\documentclass[11pt,oneside,openany]{book}
\usepackage[paperwidth=7in,paperheight=10in,margin=.75in,headheight=20pt]{geometry}
\usepackage[X2,LGR,T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage[latin,ngerman,english]{babel}
\usepackage{textalpha}
\usepackage{fix-cm}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{graphicx}
\usepackage{array}
\usepackage{microtype}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{longtable}
\usepackage{pict2e}
\usepackage{tikz}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=-1,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage]{zref}
\newcommand{\DepositEntry}[3]{\par\noindent\ifnum#1<0 \medskip\textbf{\hyperlink{#3}{#2}}\else\hspace*{1.6em}\hyperlink{#3}{#2}\fi\dotfill\zref[abspage]{#3}\par}
\hypersetup{pdftitle={Carl Friedrich Gauss, Collected Works (Werke), Volume II (1876): Higher Arithmetic, original Latin and German text with English and modern German translations},pdfauthor={Carl Friedrich Gauss}}
\newcommand{\EdPrefix}{}
\makeatletter\NewCommandCopy\Gauss@pdfbookmark*{\pdfbookmark}[3][0]{\begingroup\def\ {-}\def~{-}\let\protect\@empty\edef\x{\endgroup\noexpand\Gauss@pdfbookmark[#1]{\unexpanded{#2}}{#3}}\x}\makeatother
\makeatletter\newcommand{\GaussNewcommand}{\@ifstar{\Gauss@nc{*}}{\Gauss@nc{}}}\def\Gauss@nc#1#2{\let#2\@undefined\newcommand#1{#2}}\makeatother
\providecommand{\BookRunningTitle}{}
\makeatletter\@ifpackageloaded{graphicx}{}{\usepackage{graphicx}}\@ifpackageloaded{microtype}{}{\usepackage{microtype}}\@ifpackageloaded{adjustbox}{}{\usepackage{adjustbox}}\makeatother
\providecommand{\addfontfeatures}[1]{\lsstyle}\providecommand{\addfontfeature}[1]{\lsstyle}
\DeclareFontFamily{U}{wasy}{}
\DeclareFontShape{U}{wasy}{m}{n}{<-5.5> wasy5 <5.5-6.5> wasy6 <6.5-7.5> wasy7 <7.5-8.5> wasy8 <8.5-9.5> wasy9 <9.5-> wasy10}{}
\DeclareFontShape{U}{wasy}{b}{n}{<-> ssub * wasy/m/n}{}
\DeclareFontShape{U}{wasy}{bx}{n}{<-> ssub * wasy/m/n}{}

\input{glyphtounicode}
\pdfglyphtounicode{tfm:wasy5/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy5/descnode}{260B}
\pdfglyphtounicode{tfm:wasy5/opposition}{260D}
\pdfglyphtounicode{tfm:wasy5/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy5/earth}{2641}
\pdfglyphtounicode{tfm:wasy5/mercury}{263F}
\pdfglyphtounicode{tfm:wasy5/taurus}{2649}
\pdfglyphtounicode{tfm:wasy5/virgo}{264D}
\pdfglyphtounicode{tfm:wasy5/aquarius}{2652}
\pdfglyphtounicode{tfm:wasy5/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy6/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy6/descnode}{260B}
\pdfglyphtounicode{tfm:wasy6/opposition}{260D}
\pdfglyphtounicode{tfm:wasy6/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy6/earth}{2641}
\pdfglyphtounicode{tfm:wasy6/mercury}{263F}
\pdfglyphtounicode{tfm:wasy6/taurus}{2649}
\pdfglyphtounicode{tfm:wasy6/virgo}{264D}
\pdfglyphtounicode{tfm:wasy6/aquarius}{2652}
\pdfglyphtounicode{tfm:wasy6/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy7/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy7/descnode}{260B}
\pdfglyphtounicode{tfm:wasy7/opposition}{260D}
\pdfglyphtounicode{tfm:wasy7/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy7/earth}{2641}
\pdfglyphtounicode{tfm:wasy7/mercury}{263F}
\pdfglyphtounicode{tfm:wasy7/taurus}{2649}
\pdfglyphtounicode{tfm:wasy7/virgo}{264D}
\pdfglyphtounicode{tfm:wasy7/aquarius}{2652}
\pdfglyphtounicode{tfm:wasy7/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy8/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy8/descnode}{260B}
\pdfglyphtounicode{tfm:wasy8/opposition}{260D}
\pdfglyphtounicode{tfm:wasy8/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy8/earth}{2641}
\pdfglyphtounicode{tfm:wasy8/mercury}{263F}
\pdfglyphtounicode{tfm:wasy8/taurus}{2649}
\pdfglyphtounicode{tfm:wasy8/virgo}{264D}
\pdfglyphtounicode{tfm:wasy8/aquarius}{2652}
\pdfglyphtounicode{tfm:wasy8/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy9/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy9/descnode}{260B}
\pdfglyphtounicode{tfm:wasy9/opposition}{260D}
\pdfglyphtounicode{tfm:wasy9/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy9/earth}{2641}
\pdfglyphtounicode{tfm:wasy9/mercury}{263F}
\pdfglyphtounicode{tfm:wasy9/taurus}{2649}
\pdfglyphtounicode{tfm:wasy9/virgo}{264D}
\pdfglyphtounicode{tfm:wasy9/aquarius}{2652}
\pdfglyphtounicode{tfm:wasy9/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy10/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy10/descnode}{260B}
\pdfglyphtounicode{tfm:wasy10/opposition}{260D}
\pdfglyphtounicode{tfm:wasy10/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy10/earth}{2641}
\pdfglyphtounicode{tfm:wasy10/mercury}{263F}
\pdfglyphtounicode{tfm:wasy10/taurus}{2649}
\pdfglyphtounicode{tfm:wasy10/virgo}{264D}
\pdfglyphtounicode{tfm:wasy10/aquarius}{2652}
\pdfglyphtounicode{tfm:wasy10/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasyb10/ascnode}{260A}
\pdfglyphtounicode{tfm:wasyb10/descnode}{260B}
\pdfglyphtounicode{tfm:wasyb10/opposition}{260D}
\pdfglyphtounicode{tfm:wasyb10/jupiter}{2643}
\pdfglyphtounicode{tfm:wasyb10/earth}{2641}
\pdfglyphtounicode{tfm:wasyb10/mercury}{263F}
\pdfglyphtounicode{tfm:wasyb10/taurus}{2649}
\pdfglyphtounicode{tfm:wasyb10/virgo}{264D}
\pdfglyphtounicode{tfm:wasyb10/aquarius}{2652}
\pdfglyphtounicode{tfm:wasyb10/rightmoon}{263D}
\newcommand{\GaussGlyph}[2]{\leavevmode\pdfliteral page{/Span<</ActualText<FEFF#1>>>BDC}%
\ifnum\pdfstrcmp{#1}{03D0}=0 \raisebox{-0.0100em}{\includegraphics[height=0.7260em]{#2}}%
\else\raisebox{-0.1255em}{\includegraphics[height=0.8569em]{#2}}\fi\pdfliteral page{EMC}}
\begin{document}
\frontmatter
\pdfbookmark[-1]{About this deposit}{deposit-about}
\begin{titlepage}
\centering
\vspace*{2.2cm}
{\Large Carl Friedrich Gauss\par}
\vspace{1.2em}
{\Huge Collected Works\par}
\vspace{0.4em}
{\large (Werke)\par}
\vspace{1.4em}
{\LARGE Volume II\par}
\vspace{0.6em}
{\large G\"ottingen, 1863; second impression, 1876\par}
\vspace{2em}
{\large Higher arithmetic: the papers on quadratic and biquadratic residues\\ and on the summation of series, Gauss's notices,\\ the manuscript papers and tables, and the editor's remarks\par}
\vspace{2.5em}
{\large \hyperlink{part-orig}{Part I. Original text (Latin and German)}\par\medskip \hyperlink{part-en}{Part II. English translation}\par\medskip \hyperlink{part-de}{Part III. Modern German translation}\par}
\vfill
{\small \textbf{AI-transcribed original; AI-translated English and modern German, under the coordination of Floris Alderliefste.}\par\medskip
Original transcription and editable figures: GPT-6 Astra (6.0), OpenAI Codex, reasoning effort max. Translations: GPT-6.1 Sol, OpenAI Codex, reasoning effort max. Second-pass checks and corrections: GPT-6 Astra (OpenAI), ChatGPT Pro mode. This one-document form: Claude Opus 5.5 (Anthropic), effort max; assembled from the corrected sources by Claude Fable 5.2 (Anthropic), effort max.\par\medskip
Gauss's text and Schering's editorial matter are in the public domain. Where any rights exist in the AI-produced transcription, translations, corrections and typesetting, they are dedicated to the public domain under CC0~1.0.\par}
\end{titlepage}

\chapter*{Contents}
\markboth{Contents}{Contents}
\noindent\emph{Page numbers here count the pages of this PDF; each part keeps its own page numbers inside.}\par\medskip
\DepositEntry{0}{About this deposit}{deposit-about}
\DepositEntry{-1}{Part I. Original text}{part-orig}
\DepositEntry{0}{Werke. Band II}{orig-half-title}
\DepositEntry{0}{Zweiter Abdruck. 1876}{orig-volume-title}
\DepositEntry{0}{Theorematis arithmetici demonstratio nova}{orig-paper-one-title}
\DepositEntry{0}{Summatio quarumdam serierum singularium}{orig-paper-two-title}
\DepositEntry{0}{Theorematis fundamentalis in doctrina de residuis quadraticis demonstrationes et ampliationes novae}{orig-paper-three-title}
\DepositEntry{0}{Theoria residuorum biquadraticorum, commentatio prima}{orig-paper-four-title}
\DepositEntry{0}{Theoria residuorum biquadraticorum, commentatio secunda}{orig-paper-five-title}
\DepositEntry{0}{Anzeigen eigner Schriften}{orig-notices-title}
\DepositEntry{0}{Göttingische gelehrte Anzeigen. 1817 März 10.}{orig-notice1817march10}
\DepositEntry{0}{Göttingische gelehrta Anzeigen. 1825 April 11.}{orig-notice1825april11}
\DepositEntry{0}{Göttingische gelehrte Anzeigen. 1831 April 23.}{orig-notice1831april23}
\DepositEntry{0}{Anzeigen nicht eigner Schriften}{orig-other-notices-title}
\DepositEntry{0}{Handschriftlicher Nachlass}{orig-handschriftlicher-nachlass}
\DepositEntry{0}{Solutio congruentiae X\textasciicircum{}m-1\ensuremath{\equiv}0. Analysis residuorum}{orig-analysis-residuorum-pars-prior}
\DepositEntry{0}{Disquisitiones generales de congruentiis}{orig-disquisitiones-generales-de-congruentiis}
\DepositEntry{0}{Bemerkungen zur Analysis residuorum}{orig-bemerkungen-analysis-residuorum}
\DepositEntry{0}{Disquisitionum circa aequationes puras ulterior evolutio}{orig-aequationes-purae}
\DepositEntry{0}{Démonstration de quelques théorèmes concernants les périodes}{orig-periodes-classes}
\DepositEntry{0}{De nexu inter multitudinem classium. I}{orig-nexus-prior}
\DepositEntry{0}{De nexu inter multitudinem classium. II}{orig-nexus-second-prior}
\DepositEntry{0}{De nexu. Fragmentum III}{orig-nexus-fragment-III}
\DepositEntry{0}{De nexu. Fragmentum IV}{orig-nexus-fragment-IV}
\DepositEntry{0}{De nexu. Fragmentum V}{orig-nexus-fragment-V}
\DepositEntry{0}{De nexu. Fragmentum VI}{orig-nexus-fragment-VI}
\DepositEntry{0}{De nexu. Fragmentum VII}{orig-nexus-fragment-VII}
\DepositEntry{0}{De nexu. Fragmentum VIII}{orig-nexus-fragment-VIII}
\DepositEntry{0}{De nexu. Fragmentum IX}{orig-nexus-fragment-IX}
\DepositEntry{0}{De nexu. Fragmentum X}{orig-nexus-fragment-X}
\DepositEntry{0}{Bemerkungen zu De nexu}{orig-nexus-bemerkungen}
\DepositEntry{0}{Geometrische Seite der ternären Formen}{orig-ternary-geometry}
\DepositEntry{0}{Zur Theorie der biquadratischen Reste}{orig-nachlass-biquadratic}
\DepositEntry{0}{Zur Theorie der biquadratischen Reste. IV.}{orig-nachlass-biquadratic-IV}
\DepositEntry{0}{Zur Theorie der complexen Zahlen}{orig-nachlass-complexe-zahlen}
\DepositEntry{0}{Tafel des quadratischen Characters}{orig-quadratic-character-table}
\DepositEntry{0}{Tafel zur Verwandlung gemeiner Brüche in Decimalbrüche}{orig-decimal-table}
\DepositEntry{0}{Tafel der Frequenz der Primzahlen}{orig-prime-frequency-table}
\DepositEntry{0}{Gauss an Enke}{orig-gauss-an-enke-1849}
\DepositEntry{0}{Tafel der Anzahl der Classen binarer quadratischer Formen}{orig-class-count-table}
\DepositEntry{0}{Tafel zur Cyklotechnie}{orig-cyklotechnie}
\DepositEntry{0}{Circuli quadratura nova}{orig-circuli-quadratura-nova}
\DepositEntry{0}{Zur Berechnung der gemeinen Logarithmen}{orig-gemeine-logarithmen}
\DepositEntry{0}{Quadratorum myrias prima}{orig-quadratorum-myrias-prima}
\DepositEntry{0}{Indices der Primzahlen im höhern Zahlenreiche}{orig-indices-primes-higher}
\DepositEntry{0}{Hülfstafel bei Auflösung der unbestimmten Gleichung}{orig-hulfstafel-ausschliessung}
\DepositEntry{0}{Sectio octava. Quarundam disquisitionum ad circuli sectionem pertinentium uberior consideratio.}{orig-sectio-octava}
\DepositEntry{0}{Gauss an Dirichlet.}{orig-gauss-an-dirichlet}
\DepositEntry{0}{Bemerkungen.}{orig-bemerkungen-second-impression}
\DepositEntry{0}{Inhalt.}{orig-historical-contents}
\DepositEntry{-1}{Part II. English translation}{part-en}
\DepositEntry{0}{Translation sources and terminology}{en-translation-sources-II}
\DepositEntry{0}{Collected Works. Volume II}{en-half-title}
\DepositEntry{0}{Second printing. 1876}{en-volume-title}
\DepositEntry{0}{A new proof of an arithmetical theorem}{en-paper-one-title}
\DepositEntry{0}{Summation of certain special series}{en-paper-two-title}
\DepositEntry{0}{New Proofs and Extensions of the Fundamental Theorem in the Theory of Quadratic Residues}{en-paper-three-title}
\DepositEntry{0}{Theory of Biquadratic Residues: First Paper}{en-paper-four-title}
\DepositEntry{0}{Theory of Biquadratic Residues: Second Paper}{en-paper-five-title}
\DepositEntry{0}{Reviews of His Own Writings}{en-notices-title}
\DepositEntry{0}{Göttingische gelehrte Anzeigen. 1817 March 10.}{en-notice1817march10}
\DepositEntry{0}{Göttingische gelehrta Anzeigen. 1825 April 11.}{en-notice1825april11}
\DepositEntry{0}{Göttingische gelehrte Anzeigen. 1831, April 23.}{en-notice1831april23}
\DepositEntry{0}{Reviews of Other Authors' Writings}{en-other-notices-title}
\DepositEntry{0}{Manuscript Papers}{en-handschriftlicher-nachlass}
\DepositEntry{0}{Solution of a Pure Congruence. Analysis of Residues}{en-analysis-residuorum-pars-prior}
\DepositEntry{0}{General Investigations of Congruences}{en-disquisitiones-generales-de-congruentiis}
\DepositEntry{0}{Remarks on the Analysis Residuorum}{en-bemerkungen-analysis-residuorum}
\DepositEntry{0}{Further Development of the Investigations of Pure Equations}{en-aequationes-purae}
\DepositEntry{0}{Proof of Some Theorems Concerning the Periods of Classes}{en-periodes-classes}
\DepositEntry{0}{The Number of Classes and Their Determinant. I}{en-nexus-prior}
\DepositEntry{0}{The Number of Classes and Their Determinant. II}{en-nexus-second-prior}
\DepositEntry{0}{On the Connection. Fragment III}{en-nexus-fragment-III}
\DepositEntry{0}{On the Connection. Fragment IV}{en-nexus-fragment-IV}
\DepositEntry{0}{On the Connection. Fragment V}{en-nexus-fragment-V}
\DepositEntry{0}{On the Connection. Fragment VI}{en-nexus-fragment-VI}
\DepositEntry{0}{On the Connection. Fragment VII}{en-nexus-fragment-VII}
\DepositEntry{0}{On the Connection. Fragment VIII}{en-nexus-fragment-VIII}
\DepositEntry{0}{On the Connection. Fragment IX}{en-nexus-fragment-IX}
\DepositEntry{0}{On the Connection. Fragment X}{en-nexus-fragment-X}
\DepositEntry{0}{Remarks on On the Connection}{en-nexus-bemerkungen}
\DepositEntry{0}{Geometrical Aspect of Ternary Forms}{en-ternary-geometry}
\DepositEntry{0}{On the Theory of Biquadratic Residues}{en-nachlass-biquadratic}
\DepositEntry{0}{On the Theory of Biquadratic Residues. IV.}{en-nachlass-biquadratic-IV}
\DepositEntry{0}{On the Theory of Complex Numbers}{en-nachlass-complexe-zahlen}
\DepositEntry{0}{Table of the Quadratic Character}{en-quadratic-character-table}
\DepositEntry{0}{Table for Converting Common Fractions into Decimals}{en-decimal-table}
\DepositEntry{0}{Table of the Frequency of Prime Numbers}{en-prime-frequency-table}
\DepositEntry{0}{Gauss to Enke}{en-gauss-an-enke-1849}
\DepositEntry{0}{Table of the Number of Classes of Binary Quadratic Forms}{en-class-count-table}
\DepositEntry{0}{Table for Circle Division}{en-cyklotechnie}
\DepositEntry{0}{A New Quadrature of the Circle}{en-circuli-quadratura-nova}
\DepositEntry{0}{On Calculating Common Logarithms}{en-gemeine-logarithmen}
\DepositEntry{0}{First Ten Thousand Squares}{en-quadratorum-myrias-prima}
\DepositEntry{0}{Indices of Primes in the Higher Number Domain}{en-indices-primes-higher}
\DepositEntry{0}{Auxiliary Table for Solving the Indeterminate Equation}{en-hulfstafel-ausschliessung}
\DepositEntry{0}{Section Eight. A Fuller Consideration of Certain Investigations Concerning Circle Division.}{en-sectio-octava}
\DepositEntry{0}{Gauss to Dirichlet.}{en-gauss-an-dirichlet}
\DepositEntry{0}{Remarks.}{en-bemerkungen-second-impression}
\DepositEntry{0}{Contents.}{en-historical-contents}
\DepositEntry{-1}{Part III. Modern German translation}{part-de}
\DepositEntry{0}{Quellen und Terminologie der Übersetzungen}{de-translation-sources-II}
\DepositEntry{0}{Werke. Band II}{de-half-title}
\DepositEntry{0}{Zweiter Abdruck. 1876}{de-volume-title}
\DepositEntry{0}{Ein neuer Beweis eines arithmetischen Satzes}{de-paper-one-title}
\DepositEntry{0}{Summation einiger besonderer Reihen}{de-paper-two-title}
\DepositEntry{0}{Neue Beweise und Erweiterungen des Fundamentaltheorems in der Theorie der quadratischen Reste}{de-paper-three-title}
\DepositEntry{0}{Theorie der biquadratischen Reste: Erste Abhandlung}{de-paper-four-title}
\DepositEntry{0}{Theorie der biquadratischen Reste: Zweite Abhandlung}{de-paper-five-title}
\DepositEntry{0}{Besprechungen eigener Schriften}{de-notices-title}
\DepositEntry{0}{Göttingische gelehrte Anzeigen. 1817 März 10.}{de-notice1817march10}
\DepositEntry{0}{Göttingische gelehrta Anzeigen. 1825 April 11.}{de-notice1825april11}
\DepositEntry{0}{Göttingische gelehrte Anzeigen. 1831, 23. April.}{de-notice1831april23}
\DepositEntry{0}{Besprechungen fremder Schriften}{de-other-notices-title}
\DepositEntry{0}{Handschriftlicher Nachlass}{de-handschriftlicher-nachlass}
\DepositEntry{0}{Lösung einer reinen Kongruenz. Lehre von den Resten}{de-analysis-residuorum-pars-prior}
\DepositEntry{0}{Allgemeine Untersuchungen über Kongruenzen}{de-disquisitiones-generales-de-congruentiis}
\DepositEntry{0}{Bemerkungen zur Analysis Residuorum}{de-bemerkungen-analysis-residuorum}
\DepositEntry{0}{Weitere Entwicklung der Untersuchungen über reine Gleichungen}{de-aequationes-purae}
\DepositEntry{0}{Beweis einiger Sätze über die Perioden der Klassen}{de-periodes-classes}
\DepositEntry{0}{Klassenanzahl und Determinante. I}{de-nexus-prior}
\DepositEntry{0}{Klassenanzahl und Determinante. II}{de-nexus-second-prior}
\DepositEntry{0}{Über den Zusammenhang. Fragment III}{de-nexus-fragment-III}
\DepositEntry{0}{Über den Zusammenhang. Fragment IV}{de-nexus-fragment-IV}
\DepositEntry{0}{Über den Zusammenhang. Fragment V}{de-nexus-fragment-V}
\DepositEntry{0}{Über den Zusammenhang. Fragment VI}{de-nexus-fragment-VI}
\DepositEntry{0}{Über den Zusammenhang. Fragment VII}{de-nexus-fragment-VII}
\DepositEntry{0}{Über den Zusammenhang. Fragment VIII}{de-nexus-fragment-VIII}
\DepositEntry{0}{Über den Zusammenhang. Fragment IX}{de-nexus-fragment-IX}
\DepositEntry{0}{Über den Zusammenhang. Fragment X}{de-nexus-fragment-X}
\DepositEntry{0}{Bemerkungen zu Über den Zusammenhang}{de-nexus-bemerkungen}
\DepositEntry{0}{Geometrische Seite der ternären Formen}{de-ternary-geometry}
\DepositEntry{0}{Zur Theorie der biquadratischen Reste}{de-nachlass-biquadratic}
\DepositEntry{0}{Zur Theorie der biquadratischen Reste. IV.}{de-nachlass-biquadratic-IV}
\DepositEntry{0}{Zur Theorie der komplexen Zahlen}{de-nachlass-complexe-zahlen}
\DepositEntry{0}{Tafel des quadratischen Charakters}{de-quadratic-character-table}
\DepositEntry{0}{Tafel zur Umwandlung gewöhnlicher Brüche in Dezimalbrüche}{de-decimal-table}
\DepositEntry{0}{Tafel der Häufigkeit der Primzahlen}{de-prime-frequency-table}
\DepositEntry{0}{Gauss an Enke}{de-gauss-an-enke-1849}
\DepositEntry{0}{Tafel der Anzahl der Klassen binärer quadratischer Formen}{de-class-count-table}
\DepositEntry{0}{Tafel zur Kreisteilung}{de-cyklotechnie}
\DepositEntry{0}{Neue Quadratur des Kreises}{de-circuli-quadratura-nova}
\DepositEntry{0}{Zur Berechnung der gewöhnlichen Logarithmen}{de-gemeine-logarithmen}
\DepositEntry{0}{Die ersten zehntausend Quadrate}{de-quadratorum-myrias-prima}
\DepositEntry{0}{Indizes der Primzahlen im höheren Zahlenbereich}{de-indices-primes-higher}
\DepositEntry{0}{Hilfstafel zur Lösung der unbestimmten Gleichung}{de-hulfstafel-ausschliessung}
\DepositEntry{0}{Achter Abschnitt. Ausführlichere Betrachtung einiger Untersuchungen zur Kreisteilung.}{de-sectio-octava}
\DepositEntry{0}{Gauss an Dirichlet.}{de-gauss-an-dirichlet}
\DepositEntry{0}{Bemerkungen.}{de-bemerkungen-second-impression}
\DepositEntry{0}{Inhalt.}{de-historical-contents}

\chapter*{About this deposit}\hypertarget{deposit-about}{}\zlabel{deposit-about}
\markboth{About this deposit}{About this deposit}

\section*{This volume}
Volume~II of Gauss's collected works (\emph{Carl Friedrich Gauss Werke, Band~II}, K\"onigliche Gesellschaft der Wissenschaften zu G\"ottingen, 1863; second impression 1876; edited by Ernst Schering) holds Gauss's papers on higher arithmetic: \emph{Theorematis arithmetici demonstratio nova}, \emph{Summatio quarumdam serierum singularium}, \emph{Theorematis fundamentalis in doctrina de residuis quadraticis demonstrationes et ampliationes novae}, and the two papers \emph{Theoria residuorum biquadraticorum}; his notices of his own and of other authors' writings in the \emph{G\"ottingische gelehrte Anzeigen}; the manuscript papers from his Nachlass (among them the analysis of residues, the general investigations of congruences, the papers on the number of classes of binary quadratic forms, the geometrical aspect of ternary forms, the theory of biquadratic residues and of complex numbers, and the text headed \emph{Sectio octava} on circle division); his numerical tables (the quadratic character, the frequency of primes with his letter to Encke of 1849, the number of classes of binary quadratic forms, circle division and others); letters to Dirichlet; and the editor's remarks. This deposit gives the volume three times, in this order:
\begin{itemize}
\item Part I, the original text, Latin and German, transcribed from the scan;
\item Part II, an English translation;
\item Part III, a modern German translation.
\end{itemize}
Each part keeps its own title pages and page numbers. The contents page links to each part and its sections, and the PDF opens with its bookmarks, which lead to the same places. Marks of the form \emph{native-NNN} in the source files record where a page of the scan begins.

\section*{Source}
The text follows the second impression of 1876, in the University of California Libraries copy digitized by the Internet Archive (\url{https://archive.org/details/werkecarlf02gausrich}); \emph{native-NNN} counts the pages of that scan. The 1863 first printing is at the G\"ottinger Digitalisierungszentrum, PPN23599524X (\url{https://gdz.sub.uni-goettingen.de/id/PPN23599524X}).

\section*{Who made it}
The transcription, the translations, the corrections and the typesetting are AI-produced:
\begin{itemize}
\item the original-language transcription and its editable figures: OpenAI Codex, GPT-6 Astra (6.0) at reasoning effort max (October--November 2026);
\item the English and modern German translations: OpenAI Codex, GPT-6.1 Sol at reasoning effort max (October--November 2026);
\item the second-pass checks and corrections: GPT-6 Astra (OpenAI), ChatGPT Pro mode (12--14 December 2026);
\item this one-document form for Hexagon, which accepts pdfLaTeX sources only: Claude Opus~5.5 (Anthropic) at effort max, 7~December 2026. The three editions were typeset as separate books; here they are set with pdfLaTeX in Latin Modern, on one page size, with the editions' words unchanged. It was assembled from the corrected sources by Claude Fable~5.2 (Anthropic) at effort max, 15~December 2026.
\end{itemize}

\section*{How the editions were made}
\emph{Transcription.} The Codex sessions worked in bounded, non-overlapping assignments. Their returns were spot-checked against the scan, each observed error was recorded, and the working instructions were revised and tested again on fresh pages. Historical wording, spellings, numerical irregularities and printed references keep the source's sequence; the historical errata stay separate from the passages they correct.

\emph{Translations.} They were made from Gauss's original-language text, which remains the mathematical source. Terminology and usage follow named human references (listed below). Passages that Gauss or his editors wrote in German appear in modern German in the German translation, with the historical originals in Part I; historical editorial contributions keep their authorship and signatures.

\section*{Check state}
The editions were spot-checked against the scan in November 2026. In December 2026 the 47 places of this volume that the first pass had marked as doubtful were checked against the scans a second time, each change with an independent second reading, and damaged print was settled from a second copy where one exists (GPT-6 Astra (OpenAI), ChatGPT Pro mode, 12--14 December 2026). Not every page was read a second time. Corrections are welcome.

\section*{Human work used}
The translations credit H.~Maser; James Caddall Morehead and Adam Miller Hiltebeitel; and Paul Taylor and Bernard Leak, with the other terminology references below, for their stated roles. Our translations are not attributed to them.

\section*{Rights}
Gauss's text and Schering's editorial matter are in the public domain. The AI-produced transcription, translations, corrections and typesetting are dedicated to the public domain under CC0~1.0 (\url{https://creativecommons.org/publicdomain/zero/1.0/}).

\section*{The XeLaTeX editions}
The three editions as separate books with their PDFs, together with the other volumes, are at \url{https://github.com/KokunoYumeto/gauss-collected-works}.

{\raggedright

\selectlanguage{english}
\section*{Translation sources and terminology}
These English and German texts are translated from Gauss's original-language editions. Earlier translations are consulted to standardize mathematical terminology and usage; they are not reproduced as this edition's running text. The original mathematical formulations remain those of Gauss's source.
\begin{itemize}
\item H. Maser, German editor and translator, \emph{Carl Friedrich Gauss' Untersuchungen über höhere Arithmetik}, Berlin: Julius Springer, 1889. Reference for German arithmetical terminology and corresponding passages. \url{https://archive.org/details/carlfriedrichga00gausgoog}
\item James Caddall Morehead and Adam Miller Hiltebeitel, translators, \emph{General Investigations of Curved Surfaces of 1827 and 1825}, Princeton University Library, 1902; Project Gutenberg 36856. Reference for English mathematical terminology and usage. \url{https://www.gutenberg.org/ebooks/36856}
\item Paul Taylor with Bernard Leak, English translation of Gauss's second proof of the fundamental theorem of algebra, 1983. Reference for English mathematical terminology and usage. \url{https://www.paultaylor.eu/misc/gauss.html}
\item Ulrich Görtz, \emph{Algebra}, Wintersemester 2021/22, Section 3.1; \emph{Lineare Algebra II}, Sommersemester 2021, Section 18.4. References for contemporary German terminology. \url{https://math.ug/a-ws2122/sect0006.html} and \url{https://math.ug/la2-ss21/sec-quotient-ring.html}
\item Nikolay Moshchevitin, \emph{Eine Bemerkung über positiv definite quadratische Formen und rationale Punkte}, arXiv:1510.06214v3. Reference for German quadratic-form terminology. \url{https://arxiv.org/abs/1510.06214v3}
\end{itemize}
The geometrical and algebraic references are used for language in their respective subjects. They do not supply replacement text or proofs for these arithmetic papers.
\selectlanguage{ngerman}
\section*{Quellen und Terminologie der Übersetzungen}
Die englischen und deutschen Texte sind aus Gauss' originalsprachlichen Ausgaben übersetzt. Frühere Übersetzungen dienen dem Abgleich der mathematischen Terminologie und des Sprachgebrauchs; ihr Wortlaut wird nicht als fortlaufender Text dieser Ausgabe übernommen. Die mathematischen Formulierungen bleiben die der Originalvorlage. Die oben genannten Übersetzer und Autoren werden für diese terminologische Nutzung gewürdigt.

}

\clearpage
\markboth{}{}
\renewcommand{\EdPrefix}{orig-}
\pdfbookmark[-1]{Part I. Original text}{orig-edition}
\hypertarget{part-orig}{}\zlabel{part-orig}
\begingroup
\def\BookRunningTitle{Theorematis arithmetici demonstratio nova}
\setlength{\parindent}{1.2em}
\setlength{\parskip}{0pt plus .3pt}
\setlength{\emergencystretch}{1.4em}
\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small\nouppercase{\BookRunningTitle}}
\fancyfoot[C]{\thepage}
\GaussNewcommand{\headrulewidth}{.25pt}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{native-#1}{}\label{native-#1}}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{paper-one-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\GaussNewcommand{\BookRule}[1]{\par\smallskip\centerline{\rule{#1}{.35pt}}\smallskip}
\GaussNewcommand{\dotsfour}{\mathinner{.\,.\,.\,.}}
\GaussNewcommand{\dotstwo}{\mathinner{.\,.}}
\GaussNewcommand{\dotsfive}{\mathinner{.\,.\,.\,.\,.}}
\GaussNewcommand{\pdot}{\mathbin{.}}
\GaussNewcommand{\gbr}[1]{\left[#1\right]}
\providecommand{\GaussBetaFont}{}
\GaussNewcommand{\varbeta}{\mathord{\text{\GaussGlyph{03D0}{GaussBetaSymbol.pdf}}}}
\widowpenalty=10000\clubpenalty=10000\displaywidowpenalty=10000
\raggedbottom
\ifdefined\SourceBraceBox\else\newsavebox{\SourceBraceBox}\fi
\GaussNewcommand{\SourceVectorBrace}[1]{\begingroup
\sbox{\SourceBraceBox}{$\displaystyle #1$}%
\vcenter{\offinterlineskip\hbox{\resizebox{\wd\SourceBraceBox}{4pt}{%
\setlength{\unitlength}{1pt}\begin{picture}(100,8)
\linethickness{.45pt}
\qbezier(0,0)(0,4)(5,4)\put(5,4){\line(1,0){40}}
\qbezier(45,4)(50,4)(50,8)\qbezier(50,8)(50,4)(55,4)
\put(55,4){\line(1,0){40}}\qbezier(95,4)(100,4)(100,0)
\end{picture}}}\kern1pt\hbox{\usebox{\SourceBraceBox}}}\endgroup}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}


\frontmatter
\thispagestyle{empty}\SourceLeaf{7}
\pdfbookmark[0]{Werke. Band II}{orig-half-title}\hypertarget{orig-half-title}{}\zlabel{orig-half-title}
\begin{center}
\vspace*{1.8in}
{\Large CARL FRIEDRICH GAUSS WERKE\par}
\vspace{.5in}
{\large BAND II.\par}
\end{center}
\clearpage
\thispagestyle{empty}\SourceLeaf{9}
\pdfbookmark[0]{Zweiter Abdruck. 1876}{orig-volume-title}\hypertarget{orig-volume-title}{}\zlabel{orig-volume-title}
\begin{center}
{\Large CARL FRIEDRICH GAUSS\par}
\vspace{.35in}{\Huge WERKE\par}
\vspace{.35in}{\large ZWEITER BAND.\par}
\vspace{.2in}\includegraphics[width=1.6in]{orig_title_profile_contrast.png}\par
\vspace{.3in}{\large ZWEITER ABDRUCK\par}
\vspace{.2in}HERAUSGEGEBEN\par
\smallskip{\small VON DER\par}
\medskip{\small KÖNIGLICHEN GESELLSCHAFT DER WISSENSCHAFTEN\par}
\smallskip{\small ZU\par}
\medskip{\large GÖTTINGEN\par}
\smallskip1876.
\end{center}
\clearpage
\thispagestyle{empty}\SourceLeaf{11}
\pdfbookmark[0]{Theorematis arithmetici demonstratio nova}{orig-paper-one-title}\hypertarget{orig-paper-one-title}{}\zlabel{orig-paper-one-title}
\begin{center}
\vspace*{.8in}
{\Large THEOREMATIS ARITHMETICI\par}
\bigskip{\large DEMONSTRATIO NOVA\par}
\vspace{.6in}AUCTORE\par
\bigskip{\large CAROLO FRIDERICO GAUSS\par}
\vspace{.3in}{\small SOCIETATI REGIAE SCIENTIARUM TRADITA IAN. 15. 1808.\par}
\vspace{.65in}\rule{.85\linewidth}{.3pt}\par
\smallskip{\small Commentationes societatis regiae scientiarum Gottingensis. Vol. \textsc{xvi}.\par}
{\small Gottingae \textsc{mdcccviii}.\par}
\smallskip\rule{.85\linewidth}{.3pt}
\end{center}
\clearpage

\mainmatter
\SourceLeaf{13}%
\begin{center}\Large THEOREMATIS ARITHMETICI\end{center}

\begin{center}\large DEMONSTRATIO NOVA.\end{center}

\BookRule{35mm}

\Article{1}

Quaestiones ex arithmetica sublimiori saepenumero phaenomenon singulare offerunt, quod in analysi longe rarius occurrit, atque ad illarum illecebras augendas multum confert.  Dum scilicet in disquisitionibus analyticis plerumque ad veritates novas pertingere non licet, nisi prius principiis, quibus innituntur, quaeque ad eas viam quasi patefacere debent, penitus potiti simus: contra in arithmetica frequentissime per inductionem fortuna quadam inopinata veritates elegantissimae novae prosiliunt, quarum demonstrationes tam profunde latent tantisque tenebris obvolutae sunt, ut omnes conatus eludant, acerrimisque perscrutationibus aditum denegent.  Tantus porro adest tamque mirus inter veritates arithmeticas, primo aspectu maxime heterogeneas, nexus, ut haud raro, dum longe alia quaerimus, tandem ad demonstrationem tantopere exoptatam longisque antea meditationibus frustra quaesitam longe alia via quam qua exspectata fuerat felicissime perveniamus.  Plerumque autem huiusmodi veritates eius sunt indolis, ut pluribus viis valde diversis adiri queant, nec semper viae brevissimae sint, quae primo se offerunt.  In magno itaque certe pretio habendum erit, si, tali veritate longe incassum ventilata, dein demonstrata quidem sed per ambages abstrusiores, tandem viam simplicissimam atque genuinam detegere contigerit.

\Article{2}

Inter quaestiones, de quibus in art. praec. diximus, locum insignem tenet theorema omnem fere theoriam residuorum quadraticorum continens, quod in \emph{Disquisitionibus arithmeticis} (Sect. IV.) \emph{theorematis fundamentalis} nomine distinctum \SourceLeaf{14}est.  Pro \emph{primo} huius elegantissimi theorematis inventore ill. \textsc{Legendre} absque dubio habendus est, postquam longe antea summi geometrae \textsc{Euler} et \textsc{Lagrange} plures eius casus speciales iam per inductionem detexerant.  Conatibus horum virorum circa demonstrationem enumerandis hic non immoror; adeant quibus volupe est opus modo commemoratum.  Adiicere liceat tantummodo, in confirmationem eorum, quae in art. praec. prolata sunt, quae ad meos conatus pertinent.  In ipsum theorema proprio marte incideram anno 1795, dum omnium, quae in arithmetica sublimiori iam elaborata fuerant, penitus ignarus et a subsidiis literariis omnino praeclusus essem: sed per integrum annum me torsit, operamque enixissimam effugit, donec tandem demonstrationem in Sectione quarta operis illius traditam nactus essem.  Postea tres aliae principiis prorsus diversis innixae se mihi obtulerunt, quarum unam in Sectione quinta tradidi, reliquas elegantia illa haud inferiores alia occasione publici iuris faciam.  Sed omnes hae demonstrationes, etiamsi respectu rigoris nihil desiderandum relinquere videantur, e principiis nimis heterogeneis derivatae sunt, prima forsan excepta, quae tamen per ratiocinia magis laboriosa procedit, operationibusque prolixioribus premitur.  Demonstrationem itaque \emph{genuinam} hactenus haud affuisse non dubito pronunciare: esto iam penes peritos iudicium, an ea, quam nuper detegere successit, quamque pagellae sequentes exhibent, hoc nomine decorari mereatur.

\Article{3}

\textsc{Theorema.}  \emph{Sit $p$ numerus primus positivus; $k$ integer quicunque per $p$ non} \emph{divisibilis;}

\[
\begin{aligned}
A &\quad \text{\emph{complexus numerorum}}\quad 1,\ 2,\ 3\ \dotsfour\ \tfrac12(p-1)\\
B &\quad \text{\emph{complexus horum}}\quad \tfrac12(p+1),\ \tfrac12(p+3),\ \tfrac12(p+5)\ \dotsfour\ p-1
\end{aligned}
\]

\emph{Capiantur residua minima positiva productorum ex $k$ in singulos numeros $A$ secundum modulum $p$, quae manifesto omnia diversa erunt, atque partim ad $A$ partim ad} \emph{$B$ pertinebunt.  Iam si ad $B$ omnino $\mu$ residua pertinere supponantur, erit $k$ vel residuum vel non-residuum quadraticum ipsius $p$, prout $\mu$ par est vel impar.}

\emph{Dem.}  Sint residua ad $A$ pertinentia haec $a,\ a^{\prime}\ a^{\prime\prime}\ \dotsfour$, reliqua ad $B$ pertinentia $b,b^{\prime},b^{\prime\prime}\dotsfour$, patetque posteriorum complementa $p-b,p-b^{\prime},p-b^{\prime\prime}\dotsfour$ cuncta a numeris $a,\ a^{\prime},\ a^{\prime\prime}\ \dotsfour$ diversa esse, cum his vero simul sumta comple\SourceLeaf{15}xum $A$ explere.  Habemus itaque

\[
\begin{aligned}
1\pdot2\pdot3\ \dotsfour\ \tfrac12(p-1)=aa^{\prime} a^{\prime\prime}\ \dotsfour\ (p-b)(p-b^{\prime})(p-b^{\prime\prime})\ \dotsfour
\end{aligned}
\]

Productum posterius autem manifesto fit

\[
\begin{aligned}
&\equiv(-1)^\mu aa^{\prime} a^{\prime\prime}\ \dotsfour\ bb^{\prime} b^{\prime\prime}\ \dotsfour\ \equiv(-1)^\mu k\pdot2k\pdot3k\ \dotsfour\ \tfrac12(p-1)k\\
&\equiv(-1)^\mu k^{\frac12(p-1)}\,1\pdot2\pdot3\ \dotsfour\ \tfrac12(p-1) (\mathrm{mod.}p)
\end{aligned}
\]

Hinc erit

\[
\begin{aligned}
1\equiv(-1)^\mu k^{\frac12(p-1)}
\end{aligned}
\]

sive $k^{\frac12(p-1)}\equiv\pm1$, prout $\mu$ par est vel impar, unde theorema nostrum protinus demanat.

\Article{4}

Ratiocinia sequentia magnopere abbreviare licebit per introductionem quarundam designationum idonearum.  Exprimet igitur nobis character $(k,p)$ multitudinem productorum ex his

\[
\begin{aligned}
k,\ 2k,\ 3k\ \dotsfour\ \tfrac12(p-1)k,
\end{aligned}
\]

quorum residua minima positiva secundum modulum $p$ huius semissem superant. Porro existente $x$ quantitate quacunque non integra, per signum $[x]$ exprimemus integrum ipsa $x$ proxime minorem, ita ut $x-[x]$ semper fiat quantitas positiva intra limites $0$ et $1$ sita.  Levi iam negotio relationes sequentes evolventur:

I.  $[x]+[-x]=-1.$

II.  $[x]+h=[x+h]$, quoties $h$ est integer.

III.  $[x]+[h-x]=h-1.$

IV.  Si $x-[x]$ est fractio minor quam $\tfrac12$, erit $[2x]-2[x]=0$; si vero $x-[x]$ est maior quam $\tfrac12$, erit $[2x]-2[x]=1.$

V.  Iacente itaque residuo minimo positivo integri $h$ secundum modulum $p$ infra $\tfrac12p$, erit $\gbr{\frac{2h}{p}}-2\gbr{\frac{h}{p}}=0$; iacente autem residuo illo ultra $\tfrac12p$, erit $\gbr{\frac{2h}{p}}-2\gbr{\frac{h}{p}}=1.$

\SourceLeaf{16}%
VI.  Hinc statim sequitur $(k,p)=$

\[
\begin{aligned}
&\gbr{\frac{2k}{p}}+\gbr{\frac{4k}{p}}+\gbr{\frac{6k}{p}}\dotsfour+\gbr{\frac{(p-1)k}{p}}\\
&-2\gbr{\frac{k}{p}}-2\gbr{\frac{2k}{p}}-2\gbr{\frac{3k}{p}}\dotsfour-2\gbr{\frac{\frac12(p-1)k}{p}}.
\end{aligned}
\]

VII.  Ex VI. et I. nullo negotio derivatur

\[
\begin{aligned}
(k,p)+(-k,p)=\tfrac12(p-1)
\end{aligned}
\]

Unde sequitur, $-k$ vel eandem vel oppositam relationem ad $p$ habere (quatenus huius residuum aut non-residuum quadraticum est) ut $+k$, prout $p$ vel formae $4n+1$ fuerit, vel formae $4n+3$.  In casu priori manifesto $-1$ residuum, in posteriori non-residuum ipsius $p$ erit.

VIII.  Formulam in VI. traditam sequenti modo transformabimus. Per III. fit

\[
\begin{aligned}
\gbr{\frac{(p-1)k}{p}}&=k-1-\gbr{\frac{k}{p}},\\
\gbr{\frac{(p-3)k}{p}}&=k-1-\gbr{\frac{3k}{p}},\\
\gbr{\frac{(p-5)k}{p}}&=k-1-\gbr{\frac{5k}{p}}\dotsfour
\end{aligned}
\]

Applicando hasce substitutiones ad $\frac{p\mp1}{4}$ membra ultima seriei superioris in illa expressione, habebimus

\Needspace{8\baselineskip}\emph{primo}, quoties $p$ est formae $4n+1$

\[
\begin{aligned}
(k,p)&=\tfrac14(k-1)(p-1)\\
& -2\left\{\gbr{\frac{k}{p}}+\gbr{\frac{3k}{p}}+\gbr{\frac{5k}{p}}\dotsfour+\gbr{\frac{\frac12(p-3)k}{p}}\right\}\\
&\qquad-\left\{\gbr{\frac{k}{p}}+\gbr{\frac{2k}{p}}+\gbr{\frac{3k}{p}}\dotsfour+\gbr{\frac{\frac12(p-1)k}{p}}\right\}
\end{aligned}
\]

\Needspace{8\baselineskip}\emph{secundo}, quoties $p$ est formae $4n+3$

\[
\begin{aligned}
(k,p)&=\tfrac14(k-1)(p+1)\\
& -2\left\{\gbr{\frac{k}{p}}+\gbr{\frac{3k}{p}}+\gbr{\frac{5k}{p}}\dotsfour+\gbr{\frac{\frac12(p-1)k}{p}}\right\}\\
&\qquad-\left\{\gbr{\frac{k}{p}}+\gbr{\frac{2k}{p}}+\gbr{\frac{3k}{p}}\dotsfour+\gbr{\frac{\frac12(p-1)k}{p}}\right\}
\end{aligned}
\]

IX.  Pro casu speciali $k=+2$ e formulis modo traditis sequitur $(2,p)=\tfrac14(p\mp1)$, sumendo signum superius vel inferius, prout $p$ est formae $4n+1$ vel $4n+3$.  Erit itaque $(2,p)$ par, adeoque $2Rp$, quoties $p$ est formae $8n+1$ vel $8n+7$; contra erit $(2,p)$ impar atque $2Np$, quoties $p$ est formae $8n+3$ vel $8n+5$.

\SourceLeaf{17}%
\Article{5}

\textsc{Theorema.}  \emph{Sit $x$ quantitas positiva non integra, inter cuius multipla $x$, $2x$,} \emph{$3x\dotsfour$ usque ad $nx$ nullum fiat integer; ponatur $[nx]=h$, unde facile concluditur,} \emph{etiam inter multipla quantitatis reciprocae $\frac1x$, $\frac2x$, $\frac3x\dotsfive$ usque ad $\frac hx$ integrum non} \emph{reperiri.  Tum dico fore}

\[
\begin{aligned}
\left.\begin{aligned}
&[x]+[2x]+[3x]\dotstwo+[nx]\\
&+\gbr{\frac1x}+\gbr{\frac2x}+\gbr{\frac3x}\dotsfour+\gbr{\frac hx}
\end{aligned}\right\}=nh.
\end{aligned}
\]

\emph{Dem.}  Seriei $[x]+[2x]+[3x]\dotsfour+[nx]$, quam ponemus $=\Omega$, membra prima usque ad $\gbr{\frac1x}^{\mathrm{tum}}$ inclus. manifesto omnia erunt $=0$; sequentia usque ad $\gbr{\frac2x}^{\mathrm{tum}}$ cuncta $=1$; sequentia usque ad $\gbr{\frac3x}^{\mathrm{tum}}$ cuncta $=2$ et sic porro. Hinc fit

\[
\begin{aligned}
\left.\begin{aligned}
\Omega={}&0\times\gbr{\frac1x}\\
&+1\times\left\{\gbr{\frac2x}-\gbr{\frac1x}\right\}\\
&+2\times\left\{\gbr{\frac3x}-\gbr{\frac2x}\right\}\\
&+3\times\left\{\gbr{\frac4x}-\gbr{\frac3x}\right\}\\
&\hspace{12mm}\text{etc.}\\
&+(h-1)\left\{\gbr{\frac hx}-\gbr{\frac{h-1}{x}}\right\}\\
&+h\left\{n-\gbr{\frac hx}\right\}
\end{aligned}\right\}=hn-\gbr{\frac1x}-\gbr{\frac2x}-\gbr{\frac3x}\dotsfour-\gbr{\frac hx}
\end{aligned}
\]

Q. E. D.

\Article{6}

\textsc{Theorema.}  \emph{Designantibus $k,p$ numeros positivos impares inter se primos quoscunque, erit}

\[
\begin{aligned}
\left.\begin{aligned}
&\gbr{\frac kp}+\gbr{\frac{2k}{p}}+\gbr{\frac{3k}{p}}\dotsfour+\gbr{\frac{\frac12(p-1)k}{p}}\\
&+\gbr{\frac pk}+\gbr{\frac{2p}{k}}+\gbr{\frac{3p}{k}}\dotsfour+\gbr{\frac{\frac12(k-1)p}{k}}
\end{aligned}\right\}=\tfrac14(k-1)(p-1).
\end{aligned}
\]

\emph{Demonstr.}  Supponendo, quod licet, $k<p$, erit $\frac{\frac12(p-1)k}{p}$ minor quam $\frac12 k$, sed maior quam $\frac12(k-1)$, adeoque $\gbr{\frac{\frac12(p-1)k}{p}}=\frac12(k-1)$.  Hinc patet, theorema praesens ex praec. protinus sequi, statuendo illic $\frac kp=x$, $\frac12(p-1)=n$, adeoque $\frac12(k-1)=h$.

\SourceLeaf{18}%
Ceterum simili modo demonstrari potest, si $k$ fuerit numerus \emph{par} ad $p$ primus, fore

\[
\begin{aligned}
\left.\begin{aligned}
&\gbr{\frac kp}+\gbr{\frac{2k}{p}}+\gbr{\frac{3k}{p}}\dotsfour+\gbr{\frac{\frac12(p-1)k}{p}}\\
&+\gbr{\frac pk}+\gbr{\frac{2p}{k}}+\gbr{\frac{3p}{k}}\dotsfour+\gbr{\frac{\frac12 kp}{k}}
\end{aligned}\right\}=\tfrac14 k(p-1)
\end{aligned}
\]

At huic propositioni ad institutum nostrum non necessariae non immoramur.

\Article{7}

Iam ex combinatione theorematis praec. cum propos. VIII. art. 4. theorema fundamentale protinus demanat.  Nimirum denotantibus $k,p$ numeros primos positivos inaequales quoscunque, et ponendo

\[
\begin{aligned}
(k,p)+\gbr{\frac kp}+\gbr{\frac{2k}{p}}+\gbr{\frac{3k}{p}}\dotsfour+\gbr{\frac{\frac12(p-1)k}{p}}&=L\\
(p,k)+\gbr{\frac pk}+\gbr{\frac{2p}{k}}+\gbr{\frac{3p}{k}}\dotsfour+\gbr{\frac{\frac12(k-1)p}{k}}&=M
\end{aligned}
\]

per VIII. art. 4. patet, $L$ et $M$ semper fieri numeros pares.  At per theorema art. 6. erit

\[
\begin{aligned}
L+M=(k,p)+(p,k)+\tfrac14(k-1)(p-1)
\end{aligned}
\]

Quoties igitur $\frac14(k-1)(p-1)$ par evadit, quod fit, si vel uterque $k,p$ vel saltem alteruter est formae $4n+1$, necessario $(k,p)$ et $(p,k)$ vel ambo pares vel ambo impares esse debent.  Quoties autem $\frac14(k-1)(p-1)$ impar est, quod evenit, si uterque $k,p$ est formae $4n+3$, necessario alter numerorum $(k,p)$, $(p,k)$ par, alter impar esse debebit.  In casu priori itaque relatio ipsius $k$ ad $p$ et relatio ipsius $p$ ad $k$ (quatenus alter alterius residuum vel non-residuum est) identicae erunt, in casu posteriori oppositae.

Q. E. D.

\BookRule{35mm}

\clearpage\thispagestyle{empty}\SourceLeaf{19}
\pdfbookmark[0]{Summatio quarumdam serierum singularium}{orig-paper-two-title}\hypertarget{orig-paper-two-title}{}\zlabel{orig-paper-two-title}
\begin{center}
\vspace*{.6in}{\large SUMMATIO\par}
\bigskip{\Large QUARUMDAM SERIERUM\par}
\bigskip{\large SINGULARIUM\par}
\vspace{.65in}AUCTORE\par
\bigskip{\large CAROLO FRIDERICO GAUSS\par}
\vspace{.3in}{\small EXHIBITA SOCIETATI D. XXIV. AUGUST. MDCCCVIII.\par}
\vspace{.6in}\rule{.85\linewidth}{.3pt}\par
\smallskip{\small Commentationes societatis regiae scientiarum Gottingensis recentiores. Vol. \textsc{i}.\par}
{\small Gottingae \textsc{mdcccxi}.\par}
\smallskip\rule{.85\linewidth}{.3pt}
\end{center}

\clearpage
\GaussNewcommand{\BookRunningTitle}{Summatio quarumdam serierum singularium}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{orig-paper-two-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\SourceLeaf{21}%
\begin{center}\Large SUMMATIO\end{center}

\begin{center}\large QUARUMDAM SERIERUM SINGULARIUM.\end{center}

\BookRule{22mm}

\Article{1}

Inter veritates insigniores, ad quas theoria divisionis circuli aditum aperuit, locum haud ultimum sibi vindicat summatio in Disquiss. Arithmet. art. 356 proposita, non modo propter elegantiam suam peculiarem, miramque foecunditatem, quam fusius exponendi occasionem posthac dabit alia disquisitio, sed ideo quoque, quod eius demonstratio rigorosa atque completa difficultatibus haud vulgaribus premitur.\quad Quae sane eo minus exspectari debuissent, quum non tam in ipsum theorema cadant, quam potius in aliquam theorematis limitationem, qua neglecta demonstratio statim in promtu est, facillimeque e theoria in opere isto explicata derivatur.\quad Theorema illic exhibitum est in forma sequente.\quad Supponendo $n$ esse numerum primum, denotandoque indefinite omnia residua quadratica ipsius $n$ inter limites $1$ et $n-1$ incl. sita per $a$, omniaque non-residua inter eosdem limites iacentia per $b$, denique per $\omega$ arcum $\frac{360^{0}}{n}$, et per $k$ integrum determinatum quemcunque per $n$ non divisibilem, erit

I.\quad pro valore ipsius $n$, qui est formae $4m+1$,

\[
\begin{aligned}
\Sigma\cos ak\omega&=-\tfrac12\pm\tfrac12\surd n\\
\Sigma\cos bk\omega&=-\tfrac12\mp\tfrac12\surd n,\ \text{adeoque}\\
\Sigma\cos ak\omega-\Sigma\cos bk\omega&=\pm\surd n\\
\Sigma\sin ak\omega&=0\\
\Sigma\sin bk\omega&=0
\end{aligned}
\]

\SourceLeaf{22}%
II.\quad pro valore ipsius $n$, qui est formae $4m+3$,

\[
\begin{aligned}
\Sigma\cos ak\omega&=-\tfrac12\\
\Sigma\cos bk\omega&=-\tfrac12\\
\Sigma\sin ak\omega&=\pm\tfrac12\surd n\\
\Sigma\sin bk\omega&=\mp\tfrac12\surd n\\
\Sigma\sin ak\omega-\Sigma\sin bk\omega&=\pm\surd n
\end{aligned}
\]

Hae summationes l. c. omni rigore demonstratae sunt, neque alia difficultas hic remanet nisi in determinatione \emph{signi} quantitati radicali praefigendi.\quad Nullo quidem negotio ostendi potest, hoc signum eatenus a numero $k$ pendere, quod semper pro cunctis valoribus ipsius $k$, qui sint residua quadratica ipsius $n$, signum \emph{idem} valere debeat, et contra signum huic oppositum pro omnibus valoribus ipsius $k$, qui sint non-residua quadratica ipsius $n$.\quad Hinc totum negotium in valore $k=1$ versabitur, patetque, quam primum signum pro hoc valore valens innotuerit, pro omnibus quoque reliquis valoribus ipsius $k$ signa statim in promtu fore.\quad Verum enim vero in hac ipsa quaestione, quae primo aspectu inter faciliores referenda videtur, in difficultates improvisas incidimus, methodusque, qua ducente sine impedimentis hucusque progressi eramus, auxilium ulterius prorsus denegat.

\Article{2}

Haud abs re erit, antequam ulterius progrediamur, quaedam exempla summationis nostrae per calculum numericum evolvisse: huic vero quasdam observationes generales praemittere conveniet.

I.\quad Si in casu eo, ubi $n$ est numerus primus formae $4m+1$, omnia residua quadratica ipsius $n$ inter $1$ et $\frac12(n-1)$ incl. iacentia indefinite per $a^{\prime}$ exhibentur, omniaque non-residua inter eosdem limites per $b^{\prime}$ constat, omnes $n-a^{\prime}$ inter ipsos $a$, omnesque $n-b^{\prime}$ inter $b$ comprehensos fore: quamobrem quum omnes $a^{\prime}$, $b^{\prime}$, $n-a^{\prime}$, $n-b^{\prime}$ manifesto totum complexum numerorum $1$, $2$, $3\dotsfour$ $n-1$ expleant, omnes $a^{\prime}$ cum omnibus $n-a^{\prime}$ iuncti omnes $a$ complectentur, et perinde omnes $b^{\prime}$ cum omnibus $n-b^{\prime}$ iuncti omnes $b$ comprehendent.\quad Hinc erit

\SourceLeaf{23}%
\[
\begin{aligned}
\Sigma\cos ak\omega&=\Sigma\cos a^{\prime}k\omega+\Sigma\cos(n-a^{\prime})k\omega\\
\Sigma\cos bk\omega&=\Sigma\cos b^{\prime}k\omega+\Sigma\cos(n-b^{\prime})k\omega\\
\Sigma\sin ak\omega&=\Sigma\sin a^{\prime}k\omega+\Sigma\sin(n-a^{\prime})k\omega\\
\Sigma\sin bk\omega&=\Sigma\sin b^{\prime}k\omega+\Sigma\sin(n-b^{\prime})k\omega
\end{aligned}
\]

Iam quum habeatur $\cos(n-a^{\prime})k\omega=\cos a^{\prime}k\omega$, $\cos(n-b^{\prime})k\omega=\cos b^{\prime}k\omega$, $\sin(n-a^{\prime})k\omega=-\sin a^{\prime}k\omega$, $\sin(n-b^{\prime})k\omega=-\sin b^{\prime}k\omega$, patet sponte fieri

\[
\begin{aligned}
\Sigma\sin ak\omega&=\Sigma\sin a^{\prime}k\omega-\Sigma\sin a^{\prime}k\omega=0\\
\Sigma\sin bk\omega&=\Sigma\sin b^{\prime}k\omega-\Sigma\sin b^{\prime}k\omega=0
\end{aligned}
\]

Summatio cosinuum vero hanc formam assumit

\[
\begin{aligned}
\Sigma\cos ak\omega&=2\Sigma\cos a^{\prime}k\omega\\
\Sigma\cos bk\omega&=2\Sigma\cos b^{\prime}k\omega
\end{aligned}
\]

unde fieri debebit

\[
\begin{aligned}
1+4\Sigma\cos a^{\prime}k\omega&=\pm\surd n\\
1+4\Sigma\cos b^{\prime}k\omega&=\mp\surd n\\
2\Sigma\cos a^{\prime}k\omega-2\Sigma\cos b^{\prime}k\omega&=\pm\surd n
\end{aligned}
\]

II.\quad In casu eo, ubi $n$ est formae $4m+3$, complementum cuiusvis residui $a$ ad $n$ erit non-residuum, complementumque cuiusvis $b$ erit residuum; quocirca omnes $n-a$ convenient cum omnibus $b$, omnesque $n-b$ cum omnibus $a$. Hinc colligitur

\[
\begin{aligned}
\Sigma\cos ak\omega=\Sigma\cos(n-b)k\omega=\Sigma\cos bk\omega
\end{aligned}
\]

quare quum omnes $a$ et $b$ iuncti omnes numeros $1$, $2$, $3\dotsfour n-1$ expleant, adeoque fiat $\Sigma\cos ak\omega+\Sigma\cos bk\omega=\cos k\omega+\cos2k\omega+\cos3k\omega+\text{etc.}$ $+\cos(n-1)k\omega=-1$, summationes

\[
\begin{aligned}
\Sigma\cos ak\omega&=-\tfrac12\\
\Sigma\cos bk\omega&=-\tfrac12
\end{aligned}
\]

sponte sunt obviae.\quad Perinde erit

\[
\begin{aligned}
\Sigma\sin ak\omega=\Sigma\sin(n-b)k\omega=-\Sigma\sin bk\omega
\end{aligned}
\]

\SourceLeaf{24}%
unde patet, quomodo summationum

\[
\begin{aligned}
2\Sigma\sin ak\omega&=\pm\surd n\\
2\Sigma\sin bk\omega&=\mp\surd n
\end{aligned}
\]

altera ab altera pendeat.

\Article{3}

Ecce iam computum numericum pro aliquot exemplis:

I.\quad Pro $n=5$ adest valor unus ipsius $a^{\prime}$, puta $a^{\prime}=1$, valorque unus ipsius $b^{\prime}$, puta $b^{\prime}=2$; est autem

\[
\begin{aligned}
\cos\omega=+0{,}3090169944\qquad\cos2\omega=-0{,}8090169944
\end{aligned}
\]

adeoque $1+4\cos\omega=+\surd5$,\quad $1+4\cos2\omega=-\surd5$.

II.\quad Pro $n=13$ adsunt tres valores ipsius $a^{\prime}$, puta $1$, $3$, $4$, totidemque valores ipsius $b^{\prime}$, puta $2$, $5$, $6$, unde computamus

{\small\setlength{\arraycolsep}{2.5pt}\GaussNewcommand{\arraystretch}{1.15}
\[
\begin{array}{rclcrcl}
\cos\omega&=&+0{,}8854560257&\qquad&\cos2\omega&=&+0{,}5680647467\\
\cos3\omega&=&+0{,}1205366803&\qquad&\cos5\omega&=&-0{,}7485107482\\
\cos4\omega&=&-0{,}3546048870&\qquad&\cos6\omega&=&-0{,}9709418174\\\cline{1-3}\cline{5-7}
\text{Summa}&=&+0{,}6513878190&\qquad&\text{Summa}&=&-1{,}1513878189
\end{array}
\]
}

Hinc $1+4\Sigma\cos a^{\prime}\omega=+\surd13$,\quad $1+4\Sigma\cos b^{\prime}\omega=-\surd13$.

III.\quad Pro $n=17$ habemus quatuor valores ipsius $a^{\prime}$, puta $1$, $2$, $4$, $8$, totidemque valores ipsius $b^{\prime}$, puta $3$, $5$, $6$, $7$.\quad Hinc computantur cosinus

{\small\setlength{\arraycolsep}{2.5pt}\GaussNewcommand{\arraystretch}{1.15}
\[
\begin{array}{rclcrcl}
\cos\omega&=&+0{,}9324722294&\qquad&\cos3\omega&=&+0{,}4457383558\\
\cos2\omega&=&+0{,}7390089172&\qquad&\cos5\omega&=&-0{,}2736629901\\
\cos4\omega&=&+0{,}0922683595&\qquad&\cos6\omega&=&-0{,}6026346364\\
\cos8\omega&=&-0{,}9829730997&\qquad&\cos7\omega&=&-0{,}8502171357\\\cline{1-3}\cline{5-7}
\text{Summa}&=&+0{,}7807764064&\qquad&\text{Summa}&=&-1{,}2807764065
\end{array}
\]
}

Hinc $1+4\Sigma\cos a^{\prime}\omega=+\surd17$,\quad $1+4\Sigma\cos b^{\prime}\omega=-\surd17$.

\SourceLeaf{25}%
IV.\quad Pro $n=3$ adest valor unicus ipsius $a$, puta $a=1$, cui respondet

\[
\begin{aligned}
\sin\omega=+0{,}8660254038
\end{aligned}
\]

Hinc $2\sin\omega=+\surd3$.

V.\quad Pro $n=7$ adsunt valores tres ipsius $a$, puta $1$, $2$, $4$: hinc habentur sinus

{\small\setlength{\arraycolsep}{2.5pt}\GaussNewcommand{\arraystretch}{1.15}
\[
\begin{array}{rcll}
\sin\omega&=&+0{,}7818314825&\\
\sin2\omega&=&+0{,}9749279122&\\
\sin4\omega&=&-0{,}4338837391&\\\cline{1-3}
\text{Summa}&=&+1{,}3228756556,&\text{adeoque }2\Sigma\sin a\omega=+\surd7.
\end{array}
\]
}

VI.\quad Pro $n=11$ valores ipsius $a$ sunt $1$, $3$, $4$, $5$, $9$, quibus respondent sinus

{\small\setlength{\arraycolsep}{2.5pt}\GaussNewcommand{\arraystretch}{1.15}
\[
\begin{array}{rcll}
\sin\omega&=&+0{,}5406408175&\\
\sin3\omega&=&+0{,}9898214419&\\
\sin4\omega&=&+0{,}7557495744&\\
\sin5\omega&=&+0{,}2817325568&\\
\sin9\omega&=&-0{,}9096319954&\\\cline{1-3}
\text{Summa}&=&+1{,}6583123952,&\text{et proin }2\Sigma\sin a\omega=+\surd11.
\end{array}
\]
}

VII.\quad Pro $n=19$ valores ipsius $a$ sunt $1$, $4$, $5$, $6$, $7$, $9$, $11$, $16$, $17$, quibus respondent sinus

{\small\setlength{\arraycolsep}{2.5pt}\GaussNewcommand{\arraystretch}{1.15}
\[
\begin{array}{rcll}
\sin\omega&=&+0{,}3246994692&\\
\sin4\omega&=&+0{,}9694002659&\\
\sin5\omega&=&+0{,}9965844930&\\
\sin6\omega&=&+0{,}9157733267&\\
\sin7\omega&=&+0{,}7357239107&\\
\sin9\omega&=&+0{,}1645945903&\\
\sin11\omega&=&-0{,}4759473930&\\
\sin16\omega&=&-0{,}8371664783&\\
\sin17\omega&=&-0{,}6142127127&\\\cline{1-3}
\text{Summa}&=&+2{,}1794494718,&\text{adeoque }2\Sigma\sin a\omega=+\surd19.
\end{array}
\]
}

\SourceLeaf{26}%
\Article{4}

In omnibus hisce exemplis quantitas radicalis signum positivum obtinet, idemque facile pro valoribus maioribus $n=23$, $n=29$ etc. confirmatur, unde fortis iam probabilitas oritur, hoc generaliter perinde se habere.\quad Sed demonstratio huius phaenomeni e principiis l. c. expositis peti nequit, plenissimoque iure altioris indaginis aestimanda est.\quad Propositum itaque huius commentationes eo tendit, ut demonstrationem rigorosam huius elegantissimi theorematis, per plures annos olim variis modis incassum tentatam, tandemque per considerationes singulares satisque subtiles feliciter perfectam in medium proferamus, simulque theorema ipsum salva seu potius aucta elegantia sua ad longe maiorem generalitatem evehamus.\quad Coronidis denique loco nexum mirabilem arctissimum inter hanc summationem aliudque theorema arithmeticum gravissimum docebimus.\quad Speramus, hasce disquisitiones non modo per se geometris gratas fore, sed methodos quoque, per quas haec omnia efficere licuit, quaeque in aliis quoque occasionibus utiles esse poterunt, ipsorum attentione dignas visum iri.

\Article{5}

Petita est demonstratio nostra e consideratione generis singularis progressionum, quarum termini pendent ab expressionibus talibus

\[
\begin{aligned}
\frac{(1-x^m)\,(1-x^{m-1})\,(1-x^{m-2})\dotsfour(1-x^{m-\mu+1})}{(1-x)\,(1-xx)\,(1-x^3)\dotsfive(1-x^\mu)}
\end{aligned}
\]

Brevitatis caussa talem fractionem per $(m,\mu)$ denotabimus, et primo quasdam observationes generales circa huiusmodi functiones praemittemus.

I.\quad Quoties $m$ est integer positivus minor quam $\mu$, functio $(m,\mu)$ manifesto evanescit, numeratore factorem $1-x^{0}$ implicante.\quad Pro $m=\mu$, factores in numeratore identici erunt ordine inverso cum factoribus in denominatore, unde erit $(\mu,\mu)=1$: denique pro casu eo, ubi $m$ est integer positivus maior quam $\mu$, habentur formulae

\[
\begin{aligned}
(\mu+1,\mu)&=\frac{1-x^{\mu+1}}{1-x}=(\mu+1,1)\\
(\mu+2,\mu)&=\frac{(1-x^{\mu+2})\,(1-x^{\mu+1})}{(1-x)\qquad(1-xx)}=(\mu+2,2)\\
(\mu+3,\mu)&=\frac{(1-x^{\mu+3})(1-x^{\mu+2})(1-x^{\mu+1})}{(1-x)\qquad(1-xx)\qquad(1-x^3)}=(\mu+3,3)\ \text{etc.}
\end{aligned}
\]

\SourceLeaf{27}%
sive generaliter

\[
\begin{aligned}
(m,\mu)=(m,m-\mu)
\end{aligned}
\]

II.\quad Porro facile confirmatur, haberi generaliter

\[
\begin{aligned}
(m,\mu+1)=(m-1,\mu+1)+x^{m-\mu-1}(m-1,\mu)
\end{aligned}
\]

quamobrem, quum perinde sit

\[
\begin{aligned}
(m-1,\mu+1)&=(m-2,\mu+1)+x^{m-\mu-2}(m-2,\mu)\\
(m-2,\mu+1)&=(m-3,\mu+1)+x^{m-\mu-3}(m-3,\mu)\\
(m-3,\mu+1)&=(m-4,\mu+1)+x^{m-\mu-4}(m-4,\mu),\ \text{etc.}
\end{aligned}
\]

quae series continuari poterit usque ad

\[
\begin{aligned}
(\mu+2,\mu+1)&=(\mu+1,\mu+1)+x(\mu+1,\mu)\\
&=(\mu,\mu)+x(\mu+1,\mu)
\end{aligned}
\]

siquidem $m$ est integer positivus maior quam $\mu+1$, erit

\[
\begin{aligned}
(m,\mu+1)&=(\mu,\mu)+x(\mu+1,\mu)+xx(\mu+2,\mu)\\
&\qquad+x^3(\mu+3,\mu)+\text{etc.}\\
&\qquad+x^{m-\mu-1}(m-1,\mu)
\end{aligned}
\]

Hinc patet, si pro aliquo valore determinato ipsius $\mu$ quaevis functio $(m,\mu)$ integra sit, existente $m$ integro positivo, etiam quamvis functionem $(m,\mu+1)$ integram evadere debere.\quad Quare quum suppositio illa pro $\mu=1$ locum habeat, eadem etiam pro $\mu=2$ valebit, atque hinc etiam pro $\mu=3$ etc., i. e. generaliter pro valore quocunque integro positivo ipsius $m$ erit $(m,\mu)$ functio integra. sive productum

\[
\begin{aligned}
(1-x^m)(1-x^{m-1})(1-x^{m-2})\dotsfour(1-x^{m-\mu+1})
\end{aligned}
\]

divisibile per

\[
\begin{aligned}
(1-x)(1-x^2)(1-x^3)\dotsfour(1-x^\mu)
\end{aligned}
\]

\Article{6}

Duas iam progressiones considerabimus, quae ambae ad scopum nostrum ducere possunt.\quad Progressio prima haec est

\SourceLeaf{28}%
\[
\begin{aligned}
&1-\frac{1-x^m}{1-x}+\frac{(1-x^m)\,(1-x^{m-1})}{(1-x)\,(1-xx)}\\
&\qquad-\frac{(1-x^m)(1-x^{m-1})(1-x^{m-2})}{(1-x)\quad(1-xx)\quad(1-x^3)}+\text{etc.}
\end{aligned}
\]

sive

\[
\begin{aligned}
1-(m,1)+(m,2)-(m,3)+(m,4)-\text{etc.}
\end{aligned}
\]

quam brevitatis caussa per $f(x,m)$ denotabimus.\quad Primo statim obvium est, quoties $m$ sit numerus integer positivus, hanc seriem post terminum suum $m+1^{\mathrm{tum}}$ (qui fit $=\pm1$) \emph{abrumpi}, adeoque in hoc casu summam fieri debere functionem finitam integram ipsius $x$.\quad Porro per art. 5. II. patet, generaliter pro valore quocunque ipsius $m$ haberi

\[
\begin{aligned}
1&=1\\
-(m,1)&=-(m-1,1)-x^{m-1}\\
+(m,2)&=+(m-1,2)+x^{m-2}(m-1,1)\\
-(m,3)&=-(m-1,3)-x^{m-3}(m-1,2),\ \text{etc.}
\end{aligned}
\]

adeoque

\[
\begin{aligned}
f(x,m)&=1-x^{m-1}-(1-x^{m-2})(m-1,1)\\
&\qquad+(1-x^{m-3})(m-1,2)\\
&\qquad-(1-x^{m-4})(m-1,3)+\text{etc.}
\end{aligned}
\]

Sed manifesto fit

\[
\begin{aligned}
(1-x^{m-2})(m-1,1)&=(1-x^{m-1})(m-2,1)\\
(1-x^{m-3})(m-1,2)&=(1-x^{m-1})(m-2,2)\\
(1-x^{m-4})(m-1,3)&=(1-x^{m-1})(m-2,3),\ \text{etc.}
\end{aligned}
\]

unde deducimus aequationem

\[
\begin{aligned}
f(x,m)=(1-x^{m-1})f(x,m-2)\ .\ .\ .\ .\ .\ .\ .\ .\ [1]
\end{aligned}
\]

\Article{7}

Quum pro $m=0$ fiat $f(x,m)=1$, per formulam modo inventam erit

\[
\begin{aligned}
f(x,2)&=1-x\\
f(x,4)&=(1-x)(1-x^3)\\
f(x,6)&=(1-x)(1-x^3)(1-x^5)\\
f(x,8)&=(1-x)(1-x^3)(1-x^5)(1-x^7),\ \text{etc.}
\end{aligned}
\]

sive generaliter pro valore quocunque pari ipsius $m$

\[
\begin{aligned}
f(x,m)=(1-x)(1-x^3)(1-x^5)\dotsfour(1-x^{m-1})\ .\ .\ .\ [2].
\end{aligned}
\]

\SourceLeaf{29}%
Contra quum pro $m=1$ fiat $f(x,m)=0$, erit etiam

\[
\begin{aligned}
f(x,3)&=0\\
f(x,5)&=0\\
f(x,7)&=0\ \text{etc.}
\end{aligned}
\]

sive generaliter pro valore quocunque impari ipsius $m$

\[
\begin{aligned}
f(x,m)=0
\end{aligned}
\]

Ceterum summatio posterior iam inde derivari potuisset, quod in progressione

\[
\begin{aligned}
1-(m,1)+(m,2)-(m,3)+\text{etc.}+(m,m-1)-(m,m)
\end{aligned}
\]

terminus ultimus primum destruit, penultimus secundum etc.

\Article{8}

Ad scopum quidem nostrum sufficit casus is, ubi $m$ est integer positivus impar: sed propter rei singularitatem etiam de casibus iis, ubi $m$ vel fractus vel negativus est, pauca adiecisse haud poenitebit.\quad Manifesto tunc series nostra haud amplius abrumpetur, sed in infinitum excurret, facileque insuper perspicitur, divergentem eam fieri, quoties ipsi $x$ valor minor quam $1$ tribuatur, quapropter ipsius summatio ad valores ipsius $x$ qui sint maiores quam $1$ restringi debebit.

Per formulam [1] art. 6. habemus

\[
\begin{aligned}
f(x,-2)&=\frac{1}{1-\frac1x}\\[8pt]
f(x,-4)&=\frac{1}{1-\frac1x}\pdot\frac{1}{1-\frac1{x^3}}\\[8pt]
f(x,-6)&=\frac{1}{1-\frac1x}\pdot\frac{1}{1-\frac1{x^3}}\pdot\frac{1}{1-\frac1{x^5}},\ \text{etc.}
\end{aligned}
\]

ita ut valor functionis $f(x,m)$ etiam pro valore negativo integro pari ipsius $m$ in terminis finitis assignabilis sit.\quad Pro reliquis vero valoribus ipsius $m$ functionem $f(x,m)$ in \emph{productum infinitum} sequenti modo convertemus.

Crescente $m$ in valorem negativum \emph{infinitum}, functio $f(x,m)$ transit in

\SourceLeaf{30}%
\[
\begin{aligned}
&1+\frac1{x-1}+\frac1{x-1}\pdot\frac1{xx-1}\\
&\qquad+\frac1{x-1}\pdot\frac1{xx-1}\pdot\frac1{x^3-1}+\text{etc.}
\end{aligned}
\]

Haec itaque series aequalis est producto infinito

\[
\begin{aligned}
\frac1{1-\frac1x}\pdot\frac1{1-\frac1{x^3}}\pdot\frac1{1-\frac1{x^5}}\pdot\frac1{1-\frac1{x^7}}\;\text{etc. in infin.}
\end{aligned}
\]

Porro quum generaliter sit

\[
\begin{aligned}
f(x,m)&=f(x,m-2\lambda)\pdot(1-x^{m-1})(1-x^{m-3})\\
&\qquad(1-x^{m-5})\dotstwo(1-x^{m-2\lambda+1})
\end{aligned}
\]

erit

\[
\begin{aligned}
f(x,m)&=f(x,-\infty)\pdot(1-x^{m-1})(1-x^{m-3})(1-x^{m-5})\\
&\qquad\text{etc. in infin.}\\
&=\frac{1-x^{m-1}}{1-x^{-1}}\pdot\frac{1-x^{m-3}}{1-x^{-3}}\pdot\frac{1-x^{m-5}}{1-x^{-5}}\pdot\frac{1-x^{m-7}}{1-x^{-7}}\\
&\qquad\text{etc. in infin.}
\end{aligned}
\]

quos factores tandem continuo magis ad unitatem convergere palam est.

Attentionem peculiarem meretur casus $m=-1$, ubi fit

\[
\begin{aligned}
f(x,-1)=1+x^{-1}+x^{-3}+x^{-6}+x^{-10}+\text{etc.}
\end{aligned}
\]

Haec itaque series aequatur producto infinito

\[
\begin{aligned}
\frac{1-x^{-2}}{1-x^{-1}}\pdot\frac{1-x^{-4}}{1-x^{-3}}\pdot\frac{1-x^{-6}}{1-x^{-5}}\;\text{etc.}
\end{aligned}
\]

sive scribendo $x$ pro $x^{-1}$, erit

\[
\begin{aligned}
1+x+x^3+x^6+\text{etc.}&=\frac{1-xx}{1-x}\pdot\frac{1-x^4}{1-x^3}\pdot\frac{1-x^6}{1-x^5}\\
&\qquad\pdot\frac{1-x^8}{1-x^7}\;\text{etc.}
\end{aligned}
\]

Haec aequalitas inter duas expressiones abstrusiores, ad quas alia occasione reveniemus, valde sane est memorabilis.

\Article{9}

Secundo loco considerabimus progressionem hancce

\[
\begin{aligned}
&1+x^{\frac12}\frac{1-x^m}{1-x}+x\frac{(1-x^m)(1-x^{m-1})}{(1-x)(1-xx)}\\
&\qquad+x^{\frac32}\frac{(1-x^m)(1-x^{m-1})(1-x^{m-2})}{(1-x)(1-xx)(1-x^3)}+\text{etc.}
\end{aligned}
\]

sive

\[
\begin{aligned}
1+x^{\frac12}(m,1)+x(m,2)+x^{\frac32}(m,3)+xx(m,4)+\text{etc.}
\end{aligned}
\]

quam per $F(x,m)$ denotabimus.\quad Restringemus hanc disquisitionem ad casum eum, ubi $m$ est integer positivus, ita ut haec quoque series semper abrumpatur %

\SourceLeaf{31}%
cum termino $m+1^{\mathrm{to}}$, qui est $=x^{\frac12m}(m,m)$.\quad Quum sit.

\[
\begin{aligned}
(m,m)=1,\quad(m,m-1)=(m,1),\quad(m,m-2)=(m,2),\;\text{etc.}
\end{aligned}
\]

progressio ita quoque exhiberi poterit:

\[
\begin{aligned}
F(x,m)&=x^{\frac12m}+x^{\frac12(m-1)}(m,1)\\&\qquad+x^{\frac12(m-2)}(m,2)+x^{\frac12(m-3)}(m,3)+\text{etc.}
\end{aligned}
\]

Hinc fit

\[
\begin{aligned}
(1+x^{\frac12m+\frac12})F(x,m)&=1+x^{\frac12}(m,1)+x(m,2)\\&\qquad+x^{\frac32}(m,3)+\text{etc.}\\
&+x^{\frac12}\pdot x^m+x\pdot x^{m-1}(m,1)\\&\qquad+x^{\frac32}\pdot x^{m-2}(m,2)+\text{etc.}
\end{aligned}
\]

Quare quum habeatur (art. 5. II)

\[
\begin{aligned}
(m,1)+x^m&=(m+1,1)\\
(m,2)+x^{m-1}(m,1)&=(m+1,2)\\
(m,3)+x^{m-2}(m,2)&=(m+1,3),\;\text{etc.}
\end{aligned}
\]

provenit

\[
\begin{aligned}
(1+x^{\frac12m+\frac12})F(x,m)=F(x,m+1)\ .\; .\; .\; .\; .\; .\; .\ [3]
\end{aligned}
\]

Sed fit $F(x,0)=1$: quamobrem erit

\[
\begin{aligned}
F(x,1)&=1+x^{\frac12}\\
F(x,2)&=(1+x^{\frac12})(1+x)\\
F(x,3)&=(1+x^{\frac12})(1+x)(1+x^{\frac32}),\;\text{etc.}
\end{aligned}
\]

sive generaliter

\[
\begin{aligned}
F(x,m)&=(1+x^{\frac12})(1+x)(1+x^{\frac32})\\&\qquad\dotsfour(1+x^{\frac12m})\ .\; .\; .\; .\quad[4]
\end{aligned}
\]

\Article{10}

Praemissis hisce disquisitionibus praeliminaribus iam propius ad propositum nostrum accedamus.\quad Quum pro valore primo ipsius $n$ quadrata $1$, $4$, $9\dotsfour(\frac12(n-1))^2$ omnia inter se incongrua sint secundum modulum $n$, patet, illorum residua minima secundum hunc modulum cum numeris $a$ identica esse debere, adeoque

\[
\begin{aligned}
\Sigma\cos ak\omega&=\cos k\omega+\cos4k\omega+\cos9k\omega\\&\qquad+\text{etc.}+\cos(\tfrac12(n-1))^2k\omega\\
\Sigma\sin ak\omega&=\sin k\omega+\sin4k\omega+\sin9k\omega\\&\qquad+\text{etc.}+\sin(\tfrac12(n-1))^2k\omega
\end{aligned}
\]

Perinde quum eadem quadrata $1$, $4$, $9\dotsfour(\frac12(n-1))^2$ ordine inverso congrua sint his $(\frac12(n+1))^2$, $(\frac12(n+3))^2$, $(\frac12(n+5))^2\dotsfive(n-1)^2$, etiam erit

\SourceLeaf{32}%
\[
\begin{aligned}
\Sigma\cos ak\omega&=\cos(\tfrac12(n+1))^2k\omega\\&\qquad+\cos(\tfrac12(n+3))^2k\omega+\text{etc.}+\cos(n-1)^2k\omega\\
\Sigma\sin ak\omega&=\sin(\tfrac12(n+1))^2k\omega\\&\qquad+\sin(\tfrac12(n+3))^2k\omega+\text{etc.}+\sin(n-1)^2k\omega
\end{aligned}
\]

Statuendo itaque

\[
\begin{aligned}
T&=1+\cos k\omega+\cos4k\omega+\cos9k\omega\\&\qquad+\text{etc.}+\cos(n-1)^2k\omega\\
U&=\phantom{1+}\sin k\omega+\sin4k\omega+\sin9k\omega\\&\qquad+\text{etc.}+\sin(n-1)^2k\omega
\end{aligned}
\]

erit

\[
\begin{aligned}
1+2\Sigma\cos ak\omega&=T\\
2\Sigma\sin ak\omega&=U
\end{aligned}
\]

Hinc patet, summationes, quales in art. 1. propositae sunt, pendere a summatione serierum $T$ et $U$, quocirca, missis illis, disquisitionem nostram his adaptabimus, eaque generalitate absolvemus, ut non modo valores primos ipsius $n$, sed quoscunque compositos complectatur.\quad Numerum $k$ autem supponemus ad $n$ primum esse: nullo enim negotio casus is, ubi $k$ et $n$ divisorem communem haberent, ad hunc reduci poterit.

\Article{11}

Designemus quantitatem imaginariam $\surd{-1}$ per $i$, statuamusque

\[
\begin{aligned}
\cos k\omega+i\sin k\omega=r
\end{aligned}
\]

unde erit $r^n=1$, sive $r$ radix aequationis $r^n-1=0$.\quad Facile perspicietur, omnes numeros $k$, $2k$, $3k\dotsfour(n-1)k$ per $n$ non divisibiles atque inter se secundum modulum $n$ incongruos esse: hinc potestates ipsius $r$

\[
\begin{aligned}
1,\;r,\;rr,\;r^3\dotsfour r^{n-1}
\end{aligned}
\]

omnes erunt inaequales, singulae vero quoque aequationi $x^n-1=0$ satisfacient. Hanc ob caussam hae potestates \emph{omnes} radices aequationis $x^n-1=0$ repraesentabunt.

Hae conclusiones non valerent, si $k$ divisorem communem haberet cum $n$. Si enim $\nu$ esset talis divisor communis, foret $k\pdot\dfrac n\nu$ per $n$ divisibilis, adeoque potestas inferior quam $r^n$, puta $r^{\frac n\nu}$, unitati aequalis.\quad In hoc itaque casu potestates ipsius $r$ ad summum $\dfrac n\nu$ radices aequationis $x^n-1=0$ exhibebunt, et quidem revera tot radices diversas sistent, si $\nu$ est divisor communis \emph{maximus} nume\SourceLeaf{33}%
rorum $k$, $n$.\quad In casu nostro, ubi $k$ et $n$ supponuntur inter se primi, $r$ commode dici potest \emph{radix propria} aequationis $x^n-1=0$: contra in casu altero, ubi $k$ et $n$ haberent divisorem communem (maximum) $\nu$, $r$ vocaretur \emph{radix impropria} illius aequationis, manifesto autem tunc eadem $r$ foret radix propria aequationis $x^{\frac n\nu}-1=0$.\quad Radix impropria simplicissima est unitas, in eoque casu, ubi $n$ est numerus primus, impropriae aliae omnino non dabuntur.

\Article{12}

Quodsi iam statuimus

\[
\begin{aligned}
W=1+r+r^4+r^9+\text{etc.}+\text{etc.}+r^{(n-1)^2}
\end{aligned}
\]

patet fieri $W=T+iU$, adeoque $T$ esse partem realem ipsius $W$, atque $U$ prodire ex parte imaginaria ipsius $W$ factore $i$ suppresso.\quad Totum itaque negotium reducitur ad inventionem summae $W$: ad hunc finem vel series in art. 6 considerata, vel ea quam in art. 9 summare docuimus, adhiberi potest, prior tamen minus idonea est in casu eo, ubi $n$ est numerus par.\quad Nihilominus lectoribus gratum fore speramus, si casum eum, ubi $n$ impar est, secundum methodum duplicem tractemus.

Supponamus itaque primo, $n$ esse numerum imparem, $r$ designare radicem propriam aequationis $x^n-1=0$ quamcunque, et in functione $f(x,m)$ statui $x=r$, atque $m=n-1$.\quad Hinc patet fieri

\[
\begin{aligned}
\frac{1-x^m}{1-x}&=\frac{1-r^{-1}}{1-r}=-r^{-1}\\
\frac{1-x^{m-1}}{1-xx}&=\frac{1-r^{-2}}{1-rr}=-r^{-2}\\
\frac{1-x^{m-2}}{1-x^3}&=\frac{1-r^{-3}}{1-r^3}=-r^{-3},\;\text{etc.}
\end{aligned}
\]

usque ad

\[
\begin{aligned}
\frac{1-x}{1-x^m}=\frac{1-r^{-m}}{1-r^m}=-r^{-m}
\end{aligned}
\]

(Haud superfluum erit monere, has aequationes eatenus tantum valere, quatenus $r$ supponitur radix propria: si enim esset $r$ radix impropria, in quibusdam illarum fractionum numerator et denominator simul evanescerent, adeoque fractiones indeterminatae fierent).

Hinc deducimus aequationem sequentem

\SourceLeaf{34}%
\[
\begin{aligned}
f(r,n-1)&=1+r^{-1}+r^{-3}+r^{-6}+\text{etc.}+r^{-\frac12(n-1)n}\\
&=(1-r)(1-r^3)(1-r^5)\dotsfive(1-r^{n-2})
\end{aligned}
\]

Eadem aequatio etiamnum valebit, si pro $r$ substituitur $r^\lambda$, designante $\lambda$ integrum quemcunque ad $n$ primum: tunc enim etiam $r^\lambda$ erit radix propria aequationis $x^n-1=0$.\quad Scribamus itaque pro $r$, $r^{n-2}$ sive quod idem est $r^{-2}$, eritque

\[
\begin{aligned}
&1+r^2+r^6+r^{12}+\text{etc.}+r^{(n-1)n}\\&\qquad=(1-r^{-2})(1-r^{-6})(1-r^{-10})\ldots(1-r^{-2(n-2)})
\end{aligned}
\]

Multiplicemus utramque partem huius aequationis per

\[
\begin{aligned}
r\pdot r^3\pdot r^5\dotsfour r^{(n-2)}=r^{\frac14(n-1)^2}
\end{aligned}
\]

prodibitque, propter

\[
\begin{aligned}
r^{2+\frac14(n-1)^2}&=r^{\frac14(n-3)^2},\\r^{(n-1)n+\frac14\,n-1)^2}=r^{\frac14(n+1)^2}\\
r^{6+\frac14(n-1)^2}&=r^{\frac14(n-5)^2},\\r^{(n-2)(n-1)+\frac14(n-1)^2}=r^{\frac14(n+3)^2}\\
r^{12+\frac14(n-1)^2}&=r^{\frac14(n-7)^2},\\r^{(n-3)(n-2)+\frac14(n-1)^2}=r^{\frac14(n+5)^2},\;\text{etc.}
\end{aligned}
\]

aequatio sequens

\[
\begin{aligned}
&r^{\frac14(n-1)^2}+r^{\frac14(n-3)^2}+r^{\frac14(n-5)^2}+\text{etc.}+r+1\\
&+r^{\frac14(n+1)^2}+r^{\frac14(n+3)^2}+r^{\frac14(n+5)^2}\\&\qquad+\text{etc.}+r^{\frac14(2n-2)^2}\\
&\qquad=(r-r^{-1})(r^3-r^{-3})(r^5-r^{-5})\dotsfour(r^{n-2}-r^{-n+2})
\end{aligned}
\]

aut, partibus membri primi aliter dispositis,

\[
\begin{aligned}
&1+r+r^4+\text{etc.}+r^{(n-1)^2}\\&\qquad=(r-r^{-1})(r^3-r^{-3})\ldots(r^{n-2}-r^{-n+2})\quad\dotstwo\quad[5]
\end{aligned}
\]

\Article{13}

Factores membri secundi aequationis $[5]$ ita quoque exhiberi possunt

\[
\begin{aligned}
r-r^{-1}&=-(r^{n-1}-r^{-n+1})\\
r^3-r^{-3}&=-(r^{n-3}-r^{-n+3})\\
r^5-r^{-5}&=-(r^{n-5}-r^{-n+5}),\;\text{etc.}
\end{aligned}
\]

usque ad

\[
\begin{aligned}
r^{n-2}-r^{-n+2}=-(r^2-r^{-2})
\end{aligned}
\]

quo pacto aequatio ista hanc formam assumit:

\SourceLeaf{35}%
\[
\begin{aligned}
W&=(-1)^{\frac12(n-1)}(r^2-r^{-2})(r^4-r^{-4})(r^6-r^{-6})\\&\qquad\dotsfour(r^{n-1}-r^{-n+1})
\end{aligned}
\]

Multiplicando hanc aequationem per $[5]$ in forma primitiva, prodit

\[
\begin{aligned}
W^2&=(-1)^{\frac12(n-1)}(r-r^{-1})(r^2-r^{-2})(r^3-r^{-3})\\&\qquad\dotsfour(r^{n-1}-r^{-n+1})
\end{aligned}
\]

ubi $(-1)^{\frac12(n-1)}$ est vel $=+1$ vel $=-1$, prout $n$ est formae $4\mu+1$, vel formae $4\mu+3$.\quad Hinc

\[
\begin{aligned}
W^2&=\pm r^{\frac12n(n-1)}(1-r^{-2})(1-r^{-4})(1-r^{-6})\\&\qquad\dotsfour(1-r^{-2(n-1)})
\end{aligned}
\]

Sed nullo negotio perspicitur, $r^{-2}$, $r^{-4}$, $r^{-6}\dotsfour r^{-2n+2}$ exhibere omnes radices aequationis $x^n-1=0$, radice $x=1$ excepta, unde locum habere debebit aequatio identica indefinita

\[
\begin{aligned}
&(x-r^{-2})(x-r^{-4})(x-r^{-6})\dotsfour(x-r^{-2n+2})\\&\qquad=x^{n-1}+x^{n-2}+x^{n-3}+\text{etc.}+x+1
\end{aligned}
\]

Quamobrem statuendo $x=1$, fiet

\[
\begin{aligned}
(1-r^{-2})(1-r^{-4})(1-r^{-6})\dotsfour(1-r^{-2n+2})=n
\end{aligned}
\]

et quum manifesto sit $r^{\frac12n(n-1)}=1$, aequatio nostra transit in hanc

\[
\begin{aligned}
W^2=\pm n\  .\  .\  .\  .\  .\  .\  .\  .\  .\  .\ [6]
\end{aligned}
\]

In casu itaque eo, ubi $n$ est formae $4\mu+1$, fiet

\[
\begin{aligned}
W=\pm\surd n,\quad\text{et proin}\quad T=\pm\surd n,\quad U=0
\end{aligned}
\]

Contra in casu altero, ubi $n$ est formae $4\mu+3$, fiet

\[
\begin{aligned}
W=\pm i\surd n,\quad\text{adeoque}\quad T=0,\quad U=\pm\surd n
\end{aligned}
\]

\Article{14}

Methodus art. praec. valorem tantummodo absolutum aggregatorum $T$, $U$ assignat, ambiguumque linquit, utrum statuere oporteat $T$ in casu priori atque $U$ in casu posteriori $=+\surd n$, an $=-\surd n$.\quad Hoc autem, saltem pro casu eo ubi $k=1$, ex aequatione $[5]$ sequenti modo decidere licebit.\quad Quum sit, pro $k=1$,

\SourceLeaf{36}%
\[
\begin{aligned}
r-r^{-1}&=2i\sin\omega\\
r^3-r^{-3}&=2i\sin3\omega\\
r^5-r^{-5}&=2i\sin5\omega\;\text{etc.}
\end{aligned}
\]

aequatio ista transmutatur in

\[
\begin{aligned}
W=(2i)^{\frac12(n-1)}\sin\omega\sin3\omega\sin5\omega\ldots\sin(n-2)\omega
\end{aligned}
\]

Iam in casu eo, ubi $n$ est formae $4\mu+1$, in serie numerorum imparium

\[
\begin{aligned}
1,\;3,\;5,\;7\dotsfour\tfrac12(n-3),\quad\tfrac12(n+1)\dotsfour(n-2)
\end{aligned}
\]

reperiuntur $\frac14(n-1)$, qui sunt minores quam $\frac12n$, hisque manifesto respondent sinus positivi; contra reliqui $\frac14(n-1)$ erunt maiores quam $\frac12n$, hisque sinus negativi respondebunt: quapropter productum omnium sinuum statuendum est aequale producto e quantitate positiva in multiplicatorem $(-1)^{\frac14(n-1)}$, adeoque $W$ aequalis erit producto e quantitate reali positiva in $i^{n-1}$ sive in $1$, quoniam $i^4=1$, atque $n-1$ per $4$ divisibilis: i. e. quantitas $W$ erit realis positiva, unde necessario esse debebit

\[
\begin{aligned}
W=+\surd n,\quad T=+\surd n
\end{aligned}
\]

In casu altero, ubi $n$ est formae $4\mu+3$ in serie numerorum imparium

\[
\begin{aligned}
1,\;3,\;5,\;7\dotsfour\tfrac12(n-1),\quad\tfrac12(n+3)\dotsfour(n-2)
\end{aligned}
\]

priores $\frac14(n+1)$ erunt minores quam $\frac12n$, reliqui $\frac14(n-3)$ autem maiores.\quad Hinc inter sinus arcuum $\omega$, $3\omega$, $5\omega\dotsfour(n-2)\omega$ negativi erunt $\frac14(n-3)$, adeoque $W$ erit productum ex $i^{\frac12(n-1)}$ in quantitatem realem positivam in $(-1)^{\frac14(n-3)}$; factor tertius est $=i^{\frac12(n-3)}$, qui cum primo iunctus producit $i^{n-2}=i$, quoniam $i^{n-3}=1$.\quad Quamobrem necessario erit

\[
\begin{aligned}
W=+i\surd n,\quad\text{atque}\quad U=+\surd n
\end{aligned}
\]

\Article{15}

Iam ostendemus, quo pacto eaedem conclusiones e progressione in art. $9$ considerata deduci possint.\quad Scribamus in aequ. $[4]$ pro $x^{\frac12}$, $-y^{-1}$, eritque

\SourceLeaf{37}%
\[
\begin{aligned}
&1-y^{-1}\frac{1-y^{-2m}}{1-y^{-2}}+y^{-2}\frac{(1-y^{-2m})(1-y^{-2m+2})}{(1-y^{-2})(1-y^{-4})}\\&\qquad-y^{-3}\frac{(1-y^{-2m})(1-y^{-2m+2})(1-y^{-2m+4})}{(1-y^{-2})(1-y^{-4})(1-y^{-6})}+\text{etc.}
\end{aligned}
\]

usque ad terminum $m+1^{\mathrm{tum}}$

\[
\begin{aligned}
&=(1-y^{-1})(1+y^{-2})(1-y^{-3})(1+y^{-4})\\&\qquad\ldots(1\pm y^{-m})\  .\  .\  .\  .\ [7]
\end{aligned}
\]

Quodsi hic pro $y$ accipitur radix propria aequationis $y^n-1=0$, puta $r$, atque simul statuitur $m=n-1$, erit

\[
\begin{aligned}
\frac{1-y^{-2m}}{1-y^{-2}}&=\frac{1-r^2}{1-r^{-2}}=-r^2\\
\frac{1-y^{-2m+2}}{1-y^{-4}}&=\frac{1-r^4}{1-r^{-4}}=-r^4\\
\frac{1-y^{-2m+4}}{1-y^{-6}}&=\frac{1-r^6}{1-r^{-6}}=-r^6
\end{aligned}
\]

usque ad

\[
\begin{aligned}
\frac{1-y^{-2}}{1-y^{-2m}}=\frac{1-r^{2n-2}}{1-r^{-2n+2}}=-r^{2n-2}
\end{aligned}
\]

ubi notandum, nullum denominatorum $1-r^{-2}$, $1-r^{-4}$ etc. fieri $=0$.\quad Hinc aequatio $[7]$ hancce formam assumit

\[
\begin{aligned}
&1+r+r^4+r^9+\text{etc.}+r^{(n-1)^2}\\&\qquad=(1-r^{-1})(1+r^{-2})(1-r^{-3})\dotsfour(1+r^{-n+1})
\end{aligned}
\]

Multiplicando in membro secundo huius aequationis terminum primum per ultimum, secundum per penultimum etc., habemus

\[
\begin{aligned}
(1-r^{-1})(1+r^{-n+1})&=r-r^{-1}\\
(1+r^{-2})(1-r^{-n+2})&=r^{n-2}-r^{-n+2}\\
(1-r^{-3})(1+r^{-n+3})&=r^3-r^{-3}\\
(1+r^{-4})(1-r^{-n+4})&=r^{n-4}-r^{-n+4}\;\text{etc.}
\end{aligned}
\]

Ex his productis partialibus facile perspicietur conflari productum

\[
\begin{aligned}
&(r-r^{-1})(r^3-r^{-3})(r^5-r^{-5})\\&\qquad\dotsfour(r^{n-4}-r^{-n+4})(r^{n-2}-r^{-n+2})
\end{aligned}
\]

quod itaque erit

\[
\begin{aligned}
=1+r+r^4+r^9+\text{etc.}+r^{(n-1)^2}=W
\end{aligned}
\]

Haec aequatio identica est cum aequ. $[5]$ in art. $12$ e progressione prima derivata, ratiociniaque dein reliqua eodem modo adstruentur, ut in artt. $13$ et $14$.

\SourceLeaf{38}%
\Article{16}

Transimus ad casum alterum, ubi $n$ est numerus par.\quad Sit primo $n$ formae $4\mu+2$ sive impariter par, patetque, numeros $\frac14nn$, $(\frac12n+1)^2-1$, $(\frac12n+2)^2-4$ etc. sive generaliter $(\frac12n+\lambda)^2-\lambda\lambda$ per $\frac12n$ divisos producere quotientes impares, adeoque secundum modulum $n$ congruos fieri ipsi $\frac12n$.\quad Hinc colligitur, si $r$ sit radix propria aequationis $x^n-1=0$, adeoque $r^{\frac12n}=-1$, fieri

\[
\begin{aligned}
r^{(\frac12n)^2}&=-1\\
r^{(\frac12n+1)^2}&=-r\\
r^{(\frac12n+2)^2}&=-r^4\\
r^{(\frac12n+2)^2}&=-r^9\;\text{etc.}
\end{aligned}
\]

Hinc in progressione

\[
\begin{aligned}
1+r+r^4+r^9+\text{etc.}+r^{(n-1)^2}
\end{aligned}
\]

terminus $r^{(\frac12n)^2}$ destruet primum, sequens secundum etc., adeoque erit

\[
\begin{aligned}
W=0,\quad T=0,\quad U=0
\end{aligned}
\]

\Article{17}

Superest casus, ubi $n$ est formae $4\mu$ sive pariter par.\quad Hic generaliter $(\frac12n+\lambda)^2-\lambda\lambda$ divisibilis erit per $n$, adeoque

\[
\begin{aligned}
r^{(\frac12n+\lambda)^2}=r^{\lambda\lambda}
\end{aligned}
\]

Hinc in serie

\[
\begin{aligned}
1+r+r^4+r^9+\text{etc.}+r^{(n-1)^2}
\end{aligned}
\]

terminus $r^{(\frac12n)^2}$ aequalis erit primo, sequens secundo etc., ita ut fiat

\[
\begin{aligned}
W=2(1+r+r^4+r^9+\text{etc.}+r^{(\frac12n-1)^2})
\end{aligned}
\]

Iam supponamus, in aequ. $[7]$ art. 15 statui $m=\frac12n-1$, et pro $y$ accipi radicem propriam aequationis $y^n-1=0$, puta $r$.\quad Tunc perinde ut in art. 15 aequatio sequentem formam obtinet:

\[
\begin{aligned}
&1+r+r^4+\text{etc.}+r^{(\frac12n-1)^2}\\&\qquad=(1-r^{-1})(1+r^{-2})(1-r^{-3})\dotsfour(1-r^{-\frac12n+1})
\end{aligned}
\]

\SourceLeaf{39}%
sive

\[
\begin{aligned}
W&=2(1-r^{-1})(1+r^{-2})(1-r^{-3})(1+r^{-4})\\&\qquad\ldots(1-r^{-\frac12n+1})\quad\dotstwo\quad[8]
\end{aligned}
\]

Porro quum sit $r^{\frac12n}=-1$, adeoque

\[
\begin{aligned}
1+r^{-2}&=-r^{\frac12n-2}(1-r^{-\frac12n+2})\\
1+r^{-4}&=-r^{\frac12n-4}(1-r^{-\frac12n+4})\\
1+r^{-6}&=-r^{\frac12n-6}(1-r^{-\frac12n+6})\;\text{etc.}
\end{aligned}
\]

productumque e factoribus $-r^{\frac12n-2}$, $-r^{\frac12n-4}$, $-r^{\frac12n-6}$ etc. usque ad $-r^2$ fiat $=(-1)^{\frac14n-1}\,r^{\frac1{16}nn-\frac14n}$, aequatio praecedens ita quoque exhiberi potest

\[
\begin{aligned}
W&=2(-1)^{\frac14n-1}\,r^{\frac1{16}nn-\frac14n}(1-r^{-1})(1-r^{-2})\\&\qquad(1-r^{-3})(1-r^{-4})\dotsfour(1-r^{-\frac12n+1})
\end{aligned}
\]

Quum habeatur

\[
\begin{aligned}
1-r^{-1}&=-r^{-1}(1-r^{-n+1})\\
1-r^{-2}&=-r^{-2}(1-r^{-n+2})\\
1-r^{-3}&=-r^{-3}(1-r^{-n+3})\;\text{etc.}
\end{aligned}
\]

erit

\[
\begin{aligned}
&(1-r^{-1})(1-r^{-2})(1-r^{-3})\ldots(1-r^{-\frac12n+1})\\
&\quad=(-1)^{\frac12n-1}\,r^{-\frac18nn+\frac14n}(1-r^{-\frac12n-1})\\&\qquad(1-r^{-\frac12n-2})(1-r^{-\frac12n-3})\ldots(1-r^{-n+1})
\end{aligned}
\]

adeoque

\[
\begin{aligned}
W&=2(-1)^{\frac34n-2}\,r^{-\frac1{16}nn}(1-r^{-\frac12n-1})\\&\qquad(1-r^{-\frac12n-2})(1-r^{-\frac12n-3})\dotsfour(1-r^{-n+1})
\end{aligned}
\]

Multiplicando hunc valorem ipsius $W$ per prius inventum, adiungendoque utrimque factorem $1-r^{-\frac12n}$, prodit

\[
\begin{aligned}
(1-r^{-\frac12n})W^2&=4(-1)^{n-3}r^{-\frac14n}(1-r^{-1}\mathord{.})\\&\qquad(1-r^{-2})(1-r^{-3})\dotsfour(1-r^{-n+1})
\end{aligned}
\]

Sed fit

\[
\begin{aligned}
1-r^{-\frac12n}&=2\\
(-1)^{n-3}&=-1\\
r^{-\frac14n}&=-r^{\frac14n}
\end{aligned}
\]

\[
\begin{aligned}
(1-r^{-1})(1-r^{-2})(1-r^{-3})\dotsfour(1-r^{-n+1})=n
\end{aligned}
\]

Unde tandem concluditur

\SourceLeaf{40}%
\[
\begin{aligned}
W^2=2r^{\frac14n}n\  .\  .\  .\  .\  .\  .\  .\  .\  .\ [9]
\end{aligned}
\]

Iam facile perspicietur, $r^{\frac14n}$ esse vel $=+i$ vel $=-i$, prout scilicet $k$ vel formae $4\mu+1$ sit, vel formae $4\mu+3$.\quad Et quum sit

\[
\begin{aligned}
2i=(1+i)^2,\quad -2i=(1-i)^2
\end{aligned}
\]

erit in casu eo, ubi $k$ est formae $4\mu+1$,

\[
\begin{aligned}
W=\pm(1+i)\surd n,\quad\text{adeoque}\quad T=U=\pm\surd n
\end{aligned}
\]

in casu altero autem, ubi $k$ est formae $4\mu+3$

\[
\begin{aligned}
W=\pm(1-i)\surd n,\quad\text{adeoque}\quad T=-U=\pm\surd n
\end{aligned}
\]

\Article{18}

Methodus art. praec. valores absolutos functionum $T$, $U$ suppeditavit, conditionesque assignavit, sub quibus signa aequalia vel opposita illis tribuenda sint: sed signa ipsa hinc nondum determinantur.\quad Hoc pro eo casu, ubi statuitur $k=1$, sequenti modo supplebimus.

Statuamus $\rho=\cos\frac12\omega+i\sin\frac12\omega$, ita ut fiat $r=\rho\rho$, patetque, propter $\rho^n=-1$ aequationem $[8]$ ita exhiberi posse

\[
\begin{aligned}
W&=2(1+\rho^{n-2})(1+\rho^{-4})(1+\rho^{n-6})(1+\rho^{-8})\\&\qquad\ldots(1+\rho^{-n+4})(1+\rho^2)
\end{aligned}
\]

sive factoribus alio ordine dispositis

\[
\begin{aligned}
W&=2(1+\rho^2)(1+\rho^{-4})(1+\rho^6)(1+\rho^{-8})\\&\qquad\ldots(1+\rho^{-n+4})(1+\rho^{n-2})
\end{aligned}
\]

Iam fit

\[
\begin{aligned}
1+\rho^2&=2\rho\cos\frac12\omega\\
1+\rho^{-4}&=2\rho^{-2}\cos\omega\\
1+\rho^{-6}&=2\rho^3\cos\frac32\omega\\
1+\rho^{-8}&=2\rho^{-4}\cos2\omega,\;\text{etc.}
\end{aligned}
\]

usque ad

\[
\begin{aligned}
1+\rho^{-n+4}&=2\rho^{-\frac12n+2}\mathord{,}\cos(\frac14n-1)\omega\\
1+\rho^{n-2}&=2\rho^{\frac12n-1}\cos(\frac14n-\frac12)\omega
\end{aligned}
\]

Quamobrem habetur

\SourceLeaf{41}%
\[
\begin{aligned}
W&=2^{\frac12n}\rho^{\frac14n}\cos\frac12\omega\cos\omega\,\frac32\omega\\&\qquad\dotsfour\cos(\frac14n-\frac12)\omega
\end{aligned}
\]

Cosinus in hoc productum ingredientes manifesto omnes positivi sunt, factor $\rho^{\frac14n}$ autem fit $=\cos45^{0}+i\sin45^{0}=(1+i)\surd\frac12$.\quad Hinc colligimus, $W$ esse productum ex $1+i$ in quantitatem realem positivam, unde necessario esse debebit

\[
\begin{aligned}
W=(1+i)\surd n,\quad T=+\surd n,\quad U=+\surd n
\end{aligned}
\]

\Article{19}

Operae pretium erit, omnes summationes hactenus evolutas, hic in unum conspectum colligere.\quad Generaliter scilicet est

\[
\begin{array}{c|c|c}
T=&U=&\text{prout }n\text{ est formae}\\\hline
\pm\surd n&\pm\surd n&4\mu\\
\pm\surd n&0&4\mu+1\\
0&0&4\mu+2\\
0&\pm\surd n&4\mu+3
\end{array}
\]

et in casu eo, ubi $k$ supponitur $=1$, quantitati radicali signum positivum tribui debet.\quad Omni itaque iam rigore ea, quae pro valoribus primis ipsius $n$ in art. 3 per inductionem animadverteramus, demonstrata sunt, nihilque superest, nisi ut signa pro valoribus quibuscunque ipsius $k$ in omnibus casibus determinare doceamus.\quad Sed antequam hoc negotium in omni generalitate aggredi liceat, primo casus eos, ubi $n$ est numerus primus vel numeri primi potestas, propius considerare oportebit.

\Article{20}

Sit primo $n$ numerus primus impar, patetque per ea, quae in art. 10 exposuimus, esse $W=1+2\Sigma r^a=1+2\Sigma R^{ak}$, si statuatur $R=\cos\omega+i\sin\omega$, denotante $a$ ut illic indefinite omnia residua quadratica ipsius $n$ inter $1$ et $n-1$ contenta.\quad Quodsi quoque per $b$ indefinite omnia non-residua quadratica inter eosdem limites exprimimus, nullo negotio perspicitur, omnes numeros $ak$ congruos fieri secundum modulum $n$ vel omnibus $a$ vel omnibus $b$ (nullo ordinis respectu habito), prout $k$ vel residuum sit vel non-residuum.\quad Quamobrem in casu priori erit

\SourceLeaf{42}%
\[
\begin{aligned}
W=1+2\Sigma R^a=1+R+R^4+R^9+\text{etc.}+R^{(n-1)^2}
\end{aligned}
\]

adeoque $W=+\surd n$, si $n$ est formae $4\mu+1$, atque $W=+i\surd n$, si $n$ est formae $4\mu+3$.

Contra in casu altero, ubi $k$ est non-residuum ipsius $n$, erit

\[
\begin{aligned}
W=1+2\Sigma R^b
\end{aligned}
\]

Hinc quum manifesto omnes $a$, $b$ complexum integrum numerorum $1$, $2$, $3$ $\ldots$ expleant, adeoque sit

\[
\begin{aligned}
\Sigma R^a+\Sigma R^b=R+R^2+R^3+\text{etc.}+R^{n-1}=-1
\end{aligned}
\]

fiet

\[
\begin{aligned}
W=-1-2\Sigma R^a=-(1+R+R^4+R^9+\text{etc.}+R^{(n-1)^2})
\end{aligned}
\]

adeoque $W=-\surd n$, si $n$ est formae $4\mu+1$, atque $W=-i\surd n$, si $n$ est formae $4\mu+3$.

Hinc itaque colligitur

\emph{primo}, si $n$ est formae $4\mu+1$, atque $k$ residuum quadraticum ipsius $n$,

\[
\begin{aligned}
T=+\surd n,\quad U=0
\end{aligned}
\]

\emph{secundo}, si $n$ est formae $4\mu+1$, atque $k$ non-residuum ipsius $n$,

\[
\begin{aligned}
T=-\surd n,\quad U=0
\end{aligned}
\]

\emph{tertio}, si $n$ est formae $4\mu+3$, atque $k$ residuum ipsius $n$,

\[
\begin{aligned}
T=0,\quad U=+\surd n
\end{aligned}
\]

\emph{quarto}, si $n$ est formae $4\mu+3$, atque $k$ non-residuum ipsius $n$

\[
\begin{aligned}
T=0,\quad U=-\surd n
\end{aligned}
\]

\Article{21}

Sit secundo $n$ quadratum altiorve potestas numeri primi imparis $p$, statuaturque $n=p^{2\varkappa}q$, ita ut sit $q$ vel $=1$ vel $=p$.\quad Hic ante omnia observare convenit, si $\lambda$ sit integer quicunque per $p^\varkappa$ non divisibilis, fieri

\SourceLeaf{43}%
\[
\begin{aligned}
&r^{\lambda\lambda}+r^{(\lambda+p^\varkappa q)^2}+r^{(\lambda+2p^\varkappa q)^2}+r^{(\lambda+3p^\varkappa q)^2}\\&\qquad+\text{etc.}+r^{(\lambda+n-p^\varkappa q)^{3}}\\
&\quad=r^{\lambda\lambda}\{1+r^{2\lambda p^\varkappa q}+r^{4\lambda p^\varkappa q}\\&\qquad+r^{6\lambda p^\varkappa q}+\text{etc.}+r^{2\lambda(n-p^\varkappa q)}\}\\&\quad=\frac{r^{\lambda\lambda}(1-r^{2\lambda n})}{1-r^{2\lambda p^\varkappa q}}=0
\end{aligned}
\]

Hinc facile perspicietur, fieri

\[
\begin{aligned}
W=1+r^{p^{2\varkappa}}+r^{4p^{2\varkappa}}+r^{9p^{2\varkappa}}+\text{etc.}+r^{(n-p^\varkappa)^2}
\end{aligned}
\]

Termini enim reliqui progressionis

\[
\begin{aligned}
1+r+r^4+r^9+\text{etc.}+r^{(n-1)^2}
\end{aligned}
\]

distribui poterunt in $(p^\varkappa-1)q$ progressiones partiales, quae singulae sint $p^\varkappa$ terminorum, et per transformationem modo traditam summas evanescentes conficiant.

Hinc colligitur, in casu eo, ubi fit $q=1$, sive ubi $n$ est potestas numeri primi cum exponente pari, fieri

\[
\begin{aligned}
W=p^\varkappa=+\surd n,\;\text{adeoque}\;T=+\surd n,\quad U=0
\end{aligned}
\]

Contra in casu eo, ubi $q=p$, sive ubi $n$ est potestas numeri primi cum exponente impari, statuemus $r^{p^{2\varkappa}}=\rho$, unde $\rho$ erit radix propria aequationis $x^p-1=0$, et quidem $\rho=\cos\frac{k}{p}360^{0}+i\sin\frac{k}{p}360^{0}$, ac dein

\[
\begin{aligned}
W&=1+\rho+\rho^4+\rho^9+\text{etc.}+\rho^{(p^{\varkappa+1}-1)^2}\\&=p^\varkappa(1+\rho+\rho^4+\rho^9+\text{etc.}+\rho^{(p-1)^2})
\end{aligned}
\]

Sed summa seriei $1+\rho+\rho^4+\rho^9+\text{etc.}+\rho^{(p-1)^2}$ per art. praec. determinatur, unde sponte concluditur, fieri

\[
\begin{aligned}
W&=\pm\surd n=T,\quad\text{si fuerit }p\text{ formae }4\mu+1\\
W&=\pm i\surd n=iU,\quad\text{si fuerit }p\text{ formae }4\mu+3
\end{aligned}
\]

signo positivo vel negativo valente, prout $k$ fuerit residuum vel non-residuum ipsius $p$.

\Article{22}

Facile quoque ex iis, quae in artt. 20. et 21 exposita sunt, derivatur propositio sequens, quae infra usum notabilem nobis praestabit.\quad Statuatur

\[
\begin{aligned}
W^{\prime}=1+r^h+r^{4h}+r^{9h}+\text{etc.}+r^{h(n-1)^2}
\end{aligned}
\]

\SourceLeaf{44}%
denotante $h$ integrum quemcunque per $p$ non divisibilem, eritque in casu eo, ubi $n=p$, vel ubi $n$ est potestas ipsius $p$ cum exponente impari,

\[
\begin{aligned}
W^{\prime}&=W,\;\text{si fuerit }h\text{ residuum quadraticum ipsius }p\\
W^{\prime}&=-W,\;\text{si fuerit }h\text{ non-residuum quadraticum ipsius }p
\end{aligned}
\]

Patet enim, $W^{\prime}$ oriri ex $W$, si pro $k$ substituatur $kh$; in casu priori autem $k$ et $kh$ similes erunt, in posteriori dissimiles, quatenus sunt residua vel non-residua ipsius $p$.

In casu eo autem, ubi $n$ est potestas ipsius $p$ cum exponente pari, manifesto fit $W^{\prime}=+\surd n$, adeoque semper $W^{\prime}=W$.

\Article{23}

In artt. 20. 21. 22 consideravimus numeros primos impares, taliumque potestates: superest itaque casus, ubi $n$ est potestas binarii.

Pro $n=2$ manifesto fit $W=1+r=0$.

Pro $n=4$ prodit $W=1+r+r^4+r^9=2+2r$: hinc $W=2+2i$, quoties $k$ est formae $4\mu+1$, atque $W=2-2i$, quoties $k$ est formae $4\mu+3$.

Pro $n=8$ habemus $W=1+r+r^4+r^9+r^{16}+r^{25}+r^{36}+r^{49}=2+4r+2r^4$ $=4r$.\quad Hinc erit

\[
\begin{aligned}
W&=(1+i)\surd8,\quad\text{quoties }k\text{ est formae }8\mu+1\\
W&=(-1+i)\surd8,\quad\text{quoties }k\text{ est formae }8\mu+3\\
W&=(-1-i)\surd8,\quad\text{quoties }k\text{ est formae }8\mu+5\\
W&=(1-i)\surd8,\quad\text{quoties }k\text{ est formae }8\mu+7
\end{aligned}
\]

Si $n$ est altior potestas binarii, statuamus $n=2^{2\varkappa}q$, ita ut $q$ sit vel $=1$ vel $=2$, atque $\varkappa$ maior quam $1$.\quad Hic ante omnia observari debet, si $\lambda$ sit integer quicunque per $2^{\varkappa-1}$ non divisibilis, fieri

\[
\begin{aligned}
&r^{\lambda\lambda}+r^{(\lambda+2^\varkappa q)^2}+r^{(\lambda+2\pdot2^\varkappa q)^2}+r^{(\lambda+3\pdot2^\varkappa q)^2}\\&\qquad+\text{etc.}+r^{(\lambda+n-2^\varkappa q)^2}\\
&\quad=r^{\lambda\lambda}\{1+r^{2^{\varkappa+1}\lambda q}+r^{2\pdot2^{\varkappa+1}\lambda q}\\&\qquad+r^{3\pdot2^{\varkappa+1}\lambda q}+\text{etc.}+r^{(2n-2^{\varkappa+1}q)\lambda}\}\\&\quad=\frac{r^{\lambda\lambda}(1-r^{2\lambda n})}{1-r^{2^{\varkappa+1}\lambda q}}=0
\end{aligned}
\]

Hinc facile perspicietur, fieri

\[
\begin{aligned}
W=1+r^{2^{2\varkappa-2}}+r^{4\pdot2^{2\varkappa-2}}+r^{9\pdot2^{2\varkappa-2}}+\text{etc.}+r^{(n-2^{\varkappa-1})^2}
\end{aligned}
\]

\SourceLeaf{45}%
Statuamus $r^{2^{2\varkappa-2}}=\rho$, eritque $\rho$ radix aequationis $x^{4q}-1=0$, et quidem $\rho=\cos\frac{k}{4q}360^{0}+i\sin\frac{k}{4q}360^{0}$; dein fiet

\[
\begin{aligned}
W&=1+\rho+\rho^4+\rho^9+\text{etc.}+\rho^{(2^{\varkappa+1}q-1)^2}\\
&=2^{\varkappa-1}(1+\rho+\rho^4+\rho^9+\text{etc.}+\rho^{(4q-1)^2})
\end{aligned}
\]

Sed summa seriei $1+\rho+\rho^4+\rho^9+\text{etc.}+\rho^{(4q-1)^2}$ per ea, quae de casibus $n=4$, $n=8$ explicavimus, determinatur, unde colligimus

in casu eo, ubi $q=1$, sive ubi $n$ est potestas numeri $4$, fieri

\[
\begin{aligned}
W&=(1+i)2^\varkappa=(1+i)\surd n,\quad\text{si fuerit }k\text{ formae }4\mu+1\\
W&=(1-i)2^\varkappa=(1-i)\surd n,\quad\text{si fuerit }k\text{ formae }4\mu+3
\end{aligned}
\]

quae sunt ipsissimae formulae pro $n=4$ traditae;

in casu eo autem, ubi $q=2$, sive ubi $n$ est potestas binarii cum exponente impari maiori quam $3$, fieri

\[
\begin{aligned}
W&=(1+i)2^\varkappa\surd2=(1+i)\surd n,\quad\text{si fuerit }k\text{ formae }8\mu+1\\
W&=(-1+i)2^\varkappa\surd2=(-1+i)\surd n,\quad\text{si fuerit }k\text{ formae }8\mu+3\\
W&=(-1-i)2^\varkappa\surd2=(-1-i)\surd n,\quad\text{si fuerit }k\text{ formae }8\mu+5\\
W&=(1-i)2^\varkappa\surd2=(1-i)\surd n,\quad\text{si fuerit }k\text{ formae }8\mu+7
\end{aligned}
\]

quae quoque prorsus conveniunt cum iis, quae pro $n=8$ tradidimus.

\Article{24}

Etiam hic operae pretium erit, rationem summae progressionis

\[
\begin{aligned}
W^{\prime}=1+r^h+r^{4h}+r^{9h}+\text{etc.}+r^{h(n-1)^2}
\end{aligned}
\]

ad $W$ determinare, ubi $h$ integrum quemcunque imparem denotat.\quad Quum $W^{\prime}$ oriatur ex $W$, mutando $k$ in $kh$, valor ipsius $W^{\prime}$ perinde a forma numeri $kh$ pendebit, ut $W$ a forma ipsius $k$.\quad Statuamus $\frac{W^{\prime}}{W}=l$, patetque

I.\quad in casu eo, ubi $n=4$, vel altior potestas binarii cum exponente pari, fieri

\[
\begin{aligned}
l&=1,\quad\text{si fuerit }h\text{ formae }4\mu+1\\
l&=-i,\quad\text{si fuerit }h\text{ formae }4\mu+3,\;\text{atque }k\text{ formae }4\mu+1\\
l&=+i,\quad\text{si fuerit }h\text{ formae }4\mu+3,\;\text{atque }k\text{ eiusdem formae.}
\end{aligned}
\]

\SourceLeaf{46}%
II.\quad in casu eo, ubi $n=8$, vel altior potestas binarii cum exponente impari, fieri

\[
\begin{aligned}
l&=1,\ \text{si fuerit}\  h\text{ formae }8\mu+1,\\
l&=-1,\ \text{si fuerit}\  h\text{ formae }8\mu+5,\\
l&=+i,\ \text{si fuerit vel }h\text{ formae }8\mu+3,\;\text{atque }k\text{ formae }4\mu+1,\\
&\phantom{=+i,}\text{vel }h\text{ formae }8\mu+7,\;\text{atque }k\text{ formae }4\mu+3,\\
l&=-i,\ \text{si fuerit vel }h\text{ formae }8\mu+3,\;\text{atque }k\text{ formae }4\mu+3,\\
&\phantom{=+i,}\text{vel }h\text{ formae }8\mu+7,\;\text{atque }k\text{ formae }4\mu+1.
\end{aligned}
\]

Per praecc. determinatio summae $W$ pro iis casibus, ubi $n$ est numerus primus vel numeri primi potestas, complete perfecta est: superest itaque, ut eos quoque casus absolvamus, ubi $n$ e pluribus numeris primis compositus est, huc viam nobis sternet theorema sequens:

\Article{25}

\textsc{Theorema.}\quad \textit{Sit $n$ productum e duobus integris positivis inter se primis $a$, $b$,} \textit{statuaturque}

\[
\begin{aligned}
P&=1+ r^{aa}+r^{4aa}+r^{9aa}+\text{etc.}+r^{(b-1)^2aa}\\
Q&=1+r^{bb}+r^{4bb}+r^{9bb}+\text{etc.}+r^{(a-1)^2bb}
\end{aligned}
\]

\textit{Tum dico fore $W=PQ$.}

\textit{Demonstr.}\quad Designet $\alpha$ indefinite numeros $0,1,2,3\dotsfour a-1$, $\beta$ indefinite numeros $0,1,2,3\dotsfour b-1$, $\nu$ indefinite numeros $0,1,2,3\dotsfour n-1$.\quad Tunc patet esse

\[
\begin{aligned}
P=\Sigma r^{aa\beta\beta},\quad Q=\Sigma r^{bb\alpha\alpha},\quad W=\Sigma r^{\nu\nu}
\end{aligned}
\]

Hinc erit $PQ=\Sigma r^{aa\beta\beta+bb\alpha\alpha}$, substituendo pro $\alpha$ et $\beta$ omnes valores, omnibus modis inter se combinatos; hinc porro propter $2ab\alpha\beta=2\alpha\beta n$, erit $PQ=\Sigma r^{(a\beta+b\alpha)^2}$. Sed nullo negotio perspicitur, singulos valores ipsius $a\beta+b\alpha$ inter se diversos esse, atque alicui valori ipsius $\nu$ aequales.\quad Hinc erit $PQ=\Sigma r^{\nu\nu}=W$.

Ceterum notandum est, $r^{aa}$ esse radicem propriam aequationis $x^b-1=0$, atque $r^{bb}$ radicem propriam aequationis $x^a-1=0$.

\SourceLeaf{47}%
\Article{26}

Sit porro $n$ productum e tribus numeris inter se primis $a,b,c$, patetque, si statuatur $bc=b^{\prime}$, etiam $a$ et $b^{\prime}$ inter se primos fore; adeoque $W$ productum e duobus factoribus

\[
\begin{aligned}
&1+r^{aa}+r^{4aa}+r^{9aa}+\text{etc.}+r^{(b^{\prime}-1)^2aa}\\
&1+r^{b^{\prime}b^{\prime}}+r^{4b^{\prime}b^{\prime}}+r^{9b^{\prime}b^{\prime}}+\text{etc.}+r^{(a-1)^2b^{\prime}b^{\prime}}
\end{aligned}
\]

Sed quum $r^{aa}$ sit radix propria aequationis $x^{bc}-1=0$, erit ipse factor prior productum ex

\[
\begin{aligned}
&1+\rho^{bb}+\rho^{4bb}+\rho^{9bb}+\text{etc.}+\rho^{(c-1)^2bb}\\
&1+\rho^{cc}+\rho^{4cc}+\rho^{9cc}+\text{etc.}+\rho^{(b-1)^2cc}
\end{aligned}
\]

si statuitur $r^{aa}=\rho$.\quad Hinc patet, $W$ esse productum e factoribus tribus

\[
\begin{aligned}
&1+r^{bbcc}+r^{4bbcc}+r^{9bbcc}+\text{etc.}+r^{(a-1)^2bbcc}\\
&1+r^{aacc}+r^{4aacc}+r^{9aacc}+\text{etc.}+r^{(b-1)^2aacc}\\
&1+r^{aabb}+r^{4aabb}+r^{9aabb}+\text{etc.}+r^{(c-1)^2aabb}
\end{aligned}
\]

ubi $r^{bbcc}$, $r^{aacc}$, $r^{aabb}$ erunt resp. radices propriae aequationum $x^a-1=0$, $x^b-1=0$, $x^c-1=0$.

\Article{27}

Hinc facile concluditur generaliter, si $n$ sit productum e factoribus quotcunque inter se primis $a,b,c$ etc., $W$ fieri productum e totidem factoribus, qui sint

\[
\begin{aligned}
&1+r^{\frac{nn}{aa}}+r^{\frac{4nn}{aa}}+r^{\frac{9nn}{aa}}+\text{etc.}+r^{\frac{(a-1)^2nn}{aa}}\\
&1+r^{\frac{nn}{bb}}+r^{\frac{4nn}{bb}}+r^{\frac{9nn}{bb}}+\text{etc.}+r^{\frac{(b-1)^2nn}{bb}}\\
&1+r^{\frac{nn}{cc}}+r^{\frac{4nn}{cc}}+r^{\frac{9nn}{cc}}+\text{etc.}+r^{\frac{(c-1)^2nn}{cc}},\;\text{etc.}
\end{aligned}
\]

ubi $r^{\frac{nn}{aa}}$, $r^{\frac{nn}{bb}}$, $r^{\frac{nn}{cc}}$ etc. erunt radices propriae aequationum $x^a-1=0$, $x^b-1=0$. $x^c-1=0$ etc.

\Article{28}

Ex his principiis transitus ad determinationem completam ipsius $W$ pro valore quocunque ipsius $n$ sponte iam obvius est.\quad Decomponatur scilicet $n$ in facto\SourceLeaf{48}%
res $a,b,c$ etc. tales, qui sint vel numeri primi inaequales, vel potestates numerorum primorum inaequalium, statuatur $r^{\frac{nn}{aa}}=A$, $r^{\frac{nn}{bb}}=B$, $r^{\frac{nn}{cc}}=C$ etc. eruntque $A,B,C$ etc. radices propriae aequationum $x^a-1=0$, $x^b-1=0$, $x^c-1=0$ etc., atque $W$ productum e factoribus

\[
\begin{aligned}
&1+A+A^4+A^9+\text{etc.}+A^{(a-1)^2}\\
&1+B+B^4+B^9+\text{etc.}+B^{(b-1)^2}\\
&1+C+C^4+C^9+\text{etc.}+C^{(c-1)^2}
\end{aligned}
\]

Sed hi singuli factores per ea, quae in artt. $20,21,23$ docuimus, determinari poterunt, unde etiam valor producti innotescet.\quad Regulas pro determinandis illis factoribus hic in unum obtutum collegisse haud inutile erit.\quad Quum radix $A$ fiat $=\frac{kn}{a}\pdot\frac{360^{0}}{a}$, aggregatum $1+A+A^4+A^9+\text{etc.}+A^{(a-1)^2}$, quod per $L$ denotabimus, perinde per numerum $\frac{kn}{a}$ determinabitur, ut in disquisitione nostra generali $W$ per $k$.\quad Duodecim iam casus sunt distinguendi.

I.\quad Si $a$ est numerus primus formae $4\mu+1$, puta $=p$, vel potestas talis numeri primi cum exponente impari, simulque $\frac{kn}{a}$ residuum quadraticum ipsius $p$, erit $L=+\surd a$.

II.\quad Si manentibus reliquis $\frac{kn}{a}$ est non-residuum quadraticum ipsius $p$, erit $L=-\surd a$.

III.\quad Si $a$ est numerus primus formae $4\mu+3$, puta $=p$, vel potestas talis numeri primi cum exponente impari, simulque $\frac{kn}{a}$ residuum quadraticum ipsius $p$, erit $L=+i\surd a$.

IV.\quad Si, manentibus reliquis ut in III, $\frac{kn}{a}$ est non-residuum quadraticum ipsius $p$, erit $L=-i\surd a$.

V.\quad Si $a$ est quadratum, altiorve potestas numeri primi (imparis) cum exponente pari, erit $L=+\surd a$.

VI.\quad Si $a=2$, erit $L=0$.

VII.\quad Si $a=4$, altiorve potestas binarii cum exponente pari, simulque $\frac{kn}{a}$ formae $4\mu+1$, erit $L=(1+i)\surd a$.

VIII.\quad Si, manentibus reliquis ut in VII, $\frac{kn}{a}$ est formae $4\mu+3$, erit $L=(1-i)\surd a$.

IX.\quad Si $a=8$, altiorve potestas binarii cum exponente impari, simulque $\frac{kn}{a}$ formae $8\mu+1$, erit $L=(1+i)\surd a$.

\SourceLeaf{49}%
X.\quad Si, manentibus reliquis ut in IX, $\frac{kn}{a}$ est formae $8\mu+3$, erit $L=(-1+i)\surd a$.

XI.\quad Si manentibus reliquis $\frac{kn}{a}$ est formae $8\mu+5$, erit $L=(-1-i)\surd a$.

XII.\quad Si manentibus reliquis $\frac{kn}{a}$ est formae $8\mu+7$, erit $L=(1-i)\surd a$.

\Article{29}

Sit exempli caussa $n=2520=8\pdot9\pdot5\pdot7$, atque $k=13$.\quad Hic erit

{\small
\[
\begin{aligned}
&\text{pro }a=8,\;\text{per casum XII,}\quad L=(1-i)\surd8\\
&\text{pro factore }9,\;\text{per casum V, summa respondens erit }=\surd9\\
&\text{pro factore }5,\;\text{per casum II, summa respondens erit }=-\surd5\\
&\text{pro factore }7,\;\text{per casum III, summa respondens erit }=+i\surd7\mathord{.}
\end{aligned}
\]
}

Hinc fit $W=(1-i)\pdot(-i)\pdot\surd2520=(-1-i)\surd2520$.

Sit pro eodem valore ipsius $n$, $k=1$: tunc respondebit

\[
\begin{aligned}
&\text{factori }8\;\text{summa }(-1+i)\surd8\\
&\text{factori }9\;\text{summa }\surd9\\
&\text{factori }5\;\text{summa }\surd5\\
&\text{factori }7\;\text{summa }-i\surd7
\end{aligned}
\]

Hinc conflatur productum $W=(1+i)\surd2520$.

\Article{30}

Methodus alia, summam $W$ generaliter determinandi, petitur ex iis, quae in artt. $22.\ 24$ exposita sunt.\quad Statuamus $\cos\omega+i\sin\omega=\rho$, atque

\[
\begin{aligned}
\rho^{\frac{nn}{aa}}=\alpha,\quad\rho^{\frac{nn}{bb}}=\beta,\quad\rho^{\frac{nn}{cc}}=\gamma\;\text{etc.}
\end{aligned}
\]

ita ut habeatur $r=\rho^k$, $A=\alpha^k$, $B=\beta^k$, $C=\gamma^k$ etc.\quad Tunc erit

\[
\begin{aligned}
1+\rho+\rho^4+\rho^9+\text{etc.}+\rho^{(n-1)^2}
\end{aligned}
\]

productum e factoribus

\[
\begin{aligned}
&1+\alpha+\alpha^4+\alpha^9+\text{etc.}+\alpha^{(a-1)^2}\\
&1+\beta+\beta^4+\beta^9+\text{etc.}+\beta^{(b-1)^2}\\
&1+\gamma+\gamma^4+\gamma^9+\text{etc.}+\gamma^{(c-1)^2},\;\text{etc.}
\end{aligned}
\]

\SourceLeaf{50}%
adeoque $W$ productum e factoribus

\[
\begin{aligned}
w&=1+\rho+\rho^4+\rho^9+\text{etc.}+\rho^{(n-1)^2}\\[2pt]
\mathfrak A&=\frac{1+A+A^4+A^9+\text{etc.}+A^{(a-1)^2}}{1+\alpha+\alpha^4+\alpha^9+\text{etc.}+\alpha^{(a-1)^2}}\\[2pt]
\mathfrak B&=\frac{1+B+B^4+B^9+\text{etc.}+B^{(b-1)^2}}{1+\beta+\beta^4+\beta^9+\text{etc.}+\beta^{(b-1)^2}}\\[2pt]
\mathfrak C&=\frac{1+C+C^4+C^9+\text{etc.}+C^{(c-1)^2}}{1+\gamma+\gamma^4+\gamma^9+\text{etc.}+\gamma^{(c-1)^2}}
\end{aligned}
\]

Iam factor primus $w$ determinatus est per disquisitiones supra traditas (art. $19$); factores reliqui vero $\mathfrak A,\mathfrak B,\mathfrak C$ etc. prodeunt per formulas artt. $22.\ 24$, quas ut omnia iuncta habeantur, hic denuo colligimus\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Manifesto, quae illic erant $k$ et $h$, hic erunt $\frac{n}{a}$ et $k$ respectu factoris secundi, $\frac{n}{b}$ et $k$ respectu factoris tertii etc.}\endgroup.\quad Duodecim casus hic sunt distinguendi, scilicet

I.\quad Si $a$ est numerus primus (impar) $=p$, vel talis numeri potestas cum exponente impari, atque $k$ residuum quadraticum ipsius $p$, erit factor respondens $\mathfrak A=+1$.

II.\quad Si manentibus reliquis $k$ est non-residuum quadraticum ipsius $p$, erit $\mathfrak A=-1$.

III.\quad Si $a$ est quadratum numeri primi imparis, altiorve eius potestas cum exponente pari, erit $\mathfrak A=+1$.

IV.\quad Si $a$ est $=4$, aut altior binarii potestas cum exponente pari, simulque $k$ formae $4\mu+1$, erit $\mathfrak A=+1$.

V.\quad Si, manentibus reliquis ut in IV, $k$ est formae $4\mu+3$, atque $\frac{n}{a}$ formae $4\mu+1$, erit $\mathfrak A=-i$.

VI.\quad Si, manentibus reliquis ut in IV, $k$ est formae $4\mu+3$, atque $\frac{n}{a}$ formae $4\mu+3$, erit $\mathfrak A=+i$.

VII.\quad Si $a$ est $=8$, aut altior binarii potestas cum exponente impari, atque $k$ formae $8\mu+1$, erit $\mathfrak A=+1$.

VIII.\quad Si, manentibus reliquis ut in VII, $k$ est formae $8\mu+5$, erit $\mathfrak A=-1$.

IX.\quad Si, manentibus reliquis ut in VII, $k$ est formae $8\mu+3$, atque $\frac{n}{a}$ formae $4\mu+1$, erit $\mathfrak A=+i$.

\SourceLeaf{51}%
X.\quad Si, manentibus reliquis ut in VII, $k$ est formae $8\mu+3$, atque $\frac{n}{a}$ formae $4\mu+3$, erit $\mathfrak A=-i$.

XI.\quad Si, manentibus reliquis ut in VII, $k$ est formae $8\mu+7$, atque $\frac{n}{a}$ formae $4\mu+1$, erit $\mathfrak A=-i$.

XII.\quad Si, manentibus reliquis ut in VII, $k$ est formae $8\mu+7$, atque $\frac{n}{a}$ formae $4\mu+3$, erit $\mathfrak A=+i$.

Casum eum, ubi $a=2$, praeterimus; hic quidem $\mathfrak A$ foret $=\frac00$ sive indeterminatus, sed tunc semper $W=0$.

Factores reliqui $\mathfrak B,\mathfrak C$ etc. perinde pendent a $b,c$ etc., ut $\mathfrak A$ ab $a$, quatenus in illorum determinationem ingrediuntur.

\Article{31}

Secundum hanc methodum alteram exemplum primum art. $29$ ita se habet:

{\small
\[
\begin{aligned}
&\text{Factor }w\text{ fit }=(1+i)\surd2520\\
&\text{Pro }a=8\text{ factor respondens }\mathfrak A\text{ fit, per casum VIII, }=-1\\
&\text{Factori ipsius }n\text{ secundo }9\text{ respondet factor }+1\;\text{(per casum III.)}\\
&\text{Factori }5\text{ respondet factor }-1\;\text{(per casum II.)}\\
&\text{Factori }7\text{ respondet factor }-1\;\text{(per casum II.)}
\end{aligned}
\]
}

Hinc conflatur productum $W=(-1-i)\surd2520$, ut in art. $29$.

\Article{32}

Quum valor ipsius $W$ per methodos \textit{duas} determinari possit, quarum altera relationibus numerorum $\frac{nk}{a}$, $\frac{nk}{b}$, $\frac{nk}{c}$ etc. ad numeros $a,b,c$ etc. innititur, altera vero a relationibus ipsius $k$ ad numeros $a,b,c$ etc. pendet, inter omnes has relationes nexus quidam conditionalis intercedere debet, ita ut quaevis e reliquis determinabilis esse debeat.\quad Supponamus, omnes numeros $a,b,c$ etc. esse numeros primos impares, atque $k$ accipi $=1$; distribuanturque factores $a,b,c$ etc. in duas classes, quarum altera contineat eos, qui sunt formae $4\mu+1$, et qui denotentur per $p,p^{\prime},p^{\prime\prime}$ etc., altera vero constet ex iis, qui sunt formae $4\mu+3$, et qui exprimantur per $q,q^{\prime},q^{\prime\prime}$ etc.: multitudinem posteriorum designabimus per $m$. His ita factis, observamus primo, $n$ fieri formae $4\mu+1$, si $m$ fuerit par (quorsum etiam referri debet casus is, ubi factores classis alterius omnino desunt, sive ubi $m=0$), contra $n$ fieri formae $4\mu+3$, si $m$ fuerit impar.\quad Iam determinatio
\SourceLeaf{52}%
ipsius $W$ per methodum primam ita perficitur.\quad Pendeant numeri $P,P^{\prime}\;P^{\prime\prime}$ etc., $Q,Q^{\prime},Q^{\prime\prime}$ etc. ita a relationibus numerorum $\frac{n}{p}$, $\frac{n}{p^{\prime}}$, $\frac{n}{p^{\prime\prime}}$ etc., $\frac{n}{q}$, $\frac{n}{q^{\prime}}$, $\frac{n}{q^{\prime\prime}}$ etc. ad numeros $p,p^{\prime},p^{\prime\prime}$ etc., $q,q^{\prime},q^{\prime\prime}$ etc. resp., ut statuatur

\[
\begin{aligned}
P&=+1,\;\text{si }\frac{n}{p}\text{ est residuum quadraticum ipsius }p\\
P&=-1,\;\text{si }\frac{n}{p}\text{ est non-residuum quadraticum ipsius }p
\end{aligned}
\]

et perinde de reliquis.\quad Tunc erit $W$ productum e factoribus $P\surd p$, $P^{\prime}\surd p^{\prime}$, $P^{\prime\prime}\surd p^{\prime\prime}$ etc. $iQ\surd q$, $iQ^{\prime}\surd q^{\prime}$, $iQ^{\prime\prime}\surd q^{\prime\prime}$ etc., adeoque

\[
\begin{aligned}
W=PP^{\prime}P^{\prime\prime}\ldots QQ^{\prime}Q^{\prime\prime}\ldots i^m\surd n
\end{aligned}
\]

Per methodum secundam, aut potius statim per praecepta art. $19$, erit

\[
\begin{aligned}
W&=+\surd n,\;\text{si }n\text{ est formae }4\mu+1,\\&\qquad\text{vel quod eodem redit, si }m\text{ est par}\\
W&=+i\surd n,\;\text{si }n\text{ est formae }4\mu+3,\\&\qquad\text{vel si }m\text{ est impar.}
\end{aligned}
\]

Utrumque casum simul complecti licet per formulam sequentem:

\[
\begin{aligned}
W=i^{mm}\surd n
\end{aligned}
\]

Hinc itaque colligitur

\[
\begin{aligned}
PP^{\prime}P^{\prime\prime}\ldots QQ^{\prime}Q^{\prime\prime}\ldots=i^{mm-m}
\end{aligned}
\]

Sed $i^{mm-m}$ fit $=1$, quoties $m$ est formae $4\mu$ vel $4\mu+1$, atque $=-1$, quoties $m$ est formae $4\mu+2$ vel $4\mu+3$, unde deducimus sequens elegantissimum

\textsc{Theorema.}\quad \textit{Denotantibus $a,b,c$ etc. numeros primos impares positivos inae}\textit{quales, quorum productum statuitur $=n$, et inter quos $m$ sint formae $4\mu+3$, re}\textit{liqui formae $4\mu+1$: multitudo eorum ex his numeris $a,b,c$ etc., quorum non-resi}\textit{dua resp. sunt $\frac{n}{a}$, $\frac{n}{b}$, $\frac{n}{c}$ etc., par erit, quoties $m$ est formae $4\mu$ vel $4\mu+1$, impar} \textit{vero, quoties $m$ est formae $4\mu+2$ vel $4\mu+3$.}

Ita e. g. statuendo $a=3$, $b=5$, $c=7$, $d=11$, habemus tres numeros formae $4\mu+3$, puta $3$, $7$ et $11$; est autem $5\pdot7\pdot11\,R3$; $3\pdot7\pdot11\,R5$; $3\pdot5\pdot11\,R7$; $3\pdot5\pdot7\,N11$, sive unicus $\frac{n}{d}$ est non-residuum ipsius $d$.

\Article{33}

Celeberrimum \textit{theorema fundamentale} circa residua quadratica nihil aliud est, nisi casus specialis theorematis modo evoluti.\quad Limitando scilicet multitudinem
\SourceLeaf{53}%
numerorum $a,b,c$ etc. ad \textit{duos}, patet, si unus tantum ex ipsis, vel neuter, sit formae $4\mu+3$, fieri debere vel simul $aRb$, $bRa$, vel simul $aNb$, $bNa$; contra si uterque est formae $4\mu+3$, unus ex ipsis alterius non-residuum esse debebit, atque hic illius residuum.\quad En itaque demonstrationem \textit{quartam} huius gravissimi theorematis, cuius demonstrationem primam et secundam in Disquisitionibus Arithmeticis, tertiam nuper in commentatione peculiari tradidimus (\textit{Commentt. T. XVI}): duas alias principiis rursus omnino diversis innitentes in posterum exponemus.\quad Summopere sane est mirandum, quod hocce venustissimum theorema, quod primo omnes conatus tam pertinaciter eluserat, tot postea viis toto coelo inter se distantibus adiri potuerit.

\Article{34}

Etiam theoremata reliqua, quae quasi supplementum ad theorema fundamentale efficiunt, scilicet per quae dignoscuntur numeri primi, quorum residua vel non-residua sunt $-1,+2$ et $-2$, ex iisdem principiis derivari possunt. Incipiemus a residuo $+2$.

Statuendo $n=8a$, ita ut $a$ sit numerus primus, atque $k=1$, per methodum art. $28$. $W$ erit productum e duobus factoribus, quorum alter erit $+\surd a$, vel $+i\surd a$, si $8$, vel quod idem est $2$, est residuum quadraticum ipsius $a$; contra $-\surd a$ vel $-i\surd a$, si $2$ est non-residuum ipsius $a$.\quad Factor secundus autem est

\[
\begin{aligned}
&(1+i)\surd8,\quad\text{si }a\text{ est formae }8\mu+1\\
&(-1+i)\surd8,\quad\text{si }a\text{ est formae }8\mu+3\\
&(-1-i)\surd8,\quad\text{si }a\text{ est formae }8\mu+5\\
&(1-i)\surd8,\quad\text{si }a\text{ est formae }8\mu+7
\end{aligned}
\]

Sed per art. $18$ semper erit $W=(1+i)\surd n$; dividendo hunc valorem per quatuor valores factoris secundi, patet, factorem primum fieri debere

\[
\begin{aligned}
&+\surd a,\quad\text{si }a\text{ est formae }8\mu+1\\
&-i\surd a,\quad\text{si }a\text{ est formae }8\mu+3\\
&-\surd a,\quad\text{si }a\text{ est formae }8\mu+5\\
&+i\surd a,\quad\text{si }a\text{ est formae }8\mu+7
\end{aligned}
\]

Hinc sponte sequitur, in casu primo et quarto $2$ esse debere residuum ipsius $a$, in casu secundo et tertio autem non-residuum.

\SourceLeaf{54}%
\Article{35}

Numeri primi, quorum residuum vel non-residuum est $-1$, facile dignoscuntur adiumento theorematis sequentis, quod etiam per se ipsum satis memorabile est.

\textsc{Theorema.}\quad \textit{Productum e duobus factoribus}

\[
\begin{aligned}
W^{\prime}&=1+r^{-1}+r^{-4}+\text{etc.}+r^{-(n-1)^2}\\
W&=1+r+r^4+\text{etc.}+r^{(n-1)^2}
\end{aligned}
\]

\textit{est $=n$, si $n$ est impar; vel $=0$, si $n$ est impariter par; vel $=2n$, si $n$ est} \textit{pariter par.}

\textit{Demonstr.}\quad Quum manifesto fiat

\[
\begin{aligned}
W&=r+r^4+r^9+\text{etc.}+r^{nn}\\
&=r^4+r^9+\text{etc.}+r^{(n+1)^2}\\
&=r^9+\text{etc.}+r^{(n+2)^2}\quad\text{etc.}
\end{aligned}
\]

productum $WW^{\prime}$ ita quoque exhiberi poterit

\[
\begin{aligned}
&1+r+r^4+r^9+\text{etc.}+r^{(n-1)^2}\\
+{}&r^{-1}(r+r^4+r^9+r^{16}+\text{etc.}+r^{nn})\\
+{}&r^{-4}(r^4+r^9+r^{16}+r^{25}+\text{etc.}+r^{(n+1)^2})\\
+{}&r^{-9}(r^9+r^{16}+r^{25}+r^{36}+\text{etc.}+r^{(n+2)^2})\\
&\text{etc.}\\
+{}&r^{-(n-1)^2}(r^{(n-1)^2}+r^{nn}+r^{(n+1)^2}\\&\qquad+r^{(n+2)^2}+\text{etc.}+r^{(2n-2)^2})
\end{aligned}
\]

quod aggregatum verticaliter summatum producit

\[
\begin{aligned}
&n\\
+{}&r(1+rr+r^4+r^6+\text{etc.}+r^{2n-2})\\
+{}&r^4(1+r^4+r^8+r^{12}+\text{etc.}+r^{4n-4})\\
+{}&r^9(1+r^6+r^{12}+r^{18}+\text{etc.}+r^{6n-6})\\
+{}&\text{etc.}\\
+{}&r^{(n-1)^2}(1+r^{2n-2}+r^{4n-4}\\&\qquad+r^{6n-6}+\text{etc.}+r^{2(n-1)^2})
\end{aligned}
\]

Iam si $n$ impar est, singulae partes huius aggregati, praeter primam $n$, erunt $=0$; secunda enim manifesto fit $\frac{r(1-r^{2n})}{1-rr}$, tertia $\frac{r^4(1-r^{4n})}{1-r^4}$ etc. Quoties vero $n$ par est, excipere insuper oportebit partem

\SourceLeaf{55}%
\[
\begin{aligned}
r^{\frac14nn}(1+r^n+r^{2n}+r^{3n}+\text{etc.}+r^{nn-n})
\end{aligned}
\]

quae fit $=nr^{\frac14nn}$. In casu priori itaque fit $WW^{\prime}=n$, in posteriori autem $=n+nr^{\frac14nn}$; sed $r^{\frac14nn}$ fit $=+1$, si $n$ est pariter par, tunc itaque prodit $WW^{\prime}=2n$; contra fit $r^{\frac14nn}=-1$, si $n$ est impariter par, ubi itaque evadit $WW^{\prime}=0$. Q. E. D.

\Article{36}

Iam per art. 22 constat, si $n$ sit numerus primus impar, $\frac{W^{\prime}}{W}$ fieri $=+1$ vel $=-1$, prout $-1$ fuerit residuum vel non-residuum ipsius $n$. Hinc in casu priori esse debebit $W^2=+n$, in posteriori $W^2=-n$; quamobrem per art. 13 concludimus, casum priorem tunc tantum locum habere posse, quando $n$ sit formae $4\mu+1$, casumque posteriorem, quando $n$ sit formae $4\mu+3$.

Denique e combinatione conditionum pro residuis $+2$ et $-1$ inventarum sponte sequitur, $-2$ esse residuum cuiusvis numeri primi formae $8\mu+1$ vel $8\mu+3$, atque non-residuum cuiusvis numeri primi formae $8\mu+5$ vel $8\mu+7$.

\BookRule{42mm}

\clearpage\thispagestyle{empty}\SourceLeaf{57}
\pdfbookmark[0]{Theorematis fundamentalis in doctrina de residuis quadraticis demonstrationes et ampliationes novae}{orig-paper-three-title}\hypertarget{orig-paper-three-title}{}\zlabel{orig-paper-three-title}
\begin{center}
\vspace*{.5in}{\large THEOREMATIS FUNDAMENTALIS\par}
\medskip IN\par
\bigskip{\Large DOCTRINA DE RESIDUIS QUADRATICIS\par}
\bigskip{\large DEMONSTRATIONES ET AMPLIATIONES NOVAE\par}
\vspace{.55in}AUCTORE\par
\bigskip{\large CAROLO FRIDERICO GAUSS\par}
\vspace{.25in}{\small SOCIETATI REGIAE SCIENTIARUM TRADITAE 1817. FEBR. 10.\par}
\vspace{.5in}\rule{.9\linewidth}{.3pt}\par
\smallskip{\small Commentationes societatis regiae scientiarum Gottingensis recentiores. Vol. \textsc{iv}.\par}
{\small Gottingae \textsc{mdcccxviii}.\par}
\smallskip\rule{.9\linewidth}{.3pt}
\end{center}

\clearpage
\GaussNewcommand{\BookRunningTitle}{Theorematis fundamentalis demonstrationes}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{orig-paper-three-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\SourceLeaf{59}
\begin{center}
{\large THEOREMATIS FUNDAMENTALIS\par}
\smallskip IN\par
\smallskip{\large DOCTRINA DE RESIDUIS QUADRATICIS\par}
\medskip DEMONSTRATIONES ET AMPLIATIONES NOVAE.\par
\end{center}
\BookRule{20mm}
Theorema fundamentale de residuis quadraticis, quod inter pulcherrimas arithmeticae sublimioris veritates refertur, facile quidem per inductionem detectum, longe vero difficilius demonstratum est. Saepius in hoc genere accidere solet, ut veritatum simplicissimarum, quae scrutatori per inductionem sponte quasi se offerunt, demonstrationes profundissime lateant et post multa demum tentamina irrita, longe forte alia quam qua quaesitae erant via, tandem in lucem protrahi possint. Dein haud raro fit, quam primum una inventa est via, ut \textit{plu}\textit{res} subinde patefiant ad eandem metam perducentes, aliae brevius et magis directe, aliae quasi ex obliquo et a principiis longe diversis exorsae, inter quae et quaestionem propositam vix ullum vinculum suspicatus fuisses. Mirus huiusmodi nexus inter veritates abstrusiores non solum peculiarem quandam venustatem hisce contemplationibus conciliat, sed ideo quoque sedulo investigari atque enodari meretur, quod haud raro nova ipsius scientiae subsidia vel incrementa inde demanant.

Etsi igitur theorema arithmeticum, de quo hic agetur, per curas anteriores, quae quatuor demonstrationes inter se prorsus diversas\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Duae expositae sunt in \textit{Disquisitionum Arithmeticarum} Sect. quarta et quinta; tertia in commentatione peculiari (\textit{Commentt. Soc. Gotting. Vol. XVI}), quarta inserta est commentationi: \textit{Summatio quarundam} \textit{serierum singularium} (\textit{Commentt. Recentiores, Vol. I}).}\endgroup suppeditaverunt, plene
\SourceLeaf{60}%
absolutum videri possit, tamen denuo ad idem argumentum revertor, duasque alias demonstrationes adiungo, quae novam certe lucem huic rei affundent. Prior quidem tertiae quodammodo affinis est, quod ab eodem lemmate proficiscitur; postea vero iter diversum prosequitur, ita ut merito pro demonstratione nova haberi possit, quae concinnitate ipsa illa tertia si non superior saltem haud inferior videbitur. Contra demonstratio sexta principio plane diverso subtiliori innixa est novumque sistit exemplum mirandi nexus inter veritates arithmeticas primo aspectu longissime ab invicem remotas. Duabus hisce demonstrationibus adiungitur algorithmus novus persimplex ad diiudicandum, utrum numerus integer datus, numeri primi dati residuum quadraticum sit an non-residuum.

Alia adhuc affuit ratio, quae ut novas demonstrationes, novem iam abhinc annos promissas, nunc potissimum promulgarem, effecit. Scilicet quum inde ab anno 1805 theoriam residuorum cubicorum atque biquadraticorum, argumentum longe difficilius, perscrutari coepissem, similem fere fortunam, ac olim in theoria residuorum quadraticorum, expertus sum. Protinus quidem theoremata ea, quae has quaestiones prorsus exhauriunt, et in quibus mira analogia cum theorematibus ad residua quadratica pertinentibus eminet, per inductionem detecta fuerunt, quam primum via idonea quaesita essent: omnes vero conatus, ipsorum demonstrationibus ex omni parte perfectis potiundi, per longum tempus irriti manserunt. Hoc ipsum incitamentum erat, ut demonstrationibus iam cognitis circa residua quadratica alias aliasque addere tantopere studerem, spe fultus, ut ex multis methodis diversis una vel altera ad illustrandum argumentum affine aliquid conferre posset. Quae spes neutiquam vana fuit, laboremque indefessum tandem successus prosperi sequuti sunt. Mox vigiliarum fructus in publicam lucem edere licebit: sed antequam arduum hoc opus aggrediar, semel adhuc ad theoriam residuorum quadraticorum reverti, omnia quae de eadem adhuc supersunt agenda absolvere, atque sic huic arithmeticae sublimioris parti quasi valedicere constitui.

\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{orig-paper-three-fifth-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\SourceLeaf{61}%
\begin{center}
\textit{THEOREMATIS FUNDAMENTALIS IN THEORIA RESIDUORUM QUADRATICORUM}\par
\textit{DEMONSTRATIO QUINTA.}
\end{center}

\Article{1}

In introductione iam declaravimus, demonstrationem quintam et tertiam ab eodem lemmate proficisci, quod commoditatis caussa, in signis disquisitioni praesenti adaptatis hoc loco repetere visum est.

\textsc{Lemma.}\quad \textit{Sit $m$ numerus primus (positivus impar), $M$ integer per $m$ non divi}\textit{sibilis; capiantur residua minima positiva numerorum}

\[
\begin{aligned}
M,\ 2M,\ 3M,\ 4M\ \mathinner{.\,.\,.\,.\,.\,.}\ \tfrac12(m-1)M
\end{aligned}
\]

\textit{secundum modulum $m$ quae partim erunt minora quam $\tfrac12m$, partim maiora: poste}\textit{riorum multitudo sit $=n$. Tunc erit $M$ residuum quadraticum ipsius $m$, vel non}\textit{residuum, prout $n$ par est, vel impar.}

\textsc{Demonstr.}\quad Sint e residuis illis ea, quae minora sunt quam $\tfrac12m$, haec $a,b,c,d$ etc., reliqua vero, maiora quam $\tfrac12m$, haec $a^{\prime},\ b^{\prime},\ c^{\prime},\ d^{\prime}$ etc. Posteriorum complementa ad $m$, puta $m-a^{\prime},\ m-b^{\prime},\ m-c^{\prime},\ m-d^{\prime}$ etc. manifesto cuncta minora erunt quam $\tfrac12m$, atque tum inter se tum a residuis $a,\ b,\ c,\ d$ etc. diversa, quamobrem cum his simul sumta, ordine quidem mutato, identica erunt cum omnibus numeris $1,\ 2,\ 3,\ 4\dotsfour\tfrac12(m-1)$. Statuendo itaque productum

\[
\begin{aligned}
1\pdot2\pdot3\pdot4\dotsfive\tfrac12(m-1)=P
\end{aligned}
\]

erit

\[
\begin{aligned}
P=abcd\dotsfour\times(m-a^{\prime})(m-b^{\prime})(m-c^{\prime})(m-d^{\prime})\dotsfour
\end{aligned}
\]

adeoque

\[
\begin{aligned}
(-1)^nP=abcd\dotsfour\times(a^{\prime}-m)(b^{\prime}-m)(c^{\prime}-m)(d^{\prime}-m)\dotsfour
\end{aligned}
\]

Porro fit, secundum modulum $m$,

\[
\begin{aligned}
PM^{\frac12(m-1)}&\equiv abcd\dotstwo\times a^{\prime}b^{\prime}c^{\prime}d^{\prime}\dotstwo\\&\equiv abcd\dotstwo\times(a^{\prime}-m)(b^{\prime}-m)(c^{\prime}-m)(d^{\prime}-m)\dotstwo
\end{aligned}
\]

adeoque

\[
\begin{aligned}
PM^{\frac12(m-1)}\equiv P(-1)^n
\end{aligned}
\]

Hinc $M^{\frac12(m-1)}\equiv\pm1$, accepto signo superiori vel inferiori, prout $n$ par est vel impar, unde adiumento theorematis in \textit{Disquisitionibus Arithmeticis} art. 106 demonstrati lemmatis veritas sponte demanat.

\SourceLeaf{62}%
\Article{2}

\textsc{Theorema.}\quad \textit{Sint $m,M$ integri positivi impares inter se primi, $n$ multitudo} \textit{eorum e residuis minimis positivis numerorum}

\[
\begin{aligned}
M,\ 2M,\ 3M\dotsfive\tfrac12(m-1)M
\end{aligned}
\]

\textit{secundum modulum $m$, quae sunt maiora quam $\frac12m$; ac perinde $N$ multitudo eorum} \textit{e residuis minimis positivis numerorum}

\[
\begin{aligned}
m,\ 2m,\ 3m\dotsfive\tfrac12(M-1)m
\end{aligned}
\]

\textit{secundum modulum $M$, quae sunt maiora quam $\frac12M$.\quad Tunc tres numeri $n,N$,} \textit{$\frac14(m-1)(M-1)$ vel omnes simul pares erunt, vel unus par duoque reliqui impares.}

\textsc{Demonstr.}\quad Designemus

{\small
\begin{center}\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lll@{}}
per $f$ & complexum numerorum & $1,\ 2,\ 3\dotsfive\frac12(m-1)\mathord{.}$ \\
per $f^{\prime}$ & complexum numerorum & $m-1,\ m-2,\ m-3\dotsfive\frac12(m+1)$ \\
per $F$ & complexum numerorum & $1,\ 2,\ 3\dotsfive\frac12(M-1)$ \\
per $F^{\prime}$ & complexum numerorum & $M-1,\ M-2,\ M-3\dotsfive\frac12(M+1)$
\end{tabular}\end{center}
}

Indicabit itaque $n$, quot numeri $Mf$ residua sua minima positiva secundum modulum $m$ habeant in complexu $f^{\prime}$, et perinde $N$ indicabit, quot numeri $mF$ habeant residua sua minima positiva secundum modulum $M$ in complexu $F^{\prime}$. Denique designet

{\small
\begin{center}\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lll@{}}
$\varphi$ & complexum numerorum & $1,\ 2,\ 3\dotsfive\frac12(mM-1)$ \\
$\varphi^{\prime}$ & complexum numerorum & $mM-1,\ mM-2,\ mM-3\dotsfive\frac12(mM+1)$
\end{tabular}\end{center}
}

Quum quilibet integer per $m$ non divisibilis secundum modulum $m$ vel alicui residuo ex $f$ vel alicui ex $f^{\prime}$ congruus esse debeat, ac perinde quilibet integer per $M$ non divisibilis secundum modulum $M$ congruus sit vel alicui residuo ex $F$ vel alicui ex $F^{\prime}$: omnes numeri $\varphi$, inter quos manifesto nullus per $m$ et $M$ simul divisibilis occurrit, in octo classes sequenti modo distribui possunt.

I.\quad In prima classe erunt numeri secundum modulum $m$ alicui numero ex $f$, secundum modulum $M$ vero alicui numero ex $F$ congrui.\quad Designabimus multitudinem horum numerorum per $\alpha$.

\SourceLeaf{63}%
II.\quad Numeri secundum modulos $m,M$ resp. numeris ex $f,F^{\prime}$ congrui, quorum multitudinem statuemus $=\beta$.

III.\quad Numeri secundum modulos $m,M$ resp. numeris ex $f^{\prime},F$ congrui, quorum multitudinem statuemus $=\gamma$.

IV.\quad Numeri secundum modulos $m,M$ resp. numeris ex $f^{\prime},F^{\prime}$ congrui, quorum multitudo sit $=\delta$.

V.\quad Numeri per $m$ divisibiles, secundum modulum $M$ vero residuis ex $F$ congrui.

VI.\quad Numeri per $m$ divisibiles, secundum modulum $M$ vero residuis ex $F^{\prime}$ congrui.

VII.\quad Numeri per $M$ divisibiles, secundum modulum $m$ autem residuis ex $f$ congrui.

VIII.\quad Numeri per $M$ divisibiles, secundum modulum $m$ vero residuis ex $f^{\prime}$ congrui.

Manifesto classes V et VI simul sumtae complectentur omnes numeros $mF$, multitudo numerorum in VI contentorum erit $=N$, adeoque multitudo numerorum in V contentorum erit $\frac12(M-1)-N$.\quad Perinde classes VII et VIII simul sumtae continebunt omnes numeros $Mf$, in classe VIII reperientur $n$ numeri, in classe VII autem $\frac12(m-1)-n$.

Prorsus simili modo omnes numeri $\varphi^{\prime}$ in octo classes IX\,.\,.\,XVI distribuentur, in quo negotio si eundem ordinem servamus, facile perspicietur, numeros in classibus

\begin{center}IX, X, XI, XII, XIII, XIV, XV, XVI\end{center}

contentos resp. esse complementa numerorum in classibus

\begin{center}IV, III, II, I, VI, V, VIII, VII\end{center}

contentorum ad $mM$, ita ut in classe IX reperiantur $\delta$ numeri; in classe X, $\gamma$ et sic porro.\quad Iam patet, si omnes numeri primae classis associentur cum omnibus numeris classis nonae, haberi omnes numeros infra $mM$, qui secundum modulum $m$ alicui numero ex $f$, secundum modulum $M$ vero alicui numero ex $F$ sunt congrui, quorumque multitudinem aequalem esse multitudini omnium combinationum singulorum $f$ cum singulis $F$, facile perspicitur.\quad Habemus itaque

\[
\begin{aligned}
\alpha+\delta=\tfrac14(m-1)(M-1)
\end{aligned}
\]

\SourceLeaf{64}%
similique ratione etiam erit

\[
\begin{aligned}
\beta+\gamma=\tfrac14(m-1)(M-1)
\end{aligned}
\]

Iunctis omnibus numeris classium II, IV, VI, manifesto habebimus omnes numeros infra $\frac12mM$, qui alicui residuo ex $F^{\prime}$ secundum modulum $M$ congrui sunt.\quad Iidem vero numeri ita quoque exhiberi possunt:

\[
\begin{aligned}
F^{\prime},\ M+F^{\prime},\ 2M+F^{\prime},\ 3M+F^{\prime}\dotsfour\tfrac12(m-3)M+F^{\prime}
\end{aligned}
\]

unde omnium multitudo erit $=\frac14(m-1)(M-1)$, sive habebimus

\[
\begin{aligned}
\beta+\delta+N=\tfrac14(m-1)(M-1)
\end{aligned}
\]

Perinde e iunctione omnium classium III, IV, VIII colligere licet

\[
\begin{aligned}
\gamma+\delta+n=\tfrac14(m-1)(M-1)
\end{aligned}
\]

Ex his quatuor aequationibus oriuntur sequentes:

\[
\begin{aligned}
2\alpha&=\tfrac14(m-1)(M-1)+n+N\\
2\beta&=\tfrac14(m-1)(M-1)+n-N\\
2\gamma&=\tfrac14(m-1)(M-1)-n+N\\
2\delta&=\tfrac14(m-1)(M-1)-n-N
\end{aligned}
\]

quarum quaelibet theorematis veritatem monstrat.

\Article{3}

Quodsi iam supponimus, $m$ et $M$ esse numeros primos, e combinatione theorematis praecedentis cum lemmate art. 1 theorema fundamentale protinus demanabit.\quad Patet enim,

I.\quad quoties uterque $m,M$, sive alteruter tantum, sit formae $4k+1$, numerum $\frac14(m-1)(M-1)$ fore parem, adeoque $n$ et $N$ vel simul pares vel simul impares, et proin vel utrumque $m$ et $M$ alterius residuum quadraticum, vel utrumque alterius non-residuum quadraticum.

II.\quad Quoties autem uterque $m,M$ est formae $4k+3$, erit $\frac14(m-1)(M-1)$ impar, hinc unus numerorum $n,N$ par, alter impar, et proin unus numerorum $m,M$ alterius residuum quadraticum, alter alterius non-residuum quadraticum. Q. E. D.

\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{orig-paper-three-sixth-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\SourceLeaf{65}%
\begin{center}
\textit{THEOREMATIS FUNDAMENTALIS IN THEORIA RESIDUORUM QUADRATICORUM}\par
\textit{DEMONSTRATIO SEXTA.}
\end{center}

\Article{1}

\textsc{Theorema.}\quad \textit{Designante $p$ numerum primum (positivum imparem), $n$ integrum} \textit{positivum per $p$ non divisibilem, $x$ quantitatem indeterminatam, functio}

\[
\begin{aligned}
1+x^n+x^{2n}+x^{3n}+\text{etc.}+x^{np-n}
\end{aligned}
\]

\textit{divisibilis erit per}

\[
\begin{aligned}
1+x+xx+x^3+\text{etc.}+x^{p-1}
\end{aligned}
\]

\textsc{Demonstr.}\quad Accipiatur integer positivus $g$ ita ut fiat $gn\equiv1\quad(\text{mod. }p)$, statuaturque $gn=1+hp$.\quad Tunc erit

{\small
\[
\begin{aligned}
\frac{1+x^n+x^{2n}+x^{3n}+\text{etc.}\,x^{np-n}}{1+x+xx+x^3+\text{etc.}\,x^{p-1}} &=\frac{(1-x^{np})(1-x)}{(1-x^n)(1-x^p)}\\&=\frac{(1-x^{np})(1-x^{gn}-x+x^{hp+1})}{(1-x^n)(1-x^p)}\\
&=\frac{1-x^{np}}{1-x^p}\cdot\frac{1-x^{gn}}{1-x^n}-\frac{x(1-x^{np})}{1-x^n}\cdot\frac{1-x^{hp}}{1-x^p}
\end{aligned}
\]
}

adeoque manifesto functio integra.\quad Q. E. D.

Quaelibet itaque functio integra ipsius $x$ per $\frac{1-x^{np}}{1-x^n}$ divisibilis. etiam divisibilis erit per $\frac{1-x^p}{1-x}$.

\Article{2}

Designet $\alpha$ radicem primitivam positivam pro modulo $p$, i. e. sit $\alpha$ integer positivus talis, ut residua minima positiva potestatum $1,\alpha,\alpha\alpha,\alpha^3\dotsfive\alpha^{p-2}$ secundum modulum $p$ sine respectu ordinis cum numeris $1,2,3,4\dotsfive p-1$ identica fiant.\quad Designando porro per $fx$ functionem

\[
\begin{aligned}
x+x^\alpha+x^{\alpha\alpha}+x^{\alpha^3}+\text{etc.}+x^{\alpha^{p-2}}+1
\end{aligned}
\]

patet, $fx-1- x-xx-x^3-\text{etc.}-x^{p-1}$ divisibilem fore per $1-x^p$, adeoque a potiori per $\frac{1-x^p}{1-x}=1+x+xx+x^3+\text{etc.}+x^{p-1}$, per quam itaque functionem ipsa quoque $fx$ divisibilis erit.\quad Hinc vero sequitur, quum $x$ exprimat quantitatem indeterminatam, esse quoque $f(x^n)$ divisibilem per $\frac{1-x^{np}}{1-x^n}$, et proin (art. praec.) etiam per $\frac{1-x^p}{1-x}$, quoties quidem $n$ sit integer per $p$ non divisibilis. Contra, quoties $n$ est integer per $p$ divisibilis, singulae partes functionis $f(x^n)$ uni%

\SourceLeaf{66}%
tate deminutae divisibiles erunt per $1-x^p$; quamobrem in hoc casu etiam $f(x^n)-p$ per $1-x^p$ et proin etiam per $\frac{1-x^p}{1-x}$ divisibiles erit.

\Article{3}

\textsc{Theorema.}\quad \textit{Statuendo}

\[
\begin{aligned}
x-x^\alpha+x^{\alpha\alpha}-x^{\alpha^3}+x^{\alpha^4}-\text{etc.}-x^{\alpha^{p-2}}=\xi
\end{aligned}
\]

\textit{erit $\xi\xi\mp p$ divisibilis per $\frac{1-x^p}{1-x}$, accepto signo superiori, quoties $p$ est formae} \textit{$4k+1$, inferiori, quoties $p$ est formae $4k+3$.}

\textsc{Demonstr.}\quad Facile perspicietur, ex $p-1$ functionibus hisce

\[
\begin{aligned}
&+x\xi-xx+x^{\alpha+1}-x^{\alpha\alpha+1}\\&\qquad+\text{etc.}+x^{\alpha^{p-2}+1}\\
&-x^\alpha\xi-x^{2\alpha}+x^{\alpha\alpha+\alpha}-x^{\alpha^3+\alpha}\\&\qquad+\text{etc.}+x^{\alpha^{p-1}+\alpha}\\
&+x^{\alpha\alpha}\xi-x^{2\alpha\alpha}+x^{\alpha^3+\alpha\alpha}-x^{\alpha^4+\alpha\alpha}\\&\qquad+\text{etc.}+x^{\alpha^p+\alpha\alpha}\\
&-x^{\alpha^3}\xi-x^{2\alpha^3}+x^{\alpha^4+\alpha^3}-x^{\alpha^5+\alpha^3}\\&\qquad+\text{etc.}+x^{\alpha^{p+1}+\alpha^3}
\end{aligned}
\]

etc. usque ad

\[
\begin{aligned}
-x^{\alpha^{p-2}}\xi-x^{2\alpha^{p-2}}+x^{\alpha^{p-1}+\alpha^{p-2}}-x^{\alpha^p+\alpha^{p-2}}\\&\qquad+\text{etc.}+x^{\alpha^{2p-4}+\alpha^{p-2}}
\end{aligned}
\]

primam fieri $=0$, singulas reliquas autem per $1-x^p$ divisibiles. Quare per $1-x^p$ etiam divisibilis erit omnium summa, quae colligitur

\[
\begin{aligned}
&=\xi\xi-(f(xx)-1)+(f(x^{\alpha+1})-1)-(f(x^{\alpha\alpha+1})-1)\\&\qquad+(f(x^{\alpha^3+1})-1)-\text{etc.}\\
&\qquad+(f(x^{\alpha^{p-2}+1})-1)\\
&=\xi\xi-f(xx)+f(x^{\alpha+1})-f(x^{\alpha\alpha+1})\\&\qquad+f(x^{\alpha^3+1})-\text{etc.}+f(x^{\alpha^{p-2}+1})=\Omega
\end{aligned}
\]

Erit itaque haecce expressio $\Omega$ etiam divisibilis per $\frac{1-x^p}{1-x}$. Iam inter exponentes $2,\ \alpha+1,\ \alpha\alpha+1,\ \alpha^3+1\dotsfive\alpha^{p-2}+1$ unicus tantum erit divisibilis per $p$, puta $\alpha^{\frac12(p-1)}+1$, unde per art. praec. singulae partes expressionis $\Omega$ hae

\[
\begin{aligned}
f(xx),\quad f(x^{\alpha+1}),\quad f(x^{\alpha\alpha+1}),\quad (fx^{\alpha^3+1})\quad\text{etc.}
\end{aligned}
\]

excepto solo termino $f(x^{\alpha^{\frac12(p-1)}+1})$, divisibiles erunt per $\frac{1-x^p}{1-x}$. Istas itaque partes delere licebit, ita ut per $\frac{1-x^p}{1-x}$ etiam divisibilis maneat functio

\[
\begin{aligned}
\xi\xi\mp f(x^{\alpha^{\frac12(p-1)}+1})
\end{aligned}
\]

\SourceLeaf{67}%
ubi signum superius vel inferius valebit, prout $p$ est formae $4k+1$ vel formae $4k+3$. Et quum insuper $f(x^{\alpha^{\frac12(p-1)}+1})-p$ divisibilis sit per $\frac{1-x^p}{1-x}$, erit etiam $\xi\xi\mp p$ per $\frac{1-x^p}{1-x}$ divisibilis. Q. E. D.

Ne duplex signum ullam ambiguitatem adducere possit, per $\varepsilon$ numerum $+1$ vel $-1$ denotabimus, prout $p$ est formae $4k+1$ vel $4k+3$. Erit itaque $\frac{(1-x)(\xi\xi-\varepsilon p)}{1-x^p}$ functio integra ipsius $x$, quam per $Z$ designabimus.

\Article{4}

Sit $q$ numerus positivus impar, adeoque $\frac12(q-1)$ integer. Erit itaque $(\xi\xi)^{\frac12(q-1)}-(\varepsilon p)^{\frac12(q-1)}$ divisibilis per $\xi\xi-\varepsilon p$. et proin etiam per $\frac{1-x^p}{1-x}$. Statuamus $\varepsilon^{\frac12(q-1)}=\delta$, atque

\[
\begin{aligned}
\xi^{q-1}-\delta p^{\frac12(q-1)}=\frac{1-x^p}{1-x}\cdot Y
\end{aligned}
\]

eritque $Y$ functio integra ipsius $x$, atque $\delta=\mathord{.}+1$, quoties unus numerorum $p,q$, sive etiam uterque, est formae $4k+1$; contra erit $\delta=-1$, quoties uterque $p,q$ est formae $4k+3$.

\Article{5}

Iam supponamus, $q$ quoque esse numerum primum (a $p$ diversum) patetque per theorema in \textit{Disquisitionibus Arithmeticis} art. 51 demonstratum,

\[
\begin{aligned}
\mathord{.}\quad\xi^q-(x^q-x^{q\alpha}+x^{q\alpha\alpha}-x^{q\alpha^3}+\text{etc.}-x^{q\alpha^{p-2}})
\end{aligned}
\]

divisibilem fieri per $q$, sive formae $qX$, ita ut $X$ sit functio integra ipsius $x$ etiam respectu coëfficientium numericorum (quod etiam de functionibus reliquis integris hic occurrentibus $Z,Y,W$ subintelligendum est). Designemus pro modulo $p$ atque radice primitiva $\alpha$ indicem numeri $q$ per $\mu$, i. e. sit $q\equiv\alpha^\mu\ (\mathrm{mod.}\ p)$. Erunt itaque numeri $q,\ q\alpha,\ q\alpha\alpha,\ q\alpha^3\dotsfive q\alpha^{p-2}$ secundum modulum $p$ resp. congrui numeris $\alpha^\mu,\allowbreak\ \alpha^{\mu+1},\allowbreak\ \alpha^{\mu+2}\dotsfour\alpha^{p-2},\allowbreak\ 1,\allowbreak\ \alpha,\allowbreak\ \alpha\alpha\dotsfour\alpha^{\mu-1}$, adeoque

\[
\begin{aligned}
&x^q-x^{\alpha^\mu}\\
&x^{q\alpha}-x^{\alpha^{1+1}}\\
&x^{q\alpha\alpha}-x^{\alpha^{\mu+2}}\\
&x^{q\alpha^3}-x^{\alpha^{\mu+3}}\\
&\hspace{9mm}\begin{gathered}.\\.\\.\\.\end{gathered}
\end{aligned}
\]

\SourceLeaf{68}%
\[
\begin{aligned}
&x^{q\alpha^{p-\mu-2}}-x^{\alpha^{p-2}}\\
&x^{q\alpha^{p-\mu-1}}-x\\
&x^{q\alpha^{p-\mu}}-x^\alpha\\
&x^{q\alpha^{p-\mu+1}}-x^{\alpha\alpha}\\
&\hspace{9mm}\begin{gathered}.\\.\\.\\.\end{gathered}\\
&x^{q\alpha^{p-2}}-x^{\alpha^{\mu-1}}
\end{aligned}
\]

per $1-x^p$ divisibiles. Quibus quantitatibus, alternis vicibus positive et negative sumtis atque summatis, patet, per $1-x^p$ divisibilem esse functionem

\[
\begin{aligned}
x^q-x^{q\alpha}+x^{q\alpha\alpha}-x^{q\alpha^3}+\text{etc.}-x^{q\alpha^{p-2}}\mp\xi
\end{aligned}
\]

valente signo superiori vel inferiori, prout $\mu$ par sit vel impar, i. e. prout $q$ sit residuum quadraticum ipsius $p$ vel non-residuum. Statuemus itaque

\[
\begin{aligned}
x^q-x^{q\alpha}+x^{q\alpha\alpha}- x^{q\alpha^3}+\text{etc.}-x^{q\alpha^{p-2}}-\gamma\xi\\&=(1-x^p)W
\end{aligned}
\]

faciendo $\gamma=+1$, vel $\gamma=-1$, prout $q$ est residuum quadraticum ipsius $p$ vel non-residuum, patetque, $W$ fieri functionem integram.

\Article{6}

His ita praeparatis, e combinatione aequationum praecedentium deducimus

\[
\begin{aligned}
q\xi X=\varepsilon p(\delta p^{\frac12(q-1)}-\gamma)\\&\qquad+\frac{1-x^p}{1-x}\cdot(Z(\delta p^{\frac12(q-1)}-\gamma)\\&\qquad+Y\xi\xi-W\xi(1-x))
\end{aligned}
\]

Supponamus, ex divisione functionis $\xi X$ per

\[
\begin{aligned}
x^{p-1}+x^{p-2}+x^{p-3}+\text{etc.}+x+1
\end{aligned}
\]

oriri quotientem $U$ cum residuo $T$, sive haberi

\[
\begin{aligned}
\xi X=\frac{1-x^p}{1-x}\cdot U+T
\end{aligned}
\]

ita ut $U,T$ sint functiones integrae, etiam respectu coëfficientium numericorum, et quidem $T$ ordinis certe inferioris, quam divisor. Erit itaque

\[
\begin{aligned}
qT-\varepsilon p(\delta p^{\frac12(q-1)}-\gamma)\\&=\frac{1-x^p}{1-x}\cdot(Z(\delta p^{\frac12(q-1)}-\gamma)\\&\qquad+Y\xi\xi-W\xi(1-x)-qU)
\end{aligned}
\]

quae aequatio manifesto subsistere nequit, nisi tum membrum a laeva tum membrum a dextra per se evanescat. Erit itaque $\varepsilon p(\delta p^{\frac12(q-1)}-\gamma)$ per $q$ divisibi%
\SourceLeaf{69}%
lis, nec non etiam $\delta p^{\frac12(q-1)}-\gamma$, adeoque etiam propter $\delta\delta=1$, numerus $p^{\frac12(q-1)}-\gamma\delta$ per $q$ divisibilis erit.

Quodsi iam per $\beta$ designatur unitas positive vel negative accepta, prout $p$ est residuum vel non-residuum quadraticum numeri $q$, erit $p^{\frac12(q-1)}-\beta$ per $q$ divisibilis, adeoque etiam $\beta-\gamma\delta$, quod fieri nequit, nisi fuerit $\beta=\gamma\delta$. Hinc vero theorema fundamentale sponte sequitur. Scilicet

I. Quoties vel uterque $p,q$, vel alteruter tantum est formae $4k+1$, adeoque $\delta=+1$, erit $\beta=\gamma$, et proin vel simul $q$ residuum quadraticum ipsius $p$, atque $p$ residuum quadraticum ipsius $q$; vel simul $q$ non-residuum ipsius $p$, atque $p$ non-residuum ipsius $q$.

II. Quoties uterque $p,q$ est formae $4k+3$, adeoque $\delta=-1$, erit $\beta=-\gamma$, adeoque vel simul $q$ residuum quadraticum ipsius $p$, atque $p$ non-residuum ipsius $q$; vel simul $q$ non-residuum ipsius $p$, atque $p$ residuum ipsius $q$.

Q. E. D.

\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{orig-paper-three-algorithm-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\begin{center}\textit{Algorithmus novus ad decidendum, utrum numerus integer positivus datus numeri primi positivi dati residuum quadraticum sit an non-residuum.}\end{center}

\Article{1}

Antequam solutionem novam huius problematis exponamus, solutionem in \textit{Disquisitionibus Arithmeticis} traditam hic breviter repetemus, quae satis quidem expedite perficitur adiumento theorematis fundamentalis atque theorematum notorum sequentium:

I. Relatio numeri $a$ ad numerum $b$ (quatenus ille huius residuum qua\-draticum est sive non-residuum), eadem est quae numeri $c$ ad $b$. si $a\equiv c\ (\mathrm{mod.}\ b)$.

II. Si $a$ est productum e factoribus $\alpha,\beta,\gamma,\delta$ etc., atque $b$ numerus primus, relatio ipsius $a$ ad $b$ ita a relatione horum factorum ad $b$ pendebit, ut $a$ fiat residuum quadraticum ipsius $b$ vel non-residuum, prout inter illos factores reperitur multitudo par vel impar talium, qui sint non-residua ipsius $b$. Quoties itaque aliquis factor est quadratum, ad eum in hoc examine omnino non erit respiciendum; si quis vero factor est potestas integri cum exponente impari, illius vice ipse hic integer fungi poterit.

III. Numerus 2 est residuum quadraticum cuiusvis numeri primi formae $8m+1$ vel $8m+7$, non-residuum vero cuiusvis numeri primi formae $8m+3$ vel $8m+5$.

\SourceLeaf{70}%
Proposito itaque numero $a$, cuius relatio ad numerum primum $b$ quaeritur: pro $a$, si maior est quam $b$, ante omnia substituetur eius residuum minimum positivum secundum modulum $b$, quo residuo in factores suos primos resoluto, quaestio per theorema II reducta est ad inventionem relationis singulorum horum factorum ad $b$. Relatio factoris $2$, (siquidem adest vel semel, vel ter, vel quinquies etc.) innotescit per theorema III; relatio reliquorum, per theorema fundamentale, pendet a relatione ipsius $b$ ad singulos. Hoc itaque modo loco unius relationis numeri dati ad numerum primum $b$ iam investigandae sunt aliquae relationes numeri $b$ ad alios primos impares ipso $b$ minores, quae problemata eodem modo ad minores modulos deprimentur, manifestoque hae depressiones successivae tandem exhaustae erunt.

\Article{2}

Ut exemplo haec solutio illustretur, quaerenda sit relatio numeri $103$ ad $379$. Quum $103$ iam sit minor quam $379$, atque ipse numerus primus, protinus applicandum erit theorema fundamentale, quod docet, relationem quaesitam oppositam esse relationi numeri $379$ ad $103$. Haec iterum aequalis est relationi numeri $70$ ad $103$, quae ipsa pendet a relationibus numerorum $2,\ 5,\ 7$ ad $103$. Prima harum relationum e theoremate III innotescit. Secunda per theorema fundamentale pendet a relatione numeri $103$ ad $5$, cui per theorema I aequalis est relatio numeri $3$ ad $5$; haec iterum per theorema fundamentale pendet a relatione numeri $5$ ad $3$, cui per theorema I aequalis est relatio numeri $2$ ad $3$, per theorema III nota. Perinde relatio numeri $7$ ad $103$ per theorema fundamentale a relatione numeri $103$ ad $7$ pendet, quae per theorema I aequalis est relationi numeri $5$ ad $7$; haec iterum per theorema fundamentale pendet a relatione numeri $7$ ad $5$, cui aequalis est per theorema I relatio numeri $2$ ad $5$ per theorema III nota. Quodsi iam hanc analysin in synthesin transmutare placet, quaestionis decisio ad quatuordecim momenta refertur, quae complete hic apponimus, ut maior concinnitas solutionis novae eo clarius elucescat.

1.\quad Numerus $2$ est residuum quadraticum numeri $103$ (theor. III).

2.\quad Numerus $2$ est non-residuum quadraticum numeri $3$ (theor. III).

3.\quad Numerus $5$ est non-residuum quadraticum numeri $3$ (ex I et 2).

4.\quad Numerus $3$ est non-residuum quadraticum numeri $5$ (theor. fund. et 3).

5.\quad Numerus $103$ est non-residuum quadraticum numeri $5$ (I et 4).

\SourceLeaf{71}%
6.\quad Numerus $5$ est non-residuum quadraticum numeri $103$ (theor. fund. et 5).

7.\quad Numerus $2$ est non-residuum quadraticum numeri $5$ (theor. III).

8.\quad Numerus $7$ est non-residuum quadraticum numeri $5$ (I et 7).

9.\quad Numerus $5$ est non-residuum quadraticum numeri $7$ (theor. fund. et 8).

10.\quad Numerus $103$ est non-residuum quadraticum numeri $7$ (I et 9).

11.\quad Numerus $7$ est residuum quadraticum numeri $103$ (theor. fund. et 10).

12.\quad Numerus $70$ est non-residuum quadraticum numeri $103$ (II, 1, 6, 11).

13.\quad Numerus $379$ est non-residuum quadraticum numeri $103$ (I et 12).

14.\quad Numerus $103$ est residuum quadraticum numeri $379$ (theor. fund. et 13).

In sequentibus brevitatis caussa utemur signo in \textit{Comment. Gotting. Vol. XVI} introducto. Scilicet per $[x]$ denotabimus quantitatem $x$ ipsam, quoties $x$ est integer, sive integrum proxime minorem quam $x$, quoties $x$ est quantitas fracta, ita ut $x-[x]$ semper fiat quantitas non negativa unitate minor.

\Article{3}

\textsc{Problema.}\quad \textit{Denotantibus $a,\ b$ integros positivos inter se primos, et posito $[\frac12a]=a^{\prime}$, invenire aggregatum}

\[
\gbr{\frac ba}+\gbr{\frac{2b}a}+\gbr{\frac{3b}a}+\gbr{\frac{4b}a}+\text{etc.}+\gbr{\frac{a^{\prime}b}a}
\]

\textsc{Sol.}\quad Designemus brevitatis caussa huiusmodi aggregatum per $\varphi(a,b)$, ita ut etiam fiat

\[
\varphi(b,a)=\gbr{\frac ab}+\gbr{\frac{2a}b}+\gbr{\frac{3a}b}+\text{etc.}+\gbr{\frac{b^{\prime}a}b}
\]

si statuimus $[\frac12b]=b^{\prime}$. In demonstratione tertia theorematis fundamentalis ostensum est, pro casu eo, ubi $a$ et $b$ sunt impares, fieri

\[
\varphi(a,b)+\varphi(b,a)=a^{\prime}b^{\prime}
\]

facileque eandem methodum sequendo veritas huius propositionis ad eum quoque casum extenditur, ubi alteruter numerorum $a,\ b$ est impar, uti illic iam addigitavimus. Dividatur, ad instar methodi, per quam duorum integrorum divisor communis maximus investigatur, $a$ per $b$, sitque $\beta$ quotiens atque $c$ residuum; dein dividatur $b$ per $c$ et sic porro, ita ut habeantur aequationes

\SourceLeaf{72}%
\[
\begin{aligned}
a&=\beta b+c\\
b&=\gamma c+d\\
c&=\delta d+e\\
d&=\varepsilon e+f\ \text{etc.}
\end{aligned}
\]

Hoc modo in serie numerorum continuo decrescentium $b,c,d,e,f$ etc. tandem ad unitatem perveniemus, quum per hyp. $a$ et $b$ sint inter se primi, ita ut aequatio ultima fiat

\[
k=\lambda l+1
\]

Quum manifesto habeatur

\[
\begin{aligned}
\gbr{\frac ab}&=\gbr{\varbeta+\frac cb}=\varbeta+\gbr{\frac cb}\\
\gbr{\frac{2a}b}&=\gbr{2\varbeta+\frac{2c}b}=2\varbeta+\gbr{\frac{2c}b}\\
\gbr{\frac{3a}b}&=\gbr{3\varbeta+\frac{3c}b}=3\varbeta+\gbr{\frac{3c}b}
\end{aligned}
\]

etc.. erit

\[
\varphi(b,a)=\varphi(b,c)+\tfrac12\varbeta(b^{\prime}b^{\prime}+b^{\prime})
\]

et proin

\[
\varphi(a,b)=a^{\prime}b^{\prime}-\tfrac12\varbeta(b^{\prime}b^{\prime}+b^{\prime})-\varphi(b,c)
\]

Per similia ratiocinia fit, si statuimus $[\frac12c]=c^{\prime},\ [\frac12d]=d^{\prime}\ [\frac12e]=e^{\prime}$ etc.,

\[
\begin{aligned}
\varphi(b,c)&=b^{\prime}c^{\prime}-\tfrac12\gamma(c^{\prime}c^{\prime}+c^{\prime})-\varphi(c,d)\\
\varphi(c,d)&=c^{\prime}d^{\prime}-\tfrac12\delta(d^{\prime}d^{\prime}+d^{\prime})-\varphi(d,e)\mathord{.}\\
\varphi(d,e)&=d^{\prime}e^{\prime}-\tfrac12\varepsilon(e^{\prime}e^{\prime}+e^{\prime})-\varphi(e,f)
\end{aligned}
\]

etc. usque ad

\[
\varphi(k,l)=k^{\prime}l^{\prime}-\tfrac12\lambda(l^{\prime}l^{\prime}+l^{\prime})-\varphi(l,1)
\]

Hinc, quoniam manifesto est $\varphi(l,1)=0$, colligimus formulam

\[
\begin{aligned}
\varphi(a,b)&=a^{\prime}b^{\prime}-b^{\prime}c^{\prime}+c^{\prime}d^{\prime}-d^{\prime}e^{\prime}+\text{etc.}\pm k^{\prime}l^{\prime}\\
&\quad-\tfrac12\beta(b^{\prime}b^{\prime}+b^{\prime})+\tfrac12\gamma(c^{\prime}c^{\prime}+c^{\prime})-\tfrac12\delta(d^{\prime}d^{\prime}+d^{\prime})\\
&\quad+\tfrac12\varepsilon(e^{\prime}e^{\prime}+e^{\prime})-\text{etc.}\mp\tfrac12\lambda(l^{\prime}l^{\prime}+l^{\prime})
\end{aligned}
\]

\Article{4}

Facile iam ex iis, quae in demonstratione tertia exposita sunt, colligitur, relationem numeri $b$ ad $a$, quoties $a$ sit numerus primus, sponte cognosci e va%
\SourceLeaf{73}%
lore aggregati $\varphi(a,2b)$. Scilicet prout hoc aggregatum est numerus par vel impar, erit $b$ residuum quadraticum ipsius $a$ vel non-residuum. Ad eundem vero finem ipsum quoque aggregatum $\varphi(a,b)$ adhiberi poterit, ea tamen restrictione, ut casus ubi $b$ impar est ab eo ubi par est distinguatur. Scilicet

I.\quad Quoties $b$ est impar, erit $b$ residuum vel non-residuum quadraticum ipsius $a$, prout $\varphi(a,b)$ par est vel impar.

II.\quad Quoties $b$ est par, eadem regula valebit, si insuper $a$ est vel formae $8n+1$ vel formae $8n+7$; si vero pro valore pari ipsius $b$ modulus $a$ est vel formae $8n+3$ vel formae $8n+5$, regula opposita applicanda erit, puta, $b$ erit residuum quadraticum ipsius $a$, si $\varphi(a,b)$ est impar, non-residuum vero, si $\varphi(a,b)$ est par.

Haec omnia ex art. 4 demonstrationis tertiae facillime derivantur.

\Article{5}

\textit{Exemplum.} Si quaeritur relatio numeri $103$ ad numerum primum $379$, habemus, ad eruendum aggregatum $\varphi(379,103)$,

\[
\begin{array}{r|r|l}
a=379&a^{\prime}=189&\\
b=103&b^{\prime}=51&\beta=3\\
c=70&c^{\prime}=35&\gamma=1\\
d=33&d^{\prime}=16&\delta=2\\
e=4&e^{\prime}=2&\varepsilon=8
\end{array}
\]

hinc

\[
\begin{aligned}
\varphi(379,103)&=9639-1785+560-32-3978+630-272+24\\
&=4786
\end{aligned}
\]

unde $103$ erit residuum quadraticum numeri $379$. Si ad eundem finem aggregatum $(379,206)$ adhibere malumus, habemus hocce paradigma:

\[
\begin{array}{r|r|l}
379&189&\\
206&103&1\\
173&86&1\\
33&16&5\\
8&4&4
\end{array}
\]

unde deducimus

\SourceLeaf{74}%
\[
\begin{aligned}
\varphi(379,206)&=19467-8858+1376-64-5356+3741-680+40\\
&=9666
\end{aligned}
\]

quapropter $103$ est residuum quadraticum numeri $379$.

\Article{6}

Quum ad decidendam relationem numeri $b$ ad $a$ non opus sit, singulas partes aggregati $\varphi(a,b)$ computare, sed sufficiat novisse, quot inter eas sint impares, regula nostra ita quoque exhiberi potest:

Fiat ut supra $a=\beta b+c,\ b=\gamma c+d,\ c=\delta d+e$ etc., donec in serie numerorum $a,\ b,\ c,\ d,\ e$ etc. ad unitatem perventum sit. Statuatur $[\frac12a]=a^{\prime},\ [\frac12b]=b^{\prime},\ [\frac12c]=c^{\prime}$ etc., sitque $\mu$ multitudo numerorum imparium in serie $a^{\prime},b^{\prime},c^{\prime}$ etc. eorum, quos immediate sequitur impar; sit porro $\nu$ multitudo numerorum imparium in serie $\beta,\gamma,\delta$ etc. eorum, quibus in serie $b^{\prime},c^{\prime},d^{\prime}$ etc. resp. respondent numerus formae $4n+1$ vel formae $4n+2$. His ita factis, erit $b$ residuum quadraticum vel non-residuum ipsius $a$, prout $\mu+\nu$ est par vel impar, unico casu excepto, ubi simul est $b$ par atque $a$ vel formae $8n+3$ vel $8n+5$, pro quo regula opposita valet.

In exemplo nostro series $a^{\prime},b^{\prime},c^{\prime},d^{\prime},e^{\prime}$ duas successiones imparium sistit, unde $\mu=2$; in serie $\beta^{\prime},\gamma^{\prime},\delta^{\prime},\varepsilon^{\prime}$ duo quidem impares adsunt, sed quibus in serie $b^{\prime},c^{\prime},d^{\prime},e^{\prime}$ respondent numeri formae $4n+3$, unde $\nu=0$. Fit itaque $\mu+\nu$ par, adeoque $103$ residuum quadraticum numeri $379$.

\BookRule{42mm}

\clearpage\thispagestyle{empty}\SourceLeaf{75}
\pdfbookmark[0]{Theoria residuorum biquadraticorum, commentatio prima}{orig-paper-four-title}\hypertarget{orig-paper-four-title}{}\zlabel{orig-paper-four-title}
\begin{center}
\vspace*{.55in}{\large THEORIA\par}
\bigskip{\Large RESIDUORUM BIQUADRATICORUM\par}
\vspace{.4in}{\large COMMENTATIO PRIMA\par}
\vspace{.6in}AUCTORE\par
\bigskip{\large CAROLO FRIDERICO GAUSS\par}
\vspace{.35in}{\small SOCIETATI REGIAE TRADITA 1825. APR. 5.\par}
\vspace{.55in}\rule{.9\linewidth}{.3pt}\par
\smallskip{\small Commentationes societatis regiae scientiarum Gottingensis recentiores. Vol. \textsc{vi}.\par}
{\small Gottingae \textsc{mdcccxxviii}.\par}
\smallskip\rule{.9\linewidth}{.3pt}
\end{center}

\clearpage
\GaussNewcommand{\BookRunningTitle}{Theoria residuorum biquadraticorum}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{orig-paper-four-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\SourceLeaf{77}%
\begin{center}
{\large THEORIA RESIDUORUM BIQUADRATICORUM.\par}
\bigskip COMMENTATIO PRIMA.
\end{center}
\BookRule{28mm}

\Article{1}
Theoria residuorum quadraticorum ad pauca theoremata fundamentalia reducitur, pulcherrimis Arithmeticae Sublimioris cimeliis adnumeranda, quae primo per inductionem facile detecta, ac dein multifariis modis ita demonstrata esse constat, ut nihil amplius desiderandum relictum sit.

Longe vero altioris indaginis est theoria residuorum cubicorum et biquadraticorum. Quam quum inde ab anno 1805 perscrutari coepissemus, praeter ea, quae quasi in limine sunt posita, nonnulla quidem theoremata specialia se obtulerunt, tum propter simplicitatem suam, tum propter demonstrationum difficultatem valde insignia: mox vero comperimus, principia Arithmeticae hactenus usitata ad theoriam generalem stabiliendam neutiquam sufficere, quin potius hanc necessario postulare, ut campus Arithmeticae Sublimioris infinities quasi promoveatur, quod quomodo intelligendum sit, in continuatione harum disquisitionum clarissime elucebit. Quamprimum hunc campum novum ingressi sumus, aditus ad cognitionem theorematum simplicissimorum totam theoriam exhaurientium per inductionem statim patuit: sed ipsorum demonstrationes tam profunde latuerunt, ut post multa demum tentamina irrita tandem in lucem protrahi potuerint.

Quum iam ad promulgationem harum lucubrationum accingamur, a theoria residuorum biquadraticorum initium faciemus, et quidem in hac prima commen%
\SourceLeaf{78}%
tatione disquisitiones eas explicabimus, quas iam cis campum Arithmeticae ampliatum absolvere licuit, quae illuc viam quasi sternunt, simulque theoriae divisionis circuli quaedam nova incrementa adiungunt.

\Article{2}
Notionem residui biquadratici in \emph{Disquisitionibus Arithmeticis} art. 115 introduximus: scilicet numerus integer $a$, positivus seu negativus, integri $p$ residuum biquadraticum vocatur, si $a$ secundum modulum $p$ biquadrato congruus fieri potest, et perinde non-residuum biquadraticum, si talis congruentia non exstat. In omnibus disquisitionibus sequentibus, ubi contrarium expressis verbis non monetur, modulum $p$ esse numerum primum (imparem positivum) supponemus, atque $a$ per $p$ non divisibilem, quum omnes casus reliqui ad hunc facillime reduci possint.

\Article{3}
Manifestum est, omne residuum biquadraticum numeri $p$ eiusdem quoque residuum quadraticum esse, et proin omne non-residuum quadraticum etiam non-residuum biquadraticum. Hanc propositionem etiam convertere licet, quoties $p$ est numerus primus formae $4n+3$. Nam si in hoc casu $a$ est residuum quadraticum ipsius $p$, statuamus $a\equiv bb\; (\mathrm{mod.}\,p)$, ubi $b$ vel residuum quadraticum ipsius $p$ erit vel non-residuum: in casu priori statuemus $b\equiv cc$, unde $a\equiv c^4$, i. e. $a$ erit residuum biquadraticum ipsius $p$; in casu posteriori $-b$ fiet residuum quadraticum ipsius $p$ (quoniam $-1$ est non-residuum cuiusvis numeri primi formae $4n+3$), faciendoque $-b\equiv cc$, erit ut antea $a\equiv c^4$, atque $a$ residuum biquadraticum ipsius $p$. Simul facile perspicietur, alias solutiones congruentiae $x^4\equiv a\; (\mathrm{mod.}\,p)$, praeter has duas $x\equiv c$ et $x\equiv-c$ in hoc casu non dari. Quum hae propositiones obviae integram residuorum biquadraticorum theoriam pro modulis primis formae $4n+3$ exhauriant, tales modulos a disquisitione nostra omnino excludemus, sive hanc ad modulos primos formae $4n+1$ limitabimus.

\Article{4}
Existente itaque $p$ numero primo formae $4n+1$, propositionem art. praec. convertere non licet: nempe exstare possunt residua quadratica, quae non sunt simul residua biquadratica, quod evenit, quoties residuum quadraticum congruum est quadrato non-residui quadratici. Statuendo enim $a\equiv bb$, existente $b$ non-%
\SourceLeaf{79}%
residuo quadratico ipsius $p$, si congruentiae $x^4\equiv a$ satisfieri posset, per valorem $x\equiv c$, foret $c^4\equiv bb$, sive productum $(cc-b)(cc+b)$ per $p$ divisibile, unde $p$ vel factorem $cc-b$ vel alterum $cc+b$ metiri deberet, i. e. vel $+b$ vel $-b$ foret residuum quadraticum ipsius $p$, et proin uterque (quoniam $-1$ est residuum quadraticum), contra hyp.

Omnes itaque numeri integri per $p$ non divisibiles in tres classes distribui possent, quarum prima contineat residua biquadratica, secunda non-residua biquadratica ea, quae simul sunt residua quadratica, tertia non-residua quadratica. Manifesto sufficit, tali classificationi solos numeros $1,2,3\dotsfive p-1$ subiicere, quorum semissis ad classem tertiam reduceretur, dum altera semissis inter classem primam et secundam distribueretur.

\Article{5}
Sed praestabit, quatuor classes stabilire, quarum indoles ita se habeat.

Sit $A$ complexus omnium residuorum biquadraticorum ipsius $p$, inter $1$ et $p-1$ (inclus.) sitorum, atque $e$ non-residuum quadraticum ipsius $p$ ad arbitrium electum. Sit porro $B$ complexus residuorum minimorum positivorum e productis $eA$ secundum modulum $p$ oriundorum, et perinde $C,D$ resp. complexus residuorum minimorum positivorum e productis $eeA$, $e^3A$ secundum modulum $p$ prodeuntium. His ita factis facile perspicitur, singulos numeros $B$ inter se diversos fore, et perinde singulos $C$, nec non singulos $D$; cifram autem inter omnes hos numeros occurrere non posse. Porro patet, omnes numeros, in $A$ et $C$ contentos, esse residua quadratica ipsius $p$, omnes autem in $B$ et $D$ non-residua quadratica, ita ut certe complexus $A,C$ nullum numerum cum complexu $B$ vel $D$ communem habere possint. Sed etiam neque $A$ cum $C$, neque $B$ cum $D$ ullum numerum communem habere potest. Supponamus enim

I. numerum aliquem ex $A$, e. g. $a$ etiam in $C$ inveniri, ubi prodierit e producto $eea^{\prime}$ ipsi congruo, existente $a^{\prime}$ numero e complexu $A$. Statuatur $a\equiv\alpha^4$, $a^{\prime}\equiv\alpha^{\prime4}$; accipiaturque integer $\Theta$ ita, ut fiat $\Theta\alpha^{\prime}\equiv1$. His ita factis erit $ee\alpha^{\prime4}\equiv\alpha^4$, adeoque multiplicando per $\Theta^4$,

\[
ee\equiv\alpha^4\Theta^4
\]

i. e. $ee$ residuum biquadraticum, adeoque $e$ residuum quadraticum, contra hyp.

\SourceLeaf{80}%
II. Perinde supponendo, aliquem numerum complexibus $B,D$ communem esse, atque e productis $ea$, $e^3a^{\prime}$ prodiisse, existentibus $a,a^{\prime}$ numeris e complexu $A$, e congruentia $ea\equiv e^3a^{\prime}$ sequeretur $a\equiv eea^{\prime}$, adeoque haberetur numerus, qui e producto $eea^{\prime}$ oriundus ad $C$ simulque ad $A$ pertineret, quod impossibile esse modo demonstravimus.

Porro facile demonstratur, \emph{omnia} residua quadratica ipsius $p$, inter $1$ et $p-1$ incl. sita, necessario vel in $A$ vel in $C$, omniaque non-residua quadratica ipsius $p$ inter illos limites necessario vel in $B$ vel in $D$ occurrere debere. Nam

I. Omne tale residuum quadraticum, quod simul est residuum biqua\-draticum, per hyp. in $A$ invenitur.

II. Residuum quadraticum $h$ (ipso $p$ minus), quod simul est non-residuum biquadraticum, statuatur $\equiv gg$, ubi $g$ erit non-residuum quadraticum. Accipiatur integer $\gamma$ talis, ut fiat $e\gamma\equiv g$, eritque $\gamma$ residuum quadraticum ipsius $p$, quod statuemus $\equiv kk$. Hinc erit

\[
h\equiv gg\equiv ee\gamma\gamma\equiv eek^4
\]

Quare quum residuum minimum ipsius $k^4$ inveniatur in $A$, numerus $h$, quippe qui ex illius producto per $ee$ oritur, necessario in $C$ contentus erit.

III. Designante $h$ non-residuum quadraticum ipsius $p$ inter limites $1$ et $p-1$, eruatur inter eosdem limites numerus integer $g$ talis, ut habeatur $eg\equiv h$. Erit itaque $g$ residuum quadraticum, et proin vel in $A$ vel in $C$ contentus: in casu priori $h$ manifesto inter numeros $B$, in posteriori autem inter numeros $D$ invenietur.

Ex his omnibus colligitur, cunctos numeros $1,2,3\dotsfive p-1$ inter quatuor series $A,B,C,D$ ita distribui, ut quivis illorum in una harum reperiatur, unde singulae series $\tfrac14(p-1)$ numeros continere debent. In hac classificatione classes $A$ et $C$ quidem numeros suos essentialiter possident, sed distinctio inter classes $B$ et $D$ eatenus arbitraria est, quatenus ab electione numeri $e$ pendet, qui ipse semper ad $B$ referendus est; quapropter si eius loco alius e classe $D$ adoptatur, classes $B,D$ inter se permutantur.

\Article{6}
Quum $-1$ sit residuum quadraticum ipsius $p$, statuamus, $-1\equiv ff\; (\mathrm{mod.}\,p)$, unde quatuor radices congruentiae $x^4\equiv1$ erunt $1,f,-1,-f$. Quodsi itaque\space%

\SourceLeaf{81}%
a est residuum biquadraticum ipsius $p$, puta $\equiv\alpha^4$, quatuor radices congruentiae $x^4\equiv a$ erunt $\alpha,f\alpha,-\alpha,-f\alpha$, quas inter se incongruas esse facile perspicitur. Hinc patet, si colligantur residua minima positiva biquadratorum $1,16,81,256\dotsfour(p-1)^4$, quaterna semper aequalia fore, ita ut $\tfrac14(p-1)$ residua biquadratica diversa habeantur complexum $A$ formantia. Si residua minima biquadratorum usque ad $(\tfrac12p-\tfrac12)^4$ tantum colliguntur, singula bis aderunt.

\Article{7}
Productum duorum residuorum biquadraticorum manifesto est residuum biquadraticum, sive e multiplicatione duorum numerorum classis $A$ semper prodit productum, cuius residuum minimum positivum ad eandem classem pertinet. Perinde producta numeri ex $B$ in numerum ex $D$, vel numeri ex $C$ in numerum ex $C$, habebunt residua sua minima in $A$.

In $B$ autem cadent residua productorum $A.B$ et $C.D$; in $C$ residua productum $A.C$, $B.B$ et $D.D$; denique in $D$ residua productorum $A.D$ et $B.C$.

Demonstrationes tam obviae sunt, ut sufficiat, unam indicavisse. Sint e. g. $c$ et $d$ numeri ex $C$ et $D$, atque $c\equiv eea$, $d\equiv e^3a^{\prime}$, denotantibus $a,a^{\prime}$ numeros ex $A$. Tunc $e^4aa^{\prime}$ erit residuum biquadraticum, i. e. ipsius residuum minimum ad $A$ referetur: quare quum productum $cd$ fiat $\equiv e.e^4aa^{\prime}$, illius residuum minimum in $B$ contentum erit.

Simul facile iam diiudicari potest, ad quamnam classem referendum sit productum e pluribus factoribus. Scilicet tribuendo classi $A,B,C,D$ resp. characterem $0,1,2,3$, character producti vel aggregato characterum singulorum factorum aequalis erit, vel eius residuo minimo secundum modulum $4$.

\Article{8}
Operae pretium visum est, hasce propositiones elementares absque adminiculo theoriae residuorum potestatum evolvere, qua in auxilium vocata omnia adhuc multo facilius demonstrare licet.

Sit $g$ radix primitiva pro modulo $p$, i. e. numerus talis, ut in serie potestatum $g,gg,g^3\dotsfour$ nulla ante hanc $g^{p-1}$ unitati secundum modulum $p$ congrua evadat. Tunc residua minima positiva numerorum $1,g,gg,g^3\dotsfour g^{p-2}$ praeter ordinem cum his $1,2,3\dotsfive p-1$ convenient, et in quatuor classes sequenti modo distribuentur:

\SourceLeaf{82}%
\[
\begin{array}{c|l}
\text{ad}&\text{residua minima numerorum}\\\hline
A&1,\ g^4,g^8,g^{12}\dotsfive g^{p-5}\\
B&g,\ g^5,g^9,g^{13}\dotsfive g^{p-4}\\
C&gg,g^6,g^{10},g^{14}\dotsfive g^{p-3}\\
D&g^3,g^7,g^{11},g^{15}\dotsfive g^{p-2}
\end{array}
\]

Hinc omnes propositiones praecedentes sponte demanant.

Ceterum sicuti hic numeri $1,2,3\dotsfour p-1$ in quatuor classes distributi sunt, quarum complexus per $A,B,C,D$ designamus, ita \emph{quemvis} integrum per $p$ non divisibilem, ad normam ipsius residui minimi secundum modulum $p$, alicui harum classium adnumerare licebit.

\Article{9}
Denotabimus per $f$ residuum minimum potestatis $g^{\frac14(p-1)}$ secundum modulum $p$, unde quum fiat $ff\equiv g^{\frac12(p-1)}\equiv-1$ (\emph{Disquis. Arithm.} art. 62), patet, characterem $f$ hic idem significare quod in art. 6. Potestas $g^{\frac14\lambda(p-1)}$ itaque, denotante $\lambda$ integrum positivum, congrua erit secundum modulum $p$ numero $1,f,-1,-f$, prout $\lambda$ formae $4m,4m+1,4m+2,4m+3$ resp., sive prout residuum minimum ipsius $g^\lambda$ in $A,B,C,D$ resp. reperitur. Hinc nanciscimur criterium persimplex ad diiudicandum, ad quam classem numerus datus $h$ per $p$ non divisibilis referendus sit; pertinebit scilicet $h$ ad $A,B,C$ vel $D$, prout potestas $h^{\frac14(p-1)}$ secundum modulum $p$ numero $1,f,-1$ vel $-f$ congrua evadit.

Tamquam corollarium hinc sequitur, $-1$ semper ad classem $A$ referri, quoties $p$ sit formae $8n+1$, ad classem $C$ vero, quoties $p$ sit formae $8n+5$. Demonstratio huius theorematis a theoria residuorum potestatum independens ex iis, quae in \emph{Disquisitionibus Arithmeticis} art. 115, III docuimus, facile adornari potest.

\Article{10}
Quum \emph{omnes} radices primitivae pro modulo $p$ prodeant e residuis potestatum $g^\lambda$, accipiendo pro $\lambda$ omnes numeros ad $p-1$ primos, facile perspicitur, illas inter complexus $B$ et $D$ aequaliter dispertitas fore, basi $g$ semper in $B$ contenta. Quodsi loco numeri $g$ radix alia primitiva e complexu $B$ pro basi accipitur, classificatio eadem manebit; si vero radix primitiva e complexu $D$ tamquam basis adoptatur, classes $B$ et $D$ inter se permutabuntur.

\SourceLeaf{83}%
Si classificatio criterio in art. praec. prolato superstruitur, discrimen inter classes $B$ et $D$ inde pendebit, utram radicem congruentiae $xx\equiv-1\; (\mathrm{mod.}\,p)$ pro numero characteristico $f$ adoptemus.

\Article{11}
Quo facilius disquisitiones subtiliores, quas iam aggressuri sumus, per exempla illustrari possint, constructionem classium pro omnibus modulis infra $100$ hic apponimus. Radicem primitivam pro singulis minimam adoptavimus.

\[
\begin{gathered}
p=5\\
g=2,\ f=2\\[3pt]
\begin{array}{c|l}
A&1\\
B&2\\
C&4\\
D&3
\end{array}
\end{gathered}
\]

\[
\begin{gathered}
p=13\\
g=2,\ f=8\\[3pt]
\begin{array}{c|l}
A&1,3,9\\
B&2,5,6\\
C&4,10,12\\
D&7,8,11
\end{array}
\end{gathered}
\]

\[
\begin{gathered}
p=17\\
g=3,\ f=13\\[3pt]
\begin{array}{c|l}
A&1,4,13,16\\
B&3,5,12,14\\
C&2,8,9,15\\
D&6,7,10,11
\end{array}
\end{gathered}
\]

\[
\begin{gathered}
p=29\\
g=2,\ f=12\\[3pt]
\begin{array}{c|l}
A&1,7,16,20,23,24,25\\
B&2,3,11,14,17,19,21\\
C&4,5,6,9,13,22,28\\
D&8,10,12,15,18,26,27
\end{array}
\end{gathered}
\]

\SourceLeaf{84}%
\[
\begin{gathered}
p=37\\
g=2,\ f=31\\[3pt]
\begin{array}{c|l}
A&1,7,9,10,12,16,26,33,34\\
B&2,14,15,18,20,24,29,31,32\\
C&3,4,11,21,25,27,28,30,36\\
D&5,6,8,13,17,19,22,23,35
\end{array}
\end{gathered}
\]

\[
\begin{gathered}
p=41\\
g=6,\ f=32\\[3pt]
\begin{array}{c|l}
A&1,4,10,16,18,23,25,31,37,40\\
B&6,14,15,17,19,22,24,26,27,35\\
C&2,5,8,9,20,21,32,33,36,39\\
D&3,7,11,12,13,28,29,30,34,38
\end{array}
\end{gathered}
\]

\[
\begin{gathered}
p=53\\
g=2,\ f=30\\[3pt]
\begin{array}{c|l}
A&1,10,13,15,16,24,28,36,42,44,46,47,49\\
B&2,3,19,20,26,30,31,32,35,39,41,45,48\\
C&4,6,7,9,11,17,25,29,37,38,40,43,52\\
D&5,8,12,14,18,21,22,23,27,33,34,50,51
\end{array}
\end{gathered}
\]

\[
\begin{gathered}
p=61\\
g=2,\ f=11\\[3pt]
\begin{array}{c|l}
A&1,9,12,13,15,16,20,22,25,34,42,47,56,57,58\\
B&2,7,18,23,24,26,30,32,33,40,44,50,51,53,55\\
C&3,4,5,14,19,27,36,39,41,45,46,48,49,52,60\\
D&6,8,10,11,17,21,28,29,31,35,37,38,43,54,59
\end{array}
\end{gathered}
\]

\[
\begin{gathered}
p=73\\
g=5,\ f=27\\[3pt]
\begin{array}{c|l}
A&1,2,4,8,9,16,18,32,36,37,41,55,57,64,65,69,71,72\\
B&5,7,10,14,17,20,28,33,34,39,40,45,53,56,59,63,66,68\\
C&3,6,12,19,23,24,25,27,35,38,46,48,49,50,54,61,67,70\\
D&11,13,15,21,22,26,29,30,31,42,43,44,47,51,52,58,60,62
\end{array}
\end{gathered}
\]

\SourceLeaf{85}%
\[
\begin{gathered}
p=89\\
g=3,\ f=34\\[3pt]
\begin{array}{c|l}
A&1,2,4,8,11,16,22,25,32,39,44\mathpunct{.}\,45,\\
&50,57,64,67,73,78,81,85,87,88\\
B&3,6,7,12,14,23,24,28,33,41,43,46,\\
&48,56,61,65,66,75,77,82,83,86\\
C&5,9,10,17,18,20,21,34,36,40,42,47,\\
&49,53,55,68,69,71,72,79,80,84\\
D&13,15\mathpunct{.}\,19,26,27,29\mathpunct{.}\,30,31,35,37,38\mathpunct{.}\,51,\\
&52,54,58,59,60,62,63,70,74,76
\end{array}
\end{gathered}
\]

\[
\begin{gathered}
p=97\\
g=5,\ f=22\\[3pt]
\begin{array}{c|l}
A&1,4,6,9,16,22,24,33,35,36,43,47,\\
&50,54,61,62,64,73,75,81,88,91,93,96\\
B&5,13,14,17,19,20,21,23,29,30,41,45,\\
&52,56,67,68,74,76,77,78,80,83,84,92\\
C&2,3,8,11,12,18,25,27,31,32,44,48,\\
&49,53,65\mathpunct{.}\,66,70,72,79,85,86,89,94,95\\
D&7,10,15,26,28,34,37,38,39\mathpunct{.}\,40,42,46,\\
&51,55,57,58,59,60,63,69,71,82,87,90
\end{array}
\end{gathered}
\]

\Article{12}
Quum numerus $2$ sit residuum quadraticum omnium numerorum primorum formae $8n+1$, non-residuum vero omnium formae $8n+5$, pro modulis primis formae prioris $2$ in classe $A$ vel $C$, pro modulis formae posterioris in classe $B$ vel $D$ invenietur. Quum discrimen inter classes $B$ et $D$ non sit essentiale, quippe quod tantummodo ab electione numeri $f$ pendet, modulos formae $8n+5$ aliquantisper seponemus. Modulos formae $8n+1$ autem \emph{inductioni} subiiciendo, invenimus $2$ pertinere ad $A$ pro $p=73,89,113,233,257,281,337,353$ etc.; contra $2$ pertinere ad $C$ pro $p=17,41,97,137,193,241,313,401,409,433,449,457$ etc.

Ceterum quum pro modulo primo formae $8n+1$ numerus $-1$ sit residuum biquadraticum, patet, $-2$ semper cum $+2$ ad eandem classem referendum esse.

\SourceLeaf{86}%
\Article{13}
Si exempla art. praec. inter se comparantur, primo saltem aspectu criterium nullum simplex se offerre videtur, per quod modulos priores a posterioribus dignoscere liceret. Nihilominus \emph{duo} huiusmodi criteria dantur, elegantia et simplicitate perinsignia, ad quorum alterum considerationes sequentes viam sternent.

Modulus $p$, tamquam numerus primus formae $8n+1$, reduci poterit, et quidem unico tantum modo, sub formam $aa+2bb$ (\emph{Disquiss. Arithm.} art. 182, II); radices $a,b$ positive accipi supponemus. Manifesto $a$ impar erit, $b$ vero par; statuemus autem $b=2^\lambda c$, ita ut $c$ sit impar. Iam observamus

I. quum habeatur $p\equiv aa\ (\mathrm{mod.}\ c)$, ipsum $p$ esse residuum quadraticum ipsius $c$, et proin etiam singulorum factorum primorum, in quos $c$ resolvitur: vicissim itaque, per theorema fundamentale, singuli hi factores primi erunt residua quadratica ipsius $p$, et proin etiam illorum productum $c$ erit residuum quadraticum ipsius $p$. Quod quum etiam de numero $2$ valeat, patet, $b$ esse residuum quadraticum ipsius $p$, et proin $bb$, nec non $-bb$, residuum biquadraticum.

II. Hinc $-2bb$ ad eandem classem referri debet, in qua invenitur numerus $2$; quare quum $aa\equiv-2bb$, manifestum est, $2$ vel in classe $A$, vel in classe $C$ inveniri, prout $a$ sit vel residuum quadraticum ipsius $p$, vel non-residuum quadraticum.

III. Iam supponamus, $a$ in factores suos primos resolutum esse, e quibus ii, qui sunt vel formae $8m+1$ vel $8m+7$, denotentur per $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$ etc., ii vero, qui sunt vel formae $8m+3$ vel $8m+5$, per $\varbeta,\varbeta^{\prime},\varbeta^{\prime\prime}$ etc.: posteriorum multitudo sit $=\mu$. Quoniam $p\equiv2bb\ (\mathrm{mod.}\ a)$, erit $p$ residuum quadraticum eorum factorum primorum ipsius $a$, quorum residuum quadraticum est $2$, i. e. factorum $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$ etc.; non-residuum quadraticum vero factorum eorum, quorum non-residuum quadraticum est $2$, i. e. factorum $\beta,\beta^{\prime},\beta^{\prime\prime}$ etc. Quocirca, vice versa, per theorema fundamentale, singuli $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$ etc. erunt residua quadratica ipsius $p$, singuli $\beta,\beta^{\prime},\beta^{\prime\prime}$ etc. autem non-residua quadratica. Ex his itaque concluditur, productum $a$ fore residuum quadraticum ipsius $p$, vel non-residuum, prout $\mu$ par sit vel impar.

IV. Sed facile confirmatur, productum omnium $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$ etc. fieri formae $8m+1$ vel $8m+7$, idemque valere de producto omnium $\beta,\beta^{\prime},\beta^{\prime\prime}$ etc., si horum multitudo fuerit par, ita ut in hoc casu etiam productum $a$ necessario fieri debeat formae $8m+1$ vel $8m+7$; contra productum omnium $\beta,\beta^{\prime},\beta^{\prime\prime}$ etc., quo%
\SourceLeaf{87}%
ties ipsorum multitudo impar sit, fieri formae $8m+3$ vel $8m+5$, idemque adeo in hoc casu valere de producto $a$.

Ex his omnibus itaque colligitur theorema elegans:

\emph{Quoties $a$ est formae $8m+1$ vel $8m+7$, numerus $2$ in complexu $A$ contentus erit; quoties vero $a$ est formae $8m+3$ vel $8m+5$, numerus $2$ in complexu $C$ invenietur.}

Quod confirmatur per exempla in art. praec. enumerata; priores enim moduli ita discerpuntur: $73=1+2\pdot36$, $89=81+2\pdot4$, $113=81+2\pdot16$, $233=225+2\pdot4$, $257=225+2\pdot16$, $281=81+2\pdot100$, $337=49+2\pdot144$, $353=225+2\pdot64$; posteriores vero ita: $17=9+2\pdot4$, $41=9+2\pdot16$, $97=25+2\pdot36$, $137=9+2\pdot64$, $193=121+2\pdot36$, $241=169+2\pdot36$, $313=25+2\pdot144$, $401=9+2\pdot196$, $409=121+2\pdot144$, $433=361+2\pdot36$, $449=441+2\pdot4$, $457=169+2\pdot144$.

\Article{14}
Quum discerptio numeri $p$ in quadratum simplex et duplex nexum tam insignem cum classificatione numeri $2$ prodiderit, operae pretium esse videtur tentare, num discerptio in duo quadrata, cui numerum $p$ aeque obnoxium esse constat, similem forte successum suppeditet. Ecce itaque discerptiones numerorum $p$, pro quibus $2$ pertinet ad classem
\[
\begin{array}{c|c}
A&C\\\hline
9+64&1+16\\
25+64&25+16\\
49+64&81+16\\
169+64&121+16\\
1+256&49+144\\
25+256&225+16\\
81+256&169+144\\
289+64&1+400\\
&9+400\\
&289+144\\
&49+400\\
&441+16
\end{array}
\]

\SourceLeaf{88}%
Ante omnia observamus, duorum quadratorum . in quae $p$ discerpitur, alterum impar esse debere, quod statuemus $=aa$, alterum par, quod statuemus $=bb$. Quoniam $aa$ fit formae $8n+1$, patet, valoribus impariter paribus ipsius $b$ respondere valores ipsius $p$ formae $8n+5$, ab inductione nostra hic exclusos, quippe qui numerum $2$ in classe $B$ vel $D$ haberent. Pro valoribus autem ipsius $p$, qui sunt formae $8n+1$, $b$ esse debet pariter par, et si inductioni, quam schema allatum ob oculos sistit, fidem habere licet, numerus $2$ ad classem $A$ referendus erit pro omnibus modulis, pro quibus $b$ est formae $8n$, ad classem $C$ vero pro omnibus modulis, pro quibus $b$ est formae $8n+4$. Sed hoc theorema longe altioris indaginis est, quam id, quod in art. praec. eruimus, demonstrationique plures disquisitiones praeliminares sunt praemittendae, ordinem, quo numeri complexum $A,B,C,D$ se invicem sequuntur, spectantes.

\Article{15}
Designemus multitudinem numerorum e complexu $A$, quos immediate sequitur numerus e complexu $A,B,C,D$ resp., per $(00),(01),(02),(03)$; perinde multitudinem numerorum e complexu $B$, quos sequitur numerus e complexu $A,B,C,D$ resp. per $(10),(11),(12),(13)$; similiterque sint in complexu $C$ resp. $(20),(21),(22),(23)$ numeri, in complexu $D$ vero $(30),(31),(32),(33)$ numeri quos sequitur numerus e complexu $A,B,C,D$. Proponimus nobis, has sedecim multitudines a priori determinare. Quo commodius lectores ratiocinia generalia cum exemplis comparare possint. valores numericos terminorum schematis $(S)$
\[
\begin{array}{llll}
(00),&(01),&(02),&(03)\\
(10),&(11),&(12),&(13)\\
(20).&(21),&(22),&(23)\\
(30),&(31),&(32),&(33)
\end{array}
\]
pro singulis modulis, pro quibus classificationes in art. 11 tradidimus, hic adscribere visum est.

\[
\begin{array}{c|c|c|c}
\begin{gathered}
p=5\\[3pt]
\begin{array}{l}
0,1,0\mathpunct{.}\,0\\
0,0,0,1\\
0,0,0,0\\
0,0,1,0
\end{array}
\end{gathered}&
\begin{gathered}
p=13\\[3pt]
\begin{array}{l}
0,1,2,0\\
1,1,0,1\\
0,1,0,1\\
1,0,1,1
\end{array}
\end{gathered}&
\begin{gathered}
p=17\\[3pt]
\begin{array}{l}
0,2,1,0\\
2,0,1,1\\
1,1,1,1\\
0,1,1,2
\end{array}
\end{gathered}&
\begin{gathered}
p=29\\[3pt]
\begin{array}{l}
2\mathpunct{.}\,3,0\mathpunct{.}\,2\\
1,1,2,3\\
2,1,2\mathpunct{.}\,1\\
1,2,3,1
\end{array}
\end{gathered}
\end{array}
\]

\SourceLeaf{89}%
\[
\begin{array}{c|c|c|c}
\begin{gathered}
p=37\\[3pt]
\begin{array}{l}
2,1,2,4\\
2,2,4,1\\
2,2,2,2\\
2,4,1,2
\end{array}
\end{gathered}&
\begin{gathered}
p=41\\[3pt]
\begin{array}{l}
0,4,3,2\\
4,2,2,2\\
3,2,3,2\\
2,2,2,4
\end{array}
\end{gathered}&
\begin{gathered}
p=53\\[3pt]
\begin{array}{l}
2,3,6,2\\
4,4,2,3\\
2,4,2,4\\
4,2,3,4
\end{array}
\end{gathered}&
\begin{gathered}
p=61\\[3pt]
\begin{array}{l}
4,3,2,6\\
3,3,6,3\\
4,3,4,3\\
3,6,3,3
\end{array}
\end{gathered}
\end{array}
\]

\[
\begin{array}{c|c|c}
\begin{gathered}
p=73\\[3pt]
\begin{array}{l}
5,6,4,2\\
6,2,5,5\\
4,5,4,5\\
2,5,5,6
\end{array}
\end{gathered}&
\begin{gathered}
p=89\\[3pt]
\begin{array}{l}
3,8,6,4\\
8,4,5,5\\
6,5,6,5\\
4,5,5,8
\end{array}
\end{gathered}&
\begin{gathered}
p=97\\[3pt]
\begin{array}{l}
2,6,7,8\\
6,8,5,5\\
7,5,7,5\\
8,5,5,6
\end{array}
\end{gathered}
\end{array}
\]

Quum moduli formae $8n+1$ et $8n+5$ diverso modo se habeant, utrosque seorsim tractare oportet: a prioribus initium faciemus.

\Article{16}
Character $(00)$ indicat, quot modis diversis aequationi $\alpha+1=\alpha^{\prime}$ satisfieri possit, denotantibus $\alpha,\alpha^{\prime}$ indefinite numeros e complexu $A$. Quum pro modulo formae $8n+1$, qualem hic subintelligimus, $\alpha^{\prime}$ et $p-\alpha^{\prime}$ ad eundem complexum pertineant, concinnius dicemus, $(00)$ exprimere multitudinem modorum diversorum, aequationi $1+\alpha+\alpha^{\prime}=p$, satisfaciendi: manifesto huius aequationis vice etiam congruentia $1+\alpha+\alpha^{\prime}\equiv0\ (\mathrm{mod.}\ p$ fungi potest.

Perinde
\begin{center}
\begin{minipage}{\linewidth}
$(01)$ indicat multitudinem solutionum congruentiae $1+\alpha+\beta\equiv0\ (\mathrm{mod.}\ p)$\par
$(02)$ multitudinem solutionum congruentiae $1+\alpha+\gamma\equiv0$\par
$(03)$ multitudinem solutionum congruentiae $1+\alpha+\delta\equiv0$\par
$(11)$ multitudinem solutionum congruentiae $1+\beta+\beta^{\prime}\equiv0$ etc.
\end{minipage}
\end{center}
exprimendo indefinite per $\beta$ et $\beta^{\prime}$ numeros e complexu $B$, per $\gamma$ numeros e complexu $C$, per $\delta$ numeros e complexu $D$. Hinc statim colligimus sex aequationes sequentes:
\[
\begin{gathered}
(01)=(10),\quad(02)=(20),\quad(03)=(30),\\
(12)=(21),\quad(13)=(31),\quad(23)=(32)
\end{gathered}
\]

E quavis solutione data congruentiae $1+\alpha+\beta\equiv0$ demanat solutio congruentiae $1+\delta+\delta^{\prime}\equiv0$, accipiendo pro $\delta$ numerum inter limites $1\dotsfour p-1$
\SourceLeaf{90}%
eum qui reddit $\beta\delta\equiv1$ (qui manifesto erit e complexu $D$), et pro $\delta^{\prime}$ residuum minimum positivum producti $\alpha\delta$ (quod itidem erit e complexu $D$); perinde patet regressus a solutione data congruentiae $1+\delta+\delta^{\prime}\equiv0$ ad solutionem congruentiae $1+\alpha+\beta\equiv0$, si $\beta$ accipitur ita, ut fiat $\beta\delta\equiv1$, simulque statuitur $\alpha\equiv\beta\delta^{\prime}$. Hinc concludimus, utramque congruentiam aequali solutionum multitudine gaudere, sive esse $(01)=(33)$.

Simili modo e congruentia $1+\alpha+\gamma\equiv0$ deducimus $\gamma^{\prime}+\gamma^{\prime\prime}+1\equiv0$, si $\gamma^{\prime}$ accipitur e complexu $C$ ita ut fiat $\gamma\gamma^{\prime}\equiv1$, atque $\gamma^{\prime\prime}$ ex eodem complexu congruus producto $\alpha\gamma^{\prime}$. Unde facile colligimus, has duas congruentias aequalem solutionum multitudinem admittere, sive esse $(02)=(22)$.

Perinde e congruentia $1+\alpha+\delta\equiv0$ deducimus $\beta+\beta^{\prime}+1\equiv0$, accipiendo $\beta,\beta^{\prime}$ ita ut fiat $\beta\delta\equiv1$, $\beta\alpha\equiv\beta^{\prime}$, eritque adeo $(03)=(11)$.

Denique e congruentia $1+\beta+\gamma\equiv0$ simili modo tum congruentiam $\delta+1+\beta^{\prime}\equiv0$, tum hanc $\gamma^{\prime}+\delta^{\prime}+1\equiv0$ derivamus, atque hinc concludimus $(12)=(13)=(23)$.

Nacti sumus itaque, inter sedecim incognitas nostras, undecim aequationes, ita ut illae ad quinque reducantur, schemaque $S$ ita exhiberi possit:
\[
\begin{array}{llll}
h,&i,&k,&l\\
i,&l,&m,&m\\
k,&m,&k,&m\\
l,&m,&m,&i
\end{array}
\]

Facile vero tres novae aequationes conditionales adiiciuntur. Quum enim quemvis numerum complexus $A$, excepto ultimo $p-1$, sequi debeat numerus ex aliquo complexuum $A,B,C$ vel $D$, habebimus
\[
(00)+(01)+(02)+(03)=2n-1
\]
et perinde
\[
\begin{aligned}
(10)+(11)+(12)+(13)&=2n\\
(20)+(21)+(22)+(23)&=2n\\
(30)+(31)+(32)+(33)&=2n
\end{aligned}
\]
In signis modo introductis tres primae aequationes suppeditant:
\[
\begin{aligned}
h+i+k+l&=2n-1\\
i+l+2m&=2n\\
k+m&=n
\end{aligned}
\]

\SourceLeaf{91}%
Quarta cum secunda fit identica. Adiumento harum aequationum tres incognitarum eliminare licet, quo pacto omnes sedecim iam ad duas reductae sunt.

\Article{17}
Ut vero determinationem completam nanciscamur, investigare conveniet multitudinem solutionum congruentiae
\[
1+\alpha+\varbeta+\gamma\equiv0\ (\mathrm{mod.}\ p)
\]
designantibus $\alpha,\varbeta,\gamma$ indefinite numeros e complexibus $A,B,C$. Manifesto valor $\alpha=p-1$ non est admissibilis, quum fieri nequeat $\varbeta+\gamma\equiv0$: substituendo itaque pro $\alpha$ deinceps valores reliquos, prodibunt $h,i,k,l$ valores ipsius $1+\alpha$ ad $A,B,C,D$ resp. pertinentes. Pro quovis autem valore \emph{dato} ipsius $1+\alpha$ ad $A$ pertinente, puta pro $1+\alpha=\alpha^{0}$, congruentia $\alpha^{0}+\varbeta+\gamma\equiv0$ totidem solutiones admittet, quot congruentia $1+\varbeta^{\prime}+\gamma^{\prime}\equiv0$ (statuendo scilicet $\varbeta\equiv\alpha^{0}\varbeta^{\prime}$, $\gamma\equiv\alpha^{0}\gamma^{\prime}$), i. e. solutiones $(12)=m$. Perinde pro quovis valore dato ipsius $1+\alpha$ ad $B$ pertinente, puta pro $1+\alpha=\varbeta^{0}$, congruentia $\varbeta^{0}+\varbeta+\gamma\equiv0$ totidem solutiones habebit, quot haec $1+\alpha^{\prime}+\varbeta^{\prime}\equiv0$ (scilicet statuendo $\varbeta\equiv\varbeta^{0}\alpha^{\prime}$, $\gamma\equiv\varbeta^{0}\varbeta^{\prime}$), i. e. solutiones $(01)=i$. Similiter pro quolibet valore dato ipsius $1+\alpha$ ad $C$ pertinente, puta pro $1+\alpha=\gamma^{0}$, congruentia $\gamma^{0}+\varbeta+\gamma\equiv0$ totidem modis diversis solvi poterit, quot haec $1+\delta+\alpha^{\prime}\equiv0$ (nempe statuendo $\varbeta\equiv\gamma^{0}\delta$, $\gamma\equiv\gamma^{0}\alpha^{\prime}$), i. e. solutionum multitudo erit $(03)=l$. Denique pro quovis valore dato ipsius $1+\alpha$ ad $D$ pertinente, puta pro $1+\alpha=\delta^{0}$, congruentia $\delta^{0}+\varbeta+\gamma\equiv0$ totidem solutiones habebit, quot haec $1+\gamma^{\prime}+\delta^{\prime}\equiv0$ (statuendo $\varbeta\equiv\delta^{0}\gamma^{\prime}$, $\gamma\equiv\delta^{0}\delta^{\prime}$), i. e. $(23)=m$ solutiones. Omnibus itaque collectis, patet, congruentiam $1+\alpha+\varbeta+\gamma\equiv0$ admittere
\[
hm+ii+kl+lm
\]
solutiones diversas.

Prorsus vero simili modo eruimus, si pro $\beta$ singuli deinceps numeri complexus $B$ substituantur, summam $1+\beta$ obtinere resp. $(10),(11),(12),(13)$ sive $i,l,m,m$ valores ad $A,B,C,D$ pertinentes, et pro quovis valore \emph{dato} ipsius $1+\beta$ ad hos complexus pertinente, congruentiam $1+\beta+\alpha+\gamma\equiv0$ resp. $(02),(31),(20),(13)$ sive $k,m,k,m$ solutiones diversas admittere, ita ut multitudo omnium solutionum fiat

\SourceLeaf{92}%
\[
=ik+lm+km+mm
\]
Ad eundem valorem perducimur, si evolutionem considerationi valorum summae $1+\gamma$ superstruimus.

\Article{18}
Ex hac duplici eiusdem multitudinis expressione nanciscimur aequationem:
\[
0=hm+ii+kl-ik-km-mm
\]
atque hinc, eliminando $h$ adiumento aequationis $h=2m-k-1$,
\[
0=(k-m)^2+ii+kl-ik-kk-m
\]
Sed duae aequationes ultimae art. 16 suppeditant $k=\frac12(l+i)$, quo valore substituto $ii+kl-ik-kk$ transit in $\frac14(l-i)^2$, adeoque aequatio praecedens, per $4$ multiplicata, in hanc
\[
0=4(k-m)^2+(l-i)^2-4m
\]
Hinc, quoniam $4m=2(k+m)-2(k-m)=2n-2(k-m)$, sequitur
\[
2n=4(k-m)^2+2(k-m)+(l-i)^2
\]
sive
\[
8n+1=(4(k-m)+1)^2+4(l-i)^2
\]
Statuendo itaque
\[
4(k-m)+1=a,\quad2l-2i=b
\]
habebimus
\[
p=aa+bb
\]

Sed constat, $p$ unico tantum modo in duo quadrata discerpi posse, quorum alterum impar accipi debet pro $aa$, alterum par pro $bb$, ita ut $aa,bb$ sint numeri ex asse determinati. Sed etiam $a$ ipse erit numerus prorsus determinatus: radix enim quadrati positive accipi debet. vel negative, prout radix positiva est formae $4M+1$ vel $4M+3$. De determinatione signi ipsius $b$ mox loquemur.

Iam combinatis his novis aequationibus cum tribus ultimis art. 16, quinque numeri $h,i,k,l,m$ per $a,b$ et $n$ penitus determinantur sequenti modo:

\SourceLeaf{93}%
\[
\begin{aligned}
8h&=4n-3a-5\\
8i&=4n+a-2b-1\\
8k&=4n+a-1\\
8l&=4n+a+2b-1\\
8m&=4n-a+1
\end{aligned}
\]

Si loco ipsius $n$ modulum $p$ introducere malumus, schema $S$, singulis terminis ad evitandas fractiones per $16$ multiplicatis, ita se habet:
\[
\begin{array}{l|l|l|l}
p-6a-11&p+2a-4b-3&p+2a-3&p+2a+4b-3\\
p+2a-4b-3&p+2a+4b-3&p-2a+1&p-2a+1\\
p+2a-3&p-2a+1&p+2a-3&p-2a+1\\
p+2a+4b-3&p-2a+1&p-2a+1&p+2a-4b-3
\end{array}
\]

\Article{19}
Superest, ut signum ipsi $b$ tribuendum assignare doceamus. Iam supra, art. 10, monuimus, distinctionem inter complexus $B$ et $D$, per se non essentialem, ab electione numeri $f$ pendere, pro quo alterutra radix congruentiae $xx\equiv-1$ accipi debet, illasque inter se permutari, si loco alterius radicis altera adoptetur. Iam quum inspectio schematis modo allati doceat, similem permutationem cum mutatione signi ipsius $b$ cohaerere, praevidere licet, nexum inter signum ipsius $b$ atque numerum $f$ exstare debere. Quem ut cognoscamus, ante omnia observamus, si, denotante $\mu$ integrum non negativum, pro $z$ accipiantur omnes numeri $1,2,3\dotsfour p-1$, fieri secundum modulum $p$, vel $\Sigma z^\mu\equiv0$, vel $\Sigma z^\mu\equiv-1$, prout $\mu$ vel non-divisibilis sit per $p-1$, vel divisibilis. Pars posterior theorematis inde patet, quod pro valore ipsius $\mu$ per $p-1$ divisibili, habetur $z^\mu\equiv1$: partem priorem vero ita demonstramus. Denotante $g$ radicem primitivam, omnes $z$ convenient cum residuis minimis omnium $g^y$, accipiendo pro $y$ omnes numeros $0,1,2,3\dotsfour p-2$, eritque adeo $\Sigma z^\mu\equiv\Sigma g^{\mu\pdot y}$. Sed fit
\[
\begin{gathered}
\Sigma g^{\mu y}=\frac{g^{\mu(p-1)}-1}{g^\mu-1},\quad\text{adeoque}\\
(g^\mu-1)\Sigma z^\mu\equiv g^{\mu(p-1)}-1\equiv0
\end{gathered}
\]
Hinc vero sequitur, quoniam pro valore ipsius $\mu$ per $p-1$ non-divisibili $g^\mu$ ipsi $1$ congruus sive $g^\mu-1$ per $p$ divisibilis esse nequit, $\Sigma z^\mu\equiv0$. Q. E. D.

\SourceLeaf{94}%
Iam si potestas $(z^4+1)^{\frac14(p-1)}$ secundum theorema binomiale evolvitur, per lemma praec. fiet
\[
\Sigma(z^4+1)^{\frac14(p-1)}\equiv-2\ (\mathrm{mod.}\ p)
\]
Sed residua minima omnium $z^4$ exhibent omnes numeros $A$, quovis quater occurrente; habebimus itaque inter residua minima ipsius $z^4+1$
\[
\begin{array}{rl}
4(00)&\text{ad }A\\
4(01)&\text{ad }B\\
4(02)&\text{ad }C\\
4(03)&\text{ad }D
\end{array}
\]
pertinentia, quatuorque erunt $=0$ (puta pro $z^4\equiv p-1$). Hinc, considerando criteria complexuum $A,B,C,D$, deducimus
\[
\begin{aligned}
\Sigma(z^4+1)^{\frac14(p-1)}\equiv{}&4(00)+4f(01)\\
&-4(02)-4f(03)
\end{aligned}
\]
adeoque
\[
-2\equiv4(00)+4f(01)-4(02)-4f(03)
\]
sive substitutis pro $(00),(01)$ etc. valoribus in art. praec. inventis,
\[
-2\equiv-2a-2-2bf
\]
Hinc itaque colligimus, semper fieri debere $a+bf\equiv0$, sive, multiplicando per $f$,
\[
b\equiv af
\]
quae congruentia determinationi signi ipsius $b$, si numerus $f$ iam electus est, vel determinationi numeri $f$, si signum ipsius $b$ aliunde praescribitur, inservit.

\Article{20}
Postquam problema nostrum pro modulis formae $8n+1$ complete solvimus, progredimur ad casum alterum, ubi $p$ est formae $8n+5$: quem eo brevius absolvere licebit, quod omnia ratiocinia parum a praecedentibus differunt.

Quum pro tali modulo $-1$ ad classem $C$ pertineat, complementa numerorum complexuum $A,B,C,D$ ad summam $p$, in classibus $C,D,A,B$ resp. contenta erunt. Hinc facile colligitur

\SourceLeaf{95}%
\begin{center}
\begin{tabular}{c|l}
signum&\shortstack{denotare multitudinem\\solutionum congruentiae}\\\hline
$(00)$&$1+\alpha+\gamma\equiv0$\\
$(01)$&$1+\alpha+\delta\equiv0$\\
$(02)$&$1+\alpha+\alpha^{\prime}\equiv0$\\
$(03)$&$1+\alpha+\beta\equiv0$\\
$(10)$&$1+\beta+\gamma\equiv0$\\
$(11)$&$1+\beta+\delta\equiv0$\\
$(12)$&$1+\beta+\alpha\equiv0$\\
$(13)$&$1+\beta+\beta^{\prime}\equiv0$\\
$(20)$&$1+\gamma+\gamma^{\prime}\equiv0$\\
$(21)$&$1+\gamma+\delta\equiv0$\\
$(22)$&$1+\gamma+\alpha\equiv0$\\
$(23)$&$1+\gamma+\beta\equiv0$\\
$(30)$&$1+\delta+\gamma\equiv0$\\
$(31)$&$1+\delta+\delta^{\prime}\equiv0$\\
$(32)$&$1+\delta+\alpha\equiv0$\\
$(33)$&$1+\delta+\beta\equiv0$
\end{tabular}
\end{center}
unde statim habentur sex aequationes:
\[
\begin{gathered}
(00)=(22),\quad(01)=(32),\quad(03)=(12),\\
(10)=(23),\quad(11)=(33),\quad(21)=(30)
\end{gathered}
\]

Multiplicando congruentiam $1+\alpha+\gamma\equiv0$ per numerum $\gamma^{\prime}$ e complexu $C$ ita electum, ut fiat $\gamma\gamma^{\prime}\equiv1$, accipiendoque pro $\gamma^{\prime\prime}$ residuum minimum producti $\alpha\gamma^{\prime}$, quod manifesto quoque complexui $C$ adnumerandum erit, prodit $\gamma^{\prime}+\gamma^{\prime\prime}+1\equiv0$, unde colligimus $(00)=(20)$.

Prorsus simili modo habentur aequationes $(01)=(13)$, $(03)=(31)$, $(10)=(11)=(21)$.

Adiumento harum undecim aequationum sedecim incognitas nostras ad quinque reducere, schemaque $S$ ita exhibere possumus:
\[
\begin{array}{llll}
h,&i,&k,&l\\
m,&m,&l,&i\\
h,&m,&h,&m\\
m,&l,&i,&m
\end{array}
\]

\SourceLeaf{96}%
Porro habemus aequationes
\[
\begin{aligned}
(00)+(01)+(02)+(03)&=2n+1\\
(10)+(11)+(12)+(13)&=2n+1\\
(20)+(21)+(22)+(23)&=2n\\
(30)+(31)+(32)+(33)&=2n+1
\end{aligned}
\]
sive, adhibendo signa modo introducta, has tres (I):
\[
\begin{aligned}
h+i+k+l&=2n+1\\
2m+i+l&=2n+1\\
h+m&=n
\end{aligned}
\]
quarum itaque adiumento incognitas nostras iam ad duas reducere licet.

Aequationes reliquas e consideratione multitudinis solutionum congruentiae $1+\alpha+\beta+\gamma\equiv0$ derivabimus (per $\alpha,\beta,\gamma$, etiam hic indefinite numeros e complexibus $A,B,C$ resp. denotantes). Scilicet perpendendo \emph{primo}, $1+\alpha$ praebere $h,i,k,l$ numeros resp. ad $A,B,C,D$ pertinentes, et pro quovis valore dato ipsius $\alpha$ in his quatuor casibus resp. haberi solutiones $m,l,i,m$, multitudo omnium solutionum erit
\[
=hm+il+ik+lm
\]
\emph{Secundo} quum $1+\beta$ exhibeat $m,m,l,i$ numeros ad $A,B,C,D$ pertinentes, et pro quovis valore \emph{dato} ipsius $\beta$ in his quatuor casibus exstent solutiones $h,m,h,m$, multitudo omnium solutionum erit
\[
=hm+mm+hl+im
\]
unde derivamus aequationem
\[
0=mm+hl+im-il-ik-lm
\]
quae adiumento aequationis $k=2m-h$, ex (I) petitae, transit in hanc:
\[
0=mm+hl+hi-il-im-lm
\]
Iam ex aequationibus I habemus etiam $l+i=1+2h$, unde
\[
\begin{aligned}
2i&=1+2h+(i-l)\\
2l&=1+2h-(i-l)
\end{aligned}
\]

\SourceLeaf{97}%
Quibus valoribus in aequatione praecedente substitutis, prodit:
\[
0=4mm-4m-1-8hm+4hh+(i-l)^2
\]
Quodsi tandem pro $4m$ hic substituimus $2(h+m)-2(h-m)$ sive, propter aequationem ultimam in I, $2n-2(h-m)$, obtinemus:
\[
0=4(h-m)^2-2n+2(h-m)-1+(i-l)^2
\]
adeoque
\[
8n+5=(4(h-m)+1)^2+4(i-l)^2
\]
Statuendo itaque
\[
4(h-m)+1=a,\quad2i-2l=b
\]
fiet
\[
p=aa+bb
\]

Iam quum in hoc quoque casu $p$ unico tantum modo in duo quadrata, par alterum, alterum impar, discerpi possit, $aa$ et $bb$ erunt numeri prorsus determinati; manifesto enim $aa$ quadrato impari, $bb$ pari aequalis statui debet. Praeterea \emph{signum} ipsius $a$ ita erit stabiliendum, ut fiat $a\equiv1\ (\mathrm{mod.}\ 4)$, signumque ipsius $b$ ita, ut habeatur $b\equiv af\ (\mathrm{mod.}\ p)$, uti per ratiocinia iis, quibus in art. praec. usi sumus, prorsus similia facile demonstratur.

His praemissis quinque numeri $h,i,k,l,m$ per $a,b$ et $n$ ita determinantur:
\[
\begin{aligned}
8h&=4n+a-1\\
8i&=4n+a+2b+3\\
8k&=4n-3a+3\\
8l&=4n+a-2b+3\\
8m&=4n-a+1
\end{aligned}
\]
aut si expressiones per $p$ praeferimus, termini schematis $S$ per $16$ multiplicati ita se habebunt:
\[
\begin{array}{l|l|l|l}
p+2a-7&p+2a+4b+1&p-2a+1&p+2a-4b+1\\
p-2a-3&p-2a-3&p+2a-4b+1&p+2a+4b+1\\
p+2a-7&p-2a-3&p+2a-7&p-2a-3\\
p-2a-3&p+2a-4b+1&p+2a+4b+1&p-2a-3
\end{array}
\]

\SourceLeaf{98}%
\Article{21}
Postquam problema nostrum solvimus, ad disquisitionem principalem revertimur, determinationem completam complexus, ad quem numerus $2$ pertinet, iam aggressuri.

I. Quoties $p$ est formae $8n+1$, iam constat, numerum $2$ vel in complexu $A$ vel in complexu $C$ inveniri. In casu priori facile perspicitur, etiam numeros $\frac12(p-1)$, $\frac12(p+1)$ ad $A$ pertinere, in posteriori vero ad $C$. Iam perpendamus, si $\alpha$ et $\alpha+1$ sint numeri contigui complexus $A$, etiam $p-\alpha-1$, $p-\alpha$ tales numeros esse, sive, quod idem est, numeros complexus $A$ tales, quos sequatur numerus ex eodem complexu, binos semper associatos esse, ($\alpha$ et $p-1-\alpha$). Talium itaque numerorum multitudo, $(00)$, semper erit par, nisi quis exstat sibi ipse associatus, i. e. nisi $\frac12(p-1)$ ad $A$ pertinet, in quo casu multitudo illa impar erit. Hinc colligimus, $(00)$ imparem esse, quoties $2$ ad complexum $A$, parem vero, quoties $2$ ad $C$ pertineat. Sed habemus
\[
16(00)=aa+bb-6a-11
\]
sive statuendo $a=4q+1$, $b=4r$ (v. art. 14),
\[
(00)=qq-q+rr-1
\]
Quoniam igitur $qq-q$ manifesto semper par est, $(00)$ impar erit vel par, prout $r$ par est vel impar, adeoque $2$ vel ad $A$ vel ad $C$ pertinebit, prout $b$ est vel formae $8m$ vel formae $8m+4$. Quod est ipsum theorema, in art. 14 per inductionem inventum.

II. Sed etiam casum alterum, ubi $p$ est formae $8n+5$. aeque complete absolvere licet. Numerus $2$ hic vel ad $B$, vel ad $D$ pertinet, perspiciturque facile, in casu priori $\frac12(p-1)$ ad $B$, $\frac12(p+1)$ ad $D$, in casu posteriori autem $\frac12(p-1)$ ad $D$, $\frac12(p+1)$ ad $B$ pertinere. Iam perpendamus, si $\beta$ sit numerus ex $B$ talis, quem sequatur numerus ex $D$, fore etiam numerum $p-\beta-1$ ex $B$ atque $p-\beta$ ex $D$, i. e. numeros illius proprietatis binos associatos semper adesse. Erit itaque illorum multitudo, $(13)$, par, excepto casu, in quo unus eorum sibi ipse associatus est, i. e. ubi $\frac12(p-1)$ ad $B$, $\frac12(p+1)$ ad $D$ pertinet; tunc scilicet $(13)$ impar erit. Hinc colligimus, $(13)$ parem esse, quoties $2$ ad $D$, imparem vero, quoties $2$ ad $B$ pertineat. Sed habemus
\[
16(13)=aa+bb+2a+4b+1
\]

\SourceLeaf{99}%
sive statuendo $a=4q+1$, $b=4r+2$,
\[
(13)=qq+q+rr+2r+1
\]
Erit itaque $(13)$ impar, quoties $r$ par est; contra $(13)$ par erit, quoties $r$ est impar: unde colligimus, $2$ pertinere ad $B$, quoties $b$ sit formae $8m+2$, ad $D$ vero, quoties $b$ sit formae $8m+6$.

Summa harum investigationum ita enunciari potest:

\emph{Numerus $2$ pertinet ad complexum $A,B,C$ vel $D$, prout numerus $\frac12b$ est formae $4m$, $4m+1$, $4m+2$ vel $4m+3$.}

\Article{22}
In \emph{Disquisitionibus Arithmeticis} theoriam generalem divisionis circuli, atque solutionis aequationis $x^p-1=0$ explicavimus, interque alia docuimus, si $\mu$ sit divisor numeri $p-1$, functionem $\frac{x^p-1}{x-1}$ in $\mu$ factores ordinis $\frac{p-1}{\mu}$ resolvi posse adiumento aequationis auxiliaris ordinis $\mu$. Praeter theoriam generalem huius resolutionis simul casus speciales, ubi $\mu=2$ vel $\mu=3$, in illo opere art. 356--358 seorsim consideravimus, aequationemque auxiliarem a priori assignare docuimus, i. e. absque evolutione schematis residuorum minimorum potestatum alicuius radicis primitivae pro modulo $p$. Iam vel nobis non monentibus lectores attenti facile percipient nexum arctissimum casus proximi istius theoriae, puta pro $\mu=4$, cum investigationibus hic in artt. 15--20 explicatis, quarum adiumento ille quoque sine difficultate complete absolvi poterit. Sed hanc tractationem ad aliam occasionem nobis reservamus, ideoque etiam in commentatione praesente disquisitionem in forma pure arithmetica perficere maluimus, theoria aequationis $x^p-1=0$ nullo modo immixta. Contra coronidis loco adhuc quaedam alia theoremata nova pure arithmetica, cum argumento hactenus pertractato arctissime coniuncta, adiiciemus.

\Article{23}
Si potestas $(x^4+1)^{\frac12(p-1)}$ secundum theorema binomiale evolvitur, tres termini aderunt, in quibus exponens ipsius $x$ per $p-1$ divisibilis est, puta
\[
x^{2(p-1)},\quad Px^{p-1}\quad\text{atque }1
\]

\SourceLeaf{100}%
denotando per $P$ coëfficientem medium
\[
\frac{\frac12(p-1)\pdot\frac12(p-3)\pdot\frac12(p-5)\dotsfive\frac14(p+3)}{1\pdot2\pdot3\dotsfive\frac14(p-1)}
\]
Substituendo itaque pro $x$ deinceps numeros $1,2,3\dotsfour p-1$, obtinebimus per lemma art. 19
\[
\Sigma(x^4+1)^{\frac12(p-1)}\equiv-2-P
\]
At perpendendo ea quae in art. 19 exposuimus, insuperque, quod numeri complexuum $A,B,C,D$, ad potestatem exponentis $\frac12(p-1)$ evecti congrui sunt, secundum modulum $p$, numeris $+1,-1,+1,-1$ resp., facile intelligitur fieri
\[
\Sigma(x^4+1)^{\frac12(p-1)}\equiv4(00)-4(01)+4(02)-4(03)
\]
adeoque per schemata in fine artt. 18, 20 tradita
\[
\Sigma(x^4+1)^{\frac12(p-1)}\equiv-2a-2
\]
Comparatio horum duorum valorum suppeditat elegantissimum theorema: scilicet habemus
\[
P\equiv2a\ (\mathrm{mod.}\ p)
\]

Denotando quatuor producta
\[
\begin{array}{l}
1\pdot2\pdot3\mathpunct{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\frac14(p-1)\\
\frac14(p+3)\pdot\frac14(p+7)\pdot\frac14(p+11)\dotsfive\frac12(p-1)\\
\frac12(p+1)\pdot\frac12(p+3)\pdot\frac12(p+5)\dotsfive\frac34(p-1)\\
\frac14(3p+1)\pdot\frac14(3p+5)\pdot\frac14(3p+9)\dotsfive(p-1)
\end{array}
\]
resp. per $q,r,s,t$, theorema praecedens ita exhibitur:
\[
2a\equiv\frac rq\ (\mathrm{mod.}\ p)
\]

Quum quilibet factorum ipsius $q$ complementum suum ad $p$ habeat in $t$, erit $q\equiv t\ (\mathrm{mod.}\ p)$, quoties multitudo factorum par est, i. e. quoties $p$ est formae $8m+1$, contra $q\equiv-t$, quoties multitudo factorum impar est, sive $p$ formae $8m+5$. Perinde in casu priori erit $r\equiv s$, in posteriori $r\equiv-s$. In utroque casu erit $qr\equiv st$, et quum constet, haberi $qrst\equiv-1$, erit $qqrr\equiv-1$,

\SourceLeaf{101}%
adeoque $qr\equiv\pm f\ (\mathrm{mod.}\ p)$. Combinando hanc congruentiam cum theoremate modo invento obtinemus $rr\equiv\pm2af$, et proin, per artt. 19, 20
\[
2b\equiv\pm rr\ (\mathrm{mod.}\ p)\text{*)}
\]
\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotetext{atque $\{(a\mp b)q\}^2\equiv a\equiv\left(\frac{r-qrr}{2}\right)^2$}\endgroup

Valde memorabile est, discerptionem numeri $p$ in duo quadrata per operationes prorsus directas inveniri posse; scilicet radix quadrati imparis erit residuum absolute minimum ipsius $\frac r{2q}$, radix quadrati paris vero residuum absolute minimum ipsius $\frac12rr$ secundum modulum $p$. Expressionem $\frac r{2q}$, cuius valor pro $p=5$ fit $=1$, pro valoribus maioribus ipsius $p$, ita quoque exhibere licet:
\[
\frac{6\pdot10\pdot14\pdot18\dotsfive(p-3)}{2\pdot3\pdot4\pdot5\dotsfive\frac14(p-1)}
\]

Sed quum insuper noverimus, quonam signo affecta prodeat ex hac formula radix quadrati imparis, eo scilicet, ut semper fiat formae $4m+1$, attentione perdignum est, quod simile criterium generale respectu signi radicis quadrati paris hactenus inveniri non potuerit. Quale si quis inveniat, et nobiscum communicet, magnam de nobis gratiam feret. Interim hic adiungere visum est valores numerorum $a,b,f$, quales pro valoribus ipsius $p$ infra $200$ e residuis minimis expressionum $\frac r{2q}$, $\frac12rr$, $qr$ prodeunt.

\SourceLeaf{102}%
\[
\begin{array}{r|r|r|r}
p&a&b&f\\\hline
5&+1&+2&2\\
13&-3&-2&5\\
17&+1&-4&13\\
29&+5&+2&12\\
37&+1&-6&31\\
41&+5&+4&9\\
53&-7&-2&23\\
61&+5&-6&11\\
73&-3&-8&27\\
89&+5&-8&34\\
97&+9&+4&22\\
101&+1&-10&91\\
109&-3&+10&33\\
113&-7&+8&15\\
137&-11&+4&37\\
149&-7&-10&44\\
157&-11&-6&129\\
173&+13&+2&80\\
181&+9&+10&162\\
193&-7&+12&81\\
197&+1&-14&183
\end{array}
\]
\BookRule{.28\linewidth}

\clearpage
\SourceLeaf{103}%
\thispagestyle{empty}
\pdfbookmark[0]{Theoria residuorum biquadraticorum, commentatio secunda}{orig-paper-five-title}\hypertarget{orig-paper-five-title}{}\zlabel{orig-paper-five-title}
\begin{center}
\vspace*{.55in}{\large THEORIA\par}
\bigskip{\Large RESIDUORUM BIQUADRATICORUM\par}
\vspace{.4in}{\large COMMENTATIO SECUNDA\par}
\vspace{.6in}AUCTORE\par
\bigskip{\large CAROLO FRIDERICO GAUSS\par}
\vspace{.35in}{\small SOCIETATI REGIAE TRADITA 1831. APR. 15.\par}
\vspace{.55in}\rule{.9\linewidth}{.3pt}\par
\smallskip{\small Commentationes societatis regiae scientiarum Gottingensis recentiores. Vol. \textsc{vii}.\par}
{\small Gottingae \textsc{mdcccxxxii}.\par}
\smallskip\rule{.9\linewidth}{.3pt}
\end{center}

\clearpage
\SourceLeaf{105}%

\GaussNewcommand{\BookRunningTitle}{Theoria residuorum biquadraticorum}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{orig-paper-five-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\begin{center}
\textbf{THEORIA RESIDUORUM BIQUADRATICORUM.}\par
\bigskip COMMENTATIO SECUNDA.
\end{center}
\BookRule{.16\linewidth}
\Article{24}
In commentatione prima ea, quae ad classificationem biquadraticam numeri $+2$ requiruntur, complete absoluta sunt. Dum scilicet omnes numeros per modulum $p$ (qui supponitur esse numerus primus formae $4n+1$) non divisibiles inter quatuor complexus $A,B,C,D$ distributos concipimus, prout singuli ad potestatem exponentis $\frac14(p-1)$ evecti congrui fiunt secundum modulum $p$ ipsi $+1$, $+f$, $-1$, $-f$, denotante $f$ radicem alterutram congruentiae $ff\equiv-1\ (\mathrm{mod.}\ p)$: invenimus, diiudicationem, cuinam complexui adnumerandus sit numerus $+2$, pendere a discerptione numeri $p$ in duo quadrata, ita quidem, ut si statuatur $p=aa+bb$, denotante $aa$ quadratum impar, $bb$ quadratum par, si porro \emph{signa} ipsorum $a,b$ ita accepta supponantur, ut habeatur $a\equiv1\ (\mathrm{mod.}\ 4)$, $b\equiv af\ (\mathrm{mod.}\ p)$, numerus $+2$ ad complexum $A,B,C,D$ pertinere debeat, prout $\frac12b$ sit formae $4n$, $4n+1$, $4n+2$, $4n+3$ resp.

Sponte quoque hinc demanat regula classificationi numeri $-2$ inserviens. Scilicet quum $-1$ pertineat ad classem $A$ pro valore pari ipsius $\frac12b$, ad classem $C$ vero pro impari: pertinebit, per theorema art. 7, numerus $-2$ ad classem $A,B,C,D$, prout $\frac12b$ est formae $4n$, $4n+3$, $4n+2$, $4n+1$ resp.

Haec theoremata etiam sequenti modo exprimi possunt:

\SourceLeaf{106}%
\begin{center}
\begin{tabular}{c|c|c}
Pertinet&$+2$&$-2$\\\hline
ad complexum&\multicolumn{2}{c}{si $b$, secundum modulum $8$, fit congruus ipsi}\\\hline
$A$&$0$&$0$\\
$B$&$2a$&$6a$\\
$C$&$4a$&$4a$\\
$D$&$6a$&$2a$
\end{tabular}
\end{center}

Facile intelligitur, theoremata sic enunciata haud amplius pendere a conditione $a\equiv1\ (\mathrm{mod.}\ 4)$, sed etiamnum valere, si fuerit $a\equiv3\ (\mathrm{mod.}\ 4)$, dummodo conditio altera, $af\equiv b\ (\mathrm{mod.}\ p)$, conservetur.

Aeque facile perspicitur, summam horum theorematum eleganter contrahi posse in formulam unicam, puta:
\begin{quote}\itshape si $a$ et $b$ positive accipiuntur, semper fit\end{quote}
\[
b^{\frac12ab}\equiv a^{\frac12ab}\,2^{\frac14(p-1)}\ (\mathrm{mod.}\ p)
\]

\Article{25}
Videamus nunc, quatenus inductio classificationem numeri $3$ indigitet. Tabula art. 11 ulterius continuata (semper adoptata radice primitiva minima) monstrat, $+3$ pertinere
\begin{center}ad complexum\end{center}
\[
\begin{array}{r|r|r||r|r|r||r|r|r||r|r|r}
\multicolumn{3}{c||}{A\ \text{pro}}&\multicolumn{3}{c||}{B\ \text{pro}}&\multicolumn{3}{c||}{C\ \text{pro}}&\multicolumn{3}{c}{D\ \text{pro}}\\
p&a&b&p&a&b&p&a&b&p&a&b\\
13&-3&+2&17&+1&-4&37&+1&-6&5&+1&+2\\
109&-3&+10&29&+5&+2&61&+5&-6&41&+5&-4\\
181&+9&+10&53&-7&+2&73&-3&-8&149&-7&+10\\
193&-7&-12&89&+5&-8&97&+9&+4&173&+13&+2\\
229&-15&+2&101&+1&+10&157&-11&-6&&&\\
277&+9&+14&113&-7&-8&241&-15&-4&&&\\
&&&137&-11&-4&&&&&&\\
&&&197&+1&-14&&&&&&\\
&&&233&+13&+8&&&&&&\\
&&&257&+1&-16&&&&&&\\
&&&269&+13&+10&&&&&&\\
&&&281&+5&+16&&&&&&\\
&&&293&+17&+2&&&&&&
\end{array}
\]

\SourceLeaf{107}%
Primo saltem aspectu nexum simplicem inter valores numerorum $a,b$, quibus idem complexus respondet, non animadvertimus. At si perpendimus, diiudicationem similem in theoria residuorum quadraticorum per regulam simpliciorem absolvi respectu numeri $-3$, quam respectu numeri $+3$, spes affulget successus aeque secundi in theoria residuorum biquadraticorum. Invenimus autem, $-3$ pertinere ad complexum
\[
\begin{array}{r|r|r||r|r|r||r|r|r||r|r|r}
\multicolumn{3}{c||}{A\ \text{pro}}&\multicolumn{3}{c||}{B\ \text{pro}}&\multicolumn{3}{c||}{C\ \text{pro}}&\multicolumn{3}{c}{D\ \text{pro}}\\
p&a&b&p&a&b&p&a&b&p&a&b\\
37&+1&-6&5&+1&+2&13&-3&+2&29&+5&+2\\
61&+5&-6&17&+1&-4&73&-3&-8&41&+5&-4\\
157&-11&-6&89&+5&-8&97&+9&+4&53&-7&+2\\
193&-7&-12&113&-7&-8&109&-3&+10&101&+1&+10\\
&&&137&-11&-4&181&+9&+10&197&+1&-14\\
&&&149&-7&+10&229&-15&+2&269&+13&+10\\
&&&173&+13&+2&241&-15&-4&293&+17&+2\\
&&&233&+13&+8&277&+9&+14&&&\\
&&&257&+1&-16&&&&&&\\
&&&281&+5&+16&&&&&&
\end{array}
\]
ubi lex inductionis sponte se offert. Scilicet pertinet $-3$ ad complexum
\[
\begin{array}{ll}
A,&\text{quoties }b\text{ per }3\text{ divisibilis est, sive }b\equiv0\ (\mathrm{mod.}\ 3)\\
B,&\text{quoties }a+b\text{ per }3\text{ est divisibilis, sive }b\equiv2a\ (\mathrm{mod.}\ 3)\\
C,&\text{quoties }a\text{ per }3\text{ est divisibilis, sive }a\equiv0\ (\mathrm{mod.}\ 3)\\
D,&\text{quoties }a-b\text{ per }3\text{ est divisibilis, sive }b\equiv a\ (\mathrm{mod.}\ 3)
\end{array}
\]

\Article{26}
Numerum $+5$ adscribendum invenimus complexui
\[
\begin{array}{ll}
A\text{ pro }p=&101,\ 109,\ 149,\ 181,\ 269\\
B\text{ pro }p=&13,\ 17,\ 73,\ 97,\ 157,\ 193,\ 197,\ 233,\ 277,\ 293\\
C\text{ pro }p=&29,\ 41,\ 61,\ 89,\ 229,\ 241,\ 281\\
D\text{ pro }p=&37,\ 53,\ 113,\ 137,\ 173,\ 257
\end{array}
\]
In considerationem vocatis valoribus numerorum $a,b$ singulis $p$ respondentibus, lex hic aeque facile, ut pro classificatione numeri $-3$, prehenditur. Scilicet incidimus in complexum

\SourceLeaf{108}%
\[
\begin{array}{ll}
A,&\text{quoties }b\equiv0\ (\mathrm{mod.}\ 5)\\
B,&\text{quoties }b\equiv a\\
C,&\text{quoties }a\equiv0\\
D,&\text{quoties }b\equiv4a
\end{array}
\]

Manifestum est, has regulas complecti casus omnes, quum pro $b\equiv2a$, vel $b\equiv3a\ (\mathrm{mod.}\ 5)$, fieret $aa+bb\equiv0$, Q. E. A., quum per hypothesin $p$ sit numerus primus a $5$ diversus.

\Article{27}
Perinde inductio ad numeros $-7$, $-11$, $+13$, $+17$, $-19$, $-23$ applicata satisque producta sequentes regulas indigitat:
\begin{center}Pro numero $-7$\end{center}
\[
\begin{array}{c|l}
A&a\equiv0,\quad\text{vel }b\equiv0\ (\mathrm{mod.}\ 7)\\
B&b\equiv4a,\ \text{vel }b\equiv5a\\
C&b\equiv a,\quad\text{vel }b\equiv6a\\
D&b\equiv2a,\ \text{vel }b\equiv3a
\end{array}
\]

\begin{center}Pro numero $-11$.\end{center}
\[
\begin{array}{c|l}
A&b\equiv0,\ 5a,\ \text{vel }6a\ (\mathrm{mod.}\ 11)\\
B&b\equiv a,\ 3a\text{ vel }4a\\
C&a\equiv0,\ \text{vel }b\equiv2a\text{ vel }9a\\
D&b\equiv7a,\ 8a\text{ vel }10a
\end{array}
\]

\begin{center}Pro numero $+13$.\end{center}
\[
\begin{array}{c|l}
A&b\equiv0,\ 4a,\ 9a\ (\mathrm{mod.}\ 13)\\
B&b\equiv6a,\ 11a,\ 12a\\
C&a\equiv0;\ b\equiv3a,\ 10a\\
D&b\equiv a,\ 2a,\ 7a
\end{array}
\]

\begin{center}Pro numero $+17$.\end{center}
\[
\begin{array}{c|l}
A&a\equiv0;\ b\equiv0,\ a,\ 16a\ (\mathrm{mod.}\ 17)\\
B&b\equiv2a,\ 6a,\ 8a,\ 14a\\
C&b\equiv5a,\ 7a,\ 10a,\ 12a\\
D&b\equiv3a,\ 9a,\ 11a,\ 15a
\end{array}
\]

\SourceLeaf{109}%
\begin{center}Pro numero $-19$.\end{center}
\[
\begin{array}{c|l}
A&b\equiv0,\ 2a,\ 5a,\ 14a,\ 17a\ (\mathrm{mod.}\ 19)\\
B&b\equiv3a,\ 7a,\ 11a,\ 13a,\ 18a\\
C&a\equiv0;\ b\equiv4a,\ 9a,\ 10a,\ 15a\\
D&b\equiv a,\ 6a,\ 8a,\ 12a,\ 16a
\end{array}
\]

\begin{center}Pro numero $-23$.\end{center}
\[
\begin{array}{c|l}
A&a\equiv0;\ b\equiv0,\ 7a,\ 10a,\ 13a,\ 16a\ (\mathrm{mod.}\ 23)\\
B&b\equiv2a,\ 3a,\ 4a,\ 11a,\ 15a,\ 17a\\
C&b\equiv a,\ 5a,\ 9a,\ 14a,\ 18a,\ 22a\\
D&b\equiv6a,\ 8a,\ 12a,\ 19a,\ 20a,\ 21a
\end{array}
\]

\Article{28}
Theoremata specialia hoc modo per inductionem eruta confirmari inveniuntur, quousque haec continuetur, formamque criteriorum pulcherrimam manifestant. Si vero inter se conferuntur, ut conclusiones generales inde petantur, primo statim aspectu se offerunt observationes sequentes.

Criteria diiudicationis, ad quemnam complexum referendus sit numerus primus $\pm q$ (sumendo signum superius vel inferius, prout $q$ est formae $4n+1$ vel $4n+3$), pendent a formis numerorum $a,b$ inter se collatorum respectu moduli $q$. Scilicet

I. quoties $a\equiv0\ (\mathrm{mod.}\ q)$, $\pm q$ pertinet ad complexum determinatum, qui est $A$ pro $q=7,\ 17,\ 23$, nec non $C$ pro $q=3,\ 11,\ 13,\ 19$, unde coniectura oritur, casum priorem generaliter valere, quoties $q$ sit formae $8n\pm1$, posteriorem vero, quoties $q$ sit formae $8n\pm3$. Ceterum complexus $B$ et $D$ iam absque inductione excluduntur pro valore ipsius $a$ per $q$ divisibili, ubi fit $p\equiv bb\ (\mathrm{mod.}\ q)$, i. e. ubi $p$ est residuum quadraticum ipsius $q$, unde per theorema fundamentale $\pm q$ esse debet residuum quadraticum ipsius $p$.

II. Quoties autem $a$ per $q$ non est divisibilis, criterium pendet a valore expressionis $\frac ba\ (\mathrm{mod.}\ q)$. Admittit quidem haec expressio $q$ valores diversos, puta $0,\ 1,\ 2,\ 3\dotsfour q-1$: sed quoties $q$ est formae $4n+1$, excludendi sunt bini valo%
\SourceLeaf{110}%
res expressionis $\surd-1\ (\mathrm{mod.}\ q)$, qui manifesto nequeunt esse valores expressionis $\frac ba\ (\mathrm{mod.}\ q)$, quum $p=aa+bb$ semper supponatur esse numerus primus a $q$ diversus. Quapropter multitudo valorum admissibilium expressionis $\frac ba\ (\mathrm{mod.}\ q)$ est $=q-2$, pro $q\equiv1\ (\mathrm{mod.}\ 4)$, dum manet $=q$ pro $q\equiv3\ (\mathrm{mod.}\ 4)$.

Iam hi valores in quaternas classes distribuuntur, puta, ut quidam, indefinite per $\alpha$ denotandi, respondeant complexui $A$; alii per $\beta$ denotandi complexui $B$; alii $\gamma$ complexui $C$; denique reliqui $\delta$ complexui $D$, ita scilicet, ut $\pm q$ complexui $A,B,C,D$ adscribendus sit, prout habeatur $b\equiv\alpha a$, $b\equiv\beta a$, $b\equiv\gamma a$, $b\equiv\delta a\ (\mathrm{mod.}\ q)$.

At \emph{lex} huius distributionis abstrusior videtur, etiamsi quaedam generalia promte animadvertantur. Multitudo in ternis classibus eadem reperitur, puta $=\frac14(q-1)$ vel $\frac14(q+1)$, dum in una (et quidem in eadem, quae respondet complexui cum criterio $a\equiv0$) unitate minor est, ita ut multitudo omnium criteriorum diversorum respectu singulorum complexuum fiat eadem, puta $=\frac14(q-1)$ vel $\frac14(q+1)$. Porro animadvertimus, $0$ semper in prima classe (inter $\alpha$) reperiri, nec non complementa numerorum $\alpha,\beta,\gamma,\delta$ ad $q$, puta $q-\alpha$, $q-\beta$, $q-\gamma$, $q-\delta$ resp. in classe prima, quarta, tertia, secunda. Denique valores expressionum $\frac1\alpha$, $\frac1\beta$, $\frac1\gamma$, $\frac1\delta\ (\mathrm{mod.}\ q)$ pertinere videmus ad classem primam, quartam, tertiam, secundam, quoties criterium $a\equiv0$ respondet complexui $A$; ad classem tertiam, secundam, primam, quartam resp. autem, quoties criterium $a\equiv0$ refertur ad complexum $C$. Sed ad haec fere limitantur, quae per inductionem assequi licet, nisi audacius ea, quae infra e fontibus genuinis haurientur, anticipare nobis arrogemus.

\Article{29}
Antequam ulterius progrediamur, observare convenit, criteria pro numeris primis (positive sumtis, si sunt formae $4n+1$, negative, si formae $4n+3$) sufficere ad diiudicationem pro omnibus reliquis numeris, si modo theorema art. 7, atque criteria pro $-1$ et $\pm2$ in subsidium vocentur. Ita e. g. si desiderantur criteria pro numero $+3$, criteria in art. 25 prolata, quae referuntur ad $-3$, etiamnum pro $+3$ valebunt, quoties $\frac12b$ est numerus par: contra complexus $A,B,C,D$ cum complexibus $C,D,A,B$ permutandi erunt, quoties $\frac12b$ est impar, unde sequuntur praecepta haecce:

\SourceLeaf{111}%
\begin{center}$+3$ pertinet\end{center}
{\small
\[
\begin{array}{c|l}
\substack{\text{ad}\\\text{complexum}}&\text{si}\\
A&\begin{aligned}b\equiv0\ (\mathrm{mod.}\ 12);\\\text{vel simul }a\equiv0\ (\mathrm{mod.}\ 3),\ b\equiv2\ (\mathrm{mod.}\ 4)\end{aligned}\\
B&b\equiv8a\text{ vel }10a\ (\mathrm{mod.}\ 12)\\
C&\begin{aligned}b\equiv6a\ (\mathrm{mod.}\ 12);\\\text{vel simul }a\equiv0\ (\mathrm{mod.}\ 3),\ b\equiv0\ (\mathrm{mod.}\ 4)\end{aligned}\\
D&b\equiv2a\text{ vel }4a\ (\mathrm{mod.}\ 12)
\end{array}
\]
}

Perinde criteria pro $\pm6$ petuntur e combinatione criteriorum pro $\mp2$ et $-3$; scilicet
\begin{center}$+6$ pertinet\end{center}
{\small
\[
\begin{array}{c|l}
\substack{\text{ad}\\\text{complexum}}&\text{si}\\
A&\begin{aligned}b\equiv0,\quad2a,22a\ (\mathrm{mod.}\ 24);\\\text{vel simul }a\equiv0\ (\mathrm{mod.}\ 3),\ b\equiv4a\ (\mathrm{mod.}\ 8)\end{aligned}\\
B&\begin{aligned}b\equiv4a,\quad6a,\quad8a\ (\mathrm{mod.}\ 24);\\\text{vel simul }a\equiv0\ (\mathrm{mod.}\ 3),\ b\equiv2a\ (\mathrm{mod.}\ 8)\end{aligned}\\
C&\begin{aligned}b\equiv10a,12a,14a\ (\mathrm{mod.}\ 24);\\\text{vel simul }a\equiv0\ (\mathrm{mod.}\ 3),\ b\equiv0\ (\mathrm{mod.}\ 8)\end{aligned}\\
D&\begin{aligned}b\equiv16a,18a,20a\ (\mathrm{mod.}\ 24);\\\text{vel simul }a\equiv0\ (\mathrm{mod.}\ 3),\ b\equiv6a\ (\mathrm{mod.}\ 8)\end{aligned}
\end{array}
\]
}

\begin{center}$-6$ vero\end{center}
{\small
\[
\begin{array}{c|l}
\substack{\text{ad}\\\text{complexum}}&\text{si}\\
A&\begin{aligned}b\equiv0,\quad10a,14a\ (\mathrm{mod.}\ 24);\\\text{vel simul }a\equiv0\ (\mathrm{mod.}\ 3),\ b\equiv4a\ (\mathrm{mod.}\ 8)\end{aligned}\\
B&\begin{aligned}b\equiv4a,\quad8a,18a\ (\mathrm{mod.}\ 24);\\\text{vel simul }a\equiv0\ (\mathrm{mod.}\ 3),\ b\equiv6a\ (\mathrm{mod.}\ 8)\end{aligned}\\
C&\begin{aligned}b\equiv2a,12a,22a\ (\mathrm{mod.}\ 24);\\\text{vel simul }a\equiv0\ (\mathrm{mod.}\ 3),\ b\equiv0\ (\mathrm{mod.}\ 8)\end{aligned}\\
D&\begin{aligned}b\equiv6a,16a,20a\ (\mathrm{mod.}\ 24);\\\text{vel simul }a\equiv0\ (\mathrm{mod.}\ 3),\ b\equiv2a\ (\mathrm{mod.}\ 8)\end{aligned}
\end{array}
\]
}

Simili modo criteria pro numero $+21$ concinnabuntur e criteriis pro $-3$ et $-7$; criteria pro $-105$ e criteriis pro $-1$, $-3$, $+5$, $-7$, etc.

\Article{30}
Amplissimam itaque messem theorematum specialium aperit inductio, theoremati pro numero $2$ affinium: sed desideratur vinculum commune, desiderantur demonstrationes rigorosae, quum methodus, per quam in commentatione prima numerum $2$ absolvimus, ulteriorem applicationem non patiatur. Non desunt quidem methodi diversae, per quas demonstrationibus pro casibus particularibus potiri liceret, iis potissimum, qui distributionem residuorum quadraticorum inter complexus $A,C$ spectant, quibus tamen non immoramur, quum theoria genera%
\SourceLeaf{112}%
lis \emph{omnes} casus complectens in votis esse debeat. Cui rei quum inde ab anno $1805$ meditationes nostras dicare coepissemus, mox certiores facti sumus, fontem genuinum theoriae generalis in campo arithmeticae promoto quaerendum esse, uti iam in art. 1 addigitavimus.

Quemadmodum scilicet arithmetica sublimior in quaestionibus hactenus pertractatis inter solos numeros integros reales versatur, ita theoremata circa residua biquadratica tunc tantum in summa simplicitate ac genuina venustate resplendent, quando campus arithmeticae ad quantitates \emph{imaginarias} extenditur, ita ut absque restrictione ipsius obiectum constituant numeri formae $a+bi$, denotantibus $i$ pro more quantitatem imaginariam $\surd-1$, atque $a,b$ indefinite omnes numeros reales integros inter $-\infty$ et $+\infty$. Tales numeros vocabimus \emph{numeros integros complexos}, ita quidem, ut reales complexis non opponantur, sed tamquam species sub his contineri censeantur. Commentatio praesens tum doctrinam elementarem de numeris complexis, tum prima initia theoriae residuorum biquadraticorum sistet, quam ab omni parte perfectam reddere in continuatione subsequente suscipiemus\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Obiter saltem hic adhuc monere convenit, campum ita definitum imprimis theoriae residuorum biquadraticorum accommodatum esse. Theoria residuorum cubicorum simili modo superstruenda est considerationi numerorum formae $a+bh$, ubi $h$ est radix imaginaria aequationis $h^3-1=0$, puta $h=-\frac12+\surd\frac34\pdot i$; et perinde theoria residuorum potestatum altiorum introductionem aliarum quantitatum imaginariarum postulabit.}\endgroup.

\Article{31}
Ante omnia quasdam denominationes praemittimus, per quarum introductionem brevitati et perspicuitati consuletur.

Campus numerorum complexorum $a+bi$ continet
\begin{list}{}{\setlength{\leftmargin}{1.6em}\setlength{\labelwidth}{1.4em}\setlength{\labelsep}{.2em}}
\item[I.] numeros reales, ubi $b=0$, et, inter hos, pro indole ipsius $a$
\begin{list}{}{\setlength{\leftmargin}{1.7em}\setlength{\labelwidth}{1.5em}\setlength{\labelsep}{.2em}}
\item[1)] cifram
\item[2)] numeros positivos
\item[3)] numeros negativos
\end{list}
\item[II.] numeros imaginarios, ubi $b$ cifrae inaequalis. Hic iterum distinguuntur
\begin{list}{}{\setlength{\leftmargin}{1.7em}\setlength{\labelwidth}{1.5em}\setlength{\labelsep}{.2em}}
\item[1)] numeri imaginarii absque parte reali, i. e. ubi $a=0$
\item[2)] numeri imaginarii cum parte reali, ubi neque $b$ neque $a=0$.
\end{list}
\end{list}
Priores si placet numeri imaginarii puri, posteriores numeri imaginarii mixti vocari possunt.

\SourceLeaf{113}%
Unitatibus in hac doctrina utimur quaternis, $+1$, $-1$, $+i$, $-i$, quae simpliciter positiva, negativa, positiva imaginaria, negativa imaginaria audient.

Producta terna cuiuslibet numeri complexi per $-1$, $+i$, $-i$ illius \emph{socios} vel \emph{numeros illi associatos} appellabimus. Excepta itaque cifra (quae sibi ipsa associata est), semper quaterni numeri \emph{inaequales} associati sunt.

Contra numero complexo \emph{coniunctum} vocamus eum, qui per permutationem ipsius $i$ cum $-i$ inde oritur. Inter numeros imaginarios itaque bini \emph{inaequales} semper coniuncti sunt, dum numeri reales sibi ipsi sunt coniuncti, siquidem denominationem ad hos extendere placet.

Productum numeri complexi per numerum ipsi coniunctum utriusque \emph{normam} vocamus. Pro norma itaque numeri realis, ipsius quadratum habendum est.

Generaliter octonos numeros nexos habemus, puta
\[
\begin{array}{r|r}
a+bi&a-bi\\
-b+ai&-b-ai\\
-a-bi&-a+bi\\
b-ai&b+ai
\end{array}
\]
ubi duas quaterniones numerorum associatorum, quatuor biniones coniunctorum conspicimus, omniumque norma communis est $aa+bb$. Sed octo numeri ad quatuor inaequales reducuntur, quoties vel $a=\pm b$, vel alteruter numerorum $a,b=0$.

E definitionibus allatis protinus demanant sequentia:

Producto duorum numerorum complexorum coniunctum est productum e numeris, qui illis coniuncti sunt.

Idem valet de producto e pluribus factoribus, nec non de quotientibus.

Norma producti e duobus numeris complexis aequalis est producto ex horum normis.

Hoc quoque theorema extenditur ad producta e quotcunque factoribus et ad quotientes.

Cuiusvis numeri complexi (excipiendo cifram, quod plerumque abhinc tacite subintelligemus) norma est numerus \emph{positivus}.

Ceterum nihil obstat, quominus definitiones nostrae ad valores fractos vel adeo irrationales ipsorum $a,b$ extendantur; sed $a+bi$ tunc tantum numerus complexus integer audiet, quando \emph{uterque} $a,b$ est integer; atque tunc tantum rationalis, quando \emph{uterque} $a,b$ rationalis est.

\SourceLeaf{114}%
\Article{32}
Algorithmus operationum arithmeticarum circa numeros complexos vulgo notus est: divisio, per introductionem normae, ad multiplicationem reducitur, quum habeatur
\[
\frac{a+bi}{c+di}=(a+bi)\pdot\frac{c-di}{cc+dd}=\frac{ac+bd}{cc+dd}+\frac{bc-ad}{cc+dd}\pdot i
\]

Extractio radicis quadratae perficitur adiumento formulae
\[
\surd(a+bi)=\pm\left(\surd\frac{\surd(aa+bb)+a}{2}+i\surd\frac{\surd(aa+bb)-a}{2}\right)
\]
si $b$ est numerus positivus, vel huius
\[
\surd(a+bi)=\pm\left(\surd\frac{\surd(aa+bb)+a}{2}-i\surd\frac{\surd(aa+bb)-a}{2}\right)
\]
si $b$ est numerus negativus. Usui transformationis quantitatis complexae $a+bi$ in $r(\cos\varphi+i\sin\varphi)$ ad calculos facilitandos, non opus est hic immorari.

\Article{33}
Numerum integrum complexum, qui in factores duos ab unitatibus diversos\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{sive, quod idem est, tales, quorum normae unitate sint maiores.}\endgroup\ resolvi potest, vocamus numerum complexum compositum; contra numerus primus complexus dicetur, qui talem resolutionem in factores non admittit. Hinc statim patet, quemvis numerum compositum realem etiam esse compositum complexum. At numerus primus realis poterit esse numerus complexus compositus, et quidem hoc valebit de numero $2$ atque de omnibus numeris primis realibus positivis formae $4n+1$ (excepto numero $1$), quippe quos in bina quadrata positiva decomponi posse constat; puta, fit $2=(1+i)(1-i)$, $5=(1+2i)(1-2i)$, $13=(3+2i)(3-2i)$, $17=(1+4i)(1-4i)$ etc.

Contra numeri primi reales positivi formae $4n+3$ semper sunt numeri primi complexi. Si enim talis numerus $q$ esset $=(a+bi)(\alpha+\beta i)$, foret etiam $q=(a-bi)(\alpha-\beta i)$, adeoque $qq=(aa+bb)(\alpha\alpha+\beta\beta)$: at $qq$ unico tantum modo in factores positivos unitate maiores resolvi potest, puta in $q\times q$, unde esse debere $q=aa+bb=\alpha\alpha+\beta\beta$, Q. E. A.; quum summa duorum quadratorum nequeat esse formae $4n+3$.

\SourceLeaf{115}%
Numeri reales negativi manifesto easdem denominationes servant, quas positivi, idemque valet de numeris imaginariis puris.

Superest itaque, ut inter numeros imaginarios mixtos, compositos a primis dignoscere doceamus, quod fit per sequens

\textsc{Theorema.}\quad\emph{Quivis numerus integer imaginarius mixtus $a+bi$ est vel numerus primus complexus, vel numerus compositus, prout ipsius norma est vel numerus primus realis, vel numerus compositus.}

\emph{Dem.} I. Quoniam numeri complexi compositi norma semper est numerus compositus, patet, numerum complexum, cuius norma sit numerus primus realis, necessario esse debere numerum primum complexum. Q. E. P.

II. Si vero norma $aa+bb$ est numerus compositus, sit $p$ numerus primus positivus realis illam metiens. Duo iam casus distinguendi sunt.

1) Si $p$ est formae $4n+3$, constat, $aa+bb$ per $p$ divisibilem esse non posse, nisi $p$ simul metiatur ipsos $a,b$, unde $a+bi$ erit numerus compositus.

2) Si $p$ non est formae $4n+3$, certo in duo quadrata decomponi poterit: statuemus itaque $p=\alpha\alpha+\beta\beta$. Quum fiat
\[
(a\alpha+b\beta)(a\alpha-b\beta)=aa(\alpha\alpha+\beta\beta)-\beta\beta(aa+bb)
\]
adeoque per $p$ divisibilis, $p$ certo alterutrum factorem $a\alpha+b\beta$, $a\alpha-b\beta$ metietur, et quum insuper fiat
\[
(a\alpha+b\beta)^2+(b\alpha-a\beta)^2=(a\alpha-b\beta)^2+(b\alpha+a\beta)^2=(aa+bb)(\alpha\alpha+\beta\beta)
\]
adeoque per $pp$ divisibilis, patet, in casu priori etiam $b\alpha-a\beta$, in posteriori $b\alpha+a\beta$ per $p$ divisibilem esse debere. Quare in casu priori
\[
\frac{a+bi}{\alpha+\beta i}=\frac{a\alpha+b\beta}{p}+\frac{b\alpha-a\beta}{p}\pdot i
\]
erit numerus integer complexus, in posteriori autem
\[
\frac{a+bi}{\alpha-\beta i}=\frac{a\alpha-b\beta}{p}+\frac{b\alpha+a\beta}{p}\pdot i
\]
integer erit. Quum itaque numerus propositus vel per $\alpha+\beta i$ vel per $\alpha-\beta i$ divisibilis sit, quotientisque norma $=\frac{aa+bb}{p}$ per hyp. ab unitate diversa fiat, patet, $a+bi$ in utroque casu esse numerum complexum compositum. Q. E. S.

\SourceLeaf{116}%
\Article{34}
Totum itaque ambitum numerorum primorum complexorum exhauriunt quatuor species sequentes:

\begin{list}{}{\setlength{\leftmargin}{1.7em}\setlength{\labelwidth}{1.5em}\setlength{\labelsep}{.2em}}
\item[1)] quatuor unitates, $1,+i,-1,-i$, quas tamen, dum de numeris primis agemus, plerumque tacite subintelligemus exclusas.
\item[2)] numerus $1+i$ cum tribus sociis $-1+i$, $-1-i$, $1-i$.
\item[3)] numeri primi reales positivi formae $4n+3$ cum ternis sociis.
\item[4)] numeri complexi, quorum normae sunt numeri primi reales formae $4n+1$ unitate maiores, et quidem cuivis normae tali datae semper octoni numeri primi complexi et non plures respondebunt, quum talis norma unico tantum modo in bina quadrata decomponi possit.
\end{list}

\Article{35}
Quemadmodum numeri integri reales in pares et impares distribuuntur, atque illi iterum in pariter pares et impariter pares, ita inter numeros complexos distinctio aeque essentialis se offert: sunt scilicet

vel per $1+i$ non divisibiles, puta numeri $a+bi$, ubi alter numerorum $a,b$ est impar, alter par;

vel per $1+i$ neque vero per $2$ divisibiles, quoties uterque $a,b$ est impar;

vel per $2$ divisibiles, quoties uterque $a,b$ est par.

Numeri primae classis commode dici possunt \emph{numeri complexi impares}, secundae \emph{semipares}, tertiae \emph{pares}.

Productum e pluribus factoribus complexis semper impar erit, quoties omnes factores sunt impares; semipar, quoties unus factor est semipar, reliqui impares; par autem, quoties inter factores vel saltem duo semipares inveniuntur, vel saltem unus par.

Norma cuiusvis numeri complexi imparis est formae $4n+1$; norma numeri semiparis est formae $8n+2$; denique norma numeri paris est productum numeri formae $4n+1$ in numerum $4$ vel altiorem binarii potestatem.

\Article{36}
Quum nexus inter quaternos numeros complexos socios analogus sit nexui inter binos numeros reales oppositos (i. e. absolute aequales signisque oppositis affectos), atque ex his vulgo positivus tamquam primarius merito considerari soleat:
\SourceLeaf{117}%
quaestio oritur, num similis distinctio inter quaternos numeros complexos socios stabiliri possit, et pro utili haberi debeat. Ad quam decidendam perpendere oportet, principium distinctionis ita comparatum esse debere, ut productum duorum numerorum, qui inter socios suos pro primariis valent, semper fiat numerus primarius inter socios suos. At mox certiores fimus, tale principium omnino non dari, nisi distinctio ad numeros integros restringatur: quinadeo distinctio \emph{utilis} ad numeros impares limitanda erit. Pro his vero finis propositus duplici modo attingi potest. Scilicet

I. Productum duorum numerorum $a+bi,a^{\prime}+b^{\prime}i$ ita comparatorum, ut $a,a^{\prime}$ sint formae $4n+1$, atque $b,b^{\prime}$ pares, eadem proprietate gaudebit, ut pars realis fiat $\equiv1\ (\mathrm{mod.}\ 4)$, atque pars imaginaria par. Et facile perspicitur, inter quaternos numeros impares associatos unum solum sub illa forma contentum esse.

II. Si numerus $a+bi$ ita comparatus est, ut $a-1$ et $b$ vel simul pariter pares sint, vel simul impariter pares, eius productum per numerum complexum eiusdem formae eadem forma gaudebit, facileque perspicitur, e quaternis numeris imparibus associatis unum solum sub hac forma contineri.

Ex his duobus principiis aeque fere idoneis posterius adoptabimus, scilicet inter quaternos numeros complexos impares associatos eum pro primario habebimus, qui secundum modulum $2+2i$ unitati positivae fit congruus: hoc pacto plura insignia theoremata maiori concinnitate enunciare licebit. Ita e. g. sunt numeri primi complexi primarii $-1+2i$, $-1-2i$, $+3+2i$, $+3-2i$, $+1+4i$, $+1-4i$ etc., nec non reales $-3$, $-7$, $-11$, $-19$ etc. manifesto semper signo negativo afficiendi. Numero complexo impari primario coniunctus quoque primarius erit.

Pro numeris semiparibus et paribus in genere similis distinctio nimis arbitraria parumque utilis foret. E numeris primis associatis $1+i$, $1-i$, $-1+i$, $-1-i$ unum quidem prae reliquis pro primario eligere possumus, sed ad compositos talem distinctionem non extendemus.

\Article{37}
Si inter factores numeri complexi compositi inveniuntur tales, qui ipsi sunt compositi, atque hi iterum in factores suos resolvuntur, manifesto tandem ad factores primos delabimur, i. e. quivis numerus compositus in factores primos resolubilis est. Inter quos si qui non primarii reperiuntur, singulorum loco substitua%
\SourceLeaf{118}%
tur productum primarii associati per $i,-1$ vel $-i$. Hoc pacto patet, quemvis numerum complexum compositum $M$ reduci posse ad formam
\[
M=i^\mu A^\alpha B^\beta C^\gamma\dotsfour
\]
ita ut $A,B,C$ etc. sint numeri primi complexi primarii inaequales, atque $\mu=0,1,2$ vel $3$. Circa hanc resolutionem theorema se offert, unico tantum modo eam fieri posse, quod theorema obiter quidem consideratum per se manifestum videri posset, sed utique demonstratione eget. Ad quam sternit viam sequens

\textsc{Theorema.}\quad\emph{Productum $M=A^\alpha B^\beta C^\gamma\dotsfour$, denotantibus $A,B,C$ etc. numeros primos complexos primarios diversos, divisibile esse nequit per ullum numerum primum complexum primarium, qui inter $A,B,C$ etc. non reperitur.}

\emph{Dem.} Sit $P$ numerus primus complexus primarius inter $A,B,C$ etc. non contentus, sintque $p,a,b,c$ etc. normae numerorum $P,A,B,C$ etc. Hinc facile colligitur, normam numeri $M$ fore $=a^\alpha b^\beta c^\gamma$ etc., unde hic numerus, si $M$ per $P$ divisibilis esset, per $p$ divisibilis esse deberet. Quum singulae normae sint vel numeri primi reales (e serie $2,5,13,17$ etc.), vel numerorum primorum realium quadrata (e serie $9,49,121$ etc.), sponte patet, illud evenire non posse, nisi $p$ cum aliqua norma $a,b,c$ etc. identica fiat: supponemus itaque $p=a$. At quum $P,A$ per hyp. sint numeri primi complexi primarii non identici, facile perspicitur, haec simul consistere non posse, nisi $P,A$ sint numeri complexi imaginarii coniuncti, et proin $p=a$ numerus primus realis impar, (non quadratum numeri primi): supponemus itaque $A=k+li$, $P=k-li$. Hinc (extendendo notionem et signum congruentiae ad numeros integros complexos) erit $A\equiv2k\ (\mathrm{mod.}\ P)$, unde facile colligitur
\[
M\equiv2^\alpha k^\alpha B^\beta C^\gamma\dotsfour\ (\mathrm{mod.}\ P)
\]
Quapropter dum $M$ per $P$ divisibilis supponitur, erit etiam
\[
2^\alpha k^\alpha B^\beta C^\gamma\dotsfour
\]
per $P$ divisibilis, adeoque norma huius numeri, quae fit
\[
=2^{2\alpha}k^{2\alpha}b^\beta c^\gamma\dotsfour
\]
divisibilis per $p$. At quum $2$ et $k$ per $p$ certo non sint divisibiles, hinc sequi%
\SourceLeaf{119}%
tur, $p$ cum aliquo numerorum $b,c$ etc. identicum esse debere: sit e. g. $p=b$. Hinc vero concludimus, esse vel $B=k+li$, vel $B=k-li$, i. e. vel $B=A$, vel $B=P$, utrumque contra hyp.

Ex hoc theoremate alterum, quod resolutio in factores primos unico tantum modo perfici potest, facillime derivatur, et quidem per ratiocinia iis, quibus in \emph{Disquisitionibus Arithmeticis} pro numeris realibus usi sumus (art. 16), prorsus analoga: quapropter illis hic immorari superfluum foret.

\Article{38}
Progredimur iam ad congruentiam numerorum secundum modulos complexos. Sed in limine huius disquisitionis convenit indicare, quomodo ditio quantitatum complexarum intuitui subiici possit.

Sicuti omnis quantitas realis per partem rectae utrinque infinitae ab initio arbitrario sumendam, et secundum segmentum arbitrarium pro unitate acceptum aestimandam exprimi, adeoque per punctum alterum repraesentari potest, ita ut puncta ab altera initii plaga quantitates positivas, ab altera negativas repraesentent: ita quaevis quantitas complexa repraesentari poterit per aliquod punctum in plano infinito, in quo recta determinata ad quantitates reales refertur, scilicet quantitas complexa $x+iy$ per punctum, cuius abscissa $=x$, ordinata (ab altera lineae abscissarum plaga positive, ab altera negative sumta) $=y$. Hoc pacto dici potest, quamlibet quantitatem complexam mensurare inaequalitatem inter situm puncti ad quod refertur atque situm puncti initialis, denotante unitate positiva deflexum arbitrarium determinatum versus directionem arbitrariam determinatam; unitate negativa deflexum aeque magnum versus directionem oppositam; denique unitatibus imaginariis deflexus aeque magnos versus duas directiones laterales normales.

Hoc modo metaphysica quantitatum, quas imaginarias dicimus, insigniter illustratur. Si punctum initiale per $(0)$ denotatur, atque duae quantitates complexae $m,m^{\prime}$ ad puncta $M,M^{\prime}$ referuntur, quorum situm relative ad $(0)$ exprimunt, differentia $m-m^{\prime}$ nihil aliud erit nisi situs puncti $M$ relative ad punctum $M^{\prime}$: contra, producto $mm^{\prime}$ repraesentante situm puncti $N$ relative ad $(0)$, facile perspicies, hunc situm perinde determinari per situm puncti $M$ ad $(0)$, ut situs puncti $M^{\prime}$ determinatur per situm puncti cui respondet unitas positiva, ita ut haud inepte dicas, situs punctorum respondentium quantitatibus complexis $mm^{\prime}$
\SourceLeaf{120}%
$m,m^{\prime},1$ formare \emph{proportionem}. Sed uberiorem huius rei tractationem ad aliam occasionem nobis reservamus. Difficultates, quibus theoria quantitatum imaginariarum involuta putatur, ad magnam partem a denominationibus parum idoneis originem traxerunt (quum adeo quidam usi sint nomine absono quantitatum impossibilium), Si, a conceptibus, quos offerunt varietates duarum dimensionum, (quales in maxima puritate conspiciuntur in intuitionibus spatii) profecti, quantitates positivas directas, negativas inversas, imaginarias laterales nuncupavissemus, pro tricis simplicitas, pro caligine claritas successisset.

\Article{39}
Quae in art. praec. prolata sunt, ad quantitates complexas continuas referuntur: in arithmetica, quae tantummodo circa numeros integros versatur, schema numerorum complexorum erit systema punctorum aequidistantium et in rectis aequidistantibus ita dispositorum, ut planum infinitum in infinite multa quadrata aequalia dispertiant. Omnes numeri per numerum complexum datum $a+bi=m$ divisibiles item infinite multa quadrata formabunt, quorum latera $=\surd(aa+bb)$ sive areae $=aa+bb$; quadrata posteriora ad priora inclinata erunt, quoties quidem neuter numerorum $a,b$ est $=0$. Cuivis numero per modulum $m$ non divisibili respondebit punctum vel intra tale quadratum situm vel in latere duobus quadratis contiguo; posterior tamen casus locum habere nequit, nisi $a,b$ divisorem communem habent: porro patet, numeros secundum modulum $m$ congruos in quadratis suis locos congruentes occupare. Hinc facile concluditur, si colligantur omnes numeri intra quadratum determinatum siti, nec non omnes qui forte in duobus eius lateribus non oppositis iaceant, denique his adscribatur numerus per $m$ divisibilis, haberi systema completum residuorum incongruorum secundum modulum $m$, i. e. quemvis integrum alicui ex illis et quidem unico tantum congruum esse debere. Nec difficile foret ostendere, horum residuorum multitudinem aequalem esse moduli normae, puta $=aa+bb$. Sed consultum videtur, hoc gravissimum theorema alio modo pure arithmetico demonstrare.

\Article{40}
\textsc{Theorema.}\quad\emph{Secundum modulum complexum datum $m=a+bi$, cuius norma $aa+bb=p$, et pro quo $a,b$ sunt numeri inter se primi, quilibet integer complexus congruus erit alicui residuo e serie $0,1,2,3\dotsfour p-1$, et non pluribus.}

\SourceLeaf{121}%
\emph{Demonstr.} I. Sint $\alpha,\beta$ integri tales qui faciant $\alpha a+\beta b=1$, unde erit
\[
i=\alpha b-\beta a+m(\beta+\alpha i)
\]
Proposito itaque numero integro complexo $A+Bi$, habebimus
\[
A+Bi=A+(\alpha b-\beta a)B+m(\beta B+\alpha Bi)
\]
Quare denotando per $h$ residuum minimum positivum numeri $A+(\alpha b-\beta a)B$ secundum modulum $p$, statuendoque
\[
A+(\alpha b-\beta a)B=h+kp=h+m(ak-bki)
\]
erit
\[
A+Bi=h+m(\beta B+ak+(\alpha B-bk)i)
\]
sive
\[
A+Bi\equiv h(\mathrm{mod.}\ m).\qquad\text{Q. E. P.}
\]

II. Quoties eidem numero complexo duo numeri reales $h,h^{\prime}$ secundum modulum $m$ congrui sunt, etiam inter se congrui erunt. Statuamus itaque $h-h^{\prime}=m(c+di)$, unde fit
\[
(h-h^{\prime})(a-bi)=p(c+di)
\]
adeoque
\[
(h-h^{\prime})a=pc,\quad(h-h^{\prime})b=-pd
\]
nec non, propter $a\alpha+b\beta=1$,
\[
h-h^{\prime}=p(c\alpha-d\beta),\ \text{i. e.}\ h\equiv h^{\prime}(\mathrm{mod.}\ p)
\]
Quapropter $h$ et $h^{\prime}$, siquidem sunt inaequales, ambo simul in complexu numerorum $0,1,2,3\dotsfour p-1$ contenti esse nequeunt. Q. E. S.

\Article{41}
\textsc{Theorema.}\quad\emph{Secundum modulum complexum $m=.\,a+bi$, cuius norma $aa+bb=p$, et pro quo $a,b$ non sunt inter se primi, sed divisorem communem maximum $\lambda$ habent (quem positive acceptum supponimus), quilibet numerus complexus congruus est residuo $x+yi$ tali, ut $x$ sit aliquis numerorum $0,1,2,3\dotsfour\frac p\lambda-1$, atque $y$ aliquis horum $0,1,2,3\dotsfour\lambda-1$, et quidem unico tantum inter omnia $p$ residua, quae tali forma gaudent.}

\SourceLeaf{122}%
\emph{Demonstr.} I. Accipiendo integros $\alpha,\beta$ ita, ut fiat $\alpha a+\beta b=\lambda$, erit $\lambda i=\alpha b-\beta a+m(\beta+\alpha i)$. Iam sit $A+Bi$ numerus complexus propositus, $y$ residuum minimum positivum ipsius $B$ secundum modulum $\lambda$, atque $x$ residuum minimum positivum ipsius $A+(\alpha b-\beta a)\pdot\frac{B-y}{\lambda}$ secundum modulum $\frac p\lambda$, statuaturque
\[
A+(\alpha b-\beta a)\pdot\frac{B-y}{\lambda}=x+\frac p\lambda\pdot k
\]
Hinc erit
\[
\begin{aligned}
A+Bi-(x+yi)&=\frac p\lambda\pdot k+(B-y)i-(\alpha b-\beta a)\frac{B-y}{\lambda}\\
&=\frac p\lambda\pdot k+\frac{B-y}{\lambda}\pdot m(\beta+\alpha i)\\
&=\left(\frac a\lambda-\frac b\lambda\pdot i\right)km+\frac{B-y}{\lambda}(\beta+\alpha i)m
\end{aligned}
\]
i. e. per $m$ divisibilis, sive $A+Bi\equiv x+yi(\mathrm{mod.}\ m)$ Q. E. P.

II. Supponamus, secundum modulum $m$ eidem numero complexo congruos esse duos numeros $x+yi,x^{\prime}+y^{\prime}i$, qui proin etiam inter se congrui erunt secundum modulum $m$. A potiori itaque secundum modulum $\lambda$ congrui erunt, adeoque $y\equiv y^{\prime}(\mathrm{mod.}\lambda)$. Quodsi igitur uterque $y,y^{\prime}$ inter numeros $0,1,2,3\dotsfour\lambda-1$ contentus esse supponitur, necessario debet esse $y=y^{\prime}$. Hoc pacto vero etiam fiet $x\equiv x^{\prime}(\mathrm{mod.}\ m)$, i. e. $x-x^{\prime}$ per $m$, adeoque $\frac{x-x^{\prime}}\lambda$ integer per $\frac a\lambda+\frac b\lambda\pdot i$ divisibilis, sive
\[
\frac{x-x^{\prime}}\lambda\equiv0\left(\mathrm{mod.}\frac a\lambda+\frac b\lambda\pdot i\right)
\]
Hinc autem, quum $\frac a\lambda,\frac b\lambda$ sint numeri inter se primi, concluditur per partem secundam theorematis art. praec., $\frac{x-x^{\prime}}\lambda$ etiam per normam numeri $\frac a\lambda+\frac b\lambda\pdot i$, i. e. per numerum $\frac p{\lambda\lambda}$ divisibilem fore, adeoque $x-x^{\prime}$ per $\frac p\lambda$. Quapropter si etiam uterque $x,x^{\prime}$ in complexu numerorum $0,1,2,3\dotsfour\frac p\lambda-1$ contentus esse supponitur, necessario erit $x=x^{\prime}$, sive residua $x+yi,x^{\prime}+y^{\prime}i$ identica. Q. E. S.

Ceterum sponte patet, huc quoque referendum esse casum, ubi modulus est numerus realis, puta $b=0$, et proin $\lambda=\pm a$, nec non eum, ubi modulus est numerus pure imaginarius, puta $a=0$, et proin $\lambda=\pm b$. In utroque casu habetur $\frac p\lambda=\lambda$.

\SourceLeaf{123}%
\Article{42}
Referendo itaque omnes numeros complexos secundum modulum datum inter se congruos ad eandem classem, incongruos ad diversas, omnino aderunt $p$ classes totum numerorum integrorum ambitum exhaurientes, denotante $p$ normam moduli. Complexus totidem numerorum e singulis classibus desumtorum exhibebit systema completum residuorum incongruorum, quale in artt. 40, 41 assignavimus. Et in hocce quidem systemate electio residuorum classes suas quasi repraesentantium innixa erat principio ei, ut in quavis classe adoptaretur residuum $x+yi$ tale, pro quo $y$ habeat valorem minimum, atque inter omnia, quibus idem valor minimus ipsius $y$ inest, id, pro quo valor ipsius $x$ est minimus, exclusis valoribus negativis tum pro $x$ tum pro $y$. Sed ad alia proposita aliis principiis uti conveniet, imprimisque notandus est modus is, ubi residua talia adoptantur, quae per modulum divisa offerunt quotientes simplicissimos. Manifesto si $\alpha+\beta i,\alpha^{\prime}+\beta^{\prime}i,\alpha^{\prime\prime}+\beta^{\prime\prime}i$ etc. sunt quotientes e divisione numerorum congruorum per modulum oriundi, differentiae tum quantitatum $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$ etc. inter se erunt numeri integri, tum differentiae inter quantitates $\beta,\beta^{\prime},\beta^{\prime\prime}$ etc., patetque, semper adesse residuum unum, pro quo $\alpha$ et $\beta$ iaceant inter limites $0$ et $1$, limite priori incluso, posteriori excluso: tale residuum simpliciter vocamus residuum minimum. Si magis placet, loco illorum limitum etiam hi adoptari possunt $-\frac12$ et $+\frac12$ (altero admisso, altero excluso): residuum tali limitationi respondens \emph{absolute minimum} dicemus.

Circa\textperiodcentered haec residua minima offerunt se problemata sequentia.

\Article{43}
Residuum minimum numeri complexi dati $A+Bi$ secundum modulum $a+bi$, cuius norma $=p$, invenitur sequenti modo. Si $x+yi$ est residuum minimum quaesitum, erit $(x+yi)(a-bi)$ residuum minimum producti $(A+Bi)(a-bi)$ secundum modulum $(a+bi)(a-bi)$, i. e. secundum modulum $p$. Statuendo itaque
\[
aA+bB=Fp+f,\quad aB-bA=Gp+g
\]
ita ut $f,g$ sint residua minima numerorum $aA+bB,aB-bA$, secundum modulum $p$, erit
\SourceLeaf{124}%
\[
x+yi=\frac{f+gi}{a-bi}
\]
sive
\[
\begin{aligned}
x&=\frac{af-bg}{p}=A-aF+bG\\
y&=\frac{ag+bf}{p}=B-aG-bF
\end{aligned}
\]
Manifesto residua minima $f,g$ vel inter limites $0$ et $p-1$, vel inter hos $-\frac12p$ et $+\frac12p$ accipi debent, prout numeri complexi vel residuum simpliciter minimum vel absolute minimum desideratur.

\Article{44}
Constructio systematis completi residuorum minimorum pro modulo dato pluribus modis effici potest. Methodus prima ita procedit, ut primo determinentur limites, intra quos termini reales iacere debent, ac dein pro singulis valoribus intra hos limites sitis assignentur limites partium imaginariarum. Criterium generale residui minimi $x+yi$ pro modulo $a+bi$ in eo consistit, ut tum $ax+by=\xi$, tum $ay-bx=\eta$ iaceat inter limites $0$ et $aa+bb$, quoties de residuis simpliciter minimis agitur, vel inter limites $-\frac12(aa+bb)$ et $+\frac12(aa+bb)$, quoties residua absolute minima desiderantur, limite altero excluso. Regulae speciales distinctionem casuum, quos varietas signorum numerorum $a,b$ affert, requirerent, cui tamen evolvendae, quum nulli difficultati obnoxia sit, hic immorari supersedemus: sufficiat, methodi indolem per unicum exemplum exposuisse.

Pro modulo $5+2i$ residua simpliciter minima $x+yi$ ita comparata esse debent, ut tum $5x+2y=\xi$, tum $5y-2x=\eta$ aequetur alicui numerorum $0,1,2,3\dotsfour28$. Aequatio $29x=5\xi-2\eta$ ostendit, valores positivos ipsius $x$ maiores esse non posse quam $\frac{5\pdot28}{29}$, negativos abstrahendo a signo non maiores quam $\frac{2\pdot28}{29}$. Omnes itaque valores admissibiles ipsius $x$ erunt $-1,0,1,2,3,4$. Pro $x=-1$ debet esse $2y$ aequalis alicui numerorum $5,6,7\dotsfour33$, atque $5y$ alicui horum $-2,-1,0,1\dotsfour26$; hinc valor minimus ipsius $y$ est $+3$, maximus $+5$. Tractando perinde valores reliquos ipsius $x$, oritur sequens schema omnium residuorum minimorum:

\SourceLeaf{125}%
\[
\begin{array}{r|l}
x&y\\\hline
-1&3,4,5\\
0&0,1,2,3,4,5\\
+1&1,2,3\pdot4,5\pdot6\\
+2&1,2,3,4,5,6\\
+3&2,3,4\pdot5,6\\
+4&2,3,4
\end{array}
\]

Simili modo pro residuis absolute minimis, $\xi$ et $\eta$ alicui numerorum $-14,-13,-12\dotsfour+14$ aequales esse debent; hinc $29x$ nequit esse extra limites $-7\pdot14$ et $+7\pdot14$, adeoque $x$ alicui numerorum $-3,-2,-1,0,1,2,3$ aequalis esse debet. Pro $x=-3$ erit $2y=\xi-5x=\xi+15$ alicui numerorum $1,2,3\dotsfour29$ aequalis, $5y=\eta+2x=\eta-6$ autem alicui horum $-20,-19,-18\dotsfour+8$: hinc prodit pro $y$ valor unicus $+1$. Tractando eodem modo valores reliquos ipsius $x$, habemus schema omnium residuorum absolute minimorum:

\[
\begin{array}{r|l}
x&y\\\hline
-3&+1\\
-2&-2,-1,0,+1,+2\\
-1&-3,-2,-1,0,+1,+2\\
0&-2,-1,0,+1,+2\\
+1&-2,-1,0,+1,+2,+3\\
+2&-2,-1,0,+1,+2\\
+3&-1
\end{array}
\]

\Article{45}
In applicatione methodi secundae duos casus distinguere conveniet.

In casu priori, ubi $a$ et $b$ divisorem communem non habent, fiat $a\alpha+\beta b=1$, sitque $k$ residuum minimum positivum ipsius $\beta a-\alpha b$ secundum modulum $p$. Hinc aequationes identicae
\[
\begin{aligned}
a(\beta a-\alpha b)&=\beta p-b(\alpha a+\beta b),\\
b(\beta a-\alpha b)&=-\alpha p+a(\alpha a+\beta b)
\end{aligned}
\]
docent, esse $ak\equiv-b,bk\equiv a(\mathrm{mod.}\ p)$. Statuendo itaque ut supra $ax+by=\xi$,

\SourceLeaf{126}%
$ay-bx=\eta$, erit $\eta\equiv k\xi$, $\xi\equiv-k\eta(\mathrm{mod.}\ p)$. Omnes itaque numeri $\xi+\eta i$, quibus residua simpliciter minima $x+yi$ respondent, habebuntur, dum vel pro $\xi$ deinceps accipiuntur valores $0,1,2,3\dotsfour p-1$, et pro $\eta$ residua minima positiva productorum $k\xi$ secundum modulum $p$, vel ordine alio pro $\eta$ illi valores et pro $\xi$ residua minima productorum $-k\eta$. E singulis $\xi+\eta i$ dein respondentes $x+yi$ invenientur per formulam
\[
x+yi=\frac{\xi+\eta i}{a-bi}=\frac{a\xi-b\eta}{p}+\frac{a\eta+b\xi}{p}\pdot i
\]

Ceterum obvium est, $\eta$, dum $\xi$ unitate crescat, vel augmentum $k$ vel decrementum $p-k$ pati, adeoque $x+yi$
\[
\begin{aligned}
&\text{vel mutationem }\frac{a-kb}{p}+\frac{ak+b}{p}\pdot i\\
&\text{vel hanc }\frac{a-kb}{p}+b+\left(\frac{ak+b}{p}-a\right)i
\end{aligned}
\]
quae observatio ad constructionem faciliorem reddendam inservit.

Denique patet, si residua absolute minima $x+yi$ desiderentur, haec praecepta eatenus tantum mutari, quatenus ipsi $\xi$ deinceps tribuendi sint valores inter limites $-\frac12p$ et $+\frac12p$, dum pro $\eta$ accipere oporteat residua absolute minima productorum $k\xi$. Ecce conspectum residuorum minimorum pro modulo $5+2i$ hoc modo adornatorum:

\begin{center}Residua simpliciter minima.\end{center}
{\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{r|r||r|r||r|r}
\xi+\eta i&x+yi&\xi+\eta i&x+yi&\xi+\eta i&x+yi\\\hline
0&0&10+25i&+5i&20+21i&+2+5i\\
1+17i&-1+3i&11+13i&+1+3i&21+9i&+3+3i\\
2+5i&+i&12+i&+2+i&22+26i&+2+6i\\
3+22i&+1+4i&13+18i&+1+4i&23+14i&+3+4i\\
4+10i&+2i&14+6i&+2+2i&24+2i&+4+2i\\
5+27i&-1+5i&15+23i&+1+5i&25+19i&+3+5i\\
6+15i&+3i&16+11i&+2+3i&26+7i&+4+3i\\
7+3i&+1+i&17+28i&+1+6i&27+24i&+3+6i\\
8+20i&+4i&18+16i&+2+4i&28+12i&+4+4i\\
9+8i&+1+2i&19+4i&+3+2i&&
\end{array}
\]
}

\SourceLeaf{127}%
\begin{center}Residua absolute minima.\end{center}
{\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{r|r||r|r||r|r}
\xi+\eta i&x+yi&\xi+\eta i&x+yi&\xi+\eta i&x+yi\\\hline
-14-6i&-2-2i&-4-10i&-2i&+5-2i&+1\\
-13+11i&-3+i&-3+7i&-1+i&+6-14i&+2-2i\\
-12-i&-2-i&-2-5i&-i&+7+3i&+1+i\\
-11-13i&-1-3i&-1+12i&-1+2i&+8-9i&+2-i\\
-10+4i&-2&0&0&+9+8i&+1+2i\\
-9-8i&-1-2i&+1-12i&+1-2i&+10-4i&+2\\
-8+9i&-2+i&+2+5i&+i&+11+13i&+1+3i\\
-7-3i&-1-i&+3-7i&+1-i&+12+i&+2+i\\
-6+14i&-2+2i&+4+10i&+2i&+13-11i&+3-i\\
-5+2i&-1&&&+14+6i&+2+2i
\end{array}
\]
}

Casum secundum, ubi $a,b$ non sunt inter se primi, facile ad casum praecedentem reducere licet. Sit $\lambda$ divisor communis maximus numerorum $a,b$, atque $a=\lambda a^{\prime}$, $b=\lambda b^{\prime}$. Denotet $F$ indefinite residuum minimum pro modulo $\lambda$, quatenus tamquam numerus complexus consideratur, i. e. exhibeat indefinite numerum talem $x+yi$, ut $x,y$ sint vel inter limites $0$ et $\lambda$, vel inter hos $-\frac12\lambda$ et $+\frac12\lambda$ (prout de residuis vel simpliciter vel absolute minimis agitur): denotet porro $F^{\prime}$ indefinite residuum minimum pro modulo $a^{\prime}+b^{\prime}i$. Tunc erit $(a^{\prime}+b^{\prime}i)F+F^{\prime}$ indefinite residuum minimum pro modulo $a+bi$, prodibitque systema completum horum residuorum, dum omnia $F$ cum omnibus $F^{\prime}$ combinantur.

\Article{46}
Duo numeri complexi inter se primi dicuntur, si praeter unitates alios divisores communes non admittunt: quoties autem tales divisores communes adsunt, ii divisores communes maximi vocantur, quorum norma maxima est.

Si duorum numerorum propositorum resolutio in factores primos praesto est, determinatio divisoris communis maximi prorsus eodem modo perficitur, ut pro numeris realibus (\emph{Disquiss. Ar.} art. 18). Simul hinc elucet, omnes divisores communes duorum numerorum datorum metiri debere eorundem divisorem communem maximum hoc modo inventum. Quare quum sponte iam pateat, ternos numeros huic socios etiam esse divisores communes, semper quaterni numeri, et non plu%
\SourceLeaf{128}%
res, divisores communes maximi appellandi erunt, horumque norma erit multiplum normae cuiusvis alius divisoris communis.

Si resolutio duorum numerorum propositorum in factores simplices non adest, divisor communis maximus adiumento similis algorithmi eruitur, ut pro numeris realibus. Sint $m,m^{\prime}$ duo numeri propositi, formeturque per divisionem repetitam series $m^{\prime\prime},m^{\prime\prime\prime}$ etc. ita, ut $m^{\prime\prime}$ sit residuum absolute minimum ipsius $m$ secundum modulum $m^{\prime}$, dein $m^{\prime\prime\prime}$ residuum absolute minimum ipsius $m^{\prime}$ secundum modulum $m^{\prime\prime}$ et sic porro. Denotando normas numerorum $m,m^{\prime},m^{\prime\prime},m^{\prime\prime\prime}$ etc. resp. per $p,p^{\prime},p^{\prime\prime},p^{\prime\prime\prime}$ etc., erit $\frac{p^{\prime\prime}}{p^{\prime}}$ norma quotientis $\frac{m^{\prime\prime}}{m^{\prime}}$, adeoque per definitionem residui absolute minimi certo non maior quam $\frac12$; idem valet de $\frac{p^{\prime\prime\prime}}{p^{\prime\prime}}$ etc. Quapropter integri reales positivi $p^{\prime},p^{\prime\prime},p^{\prime\prime\prime}$ etc. seriem continuo decrescentem formabunt, unde necessario tandem ad terminum $0$ pervenietur, sive, quod idem est, in serie $m,m^{\prime},m^{\prime\prime},m^{\prime\prime\prime}$ etc. tandem ad terminum perveniemus, qui praecedentem absque residuo metitur. Sit hic $m^{(n+1)}$, statuamusque
\[
\begin{aligned}
m&=km^{\prime}+m^{\prime\prime}\\
m^{\prime}&=k^{\prime}m^{\prime\prime}+m^{\prime\prime\prime}\\
m^{\prime\prime}&=k^{\prime\prime}m^{\prime\prime\prime}+m^{\prime\prime\prime\prime}
\end{aligned}
\]
etc. usque ad
\[
m^{(n)}=k^{(n)}m^{(n+1)}
\]

Percurrendo has aequationes ordine inverso, elucet, $m^{(n+1)}$ singulos terminos praecedentes $m^{(n)}\dotsfour m^{\prime\prime},m^{\prime},m$ metiri; percurrendo autem easdem aequationes ordine directo, manifestum est, quemvis divisorem communem numerorum $m,m^{\prime}$ etiam metiri singulos sequentes. Conclusio prior docet, $m^{(n+1)}$ esse divisorem communem numerorum $m,m^{\prime}$; posterior autem, hunc divisorem esse maximum.

Ceterum quoties residuum ultimum $m^{(n+1)}$ alicui quatuor unitatum $1,-1,i,-i$ aequale evadit, hoc indicium erit, $m$ et $m^{\prime}$ inter se primos esse.

\Article{47}
Si aequationes art. praec., omissa ultima, ita combinantur, ut $m^{\prime\prime},\allowbreak m^{\prime\prime\prime},\allowbreak m^{\prime\prime\prime\prime}\dotsfour\allowbreak m^{(n)}$ eliminentur, orietur aequatio talis
\[
m^{(n+1)}=hm+h^{\prime}m^{\prime}
\]
\SourceLeaf{129}%
ubi $h,h^{\prime}$ erunt integri, et quidem, si designatione in \emph{Disquiss. Ar.} art. 27 introducta uti placet
\[
\begin{aligned}
h&=\pm[k^{\prime},k^{\prime\prime},k^{\prime\prime\prime}\dotsfour k^{(n-1)}]\\
&=\pm[k^{(n-1)},k^{(n-2)}\dotsfour k^{\prime\prime},k^{\prime}]\\
h^{\prime}&=\mp[k,k^{\prime},k^{\prime\prime},k^{\prime\prime\prime}\dotsfour k^{(n-1)}]\\
&=\mp[k^{(n-1)},k^{(n-2)}\dotsfour k^{\prime\prime},k^{\prime},k]
\end{aligned}
\]
valentibus signis superioribus vel inferioribus, prout $n$ par est vel impar. Hoc theorema ita enunciamus:

\emph{Divisor communis maximus duorum numerorum complexorum $m,m^{\prime}$ redigi potest ad formam $hm+h^{\prime}m^{\prime}$, ita ut $h,h^{\prime}$ sint integri.}

Manifesto enim hoc non solum de eo divisore communi maximo valet, ad quem algorithmus art. praec. deduxit, sed etiam de tribus illi associatis, pro quibus loco coëfficientium $h,h^{\prime}$ accipere oportebit vel hos $hi,h^{\prime}i$ vel $-h,-h^{\prime}$, vel $-hi,-h^{\prime}i$.

Quoties itaque numeri $m,m^{\prime}$ inter se primi sunt, satisfieri poterit aequationi
\[
1=hm+h^{\prime}m^{\prime}
\]

Propositi sint e. g. numeri $31+6i=m$, $11-20i=m^{\prime}$. Hic invenimus
\[
\begin{aligned}
k&=i,&m^{\prime\prime}&=+11-5i\\
k^{\prime}&=+1-i,&m^{\prime\prime\prime}&=+5-4i\\
k^{\prime\prime}&=+2,&m^{\prime\prime\prime\prime}&=+1+3i\\
k^{\prime\prime\prime}&=-1-2i,&m^{\prime\prime\prime\prime\prime}&=+i\\
k^{\prime\prime\prime\prime}&=+3-i
\end{aligned}
\]
atque hinc
\[
\begin{aligned}
[k^{\prime},k^{\prime\prime},k^{\prime\prime\prime}]&=-6-5i\\
[k,k^{\prime},k^{\prime\prime},k^{\prime\prime\prime}]&=+4-10i
\end{aligned}
\]
et proin
\[
m^{\prime\prime\prime\prime\prime}=i=(6+5i)m+(4-10i)m^{\prime}
\]
nec non
\[
1=(5-6i)m+(-10-4i)m^{\prime}
\]
quod calculo instituto confirmatur.

\Article{48}
Per praecedentia omnia, quae ad theoriam congruentiarum primi gradus in arithmetica numerorum complexorum requiruntur, praeparata sunt: sed quum illa
\SourceLeaf{130}%
essentialiter non differat ab ea, quae pro arithmetica numerorum realium locum habet, atque in \emph{Disquisitionibus Arithmeticis} copiose exposita est, praecipua momenta hic adscripsisse sufficiet.

I. Congruentia $mt\equiv1\ (\mathrm{mod.}\ m^{\prime})$ aequivalet aequationi indeterminatae $mt+m^{\prime}u=1$, et si huic satisfit per valores $t=h,u=h^{\prime}$, illius solutio generaliter exhibetur per $t\equiv h(\mathrm{mod.}\ m^{\prime})$: conditio autem solubilitatis est, ut modulus $m^{\prime}$ cum coëfficiente $m$ divisorem communem non habeat.

II. Solutio congruentiae $ax+b\equiv c(\mathrm{mod.}\ M)$ in casu eo, ubi $a,M$ sunt inter se primi, pendet a solutione huius
\[
at\equiv1\ (\mathrm{mod.}\ M)
\]
cui si satisfacit $t=h$, illius solutio generalis continetur in formula
\[
x\equiv(c-b)h\ (\mathrm{mod.}\ M)
\]

III, Congruentia $ax+b\equiv c(\mathrm{mod.}\ M)$ in casu eo, ubi $a,M$ divisorem communem $\lambda$ habent, aequivalet huic
\[
\frac a\lambda\pdot x\equiv\frac{c-b}\lambda\ \left(\mathrm{mod.}\frac M\lambda\right)
\]
Dum itaque pro $\lambda$ adoptatur divisor communis maximus numerorum $a,M$, solutio congruentiae propositae ad casum praecedentem reducitur, patetque, ad resolubilitatem requiri et sufficere, ut $\lambda$ etiam differentiam $c-b$ metiatur.

\Article{49}
Hactenus elementaria tantum attigimus, quae tamen nexus caussa omittere non licuit. In disquisitionibus altioribus arithmetica numerorum complexorum arithmeticae realium in eo similis est, quod theoremata elegantiora et simpliciora prodeunt, dum tales modulos, qui sunt numeri primi, solos admittimus: revera illorum extensio ad modulos compositos plerumque prolixior quam difficilior est, et laboris potius quam artis. Quapropter in sequentibus imprimis de modulis primis agetur.

\Article{50}
Denotante $X$ functionem indeterminatae $x$ talem
\[
Ax^n+Bx^{n-1}+Cx^{n-2}+\text{etc.}+Mx+N;
\]

\SourceLeaf{131}%
ubi $n$ est integer realis positivus, $A,B,C$ etc. integri reales vel imaginarii, $m$ autem integer complexus: vocabimus hic quoque \emph{radicem} congruentiae $X\equiv0\pmod m$ quemlibet integrum, qui pro $x$ substitutus ipsi $X$ valorem per modulum $m$ divisibilem conciliat. Solutiones per radices secundum modulum congruas non spectabimus tamquam diversas.

Quoties modulus est numerus primus, talis congruentia ordinis $n$ hic quoque plures quam $n$ solutiones diversas admittere non potest. Denotante $\alpha$ integrum quemvis determinatum (complexum), $X$ adiumento divisionis per $x-\alpha$ indefinite ad formam $X=(x-\alpha)X^{\prime}+h$ reduci potest, ita ut $h$ fiat integer determinatus atque $X^{\prime}$ functio ordinis $n-1$ cum coëfficientibus integris. Iam quoties $\alpha$ est radix congruentiae $X\equiv0\pmod m$, manifesto $h$ divisibilis erit per $m$, sive habebitur indefinite $X\equiv(x-\alpha)X^{\prime}\pmod m$.

Perinde si denotante $\beta$ integrum determinatum, $X^{\prime}$ ad formam $(x-\beta)X^{\prime\prime}+h^{\prime}$ reducitur, $X^{\prime\prime}$ erit functio ordinis $n-2$ cum coëfficientibus integris. Si vero $\beta$ supponitur esse radix congruentiae $X\equiv0$, etiam satisfacere debet huic $(\beta-\alpha)X^{\prime}\equiv0$, nec non huic $X^{\prime}\equiv0$, siquidem radices $\alpha,\beta$ sunt incongruae, unde colligimus, etiam $h^{\prime}$ per $m$ divisibilem esse debere, sive indefinite $X\equiv(x-\alpha)(x-\beta)X^{\prime\prime}\pmod m$.

Simili modo accedente radice tertia $\gamma$ prioribus incongrua, habebimus indefinite $X\equiv(x-\alpha)(x-\beta)(x-\gamma)X^{\prime\prime\prime}$, ita ut $X^{\prime\prime\prime}$ sit functio ordinis $n-3$ cum coëfficientibus integris. Eodem modo ulterius procedere licet, patetque simul, coëfficientem termini altissimi in singulis functionibus esse $=A$, quem per $m$ non divisibilem esse supponere licet, alioquin enim congruentia $X\equiv0$ essentialiter ad ordinem inferiorem referenda esset. Quoties itaque adsunt $n$ radices incongruae, puta $\alpha,\beta,\gamma\dotsfour\nu$, habebimus indefinite
\[
X\equiv A(x-\alpha)(x-\beta)(x-\gamma)\dotsfour(x-\nu)\pmod m
\]
quapropter substitutio novi valoris singulis $\alpha,\beta,\gamma\dotsfour\nu$ incongrui certo ipsi $X$ valorem per $m$ non divisibilem conciliaret, unde theorematis veritas sponte sequitur.

Ceterum haec demonstratio essentialiter convenit cum ea, quam in \emph{Disq. Ar.} art.~43 tradidimus, et cuius singula momenta pro numeris complexis perinde valent ac pro realibus.

\SourceLeaf{132}%
\Article{51}
Quae in Sectione tertia \emph{Disquisitionum Arithmeticarum} circa residua potestatum tradita sunt, ad maximam partem, levibus mutationibus adhibitis, etiam in arithmetica numerorum complexorum valent: quinadeo demonstrationes theorematum plerumque retineri possent. Ne tamen quid desit, theoremata principalia demonstrationibus concisis firmata proferemus, ubi semper subintelligendum est, modulum esse numerum primum.

\textsc{Theorema.} \emph{Denotante $k$ integrum per modulum $m$, cuius norma $=p$, non divisibilem, erit $k^{p-1}\equiv1\pmod m$.}

\emph{Demonstr.} Constituant $a,b,c$ etc. systema completum residuorum incongruorum pro modulo $m$, ita tamen, ut residuum per $m$ divisibile omissum sit, adeoque multitudo illorum numerorum, quorum complexum denotamus per $C$, sit $=p-1$. Sit porro $C^{\prime}$ complexus productorum $ka,kb,kc$ etc. Ex his productis per hyp. nullum erit divisibile per $m$, quare singula habebunt residua congrua in complexu $C$, puta fieri poterit $ak\equiv a^{\prime},bk\equiv b^{\prime},ck\equiv c^{\prime}$ etc. $(\operatorname{mod.}m)$, ita ut numeri $a^{\prime},b^{\prime},c^{\prime}$ etc. ipsi in complexu $C$ inveniantur: denotemus complexum numerorum $a^{\prime},b^{\prime},c^{\prime}$ etc. per $C^{\prime\prime}$. Sint $P,P^{\prime},P^{\prime\prime}$ producta e singulis numeris complexuum $C,C^{\prime},C^{\prime\prime}$ resp., sive
\[
\begin{aligned}
P&=abc\dotsfour\\
P^{\prime}&=k^{p-1}abc\dotsfour=k^{p-1}P\\
P^{\prime\prime}&=a^{\prime}b^{\prime}c^{\prime}\dotsfour
\end{aligned}
\]
Quum numeri complexus $C^{\prime\prime}$ deinceps congrui sint numeris complexus $C^{\prime}$, erit $P^{\prime\prime}\equiv P^{\prime}$ sive $P^{\prime\prime}\equiv k^{p-1}P$. At quum facile perspiciatur, binos quosvis numeros complexus $C^{\prime\prime}$ inter se incongruos, adeoque omnes inter se diversos esse, necessario numeri complexus $C^{\prime\prime}$ cum numeris complexus $C$ prorsus conveniunt, ordine tantummodo mutato, unde fit $P^{\prime\prime}=P$. Erit itaque $(k^{p-1}-1)P$ numerus per $m$ divisibilis, unde, quum $m$ sit numerus primus singulos factores ipsius $P$ non metiens, necessario $k^{p-1}-1$ per $m$ divisibilis esse debebit. Q.~E.~D.

\Article{52}
\textsc{Theorema.} \emph{Denotante $k$, ut in art. praec., integrum per modulum $m$ non divisibilem, atque $t$ exponentem minimum (praeter $0$), pro quo $k^t\equiv1\pmod m$, erit $t$ divisor cuiusvis alius exponentis $u$, pro quo $k^u\equiv1\pmod m$.}

\SourceLeaf{133}%
\emph{Demonstr.} Si $t$ non esset divisor ipsius $u$, sit $gt$ multiplum ipsius $u$ proxime maius quam $u$, adeoque $gt-u$ integer positivus minor quam $t$. Ex $k^t\equiv1,k^u\equiv1$, sequitur $0\equiv k^{gt}-k^u\equiv k^u(k^{gt-u}-1)$, adeoque $k^{gt-u}\equiv1$, i.~e. datur potestas ipsius $k$ cum exponente minori quam $t$ unitati congrua, contra hyp.

Tamquam corollarium hinc sequitur, $t$ certo metiri numerum $p-1$.

Numeros tales $k$, pro quibus $t=p-1$, etiam hic \emph{radices primitivas} pro. modulo $m$ vocabimus: quales revera adesse iam ostendemus.

\Article{53}
Resolvatur numerus $p-1$ in factores suos primos, ita ut habeatur
\[
p-1=a^\alpha b^\beta c^\gamma\dotsfour
\]
designantibus $a,b,c$ etc. numeros primos reales positivos inaequales. Sint $A,B,C$ etc. integri (complexi) per $m$ non divisibiles, atque resp. congruentiis
\[
x^{\frac{p-1}a}\equiv1,\quad x^{\frac{p-1}b}\equiv1,\quad x^{\frac{p-1}c}\equiv1\quad\text{etc.}
\]
secundum modulum $m$ \emph{non} satisfacientes, quales dari e theoremate art.~50 manifestum est. Denique sit $h$ congruus secundum modulum $m$ producto
\[
A^{\frac{p-1}{a^\alpha}}B^{\frac{p-1}{b^\beta}}C^{\frac{p-1}{c^\gamma}}\dotsfour
\]
Tunc dico, $h$ fore radicem primitivam.

\emph{Demonstr.} Denotando per $t$ exponentem infimae potestatis $h^t$ unitati congruae, erit, si $h$ non esset radix primitiva, $t$ submultiplum ipsius $p-1$, sive $\frac{p-1}t$ integer unitate maior. Manifesto hic integer factores suos primos reales inter hos $a,b,c$ etc. habebit: supponamus itaque, (quod licet), $\frac{p-1}t$ esse divisibilem per $a$, statuamusque $p-1=atu$. Erit itaque, propter $h^t\equiv1$, etiam $h^{tu}\equiv1$ sive
\[
A^{\frac{p-1}{a^\alpha}\pdot\frac{p-1}a}B^{\frac{p-1}{b^\beta}\pdot\frac{p-1}a}C^{\frac{p-1}{c^\gamma}\pdot\frac{p-1}a}\dotsfour\equiv1
\]
At manifesto $\frac{p-1}{ab^\beta}$ est integer, adeoque
\[
B^{\frac{p-1}{b^\beta}\pdot\frac{p-1}a}=(B^{p-1})^{\frac{p-1}{ab^\beta}}\equiv1
\]
perinde etiam
\SourceLeaf{134}%
$C^{\frac{p-1}{c^\gamma}\pdot\frac{p-1}a}\equiv1$, et sic porro; quapropter esse debet $A^{\frac{p-1}{a^\alpha}\pdot\frac{p-1}a}\equiv1$
Iam determinetur integer positivus $\lambda$ talis, ut fiat
\[
\lambda b^\beta c^\gamma\dotsfour\equiv1\pmod a
\]
quod fieri poterit, quum numerus primus $a$ ipsum $b^\beta c^\gamma\dotsfour$ non metiatur, statuaturque $\lambda b^\beta c^\gamma\dotsfour=1+a\mu$. Manifesto fit $A^{\lambda\pdot\frac{p-1}{a^\alpha}\pdot\frac{p-1}a}\equiv1$, sive, quoniam $\lambda\pdot\frac{p-1}{a^\alpha}\pdot\frac{p-1}a=(1+a\mu)\frac{p-1}a=(p-1)\mu+\frac{p-1}a$ habemus $A^{(p-1)\mu}\pdot A^{\frac{p-1}a}\equiv1$ atque hinc, quum sponte sit $A^{(p-1)\mu}\equiv1$, etiam $A^{\frac{p-1}a}\equiv1$, quod est contra hypothesin. Suppositio itaque, $t$ esse submultiplum ipsius $p-1$, consistere nequit, eritque adeo necessario $h$ radix primitiva.

\Article{54}
Denotante $h$ radicem primitivam pro modulo $m$, cuius norma $=p$, termini progressionis
\[
1,h,hh,h^3\dotsfour h^{p-2}
\]
inter se incongrui erunt, unde facile colligitur, quemlibet integrum non divisibilem per modulum uni ex istis congruum esse debere, sive illam seriem exhibere systema completum residuorum incongruorum exclusa cifra. Exponens eius potestatis, cui numerus datus congruus est, vocari potest huius \emph{index}, dum $h$ tamquam \emph{basis} consideratur. Ecce quaedam exempla, ubi cuivis indici residuum absolute minimum apposuimus.

\begin{center}\emph{Exemplum primum.}\end{center}
\[
m=5+4i,\quad p=41,\quad h=1+2i
\]
\begingroup\small
\[
\setlength{\arraycolsep}{2pt}
\begin{array}{r|r||r|r||r|r||r|r||r|r}
\text{Ind.}&\text{Residuum}&\text{Ind.}&\text{Residuum}&\text{Ind.}&\text{Residuum}&\text{Ind.}&\text{Residuum}&\text{Ind.}&\text{Residuum}\\\hline
0&+1&8&-4&16&-2+2i&24&+2i&32&+1+i\\
1&+1+2i&9&-3+i&17&-1+2i&25&-3i&33&+1+3i\\
2&+1-i&10&-i&18&+4i&26&+2+2i&34&+2\\
3&+3+i&11&+2-i&19&+1+3i&27&+2+i&35&-3\\
4&-2i&12&-1-i&20&-1&28&+4&36&+2-2i\\
5&+3i&13&+1-3i&21&-1-2i&29&+3-i&37&+1-2i\\
6&-2-2i&14&-2&22&-1+i&30&+i&38&-4i\\
7&-2-i&15&+3&23&-3-i&31&-2+i&39&-1-3i
\end{array}
\]
\endgroup

\SourceLeaf{135}%
\begin{center}\emph{Exemplum secundum.}\end{center}
\[
m=7,\quad p=49,\quad h=1+2i
\]
\begingroup\small
\[
\setlength{\arraycolsep}{2pt}
\begin{array}{r|r||r|r||r|r||r|r||r|r}
\text{Ind.}&\text{Residuum}&\text{Ind.}&\text{Residuum}&\text{Ind.}&\text{Residuum}&\text{Ind.}&\text{Residuum}&\text{Ind.}&\text{Residuum}\\\hline
0&+1&10&-1-i&20&+2i&30&+2-2i&40&+3\\
1&+1+2i&11&+1-3i&21&+3+2i&31&-1+2i&41&+3-i\\
2&-3-3i&12&-i&22&-1+i&32&+2&42&-2-2i\\
3&+3-2i&13&+2-i&23&-3-i&33&+2-3i&43&+2+i\\
4&-3i&14&-3+3i&24&-1&34&+1+i&44&-2i\\
5&-1-3i&15&-2-3i&25&-1-2i&35&-1+3i&45&-3-2i\\
6&-2+2i&16&-3&26&+3+3i&36&+i&46&+1-i\\
7&+1-2i&17&-3+i&27&-3+2i&37&-2+i&47&+3+i\\
8&-2&18&+2+2i&28&+3i&38&+3-3i&&\\
9&-2+3i&19&-2-i&29&+1+3i&39&+2+3i&&
\end{array}
\]
\endgroup

\Article{55}
Adiicimus circa radices primitivas et algorithmum indicum quasdam observationes, demonstrationibus propter facilitatem omissis.

I. Indices secundum modulum $p-1$ congrui in systemate dato residuis secundum modulum $m$ congruis respondent et vice versa.

II. Residua, quae respondent indicibus ad $p-1$ primis, etiam sunt radices primitivae et vice versa.

III. Si accepta radice primitiva $h$ pro basi, radicis alius primitivae $h^{\prime}$ index est $t$, et vice versa $t^{\prime}$ index ipsius $h$, dum $h^{\prime}$ pro basi accipitur, erit $tt^{\prime}\equiv1\pmod{p-1}$; et si iisdem positis indices cuiusdam alius numeri in his duobus systematibus resp. sunt $u,u^{\prime}$, erit $tu^{\prime}\equiv u,t^{\prime}u\equiv u^{\prime}\pmod{p-1}$.

IV. Dum numeri $1,1+i$ eorumque terni socii (tamquam nimis ieiuni) a modulis nobis considerandis excluduntur, restant numeri primi ii, quos in art.~34 tertio et quarto loco posuimus. Posteriorum normae erunt numeri primi reales formae $4n+1$; priorum normae autem quadrata numerorum primorum realium imparium: in utroque igitur casu $p-1$ per $4$ divisibilis est.

V. Denotando indicem numeri $-1$ per $u$, erit $2u\equiv0\pmod{p-1}$, adeoque vel $u\equiv0$, vel $u\equiv\frac12(p-1)$: at quum index $0$ respondeat residuo $+1$, index numeri $-1$ necessario debet esse $\frac12(p-1)$.

VI. Perinde denotando per $u$ indicem numeri $i$, erit $2u\equiv\frac12(p-1)\pmod{p-1}$, adeoque vel $u\equiv\frac14(p-1)$, vel $u\equiv\frac34(p-1)$. Sed hic ambiguitas ab electione radicis primitivae pendet. Scilicet si radice primitiva $h$ pro basi ac%
\SourceLeaf{136}%
cepta index numeri $i$ est $\frac14(p-1)$, index fiet $\frac34(p-1)$, dum pro basi accipitur $h^\mu$, designante $\mu$ integrum positivum formae $4n+3$ ad $p-1$ primum, e.~g. ipsum numerum $p-2$, et vice versa. Quare semissis altera radicum primitivarum conciliat numero $i$ indicem $\frac14(p-1)$, altera indicem $\frac34(p-1)$, manifestoque pro illis basibus $-i$ indicem $\frac34(p-1)$, pro his indicem $\frac14(p-1)$ habebit.

VII. Quoties modulus est numerus primus realis positivus formae $4n+3$, puta $=q$, adeoque $p=qq$, indices omnium numerorum realium per $q+1$ divisibiles erunt; denotante enim $t$ indicem numeri realis $k$, erit, propter $k^{q-1}\equiv\pmod q$, $(q-1)t\equiv0\pmod{qq-1}$, adeoque $\frac{t}{q+1}$ integer. Perinde indices numerorum pure imaginariorum ut $ki$ per $\frac12(q+1)$ divisibiles erunt. Patet itaque, radices primitivas pro talibus modulis inter solos numeros mixtos quaerendas esse.

VIII. Contra pro modulo $m$, qui est numerus primus complexus mixtus, (cuiusque proin norma $p$ est numerus primus realis formae $4n+1$), radices primitivae quaelibet etiam inter numeros reales eligi possunt, inter quos completum adeo systema residuorum incongruorum monstrare licet (art.~40). Manifesto autem quilibet numerus realis, qui est radix primitiva pro modulo complexo $m$, simul erit in arithmetica numerorum realium radix primitiva pro modulo $p$, et vice versa.

\Article{56}
Etiamsi theoria residuorum et non-residuorum quadraticorum in arithmetica numerorum complexorum sub ipsa theoria residuorum biquadraticorum contenta sit, tamen antequam ad hanc transeamus, illius theoremata palmaria hic seorsim proferemus: brevitatis vero caussa de solo casu principali, ubi modulus est numerus primus complexus (impar), hic loquemur.

Sit $m$ talis modulus, atque $p$ eius norma. Manifesto quivis integer (per $m$ non divisibilis, quod hic semper subintelligendum) quadrato secundum modulum $m$ congruus fieri vel potest vel non potest, prout illius index, radice aliqua primitiva pro basi accepta, par est vel impar; in casu priori ille integer residuum quadraticum ipsius $m$ dicetur, in posteriori non-residuum. Hinc concluditur, inter $p-1$ numeros qui systema completum residuorum incongruorum (per $m$ non divisibilium) exhibeant, semissem ad residua quadratica, semissem alteram ad non-residua quadratica referri. Cuivis vero alii numero extra illud systema idem
\SourceLeaf{137}%
character hoc respectu tribuendus est, quo gaudet numerus systematis illi congruus.

Porro ibinde sequitur, productum e duobus residuis quadraticis, nec non productum e duobus non-residuis esse residuum quadraticum, contra productum e residuo quadratico in non-residuum fieri non-residuum; et generaliter productum e quotcunque factoribus esse residuum quadraticum vel non-residuum, prout multitudo non-residuorum inter factores par sit vel impar.

Pro distinguendis residuis quadraticis a non-residuis statim se offert criterium generale sequens:

Numerus $k$ per modulum non divisibilis huius residuum vel non-residuum quadraticum est, prout habetur vel $k^{\frac12(p-1)}\equiv1$, vel $k^{\frac12(p-1)}\equiv-1\pmod m$.

Veritas huius theorematis statim inde sequitur, quod, accepta radice primitiva quacunque pro basi, index potestatis $k^{\frac12(p-1)}$ fit vel $\equiv0$ vel $\equiv\frac12(p-1)$, prout index numeri $k$ par est vel impar.

\Article{57}
Facile quidem est, pro modulo dato systema residuorum incongruorum completum in duas classes, puta residua et non-residua quadratica distinguere, quo pacto simul omnibus reliquis numeris classes suae sponte assignantur. At longe altioris indaginis est quaestio de criteriis ad distinguendum modulos eos, pro quibus numerus datus est residuum quadraticum, ab iis, pro quibus est non-residuum.

Quod quidem attinet ad unitates reales $+1$ et $-1$, hae in arithmetica numerorum complexorum sunt reapse quadrata, adeoque etiam residua quadratica pro \emph{quovis} modulo. Aeque facile e criterio art. praec. sequitur, numerum $i$ (et perinde $-i$) esse residuum quadraticum cuiusvis moduli, cuius norma $p$ sit formae $8n+1$, non-residuum vero cuiusvis moduli, cuius norma sit formae $8n+5$. Quum manifesto nihil intersit, utrum numerus $m$, an aliquis numerorum ipsi associatorum $im,-m,-im$ pro modulo adoptetur, supponere licebit, modulum esse associatorum primarium (art.~36, II), adeoque statuendo modulum $=a+bi$, esse $a$ imparem, $b$ parem. Quo pacto quum semper sit $aa\equiv1\pmod8$, $bb$ vero vel $\equiv0$ vel $\equiv4\pmod8$, prout $b$ sit pariter par vel impariter par, patet, numeros $+i$ et $-i$ in casu priori esse residua quadratica moduli, in posteriori non-residua.

\SourceLeaf{138}%
\Article{58}
Quum diiudicatio characteris numeri compositi, utrum sit residuum quadraticum an non-residuum, pendeat a characteribus factorum, manifesto sufficiet, si evolutionem criteriorum ad distinguendos modulos, pro quibus numerus datus $k$ sit residuum quadraticum, ab iis, pro quibus sit non-residuum, ad tales valores ipsius $k$ limitemus, qui sint numeri primi, insuperque inter associatos primarii. In qua investigatione \emph{inductio} protinus theoremata maxime elegantia suppeditat.

Incipiamus a numero $1+i$, qui invenitur esse residuum quadraticum modulorum
\[
\begin{gathered}
-1+2i,\ +3-2i,\ -5-2i,\ -1-6i,\ +5+4i,\ +5-4i,\\
-7,\ +7+2i,\ -5+6i,\quad\text{etc.}
\end{gathered}
\]
non-residuum quadraticum autem sequentium
\[
\begin{gathered}
-1-2i,\ -3,\ +3+2i,\ +1+4i,\ +1-4i,\ -5+2i,\\
-1+6i,\ +7-2i,\ -5-6i,\ -3+8i,\ -3-8i,\\
+5+8i,\ +5-8i,\ +9+4i,\ +9-4i\quad\text{etc.}
\end{gathered}
\]

Si hunc conspectum, in quo semper quaternis modulis associatis primarium apposuimus, attente examinamus, facile animadvertimus, modulos $a+bi$ in priori classe omnes esse tales, pro quibus $a+b$ fiat $\equiv+1\pmod8$, in posteriori vero tales, pro quibus $a+b\equiv-3\pmod8$. Manifesto hoc criterium, si loco moduli primarii $m$ adoptamus associatum $-m$, ita immutari debet, ut pro modulis prioris classis sit $a+b\equiv-1$, pro modulis posterioris $\equiv+3\pmod8$. Quare, siquidem inductio non fefellerit, generaliter, designante $a+bi$ numerum primum, in quo $a$ impar. $b$ par, $1+i$ fit eius residuum quadraticum vel non-residuum quadraticum, prout $a+b\equiv\pm1$, vel $\equiv\pm3\pmod8$.

Pro numero $-1-i$ eadem regula valet, quae pro $1+i$. Contra considerando $1-i$ tamquam productum ex $-i$ in $1+i$, manifestum est, numero $1-i$ eundem characterem competere, qui tribuendus sit ipsi $1+i$, quoties $b$ sit pariter par, oppositum autem, quoties $b$ sit impariter par, unde facile colligitur, $1-i$ esse residuum quadraticum numeri primi $a+bi$, quoties sit $a-b\equiv\pm1$, non-residuum autem, quoties habeatur $a-b\equiv\pm3\pmod8$, semper supponendo, $a$ esse imparem, $b$ parem.

Ceterum haec secunda propositio e priori etiam deduci potest adiumento theorematis generalioris, quod ita enunciamus:

\SourceLeaf{139}%
In theoria residuorum quadraticorum character numeri $\alpha+\beta i$ respectu moduli $a+bi$ idem est, qui numeri $\alpha-\beta i$ respectu moduli $a-bi$.

Demonstratio huius theorematis inde petitur, quod uterque modulus eandem normam $p$ habet, atque quoties $(\alpha+\beta i)^{\frac12(p-1)}-1$ per $a+bi$ divisibilis est, etiam $(\alpha-\beta i)^{\frac12(p-1)}-1$ per $a-bi$ divisibilis evadit, quoties autem $(\alpha+\beta i)^{\frac12(p-1)}+1$ per $a+bi$ divisibilis est, etiam $(\alpha-\beta i)^{\frac12(p-1)}+1$ per $a-bi$ divisibilis esse debet.

\Article{59}
Progrediamur ad numeros primos impares.

Numerum $-1+2i$ invenimus esse residuum quadraticum modulorum $+3+2i$, $+1-4i$, $-5+2i$, $-5-2i$, $-1-6i$, $+7-2i$, $-3+8i$, $+5+8i$, $+5-8i$, $+9+4i$ etc.

non-residuum autem modulorum $-1-2i$, $-3$, $+3-2i$, $+1+4i$, $-1+6i$, $+5+4i$, $+5-4i$, $-7$, $+7+2i$, $-5+6i$, $-5-6i$, $-3-8i$, $+9-4i$ etc.

Reducendo modulos prioris classis ad residua eorum absolute minima secundum modulum $-1+2i$, haec sola invenimus $+1$ et $-1$, puta $+3+2i\equiv-1$, $+1-4i\equiv-1$, $-5+2i\equiv+1$, $-5-2i\equiv-1$ etc.

Contra omnes moduli posterioris classis congrui inveniuntur secundum modulum $-1+2i$ vel ipsi $+i$, vel ipsi $-i$.

At numeri $+1,-1$ ipsi sunt residua quadratica moduli $-1+2i$, atque $+i$ et $-i$ eiusdem non-residua: quocirca, quatenus inductioni fidem habere licet, prodit theorema: Numerus $-1+2i$ est residuum vel non-residuum quadraticum numeri primi $a+bi$, prout hic est residuum vel non-residuum quadraticum ipsius $-1+2i$, siquidem $a+bi$ est primarius e quaternis associatis, vel potius, si $a$ est impar, $b$ par.

Ceterum ex hoc theoremate sponte sequuntur theoremata analoga circa numeros $+1-2i$, $-1-2i$, $+1+2i$.

\Article{60}
Instituendo similem inductionem circa numerum $-3$ vel $+3$, invenimus, utrumque esse residuum quadraticum modulorum $+3+2i$, $+3-2i$,
\SourceLeaf{140}%
$-1+6i$, $-1-6i$, $-7$, $-5+6i$, $-5-6i$, $-3+8i$, $-3-8i$, $+9+4i$, $+9-4i$ etc.

non-residuum vero horum $-1+2i$, $-1-2i$, $+1+4i$, $+1-4i$, $-5+2i$, $-5-2i$, $+5+4i$, $+5-4i$, $+7+2i$, $+7-2i$, $+5+8i$, $+5-8i$ etc.

Priores secundum modulum $3$ congrui sunt alicui ex his quatuor numeris $+1,-1,+i,-i$; posteriores autem alicui ex his $+1+i,+1-i,-1+i,-1-i$. Illi sunt ipsa residua quadratica numeri $3$, hi non-residua.

Docet itaque haec inductio, numerum primum $a+bi$, supponendo $a$ imparem, $b$ parem, ad numerum $-3$ (nec non ad $+3$) eandem relationem habere, quam hic habet ad illum, quatenus scilicet alter alterius residuum quadraticum sit aut non-residuum.

Extendendo similem inductionem ad alios numeros primos, ubique hanc elegantissimam reciprocitatis legem confirmatam invenimus, deferimurque ad theorema hocce fundamentale circa residua quadratica in arithmetica numerorum complexorum:

\emph{Denotantibus $a+bi,A+Bi$ numeros primos tales, ut $a,A$ sint impares, $b,B$ pares: erit vel uterque alterius residuum quadraticum, vel uterque alterius non-residuum.}

At non obstante summa theorematis simplicitate, ipsius demonstratio magnis difficultatibus premitur, quibus tamen hic non immoramur, quum theorema ipsum sit tantummodo casus specialis theorematis generalioris, summam theoriae residuorum biquadraticorum quasi exhaurientis. Ad hanc igitur iam transeamus.

\Article{61}
Quae in art.~2 prioris commentationis de notione residui et non-residui biquadratici prolata sunt, etiam ad arithmeticam numerorum complexorum extendimus, et perinde ut illic etiam hic disquisitionem ad modulos tales, qui sunt numeri primi, restringimus: simul plerumque tacite subintelligendum erit, modulum ita accipi, ut sit inter associatos primarius, puta $\equiv1$ secundum modulum $2+2i$, nec non numeros, de quorum charactere (quatenus sint residua biquadratica vel non-residua) agitur, per modulum non esse divisibiles.

Pro modulo itaque dato numeri per eum non divisibiles in tres classes dispertiri possent, quarum prima contineret residua biquadratica, secunda non-residua biquadratica ea, quae sunt residua quadratica, tertia non-residua quadratica.

\SourceLeaf{141}%
Sed hic quoque praestat, loco tertiae classis binas stabilire, ut omnino habeantur quaternae.

Assumta radice quacunque primitiva pro basi, residua biquadratica habebunt indices per $4$ divisibiles sive formae $4n$; non-residua ea, quae sunt residua quadratica, habebunt indices formae $4n+2$; denique non-residuorum quadraticorum indices erunt partim formae $4n+1$, partim formae $4n+3$. Hoc modo classes quaternae quidem oriuntur, at distinctio inter binas posteriores non esset absoluta, sed ab electione radicis primitivae pro basi assumtae dependens; facile enim perspicitur, semissem radicum primitivarum non-residuo quadratico dato conciliare indicem formae $4n+1$, semissem alteram vero indicem formae $4n+3$. Quam ambiguitatem ut tollamus, supponemus semper talem radicem primitivam adoptari, pro qua index $\frac14(p-1)$ competat numero $+i$ (conf. art.~55, VI). Hoc pacto classificatio oritur, quam concinnius independenter a radicibus primitivis ita enunciare possumus.

Classis \emph{prima} contineat numeros $k$ eos, pro quibus fit $k^{\frac14(p-1)}\equiv1$; hi numeri sunt moduli residua biquadratica.

Classis \emph{secunda} contineat eos, pro quibus $k^{\frac14(p-1)}\equiv i$.

Classis \emph{tertia} eos, pro quibus $k^{\frac14(p-1)}\equiv-1$.

Classis \emph{quarta} denique eos, pro quibus $k^{\frac14(p-1)}\equiv-i$.

Classis tertia comprehendet non-residua biquadratica ea, quae sunt residua quadratica; inter secundam et quartam non-residua quadratica distributa erunt.

Numeris harum classium tribuemus resp. \emph{characteres biquadraticos} $0,1,2,3$. Si characterem $\lambda$ numeri $k$ secundum modulum $m$ ita definimus, ut sit exponens eius potestatis ipsius $i$, cui numerus $k^{\frac14(p-1)}$ congruus est, manifesto characteres secundum modulum $4$ congrui pro aequivalentibus habendi sunt. Ceterum haec notio tantisper ad modulos eos limitatur, qui sunt numeri primi: in continuatione harum disquisitionum ostendemus, quomodo etiam modulis compositis adaptari possit.

\Article{62}
Quo facilius inductio copiosa circa numerorum characteres adstrui possit, tabulam compendiosam hic adiungimus, cuius auxilio character cuiusvis numeri propositi respectu moduli, cuius norma valorem $157$ non transcendit, levi opera obtinetur, dummodo ad observationes sequentes attendatur.

\SourceLeaf{142}%
Quum character numeri compositi aequalis sit (sive secundum modulum $4$ congruus) aggregato characterum singulorum factorum, sufficit, si pro modulo dato characteres numerorum primorum assignare possumus. Porro quum characteres unitatum $-1,i,-i$ manifesto sint congrui numeris $\frac12(p-1),\frac14(p-1),\frac34(p-1)$ secundum modulum $4$, etiam sufficiet, characteres numerorum inter associatos primariorum exhibuisse. Denique quum moduli secundum modulum $m$ congrui eundem characterem habeant, sufficit, characteres talium numerorum in tabulam recipere, qui continentur in systemate residuorum absolute minimorum. Praeterea per ratiocinium simile ut in art.~58 demonstratur, si pro modulo $a+bi$ character numeri $A+Bi$ sit $\lambda$, pro modulo $a-bi$ autem $\lambda^{\prime}$ sit character numeri $A-Bi$, semper esse $\lambda\equiv-\lambda^{\prime}\pmod4$, sive $\lambda+\lambda^{\prime}$ per $4$ divisibilem: quapropter sufficit, in tabulam recipere modulos, in quibus $b$ est vel $0$ vel positivus.

Ita e.~g. si quaeritur character numeri $11-6i$ respectu moduli $-5-6i$, substituimus loco horum numerorum hosce $11+6i,-5+6i$; dein determinamus (art.~43) residuum absolute minimum numeri $11+6i$ secundum modulum $-5+6i$, quod fit $-1-4i=-1\times(1+4i)$; quare quum pro modulo $-5+6i$ character ipsius $-1$ sit $30$, character numeri $1+4i$ autem, ex tabula, $2$, erit $32$ sive $0$ character numeri $11+6i$ pro modulo $-5+6i$, et proin per observationem ultimam etiam character numeri $11-6i$ pro modulo $-5-6i$. Perinde si quaeritur character numeri $-5+6i$ respectu moduli $11+6i$, illius residuum absolute minimum $1-5i$ resolvitur in factores $-i\;1+i,\;3-2i$, quibus respondent characteres $117,0,1$, unde character quaesitus erit $118$ sive $2$; idem character etiam numero $-5-6i$ respectu moduli $11-6i$ tribuendus est.

\[
\begin{array}{r|c|l}
\text{Modulus.}&\text{Character.}&\text{Numeri.}\\\hline
-3&3&1+i\\
+3+2i&3&1+i\\
+1+4i&1&-1+2i\\
&3&1+i\\
-5+2i&0&-1-2i\\
&1&1+i\\
&2&-1+2i\\
-1+6i&0&-3\\
&1&1+i,\ -1+2i
\end{array}
\]

\SourceLeaf{143}%
\[
\begin{array}{r|c|l}
\text{Modulus.}&\text{Character.}&\text{Numeri.}\\\hline
-1+6i&2&-1-2i\\
+5+4i&0&1+i\\
&1&-3\\
&3&-1+2i,\ -1-2i\\
-7&0&-3\\
&1&-1+2i,\ 3-2i\\
&2&1+i\\
&3&-1-2i,\ 3+2i\\
+7+2i&0&1+i,\ 3+2i,\ 3-2i,\ 1-4i\\
&1&-3\\
&2&-1-2i,\ 1+4i\\
&3&-1+2i\\
-5+6i&0&1+i,\ -3,\ 3+2i,\ 3-2i\\
&1&1-4i\\
&2&1+4i\\
&3&-1+2i,\ -1-2i\\
-3+8i&0&-1+2i,\ 3-2i,\ 1-4i\\
&1&1+i,\ 3+2i\\
&2&-3\\
&3&-1-2i,\ 1+4i,\ -5+2i\\
+5+8i&0&-1-2i\\
&1&-5-2i,\ -1+6i\\
&2&-1+2i,\ 3-2i\\
&3&1+i,\ -3,\ 3+2i,\ 1+4i,\ 1-4i\\
+9+4i&0&-1+2i,\ 3+2i\\
&1&1+i,\ -1-2i,\ 3-2i\\
&2&-3,\ 1+4i\\
&3&1-4i,\ -5+2i\\
-1+10i&0&1+i,\ -1+2i,\ -1-2i,\ 3+2i\\
&1&-3\\
&2&3-2i,\ -5+2i,\ 5-4i\\
&3&1+4i,\ 1-4i
\end{array}
\]

\SourceLeaf{144}%
\[
\begin{array}{r|c|l}
\text{Modulus.}&\text{Character.}&\text{Numeri.}\\\hline
+3+10i&1&1+i,\ -1-2i,\ 1-4i\\
&2&-3,\ 3+2i,\ 1+4i,\ -5-2i\\
&3&-1+2i,\ 3-2i\\
-7+8i&0&1+i,\ -7\\
&1&3+2i,\ 3-2i,\ 1-4i,\ -5-2i\\
&2&-1-2i,\ 1+4i,\ -5+2i,\ -1-6i\\
&3&-1+2i,\ -3,\ -1+6i\\
-11&0&-3\\
&1&1+i,\ 3-2i,\ 1+4i,\ -5+2i,\ 5+4i\\
&2&-1+2i,\ -1-2i\\
&3&3+2i,\ 1-4i,\ -5-2i,\ 5-4i\\
-11+4i&0&1+i,\ -1+2i,\ 3+2i,\ 5+4i\\
&1&-1-2i,\ -1+6i\\
&2&-5+2i\\
&3&-3,\ 3-2i,\ 1+4i,\ 1-4i,\ -5-2i\\
+7+10i&0&1+4i,\ 1-4i,\ -1+6i,\ -1-6i\\
&1&-1+2i,\ 3+2i,\ -5+2i\\
&2&1+i,\ 3-2i\\
&3&-1-2i,\ -3,\ -5-2i\\
+11+6i&0&1+i,\ -1+2i,\ -3,\ 1+4i,\ 1-4i,\ -7\\
&1&-1-2i,\ 3+2i,\ 3-2i\\
&2&-5-2i,\ -1+6i,\ 5-4i\\
&3&-5+2i,\ 5+4i,\ 7-2i.
\end{array}
\]

\Article{63}
Operam nunc dabimus, ut criteria communia modulorum, pro quibus numerus primus datus characterem eundem habet, per inductionem detegamus. Modulos semper supponimus primarios inter associatos, puta tales $a+bi$, pro quibus vel $a\equiv1,b\equiv0$, vel $a\equiv3,b\equiv2\pmod4$.

Respectu numeri $1+i$, a quo initium facimus, inductionis lex facilius arripitur, si modulos prioris generis (pro quibus $a\equiv1,b\equiv0$) a modulis posterioris generis (pro quibus $a\equiv3,b\equiv2$) separamus. Adiumento tabulae art. praec. invenimus respondere
\SourceLeaf{145}%
\[
\begin{array}{c|l}
\text{characterem}&\text{modulis primi generis.}\\\hline
0&5+4i,\ -7+8i,\ -7-8i,\ -11+4i\\
1&1-4i,\ -3+8i,\ -3-8i,\ 9+4i,\ -11\\
2&5-4i,\ -7,\ -11-4i\\
3&-3,\ 1+4i,\ 5+8i,\ 5-8i,\ 9-4i
\end{array}
\]
Si haec septemdecim exempla attente consideramus, in omnibus invenimus characterem $\equiv\frac14(a-b-1)\pmod4$.

Perinde respondet
\[
\begin{array}{c|l}
\text{character}&\text{modulis secundi generis.}\\\hline
0&3-2i,\ -1-6i,\ 7+2i,\ -5+6i,\ -1+10i,\ 11+6i\\
1&-5+2i,\ -1+6i,\ 7-2i,\ -1-10i,\ 3+10i\\
2&-1+2i,\ -5-2i,\ 3-10i,\ 7+10i\\
3&-1-2i,\ 3+2i,\ -5-6i,\ 7-10i,\ 11-6i
\end{array}
\]
In omnibus his viginti exemplis, levi attentione adhibita, invenitur character $\equiv\frac14(a-b-5)\pmod4$.

Facile has duas regulas in unam pro utroque modulorum genere valentem contrahere licet, si perpendimus, $\frac14bb$ esse pro modulis prioris generis $\equiv0$, pro modulis posterioris generis $\equiv1\pmod4$. Est itaque character numeri $1+i$ respectu moduli cuiusvis primi inter associatos primarii $\equiv\frac14(a-b-1-bb)\pmod4$.

Obiter hic annotare convenit, quum $(b+1)^2$ semper sit formae $8n+1$, sive $\frac14(2b+bb)$ par, characterem istum semper parem vel imparem fieri, prout $\frac14(a+b-1)$ par sit vel impar, quod quadrat cum regula pro charactere quadratico in art.~58 prolata.

Quum $\frac14(a-b-1),\frac14(a-b+3)$ sint integri, quorum alter par, alter impar, ipsorum productum par erit, sive $\frac18(a-b-1)(a-b+3)\equiv0\pmod4$. Hinc loco expressionis allatae pro charactere biquadratico haec quoque adoptari potest
\[
\frac14(a-b-1-bb)-\frac18(a-b-1)(a-b+3)=\frac18(-aa+2ab-3bb+1)
\]
quae forma eo quoque nomine se commendat, quod non restringitur ad modulos primarios, sed tantummodo supponit, $a$ esse imparem, $b$ parem: manifesto enim in hac suppositione vel $a+bi$, vel $-a-bi$ erit numerus inter associatos primarius, valorque istius formulae pro utroque modulo idem.

\SourceLeaf{146}%
\Article{64}
Proficiscendo a regula ultima in art. praec. eruta invenimus esse
\[
\begin{array}{c|l}
\text{numeri}&\text{characterem}\equiv\\\hline
-1+i&\frac18(aa+2ab-bb-1)\\
-1-i&\frac18(-aa+2ab+bb+1)\\
+1-i&\frac18(aa+2ab+3bb-1)
\end{array}
\]

Hoc statim inde sequitur, quod character ipsius $i$ est $\frac14(aa+bb-1)$, character ipsius $-1$ autem $\frac12(aa+bb-1)\equiv\frac12bb$, quum $aa-1$ semper sit formae $8n$. Manifesto hae quatuor regulae, etiamsi hactenus ab inductione mutuatae sint, ita inter se sunt nexae, ut quamprimum unius demonstratio absoluta fuerit, tres reliquae simul sint demonstratae. Vix opus est monere, etiam in his regulis tantummodo supponi $a$ imparem, $b$ parem.

Si formulas ad modulos primarios restrictas adhibere non displicet, hac forma uti possumus. Est
\[
\begin{array}{c|l}
\text{numeri}&\text{character}\equiv\\\hline
-1+i&\frac14(-a-b+1-bb)\\
-1-i&\frac14(a-b-1+bb)\\
+1-i&\frac14(-a-b+1+bb)
\end{array}
\]

Formulae simplicissimae prodeunt, si, ut initio inductionis nostrae feceramus, modulos primi et secundi generis distinguimus. Est scilicet character
\[
\begin{array}{c|c|c}
\text{numeri}&\text{pro modulis primi generis}&\text{pro modulis secundi generis}\\\hline
-1+i&\frac14(-a-b+1)&\frac14(-a-b-3)\\
-1-i&\frac14(a-b-1)&\frac14(a-b+3)\\
+1-i&\frac14(-a-b+1)&\frac14(-a-b+5)
\end{array}
\]

\Article{65}
Pro numero $-1+2i$, ad quem iam progredimus, eandem distinctionem inter modulos $a+bi$ eos, pro quibus $a\equiv1,b\equiv0$, atque eos, pro quibus $a\equiv3,b\equiv2$ quoque adhibebimus. Tabula art.~62 docet, respectu illius numeri respondere
\SourceLeaf{147}%
\[
\begin{array}{c|l}
\text{characterem}&\text{modulis primi generis}\\\hline
0&-3+8i,\ +5-8i,\ +9+4i,\ -11+4i\\
1&+1+4i,\ +5-4i,\ -7,\ -3-8i\\
2&+1-4i,\ +5+8i,\ -7-8i,\ -11\\
3&-3,\ +5+4i,\ +9-4i,\ -7+8i,\ -11-4i
\end{array}
\]

Revocatis singulis his modulis ad residua absolute minima secundum modulum $-1+2i$, animadvertimus, omnes, quibus respondet character $0$, esse $\equiv1$; eos, quibus character $1$ respondet, $\equiv i$; eos, quorum character est $2$, fieri $\equiv-1$; denique omnes, quorum character est $3$, fieri $\equiv-i$. At characteres numerorum $1,i,-1,-i$ pro modulo $-1+2i$ ipsi sunt $0,1,2,3$ resp.; quapropter in omnibus his $17$ exemplis character numeri $-1+2i$ respectu moduli prioris generis $a+bi$, cum charactere huius numeri respectu moduli $-1+2i$ identicus est.

Perinde adiumento tabulae invenitur, respondere
\[
\begin{array}{c|l}
\text{characterem}&\text{modulis secundi generis}\\\hline
0&+3+2i,\ -5-2i,\ -1+10i,\ -1-10i,\ +11+6i\\
1&+3-2i,\ -1+6i,\ -5-6i,\ +7+10i,\ +7-10i\\
2&-5+2i,\ -1-6i,\ +7-2i\\
3&-1-2i,\ +7+2i,\ -5+6i,\ +3+10i,\ +3-10i,\ +11-6i
\end{array}
\]

Revocatis his modulis ad residua minima secundum modulum $-1+2i$, omnia, quibus resp. characteres $0,1,2,3$ respondent, congrua inveniuntur numeris $-1,-i,+1,+i$; his vero ipsis numeris, si vice versa $-1+2i$ pro modulo adoptatur, competent characteres $2,3,0,1$ resp. Quapropter in omnibus his $19$ exemplis character numeri $-1+2i$ respectu moduli secundi generis duabus unitatibus differt a charactere huius numeri respectu numeri $-1+2i$ pro modulo habiti.

Ceterum nullo negotio perspicitur, prorsus similia respectu numeri $-1-2i$ locum habitura esse.

\Article{66}
Pro numero $-3$ distinctionem inter modulos primi generis et secundi omittimus, quum eventus doceat, illam hic superfluam esse. Respondet itaque
\SourceLeaf{148}%
\[
\begin{array}{c|l}
\text{character}&\text{modulis}\\\hline
0&\begin{gathered}-1+6i,\ -1-6i,\ -7,\ -5+6i,\\-5-6i,\ -11,\ 11+6i,\ 11-6i\end{gathered}\\[3pt]
1&\begin{gathered}-1-2i,\ 1-4i,\ -5+2i,\ 5+4i,\ 7+2i,\\5-8i,\ -1+10i,\ -7-8i,\ -11-4i,\ 7-10i\end{gathered}\\[3pt]
2&\begin{gathered}3+2i,\ 3-2i,\ -3+8i,\ -3-8i,\\9+4i,\ 3+10i,\ 3-10i\end{gathered}\\[3pt]
3&\begin{gathered}-1+2i,\ 1+4i,\ -5-2i,\ 5-4i,\ 7-2i,\\5+8i,\ -1-10i,\ -7+8i,\ -11+4i,\ 7+10i\end{gathered}
\end{array}
\]

Revocatis his modulis ad residua minima secundum modulum $3$, videmus, eos, quibus respondet character $0$, esse partim $\equiv1$, partim $\equiv-1$; eos, quorum character est $1$, fieri vel $\equiv1-i$, vel $\equiv-1+i$, eos, quorum character est $2$, fieri vel $\equiv i$, vel $\equiv-i$; denique eos, quibus competit character $3$, esse vel $\equiv1+i$, vel $\equiv-1-i$. Ex hac itaque inductione colligimus, characterem numeri $-3$ pro modulo, qui est numerus primus inter associatos primarius, identicum esse cum charactere huius ipsius numeri, dum $3$, sive, quod eodem redit, $-3$ tamquam modulus consideratur.

\Article{67}
Simili inductione circa alios numeros primos instituta, invenimus, numeros $3\pm2i,-1\pm6i,7\pm2i,-5\pm6i$ etc. suppeditare theoremata ei similia, ad quod in art.~65 respectu numeri $-1+2i$ pervenimus; contra numeros $1\pm4i,5\pm4i,-3\pm8i,5\pm8i,9\pm4i$ etc. perinde se habere ut numerum $-3$. Inductio itaque perducit ad elegantissimum theorema,. quod ad instar theoriae residuorum quadraticorum in arithmetica numerorum realium \textsc{Theorema fundamentale} theoriae residuorum biquadraticorum nuncupare liceat, scilicet:

\emph{Denotantibus $a+bi,a^{\prime}+b^{\prime}i$ numeros primos diversos inter associatos suos primarios, i.~e. secundum modulum $2+2i$ unitati congruos, character biquadraticus numeri $a+bi$ respectu moduli $a^{\prime}+b^{\prime}i$ identicus erit cum charactere numeri $a^{\prime}+b^{\prime}i$ respectu moduli $a+bi$, si vel uterque numerorum $a+bi,a^{\prime}+b^{\prime}i$, vel alteruter saltem, ad primum genus refertur, i.~e. secundum modulum $4$ unitati congruus est: contra characteres illi duabus unitatibus inter se different, si neuter numerorum $a+bi,a^{\prime}+b^{\prime}i$ ad primum genus refertur, i.~e. si uterque secundum modulum $4$ congruus est numero $3+2i$.}

\SourceLeaf{149}%
At non obstante summa huius theorematis simplicitate, ipsius demonstratio inter mysteria arithmeticae sublimioris maxime recondita referenda est, ita ut, saltem ut nunc res est, per subtilissimas tantummodo investigationes enodari possit, quae limites praesentis commentationis longe transgrederentur. Quamobrem promulgationem huius demonstrationis, nec non evolutionem nexus inter hoc theorema atque ea, quae in initio huius commentationis per inductionem stabilire coeperamus, ad commentationem tertiam nobis reservamus. Coronidis tamen loco iam hic trademus, quae ad demonstrationem theorematum in art.~63.~64 propositorum requiruntur.

\Article{68}
Initium facimus a numeris primis $a+bi$ talibus, pro quibus $b=0$ (tertia specie art.~34), ubi itaque (ut numerus inter associatos primarius sit) $a$ debet esse numerus primus realis negativus formae $-(4n+3)$, pro quo scribemus $-q$, quales sunt $-3,-7,-11,-19$ etc. Denotando per $\lambda$ characterem numeri $1+i$, illo numero pro modulo accepto, esse debet
\[
i^\lambda\equiv(1+i)^{\frac14(qq-1)}\equiv2^{\frac18(qq-1)}\pdot i^{\frac18(qq-1)}\pmod q
\]
Sed constat, $2$ esse residuum quadraticum, vel non-residuum quadraticum ipsius $q$, prout $q$ sit formae $8n+7$, vel formae $8n+3$, unde colligimus, esse generaliter
\[
2^{\frac12(q-1)}\equiv(-1)^{\frac14(q+1)}\equiv i^{\frac12(q+1)}\pmod q
\]
adeoque evehendo ad potestatem exponentis $\frac14(q+1)$
\[
2^{\frac18(qq-1)}\equiv i^{\frac18(q+1)^2}\pmod q
\]
Aequatio itaque praecedens hanc formam induit
\[
i^\lambda\equiv i^{\frac18(q+1)^2+\frac18(qq-1)}\equiv i^{\frac14(qq+q)}\pmod q
\]
unde sequitur
\[
\lambda\equiv\frac14(qq+q)\equiv\frac14(q+1)^2-\frac14(q+1)\pmod4
\]
sive quum habeatur $\frac14(q+1)^2\equiv0\pmod4$, $\lambda\equiv-\frac14(q+1)\equiv\frac14(a-1)\pmod4$. Quod est ipsum theorema art.~63 pro casu $b=0$.

\SourceLeaf{150}%
\Article{69}
Longe vero difficilius absolvuntur moduli $a+bi$ tales, pro quibus non est $b=0$ (numeri quartae speciei art.~34), pluresque disquisitiones erunt praemittendae. Normam $aa+bb$, quae erit numerus primus realis formae $4n+1$, designabimus per $p$.

Denotetur per $S$ complexus omnium residuorum simpliciter minimorum pro modulo $a+bi=m$, exclusa cifra, ita ut multitudo numerorum in $S$ contentorum sit $=p-1$. Designet $x+yi$ indefinite numerum huius systematis, statuaturque $ax+by=\xi,ay-bx=\eta$. Erunt itaque $\xi,\eta$ integri inter limites $0$ et $p$ \emph{exclusive} contenti; in casu praesente enim, ubi $a,b$ inter se primi sunt, formulae art.~45, puta $\eta\equiv k\xi,\xi\equiv-k\eta\pmod p$ docent, neutrum numerorum $\xi,\eta$ esse posse $=0$, nisi alter simul evanescat, adeoque fiat $x=0,y=0$, quam combinationem iam eiecimus. Criterium itaque numeri $x+yi$ in $S$ contenti, consistit in eo, ut quatuor numeri $\xi,\eta,p-\xi,p-\eta$ sint positivi.

Praeterea observamus pro nullo tali numero esse posse $\xi=\eta$; hinc enim sequeretur $p(x+y)=a(\xi+\eta)+b(\xi-\eta)=2a\xi$, quod est absurdum, quum nullus factorum $2,a,\xi$ per $p$ divisibilis sit. Simili ratione aequatio $p(x-y+a+b)=2a\xi+(a+b)(p-\xi-\eta)$ docet, esse non posse $\xi+\eta=p$. Quapropter quum numeri $\xi-\eta,p-\xi-\eta$ esse debeant vel positivi vel negativi, hinc petimus subdivisionem systematis $S$ in quatuor complexus $C,C^{\prime},C^{\prime\prime},C^{\prime\prime\prime}$, puta ut coniiciantur
\[
\begin{array}{c|ll}
\text{in complexum}&\multicolumn{2}{c}{\text{numeri pro quibus}}\\\hline
C&\xi-\eta\text{ positivus},&p-\xi-\eta\text{ positivus}\\
C^{\prime}&\xi-\eta\text{ positivus},&p-\xi-\eta\text{ negativus}\\
C^{\prime\prime}&\xi-\eta\text{ negativus},&p-\xi-\eta\text{ negativus}\\
C^{\prime\prime\prime}&\xi-\eta\text{ negativus},&p-\xi-\eta\text{ positivus}
\end{array}
\]

Criterium itaque numeri complexus $C$ proprie sextuplex est, puta sex numeri $\xi,\eta,p-\xi,p-\eta,\xi-\eta,p-\xi-\eta$ positivi esse debent; sed manifesto conditiones $2,5$ et $6$ iam sponte implicant reliquas. Similia circa complexus $C^{\prime},C^{\prime\prime},C^{\prime\prime\prime}$ valent, ita ut criteria completa sint triplicia, puta

\SourceLeaf{151}%
\[
\begin{array}{c|lll}
\text{pro complexu}&\multicolumn{3}{c}{\text{positivi esse debent numeri}}\\\hline
C&\eta,&\xi-\eta,&p-\xi-\eta\\
C^{\prime}&p-\xi,&\xi-\eta,&\xi+\eta-p\\
C^{\prime\prime}&p-\eta,&\eta-\xi,&\xi+\eta-p\\
C^{\prime\prime\prime}&\xi,&\eta-\xi,&p-\xi-\eta
\end{array}
\]

Ceterum vel nobis non monentibus quisque facile intelliget, in repraesentatione figurata numerorum complexorum (vid. art.~39) numeros systematis $S$ intra quadratum contineri, cuius latera iungant puncta numeros $0,a+bi,(1+i)(a+bi),i(a+bi)$ repraesentantia, et subdivisionem systematis $S$ respondere partitioni quadrati per rectas diagonales. Sed hocce loco ratiocinationibus pure arithmeticis uti maluimus, illustrationem per intuitionem figuratam lectori perito brevitatis caussa linquentes.

\Article{70}
Si quatuor numeri complexi $r=x+yi,r^{\prime}=x^{\prime}+y^{\prime}i,r^{\prime\prime}=x^{\prime\prime}+y^{\prime\prime}i,r^{\prime\prime\prime}=x^{\prime\prime\prime}+y^{\prime\prime\prime}i$ ita inter se nexi sunt, ut habeatur $r^{\prime}=m+ir,r^{\prime\prime}=m+ir^{\prime}=(1+i)m-r,r^{\prime\prime\prime}=m+ir^{\prime\prime}=im-ir$, atque primus $r$ ad complexum $C$ pertinere supponitur, reliqui $r^{\prime},r^{\prime\prime},r^{\prime\prime\prime}$ resp. ad complexus $C^{\prime},C^{\prime\prime},C^{\prime\prime\prime}$ pertinebunt. Statuendo enim $\xi=ax+by,\eta=ay-bx,\xi^{\prime}=ax^{\prime}+by^{\prime},\eta^{\prime}=ay^{\prime}-bx^{\prime},\xi^{\prime\prime}=ax^{\prime\prime}+by^{\prime\prime},\eta^{\prime\prime}=ay^{\prime\prime}-bx^{\prime\prime},\xi^{\prime\prime\prime}=ax^{\prime\prime\prime}+by^{\prime\prime\prime},\eta^{\prime\prime\prime}=ay^{\prime\prime\prime}-bx^{\prime\prime\prime}$, invenitur
\[
\begin{aligned}
\eta&=p-\xi^{\prime}=p-\eta^{\prime\prime}=\xi^{\prime\prime\prime}\\
\xi-\eta&=\xi^{\prime}+\eta^{\prime}-p=\eta^{\prime\prime}-\xi^{\prime\prime}=p-\xi^{\prime\prime\prime}-\eta^{\prime\prime\prime}\\
p-\xi-\eta&=\xi^{\prime}-\eta^{\prime}=\xi^{\prime\prime}+\eta^{\prime\prime}-p=\eta^{\prime\prime\prime}-\xi^{\prime\prime\prime}
\end{aligned}
\]
unde adiumento criteriorum theorematis veritas sponte demanat. Et quum rursus fiat $r=m+ir^{\prime\prime\prime}$, facile perspicitur, si $r$ supponatur pertinere ad $C^{\prime}$, numeros $r^{\prime},r^{\prime\prime},r^{\prime\prime\prime}$ pertinere resp. ad $C^{\prime\prime},C^{\prime\prime\prime},C$; si ille ad $C^{\prime\prime}$, hos ad $C^{\prime\prime\prime},C,C^{\prime}$; denique si ille ad $C^{\prime\prime\prime}$, hos ad $C,C^{\prime},C^{\prime\prime}$.

Simul hinc colligitur, in singulis complexibus $C,C^{\prime},C^{\prime\prime},C^{\prime\prime\prime}$ aeque multos numeros reperiri, puta $\frac14(p-1)$.

\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. 37}{orig-paper-five-native151-art37}\centerline{\textbf{37.}}\nobreak\smallskip
\textsc{Theorema.} \emph{Si denotante $k$ integrum per $m$ non divisibilem singuli numeri complexus $C$ per $k$ multiplicantur, productorumque residuis simpliciter minimis secundum
\SourceLeaf{152}%
modulum $m$ inter complexus $C,C^{\prime},C^{\prime\prime},C^{\prime\prime\prime}$ distributis, multitudo eorum, quae ad singulos hos complexus pertinent, resp. per $c,c^{\prime},c^{\prime\prime},c^{\prime\prime\prime}$ denotatur: character numeri $k$ respectu moduli $m$ erit $\equiv c^{\prime}+2c^{\prime\prime}+3c^{\prime\prime\prime}\pmod4$.}

\emph{Demonstr.} Sint illa $c$ residua minima ad $C$ pertinentia $\alpha,\beta,\gamma,\delta$ etc.; dein $c^{\prime}$ residua ad $C^{\prime}$ pertinentia haec $m+i\alpha^{\prime},m+i\beta^{\prime},m+i\gamma^{\prime},m+i\delta^{\prime}$ etc.; porro $c^{\prime\prime}$ residua ad $C^{\prime\prime}$ pertinentia haec $(1+i)m-\alpha^{\prime\prime},(1+i)m-\beta^{\prime\prime},(1+i)m-\gamma^{\prime\prime},(1+i)m-\delta^{\prime\prime}$ etc.; denique $c^{\prime\prime\prime}$ residua ad $C^{\prime\prime\prime}$ pertinentia haec $im-i\alpha^{\prime\prime\prime},im-i\beta^{\prime\prime\prime},im-i\gamma^{\prime\prime\prime},im-i\delta^{\prime\prime\prime}$ etc. Iam consideremus quatuor producta, scilicet
\begin{enumerate}
\GaussNewcommand{\labelenumi}{\arabic{enumi})}
\item productum ex omnibus $\frac14(p-1)$ numeris complexum $C$ constituentibus:
\item productum productorum, quae e multiplicatione singulorum horum numerorum per $k$ orta erant;
\item productum e residuis minimis horum productorum, puta e numeris $\alpha,\beta,\gamma,\delta$ etc., $m+i\alpha^{\prime},m+i\beta^{\prime}$ etc. etc.
\item productum ex omnibus $c+c^{\prime}+c^{\prime\prime}+c^{\prime\prime\prime}$ numeris $\alpha,\beta,\gamma,\delta$ etc., $\alpha^{\prime},\beta^{\prime},\gamma^{\prime},\delta^{\prime}$ etc., $\alpha^{\prime\prime},\beta^{\prime\prime},\gamma^{\prime\prime},\delta^{\prime\prime}$ etc.
\end{enumerate}
Denotando haec quatuor producta ordine suo per $P,P^{\prime},P^{\prime\prime},P^{\prime\prime\prime}$, manifesto erit
\[
\begin{gathered}
P^{\prime}=k^{\frac14(p-1)}P,\quad P^{\prime}\equiv P^{\prime\prime},\quad
P^{\prime\prime}\equiv P^{\prime\prime\prime}i^{c^{\prime}+2c^{\prime\prime}+3c^{\prime\prime\prime}}\pmod m
\end{gathered}
\]
et proin
\[
Pk^{\frac14(p-1)}\equiv P^{\prime\prime\prime}i^{c^{\prime}+2c^{\prime\prime}+3c^{\prime\prime\prime}}\pmod m
\]

At facile perspicitur, numeros $\alpha^{\prime},\allowbreak\beta^{\prime},\allowbreak\gamma^{\prime},\allowbreak\delta^{\prime}$ etc., $\alpha^{\prime\prime},\allowbreak\beta^{\prime\prime},\allowbreak\gamma^{\prime\prime},\allowbreak\delta^{\prime\prime}$ etc., $\alpha^{\prime\prime\prime},\allowbreak\beta^{\prime\prime\prime},\allowbreak\gamma^{\prime\prime\prime},\allowbreak\delta^{\prime\prime\prime}$ etc. omnes ad complexum $C$ pertinere, atque tum inter se tum a numeris $\alpha,\allowbreak\beta,\allowbreak\gamma,\allowbreak\delta$ etc. diversos esse, sicuti hi ipsi inter se diversi sint. Omnes itaque hi numeri simul sumti, et abstrahendo ab ordine, prorsus identici esse debent cum omnibus numeris complexum $C$ constituentibus, unde colligimus $P=P^{\prime\prime\prime}$, adeoque
\[
Pk^{\frac14(p-1)}\equiv Pi^{c^{\prime}+2c^{\prime\prime}+3c^{\prime\prime\prime}}\pmod m
\]
Denique quum singuli factores producti $P$ per $m$ non sint divisibiles, hinc concluditur
\[
k^{\frac14(p-1)}\equiv i^{c^{\prime}+2c^{\prime\prime}+3c^{\prime\prime\prime}}\pmod m
\]
unde $c^{\prime}+2c^{\prime\prime}+3c^{\prime\prime\prime}$ erit character numeri $k$ respectu moduli $m$. Q.~E.~D.

\SourceLeaf{153}%
\Article{72}
Quo theorema generale art. praec. ad numerum $1+i$ applicari possit, complexum $C$ denuo in duos complexus minores $G$ et $G^{\prime}$ subdividere oportet, et quidem referemus in complexum $G$ numeros eos $x+yi$, pro quibus $ax+by=\xi$ minor est quam $\frac12p$, in alterum $G^{\prime}$ eos, pro quibus $\xi$ est maior quam $\frac12p$; multitudinem numerorum in complexibus $G,G^{\prime}$ contentorum resp. per $g,g^{\prime}$ denotabimus, unde erit $g+g^{\prime}=\frac14(p-1)$.

Criterium completum numerorum ad $G$ pertinentium itaque erit, ut tres numeri $\eta,\xi-\eta,p-2\xi$ sint positivi: nam conditio tertia pro complexu $C$, secundum quam $p-\xi-\eta$ positivus esse debet, sub illis implicite iam continetur, quum sit $p-\xi-\eta=(\xi-\eta)+(p-2\xi)$. Perinde criterium completum numerorum ad $G^{\prime}$ pertinentium consistet in valoribus positivis trium numerorum $\eta,p-\xi-\eta,2\xi-p$.

Hinc facile concluditur, productum cuiusvis numeri complexus $G$ per numerum $1+i$ pertinere ad complexum $C^{\prime\prime\prime}$; si enim statuitur
\[
\begin{gathered}
(x+yi)(1+i)=x^{\prime}+y^{\prime}i,\quad\text{atque}\quad ax^{\prime}+by^{\prime}=\xi^{\prime},\ ay^{\prime}-bx^{\prime}=\eta^{\prime},\ \text{invenitur}\\
\xi^{\prime}=\xi-\eta,\quad\eta^{\prime}-\xi^{\prime}=2\eta,\quad p-\xi^{\prime}-\eta^{\prime}=p-2\xi
\end{gathered}
\]
i.~e. criterium pro numero $x+yi$ complexui $G$ subdito identicum est cum criterio pro numero $x^{\prime}+y^{\prime}i$ ad complexum $C^{\prime\prime\prime}$ pertinente.

Prorsus simili modo ostenditur, productum cuiusvis numeri complexus $G^{\prime}$ per $1+i$ pertinere ad complexum $C^{\prime\prime}$.

Erit itaque, si in art. praec. ipsi $k$ valorem $1+i$ tribuimus, $c=0,c^{\prime}=0,c^{\prime\prime}=g^{\prime},c^{\prime\prime\prime}=g$, et proin character numeri $1+i$ fiet $3g+2g^{\prime}=\frac12(p-1)+g$. Et quum characteres numerorum $i,-1$, sint $\frac14(p-1),\frac12(p-1)$, characteres numerorum $-1+i,-1-i,1-i$ resp. erunt $\frac34(p-1)+g,g,\frac14(p-1)+g$. Totus igitur rei cardo iam in investigatione numeri $g$ vertitur.

\Article{73}
Quae in artt.~69---72 exposuimus, proprie independentia sunt a suppositione, $m$ esse numerum primarium: abhinc vero saltem supponemus, $a$ imparem, $b$ parem esse, praetereaque $a,b$ et $a-b$ esse numeros positivos. Ante omnia limites valorum ipsius $x$ in complexu $G$ stabilire oportet.

\SourceLeaf{154}%
Statuendo $ay-bx=\eta,(a+b)x-(a-b)y=\zeta,p-2ax-2by=\theta$, criterium numerorum $x+yi$ ad complexum $G$ pertinentium consistit in tribus conditionibus, ut $\eta,\zeta,\theta$ sint numeri positivi. Quum fiat $px=(a-b)\eta+a\zeta,p(a-2x)=a\theta+2b\eta$, manifestum est, $x$ et $2a-x$ esse debere numeros positivos, sive $x$ alicui numerorum $1,2,3\ldots\frac12(a-1)$ aequalem. Porro quum sit $(a-b)\theta=2b\zeta+p(a-b-2x)$, patet, quamdiu $x$ minor sit quam $\frac12(a-b)$, conditionem secundam (iuxta quam $\zeta$ positivus esse debet) iam implicare tertiam (quod $\theta$ debet esse positivus); contra quoties $x$ sit maior quam $\frac12(a-b)$, conditionem secundam iam contineri sub tertia. Quamobrem pro valoribus ipsius $x$ his $1,2,3\ldots\frac12(a-b-1)$ tantummodo prospiciendum est, ut $\eta$ et $\zeta$ positivi evadant, sive ut $y$ maior sit quam $\frac{bx}{a}$ et minor quam $\frac{(a+b)x}{a-b}$: pro valore itaque tali dato ipsius $x$ aderunt numeri $x+yi$ omnino
\[
\left[\frac{(a+b)x}{a-b}\right]-\left[\frac{bx}{a}\right]
\]
si uncis in eadem significatione utimur, qua iam alibi passim usi sumus (Conf. \emph{Theorematis arithm. dem. nova} art.~4 et \emph{Theorematis fund. in doctr. de residuis quadr.} etc. \emph{Algorithm. nov.} art.~3). Contra pro valoribus ipsius $x$ his $\frac12(a-b+1),\frac12(a-b+3)\dotsfour\frac12(a-1)$ sufficiet, ut ipsis $\eta$ et $\theta$ valores positivi concilientur, sive ut $y$ maior sit quam $\frac{bx}{a}$ et minor quam $\frac{p-2ax}{2b}$ sive $\frac12b+\frac{aa-2ax}{2b}$: quare pro valore tali dato ipsius $x$ aderunt numeri $x+yi$ omnino
\[
\left[\frac12b+\frac{aa-2ax}{2b}\right]-\left[\frac{bx}{a}\right]
\]
Hinc itaque colligimus, multitudinem numerorum complexus $G$ esse
\[
g=\Sigma\left[\frac{(a+b)x}{a-b}\right]+\Sigma\left[\frac12b+\frac{aa-2ax}{2b}\right]-\Sigma\left[\frac{bx}{a}\right]
\]
ubi in termino primo summatio extendenda est per omnes valores integros ipsius $x$ ab $1$ usque ad $\frac12(a-b-1)$, in secundo ab $\frac12(a-b+1)$ usque ad $\frac12(a-1)$, in tertio ab $1$ usque ad $\frac12(a-1)$.

Si characteristica $\varphi$ in eadem significatione utimur, ut loco citato (\emph{Theorematis fund.} etc. \emph{Algor. nov.} art.~3), puta ut sit
\[
\varphi(t,u)=\left[\frac{u}{t}\right]+\left[\frac{2u}{t}\right]+\left[\frac{3u}{t}\right]\dotsfour+\left[\frac{t^{\prime}u}{t}\right]
\]
denotantibus $t,u$ numeros positivos quoscunque, atque $t^{\prime}$ numerum $[\frac12t]$, terminus ille primus fit $=\varphi(a-b,a+b)$, tertius $=-\varphi(a,b)$; secundus vero fit
\SourceLeaf{155}%
\[
=\frac14bb+\Sigma\left[\frac{aa-2ax}{2b}\right]
\]
Sed fit, scribendo terminos inverso ordine,
\[
\begin{aligned}
\Sigma\left[\frac{aa-2ax}{2b}\right]&=\left[\frac{a}{2b}\right]+\left[\frac{3a}{2b}\right]+\left[\frac{5a}{5b}\right]+\dotsfour+\left[\frac{(b-1)a}{2b}\right]\\
&=\varphi(2b,a)-\varphi(b,a)
\end{aligned}
\]
Formula itaque nostra sequentem induit formam:
\[
g=\varphi(a-b,a+b)+\varphi(2b,a)-\varphi(a,b)-\varphi(b,a)+\frac14bb
\]

Consideremus primo terminum $\varphi(a-b,a+b)$, qui protinus transmutatur in $\varphi(a-b,2b)+1+2+3+\text{ etc. }+\frac12(a-b-1)$ sive in
\[
\varphi(a-b,2b)+\frac18((a-b)^2-1)
\]

Dein quum per theorema generale fiat $\varphi(t,u)+\varphi(u,t)=[\frac12t]\pdot[\frac12u]$, dum $t,u$ sunt integri positivi inter se primi, habemus
\[
\varphi(a-b,2b)=\frac12b(a-b-1)-\varphi(2b,a-b)
\]
adeoque
\[
\varphi(a-b,a+b)=\frac18(aa+2ab-3bb-4b-1)-\varphi(2b,a-b)
\]

Disponamus partes ipsius $\varphi(2b,a-b)$ sequenti modo
\[
\begin{aligned}
&\left[\frac{a-b}{2b}\right]+\left[\frac{3(a-b)}{2b}\right]+\left[\frac{5(a-b)}{2b}\right]+\text{ etc. }+\left[\frac{(b-1)(a-b)}{2b}\right]\\
&+\left[\frac{a-b}{b}\right]+\left[\frac{2(a-b)}{b}\right]+\left[\frac{3(a-b)}{b}\right]+\text{ etc. }+\left[\frac{\frac12b(a-b)}{b}\right]
\end{aligned}
\]
Series secunda manifesto fit
\[
\begin{aligned}
&=\varphi(b,a-b)=\varphi(b,a)-1-2-3-\text{ etc. }-\frac12b\\
&=\varphi(b,a)-\frac18(bb+2b)
\end{aligned}
\]
seriem primam ordine terminorum inverso ita exhibemus:
\[
\begin{aligned}
&\left[\frac12(a+1-b)-\frac{a}{2b}\right]+\left[\frac12(a+3-b)-\frac{3a}{2b}\right]\\
&+\left[\frac12(a+5-b)-\frac{5a}{2b}\right]+\text{etc.}+\left[\frac12(a-1)-\frac{(b-1)a}{2b}\right]
\end{aligned}
\]
quae expressio. quum denotante $t$ numerum integrum, $u$ fractum, generaliter sit $[t-u]=t-1-[u]$, mutatur in sequentem
\[
\begin{aligned}
&\frac18b(2a-4-b)-\left[\frac{a}{2b}\right]-\left[\frac{3a}{2b}\right]-\left[\frac{5a}{2b}\right]-\text{ etc. }-\left[\frac{(b-1)a}{2b}\right]\\
&=\frac18b(2a-4-b)-\varphi(2b,a)+\varphi(b,a)
\end{aligned}
\]

\SourceLeaf{156}%
Hinc fit
\[
\varphi(2b,a-b)=2\varphi(b,a)-\varphi(2b,a)+\frac14b(a-3-b)
\]
et proin
\[
\varphi(a-b,a+b)=\varphi(2b,a)-2\varphi(b,a)+\frac18(aa-bb+2b-1)
\]
Substituendo hunc valorem in formula pro $g$ supra tradita, insuperque $\varphi(a,b)+\varphi(b,a)=\frac14b(a-1)$, obtinemus
\[
g=2\varphi(2b,a)-2\varphi(b,a)+\frac18(aa-2ab+bb+4b-1)
\]

\Article{74}
Per ratiocinia prorsus similia absolvitur casus is, ubi manentibus $a$, $b$ positivis $a-b$ est negativus, sive $b-a$ positivus. Aequationes $p(a-2x)=2b\eta+a\theta$, $p(b-a+2x)=2b\zeta+(b-a)\theta$ docent, $\frac12a-x$ atque $x+\frac12(b-a)$ positivos, et proin $x$ alicui numerorum $-\frac12(b-a-1),-\frac12(b-a-3),-\frac12(b-a-5)\dotsfour+\frac12(a-1)$ aequalem esse debere. Porro ex aequatione $px+(b-a)\eta=a\zeta$ sequitur, pro valoribus negativis ipsius $x$ conditionem, ex qua $\eta$ debet esse positivus, iam contineri sub conditione, ex qua $\zeta$ debet esse positivus, contrarium vero evenire, quoties ipsi $x$ valor positivus tribuatur. Hinc valores ipsius $y$ pro valore determinato negativo ipsius $x$ inter $\frac{(a+b)x}{a-b}$ et $\frac{p-2ax}{2b}$, contra pro valore positivo ipsius $x$ inter $\frac{bx}{a}$ et $\frac{p-2ax}{2b}$ contenti esse debent: manifesto pro $x=0$ hi limites sunt $0$ et $\frac{p-2ax}{2b}$, valore $y=0$ ipso excluso. Hinc colligitur
\[
g=-\Sigma\left[\frac{(a+b)x}{a-b}\right]+\Sigma\left[\frac12b+\frac{aa-2ax}{2b}\right]-\Sigma\left[\frac{bx}{a}\right]
\]
ubi in termino primo summatio extendenda est per omnes valores negativos ipsius. $x$ inde a $-1$ usque ad $-\frac12(b-a-1)$; in secunda per omnes valores ipsius $x$ inde a $-\frac12(b-a-1)$ usque ad $\frac12(a-1)$; in tertia per omnes valores positivos ipsius $x$ inde a $+1$ usque ad $\frac12(a-1)$: hoc pacto e summatione prima prodit $-\varphi(b-a,b+a)$, e secunda perinde ut in art. praec. $\frac14bb+\varphi(2b,a)-\varphi(b,a)$, denique e tertia $-\varphi(a,b)$, sive habetur
\[
g=-\varphi(b-a,b+a)+\varphi(2b,a)-\varphi(b,a)-\varphi(a,b)+\frac14bb
\]
Iam simili modo ut in art. praec. evolvitur
\SourceLeaf{157}%
\[
\begin{aligned}
\varphi(b-a,b+a)&=\varphi(b-a,2b)-\frac18((b-a)^2-1)\\
&=\frac18(3bb-2ab-aa-4b+1)-\varphi(2b,b-a)
\end{aligned}
\]
nec non
\[
\varphi(2b,b-a)=\varphi(2b,a)-2\varphi(b,a)+\frac14b(b-1-a)
\]
adeoque
\[
\varphi(b-a,b+a)=2\varphi(b,a)-\varphi(2b,a)+\frac18(bb-aa-2b+1)
\]
tandemque
\[
g=2\varphi(2b,a)-2\varphi(b,a)+\frac18(aa-2ab+bb+4b-1)
\]
Evictum est itaque, eandem formulam pro $g$ valere, sive sit $a-b$ positivus sive negativus, dummodo $a$, $b$ sint positivi.

\Article{75}
Ut reductionem ulteriorem assequamur, statuemus
\[
\begin{aligned}
L&=\left[\frac{a}{2b}\right]+\left[\frac{2a}{2b}\right]+\left[\frac{3a}{2b}\right]+\text{etc.}+\left[\frac{\frac12ba}{2b}\right]\\
M&=\left[\frac{(\frac12b+1)a}{2b}\right]+\left[\frac{(\frac12b+2)a}{2b}\right]+\left[\frac{(\frac12b+3)a}{2b}\right]+\text{etc.}+\left[\frac{ba}{2b}\right]\\
N&=\left[\frac{a+b}{2b}\right]+\left[\frac{2a+b}{2b}\right]+\left[\frac{3a+b}{2b}\right]+\text{etc.}+\left[\frac{\frac12ba+b}{2b}\right]
\end{aligned}
\]
Quum facile perspiciatur, haberi generaliter $[u]+[u+\frac12]=[2u]$, quamcunque quantitatem realem denotet $u$, fit $L+N=\varphi(b,a)$, et quum manifesto sit $L+M=\varphi(2b,a)$, erit
\[
\varphi(2b,a)-\varphi(b,a)=M-N
\]

Porro autem obvium est, aggregatum termini primi seriei $N$ cum penultimo termino seriei $M$, puta $\left[\frac{a+b}{2b}\right]+\left[\frac{(b-1)a}{2b}\right]$ fieri $=\frac12(a-1)$, atque eandem summam effici e termino secundo seriei $N$ cum antepenultimo seriei $M$, et sic porro: quare quum etiam terminus ultimus seriei $M$ fiat $=\frac12(a-1)$, ultimus vero terminus seriei $N$ sit $=\left[\frac{a+2}{4}\right]=\frac14(a\mp1)$, valente signo superiori vel inferiori, prout $a$ est formae $4n+1$ vel $4n-1$: erit
\[
M+N=\frac14(a-1)b+\frac14(a\mp1)
\]
et proin
\[
\varphi(2b,a)-\varphi(b,a)=\frac14(a-1)b+\frac14(a\mp1)-2N
\]

\SourceLeaf{158}%
Formula itaque pro $g$ in artt. 73 et 74 inventa, transit in sequentem
\[
g=\frac18((a+b)^2-1)+2n-4N
\]
statuendo $a\mp1=4n$, ubi $n$ erit integer. Sed quum hinc habeatur $1=16nn-8an+aa$, formula haec etiam sequenti modo exhiberi potest:
\[
g=\frac18(-aa+2ab+bb+1)+4(\frac12(a+1)n-nn-N)
\]
Quapropter quum $g$ sit character numeri $-1-i$ pro modulo $a+bi$, hic character fit $\equiv\frac18(-aa+2ab+bb+1)\pmod4$, quod est ipsum theorema supra (art. 64) per inductionem erutum, sponteque inde demanant theoremata circa characteres numerorum $1+i$, $1-i$, $-1+i$. Quamobrem haec quatuor theoremata, pro casu eo, ubi $a$ et $b$ sunt positivi, iam rigorose sunt demonstrata.

\Article{76}
Si manente $a$ positivo $b$ est negativus, statuatur $b=-b^{\prime}$, ut fiat $b^{\prime}$ positivus. Quum iam evictum sit, ita pro modulo $a+b^{\prime}i$ characterem numeri $-1-i$ esse $\equiv\frac18(-aa+2ab^{\prime}+b^{\prime}b^{\prime}+1)\pmod4$, character numeri $-1+i$ pro modulo $a-b^{\prime}i$ per theorema in art. 62 prolatum erit $\equiv\frac18(aa-2ab^{\prime}-b^{\prime}b^{\prime}-1)$, i.e. character numeri $-1+i$ pro modulo $a+bi$ fit $\equiv\frac18(aa+2ab-bb-1)$: hoc vero est ipsum theorema in art. 64 allatum, unde tria reliqua circa characteres numerorum $1+i$, $1-i$, $-1-i$ sponte demanant. Quapropter ista theoremata etiam pro casu, ubi $b$ negativus est, demonstrata sunt, scilicet pro omnibus casibus, ubi $a$ est positivus.

Denique si $a$ est negativus, statuatur $a=-a^{\prime}$, $b=-b^{\prime}$. Quum itaque per iam demonstrata character numeri $1+i$ respectu moduli $a^{\prime}+b^{\prime}i$ sit $\equiv\frac18(-a^{\prime}a^{\prime}+2a^{\prime}b^{\prime}-3b^{\prime}b^{\prime}+1)\pmod4$, nihilque intersit, utrum numerum $a^{\prime}+b^{\prime}i$ an oppositum $-a^{\prime}-b^{\prime}i$ moduli loco habeamus; manifesto character numeri $1+i$ respectu moduli $a+bi$ est $\equiv\frac18(-aa+2ab-3bb+1)$, et similia valent circa characteres numerorum $1-i$, $-1+i$, $-1-i$. 

Ex his itaque colligitur, demonstrationem theorematum circa characteres numerorum $1+i$, $1-i$, $-1+i$, $-1-i$ (artt. 63. 64) nulli amplius limitationi obnoxiam esse.
\BookRule{.28\linewidth}

\clearpage\SourceLeaf{159}%
\thispagestyle{empty}
\pdfbookmark[0]{Anzeigen eigner Schriften}{orig-notices-title}\hypertarget{orig-notices-title}{}\zlabel{orig-notices-title}
\begin{center}
\vspace*{1in}{\Large ANZEIGEN\par}
\vspace{.4in}{\large EIGNER\par}
\vspace{.4in}{\Large SCHRIFTEN.\par}
\end{center}

\clearpage\SourceLeaf{161}%
\GaussNewcommand{\BookRunningTitle}{Anzeigen eigner Schriften}
\pdfbookmark[1]{Theorematis arithmetici demonstratio nova. Anzeige 1808 Mai 12}{orig-notice-1808-05-12}
\begin{center}
\rule{.86\linewidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 1808 Mai 12.\par
\rule{.86\linewidth}{.3pt}
\end{center}

Eine vom Herrn Prof. \textsc{Gauss} am 15. Januar d. J. der königl. Societät der Wissenschaften überreichte Abhandlung,
\begin{center}\emph{Theorematis arithmetici demonstratio nova},\end{center}
deren Inhaltsanzeige wir hier noch nachzuholen haben, hat das berühmte Fundamental-Theorem der Lehre von den quadratischen Resten zum Gegenstande, welches sowohl in der ganzen \emph{höhern Arithmetik}, als in den angrenzenden Theilen der Analysis eine so wichtige Rolle spielt. Bekanntlich heisst eine ganze Zahl $a$ \emph{quadratischer Rest} der ganzen Zahl $b$, wenn es Zahlen der Form $xx-a$ gibt, die durch $b$ theilbar sind, sowie im entgegengesetzten Falle $a$ \emph{quadratischer Nichtrest} von $b$ genannt wird: die Zahl $a$ kann positiv oder negativ sein, $b$ hingegen wird immer als positiv angesehen. Die höhere Arithmetik lehrt, dass alle Primzahlen $b$, für welche eine gegebene Zahl $a$ quadratischer Rest ist, unter gewissen linearischen Formen begriffen sind, so wie wiederum andere linearische Formen alle Primzahlen enthalten, von denen $a$ Nichtrest ist. So ist z. B. $-1$ quadratischer Rest aller Primzahlen der Form $4n+1$, quadratischer Nichtrest aller Primzahlen der Form $4n+3$; ferner $+2$ ist quadratischer Rest aller Primzahlen der Form $8n+1$, $8n+7$, hingegen quadratischer Nichtrest aller Primzahlen der Formen $8n+3$, $8n+5$. Aehnlicher specieller Lehrsätze gibt es eine unendliche Menge, die sich aber alle aus der Verbindung der beiden angeführten
\SourceLeaf{162}%
mit folgendem allgemeinen ableiten lassen: Zwei ungleiche positive (ungerade) Primzahlen, $p$, $q$, haben allemal \emph{gleiche} Relation wechselseitig zu einander (d. i. die eine ist quadratischer Rest oder Nichtrest der andern, je nachdem die andere Rest oder Nichtrest der ersten ist), wenn entweder beide von der Form $4n+1$ sind, oder wenigstens die eine: hingegen ist ihre wechselseitige Relation entgegengesetzt (d. i. die eine ist Nichtrest der andern, wenn diese Rest von jener ist, und umgekehrt), so oft \emph{beide} zugleich von der Form $4n+3$ sind. Dies ist das erwähnte Fundamental-Theorem, welches man in mehr als einer Gestalt ausdrücken kann: die hier gewählte ist diejenige, in der es in der Abhandlung des Hrn. Prof. \textsc{Gauss} neu bewiesen ist.

Die schönsten Lehrsätze der höhern Arithmetik, und namentlich auch diejenigen, wovon hier die Rede ist, haben das Eigne, dass sie durch Induction leicht entdeckt werden, ihre Beweise hingegen äusserst versteckt liegen, und nur durch sehr tief eindringende Untersuchungen aufgespürt werden können. Gerade dies ist es, was der höhern Arithmetik jenen zauberischen Reiz gibt, der sie zur Lieblingswissenschaft der ersten Geometer gemacht hat, ihres unerschöpflichen Reichthums nicht zu gedenken, woran sie alle andere Theile der reinen Mathematik so weit übertrifft. Die beiden oben erwähnten Specialsätze waren schon \textsc{Fermat} bekannt, welcher, seiner Behauptung nach, auch im Besitz ihrer Beweise war: ob er sich darin nicht täuschte, können wir nicht entscheiden, da er nie Etwas davon bekannt gemacht hat: aber für möglich dürfen wir es gewiss halten, da mehrere Beispiele von Selbsttäuschung bei andern grossen Geometern, namentlich bei \textsc{Euler}, \textsc{Legendre} und auch bei \textsc{Fermat} selbst, vorhanden sind. Von dem ersten jener Theoreme gab \textsc{Euler} den ersten Beweis; allein das andere zu demonstriren, glückte diesem grossen Geometer, seiner eifrigen, viele Jahre hindurch fortgesetzten, Bemühungen ungeachtet, nicht; erst \textsc{Lagrange} war es vorbehalten, diese Lücke auszufüllen. Beide Geometer bewiesen auch noch verschiedene andere specielle Sätze, eine grössere Anzahl aber, die sie durch Induction fanden, entzog sich ihren Bemühungen, sie zu beweisen, stets. Es ist indess ein merkwürdiges Spiel des Zufalls, dass beide Geometer durch Induction nicht auf das allgemeine Fundamental-Theorem gekommen sind, das einer so einfachen Darstellung fähig ist. Dieses ist zuerst, obwohl in einer etwas andern Gestalt, von \textsc{Legendre} vorgetragen, in der \emph{Histoire de l'Académie des Sciences de Paris} 1785; sowohl hier, als nachher in seinem Werke: \emph{Essai d'une théorie des nombres}, hat
\SourceLeaf{163}%
dieser treffliche Analyst den Beweis auf sehr scharfsinnige Untersuchungen zu gründen gesucht, die aber gleichwohl nicht zu dem gewünschten Ziele geführt haben, welches, wenn wir uns nicht irren, auch auf diesem Wege nicht erreicht werden konnte.

Der Verfasser der Abhandlung, welcher diese Anzeige gewidmet ist, betrat die Bahn der höhern Arithmetik zu einer Zeit, wo ihm alle frühern Arbeiten andrer Geometer in dieser Wissenschaft ganz unbekannt waren: diesem Umstande ist es hauptsächlich zuzuschreiben, dass er überall einen ganz eigenthümlichen Gang genommen hat. Jenes Fundamental-Theorem fand er zwar schon sehr früh durch Induction, allein erst ein ganzes Jahr später gelang es ihm, nach vielen Schwierigkeiten und vergeblichen Versuchen, den ersten vollkommen strengen Beweis aufzufinden, der im vierten Abschnitte seiner \emph{Disquisitiones Arithmeticae} entwickelt ist: dieser Beweis gründet sich aber auf sehr mühsame und weitläufige Auseinandersetzungen. In der Folge kam er noch auf drei andre Beweise, die zwar von jener Unbequemlichkeit frei sind, aber dagegen andre sehr tiefliegende und ihrem Inhalte nach ganz heterogene Untersuchungen voraussetzen: der eine dieser Beweise ist gleichfalls in dem angeführten Werke Art. 262 mitgetheilt, die beiden andern werden zu ihrer Zeit bekannt gemacht werden. Immer blieb also noch der Wunsch übrig, dass es möglich sein möchte, einen kürzern, von fremdartigen Untersuchungen unabhängigen, Beweis zu entdecken. Der Verf. hofft daher, dass die Freunde der höhern Arithmetik mit Vergnügen einen fünften Beweis sehen werden, der in gegenwärtiger Abhandlung auf weniger als fünf Seiten vorgetragen ist, und in jeder Hinsicht nichts zu wünschen übrig zu lassen scheint. Bei der gedrängten Kürze, worin dieser Beweis abgefasst ist, können wir freilich hier von dem Gange desselben nur eine unvollkommene Idee geben: mehr würde hier aber auch um so überflüssiger sein, da der XVIte Band der \emph{Commentationes}, worin er bereits abgedruckt ist, nächstens erscheinen wird.

Die Grundlage des Beweises ist folgender neuer Lehrsatz: Wenn $p$ eine (positive ungerade) Primzahl, $k$ eine beliebige, durch $p$ nicht theilbare, ganze Zahl bedeutet; wenn ferner unter den Resten, die aus der Division der $\frac12(p-1)$ Producte $k$, $2k$, $3k\dotsfour\frac12(p-1)k$ durch $p$ entstehen, in allen sich $\mu$ Reste befinden, die grösser als $\frac12p$ sind (also $\frac12(p-1)-\mu$ solche, die kleiner sind als $\frac12p$), so wird $k$ ein quadratischer Rest von $p$ sein, wenn $\mu$ gerade ist, hingegen ein quadratischer Nichtrest, wenn $\mu$ ungerade ist. Die Zahl $\mu$, die bloss von $k$
\SourceLeaf{164}%
und $p$ abhängig ist, mag durch das Zeichen $(k,p)$ dargestellt werden. Durch eine Reihe von Schlüssen, die keines Auszugs fähig sind, wird nun gezeigt, dass, wenn $k$ und $p$ zwei ungerade Zahlen sind, die keinen gemeinschaftlichen Theiler haben, allemal $(k,p)+(p,k)+\frac14(k-1)(p-1)$ eine \emph{gerade} Zahl wird: daraus folgt also, dass, so oft $k$ und $p$ beide von der Form $4n+3$ sind, nothwendig eine der Zahlen $(k,p)$, $(p,k)$ gerade, die andere ungerade sein muss; in allen übrigen Fällen hingegen, d. i. so oft beiden Zahlen $k$ und $p$, oder wenigstens einer, die Form $4n+1$ zukommt, werden nothwendig entweder .$(k,p)$, $(p,k)$ beide zugleich gerade, oder beide zugleich ungerade sein. Hieraus folgt, in Verbindung mit obigem Lehrsatze, die Wahrheit des Fundamental-Theorems von selbst.--- Auf demselben Wege, auf dem diese Resultate gefunden werden, wird in der Abhandlung zugleich ein neuer Beweis für die oben erwähnten beiden Specialsätze gegeben: es lässt sich nemlich leicht zeigen, dass $(-1,p)=\frac12(p-1)$, also gerade oder ungerade, je nachdem $p$ die Form $4n+1$ oder $4n+3$ hat; eben so wird $(2,p)=\frac14(p-1)$, wenn $p$ die Form $4n+1$ hat, und $(2,p)=\frac14(p+1)$, wenn $p$ von der Form $4n+3$ ist, daher $(2,p)$ gerade wird, so oft $p$ die Form $8n+1$ oder $8n+7$ hat, hingegen ungerade, so oft $p$ von der Form $8n+3$ oder $8n+5$ ist.
\BookRule{.28\linewidth}

\clearpage\SourceLeaf{165}%
\pdfbookmark[1]{Summatio quarumdam serierum singularium. Anzeige 1808 September 19}{orig-notice-1808-09-19}
\begin{center}
\rule{.98\linewidth}{.3pt}\par
Göttingische Gelehrte Anzeigen.\quad 1808 September 19.\par
\rule{.98\linewidth}{.3pt}
\end{center}

Eine von Hrn. Prof. \textsc{Gauss} der königl. Societät der Wissenschaften übergebene Vorlesung:
\begin{center}\emph{Summatio quarumdam serierum singularium},\end{center}
hat zum Zweck, eine merkwürdige, zur Theilung des Kreises gehörige, Untersuchung, wozu der Grund bereits in den \emph{Disquisitionibus Arithmeticis} gelegt war, ausführlicher und in grösserer Allgemeinheit zu entwickeln, sie mit vollständigen Beweisen zu versehen, und ihren unerwarteten Zusammenhang mit andern wichtigen Wahrheiten zu zeigen. Wenn $n$ eine Primzahl, $k$ eine beliebige, durch $n$ nicht theilbare, ganze Zahl, $\omega$ den Bogen $\frac1n360^{0}$ bedeutet, und die verschiedenen, unter den Zahlen $1,2,3,4,\dotsfour n-1$ befindlichen, quadratischen Reste von $n$ durch $a,a^{\prime},a^{\prime\prime}$ u. s. w., hingegen die nach Ausschluss dieser von jenen übrig bleibenden, oder die quadratischen Nicht-Reste von $n$, durch $b,b^{\prime},b^{\prime\prime}$ u. s. w. vorgestellt werden: so ist in dem angeführten Werke Art. 356 bewiesen, dass in dem Falle, wo $n$ von der Form $4n+1$ ist,
\[
\left.\begin{aligned}
&\cos ak\omega+\cos a^{\prime}k\omega+\cos a^{\prime\prime}k\omega+\text{etc.}\\
&-\cos bk\omega-\cos b^{\prime}k\omega-\cos b^{\prime\prime}k\omega-\text{etc.}
\end{aligned}\right\}=\pm\surd n.
\]
und
\[
\left.\begin{aligned}
&\sin ak\omega+\sin a^{\prime}k\omega+\sin a^{\prime\prime}k\omega+\text{etc.}\\
&-\sin bk\omega-\sin b^{\prime}k\omega-\sin b^{\prime\prime}k\omega-\text{etc.}
\end{aligned}\right\}=0
\]

\SourceLeaf{166}%
hingegen in dem Falle, wo $n$ von der Form $4m+3$ ist, die Summe der ersten Reihe $=0$, und die der zweiten $=\pm\surd n$ wird. Das der Wurzelgrösse vorzusetzende Zeichen hängt von dem Werthe der Zahl $k$ oder vielmehr von dessen Relation zu $n$ ab, und lässt sich leicht für \emph{alle} Werthe von $k$ bei einem gegebenen Werthe von $n$ bestimmen, sobald es für \emph{einen} bestimmt ist. Man kann nemlich zeigen, dass für alle Werthe von $k$, welche quadratische Reste von $n$ sind, durchaus \emph{einerlei} Zeichen gilt, und dann das entgegengesetzte für alle diejenigen, die quadratische Nichtreste von $n$ sind. Da in dem angeführten Werke die Untersuchung so weit bereits geführt, und nur die Bestimmung des Zeichens für irgend einen Werth von $k$ noch übrig war: so hätte man glauben sollen, dass nach Beseitigung der Hauptsache diese nähere Bestimmung sich leicht würde ergänzen lassen, um so mehr, da die Induction dafür sogleich ein äusserst einfaches Resultat gibt: für $k=1$, oder für alle Werthe, welche quadratische Reste von $n$ sind, muss nemlich die Wurzelgrösse in obigen Formeln durchaus \emph{positiv} genommen werden. Allein bei der Aufsuchung des Beweises dieser Bemerkung treffen wir auf ganz unerwartete Schwierigkeiten, und dasjenige Verfahren, welches so genugthuend zu der Bestimmung des absoluten Werths jener Reihen führte, wird durchaus unzureichend befunden, wenn es die vollständige Bestimmung der Zeichen gilt. Den \emph{metaphysischen} Grund dieses Phänomens (um den bei den Französischen Geometern üblichen Ausdruck zu gebrauchen) hat man in dem Umstande zu suchen, dass die Analyse bei der Theilung des Kreises zwischen den Bögen $\omega,2\omega,3\omega\ldots(n-1)\omega$ keinen Unterschied macht, sondern alle auf gleiche Art umfasst; und da hiedurch die Untersuchung ein neues Interesse erhält: so fand Hr. Prof. \textsc{Gauss} hierin gleichsam eine Aufforderung, nichts unversucht zu lassen, um die Schwierigkeit zu besiegen. Erst nach vielen und mannigfaltigen vergeblichen Versuchen ist ihm dieses auf einem auch an sich selbst merkwürdigen Wege gelungen. Er geht nemlich von der Summation einiger Reihen aus, deren Glieder unter folgender Form begriffen sind:
\[
\frac{(1-x^m)(1-x^{m-1})(1-x^{m-2})\ldots(1-x^{m-\mu+1})}{(1-x)\ (1-xx)\ (1-x^3)\dotsfour(1-x^\mu)}
\]
Bezeichnet man, der Kürze halber, eine solche Function durch $(m,\mu)$, welche, wie in der Abhandlung gezeigt wird, immer eine \emph{ganze} Function von $x$ ist: so brechen die Reihen
\SourceLeaf{167}%
\[
1-(m,1)+(m,2)-(m,3)+\text{etc.}
\]
\[
1+x^{\frac12}(m,1)+x(m,2)+x^{\frac32}(m,3)+\text{etc.}
\]
nach dem $m+1^{\mathrm{sten}}$ Gliede ab, insofern $m$ eine ganze positive Zahl bedeutet, und die Summe der ersten Reihe wird für gerade Werthe von $m$
\[
=(1-x)(1-x^3)(1-x^5)\ldots(1-x^{m-1})
\]
und $=0$ für ungerade Werthe von $m$; hingegen die Summe der zweiten Reihe wird allemal
\[
=(1+x^{\frac12})(1+x)(1+x^{\frac32})\ldots(1+x^{\frac12m})
\]
Auch für gebrochene und negative Werthe von $m$ führt die Summation dieser Reihen auf interessante Resultate, obwohl dieselben zu der gegenwärtigen Absicht nicht nöthig sind: wir begnügen uns, nur eines derselben hier anzuführen. Die unendliche Reihe
\[
1+x+x^3+x^6+x^{10}+\text{etc.}
\]
wo die Exponenten die Trigonalzahlen sind, ist das Product aus den Factoren
\[
\frac{1-xx}{1-x}\times\frac{1-x^4}{1-x^3}\times\frac{1-x^6}{1-x^5}\times\frac{1-x^8}{1-x^7}\ \text{etc.}
\]
oder, wenn man lieber will, aus
\[
(1+x)^2(1+xx)^2(1+x^3)^2(1+x^4)^2\ \text{etc.}
\]
in
\[
(1-x)(1-xx)1-x^3)(1-x^4)\ \text{etc.}
\]

Die Entwicklung der Art, wie diese Summationen auf den Hauptgegenstand angewandt werden, würde uns hier zu weit führen: wir dürfen die Leser um so eher auf diese selbst verweisen, da sie bald im Druck erscheinen wird. Jene oben angeführten Summationen sind nur eine specielle Anwendung von der Summation folgender Reihen:
\[
1+\cos k\omega+\cos4k\omega+\cos9k\omega+\text{etc.}+\cos(n-1)^2k\omega=T
\]
\[
\sin k\omega+\sin4k\omega+\sin9k\omega+\text{etc.}+\sin(n-1)^2k\omega=U
\]
welche in der Abhandlung für alle Werthe von $k$, und ohne die Einschränkung,
\SourceLeaf{168}%
dass $n$ eine Primzahl sei, gelehrt wird. Es wird nemlich gezeigt, dass
\[
T=\pm\surd n,\quad T=\pm\surd n,\quad T=0,\quad T=0
\]
und
\[
U=\pm\surd n,\quad U=0,\quad U=0,\quad U=\pm\surd n
\]
wird, je nachdem $n$ von der Form $4m,4m+1,4m+2,4m+3$ resp. ist; das Zeichen der Wurzelgrösse hängt hier wiederum von $k$ ab, und die Unterscheidung vieler einzelner Fälle nöthig machende Bestimmung desselben auf zwei verschiedenen Wegen wird so entwickelt und bewiesen, dass nichts zu wünschen übrig bleiben wird. Die Vergleichung dieser beiden Wege unter sich führt noch auf folgenden sehr merkwürdigen Lehrsatz: Wenn $n$ das Product aus einer beliebigen Anzahl ungleicher ungerader Primzahlen $a,b,c,d$ u. s. w. ist, unter welchen sich zusammen $\mu$ von der Form $4m+3$ befinden: wenn ferner unter jenen Factoren zusammen $\nu$ vorkommen, von deren jedem das Product der übrigen (also resp. $\frac na,\frac nb,\frac nc,\frac nd$ u. s. w.) ein quadratischer Nichtrest ist; so wird $\nu$ gerade sein, so oft $\mu$ von der Form $4m$ oder $4m+1$ ist, hingegen ungerade, so oft $\mu$ von der Form $4m+2$ oder $4m+3$ ist. Von diesem Lehrsatze ist das bekannte Fundamental-Theorem bei den quadratischen Resten nur ein specieller Fall, sowie umgekehrt jener leicht aus diesem abgeleitet werden kann. Man sieht sich also durch diese Untersuchungen zugleich im Besitz von einem vierten Beweise dieses wichtigen Theorems, welches von dem Verf. zuerst auf zwei ganz verschiedenen Wegen in den \emph{Disquisitionibus Arithmeticis} und auf einem dritten eben so verschiedenen unlängst in einer eigenen Abhandlung bewiesen war.
\BookRule{.28\linewidth}

\clearpage
\SourceLeaf{169}%
\pdfbookmark[0]{Göttingische gelehrte Anzeigen. 1817 März 10.}{orig-notice1817march10}\hypertarget{orig-notice1817march10}{}\zlabel{orig-notice1817march10}
\begin{center}
\rule{.82\linewidth}{.35pt}\par
Göttingische gelehrte Anzeigen.\quad 1817 März 10.\par
\rule{.82\linewidth}{.35pt}
\end{center}
Am 10. Februar wurde der Königl. Societät von Hrn. Hofr. \textsc{Gauss} eine Vorlesung eingereicht, überschrieben:
\begin{center}\itshape
Theorematis fundamentalis in doctrina de residuis quadraticis demonstrationes et ampliationes novae.
\end{center}

Es ist eine Eigenthümlichkeit der höhern Arithmetik, dass so viele ihrer schönsten Lehrsätze mit grösster Leichtigkeit durch Induction entdeckt werden können, deren Beweise jedoch nichts weniger als nahe liegen, sondern oft erst nach vielen vergeblichen Versuchen mit Hülfe tiefeindringender Untersuchungen und glücklicher Combinationen gefunden werden. Dies merkwürdige Phänomen entspringt aus der oft wunderbaren Verkettung der verschiedenartigen Lehren in jenem Theile der Mathematik, und eben daher kommt es, dass häufig solche Lehrsätze, von denen anfangs ein Beweis Jahre lang vergeblich gesucht war, späterhin sich auf mehreren ganz verschiedenen Wegen beweisen lassen. Sobald ein neuer Lehrsatz durch Induction entdeckt ist, hat man die Auffindung \emph{irgend eines} Beweises freilich als das erste Erforderniss zu betrachten: allein nachdem ein solcher geglückt ist, darf man in der höhern Arithmetik die Untersuchung nicht immer als abgeschlossen und die Aufspürung anderer Beweise als überflüssigen Luxus ansehen. Denn theils kommt man gewöhnlich auf die schönsten und einfachsten
\SourceLeaf{170}%
Beweise nicht zuerst, und dann ist gerade die Einsicht in die wunderbare Verkettung der Wahrheit der höhern Arithmetik dasjenige, was einen Hauptreiz dieses Studiums ausmacht, und nicht selten wiederum zur Entdeckung neuer Wahrheiten führt. Aus diesen Gründen ist hier die Auffindung neuer Beweise für schon bekannte Wahrheiten öfters für wenigstens eben so wichtig anzusehen, als die Entdeckung der Wahrheit selbst. Kennern der höhern Arithmetik sind diese Betrachtungen nicht neu; man weiss, dass ein grosser Theil von \textsc{Eulers} Verdiensten um dieselbe in der Auffindung von Beweisen für Lehrsätze besteht, die schon von \textsc{Fermat} wie es scheint durch Induction gefunden waren.

Die Lehre von den quadratischen Resten gibt einen einleuchtenden Beleg zu dem vorhin Gesagten. Sie beruhet hauptsächlich auf dem sogenannten Fundamental-Theorem, welches darin besteht, dass die wechselseitigen Relationen zweier (ungeraden positiven) Primzahlen zu einander (in sofern der eine quadratischer Rest oder Nichtrest der andern ist) einerlei sind, so oft eine der Primzahlen oder beide unter der Form $4k+1$ stehen, entgegengesetzt aber, so oft beide Primzahlen von der Form $4k+3$ sind. Für solche Leser, die mit der höhern Arithmetik weniger bekannt sind, erinnern wir, dass eine ganze Zahl quadratischer Rest einer andern heisst, wenn die erstere um ein Vielfaches der andern vermehrt ein Quadrat geben kann; Nichtrest hingegen, wenn dies nicht möglich ist. Die Geschichte dieses schönen durch Induction äusserst leicht zu findenden Lehrsatzes wollen wir hier nicht vollständig wiederholen, sondern nur bemerken, dass der Verfasser vorliegender Abhandlung, nach Anfangs ziemlich lange vergeblich angestellten Untersuchungen, nach und nach bereits vier unter sich ganz verschiedene Beweise gegeben hat, wovon zwei in den \emph{Disquisitionibus Arithmeticis} enthalten sind, der dritte den Gegenstand einer eigenen Abhandlung im sechzehnten Bande der Commentationen ausmacht, und der vierte in eine Abhandlung \emph{summatio quarumdam serierum singularium} im ersten Bande der \emph{Commentationes recentiores} verwebt ist; über diese beiden Abhandlungen kann man unsere Anzeigen 1808. Mai 12 und Sept. 19 nachsehen, wo auch vollständigere geschichtliche Nachweisungen befindlich sind. Dass der Verf. bei diesen vier Beweisen, ungeachtet jeder derselben für sich in Rücksicht auf Strenge nichts zu wünschen übrig lässt, noch nicht stehen geblieben ist, bedarf zwar bei den Freunden der höhern Arithmetik keiner Rechtfertigung; indessen würde er doch wahrscheinlich sich nicht so eifrig bemüht haben, jenen Beweisen noch andere hinzuzufügen, wenn

\SourceLeaf{171}%
nicht ein besonderer Umstand ihn dazu veranlasst hätte, der hier erwähnt werden muss. Seit dem Jahre 1805 hatte er nemlich angefangen, sich mit den Theorien der cubischen und biquadratischen Reste zu beschäftigen, welche noch weit reichhaltiger und interessanter sind, als die Theorie der quadratischen Reste. Es zeigten sich bei jenen Untersuchungen dieselben Erscheinungen wie bei der letztern, nur gleichsam mit vergrössertem Massstabe. Durch Induction, sobald nur der rechte Weg dazu eingeschlagen war, fanden sich sogleich eine Anzahl höchst einfacher Theoreme, die jene Theorien ganz erschöpfen, mit den für die quadratischen Reste geltenden Lehrsätzen eine überraschende Aehnlichkeit haben, und namentlich auch zu dem Fundamentaltheorem das Gegenstück darbieten. Allein die Schwierigkeiten, für jene Lehrsätze ganz befriedigende Beweise zu finden, zeigten sich hier noch viel grösser, und erst nach vielen, eine ziemliche Reihe von Jahren hindurch fortgesetzten Versuchen ist es dem Verfasser endlich gelungen, sein Ziel zu erreichen. Die grosse Analogie der Lehrsätze selbst, bei den quadratischen und bei den höhern Resten, liess vermuthen, dass es auch analoge Beweise für jene und diese geben müsse; allein die zuerst für die quadratischen Reste gefundenen Beweisarten vertrugen gar keine Anwendung auf die höhern Reste, und gerade dieser Umstand war der Beweggrund, für jene immer noch andere neue Beweise aufzusuchen. Der Verf. wünscht daher, dass man die vorliegende Abhandlung, die für die Theorie der quadratischen Reste noch einige neue Hülfsquellen eröffnet, als Vorläuferin der Theorie der cubischen und biquadratischen Reste betrachte, die er in Zukunft bekannt zu machen denkt, und die zu den schwierigsten Gegenständen der höhern Arithmetik gehören.

Die gegenwärtige Abhandlung besteht aus dreien von einander unabhängigen Theilen. Sie enthält nemlich den fünften und sechsten Beweis des Fundamental-Theorems und eine neue, mit dem dritten Beweise zusammenhängende Methode,\textperiodcentered\ zu entscheiden, ob eine vorgegebene ganze Zahl von einer gegebenen Primzahl quadratischer Rest oder Nichtrest sei. Unter den vier ersten Beweisen war der dritte unstreitig derjenige, der die grösste Einfachheit mit Unabhängigkeit von fremdartigen Untersuchungen vereinigte, daher ihn auch \textsc{Legendre} in die neue Ausgabe seines \emph{Essai d'une théorie des nombres} aufgenommen hat. Der \emph{fünfte} Beweis scheint dem dritten in beiden Hinsichten wenigstens gleich zu kommen. Beide Beweise haben insofern einige Verwandtschaft, dass sie von einem und demselben Lehrsatze ausgehen, sind aber bei der weitern Ausführung völlig von \SourceLeaf{172}%
einander verschieden. Dieser Lehrsatz besteht in Folgendem: Wenn $m$ eine (positive ungerade) Primzahl; $M$ eine ganze durch $m$ nicht theilbare Zahl bedeutet, wenn ferner unter den Resten, die aus der Division der Producte
\[
M,\ 2M,\ 3M,\ 4M\mathinner{.\,.\,.\,.\,.\,.}\tfrac12(m-1)M
\]
durch $m$ entstehen, die Anzahl derjenigen, die grösser als $\frac12m$ sind, durch $n$ bezeichnet wird, so ist $M$ quadratischer Rest oder Nichtrest von $m$, jenachdem $n$ gerade oder ungerade ist. Um nun zu dem Beweise des Fundamentallehrsatzes zu gelangen, wird angenommen, dass auch $M$ eine ungerade positive Primzahl und $N$ in Beziehung auf $M$ und $m$ dasselbe bedeutet, was $n$ in Beziehung auf $m$ und $M$ ausdrückt, so dass $N$ gerade oder ungerade entscheidet, ob $m$ quadratischer Rest oder Nichtrest von $M$ ist. Durch eine sehr kurze Reihe von Schlüssen zeigt der Verfasser, dass die Anzahl aller positiven ganzen Zahlen, die zugleich kleiner als $\frac12mM$ sind, mit $m$ dividirt einen Rest kleiner als $\frac12m$, und mit $M$ dividirt einen Rest kleiner als $\frac12M$ geben,
\[
=\tfrac18(m-1)(M-1)+\tfrac12n+\tfrac12N
\]
und folglich allemal
\[
\tfrac14(m-1)(M-1)+n+N
\]
eine gerade Zahl sei. So oft also wenigstens eine der Zahlen $m,M$ von der Form $4k+1$ ist, mithin $\frac14(m-1)(M-1)$ gerade, wird auch $n+N$ gerade sein, folglich entweder $n$ und $N$ beide gerade, oder beide ungerade. Wenn hingegen sowohl $m$ als $M$ von der Form $4k+3$ ist, wird nothwendig $n+N$ ungerade, folglich eine der Zahlen $n,N$ gerade, die andere ungerade sein. Hieraus folgt in Verbindung mit obigem Lehrsatze das Fundamental-Theorem von selbst.

Der \emph{sechste} Beweis ist zwar von gleicher Kürze und Concinnität wie der fünfte, beruhet aber doch auf etwas künstlichern Combinationen. Der beschränkte Raum dieser Blätter erlaubt nur, mit Uebergehung des Einzelnen, hier das Hauptmoment zu berühren. Es bezeichnen
\begin{description}
\item[$p,q$] zwei (ungleiche positive ungerade) Primzahlen,
\item[$\alpha$] eine sogenannte \emph{radix primitiva} für den Modulus $p$, d. i. eine durch $p$ nicht theilbare (hier positive) ganze Zahl von der Art, dass keine niedrigere Potenz als $\alpha^{p-1}$ nach dem Modulus $p$ der Einheit congruent wird
\item[$x$] eine unbestimmte Grösse
\SourceLeaf{173}%
\item[$\xi$] die Function
\[
x-x^\alpha+x^\zeta-x^\eta+x^\theta-\text{etc.}-x^\lambda
\]
wo (des bequemern Drucks wegen) $\zeta,\eta,\theta\ldots\lambda$ statt der Zahlen $\alpha\alpha,\allowbreak \alpha^3,\allowbreak \alpha^4\ldots\allowbreak \alpha^{p-2}$ gesetzt sind;
\item[$\varepsilon$] die Einheit, positiv genommen, wenn $p$ von der Form $4k+1$, negativ, wenn $p$ von der Form $4k+3$ ist;
\item[$\delta$] die Einheit, positiv genommen, wenn wenigstens eine der Zahlen $p,q$ von der Form $4k+1$ ist, negativ, wenn beide von der Form $4k+3$ sind;
\item[$\gamma$] die Einheit, positiv genommen, wenn $q$ ein quadratischer Rest von $p$ ist, negativ, wenn $q$ quadratischer Nichtrest von $p$ ist;
\item[$\beta$] die Einheit, positiv genommen, wenn $p$ ein quadratischer Rest von $q$, negativ, wenn $p$ quadratischer Nichtrest von $q$ ist.
\end{description}

Nach diesen Vorbereitungen folgt leicht aus dem 51. Art. der \emph{Disquisitiones Arithmeticae}, dass die Function
\[
\xi^q-x^q+x^{q\alpha}-x^{q\zeta}+x^{q\eta}-x^{q\theta}+\text{etc.}+x^{q\lambda}
\]
entwickelt lauter durch $q$ theilbare Coëfficienten bekommt, und daher, wenn diese Function $=qX$ gesetzt wird, $X$ eine auch in Beziehung auf die Coëfficienten \emph{ganze} Function werde. Durch Schlüsse, in die näher einzugehen hier zu weitläufig sein würde, wird in der Abhandlung bewiesen, dass die Function $qX\xi$ mit $x^{p-1}+x^{p-2}+x^{p-3}+x^{p-4}+\text{etc.}+x+1$ dividirt, den Rest
\[
\varepsilon p(\delta p^{\frac12(q-1)}-\gamma)
\]
gibt, daher aus der Division der Function $X\xi$ mit demselben Divisor der Rest
\[
\frac{\varepsilon p(\delta p^{\frac12(q-1)}-\gamma)}{q}
\]
hervorgehen wird. Diese Grösse muss daher nothwendig eine ganze Zahl sein, woraus, weil $\delta\delta=1$ ist, leicht geschlossen wird, dass
\[
p^{\frac12(q-1)}-\gamma\delta
\]
durch $q$ theilbar sein müsse. Da nun auch $p^{\frac12(q-1)}-\beta$ durch $q$ nach einem bekannten Theorem theilbar ist, so wird nothwendig $\beta=\gamma\delta$ sein, woraus wiederum das Fundamental-Theorem von selbst folgt.

\SourceLeaf{174}%
Das Fundamental-Theorem, verbunden mit einigen bekannten Lehrsätzen, kann zwar zu einer ziemlich kurzen Auflösung der Aufgabe dienen, zu entscheiden, ob eine vorgegebene ganze positive Zahl von einer gegebenen Primzahl quadratischer Rest oder Nichtrest sei, wie in der Abhandlung ausführlich gezeigt ist. Allein bei weiterm Nachdenken über den dritten Beweis des Fundamental-Theorems kam der Verf. auf eine noch viel geschmeidigere Auflösung, welche die dritte Abtheilung der Abhandlung ausmacht, und wovon wir hier blos die Endregel hersetzen, indem wir die Entwickelung ihrer Gründe Kürze halber übergehen. Wenn entschieden werden soll, ob die ganze positive Zahl $b$, welche durch die Primzahl $a$ nicht theilbar ist, von dieser ein quadratischer Rest oder Nichtrest sei, so bilde man, ganz auf dieselbe Art, wie wenn der grösste gemeinschaftliche Divisor von $a$ und $b$ gesucht werden sollte, die Gleichungen
\[
\begin{aligned}
a&=\beta b+c\\
b&=\gamma c+d\\
c&=\delta d+e\\
d&=\varepsilon e+f\text{ u. s. w.}
\end{aligned}
\]
bis man in der Reihe der Zahlen $a,b,c,d,e,f$ u. s. w. auf .die Einheit kommt. Man. bezeichne die Zahlen $\frac12a,\frac12b,\frac12c,\frac12d$ u. s. w., mit Weglassung des ihnen anhängenden Bruches $\frac12$, in so fern einige der Zahlen $a,b,c,d$ u. s. w. ungerade sind, durch $a^{\prime},b^{\prime},c^{\prime},d^{\prime}$ u. s. w.; man nenne $\mu$ die Anzahl der in der Reihe $a^{\prime},b^{\prime},c^{\prime},d^{\prime}$ u. s. w. vorkommenden Folgen zweier ungeraden Zahlen unmittelbar nach einander, endlich nenne man $\nu$ die Anzahl derjenigen ungeraden Zahlen in der Reihe $\beta,\gamma,\delta,\varepsilon$ u. s. w., welchen in der Reihe $b^{\prime},c^{\prime},d^{\prime},e^{\prime}$ u. s. w. der Ordnung nach eine Zahl von der Form $4k+1$ oder $4k+2$ entspricht. Dieses vorausgesetzt, wird $b$ quadratischer Rest oder Nichtrest von $a$ sein, je nachdem $\mu+\nu$ gerade oder ungerade ist, den einzigen Fall ausgenommen, wo zugleich $b$ gerade und $a$ von der Form $8k+3$ oder $8k+5$ ist, in welchem von jener Regel das Gegentheil Statt findet, so dass ein gerades $\mu+\nu$ anzeigt, dass $b$ quadratischer Nichtrest von $a$ ist, ein ungerades $\mu+\nu$ hingegen, dass $b$ quadratischer Rest von $a$ ist.
\BookRule{.28\linewidth}

\clearpage
\SourceLeaf{175}%
\pdfbookmark[0]{Göttingische gelehrta Anzeigen. 1825 April 11.}{orig-notice1825april11}\hypertarget{orig-notice1825april11}{}\zlabel{orig-notice1825april11}
\begin{center}
\rule{.82\linewidth}{.35pt}\par
.Göttingische gelehrta Anzeigen.\quad 1825 April 11.\par
\rule{.82\linewidth}{.35pt}
\end{center}
Am 5. April überreichte Hr. Hofr. \textsc{Gauss} der Königl. Societät eine Vorlesung, überschrieben:
\begin{center}\itshape
Theoria Residuorum Biquadraticorum, Commentatio prima.
\end{center}

Die Theorie der quadratischen Reste bildet bekanntlich einen der interessantesten Theile der Höhern Arithmetik, welchen man jetzt nach vielfach wiederholten Untersuchungen als vollendet und abgeschlossen betrachten kann: die Geschichte desselben betreffende Nachrichten findet man in diesen Blättern 1808 Mai 12 und Sept. 19, und 1817 März 10. An letzterm Orte sind auch bereits einige vorläufige Nachrichten über die Nachforschungen mitgetheilt, welche der Verfasser der vorliegenden Abhandlung seit dem Jahre 1805 über die verwandte, eben so fruchtbare und interessante, aber sehr viel schwierigere Theorie der cubischen und biquadratischen Reste angestellt hatte. Obgleich schon damals im Besitz der wesentlichen Momente dieser Theorie, ist er doch bisher durch andere Arbeiten abgehalten, öffentlich etwas davon bekannt zu machen, und erst jetzt ist es ihm möglich geworden, sich mit der Ausarbeitung eines Theils dieser Untersuchungen zu beschäftigen. Der Anfang ist jetzt mit der Theorie der biquadratischen Reste gemacht, die der Theorie der quadratischen Reste näher verwandt ist, als die der cubischen. Inzwischen ist die gegenwärtige Abhandlung

\SourceLeaf{176}%
noch keinesweges dazu bestimmt, den überaus reichhaltigen Gegenstand zu erschöpfen. Die Entwickelung der \emph{allgemeinen} Theorie, welche eine ganz eigenthümliche Erweiterung des Feldes der höhern Arithmetik erfordert, bleibt vielmehr der künftigen Fortsetzung vorbehalten, während in diese erste Abhandlung diejenigen Untersuchungen aufgenommen sind, welche sich ohne eine solche Erweiterung vollständig darstellen liessen. Von den Resultaten kann in dieser Anzeige nur ein Theil ausgehoben werden.

Eine ganze Zahl $a$ heisst biquadratischer Rest der ganzen Zahl $p$, wenn es Zahlen der Form $x^4-a$ gibt, die durch $p$ theilbar sind; biquadratischer Nichtrest hingegen, wenn keine Zahlen jener Form durch $p$ theilbar sein können. Offenbar sind alle biquadratischen Reste von $p$ zugleich quadratische Reste derselben Zahl, und also alle quadratischen Nichtreste auch biquadratische Nichtreste: allein nicht alle quadratischen Reste sind zugleich biquadratische Reste. Es ist zureichend, die Untersuchungen auf den Fall einzuschränken, wo $p$ eine Primzahl von der Form $4n+1$, und $a$ nicht durch $p$ theilbar ist, da alle anderen Fälle sich leicht auf diesen zurückführen lassen.

Die Untersuchungen über diesen Gegenstand zerfallen in zwei Abtheilungen, je nachdem $p$ oder $a$ als gegeben angesehen wird. Die erstere ist von viel geringerer Schwierigkeit als die zweite, und verglichen mit letzterer als ganz elementarisch zu betrachten. Alles Wesentliche, was darüber zu sagen ist, enthält die Abhandlung vollständig.

Aus der zweiten Abtheilung hingegen sind hier nur erst einige specielle Fälle abgehandelt, die sich ohne zu grosse Zurüstungen abmachen liessen, und als Vorbereitungen zu der künftig zu gebenden allgemeinen Theorie dienen können. Dies sind diejenigen, wo $a=-1$, und $a=\pm2$ gesetzt wird. Der erstere Fall hat gar keine Schwierigkeit: es war auch schon in dem Werke, \emph{Disquisitiones Arithmeticae}, gezeigt, dass $-1$ ein biquadratischer Rest von $p$ ist, so oft $p$ die Form $8n+1$ hat, hingegen ein blos quadratischer Rest und biquadratischer Nichtrest von $p$, wenn $p$ von der Form $8n+5$ wird. Ganz anders verhält es sich mit dem Fall $a=\pm2$. Es ist zwar längst bekannt, dass $+2$ und $-2$ von $p$ quadratische und also auch biquadratische Nichtreste sind, wenn $p$ die Form $8n+5$ hat, und wenigstens quadratische Reste, wenn $p$ von der Form $8n+1$ ist, wie auch dass bei dieser Form von $p$ entweder $+2$ und $-2$ zugleich biquadratische Reste, oder zugleich biquadratische Nichtreste werden: 
\SourceLeaf{177}%
allein die Unterscheidung, welcher dieser beiden Fälle eintrete, ist eine Untersuchung von viel höherer Art, und es werden dazu in der Abhandlung zwei verschiedene Criterien entwickelt.

Das erste Criterium hängt mit der Zerlegung der Zahl $p$ in ein einfaches und ein doppeltes Quadrat zusammen, die bekanntlich (da, wie schon bemerkt ist, angenommen wird, dass $p$ eine Primzahl sei) immer möglich und nur auf Eine Art möglich ist. Setzt man $p=gg+2hh$, so wird $\pm2$ ein biquadratischer Rest von $p$, wenn $g$ von der Form $8n+1$ oder $8n+7$, ein biquadratischer Nichtrest hingegen, wenn $g$ von der Form $8n+3$ oder $8n+5$ ist.

Das zweite Criterium hängt zusammen mit der Zerlegung der Zahl $p$ in zwei Quadrate, die bekanntlich auch immer möglich und nur auf Eine Art möglich ist. Setzt man $p=ee+ff$, und nimmt an, dass $ee$ das ungerade, $ff$ das gerade Quadrat bedeutet, so bringt schon die vorausgesetzte Form von $p=8n+1$ mit sich, dass auch $\frac12f$ eine gerade Zahl wird, also $f$ entweder von der Form $8m$ oder von der Form $8m+4$: im ersten Fall nun wird $\pm2$ biquadratischer Rest, im andern biquadratischer Nichtrest von $p$ sein.

Wir deuten hier nur die Bemerkung an, wozu die höhere Arithmetik so oft Gelegenheit gibt, dass nicht so wohl die Schönheit und Einfachheit der Theoreme selbst, als die Schwierigkeit ihrer Begründung sie vorzüglich merkwürdig macht. Sobald man einmal veranlasst ist, das Dasein eines Zusammenhanges zwischen dem Verhalten der Zahl $\pm2$ und den beiden angeführten Zerlegungen der Zahl $p$ zu vermuthen, ist es äusserst leicht, diesen Zusammenhang durch Induction wirklich zu entdecken. Allein schon bei dem ersten Criterium ist der Beweis dafür nicht ganz leicht zu führen, viel tiefer versteckt liegt er aber bei dem zweiten, wo er mit anderweitigen subtilen Hülfsuntersuchungen innigst verkettet ist, die ihrerseits wieder zu einer merkwürdigen Erweiterung der Theorie der Kreistheilung führen. Diese wunderbare Verkettung der Wahrheiten ist es vorzüglich. was, wie man schon oft bemerkt hat, der höhern Arithmetik einen so eigenthümlichen Reiz gibt. Diese Begründungen selbst vertragen übrigens natürlich hier keinen Auszug, und müssen in der Abhandlung selbst nachgesehen werden. Allein ein paar andere neue arithmetische Theoreme, welche gleichfalls mit der Begründung des zweiten Criterium innigst verbunden sind, verdienen wohl, ihrer Einfachheit wegen, hier noch besonders herausgehoben zu werden.

Wenn $p$ eine Primzahl von der Form $4k+1$ ist, und $=ee+ff$ 
\SourceLeaf{178}%
gesetzt wird, so dass $ee$ das ungerade, $ff$ das gerade Quadrat bedeutet; wenn man ferner
\[
1\pdot2\pdot3\mathinner{.\,.\,.\,.\,.\,.}\ k=q
\]
\[
(k+1)(k+2)(k+3)\dotsfive2k=r
\]
setzt, so wird allemal $\pm e$ der kleinste Rest sein, welcher hervorgeht, indem man $\frac r{2q}$ mit $p$ dividirt, und $\pm f$ der kleinste Rest, welchen man aus der Division von $\frac12rr$ mit $p$ erhält (kleinsten Rest immer so verstanden, dass er zwischen den Grenzen $-\frac12p$ und $+\frac12p$ genommen wird). Die Zahl $\frac r{2q}$, welche für $p=5$ den Werth $1$ erhält, kann man für grössere Werthe von $p$ auch in folgende Form setzen
\[
\frac{6\pdot10\pdot14\pdot18\dotsfive(p-3)}{2\pdot3\pdot4\pdot5\dotsfive k}
\]
Es ist sehr merkwürdig, dass so die Zerlegung der Zahl $p$ in zwei Quadrate ganz auf directem Wege erhalten werden kann: aber fast noch merkwürdiger ist ein dabei Statt findender Nebenumstand. Allemal nemlich findet man durch dieses Verfahren die Wurzel des ungeraden Quadrates, $e$, mit positivem Zeichen, wenn $e$, positiv genommen, von der Form $4m+1$ ist, und mit negativem, wenn $e$ positiv genommen von der Form $4m+3$ ist. Hingegen hat für das Zeichen, mit welchem die Wurzel des geraden Quadrats, $f$, aus jener Operation hervorgeht, noch durchaus keine allgemeine Regel aufgefunden werden können, weder a priori, noch auf dem Wege der Induction, und der Verfasser empfiehlt daher, am Schlusse der Abhandlung, diesen Gegenstand den Freunden der höhern Arithmetik zu weiterer Nachforschung, überzeugt, dass mit dem Gelingen derselben sich zugleich eine ergiebige Quelle neuer Erweiterungen dieses schönen Theils der Mathematik eröffnen werde.
\BookRule{.28\linewidth}

\clearpage
\SourceLeaf{179}%
\pdfbookmark[0]{Göttingische gelehrte Anzeigen. 1831 April 23.}{orig-notice1831april23}\hypertarget{orig-notice1831april23}{}\zlabel{orig-notice1831april23}
\begin{center}
\rule{.82\linewidth}{.35pt}\par
Göttingische gelehrte Anzeigen.\quad 1831 April 23.\par
\rule{.82\linewidth}{.35pt}
\end{center}
Eine am 15. April von dem Hofr. \textsc{Gauss} der Königl. Societät überreichte Vorlesung:
\begin{center}\itshape
Theoria residuorum biquadraticorum, commentatio secunda,
\end{center}
ist die Fortsetzung der bereits im sechsten Bande der \emph{Commentationes novae} abgedruckten Abhandlung, wovon auch in unsern Blättern zu seiner Zeit 1825 April 11 eine Anzeige gemacht war. Auch diese Fortsetzung, obgleich mehr als doppelt stärker wie die erste Abhandlung, erschöpft den überaus reichhaltigen Gegenstand noch nicht, und erst einer künftigen dritten Abhandlung wird die Vollendung des Ganzen vorbehalten bleiben.

Obgleich die Grundbegriffe dieser Lehren und der Inhalt der ersten Abhandlung als allen, die aus der höhern Arithmetik ein Studium gemacht haben, bekannt vorausgesetzt werden können, wollen wir doch jene zur Bequemlichkeit solcher Freunde dieses Theils der Mathematik, welchen die erste Abhandlung nicht gleich zur Hand ist, hier kurz in Erinnerung bringen. In Beziehung auf eine beliebige ganze Zahl $p$ heisst eine andere $k$ ein biquadratischer Rest, wenn es Zahlen der Form $x^4-k$ gibt, die durch $p$ theilbar sind; im entgegengesetzten Fall heisst sie biquadratischer Nichtrest von $p$. Es ist zureichend, sich hiebei auf den Fall einzuschränken, wo $p$ eine Primzahl der Form $4n+1$, und $k$ durch
\SourceLeaf{180}%
dieselbe nicht theilbar ist, da alle andere Fälle entweder für sich klar, oder auf diesen zurückzuführen sind.

Für einen solchen \emph{gegebenen} Werth von $p$ zerfallen sämmtliche durch $p$ nicht theilbare Zahlen in \emph{vier} Classen, wovon die eine die biquadratischen Reste, eine zweite solche biquadratische Nichtreste, die quadratische Reste von $p$ sind, enthält, und in die beiden übrigen die biquadratischen Nichtreste, welche zugleich quadratische Nichtreste sind, vertheilt werden. Das Princip dieser Vertheilung besteht darin, dass allemal entweder $k^n-1$, oder $k^n+1$, oder $k^n-f$, oder $k^n+f$ durch $p$ theilbar sein wird, wo $f$ eine ganze Zahl bedeutet, die $ff+1$ durch $p$ theilbar macht. Jeder, dem die elementarische Terminologie bekannt ist, sieht von selbst, wie diese Worterklärungen in dieselbe eingekleidet werden.

Die Theorie dieser Classificirung nicht nur für den an der Oberfläche liegenden Fall $k=-1$, sondern auch für die, subtile Hülfsuntersuchungen erfordernden, Fälle $k=\pm2$, findet sich in der ersten Abhandlung ganz vollendet. Im Anfang der gegenwärtigen Abhandlung wird nun zu grösseren Werthen von $k$ fortgeschritten: man braucht aber dabei zunächst nur solche in Betracht zu ziehen, die selbst Primzahlen sind, und der Erfolg zeigt, dass die Resultate am einfachsten ausfallen, wenn man die Werthe positiv oder negativ nimmt, je nachdem sie, absolut betrachtet, von der Form $4m+1$ oder $4m+3$ sind. Die Induction gibt hier sofort mit grosser Leichtigkeit eine reiche Ernte von neuen Lehrsätzen, wovon wir hier nur ein paar anführen. Die Numerirung der Classen mit $1,2,3,4$ wird auf die Fälle bezogen, wo $k^n$ den Zahlen $1,f,-1,-f$ congruent wird; zugleich ist für die Zahl $f$ immer derjenige Werth angenommen, welcher $a+bf$ durch $p$ theilbar macht, wenn $aa+bb$ die Zerlegung von $p$ in ein ungerades und ein gerades Quadrat vorstellt. So findet sich durch die Induction, dass die Zahl $-3$ allemal zu der Classe $1,2,3,4$ gehört, je nachdem $b,a+b,a,a-b$ durch $3$ theilbar ist; dass die Zahl $+5$ der Reihe nach zu jenen Classen gehört, je nachdem $b,a-b,a,a+b$ durch $5$ theilbar ist; dass die Zahl $-7$ in die Classe $1$ fällt, wenn $a$ oder $b$; in die Classe $2$, wenn $a-2b$ oder $a-3b$; in die Classe $3$, wenn $a-b$ oder $a+b$; in die Classe $4$, wenn $a+2b$ oder $a+3b$ durch $7$ theilbar ist. Aehnliche Theoreme ergeben sich in Beziehung auf die Zahlen $-11,+13,+17,-19,-23$ u. s. f. So leicht sich aber alle dergleichen specielle Theoreme durch die Induction entdecken lassen, so schwer scheint

\SourceLeaf{181}%
es, auf diesem Wege ein allgemeines Gesetz für diese Formen aufzufinden, wenn auch manches Gemeinschaftliche bald in die Augen fällt, und noch viel schwerer ist es, für diese Lehrsätze die Beweise zu finden. Die für die Zahlen $+2$ und $-2$ in der ersten Abhandlung gebrauchten Methoden vertragen hier keine Anwendung mehr, und wenn gleich andere Methoden ebenfalls das, was sich auf die erste und dritte Classe bezieht, zu erledigen dienen könnten, so zeigen sich doch solche zur Begründung von \emph{vollständigen} Beweisen untauglich.

Man erkennt demnach bald, dass man in dieses reiche Gebiet der höhern Arithmetik nur auf ganz neuen Wegen eindringen kann. Der Verf. hatte schon in der ersten Abhandlung eine Andeutung gegeben, dass dazu eine eigenthümliche Erweiterung des ganzen Feldes der höhern Arithmetik wesentlich erforderlich ist, ohne damals sich näher darüber zu erklären, worin dieselbe bestehe: die gegenwärtige Abhandlung ist dazu bestimmt, diesen Gegenstand ins Licht zu setzen.

Es ist dieses nichts anders, als dass für die wahre Begründung der Theorie der biquadratischen Reste das Feld der höhern Arithmetik, welches man sonst nur auf die reellen ganzen Zahlen ausdehnte, auch über die imaginären erstreckt werden, und diesen das völlig gleiche Bürgerrecht mit jenen eingeräumt werden muss. Sobald man dies einmal eingesehen hat, erscheint jene Theorie in einem ganz neuen Lichte, und ihre Resultate gewinnen eine höchst überraschende Einfachheit.

Ehe jedoch in diesem erweiterten Zahlengebiet die Theorie der biquadratischen Reste selbst entwickelt werden kann, müssen in jenem die dieser Theorie vorangehenden Lehren der höhern Arithmetik, die bisher nur in Beziehung auf reelle Zahlen bearbeitet sind, an dieser Erweiterung Theil nehmen. Von diesen vorgängigen Untersuchungen können wir hier nur Einiges anführen. Der Verf. nennt jede Grösse $a+bi$, wo $a$ und $b$ reelle Grössen bedeuten, und $i$ der Kürze wegen anstatt $\surd-1$ geschrieben ist, eine complexe ganze Zahl, wenn zugleich $a$ und $b$ ganze Zahlen sind. Die complexen Grössen stehen also nicht den reellen entgegen, sondern enthalten diese als einen speciellen Fall, wo $b=0$, unter sich. Zur bequemern Handhabung war es erforderlich, mehrere auf die complexen Grössen sich beziehende Begriffsbildungen mit besondern Benennungen zu belegen, welche wir aber in dieser Anzeige zu umgehen suchen werden.

So wie in der Arithmetik der reellen Zahlen nur von zwei Einheiten, der positiven und negativen, die Rede ist, so haben wir in der Arithmetik der 
\SourceLeaf{182}%
complexen Zahlen vier Einheiten $+1$, $-1$, $+i$, $-i$. \emph{Zusammengesetzt} heisst eine complexe ganze Zahl, wenn sie das Product aus zwei von der Einheit verschiedenen ganzen Factoren ist; eine complexe Zahl hingegen, die eine \emph{solche} Zerlegung in Factoren nicht zulässt, heisst eine complexe Primzahl. So ist z. B. die reelle Zahl $3$, auch als complexe Zahl betrachtet, eine Primzahl, während $5$ als complexe Zahl zusammengesetzt ist $=(1+2i)(1-2i)$. Eben so wie in der höhern Arithmetik der reellen Zahlen spielen auch in dem erweiterten Felde dieser Wissenschaft die Primzahlen eine Hauptrolle.

Wird eine complexe ganze Zahl $a+bi$ als Modulus angenommen, so lassen sich $aa+bb$ unter sich nicht congruente, und nicht mehrere, complexe Zahlen aufstellen, von denen eine jede vorgegebene ganze complexe Zahl congruent sein muss, und die man ein vollständiges System incongruenter Reste nennen kann. Die sogenannten kleinsten und absolut kleinsten Reste in der Arithmetik der reellen Zahlen haben auch hier ihr vollkommenes Analogon. So besteht z. B. für den Modulus $1+2i$ das vollständige System der absolut kleinsten Reste aus den Zahlen $0$, $1$, $i$, $-1$ und $-i$. Fast die sämmtlichen Untersuchungen der vier ersten Abschnitte der \emph{Disquisitiones Arithmeticae} finden mit einigen Modificationen, auch in der erweiterten Arithmetik ihren Platz. Das berühmte \textsc{Fermat}sche Theorem z. B. nimmt hier folgende Gestalt an: Wenn $a+bi$ eine complexe Primzahl ist, und $k$ eine durch jene nicht theilbare complexe Zahl, so ist immer $k^{aa+bb-1}\equiv1$ für den Modulus $a+bi$. Ganz besonders merkwürdig ist es aber, dass das Fundamentaltheorem für die quadratischen Reste in der Arithmetik der complexen Zahlen sein vollkommenes, nur hier noch einfacheres, Gegenstück hat; sind nemlich $a+bi$, $A+Bi$ complexe Primzahlen, so dass $a$ und $A$ ungerade, $b$ und $B$ gerade sind, so ist die erste quadratischer Rest der zweiten, wenn die zweite quadratischer Rest der ersten ist, hingegen die erste quadratischer Nichtrest der zweiten, wenn die zweite quadratischer Nichtrest der ersten ist.

Indem die Abhandlung nach diesen Voruntersuchungen zu der Lehre von den biquadratischen Resten selbst übergeht, wird zuvörderst anstatt der blossen Unterscheidung zwischen biquadratischen Resten und Nichtresten eine Vertheilung der durch den Modulus nicht theilbaren Zahlen in vier Classen festgesetzt. Ist nemlich der Modulus eine complexe Primzahl $a+bi$, wo immer $a$ ungerade, $b$ gerade vorausgesetzt, und der Kürze wegen $p$ statt $aa+bb$ geschrieben wird, und $k$ eine complexe durch $a+bi$ nicht theilbare Zahl, so wird allemal $k^{\frac14(p-1)}$
\SourceLeaf{183}%
einer der Zahlen $+1,+i,-1,-i$ congruent sein, und dadurch eine Vertheilung sämmtlicher durch $a+bi$ nicht theilbarer Zahlen in vier Classen begründet, denen der Reihe nach der biquadratische Character $0,1,2,3$ beigelegt wird. Offenbar bezieht sich der Character $0$ auf die biquadratischen Reste, die übrigen auf die biquadratischen Nichtreste, und zwar so, dass dem Character $2$ zugleich quadratische\textperiodcentered\ Reste, den Charactern $1$ und $3$ hingegen quadratische Nichtreste entsprechen.

Man erkennt leicht, dass es hauptsächlich darauf ankommt, diesen Character blos für solche Werthe von $k$ bestimmen zu können, die selbst complexe Primzahlen sind, und hier führt sogleich die Induction zu höchst einfachen Resultaten.

Wird zuerst $k=1+i$ gesetzt, so zeigt sich, dass der Character dieser Zahl allemal $\equiv\frac18(-aa+2ab-3bb+1)(\mathrm{mod.}\ 4)$ wird, und ähnliche Ausdrücke finden sich für die Fälle $k=1-i$, $k=-1+i$, $k=-1-i$.

Ist hingegen $k=\alpha+\beta i$ eine solche Primzahl, wo $\alpha$ ungerade und $\beta$ gerade ist, so ergibt sich durch die Induction sehr leicht ein dem Fundamentaltheorem für die quadratischen Reste ganz analoges Reciprocitätsgesetz, welches am einfachsten auf folgende Art ausgedrückt werden kann:

Wenn sowohl $\alpha+\beta-1$ als $a+b-1$ durch $4$ theilbar sind (auf welchen Fall alle übrigen leicht zurückgeführt werden können), und der Character der Zahl $\alpha+\beta i$ in Beziehung auf den Modulus $a+bi$ durch $\lambda$, hingegen der Character von $a+bi$ in Beziehung auf den Modulus $\alpha+\beta i$ durch $l$ bezeichnet wird: so ist $\lambda=l$, wenn zugleich eine der Zahlen $\beta,b$ (oder beide) durch $4$ theilbar ist. hingegen $\lambda=l\pm2$, wenn keine der Zahlen $\beta,b$ durch $4$ theilbar ist.

Diese Theoreme enthalten im Grunde alles Wesentliche der Theorie der biquadratischen Reste in sich: so leicht es aber war, sie durch Induction zu entdecken, so schwer ist es, strenge Beweise für sie zu geben, besonders für das zweite, das Fundamentaltheorem der biquadratischen Reste. Wegen des grossen Umfanges, zu welchem schon die gegenwärtige Abhandlung angewachsen ist, sah sich der Verfasser genöthigt, die Darstellung des Beweises für das letztere Theorem, in dessen Besitz er seit $20$ Jahren ist, für eine künftige dritte Abhandlung zurückzulassen. Dagegen ist in vorliegender Abhandlung noch der vollständige Beweis für das erstere die Zahl $1+i$ betreffende Theorem (von welchem die 
\SourceLeaf{184}%
anderen für $1-i$, $-1+i$, $-1-i$ abhängig sind) mitgetheilt, welcher schon einigen Begriff von der Verwicklung des Gegenstandes geben kann.

Wir haben nun noch einige allgemeine Anmerkungen beizufügen. Die Versetzung der Lehre von den biquadratischen Resten in das Gebiet der complexen Zahlen könnte vielleicht manchem, der mit der Natur der imaginären Grössen weniger vertraut und in falschen Vorstellungen davon befangen ist, anstössig und unnatürlich scheinen, und die Meinung veranlassen, dass die Untersuchung dadurch gleichsam in die Luft gestellt sei, eine schwankende Haltung bekomme, und sich von der Anschaulichkeit ganz entferne. Nichts würde ungegründeter sein, als eine solche Meinung. Im Gegentheil ist die Arithmetik der complexen Zahlen der anschaulichsten Versinnlichung fähig, und wenngleich der Verf. in seiner diesmaligen Darstellung eine rein arithmetische Behandlung befolgt hat, so hat er doch auch für diese die Einsicht lebendiger machende und deshalb sehr zu empfehlende Versinnlichung die nöthigen Andeutungen gegeben. welche für selbstdenkende Leser zureichend sein werden. So wie die absoluten ganzen Zahlen durch eine in einer geraden Linie unter gleichen Entfernungen geordnete Reihe von Punkten dargestellt werden, in der der Anfangspunkt die Zahl $0$, der nächste die Zahl $1$ u. s. w. vertritt; und so wie dann zur Darstellung der negativen Zahlen nur eine unbegrenzte Verlängerung dieser Reihe auf der entgegengesetzten Seite des Anfangspunkts erforderlich ist: so bedarf es zur Darstellung der complexen ganzen Zahlen nur des Zusatzes, dass jene Reihe als in einer bestimmten unbegrenzten Ebene befindlich angesehen, und parallel mit ihr auf beiden Seiten eine unbeschränkte Anzahl ähnlicher Reihen in gleichen Abständen von einander angenommen werde, so dass wir anstatt einer Reihe von Punkten ein System von Punkten vor uns haben, die sich auf eine zweifache Art in Reihen von Reihen ordnen lassen, und zur Bildung einer Eintheilung der ganzen Ebene in lauter gleiche Quadrate dienen. Der nächste Punkt bei $0$ in der ersten Nebenreihe auf der einen Seite der Reihe, welche die reellen Zahlen repräsentirt, bezieht sich dann auf die Zahl $i$, so wie der nächste Punkt bei $0$ in der ersten Nebenreihe auf der andern Seite auf $-i$ u. s. f. Bei dieser Darstellung wird die Ausführung der arithmetischen Operationen in Beziehung auf die complexen Grössen, die Congruenz, die Bildung eines vollständigen Systems incongruenter Zahlen für einen gegebenen Modulus u. s. f. einer Versinnlichung fähig, die nichts zu wünschen übrig lässt.

\SourceLeaf{185}%
Von der andern Seite wird hiedurch die wahre Metaphysik der imaginären Grössen in ein neues helles Licht gestellt.

Unsere allgemeine Arithmetik, von deren Umfang die Geometrie der Alten so weit überflügelt wird, ist ganz die Schöpfung der neuern Zeit. Ursprünglich ausgehend von dem Begriff der absoluten ganzen Zahlen hat sie ihr Gebiet stufenweise erweitert; zu den ganzen Zahlen sind die gebrochenen, zu den rationalen die irrationalen, zu den positiven die negativen, zu den reellen die imaginären hinzugekommen. Dies Vorschreiten ist aber immer anfangs mit furchtsam zögerndem Schritt geschehen. Die ersten Algebraisten nannten noch die negativen Wurzeln der Gleichungen falsche Wurzeln, und sie sind es auch, wo die Aufgabe, auf welche sie sich beziehen, so eingekleidet vorgetragen ist, dass die Beschaffenheit der gesuchten Grösse kein Entgegengesetztes zulässt. Allein so wenig man in der \emph{Allgemeinen} Arithmetik Bedenken hat, die gebrochenen Zahlen mit aufzunehmen, obgleich es so viele zählbare Dinge gibt, wobei eine Bruchzahl ohne Sinn ist, eben so wenig durften in jener den negativen Zahlen gleiche Rechte mit den positiven deshalb versagt werden, weil unzählige Dinge kein Entgegengesetztes zulassen: die Realität der negativen Zahlen ist hinreichend gerechtfertigt, da sie in unzähligen andern Fällen ein adäquates Substrat finden. Darüber ist man nun freilich seit langer Zeit im Klaren: allein die den reellen Grössen gegenübergestellten imaginären --- ehemals. und hin und wieder noch jetzt, obwohl unschicklich, \emph{unmögliche} genannt --- sind noch immer weniger eingebürgert als nur geduldet, und erscheinen also mehr wie ein an sich inhaltleeres Zeichenspiel, dem man ein denkbares Substrat unbedingt abspricht, ohne doch den reichen Tribut, welchen dieses Zeichenspiel zuletzt in den Schatz der Verhältnisse der reellen Grössen steuert, verschmähen zu wollen.

Der Verf. hat diesen hochwichtigen Theil der Mathematik seit vielen Jahren aus einem verschiedenen Gesichtspunkt betrachtet, wobei den imaginären Grössen eben so gut ein Gegenstand untergelegt werden kann, wie den negativen: es hat aber bisher an einer Veranlassung gefehlt, dieselbe öffentlich bestimmt auszusprechen, wenn gleich aufmerksame Leser die Spuren davon in der $1799$ erschienenen Schrift über die Gleichungen, und in der Preisschrift über die Umbildung der Flächen leicht wiederfinden werden. In der gegenwärtigen Abhandlung sind die Grundzüge davon kurz angegeben; sie bestehen in Folgendem.

Positive und negative Zahlen können nur da eine Anwendung finden, wo

\SourceLeaf{186}%
das gezählte ein Entgegengesetztes hat, was mit ihm vereinigt gedacht der Vernichtung gleich zu stellen ist. Genau besehen findet diese Voraussetzung nur da Statt, wo nicht Substanzen (für sich denkbare Gegenstände) sondern Relationen zwischen je zweien Gegenständen das gezählte sind. Postulirt wird dabei, dass diese Gegenstände auf eine bestimmte Art in eine Reihe geordnet sind z. B. $A,B,C,D\dotsfour$, und dass die Relation des $A$ zu $B$ als der Relation des $B$ zu $C$ u. s. w. gleich betrachtet werden kann. Hier gehört nun zu dem Begriff der Entgegensetzung nichts weiter als der \emph{Umtausch} der Glieder der Relation, so dass wenn die Relation (oder der Uebergang) von $A$ zu $B$ als $+1$ gilt, die Relation von $B$ zu $A$ durch $-1$ dargestellt werden muss. Insofern also eine solche Reihe auf beiden Seiten unbegrenzt ist, repräsentirt jede reelle ganze Zahl die Relation eines beliebig als Anfang gewählten Gliedes zu einem bestimmten Gliede der Reihe.

Sind aber die Gegenstände von solcher Art, dass sie nicht in Eine, wenn gleich unbegrenzte, Reihe geordnet werden können, sondern sich nur in Reihen von Reihen ordnen lassen, oder was dasselbe ist, bilden sie eine Mannigfaltigkeit von zwei Dimensionen; verhält es sich dann mit den Relationen einer Reihe zu einer andern oder den Uebergängen aus einer in die andere auf eine ähnliche Weise wie vorhin mit den Uebergängen von einem Gliede einer Reihe zu einem andern Gliede derselben Reihe, so bedarf es offenbar zur Abmessung des Ueberganges von einem Gliede des Systems zu einem andern ausser den vorigen Einheiten $+1$ und $-1$ noch zweier andern unter sich auch entgegengesetzten $+i$ und $-i$. Offenbar muss aber dabei noch postulirt werden, dass die Einheit $i$ allemal den Uebergang von einem gegebenen Gliede einer Reihe zu einem \emph{bestimmten} Gliede der unmittelbar angrenzenden Reihe bezeichne. Auf diese Weise wird also das System auf eine doppelte Art in Reihen von Reihen geordnet werden können.

Der Mathematiker abstrahirt gänzlich von der Beschaffenheit der Gegenstände und dem Inhalt ihrer Relationen; er hat es blos mit der Abzählung und Vergleichung der Relationen unter sich zu thun: insofern ist er eben so, wie er den durch $+1$ und $-1$ bezeichneten Relationen, an sich betrachtet, Gleichartigkeit beilegt, solche auf alle vier Elemente $+1$, $-1$, $+i$ und $-i$ zu erstrecken befugt.

Zur Anschauung lassen sich diese Verhältnisse nur durch eine Darstellung
\SourceLeaf{187}%
im Raume bringen, und der einfachste Fall ist, wo kein Grund vorhanden ist, die Symbole der Gegenstände anders als quadratisch anzuordnen, indem man nemlich eine unbegrenzte Ebene durch zwei Systeme von Parallellinien, die einander rechtwinklig durchkreuzen, in Quadrate vertheilt, und die Durchschnittspunkte zu den Symbolen wählt. Jeder solche Punkt $A$ hat hier vier Nachbaren, und wenn man die Relation des $A$ zu einem benachbarten Punkte durch $+1$ bezeichnet, so ist die durch $-1$ zu bezeichnende von selbst bestimmt, während man, welche der beiden andern man will, für $+i$ wählen, oder den sich auf $+i$ beziehenden Punkt nach Gefallen \emph{rechts} oder \emph{links} nehmen kann. Dieser Unterschied zwischen rechts und links ist, so bald man vorwärts und rückwärts \emph{in} der Ebene, und oben und unten in Beziehung auf die beiden Seiten der Ebene einmal (nach Gefallen) festgesetzt hat, \emph{in sich} völlig bestimmt, wenn wir gleich unsere Anschauung dieses Unterschiedes andern \emph{nur} durch Nachweisung an wirklich vorhandenen materiellen Dingen mittheilen können\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Beide Bemerkungen hat schon \textsc{Kant} gemacht, aber man begreift nicht, wie dieser scharfsinnige Philosoph in der ersteren einen Beweis für seine Meinung, dass der Raum \emph{nur} Form unserer äussern Anschauung sei, zu finden glauben konnte, da die zweite so klar das Gegentheil, und dass der Raum unabhängig von unserer Anschauungsart eine reelle Bedeutung haben muss, beweiset.}\endgroup. Wenn man aber auch über letzteres sich entschlossen hat, sieht man, dass es doch von unserer Willkür abhing, welche von den beiden in Einem Punkte sich durchkreuzenden Reihen wir als Hauptreihe, und welche Richtung in ihr man als auf positive Zahlen sich beziehend ansehen wollten; man sieht ferner, dass wenn man die vorher als $+i$ behandelte Relation für $+1$ nehmen will, man nothwendig die vorher durch $-1$ bezeichnete Relation für $+i$ nehmen muss. Das heisst aber, in der Sprache der Mathematiker, $+i$ ist mittlere Proportionalgrösse zwischen $+1$ und $-1$ oder entspricht dem Zeichen $\surd-1$: wir sagen absichtlich nicht \emph{die} mittlere Proportionalgrösse, denn $-i$ hat offenbar gleichen Anspruch. Hier ist also die Nachweisbarkeit einer anschaulichen Bedeutung von $\surd-1$ vollkommen gerechtfertigt, und mehr bedarf es nicht, um diese Grösse in das Gebiet der Gegenstände der Arithmetik zuzulassen.

Wir haben geglaubt, den Freunden der Mathematik durch diese kurze Darstellung der Hauptmomente einer neuen Theorie der sogenannten imaginären Grössen einen Dienst zu erweisen. Hat man diesen Gegenstand bisher aus einem falschen Gesichtspunkt betrachtet und eine geheimnissvolle Dunkelheit dabei 
\SourceLeaf{188}%
gefunden, so ist dies grossentheils den wenig schicklichen Benennungen zuzuschreiben. Hätte man $+1$, $-1$, $\surd-1$ nicht positive, negative, imaginäre (oder gar unmögliche) Einheit, sondern etwa directe, inverse, laterale Einheit genannt, so hätte von einer solchen Dunkelheit kaum die Rede sein können. Der Verf. hat sich vorbehalten, den Gegenstand, welcher in der vorliegenden Abhandlung eigentlich nur gelegentlich berührt ist, künftig vollständiger zu bearbeiten, wo dann auch die Frage, warum die Relationen zwischen Dingen, die eine Mannigfaltigkeit von mehr als zwei Dimensionen darbieten, nicht noch andere in der allgemeinen Arithmetik zulässige Arten von Grössen liefern können, ihre Beantwortung finden wird.
\BookRule{.28\linewidth}

\clearpage
\SourceLeaf{189}%
\thispagestyle{empty}
\pdfbookmark[0]{Anzeigen nicht eigner Schriften}{orig-other-notices-title}\hypertarget{orig-other-notices-title}{}\zlabel{orig-other-notices-title}
\begin{center}
\vspace*{1in}{\Large ANZEIGEN\par}
\vspace{.4in}{\large NICHT EIGNER\par}
\vspace{.4in}{\Large SCHRIFTEN.\par}
\end{center}

\clearpage
\SourceLeaf{191}%
\GaussNewcommand{\BookRunningTitle}{Anzeigen nicht eigner Schriften}
\pdfbookmark[1]{Recherches sur l'irréductibilité. Anzeige 1809 März 11}{orig-notice-1809-03-11}
\begin{center}
\rule{.86\linewidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 1809 März 11.\par
\rule{.86\linewidth}{.3pt}
\end{center}
\begin{center}
\emph{Recherches sur l'irréductibilité Arithmétique et Géométrique des nombres et de leurs puissances.}\quad 1808.\quad (Ohne Druckort.\quad 25 S. in gr. Quart.)
\end{center}

Eine Schrift, deren Zweck dahin geht, die irrationalen Wurzelgrössen in Gestalt von rationalen Grössen darzustellen. Wir müssen uns begnügen, die Freunde der Mathematik auf dieses Werkchen aufmerksam gemacht zu haben, da die Grenzen dieser Blätter uns nicht verstatten, in die Darstellung und Prüfung des dem Verf. eigenthümlichen Gesichtspunkts und der von der gewöhnlichen ganz abgehenden Behandlung der Wurzelgrössen hier umständlicher einzugehen.

\Needspace{8\baselineskip}
\pdfbookmark[1]{Chernac, Cribrum Arithmeticum. Anzeige 1812 März 23}{orig-notice-1812-03-23}
\begin{center}
\rule{.86\linewidth}{.3pt}\par
Göttingische Gelehrte Anzeigen.\quad 1812 März 23.\par
\rule{.86\linewidth}{.3pt}
\end{center}
\emph{Cribrum Arithmeticum, sive tabula continens numeros primos a compositis segregatos, occurrentes in serie numerorum ab unitate progredientium usque ad decies centena milia et ultra haec ad viginti millia} $(1020000)$. \emph{Numeris compositis, per} $2$, $3$, $5$ \emph{non dividuis, adscripti sunt divisores simplices, non minimi tantum, sed omnino}
\SourceLeaf{192}%
\emph{omnes. Confecit} \textsc{Ladislaus Chernac}, \emph{Pannonius, A. L. M. Philos. et Medic. Doctor, in almo lyceo Daventriensi philosophiae professor. Daventriae} 1811. (Auf Kosten des Verfassers, gedruckt bei J. H. Lange.\quad XXII u. 1022 S. gr. Quart.)

Der vollständige Titel dieses wichtigen und sehr verdienstlichen Werks bezeichnet den Inhalt schon hinreichend: es ist eine durch eine eben so sorgfältige als mühsame Arbeit von mehreren Jahren berechnete Tafel für alle einfache Factoren aller durch $2$, $3$ und $5$ nicht theilbaren Zahlen von $1$ bis $1020000$, sauber und, soviel wir bei hin und wider angestellter Prüfung gefunden haben, sehr correct gedruckt. Wie schätzbar ein solches der Arithmetik gemachtes Geschenk sei, beurtheilt ein Jeder leicht, der viel mit grössern Zahlenrechnungen zu thun hat. Der Verf. verdient doppelten Dank, sowohl für seine höchst mühsame Arbeit selbst, wodurch er seinen Namen den unvergesslichen von \textsc{Rhaeticus}, \textsc{Pitiscus}, \textsc{Brigg}, \textsc{Vlacq}, \textsc{Wolfram}, \textsc{Taylor} u. A. zugesellt hat, als für den gewiss sehr erheblichen auf den Druck gemachten Aufwand, wofür sich sonst schwerlich ein Verleger gefunden haben möchte. Schon öfters sind dergleichen Tafeln, obwohl meistens in geringerer Ausdehnung, berechnet, aber entweder ganz im Manuscripte geblieben, oder im Abdruck nicht vollendet. \textsc{Lambert} munterte bekanntlich ehedem nach besten Kräften zur Fortsetzung der \textsc{Pell}schen, bis $100000$ gehenden und oft abgedruckten, Tafel auf, und einer von \textsc{Bernoulli} in \textsc{Lambert}'s Briefwechsel gegebenen Nachricht zufolge hatte \textsc{Oberreit} sie bis $500000$ fortgeführt, wovon die Abschrift in \textsc{Schulze}'s Hände gekommen war. \textsc{Anton Felkel} hatte sie, wie in der Monatl. Correspondenz 2. Bd. S. 223 berichtet wird, bis zu zwei Millionen in der Handschrift vollendet, und wollte sie späterhin bis $2460000$ geben; allein was davon in Wien auf öffentliche Kosten bereits gedruckt war, wurde, weil sich keine Käufer fanden, im Türkenkriege zu Patronen verbraucht! So ging eine verdienstliche vieljährige Arbeit für das Publicum verloren: um so mehr hielten wir es für Pflicht, die Erscheinung des gegenwärtigen Werks hier anzuzeigen. Die erste Million ist nun für Jedermanns Gebrauch da; und wer Gelegenheit und Eifer für diesen Gegenstand hat, möge daher seine Mühe auf das Weitere richten.

\SourceLeaf{193}%
\Needspace{8\baselineskip}
\pdfbookmark[1]{Burckhardt, deuxième million. Anzeige 1814 November 3}{orig-notice-1814-11-03}
\begin{center}
\rule{.86\linewidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 1814 November 3.\par
\rule{.86\linewidth}{.3pt}
\end{center}
\emph{Tables des diviseurs pour tous les nombres du deuxième million, ou plus exactement depuis} $1020000$ \emph{à} $2028000$, \emph{avec les nombres premiers qui s'y trouvent. Par} \textsc{J. Ch. Burckhardt}, \emph{membre de l'institut impérial, du bureau des longitudes de France, et de plusieurs autres sociétés savantes. Paris}, 1814. \emph{M\textsuperscript{me} V\textsuperscript{e} Courcier}. (VIII. u. 112 S. in Folio.)

Früher, als wir bei der Anzeige der die erste Million umfassenden Factorentafel von \textsc{Chernac} zu hoffen gewagt hätten, können wir schon die Vollendung und Erscheinung einer ähnlichen Tafel für die zweite Million berichten. Der verdiente Verfasser, dessen Name schon die grösste Sorgfalt und Genauigkeit verbürgt, hat sich durch diese mühsame Arbeit alle Freunde der Arithmetik sehr verpflichtet. \textsc{Chernac}'s Tafel für die erste Million gibt alle einfachen Factoren; die \textsc{Burckhardt}'sche für die zweite hingegen nur jedesmal den kleinsten Divisor. Die vollständige Zerlegung einer Zahl der zweiten Million erfordert also die Division mit dem kleinsten Divisor und das Aufsuchen des Quotienten in der \textsc{Chernac}'schen Tafel: allein diese kleine Mühe ist von gar keiner Erheblichkeit gegen den grossen Vortheil, die Tafel in einem so viel kleineren Raum zu besitzen, wobei die Aussicht bleibt, mit der Zeit die Tafel noch bis zu zehn Millionen ausgedehnt zu sehen. Die Zusammendrängung in den kleinen Band hat der Verfasser theils durch die Beschränkung auf den kleinsten Divisor, theils durch einen möglichst öconomischen Druck möglich gemacht. Wenn $a$ unbestimmt jede der achtzig Zahlen unter $300$ bedeutet, die durch $2$, $3$ und $5$ nicht theilbar sind, so ist überhaupt jede durch $2$, $3$ und $5$ nicht theilbare Zahl in der Form $300n+a$ begriffen. Alle achtzig Zahlen, für welche $n$ einerlei Werth hat, finden sich in Einer verticalen Columne, und solcher Columnen enthält jede Seite dreissig. Jede Seite umfasst also von neuntausend in der natürlichen Ordnung fortschreitenden Zahlen alle, welche durch $2$, $3$ oder $5$ nicht theilbar sind.

Die Methode, nach welcher Herr \textsc{Burckhardt} seine Tafel construirt hat, verdient hier noch eine besondere Erwähnung. Er liess ein Netz in Kupfer stechen, wo durch $81$ horizontale und $78$ verticale Linien ein in $80\times77$ d. i. $6160$ kleine Quadrate getheiltes Rechteck gebildet wurde, und davon die nöthige Anzahl von Abdrücken machen. An der Seite konnten sogleich die achtzig Werthe
\SourceLeaf{194}%
von $a$ mit gestochen werden; die Werthe von $300n$ in fortlaufender Ordnung wurden mit der Feder über die $77$ verticalen Columnen geschrieben. So stellt jedes Blatt alle durch $2$, $3$ und $5$ nicht theilbaren Zahlen vor, welche unter je $23100$ in natürlicher Ordnung fortschreitenden Zahlen befindlich sind, und $44$ Blätter sind hinreichend, eine ganze Million zu umfassen. Man sieht leicht, dass die Zahlen, deren kleinster Theiler $7$ oder $11$ ist, auf jedem folgenden Blatte in derselben Ordnung wiederkehren, daher diese Divisoren sogleich auf die Kupferplatte gestochen werden konnten, und mithin auf jedem Blatte schon von selbst an den gehörigen Plätzen erschienen. Um nun die folgenden Divisoren z. B. $13$ einzutragen, nahm Herr B. von einem überzähligen Blatt der Breite nach blos $13$ Columnen, und indem er dasselbe als den Anfang seiner Tafel betrachtete, schnitt er alle die Quadrate, die den Divisor $13$ enthalten mussten, aus. Er brauchte also dieses Gitter nur auf die dreizehn ersten Columnen des ersten Blattes zu legen, dann auf die dreizehn folgenden u. s. w., um sogleich alle Plätze zu sehen, die, in so fern sie nicht schon $7$ oder $11$ enthielten, mit $13$ ausgefüllt werden mussten. Eben so wurde nachher mit dem Divisor $17$ u. s. w. verfahren. Bis zum Divisor $73$ reichten auf diese Weise die überzähligen Blätter hin; für die grössern Divisoren $79$, $83$ u. s. w. scheint Herr B. den Rahmen aus zwei oder mehreren Theilen zusammengesetzt zu haben. Bei den Divisoren hingegen, die über $500$ hinausgehen, zog Herr B. vor, die Vielfachen durch Addition zu suchen, wobei er für den andern Factor blos die Primzahlen zu nehmen brauchte. Wir finden dies ganze Verfahren höchst zweckmässig, und würden es allen denen zur Nachahmung empfehlen, die etwa Neigung haben sollten, die Tafel noch weiter fortzusetzen. Für die dritte und vierte Million hat inzwischen der Verfasser selbst schon einen grossen Theil der Rechnungen ausgeführt, daher wir gegründete Hoffnung haben, auch diese demnächst durch den Druck bekannt gemacht zu sehen.

\Needspace{8\baselineskip}
\pdfbookmark[1]{Burckhardt, troisième million. Anzeige 1816 November 7}{orig-notice-1816-11-07}
\begin{center}
\rule{.86\linewidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 1816 November 7.\par
\rule{.86\linewidth}{.3pt}
\end{center}
\emph{Tables des diviseurs pour tous les nombres du troisième million, ou plus exactement, depuis} $2028000$ \emph{à} $3036000$, \emph{avec les nombres premiers qui s'y trouvent; par} \textsc{J. Chr. Burckhardt}, \emph{membre de l'académie royale des sciences, du bureau des }
\SourceLeaf{195}%
\emph{longitudes de France et de plusieurs autres sociétés savantes. Paris} 1816. \emph{M\textsuperscript{me} V\textsuperscript{e} Courcier}. (112 Seiten in Folio.)

Da wir bereits bei der Anzeige der Tafel für die Factoren der zweiten Million die von dem verdienten Verf. angewandte Berechnungsmethode und die Einrichtung der Tafel selbst umständlich beschrieben haben, so können wir uns hier mit der blossen Anzeige von der Erscheinung der Tafel für die dritte Million begnügen. In Kurzem haben wir nun auch noch die Tafel für die \emph{erste} Million, auf dieselbe Art dargestellt von dem Verf. zu erwarten, so dass dann die ganze Tafel bis über drei Millionen nur einen mässigen Band ausmachen wird. Dem Verf. gebührt dafür der Dank aller Freunde der Arithmetik, die durch diese mühsame Arbeit ein Bedürfniss in einer Ausdehnung befriedigt sehen, die alles, was man noch vor wenigen Jahren zu hoffen wagen konnte, weit übersteigt.

\Needspace{8\baselineskip}
\pdfbookmark[1]{Burckhardt, premier million. Anzeige 1817 August 9}{orig-notice-1817-08-09}
\begin{center}
\rule{.86\linewidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 1817 August 9.\par
\rule{.86\linewidth}{.3pt}
\end{center}
\emph{Tables des diviseurs, pour tous les nombres du premier million, ou plus exactement depuis} $1$ \emph{à} $1020000$, \emph{avec les nombres premiers qui s'y trouvent; par} \textsc{J. Chr. Burckhardt}, \emph{membre de l'académie des sciences dans l'institut royal, du bureau des longitudes de France, et de plusieurs autres sociétés savantes. Paris} 1817. \emph{M\textsuperscript{me} V\textsuperscript{e} Courcier}. (114 Seiten in Folio.)

Indem wir uns hier auf die Anzeigen der Tafeln für die zweite und dritte Million beziehen, kündigen wir jetzt blos das wirkliche\textperiodcentered\ Erscheinen dieser Factorentafeln für die erste Million an. Wir besitzen also nunmehr ein zusammenhängendes Ganzes für die drei ersten Millionen. Für die gegenwärtige erste Million bediente sich der Verfasser theils des \emph{Cribrum Arithmeticum} von \textsc{Chernac}, theils einer handschriftlichen Tafel von \textsc{Schenmark}, welche die Bibliothek des Königlichen Instituts besitzt. Letztere war indessen nicht ganz mit aller zu wünschenden Sorgfalt construirt, und die Entscheidung in Fällen, wo beide von einander abwichen, welche von beiden Recht habe, war oft ziemlich mühsam. In der \textsc{Chernac}'schen Tafel zeigte sich nur eine sehr geringe Anzahl von Fehlern, welche Herr \textsc{Burckhardt} hier mitgetheilt hat.

\SourceLeaf{196}%
Auch für die vierte, fünfte und sechste Million hat der Verf. die Materialien bereits grösstentheils vorräthig, und er erbietet sich, diese Fortsetzung zu liefern, wenn der Verleger durch einen hinreichenden Absatz der drei ersten Millionen aufgemuntert wird. Es wäre in der That sehr zu beklagen, wenn die Früchte einer so mühsamen und nützlichen Arbeit der Welt entzogen werden sollten.

\Needspace{8\baselineskip}
\pdfbookmark[1]{Erchinger, Siebenzehneck. Anzeige 1825 December 19}{orig-notice-1825-12-19}
\begin{center}
\rule{.86\linewidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 1825 December 19.\par
\rule{.86\linewidth}{.3pt}
\end{center}
Der Königl. Societät ist abseiten des Herrn \textsc{Erchinger} zu Thuningen im Königreich Würtemberg eine kleine Abhandlung vorgelegt worden, welche die
\begin{center}\emph{Geometrische Construction des regelmässigen Siebenzehnecks}\end{center}
zum Gegenstande hat. Die Allgemeine Theorie der regelmässigen Vielecke hat bekanntlich durch die innige Verbindung, in welche sie mit der höhern Arithmetik gebracht ist, eine neue Gestalt und Erweiterung erhalten; ein, wenn gleich verhältnissmässig nur kleiner Theil derselben ist die Theorie derjenigen Vielecke, die sich geometrisch beschreiben lassen. Seit dem Zeitalter der Griechen wusste man, dass das Dreieck, Fünfeck, Funfzehneck und alle diejenigen Vielecke, welche durch Verdopplung oder wiederholte Verdopplung der Seitenzahl aus diesen entspringen, jene Eigenschaft haben, und man glaubte, behauptete auch wohl ausdrücklich, dass dieses die einzigen seien. Die höhere Arithmetik hat gelehrt, dass dieses ein Irrthum war: indem sie die wahren Quellen der ganz allgemeinen Theorie offen legte, ergab sich von selbst, dass es ausser den genannten Vielecken noch unzählige andere gibt, die geometrisch construirt werden können, von denen das Siebenzehneck das einfachste ist. Die Ueberlegenheit der Analyse, welche das Allgemeinste, wie das Besondere mit gleicher Leichtigkeit umfasst, über die Geometrie, die immer beim Besondern stehen bleiben muss, beim Fortschreiten von den einfachern Fällen zu den zusammengesetztern durch stets vergrösserte Verwicklung aufgehalten wird, und jenen den bekannten nächsten Fall schwerlich jemals ohne fremde Hülfe erreicht hätte, zeigt sich dabei im hellsten Lichte. Inzwischen ist es immer wichtig, interessant und wünschenswerth, dass auch die rein geometrischen Behandlungen fortwährend cultivirt werden, und dass die 
\SourceLeaf{197}%
Geometrie wenigstens einen Theil der neuen Felder, die die Analyse erobert, sich aneigne. Ref. ist nicht bekannt, dass bisher jemand die Construction des Siebenzehnecks öffentlich behandelt hätte, ausser Herrn \textsc{Pauker} in den Schriften der Kurländischen Gesellschaft und in seiner Geometrie. Verschieden davon und mehr im rein geometrischen Geiste durchgeführt ist die von Hrn \textsc{Erchinger}, welche in Folgendem besteht. (Die dazu gehörige Figur, eine gerade Linie, auf welcher der Folge nach die Punkte $DBGAIFCE$ liegen, kann jeder sich selbst zeichnen.) Eine nach Gefallen angenommene gerade Linie $AB$ verlängere man rückwärts und vorwärts nach $C$ und $D$ so, dass $AC\times BC=AD\times BD=4AB\times AB$ werden; ferner bestimme man die Punkte $E$, $G$ an beiden Seiten der verlängerten Linie $CA$ so, dass $AE\times EC=AG\times CG=AB\times AB$, und den Punkt $F$ auf der Seite $A$ der verlängerten Linie $BA$ so, dass $AF\times DF=AB\times AB$ wird; endlich theile man $AE$ in $I$ so, dass $AI\times EI=AB\times AF$ werde, wo $AI$ der kleinere, und $EI$ der grössere Abschnitt von $AE$ ist. Man mache dann ein Dreieck, in welchem zwei Seiten jede $=AB$, die dritte $=AI$ wird. Beschreibt man um dieses Dreieck einen Kreis, so wird $AI$ die Seite des in den Kreis beschriebenen regelmässigen Siebenzehnecks sein.

Wenn man die Richtigkeit dieser Construction durch die Vergleichung mit der in den \emph{Disquisitiones Arithmeticae} Art. 354 als ein Beispiel aufgestellter Theorie des Siebenzehnecks prüft, so bemerkt man leicht, dass jene nichts anders ist, als die geometrische Uebersetzung derjenigen Gleichungen, auf welche die Anwendung der allgemeinen Theorie führt: in der That sind die Entfernungen der Punkte $C$, $D$, $E$, $F$, $G$, $I$ von $A$ nichts anderes, als die Grössen, die a. a. O. mit $(8\pdot1)$, $(8\pdot3)$, $(4\pdot1)$, $(4\pdot3)$, $(4\pdot9)$, $(2\pdot1)$ bezeichnet sind, wenn man das positive und negative Zeichen durch die Lage ausdrückt, und die Entfernung des Punktes $B$ von $A$ in eben dem Sinn genommen $=-1$ setzt. Allein das eigentlich Verdienstliche der Abhandlung des Hrn. \textsc{Erchinger} besteht nicht sowohl in der Aufstellung der Construction selbst, da die Analyse bereits den einfachsten Weg vorgezeichnet hatte, als in der rein geometrischen Begründung ihrer Richtigkeit, und diese ist mit so musterhafter mühsamer Sorgfalt, alles nicht rein Elementarische zu vermeiden, durchgeführt, dass sie dem Verf. zur Ehre gereicht, und den Wunsch veranlasst, dass sein in der That nicht gemeines mathematisches Talent alle Aufmunterung finden möge.

\SourceLeaf{198}%
\Needspace{8\baselineskip}
\pdfbookmark[1]{Seeber, positive ternäre quadratische Formen. Anzeige 1831 Juli 9}{orig-notice-1831-07-09}
\begin{center}
\rule{.86\linewidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 1831 Juli 9.\par
\rule{.86\linewidth}{.3pt}
\end{center}
\emph{Untersuchungen über die Eigenschaften der positiven ternären quadratischen Formen von} \textsc{Ludwig August Seeber}, \emph{Dr. der Philosophie, ordentl. Professor der Physik an der Universität in Freiburg. Freiburg im Breisgau} 1831. (248 S. in 4.)

Die Functionen zweier unbestimmten Grössen $x$ und $y$ von der Gestalt $axx+2bxy+cyy$, wo $a,b,c$ bestimmte ganze Zahlen vorstellen, bilden bekanntlich unter dem Namen der \emph{quadratischen Formen}, oder, wo eine weitere Unterscheidung erforderlich wird, der \emph{binären quadratischen Formen}, einen der interessantesten und reichhaltigsten Gegenstände der höheren Arithmetik. Die dabei zunächst vorkommenden Aufgaben: zu entscheiden, ob eine solche gegebene Form eine andere $a^{\prime}x^{\prime}x^{\prime}+2b^{\prime}x^{\prime}y^{\prime}+c^{\prime}y^{\prime}y^{\prime}$ unter sich begreift, d. i. durch eine Substitution $x=\alpha x^{\prime}+\beta y^{\prime}$, $y=\gamma x^{\prime}+\delta y^{\prime}$, in welcher $\alpha,\beta,\gamma,\delta$ ganze Zahlen sind, in dieselbe verwandelt werden kann; ob eine solche Relation zweier Formen eine gegenseitige ist, wo die Formen äquivalent heissen; ferner in beiden Fällen alle möglichen Umformungen der einen in die andere anzugeben; endlich alle möglichen Darstellungen einer gegebenen ganzen Zahl durch eine gegebene Form vermöge ganzer Werthe der unbestimmten Grössen aufzufinden --- diese Aufgaben sind in den \emph{Disquisitiones Arithmeticae} vollständig aufgelöset, machen aber von dem die quadratischen Formen betreffenden Abschnitte dieses Werks nur den bei weitem kleineren Theil aus. Die darauf folgenden feineren Untersuchungen erfordern\textsuperscript{.} zum Theil eine vorläufige Bearbeitung eines um eine Stufe höheren und viel grössere Schwierigkeiten darbietenden Feldes, nemlich der Lehre von ähnlichen Functionen dreier unbestimmter Grössen $x,y,z$, welche also die Gestalt haben $axx+byy+czz+2a^{\prime}yz+2b^{\prime}xz+2c^{\prime}xy$, und ternäre quadratische Formen heissen. Die Auflösung der diese ternären Formen betreffenden Hauptaufgaben ist in dem erwähnten Werke entwickelt, jedoch nur so weit, als zu dem angezeigten Zwecke nothwendig war. Nach einem Zwischenraum von dreissig Jahren hat nun der Verfasser des vorliegenden Werks zuerst diese Untersuchungen wieder aufgenommen, und in Beziehung auf die eine Hauptgattung der ternären Formen, nemlich die positiven, dasjenige was in den \emph{Disquisitiones }
\SourceLeaf{199}%
\emph{Arithmeticae} unvollendet gelassen war, zur Vollständigkeit gebracht. Für diejenigen, welche aus der höheren Arithmetik ein tieferes Studium gemacht haben, würden wir dasjenige, was in dem vorliegenden Werke Neues geleistet ist, mit wenigen Worten bezeichnen können; allein, um auch andern verständlich zu sein, müssen wir uns etwas mehr Ausführlichkeit verstatten, und wir thun dies um so lieber, da diese Untersuchungen auch ausserhalb des Gebietes der höheren Arithmetik ein eigenthümliches Interesse haben.

Die Eigenschaften einer binären Form $axx+2bxy+cyy$ hängen vornehmlich von der Zahl $bb-ac$ ab, welche daher der Determinant jener Form heisst. Zwei äquivalente Formen haben allemal gleiche Determinanten. Allein nicht alle Formen, die einen gegebenen Determinanten haben, sind darum schon äquivalent, vielmehr zerfallen solche Formen in eine kleinere oder grössere, aber stets endliche Anzahl von Classen, so dass die zu einerlei Classe gehörigen unter sich äquivalent, die zu verschiedenen Classen gehörenden hingegen nicht äquivalent sind. Durch Formen, deren Determinant positiv ist, lassen sich ohne Unterschied positive und negative Zahlen darstellen; hingegen durch Formen mit negativem Determinanten sind nur solche Zahlen darstellbar, welche mit $a$ und $c$ einerlei Zeichen haben, daher hier positive und negative Formen unterschieden werden. Die einfachsten Formen in jeder Classe haben bestimmte Kriterien, heissen reducirte Formen, und können als Repräsentanten der ganzen Classe betrachtet werden.

Aehnliche Verhältnisse in Beziehung auf die ternären Formen sind in den \emph{Disquisitiones Arithmeticae} nachgewiesen. Determinant der ternären Form
\[
axx+byy+czz+2a^{\prime}yz+2b^{\prime}xz+2c^{\prime}xy
\]
heisst die Zahl
\[
aa^{\prime}a^{\prime}+bb^{\prime}b^{\prime}+cc^{\prime}c^{\prime}-abc-2a^{\prime}b^{\prime}c^{\prime}
\]
Auch hier ist zur Aequivalenz zweier Formen die Gleichheit der Determinanten erforderlich, aber nicht zureichend, sondern sämmtliche Formen mit einem bestimmten Determinanten zerfallen in eine endliche Anzahl von Classen, in deren jeder die einfachsten Formen reducirte heissen können und alle übrigen gleichsam repräsentiren. Mit dem Unterschiede zwischen positiven und negativen Formen verhält es sich aber hier anders, als bei den binären Formen. Für jeden gegebenen Determinanten, er sei positiv oder negativ, gibt es theils Formen, durch welche
\SourceLeaf{200}%
ohne Unterschied positive und negative Zahlen darstellbar sind (indifferente Formen), theils solche Formen, durch die entweder nur positive oder nur negative Zahlen sich darstellen lassen (positive oder negative Formen); allein positive Formen gibt es nur für negative Determinanten, und negative nur für positive. Uebrigens ist es von selbst klar, dass die Qualification einer Form, insofern sie indifferent, positiv oder negativ ist, zugleich der ganzen Classe, zu welcher sie gehört, zukommt. Das vorliegende Werk beschränkt sich auf die positiven Formen, deren Determinanten also negativ sein müssen: offenbar findet aber alles, was von diesen gilt, von selbst seine Uebertragung auf die negativen Formen, während die in dem Werke ganz ausgeschlossenen indifferenten Formen eine ganz abweichende Behandlung erfordern.

In den \emph{Disquisitiones Arithmeticae} war, wie schon erwähnt ist, die Theorie der ternären Formen nur so weit entwickelt, als für den dortigen Zweck nöthig war, und daher die Aufgabe, die Aequivalenz zweier gegebenen ternären Formen zu entscheiden, noch nicht in vollständiger Allgemeinheit aufgelöset. Zwar war daselbst gezeigt, wie man zu jeder vorgegebenen Form eine äquivalente der einfachsten Art finden, und dass es solcher reducirten Formen für jeden gegebenen Determinanten nur eine endliche Anzahl geben könne; allein da es in jeder Classe mehrere solcher reducirten Formen gibt, die sich nicht in allen Fällen \emph{sogleich} als äquivalent ergeben, so fehlte noch ein Kriterium, woran man die Aequivalenz oder Nicht-Aequivalenz solcher Formen mit Gewissheit erkennen kann. Dieses Bedürfniss hat nun der Verfasser des vorliegenden Werks in Beziehung auf die positiven Formen vollständig und mit musterhafter Gründlichkeit gehoben. Sein Verfahren ist übrigens etwas anders eingekleidet, als wir die Sache so eben ausgesprochen haben, und wie sie sich verhalten müsste, wenn man in den Begriff der reducirten positiven Formen nur die wesentlichsten Bedingungen der grössten Einfachheit aufnimmt, welche in dem Fall der positiven Formen die sind, dass die (ihrer Natur nach positiven) Zahlen $a,b,c$ nicht kleiner sein dürfen, als respective $b^{\prime}$ oder $c^{\prime}$, $a^{\prime}$ oder $c^{\prime}$, $a^{\prime}$ oder $b^{\prime}$ ohne Rücksicht auf die Zeichen. Herr \textsc{Seeber} hat nemlich dem Begriff der reducirten Formen noch solche Modificationen hinzugesetzt, dass es in jeder Classe immer nur Eine der Art geben kann, Eine aber geben muss. Wegen eines schönen von Herrn \textsc{Seeber} durch Induction gefundenen weiter unten noch zu erwähnenden Theorems führen wir hier die Hauptbedingungen, welche Hr. S. in den Begriff der reducirten Formen 

\SourceLeaf{201}%
aufgenommen hat, an: diese sind 1) dass unter den Zahlen $a^{\prime},b^{\prime},c^{\prime}$ nicht zwei von entgegengesetzten Zeichen sein dürfen; 2) dass ohne Rücksicht auf das Zeichen $2b^{\prime}$ und $2c^{\prime}$ nicht grösser als $a$ sein dürfen, ferner $a$ und $2a^{\prime}$ nicht grösser als $b$, und $b$ nicht grösser als $c$; 3) dass in dem Fall, wo $a^{\prime},b^{\prime},c^{\prime}$ zugleich negativ sind, die doppelte Summe dieser Zahlen nicht grösser als $a+b$ sein darf. Die übrigen noch für einige specielle Fälle hinzukommenden Modificationen können wir hier übergehen.

Den Hauptinhalt des Werkes macht nun zuerst die Auflösung der Aufgabe aus, zu jeder gegebenen positiven Form eine äquivalente zu finden, die nach der festgesetzten Definition den Character einer reducirten hat, und dann der strenge Beweis des Lehrsatzes, dass zwei nicht identische reducirte Formen nicht äquivalent sein können, oder was dasselbe ist, dass es in jeder Classe nur eine reducirte Form gibt. Dem Geiste der Gründlichkeit, womit diese Gegenstände durchgeführt sind, müssen wir volle Gerechtigkeit widerfahren lassen, und wenn wir es dabei bedauern müssen, dass damit eine sehr grosse und vielleicht manchen abschreckende Weitläuftigkeit verbunden gewesen ist, da die Auflösung des Problems 41 Seiten, und der Beweis des Theorems 91 Seiten einnimmt, so wollen wir dies doch keinesweges als einen Tadel angesehen wissen. Wenn ein schwieriges Problem oder Theorem aufzulösen oder zu beweisen vorliegt, so ist allezeit der erste und mit gebührendem Danke zu erkennende Schritt, dass überhaupt eine Auflösung oder ein Beweis gefunden werde, und die Frage, ob dies nicht auf eine leichtere und einfachere Art hätte geschehen können, bleibt so lange eine müssige, als die Möglichkeit nicht zugleich durch die That entschieden wird. Wir halten es daher für unzeitig, hier bei dieser Frage zu verweilen. --- Der übrige Theil des Werkes enthält noch hauptsächlich die mit gleicher Gründlichkeit durchgeführten Auflösungen der Aufgaben: zu entscheiden, ob eine gegebene Form eine andere gegebene ihr nicht äquivalente unter sich begreife; alle möglichen Transformationen einer gegebenen Form in eine gegebene äquivalente oder nur unter ihr begriffene zu finden; endlich für einen gegebenen Determinanten alle möglichen Classen positiver ternärer Formen anzugeben.

Wir müssen noch bemerken, dass Herr \textsc{Seeber} die Gestalt der ternären Formen etwas anders gefasst hat, als in den \emph{Disquisitiones Arithmeticae} geschehen war, wo, mit Vorbedacht, die Coëfficienten der Producte $yz$, $xz$, $xy$ als gerade Zahlen vorausgesetzt waren, wogegen Hr. S. auch ungerade zulässt, und daher
\SourceLeaf{202}%
mit $a^{\prime},b^{\prime},c^{\prime}$ bezeichnet, was oben mit $2a^{\prime}$, $2b^{\prime}$, $2c^{\prime}$ bezeichnet war. Offenbar ist die grössere Allgemeinheit, welche dadurch erreicht wird, nur scheinbar, oder doch überflüssig, da alles was von solchen Formen mit ungeraden Coëfficienten gesagt werden kann, sich auch von selbst ergibt, wenn man anstatt derselben ihr Doppeltes in Betracht zieht: wir können daher diese Abänderung, wodurch überdies einiger Verlust an Einfachheit entsteht, nicht billigen. Eine Folge davon ist gewesen, dass das, was Herr \textsc{Seeber} Determinant nennt, allemal das Vierfache von der Zahl ist, welche in den \emph{Disquisitiones Arithmeticae} diesen Namen führt. In gegenwärtiger Anzeige haben wir die Terminologie der \emph{Disquisitiones Arithmeticae} beibehalten.

Bei dem zuletzt erwähnten Problem (zu jedem gegebenen Determinanten alle möglichen reducirten Formen anzugeben) hat Herr \textsc{Seeber}, um Grenzen für die drei ersten Coëfficienten zu haben, ein Theorem benutzt, vermöge dessen das Product derselben $abc$ nicht grösser sein kann, als der dreifache Determinant. Dieses Theorem ist von Hn. \textsc{Seeber} strenge bewiesen; allein in der Vorrede bemerkt er, dass er unter mehr als 600 von ihm untersuchten Fällen nicht einen einzigen gefunden habe, wo jenes Product das Doppelte des Determinanten überschritten hätte, und hält es daher für höchst wahrscheinlich, dass diese engere Begrenzung allgemeingültig sei; es sei ihm jedoch nicht gelungen, einen strengen Beweis dafür zu finden. Da dieses auf dem Wege der Induction von Herrn \textsc{Seeber} gefundene Theorem sowohl an sich merkwürdig, als für die Abkürzung der Auflösung der erwähnten Aufgabe wichtig ist, so wollen wir hier, um auch unsererseits in dieser Anzeige einen Beitrag zur Vervollkommnung dieser Theorie zu geben, einen sehr einfachen Beweis beifügen. Es müssen dabei zwei Fälle unterschieden werden.

I. Wenn von den Zahlen $a^{\prime},b^{\prime},c^{\prime}$ keine negativ ist, so setze man
\[
\begin{aligned}
b-2a^{\prime}&=d,&c-2b^{\prime}&=e,&a-2c^{\prime}&=f\\
c-2a^{\prime}&=g,&a-2b^{\prime}&=h,&b-2c^{\prime}&=i
\end{aligned}
\]
wo aus der Definition der reducirten positiven Formen sogleich folgt, dass wenn
\[
axx+byy+czz+2a^{\prime}yz+2b^{\prime}xz+2c^{\prime}xy
\]
eine solche ist, keine jener sechs Zahlen negativ ist, so wie sich von selbst versteht, dass $a,b,c$ positiv sind. Bezeichnet man nun den (negativen) 
\SourceLeaf{203}%
Determinanten der Form durch $-D$, so hat man, wie man sich durch die Entwickelung leicht überzeugt, die identische Gleichung
\[
2D-abc=aa^{\prime}d+bb^{\prime}e+cc^{\prime}f+a^{\prime}hi+b^{\prime}gi+c^{\prime}gh+ghi
\]
in welcher keines der sieben Glieder zur Rechten negativ sein kann, und folglich $abc$ nicht grösser als $2D$. Dasselbe folgt auf gleiche Weise aus der identischen Gleichung
\[
2D-abc=aa^{\prime}g+bb^{\prime}h+cc^{\prime}i+a^{\prime}ef+b^{\prime}df+c^{\prime}de+def
\]

II. Wenn keine der Zahlen $a^{\prime},b^{\prime},c^{\prime}$ positiv ist, setze man
\[
\begin{aligned}
b+2a^{\prime}&=d,&c+2b^{\prime}&=e,&a+2c^{\prime}&=f\\
c+2a^{\prime}&=g,&a+2b^{\prime}&=h,&b+2c^{\prime}&=i
\end{aligned}
\]
\[
\begin{aligned}
b+c+2a^{\prime}+2b^{\prime}+2c^{\prime}&=k\\
a+c+2a^{\prime}+2b^{\prime}+2c^{\prime}&=l\\
a+b+2a^{\prime}+2b^{\prime}+2c^{\prime}&=m
\end{aligned}
\]
und den Determinanten der Form wie vorhin $=-D$. Vermöge der Definition der reducirten positiven Formen wird keine der neun Zahlen $d,\allowbreak e,\allowbreak f,\allowbreak g,\allowbreak h,\allowbreak i,\allowbreak k,\allowbreak l,\allowbreak m$ negativ sein können, und so ergibt sich aus der identischen Gleichung
\[
\begin{aligned}
6D-3abc={}&-aa^{\prime}(d+2k)-bb^{\prime}(e+2l)-cc^{\prime}(f+2m)\\
&-a^{\prime}hi-b^{\prime}gi-c^{\prime}gh+def+2ghi
\end{aligned}
\]
in welcher, weil $a^{\prime},b^{\prime},c^{\prime}$ nicht positiv, sondern negativ oder Null sind, alle Glieder zur Rechten positiv oder Null werden, dass $3abc$ nicht grösser als $6D$, oder $abc$ nicht grösser als $2D$ sein kann. Dasselbe folgt eben so aus der identischen Gleichung
\[
\begin{aligned}
6D-3abc={}&-aa^{\prime}(g+2k)-bb^{\prime}(h+2l)-cc^{\prime}(i+2m)\\
&-a^{\prime}ef-b^{\prime}df-c^{\prime}de+2def+ghi
\end{aligned}
\]
Beide Gleichungen sind symmetrisch. Verzichtet man auf völlige Symmetrie, so ist der Beweis mit einer noch geringern Anzahl von Gliedern zu führen, z.~B. durch die identische Gleichung
\[
\begin{aligned}
8D-4abc={}&-2aa^{\prime}(g+k)-2bb^{\prime}(e+l)-4cc^{\prime}m\\
&+(c+e)df+(c+g)hi
\end{aligned}
\]

\SourceLeaf{204}%
Wir wollen nun noch einiges über die Bedeutung der positiven binären und ternären quadratischen Formen ausser dem Gebiete der höheren Arithmetik hinzusetzen: von den negativen besonders zu handeln ist unnöthig, und die indifferenten entziehen sich dieser Behandlung ganz.

Die positive binäre Form $axx+2bxy+cyy$ stellt allgemein das Quadrat der Entfernung zweier unbestimmter Punkte in einer Ebene vor, deren Coordinaten in Beziehung auf zwei unter einem Winkel, dessen Cosinus $=\frac{b}{\surd ac}$ ist, gegen einander geneigte Axen um $x\surd a$, $y\surd c$ verschieden sind. Insofern $x$ und $y$ also nur \emph{ganze} Zahlen bedeuten sollen, bezieht sich die Form auf ein System parallelogrammatisch geordneter Punkte, die in den Durchschnitten zweier Systeme von Parallellinien liegen. Die Linien jedes Systems sind in gleichen Entfernungen von einander, und zwar sind die des einen, wenn sie parallel mit den Linien des zweiten gemessen werden, $=\surd a$; die Entfernungen des andern, parallel mit den Linien des ersten gemessen, $=\surd c$: die Neigung beider Systeme gegen einander die oben angegebene. Auf diese Weise erscheint die Ebene in lauter gleiche Parallelogramme getheilt, deren Eckpunkte das Punktensystem ausmachen, ohne dass irgend einer der Punkte innerhalb eines Parallelogrammes fallen kann. Der Determinant mit positivem Zeichen genommen, also $ac-bb$, bedeutet das Quadrat des Flächeninhalts eines Elementar-Parallelogramms. Ein und dasselbe System solcher Punkte kann auf unendlich viele verschiedene Arten parallelogrammatisch abgetheilt, und also auf ebenso viele verschiedene Formen zurückgeführt werden: alle diese verschiedenen Formen sind aber, was in der Kunstsprache äquivalent heisst, und der Inhalt eines Elementar-Parallelogramms bleibt allemal derselbe. Zwei Formen, die nicht äquivalent sind, von denen aber die eine die andere unter sich begreift, beziehen sich auf dasselbe System von Punkten, aber die erstere Form auf das ganze System, die zweite auf einen Theil. Zwei Formen, die, nach der Kunstsprache, uneigentlich äquivalent (improprie aequivalentes) heissen, beziehen sich auf zwei gleiche aber verkehrt liegende Systeme von Punkten, indem man sich die Ebene umgekehrt gelegt denkt u.~s.~w.

Auf gleiche Weise bedeutet allgemein die positive ternäre Form
\[
axx+byy+czz+2a^{\prime}yz+2b^{\prime}xz+2c^{\prime}xy
\]
das Quadrat der Entfernung zweier unbestimmter Punkte im Raume, deren Coordinaten in Beziehung auf drei Axen (1), (2), (3) die Unterschiede $x\surd a$, $y\surd b$, $z\surd c$
\SourceLeaf{205}%
geben: die Cosinus der Winkel zwischen den Axen (2) und (3), (1) und (3), (1) und (2) sind hier resp. $\frac{a^{\prime}}{\surd bc}$, $\frac{b^{\prime}}{\surd ac}$, $\frac{c^{\prime}}{\surd ab}$. Insofern hier $x,y,z$ blos ganze Zahlen bedeuten sollen, bezieht sich die Form auf ein System parallelepipedisch geordneter, d.~i. durch die Durchschnitte dreier Systeme paralleler äquidistanter Ebenen sich ergebender Punkte. Der ganze Raum erscheint so in lauter gleiche Parallelepipeden getheilt, deren Eckpunkte jenes System von Punkten ausmachen, und das Quadrat des Rauminhalts eines Elementar-Parallelepipedum ist dem mit positivem Zeichen genommenen\textsuperscript{.} Determinanten der ternären Form gleich. Aequivalente Formen repräsentiren ein und dasselbe System von Punkten, nur auf andere Axen oder Fundamentalebenen bezogen. Auf gleiche Weise finden alle andere Hauptmomente der Theorie der ternären Formen hier ihre geometrische Bedeutung, das Enthaltensein einer Form unter einer andern, die Darstellung einer bestimmten Zahl oder einer unbestimmten binären Form durch eine ternäre, die Lehre von den zugeordneten ternären Formen (formae adiunctae), das Wegfallen der Unterscheidung zwischen eigentlicher und uneigentlicher Aequivalenz, das Wesen der reducirten Formen u.~s.~w., wir müssen uns aber auf obige Andeutungen beschränken, zumal da das vorliegende Werk, welches die ternären Formen lediglich aus rein arithmetischem Gesichtspunkte betrachtet, nur mittelbarer Weise Veranlassung dazu gegeben hat. Man wird wenigstens daraus erkennen, welch ein reiches Feld hier den Untersuchungen geöffnet ist, die nicht blos für sich ein hohes theoretisches Interesse haben, sondern auch zu einer eben so bequemen als allgemeinen Behandlung aller Relationen unter den Krystallformen benutzt werden können. In das Detail dieser Benutzung einzugehen, ist hier der Ort nicht: wir dürfen jedoch die Bemerkung nicht übergehen, dass wenn gleich ursprünglich angenommen ist, dass $a,b,c,a^{\prime},b^{\prime},c^{\prime}$ ganze Zahlen vorstellen, doch der grösste Theil der Lehre von den ternären Formen, und namentlich dasjenige, was für jene Benutzung erforderlich ist, auch unabhängig von jener Voraussetzung gültig bleibt. In der That führen zwar \textsc{Haüy}'s Angaben bei den meisten Krystallgattungen auf sehr einfache ganze Werthe der Coëfficienten in den ternären Formen, welche sich auf die jenen entsprechende Anordnung des Punktensystems beziehen; allein die genaueren spätern Messungen von \textsc{Wollaston}, \textsc{Malus}, \textsc{Biot}, \textsc{Kupffer} u.~a. stehen damit im Widerspruch, und machen es zweifelhaft, ob rationale Verhältnisse jener Coëfficienten überall naturgemäss sind; jedenfalls aber lassen sich, wenn man nicht in der Theorie die 

\SourceLeaf{206}%
Beschränkung auf ganze Werthe der Coëfficienten weglassen will, da es dabei nicht auf absolute Werthe, sondern nur auf ihr Verhältniss unter einander ankommt, allezeit ganze Zahlen finden, die den Messungsresultaten so nahe kommen, wie man nur will.

Schliesslich wollen wir noch dem oben angeführten \textsc{Seeber}'schen Lehrsatze seine geometrische Bedeutung unterlegen. Wenn ein Parallelepipedum so beschaffen ist, dass keine seiner zwölf Kanten (unter denen je vier einander gleich sind) grösser ist, weder als eine der zwölf Diagonalen von Seitenflächen (die paarweise gleich sind), noch als eine der vier Diagonalen des Parallelepipedum: so ist der mit $\surd2$ multiplicirte Rauminhalt desselben nicht kleiner, als der Rauminhalt eines aus denselben Kanten gebildeten rechtwinklichten Parallelepipedum.
\BookRule{.28\linewidth}

\clearpage
\SourceLeaf{207}%
\GaussNewcommand{\BookRunningTitle}{Handschriftlicher Nachlass}
\thispagestyle{empty}
\pdfbookmark[0]{Handschriftlicher Nachlass}{orig-handschriftlicher-nachlass}\hypertarget{orig-handschriftlicher-nachlass}{}\zlabel{orig-handschriftlicher-nachlass}
\vspace*{.25\textheight}
\begin{center}
{\Large HANDSCHRIFTLICHER}\par\vspace{2.8cm}
{\Huge NACHLASS.}
\end{center}
\vfill

\clearpage
\SourceLeaf{209}%
\GaussNewcommand{\BookRunningTitle}{Nachlass. Analysis residuorum}
\pdfbookmark[0]{Solutio congruentiae X^m-1≡0. Analysis residuorum}{orig-analysis-residuorum-pars-prior}\hypertarget{orig-analysis-residuorum-pars-prior}{}\zlabel{orig-analysis-residuorum-pars-prior}
\begin{center}
{\large SOLUTIO CONGRUENTIAE $X^m-1\equiv0$.}\par\medskip
ANALYSIS RESIDUORUM. CAPUT SEXTUM. PARS PRIOR.
\end{center}
\BookRule{.18\linewidth}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{orig-analysis-residuorum-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\Article{237}
In Cap. \textsc{iii} docuimus, congruentiam $x^n\equiv1$, si pro modulo accipiatur numerus primus $p$, habere $\mu$ radices, quando $\mu$ est maxima communis mensura numerorum $n$ et $p-1$, hasque radices cum radicibus congr. $x^\mu\equiv1$ penitus convenire. Quamobrem eum casum considerare sufficit, ubi $n$ est pars aliquota numeri $p-1$. Quod autem non modo congruentiae $x^n-1\equiv0$ sed cuiusvis alius solutio pro modulis quibuscunque ex solutione pro modulis, qui sunt numeri primi, possit derivari, iam passim est ostensum infraque (Cap. \textsc{viii}) fusius docebitur.

\Article{238}
Sed ne hic quidem subsistere opus est; namque eodem Capite \textsc{iii} exposuimus, congruentiae $x^n\equiv1$ solutionem a resolutione similium congruentiarum pendere $x^a\equiv1$, $x^b\equiv1$ etc., ubi $a,b$ etc. sunt numeri primi aut numerorum primorum potestates et $n$ productum ex his numeris. Si scilicet $A,B$ etc. sunt respective radices quaecunque congruentiarum $x^a\equiv1$, $x^b\equiv1$ etc., productum ex his $AB\ldots$ erit aliqua e radicibus congruentiae $x^n\equiv1$. Nostrae igitur investigationes ad solutionem congruentiae $x^n\equiv1\;(\mathrm{mod.}\,p)$ restringentur, quando $p$ est numerus primus, $n$ numerus primus aut numeri primi potestas, simulque pars aliquota numeri $p-1$.

\SourceLeaf{210}%
\Article{239}
Porro ex Cap. \textsc{iii} constat, inter congruentiae $x^n\equiv1$ radices semper aliquas dari, per quarum potestates omnes ceterae exhiberi possunt. Ita si $r$ designet huiusmodi radicem (\emph{primitivam} supra diximus, quando $n=p-1$, hancque expressionem hic quamquam significatione latiori retinebimus) omnes congr. propos. radices erunt
\[
1,\ r,\ rr,\ r^3\quad\dotsfive\quad r^{n-1}
\]
Huiusmodi ergo radices omni studio sunt investigandae, quoniam his inventis ceterae sponte patebunt. Brevitatis gratia quamcunque ipsius $r$ potestatem per exponentem uncis inclusum designamus, ita ut $(0)$ denotet unitatem, $(1)$ radicem quamcunque primitivam congruentiae $x^n\equiv1$, $(2)$ ipsius $(1)$ quadratum etc.: ita ut haec series $(0),\ (1),\ (2),\ (3),\dotsfour(n-1)$ omnes radices amplectatur. Ceterum constat, $(k)$ semper fore talem radicem primitivam, quoties $k$ ad $n$ est primus; i.~e. nostro casu (ubi $n$ est numeri primi $t$ potestas $=t^\nu$), quoties $t$ ipsum $k$ non dividit. Manifesto vero signa $(1)$, $(2)$ etc. per se sunt indeterminata; sed simulac ipsi $(1)$ valor aliquis determinatus tribuitur, omnia cetera determinata fient.

\Article{240}
Quoniam radices primitivas prae ceteris investigare propositum est, has a ceteris primum separare oportet. Quod fiet, si e serie $(0),(1),(2)\ldots(n-1)$ omnes terminos $(k)$ eiiciamus, ubi $k$ per $t$ dividitur; quodsi autem $n$ est numerus primus seu $\nu=1$, unicus $(0)$ erit abrogandus. Priusquam vero ad disquisitionem radicum superstitum progrediamur, lectorem sedulo admonemus exempla aliquot sibi conficere, ut omnia, quae sine his forsan generalius dicta viderentur, in concreto intueri possit. Nos aliquod apponimus; sed non ideo superfluum erit alia proprio Marte elaborare.

Sit $p=29$; $n=7$ et septenae congruentiae $x^7\equiv1\;(\mathrm{mod.}\,29)$ radices erunt $1,7,16,20,23,24,25$. Quoniam $n$ est numerus primus, omnes hae radices praeter $1$ erunt primitivae; posito igitur $7=(1)$ signa haec significabunt:
\[
\begin{array}{ccccccc}
(0)&(1)&(2)&(3)&(4)&(5)&(6)\\
1&7&20&24&23&16&25
\end{array}
\]

\SourceLeaf{211}%
Quivis ceterum memor erit, signa $(n)$ et $(0)$, $(n+1)$ et $(1)$ etc. et in genere $(a)$ et $(b)$ aequivalere, quoties $a\equiv b\;(\mathrm{mod.}\,n)$.

\Article{241}
Sed ad nostrum propositum alio adhuc modo erit procedendum. Videlicet eos tantum terminos $(k)$ retinemus, ubi $k$ per $t$ non dividitur, quorum multitudo est $\frac{t-1}{t}\pdot n=\lambda$; omnes autem hi numeri (aut ipsis secundum $n$ congrui) per potestates successivas alicuius numeri exhiberi possunt. Sit hic $=\rho$; quare omnes radices primitivae congruentiae $x^n\equiv1$ ita denotabuntur
\[
(1)\quad(\rho)\quad(\rho^2)\quad(\rho^3)\ \dotsfour\ (\rho^{\lambda-1})
\]
Hoc autem artificio id obtinemus, ut omnes radices non primitivae penitus excludantur, cuius rei rationes et emolumenta infra clarius cognoscentur. In nostro igitur exemplo ponere possumus $\rho=3$ et radices congruentiae $x^7\equiv1$ primitivae ita ordinantur
\[
\begin{array}{rcccccc}
&(1)&(3)&(3^2)&(3^3)&(3^4)&(3^5)\\
\text{seu}&(1)&(3)&(2)&(6)&(4)&(5)\\
\text{quae erunt}&7&24&20&25&23&16
\end{array}
\]

\Article{242}
Ne lector ignarus sit, quorsum disquisitiones sequentes tendant, theorema, quod demonstrandum atque dilucidandum nobis proponimus, indicare iuvabit.

\emph{Si numerus $\lambda$ (qui est $=t^{\nu-1}\pdot t-1$) habeat factores simplices $a,b,c,d$ etc. et sit $\lambda=a^\alpha b^\beta c^\gamma\ldots$, resolutio congruentiae $x^n-1\equiv0$ pendet a resolutione $\alpha+\beta+\dotstwo$ congruentiarum inferiorum, quarum $\alpha$ sunt gradus $a$, $\beta$ gradus $b$, $\gamma$ gradus $c$ etc.}

Ita in nostro exemplo congruentiae $x^7\equiv1$ resolutio pendet a congruentia secundi gradus et ab alia tertii gradus; perspiciturque in genere numquam gradum harum congruentiarum a modulo $p$ pendere. Ut autem ad huius theorematis demonstrationem perveniamus, necesse est aliquas propositiones ad nexum inter congruentias earumque radices spectantes praemittere, quamquam proprie in Cap. octavo hae disquisitiones ulterius sint persequendae.

\SourceLeaf{212}%
\Article{243}
\textsc{Theorema.}\quad\emph{Si congruentia}
\[
x^m+Ax^{m-1}+Bx^{m-2}+\dotsfour+N\equiv0\;(\mathit{mod.\ primus})
\]
\emph{ita sit comparata, ut confecto producto ex $m$ factoribus $x-r$, $x-r^{\prime}$, $x-r^{\prime\prime}$, $x-r^{\prime\prime\prime}\ldots$ quod sit $x^m+ax^{m-1}+bx^{m-2}\ldots+n$, sit $A\equiv a$, $B\equiv b$, $C\equiv c$ etc. secundum mod.\,$p$, quantitates $r,r^{\prime},r^{\prime\prime}\ldots$ erunt radices congruentiae propositae nullasque alias habebit.}

\emph{Demonstratio.}\quad I. Erit semper
\[
\begin{aligned}
&x^m+Ax^{m-1}+Bx^{m-2}+\ldots\\
&\qquad\equiv x^m+ax^{m-1}+bx^{m-2}+\ldots\;(\mathrm{mod.}\,p)
\end{aligned}
\]
Sed posterior congruentiae pars fit $=0$ ponendo $x=r$, $x=r^{\prime}$, $x=r^{\prime\prime}$ etc., quare pro his ipsius $x$ valoribus prior pars fiet $\equiv0\;(\mathrm{mod.}\,p)$. Q. E. Primum.

II. Si autem alius adhuc valor $\rho$ nulli horum $r,r^{\prime}$ etc. congruus congruentiae propositae satisfaceret, foret
\[
\begin{aligned}
0&\equiv\rho^m+A\rho^{m-1}+B\rho^{m-2}+\ldots\\
&\equiv\rho^m+a\rho^{m-1}+b\rho^{m-2}+\ldots\\
&\equiv(\rho-r)(\rho-r^{\prime})(\rho-r^{\prime\prime})(\rho-r^{\prime\prime\prime})\ldots
\end{aligned}
\]
sed quoniam nullus factorum $\rho-r$, $\rho-r^{\prime}$, $\rho-r^{\prime\prime}$, etc. est $\equiv0$, productum ex omnibus fieri $\equiv0$, ob $p$ primum est absurdum. Quare praeter radices $r,r^{\prime}$ etc. nullae dantur aliae. Q. E. Secundum.

\Article{244}
\textsc{Problema.}\quad\emph{Sint $r,r^{\prime},r^{\prime\prime}\ldots$ quantitates incognitae, quarum multitudo sit $=m$, quarum summa sit $=\alpha$, summa quadratorum $=\beta$, summa cuborum $=\gamma\ldots$, summa potestatum, quarum exponens est $m$, $=\mu$, danturque non hi numeri (quorum multitudo etiam $=m$) ipsi, sed alii $\alpha^{\prime},\beta^{\prime},\gamma^{\prime}$ etc. singulis congrui secundum modulum $p$, qui sit numerus primus et $>m$, invenire congruentiam $m^{\mathrm{ti}}$ gradus, cuius radices sint $r,r^{\prime},r^{\prime\prime}$ etc.}

\emph{Solutio.}\quad Considerentur $r,r^{\prime},r^{\prime\prime}$ etc. quasi radices alicuius aequationis
\[
x^m+Ax^{m-1}+Bx^{m-2}+Cx^{m-3}+\ldots=0
\]
determinenturque eius coëfficientes $A,B,C$ etc. (adhibendo tantummodo congruentiam loco aequalitatis) ad methodum cognitam, faciendo scilicet
\SourceLeaf{213}%
\[
\begin{aligned}
-A&\equiv\alpha^{\prime}\\
-2B&\equiv\beta^{\prime}+A\alpha^{\prime}\\
-3C&\equiv\gamma^{\prime}+A\beta^{\prime}+B\alpha^{\prime}\\
-4D&\equiv\delta^{\prime}+A\gamma^{\prime}+B\beta^{\prime}+C\alpha^{\prime}\\
&\text{etc.}\\
-mN&\equiv\mu^{\prime}+A\lambda^{\prime}+\text{etc.}
\end{aligned}
\]
Hi vero coëfficientes non possunt esse indeterminati, quia omnes numeri $1,2,3\ldots m<p$. Dico congruentiam
\[
x^m+Ax^{m-1}+Bx^{m-2}+\ldots+N\equiv0
\]
esse quaesitam.

\emph{Demonstr.}\quad Ponatur aequationem, cuius radices sunt $r,r^{\prime},r^{\prime\prime},r^{\prime\prime\prime}$ etc., esse hanc
\[
x^m+ax^{m-1}+bx^{m-2}+\ldots=0
\]
eritque
\[
\begin{aligned}
-a&=\alpha\\
-2b&=\beta+a\alpha\\
-3c&=\gamma+a\beta+b\alpha\\
-4d&=\delta+a\gamma+b\beta+c\alpha\\
&\text{etc.}
\end{aligned}
\]
Cuique autem manifestum hinc erit, fore
\[
a\equiv A,\quad b\equiv B,\quad c\equiv C\ \text{etc.}\;(\mathrm{mod.}\,p)
\]
quare per \S\ praec. numeri $r,r^{\prime},r^{\prime\prime}$ etc., qui sunt radices \emph{aequationis}
\[
x^m+ax^{m-1}+bx^{m-2}+\ldots=0
\]
erunt simul radices \emph{congruentiae}
\[
x^m+Ax^{m-1}+Bx^{m-2}+\ldots\equiv0\qquad\text{Q. E. D.}
\]
Exempla componenda lectoribus linquimus.

\Article{245}
Ad propositum nostrum revertimur. Retentis characteribus \S\S.\ 242 et antec. adhibitis ostendere aggredimur, si $\lambda$ sit productum e factoribus quibuscunque
\SourceLeaf{214}%
$efg$ etc., radices congruentiae $x^n\equiv1$ primitivas, quarum multitudo est $\lambda$, ita in $e$ classes discerpi posse, ut aggregata radicum in eandem classem relatarum per congruentiam gradus $e^{\mathrm{ti}}$ dentur; his vero tamquam cognitis suppositis quamvis classem ita in $f$ ordines subdividi posse, ut aggregata cuiusvis ordinis per congruentiam $f^{\mathrm{ti}}$ gradus dentur, hique ordines rursus subdividi possunt etc., usque dum ad singulas radices perveniatur.

\Article{246}
\emph{Definitio.}\quad Complexum terminorum \emph{omnium} in tali forma $(\rho^{ke+\alpha})$ (\S.\ 241) contentorum \emph{periodum completam} sive simpliciter \emph{periodum} dicemus. Designat vero $e$ divisorem aliquem numeri $\lambda$; $\alpha$ numerum quemcunque datum, $k$ omnes numeros integros a $0$ usque ad $\frac{\lambda}{e}-1$; brevitatis vero gratia talem periodum ita designamus $(e\ast\alpha)$. Ita in exemplo nostro termini
\[
\begin{array}{rclcl}
&(1),(2),(4)&\text{periodos}&(2\ast0)&\text{constituent,}\\
&(3),(6),(5)&&(2\ast1)&\\
\text{hi vero}&(1),(6)&\text{hasce}&(3\ast0)&\\
&(3),(4)&&(3\ast1)&\\
&(2),(5)&&(3\ast2)&
\end{array}
\]

\emph{Iam si omnes termini in periodos quomodocunque distribuantur, singulaeque periodi iterum in periodos minores et sic porro, dicimus, id obtineri quod in \S.\ praec. promisimus.}

Antequam vero hanc expositionem ipsam aggrediamur, ostendemus, formationi talis periodi, quamquam a duabus quantitatibus quodammodo arbitrariis $r,\rho$ dependeat, nihil tamen vagi inesse, seu quomodocunque hae quantitates eligantur, semper eosdem terminos in eandem periodum concurrere (siquidem quot terminos periodus continere debeat, fuerit praescriptum).

Criterium, duos terminos $A,B$ in eadem periodo esse, inde petitur, quod uterque in tali forma continetur: $(\rho^{ke+\alpha})$ sive esse $A\equiv r^{\rho^{ke+\alpha}}$, $B\equiv r^{\rho^{k^{\prime}e+\alpha}}\;(\mathrm{mod.}\,p)$. Hic autem $r$ est radix primitiva congruentiae $x^n\equiv1\;(\mathrm{mod.}\,p)$; $\rho$ vero radix primitiva congruentiae $x^\lambda\equiv1\;(\mathrm{mod.}\,n)$; vide supra.

Demonstrandum est, si loco numerorum $r,\rho$ alii eligantur, puta $s,\sigma$, tunc $A$ et $B$ in similibus formis $s^{\sigma^{le+\beta}}$, $s^{\sigma^{l^{\prime}e+\beta}}$ comprehendi.

\SourceLeaf{215}%
Sit $s^m\equiv r\;(\mathrm{mod.}\,p)$; $\sigma^\mu\equiv\rho\;(\mathrm{mod.}\,n)$ et $m\equiv\sigma^\zeta\;(\mathrm{mod.}\,n)$, quod fieri potest, quia $r,\rho$ sunt radices primitivae: erit vero $m$ primus ad $n$, $\mu$ ad $\lambda$ (Cap. \textsc{iii}). Per debitas substitutiones obtinebimus
\[
A\equiv s^{\sigma^{\mu ke+\mu\alpha+\zeta}},\qquad B=s^{\sigma^{\mu k^{\prime}e+\mu\alpha+\zeta}}\qquad\text{Q. E. D.}
\]

\Article{247}
\textsc{Theorema.}\quad\emph{Productum e binis periodis similibus independenter a numero $p$ componi potest per additionem periodorum similium et numerorum datorum.}

(Periodos similes vocamus, quae aeque multos terminos comprehendant sive ubi numerus $e$ est idem).

Exempl. Sit $n=7$, productum e periodis $(1)+(6)$ et $(2)+(5)$ erit (propter $(a)\times(b)=(a+b)$) $(3)+(6)+(8)+(11)$ sive constat e periodis $(3)+(4)$ et $(1)+(6)$.

\emph{Demonstr.}\quad Sit $\frac{\lambda}{e}=f$, atque periodi datae $(e\ast\alpha)$ et $(e\ast\beta)$ seu aggregata
\[
\begin{aligned}
&(\rho^\alpha)+(\rho^{\alpha+e})+(\rho^{\alpha+2e})+\ldots+(\rho^{\alpha+(f-1)e})\ \dotsfive\ P\\
&(\rho^\beta)+(\rho^{\beta+e})+(\rho^{\beta+2e})+\ldots+(\rho^{\beta+(f-1)e})\ \dotsfive\ Q
\end{aligned}
\]

Productum $PQ$ ex $f^2$ terminis constabit. Hi vero ita sunt ordinandi. Formentur $f$ series, quarum singulae ex $f$ terminis constent. Prima complectatur productum ipsius $P$ in $(\rho^\beta)$, secunda productum $P\pdot(\rho^{\beta+e})$ etc. etc. In prima serie primum locum occupet productum ex parte $(\rho^\alpha)$ oriundum, secundum productum ex $(\rho^{\alpha+e})$ et sic cetera deinceps; in secunda vero primus locus producto e parte $(\rho^{\alpha+e})$ oriundo tribuatur, secundus producto e parte $(\rho^{\alpha+2e})$ etc., ultimus denique producto e parte $(\rho^\alpha)$; tertia inchoet a producto e parte $(\rho^{\alpha+2e})$ et sic porro, post productum. e parte ultima sequatur productum e parte prima et secunda etc. etc., sive partibus successivis periodi $P$ per $1,2,3\ldots z$ et periodi $Q$ per $\mathrm{I},\mathrm{II},\mathrm{III},\dotsfour Z$ designati $PQ$ partes constituantur
\[
\begin{aligned}
&1\pdot\mathrm{I}+2\pdot\mathrm{I}+3\pdot\mathrm{I}+4\pdot\mathrm{I}+\dotstwo+z\pdot\mathrm{I}\\
&2\pdot\mathrm{II}+3\pdot\mathrm{II}+4\pdot\mathrm{II}+\dotsfour+1\pdot\mathrm{II}\\
&3\pdot\mathrm{III}+4\pdot\mathrm{III}+\ldots+1\pdot\mathrm{III}+2\pdot\mathrm{III}\\
&\qquad\text{etc.}\quad\text{etc.}
\end{aligned}
\]

Tunc omnes termini in singulis seriebus eundem locum occupantes in $f$ ordines colligantur; et dico

\SourceLeaf{216}%
\par\noindent $1^{\circ}$ si aliquis terminus $\equiv1$, tum omnes ceteros eiusdem ordinis etiam fore $\equiv1$

\noindent $2^{\circ}$ quemvis ordinem, in quo nullus terminus $\equiv1$, periodum formare. --- Manifesto his demonstratis propositum consecuti erimus.

Forma generalis talis ordinis erit
\[
\begin{gathered}
(\rho^{\alpha+ke}+\rho^\beta),\quad(\rho^{\alpha+(k+1)e}+\rho^{\beta+e}),\quad(\rho^{\alpha+(k+2)e}+\rho^{\beta+2e}),\\
\ldots\ (\rho^{\alpha+(k+f-1)e}+\rho^{\beta+(f-1)e})
\end{gathered}
\]
potest enim pro $\rho^{\alpha+(k-1)e}$ etiam scribi $\rho^{\alpha+(k+f-1)e}$ propter $ef=\lambda$ et $\rho^\lambda\equiv1\;(\mathrm{mod.}\,n)$, et sic de antecedentibus. Ponatur $\rho^{\alpha+ke}+\rho^\beta\equiv\rho^\chi\;(\mathrm{mod.}\,n)$, quod est permissum, nisi forte $\rho^{\alpha+ke}+\rho^\beta$ per $n$ divisibilis\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Propositio paullo aliter exprimi debebit, si $n$ generaliter numeri primi potestatem denotat; quando vero est numerus primus, nihil immutandum.}\endgroup, poteritque ordo ita exhiberi $(\rho^\chi)$, $(\rho^{\chi+e})$, $(\rho^{\chi+2e})\ldots(\rho^{\chi+(f-1)e})$, qui manifesto est periodus $(e\ast\chi)$; si vero $\rho^{\alpha+ke}+\rho^\beta$ per $n$ dividitur, omnes ordinis termini erunt $\equiv(0)$ i.\,e. $\equiv1$. Q.\,E.\,D.

\emph{Annot.} Demonstratio haec simul methodum facillimam ostendit productum evolvendi. Aliam infra dabimus, quae hac quidem praerogativa caret, sed ob simplicitatem non contemnenda videtur.

\Article{248}
Periodos omnes minores, quae periodum maiorem constituunt, periodorum systema nominamus. Ita periodi
\[
(ef\ast\alpha),\quad(ef\ast f+\alpha),\quad(ef\ast2f+\alpha)\ \dotsfour\ (ef\ast(e-1)f+\alpha)
\]
e quibus componitur periodus $(f\ast\alpha)$, hoc nomine designabuntur. \emph{Rite ordinatum} erit, si numeri post signum $\ast$ positi, ut hic $\alpha$, $f+\alpha$, $2f+\alpha$, secundum seriem arithmeticam (cuius differentia est $f$) progrediantur; \emph{similia} denique erunt systemata, si tam minores quam maiores periodi sint similes.

\textsc{Theorema.} \emph{Si periodi systematum duorum similium rite ordinatorum invicem multiplicentur, prima scilicet in primam, secunda in secundam, tertia in tertiam etc., summa omnium productorum e periodis maiori similibus et numeris datis componi potest.}

\emph{Demonstr.} Sint systemata
\[
\begin{gathered}
(ef\ast\alpha),\quad(ef\ast\alpha+f),\quad(ef\ast\alpha+2f)\ldots\\
(ef\ast\beta),\quad(ef\ast\beta+f),\quad(ef\ast\beta+2f)\ldots
\end{gathered}
\]

\SourceLeaf{217}%
Producta e singulis periodis systematis prioris in periodos respondentes posterioris constabunt (§.\ praec.) e numeris integris et periodis similibus. Sed parvula attentio ad genesin harum periodorum docebit, si $(ef\ast\alpha)\times(ef\ast\beta)$ constet ex numero integro $N$ et periodis $(ef\ast A)$, $(ef\ast B)$, $(ef\ast C)$ etc. tum constare producta
\[
\begin{aligned}
&(ef\ast\alpha+f)\times(ef\ast\beta+f)\text{ ex }N\text{ et perr.}\\
&\hspace{2em}(ef\ast A+f),\quad(ef\ast B+f),\quad(ef\ast C+f)\text{ etc.}\\
&(ef\ast\alpha+2f)\times(ef\ast\beta+2f)\text{ ex }N\text{ et perr.}\\
&\hspace{2em}(ef\ast A+2f),\quad(ef\ast B+2f),\quad(ef\ast C+2f)\text{ etc.}
\end{aligned}
\]
et generaliter
\[
\begin{aligned}
&(ef\ast\alpha+\mu f)\times(ef\ast\beta+\mu f)\text{ ex }N\text{ et perr.}\\
&\hspace{2em}(ef\ast A+\mu f),\quad(ef\ast B+\mu f),\quad(ef\ast C+\mu f)\text{ etc.}
\end{aligned}
\]
Unde sponte patet, omnium periodorum summam fore
\[
eN+(f\ast A)+(f\ast B)+(f\ast C)\text{ etc.}\qquad\text{Q.\,E.\,D.}
\]
Etiam haec demonstratio methodum suppeditat summam illam inveniendi.

\Article{249}
Facile est hoc theorema generalius adhuc reddere. Scilicet si habeantur quotcunque systemata rite ordinata similia fiantque producta ex omnibus periodis primis, secundis etc., omnium horum productorum summam constare e numeris et periodis maioribus. Si omnia haec systemata aequalia assumantur, summa potestatum quarumcunque omnium periodorum constabit e numeris et periodis maiori similibus. Iam hinc patescit, quorsum haec tendant. Sit $\lambda=efgh\ldots$; discerpantur omnes radices primae in $e$ periodos $A,A^{\prime},A^{\prime\prime}$ etc., quaevis harum iterum in $f$: $B,B^{\prime},B^{\prime\prime}$ etc., harum singulae in $g$: $C,C^{\prime},C^{\prime\prime}$ etc. Iam omnium periodorum summa datur, est scilicet $\equiv-1$. Sed secundum ea, quae modo diximus, dabitur etiam
\[
\begin{gathered}
(A)^2+(A^{\prime})^2+(A^{\prime\prime})^2+(A^{\prime\prime\prime})^2+\text{etc.}\\
(A)^3+(A^{\prime})^3+(A^{\prime\prime})^3+(A^{\prime\prime\prime})^3+\text{etc.}\\
\text{etc. etc.}
\end{gathered}
\]

Hinc e §.\ 244 congruentia gradus $e^{\mathrm{ti}}$ inveniri poterit, cuius radices sint $A,A^{\prime},A^{\prime\prime}$ etc. Iam his tamquam cognitis suppositis, quaevis periodus discerpatur in minores
\SourceLeaf{218}%
\[
\begin{array}{rclll}
A&\text{in}&B,&B^{\prime},&B^{\prime\prime}\ldots\\
A^{\prime}&\text{in}&B^{(n)},&B^{(n+1)},&B^{(n+2)}\ldots\\
&\text{etc.}
\end{array}
\]
Datur ergo $B+B^{\prime}+B^{\prime\prime}+\ldots\equiv A$. Sed constat
\[
\begin{gathered}
(B)^2+(B^{\prime})^2+(B^{\prime\prime})^2+\ldots\\
(B)^3+(B^{\prime})^3+(B^{\prime\prime})^3+\ldots\\
\text{etc.}
\end{gathered}
\]
ex unitatibus et periodis $A,A^{\prime},A^{\prime\prime}$ etc. Quare $B,B^{\prime},B^{\prime\prime}$ etc. dabuntur per congruentiam gradus $f^{\mathrm{ti}}$, ex qua inveniri possunt; similique modo periodi, ex quibus constant $A^{\prime},A^{\prime\prime}$ etc., poterunt determinari. Quisquis autem hinc videbit, prorsus simili methodo quamvis periodum in minores subdividi posse, donec ad radices ipsas perveniatur.

\Article{250}
Sed in harum regularum applicatione difficultas occurrit, quam dimovere debemus. Quoniam scilicet quaevis congruentia plures radices habeat, quod cuique signum tribuendum sit, ut ab invicem rite dignosci possint, est videndum. Quoniam periodorum designatio a numeris $r,\rho$ pendet, qui ad libitum assumi possunt, necessario etiam designationi aliquid arbitrarii inhaerere debet. Numerus quidem $\rho$ iam ab initio est stabiliendus. Methodi nostrae indoles in eo potissimum consistit, ut ex periodis maioribus periodos minores deducamus. Sed hoc sine debito periodorum ordine, quem per \emph{signa} assecuti sumus, fieri nequit. Quare eo nitendum est, ut omnes periodi, quamprimum sunt inventae, signis suis distinguantur.

Sit periodus $A$ designata per $(e\ast\alpha)$ atque in $f$ periodos $B,C,D$ etc. discerpta, quas designare oportet. Patet quamvis in tali forma fore contentam $(ef\ast ke+\alpha)$; sed dico, pro aliqua earum $B$ numerum $k$ ad libitum assumi et inde ceterarum collocationem derivari posse.

Sit $R$ radix aliqua primitiva congr. $x^n\equiv1$ constetque $B$ e terminis $R^\mu+R^\nu+\text{etc.}$, sit $\frac1\mu\rho^{ke+\alpha}\equiv\frac1\upsilon\;(\mathrm{mod.}\,n)$ et quoniam valor ipsius $r$ est arbitrarius (si modo $A$ nanciscatur signum $(e\ast\alpha)$, quod sponte fieri manifestum est), ponatur $r\equiv R^\upsilon\;(\mathrm{mod.}\,p)$; quare terminus primus ipsius $B$ erit $r^{\rho^{ke+\alpha}}$ et $B$ per
\SourceLeaf{219}%
$(ef\ast ke+\alpha)$ designare licet. Si loco ipsius $R^\mu$ terminum $R^\nu$ consideravissemus, alium ipsius $r$ valorem nacti essemus; sed sine negotio perspicitur, pro quacunque radice $\rho$, radicem $r$, $\frac\lambda{ef}$ valores diversos habere posse.

\Article{251}
Iam quomodo ex designatione unius periodi ceterae signis suis distinguantur, videamus. Ad hunc vero finem aliam methodum quaerere oportet reliquas periodos inveniendi; namque quatenus reliquae ut ipsa $A$ radices alicuius congruentiae sunt, nullus in illis ordo cernitur. Ponamus ipsum $A$ ita esse designatum $(ef\ast0)$, ex praecc. sequitur, fore
\[
\begin{aligned}
A^2&\text{ formae }M+N(ef\ast0)+O(ef\ast1)+P(ef\ast2)+\ldots\\
A^3&\text{ formae }M^{\prime}+N^{\prime}(ef\ast0)+O^{\prime}(ef\ast1)+\ldots\\
&\text{etc.}\\
A^{ef-1}&\text{ formae }M^\ast+N^\ast(ef\ast0)+O^\ast(ef\ast1)+\ldots
\end{aligned}
\]
His accedit congruentia
\[
(ef\ast0)+(ef\ast1)+\ldots+(ef\ast ef-1)\equiv-1
\]
Habentur itaque $cf-1$ congruentiae lineares totidemque quantitates incognitae, quae igitur per eliminationem determinari possunt.

\emph{Annot.} Casus occurrere potest, quo quantitates incognitae per huiusmodi expressiones dantur $\frac{V}{Wp}$; quomodo vero huic difficultati remedium afferri possit, infra docebimus. Hic, quoniam hic casus perraro occurrere potest, ei immorari nolumus.

\Article{252}
Haec in genere de solutione congruentiarum purarum sufficiant. Passim infra multa adhuc de ipsis dicentur; praesertim multa ex solutione aequationum purarum huc trahi possunt, quae loco suo annotare non negligemus. Exemplum adhuc apponimus, quo cum praeceptis collato, omnia minus peritis clariora fient.

Sit $n=31$, $p=311$, sive investigandae sunt radices congruentiae $x^{31}-1\equiv0\;(\mathrm{mod.}\,311)$. Statim radix primitiva congruentiae $y^{30}-1\equiv\;(\mathrm{mod.}\,31)$ est quaerenda, qualis est $y\equiv3$. Ponamus itaque $\rho\equiv3$ et omnes congruentiae propositae radices primitivas primum in $5$ periodos discerpamus, scilicet
\SourceLeaf{220}%
\[
\begin{array}{rl}
(5\ast0)\ \dotsfive&(1)+(26)+(25)+(30)+(5)+(6)\\
(5\ast1)\ \dotsfive&(3)+(16)+(13)+(28)+(15)+(18)\\
(5\ast2)\ \dotsfive&(9)+(17)+(8)+(22)+(14)+(23)\\
(5\ast3)\ \dotsfive&(27)+(20)+(24)+(4)+(11)+(7)\\
(5\ast4)\ \dotsfive&(19)+(29)+(10)+(12)+(2)+(21)
\end{array}
\]

Per calculos requisitos invenietur summa periodd. $\equiv-1$, quadrat. $\equiv25$, cub. $\equiv26$, biquad. $\equiv249$, pott. quintt. $\equiv564$.

Quare periodi erunt radices congruentiae
\[
x^5+x^4-12x^3-21x^2+x+5\equiv0
\]

Porro autem invenitur
\[
\begin{aligned}
(5\ast0)^2&\equiv6+2(5\ast0)+2(5\ast3)+(5\ast4)\\
(5\ast0)^3&\equiv12+15(5\ast0)+4(5\ast1)+3(5\ast2)+6(5\ast3)+6(5\ast4)\\
(5\ast0)^4&\equiv90+60(5\ast0)+28(5\ast1)+26(5\ast2)+49(5\ast3)+38(5\ast4)
\end{aligned}
\]
et hinc per eliminationem
\[
\begin{aligned}
5(5\ast1)&\equiv3(5\ast0)^4-(5\ast0)^3-33(5\ast0)^2-24(5\ast0)+15\\
5(5\ast2)&\equiv-2(5\ast0)^4-(5\ast0)^3+22(5\ast0)^2+31(5\ast0)\\
5(5\ast3)&\equiv(5\ast0)^4-2(5\ast0)^3\\
5(5\ast4)&\equiv-2(5\ast0)^4+4(5\ast0)^3
\end{aligned}
\]

Congruentiae vero inventae una radix est $\equiv17$; quare si ponatur $(5\ast0)\equiv17$, erit $(5\ast1)\equiv183$, $(5\ast2)\equiv263$, $(5\ast3)\equiv91$, $(5\ast4)\equiv67$.

Iam periodi inventae iterum discerpantur singulae in ternas; scilicet
\[
\begin{array}{rl}
(5\ast0)&\text{in }(15\ast0),\ (15\ast5),\ (15\ast10)\\
&\text{sive in }(1)+(30),\ (26)+(5),\ (25)+(6)\\
(5\ast1)&\text{in }(15\ast1),\ (15\ast6),\ (15\ast11)\\
&\text{sive in }(3)+(28),\ (16)+(15),\ (13)+(18)\\
&\text{etc.}\qquad\text{etc.}
\end{array}
\]

Ponatur periodos, in quas discerpta est
\[
\begin{array}{rll}
(5\ast0)&\text{esse radices congr.}&x^3+Ax^2+Bx+C\equiv0\\
(5\ast1)&&x^3+A^{\prime}x^2+B^{\prime}x+C^{\prime}\equiv0\\
(5\ast2)&&x^3+A^{\prime\prime}x^2+B^{\prime\prime}x+C^{\prime\prime}\equiv0\\
&\text{etc.}
\end{array}
\]

\SourceLeaf{221}%
eritque
\[
\begin{array}{lll}
A\equiv-(5\ast0),&B\equiv(5\ast0)+(5\ast3),&C\equiv-2-(5\ast4)\\
A^{\prime}\equiv-(5\ast1),&B^{\prime}\equiv(5\ast1)+(5\ast4),&C^{\prime}\equiv-2-(5\ast0)\\
\text{etc.}&\text{etc.}&\text{etc.}
\end{array}
\]

Quare
\[
\begin{array}{lll}
(15\ast0),\ (15\ast5),\ (15\ast10)&\begin{gathered}\text{erunt radices}\\\text{congr.}\end{gathered}&x^3-17x^2+108x-60\equiv0\\
(15\ast1),\ (15\ast6),\ (15\ast11)&&\\
(15\ast2),\ (15\ast7),\ (15\ast12)&&\\
(15\ast3),\ (15\ast8),\ (15\ast13)&&\\
(15\ast4),\ (15\ast9),\ (15\ast14)&&
\end{array}
\]

Hic autem habetur
\[
\begin{gathered}
(15\ast0)^3-3(15\ast0)\equiv(15\ast1)\\
(15\ast1)^3-3(15\ast1)\equiv(15\ast2)\\
\text{etc.}
\end{gathered}
\]

Unde si una radicum primae congruentiae, $10$, ponatur $(15\ast0)$ habetur
\[
\begin{array}{rlrlrl}
(15\ast0)\equiv&10&(15\ast5)\equiv&& (15\ast10)\equiv&\\
(15\ast1)\equiv&37&(15\ast6)\equiv&& (15\ast11)\equiv&\\
(15\ast2)\equiv&-151&(15\ast7)\equiv&& (15\ast12)\equiv&\\
(15\ast3)\equiv&-39&(15\ast8)\equiv&& (15\ast13)\equiv&\\
(15\ast4)\equiv&-112&(15\ast9)\equiv&& (15\ast14)\equiv&
\end{array}
\]

Tandem harum singularum periodorum capiantur termini constituentes eruntque
\[
\begin{array}{lll}
(1),\ (30)&\text{radices congr.}&x^2-(15\ast0)x+1\equiv0\\
(3),\ (28)&&x^2-(15\ast1)x+1\equiv0\\
&\text{etc.}
\end{array}
\]

Prima congruentiae radices sunt $126$ et $195$, quae igitur erunt radices primitivae congruentiae $x^{31}\equiv1$ et ex his reliquae sine negotio deduci possunt.
\BookRule{.28\linewidth}

\par\bigskip\Needspace{9\baselineskip}
\SourceLeaf{222}%
\GaussNewcommand{\BookRunningTitle}{Nachlass. Disquisitiones generales de congruentiis}
\pdfbookmark[0]{Disquisitiones generales de congruentiis}{orig-disquisitiones-generales-de-congruentiis}\hypertarget{orig-disquisitiones-generales-de-congruentiis}{}\zlabel{orig-disquisitiones-generales-de-congruentiis}
\begin{center}
{\large DISQUISITIONES GENERALES DE CONGRUENTIIS.}\par\medskip
ANALYSIS RESIDUORUM CAPUT OCTAVUM.
\end{center}
\BookRule{.18\linewidth}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{orig-disquisitiones-generales-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\Article{330}
Quae in Sectionibus praecedentibus de congruentiis sunt tradita, simplicissimos tantum casus attinent methodisque particularibus plerumque sunt eruta. In hac Sectione periculum faciemus congruentiarum theoriam, quantum quidem adhuc licet, ad altiora principia reducere, simili fere modo ut \emph{aequationum} theoria considerari solet, quacum insignis intercedit analogia, uti iam saepius observavimus. Quoniam igitur omnes congruentiae algebraicae unicam incognitam involventes ad hanc formam reduci possunt
\[
X\equiv0
\]
ubi $X$ est functio algebraica incognitae $x$, nullas fractiones involvens, huiusmodi functiones imprimis erunt considerandae.

\Article{331}
Si $P,Q$ sint functiones indeterminatae $x$ huius formae
\[
\begin{gathered}
A+Bx+Cxx+Dx^3+\ldots\\
H+Ix+Kxx+Lx^3+\ldots
\end{gathered}
\]
(quales abhinc semper per \emph{functiones} simpliciter designamus) et in utraque coëfficientes similium ipsius $x$ potestatum secundum quemcunque modulum sint 
\SourceLeaf{223}%
congrui, \emph{functiones secundum hunc modulum congruae} dicentur. Perspicuum autem est, functiones congruas, si pro indeterminata valores aequales aut congrui accipiantur, valores congruos nancisci. Quae in Capp \textsc{i}. et \textsc{ii}. de \emph{numeris} demonstravimus, plerumque etiam de functionibus sunt tenenda; ita si $P\equiv P^{\prime}$, $Q\equiv Q^{\prime}$, $R\equiv R^{\prime}$ etc., patet, fore $P+Q+R\text{ etc.}\equiv P^{\prime}+Q^{\prime}+R^{\prime}+\text{etc.}$; $P-Q\equiv P^{\prime}-Q^{\prime}$; $PQ\equiv P^{\prime}Q^{\prime}$; $PQR\text{ etc.}\equiv P^{\prime}Q^{\prime}R^{\prime}\text{ etc.}$ Demonstrationes facillimae, possuntque simili modo adornari ut Cap.\ $\mathrm{I}^{\mathrm{mo}}$.

Si $PQ\equiv R$, functionem $Q$ per $\frac RP$ designabimus apposito modulo, dicemusque, $Q$ esse quotientem, si $R$ per $P$ secundum hunc modulum dividatur. Manifestum autem est, loco ipsius $Q$ omnes functiones ipsi congruas accipi posse, quas omnes tamquam \emph{unicum} valorem spectabimus. Infra vero ostendemus, quibus casibus talis quotiens plures valores (i.\,e. incongruos) nancisci possit.

\Article{332}
Si modulus sit numerus primus et divisor $Q$ unicum tantum terminum involvat $Hx^h$, cuius coëfficiens $H$ per modulum non dividitur, i.\,e. si modo $H$ non sit $\equiv0$, quotiens plures valores habere nequit. Si enim esset $QA\equiv P$ et $QB\equiv P$, foret $Q(A-B)\equiv0$. Iam sit
\[
Q\equiv\dotstwo+Hx^h+Ix^{h+1}+\text{etc.}
\]
ita ut $H$ per $p$ non dividatur, et
\[
A-B\equiv Lx^l+Mx^{l+1}+\text{etc.}
\]
ita ut $L$ per $p$ non dividatur (hanc autem formam $A-B$ habebit, quia supponimus $A$ non $\equiv B$). Foretque $Q(A-B)\equiv HLx^{h+l}+\text{etc.}\equiv0$. Q.\,E.\,A., quia $HL$ non $\equiv0$.

Facile iam regulae dantur functionem $P$ per $Q$, siquidem fieri potest, dividendi; sit
\[
\begin{aligned}
P&\equiv ax^\alpha+bx^{\alpha+1}+cx^{\alpha+2}+\text{etc.}+kx^\kappa\\
Q&\equiv mx^\mu+nx^{\mu+1}+qx^{\mu+2}+\text{etc.}+tx^\tau
\end{aligned}
\]
ita ut $a,k,m,t$ per modulum non dividantur, debetque esse $\alpha$ non $<\mu$, $\kappa$ non $<\tau$. Divisio autem simili modo institui potest, ut in calculo logistico communi, modo semper pro quotiente numerus integer accipiatur; scilicet quotiens semper
\SourceLeaf{224}%
hanc formam habebit $\frac rm$, quod secundum modulum determinari debet. Iam si postquam $\kappa+\mu-\alpha-\tau+1$ termini sunt inventi, residuum remaneat, quod erit formae
\[
Ax^{\kappa+\mu-\tau+1}+Bx^{\kappa+\mu-\tau+2}+\dotstwo+Cx^\kappa
\]
neque omnes coëfficientes $A,B,C\dotstwo$ sint $\equiv0$, $P$ per $Q$ dividi nequit.

Ceterum patet, divisionem etiam a terminis, qui maximas dimensiones habent, $kx^\kappa$, $tx^\tau$ incipi potuisse; operatio facilitabitur, si $Q$ ad formam redigatur
\[
mx^\mu(1+qx+rxx+\text{etc.})
\]
unde fiet posito $mv\equiv1$
\[
\frac PQ\equiv\frac{vP:x^\mu}{1+qx+\text{etc.}}
\]
tunc vero divisio per methodos communes perfici potest.

\Article{333}
\textsc{Theorema.} \emph{Si $x\equiv a$ fuerit radix congruentiae $\xi\equiv0$, $\xi$ per $x-a$ dividi poterit secundum congruentiae modulum.}

\emph{Demonstratio.} Si enim dividi non posset, foret $\xi\equiv(x-a)\xi^{\prime}+b$, ita ut $b$ per modulum dividi non posset. Iam si $x$ ponatur $\equiv a$, $\xi$ fiet $\equiv0$ (hyp.), quare $(x-a)\xi^{\prime}+b\equiv0$; sed tunc etiam $(x-a)\xi^{\prime}\equiv0$, quare $b$ necessario erit $\equiv0$.

\Article{334}
\textsc{Problema.} \emph{Datis binis functionibus, earum communem divisorem (maximae dimensionis) invenire secundum modulum datum.}

\emph{Solutio.} Sint functiones $A,B$. Habeat $A$ totidem aut plures dimensiones quam $B$; dividatur $A$ per $B$, si fieri potest sine residuo, $B$ erit divisor communis quaesitus. Si residuum maneat $C$, hoc inferiorem dimensionem habebit, quam $B$. Sit itaque
\[
A\equiv aB+C,\quad B\equiv bC+D,\quad C\equiv cD+E,\quad\text{etc.}
\]
ita ut $A,B,C,D,a,b,c$ etc. sint functiones, et dimensiones functionum $A,B,C,D$ etc. constituant seriem decrescentem. Iam si tandem aliqua divisio succedat, ex.\ gr.\ $D\equiv dE$, ultimus divisor erit divisor communis quaesitus; si vero nulla succedat, tandem ad residuum pervenietur, quod nullam dimensionem
\SourceLeaf{225}%
habeat i.\,e. ad \emph{numerum}; hoc autem casu functiones $A,B$ communem divisorem non habent.

\emph{Demonstr.} Si divisor $E$ functionem praecedentem sine residuo dividat, omnes antecedentes dividere facile perspicitur; quare $E$ erit divisor communis functionum $A,B$. Q.\,E.\,Pr. Si autem daretur divisor maioris dimensionis, puta $E^{\prime}$, hic propter $C\equiv A-aB$ etiam $C$ similique argumento etiam $D$ etc. adeoque $E$ divideret, functio maioris dimensionis functionem minoris. Q.\,E.\,A.\ Q.\,E.\,Scd. Hinc etiam patet, si divisor communis ullius dimensionis datur, ad residuum nullius dimensionis perveniri non posse; alias enim functio nullius dimensionis per functionem alicuius dimensionis divideretur. Q.\,E.\,A.

\Article{335}
\textsc{Theorema.} \emph{Si $A,B$ sint functiones inter se primae secundum modulum $p$; $A$ autem dimensionis $\alpha$, $B$ dimensionis $\beta$; inveniri poterunt functiones $P,Q$, dimensionum quae sunt respective $<\beta$, $<\alpha$, ita ut}
\[
PA+QB\equiv1\;(\mathit{mod.}\,p)
\]

\emph{Demonstr.} Hoc enim casu erit
\[
A\equiv aB+C,\quad B\equiv bC+D,\quad\text{etc.}\quad K\equiv kL+M
\]
ita ut dimensiones functionum $A,B,C,D,\dotstwo K,L,M$ continuo decrescant et $M$ nullam dimensionem habeat. Iam formentur series
\[
\begin{gathered}
a,\quad a^{\prime},\quad a^{\prime\prime},\quad a^{\prime\prime\prime},\ldots a^{(\kappa)}\\
1,\quad b,\quad b^{\prime},\quad b^{\prime\prime},\ldots b^{(\kappa-1)}
\end{gathered}
\]
ita ut
\[
\begin{array}{llll}
a^{\prime}\equiv ba+1&a^{\prime\prime}\equiv ca^{\prime}+a&a^{\prime\prime\prime}\equiv da^{\prime\prime}+a^{\prime}&\text{etc.}\\
b^{\prime}\equiv cb+1&b^{\prime\prime}\equiv db^{\prime}+b&b^{\prime\prime\prime}\equiv eb^{\prime\prime}+b^{\prime}&\text{etc.}
\end{array}
\]
eritque
\[
A-aB\equiv+C,\quad bA-a^{\prime}B\equiv-D,\quad b^{\prime}A-a^{\prime\prime}B\equiv+E,\quad\text{etc.}
\]
uti sine negotio perspicitur; hinc tandem
\[
b^{(\kappa-1)}A-a^{(\kappa)}B\equiv\pm M
\]
Iam sit $\frac1{\pm M}\equiv\mu$, eritque ponendo $P\equiv\mu b^{(\kappa-1)}$, $Q\equiv-\mu a^{(\kappa)}$

\SourceLeaf{226}%
\[
PA+QB\equiv1
\]
Porro vero manifestum est,
\[
\begin{aligned}
\text{Dimens. ipsius }B+\text{Dim. ipsius }a&\text{ esse }=\text{Dim. }A.\\
\text{Dim. }C+\text{Dim. }b&=\pdot\text{Dim. }B\\
&\text{etc.}\\
\text{Dim. }L+\text{Dim. }k&=\text{Dim. }K
\end{aligned}
\]
Quare
\[
\text{Dim. }L+\text{Sum. Dim. }a,b,\dotstwo k=\text{Dim. }A
\]
Patet vero dimensionem ipsius $a^{(\kappa)}$ adeoque etiam
\[
\text{Dim. ipsius }Q\text{ esse }=\text{Sum. Dim. }a,b,c,\dotstwo\text{ i. e. }=\alpha-\text{Dim. }L
\]
itaque
\[
\text{Dim. ipsius }P=\beta-\text{Dim. }L\qquad\text{Q. E. D.}
\]

\Article{336}
Hinc autem sequitur, si $M$ est divisor communis maximae dimensionis functionum $A,B$, semper poni posse
\[
AP+BQ\equiv M
\]

Exempla praecedentis theorematis brevitatis gratia omitto, sed lectores non negligent, per ea facilitatem huius generis problemata tractandi sibi comparare. Ceterum operae pretium erit admonere, theorema praecedens etiam de functionibus absolute sumtis valere, quarum quidem coëfficientes sint numeri rationales. Hoc ex demonstrationis modo per se elucebit. Nobis autem ei rei immorari non licet. Similia lector etiam non admonitus in sequentibus observabit.

Si $A$ nec cum $B$ nec cum $C$ divisorem ullius dimensionis communem habeat, etiam cum producto $BC$ nullum habebit divisorem communem. Sit enim
\[
PA+QB\equiv1,\quad\text{erit}\quad PAC+QBC\equiv C
\]
Iam si $A$ cum $BC$ divisorem $M$ communem haberet, hic etiam ipsam $C$ divideret contra hyp. Hinc generaliter si functio $A$ ad $B,C,D$ etc. prima, etiam ad omnium productum erit prima.

Si $A,B,C,D$ etc. nullum divisorem habeant omnibus communem, fieri potest
\SourceLeaf{227}%
\[
PA+QB+RC+SD+\text{etc.}\equiv1
\]
Sit divisor maximae dimensionis inter $A$ et $B,M$; inter $M$ et $C,M^{\prime}$; inter $M^{\prime}$ et $D,M^{\prime\prime}$ etc.: patet, ultimum huius seriei terminum fore nullius dimensionis (hyp.). Quare poni poterit
\[
aA+bB\equiv M,\quad mM+cC\equiv M^{\prime},\quad m^{\prime}M^{\prime}+dD\equiv M^{\prime\prime},\quad\text{etc.}
\]
unde substitutionibus factis theorematis veritas apparet.

\Article{337}
\textsc{Theorema.} \emph{Si $A,B,C$ etc. sint functiones inter se primae (quarum binae quaeque nullum habeant divisorem communem) secundum modulum $p$, et functio $M$ secundum eundem modulum per singulas sit divisibilis; etiam per omnium productum erit divisibilis.}

\emph{Demonstr.} Poni enim potest $PA+QB\equiv1$, quare erit
\[
\frac MA Q+\frac MB P\equiv\frac M{AB}
\]
Iam quum $C$ ad $AB$ prima, erit etiam $M$ per $ABC$ divisibilis similique ratiocinio per $ABCD$ etc.

\Article{338}
Si congruentia $\xi\equiv0$ habeat radices $x\equiv a$, $x\equiv b$, $x\equiv c$ etc., $\xi$ per productum ex $(x-a)$, $(x-b)$, $(x-c)$ etc. dividi poterit; cum enim $a,b,c\pdot$ etc. supponantur incongrui, functiones $x-a,x-b,x-c$ etc. erunt primae inter se, et quum $\xi$ per singulas dividatur, etiam per productum ex omnibus dividetur. Hinc patet, radicum multitudinem congruentiae dimensionem superare non posse: quae est demonstratio huius theorematis, quam polliciti sumus.

Sed simul hinc perspicitur, quomodo congruentiarum solutio partem tantummodo constituat multo altioris disquisitionis, scilicet de resolutione functionum in factores. Manifestum est, congruentiam $\xi\equiv0$ nullas habere radices reales, si $\xi$ nullos factores unius dimensionis habeat; at hinc nihil obstat, quominus $\xi$ in factores duarum, trium pluriumve dimensionum resolvi possit, unde radices quasi \emph{imaginariae} illi attribui possint. Revera, si simili licentia, quam recentiores mathematici usurparunt, uti talesque quantitates imaginarias introducere 
\SourceLeaf{228}%
voluissemus, omnes nostras disquisitiones sequentes incomparabiliter contrahere licuisset; sed nihilominus maluimus omnia ex principiis deducere\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Alia forsan occasione de hac re opinionem nostram fusius explicabimus.}\endgroup.

\Article{339}
\emph{Functiones} secundum modulum determinatum \emph{primae} vocantur, quae per nullas functiones inferiorum dimensionum secundum hunc modulum dividi possunt.

Ita omnes functiones unius dimensionis erunt primae, functiones autem duarum dimensionum aut erunt primae aut ex binis unius dimensionis compositae: quare $\xi$ erit functio prima duarum dimensionum, si congruentia $\xi\equiv0$ nullas radices reales admittit. Ex. gr. $xx+x+1$ pro modulo $5$ est prima, quia
\[
xx+x+1\equiv(x-2)^2-3\;(\mathrm{mod.}\,5)
\]
et $3$ non-residuum quadraticum numeri $5$.

Hae vero functiones primae prae omnibus attentionem nostram desiderant. Quamvis enim aliae quam primi gradus ad inveniendas radices reales inservire non possint, amplior earum consideratio tum ob insignes ipsarum proprietates tum ob alias egregias veritates ex his deducendas sese commendat.

\Article{340}
\textsc{Theorema.} \emph{Functio quaecunque aut est prima aut ex functionibus primis composita; posteriorique casu unico tantum modo e functionibus primis componi potest.}

\emph{Demonstr.} Nisi enim functio proposita $A$ sit prima, per aliam inferioris dimensionis $B$ dividetur. Si $B$ non est functio prima, per aliam $C$ inferioris gradus dividetur, itaque pergendo patet, tandem ad functionem primam deveniri, quoniam alias haec series foret infinita, quod, quoniam dimensiones perpetuo decrescunt, absurdum est. Iam si ultima functio prima sit $L$, haec omnes antecedentes metietur. Quare $A\equiv LA^{\prime}$ eritque $A^{\prime}$ inferioris dimensionis quam $A$. Quod iterum fiet $A^{\prime}\equiv L^{\prime}A^{\prime\prime}$ etc., patet, tandem ad functionem primam perveniri, adeoque $A$ erit $\equiv$ producto e functionibus primis $L,L^{\prime},L^{\prime\prime}$ etc.\ $\pdot$Q.\,E.\,Pr.

Iam si etiam esset $A\equiv MM^{\prime}M^{\prime\prime}$ etc. neque omnes $L,L^{\prime},L^{\prime\prime}$ etc. eaedem cum omnibus $M,M^{\prime},M^{\prime\prime}$ etc., eiiciantur eae, quae utrique seriei communes
\SourceLeaf{229}%
sunt. Remaneantque $\lambda,\lambda^{\prime},\lambda^{\prime\prime}\dotstwo$; $\mu,\mu^{\prime},\mu^{\prime\prime},\ldots$ eritque $\mu$ ad $\lambda,\lambda^{\prime},\lambda^{\prime\prime}$ etc. prima, quare etiam ad productum $\lambda\lambda^{\prime}\lambda^{\prime\prime}$ etc.; tamen esse debet
\[
\lambda\lambda^{\prime}\lambda^{\prime\prime}\dotstwo\equiv\mu\mu^{\prime}\mu^{\prime\prime}\dotstwo\text{ i. e. }\frac{\lambda\lambda^{\prime}\lambda^{\prime\prime}\dotstwo}{\mu}\equiv\mu^{\prime}\mu^{\prime\prime}\dotstwo\quad\text{Q. E. A.}
\]

\Article{341}
Primum caput harum investigationum in eo consistet, ut functionum primarum cuiusvis dimensionis multitudinem determinemus. Quoniam enim pro modulo determinato numerus omnium functionum diversarum (incongruarum) cuiuslibet gradus est definitus, ex his vero aliae sunt ex primis inferiorum graduum compositae, aliae primae, etiam harum numerus finitus erit. Rigorosa huius rei evolutio satis est lubrica; a casibus simplicioribus incipiemus.

Posito modulo $=p$, numerus omnium functionum diversarum $n^{\mathrm{ti}}$ gradus huius formae
\[
x^n+Ax^{n-1}+Bx^{n-2}+Cx^{n-3}+\text{etc.}
\]
erit $p^n$; coëfficientium enim $\pdot A,B\pdot C$ etc. numerus est $n$; et quum quivis independenter a reliquis possit esse $\equiv0,1,2,3\dotstwo(p-1)(\mathrm{mod.}\,p)$, ex combinationum theoria sequitur, $p^n$ combinationes diversas haberi, quae igitur omnium functionum diversarum huius gradus complexum definiunt.

Ita functiones unius dimensionis erunt $p$, scilicet $x,x+1,x+2$ usque ad $x+p-1$; functiones duarum dimensionum $pp$ etc.

\Article{342}
Iam supra monuimus, omnes functiones primi gradus pro primis habendas esse; si igitur, quod ad propositum nostrum sufficit, ad eas functiones nos restringamus, quarum terminus summus habet coëfficientem $1$, erunt $p$ functiones primi gradus seu unius dimensionis.

Functiones secundi gradus omnes aut e binis primi gradus erunt compositae aut primae. Iam ex combinationum theoria constat, $p$ res diversas admissis repetitionibus $\frac{p\pdot p+1}{1\pdot2}$ modis diversis combinari posse, quare totidem functiones erunt e binis primis unius dimensionis compositae, adeoque $pp-\frac{p\pdot p+1}{1\pdot2}=\frac12(pp-p)$ functiones primae duarum dimensionum.

\SourceLeaf{230}%
Simili modo e functionibus omnibus tertii gradus, quarum numerus est $p^3$, excludendae sunt eae, quae e ternis primis unius dimensionis componuntur, quarum numerus est $\frac{p\pdot p+1\pdot p+2}{1\pdot2\pdot3}$; insuperque eae, quae e functione prima unius aliaque duarum dimensionum componuntur, quarum numerus est $p\pdot\frac12(pp-p)$; quibus deletis restabunt $\frac13(p^3-p)$; tot igitur sunt primae trium dimensionum. Elucet hoc modo semper continuari posse.

\Article{343}
Ut autem hae operationes facilius absolvantur simulque ad evolutionem legis generalis via sternatur, rem generaliter considerabimus. Brevitatis gratia designamus per $(1)$ multitudinem functionum primarum unius dimensionis, per $(2)$ numerum functionum primarum duarum dimensionum, sic porro per $(1^2)$ multitudinem functionum e binis primis unius dimensionis compositarum etc. etc., generaliter per $(1^\alpha2^\beta3^\gamma\ldots)$ multitudinem functionum omnium, quae e functionibus primis compositae sunt, scilicet ex $\alpha$ unius, $\beta$ duarum, $\gamma$ trium etc. dimensionum, quarum itaque dimensio erit $\alpha+2\beta+3\gamma+\text{etc.}$ Tum per praecedentia theoriamque combinationum elucet, fore
\[
(1^\alpha2^\beta3^\gamma4^\delta\ldots)=(1^\alpha)(2^\beta)(3^\gamma)(4^\delta)\dotstwo
\]
\[
(1^\alpha)=\frac{(1)\pdot(1)+1\pdot(1)+2\pdot(1)+3\ldots(1)+\alpha-1}{1\pdot2\pdot3\pdot4\ldots\alpha}
\]
seu generaliter
\[
(a^\alpha)=\frac{(a)\pdot(a)+1\pdot(a)+2\pdot(a)+3\ldots(a)+\alpha-1}{1\pdot2\pdot3\pdot4\ldots\alpha}
\]

Denique manifestum est, si omnes modi diversi numerum $n$ e numeris $1,2,3,\ldots$ per additionem componendi colligantur, qui designentur per $\alpha\pdot1+\beta\pdot2+\gamma\pdot3+\text{etc.}$, summam omnium harum expressionum $(1^\alpha2^\beta3^\gamma\dotstwo)$ aequalem fore multitudini omnium functionum $n$ dimensionum, i. e. $=p^n$. Ita
\[
\begin{aligned}
p&=(1)\\
pp&=(1^2)+(2)\\
p^3&=(1^3)+(1\pdot2)+(3)\\
p^4&=(1^4)+(1^2\pdot2)+(1\pdot3)+(2^2)+(4)\\
&\text{etc.}
\end{aligned}
\]

Perspicuum est, in expressione $p^n$ praeter quantitates $(1),(2),(3)$ etc. etiam hanc

\SourceLeaf{231}%
ingredi $(n)$, unde patet, quomodo omnes quantitates per praecedentes sint determinandae. Ita invenitur
\[
\begin{array}{lll}
(1)=p&(4)=\frac14(p^4-pp)&(7)=\frac17(p^7-p)\\
(2)=\frac12(pp-p)&(5)=\frac15(p^5-p)&(8)=\frac18(p^8-p^4)\\
(3)=\frac13(p^3-p)&(6)=\frac16(p^6-p^3-pp+p)&\text{etc.}
\end{array}
\]

\Article{344--346}
Observatur ex hoc seriei initio, summum terminum expressionis $(n)$ esse $\frac1n p^n$, ad quem, si $n$ est primus, accedit $-\frac1n p$; at si $n$ est compositus, lex minus elucet. Si vero attentius rem consideramus, videmus esse
\[
\begin{array}{ll}
p=(1)&p^5=5(5)+(1)\\
pp=2(2)+(1)&p^6=6(6)+3(3)+2(2)+(1)\\
p^3=3(3)+(1)&p^7=7(7)+(1)\\
p^4=4(4)+2(2)+(1)&p^8=8(8)+4(4)+2(2)+(1)\text{ etc.}
\end{array}
\]
ubi lex progressionis est manifesta; scilicet si omnes numeri $n$ divisores sint $\alpha,\beta,\gamma,\delta$ etc., erit
\[
p^n=\alpha(\alpha)+\beta(\beta)+\gamma(\gamma)+\delta(\delta)+\text{etc.}
\]

Huius observationis generalitatem iam demonstrare accingimur.

Ostendimus summam omnium talium expressionum $(1^\alpha)(2^\beta)(3^\gamma)\ldots$ si semper $\alpha+2\beta+3\gamma+\ldots=n$, exhaurire omnes functiones $n$ dimensionum adeoque esse $=p^n$. Hinc patet, \textemdash\ \textemdash\ \textemdash. Si
\[
\left(\frac1{1-x}\right)^{(1)}\left(\frac1{1-xx}\right)^{(2)}\left(\frac1{1-x^3}\right)^{(3)}\ldots
\]
evolvatur in seriem $1+Ax+Bx^2\ldots=P$, erit
\[
A=p,\quad B=p^2,\quad C=p^3\text{ etc.}
\]
\[
\frac{x\,\mathrm{d}P}{P\,\mathrm{d}x}=\frac{(1)x}{1-x}+\frac{2(2)x^3}{1-x^2}+\frac{3(3)x^3}{1-x^3}\ldots
\]
\noindent\hspace*{.28\linewidth}\textemdash\ \textemdash\ \textemdash\ \textemdash

[hinc substituendo $\frac{px}{1-px}$ pro $\frac{x\,\mathrm{d}P}{P\,\mathrm{d}x}$ et evolvendo singulas fractiones in series infinitas theorematis veritas sponte elucet.]

\SourceLeaf{232}%
\Article{347}
Theorema hoc etiam alio modo exprimi potest. Scilicet si numeri $n$ divisores omnes sint $n,1,\delta,\delta^{\prime},\delta^{\prime\prime},\delta^{\prime\prime\prime}$ etc., theorema in eo consistit, ut sit
\[
p^n=n(n)+(1)+\delta(\delta)+\delta^{\prime}(\delta^{\prime})+\text{etc.}
\]
Iam patet, productum ex $(n)$ functionibus primis, quae sunt $n$ dimensionum, habere $n(n)$ dimensiones et sic de reliquis, quare

\emph{Productum ex omnibus functionibus primis dimensionis unius, dimensionum $n,\delta,\delta^{\prime}$ etc. habebit $p^n$ dimensiones.}

Facile nunc est ex hoc theoremate valorem expressionis $(n)$ ipsam deducere, sed brevitatis gratia analysin, quae non est difficilis, supprimimus. Sit itaque $n=a^\alpha b^\beta c^\gamma$ etc., ita ut $a,b,c$ etc. sint numeri primi diversi, eritque
\[
n(n)=p^n-\Sigma p^{\frac na}+\Sigma p^{\frac n{ab}}-\Sigma p^{\frac n{abc}}\text{ etc.}
\]
ubi $\Sigma p^{\frac n{abc\dotstwo}}$ significat complexum omnium expressionum huic $p^{\frac n{abc\dotstwo}}$ similium, si quantitates $a,b,c\dotstwo$ quomodocunque inter se permutentur. Ita pro $n=36$ erit $36(36)=p^{36}-p^{18}-p^{12}+p^6$.

Unam adhuc observationem adiicere liceat. Si $n$ est formae $a^\alpha$ et $a$ primus, erit $n(n)=p^n-p^{\frac na}$, quare, quum $(n)$ necessario sit integer, erit quicquid sit $p$,
\[
p^n\equiv p^{\frac na}\;(\mathrm{mod.}\,n)
\]
quare, si $p$ ad $a$ primus erit,
\[
p^{n-\frac na}\equiv1\;(\mathrm{mod.}\,n)
\]
et pro $\alpha=1$
\[
p^{a-1}\equiv1\;(\mathrm{mod.}\,a)
\]
Memorabile est, haec theoremata tam diversis modis erui posse.

\Article{348}
\textsc{Problema.} \emph{Data aequatione}
\[
x^m+Ax^{m-1}+Bx^{m-2}+Cx^{m-3}+\text{etc.}+M=0
\]
\emph{cuius radices sunt $x=a$, $x=b$, $x=c$ etc., invenire aequationem, cuius radices sint $x=a^\tau$, $x=b^\tau$, $x=c^\tau$ etc.}

\SourceLeaf{233}%
\emph{Solutio prima.} Quaerantur per theorema notum summae radicum aequationis propositae, earum quadratorum, cuborum etc. usque ad potestatem $m\tau^{\mathrm{tam}}$. Hinc igitur habentur etiam summae radicum aequationis quaesitae nec non quadratorum etc. scilicet $\Sigma a^\tau$, $\Sigma a^{2\tau}$ etc., unde per idem theorema coëfficientes determinari possunt.

Ad praxin quidem haec solutio est facilior; sed ad institutum nostrum nec non ad ostendendum, coëfficientes aequationis quaesitae fore integros, si aequationis propositae coëfficientes fuerint integri, quae sequitur magis est accomodata.

\emph{Solutio secunda.} Sit $\theta$ radix prima aequationis $x^\tau=1$, fiatque productum ex
\[
\begin{aligned}
&x^m+Ax^{m-1}+Bx^{m-2}+\text{etc.}\\
&x^m+A\theta x^{m-1}+B\theta\theta x^{m-2}+\text{etc.}\\
&x^m+A\theta\theta x^{m-1}+B\theta^4x^{m-2}+\text{etc.}\\
&\text{etc.}\\
&x^m+A\theta^{\tau-1}x^{m-1}+B\theta^{2\tau-2}x^{m-2}+\text{etc.}
\end{aligned}
\]
Huius itaque producti radices erunt
\[
\begin{array}{llll}
a,&\theta a,&\theta\theta a&\text{etc.}\\
b,&\theta b,&\theta\theta b&\text{etc.}\\
c,&\theta c,&\theta\theta c&\text{etc.}
\end{array}
\]
i. e. productum aequale erit huic
\[
(x^\tau-a^\tau)(x^\tau-b^\tau)(x^\tau-c^\tau)\ldots
\]
adeoque huius formae
\[
x^{\tau m}+A^{\prime}x^{\tau(m-1)}+B^{\prime}x^{\tau(m-2)}+\text{etc.}
\]
Iam si pro $x^\tau$ scribatur $x$, erit
\[
x^m+A^{\prime}x^{m-1}+B^{\prime}x^{m-2}+\text{etc.}=(x-a^\tau)(x-b^\tau)(x-c^\tau)\ldots
\]
adeoque
\[
x^m+A^{\prime}x^{m-1}+B^{\prime}x^{m-2}+\text{etc.}=0
\]
aequatio quaesita. Quod vero hic $A^{\prime},B^{\prime}$ etc. sint non solum rationales sed etiam integri, facile ex theoria aequationis $x^\tau=1$ deducitur.

Quoniam hac operatione in sequentibus saepe utemur, per $(P,\rho^\tau)$ 
\SourceLeaf{234}%
indicabimus functionem, qua cifrae aequali posita aequatio proveniens habeat radices, quae sunt potestates $\tau^{\mathrm{tae}}$ radicum aequationis $P=0$.

Si $P\equiv Q$ secundum modulum quemcunque, erit etiam $(P,\rho^\tau)\equiv(Q,\rho^\tau)$ secundum eundem modulum.

\Article{349}
\textsc{Theorema.} \emph{Coëfficiens termini $x^n$ in $(P,\rho^\tau)$ congruus est secundum modulum $\tau$ coëfficiens termini $x^{\tau n}$ in $P^\tau$, siquidem $\tau$ est numerus primus} (quod pro hoc casu est tertia solutio problematis praecedentis).

\emph{Demonstr.} Ex capite sexto sequitur, producti
\[
(x^m+Ax^{m-1}+\text{etc.})(x^m+A\theta x^{m-1}+\text{etc.})\ldots
\]
coëfficientem quemcunque habere hanc formam, postquam pro $\theta^\tau$ substituta est unitas,
\[
E+(1+\theta+\theta\theta+\text{etc.}+\theta^{\tau-1})F
\]
Quodsi iam $\theta$ consideretur tamquam radix prima aequationis $x^\tau=1$, totum productum abiit in $E$; si vero ponatur $\theta=1$, totum productum abiit in $P^\tau=E+\tau F$, quare erit coëfficiens termini $x^{n\tau}$ in $P^\tau$ congruus secundum modulum $\tau$ coëfficienti termini $x^{n\tau}$ in $E$, i. e. coëfficienti termini $x^n$ in $(P,\rho^\tau)$.

\Article{350}
\textsc{Theorema.} \emph{Si $\tau$ est numerus primus, erit}
\[
(P,\rho^\tau)\equiv P\;(\mathit{mod.}\,\tau)
\]

\emph{Demonstr.} Sit coëfficiens termini $x^n$ in $(P,\rho^\tau)=N^{\prime}$, in $P$ vero eiusdem termini coëfficiens $=N$. Tunc posito
\[
P=x^m+Ax^{m-1}+\text{etc.}+Nx^n+\text{etc.}
\]
erit
\[
P^\tau\equiv x^{m\tau}+A^\tau x^{(m-1)\tau}+\text{etc.}+N^\tau x^{n\tau}+\text{etc.}\;(\mathrm{mod.}\,\tau)
\]
adeoque (§. praec.) $N^{\prime}\equiv N^\tau\;(\mathrm{mod.}\,\tau)$; quare, quum $N^\tau\equiv N$, erit $N^{\prime}\equiv N$. Q.\,E.\,D.

Hinc etiam patet, esse $(P,\rho^\alpha)\equiv(P,\rho^{\alpha\tau})$ et $(P,\rho^\tau)\equiv(P,\rho^{\tau\tau})$, unde generaliter
\[
(P,\rho^\alpha)\equiv(P,\rho^{\alpha\tau^k})\;(\mathrm{mod.}\,\tau)
\]

\SourceLeaf{235}%
\Article{351}
\textsc{Theorema.} \emph{Datur valor numeri $\nu$ minor quam $p^m$, ita ut functio $x^\nu-1$ per functionem propositam $P$ $m$ dimensionum, cuius pars infima indeterminatam $x$ non involvit, secundum modulum $p$ dividi possit.}

\emph{Dem.} Dividatur per $P$ series functionum $1,x,xx\ldots$ usque ad $x^{p^m-1}$, simulac dimensionem $m$ superant, et quoniam nulla per $P$ sine residuo dividi poterit, omnia residua ad hanc formam redigi poterunt
\[
Ax^{m-1}+Bx^{m-2}+\dotstwo+N
\]
ita ut omnes coëfficientes sint positivi et $<p$. Sed patet, quum nunquam omnes possint esse $=0$, $p^m-1$ tantummodo functiones dari, quarum alicui singulae aequales esse debent, quare quum usque ad potestatem ipsius $x$, cuius exponens est $p^m-1$, $p^m$ residua habeantur, necessario duo ad minimum eadem esse debent. Prodeat igitur idem residuum, si $x^a$ et $x^{a+\nu}$ per $P$ dividantur, ita ut $a+\nu<p^m$. Quare $x^{a+\nu}-x^a$ per $P$ dividi poterit. Hinc quoniam (hyp.) $x$ adeoque etiam $x^a$ functio est ad $P$ prima, etiam $x^\nu-1$ per $P$ dividi poterit Q.\,E.\,D.

\emph{Coroll.} Si $x^\nu-1$ per $P$ dividatur, etiam $x^{k\nu}-1$ per $P$ dividi poterit, denotante $k$ numerum quemcunque integrum.

\Article{352}
\textsc{Theorema.} \emph{Manentibus denominationibus ut in §. praec., si $P$ fuerit functio prima et $x^\nu$ infima potestas, quae unitate mulctata per $P$ dividi possit, erit $\nu$ aut $=p^m-1$ aut pars aliquota huius numeri, excepto unico casu, ubi $P=x$.}

\emph{Dem.} Quoniam $P$ est functio prima $m$ dimensionum, dabuntur $p^m-1$ functiones diversae pauciorum quam $m$ dimensionum (exclusa scilicet ab omnium numero functione $0$), quae omnes ad $P$ erunt primae. Iam quum $x^\nu$ supponatur esse infima potestas, quae per $P$ divisa unitatem relinquit, palam est, si omnes inferiores potestates ab $1,x,\dotstwo$ usque ad $x^{\nu-1}$ per $P$ dividantur, $\nu$ residua diversa prodire, quae per $A$ generaliter designentur. Iam si haec exhauriant omnia quae sunt possibilia, theorema erit demonstratum; sin vero quaedam nondum sint in eorum numero, sit quodcunque eorum $B$; iam perspicuum est, functionem $Bx^\nu$ per $P$ divisam residuum $B$ dare et generaliter esse $Bx^{\nu+k}\equiv Bx^k(\mathrm{mod.}\,P)$; sed omnes functiones ab $B$ usque ad $Bx^{\nu-1}$ diversae inter se et ab residuis $A$

\SourceLeaf{236}%
dabunt residua; si scilicet esset $Bx^\lambda\equiv Bx^{\lambda+\delta}(\mathrm{mod.}\,P)$, foret etiam $1\equiv x^\delta(\mathrm{mod.}\,P)$, et $\delta<\nu$ contra hyp.; si vero esset $Bx^\lambda\equiv x^\mu(\mathrm{mod.}\,P)$, foret $B\equiv x^{\mu+\nu-\lambda}(\mathrm{mod.}\,P)$ adeoque $B$ unum ex residuis $A$ contra hyp. Quare patet haberi adhuc $\nu$ nova residua. Simili modo ulterius progredi licebit (omnino ut supra \textsection.\ .) apparebitque numerum omnium residuorum possibilium $p^m-1$ esse aut $=\nu$, aut $=2\nu$, aut $=3\nu$, aut generaliter multiplum numeri $\nu$. Q. E. D.

\Article{353}
Ex theoremate praec. et Coroll. \textsection.\ 351 sequitur, quamvis functionem primam $n$ dimensionum metiri functionem $x^{p^n-1}-1$ secundum modulum $p$. Omnes itaque functiones unius dimensionis excepta unica, quae est $\equiv x$, metientur $x^{p-1}-1$, quod est theorema \textsc{Fermatianum}; omnes autem functiones primae secundi gradus i. e. formae $xx+Ax+B$ metientur functionem $x^{pp-1}-1$ etc. Iam sint numeri $n$ divisores omnes $n,\delta,\delta^{\prime},\delta^{\prime\prime}$ etc.\ .\ $1$, patetque, $p^n-1$ etiam per $p^\delta-1$, $p^{\delta^{\prime}}-1$, $p^{\delta^{\prime\prime}}-1$ etc. $p-1$ dividi posse, quare functio $x^{p^n-1}-1$ per \emph{omnes functiones primas dimensionum $n,\delta,\delta^{\prime},\delta^{\prime\prime}$ etc. usque ad functiones primas unius dimensionis (exclusa functione $x$)} dividi poterit, quare etiam (quum omnes hae functiones sint absolute adeoque etiam inter se primae) per \emph{productum ex omnibus}. Sed idem hoc productum habet $p^n-1$ dimensiones (\textsection.\ 347.) (ob deficientiam unius functionis $x$); quare patet, \emph{hoc productum ipsum ipsi $x^{p^n-1}-1\;(\mathrm{mod.}\,p)$ congruum esse debere.}

\Article{354}
\textsc{Theorema.} \emph{Si functio $x^\nu-1$ per functionem $P$ dividitur, erit}
\[
(P,\rho^{k\nu+t})\equiv(P,\rho^t)
\]
\emph{denotantibus $k,t$ numeros quoscunque integros.}

\emph{Dem.} Sit
\[
P=x^m+Ax^{m-1}+Bx^{m-2}+\text{etc.}
\]
notum est, si
\[
\frac{mx^{m-1}+(m-1)Ax^{m-2}+\text{etc.}}{x^m+Ax^{m-1}+\text{etc.}}
\]
in seriem infinitam formae
\[
m\frac1x+\alpha\frac1{xx}+\beta\frac1{x^3}+\gamma\frac1{x^4}+\text{etc.}
\]
\SourceLeaf{237}%
evolvatur, fore $\alpha$ summam radicum aequationis $P=0$, $\beta$ summam quadratorum etc. Unde sine labore deducitur, potestatum $\nu+1$, $\nu+2$ etc.$^{\mathrm{tarum}}$ summam congruam esse summae radicum, quadratorum etc. Hinc vero nisi modulus est aequalis aut inferior numero dimensionum functionis $P$, sequitur esse
\[
(P,\rho^{\nu+1})\equiv P,\quad(P,\rho^{\nu+2})\equiv(P,\rho^2),\quad(P,\rho^{\nu+3})\equiv(P,\rho^3)\text{ etc.}
\]
Istum autem casum infra considerabimus.

\Article{355}
\textsc{Theorema.} \emph{Si in serie}
\[
(P,\rho^{0}),\quad(P,\rho)\quad(P,\rho^2),\quad(P,\rho^3)\text{ etc.}
\]
\emph{post terminum $\nu^{\mathrm{tum}}$ sequentes primis deinceps sunt congrui, $x^\nu-1$ per $P$ dividi poterit, siquidem $P$ nullum factorem pluries contineat.}

\emph{Dem.} Posito $\frac{\mathrm{d}P}{\mathrm{d}x}=Q$, erit $Q$ functio ad $P$ prima. Sit
\[
\frac QP\equiv\frac Ax+\frac B{xx}+\frac C{x^3}+\text{etc.}
\]
tum post terminum $\frac N{x^\nu}$ sequetur (hyp.)
\[
\frac A{x^{\nu+1}}+\frac B{x^{\nu+2}}+\frac C{x^{\nu+3}}+\text{etc.}
\]
Quare erit
\[
\frac QP\equiv\frac{Ax^{\nu-1}+Bx^{\nu-2}+\text{etc.}}{x^\nu-1}
\]
unde patet, functionem $x^\nu-1$ per $P$ dividi posse. Q. E. D.

\Article{356}
\textsc{Theorema.} \emph{Si $P$ sit functio ipsius $x$ prima $m$ dimensionum et $X$ functio ipsorum $x,x^p,x^{pp},x^{p^3}\dotstwo x^{p^{m-1}}$, in quam omnes hae quantitates aequaliter ingrediantur, i. e. quae eadem maneat, quomodocunque eae inter se permutentur, functio $X$ per $P$ divisa dabit residuum, quod erit numerus.}

\emph{Dem.} Sit residuum
\[
Ax^{m-1}+Bx^{m-2}+\dotstwo+N\equiv\xi
\]
omnes coëfficientes $A,B,C\ldots$ usque ad $N$ exclusive erunt $\equiv0$. Hoc ita demonstratur. Quum $X-\xi$ per $P$ dividatur, etiam $X^p-\xi^p$ per $P$ dividi 
\SourceLeaf{238}%
poterit. Sed facile perspicitur, $X^p$ esse id, quod fit $X$, si pro $x$ ponatur $x^p$, pro $x^p$, $x^{pp}$ etc.\ .\ et pro $x^{p^{m-1}}$, $x^{p^m}$ seu quod idem est $x$. Hinc patet, esse $X^p\equiv X\;(\mathrm{mod.}\,P)$; quare, quum $X^p\equiv\xi^p$ et $X\equiv\xi(\mathrm{mod.}\,P)$, erit etiam $\xi^p\equiv\xi(\mathrm{mod.}\,P$ seu
\[
\xi^p-\xi\equiv0(\mathrm{mod.}\,P)
\]
At $\xi^p-\xi$ secundum modulum $p$ congruum est producto ex $\xi,\xi+1,\xi+2,\dotstwo$ usque ad $\xi+p-1$, qui factores omnes ad $P$ primi erunt, nisi $\xi$ sit simpliciter numerus. Quare etiam $\xi^p-\xi$ alio modo per $P$ divisibilis non erit. Q. E. D.

Huiusmodi functiones sunt summa omnium, summa quadratorum, cuborum etc., summa productorum e binis, ternis etc. Quis vero sit ille numerus, per \textsection\ sq. determinabimus:

\Article{357}
\textsc{Theorema.} \emph{Sit functio prima \textsection\ praec.}
\[
P\equiv x^m-Ax^{m-1}+Bx^{m-2}-Cx^{m-3}+\text{etc.}
\]
\emph{erit residuum, si summa quantitatum $x,x^p$ etc. $x^{p^{m-1}}$ per $P$ dividatur, $\equiv A$, si summa productorum e binis, $\equiv B$, si summa productorum e ternis, $\equiv C$ etc.}

\emph{Dem.} Sint functiones illae $X,Y,Z$ etc. earumque residua ordine suo numeri $A^{\prime},B^{\prime},C^{\prime}$ etc. Iam facile intelligitur, esse $x,x^p,x^{pp}$ etc. radices aequationis
\[
z^m-Xz^{m-1}+Yz^{m-2}-Zz^{m-3}+\text{etc.}=0
\]
Quare erit ponendo $z=x$
\[
x^m-Xx^{m-1}+Yx^{m-2}-Zx^{m-3}+\text{etc.}=0
\]
Sed functiones $X-A^{\prime}$, $Y-B^{\prime}$, $Z-C^{\prime}$ etc. per $P$ dividi possunt, quare etiam functio
\[
x^m-A^{\prime}x^{m-1}+B^{\prime}x^{m-2}-C^{\prime}x^{m-3}+\text{etc.}
\]
Hoc autem aliter fieri nequit, nisi sit $A^{\prime}\equiv A$, $B^{\prime}\equiv B$, $C^{\prime}\equiv C$ etc. Q. E. D.

Ceterum notum est, quaecunque alia functio sit $X$ ipsorum $x,x^p$ etc. [in quam omnes hae quantitates aequaliter ingrediantur,] eam semper ex his deduci posse. Ita erit
\SourceLeaf{239}%
\[
x^2+x^{2p}+x^{3pp}+\text{etc.}\equiv AA-2B(\mathrm{mod.}\,P)\text{ etc. etc.}
\]
Exempl. Sit $p=5$ et $P\equiv x^2+2x+3$, erit functio $x+x^5$ per $P$ divisa $\equiv-2$, $x^6\equiv3$ etc. etc.

\Article{358.\ 359}
\textsc{Theorema.} \emph{Sit $P$ functio prima et $x^\nu$ infima potestas ipsius $x$, quae per $P$ divisa dat residuum $1$; porro sit $P\equiv(P,\rho^n)$, erit $n$ alicui numeri $p$ potestati secundum $\nu$ congruus.}

\emph{Dem.} Supra ostendimus, si $P$ sit
\[
=x^m+Ax^{m-1}+Bx^{m-2}+\text{etc.}
\]
fore
\[
\begin{aligned}
z^m+Az^{m-1}+Bz^{m-2}+\text{etc.}\qquad\qquad\qquad\qquad&\\
{}-(z-x)(z-x^p)\dotstwo(z-x^{p^{m-1}})&
\end{aligned}
\]
per $P$ divisibilem. Simili modo sequeretur esse
\[
\begin{aligned}
z^m+Az^{m-1}+Bz^{m-3}+\text{etc.}\qquad\qquad\qquad\qquad&\\
{}-(z-x^n)(z-x^{np})\dotstwo(z-x^{np^{m-1}})&
\end{aligned}
\]
per $P$ divisibilem. Quoniam autem hi factores inter se sunt primi, necessario singuli singulis secundum $P,p$ congrui esse debent. Quare $z-x^n$ debet esse $\equiv z-x^{p^\kappa}$ i. e. $p^\kappa\equiv n(\mathrm{mod.}\,\nu)$. Q. E. D.\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Si $(P,\rho^a)\equiv(P,\rho^b)(\mathrm{mod.}\,p)$ erit $a\equiv p^\kappa b(\mathrm{mod.}\,\nu)$.

\emph{Demonstratio.} Sit $z^m+Az^{m-1}+Bz^{m-2}+\dotstwo=\Pi$ erit $(\Pi,\rho^a)\equiv(\Pi,\rho^b)(\mathrm{mod.}\,P)$; est autem
\[
\begin{aligned}
(\Pi,\rho^a)&\equiv(z-x^a)(z-x^{ap})(z-x^{app})\dotstwo(z-x^{ap^{m-1}}),\\
(\Pi,\rho^b)&\equiv(z-x^b)(z-x^{bp})(z-x^{bpp})\dotstwo(z-x^{bpm-1})
\end{aligned}
\]
unde patet propositio.

Productum ex $\Pi,(\Pi,\rho^2),(\Pi,\rho^3)$ etc. $(\Pi,\rho^\nu)$ est $\equiv(z^\nu-1)^m(\mathrm{mod.}\,P)$; est enim
\[
\begin{aligned}
(z-x)(z-x^2)(z-x^3)\ldots(z-x^\nu)&\\
{}\equiv(z-x^p)(z-x^{2p})(z-x^{3p})\dotstwo(z-x^{\nu p})&\equiv\text{etc.}\equiv z^\nu-1
\end{aligned}
\]
In serie $P,(P,\rho^2),(P,\rho^3)$ etc.$\dotsfour(P,\rho^\nu)$ omnes divisores primi functionis $x^\nu-1$ occurrunt, et quidem quisque $m$ vicibus. Inde patet, productum ex omnibus esse $\equiv(x^\nu-1)^m$.}\endgroup

\par\medskip\Needspace{5\baselineskip}
\begin{center}\emph{De inventione divisorum primorum functionis $x^\nu-1$ secundum modulum primum.}\end{center}
\Article{360}
Si $\nu$ per modulum $p$ seu per aliquam eius potestatem est divisibilis, sit $\nu=p^k\lambda$, eritque
\[
x^\nu-1\equiv(x^\lambda-1)^{p^k}(\mathrm{mod.}\,p)
\]
Unde manifestum est, eum tantummodo casum considerari oportere, ubi $\nu$ per $p$ non dividitur.

\SourceLeaf{240}%
Si $p^m\equiv1(\mathrm{mod.}\,\nu)$ et quidem $m$ quam minimus, tum patet $x^{p^m-1}-1$ per $x^\nu-1$ dividi posse. Quamobrem $x^\nu-1$ alios divisores habere nequit quam $x^{p^m-1}-1$. At haecce expressio habet divisores primos $m$ dimensionum aliosque, quorum dimensionum numerus est divisor numeri $m$. Tales igitur etiam $x^\nu-1$ habebit. Quot autem cuiusvis generis habeat, per exemplum declaramus, unde facile lex generalis deduci poterit.

Sit $\nu=63$ et $p=13$, erit $m=6$. Quare $x^{63}-1$ secundum modulum $13$ factores primos habebit sex, trium, duarum dimensionum uniusque. Iam palam est, productum ex factoribus unius dimensionis fore divisorem communem (maximae dimensionis) functionum $x^{63}-1$ et $x^{12}-1$ i. e. $x^3-1$; quare tres erunt factores primi unius dimensionis. Productum ex omnibus factoribus primis duarum dimensionum uniusque erit divisor communis functionum $x^{63}-1$ et $x^{168}-1$ i. e. $x^{21}-1$; quare erunt $\frac{21-3}2$ sive $9$ factores duarum dimensionum. Productum ex factoribus primis trium dimensionum uniusque erit divisor communis functionum $x^{63}-1$ et $x^{2196}-1$ i. e. $x^9-1$; quare erunt $\frac{9-3}3$ i. e. $2$ divisores trium dimensionum. Tandem reliqui erunt sex dimensionum, quorum igitur numerus $=\frac{63-6-18-3}6$ i. e. $6$.

Facile per attentam huius rei ponderationem sequens regula generalis deducitur:

\emph{Sit $\delta$ divisor ipsius $m$, sint omnes numeri $\delta$ divisores ipso $\delta$ minores $\delta^{\prime},\delta^{\prime\prime},\delta^{\prime\prime\prime}$ etc. Sint divisores communes maximi ipsius $\nu$ cum $p^\delta-1$, $p^{\delta^{\prime}}-1$, $p^{\delta^{\prime\prime}}-1$ etc. respective $\mu,\mu^{\prime},\mu^{\prime\prime}$ etc., sit $\frac\mu{\mu^{\prime}};\frac\mu{\mu^{\prime\prime}},\frac\mu{\mu^{\prime\prime\prime}}$ etc. $=\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}$ etc. habebitque $x^\nu-1$ $\frac1\delta$ties tot divisores primos $\delta$ dimensionum, quot infra numerum $\mu$ sunt numeri per nullum numerorum $\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}$ etc. divisibiles.}

\Article{361}
\textsc{Theorema.} \emph{Si functio $X$ indeterminatae $x$ per aliam $\xi$ dividi possit et $X$ si pro $x$ scribatur $x^k$, transeat in $X^{\prime}$, $X^{\prime}$ per $(\xi,\rho^{\frac1k})$ dividi poterit.}

\emph{Dem.} Sit $X\equiv\xi\upsilon$ transeantque $\xi,\upsilon$ in $\xi^{\prime},\upsilon^{\prime}$, si pro $x$ scribatur $x^k$. Patet, fore $X^{\prime}\equiv\xi^{\prime}\upsilon^{\prime}$. At $\xi^{\prime}$ per $(\xi,\rho^{\frac1k})$ dividi potest. Quare etiam $X^{\prime}$. Q. E. D.

\Article{362}
His principiis positis facili negotio divisores primos functionis $x^\nu-1$ determinare possumus. Supponimus, omnes eos divisores, qui etiam functionem 

\SourceLeaf{241}%
aliquam $x^\nu-1$ dividunt, existente $\nu^{\prime}<\nu$, iam inventos esse, reliquosque investigare proponi. Hi autem omnes in hac expressione comprehendi possunt $(P,\rho^k)$, si $P$ sit unus ex ipsis et pro $k$ omnes numeri minores quam $\nu$ ad ipsumque primi substituantur.

In Cap. \textsc{vi} ostendimus, quomodo radices primae aequationis $x^\nu=1$ ita in classes discerpi possint, ut, omnibus per alicuius potestates expressis, eadem in classes distributio habeatur, quaecunque radix prima pro hac basi accipiatur; \emph{periodos} huiusmodi radicum complexus vocavimus. Iam patet, functiones $x,x^\alpha,x^\beta,x^\gamma$ etc., designantibus $\alpha,\beta,\gamma$ etc. omnes numeros ad $\nu$ primos, simili modo in periodos resolvi posse, quamque periodum maiorem rursus in minores donec tandem ad periodos formae $x^k,x^{kp},x^{kpp}\dotstwo x^{kp^{m-1}}$ perveniatur. Hoc ita facto patet

$1^{\mathrm{o}}$ Quoniam periodus quaeque ex huiusmodi periodis minimis $x^k+x^{kp}+\text{etc.}$ composita est, si per quamcunque functionem primam $m$ dimensionum dividatur, residuum fore numerum.

$2^{\mathrm{o}}$. Quum omnes periodi termini semper ad hanc formam reduci queant $x^{\kappa\pdot a^\alpha b^\beta c^\gamma}\dotstwo$, ubi $\kappa.\ a,b,c\dotstwo$ sunt numeri determinati, pro $\alpha,\beta,\gamma\dotstwo$ autem omnes valores substitui possunt; patet, periodum in se ipsam mutari, si pro $x$ substituatur $x^k$ et $k$ sit formae $a^\alpha b^\beta c^\gamma\dotstwo(\mathrm{mod.}\,\nu)$, unde facile perspicitur omnes functiones $P,(P\;\rho^k)$ etc., designante $k$ huiusmodi numerum, si periodus per eas dividatur, idem residuum dare.

$3^{\mathrm{o}}$. Quare periodus subducto tali residuo per productum ex omnibus functionibus $(P,\rho^k)$ dividi poterit.

\Article{363}
Summa rei in hoc vertitur, ut haec residua determinentur. Primo quaeratur residuum, quod periodus maxima per productum ex omnibus functionibus primis idoneis dabit. Si hoc productum sit
\[
\equiv x^\lambda-Ax^{\lambda-1}+\text{etc.}
\]
erit residuum hoc $\equiv A$. Huius autem producti forma facile invenitur et ex Cap. \textsc{vi} sequitur esse $A=0$, si $\nu$ per quadratum dividi possit, contra esse $A$ aut $=+1$ aut $=-1$, prout multitudo factorum primorum numeri $\nu$ sit par aut impar.

Iam resolvatur haec periodus maxima in periodos inferiores repraesententurque periodi cuiusvis termini per $x^{kp^\pi u}$, ita ut $k$ in quavis periodo sit numerus
\SourceLeaf{242}%
determinatus, pro diversis vero variabilis, $\pi$ et $u$ autem in quavis periodo variabiles, eos autem valores, quos in aliqua periodo habent, etiam in reliquis adipisci possint. Supponatur aliquantisper aliqua functio prima $P$ pro basi sitque residuum, quod periodi $\Sigma x^{p^\pi u}$, $\Sigma x^{k^{\prime}p^\pi u}$ etc. per eam divisae praebent respective $A,A^{\prime}$ etc., erit $\Sigma x^{p^\pi u}-A$ per productum ex omnibus functionibus $(P,\rho^u)$ divisibilis. $\Sigma x^{k^{\prime}p^\pi u}-A^{\prime}$ per productum ex omnibus functionibus $(P,\rho^{k^{\prime}u})$ etc. etc. At facile liquet, quantitates $A,A^{\prime}$ etc. esse radices congruentiae datae. Scilicet sint periodi radicum aequationis $x^\nu=1$ periodis praecedentibus correspondentes radices aequationis $Q=0$, erunt $A,A^{\prime}$ etc. radices congruentiae $Q\equiv0$. Namque erit
\[
\begin{aligned}
A+A^{\prime}+\text{etc.}&\equiv\text{summae periodorum},\\
AA+A^{\prime}A^{\prime}+\text{etc.}&\equiv\text{summae quadratorum periodorum}
\end{aligned}
\]
etc. etc. Calculus enim prorsus similis erit ei, quem Cap. \textsc{vi} exposuimus, si pro $\rho$ substituatur $x$, quoniam etiam hic poni potest pro $x^\nu$ unitas, uti illic pro $\rho^\nu$.

Inventis radicibus $A,A^{\prime}$ etc. aliqua pro residuo periodi $\Sigma x^{p^\pi u}$ eligatur et inde reliquarum residua simili modo uti Cap. \textsc{vi} ordinentur. Namque illud etiam hic arbitrio relinquitur, quum functio $P$ sit prorsus hactenus indeterminata. Calculus sequens omnino analogus est ei, quem Cap. \textsc{vi} pertractavimus, singula exponere nimis prolixum nobis foret. Tandem postquam ad $\Sigma x^{p^\pi}$ perventum est, rei summa perfecta est. Namque posito
\[
P\equiv x^m+ax^{m-1}+bx^{m-2}+\text{etc.}
\]
erit $-a\equiv\Sigma x^{p^\pi}$, eodem modo coëfficiens secundus reliquarum functionum $(P,\rho^k)$, habebitur, unde reliqui ipsius $P$ determinari possunt. Saepius evenire potest, ut ad congruentias identicas perveniatur, ex quibus nihil derivari posse videtur. Quomodo huic difficultati obveniri possit, infra monstrabitur.

\Article{364}
Omnia haec per exemplum multo clariora fient. Resolvenda proponitur functio $x^{15}-1$ secundum modulum $17$ in factores. Erit $m=4$ et quoniam productum ex omnibus functionibus elementaribus
\[
\equiv\frac{x^{15}-1\pdot x-1}{x^3-1\pdot x^5-1}=x^8-x^7+x^5-x^4+x^3-x+1
\]

\SourceLeaf{243}%
Quare duo tantummodo erunt factores primi quatuor dimensionum $P$ et $P^{\prime}$. Iam $x,xx,x^4,x^7,x^8,x^{11},x^{13},x^{14}$ in has duas periodos distribuantur
\[
\begin{aligned}
\Sigma x^{17^\alpha}&\equiv x+xx+x^4+x^8,\\
\Sigma x^{7\pdot17^\alpha}&\equiv x^7+x^{11}+x^{13}+x^{14}
\end{aligned}
\]
Sit secundum alteram functionem $P,P^{\prime}$
\[
\Sigma x^{17^\alpha}\equiv A,\quad\Sigma x^{7\pdot17^\alpha}\equiv A^{\prime}
\]
eritque
\[
\begin{aligned}
A+A^{\prime}&\equiv1\\
AA&\equiv\Sigma x^{2\pdot17^\alpha}+\Sigma x^{3\pdot17^\alpha}+\Sigma x^{5\pdot17^\alpha}+\Sigma x^{9\pdot17^\alpha}\\
A^{\prime}A^{\prime}&\equiv\Sigma x^{14\pdot17^\alpha}+\Sigma x^{6\pdot17^\alpha}+\Sigma x^{5\pdot17^\alpha}+\Sigma x^{3\pdot17^\alpha}
\end{aligned}
\]
quare
\[
\begin{aligned}
AA+A^{\prime}A^{\prime}&\equiv\Sigma x^{17^\alpha}+\Sigma x^{7\pdot17^\alpha}+4\Sigma x^{3\pdot17^\alpha}+2\Sigma x^{5\pdot17^\alpha}\\
&\equiv1-4-4\equiv-7
\end{aligned}
\]
Hinc $A$ et $A^{\prime}$ erunt radices congruentiae
\[
xx-x+4\equiv0\;(\mathrm{mod.}\,17)
\]
quae sunt $6,12$. Hinc $P$ dividet
\[
x^8+x^4+xx+x-6
\]
eritque
\[
\equiv x^4-6x^3-2xx-12x+1
\]
$P^{\prime}$ autem erit $\equiv(P,\rho^7)$ eritque
\[
\equiv x^4-12x^3-2xx-6x+1
\]

\Article{365}
Sufficit nobis hic possibilitatem solutionum harum monstravisse. Multa artificia, quibus hae operationes sublevari possunt, praeterimus brevitatis gratia. At consequentias quasdam pergraves praetermittere non possumus.

Per praecedentia demonstratum est, omnes aequationes auxiliares pro solutione aequationis $x^\nu=1$, si in congruentias convertantur, habere radices possibiles, quando periodus
\SourceLeaf{244}%
\[
x+x^p+x^{pp}+\dotstwo+x^{p^{m-1}}
\]
nondum est disiuncta. Subsistamus in casu, ubi $\nu$ est numerus primus; erit $m$ divisor ipsius $\nu-1$. Hic itaque congruentiae auxiliares, si numerus periodorum, quae per illas inveniuntur, est pars aliquota numeri $\frac{\nu-1}m$, habent radices reales. Si itaque $\frac{\nu-1}m$ est par i. e. si $m$ est divisor numeri $\frac{\nu-1}2$ seu si $p^{\frac{\nu-1}2}\equiv1\;(\mathrm{mod.}\,\nu)$ seu si $p$ est residuum quadraticum numeri primi $\nu$, aequatio quadratica, per quam radices in duas periodos dividuntur, habebit radices reales secundum modulum $p$. At in Cap. \textsc{vi} monstravimus, hanc aequationem posito $\nu=4n\pm1$ semper esse $xx+x\mp n=0$. Quare habetur insigne

\textsc{Theorema.} \emph{Si numerus primus $p$ est residuum quadraticum numeri primi $4n\pm1$, congruentia}
\[
xx+x\mp n\equiv0(\mathrm{mod.}\,p)
\]
\emph{habebit radices reales, adeoque etiam congruentia}
\[
4xx+4x\mp4n\equiv0\quad\text{seu}\quad(2x+1)^2\mp\nu\equiv0
\]
\emph{i. e. $\pm\nu$ erit residuum quadraticum numeri $p$.}

\Article{366}
Haec igitur est tertia theorematis fundamentalis Capitis \textsc{iv} completa demonstratio, eo magis attentione digna, quod principia, e quibus est petita, ab iis quibus ad priores usi sumus, prorsus sunt diversa.\ .At ex eodem hoc fonte, sed via opposita quartam deducamus. Scilicet sit $\nu$ numerus primus formae $4n\pm1$, $p$ alius primus quicunque, sitque $\pm\nu$ residuum quadraticum numeri primi $p$, demonstrabimus, $p$ fore residuum quadraticum numeri $\nu$.

Sit $p^m$ minima potestas numeri $p$, quae sit $\equiv1(\mathrm{mod.}\,\nu)$. Divisores elementares functionis $\frac{x^\nu-1}{x-1}$ secundum $p$ habebunt $m$ dimensiones, quare omnium numerus erit $=\frac{\nu-1}m$. Iam quoniam $\pm\nu Rp$, congruentia
\[
xx+x\mp n\equiv0(\mathrm{mod.}\,p)
\]
erit resolubilis; sint radices $A,A^{\prime}$. Distribuantur functiones $x,xx,\dotstwo x^{\nu-1}$ in binas classes per $\xi,\xi^{\prime}$ designandas, erit
\SourceLeaf{245}%
\[
\begin{aligned}
\xi+\xi^{\prime}&\equiv A+A^{\prime}+(1+x+xx+\dotstwo+x^{\nu-1})\\
\xi\xi^{\prime}&\equiv AA^{\prime}+\lambda(1+x+xx+\dotstwo+x^{\nu-1})
\end{aligned}
\]
quare
\[
(z-\xi)(z-\xi^{\prime})-(z-A)(z-A^{\prime})
\]
per quemvis divisorem elementarem functionis $\frac{x^\nu-1}{x-1}$ erit divisibilis. Hinc autem quivis horum divisorum elementarium aut $\xi-A$ et $\xi^{\prime}-A^{\prime}$, aut $\xi-A^{\prime}$ et $\xi^{\prime}-A$ dividet. Hinc patet (quoniam $A$ non $\equiv A^{\prime}$), si pro $x$ ponatur $x^p$, $\xi$ et $\xi^{\prime}$ non immutari. Si enim $\xi$ in $\xi^{\prime}$ et vice versa transiret, $\xi-A$ et $\xi-A^{\prime}$ per eandem functionem primam dividerentur. Q. E. A. Hinc denique sequitur, $\frac{\nu-1}2$ per $m$ dividi seu $p^{\frac{\nu-1}2}-1$ per $\nu$. Quare $p$ erit residuum quadraticum ipsius $\nu$. Q. E. D.

Facile autem est omnes theorematis fundamentalis casus ex utroque theoremate derivare.

\Article{367}
Quamvis ad casum, ubi $\nu$ est numerus primus, hic nos restrinxerimus, tamen etiam, si $\nu$ sit compositus, theoremata analoga haud magno negotio determinari possunt, quod fusius exponere brevitatis gratia nunc non licet.

Manifestum est, similes observationes etiam de maiori periodorum multitudine formari posse. Ita si $\frac{\nu-1}m$ per $3$ dividitur i. e. si $p$ est residuum cubicum numeri primi $\nu$, aequatio, per quam radices aequationis $x^\nu=1$ in tres periodos distribuuntur quamque in Cap. \textsc{vi} a priori determinandam docuimus, solubilis erit secundum modulum $p$ et vice versa. Ita ex. gr. congruentia $x^3+xx-2x-1\equiv0$ secundum modulum primum quemcunque, qui est formae $7n\pm1$, resolvi potest, si vero aliam formam habeat, non poterit.

Non difficile nobis foret hoc Caput multis aliis observationibus locupletare, nisi limites, intra quos restringi oportet, vetarent. Iis qui ulterius progredi amant, haec principia viam saltem addigitare poterunt.

\Article{368}
Congruentiam aliquam $S\equiv0$ radices seu generalius divisores \emph{aequales} habere dicimus, si per functionis alicuius potestatem dividi possit.

\SourceLeaf{246}%
Num congruentia proposita divisores aequales habeat, eodem modo diiudicatur, uti in aequationum theoria. Ponamus
\[
X\equiv\xi^mP
\]
patet fore
\[
\frac{\mathrm{d}X}{\mathrm{d}x}\equiv\xi^{m-1}\left(mP\frac{\mathrm{d}\xi}{\mathrm{d}x}+\xi\frac{\mathrm{d}P}{\mathrm{d}x}\right)
\]
quare $\frac{\mathrm{d}X}{\mathrm{d}x}$ per $\xi^{m-1}$ dividetur. Generaliter sit
\[
X\equiv A^aB^bC^c\text{ etc.}
\]
ubi $A,B,C$ etc. denotant functiones primas diversas, erit
\[
\frac{\mathrm{d}X}{\mathrm{d}x}\equiv X\left(\frac{a\,\mathrm{d}A}{A\,\mathrm{d}x}+\frac{b\,\mathrm{d}B}{B\,\mathrm{d}x}+\frac{c\,\mathrm{d}C}{C\,\mathrm{d}x}+\text{etc.}\right)
\]
unde patet, nisi aliquis numerorum $a,b,c$ etc. per modulum dividatur, $\frac{\mathrm{d}X}{\mathrm{d}x}$ per $A^{a-1}B^{b-1}C^{c-1}$ etc. dividi posse, non autem per $A^a,B^b,C^c$ etc. Hinc sequitur

\textsc{Theorema.} \emph{Si functionum $X$ et $\frac{\mathrm{d}X}{\mathrm{d}x}$ divisor communis maximae dimensionis sit $\xi$, omnes factores primos, quos $\xi$ habet, etiam $X$ habebit et quidem quemvis toties $+1$ vice quoties $\xi$, si igitur $X$ et $\frac{\mathrm{d}X}{\mathrm{d}x}$ sint functiones inter se primae, $X$ nullos factores aequales habebit.}

\Article{369}
Exemplum I. Quaeritur an functio
\[
x^5+3x^4-6x^3+3x-4\ldots(X)
\]
secundum modulum $17$ divisores aequales habeat. Erit
\[
\frac{\mathrm{d}X}{\mathrm{d}x}\equiv5x^4-5x^3-xx+3
\]
Hinc invenitur, functiones $X$ et $\frac{\mathrm{d}X}{\mathrm{d}x}$ inter se esse primas, quare $X$ divisores aequales non habet.

Exemplum II. Sit
\[
X\equiv x^5+6x^4-3x^3-4xx+2x-3(\mathrm{mod.}\,13)
\]
erit
\[
\frac{\mathrm{d}X}{\mathrm{d}x}\equiv5x^4-2x^3+4xx+5x+2
\]
maxima vero functionum $X,\frac{\mathrm{d}X}{\mathrm{d}x}$ communis mensura $\equiv5xx+7x+7$ seu 
\SourceLeaf{247}%
multiplicata per $8$: $xx+4x+4$; at quum hic divisor sit $\equiv(x+2)^2$, functio $X$ per $(x+2)^3$ dividi poterit quotiensque (qui est $xx+11$) nullum amplius divisorem duplicem involvit.

\Article{370.\ 371}
Si ex \textsection.\textsection.\ praecc. functio $X$ ita est exhibita $A^aB^bC^c$ etc., ita ut $A,B,C$ etc. inter se sint primae et numeri $a,b,c$ etc. inaequales, resolutio etiam ulterius extendi potest. Sit itaque $X$ functio, quae nullos amplius divisores aequales involvit. Supra vidimus, $x^p-x$ esse productum ex omnibus functionibus primis unius dimensionis. Sit $\xi$ divisor communis maximae dimensionis functionum $X$ et $x^p-x$, erit $\xi$ productum ex omnibus divisoribus ipsius $X$ unius dimensionis, et $\frac X\xi$ huiusmodi divisores non amplius habebit. Quodsi autem inveniatur, functiones $X$ et $x^p-x$ esse inter se primas, $X$ nullum divisorem unius dimensionis habebit adeoque congruentia $X\equiv0$ radices reales non habebit. Porro quoniam $x^{pp}-x$ est productum ex omnibus functionibus primis duarum dimensionum uniusque, divisor communis maximae dimensionis functionum $x^{pp}-x$ et $\frac X\xi$, $\xi^{\prime}$ involvet omnes divisores ipsius $X$, qui sunt duarum dimensionum. Hinc ulterius progrediendo perspicitur, $X$ hoc modo in factores $\xi,\xi^{\prime},\xi^{\prime\prime}$ etc. resolvi, qui continent respective omnes divisores unius, duarum, trium etc. dimensionum.

\Article{372}
Si autem productum ex pluribus functionibus primis eiusdem dimensionis datum est, singulae functiones tentando erui debent. Magnam analogiam habet hoc problema cum eo, quod numerorum compositorum factores quaerere iubet. Hic vero iam a priori determinatur, an functio proposita in factores adhuc discerpi possit. Quum et hic factorum omnium possibilium multitudo sit finita, simili subsidio ut supra uti possumus. Sed huic rei inhaerere nolumus, nam calculator exercitatus principia probe assecutus, quando opus est, facile artificia particularia reperiet.

Progredimur ad aliud caput, scilicet ad considerationem congruentiarum, si modulus non est numerus primus, uti hactenus semper supposuimus. Praesertim vero hic ille casus attentione dignus est, ubi modulus est numeri primi potestas, tum per se tum quod ad aliqua dubia removenda (\textsection.\textsection.\ .\ .) necessarius sit.

\SourceLeaf{248}%
\Article{373}
\textsc{Problema.} \emph{Si functio $X$ secundum modulum $p$ in factores inter se primos $\xi,\xi^{\prime},\xi^{\prime\prime}$ etc. sit resoluta, $X$ secundum modulum $pp$ in similes factores $\Xi,\Xi^{\prime},\Xi^{\prime\prime}$ etc. resolvere ita, ut sit}
\[
\xi\equiv\Xi,\quad\xi^{\prime}\equiv\Xi^{\prime},\quad\xi^{\prime\prime}\equiv\Xi^{\prime\prime},\text{ etc.}\;(\mathrm{mod.}\,p)
\]

\emph{Sol.} Sit $X\equiv\xi\psi(\mathrm{mod.}\,p)$ seu $X=\xi\psi+p\Sigma$. Ponatur
\[
\Xi=\xi+p\varphi,\quad\Psi=\psi+p\omega
\]
erit
\[
\Xi\Psi=X-p\Sigma+(\varphi\psi+\xi\omega)p+pp\varphi\omega
\]
Si igitur $\Xi\Psi$ esse debet $\equiv X(\mathrm{mod.}\,pp)$, necessario debet esse $\varphi\psi+\xi\omega-\Sigma$ per $p$ divisibilis. At cum $\psi$ et $\xi$ secundum modulum $p$ sint functiones inter se primae, $\varphi$ et $\omega$ ita determinari poterunt, ut haec conditio adimpleatur (\textsection.\ 336), et quidem insuper ita, ut dimensiones ipsarum $\varphi$ et $\omega$ sint respective unitate minores dimensionibus functionum $\xi,\psi$. Hinc erit $X\equiv\Xi\Psi(\mathrm{mod.}\,pp)$. Patet, simili modo $\Psi$ rursus in factores $\Xi^{\prime}\Omega$ discerpi posse, ita ut alter $\Xi^{\prime}$ sit $\equiv\xi^{\prime}(\mathrm{mod.}\,p)$ et ita porro, unde tandem
\[
X\equiv\Xi\,\Xi^{\prime}\,\Xi^{\prime\prime}\text{ etc.}\;(\mathrm{mod.}\,pp).\quad\text{Q. E. Fac.}
\]

\Article{374}
Facile hinc probari potest, functionem $X$ etiam secundum modulos $p^3,p^4$ etc. in factores resolvi posse. Generaliter sit
\[
X\equiv PQ(\mathrm{mod.}\,p^m)\quad\text{seu}\quad X=PQ+p^mR
\]
et functio $P$ ad ipsam $Q$ prima secundum modulum $p$; posito
\[
P^{\prime}=P+Ap^m,\quad Q^{\prime}=Q+Bp^m
\]
erit
\[
P^{\prime}Q^{\prime}=X-p^mR+(AQ+BP)p^m+ABp^{2m}
\]
Hinc pro quovis modulo $p^\nu$ ($\nu$ existente $>m$ et $<2m+1$) erit
\[
P^{\prime}Q^{\prime}\equiv X,\quad\text{si}\quad R\equiv AQ+BP(\mathrm{mod.}\,p^{\nu-m})
\]

\SourceLeaf{249}%
Ex his perspicitur, si functio $X$ aequales non habeat divisores secundum modulum $p$, eam secundum modulum $p^k$ similiter in factores discerpi posse, uti secundum modulum $p$. At si $X$ divisores aequales habeat, res fit multo magis complicata neque adeo ex principiis praecedentibus prorsus exhauriri potest. Quare quum quae huc pertineant cuncta communicare non possimus, unicum casum tantummodo considerabimus, qui plurimum occurrit cuiusque enodatio ad quaedam in praecedentibus dubia solvenda requiritur. Hic est, si factores aequales unius dimensionis tantum respiciantur. Hic proprie etiam ad congruentiarum radices inveniendas adhiberi potest. Generaliter alia occasione hanc rem pertractabimus.

\Article{375}
Sit igitur $X\equiv X^{\prime}(x-a)^m(\mathrm{mod.}\,p)$ et functio $X^{\prime}$ ad $x-a$ prima: desiderantur omnes divisores unius dimensionis huic $x-a$ secundum modulum $p$ congrui ipsius $X$ secundum modulos $pp,p^3$ etc. (Supponimus, functionem $X$ absolute per $x-a$ dividi non posse; alias enim $x-a$ secundum modulum quemcunque functionem $X$ divideret). Si substituatur $z+a$ pro $x$, habebitur
\[
Z\equiv Z^{\prime}z^m(\mathrm{mod.}\,p)\quad\text{seu}\quad Z=Z^{\prime}z^m+pA
\]
Iam si $Z$ secundum modulum $pp$ per aliquem divisorem formae $z+\alpha p$ dividi potest, necessario $A$ debet esse formae $zZ^{\prime\prime}+pB$. Nisi hoc sit, disquisitio iam est finita. Ponamus igitur
\[
\begin{aligned}
Z&\equiv Z^{\prime}z^m+pZ^{\prime\prime}z(\mathrm{mod.}\,pp)\\
&\text{seu}\quad Z=Z^{\prime}z^m+pZ^{\prime\prime}z+ppB
\end{aligned}
\]
patetque, $Z$ per $z$ ac quemcunque alium divisorem huic secundum modulum $p$ congruum dividi posse.

Ut attentio fixetur, ponemus $m=4$, facile perspicitur, quemvis alium casum simili modo tractari posse. Iam si $Z$ secundum modulum $p^3$ per aliquem divisorem formae $z+\alpha p$ dividi potest, erit
\[
\begin{aligned}
0&\equiv-\alpha ppZ^{\prime\prime}+ppB(\mathrm{modd.}\,z+\alpha p,p^3)\\
&\text{seu}\quad\alpha Z^{\prime\prime}\equiv B(\mathrm{modd.}\,z,p)
\end{aligned}
\]
Iam tres casus esse possunt

1) si $Z^{\prime\prime}\equiv0(\mathrm{modd.}\,z,p)$ et $B$ non $\equiv0$, tunc patet, nullum ipsius $\alpha$ valorem congruentiae satisfacere adeoque $Z$ secundum modulum $p^3$ nullum divisorem formae $z+\alpha p$ habere. Quare disquisitio erit finita

\SourceLeaf{250}%
2) si nec $Z^{\prime\prime}$ nec $B\equiv0(\mathrm{modd.}\,z,p)$; tunc $\alpha$ unicum valorem habebit, scilicet
\[
\alpha\equiv\frac B{Z^{\prime\prime}}(\mathrm{modd.}\,z,p).
\]
Quare erit unicus divisor $\equiv z+\alpha p(\mathrm{mod.}\,pp)$ ipsius $Z$ secundum modulum $p^3$; eritque
\[
Z\equiv V(z+\alpha p)+p^3W
\]
Iam ponatur divisor ipsius $Z(\mathrm{mod.}\,p^4)$ $z+\alpha p+\beta pp$ eritque
\[
0\equiv\qquad\qquad
\]
\BookRule{.28\linewidth}

\par\bigskip\Needspace{6\baselineskip}
\pdfbookmark[0]{Bemerkungen zur Analysis residuorum}{orig-bemerkungen-analysis-residuorum}\hypertarget{orig-bemerkungen-analysis-residuorum}{}\zlabel{orig-bemerkungen-analysis-residuorum}
\begin{center}\large\bfseries BEMERKUNGEN ZUR ANALYSIS RESIDUORUM.\end{center}
\BookRule{.09\linewidth}
\GaussNewcommand{\BookRunningTitle}{Nachlass. Bemerkungen zur Analysis residuorum}

Die beiden vorstehenden Abhandlungen sind einem umfangreichen Manu\-scripte entnommen, welches den Titel Analysis Residuorum führt und vermuthlich aus dem Jahre 1797 oder 1798 stammt; durch eine gänzliche Umarbeitung sind aus demselben später die Disquisitiones Arithmeticae entstanden. Der vollständige Titel des Caput sextum lautet:

Solutio congruentiae $x^m-1\equiv0$ et aequationis $x^m-1=0$; cum dilucidationibus super theoria polygonorum regularium.

Der zweite Theil desselben (\textsection\textsection.\ 253--278) ist seinem wesentlichen Inhalte nach in die siebente Section der Disqq. Arithm. übergegangen.

Ausserdem ist noch zum Theil erhalten das Caput septimum. Variae quarundam investigationum praecedentium applicationes (\textsection\textsection.\ 279--302). Es zerfällt in folgende Unterabtheilungen:

De fractionum communium transmutationibus (\textsection\textsection.\ 279--281).

De fractionum communium in decimales conversione (\textsection\textsection.\ 282--292).

De resolutione aequationis indeterminatae $xx=a+by$ (\textsection\textsection.\ 293--297).

De resolutione aequationis indeterminatae $axx+byy=c$ (\textsection\textsection.\ 298--301).

De investigatione divisorum numerorum (\textsection.\ 302; die folgenden Bogen fehlen).

Dies alles ist fast wörtlich in die sechste Section der Disqq. Arithm. aufgenommen.

Die beiden hier mitgetheilten Abschnitte behandeln die Gegenstände, welche, wie aus der Vorrede und den Artikeln 11, 44, 61, 62, 65, 84 der Disqq. Arithm. hervorgeht, den Inhalt der achten Section dieses Werkes bilden sollten. Es verdient indessen bemerkt zu werden, dass dieser Plan später wieder abgeändert ist; es findet sich nemlich unter den Manuscripten ein Fragment mit der Ueberschrift Sectio octava: Quarundam disquisitionum ad circuli sectionem pertinentium uberior consideratio. Dasselbe 

\SourceLeaf{251}%
beginnt mit Art.\ 367 und sollte also die Fortsetzung der Disqq.\ Arithm.\ bilden; die wenigen noch vorhandenen Artikel sind aber später ihrem Inhalte nach in die Abhandlung Summatio quarundam serierum singularium übergegangen, und deshalb wird dieses Fragment von der gegenwärtigen Ausgabe ausgeschlossen.

In dem vorstehenden Abdruck der beiden Theile der Analysis Residuorum ist der Text des Originals im Wesentlichen treu beibehalten, obgleich dasselbe in formeller Beziehung nicht druckfertig zu nennen ist; in den folgenden Bemerkungen sind die wichtigsten Abänderungen bezeichnet, und zugleich einige Erläuterungen hinzugefügt.

\textsection.\ 237.\ Vergl.\ Disqq.\ Arithm.\ artt.\ 61, 62.

\textsection.\ 239.\ Vergl.\ Disqq.\ Arithm.\ artt.\ 53, 54, 65.

\textsection.\ 241.\ Wenn $n=2^\nu$ und $\nu\geqq3$ ist, so existirt zwar keine Zahl $\rho$ von der angegebenen Art, aber die ganze Untersuchung wird hierdurch nicht wesentlich geändert.

\textsection.\ 251.\ Vermuthlich sollte die hier bemerkte Schwierigkeit durch die Einführung höherer Potenzen von $p$ als Moduln beseitigt werden. Vergl.\ \textsection\textsection.\ 363, 372, 373.

\textsection.\ 332.\ Die Voraussetzung, dass der Modulus eine Primzahl ist, wird bis \textsection.\ 372 incl.\ beibehalten.

\textsection.\ 338.\ Das unvollständige Citat kann auf Disqq.\ Arithm.\ art.\ 44 bezogen werden.

\textsection\textsection.\ 344--346.\ Von den beiden im Manuscript vorhandenen Beweisen ist hier der erste, welcher mit den Worten iam demonstrare accingimur eingeleitet wird und sich auf eine nähere Untersuchung der Ausdrücke $(1^\alpha2^\beta3^\gamma\ldots)$ gründet, nach der eigenen Vorschrift des Verfassers ganz unterdrückt (`Tota praecedens demonstratio una cum altera theorematis praec., quam adiicere mens erat, supprimenda erit, quoniam aliam infinities simpliciorem deteximus. Nititur ea huic fundamento'); in dem obigen Abdruck ist ferner der zweite Beweis dadurch abgekürzt, dass die Entwicklung von $\frac{x\,\mathrm{d}P}{P\,\mathrm{d}x}$ statt derjenigen von $\frac{x\,\mathrm{d}P}{\mathrm{d}x}$ betrachtet wird, wodurch zugleich eine im Original enthaltene Beziehung auf den unterdrückten ersten Beweis umgangen wird.

\textsection.\ 348.\ Der Ausdruck radix prima ist hier in derselben Bedeutung zu nehmen, wie der Ausdruck radix propria in der Abhandlung Summatio quarundam serierum singularum art.\ 11. --- Bei der Behauptung, dass die Coëfficienten $A^{\prime}.B^{\prime}\ldots$ des entwickelten Productes ganze rationale Zahlen sind, wird auf das sechste Capitel verwiesen, in welchem aber die Theorie der Gleichung $x^\tau-1=0$ nur für den Fall behandelt wird, dass $\tau$ eine Primzahl ist; die Form des Beweises in \textsection.\ 349 führt zunächst auf folgende Ergänzung. Wird das entwickelte Product in die (für alle Wurzeln der Gleichung $\theta^\tau=1$ geltende) Form
\[
S=E+F\theta+\ldots+N\theta^{\tau-1}
\]
gebracht, so sind die Coëfficienten $E,F\ldots N$ ganze rationale Functionen von $x$ mit ganzen rationalen Coëfficienten; da ferner das Product ungeändert bleibt, wenn $\theta$ durch $\theta^k$ ersetzt wird, wo $k$ irgend eine relative Primzahl zu $\tau$ bedeutet, so gilt dasselbe von dem Ausdruck $S$, und hieraus ergiebt sich ohne Schwierigkeit, dass alle diejenigen in $S$ enthaltenen Potenzen von $\theta$, deren Exponenten $s$ einen und denselben grössten gemeinschaftlichen Divisor mit $\tau$ haben, auch identische Coëfficienten haben müssen; da endlich eine jede Summe solcher Potenzen $\theta^s$ immer eine ganze Zahl ist, so leuchtet ein, dass der Ausdruck $S$, und folglich auch das in Rede stehende Product eine ganze Function von $x$ mit ganzen Coëfficienten ist, was zu zeigen war. Ebenso geht aus dieser Betrachtung zugleich die Richtigkeit der Bemerkung am Schlusse des Paragraphen hervor. Andere Gründe lassen indessen vermuthen, dass dem Verfasser schon damals das allgemeine Theorem über die Transformation der symmetrischen Functionen (Demonstratio nova altera theorematis omnem functionem etc.\ art.\ 4) bekannt war, aus welchem sich die obigen Sätze als unmittelbare Folgerungen ergeben.

\textsection.\ 352.\ Das Zeichen $R\equiv S(\mathrm{mod.}\,P)$ oder auch $R\equiv S(\mathrm{mod.}\,P,p)$ bedeutet hier und im 
\SourceLeaf{252}%
Folgenden, dass die Differenz $R-S$ nach dem Modul $p$ den Divisor $P$ hat. --- Das unvollständige Citat kann auf Disqq.\ Arithm.\ art.\ 49 bezogen werden.

\textsection.\ 354.\ Durch Multiplication mit $x^\nu-1$ ergiebt sich, dass die Summen gleich hoher Potenzen der Wurzeln der beiden Gleichungen $(P,\rho^{k\nu+t})=0$, $(P,\rho^t)=0$ einander congruent sind $(\mathrm{mod.}\,p)$, und hieraus folgt die Congruenz $(P,\rho^{k\nu+t})\equiv(P,\rho^t)(\mathrm{mod.}\,p)$, sobald $m<p$ ist (vergl.\ \textsection.\ 244); ist aber $m\geqq p$, so lässt sich der Coëfficient der Potenz $x^{m-p}$ in einer Gleichung nicht mehr aus den gegebenen Potenzsummen ihrer Wurzeln nach dem Modul $p$ bestimmen, weil er in den hierzu dienenden \textsc{Newton}'schen Formeln mit dem Factor $p$ behaftet ist. In der That darf man aus der Congruenz je zweier gleich hoher Potenzsummen der Wurzeln der Gleichungen $A=0$, $B=0$ allgemein nur folgern, dass $A\equiv\mathfrak A^p\mathfrak C$, $B=\mathfrak B^p\mathfrak C(\mathrm{mod.}\,p)$ ist, wo $\mathfrak C$ den grössten gemeinschaftlichen Divisor der beiden Functionen $A,B$ nach dem Primzahl-Modulus $p$ bezeichnet, $\mathfrak A$ und $\mathfrak B$ aber ganz unbestimmte Functionen sind. Es ist zu vermuthen, dass der Verfasser die Allgemeingültigkeit des Satzes aus der Theorie der Transformation der symmetrischen Functionen und speciell aus dem folgenden Satze abgeleitet hat: Ist in Bezug auf einen beliebigen Modulus $p$ die Differenz $R(x)-S(x)$ theilbar durch die Function $P(x)$, und sind $a,b,c\ldots$ die Wurzeln der Gleichung $P(x)=0$, so sind die Functionen
\[
\begin{gathered}
(x-R(a))(x-R(b))(x-R(c))\ldots\quad\text{und}\\
(x-S(a))(x-S(b))(x-S(c))\ldots
\end{gathered}
\]
einander nach dem Modul $p$ congruent.

\textsection.\ 355.\ Es wird in \textsection.\ 368 gezeigt, dass $P$ und $\frac{\mathrm{d}P}{\mathrm{d}x}$ keinen gemeinschaftlichen Divisor haben, wenn $P$ keinen Factor mehr als einmal enthält.

\textsection\textsection.\ 358, 359.\ Die unter den Text gesetzte Note ist einem einzelnen Blatt entnommen, welches wahrscheinlich den schon in der Handschrift gestrichenen \textsection.\ 359 ersetzen sollte.

\textsection.\ 360.\ In dem Ausdruck des Theorems ist eine Ungenauigkeit der Handschrift berichtigt.

\textsection.\ 361.\ Hier bedeutet der Exponent $\frac1k$ in dem Zeichen $(\xi,\rho^{\frac1k})$ jede positive ganze Zahl $k^{\prime}$ von der Beschaffenheit, dass $kk^{\prime}\equiv1(\mathrm{mod.}\,\nu)$ wird, wo $\nu$ die kleinste positive ganze Zahl ist, für welche $x^\nu-1$ durch $\xi$ nach dem Modul $p$ theilbar wird; hierbei ist vorauszusetzen, dass $\xi$ nicht durch $x$ theilbar nach dem Modul $p$, und ausserdem, dass $k$ relative Primzahl zu $\nu$ ist. Die Richtigkeit der Behauptung, dass $\xi^{\prime}$ durch $(\xi,\rho^{\frac1k})$ theilbar ist $(\mathrm{mod.}\,p)$, ergiebt sich aus \textsection.\ 354.

\textsection.\ 363.\ Die Schlussbemerkung bezieht sich vermuthlich auf die Einführung von Moduln, welche Potenzen der Primzahl $p$ sind; vergl.\ \textsection\textsection.\ 251, 372, 373.

\textsection.\ 367.\ Die Wurzeln der Gleichung $x^3+xx-2x-1=0$ sind die zweigliedrigen Perioden, in welche die Wurzeln der Gleichung $\frac{x^7-1}{x-1}=0$ zerfallen. Dasselbe Beispiel findet sich auch auf einem einzelnen Blatt, wo das Hauptresultat der \textsection\textsection.\ 362, 363 unter dem Titel `der goldene Lehrsatz' ausgesprochen ist.

\textsection.\ 371.\ Dieser Paragraph sollte ein Beispiel enthalten; doch ist dasselbe nicht ausgeführt.
\begin{flushright}R.\ \textsc{Dedekind}.\end{flushright}
\BookRule{.28\linewidth}

\SourceLeaf{253}%
\par\bigskip\Needspace{9\baselineskip}
\pdfbookmark[0]{Disquisitionum circa aequationes puras ulterior evolutio}{orig-aequationes-purae}\hypertarget{orig-aequationes-purae}{}\zlabel{orig-aequationes-purae}
\begin{center}\large\bfseries DISQUISITIONUM CIRCA AEQUATIONES PURAS\par\medskip ULTERIOR EVOLUTIO.\end{center}
\BookRule{.12\linewidth}
\GaussNewcommand{\BookRunningTitle}{Nachlass. Disquisitionum circa aequationes puras}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{orig-purae-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}

\Article{1}
Quum methodus ea, per quam in \emph{Disquiss.\ Arithm.}\ art.\ 360 aequationem $x^n-1=0$ solvere docuimus, theoriam foecundissimam et gravissimam constituat, cuius prima tantum momenta in opere illo attingere licuit, gratum geometris fore speramus, si hoc argumentum denuo hic resumimus, quae breviter tantum partimque demonstrationibus suppressis adumbrata fuerant, uberius tractamus, et quae ex illo tempore accesserunt incrementa profundius persequimur.

Exponens $n$ supponitur esse numerus primus, numerusque $n-1$ in factores $\alpha\times\beta\times\gamma$ resolutus; porro designamus per $g$ aliquam radicem primitivam pro modulo $n$. Exhibeat $r$ indefinite radicem aequationis $x^n-1=0$, atque $R$ indefinite radicem aequationis $x^\beta-1=0$. Designando itaque peripheriam circuli, cuius radius $=1$, per $P$, quantitatemque imaginariam $\mathord{\surd}{-1}$ per $i$, omnes radices aequationis $x^\beta-1=0$, sive omnes valores ipsius $R$ exhibebuntur per formulam
\[
\cos\frac{kP}{\theta}+i\sin\frac{kP}{\theta}
\]
exprimente $k$ indefinite numeros integros $0,1,2,3\ldots\beta-1$. Porro patet, omnes potestates cuiusvis radicis $R$ ipsas quoque esse radices, nec non, si $R$ fuerit radix valori ipsius $k$ ad $\beta$ primo respondens, omnes potestates $R^{0},R,R^2,R^3\ldots R^{\beta-1}$ inter se diversas esse, adeoque totum radicum complexum exhaurire; in hoc casu ipsam $R$ radicem \emph{propriam} aequationis $x^\beta-1=0$ dicemus; contra radix $R$ 
\SourceLeaf{254}%
valori ipsius $k$ ad $\beta$ non primo respondens \emph{impropria} vocabitur, nulloque negotio perspicitur, si $\delta$ fuerit divisor communis maximus numerorum $k$ et $\beta$, fore $R^{\frac\beta\delta .}=1$, omnes vero potestates $R^{0},R,R^2,R^3\ldots R^{\frac\beta\delta-1}$ inter se diversas, adeoque $R$ radicem propriam aequationis $x^{\frac\beta\delta}-1=0$. Eadem de aequatione $x^n-1=0$ valebunt, sed huius radices omnes necessario sunt propriae radice $1$ excepta.

\Article{2}
His praemissis disquisitio nostra imprimis versabitur circa functiones huius formae, e $\beta\gamma$ terminis conflatas
\[
r+Rr^{g^\alpha}+R^2r^{g^{2\alpha}}+R^3r^{g^{3\alpha}}\ldots+R^{\beta\gamma-1}r^{g^{\alpha\beta\gamma-\alpha}}
\]
quas compendii caussa per hunc characterem $[r,R]$ designabimus. Singuli termini talis expressionis sunt producta e potestatibus ipsius $r$ in potestates ipsius $R$; illarum exponentes progressionem geometricam constituunt, exponentes harum arithmeticam. Exponentes
\[
1,\quad g^\alpha,\quad g^{2\alpha},\quad g^{3\alpha}\ldots\ldots g^{\alpha\beta\gamma-\alpha}
\]
omnes inter se incongrui sunt secundum modulum $n$, adeoque illae potestates ipsius $r$ inter se diversae; ulterius vero continuatae eandem seriem denuo inciperent, quum sit $g^{\alpha\beta\gamma}\equiv1(\mathrm{mod.}\,n)$, adeoque $r^{g^{\alpha\beta\gamma}}=r$. Factores alteri autem
\[
1,\quad R,\quad R^2,\quad R^3\dotsfour R^{\beta\gamma-1}
\]
constituunt $\gamma$ periodos aequales, quum sit $R^\beta=1$, $R^{\beta-1}=R$ etc. Hinc patet, functionem $[r,R]$ ita quoque exhiberi posse
\[
\begin{aligned}
&r+r^{g^{\alpha\beta}}+r^{g^{2\alpha\beta}}\ldots\ldots+r^{g^{\alpha\beta\gamma-\alpha\beta}}\\
&{}+R\bigl(r^{g^\alpha}+r^{g^{\alpha\beta+\alpha}}+r^{g^{2\alpha\beta+\alpha}}\ldots\ldots+r^{g^{\alpha\beta\gamma-\alpha\beta+\alpha}}\bigr)\\
&{}+R^2\bigl(r^{g^{2\alpha}}+r^{g^{\alpha\beta+2\alpha}}+r^{g^{2\alpha\beta+2\alpha}}\ldots\ldots+r^{g^{\alpha\beta\gamma-\alpha\beta+2\alpha}}\bigr)\\
&{}+\text{etc.}\\
&{}+R^{\beta-1}\bigl(r^{g^{\alpha\beta-\alpha}}+r^{g^{2\alpha\beta-\alpha}}+r^{g^{3\alpha\beta-\alpha}}\ldots\ldots+r^{g^{\alpha\beta\gamma-\alpha}}\bigr).
\end{aligned}
\]
sive introducendo signum art.\ 343 Disq.\ Ar.
\[
[r,R]=(\gamma,1)+R(\gamma,g^\alpha)+R^2(\gamma,g^{2\alpha})\ldots+R^{\beta-1}(\gamma,g^{\alpha\beta-\alpha})
\]

\SourceLeaf{255}%
\Article{3}
Si pro radice $r$ unitatem accipimus, habemus
\[
[1,R]=1+R+R^2+R^3\ldots+R^{\beta\gamma-1}=\gamma(1+R+R^2+R^3\ldots+R^{\beta-1})
\]
huius valor erit $=\beta\gamma$, si etiam pro $R$ accipitur radix $1$, sed $=0$ pro quovis alio valore ipsius $R$. Contra manente $r$ indeterminata, positaque $R=1$, erit $[r,1]=r+r^{g^\alpha}+r^{g^{2\alpha}}+r^{g^{3\alpha}}\ldots+r^{g^{\alpha\beta\gamma-\alpha}}$, sive adhibito signo in Disq.\ Ar.\ introducto, $[r,1]=(\beta\gamma,1)$, i.\ e.\ constabit e periodo $\beta\gamma$ radicum, e quibus una est ipsa $r$. Quoties est $\alpha=1$, haec periodus omnes radices $r,r^2,r^3\ldots r^{n-1}$ complectetur ordine tantum mutato.

Notentur adhuc relationes sequentes, quarum ratio sponte elucet:
\[
[r,R]=R[r^{g^\alpha},R]=R^2[r^{g^{2\alpha}},R]\quad\text{sive generaliter}\quad=R^k[r^{g^{\alpha k}},R]
\]
denotante $k$ integrum positivum quemcunque. Hinc patet, functionem $[r^m,R]$ vel esse $=[1,R]$, scilicet si fuerit $m$ divisibilis per $n$, vel reduci posse ad formam $R^\mu[r^{g^\nu},R]$ in casibus reliquis et quidem ita, ut sit $\nu<\alpha$. Si enim $m$ non est divisibilis per $n$, congruus erit secundum modulum $n$ alicui potestati ipsius $g$, cuius exponens ad instar Disq.\ Ar.\ per $\mathrm{ind.}\,m$ commode exprimitur; statuendo itaque $\mathrm{ind.}\,m=\lambda\alpha+\nu$, quod manifesto fieri potest, ita ut sit $\nu<\alpha$, erit $[r^m,R]=[r^{g^{\lambda\alpha+\nu}},R]=R^{-\lambda}[r^{g^\nu},R]$: faciendus est itaque $\mu=-\lambda$ aut si exponentem positivum desideras, $\mu\equiv-\lambda(\mathrm{mod.}\,\varbeta)$.

\Article{4}
\textsc{Theorema.} \emph{Designante $r^{\prime}$ perinde ut $r$ indefinite radicem aequationis $x^n-1=0$, nec non $R^{\prime}$ perinde ut $R$ indefinite radicem aequationis $x^{\varbeta}-1=0$, erit productum}
\[
\begin{aligned}
&[r,R]\times[r^{\prime},R^{\prime}]=\\
&\quad[rr^{\prime},RR^{\prime}]+R[r^{g^\alpha}r^{\prime},RR^{\prime}]+R^2[r^{g^{2\alpha}}r^{\prime},RR^{\prime}]\\
&\quad{}+R^3[r^{g^{3\alpha}}r^{\prime},RR^{\prime}]\ldots+R^{\varbeta\gamma-1}[r^{g^{\alpha\varbeta\gamma-\alpha}}r^{\prime},RR^{\prime}]
\end{aligned}
\]

\emph{Demonstr.} Absolvendo multiplicationem ipsius $[r,R]$ per singulas partes ipsius $[r^{\prime},R^{\prime}]$, productum in hac forma exhiberi potest
\[
\begin{aligned}
&[r,R]r^{\prime}+RR^{\prime}[r^{g^\alpha},R]r^{\prime g^\alpha}+R^2R^{\prime2}[r^{g^{2\alpha}},R]r^{\prime g^{2\alpha}}\\
&{}+R^3R^{\prime3}[r^{g^{3\alpha}},R]r^{\prime g^{3\alpha}}\ldots\\
&{}+R^{\beta\gamma-1}R^{\prime\beta\gamma-1}[r^{g^{\alpha\beta\gamma-\alpha}},R]r^{\prime g^{\alpha\beta\gamma-\alpha}}
\end{aligned}
\]

\SourceLeaf{256}%
Collectis dein singularum partium rite evolutarum terminis primis, prodit $[rr^{\prime},RR^{\prime}]$; perinde collectis terminis secundis, emergit $R[r^{g^\alpha}r^{\prime},RR^{\prime}]$ et sic porro, unde tandem producti forma tradita conflatur. Q.\ E.\ D.

Ceterum per solam permutationem ipsarum $r,R$ cum $r^{\prime},R^{\prime}$ patet, idem productum etiam sub hanc formam poni posse:
\[
\begin{aligned}
&[rr^{\prime},RR^{\prime}]+R^{\prime}[rr^{\prime g^\alpha},RR^{\prime}]+R^{\prime2}[rr^{\prime g^{2\alpha}},RR^{\prime}]\\
&{}+R^{\prime3}[rr^{\prime g^{3\alpha}},RR^{\prime}]\dotsfour+R^{\prime\varbeta\gamma-1}[rr^{\prime g^{\alpha\varbeta\gamma-\alpha}},RR^{\prime}]
\end{aligned}
\]

Hinc porro concluditur, si etiam $r^{\prime\prime},r^{\prime\prime\prime}$ etc.\ indefinite exprimant radices aequationis $x^n-1=0$, nec non $R^{\prime\prime},R^{\prime\prime\prime}$ etc.\ indefinite radices aequationis $x^{\varbeta}-1=0$, productum e functionibus $[r,R],[r^{\prime},R^{\prime}],[r^{\prime\prime},R^{\prime\prime}],[r^{\prime\prime\prime},R^{\prime\prime\prime}]$ etc., quantacunque fuerit ipsarum multitudo, aequale fore aggregato
\[
\begin{gathered}
\Sigma R^{\prime k^{\prime}}R^{\prime\prime k^{\prime\prime}}R^{\prime\prime\prime k^{\prime\prime\prime}}\text{ etc.}\\
{}[rr^{\prime g^{\alpha k^{\prime}}}r^{\prime\prime g^{\alpha k^{\prime\prime}}}r^{\prime\prime\prime g^{\alpha k^{\prime\prime\prime}}}\text{ etc.},\ RR^{\prime}R^{\prime\prime}R^{\prime\prime\prime}\text{ etc.}]
\end{gathered}
\]
substitutis pro $k^{\prime},k^{\prime\prime},k^{\prime\prime\prime}$ etc.\ omnibus numeris $0,1,2,3\ldots\varbeta\gamma-1$, omnibus modis diversis possibilibus inter se combinatis, quo pacto omnino $\varbeta^{\mu-1}\gamma^{\mu-1}$ termini emergent, si per $\mu$ multitudo illarum functionum inter se multiplicatarum denotatur.

\Article{5}
Formula, per quam in art.\ praec.\ productum e functionibus quotcunque expressimus, generalis est, neque ullum nexum inter radices $r,r^{\prime},r^{\prime\prime},r^{\prime\prime\prime}$ etc., vel inter $R,R^{\prime},R^{\prime\prime},R^{\prime\prime\prime}$ etc.\ supponit. Nullo inde negotio deducitur, si radices $r^{\prime},r^{\prime\prime},r^{\prime\prime\prime}$ etc.\ tamquam potestates ipsius $r$, radicesque $R^{\prime},R^{\prime\prime},R^{\prime\prime\prime}$ etc.\ tamquam potestates ipsius $R$ considerare liceat, singulas partes producti sub forma $R^M[r^m,R^\lambda]$ comprehensas fore, ubi exponens $\lambda$ pro singulis idem erit, scilicet $R^\lambda=RR^{\prime}R^{\prime\prime}R^{\prime\prime\prime}$ etc. Quamobrem per ea, quae in art.\ 3 monuimus, huiusmodi productum reducetur ad formam sequentem
\[
\begin{aligned}
&A[1,R^\lambda]+B[r,R^\lambda]+B^{\prime}[r^g,R^\lambda]+B^{\prime\prime}[r^{g^2},R^\lambda]+B^{\prime\prime\prime}[r^{g^3},R^\lambda]+\text{etc.}\\
&\hspace{5em}{}+B^{(\alpha-1)}[r^{g^{\alpha-1}},R^\lambda]
\end{aligned}
\]
ubi singuli coëfficientes $A,B,B^{\prime},B^{\prime\prime},B^{\prime\prime\prime}$ etc.\ erunt formae
\[
h+h^{\prime}R+h^{\prime\prime}R^2+h^{\prime\prime\prime}R^3+\text{etc.}+h^{(\beta-1)}R^{\beta-1}
\]
designantibus $h,h^{\prime},h^{\prime\prime},h^{\prime\prime\prime}$ etc.\ numeros determinatos integros.

\SourceLeaf{257}%
Casus simplicissimus is erit, ubi ponitur $r=r^{\prime}=r^{\prime\prime}=r^{\prime\prime\prime}$ etc., nec non $R=R^{\prime}=R^{\prime\prime}=R^{\prime\prime\prime}$ etc.; tunc productum nostrum transit in potestatem $[r,R]^\lambda$, quae itaque ad formam supra traditam semper reveniet.

\Article{6}
Statuendo itaque $\lambda=\beta$, potestas $[r,R]^\beta$ hanc formam nanciscetur:
\[
\begin{aligned}
&A[1,1]+B[r,1]+B^{\prime}[r^g,1]+\text{etc.}+B^{\alpha-1)}[r^{g^{\alpha-1}},1]\\
&{}=\beta\gamma A+B(\beta\gamma,1)+B^{\prime}(\beta\gamma,g)+B^{\prime\prime}(\beta\gamma,g^2)+\text{etc.}\\
&\qquad{}+B^{(\alpha-1)}(\beta\gamma,g^{\alpha-1})=\theta^{\prime}
\end{aligned}
\]

Quodsi itaque non modo valor radicis $R$ (adeoque et valores coëfficientium $A,B,B^{\prime}$ etc.), sed etiam valores singulorum aggregatorum $\beta\gamma$ terminorum $(\beta\gamma,1),(\beta\gamma,g)$ etc.\ cogniti supponuntur, valor ipsius $\theta^{\prime}$ sponte innotescet, unde erui poterit $[r,R]$ per formulam ${}^{\beta}\!\surd\theta^{\prime}$. Haec expressio $\beta$ valores diversos admittit; unde dubium videri posset, quemnam adoptare oporteat: facile autem ostenditur, hoc prorsus arbitrarium esse, quoties $R$ sit radix \emph{propria} aequationis $x^\beta-1=0$. In hoc enim casu patet, illos $\beta$ valores expressionis radicalis ${}^{\beta}\!\surd\theta^{\prime}$ fore
\[
[r,R],\quad[r^{g^\alpha},R],\quad[r^{g^{2\alpha}},R]\dotsfour[r^{g^{\alpha\beta-\alpha}},R]
\]
quippe quarum functionum potestates $\beta^{\mathrm{tae}}$ per art.\ 3 inter se aequales erunt, ipsae vero inter se ipsis $\beta$ radicibus diversis aequationis $x^\beta-1=0$ proportionales: sed quamdiu aggregata $\beta\gamma$ terminorum $(\beta\gamma,1),(\beta\gamma,g)$ etc.\ tantum cognita sunt, ipsa radix $r$ eatenus tantum determinata est, quod in complexu $(\beta\gamma,1)$ contenta esse debet, arbitrariumque manet, quamnam ex hoc complexu pro $r$ adoptemus. Hae radices vero sunt $r,r^{g^\alpha},r^{g^{2\alpha}}$ etc., et proin etiam e functionibus $[r,R],[r^{g^\alpha},R],[r^{g^{2\alpha}},R]$ etc.\ quamlibet pro $[r,R]$ adoptare possumus.

Hae conclusiones non valerent, si $R$ non esset radix propria aequationis $x^\beta-1=0$: supponendo enim, $R$ esse radicem propriam aequationis $x^{\beta^{\prime}}-1=0$, ita ut $\beta^{\prime}$ sit divisor ipsius $\beta$, facile patet, fieri
\[
[r,R]=[r^{g^{\alpha\beta^{\prime}}},R],\quad[r^{g^\alpha},R]=[r^{g^{\alpha\beta^{\prime}+\alpha}},R]\text{ etc.}
\]
adeoque in complexu $\beta$ functionum $[r,R],[r^{g^\alpha},R]\ldots[r^{g^{\alpha\beta-\alpha}},R]$ tantummodo $\beta^{\prime}$ diversas reperiri, et proin etiam e valoribus expressionis ${}^{\beta}\!\surd\theta^{\prime}$ haud plures quam $\beta^{\prime}$ admissibiles esse, reliquos $\beta-\beta^{\prime}$ autem spurios. At nullo negotio perspicitur, in hoc casu haud opus esse usque ad potestatam $\beta^{\mathrm{tam}}$ functionis $[r,R]$ 
\SourceLeaf{258}%
ascendere, sed iam potestatem $[r,R]^{\beta^{\prime}}$ ad formam nostram
\[
\beta\gamma A+B(\beta\gamma,1)+B^{\prime}(\beta\gamma,g)+B^{\prime\prime}(\beta\gamma,g^2)\text{ etc.}
\]
reduci. Habebimus itaque $[r,R]$ per expressionem talem ${}^{\beta^{\prime}}\!\surd\theta$, nihilque intererit, quemnam valorem huius expressionis adoptemus.

\Article{7}
Perinde ut $[r,R]$ etiam functiones $[r,R^2]$, $[r,R^3]$ etc.\ sive generaliter $[r,R^k]$ determinare licebit: patet enim, si substituendo in $\theta^{\prime}$ loco ipsius $R$ potestates $R^2,R^3$ etc.\ $R^k$ emergere supponantur functiones $\theta^{\prime\prime},\theta^{\prime\prime\prime}$ etc.\ $\theta^{(k)}$, fore $[r,R^2]^\beta=\theta^{\prime\prime}$, $[r,R^3]^\beta=\theta^{\prime\prime\prime}$ etc.\ et generaliter $[r,R^k]^\beta=\theta^{(k)}$; quamobrem hae quoque functiones per expressiones radicales exprimi poterunt, $[r,R^2]={}^{\beta}\!\surd\theta^{\prime\prime}$ etc. Sed haud convenit, hisce expressionibus radicalibus uti, quoties quantitas aliqua per functionem ipsarum $[r,R]$, $[r,R^2]$ etc.\ exprimenda est. Scilicet quum singularum valores haud penitus determinati sint, dubium maneret, quosnam inter se combinare liceret: manifesto autem hoc neutiquam arbitrarium est; facile enim perspicitur, simulac pro $[r,R]$ valor determinatus accipiatur, etiam omnes $[r,R^2]$, $[r,R^3]$ etc.\ valores penitus determinatos nancisci debere, qui autem per expressiones radicales non indicantur. His itaque reiectis, expressiones alias indagare oportet, quarum adiumento $[r,R^2]$, $[r,R^3]$ etc.\ \emph{rationaliter} per $[r,R]$ atque quantitates cognitas exhibeantur, quod facile sequenti modo efficimus.

Per theorema art.\ 4, eaque quae in art.\ 5 docuimus, etiam productum $[r,R^k]\times[r,R]^{\beta-k}$ ad formam talem
\[
\begin{aligned}
&\beta\gamma A+B(\beta\gamma,1)+B^{\prime}(\beta\gamma,g)+B^{\prime\prime}(\beta\gamma,g^2)+\text{etc.}\\
&\qquad{}+B^{(\alpha-1)}(\beta\gamma,g^{\alpha-1})
\end{aligned}
\]
reducetur, ubi $A,B,B^{\prime},B^{\prime\prime}$ etc.\ erunt functiones rationales ipsius $R$. Positis itaque productis
\[
\begin{aligned}
[r,R^2]\times[r,R]^{\beta-2}&=\vartheta^{\prime\prime}\\
\relax[r,R^3]\times[r,R]^{\beta-3}&=\vartheta^{\prime\prime\prime}\\
\relax[r,R^4]\times[r,R]^{\beta-4}&=\beta^{\prime\prime\prime\prime}\\
&\text{etc.}
\end{aligned}
\]
erunt etiam $\vartheta^{\prime\prime},\vartheta^{\prime\prime\prime},\vartheta^{\prime\prime\prime\prime}$ etc.\ quantitates rationaliter assignabiles, atque
\SourceLeaf{259}%
\[
\begin{aligned}
[r,R^2]&=\frac{\vartheta^{\prime\prime}}{\theta^{\prime}}[r,R]^2\\
\relax[r,R^3]&=\frac{\vartheta^{\prime\prime\prime}}{\theta^{\prime}}[r,R]^3\\
\relax[r,R^4]&=\frac{\vartheta^{\prime\prime\prime\prime}}{\theta^{\prime}}[r,R]^4\\
&\text{etc.}
\end{aligned}
\]

Hae expressiones itaque valores functionum $[r,R^2]$, $[r,R^3]$ etc.\ rationaliter exhibent, siquidem non fuerit $[r.R]=0$, in quo casu indeterminatae fierent: at rigorose demonstrare possumus, numquam fieri posse $[r,R]=0$, quoties quidem $r$ denotet radicem ab $1$ diversam, etiamsi expositionem huius demonstrationis, ne hic nimis prolixi fiamus, ad aliam occasionem nobis reservare oporteat.

\Article{8}
Quae in artt.\ praec.\ exposuimus, usum praestant, si a periodis $\beta\gamma$ terminorum ad periodos $\gamma$ terminorum descendere propositum est. Nullo scilicet negotio perspicitur, denotante $R$ radicem propriam, haberi
\[
\begin{aligned}
\beta(\gamma,1)&=(\beta\gamma,1)+[r,R]+[r,R^2]+[r,R^3]+\text{etc.}+[r,R^{\beta-1}]\\
\beta(\gamma,g^\alpha)&=(\beta\gamma,1)+R^{\beta-1}[r,R]+R^{\beta-2}[r,R^2]\\
&\qquad{}+R^{\beta-3}[r,R^3]+\text{etc.}+R[r,R^{\beta-1}]\\
\beta(\gamma,g^{2\alpha})&=(\beta\gamma,1)+R^{2\beta-2}[r,R]+R^{2\beta-4}[r,R^2]\\
&\qquad{}+R^{2\beta-6}[r,R^3]+\text{etc.}+R^2[r,R^{\beta-1}]\\
&\text{etc.}
\end{aligned}
\]

Si hic pro singulis $[r,R]$, $[r,R^2]$ etc.\ expressiones radicales ${}^{\beta}\!\surd\theta^{\prime}$, ${}^{\beta}\!\surd\theta^{\prime\prime}$ etc.\ acciperentur, valor cuiusvis seriei inter valores $\beta^{\beta-1}$ dubius esset, qui contra adoptatis expressionibus rationalibus pro $[r,R^2]$ etc.\ ambiguitati alii non erit obnoxius, nisi quae per rei naturam est inevitabilis. Haec observatio attentionem ill.\ \textsc{Lagrange} subterfugisse videtur, qui methodum nostram in Disquis.\ arithm.\ art.\ 360 traditam, ubi haud inconsulto neglectis expressionibus radicalibus solas rationales proposueramus, \emph{simplificavisse} sibi visus est, dum illas pro his substituit (Traité de la résolution numérique des équations; édition $2^{\mathrm{me}}$ pag.\ 311).

Ceterum vix opus est hic monere, simulac valores periodorum $(\gamma,1)$, $(\gamma,g^\alpha)$ etc., aut tantummodo unius ex ipsis eruti sint, valores omnium reliquarum periodorum $\gamma$ terminorum rationaliter inde deduci posse. Descensus itaque a periodis $\beta\gamma$ terminorum ad periodos $\gamma$ terminorum requirit solutionem aequationum $x^\beta=1$, $x^\beta=\theta^{\prime}$, operationesque reliquae rationaliter perficiuntur.

\SourceLeaf{260}%
\Article{9}
Haec omnia eodem fere modo iam in Disquis.\ Ar.\ pertractata fuerant; quaedam autem illic adiecta fuerant suppressa demonstratione, quam hic explere consultum iudicamus. Annuntiavimus illic, evolutionem valoris quantitatis radicalis ${}^{\beta}\!\surd\theta^{\prime}$, quae quandoquidem $\theta^{\prime}$ est quantitas imaginaria, sectionem tum rationis tum anguli in $\beta$ partes requirere videtur, a sola posteriori pendere, prioremque semper ad solam extractionem unius radicis quadratae reduci posse: hoc ita demonstramus.

Designando ut supra quantitatem imaginariam $\surd-1$ per $i$, statuendoque $\theta^{\prime}=P+iQ$, atque aliquem valorem expressionis ${}^{\beta}\!\surd\theta^{\prime}=p+iq$, ita ut $P,Q,p,q$ sint reales, constat, si quantitates positivae $E,e$ angulique $F,f$ ita determinentur, ut sit $P=E\cos F$, $Q=E\sin F$, $p=e\cos f$, $q=e\sin f$, fore $e={}^{\beta}\!\surd E$, atque $f$ aequalem alicui ex angulis
\[
\frac1\beta F,\quad\frac1\beta(F+360^{0}),\quad\frac1\beta(F+720^{0})\dotsfour\frac1\beta(F+(\beta-1)360^{0})
\]
Determinabitur itaque $f$\textsuperscript{.}\ ger sectionem anguli $F$ in $\beta$ partes, at extractione radicis ${}^{\beta}\!\surd E$ sequenti modo supersedere possumus. Quodvis productum $r^kR^K$ partem suam realem habet communem cum $r^{-k}R^{-K}$, partes imaginariae autem factorem $i$ implicantes in his productis aequales sed oppositae erunt. Hinc sponte sequitur $[r^{-1},R^{-1}]=p-iq=e(\cos f-i\sin f)$, adeoque
\[
[r,R]\times[r^{-1},R^{-1}]=e^2
\]

Sed productum illud per theorema art.\ 4 fit
\[
\begin{aligned}
&{}=[1,1]+R[r^{g^\alpha-1},1]+R^2[r^{g^{2\alpha}-1},1]+\text{etc.}\\
&\qquad{}+R^{\beta\gamma-1}[r^{g^{\alpha\beta\gamma-\alpha}-1},1]\\
&{}=\beta\gamma+R(\beta\gamma,g^\alpha-1)+R^2(\beta\gamma,g^{2\alpha}-1)+\text{etc.}\\
&\qquad{}+R^{\beta\gamma-1}(\beta\gamma,g^{\alpha\beta\gamma-\alpha}-1)
\end{aligned}
\]
quae quantitas determinabilis est, si $R$ omnesque periodi $\beta\gamma$ terminorum cognitae supponuntur. Determinatio ipsius $e$ itaque solam extractionem radicis quadratae postulat.

In casu speciali, ubi $\alpha=1$, singulae periodi $(\beta\gamma,g^\alpha-1)$, $(\beta\gamma,g^{2\alpha}-1)$ etc.\ manifesto sunt $=r+r^2+r^3+r^4+\text{etc.}+r^{n-1}$, adeoque
\[
\begin{aligned}
ee&=\beta\gamma+(R+R^2+R^3+\text{etc.}+R^{\beta\gamma-1})(r+r^2+r^3+\text{etc.}+r^{n-1})\\
&=\beta\gamma+1=n
\end{aligned}
\]

\SourceLeaf{261}%
siquidem $r$ et $R$ radices ab $1$ diversas exhibere supponuntur, et proin semper $e=\surd n$ (Disq. arithm. art. 360 fin.).

\Article{10}
Hactenus disquisitionem nostram summa generalitate instituimus, ut valores quoscunque numerorum $\alpha,\beta,\gamma$ complectatur: abhinc vero ad casum magis limitatum, ubi $\alpha=1$, transibimus, qui ad disquisitiones foecundissimas et elegantissimas viam nobis sternet. Exprimet itaque signum $[r,R]$ functionem
\[
r+Rr^g+R^2r^{g^2}+R^3r^{g^3}+\text{etc.}+R^{n-2}r^{g^{n-2}}
\]
ubi $n$ est numerus primus, $r$ indefinite radix aequationis $x^n-1=0$ (radice $1$ non excepta), $R$ indefinite radix aequationis $x^\beta-1=0$, denotante $\beta$ divisorem datum ipsius $n-1$, denique $g$ integer, qui est radix primitiva determinata pro modulo $n$. Porro brevitatis caussa scribemus
\[
\begin{aligned}
1+r+r^2+r^3+\text{etc.}+r^{n-1}&=s\\
1+R+R^2+R^3+\text{etc.}+R^{n-2}&=S
\end{aligned}
\]
unde patet $s$ fieri $=n$ pro $r=1$, sed $s=0$ pro quovis alio valore ipsius $r$, et perinde $S=n-1$ pro $R=1$, sed $S=0$ pro quovis alio valore ipsius $R$.

Per art. 3 itaque habemus $[1,R]=S$, $[r,1]=s-1$; porro pro quovis valore integri $m$ per $n$ non divisibili $[r^m,R]=R^{-\operatorname{ind}m}[r,R]$, aut generalius $[r^m,R^M]=R^{-M\operatorname{ind}m}[r,R^M]$, ubi $\operatorname{ind}m$ est exponens potestatis numeri $g$ secundum modulum $n$ ipsi $m$ congruae. Applicando hanc transformationem ad ea, quae in art. 5 docuimus, sequitur, productum e duabus pluribusve functionibus talibus $[r^h,R^H]$ reduci ad formam hanc
\[
A[1,R^\lambda]+B[r,R^\lambda]
\]
ubi $A$ et $B$ erunt functiones rationales ipsius $R$ cum coëfficientibus integris, atque $\lambda$ aggregatum omnium valorum ipsius $H$. Magni momenti erit, huiusmodi transformationes ad algorithmum expeditum reducere, ad quem finem imprimis indoles producti e duabus functionibus propius nobis consideranda erit.

\Article{11}
Productum $[r,R^\mu]\times[r,R^\nu]$ per theorema art. 4 fit $=$
\SourceLeaf{262}%
\[
\begin{aligned}
&[r^2,R^{\mu+\nu}]+R^\mu[r^{g+1},R^{\mu+\nu}]+R^{2\mu}[r^{g^2+1},R^{\mu+\nu}]\\
&\qquad+R^{3\mu}[r^{g^3+1},R^{\mu+\nu}]+\text{etc.}+R^{(n-2)\mu}[r^{g^{n-2}+1},R^{\mu+\nu}]
\end{aligned}
\]
Inter $n-1$ exponentes $2,g+1,g^2+1,g^3+1$ etc. $g^{n-2}+1$ unus tantum reperitur per $n$ divisibilis, puta $g^{\frac12(n-1)}+1$, aggregati itaque nostri terminus respondens erit $R^{\frac12(n-1)\mu}[1,R^{\mu+\nu}]$: hic terminus erit $=0$, quoties non est $R^{\mu+\nu}=1$, et $=(n-1)R^{\frac12(n-1)\mu}=\pm(n-1)$, pro $R^{\mu+\nu}=1$. Partes reliquae aggregati nostri, quarum summam statuemus $=\Omega$, sequenti modo transformantur:
\[
\begin{aligned}
[r^2,R^{\mu+\nu}]&=R^{-(\mu+\nu)\operatorname{ind}2}[r,R^{\mu+\nu}]\\
R^\mu[r^{g+1},R^{\mu+\nu}]&=R^{\mu-(\mu+\nu)\operatorname{ind}(g+1)}[r,R^{\mu+\nu}]\\
R^{2\mu}[r^{g^2+1},R^{\mu+\nu}]&=R^{2\mu-(\mu+\nu)\operatorname{ind}(g^2+1)}[r,R^{\mu+\nu}]\\
R^{3\mu}[r^{g^3+1},R^{\mu+\nu}]&=R^{3\mu-(\mu+\nu)\operatorname{ind}(g^3+1)}[r.R^{\mu+\nu}]\\
&\text{etc.}
\end{aligned}
\]

Hinc colligimus
\[
\text{I.}\qquad\Omega=[r,R^{\mu+\nu}]\times\Sigma R^{\mu\operatorname{ind}x-(\mu+\nu)\operatorname{ind}(x+1)}
\]
si pro $x$ successive substituantur valores $1,g,g^2,g^3\dotsfour g^{n-2}$ excepto hoc $g^{\frac12(n-1)}$, seu quod manifesto eodem redit, si pro $x$ substituantur valores $1,2,3,4\dotsfour n-2$, quoniam valores hi illis (etsi ordine mutato) congrui sunt secundum modulum $n$.

Statuendo integro $y$ ipsi $x$ reciproco secundum modulum $n$, i. e. ita determinatum, ut fiat $xy\equiv1\pmod n$, erit $\operatorname{ind}x\equiv-\operatorname{ind}y\pmod{n-1}$, atque $\operatorname{ind}(x+1)+\operatorname{ind}y\equiv\operatorname{ind}(xy+y)\equiv\operatorname{ind}(1+y)\pmod{n-1}$; hinc fit
\[
\begin{aligned}
\mu\operatorname{ind}x-(\mu+\nu)\operatorname{ind}(x+1)&\equiv-\mu\operatorname{ind}y-(\mu+\nu)\{\operatorname{ind}(y+1)-\operatorname{ind}y\}\\
&\equiv\nu\operatorname{ind}y-(\mu+\nu)\operatorname{ind}(y+1)
\end{aligned}
\]
Quamobrem quum numeri ipsis $1,2,3\dots n-2$ reciproci cum his ipsis ordine tantum mutato conveniant, etiam erit
\[
\text{II.}\qquad\Omega=[r,R^{\mu+\nu}]\times\Sigma R^{\nu\operatorname{ind}y-(\mu+\nu)\operatorname{ind}(y+1)}
\]
substituendo pro $y$ successive numeros $1,2,3\dots n-2$. Eadem formula immediate ex I derivatur, quum manifesto numeros $\mu,\nu$ inter se permutare liceat.

Denique statuendo integrum $z$ ipsi $x+1$ reciprocum secundum 
\SourceLeaf{263}%
modulum $n$, sive $xz+z\equiv1\pmod n$, erit $\operatorname{ind}(1-z)\equiv\operatorname{ind}x+\operatorname{ind}z\pmod{n-1}$, $\operatorname{ind}(x+1)\equiv-\operatorname{ind}z\pmod{n-1}$ adeoque
\[
\begin{aligned}
\mu\operatorname{ind}x-(\mu+\nu)\operatorname{ind}(x+1)&\equiv\mu(\operatorname{ind}(1-z)-\operatorname{ind}z)+(\mu+\nu)\operatorname{ind}z\\
&\equiv\mu\operatorname{ind}(1-z)+\nu\operatorname{ind}z
\end{aligned}
\]
Quare quum percurrente $x$ valores $1,2,3\dots n-2$, numerus $z$ percurrere debeat valores $2,3,4\dots n-1$ (etsi alio ordine), nanciscimur expressionem tertiam
\[
\text{III.}\qquad\Omega=[r,R^{\mu+\nu}]\times\Sigma R^{\mu\operatorname{ind}(1-z)+\nu\operatorname{ind}z}
\]
substituendo pro $z$ successive valores $2,3,4\dots n-1$, aut si mavis
\[
\begin{aligned}
\text{IV.}\qquad\Omega&=[r,R^{\mu+\nu}]\times\Sigma R^{\mu\operatorname{ind}(n+1-z)+\nu\operatorname{ind}z}\\
&=[r,R^{\mu+\nu}]\times\Sigma R^{\mu\operatorname{ind}z+\nu\operatorname{ind}(n+1-z)}
\end{aligned}
\]
Quum habeatur $\operatorname{ind}(1-z)=\frac12(n-1)+\operatorname{ind}(z-1)$, productum nostrum ita quoque exhiberi poterit:
\[
\begin{aligned}
[r,R^\mu]\times[r,R^\nu]&=R^{\frac12(n-1)\mu}\{[1,R^{\mu+\nu}]+[r,R^{\mu+\nu}]\times\Sigma R^{\mu\operatorname{ind}(z-1)+\nu\operatorname{ind}z}\}\\
&=R^{\frac12(n-1)\nu}\{[1,R^{\mu+\nu}]+[r,R^{\mu+\nu}]\times\Sigma R^{\mu\operatorname{ind}z+\nu\operatorname{ind}(z-1)}\}
\end{aligned}
\]
ubi semper pro $z$ substituendi concipiuntur valores $2,3,4\dotsfour n-1$.

Ceterum in omnibus his formulis pro numeris
\[
\mu\operatorname{ind}x-(\mu+\nu)\operatorname{ind}(x+1),\quad\nu\operatorname{ind}y-(\mu+\nu)\operatorname{ind}(y+1),\quad\mu\operatorname{ind}(1-z)+\nu\operatorname{ind}z
\]
etc. manifesto ipsorum residua minima secundum modulum $\beta$ substitui poterunt.

Si $\mu+\nu\equiv0\pmod\beta$ erit
\[
\begin{aligned}
[r,R^\mu][r,R^\nu]&=(n-1)R^{\frac12(n-1)\mu}\\
&\quad+(r+r^2+r^3+\dots+r^{n-1})\\
&\qquad\times(1+R^\mu+R^{2\mu}+R^{3\mu}+\dots+R^{(n-2)\mu}-R^{\frac12(n-1)\mu})
\end{aligned}
\]

\Article{12}
Productum $[1,R^\mu]\times[r,R^\nu]$ per theorema art. 4 fit
\[
\begin{aligned}
&=[r,R^{\mu+\nu}]+R^\mu[r,R^{\mu+\nu}]+R^{2\mu}[r,R^{\mu+\nu}]+\text{etc.}+R^{(n-2)\mu}[r,R^{\mu+\nu}]\\
&=[r,R^{\mu+\nu}]\times(1+R^\mu+R^{2\mu}+R^{3\mu}+\text{etc.}+R^{(n-2)\mu})\\
&=[r,R^{\mu+\nu}]\times\frac{n-1}\beta(1+R^\mu+R^{2\mu}+R^{3\mu}+\text{etc.}+R^{(\beta-1)\mu})
\end{aligned}
\]

\SourceLeaf{264}%
Hinc productum $[1,R^\mu]\times[1,R^\nu]$ evolvitur in
\[
\frac{n-1}\beta[1,R^{\mu+\nu}]\times(1+R^\mu+R^{2\mu}+R^{3\mu}+\text{etc.}+R^{(\beta-1)\mu})
\]
Nullo iam negotio generaliter productum $[r^m,R^\mu]\pdot[r^{m^{\prime}},R^{\mu^{\prime}}]$ erui poterit, quum enim fiat $[r^m,R^\mu]=R^{-\mu\operatorname{ind}m}[r,R^\mu]$ pro valore ipsius $m$ per $n$ non divisibili, et $=[1,R^\mu]$ pro valore divisibili, et quum similis transformatio de factore altero $[n^{m^{\prime}},R^{\mu^{\prime}}]$ valeat, multiplicatio vel ad problema art. praec. reducetur, vel ad casus eos, quos in hoc art. consideravimus.

\Article{13}
Postquam productum e duobus factoribus evolvere docuimus, evolutio producti e factoribus pluribus nulli difficultati obnoxia erit. Producto $[r,R^\mu]\times[r,R^\nu]$ ad formam $A[1,R^{\mu+\nu}]+B[r,R^{\mu+\nu}]$ reducto, patet, si accedat factor tertius $[r,R^\pi]$, productum fieri $=C[1,R^{\mu+\nu+\pi}]+D[r,R^{\mu+\nu+\pi}]$ statuendo
\[
[r,R^{\mu+\nu}][r,R^\pi]=c[1,R^{\mu+\nu+\pi}]+d[r,R^{\mu+\nu+\pi}]
\]
atque
\[
\begin{aligned}
C&=Bc\\
D&=Bd+A\{1+R^{\mu+\nu}+R^{2\mu+2\nu}+\text{etc.}+R^{(n-2)(\mu+\nu)}\}
\end{aligned}
\]
Hinc potest $[r,R]^\lambda$ facile ad formam $A[1,R^\lambda]+B[r,R^\lambda]$ reduci poterit.

Exempli caussa evolvemus potestates functionis $[r,R]$ pro $n=11$, $\beta=5$, ubi statuemus $g=2$. Hinc respondebunt
\[
\begin{array}{r@{\quad}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r}
\text{numeris}&1&2&3&4&5&6&7&8&9&10\\
\text{indices}&0&1&8&2&4&9&7&3&6&5
\end{array}
\]
Habemus itaque ad evolutionem quadrati $[r,R]^2$ secundum formulam I art. 11:
\[
\mu=1,\quad\nu=1
\]
\[
\begin{array}{l@{\quad}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r}
\text{valores ipsius }x\ \ldots&1&2&3&4&5&6&7&8&9\\
\operatorname{ind}x\ \ldots&0&1&8&2&4&9&7&3&6\\
2\operatorname{ind}(x+1)\ \ldots&2&16&4&8&18&14&6&12&10\\
\multicolumn{10}{l}{\text{Res. min. ipsius }\operatorname{ind}x-2\operatorname{ind}(x+1)}\\
\quad\text{secundum modulum }5\ \ldots&3&0&4&4&1&0&1&1&1
\end{array}
\]
unde deducimus
\SourceLeaf{265}%
\[
\Omega=[r,R^2]\times\{2+4R+R^3+2R^4\}
\]
atque
\[
1^{\circ}.\qquad[r,R]^2=[1,R^2]+[r,R^2]\times\{2+4R+R^3+2R^4\}
\]
Eadem expressio resultat ex formula III art. 11 scilicet
\[
\begin{array}{l@{\quad}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r}
\text{valores ipsius }z\ \ldots&2&3&4&5&6&7&8&9&10\\
\operatorname{ind}z\ \ldots&1&8&2&4&9&7&3&6&5\\
\operatorname{ind}(n+1-z)\ \ldots&5&6&3&7&9&4&2&8&1\\
\multicolumn{10}{l}{\text{resid. min. ipsius }\operatorname{ind}z+\operatorname{ind}(n+1-z)}\\
\quad\text{secundum modulum }5\ \ldots&1&4&0&1&3&1&0&4&1
\end{array}
\]

Prorsus simili modo invenitur
\[
\begin{aligned}
2^{\circ}.\qquad[r,R^2]\pdot[r,R]&=[1,R^3]+[r,R^3]\times\{2+R+4R^2+2R^3\}\\
3^{\circ}.\qquad[r,R^3]\pdot[r,R]&=[1,R^4]+[r,R^4]\times\{2+4R+R^3+2R^4\}
\end{aligned}
\]
Denique fit
\[
4^{\circ}.\qquad[r,R^4]\pdot[r,R]=[1,1]+[r,1]\times\{1+2R+2R^2+2R^3+2R^4\}
\]
Hinc multiplicando aequationem $1^{\circ}$ per $[r,R]$ et substituendo pro $[r,R^2]\pdot[r,R]$ valorem suum ex $2^{\circ}$, nec non
\[
[1,R^2]\pdot[r,R]=[r,R^3]\pdot\{2+2R+2R^2+2R^3+2R^4\}
\]
deducimus
\[
\begin{aligned}
[r,R]^3&=[1,R^3]\times\{2+4R+R^3+2R^4\}\\
&\quad+[r,R^3]\times\{12+22R+18R^2+24R^3+15R^4\}
\end{aligned}
\]
et simili modo
\[
\begin{aligned}
[r,R]^4&=[1,R^4]\times\{12+22R+18R^2+24R^3+15R^4\}\\
&\quad+[r,R^4]\times\{164+170R+205R^2+180R^3+190R^4\}\\
\relax[r,R]^5&=[1,1]\times\{164+170R+205R^2+180R^3+190R^4\}\\
&\quad+[r,1]\times\{1836+1830R+1795R^2+1820R^3+1810R^4\}\\
&=1640+1700R+2050R^2+1800R^3+1900R^4\\
&\quad+(1836+1830R+1795R^2+1820R^3+1810R^4)(s-1)\\
&=918Ss-98S-(6R+41R^2+16R^3+26R^4)s\\
&\quad+66R+451R^2+176R^3+286R^4
\end{aligned}
\]

\SourceLeaf{266}%
\Article{14}
Calculus in praecc.\textsuperscript{'} ita absolutus, ut ad omnes valores ipsius $r$ ipsiusque $R$ extendi possit, notabiliter contrahitur, si ipsam $R$ statim ab initio tamquam radicem propriam aequationis $x^\beta-1=0$ consideramus. Hacce suppositione productum $[r,R^\mu]\times[r,R^\nu]$ reducetur ad formam $B[r,R^{\mu+\nu}]$, quoties $\mu+\nu$ per $\beta$ non est divisibilis; quando vero $\mu+\nu$ per $\beta$ divisibilis est, illud productum fit $=(n-1)R^{\frac12(n-1)\mu}+[r,1]\Sigma R^{\mu\operatorname{ind}x}$, substituendo pro $\operatorname{ind}x$ omnes numeros $0,1,2,3\dotsfour n-2$ excepto hoc $\frac12(n-1)$. Hinc facile colligitur (si $\mu$ et proin etiam $\nu$ per $\beta$ non est divisibilis), in hoc casu esse
\[
[r,R^\mu]\pdot[r,R^\nu]=R^{\frac12(n-1)\mu}\{n-1-[r,1]\}
\]
adeoque $=0$ pro $r=1$, et $=nR^{\frac12(n-1)\mu}$ pro quovis alio valore ipsius $r$. Ceterum quum $R^{\frac12(n-1)\mu}$ fiat $=+1$, vel $=-1$, prout $\frac{n-1}\beta\pdot\mu$ est numerus par vel impar, productum nostrum fit in casu priori $=n$, in posteriori $=-n$.

Hinc porro sequitur, statui posse
\[
\begin{aligned}
[r,R]^2&=A^{\prime}[r,R^2]\\
\relax[r,R^2]\pdot[r,R]&=A^{\prime\prime}[r,R^3]\\
\relax[r,R^3]\pdot[r,R]&=A^{\prime\prime\prime}[r,R^4]
\end{aligned}
\]
etc. usque ad
\[
[r,R^{\beta-2}]\pdot[r,R]=A^{(\beta-2)}[r,R^{\beta-1}]
\]
unde habemus
\[
\begin{aligned}
[r,R]^2&=A^{\prime}[r,R^2]\\
\relax[r,R]^3&=A^{\prime}A^{\prime\prime}[r,R^3]\\
\relax[r,R]^4&=A^{\prime}A^{\prime\prime}A^{\prime\prime\prime}[r,R^4]
\end{aligned}
\]
etc. Denique
\[
[r,R]^\beta=\pm nA^{\prime}A^{\prime\prime}A^{\prime\prime\prime}\dots A^{(\beta-2)}
\]
ubi signum superius vel inferius accipiendum est, prout $\frac{n-1}\beta$ par est vel impar.

Patet itaque, postquam valor ipsius $[r,R]$ inventus fuerit, functiones reliquas
\[
[r,R^2]=\frac{[r,R]^2}{A^{\prime}},\quad[r,R^3]=\frac{[r,R]^3}{A^{\prime}A^{\prime\prime}}\quad\text{etc.}
\]
hic multo expeditius determinari posse, quam in casibus iis, ubi $\alpha$ non est $=1$,
\SourceLeaf{267}%
ut iam in \emph{Disq. Ar.} (Art. 360, \textsc{iii}) monuimus. Per considerationem uberiorem indolis functionum $A^{\prime},A^{\prime\prime}$ etc. hae operationes adhuc magis facilitantur.

\Article{15}
In art. 9 ostendimus, valorem functionis $[r,R]$ reduci posse ad formam $\surd n(\cos f+i\sin f)$, eodemque modo functiones $[r,R^2]$, $[r,R^3]$ etc. usque ad $[r,R^{\beta-1}]$ ad similem formam reduci poterunt. Statuamus
\[
\begin{aligned}
[r,R]&=\surd n(\cos f^{\prime}+i\sin f^{\prime})\\
\relax[r,R^2]&=\surd n(\cos f^{\prime\prime}+i\sin f^{\prime\prime})\\
\relax[r,R^3]&=\surd n(\cos f^{\prime\prime\prime}+i\sin f^{\prime\prime\prime})\\
&\text{etc.}
\end{aligned}
\]
eritque
\[
\begin{aligned}
A^{\prime}&=\surd n(\cos(2f^{\prime}-f^{\prime\prime})+i\sin(2f^{\prime}-f^{\prime\prime}))\\
A^{\prime\prime}&=\surd n(\cos(f^{\prime}+f^{\prime\prime}-f^{\prime\prime\prime})+i\sin(f^{\prime}+f^{\prime\prime}-f^{\prime\prime\prime}))\\
A^{\prime\prime\prime}&=\surd n(\cos(f^{\prime}+f^{\prime\prime\prime}-f^{\prime\prime\prime\prime})+i\sin(f^{\prime}+f^{\prime\prime\prime}-f^{\prime\prime\prime\prime}))\\
&\text{etc.}
\end{aligned}
\]
Hinc patet, si functiones $A^{\prime},A^{\prime\prime},A^{\prime\prime\prime}$ etc. reducantur ad formas
\[
\begin{aligned}
A^{\prime}&=a^{\prime}(\cos b^{\prime}+i\sin b^{\prime})\\
A^{\prime\prime}&=a^{\prime\prime}(\cos b^{\prime\prime}+i\sin b^{\prime\prime})\\
A^{\prime\prime\prime}&=a^{\prime\prime\prime}(\cos b^{\prime\prime\prime}+i\sin b^{\prime\prime\prime})\\
&\text{etc.}
\end{aligned}
\]
et quidem ita, ut omnes $a^{\prime},a^{\prime\prime},a^{\prime\prime\prime}$ etc. sint positivi, fore
\[
\begin{aligned}
a^{\prime}&=a^{\prime\prime}=a^{\prime\prime\prime}\text{ etc.}=\surd n\\
f^{\prime}&=\frac1\beta(b^{\prime}+b^{\prime\prime}+b^{\prime\prime\prime}+\text{etc.}+b^{(\beta-2)})
\end{aligned}
\]
si fuerit $\frac{n-1}\beta$ par, vel
\[
f^{\prime}=\frac1\beta(180^{0}+b^{\prime}+b^{\prime\prime}+\text{etc.}+b^{(\beta-2)})
\]
si fuerit $\frac{n-1}\beta$ impar, ac dein
\[
\begin{aligned}
[r,R]&=\surd n(\cos f^{\prime}+i\sin f^{\prime})\\
\relax[r,R^2]&=\surd n(\cos(2f^{\prime}-b^{\prime})+i\sin(2f^{\prime}-b^{\prime}))\\
\relax[r,R^3]&=\surd n(\cos(3f^{\prime}-b^{\prime}-b^{\prime\prime})+i\sin(3f^{\prime}-b^{\prime}-b^{\prime\prime}))\\
&\text{etc.}
\end{aligned}
\]
\SourceLeaf{268}%
denique erit per formulas art. 8
\[
\begin{aligned}
\left(\frac{n-1}\beta,1\right)&=-\frac1\beta+\frac{\surd n}\beta\{\cos f^{\prime\prime}+\cos(2f^{\prime}-b^{\prime})+\cos(3f^{\prime}-b^{\prime}-b^{\prime\prime})+\text{etc.}\\
&\qquad+\cos((\beta-1)f^{\prime}-b^{\prime}-b^{\prime\prime}-b^{\prime\prime\prime}-\text{etc.}-b^{(\beta-2)})\}\\
&\quad+\frac{i\surd n}\beta\{\sin f^{\prime}+\sin(2f^{\prime}-b^{\prime})+\sin(3f^{\prime}-b^{\prime}-b^{\prime\prime})+\text{etc.}\}
\end{aligned}
\]
et perinde prodeunt valores functionum $\left(\frac{n-1}\beta,g\right)$, $\left(\frac{n-1}\beta,g^2\right)$, $\left(\frac{n-1}\beta,g^3\right)$ etc., si in hac formula pro $f^{\prime}$ resp. substituitur $f^{\prime}-\frac{360^{0}k}\beta$, $f^{\prime}-2\frac{360^{0}k}\beta$, $f^{\prime}-3\frac{360^{0}k}\beta$ etc., supponendo $R=\cos\frac{360^{0}k}\beta+i\sin\frac{360^{0}k}\beta$.

\Article{16}
Simplificatio nova ex observatione sequente petitur. Quum per art. 14 fiat
\[
\pm[r,R][r,R^{\beta-1}]=[r,R^2][r,R^{\beta-2}]=\pm[r,R^3][r,R^{\beta-3}]\text{ etc.}=n
\]
accipiendo [in producto primo, tertio etc.] signum superius vel inferius, prout $\frac{n-1}\beta$ par est vel impar, esse debebit in casu priori
\[
\cos(f^{\prime}+f^{(\beta-1)})=\cos(f^{\prime\prime}+f^{(\beta-2)})=\cos(f^{\prime\prime\prime}+f^{(\beta-3)})\text{ etc.}=1
\]
in posteriori
\[
-\cos(f^{\prime}+f^{(\beta-1)})=\cos(f^{\prime\prime}+f^{(\beta-2)})=-\cos(f^{\prime\prime\prime}+f^{(\beta-3)})\text{ etc.}=1
\]
et in utroque casu
\[
\sin(f^{\prime}+f^{(\beta-1)})=\sin(f^{\prime\prime}+f^{(\beta-2)})=\sin(f^{\prime\prime\prime}+f^{(\beta-3)})\text{ etc.}=0
\]
Hinc statuere licebit in casu priori
\[
f^{(\beta-1)}=-f^{\prime},\quad f^{(\beta-2)}=-f^{\prime\prime},\quad f^{(\beta-3)}=-f^{\prime\prime\prime}\quad\text{etc.}
\]
in posteriori
\[
f^{(\beta-1)}=180^{0}-f^{\prime},\quad f^{(\beta-2)}=-f^{\prime\prime},\quad f^{(\beta-3)}=180^{0}-f^{\prime\prime\prime}\quad\text{etc.}
\]
hinc vero sequitur, in priori casu esse
\[
\begin{aligned}
b^{(\beta-2)}&=b^{\prime},&b^{(\beta-3)}&=b^{\prime\prime},&b^{(\beta-4)}&=b^{\prime\prime\prime}\quad\text{etc.}\\
A^{(\beta-2)}&=A^{\prime},&A^{(\beta-3)}&=A^{\prime\prime},&A^{(\beta-4)}&=A^{\prime\prime\prime}\quad\text{etc.}
\end{aligned}
\]
in posteriori vero
\SourceLeaf{269}%
\[
\begin{aligned}
b^{(\beta-2)}&=b^{\prime}-180^{0},&b^{(\beta-3)}&=b^{\prime\prime}+180^{0},&b^{(\beta-4)}&=b^{\prime\prime\prime}-180^{0}\quad\text{etc.}\\
A^{(\beta-2)}&=-A^{\prime},&A^{(\beta-3)}&=-A^{\prime\prime},&A^{(\beta-4)}&=-A^{\prime\prime\prime}\quad\text{etc.}
\end{aligned}
\]
ita ut multitudo functionum $A^{\prime},A^{\prime\prime},A^{\prime\prime\prime}$ etc. ad semissem reducatur. Hinc porro colligitur, in priori casu fore
\[
f^{\prime}=\frac1\beta(2b^{\prime}+2b^{\prime\prime}+\text{etc.}+2b^{(\frac12\beta-1)})
\]
\[
\begin{aligned}
\left(\frac{n-1}\beta,1\right)&=-\frac1\beta+\frac{\surd n}\beta\{2\cos f^{\prime}+2\cos(2f^{\prime}-b^{\prime})\\
&\qquad+2\cos(3f^{\prime}-b^{\prime}-b^{\prime\prime})+\text{etc.}\\
&\qquad+2\cos((\tfrac12\beta-1)f^{\prime}-b^{\prime}-b^{\prime\prime}-\text{etc.}-b^{(\frac18\beta-2)})\\
&\qquad+\cos(\tfrac12\beta f^{\prime}-b^{\prime}-b^{\prime\prime}-\text{etc.}-b^{(\frac12\beta-1)})\}
\end{aligned}
\]
(ubi terminus ultimus manifesto est $=\cos0=1$) vel
\[
f^{\prime}=\frac1\beta(2b^{\prime}+2b^{\prime\prime}+\text{etc.}+2b^{(\frac12(\beta-3))}+b^{(\frac12(\beta-1))})
\]
\[
\begin{aligned}
\left(\frac{n-1}\beta,1\right)&=-\frac1\beta+\frac{\surd n}\beta\{2\cos f^{\prime}+2\cos(2f^{\prime}-b^{\prime})\\
&\qquad+2\cos(3f^{\prime}-b^{\prime}-b^{\prime\prime})+\text{etc.}\\
&\qquad+2\cos(\tfrac12(\beta-1)f^{\prime}-b^{\prime}-b^{\prime\prime}-\text{etc.}-b^{(\frac12(\beta-3))})\}
\end{aligned}
\]
prout $\beta$ par est vel impar; et in casu posteriori

\[
f^{\prime}=\frac1\beta(2b^{\prime}+2b^{\prime\prime}+\text{etc.}+2b^{(\frac12\beta-1)})
\]
\[
\begin{aligned}
\left(\frac{n-1}\beta,1\right)&=-\frac1\beta+\frac{\surd n}\beta\{2\cos(2f^{\prime}-b^{\prime})+2\cos(4f^{\prime}-b^{\prime}-b^{\prime\prime}-b^{\prime\prime\prime})+\text{etc.}\\
&\qquad+2\cos((\tfrac12\beta-2)f^{\prime}-b^{\prime}-b^{\prime\prime}-\text{etc.}-b^{(\frac12\beta-3)})\\
&\qquad+\cos(\tfrac12\beta f^{\prime}-b^{\prime}-b^{\prime\prime}-\text{etc.}-b^{(\frac12\beta-1)})\}\\
&\quad+i\frac{\surd n}\beta\{2\sin f^{\prime}+2\sin(3f^{\prime}-b^{\prime}-b^{\prime\prime})+\text{etc.}\\
&\qquad+2\sin((\tfrac12\beta-1)f^{\prime}-b^{\prime}-b^{\prime\prime}-\text{etc.}-b^{(\frac12\beta-2)})\}
\end{aligned}
\]
vel
\[
f^{\prime}=\frac1\beta(2b^{\prime}+2b^{\prime\prime}+\text{etc.}+2b^{(\frac12\beta-1)}+180^{0})
\]
\[
\begin{aligned}
\left(\frac{n-1}\beta,1\right)&=-\frac1\beta+\frac{\surd n}\beta\{2\cos(2f^{\prime}-b^{\prime})+2\cos(4f^{\prime}-b^{\prime}-b^{\prime\prime}-b^{\prime\prime\prime})+\text{etc.}\\
&\qquad+2\cos((\tfrac12\beta-1)f^{\prime}-b^{\prime}-b^{\prime\prime}-\text{etc.}-b^{(\frac12\beta-2)})\}\\
&\quad+i\frac{\surd n}\beta\{2\sin f^{\prime}+2\sin(3f^{\prime}-b^{\prime}-b^{\prime\prime})+\text{etc.}\\
&\qquad+2\sin((\tfrac12\beta-2)f^{\prime}-b^{\prime}-b^{\prime\prime}-\text{etc.}-b^{(\frac12\beta-3)})\\
&\qquad+\sin(\tfrac12\beta f^{\prime}-b^{\prime}-b^{\prime\prime}-\text{etc.}-b^{(\frac12\beta-1)})\}
\end{aligned}
\]
prout $\frac12\beta$ par est vel impar. De periodis reliquis $\frac{n-1}\beta$ terminorum eadem valent, quae supra annotavimus. Generaliter itaque hinc concluditur, ad determinationem harum periodorum requiri sectionem circuli integri in $\beta$ partes, a qua
\SourceLeaf{270}%
constructio angulorum $b^{\prime},b^{\prime\prime},b^{\prime\prime\prime}$ etc. rationaliter pendet, dein divisionem anguli $b^{\prime}+b^{\prime\prime}+b^{\prime\prime\prime}+\text{etc.}$ in $\beta$ partes, denique radicem quadratam $\surd n$. Quodsi statuitur statim $\beta=\frac12(n-1)$, periodi illae manifesto coincidunt cum duplicatis cosinibus angulorum $\frac{360^{0}}n$, $2\frac{360^{0}}n$, $3\frac{360^{0}}n$ etc. usque ad $\frac12(n-1)\frac{360^{0}}n$, ita ut divisio circuli in $n$ partes pendeat a divisione circuli integri in $\frac12(n-1)$ partes, divisione anguli, qui illa sectione perfecta construi potest, in $\frac12(n-1)$ partes, atque quantitate radicali $\surd n$. Si usque ad sinus angulorum $\frac{360^{0}}n$ etc. progredi constitutum est, una operatione amplius opus erit.

\Article{17}
Resumamus ad maiorem illustrationem exemplum art. 13, ubi invenimus
\[
\begin{aligned}
A^{\prime}=A^{\prime\prime\prime}&=2+4R+R^3+2R^4=2R-2R^2-R^3\\
A^{\prime\prime}&=2+R+4R^2+2R^3=-R+2R^2-2R^4
\end{aligned}
\]
Accipiendo pro $R$ valorem $\cos72^{0}+i\sin72^{0}$, erit
\[
\begin{aligned}
A^{\prime}=A^{\prime\prime\prime}&=2\cos72^{0}-3\cos144^{0}+i(2\sin72^{0}-\sin144^{0})\\
A^{\prime\prime}&=-3\cos72^{0}+2\cos144^{0}+i(\sin72^{0}+2\sin144^{0})
\end{aligned}
\]
Determinabuntur itaque anguli $b^{\prime},b^{\prime\prime}$ per aequationes
\[
\begin{aligned}
1)\qquad\sin b^{\prime}&=\frac{2\sin72^{0}-\sin144^{0}}{\surd11}\\
2)\qquad\cos b^{\prime}&=\frac{2\cos72^{0}-3\cos144^{0}}{\surd11}\\
3)\qquad\operatorname{tang}b^{\prime}&=\frac{2\sin72^{0}-\sin144^{0}}{2\cos72^{0}-3\cos144^{0}}\\
4)\qquad\sin b^{\prime\prime}&=\frac{\sin72^{0}+2\sin144^{0}}{\surd11}\\
5)\qquad\cos b^{\prime\prime}&=\frac{-3\cos72^{0}+2\cos144^{0}}{\surd11}\\
6)\qquad\operatorname{tang}b^{\prime\prime}&=\frac{\sin72^{0}+2\sin144^{0}}{-3\cos72^{0}+2\cos144^{0}}
\end{aligned}
\]
Quaelibet aequationum $1,2,3$ sufficit ad determinandum angulum $b^{\prime}$, si quadrans in quo accipiendus est innotuerit; hoc e signis quantitatum $2\sin72^{0}-\sin144^{0}$, $2\cos72^{0}-3\cos144^{0}$ decidi debebit: idem valet de angulo $b^{\prime\prime}$. In casu nostro $b^{\prime}$ accipietur inter $0$ et $90^{0}$, $b^{\prime\prime}$ inter $90^{0}$ et $180^{0}$. Si aequationis $3$ numerator et denominator multiplicantur per $-3\cos72^{0}+2\cos144^{0}$, transibit in hanc

\SourceLeaf{271}%
\[
\operatorname{tang}b^{\prime}=\frac2{31}\{-\sin72^{0}+13\sin144^{0}\}
\]
et perinde ex aequatione $6$, multiplicato numeratore et denominatore per $2\cos72^{0}-3\cos144^{0}$, prodit
\[
\operatorname{tang}b^{\prime\prime}=\frac2{31}\{-13\sin72^{0}-\sin144^{0}\}
\]
Hinc fit in numeris
\[
\begin{aligned}
\operatorname{tang}b^{\prime}&=+0{,}4316226944,\quad\log\operatorname{tang}b^{\prime}=9{,}6351042715\\
&\hspace{1em}b^{\prime}=23^{0}20^{\prime}46^{\prime\prime}04603\\
\operatorname{tang}b^{\prime\prime}&=-0{,}8355819332,\quad\log\operatorname{tang}b^{\prime\prime}=9{,}9219890411\mathrm n\\
&\hspace{1em}b^{\prime\prime}=140^{0}7^{\prime}6^{\prime\prime}52441
\end{aligned}
\]
unde derivatur
\[
5f^{\prime}=186^{0}48^{\prime}38^{\prime\prime}61647,\qquad f^{\prime}=37^{0}21^{\prime}43^{\prime\prime}723294
\]

.Habemus itaque
\[
\begin{aligned}
(2,1)&=-\frac15+\frac{\surd11}5\{2\cos37^{0}21^{\prime}43^{\prime\prime}723294+2\cos51^{0}22^{\prime}41^{\prime\prime}400558\}\\
(2,2)&=-\frac15+\frac{\surd11}5\{2\cos325^{0}21^{\prime}43^{\prime\prime}723294+2\cos267^{0}22^{\prime}41^{\prime\prime}400558\}\\
(2,4)&=-\frac15+\frac{\surd11}5\{2\cos253^{0}21^{\prime}43^{\prime\prime}723294+2\cos123^{0}22^{\prime}41^{\prime\prime}400558\}\\
(2,8)&=-\frac15+\frac{\surd11}5\{2\cos181^{0}21^{\prime}43^{\prime\prime}723294+2\cos339^{0}22^{\prime}41^{\prime\prime}400558\}\\
(2,5)&=-\frac15+\frac{\surd11}5\{2\cos109^{0}21^{\prime}43^{\prime\prime}723294+2\cos195^{0}22^{\prime}41^{\prime\prime}400558\}
\end{aligned}
\]
unde invenitur
\[
\begin{array}{rclcl}
(2,1)&=&+1{,}6825070652&=&2\cos\frac{360^{0}}{11}\\[3pt]
(2,2)&=&+0{,}8308299&=&2\cos\frac{720^{0}}{11}\\[3pt]
(2,4)&=&&=&2\cos\frac{1440^{0}}{11}\\[3pt]
(2,8)&=&&=&2\cos\frac{2880^{0}}{11}\\[3pt]
(2,5)&=&&=&2\cos\frac{1800^{0}}{11}
\end{array}
\]

\Article{18}
Exemplum aliud nobis suppeditabit aequatio $x^{17}-1=0$, quam per aliam methodum iam in \emph{Disquis. Arithm.} pertractaveramus. Statuemus itaque $n=17$, $\beta=8$, $g=3$; hinc respondent
\SourceLeaf{272}%
\[
\begin{array}{r*{16}{@{\;}r}}
\text{numeris}&1\pdot&2\pdot&3\pdot&4\pdot&5\pdot&6\pdot&7\pdot&8\pdot&9\pdot&10\pdot&11\pdot&12\pdot&13\pdot&14\pdot&15\pdot&16\\
\text{indices}&0\pdot&14\pdot&1\pdot&12\pdot&5\pdot&15\pdot&11\pdot&10\pdot&2\pdot&3\pdot&7\pdot&13\pdot&4\pdot&9\pdot&6\pdot&8
\end{array}
\]
Hinc invenimus
\[
\begin{aligned}
A^{\prime}=A^{\prime\prime\prime\prime\prime\prime}&=2R+2R^2+3R^4+4R^5+2R^6+2R^7\\
A^{\prime\prime}=A^{\prime\prime\prime\prime\prime}&=2+3R+R^3+R^4+3R^5+4R^6+R^7\\
A^{\prime\prime\prime}=A^{\prime\prime\prime\prime}&=3+3R+2R^2+3R^3+R^5+2R^6+R^7
\end{aligned}
\]
sive, quum in hoc casu fiat $R^4+1=0$
\[
\begin{aligned}
A^{\prime}=A^{\prime\prime\prime\prime\prime\prime}&=-3-2R-2R^3\\
A^{\prime\prime}=A^{\prime\prime\prime\prime\prime}&=1-4R^2\\
A^{\prime\prime\prime}=A^{\prime\prime\prime\prime}&=3+2R+2R^3
\end{aligned}
\]
Statuendo itaque $R=\cos45^{0}+i\sin45^{0}$ erit
\[
\begin{aligned}
A^{\prime}=A^{\prime\prime\prime\prime\prime\prime}&=-3-2i\surd2,\\
A^{\prime\prime}=A^{\prime\prime\prime\prime\prime}&=1-4i,\\
A^{\prime\prime\prime}=A^{\prime\prime\prime\prime}&=3+2i\surd2
\end{aligned}
\]

Invenientur itaque $b^{\prime},b^{\prime\prime},b^{\prime\prime\prime}$ per aequationes
\[
\begin{aligned}
\sin b^{\prime}&=-\surd\tfrac8{17}&\sin b^{\prime\prime}&=-\surd\tfrac{16}{17}&\sin b^{\prime\prime\prime}&=+\surd\tfrac8{17}\\
\cos b^{\prime}&=-\surd\tfrac9{17}&\cos b^{\prime\prime}&=+\surd\tfrac1{17}&\cos b^{\prime\prime\prime}&=+\surd\tfrac9{17}\\
\operatorname{tang}b^{\prime}&=+\surd\tfrac89&\operatorname{tang}b^{\prime\prime}&=-4&\operatorname{tang}b^{\prime\prime\prime}&=+\surd\tfrac89
\end{aligned}
\]
unde deducimus
\[
b^{\prime}=223^{0}18^{\prime}49^{\prime\prime},\quad b^{\prime\prime}=284^{0}2^{\prime}10,\quad b^{\prime\prime\prime}=43^{0}18^{\prime}49^{\prime\prime}=b^{\prime}-180^{0}
\]
\[
4f^{\prime}=550^{0}39^{\prime}48^{\prime\prime},\qquad f^{\prime}=137^{0}39^{\prime}57^{\prime\prime}
\]
\[
\begin{aligned}
(2,1)&=-\frac18+\frac{\surd17}8\{2\cos137^{0}39^{\prime}57^{\prime\prime}+2\cos52^{0}1^{\prime}5^{\prime\prime}+2\cos265^{0}38^{\prime}52^{\prime\prime}+1\}\\
(2,4)&=-\frac18+\frac{\surd17}8\{2\cos92^{0}39^{\prime}57^{\prime\prime}+2\cos322^{0}1^{\prime}5^{\prime\prime}+2\cos130^{0}38^{\prime}52^{\prime\prime}-1\}\\
(2,9)&=-\frac18+\frac{\surd17}8\{2\cos47^{0}39^{\prime}57^{\prime\prime}+2\cos232^{0}1^{\prime}5^{\prime\prime}+2\cos355^{0}38^{\prime}52^{\prime\prime}+1\}\\
(2,10)&=-\frac18+\frac{\surd17}8\{2\cos2^{0}39^{\prime}57^{\prime\prime}+2\cos142^{0}1^{\prime}5^{\prime\prime}+2\cos220^{0}38^{\prime}52^{\prime\prime}-1\}\\
(2,13)&=-\frac18+\frac{\surd17}8\{2\cos317^{0}39^{\prime}57^{\prime\prime}+2\cos52^{0}1^{\prime}5^{\prime\prime}+2\cos85^{0}38^{\prime}52^{\prime\prime}+1\}\\
(2,5)&=-\frac18+\frac{\surd17}8\{2\cos272^{0}39^{\prime}57^{\prime\prime}+2\cos322^{0}1^{\prime}5^{\prime\prime}+2\cos310^{0}38^{\prime}52^{\prime\prime}-1\}\\
(2,15)&=-\frac18+\frac{\surd17}8\{2\cos227^{0}39^{\prime}57^{\prime\prime}+2\cos232^{0}1^{\prime}5^{\prime\prime}+2\cos175^{0}38^{\prime}52^{\prime\prime}+1\}\\
(2,11)&=-\frac18+\frac{\surd17}8\{2\cos182^{0}39^{\prime}57^{\prime\prime}+2\cos142^{0}1^{\prime}5^{\prime\prime}+2\cos40^{0}38^{\prime}52^{\prime\prime}-1\}
\end{aligned}
\]

\SourceLeaf{273}%
\[
\begin{array}{rclcl}
\frac12(2,1)&=&+0{,}092268&=&\cos\frac4{17}360^{0}\\[3pt]
\frac12(2,3)&=&&=&\cos\frac5{17}360^{0}\\[3pt]
\frac12(2,9)&=&&=&\cos\frac2{17}360^{0}\\[3pt]
\frac12(2,10)&=&&=&\cos\frac6{17}360^{0}\\[3pt]
\frac12(2,13)&=&+0{,}93247&=&\cos\frac1{17}360^{0}\\[3pt]
\frac12(2,5)&=&&=&\cos\frac3{17}360^{0}\\[3pt]
\frac12(2,15)&=&&=&\cos\frac8{17}360^{0}\\[3pt]
\frac12(2,11)&=&&=&\cos\frac7{17}360^{0}
\end{array}
\]
\begin{center}*\qquad\qquad*\\*\end{center}

Ab his disquisitionibus generalioribus supra functiones $[r,R]$, quae theoriam secundam aequationum purarum in art. 360 \emph{Disquiss. Ar.} inchoatam magis illustrant et ampliant, ad casuum quorundam specialium considerationem accuratiorem (puta si pro $\beta$ valores determinati accipiuntur) progredimur; plures hinc investigationes non minus fertiles quam elegantes prodibunt, quarum aliae quidem iam in \emph{Disq. Ar.} (artt.\ .\ .\ .) pertractatae erant (sed per methodum diversam), aliae vero tamquam prorsus novae considerandae sunt. Mirum vero nexum inter hasce disquisitiones Arithmeticamque sublimiorem, quae incrementa maxima hactenusque inexspectata inde capit, in commentatione alia mox publici iuris facienda evolvere nobis reservamus. — Ceterum in tota disquisitione sequente supponemus, pro $r$ accipi radicem \emph{propriam} aequationis $x^n-1=0$, et pro $R$ radicem propriam aequationis $R^\beta-1=0$.

\Article{19}
Initium facimus a valore $\beta=2$, ubi itaque pro $R$ accipiendus est valor $-1$. Functio itaque nostra $[r,R]$ fit
\[
=r-r^g+r^{g^2}-r^{g^3}\dotsfour-r^{g^{n-2}}
\]
habeturque
\[
[r,R]=-[r^g,R]=+[r^{g^2},R]=-[r^{g^3},R]\quad\text{etc.}
\]
et generaliter, designante $\lambda$ integrum quemcunque per $n$ non divisibilem
\SourceLeaf{274}%
\[
\begin{aligned}
[r^\lambda,R]&=+[r,R]\quad\text{si }\lambda\text{ est residuum quadraticum ipsius }n,\\
\relax[r^\lambda,R]&=-[r,R]\quad\text{si }\lambda\text{ est non-residuum quadraticum ipsius }n.
\end{aligned}
\]
Porro patet, si residua quadratica ipsius $n$ inter $1,2,3\dots n-1$ contenta indefinite designentur per $a$, atque non-residua ipsius $n$ inter eosdem limites per $b$, numeros
\[
1,g^2,g^4\dotsfour g^{n-3}
\]
si ad ordinem non respiciatur, congruos esse secundum modulum $n$ numeris $a$, et perinde numeros
\[
g,g^3,g^5\dotsfour g^{n-2}
\]
congruos ipsis $b$, ita ut fiat $[r,R]=\Sigma r^a-\Sigma r^b$.

Quodsi itaque statuimus $\frac{360^{0}}n=\omega$, atque $r=\cos k\omega+i\sin k\omega$, erit $[r,R]=\Sigma\cos ak\omega-\Sigma\cos bk\omega+i\Sigma\sin ak\omega-i\Sigma\sin bk\omega$. Iam per art. 14 quadratum functionis $[r,R]$ erit $=+n$ vel $=-n$, prout $n$ est formae $4z+1$ vel $4z-1$, adeoque in casu priori $[r,R]=\pm\surd n$, in posteriori $[r.R]=\pm i\surd n$; signum vero quantitati radicali praefixum ambiguum manet. Hinc derivantur summationes sequentes

\noindent I.\quad Si $n$ est formae $4z+1$
\[
\begin{aligned}
\Sigma\cos ak\omega-\Sigma\cos bk\omega&=\pm\surd n\\
\Sigma\sin ak\omega-\Sigma\sin bk\omega&=0
\end{aligned}
\]
\noindent II.\quad Si $n$ est formae $4z-1$
\[
\begin{aligned}
\Sigma\cos ak\omega-\Sigma\cos bk\omega&=0\\
\Sigma\sin ak\omega-\Sigma\sin bk\omega&=\pm\surd n
\end{aligned}
\]

Praeterea quum manifesto totus complexus numerorum $a,b$ conveniat cum his $1,2,3\dots n-1$, fit $\Sigma r^a+\Sigma r^b=r+r^2+r^3+\text{etc.}+r^{n-1}=-1$, et proin $\Sigma\cos ak\omega+\Sigma\cos bk\omega=-1$, $\Sigma\sin ak\omega+\Sigma\sin bk\omega=0$. Hinc e summationibus praecedentibus demanant sequentes:

\noindent I.\quad Pro casu priori
\[
\begin{aligned}
\Sigma\cos ak\omega&=-\tfrac12\pm\tfrac12\surd n\\
\Sigma\cos bk\omega&=-\tfrac12\mp\tfrac12\surd n\\
\Sigma\sin ak\omega&=\Sigma\sin bk\omega=0
\end{aligned}
\]

\SourceLeaf{275}%
\noindent II.\quad Pro casu posteriori
\[
\begin{aligned}
\Sigma\cos ak\omega&=\Sigma\cos bk\omega=-\tfrac12\\
\Sigma\sin ak\omega&=\pm\tfrac12\surd n\\
\Sigma\sin bk\omega&=\mp\tfrac12\surd n
\end{aligned}
\]
Hae summationes per methodum haud multum diversam in \emph{Disquiss. Arr.} art. 356 iam sunt erutae; neutra quidem methodus ambiguitatem signi quantitati radicali praefigendi tollere valet, attamen hunc defectum in commentatione peculiari nuper supplevimus, ubi demonstratum est, pro valore $k=1$ signa superiora in omnibus formulis allatis accipi debere.
\BookRule{.3\textwidth}

\par\bigskip
\pdfbookmark[1]{Bemerkungen}{orig-purae-bemerkungen}
\begin{center}\textsc{Bemerkungen.}\end{center}
\begingroup\small
Von der ursprünglichen Fortsetzung dieser Abhandlung von art. 19 an, welche der Behandlung specieller Fälle gewidmet war, sind nur noch einige Artikel vorhanden, die sich mit der quadratischen Gleichung beschäftigen, deren Wurzeln die beiden $\frac{n-1}2$-gliedrigen Perioden sind; das Manuscript bricht im Anfang der Untersuchung ab, durch welche das Vorzeichen der bei der Auflösung derselben auftretenden Quadratwurzel bestimmt werden sollte; aus der Uebereinstimmung dieses noch vorhandenen Anfangs mit der Abhandlung Summatio quarumdam serierum singularium geht hervor, dass der Verfasser seinen Plan änderte, um die eben erwähnte Bestimmung des Vorzeichens zum Gegenstande einer besondern Abhandlung zu machen. Vergleicht man hiermit das Citat im art. 8 (wo im Manuscript statt der zweiten Ausgabe des Werkes von \textsc{Lagrange} durch ein Versehen die dritte angegeben war), so ergibt sich, dass diese Handschrift aus dem Jahre 1808 stammt. Dass aber die Publication des Vorhergehenden nicht aufgegeben war, lehrt ein bei art. 19 offenbar in späterer Zeit eingeschobenes Blatt, auf welchem eine andere Fortsetzung beginnt und bezüglich der Bestimmung des Vorzeichens schon auf die Abhandlung Summatio etc. verwiesen wird. Diese zweite Fortsetzung, welche aber auch bald abbricht, ist hier mitgetheilt. Der Text des durchaus druckfertigen Manuscriptes ist bei der Herausgabe treu beibehalten, nur in art. 16 mussten die Formeln für den zweiten Fall hinzugefügt werden.
\begin{flushright}R. \textsc{Dedekind}.\end{flushright}
\endgroup
\BookRule{.34\textwidth}

\clearpage
\SourceLeaf{276}%
\GaussNewcommand{\BookRunningTitle}{Démonstration de quelques théorèmes}
\pdfbookmark[0]{Démonstration de quelques théorèmes concernants les périodes}{orig-periodes-classes}\hypertarget{orig-periodes-classes}{}\zlabel{orig-periodes-classes}
\begin{center}
\Large\bfseries DÉMONSTRATION DE QUELQUES THÉORÈMES CONCERNANTS\par\medskip
\large LES PÉRIODES DES CLASSES DES FORMES BINAIRES DU SECOND DEGRÉ.
\end{center}
\BookRule{.18\textwidth}

\pdfbookmark[1]{Théorème I}{orig-periodes-theoreme-I}
\textsc{Théorème. I.}\quad\emph{Le nombre des classes (pr. pr.) d’un même déterminant, qui élevées à la dignité $P^{\mathrm{me}}$, $P$ étant ou un nombre premier ou la puissance d’un nombre premier $=p^\pi$, produisent la classe principale $K$, est égal ou à $1$ ou à une puissance de ce même nombre premier $p$.}

\emph{Démonstration.}\quad Soit $(\mathfrak Q)$ le groupe entier de toutes les classes en question et $n$ leur nombre. Puisque la classe principale $K$ est nécessairement contenue dans $(\mathfrak Q)$, le théorème est évident, si elle y est la seule. Mais s’il y en a d’autres, le nombre des classes contenues dans la période de chacune sera une puissance de $p$; soit une d’elles $A$, et supposons que sa période $(\mathfrak A)$ contienne $p^\alpha$ classes, qui seront toutes comprises dans $(\mathfrak Q)$. Or si les classes de cette période $(\mathfrak A)$ épuisent $(\mathfrak Q)$, on aura $p^\alpha=n$, et le théorème sera démontré; sinon, soit $B$ une classe quelconque de $(\mathfrak Q)$ non contenue dans $(\mathfrak A)$, et supposons que sa période soit développée jusqu’à ce qu’on y parvienne à une classe $bB$, qui soit en même temps parmi les classes de $(\mathfrak A)$, ce qui doit nécessairement arriver, parceque du moins la classe principale est commune à cette période et à $(\mathfrak A)$. Or supposant que $bB$ soit la \emph{première} classe dans la période de $B$ commune à $(\mathfrak A)$, ou $b$ le plus petit possible, je dis

$1^{\circ}$.\quad Que $b$ sera une puissance de $p$. Car il est évident qu’en faisant $b=p^\beta h$, $bB=iA$ et $hk\equiv1\pmod{p^\pi}$ (ce qui se pourra) on aura $kbB=p^\beta hkB=p^\beta B=ikA$,
\SourceLeaf{277}%
c’est à dire que $p^\beta B$ sera aussi parmi les classes de $(\mathfrak A)$, d’où il s’ensuit que $h=1$ et $b=p^{\varbeta}$.

$2^{\circ}$.\quad Qu’en désignant les classes $K,B,2B\dotsfour(b-1)B$ par $(\mathfrak B)$, toutes les compositions d’une classe de $(\mathfrak A)$ avec une classe de $(\mathfrak B)$ donneront $p^{\alpha+\varbeta}$ classes différentes. Car en supposant $mA+nB=m^{\prime}A+n^{\prime}B$ et $n=n^{\prime}$, on aura nécessairement $m=m^{\prime}$; si $n>n^{\prime}$, on aura $(n-n^{\prime})B=(m^{\prime}-m)A$, ce qui est impossible, si l’on n’a pas $n=n^{\prime}$.

$3^{\circ}$.\quad Que ces $p^{\alpha+\varbeta}$ classes différentes seront comprises sous $(\mathfrak Q)$, ce qui est évident.

Or, si ces $p^{\alpha+\varbeta}$ classes épuisent $(\mathfrak Q)$, le théorème est démontré; sinon, on choisira nne autre classe de $(\mathfrak Q)$ non contenue parmi celles-là, savoir $C$; on continuera sa période jusqu’à ce qu’on y parvienne à une classe déjà comprise sous les classes composées de $(\mathfrak A)$ et $(\mathfrak B)$. Par un raisonnement semblable au précédent\textsuperscript{'} on démontrera, que l’exposant de cette classe doit être une puissance de $p$, $=p^\gamma$, et que la composition des $p^\gamma$ classes premières de la période de $C$ avec les $p^{\alpha+\beta}$ classes déjà trouvées donnera $p^{\alpha+\beta+\gamma}$ classes différentes toutes comprises dans $(\mathfrak Q)$. Si ces classes n’épuisent pas encore $(\mathfrak Q)$, on traitera de la même manière une quatrième classe $D$ etc., et il est évident que $(\mathfrak Q)$ étant formé d’un nombre fini de classes, ces opérations finiront aussi et qu’on aura $n$ égal à une puissance de $p$.\quad C. Q. F. D.

\par\bigskip
\pdfbookmark[1]{Théorème II}{orig-periodes-theoreme-II}
\textsc{Théorème. II.}\quad\emph{Le nombre de toutes les classes du genre principal étant exprimé par $a^\alpha b^\beta c^\gamma$ etc., $a,b,c$, dénotant des nombres premiers différents, il y aura dans ce genre $a^\alpha,b^{\varbeta},c^\gamma$ etc. classes, qui étant élevées à la dignité $a^\alpha,b^{\varbeta},c^\gamma$ etc. resp. produisent la classe principale.}

\emph{Démonstration}\quad Soient $A,A^{\prime},A^{\prime\prime}$ etc. toutes les classes qui élevées à la dignité $a^\alpha$ produisent $K$ et $(\mathfrak A)$ leur totalité; de même $B,B^{\prime},B^{\prime\prime}$ etc. $(\mathfrak B)$, $C,C^{\prime},C^{\prime\prime}$, $(\mathfrak C)$ etc. etc. Je dis que de la composition de toutes les classes de $(\mathfrak A)$ avec toutes les classes de $(\mathfrak B)$ avec toutes les classes de $(\mathfrak C)$ etc. il proviendra des classes différentes entre elles. Car si $A+B+C\dots=A^{\prime}+B^{\prime}+C^{\prime}\dots$ etc., on aura, en faisant $A-A^{\prime}=A^{\prime\prime}$, $B-B^{\prime}=B^{\prime\prime}$ etc.,
\[
A^{\prime\prime}+B^{\prime\prime}+C^{\prime\prime}\text{ etc.}=K
\]
donc élevant à la dignité $b^\beta c^\gamma$ etc., $(b^\beta c^\gamma\dots)A^{\prime\prime}=K$, d’où il s’ensuit facilement
\SourceLeaf{278}%
$A^{\prime\prime}=K$ et $A=A^{\prime}$ et de la même manière on aura $B=B^{\prime}$, $C=C^{\prime}$ etc. Soit la totalité de ces classes $=(S)$. De plus il est clair que toutes ces classes seront du genre principal. Enfin il ne peut exister aucune classe dans le genre principal qui ne soit comprise sous $(S)$. Soit\ .\ .\ .
\BookRule{.34\textwidth}

\par\bigskip
\pdfbookmark[1]{Bemerkung}{orig-periodes-bemerkung}
\begin{center}\textsc{Bemerkung.}\end{center}
\begingroup\small
Dieses im Jahre 1801 geschriebene Fragment bezieht sich auf Disq. Arithm. art. 306, \textsc{ix}. Das Wort \emph{dignité} wird hier in einem sonst nicht üblichen Sinne gebraucht.
\begin{flushright}\textsc{Stern}.\end{flushright}
\endgroup
\BookRule{.34\textwidth}

\clearpage
\SourceLeaf{279}%
\GaussNewcommand{\BookRunningTitle}{De nexu inter multitudinem classium}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{orig-nexus-prior-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\pdfbookmark[0]{De nexu inter multitudinem classium. I}{orig-nexus-prior}\hypertarget{orig-nexus-prior}{}\zlabel{orig-nexus-prior}
\begin{center}
[I.]\par\medskip
\Large\bfseries DE NEXU INTER MULTITUDINEM CLASSIUM, IN QUAS FORMAE BINARIAE SECUNDI GRADUS DISTRIBUUNTUR, EARUMQUE DETERMINANTEM.\par\medskip
\normalsize COMMENTATIO PRIOR\par\medskip
SOCIETATI REGIAE EXHIBITA 1834\ .\ .\ .\ .
\end{center}
\BookRule{.18\textwidth}

\Article{1}
Triginta tres iam elapsi sunt anni, ex quo principia nexus mirabilis, cui haec commentatio dicata est, deteximus, uti iam in fine \emph{Disquisitionum Arithmeticarum} annunciatum est. Sed aliae occupationes ab hac scrutatione per longum tempus detraxerant, donec recentiori tempore ad eam reverti et per novas curas eam ampliare contigit. Attamen quum haec nova Arithmeticae Sublimioris pars limites unius commentationis excedat, haecce prior formis determinantium negativorum dicata erit: formae vero determinantium positivorum, quae tractationem prorsus peculiarem requirunt, commentationi alteri reservatae manere debebunt.

\Article{2}
Basis totius argumenti est disquisitio peculiaris circa multitudinem omnium combinationum valorum integrorum, quos duo numeri integri indefiniti $x,y$ intra ambitum praescriptum accipiunt. Manifesto hoc problema etiam sub aspectu geometrico exhiberi potest, ut eruatur multitudo \emph{numerorum complexorum}, quorum repraesentatio intra figuram praescriptam cadit. Indoles figurae ex indole lineae quae eam circumdat, adeoque pendebit vel ab unica aequatione inter coordinatas $x,y$ (quoties peripheria est curva in se rediens) vel a pluribus huiusmodi 
\SourceLeaf{280}%
aequationibus (quoties .constat e pluribus partibus curvis seu rectis), pendebitque ab arbitrio nostro, utrum puncta numeris integris complexis respondentia, si quae forte in ipsa peripheria sint, multitudini annumerare velimus an inde excludere.

In repraesentatione analytica problematis conditiones illius limitationis semper ita exhiberi poterunt, ut functio data variabilium $x,y$ vel una vel plures $P,Q,R$ etc. nancisci debeant valores positivos, vel non-negativos (prout valor $0$ vel excluditur vel admittitur).

Ita e. g. si figura praescripta est circulus, cuius radius $=\surd A$, dum centrum cadit in punctum numero complexo integro respondens, conditio analytica erit, ut $A-xx-yy$ non sit negativus, siquidem, quod semper supponemus, puncta in ipsa peripheria sita retinere placet. Si figura est triangulum, tres functiones lineares $ax+by+c$, $a^{\prime}x+b^{\prime}y+c^{\prime}$, $a^{\prime\prime}x+b^{\prime\prime}y+c^{\prime\prime}$ valores non-negativos habere debent, similiterque in aliis casibus.

\Article{3}
Solutio problematis \emph{exacta}, generaliter loquendo, ita procedere debet, ut primo e natura conditionum variabilis altera e. g. $x$ intra limites coërceatur, inter quos valores singuli integri deinceps percurrant, et quot valores integri alterius $y$ singulis respondeant, eruere oportet, quorum multitudines dein in summam colligi debent. In casibus specialibus plerumque aderunt artificia specialia ad laborem abbreviandum.

E. g. si figura, ut supra, est circulus, cuius radius $=\surd A$, sit $r$ integer proxime minor quam $\surd A$, vel ipse $\surd A$, si $A$ est quadratum. Perinde sint $r^{\prime},r^{\prime\prime},r^{\prime\prime\prime}$ etc. $r^{(r)}$ integri proxime minores quam $\surd(A-1)$, $\surd(A-4)$, $\surd(A-9)$ etc. usque ad $\surd(A-rr)$. Tunc multitudo quaesita erit
\[
\begin{aligned}
&=2r+1+2(2r^{\prime}+1)+2(2r^{\prime\prime}+1)+2(2r^{\prime\prime\prime}+1)+\text{etc.}\\
&=1+4r+4r^{\prime}+4r^{\prime\prime}+4r^{\prime\prime\prime}+\text{etc.}+4r^{(r)}
\end{aligned}
\]

Brevior erit in hoc exemplo methodus sequens. Sit $q$ integer proxime minor quam $\surd\tfrac12 A$ (vel huic aequalis, quoties est integer), atque $r^{(q+1)}$, $r^{(q+2)}$, $r^{(q+3)}$ etc. integri proxime minores quam $\surd(A-(q+1)^2)$, $\surd(A-(q+2)^2)$, $\surd(A-(q+3)^2)$ etc. usque ad $\surd(A-rr)$. Tunc erit multitudo quaesita
\[
=4qq+1+4r+8(r^{(q+1)}+r^{(q+2)}+r^{(q+3)}+\text{etc.}+r^{(r)})
\]

\SourceLeaf{281}%
Per hanc formulam eruta est multitudo
\[
\begin{array}{r|r||r|r||r|r}
A&&A&&A&\\\hline
100&317&1000&3149&10000&31417\\
200&633&2000&6293&20000&62845\\
300&949&3000&9425&30000&94237\\
400&1257&4000&12581&40000&125629\\
500&1581&5000&15705&50000&157093\\
600&1885&6000&18853&60000&188453\\
700&2209&7000&21993&70000&219901\\
800&2521&8000&25137&80000&251305\\
900&2821&9000&28269&90000&282697\\
1000&3149&10000&31417&100000&314197
\end{array}
\]

\Article{4}
Ad propositum nostrum non requiritur determinatio exacta, sed potius indagatio expressionis, quae ad multitudinem exactam quam prope velis accedere potest, dum limites in infinitum ampliantur. Sed ante omnia quum haec aliquid vagi involvant, rem exactius explicare oportet.

Supponemus itaque, functiones $P,Q,R$ etc. praeter variabiles $x,y$ implicare elementum constans $k$, ita ut singulae $P,Q,R$ etc. sint functiones homogeneae trium quantitatum $x,y,k$. Hoc pacto figura per aequationes $P=0,Q=0,R=0$ etc. determinata pendebit a $k$, ita ut valoribus diversis ipsius $k$ respondeant figurae similes et respectu initii coordinatarum similiter positae, dimensionesque lineares similes valoribus ipsius $k$, areae valoribus ipsius $kk$ proportionales erunt. Denotetur iam multitudo punctorum intra figuram per $M$, area per $V$, patetque $M$ et $V$, crescente $k$, crescere debere; crescente vero $k$ in infinitum, $M$ et $V$ ad rationem aequalitatis quam proxime velis accedent, vel si elementarem claritatem postulas, proposita quantitate quantumvis parva $\lambda$, semper assignari poterit terminus talis, ut pro quolibet valore ipsius $k$ hunc terminum superante certo $\frac MV$ iacere debeat inter $1-\lambda$ et $1+\lambda$. Secundum morem suetum hoc ita indicare licet: fieri $M=V$ pro valore infinito ipsius $k$.

In exemplo nostro conditio requisita locum tenet, statuendo $k=\surd A$, curvaque fit circulus, cuius area $=\pi A$, denotante $\pi$ semicircumferentiam circuli pro radio $=1$. Numeri supra traditi convergentiam luculenter addigitant.

\SourceLeaf{282}%
Ceterum si operae pretium esset, facile demonstrationem illius theorematis antiquo rigore absolvere possemus, quam tamen hocce quidem loco supprimere maluimus ad difficiliora properantes.

\Article{5}
In hacce commentatione limes per \emph{unicam} aequationem talem exprimetur $axx+2bxy+cyy=A$, ita quidem ut $a,b,c$ sint integri, atque $bb-ac$ numerus negativus quem statuemus $=-D$. Manifesto curva figuram definiens erit ellipsis, patetque facile, quadrata semiaxium esse radices aequationis
\[
(ac-bb)qq-(a+c)Aq+AA=0\quad\text{sive}\quad
=A\left(\frac{a+c\pm\surd(4bb+(a-c)^2)}{2(ac-bb)}\right)
\]

Productum harum radicum fit $\frac{AA}{ac-bb}=\frac{AA}D$, proin area ellipsis $=\frac{\pi A}{\surd D}$. Hinc itaque colligitur, multitudinem omnium combinationum valorum integrorum ipsarum $x,y$, pro quibus $axx+2bxy+cyy$ valorem $A$ non superet, crescente $A$ continuo magis appropinquare ad $\frac{\pi A}{\surd D}$, et pro $A$ infinito huic valorem aequalem statui debere. Ceterum manifestum est, hocce respectu nihil interesse, utrum combinatio $x=0,y=0$ reliquis annumeretur, an inde excludatur. Hoc itaque modo multitudo quaesita (in ratione posteriori) nihil aliud est, nisi aggregatum multitudinum repraesentationum singulorum numerorum $1,2,3\ldots A$ per formam binariam secundi gradus $axx+2bxy+cyy$; et quum inter illos numeros alii omnino per hanc formam repraesentari nequeant, alii plures, alii pauciores repraesentationes admittant, quantitas $\frac\pi{\surd D}$ consideranda erit tamquam valor medius multitudinis repraesentationum numeri positivi indefiniti per formam quamlibet, cuius determinans $=-D$.

\Article{6}
Antequam quae hinc sequantur generaliter perscrutemur, ut modus argumentationis facilius penetrari possit, casus quosdam singulares evolvere visum est. Resumamus itaque primo formam $xx+yy$, pro qua itaque multitudo repraesentationum numeri indefiniti valorem medium $=\pi$ nanciscitur. Multitudo vero repraesentationum actualium numeri dati haud difficile e principiis generalibus in Disquisitionibus Arithmeticis stabilitis determinatur. Designemus per $fA$ multitudinem repraesentationum numeri $A$, quae erit $=4$, si $A=1$ vel $2$ vel potestas binarii; $=8$, si $A$ est numerus primus formae $4n+1$, vel productum
\SourceLeaf{283}%
talis numeri primi in potestatem binarii; $=0$, si $A$ est numerus primus formae $4n+3$, vel per talem numerum primum divisibilis, neque vero per ipsius quadratum; denique \emph{generaliter}
\[
\begin{aligned}
\text{vel}\quad&=4(\alpha+1)(\beta+1)(\gamma+1)\ldots\\
\text{vel}\quad&=0
\end{aligned}
\]
prout, reducto numero $A$ ad formam $2^\mu Sa^\alpha b^\beta c^\gamma\ldots$, designantibus $a,b,c$ etc. numeros primos inaequales formae $4n+1$, $S$ autem productum e numeris primis formae $4n+3$, si qui inter factores numeri $A$ semel pluriesve occurrunt, numerus $S$ est vel quadratum vel non quadratum. Patet itaque, $fA$ unice pendere a modo, quo numeri primi $3,5,7,11,13$ etc. inter factores numeri $A$ reperiuntur, ita ut generaliter statuere oporteat
\[
fA=4(3)\pdot(5)\pdot(7)\pdot(11)\pdot(13)\dotsfour
\]
si valores characterum $(3),(5),(7)$ etc. ita acceptos supponimus, ut denotante $p$ numerum primum sit

\begin{description}
\item[primo] $(p)=1$, si $p$ ipsum $A$ non metitur
\item[secundo] $(p)=\alpha+1$, si $p$ est formae $4n+1$, atque $p^\alpha$ potestas summa ipsum $A$ metiens
\item[tertio] $(p)=0$, si $p$ est formae $4n+3$, atque exponens potestatis altissimae ipsius $p$ ipsum $A$ metientis est impar: denique
\item[quarto] $(p)=1$, si $p$ est formae $4n+3$, atque exponens potestatis summae ipsius $p$ ipsum $A$ metientis est par.
\end{description}
Manifesto casus primus sub secundo et quarto continetur.

Hoc itaque modo termini progressionis $f1,f2,f3,f4$ etc. valde irregulariter procedunt, etiamsi quo maior multitudo sumatur, eo accuratius valor medius $=\pi$ inde surgere debeat. Aggregatum $f1+f2+f3+\ldots+fA$ denotabimus per $FA$.

\Article{7}
Statuamus iam generaliter $fm+f3m=f^{\prime}m$, perspicieturque facile, fieri
\[
f^{\prime}A=4(5)\pdot(7)\pdot(11)\pdot(13)\ldots
\]
\SourceLeaf{284}%
i. e. $f^{\prime}A$ a relatione ipsius $A$ ad divisorem $3$ erit independens, unde seriei $f^{\prime}1,f^{\prime}2,f^{\prime}3,f^{\prime}4,f^{\prime}5,f^{\prime}6$ etc. irregularitas tum serius incipiet tum longe minor erit. Porro si statuimus
\[
f^{\prime}1+f^{\prime}2+f^{\prime}3+f^{\prime}4+\text{etc.}+f^{\prime}m=F^{\prime}m
\]
erit
\[
\begin{aligned}
F^{\prime}3A&=F3A+f3+f6+f9+\ldots+f9A\\
&=F3A+FA
\end{aligned}
\]
Hinc facile concluditur crescente $A$ in infinitum, statui debere
\[
F^{\prime}3A=4\pi A
\]
sive valorem medium terminorum seriei $f^{\prime}1,f^{\prime}2,f^{\prime}3,f^{\prime}4$ etc. esse
\[
=\tfrac43\pi
\]

Simili modo statuendo generaliter $-f^{\prime}m+f^{\prime}5m=f^{\prime\prime}m$, fiet
\[
f^{\prime\prime}A=4(7)(11)(13)\ldots
\]
sive e serie nova $f^{\prime\prime}1,f^{\prime\prime}2$ etc. abeunt vacillationes a relatione ad numerum $5$ pendentes. Statuendoque aggregatum
\[
f^{\prime\prime}1+f^{\prime\prime}2+f^{\prime\prime}3+\ldots+f^{\prime\prime}m=F^{\prime\prime}m
\]
fiet
\[
F^{\prime\prime}5m=-F^{\prime}m+F^{\prime}5m
\]
unde concluditur crescente $m$ in infinitum, statui debere
\[
F^{\prime\prime}5m=\tfrac43\pi\pdot4m
\]
sive valorem medium terminorum seriei esse $=\tfrac43\pdot\tfrac45\pi$.

Si eodem modo ulterius procedimus, progressiones novas formando, dum deinceps factores $(7),(11),(13),(17)$ etc. tollimus, hae continuo magis ad invariabilitatem appropinquabunt, valoresque medii deinceps novos factores $\tfrac87,\tfrac{12}{11},\tfrac{12}{13},\tfrac{16}{17},\tfrac{20}{19}$ etc. nanciscentur, ubi denominatores erunt numeri primi serie naturali, numeratores vero unitate vel maiores vel minores, prout illi sunt formae $4n-1$, vel ${}^{.}4n+1$. Quare quum hoc processu in infinitum continuato valor 
\SourceLeaf{285}%
constans $4$ valori medio continuo propior fieri debeat, habemus
\[
4=\pi\pdot\tfrac43\pdot\tfrac45\pdot\tfrac87\pdot\tfrac{12}{11}\pdot\tfrac{12}{13}\ldots\text{ in inf.}
\]
sive
\[
\pi=4\pdot\frac3{3+1}\pdot\frac5{5-1}\pdot\frac7{7+1}\pdot\frac{11}{11+1}\pdot\frac{13}{13-1}\ldots
\]
Si singulae fractiones evolvuntur in series infinitas
\[
\begin{aligned}
\frac3{3+1}&=1-\frac13+\frac19-\frac1{27}+\ldots\\
\frac5{5-1}&=1+\frac15+\frac1{25}+\frac1{125}+\ldots\\
\frac7{7+1}&=1-\frac17+\frac1{49}-\frac1{343}+\ldots\\
&\text{etc.}
\end{aligned}
\]
productum facile evolvitur in
\[
1-\tfrac13+\tfrac15-\tfrac17+\tfrac19-\tfrac1{11}+\tfrac1{13}\dotsfour
\]
cuius seriei summam esse $=\tfrac14\pi$ vulgo notum est. Revera via inversa olim iam hinc aequalitas inter $\tfrac14\pi$ et productum infinitum $\tfrac43\pdot\tfrac45\pdot\tfrac87\ldotp\ldotp$ ab ill. \textsc{Euler} erutum fuerat (\emph{Introd. in analys. inf.} T. I. Cap. xv. art. 285).

\Article{8}
Consideremus secundo loco formam $xx+2yy$, pro qua multitudo repraesentationum numeri indefiniti valorem medium $=\frac\pi{\surd2}$ habebit. Designando per $fA$ multitudinem repraesentationum numeri dati $A$ per istam formam, haec erit $=2$ pro $A=1$ vel $A=2$, vel quoties $A$ est potestas binarii; porro $fA=4$, quoties $A$ est aliquis e serie numerorum primorum, quorum residuum quadraticum est $-2$, sive qui sunt formae $8k+1,8k+3$, puta $A=3,11,17,19,41,43$ etc.; denique $fA=0$, quoties $A$ est numerus primus, cuius non-residuum quadraticum est $-2$, puta e serie $5,7,13,23,29,31$ etc. sive vel formae $8k+5$, vel formae $8k+7$. Generaliter vero statui debet
\[
\begin{aligned}
\text{vel}\quad fA&=2(\alpha+1)(\beta+1)(\gamma+1)\ldots\\
\text{vel}\quad fA&=0
\end{aligned}
\]
prout reducto numero $A$ ad formam $2^\mu Sa^\alpha b^\beta c^\gamma\ldots$, designantibus $a,b,c$ etc. numeros primos inaequales formae $8k+1,8k+3$, contra $S$ productum e 

\SourceLeaf{286}%
numeris reliquis (formae $8k+5,8k+7$), si qui inter factores numeri $A$ habentur, prout $S$ est quadratum vel non quadratum. Hinc per ratiocinia prorsus similia ut in art. praec. a serie $f1,f2,f3,f4,f5$ etc., puta $2,2,4,2,0,2$ etc. deinceps ad alias continuo longius \emph{constantes} progrediemur, quarum valores \emph{medii} sint deinceps $\frac\pi{\surd2}$, $\frac\pi{\surd2}\pdot\frac23$, $\frac\pi{\surd2}\pdot\frac23\pdot\frac65$, $\frac\pi{\surd2}\pdot\frac23\pdot\frac65\pdot\frac87$ etc.; progrediemur ita, ut deducamur ad aequationem
\[
2=\frac\pi{\surd2}\pdot\frac23\pdot\frac65\pdot\frac87\pdot\frac{10}{11}\pdot\frac{14}{13}\pdot\frac{16}{17}\pdot\frac{18}{19}\ldots
\]
ubi denominatores constituunt seriem naturalem numerorum primorum, numeratores vero unitate minores sunt, quoties denominatores sunt formae $8k+1$, vel $8k+3$, contra unitate maiores, quoties denominatores sunt formae $8k+5$ vel $8k+7$.
\BookRule{.30\textwidth}

\clearpage
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{orig-nexus-second-prior-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\pdfbookmark[0]{De nexu inter multitudinem classium. II}{orig-nexus-second-prior}\hypertarget{orig-nexus-second-prior}{}\zlabel{orig-nexus-second-prior}
\begin{center}
[II.]\par\medskip
\Large\bfseries DE NEXU INTER MULTITUDINEM CLASSIUM, IN QUAS FORMAE BINARIAE SECUNDI GRADUS DISTRIBUUNTUR, EARUMQUE DETERMINANTEM.\par\medskip
\normalsize COMMENTATIO PRIOR\par\medskip
SOCIETATI REGIAE EXHIBITA 1837\ .\ .\ .
\end{center}
\BookRule{.18\textwidth}

\Article{1}
Triginta sex elapsi sunt anni, ex quo principia nexus mirabilis in hac commentatione tractandi detecta sunt, uti iam in fine \emph{Disquisitionum arithmeticarum} annuntiatum est. Sed aliae occupationes per longum tempus ab hac scrutatione detraxerant, donec recentiori tempore ad eam reverti et per novas curas eam ampliare contigerit. Attamen quum ambitus huius novae Arithmeticae Sublimioris partis limites unius commentationis transgrediatur, haecce prior formis determinantium negativorum dicata erit: formae autem determinantium positivorum, quae tractationem prorsus peculiarem requirunt, commentationi alteri reservatae manebunt.

\SourceLeaf{287}%
\Article{2}
Ad propositum nostrum opus erit theoremate per se quidem arithmetico, cuius tamen indolem commodius et clarius per considerationes in forma geometrica exhibendas ob oculos ponere licet.

Proposita in plano indefinito figura per lineam qualemcunque terminata, illius area approximative assignari poterit, si plano in quadrata dispertito multitudo tum eorum quae integra sunt intra figuram, tum eorum quae ambitus figurae secat, numeretur, manifestoque area iusto minor vel maior prodibit, prout quadrata posteriora vel omittuntur vel prioribus adnumerantur: si vero quadrata posteriora in limine sita, ad normam qualiscunque principii, partim excludere partim adnumerare placuerit, error modo positivus modo negativus esse poterit, necessario tamen minor quam aggregatum cunctorum quadratorum in limine. Quo minora quadrata accipiantur, eo exactius hoc modo area determinabitur, talemque approximationem in infinitum producere sive quadrata tam parva accipere licebit, ut error quavis quantitate data minor evadat. Quod quamquam iam per se evidens esse videatur, tamen demonstratione rigorosa munire non aspernabimur.

Bina quadrata vel unum punctum angulare, vel duo, vel nullum commune habere possunt; in casu primo et secundo contigua, in tertio disiuncta dicentur. Manifesto quadrata, quae omnia inter se contigua sint, quaterna tantum exstant, adeoque inter quina quadrata diversa duo ad minimum disiuncta inveniri debent. Iam quum distantia inter duo puncta in quadratis disiunctis sita nequeat esse minor quam latus quadratorum, quod per $a$ designabimus, patet, si punctum a quocunque alicuius quadrati loco profectum deinceps quadratum secundum, tertium, quartum traiecerit, tandem ad quintum pervenerit, longitudinem viae certe non esse minorem quam $a$. Et quum simili ratione si linea continuo alia quadrata permeat, pars inter quadratum quintum et nonum, nec non inter nonum et decimum tertium etc. non possit esse minor quam $a$, facile colligimus, lineam quamcunque in se ipsam redeuntem, quae omnino $n$ quadrata diversa attigerit, certo non posse esse minorem quam $\frac{(n-4)a}4$. Vice versa itaque linea clausa, cuius longitudo est $=l$, certo plura quam $4+\frac{4l}a$ quadrata diversa attigisse non potest. Quorum area $=4aa+4al$ quum decrescente $a$ in infinitum quavis quantitate data minor fieri possit, idem a potiori valebit de errore quadraturae de qua supra diximus.

\SourceLeaf{288}%
\Article{3}
Principium admissionis vel exclusionis quadratorum in limite figurae positorum multis modis diversis condi posset: simplicissimum tamen videtur, tantummodo situm centri cuiusque quadrati respicere, ita ut admittantur quadrata, quorum centra sunt intra figuram, excludantur ea, quorum centra sunt extra figuram, denique arbitrio relinquatur, utrum centra, quae forte in peripheria ipsa sunt, interioribus vel exterioribus adnumerare malimus. Loco centrorum etiam quaevis alia puncta in singulis quadratis similiter sita adoptare possemus.

Hoc pacto res eo redit, ut in plano puncta aequidistantia et in rectis aequidistantibus ita disseminata concipiamus, ut quadrata offerant: quo facto per theorema art. praec. affirmare possumus, multitudinem punctorum in figura contentorum in quadratum distantiae binorum punctorum proximorum multiplicatam areae figurae quam prope velis aequalem evadere, si modo distantia ista satis parva accipiatur, sive ad instar vulgaris loquendi modi, productum illud aream exhibere, si distantia sit infinite parva.

\Article{4}
Curva per aequationem inter coordinatas orthogonales $p,q$ hancce
\[
app+2bpq+cqq=1
\]
expressa, est sectio conica, et quidem ellipsis, si $a,c$ atque $ac-bb$ sunt quantitates positivae: area hac ellipsi circumscripta invenitur $\pdot=\frac\pi{\surd(ac-bb)}$. Valor quantitatis $app+2bpq+cqq$ extra ellipsem ubique fit maior quam $1$, intra ellipsem minor quam $1$, negativus nullibi.

Concipiatur .systema punctorum per planum, in quo ellipsis sita est, ita disseminatorum, ut forment quadrata, quorum latera $=\lambda$ axibus coordinatarum sint parallela, ubi nihil refert, utrum initium coordinatarum sive centrum ellipsis cum aliquo horum punctorum coincidat necne. Sit multitudo punctorum intra ellipsem, adnumeratis si quae sunt in ipsa peripheria, $=m$, eritque per theorema art. praec. $\frac\pi{\surd(ac-bb)}$ limes quantitatis $m\lambda\lambda$, ad quem quam prope velis accedit, decrescente $\lambda$ in infinitum.

Si initium coordinatarum cum aliquo systematis puncto coincidere supponimus, statuendo $p=\lambda x,q=\lambda y$, manifesto pro singulis punctis systematis $x$ et $y$ erunt numeri integri, et vice versa quaevis combinatio valorum integrorum
\SourceLeaf{289}%
quantitatum $x,y$ respondebit alicui systematis puncto. Hinc numerus $m$ nihil aliud est, nisi multitudo omnium combinationum valorum integrorum quantitatum $x,y$, pro quibus $F$ non fit maior quam $M$, si brevitatis caussa functionem, seu formam secundi ordinis $axx+2bxy+cyy$ per $F$, atque quantitatem $\frac1{\lambda\lambda}$ per $M$ denotamus. Determinans huius formae est $bb-ac$, pro quo scribemus $-D$. Hoc pacto theorema nostrum iam ita enunciandum erit.

\textsc{Theorema I.}\quad\emph{Multitudo $m$ omnium combinationum valorum integrorum indeterminatarum $x,y$, pro quibus valor formae determinantis negativi $-D$ limitem $M$ non egreditur, fit $=\frac{\pi M}{\surd D}$, proxime quidem, sed approximatione in infinitum crescente, dum $M$ crescit in infinitum. Vix erit monendum, approximationem infinitam hic (et perinde in sequentibus) non ita intelligendam, ac si differentia inter $\frac{\pi M}{\surd D}$ et $m$ ipsa in infinitum decrescat, sed ratio inter has quantitates ad aequalitatem in infinitum appropinquabit, sive $\frac{\pi M}{m\surd D}-1$ in infinitum decrescet.}

\Article{5}
Ad dinumerationem reapse efficiendam ita procedi potest, ut pro singulis valoribus integris ipsius $x$ inter limites $-\surd\frac{cM}D$ atque $+\surd\frac{cM}D$ sitis bini valores ipsius $y$ aequationi $F=M$ respondentes computentur, unde multitudo integrorum inter hos iacentium sponte habetur. Quum haec multitudo eadem sit pro valoribus oppositis ipsius $x$, laboris dimidia fere parte liberamur. Res ita quoque perfici potest, ut valores ipsius $x$ dinumerentur singulis valoribus ipsius $y$ inter limites $-\surd\frac{aM}D$ atque $+\surd\frac{aM}D$ respondentes. Per combinationem idoneam utriusque methodi labor amplius sublevari potest, quod tamen fusius hic non exsequimur: sufficiat de casu simplicissimo quaedam adiungere.

Sit forma $F=xx+yy$, sive curva circulus, designentque $r,r^{\prime},r^{\prime\prime},r^{\prime\prime\prime}\ldots r^{(r)}$ numeros integros proxime minores quam
\[
\surd M,\quad\surd(M-1),\quad\surd(M-4),\quad\surd(M-9)\ldots\surd(M-rr)
\]
vel si quae inter has quantitates sunt integri, hos ipsos. Tunc erit multitudo quaesita
\[
\begin{aligned}
m&=2r+1+2(2r^{\prime}+1)+2(2r^{\prime\prime}+1)+2(2r^{\prime\prime\prime}+1)+\text{etc.}+2(2r^{(r)}+1)\\
&=1+4r+4r^{\prime}+4r^{\prime\prime}+4r^{\prime\prime\prime}+\text{etc.}+4r^{(r)}
\end{aligned}
\]

Expeditius autem idem assequimur, denotando per $q$ integrum proxime
\SourceLeaf{290}%
minorem quam $\surd\tfrac12 M$ (vel hanc quantitatem ipsam, si fit numerus integer) adiumento formulae
\[
m=4qq+1+4r+8(r^{(q+1)}+r^{(q+2)}+r^{(q+3)}+\text{etc.}+r^{(r)})
\]
Hoc modo eruta sunt sequentia.
\[
\begin{array}{r|r||r|r||r|r}
M&m&M&m&M&m\\\hline
100&317&1000&3149&10000&31417\\
200&633&2000&6293&20000&62845\\
300&949&3000&9425&30000&94237\\
400&1257&4000&12581&40000&125629\\
500&1581&5000&15705&50000&157093\\
600&1885&6000&18853&60000&188453\\
700&2209&7000&21993&70000&219901\\
800&2521&8000&25137&80000&251305\\
900&2821&9000&28269&90000&282697\\
1000&3149&10000&31417&100000&314197
\end{array}
\]

\Article{6}
Theoremati art. 4 maiorem generalitatem conciliamus sequenti modo.

\textsc{Theorema II.}\quad\emph{Si non omnes combinationes valorum integrorum quantitatum $x,y$ pro quibus $F$ non egreditur valorem $M$, colligendae sunt, sed tantummodo per saltus, puta eae, ubi $x$ congruus est numero dato $G$ secundum modulum datum $g$, atque $y$ congruus numero dato $H$ secundum modulum datum $h$, harum combinationum multitudo $m^{\prime}$ exprimetur proxime per $\frac{\pi M}{gh\surd D}$, approximatione in infinitum aucta, dum $M$ in infinitum crescet.}

Revera statuendo $x=gx^{\prime}+G,y=hy^{\prime}+H$, patet, $m^{\prime}$ esse multitudinem omnium combinationum valorum integrorum quantitatum $x^{\prime},y^{\prime}$, pro quibus
\[
agg(x^{\prime}+\tfrac Gg)^2+2bgh(x^{\prime}+\tfrac Gg)(y^{\prime}+\tfrac Hh)+chh(y^{\prime}+\tfrac Hh)^2
\]
valorem $M$ non egrediatur. Manifesto igitur si in plano systema punctorum perinde quidem ut in art. 4 disseminatum supponimus, attamen ita ut non initium coordinatarum sed punctum, cuius coordinatae sunt $p=\frac{G\lambda}g,q=\frac{H\lambda}h$, cum aliquo systematis puncto coincidat, $m^{\prime}$ exprimet multitudinem punctorum intra 

\SourceLeaf{291}%
ellipsin, cuius aequatio est
\[
aggpp+2bghpq+chhqq=1
\]
iacentium semper adnumeratis si quae sunt in peripheria ipsa. Cuius ellipsis area $=\frac\pi{gh\surd(ac-bb)}=\frac\pi{gh\surd D}$ erit limes, ad quem productum $m^{\prime}\lambda\lambda=\frac{m^{\prime}}M$ in infinitum appropinquabit, decrescente $\lambda$ vel crescente $M$ in infinitum.

Ceterum manifestum est, theorema nostrum complecti casum ubi alterutra indeterminatarum $x,y$ sola per saltus progredi debet, dum alterius valor nulli conditioni subiicietur. Patet enim, hoc idem esse, ac si vel $h$ vel $g$ statuatur $=1$.

\Article{7}
Quae hactenus exposita sunt, ab indole coëfficientium formae $axx+2bxy+cyy$ sunt independentia: abhinc vero supponemus, hosce coëfficientes esse integros. Ita quaevis combinatio valorum integrorum quantitatum $x,y$ ipsi formae valorem integrum conciliabit, sive repraesentationi alicuius numeri integri per istam formam respondebit. Hinc patet, complexum omnium combinationum valorum integrorum quantitatum $x,y$, per quos forma $F=axx+2bxy+cyy$ valorem non maiorem limite $M$ nanciscatur, esse idem ac complexum omnium repraesentationum numerorum integrorum limitem $M$ non egredientium, sive usque ad hunc limitem incl., si ipse est numerus integer. Quodsi itaque brevitatis gratia multitudinem repraesentationum diversarum numeri determinati integri $n$ per formam $F$ per $F(n)$, vel quatenus ambiguitas non metuenda simpliciter per $Fn$ denotamus, numerus supra per $m$ expressus erit $=F0+F1+F2+F3+\text{etc.}+FM$, theoremaque primum sequentem induit formam.

\textsc{Theorema III.}\quad\emph{Aggregatum $F0+F1+F2+\text{etc.}+FM$ proxime exprimitur per $\frac{\pi M}{\surd D}$, approximatione in infinitum crescente, dum $M$ in infinitum augetur.}

\Article{8}
Theoremati tertio repraesentationes \emph{omnium} numerorum spectanti aliud adiungere convenit, solos numeros impares spectans. Manifesto per formam $F$ numeri impares repraesentari nequeunt, si $a$ et $c$ simul sunt numeri pares: quapropter disquisitio ad tres reliquos casus restricta erit.

I. Quoties $a$ est impar, $c$ par, numerus impar repraesentatur, tribuendo ipsi $x$ valorem imparem, valore ipsius $y$ arbitrario manente. Theorema II. 
\SourceLeaf{292}%
itaque, statuendo $g=2,G=1,h=1$, docet, multitudinem omnium combinationum valorum talium ipsorum $x,y$, qui formae valorem imparem limite $M$ non maiorem concilient, approximatione infinita exprimi per $\frac{\pi M}{2\surd D}$, crescente $M$ in infinitum.

II. Quoties $a$ est par, $c$ impar, ad repraesentationem numeri imparis requiritur, ut $y$ sit impar, unde statuendo $g=1,h=2,H=1$, ad eandem conclusionem deferimur.

III. Quoties tum $a$ tum $c$ impar est, vel valor impar ipsius $x$ cum valore pari ipsius $y$ combinari debet, vel valor par ipsius $x$ cum valore impari ipsius $y$, ut prodeat valor impar formulae. Multitudo omnium combinationum tum prioris generis tum posterioris, pro quibus valor formae limitem $M$ non egreditur, approximatione infinita per $\frac{\pi M}{4\surd D}$ exprimitur, quapropter multitudo omnium combinationum, quae formae valores impares limitem $M$ non egredientes producunt, etiam hic approximatione infinita per $\frac{\pi M}{2\surd D}$ exprimitur.

Iam quum complexus omnium talium combinationum nihil aliud sit, nisi complexus omnium repraesentationum omnium numerorum $1,3,5,7\ldots M$, quoties $M$ est integer impar, vel $1,3,5,7\dotsfour M-1$, quoties $M$ est par, habemus

\textsc{Theorema IV.}\quad\emph{Aggregatum}
\[
F1+F3+F5+F7\ldotp\ldotp+FM\quad\text{vel}\quad F1+F3+F5+F7\ldotp\ldotp+F(M-1)
\]
\emph{(prout $M$ impar est vel par) approximatione infinita exprimitur per $\frac{\pi M}{2\surd D}$, siquidem $F$ est forma, in qua alteruter coëfficientium $a,c$ vel uterque est impar.}
\BookRule{.30\textwidth}

\par\bigskip\pdfbookmark[0]{De nexu. Fragmentum III}{orig-nexus-fragment-III}\hypertarget{orig-nexus-fragment-III}{}\zlabel{orig-nexus-fragment-III}\centerline{[III.]}\medskip
Es sei $C$ der Complexus der Repräsentanten sämmtlicher Classen der formae proprie primitivae für den Determinant $-D$. Wir bezeichnen durch $(n)$ die Anzahl aller Darstellungen der Zahl $n$ durch Formen aus dem Complexus $C$. Es sei $p$ eine ungerade Primzahl. Dann ist

\SourceLeaf{293}%
\[
\begin{aligned}
&1.\quad(pn)=(n)\quad\text{wenn }p\text{ ein Divisor von }D\\
&\left.\begin{aligned}2.\quad(pn)&=(n)+(h)\\3.\quad(pn)&=-(n)+(h)\end{aligned}\right\}
\ \text{wenn }p\text{ Nichtdivisor von }D\\
&\hspace{7em}\left\{\begin{aligned}&\text{Divisor von }xx+D\\&\text{Nichtdivisor von }xx+D\end{aligned}\right.
\end{aligned}
\]
wo $n=hp^\mu$, $\mu$ beliebig und $h$ nicht durch $p$ theilbar.
\[
\begin{aligned}
\text{Im Fall }1.\ \text{ist}\quad&(h)=(ph)=(pph)=(p^3h)\text{ etc.}\\
2.\quad&(ph)=2(h),\ (pph)=3(h),\ (p^3h)=4(h)\text{ etc.}\\
3.\quad&(ph)=0,\ (pph)=(h),\ (p^3h)=0,\ (p^4h)=(h)\text{ etc.}
\end{aligned}
\]
\begin{center}$\ast\qquad\ast$\par$\ast$\end{center}

Aus jeder Classis pr. pr. für den Determinans $=-D$, deren Anzahl $=\lambda$, sei eine Form ausgewählt, und der Complexus dieser Form sei $L$.

Man bezeichne durch $fA$ die Anzahl sämmtlicher Darstellungen der Zahl $A$ durch Formen aus $L$.

Es sei ferner $f(A;p)=f\frac A{p^\alpha}$, wenn $p^\alpha$ die höchste Potenz der Primzahl $p$ ist, welche $A$ misst; ferner $f(A;p,q)=f\frac A{p^\alpha q^\beta}$, wenn $q$ eine andere Primzahl deren höchste $A$ messende Potenz $=q^\beta$ und so ferner $f(A;p,q,r)=f\frac A{p^\alpha q^\beta r^\gamma}$ wenn $r$ eine dritte Primzahl, deren höchste Potenz $A$ messend $r^\gamma$ ist u. s. w.
\BookRule{.30\textwidth}

\par\bigskip\pdfbookmark[0]{De nexu. Fragmentum IV}{orig-nexus-fragment-IV}\hypertarget{orig-nexus-fragment-IV}{}\zlabel{orig-nexus-fragment-IV}\centerline{[IV.]}\medskip
Man bezeichne durch $(n)$ die Anzahl der Werthe $x$ aus dem Complexus
\[
0,1,2,3,4\dotsfour p^n-1
\]
für welche $xx-D=xx-ap^\mu$ durch $p^n$ theilbar ist.
\[
\begin{array}{c@{\qquad}cc}
1)\ \mu\text{ ungerade z. B. }=7.&\multicolumn2c{2)\ \mu\text{ gerade z. B. }=6}\\
(1)=1&aNp&aRp\\
(2)=p&(1)=1&(1)=1\\
(3)=p&(2)=p&(2)=p\\
(4)=pp&(3)=p&(3)=p\\
(5)=pp&(4)=pp&(4)=pp
\end{array}
\]

\SourceLeaf{294}%
\[
\begin{array}{c@{\qquad}c@{\qquad}c}
(6)=p^3&(5)=pp&(5)=pp\\
(7)=p^3&(6)=p^3&(6)=p^3\\
(8)=0&(7)=0&(7)=2p^3\\
(9)=0&(8)=0&(8)=2p^3\\
\text{etc.}&\text{etc.}&\text{etc.}
\end{array}
\]

\[
\begin{array}{c@{\qquad}c}
\text{Man mache nun}&\text{Dann ist}\\[.4em]
(1)-\dfrac{(2)}p=(1)^{\prime}&fp=(1)^{\prime}\\[.4em]
(2)-\dfrac{(3)}p=(2)^{\prime}&fpp=1+(2)^{\prime}\\[.4em]
(3)-\dfrac{(4)}p=(3)^{\prime}&fp^3=(1)^{\prime}+(3)^{\prime}\\[.4em]
(4)-\dfrac{(5)}p=(4)^{\prime}&fp^4=1+(2)^{\prime}+(4)^{\prime}\\
\text{etc.}&\text{etc.}
\end{array}
\]
Es ist folglich, $\frac{p-1}p(1+\frac{fp}p+\frac{fpp}{pp}+\frac{fp^3}{p^3}+\text{etc.})=T$ gesetzt,
\[
\begin{aligned}
\frac{p+1}p T&=1+\frac{(1)^{\prime}}p+\frac{(2)^{\prime}}{pp}+\frac{(3)^{\prime}}{p^3}+\frac{(4)^{\prime}}{p^4}+\text{etc.}\\
&=1+\frac{(1)}p=1+\frac1p
\end{aligned}
\]
Also $T=1$
\BookRule{.30\textwidth}

\par\bigskip\pdfbookmark[0]{De nexu. Fragmentum V}{orig-nexus-fragment-V}\hypertarget{orig-nexus-fragment-V}{}\zlabel{orig-nexus-fragment-V}\centerline{[V.]}\medskip
Multitudo classium mediocris\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{[Vergl. \emph{Disquiss. Arithm.} art. 302; die dortige Formel weicht um eine Constante $\delta$ von der hier im Text vorkommenden ab.]}\endgroup\ circa determinantem negativum $-D$ est proxime
\[
=\frac{\pi\surd D}{4(1+\tfrac1{27}+\tfrac1{125}+\text{etc.})}
\]
Multitudo vera exprimitur sequentibus formulis, ubi brevitatis caussa scribitur $m$ pro multitudine mediocri, $M$ pro vera; $p,q$ exprimunt omnes numeros impares primos ipsum $D$ non metientes, ille divisores, hic non-divisores ipsius $\square+D$; $r$ numeros\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{[impares.]}\endgroup\ primos ipsum $D$ metientes:

\SourceLeaf{295}%
\[
\begin{aligned}
\text{I.}\quad M&=m\ \text{Prod. ex }\frac{p^3+p^2}{p^3-1}\pdot\frac{q^3-q^2}{q^3-1}\pdot\frac{r^3-r}{r^3-1}\\
\text{II.}\quad M&=\frac{\pi\surd D}4\ \text{Prod. ex }\frac{p+1}p\pdot\frac{q-1}q\pdot\frac{rr-1}{rr}\\
\text{III. NB.}\quad M&=\frac{2\surd D}\pi\ \text{Prod. ex }\frac p{p-1}\pdot\frac q{q+1}\\
\text{IV.}\quad M&=\surd\left\{\frac D2\pdot\text{Prod. ex }\frac{p+1}{p-1}\pdot\frac{q-1}{q+1}\pdot\frac{rr-1}{rr}\right\}\\
\text{V.}\quad M&=\frac{2\surd D}\pi\{1\pm\tfrac13\pm\tfrac15\pm\tfrac17\pm\tfrac19\text{ etc.}\}
\end{aligned}
\]
NB. Die Formel III wird unmittelbar aus der Vergleichung der beiden Arten, die darstellbaren Zahlen bis zu einer gewissen Grenze zu zählen, abgeleitet.
\BookRule{.30\textwidth}

\par\bigskip\pdfbookmark[0]{De nexu. Fragmentum VI}{orig-nexus-fragment-VI}\hypertarget{orig-nexus-fragment-VI}{}\zlabel{orig-nexus-fragment-VI}\centerline{[VI.]}\medskip
\textsc{Theorema.} Multitudo classium, in quas omnes formae binariae proprie primitivae determinantis negativi $-D$\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{[distribuuntur.]}\endgroup, aequalis est
\[
\frac\pi4\times\surd D\times\text{Prod. ex. }\frac{p-1}p\frac{q+1}q\times\frac{rr-1}{rr}
\]
designantibus
\begin{description}
\item[$p$] omnes numeros primos\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{[impares.]}\endgroup\ quorum non-res. est $-D$
\item[$q$] omnes numeros primos\textsuperscript{**)} quorum res. $-D$
\item[$r$] omnes numeros primos\textsuperscript{**)} ipsum $D$ metientes
\end{description}
\[
=\frac{\frac\pi4\surd D\ \text{Prod. ex }\frac{rr-1}{rr}}{1\pm\tfrac13\pm\tfrac15\text{ etc.}}
\]

ubi in denom. signum posit. praeponitur fractt., quarum denom. sunt in forma non divis.; negat. iis, quarum denom. sunt in forma divisorum ipsius $xx+D$; eae vero, quarum denom. ad $D$ non forent primi, omnino omittuntur\begingroup\GaussNewcommand{\thefootnote}{***)}\footnote{[Bezeichnet man mit $m$ alle positiven ganzen Zahlen, die relative Primzahlen zu $2D$ sind, und benutzt man das durch \textsc{Jacobi} verallgemeinerte Symbol von \textsc{Legendre}, so ist die obige Regel für die Zeichenbestimmung in folgender Weise zu berichtigen: in der vorhergehenden Formel ist der Nenner
\[
1\pm\tfrac13\pm\tfrac15\text{ etc.}=\Sigma\pm\left(\frac{-D}m\right)\frac1m
\]
wo das obere oder untere Zeichen zu nehmen ist, je nachdem die Zahl $m$ ein Product aus einer geraden oder ungeraden Anzahl (gleicher oder ungleicher) Primzahlen ist; dagegen ist im Zähler der nachfolgenden Formel
\[
1\pm\tfrac13\pm\tfrac15\ldots=\Sigma\left(\frac{-D}m\right)\frac1m
\]
]}\endgroup.

\SourceLeaf{296}%
\[
\begin{aligned}
&=\frac{2\surd D(1\pm\tfrac13\pm\tfrac15\ldots)}\pi\\
&=\frac{\operatorname{cotg}\theta\pm\operatorname{cotg}3\theta\pm\operatorname{cotg}5\theta\ldots\pm\operatorname{cotg}n\theta}{N:\surd D}
\end{aligned}
\]
ponendo $\theta=\frac\pi N$, $N=\left\{\begin{smallmatrix}1\\4\end{smallmatrix}\right\}D$ et ponendo pro $n$ omnes numeros ad $D$ primos signo ut supra determinato\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{[Siehe die weiter unten folgende Note zu diesem Fragment.]}\endgroup.

Pro determ. pos. erit mult. Classium\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{[In der nachfolgenden Formel bedeutet $D$ den positiven Determinanten, und es ist
\[
1\pm\tfrac13\pm\tfrac15\ldots=\Sigma\left(\frac Dm\right)\frac1m
\]
]}\endgroup
\[
=\frac{2\surd D(1\pm\tfrac13\pm\tfrac15\ldots)}{\log .T+U\surd D}
\]
Designantibus $T,U$ valores minimos quantitatum $t,u$ aequationi $tt-Duu=1$ satisfacientes
\[
=\frac{\log\sin\tfrac12\theta\pm\log\sin\tfrac32\theta\pm\log\sin\tfrac52\theta\text{ etc.}}{\log T+U\surd D}
\]
\BookRule{.30\textwidth}

\par\bigskip\pdfbookmark[0]{De nexu. Fragmentum VII}{orig-nexus-fragment-VII}\hypertarget{orig-nexus-fragment-VII}{}\zlabel{orig-nexus-fragment-VII}\centerline{[VII.]}\medskip
Pro determinante negativo $-p$, qui\begingroup\GaussNewcommand{\thefootnote}{***)}\footnote{[d. h. wenn $p$ eine positive Primzahl von der Form $4n+1$ ist.]}\endgroup\ est numerus primus formae $4n+1$, multitudo classium est\begingroup\GaussNewcommand{\thefootnote}{$\dagger$)}\footnote{[multitudo classium est $=2(\alpha-\beta)$.]}\endgroup\ $=(\alpha-\beta)$, ubi $\alpha$ multitudo residuorum quadraticorum in quadrante primo
\[
1\pdot2\pdot3\dotsfour\tfrac14(p-1)
\]
$\beta$ multitudo non-residuorum.
\BookRule{.30\textwidth}

\SourceLeaf{297}%
\par\bigskip\pdfbookmark[0]{De nexu. Fragmentum VIII}{orig-nexus-fragment-VIII}\hypertarget{orig-nexus-fragment-VIII}{}\zlabel{orig-nexus-fragment-VIII}\centerline{[VIII.]}\medskip
\[
b\equiv2m+a-1\pmod8
\]
wo $m$ die [halbe] Anzahl der Classen für den Determinans $-p$

\begingroup\small
\[
\begin{array}{r|r|r|r|r|r|r|r}
p&m&a&b&f&\frac{2m+a-1-b}8&\alpha&\beta\\\hline
17&2&+1&-4&-4&+1&3&2\\
41&4&+5&+4&+9&+1&3&4\\
73&2&-3&-8&+27&+1&1&6\\
89&6&+5&-8&+34&+3&9&2\\
97&2&+9&+4&+22&+1&5&6\\
113&4&-7&+8&+15&-1&9&4\\
137&4&-11&+4&+37&-1&3&8\\
193&2&-7&+12&+81&-2&11&6\\
233&6&+13&+8&+144&+2&15&2\\
241&6&+15&+4&+64&-1&13&6\\
257&8&+1&+16&+16&0&15&4\\
281&10&+5&-16&+53&+5&9&10\\
313&4&+13&-12&-25&+1&5&12\\
337&4&+9&+16&-148&0&7&12\\
353&8&+17&+8&+42&+3&15&8\\
5&.1&+1&+2&+2&0&&\\
13&1&-3&-2&+5&0&&\\
29&3&+5&+2&+12&+1&&\\
37&1&+1&-6&-6&+1&&\\
53&3&-7&-2&+23&0&&\\
61&3&+5&-6&+11&+2&&\\
101&7&+1&-10&-10&+3&&\\
109&3&-3&+10&+33&-1&&\\
149&7&-7&-10&+44&+2&&\\
157&3&-11&-6&-28&0&&\\
173&7&+13&+2&+80&+3&&\\
181&5&+9&+10&-19&+1&&\\
197&5&+1&-14&-14&+3&&\\
229&5&-15&+2&-107&-1&&\\
269&11&+13&+10&-82&+3&&\\
277&3&+9&+14&-60&0&&\\
293&9&+17&+2&+138&+4&&\\
317&5&-11&+14&+114&-2&&\\
349&7&+5&+18&-136&0&&\\
373&5&-7&+18&+104&-2&&\\
389&11&+17&-10&-115&+6&&\\
397&3&-19&-6&+63&-1&&
\end{array}
\]
\endgroup
\BookRule{.30\textwidth}

\SourceLeaf{298}%
\par\bigskip\pdfbookmark[0]{De nexu. Fragmentum IX}{orig-nexus-fragment-IX}\hypertarget{orig-nexus-fragment-IX}{}\zlabel{orig-nexus-fragment-IX}\centerline{[IX.]}\medskip
\begin{center}\emph{Vertheilung der quadratischen Reste in Octanten.}\end{center}
$p$ Primzahl; $(r)$ Anzahl der quadratischen Reste von $p$, welche zwischen $(r-1)\frac p8$ und $r\frac p8$ liegen.

Erster Fall; $p=8n+1$.
\[
\begin{aligned}
2t&\quad\text{Anzahl der Classen für den Determinans }-p;\\
2u&\quad\text{Anzahl der Classen für den Determinans }-2p.
\end{aligned}
\]
\[
\begin{aligned}
(1)=(8)&=\tfrac14(2n+t+u)\\
(2)=(4)=(5)=(7)&=\tfrac14(2n+t-u)\\
(3)=(6)&=\tfrac14(2n-3t+u)
\end{aligned}
\]
\[
\begin{array}{r|r|r|r|r|r|r}
p&2n&t&u&(1)&(2)&(3)\\\hline
17&4&2&2&2&1&0\\
41&10&4&2&4&3&0\\
73&18&2&8&7&3&5\\
89&22&6&4&8&6&2\\
97&24&2&10&9&4&7\\
113&28&4&4&9&7&5\\
137&34&4&6&11&8&7\\
193&48&2&10&15&10&13\\
233&58&6&4&17&15&11\\
241&60&6&10&19&14&13\\
257&64&8&8&20&16&12\\
281&70&10&4&21&19&11\\
313&78&4&18&25&16&21\\
337&84&4&12&25&19&21\\
353&88&8&12&27&21&19\\
401&100&10&6&29&26&19
\end{array}
\]

Zweiter Fall; $p=8n+5$.
\[
\begin{aligned}
2t&\quad\text{Anzahl der Classen für den Determinans }-p;\\
2u&\quad\text{Anzahl der Classen für den Determinans }-2p.
\end{aligned}
\]
\[
\begin{aligned}
(1)=(3)=(6)=(8)&=\tfrac14(2n-t+u)\\
(2)=(7)&=\tfrac14(2n+3t-u+2)\\
(4)=(5)&=\tfrac14(2n-t-u+2)
\end{aligned}
\]
\[
\begin{array}{r|r|r|r|r|r|r}
p&2n&t&u&(1)&(2)&(4)\\\hline
5&0&1&1&0&1&0\\
13&2&1&3&1&1&0\\
29&6&3&1&1&4&1\\
37&8&1&5&3&2&1\\
53&12&3&3&3&5&2\\
61&14&3&5&4&5&2\\
101&24&7&3&5&11&4\\
109&26&3&5&7&8&5\\
149&36&7&3&8&14&7\\
157&38&3&13&12&9&6\\
173&42&7&5&10&15&8\\
181&44&5&9&12&13&8\\
197&58&5&5&12&15&10\\
229&56&5&13&16&15&10\\
269&66&11&5&15&24&13\\
277&68&3&11&19&17&14\\
293&72&9&9&18&23&14\\
317&78&5&7&20&22&17\\
349&86&7&13&23&24&17\\
373&92&5&13&25&24&19\\
389&96&11&7&23&31&20\\
397&98&3&21&29&22&19
\end{array}
\]

\SourceLeaf{299}%
Dritter Fall; $p=8n+3$.
\[
\begin{aligned}
t&\quad\text{Anzahl der Classen für den Determinans }-p\\
2u&\quad\text{Anzahl der Classen für den Determinans }-2p.
\end{aligned}
\]
\[
\begin{aligned}
(1)=(4)=(7)&=\tfrac14(2n+t-u)\\
(2)=(5)=(8)&=\tfrac14(2n-t+u)\\
(3)&=\tfrac14(2n+t+u+2)\\
(6)&=\tfrac14(2n-t-u+2)
\end{aligned}
\]
\[
\begin{array}{r|r|r|r|r|r|r|r}
p&2n&t&u&(1)&(2)&(3)&(6)\\\hline
3&0&1&1&0&0&1&0\\
11&2&3&1&1&0&2&0\\
19&4&3&3&1&1&3&0\\
43&10&3&5&2&3&5&1\\
59&14&9&3&5&2&7&1\\
67&16&3&7&3&5&7&2\\
83&20&9&5&6&4&9&2\\
107&26&9&3&8&5&10&4\\
131&32&15&3&11&5&13&4\\
139&34&9&7&9&8&13&5\\
163&40&3&11&8&12&14&7\\
179&44&15&3&14&8&16&7\\
211&52&9&5&14&12&17&10\\
227&56&15&7&16&12&20&9\\
251&62&21&7&19&12&23&9\\
283&70&9&15&16&19&24&12\\
307&76&9&17&17&21&26&13\\
331&82&9&11&20&21&26&16\\
347&86&15&5&24&19&27&17\\
379&94&9&11&23&24&29&19
\end{array}
\]

Vierter Fall; $p=8n+7$.
\[
\begin{aligned}
t&\quad\text{Anzahl der Classen für den Determinans }-p;\\
2u&\quad\text{Anzahl der Classen für den Determinans }-2p.
\end{aligned}
\]
\[
\begin{aligned}
(1)&=\tfrac14(2n+2t-u)\\
(2)=(3)=(5)&=\tfrac14(2n+u+2)\\
(4)=(6)=(7)&=\tfrac14(2n-u+2)\\
(8)&=\tfrac14(2n-2t+u)
\end{aligned}
\]
\[
\begin{array}{r|r|r|r|r|r|r|r}
p&2n&t&u&(1)&(2)&(4)&(8)\\\hline
7&0&1&2&0&1&0&0\\
23&4&3&2&2&2&1&0\\
31&6&3&4&2&3&1&1\\
47&10&5&4&4&4&2&1\\
71&16&7&2&7&5&4&1\\
79&18&5&4&6&6&4&3\\
103&24&5&10&6&9&4&6\\
127&30&5&8&8&10&6&7\\
151&36&7&6&11&11&8&7\\
167&40&11&6&14&12&9&6\\
191&46&13&4&17&13&11&6\\
199&48&9&10&14&15&10&10\\
223&54&7&16&13&18&10&14\\
239&58&15&4&21&16&14&8\\
263&64&13&6&21&18&15&11\\
271&66&11&12&19&20&14&14\\
311&76&19&6&27&21&18&11\\
359&88&19&6&30&24&21&14\\
367&90&9&20&22&28&18&23\\
383&94&17&12&29&27&21&18
\end{array}
\]
\BookRule{.30\textwidth}

\SourceLeaf{300}%
\par\bigskip\pdfbookmark[0]{De nexu. Fragmentum X}{orig-nexus-fragment-X}\hypertarget{orig-nexus-fragment-X}{}\zlabel{orig-nexus-fragment-X}\centerline{[X.]}\medskip
\begin{center}\emph{Vertheilung der quadratischen Reste in Zwölftel.}\end{center}
$p$ Primzahl; $(r)$ Anzahl der quadratischen Reste von $p$, welche zwischen $\frac{r-1}{12}p$ und $\frac r{12}p$ liegen.

Erster Fall; $p=24n+1$.
\[
\begin{aligned}
2t&\quad\text{Anzahl der Classen für den Determinans }-p\\
4u&\quad\text{Anzahl der Classen für den Determinans }-3p
\end{aligned}
\]
\[
\begin{aligned}
(1)=(12)&=\tfrac16(6n+3t+2u)\\
(2)=(4)=(6)=(7)=(9)=(11)&=\tfrac16(6n-3t+2u)\\
(3)=(5)=(8)=(10)&=\tfrac16(6n+3t-4u)
\end{aligned}
\]
\[
\begin{array}{r|r|r|r|r|r|r}
p&n&t&u&(1)&(2)&(3)\\\hline
73&3&2&3&5&3&2\\
97&4&2&3&6&4&3\\
193&8&2&6&11&9&5\\
241&10&6&3&14&8&11
\end{array}
\]

Zweiter Fall; $p=24n+13$.
\[
\begin{aligned}
2t&\quad\text{Anzahl der Classen für den Determinans }-p;\\
4u&\quad\text{Anzahl der Classen für den Determinans }-3p.
\end{aligned}
\]
\[
\begin{aligned}
(1)=(3)=(10)=(12)&=\tfrac12(2n+1+t)\\
(2)=(6)=(7)=(1.1)&=\tfrac12(2n+1-t)\\
(4)=(9)&=\tfrac12(2n+1-t+2u)\\
(5)=(8)&=\tfrac12(2n+1+t-2u)
\end{aligned}
\]
\[
\begin{array}{r|r|r|r|r|r|r|r}
p&n&t&u&(1)&(2)&(4)&(5)\\\hline
13&0&1&1&1&0&1&0\\
37&1&1&2&2&1&3&0\\
61&2&3&2&4&1&3&2\\
109&4&3&3&6&3&6&3\\
157&6&3&4&8&5&9&4\\
181&7&5&3&10&5&8&7\\
229&9&5&3&12&7&10&9
\end{array}
\]

Dritter Fall; $p=24n+5$.
\[
\begin{aligned}
2t&\quad\text{Anzahl der Classen für den Determinans }-p;\\
2u&\quad\text{Anzahl der Classen für den Determinans }-3p.
\end{aligned}
\]

\SourceLeaf{301}%
\[
\begin{aligned}
(1)=(2)=(6)=(7)=(11)=(12)&=n\\
(3)=(10)&=\tfrac12(2n+1+t)\\
(4)=(9)&=\tfrac12(2n-t+u)\\
(5)=(8)&=\tfrac12(2n+1-u)
\end{aligned}
\]
\[
\begin{array}{r|r|r|r|r|r|r|r}
p&n&t&u&(1)&(3)&(4)&(5)\\\hline
5&0&1&1&0&1&0&0\\
29&1&3&3&1&3&1&0\\
53&2&3&5&2&4&3&0\\
101&4&7&5&4&8&3&2\\
149&6&7&7&6&10&6&3\\
173&7&7&9&7&11&8&3\\
197&8&5&11&8&11&11&3\\
269&11&11&7&11&17&9&8
\end{array}
\]

Vierter Fall; $p=24n+17$.
\[
\begin{aligned}
2t&\quad\text{Anzahl der Classen für den Determinans }-p;\\
2u&\quad\text{Anzahl der Classen für den Determinans }-3p.
\end{aligned}
\]
\[
\begin{aligned}
(1)=(2)=(6)=(7)=(11)=(12)&=\tfrac16(6n+3+u)\\
(3)=(10)&=\tfrac16(6n+6+3t-2u)\\
(4)=(9)&=\tfrac16(6n+3-3t+u)\\
(5)=(8)&=\tfrac16(6n+6-2u)
\end{aligned}
\]
\[
\begin{array}{r|r|r|r|r|r|r|r}
p&n&t&u&(1)&(3)&(4)&(5)\\\hline
17&0&2&3&1&1&0&0\\
41&1&4&3&2&3&0&1\\
89&3&6&3&4&6&1&3\\
113&4&4&9&6&4&4&2\\
137&5&4&9&7&5&5&3\\
233&9&6&15&12&8&9&5\\
257&10&8&9&12&12&8&8
\end{array}
\]
\BookRule{.30\textwidth}

\SourceLeaf{302}%
\par\bigskip\pdfbookmark[0]{Bemerkungen zu De nexu}{orig-nexus-bemerkungen}\hypertarget{orig-nexus-bemerkungen}{}\zlabel{orig-nexus-bemerkungen}
\begin{center}
\textsc{Bemerkungen zur Abhandlung}\\[1em]
\textsc{De nexu inter multitudinem classium, in quas formae binariae secundi gradus distribuuntur, earumque determinantem.}
\end{center}
\BookRule{.16\textwidth}
\par\medskip\pdfbookmark[1]{Zu I. und II.}{orig-nexus-note-I-II}\centerline{Zu I. und II.}\smallskip

Die zweite Formel für die Anzahl der innerhalb des Kreises liegenden Puncte (I. art. 3 und II. art. 5) ergiebt sich aus der Betrachtung des in denselben eingeschriebenen Quadrates, dessen Seiten den Coordinatenaxen parallel sind; die Vergleichung beider Formeln führt zu dem auch arithmetisch leicht zu beweisenden Satze
\[
r^{\prime}+r^{\prime\prime}+\ldots+r^{(q)}=qq+r^{(q+1)}+r^{(q+2)}+\ldots+r^{(r)}
\]
aus welchem sich wieder die Richtigkeit der ersten von den beiden folgenden Regeln ergiebt, die sich auf einem besondern Blatt vorfanden:

„Auflösungen der Gleichung $xx+yy\leqq A$; formula
\[
1+4\surd A+4\surd\tfrac12 A+8\Sigma(\surd(A-nn)-n)
\]
wo bei jeder Wurzel der Bruch weggelassen und von $n=1$ bis $n=\surd A$ „(soll heissen $\surd\tfrac12 A$)“ summirt wird.

Andre Formel
\[
1+4\{A-\tfrac A3+\tfrac A5-\tfrac A7+\tfrac A9-\tfrac A{11}\ldots\}
\]
wo bei jedem Theil der Bruch weggelassen.“

Diese letztere Formel folgt aus dem später (I. art. 6) zur Anwendung kommenden Satze über die Anzahl aller verschiedenen Darstellungen einer bestimmten Zahl durch die Form $xx+yy$ (vergl. Disqq. Arithm. art. 182, Note), welcher leicht in den folgenden umgeformt werden kann: die Anzahl der verschiedenen Darstellungen einer positiven ganzen Zahl $m$ durch die Form $xx+yy$ ist $=4(a-b)$, wo $a,b$ die Anzahlen der Divisoren von $m$ bedeuten, welche resp. von der Form $4n+1,\ 4n+3$ sind. Aus der Vergleichung
\SourceLeaf{303}%
dieser arithmetischen Formel mit der (in I. art. 5 oder II. art. 4) durch geometrische Betrachtungen gewonnenen mittlern Darstellungsanzahl erhält man leicht und in aller Strenge das bekannte Resultat
\[
\frac\pi4=1-\tfrac13+\tfrac15-\tfrac17+\ldots
\]
welches in der Abhandlung (I. art. 7) durch eine ähnliche Vergleichung, aber mit Hülfe unendlicher Producte abgeleitet wird.
\BookRule{.25\textwidth}

\par\medskip\pdfbookmark[1]{Zu III und IV.}{orig-nexus-note-III-IV}\centerline{Zu III und IV.}\smallskip
Ist $C$ der Complex aller positiven, nicht eigentlich-äquivalenten formae proprie primitivae von negativem Determinant $-D$, und legt man den Variabeln dieser Formen je zwei Werthe bei, welche relative Primzahlen zu einander sind, so ist die Anzahl aller Darstellungen einer positiven ganzen Zahl $m$ gleich $\epsilon\psi(m)$, wo $\epsilon$ die Anzahl der Auflösungen der Gleichung $tt+Duu=1$, und $\psi(m)$ die Anzahl derjenigen Wurzeln $n$ der Congruenz $nn+D\equiv0\pmod m$ bedeutet, für welche die drei Zahlen $m,\ 2n$ und $\frac{nn+D}m$ ohne gemeinschaftlichen Divisor sind (Disqq. Arithm. art. 180). Der Factor $\epsilon$ ist $=4$ für $D=1$, in allen andern Fällen $=2$. Ist ferner $m=p^\pi p^{\prime\pi^{\prime}}p^{\prime\prime\pi^{\prime\prime}}\ldots$, wo $p,p^{\prime},p^{\prime\prime}\ldots$ von einander verschiedene Primzahlen bedeuten, so ist $\psi(m)=\psi(p^\pi)\psi(p^{\prime\pi^{\prime}})\psi(p^{\prime\prime\pi^{\prime\prime}})\ldots$; bedeutet $\mathfrak A(m)$ die Anzahl der Wurzeln $n$ der Congruenz $nn+D\equiv0\pmod m$, und bedient man sich des von \textsc{Legendre} eingeführten, von \textsc{Jacobi} verallgemeinerten Zeichens, so ist $\psi(p^\pi)=\mathfrak A(p^\pi)=1+\left(\frac{-D}p\right)$, wenn $p$ nicht in $2D$ aufgeht, sonst aber $=\mathfrak A(p^\pi-\frac1p\mathfrak A(p^{\pi+1})$; die Anzahl $\mathfrak A(p^\pi)$ lässt sich immer leicht bestimmen (Disqq. Arithm. art. 104), für die Folge reicht aber die Bemerkung aus, dass $\mathfrak A(p^\pi)$ immer von $\pi$ unabhängig wird, sobald $\pi$ eine gewisse Grösse überschreitet.

Legt man den Variabeln der in dem Complex $C$ enthaltenen Formen alle ganzzahligen Werthe ohne Ausnahme bei (Disqq. Arithm. art. 181), so wird die Anzahl $(m)$ aller Darstellungen der Zahl $m$ gleich $\epsilon f(m)$, wo $f(m)=\Sigma\psi\left(\frac m{\mu\mu}\right)$ ist, und das Summenzeichen sich auf alle quadratischen Divisoren $\mu\mu$ der Zahl $m$ bezieht. Hieraus folgt unmittelbar
\[
f(m)=f(p^\pi p^{\prime\pi^{\prime}}p^{\prime\prime\pi^{\prime\prime}}\ldots)=f(p^\pi)f(p^{\prime\pi^{\prime}})f(p^{\prime\prime\pi^{\prime\prime}})\ldots
\]
und
\[
f(p^\pi)=\psi(p^\pi)+\psi(p^{\pi-2})+\psi(p^{\pi-4})+\ldots
\]
welche Reihe so lange fortzusetzen ist, als die Exponenten $\pi,\ \pi-2,\ \pi-4\ldots$ nicht negativ werden. Wenn $p$ nicht in $2D$ aufgeht, so folgt hieraus
\[
f(p^\pi)=1+\left(\frac{-D}p\right)+\left(\frac{-D}{pp}\right)+\ldots+\left(\frac{-D}{p^\pi}\right)
\]
und allgemein, wenn $m$ relative Primzahl zu $2D$ ist,
\[
f(m)=\Sigma\left(\frac{-D}n\right)
\]
wo das Summenzeichen sich auf alle Divisoren $n$ der Zahl $m$ bezieht.

\SourceLeaf{304}%
Aus diesen Bemerkungen ergiebt sich unmittelbar die Richtigkeit der im Text (III, 1, 2, 3) aufgestellten Sätze über die Anzahl $(m)$, wenn man für den ersten derselben noch die Bedingung hinzufügt, dass $D$ nicht durch $pp$ theilbar sein darf (die Bestimmung der Classenanzahl ist schon in den Disqq. Arithm. art. 256 auf den Fall zurückgeführt, in welchem $D$ durch kein Quadrat theilbar ist). Zugleich findet man, auch ohne Rücksicht auf diese Beschränkung, dass die unendliche Reihe
\[
1+\frac{f(p)}p+\frac{f(pp)}{pp}+\frac{f(p^3)}{p^3}+\ldots
\]
den Werth
\[
\frac1{1-\frac1p}\quad\text{oder}\quad\frac1{1-.\frac1p}\pdot\frac1{1-\left(\frac{-D}p\right)\frac1p}
\]
hat, je nachdem $2D$ durch die Primzahl $p$ theilbar oder nicht theilbar ist.
\BookRule{.25\textwidth}

\par\medskip\pdfbookmark[1]{Zu V.}{orig-nexus-note-V}\centerline{Zu V.}\smallskip
Die zu der Formel III hinzugefügte Bemerkung giebt den Weg an, auf welchem der Verf. zur Bestimmung der Anzahl $k$ der in dem Complex $C$ enthaltenen Formen gelangt ist. Aus geometrischen Betrachtungen (vergl. I. art. 5 und II. art. 4) ergiebt sich, dass der Grenzwerth, welchem sich der Quotient
\[
\frac{(1)+(2)+(3)+\ldots+(m)}m
\]
mit unbegrenzt wachsendem $m$ nähert, d. h. die mittlere Anzahl der Darstellungen einer unbestimmten positiven ganzen Zahl
\[
=k\frac\pi{\surd D}
\]
ist; ein zweiter Ausdruck für denselben Grenzwerth lässt sich auf verschiedene Arten aus der Natur der im Vorhergehenden bestimmten Anzahl $(m)=\epsilon f(m)$ der Darstellungen der Zahl $m$ ableiten. Der zu diesem Zweck von dem Verf. zunächst eingeschlagene Weg scheint nach den vorhandenen Bruchstücken (I. artt. 7, 8; III und IV) folgender gewesen zu sein.

Ist $\theta(m)$ irgend eine Function der positiven ganzen Zahl $m$, und $p$ irgend eine Primzahl, so kann man aus $\theta(m)$ immer eine neue Function $\theta^{\prime}(m)$ ableiten, deren Werth unabhängig davon ist, ob und wie oft $p$ als Factor in $m$ enthalten ist, und welche für alle durch $p$ nicht theilbaren Zahlen $m$ mit $\theta(m)$ übereinstimmt; eine solche Function erhält man, wenn man $\theta^{\prime}(m)=\theta\left(\frac m{p^\pi}\right)$ setzt, wo $p^\pi$ die höchste in $m$ aufgehende Potenz von $p$ bedeutet; und man kann sagen, dass die Function $\theta^{\prime}(m)$ aus $\theta(m)$ durch Elimination der Primzahl $p$ entsteht. Bildet man auf diese Weise aus $f(m)$ eine neue Function $f^{\prime}(m)$ durch Elimination der Primzahl $2$, aus dieser die Function $f^{\prime\prime}(m)$ durch Elimination von $3$ u. s. f., so wird jede folgende dieser Functionen einen regelmässigern Verlauf haben, als die vorhergehenden; eliminirt man eine Primzahl nach der andern, wie sie ihrer Grösse nach auf einander folgen, so wird eine solche Function
\SourceLeaf{305}%
$\theta(m)$ für unendlich viele Werthe von $m$ den Werth $f(1)=1$ haben, und namentlich für alle diejenigen Werthe von $m$, welche kleiner sind als die zuletzt eliminirte Primzahl. Durch unendliche Fortsetzung dieses Processes nähert man sich immer mehr der Function $f^\infty(m)$, welche für alle Werthe von $m$ den Werth $1$ hat, und deren mittlerer Werth folglich ebenfalls $=1$ ist. Gelingt es nun den mittlern Werth irgend einer Function $\theta(m)$ durch denjenigen der nächstfolgenden $\theta^{\prime}(m)$ auszudrücken, so wird man auch den mittlern Werth der Function $f(m)$ durch eine unendliche Kette von Operationen finden können.

Ist $p$ die Primzahl, durch deren Elimination $\theta^{\prime}(m)$ aus $\theta(m)$ entsteht, so ist $\theta(m)=\theta^{\prime}(m)f(p^\pi)$, wenn $p^\pi$ wieder die höchste in $m$ aufgehende Potenz von $p$ bedeutet. Für den Fall, dass $p$ nicht in $2D$ aufgeht, findet man hieraus leicht, dass
\[
\theta^{\prime}(m)=\theta(mp)-\left(\frac{-D}p\right)\theta(m)
\]
ist; setzt man zur Abkürzung
\[
\begin{aligned}
\Theta(m)&=\theta(1)+\theta(2)+\ldots+\theta(m)\\
\Theta^{\prime}(m)&=\theta^{\prime}(1)+\theta^{\prime}(2)+\ldots+\theta(m)
\end{aligned}
\]
so ergiebt sich
\[
\Theta^{\prime}(mp)=\Theta(mp)-\left(\frac{-D}p\right)\Theta(m)
\]
und hieraus, wenn man mit $\omega,\omega^{\prime}$ resp. die mittlern Werthe der Functionen $\theta(m),\theta^{\prime}(m)$ bezeichnet,
\[
\omega=\frac{\omega^{\prime}}{1-\left(\frac{-D}p\right)\frac1p}
\]

Wenn aber die Primzahl $p$ in $2D$ aufgeht, so findet zwar zwischen den Functionen $\theta(m)$ und $\theta^{\prime}(m)$ im Allgemeinen keine so einfache Beziehung mehr Statt; indessen ergiebt sich auf ähnliche Art leicht, dass in diesem Fall $\omega=\omega^{\prime}$ ist. Ein anderer Weg, die Beziehung zwischen $\omega$ und $\omega^{\prime}$ in beiden Fällen abzuleiten, ist folgender. Setzt man
\[
\vartheta(m)=\Sigma\theta(\mu)
\]
wo das Summenzeichen sich auf alle Zahlen $\mu$ bezieht, die nicht durch $p$ theilbar und ausserdem nicht grösser als $m$ sind, und bezeichnet man mit $m^{\prime},m^{\prime\prime},m^{\prime\prime\prime}\ldots$ resp. die grössten in $\frac mp,\frac{m^{\prime}}p,\frac{m^{\prime\prime}}p\ldots$ enthaltenen ganzen Zahlen, so ist
\[
\begin{aligned}
\Theta(m)&=\vartheta(m)+\vartheta(m^{\prime})f(p)+\vartheta(m^{\prime\prime})f(pp)+\vartheta(m^{\prime\prime\prime})f(p^3)+\ldots\\
\Theta^{\prime}(m)&=\vartheta(m)+\vartheta(m^{\prime})+\vartheta(m^{\prime\prime})+\vartheta(m^{\prime\prime\prime})+\ldots
\end{aligned}
\]
und hieraus folgt
\[
\frac\omega{\omega^{\prime}}=(1-\tfrac1p)\{1+\frac{f(p)}p+\frac{f(pp)}{pp}+\frac{f(p^3)}{p^8}+\ldots\}
\]
was mit dem oben gefundenen Resultat übereinstimmt (vergl. die Note zu III und IV).

Der mittlere Werth der Function $f(m)$ ist daher gleich dem unendlichen Product
\[
\Pi\frac1{1-\left(\frac{-D}p\right)\frac1p}
\]

\SourceLeaf{306}%
in welchem $p$ alle in $2D$ nicht aufgehenden Primzahlen durchlaufen muss, und hieraus folgt
\[
k=\frac{\epsilon\surd D}\pi\Pi\frac1{1-\left(\frac{-D}p\right)\frac1p}
\]

Hinsichtlich der Strenge dieser Deduction bleibt aber ein Bedenken übrig, welches sich auf die Methode bezieht, den mittlern Werth der Function $f(m)$ durch successive Elimination aller Primzahlen zu bestimmen; denn wenn es auch einleuchtet, dass der Werth der durch Elimination der ersten $n$ Primzahlen erhaltenen Function $f^{(n)}(m)$ mit dem der Function $f^\infty(m)=1$ übereinstimmt, so lange $m$ kleiner bleibt als die zuletzt eliminirte Primzahl, und dass also durch die Wahl eines hinreichend grossen Werthes $n$ diese Uebereinstimmung bis zu jeder vorher vorgeschriebenen Grösse der Zahl $m$ getrieben werden kann, so ist hiermit allein doch keineswegs erwiesen, dass mit unbegrenzt wachsendem $n$ der mittlere Werth der Function $f^{(n)}(m)$ sich dem mittlern Werthe der Function $f^\infty(m)$, d. h. dem Werthe $1$ unbegrenzt nähert. In welcher Weise der Verf. diese Lücke auszufüllen beabsichtigte, lässt sich aus den vorhandenen Papieren nicht mit Sicherheit erkennen; doch führt die schon oben (in der Note zu I) mitgetheilte Formel
\[
1+4\{A-\frac A3+\frac A5-\frac A7+\frac A9-\frac A{11}\ldots\}
\]
für die Anzahl der Paare von Zahlen, deren Quadratsumme den Werth $A$ nicht übertrifft, zu der Vermuthung, dass der Verf., mit Umgehung des unendlichen Productes, für den mittlern Werth der Function $f(m)$ unmittelbar die unendliche Reihe
\[
\Sigma\left(\frac{-D}n\right)\frac1n
\]
gefunden hat, in welcher $n$ der Grösse nach alle positiven ganzen Zahlen durchlaufen muss, die relative Primzahlen zu $2D$ sind. Die einfachste Art, diesen Uebergang anzudeuten, scheint die folgende zu sein.

Ist $\mu$ der grösste aller derjenigen Divisoren einer Zahl $m$, welche relative Primzahlen zu $2D$ sind, und setzt man $\theta(m)=f(\mu)$, so ist $\theta(m)$ diejenige Function, welche durch Elimination aller in $2D$ aufgehenden Primzahlen aus $f(m)$ entsteht, und deren mittlerer Werth nach dem Obigen mit demjenigen der Function $f(m)$ übereinstimmt. Da nun $\theta(m)=\Sigma\left(\frac{-D}n\right)$ ist, wo $n$ alle Divisoren von $\mu$, d. h. alle diejenigen Divisoren von $m$ durchläuft, welche relative Primzahlen zu $2D$ sind, so ergiebt sich die der obigen analoge Formel
\[
\Theta(m)=\theta(1)+\theta(2)+\ldots+\theta(m)=\Sigma\left(\frac{-D}n\right)\frac mn
\]
wo in der Summe rechter Hand der Buchstabe $n$ alle relativen Primzahlen zu $2D$ durchläuft, und von dem Quotienten $\frac mn$ immer nur die grösste in ihm enthaltene ganze Zahl beizubehalten ist. Ordnet man die Glieder dieser Reihe so, dass die Zahlen $n$ ihrer Grösse nach wachsend auf einander folgen, so nimmt der Factor $\frac mn$ fortwährend ab oder doch wenigstens nie zu, und die Reihe bricht ab, sobald $n>m$ wird. Ausserdem ergiebt sich aus dem Fundamentaltheorem in der Theorie der quadratischen Reste und aus der Verallgemeinerung desselben, dass die Summe von je $\varphi(4D)$ auf einander folgenden Werthen des Factors $\left(\frac{-D}n\right)$ verschwindet, woraus folgt, dass die Summe von noch so vielen auf einander folgenden Werthen
\SourceLeaf{307}%
desselben ihrem absoluten Werth nach die endliche, nur von dem Determinant $D$ abhängige Grösse $\Delta=\varphi(2D)$ niemals übertrifft. Verbindet man diese beiden Bemerkungen mit einander, so findet man leicht, dass die Summe aller auf das Glied $\left(\frac{-D}n\right)\frac mn$ folgenden Glieder absolut genommen kleiner als $\Delta\frac mn$ ist, und dasss folglich der Quotient $\Theta(m):m$ bei unendlich wachsendem $m$ die in der angegebenen Art geordnete, convergirende unendliche Reihe
\[
\Sigma\left(\frac{-D}n\right)\frac1n
\]
zum Grenzwerthe hat. Nachdem so der gemeinschaftliche mittlere Werth der Functionen $\theta(m)$ und $f(m)$ gefunden ist, erhält man unmittelbar
\[
k=\frac{\epsilon\surd D}\pi\Sigma\left(\frac{-D}n\right)\frac1n
\]

Es verdient noch bemerkt zu werden, dass die Artikel 6 und 8 der Abhandlung II auf eine in mancher Beziehung einfachere und auch leicht auszuführende Behandlungsweise des Problems hindeuten, bei welcher nur die Darstellungen ungerader oder sogar nur solcher Zahlen betrachtet werden, die relative Primzahlen zu $2D$ sind.
\BookRule{35mm}

\pdfbookmark[2]{Zu VI und VII.}{orig-nexus-remarks-vi-vii}
\begin{center}\large Zu VI und VII.\end{center}

Die Art, wie der Verf. die Summation der Reihe $\Sigma\left(\frac{-D}n\right)\frac1n$ ausgeführt hat, ergiebt sich aus einigen speciellen Beispielen, welche sich auf einzelnen Blättern vorfinden.

Ist $D\equiv3\pmod4$, so folgt aus dem Fundamentaltheorem in der Theorie der quadratischen Reste mit Benutzung der Reihe
\[
\operatorname{cotang}u=\frac1u+\frac1{u-\pi}+\frac1{u+\pi}+\frac1{u-2\pi}+\frac1{u+2\pi}+\ldots
\]
dass
\[
\Sigma\left(\frac{-D}n\right)\frac1n=\Sigma\left(\frac nD\right)\frac1n=\frac\pi{2D}\Sigma\left(\frac\nu D\right)\operatorname{cotang}\frac{\nu\pi}{2D}
\]
ist, wo $\nu$ alle relativen Primzahlen zu $2D$ durchläuft, die kleiner als $D$ sind; setzt man
\[
\surd-1=i,\quad\cos\frac{2\pi}D+i\sin\frac{2\pi}D=r
\]
und bezeichnet mit $\mu$ alle relativen Primzahlen zu $D$, welche nicht grösser als $D$ sind, so lässt sich die vorstehende Summe leicht in die folgende umformen
\[
\Sigma\left(\frac{-D}n\right)\frac1n=\frac{\pi i}{4D}\left(\frac2D\right)\Sigma\left(\frac\mu D\right)\frac{r^\mu-1}{r^\mu+1}
\]
Wendet man nun die für jede Wurzel $\omega$ der Gleichung $\omega^D=1$ gültige Formel
\SourceLeaf{308}%
\[
\frac{\omega-1}{\omega+1}=\Sigma(-1)^{\alpha-1}\omega^\alpha
\]
an, in welcher $\alpha$ die Zahlen $1,2,3\ldots(D-1)$ durchlaufen muss, so erhält man durch Umkehrung der Summationsordnung
\[
\Sigma\left(\frac{-D}n\right)\frac1n=\frac{\pi i}{4D}\left(\frac2D\right)\Sigma(-1)^{\alpha-1}\Sigma\left(\frac\mu D\right)r^{\alpha\mu}
\]
Die auf $\mu$ bezügliche Summation lässt sich bekanntlich mit Hülfe der in der Abhandlung \emph{Summatio quarundam serierum singularium} bewiesenen Sätze ausführen; beschränkt man sich auf den Fall, in welchem $D$ durch kein Quadrat theilbar ist, so findet man allgemein
\[
\Sigma\left(\frac\mu D\right)r^{\alpha\mu}=\left(\frac\alpha D\right)i^{\left(\frac{D-1}2\right)^2}\surd D
\]
wo $\left(\frac\alpha D\right)=0$ gesetzt werden muss, falls $\alpha$ keine relative Primzahl zu $D$ ist. In dem Fall $D\equiv3\pmod4$ erhält man daher
\[
\Sigma\left(\frac{-D}n\right)\frac1n=\frac\pi{4\surd D}\left(\frac2D\right)\Sigma(-1)^\alpha\left(\frac\alpha D\right)=\frac\pi{2\surd D}\Sigma\left(\frac{\alpha^{\prime}}D\right)
\]
wo $\alpha^{\prime}$ alle relativen Primzahlen zu $D$ durchläuft, die kleiner als $\frac12D$ sind; da endlich $\epsilon=2$ ist, so wird die Anzahl der Classen
\[
k=\Sigma\left(\frac{\alpha^{\prime}}D\right)
\]

Ist dagegen $D\equiv1\pmod4$, so erhält man mit Benutzung der Reihe
\[
\operatorname{cosec}u=\frac1u-\frac1{u-\pi}-\frac1{u+\pi}+\frac1{u-2\pi}+\frac1{u+2\pi}-\ldots
\]
auf ähnliche Weise
\[
\begin{aligned}
\Sigma\left(\frac{-D}n\right)\frac1n&=\Sigma(-1)^{\frac{n-1}2}\left(\frac nD\right)\frac1n
=\frac\pi{2D}\Sigma(-1)^{\frac{\nu-1}2}\left(\frac\nu D\right)\operatorname{cosec}\frac{\nu\pi}{2D}\\
&=\frac\pi{2D}\Sigma\left(\frac\mu D\right)\frac{r^\mu}{r^{2\mu}+1}
\end{aligned}
\]
wo die Buchstaben $\nu$ und $\mu$ die frühere Bedeutung haben; schliesst man den evidenten Fall $D=1$ aus und wendet die für jede Wurzel $\omega$ der Gleichung $\omega^D=1$ (mit Ausnahme von $\omega=1$) gültige Formel
\[
\frac\omega{\omega\omega+1}=1+\Sigma\omega^{4\alpha^{\prime\prime}}+\Sigma\omega^{D-4\alpha^{\prime\prime}}
\]
an, in welcher $\alpha^{\prime\prime}$ die Zahlen $1,2,3\ldots\frac14(D-1)$ durchlaufen muss, so ergiebt sich, wieder unter der Beschränkung, dass $D$ durch kein Quadrat theilbar ist,
\[
\Sigma\left(\frac{-D}n\right)\frac1n=\frac\pi{\surd D}\Sigma\left(\frac{\alpha^{\prime\prime}}D\right)
\]
und hieraus, da $\epsilon=2$ ist,
\[
k=2\Sigma\left(\frac{\alpha^{\prime\prime}}D\right)
\]

\SourceLeaf{309}%
Ganz ähnlich würden sich die Fälle behandeln lassen, in welchen $D$ gerade ist. —

Was die Bestimmung der Classen-Anzahl für \emph{positive} Determinanten $D$ betrifft, so finden sich ausser der im Text mitgetheilten Schlussformel nur einzelne geometrische Figuren vor, welche Hyperbel-Sectoren von endlichen Dimensionen darstellen, und neben denselben Ungleichungen, durch welche die Punkte, deren Coordinaten die Variabeln der quadratischen Formen sind, in das Innere eines solchen Hyperbel-Sectors gedrängt werden. Diese Hyperbel-Sectoren treten an die Stelle der Ellipsen, welche den quadratischen Formen von negativen Determinanten entsprechen, und durch die Bestimmung ihres Flächeninhalts ergiebt sich wieder die mittlere Darstellungsanzahl, wenn nämlich nur solche Darstellungen zugelassen werden, bei welchen die Variabeln den eben erwähnten Ungleichungen Genüge leisten. Andererseits dienen diese Ungleichungen dazu, aus den unendlich vielen Darstellungen einer Zahl $m$, welche alle zu einer und derselben Wurzel $n$ der Congruenz $nn-D\equiv0\pmod{\frac m{\mu\mu}}$ gehören und welche den sämmtlichen Auflösungen der Gleichung $tt-Duu=1$ entsprechen (vergl. Disqq. Arithm. art. 205), eine einzige zu isoliren und alle andern auszuschliessen. Die Anzahl aller zugelassenen Darstellungen der Zahl $m$ durch den Complex aller nicht eigentlich äquivalenten formae proprie primitivae ist dann gleich dem Werth der Function $f(m)$, in welcher nur $-D$ durch $D$ zu ersetzen ist, und aus der Betrachtung der Eigenschaften derselben ergiebt sich, wie früher bei negativen Determinanten, ein zweiter Ausdruck für die mittlere Darstellungsanzahl; die Vergleichung desselben mit dem vorher durch geometrische Betrachtungen abgeleiteten Werthe führt dann unmittelbar zu der Bestimmung der Anzahl der Classen.
\BookRule{35mm}

\pdfbookmark[2]{Zu VIII.}{orig-nexus-remarks-viii}
\begin{center}\large Zu VIII.\end{center}

Hier bedeutet $p$ eine positive Primzahl von der Form $4n+1$; die Bezeichnung stimmt mit der in der Abhandlung \emph{Theoria residuorum biquadraticorum} I. art. 23 angewendeten überein; es ist also
\[
\begin{gathered}
f\equiv1\pdot2\pdot3\dotsfour\tfrac12(p-3)\pdot\tfrac12(p-1)\pmod p\\
p=aa+bb;\quad a\equiv1\pmod4;\quad b\equiv af\pmod p
\end{gathered}
\]
die mit $\alpha,\beta$ bezeichneten Zahlen sind durch die Zerlegung $p=\alpha\alpha+2\beta\beta$ bestimmt. Die Columne $f$ ist den beiden vorgefundenen Tabellen hinzugefügt; ausserdem sind einige Lücken in denselben ausgefüllt.

Der im Text aufgestellte Satz hängt mit dem biquadratischen Charakter der Zahl $2$ zusammen; da nämlich (vergl. \emph{Theoria resid. biqu.} I. art. 21)
\[
2^{\frac{p-1}4}\equiv f^{\frac12 b}\pmod p
\]
ist, so folgt aus der Congruenz
\[
b\equiv2m+a-1\pmod8
\]
die andere
\SourceLeaf{310}%
\[
2^{\frac{p-1}4}\equiv f^{m+\frac{a-1}2}\pmod p
\]
und umgekehrt jene aus dieser. Der Beweis dieser letztern Congruenz ergiebt sich leicht auf folgende Art. Ist $\mu$ die Anzahl der quadratischen Reste $\alpha_1$, welche zwischen $0$ und $\frac14p$ liegen, so ist (nach VII)
\[
m=2\mu-\tfrac14(p-1)
\]
und die Anzahl der quadratischen Reste $\alpha_2$, welche zwischen $\frac14p$ und $\frac12p$ liegen, ist $=\frac14(p-1)-\mu$. Ist nun $p\equiv1\pmod8$, also die Zahl $2$ quadratischer Rest, so stimmen die Zahlen $2\alpha_1$ und $p-2\alpha_2$ im Complex mit den Zahlen $\alpha_1$ und $\alpha_2$ überein, und bezeichnet man das Product dieser Zahlen mit $A$, so ergiebt sich
\[
2^{\frac{p-1}4}A\equiv(-1)^{\frac14(p-1)-\mu}A\pmod p
\]
und folglich
\[
2^{\frac{p-1}4}\equiv(-1)^\mu\equiv f^{2\mu}\equiv f^{m+\frac14(p-1)}\pmod p
\]
da ferner in diesem Fall $b\equiv0\pmod4$, und folglich
\[
\frac{p-1}4=(a+1)\frac{a-1}4+\frac{bb}4\equiv2\frac{a-1}4\equiv\frac{a-1}2\pmod4
\]
ist, so erhält man die zu beweisende Congruenz
\[
2^{\frac{p-1}4}\equiv f^{m+\frac{a-1}2}\pmod p
\]

Ist dagegen $p\equiv5\pmod8$, also die Zahl $2$ quadratischer Nichtrest, so stimmen die Zahlen $2\alpha_1$ und $p-2\alpha_2$ mit den sämmtlichen zwischen $0$ und $\frac12p$ liegenden quadratischen Nichtresten überein; bezeichnet man ihr Product mit $B$, und das Product der Zahlen $\alpha_1$ und $\alpha_2$ wieder mit $A$, so ist
\[
f\equiv AB,\quad(-1)^{\frac{p-1}4-\mu}2^{\frac{p-1}4}A\equiv B\pmod p
\]
erhebt man diese beiden Congruenzen zum Quadrat, indem man berücksichtigt, dass
\[
ff\equiv-1,\quad2^{\frac{p-1}2}\equiv-1\pmod p
\]
ist, so erhält man
\[
-1\equiv AABB,\quad-AA\equiv BB
\]
und hieraus $A^4\equiv+1$; da nun $A$ ein Product aus quadratischen Resten, also $AA$ ein Product aus biquadratischen Resten und folglich selbst ein biquadratischer Rest ist, so muss $AA\equiv+1$ sein, weil $-1$ ein biquadratischer Nichtrest ist. Hieraus folgt

\SourceLeaf{311}%
\[
(-1)^{\frac{p-1}4-\mu}2^{\frac{p-1}4}\equiv AB\equiv f\pmod p
\]
und
\[
2^{\frac{p-1}4}\equiv(-1)^{\mu-1}f\equiv f^{2\mu-1}\equiv f^{m+\frac{p-5}4}\pmod p
\]
da endlich in diesem Fall $b\equiv2\pmod4$, und folglich
\[
\frac{p-5}4=(a+1)\frac{a-1}4+\frac{bb-4}4\equiv2\frac{a-1}4\equiv\frac{a-1}2\pmod4
\]
ist, so erhält man wieder die zu beweisende Congruenz
\[
2^{\frac{p-1}4}\equiv f^{m+\frac{a-1}2}\pmod p
\]
\BookRule{35mm}

\pdfbookmark[2]{Zu IX.}{orig-nexus-remarks-ix}
\begin{center}\large Zu IX.\end{center}

Es sei $p$ eine positive ungerade durch kein Quadrat theilbare Zahl, und
\[
S_r=\Sigma\left(\frac{s_r}p\right)
\]
wo $s_r$ alle relativen Primzahlen zu $p$ durchlaufen muss, welche zwischen $(r-1)\frac p8$ und $r\frac p8$ liegen; bezeichnet man die Anzahlen der nicht eigentlich äquivalenten formae proprie primitivae für die Determinanten $-p$ und $-2p$ resp. mit $C_1$ und $C_2$, so ist (vergl. \textsc{Dirichlet} Recherches sur diverses applications etc. §. 11 in \textsc{Crelle}'s Journal XXI)
\[
C_1=2(S_1+S_2),\quad C_2=2(S_1-S_4)
\]
oder
\[
C_1=S_1+S_2+S_3+S_4,\quad C_2=2(S_2+S_3)
\]
je nachdem $p\equiv1$ oder $\equiv3\pmod4$ ist. Bedenkt man ferner, dass die Zahlen $s_1$ und $s_2$ im Complex mit den Zahlen $2s_1$ und $p-2s_4$, und ebenso die Zahlen $s_3$ und $s_4$ im Complex mit den Zahlen $2s_2$ und $p-2s_3$ übereinstimmen, und dass im Falle $p\equiv1\pmod4$ die Summe $S_1+S_2+S_3+S_4=0$ ist, so ergeben sich in beiden Fällen noch zwei neue Relationen zwischen den vier Summen $S_1,S_2,S_3,S_4$, so dass jede derselben durch $C_1$ und $C_2$ ausgedrückt werden kann. Man erhält auf diese Weise, wenn $p\equiv1\pmod4$ ist,
\[
\begin{aligned}
S_1=S_8&=\tfrac14\left(\frac2p\right)C_1+\tfrac14C_2\\
S_2=S_7&=\tfrac14\left(2-\left(\frac2p\right)\right)C_1-\tfrac14C_2\\
S_3=S_6&=-\tfrac14\left(2+\left(\frac2p\right)\right)C_1+\tfrac14C_2\\
S_4=S_5&=\tfrac14\left(\frac2p\right)C_1-\tfrac14C_2
\end{aligned}
\]
\SourceLeaf{312}%
und, wenn $p\equiv3\pmod4$ ist
\[
\begin{aligned}
S_1=-S_8&=\tfrac14\left(3+\left(\frac2p\right)\right)C_1-\tfrac14C_2\\
S_2=-S_7&=-\tfrac14\left(1-\left(\frac2p\right)\right)C_1+\tfrac14C_2\\
S_3=-S_6&=\tfrac14\left(1-\left(\frac2p\right)\right)C_1+\tfrac14C_2\\
S_4=-S_5&=\tfrac14\left(1-\left(\frac2p\right)\right)C_1-\tfrac14C_2
\end{aligned}
\]

Ist $p$ eine Primzahl, so findet man hieraus unmittelbar die im Text angegebenen Formeln für die Anzahl der quadratischen Reste, welche in den einzelnen Octanten enthalten sind.
\BookRule{35mm}

\pdfbookmark[2]{Zu X.}{orig-nexus-remarks-x}
\begin{center}\large Zu X.\end{center}

Es sei $p$ eine positive und durch kein Quadrat theilbare Zahl von der Form $6n\pm1$, und
\[
S_r=\Sigma\left(\frac{s_r}p\right)
\]
wo $s_r$ alle relativen Primzahlen zu $p$ durchlaufen muss, welche zwischen $(r-1)\frac p{12}$ und $r\frac p{12}$ liegen; bezeichnet man die Anzahlen der nicht eigentlich äquivalenten formae proprie primitivae für die Determinanten $-p$ und $-3p$ mit $C_1$, $C_3$, so findet man leicht (vergl. \textsc{Dirichlet} Recherches etc. §. 11 oder die Note zu VI und VII)
\[
C_1=2(S_1+S_2+S_3),\quad C_3=2(S_1+S_2-S_5-S_6)
\]
oder
\[
C_1=S_1+S_2+S_3+S_4+S_5+S_6,\quad C_3=2(S_2+S_3+S_4+S_5)
\]
je nachdem $p\equiv1$ oder $\equiv3\pmod4$ ist. Berücksichtigt man ferner, dass
\begin{center}\small
\begin{tabular}{@{}ccccccl@{}}
die&Zahlen&$s_1$ und $s_2$&mit&den&Zahlen&$2s_1$ und $p-2s_6$\\
„&„&$s_3$ und $s_4$&„&„&„&$2s_2$ und $p-2s_5$\\
„&„&$s_5$ und $s_6$&„&„&„&$2s_3$ und $p-2s_4$
\end{tabular}
\end{center}
und ebenso
\begin{center}\small
\begin{tabular}{@{}ccccccl@{}}
die&Zahlen&$s_1,s_2,s_3$&mit&den&Zahlen&$3s_1,\ 3s_5-p,\ p-3s_4$\\
„&„&$s_4,s_5,s_6$&„&„&„&$3s_2,\ 3s_6-p,\ p-3s_3$
\end{tabular}
\end{center}
übereinstimmen, und dass im Falle $p\equiv1\pmod4$ die Summe $S_1+S_2+S_3+S_4+S_5+S_6=0$ ist, so erhält man ausser den beiden obigen noch vier neue Relationen zwischen den sechs Summen $S_1,S_2\ldots S_6$, so dass dieselben sämmtlich aus $C_1$ und $C_3$ bestimmt werden können. Man erhält auf diese Weise, wenn $p\equiv1\pmod4$ ist,
\SourceLeaf{313}%
\[
\begin{aligned}
S_1=S_{12}&=\tfrac14\left(1+\left(\frac3p\right)\right)C_1+\tfrac1{12}\left(1+\left(\frac2p\right)\right)C_3\\
S_2=S_{11}&=-\tfrac14\left(1+\left(\frac3p\right)\right)C_1+\tfrac1{12}\left(1+\left(\frac2p\right)\right)C_3\\
S_3=S_{10}&=\tfrac12C_1-\tfrac16\left(1+\left(\frac2p\right)\right)C_3\\
S_4=S_9&=-\tfrac12C_1-\tfrac16\left(2-\left(\frac2p\right)\right)C_3\\
S_5=S_8&=\tfrac14\left(1+\left(\frac3p\right)\right)C_1-\tfrac1{12}\left(5-\left(\frac2p\right)\right)C_3\\
S_6=S_7&=-\tfrac14\left(1+\left(\frac3p\right)\right)C_1+\tfrac1{12}\left(1+\left(\frac2p\right)\right)C_3
\end{aligned}
\]
und, wenn $p\equiv3\pmod4$ ist,
\[
\begin{aligned}
S_1=-S_{12}&=\tfrac1{12}\left(9+3\left(\frac2p\right)-\left(\frac3p\right)+\left(\frac6p\right)\right)C_1-\tfrac14C_3\\
S_2=-S_{11}&=\tfrac14\left(-1+\left(\frac2p\right)+\left(\frac3p\right)-\left(\frac6p\right)\right)C_1+\tfrac14C_3\\
S_3=-S_{10}&=\tfrac16\left(-\left(\frac3p\right)+\left(\frac6p\right)\right)C_1\\
S_4=-S_9&=\tfrac16\left(3-2\left(\frac3p\right)-\left(\frac6p\right)\right)C_1\\
S_5=-S_8&=\tfrac14\left(-1-\left(\frac2p\right)+\left(\frac3p\right)+\left(\frac6p\right)\right)C_1+\tfrac14C_3\\
S_6=-S_7&=\tfrac1{12}\left(3-3\left(\frac2p\right)+\left(\frac3p\right)-\left(\frac6p\right)\right)C_1-\tfrac14C_3
\end{aligned}
\]

Ist $p$ eine Primzahl, so findet man aus dem ersten System die im Text angegebenen Formeln; für die andern Fälle erhält man ähnliche Formeln aus dem zweiten System.
\begin{flushright}\textsc{R. Dedekind.}\end{flushright}
\BookRule{55mm}

\clearpage
\GaussNewcommand{\BookRunningTitle}{Geometrische Seite der ternären Formen}
\SourceLeaf{315}%
\pdfbookmark[0]{Geometrische Seite der ternären Formen}{orig-ternary-geometry}\hypertarget{orig-ternary-geometry}{}\zlabel{orig-ternary-geometry}
\begin{center}\Large\bfseries GEOMETRISCHE SEITE DER TERNÄREN FORMEN.\end{center}
\BookRule{30mm}

Ein Punkt im Raume $(0)$ sei als Anfangspunkt angenommen. Der Uebergang von da zu drei andern Punkten $P,P^{\prime},P^{\prime\prime}$, die mit jenem nicht in einer Ebene liegen, sei resp. $t,t^{\prime},t^{\prime\prime}$; wo, so oft keine Verwechslung möglich ist, die Punkte $P,P^{\prime},P^{\prime\prime}$ selbst durch $(t)$. $(t^{\prime})$, $(t^{\prime\prime})$ bezeichnet werden mögen.

Es sei ferner allgemein $(t,t^{\prime})$ das Product der Länge der beiden Linien $t,t^{\prime}$ in den Cosinus ihrer Neigung etc.

Man hat allgemein $(\alpha t+\alpha^{\prime}t^{\prime}+\alpha^{\prime\prime}t^{\prime\prime}+\ldots\quad\varbeta u+\varbeta^{\prime}u^{\prime}+\varbeta^{\prime\prime}u^{\prime\prime}+\mathinner{.\,.})$ wenn man die Multiplication
\[
(\alpha t+\alpha^{\prime}t^{\prime}+\alpha^{\prime\prime}t^{\prime\prime}+\mathinner{.\,.})\times(\varbeta u+\varbeta^{\prime}u^{\prime}+\varbeta^{\prime\prime}u^{\prime\prime}+\mathinner{.\,.})
\]
ausführt und statt $tu,\allowbreak tu^{\prime},\allowbreak tu^{\prime\prime},\allowbreak t^{\prime}u^{\prime},\allowbreak t^{\prime}u^{\prime\prime}\mathinner{.\,.}$ u. s. w. $(t,u),\allowbreak(t,u^{\prime}),\allowbreak(t,u^{\prime\prime}),\allowbreak(t^{\prime},u^{\prime}),\allowbreak(t^{\prime},u^{\prime\prime})$ u. s. w. schreibt.

Jeder Punkt im Raume wird durch ein Trinomium
\[
(xt+x^{\prime}t^{\prime}+x^{\prime\prime}t^{\prime\prime})
\]
dargestellt werden können.

Für alle Punkte, die in einer bestimmten Ebene liegen, wird dann eine Gleichung
\[
\lambda x+\lambda^{\prime}x^{\prime}+\lambda^{\prime\prime}x^{\prime\prime}=L
\]

\SourceLeaf{316}%
statt finden, wo $\lambda,\lambda^{\prime},\lambda^{\prime\prime},L$ bestimmte Zahlen bedeuten. Für eine Ebene durch die drei Punkte $\mu t,\mu^{\prime}t^{\prime},\mu^{\prime\prime}t^{\prime\prime}$ ist
\[
\lambda\mu=\lambda^{\prime}\mu^{\prime}=\lambda^{\prime\prime}\mu^{\prime\prime}=L
\]

Schreibt man
\[
\begin{gathered}
(t,t)=a,\quad(t^{\prime},t^{\prime})=a^{\prime},\quad(t^{\prime\prime},t^{\prime\prime})=a^{\prime\prime},\\
(t^{\prime},t^{\prime\prime})=b,\quad(t,t^{\prime\prime})=b^{\prime},\quad(t,t^{\prime})=b^{\prime\prime}
\end{gathered}
\]
und
\[
\begin{gathered}
a^{\prime}a^{\prime\prime}-bb=A,\quad aa^{\prime\prime}-b^{\prime}b^{\prime}=A^{\prime},\quad aa^{\prime}-b^{\prime\prime}b^{\prime\prime}=A^{\prime\prime}\\
b^{\prime}b^{\prime\prime}-ab=B,\quad bb^{\prime\prime}-a^{\prime}b^{\prime}=B^{\prime},\quad bb^{\prime}-a^{\prime\prime}b^{\prime\prime}=B^{\prime\prime}\\
D=aa^{\prime}a^{\prime\prime}+2bb^{\prime}b^{\prime\prime}-abb-a^{\prime}b^{\prime}b^{\prime}-a^{\prime\prime}b^{\prime\prime}b^{\prime\prime}
\end{gathered}
\]
so ist
\[
\begin{array}{rclll}
T&=&At+B^{\prime\prime}t^{\prime}+B^{\prime}t^{\prime\prime}&\text{senkrecht gegen}&t^{\prime}\text{ und }t^{\prime\prime}\\
T^{\prime}&=&B^{\prime\prime}t+A^{\prime}t^{\prime}+Bt^{\prime\prime}&&t\text{ und }t^{\prime\prime}\\
T^{\prime\prime}&=&B^{\prime}t+Bt^{\prime}+A^{\prime\prime}t^{\prime\prime}&&t\text{ und }t^{\prime}
\end{array}
\]
und allgemein, wenn
\[
\lambda x+\lambda^{\prime}x^{\prime}+\lambda^{\prime\prime}x^{\prime\prime}=L
\]
die Gleichung einer Ebene ist, so wird die Linie
\[
\lambda T+\lambda^{\prime}T^{\prime}+\lambda^{\prime\prime}T^{\prime\prime}
\]
gegen dieselbe senkrecht sein.

Es ist dann ferner
\[
\begin{aligned}
aT+b^{\prime\prime}T^{\prime}+b^{\prime}T^{\prime\prime}&=Dt\\
b^{\prime\prime}T+a^{\prime}T^{\prime}+bT^{\prime\prime}&=Dt^{\prime}\\
b^{\prime}T+bT^{\prime}+a^{\prime\prime}T^{\prime\prime}&=Dt^{\prime\prime}
\end{aligned}
\]
und die Linien $t,t^{\prime},t^{\prime\prime}$ sind senkrecht gegen die Ebenen, deren Gleichungen
\[
\begin{aligned}
ax+b^{\prime\prime}x^{\prime}+b^{\prime}x^{\prime\prime}&=\mathrm{Const}\\
b^{\prime\prime}x+a^{\prime}x^{\prime}+bx^{\prime\prime}&=\mathrm{Const}\\
b^{\prime}x+bx^{\prime}+a^{\prime\prime}x^{\prime\prime}&=\mathrm{Const}
\end{aligned}
\]

\SourceLeaf{317}%
Der doppelte Flächeninhalt des Dreiecks durch die Punkte $mt,m^{\prime}t^{\prime},m^{\prime\prime}t^{\prime\prime}$ ist aequal der Quadratwurzel aus dem Werthe der Form
\[
F\ldots\left(\begin{smallmatrix}A,&A^{\prime},&A^{\prime\prime}\\B,&B^{\prime},&B^{\prime\prime}\end{smallmatrix}\right)
\]
wenn substituirt wird $X=m^{\prime}m^{\prime\prime},X^{\prime}=mm^{\prime\prime},X^{\prime\prime}=mm^{\prime}$, während der sechsfache Cubikinhalt der Pyramide, die sich dadurch mit dem $0$ Punkte bildet, $=mm^{\prime}m^{\prime\prime}\surd D$ wird, folglich ist das Perpendikel
\[
=\surd\frac{D}{F(\frac1m,\frac1{m^{\prime}},\frac1{m^{\prime\prime}})}
\]
$T,T^{\prime},T^{\prime\prime}$ beziehen sich ebenso auf die Form $\left(\begin{smallmatrix}AD,&A^{\prime}D,&A^{\prime\prime}D\\BD,&B^{\prime}D,&B^{\prime\prime}D\end{smallmatrix}\right)$ wie $t,t^{\prime},t^{\prime\prime}$ auf $\left(\begin{smallmatrix}a,&a^{\prime},&a^{\prime\prime}\\b,&b^{\prime},&b^{\prime\prime}\end{smallmatrix}\right)$

Die drei Wurzeln der Gleichung
\[
0=p^3-pp(a+a^{\prime}+a^{\prime\prime})+p(A+A^{\prime}+A^{\prime\prime})-D
\]
stellen die Quadrate der drei Hauptaxen eines in dasjenige Parallelepipedum einbeschriebenen Ellipsoids vor, auf welches sich die ternäre positive Form
\[
\left(\begin{smallmatrix}a,&a^{\prime},&a^{\prime\prime}\\b,&b^{\prime},&b^{\prime\prime}\end{smallmatrix}\right)
\quad\text{mit Adjuncte }\left(\begin{smallmatrix}A,&A^{\prime},&A^{\prime\prime}\\B,&B^{\prime},&B^{\prime\prime}\end{smallmatrix}\right)
\quad\text{und Determ. }=-D
\]
bezieht.
\BookRule{.30\textwidth}

\subsection*{Beziehung der Raumverhältnisse auf ein gegebenes Tetraeder.}
\pdfbookmark[1]{Beziehung der Raumverhältnisse auf ein gegebenes Tetraeder}{orig-ternary-tetraeder}
Es seien $(0),(1),(2),(3)$ die vier Ecken, gegenüberstehenden Flächen und Perpendikel. Es kommen dann jedem Punkte des Raums $P$ gegen einen beliebigen Anfangspunkt $M$ vier Coordinaten zu $x,x^{\prime},x^{\prime\prime},x^{\prime\prime\prime}$, unter welchen aber die Relation
\[
x+x^{\prime}+x^{\prime\prime}+x^{\prime\prime\prime}=0
\]
Statt findet. Es bedeutet nemlich $x$ den Quotienten, wenn man die Distanz des
\SourceLeaf{318}%
Punktes $P$ von einer durch $M$ mit dem Planum $(0)$ parallel gelegten Ebene mit dem Perpendikel $(0)$ dividirt u. s. f.

Allgemein ist dann
\[
\begin{aligned}
-(PM)^2={}&xx^{\prime}(01)^2+xx^{\prime\prime}(02)^2+xx^{\prime\prime\prime}(03)^2\\
&+x^{\prime}x^{\prime\prime}(12)^2+x^{\prime}x^{\prime\prime\prime}(13)^2+x^{\prime\prime}x^{\prime\prime\prime}(23)^2
\end{aligned}
\]
\BookRule{.30\textwidth}

\emph{Das Grundgesetz der Crystallisation} lässt sich am kürzesten so aussprechen: Zwischen je fünf Ebenen, welche dabei vorkommen, gibt es folgende Relation:

Sind ihre Normalen auf der Kugelfläche $(0),(1),(2),(3),(4)$, so sind allezeit die Producte $\sin102\pdot\sin304$, $\sin103\pdot\sin204$, $\sin203\pdot\sin104$ in einem rationalen Verhältnisse; ist dies wie $\alpha:\beta:\gamma$, so ist $\beta=\alpha+\gamma$.

Sind die Coordinaten der $5$ Punkte auf der Kugelfläche
\[
\left.\begin{array}{ccc}
a&b&c\\a^{\prime}&b^{\prime}&c^{\prime}\\a^{\prime\prime}&b^{\prime\prime}&c^{\prime\prime}\\a^{\prime\prime\prime}&b^{\prime\prime\prime}&c^{\prime\prime\prime}\\0&0&1
\end{array}\right\}
\quad\text{so müssen}\quad
\begin{gathered}
(ab^{\prime}-ba^{\prime})\pdot(a^{\prime\prime}b^{\prime\prime\prime}-b^{\prime\prime}a^{\prime\prime\prime})\\
(ab^{\prime\prime}-ba^{\prime\prime})\pdot(a^{\prime\prime\prime}b^{\prime}-b^{\prime\prime\prime}a^{\prime})\\
(ab^{\prime\prime\prime}-ba^{\prime\prime\prime})\pdot(a^{\prime}b^{\prime\prime}-b^{\prime}a^{\prime\prime})
\end{gathered}
\]
in rationalem Verhältnisse stehen.

Allgemein seien $1,2,3,4,5$ die $5$ Punkte auf der Kugelfläche, $0$ der Mittelpunkt; dann stehen, wenn $12$ den körperlichen Inhalt des Tetraeders $0345$ bedeutet
\[
\left.\begin{array}{c}23\pdot45\\24\pdot53\\25\pdot34\end{array}\right\}
\quad\text{in rationalem Verhältnisse}
\]
ebenso
\[
\left.\begin{array}{c}12\pdot34\\13\pdot42\\14\pdot23\end{array}\right\}\quad\text{u. s. f.}
\]

\SourceLeaf{319}%
\subsection*{Transformationen der Form $\left(\begin{smallmatrix}5,&5,&5\\-1,&-1,&-1\end{smallmatrix}\right)$ Det. $=108$}
\pdfbookmark[1]{Transformationen der Form}{orig-ternary-transformationen}
\begin{center}\scriptsize
\setlength{\tabcolsep}{2pt}
\begin{tabular}{ccccc l}
&&&&&Chaux carbonatée\\
$\left\{\begin{smallmatrix}+1&+1&-1\\-1&+1&+1\\+1&-1&+1\end{smallmatrix}\right\}$&
$\begin{gathered}\left(\begin{smallmatrix}17&17&17\\-7&-7&-7\end{smallmatrix}\right)\\36\pdot108\end{gathered}$&&
$\begin{gathered}\left(\begin{smallmatrix}240&240&240\\+168&+168&+168\end{smallmatrix}\right)\\256\pdot11664\end{gathered}$&
$\begin{gathered}\left(\begin{smallmatrix}10&10&10\\+7&+7&+7\end{smallmatrix}\right)\\216\end{gathered}$&equiaxe\\[1.4ex]
$\left\{\begin{smallmatrix}+1&+1&0\\0&+1&+1\\+1&0&+1\end{smallmatrix}\right\}$&
$\begin{gathered}\left(\begin{smallmatrix}8&8&8\\+2&+2&+2\end{smallmatrix}\right)\\4\pdot108\end{gathered}$&
$\begin{gathered}\left(\begin{smallmatrix}4&4&4\\+1&+1&+1\end{smallmatrix}\right)\\54\end{gathered}$&
$\begin{gathered}\left(\begin{smallmatrix}15&15&15\\-3&-3&-3\end{smallmatrix}\right)\\27\pdot108\end{gathered}$&
$\begin{gathered}\left(\begin{smallmatrix}5&5&5\\-1&-1&-1\end{smallmatrix}\right)\\54\end{gathered}$&inverse\\[1.4ex]
$\left\{\begin{smallmatrix}+2&+1&+1\\+1&+2&+1\\+1&+1&+2\end{smallmatrix}\right\}$&
$\begin{gathered}\left(\begin{smallmatrix}20&20&20\\+14&+14&+14\end{smallmatrix}\right)\\16\pdot108\end{gathered}$&
$\begin{gathered}\left(\begin{smallmatrix}10&10&10\\+7&+7&+7\end{smallmatrix}\right)\\216\end{gathered}$&
$\begin{gathered}\left(\begin{smallmatrix}51&51&51\\-21&-21&-21\end{smallmatrix}\right)\\432\pdot108\end{gathered}$&
$\begin{gathered}\left(\begin{smallmatrix}17&17&17\\-7&-7&-7\end{smallmatrix}\right)\\16\pdot108\end{gathered}$&contrastante\\[1.4ex]
$\left\{\begin{smallmatrix}+1&+2&+2\\+2&+1&+2\\+2&+2&+1\end{smallmatrix}\right\}$&
$\begin{gathered}\left(\begin{smallmatrix}29&29&29\\+23&+23&+23\end{smallmatrix}\right)\\25\pdot108\end{gathered}$&&
$\begin{gathered}\left(\begin{smallmatrix}312&312&312\\-138&-138&-138\end{smallmatrix}\right)\\67500\pdot108\end{gathered}$&
$\begin{gathered}\left(\begin{smallmatrix}52&52&52\\-23&-23&-23\end{smallmatrix}\right)\\33750\end{gathered}$&mixte
\end{tabular}\end{center}

Setzt man die ursprüngliche Form allgemein $\left(\begin{smallmatrix}t,&t,&t\\u,&u,&u\end{smallmatrix}\right)$ und eine abgeleitete $\left(\begin{smallmatrix}T,&T,&T\\U,&U,&U\end{smallmatrix}\right)$ so ist
\[
\begin{array}{rll}
1,&T=3t-2u&U=-t+2u\\
2,&T=2t+2u&U=t+3u\\
3,&T=6t+10u&U=5t+11u\\
4,&T=9t+16u&U=8t+17u
\end{array}
\]

Die Form $\left(\begin{smallmatrix}1,&3,&k\\0,&0,&0\end{smallmatrix}\right)$ geht durch die Substitution
\[
\begin{array}{lll}
x=u+u^{\prime}-2u^{\prime\prime}&\text{umgekehrt}&6u=x+3y+2z\\
y=u-u^{\prime}&&6u^{\prime}=x-3y+2z\\
z=u+u^{\prime}+u^{\prime\prime}&&6u^{\prime\prime}=-2x+2z
\end{array}
\]
\[
x\equiv z^{\prime}\pmod3,\quad x\equiv y\pmod2
\]
über in $\left(\begin{smallmatrix}4+k,&4+k,&4+k\\k-2,&k-2,&k-2\end{smallmatrix}\right)$

Um den Kalkspath zu produciren ist $k=0{,}973103$ zu setzen.

Hind die complexen Werthe der orthographischen Projection von drei gleich langen und unter einander senkrechten Graden $a,b,c$, so ist $aa+bb+cc=0$, allgemein kann man setzen, $p$ und $q$ beliebige complexe Zahlen bedeutend
\[
\begin{gathered}
a=(p-q)(q-pii),\quad b=(q-qi)(pii-pi),\\c=(qi-p)(pi-q)
\end{gathered}
\]

\SourceLeaf{320}%
\subsection*{Hexakisoctaeder.}
\pdfbookmark[1]{Hexakisoctaeder}{orig-ternary-hexakisoctaeder}
\begin{center}
\resizebox{!}{14mm}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (210,250);
\begin{pgfinterruptboundingbox}
\draw[line width=2.2bp] (35,22) -- (172,104) -- (33,204) -- cycle;
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (75,125) {\scalebox{3.7}{\ensuremath{pqr}}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}\qquad Gleichung: $px+qy+rz=1$
\end{center}

\begin{center}\emph{Coordinaten.}\end{center}
\begin{center}
\begin{minipage}{.28\textwidth}\centering
\resizebox{\linewidth}{!}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (490,475);
\begin{pgfinterruptboundingbox}
\draw[line width=2.2bp] (255,54) -- (407,169) -- (438,358) -- (256,433) -- (78,363) -- (104,174) -- cycle;
\draw[line width=2.2bp] (255,54) -- (255,259) -- (256,433);
\draw[line width=2.2bp] (104,174) -- (255,259) -- (438,358);
\draw[line width=2.2bp] (78,363) -- (255,259) -- (407,169);
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (196,166) {\scalebox{3.2}{\ensuremath{\varbeta\alpha\gamma}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (313,164) {\scalebox{3.2}{\ensuremath{\alpha\varbeta\gamma}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (158,266) {\scalebox{3.2}{\ensuremath{\gamma\alpha\varbeta}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (361,266) {\scalebox{3.2}{\ensuremath{\alpha\gamma\varbeta}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (196,350) {\scalebox{3.2}{\ensuremath{\gamma\varbeta\alpha}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (311,353) {\scalebox{3.2}{\ensuremath{\varbeta\gamma\alpha}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (257,30) {\scalebox{3.5}{\ensuremath{z}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (43,372) {\scalebox{3.5}{\ensuremath{x1}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (455,370) {\scalebox{3.5}{\ensuremath{y}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (254,452) {\scalebox{3.5}{\ensuremath{2}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (273,260) {\scalebox{3.5}{\ensuremath{3}}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}
\[\alpha<\varbeta<\gamma\]
\end{minipage}\hfill
\begin{minipage}{.68\textwidth}
\[
\begin{array}{rccc}
1.&\dfrac1\gamma&0&0\\[1ex]
2.&\dfrac1{\beta+\gamma}&\dfrac1{\beta+\gamma}&0\\[1ex]
3.&\dfrac1{\alpha+\beta+\gamma}&\dfrac1{\alpha+\beta+\gamma}&\dfrac1{\alpha+\beta+\gamma}
\end{array}
\]
\end{minipage}
\end{center}

Sechsfacher Inhalt einer Elementarpyramide
\[
=\frac1{\gamma\pdot(\beta+\gamma)(\alpha+\beta+\gamma)}
\]
Alle [Flächen] sind um eine Kugel beschrieben, deren Halbmesser
\[
=\frac1{\surd(\alpha\alpha+\beta\beta+\gamma\gamma)}
\]
Doppelte Fläche eines Dreiecks
\[
=\frac{\surd(\alpha\alpha+\beta\beta+\gamma\gamma)}{\gamma(\beta+\gamma)(\alpha+\beta+\gamma)}
\]
Kante
\[
\begin{aligned}
1\pdot2&=\frac{\surd(\beta\beta+\gamma\gamma)}{\gamma(\beta+\gamma)},\\
1\pdot3&=\frac{\surd((\alpha+\beta)^2+2\gamma\gamma)}{\gamma(\alpha+\beta+\gamma)},\\
2\pdot3&=\frac{\surd(2\alpha\alpha+(\beta+\gamma)^2)}{(\beta+\gamma)(\alpha+\beta+\gamma)}
\end{aligned}
\]
Cosinus Kanten Winkel $3\pdot1\pdot2$
\[
=\frac{\alpha\beta+\beta\beta+\gamma\gamma}{\surd(\beta\beta+\gamma\gamma)((\alpha+\beta)^3+2\gamma\gamma)}
\]
Sinus
\[
=\frac{\gamma\pdot\surd(\alpha\alpha+\beta\beta+\gamma\gamma)}{\surd(\beta\beta+\gamma\gamma)((\alpha+\beta)^2+2\gamma\gamma)}
\]

\begin{center}\emph{Vorkommende Werthe.}\end{center}
\begin{center}
\begin{tabular}{rccc l}
&$\alpha$&$\beta$&$\gamma$&\\
7.&0.&0.&1&Hexaeder\\
3.&0.&1.&1&Rhombendodekaeder\\
6.&0.&1.&2&Tetrakishexaeder\\
&0.&1.&3&\\
&0.&2.&3&\\
1.&1.&1.&1&Octaeder\\
5.&1.&1.&2&Trapezicositetraeder\\
&1.&1.&3&\\[1.2ex]
&$\alpha$&$\beta$&$\gamma$&\\
2.&1.&2.&2.&Triakisoctaeder\\
4.&1.&2.&3.&Hexakisoctaeder\\
&1.&2.&4.&\\
2.&1.&3.&3.&Triakisoctaeder\\
4.&1.&3.&5.&Hexakisoctaeder\\
2.&2.&3.&3&Triakisoctaeder\\
&2.&3.&4?&\\
&3.&5.&11&
\end{tabular}
\end{center}
\BookRule{.36\textwidth}

\SourceLeaf{321}%
\section*{BEMERKUNGEN.}
\pdfbookmark[1]{Bemerkungen zur geometrischen Seite der ternären Formen}{orig-ternary-bemerkungen}
\BookRule{.15\textwidth}
Neben den vorstehenden Notizen, welche die in der Anzeige von \textsc{Seeber}'s Untersuchungen der ternären Formen gegebenen Gesichtspunkte theilweise weiter entwickeln, sind in der Handschrift mehre eigne mit einem achtzölligen \textsc{Reichenbach}'schen Theodolithen ausgeführte Crystallmessungen aufgezeichnet. Die einzelnen Protokolle enthalten das jedesmalige Datum der Beobachtung, woraus zu ersehen ist, dass diese Untersuchung dem Monat Juli $1831$ angehört.

Aus der Theorie der indifferenten ternären quadratischen Formen findet sich im handschriftlichen Nachlass nur der folgende, wahrscheinlich in der Zeit der Ausarbeitung der Disqu. Arr. aufgezeichnete Lehrsatz
\begin{quote}
‘Omnes transformationes formae ternariae
\[
\left(\begin{smallmatrix}1,&1,&-1\\0,&0,&0\end{smallmatrix}\right)
\]
in se ipsam exhibentur per formulam
\[
\begin{array}{ccc}
\alpha\delta+\beta\gamma&\alpha\beta-\gamma\delta&\alpha\beta+\gamma\delta\\[.5ex]
\alpha\gamma-\beta\delta&\frac12(\alpha\alpha+\delta\delta-\beta\beta-\gamma\gamma)&\frac12(\alpha\alpha+\gamma\gamma-\beta\beta-\delta\delta)\\[.5ex]
\alpha\gamma+\beta\delta&\frac12(\alpha\alpha+\beta\beta-\gamma\gamma-\delta\delta)&\frac12(\alpha\alpha+\beta\beta+\gamma\gamma+\delta\delta)
\end{array}
\]
acceptis $\alpha,\beta,\gamma,\delta$ ita ut fiat $\alpha\delta-\beta\gamma=1$.’
\end{quote}

Es entstehen nemlich alle Transformationen, in denen die neun Coëfficienten ganze Zahlen sind, wenn für $\alpha,\beta,\gamma,\delta$ sowohl alle die der Bedingungsgleichung genügenden ganzen Zahlen und zwar zwei gerade und zwei ungerade gesetzt werden, als auch alle die ungeraden Vielfache von $\surd\frac12$, welche dieselbe Bedingungsgleichung $\alpha\delta-\beta\gamma=1$ erfüllen.

\SourceLeaf{322}%
Zu Seite $309$. Chaux carbonatée équiaxe, inverse, contrastante und mixte sind die von \textsc{Hauy} (Traité de Minéralogie $1801$ Tome II pag. $132$, $137$) gebrauchten Benennungen.

Die Tafel der Transformationen der Form $\left(\begin{smallmatrix}5,&5,&5\\1,&1,&1\end{smallmatrix}\right)$ enthält in der ersten Verticalreihe die Coëfficienten der Substitution, in der zweiten die dadurch entstandene neue Form, in der dritten die der letztern Form entsprechende primitive, wenn diese nicht selbst schon eine solche ist, und in der vierten deren Adjuncta.
\begin{flushright}\textsc{Schering.}\end{flushright}
\BookRule{.30\textwidth}

\SourceLeaf{323}%
\chapter*{ZUR THEORIE DER BIQUADRATISCHEN RESTE.}
\pdfbookmark[0]{Zur Theorie der biquadratischen Reste}{orig-nachlass-biquadratic}\hypertarget{orig-nachlass-biquadratic}{}\zlabel{orig-nachlass-biquadratic}
\GaussNewcommand{\BookRunningTitle}{Zur Theorie der biquadratischen Reste}
\BookRule{.18\textwidth}
\begin{center}\textbf{[I.]}\end{center}
\pdfbookmark[1]{I}{orig-nachlass-biquadratic-I}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[2]{Art. #1}{orig-nachlass-biquadratic-I-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\Article{1}
Wir erweitern das Gebiet der höhern Arithmetik, indem wir darin auch die imaginären Grössen aufnehmen. Bei der gegenwärtigen Untersuchung nennen wir eine ganze imaginäre Zahl jede Grösse $x+iy$, wenn $x,y$ reelle ganze Zahlen sind.

\Article{2}
Die unendliche Anzahl imaginärer ganzer Zahlen lässt sich am bequemsten durch Punkte in einer unbegrenzten Ebene sinnlich darstellen; wir nennen schlechthin denjenigen Punkt, dessen Abscisse $x$, die Ordinate $y$ ist, den Punkt $x+iy$, alle Punkte, die ganze Zahlen vorstellen, sollen Ganzepunkte heissen.

\Article{3}
Um etwas bestimmtes festzusetzen, sollen die Abscissen immer auf der linken Seite positiv, die Ordinaten oben positiv sein.

\Article{4}
Die gerade Linie von dem Punkte $x+iy$ zu dem Punkte $x^{\prime}+iy^{\prime}$ gezogen soll schlechtweg die gerade Linie $(x+iy,x^{\prime}+iy^{\prime})$ heissen, wir nehmen dabei zugleich, insofern es darauf ankommt, auf die Richtung Rücksicht und unterscheiden also die gerade Linie $x+iy,x^{\prime}+iy^{\prime}$ von der $x^{\prime}+iy^{\prime},x+iy$.

\SourceLeaf{324}%
\Article{5}
Der Kürze wegen wollen wir imaginäre Grössen wie $x+iy$ auch durch einen einzigen Buchstaben bezeichnen, wie $z$.

\Article{6}
Die Figur, welche durch die geraden Linien $zz^{\prime},z^{\prime}z^{\prime\prime},z^{\prime\prime}z^{\prime\prime\prime}\ldots z^{n-1}z^n,z^nz$ begrenzt wird, nennen wir schlechtweg die Figur $zz^{\prime}z^{\prime\prime}z^{\prime\prime\prime}\dotstwo z^n$. Wir schliessen dabei den Fall nicht aus, wo etwa einige dieser Linien einander schneiden.

\Article{7}
Durch $S(z,z^{\prime},z^{\prime\prime}\ldots z^n)$ bezeichnen wir allgemein die Summe von so vielen reellen ganzen Zahlen, als Ganzepunkte innerhalb der Figur liegen, indem wir für jeden Punkt, um den die Grenzlinie der Figur einmal, zweimal, dreimal u.s.w. herumgeht, die Zahl $\pm1$, $\pm2$, $\pm3$ etc. setzen; die obern Zeichen gelten, wenn die Grenzlinie den Punkt so umgibt, dass dieser auf der rechten Seite der Figur liegt, die untern im entgegengesetzten Fall. Schneiden sich also keine Seiten der Figur, so ist $S(z,z^{\prime},z^{\prime\prime}\dotstwo)$ schlechthin die Anzahl der Punkte innerhalb der Figur, positiv oder negativ genommen.

\Article{8}
Offenbar ist immer
\[
\begin{aligned}
S(z,z^{\prime},z^{\prime\prime}\ldots z^n)&=S(z^{\prime},z^{\prime\prime},z^{\prime\prime\prime}\dotstwo z^n,z)\\
&=S(z^{\prime\prime},z^{\prime\prime\prime}\dotstwo z^{\prime})\text{ etc.}\\
&=-S(z^n,z^{n-1}\dotstwo z^{\prime\prime},z^{\prime},z)\\
&=-S(z^{n-1}\pdot z^{n-2}\dotstwo z^{\prime},z,z^n)\text{ etc.}
\end{aligned}
\]

\Article{9}
Wie es hiebei mit den auf der Grenzlinie selbst liegenden Punkten gehalten werden soll, muss noch näher bestimmt werden. Es gibt viele Fälle, wo auf der Grenzlinie gar keine ganze Punkte liegen können: dann ist keine Bestimmung nöthig. Liegen aber auf der Grenzlinie $zz^{\prime}$ solche Punkte, so zeigen wir durch ein zwischen $z$ und $z^{\prime}$ eingeschobenes $+$ an, dass diese Punkte so betrachtet werden sollen, als lägen sie rechts von der Grenzlinie, so wie durch ein $-$, als lägen sie links. Auch werden wir wol ein $0$ oder $\frac12$ einschieben, wodurch angedeutet werden soll, dass sie gar nicht oder nur mit dem halben Werthe auf
\SourceLeaf{325}%
jeder Seite in Betracht gezogen werden sollen. Falls einer oder der andere der Punkte $z,z^{\prime},z^{\prime\prime}$ etc. selbst ein Ganzepunkt, so wird er, wo nicht ausdrücklich das Gegentheil gesagt wird, gar nicht mitgezählt, als insofern er zugleich etwa als Nicht-Eckpunkt auch in Betracht kommt.

\Article{10}
Lehrsätze. Wenn alle $z,z^{\prime},z^{\prime\prime}$ etc. um eine und dieselbe Ganzezahl vermehrt werden, so bleibt das $S$ ungeändert.

Wenn $i$ in $-i$ und jedes Bindezeichen ins entgegengesetzte verwandelt wird, so ändert $S$ bloss das Zeichen.
\[
\begin{aligned}
S(z,z^{\prime},z^{\prime\prime}\ldots z^n)={}&S(z,u,u^{\prime}\dotstwo u^n,z^{\prime},z^{\prime\prime},z^n)\\
&-S(z,u,u^{\prime}\dotstwo u^n,z^{\prime})\\
={}&S(z,u,u^{\prime},u^{\prime\prime}\dotstwo u^n,z^m,z^{m+1}\dotstwo z^n)\\
&-S(z,u,u^{\prime},u^{\prime\prime}\dotstwo u^n,z^m,z^{m-1}\dotstwo z^{\prime},z)
\end{aligned}
\]
wo die Bindezeichen correspondiren müssen, aber zwischen den rückwärts laufenden Gliedern entgegengesetzt werden.

Ist $\zeta$ eine ganze Zahl $=a+bi$, so ist, wenn die gegenüberliegenden Bindezeichen entgegengesetzt,
\[
S(z,z^{\prime},z^{\prime}+\zeta,z+\zeta)=[bx^{\prime}-ay^{\prime}]-[bx-ay]
\]
Hiebei ist zu bemerken, dass wenn $bx^{\prime}-ay^{\prime}$ selbst eine ganze Zahl ist, diese für $[bx^{\prime}-ay^{\prime}]$ angenommen werde, wenn das Bindezeichen zwischen $z^{\prime}$ und $z^{\prime}+\zeta$ $+$ ist, hingegen $1$ oder $\frac12$ weniger, wenn dieses Bindezeichen $-$ oder $\frac12$ ist; bei $bx-ay$ gilt das Umgekehrte.

Uebrigens gilt die Formel nur für den Fall, wo $a$ und $b$ keinen gemeinschaftlichen Divisor haben; ist ihr grösster gemeinschaftlicher Theiler $=h$, so hat man dafür zu nehmen
\[
h\left[\frac{bx^{\prime}-ay^{\prime}}h\right]-h\left[\frac{bx-ay}h\right]
\]

\Article{11}
Wenden wir uns nun näher zu unserm Gegenstande selbst. Wenn für den Modulus $m=a+bi$ die Zahlen $f,f^{\prime},f^{\prime\prime}$ etc. so beschaffen sind, dass sie erstlich alle nach dem Modulus $m$ unter sich incongruent sind, zweitens aber jede ganze Zahl einer von ihnen nothwendig congruent sein muss, so nennen wir den

\SourceLeaf{326}%
Inbegriff der Zahlen $f,f^{\prime},f^{\prime\prime}$ etc. das System der Primitivreste von $m$. Ihre Anzahl ist immer $=aa+bb$.

\Article{12}
Man kann das System der Primitivreste auf vielfache Art bilden; die einfachste ist, die Punkte innerhalb des Quadrats $0,m,(1+i)m,im$ zu wählen; dazu müssen aber noch hinzugefügt werden
\begin{enumerate}
\item[I.] der Punkt oder die Grösse $0$
\item[II.] alle Punkte auf zwei einander nicht gegenüberliegenden Grenzlinien.
\end{enumerate}
Anstatt auf einer der $4$ Grenzlinien alle Punkte zu nehmen, kann man sie auch auf mehren zugleich nehmen.

Diese Auswahl dieser Punkte auf den Grenzlinien, falls welche darauf fallen, kann auf mehrfache Art geschehen, so dass obigen Bedingungen Genüge geschieht. Am einfachsten ist die folgende Manier.

Man nehme auf der Grenzlinie $0,m$ alle Punkte zwischen $0$ und $\frac12m$ inclus. und auf der Grenzlinie $0,im$ alle Punkte von $\frac12im$ bis $im$ exclusive und auf ähnliche Art bei den beiden andern.

Man kann diese beiden Manieren so sinnlich darstellen
\begin{center}\resizebox{.85\textwidth}{!}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (1230,440);
\begin{pgfinterruptboundingbox}
\draw[line width=2.2bp] (228,69) -- (72,214) -- (218,366) -- (373,219) -- (326,168);
\draw[line width=2.2bp] (322,163) -- (257,96);
\draw[line width=2.2bp] (250,90) -- (228,69);
\draw[line width=2bp] (148,136) circle[radius=5bp];
\draw[line width=2bp] (304,140) circle[radius=5bp];
\draw[line width=2bp] (297,284) circle[radius=5bp];
\draw[line width=2bp] (152,290) circle[radius=5bp];
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (53,214) {\scalebox{3.5}{\ensuremath{m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (228,48) {\scalebox{3.5}{\ensuremath{(1+i)m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (399,220) {\scalebox{3.5}{\ensuremath{im}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (213,387) {\scalebox{3.5}{\ensuremath{0}}};
\draw[line width=2.2bp] (839,229) -- (993,77) -- (1143,234) -- (987,378) -- cycle;
\draw[line width=2bp] (878,197) circle[radius=5bp];
\draw[line width=2bp] (906,155) circle[radius=5bp];
\draw[line width=2bp] (951,112) circle[radius=5bp];
\draw[line width=2bp] (1023,116) circle[radius=5bp];
\draw[line width=2bp] (1069,151) circle[radius=5bp];
\draw[line width=2bp] (1112,193) circle[radius=5bp];
\draw[line width=2bp] (869,270) circle[radius=5bp];
\draw[line width=2bp] (915,303) circle[radius=5bp];
\draw[line width=2bp] (956,344) circle[radius=5bp];
\draw[line width=2bp] (984,373) circle[radius=5bp];
\draw[line width=2bp] (1024,352) circle[radius=5bp];
\draw[line width=2bp] (1055,309) circle[radius=5bp];
\draw[line width=2bp] (1098,269) circle[radius=5bp];
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (819,229) {\scalebox{3.5}{\ensuremath{m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (991,54) {\scalebox{3.5}{\ensuremath{(1+i)m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1166,236) {\scalebox{3.5}{\ensuremath{im}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (978,397) {\scalebox{3.5}{\ensuremath{0}}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}\end{center}

\Article{13}
Schliesst man von den Primitivpunkten aus
\begin{enumerate}
\item[I.] Bloss den Punkt $0$, wenn $a$ gerade und $b$ ungerade oder umgekehrt.
\item[II.] Die Punkte $0$ und $\frac12(1+i)m$, wenn $a$ und $b$ beide ungerade.
\item[III.] Die vier Punkte $0,\frac12m,\frac12(1+i)m,\frac12im$, wenn $a$ und $b$ beide gerade,
\end{enumerate}
so nennen wir die übrigbleibenden eigentliche Primitivpunkte, die ausgeschlossenen uneigentliche. Die Anzahl von jenen ist also
\[
\begin{array}{rrcl}
\text{in Fall}&\mathrm{I}&=&aa+bb-1\\
&\mathrm{II}&=&aa+bb-2\\
&\mathrm{III}&=&aa+bb-4
\end{array}
\]
also immer durch $4$ theilbar.

\SourceLeaf{327}%
\Article{14}
Diese eigentlichen Primitivpunkte lassen sich in $4$ Classen $F,F^{\prime},F^{\prime\prime},F^{\prime\prime\prime}$ theilen, so dass
\[
\begin{array}{llll}
iF\equiv F^{\prime}&iF^{\prime}\equiv F^{\prime\prime}&iF^{\prime\prime}\equiv F^{\prime\prime\prime}&iF^{\prime\prime\prime}\equiv F\\
-F\equiv F^{\prime\prime}&-F^{\prime}\equiv F^{\prime\prime\prime}&-F^{\prime\prime}\equiv F&-F^{\prime\prime\prime}\equiv F^{\prime}\\
-iF\equiv F^{\prime\prime\prime}&-iF^{\prime}\equiv F&-iF^{\prime\prime}\equiv F^{\prime}&-iF^{\prime\prime\prime}\equiv F^{\prime\prime}
\end{array}
\]
Hiebei findet nun folgendes höchst wichtige Theorem statt.

Es sei $M$ eine Zahl, welche mit $m$ keinen Factor gemein hat. Von den Zahlen $MF$ gehören in die Classe $F$ eine Anzahl von $n$
\[
\begin{array}{cc}F^{\prime}&n^{\prime}\\F^{\prime\prime}&n^{\prime\prime}\\F^{\prime\prime\prime}&n^{\prime\prime\prime}\end{array}
\]
und der kleinste Rest von $n^{\prime}+2n^{\prime\prime}+3n^{\prime\prime}$ nach dem Modulus $4$ sei $=N$, also $N$ einer der $4$ Zahlen $0,1,2,3$ gleich: unter dieser Voraussetzung ist $N$ \emph{unabhängig} von der Art der Vertheilung der Primitivreste in Classen. Wir nennen ihn den Decident des biquadratischen Verhältnisses der Zahl $M$ zu $m$.

\Article{15}
Die einfachste Art der Vertheilung ist allerdings folgende
\begin{center}\resizebox{.35\textwidth}{!}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (520,520);
\begin{pgfinterruptboundingbox}
\draw[line width=2.8bp] (72,266) -- (269,75) -- (368,176);
\draw[line width=2.8bp] (375,183) -- (462,269) -- (263,465) -- (248,450);
\draw[line width=2.8bp] (240,439) -- (72,266);
\draw[line width=2.8bp] (169,170) -- (262,266) -- (360,365);
\draw[line width=2.8bp] (365,170) -- (329,205);
\draw[line width=2.8bp] (323,211) -- (262,266) -- (162,362);
\draw[line width=2.3bp] (218,113) circle[radius=5bp];
\draw[line width=2.3bp] (313,124) circle[radius=5bp];
\draw[line width=2.3bp] (122,224) circle[radius=5bp];
\draw[line width=2.3bp] (417,218) circle[radius=5bp];
\draw[line width=2.3bp] (110,315) circle[radius=5bp];
\draw[line width=2.3bp] (411,311) circle[radius=5bp];
\draw[line width=2.3bp] (215,409) circle[radius=5bp];
\draw[line width=2.3bp] (320,418) circle[radius=5bp];
\draw[line width=2.8bp] (209,222) -- (221,210);
\draw[line width=2.8bp] (215,228) -- (227,216);
\draw[line width=2.8bp] (301,218) -- (313,230);
\draw[line width=2.8bp] (307,212) -- (319,224);
\draw[line width=2.8bp] (205,308) -- (217,320);
\draw[line width=2.8bp] (211,302) -- (223,314);
\draw[line width=2.8bp] (300,318) -- (312,306);
\draw[line width=2.8bp] (306,324) -- (318,312);
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (267,173) {\scalebox{4.1}{\ensuremath{F^{\prime\prime}}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (172,249) {\scalebox{4.1}{\ensuremath{F^{\prime}}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (368,272) {\scalebox{4.1}{\ensuremath{F^{\prime\prime\prime}}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (267,364) {\scalebox{4.1}{\ensuremath{F}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (49,266) {\scalebox{3.9}{\ensuremath{m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (270,49) {\scalebox{3.9}{\ensuremath{(1+i)m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (485,270) {\scalebox{3.9}{\ensuremath{im}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (257,485) {\scalebox{3.9}{\ensuremath{0}}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}\end{center}
Inzwischen kann in speciellen Fällen eine andere Vertheilung vortheilhafter sein.

\Article{16}
Sind $f,f^{\prime},f^{\prime\prime}$ etc. die sämmtlichen Primitivreste des Modulus $m$, so ist
\SourceLeaf{328}%
\[
\begin{aligned}
&S(z+\tfrac fm,\ z^{\prime}+\tfrac fm,\ z^{\prime\prime}+\tfrac fm,\ \text{etc.})\\
&+S(z+\tfrac{f^{\prime}}m,\ z^{\prime}+\tfrac{f^{\prime}}m,\ z^{\prime\prime}+\tfrac{f^{\prime}}m,\ \text{etc.})\\
&+S(z+\tfrac{f^{\prime\prime}}m,\ z^{\prime}+\tfrac{f^{\prime\prime}}m,\ z^{\prime\prime}+\tfrac{f^{\prime\prime}}m,\ \text{etc.})\\
&+\text{etc.}\\
&=S(mz,mz^{\prime},mz^{\prime\prime},\ \text{etc.}
\end{aligned}
\]

\Article{17}
\begin{center}\emph{Theorie des biquadratischen Restes} $1+i$.\end{center}
Der Modulus soll mit dem Reste keinen Theiler gemein haben, wir nehmen also an, dass von den Zahlen $a$ und $b$ die eine gerade, die andere ungerade sei. Die Vertheilung der eigentlichen Primitivreste in die vier Classen stellt folgendes Schema vor
\begin{center}\resizebox{.90\textwidth}{!}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (1290,520);
\begin{pgfinterruptboundingbox}
\draw[line width=2.4bp] (55,259) -- (253,62) -- (452,260) -- (254,455) -- cycle;
\draw[line width=2.4bp] (253,62) -- (254,455);
\draw[line width=2.4bp] (55,259) -- (452,260);
\draw[line width=2bp] (108,211) circle[radius=4.5bp];
\draw[line width=2bp] (200,107) circle[radius=4.5bp];
\draw[line width=2bp] (300,113) circle[radius=4.5bp];
\draw[line width=2bp] (407,206) circle[radius=4.5bp];
\draw[line width=2bp] (105,312) circle[radius=4.5bp];
\draw[line width=2bp] (212,409) circle[radius=4.5bp];
\draw[line width=2bp] (397,311) circle[radius=4.5bp];
\draw[line width=2bp] (306,409) circle[radius=4.5bp];
\draw[line width=2bp] (158,255) circle[radius=4.5bp];
\draw[line width=2bp] (356,263) circle[radius=4.5bp];
\draw[line width=2bp] (257,177) circle[radius=4.5bp];
\draw[line width=2bp] (246,353) circle[radius=4.5bp];
\draw[line width=2.8bp] (145,154) -- (157,166);
\draw[line width=2.8bp] (344,168) -- (356,156);
\draw[line width=2.8bp] (153,365) -- (165,353);
\draw[line width=2.8bp] (348,352) -- (360,364);
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (191,204) {\scalebox{4}{\ensuremath{F^{\prime}}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (318,202) {\scalebox{4}{\ensuremath{F^{\prime\prime}}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (182,323) {\scalebox{4}{\ensuremath{F}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (312,338) {\scalebox{4}{\ensuremath{F^{\prime\prime\prime}}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (33,259) {\scalebox{3.8}{\ensuremath{m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (273,43) {\scalebox{3.8}{\ensuremath{(1+i)m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (483,262) {\scalebox{3.8}{\ensuremath{im}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (253,479) {\scalebox{3.8}{\ensuremath{0}}};
\draw[line width=2.4bp] (918,254) -- (1111,252) -- (1112,456) -- cycle;
\draw[line width=2.4bp] (1011,351) -- (1111,252);
\fill (1013,254) circle[radius=2.4bp];
\fill (1112,351) circle[radius=2.4bp];
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (895,256) {\scalebox{3.8}{\ensuremath{m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (994,225) {\scalebox{3.4}{\ensuremath{(\frac14+\frac34 i)m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=west] at (1119,253) {\scalebox{3.4}{\ensuremath{(\frac12+\frac12 i)m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (985,367) {\scalebox{3.8}{\ensuremath{\frac12 m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=west] at (1120,345) {\scalebox{3.4}{\ensuremath{(\frac14+\frac14 i)m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1106,475) {\scalebox{3.8}{\ensuremath{0}}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}\end{center}

Zu $n$ sind zu rechnen alle Zahlen auf
\[
\text{der Linie }0\ldots\tfrac12m\qquad\text{Anzahl }=g
\]
Zu $n^{\prime}$ alle Zahlen auf
\[
\text{der Linie }0\ldots(\tfrac14+\tfrac14i)m\qquad\text{Anzahl }=g^{\prime}
\]
Zu $n^{\prime\prime}$ alle Zahlen innerhalb
\[
\text{des Dreiecks }\tfrac12m,m,(\tfrac12+\tfrac12i)m\qquad\text{Anzahl }=h
\]
Zu $n^{\prime\prime\prime}$ alle Zahlen innerhalb
\[
\text{des Dreiecks }0,\tfrac12m,(\tfrac12+\tfrac12i)m\qquad\text{Anzahl }=h^{\prime}
\]
und ausserdem alle Zahlen auf
\[
\text{der Linie }(\tfrac14+\tfrac14i)m\dotstwo(\tfrac12+\tfrac12i)m\qquad\text{Anzahl }=g^{\prime\prime}
\]

Man hat immer $g^{\prime}+g^{\prime\prime}=g$, $aa+bb=p$, $\frac14(p-1)=g+g^{\prime}+g^{\prime\prime}+h+h^{\prime}$ Der Decident ist also
\SourceLeaf{329}%
\[
D=S(0_{(+)},\tfrac12m,(\tfrac12+\tfrac12i)m_{(-)})+\tfrac12(p-1)+2g^{\prime\prime}
\]

Man nehme nun an, dass für den Modulus $m+1+i$
\[
\begin{array}{clc}
g&\text{übergehe in}&G\\
g^{\prime}&&G^{\prime}\\
g^{\prime\prime}&&G^{\prime\prime}\\
h&&H\\
h^{\prime}&&H^{\prime}
\end{array}
\]
so hat man
\[
\begin{aligned}
&\Delta S(0_{(+)},\tfrac12m,(\tfrac12+\tfrac12i)m_{(-)})\\
&\quad=+S(0_{(+)},(\tfrac12+\tfrac12i)m,(\tfrac12+\tfrac12i)m+i_{(-)})\\
&\qquad-S(0_{(+)},\tfrac12m,\tfrac12m+\tfrac12+\tfrac12i_{(-)})\\
&\qquad-S(\tfrac12m,(\tfrac12+\tfrac12i)m,(\tfrac12+\tfrac12i)m+i,\ \tfrac12m+\tfrac12+\tfrac12i)
\end{aligned}
\]

Das letzte dieser $S$ ist
\[
=\left[\tfrac12(a-b)\right]-\left[\tfrac12a\right]-S((\tfrac12+\tfrac12i)m,\tfrac12m,\tfrac12m+\tfrac12-\tfrac12i)
\]
wenn $a$ ungerade oder gerade
\[
\begin{aligned}
={}&\left[\tfrac12(a-b)\right]-\left[\tfrac12a\right]-S(-\tfrac12+\tfrac12i,\tfrac12m-\tfrac12+\tfrac12i,\tfrac12m+i)\\
={}&\left[\tfrac12(a-b)\right]-\left[\tfrac12a\right]+S(0_{(+)},\tfrac12m,\tfrac12m+\tfrac12+\tfrac12i_{(-)})\\
&-S(0_{(+)},(\tfrac12+\tfrac12i)m,(\tfrac12+\tfrac12i)m+i_{(-)})
\end{aligned}
\]

Also
\[
\begin{aligned}
\Delta D={}&-\left[\tfrac12(a-b)\right]+\left[\tfrac12a\right]\\
&+2S(0_{(+)},(\tfrac12+\tfrac12i)m,(\tfrac12+\tfrac12i)m+i_{(-)})+a+b+1\\
&-2S(0_{(+)},\tfrac12m,\tfrac12m+\tfrac12+\tfrac12i_{(-)})-2g^{\prime\prime}+2G^{\prime\prime}
\end{aligned}
\]

Die Bindezeichen gelten alle für den Fall, wo $a-b$ positiv ist, sonst nimmt man die entgegengesetzten.

Wir zerlegen ferner $S(0_{(+)},(\frac12+\frac12i)m,(\frac12+\frac12i)m+i_{(-)})$ in
\[
\begin{aligned}
&S(0_{(+)},(\tfrac14+\tfrac14i)m,(\tfrac14+\tfrac14m)+\tfrac12i_{(-)})\\
&+\left[\tfrac12(a-b)\right]-\left[\tfrac14(a-b)\right]\\
&-S((\tfrac12+\tfrac12i)m_{(-)},(\tfrac14+\tfrac14i)m,(\tfrac14+\tfrac14i)m-\tfrac12i_{(-)})
\end{aligned}
\]

\SourceLeaf{330}%
Der letzte Theil
\[
\begin{aligned}
={}&-S(\tfrac12+\tfrac12i_{(-)},(-\tfrac14-\tfrac14i)m+\tfrac12+\tfrac12i,\ (-\tfrac14-\tfrac14i)m+\tfrac12_{(+)})\\
={}&-S(-\tfrac12-\tfrac12i_{(-)},(\tfrac14+\tfrac14i)m-\tfrac12-\tfrac12i,\ (\tfrac14+\tfrac14i)m-\tfrac12_{(+)})\\
={}&-S(-\tfrac12-\tfrac12i_{(+)},(\tfrac14+\tfrac14i)m-\tfrac12-\tfrac12i,\ (\tfrac14+\tfrac14i)m-\tfrac12_{(-)})+g^{\prime\prime}-G^{\prime\prime}\\
={}&S(0_{(+)},(\tfrac14+\tfrac14i)m,(\tfrac14+\tfrac14i)m+\tfrac12i_{(-)})\\
&-S(0_{(+)},\tfrac12m,\tfrac12m+\tfrac12+\tfrac12i_{(-)})+g^{\prime\prime}-G^{\prime\prime}
\end{aligned}
\]

Dadurch wird also
\[
\begin{aligned}
\Delta D={}&+\left[\tfrac12(a-b)\right]+\left[\tfrac12a\right]\\
&-4S(-\tfrac12-\tfrac12i_{(+)},\tfrac14+\tfrac14im-\tfrac12-\tfrac12i,\ (\tfrac14+\tfrac14i)m-\tfrac12_{(-)})\\
&-2\left[\tfrac14(a-b)\right]+a+b+1
\end{aligned}
\]

Für den Fall der Vermehrung des Modulus um $1-i,-1+i,-1-i$ ist keine besondere Untersuchung nöthig, weil offenbar die Moduli $m,im,-m,-im$ gleiche Decidenten haben. Wir haben also folgende Lehrsätze:

Ist der Decident des Modulus $a+bi,=D$, so sind die Decidenten von
{\small
\[
\begin{array}{l|l}
a+1+(b+1)i&D+a+b+1+[\tfrac12a]+[\tfrac12(a-b)]-2[\tfrac14(a-b)]\\
a+1+(b-1)i&D+a-b+1+[-\tfrac12b]+[-\tfrac12(a+b)]-2[-\tfrac14(a+b)]\\
a-1+(b+1)i&D-a+b+1+[\tfrac12b]+[\tfrac12(a+b)]-2[\tfrac14(a+b)]\\
a-1+(b-1)i&D-a-b+1+[-\tfrac12a]+[\tfrac12(b-a)]-2[\tfrac14(b-a)]
\end{array}
\]
}

Hieraus ferner
{\footnotesize
\[
\begin{array}{l|l|l}
&&\begin{gathered}\text{oder insofern }a\text{ un-}\\\text{gerade ist}\end{gathered}\\
a+2+bi&\begin{aligned}D-\tfrac{a-b-3}2+2[\tfrac12a]&-2[\tfrac{a-b}4]\\&-2[\tfrac{-a-b-2}4]\end{aligned}&D+\tfrac{b-a-1}2\\[1ex]
a-2+bi&\begin{aligned}D+\tfrac{a-b+3}2+2[-\tfrac12a]&-2[\tfrac{b-a}4]\\&-2[\tfrac{a+b-2}4]\end{aligned}&D\\[1ex]
a+(b+2)i&\begin{aligned}D-\tfrac{a+b-3}2+2[\tfrac12b]&-2[\tfrac{a+b}4]\\&-2[\tfrac{a-b-2}4]\end{aligned}&D+\tfrac{a+b-3}2\\[1ex]
a+(b-2)i&\begin{aligned}D+\tfrac{a+b+3}2+2[-\tfrac12b]&-2[\tfrac{-a-b}4]\\&-2[\tfrac{b-a-2}4]\end{aligned}&
\end{array}
\]
}

\[
\begin{array}{l|rl}
a+2+(b+2)i&2a-b+1+D&\text{oder }D+b-1\\
a+2+(b-2)i&-a-2b+1+D&D+a-1\\
a-2+(b+2)i&a+2b+1+D&D-a-1\\
a-2+(b-2)i&-2a+b+1+D&D-b-1
\end{array}
\]

\SourceLeaf{331}%
\[
\begin{array}{l|l@{\qquad}l|l}
a+4+bi&D+a+b&a+8+bi&D+2\\
a+(b+4)i&D-a+b&&\\
a-4+bi&D-a-b&&\\
a+(b-4)i&D+a-b&&
\end{array}
\]
\[
\begin{array}{l|l}
a+4+(b+4)i&D+2b\\
a+4+(b-4)i&D+2a\\
a-4+(b+4)i&D+2a\\
a-4+(b-4)i&D+2b
\end{array}
\]

Das Resultat der vorhergehenden Untersuchungen ist also folgendes:
Für den Modulus $m=a+bi$, wo $a$ ungerade, $b$ gerade, wird
\[
\begin{aligned}
D\frac{1+i}{m}&=\tfrac18(-aa+2ab+bb-8b+1)\\
&\quad\text{(und wenn }a+bi=1+(2+2i)(\alpha+\beta i))\\
&\text{oder }\tfrac18(-aa+2ab-3bb+1)\equiv-(\alpha-\beta)^2-\beta
\end{aligned}
\]
\[
\begin{aligned}
D\frac{1-i}{m}&=\tfrac18(+aa+2ab-bb-8b-1)\\
&\text{oder }\tfrac18(+aa+2ab+3bb-1)
\end{aligned}
\]
\[
\begin{aligned}
D\frac{-1-i}{m}&=\tfrac18(-aa+2ab+bb+1)\\
&=\beta+\alpha\alpha+2\alpha\beta-\beta\beta\equiv-\beta+(\alpha+\beta)^2
\end{aligned}
\]
\[
\begin{aligned}
D\frac{-1+i}{m}&=\tfrac18(+aa+2ab-bb-1)\\
&=\alpha+\alpha\alpha-2\alpha\beta-\beta\beta\equiv-\alpha-(\alpha+\beta)^2
\end{aligned}
\]
\[
\begin{aligned}
D\frac2m&=\tfrac12ab\\
D\frac im&=\tfrac14(aa+bb-1)\\
D\frac{-1}m&=\tfrac12(aa+bb-1)
\end{aligned}
\]

\begin{center}\emph{Allgemeines Theorem über die Decidenten.}\end{center}
Es seien $A,B,C$ etc. ungleiche (unger. imag.) Primzahlen, deren keine die Zahl $M$ misst: alsdann ist
\[
D\frac{M}{A^\alpha B^\beta C^\gamma D^\delta}=\alpha D\frac MA+\beta D\frac MB+\gamma D\frac MC+\text{etc.}
\]
\[
M^{\frac14(aa+bb-1)}\equiv i^{D\frac{M}{a+bi}}\ (\mathrm{mod.}\ (a+bi)\quad\text{wenn }a+bi\text{ eine Primzahl}
\]

\[
\begin{aligned}
D\frac{1+i}m&=\tfrac18(-aa+2ab-3bb+1)\\
&=-\tfrac18(3(a-b)\mp1)(a-b\mp1)\quad\text{wenn }a\equiv\substack{1\\3}\\
D\frac{1-i}m&=\tfrac18(+aa+2ab+3bb-1)\\
D\frac{-1-i}m&=\tfrac18(-aa+2ab+bb+1)\\
&=\tfrac18(a-b\mp1)(a-b\mp3)\quad\text{wenn }a\equiv\pm1\\
D\frac{-1+i}m&=\tfrac18(+aa+2ab-bb-1)
\end{aligned}
\]

\SourceLeaf{332}%
Allgemein $m\equiv1\ \mathrm{mod.}(1+i)$
\[
\begin{aligned}
D\frac{1+i}m&=-\text{P. Real. }\frac{(1+i)(m^4-1)}{16}=\text{Coëff. im. }\frac{m^4-1}{8+8i}\\
D\frac{1-i}m&=+\text{P. Real. }\frac{(1-i)(m^4-1)}{16}=\text{Coëff. im. }\frac{m^4-1}{8-8i}
\end{aligned}
\]

\[
\begin{array}{c|rrrrrrrr}
\multicolumn{9}{c}{1+i\ (\mathrm{mod.}\ 16)}\\\hline
a&\multicolumn{8}{l}{\quad b}\\
&0&2&4&6&8&10&12&14\\\hline
1&0&3&3&0&2&1&1&2\\
3&3&3&0&2&1&1&2&0\\
5&1&2&0&3&3&0&2&1\\
7&2&0&3&3&0&2&1&1\\
9&2&1&1&2&0&3&3&0\\
11&1&1&2&0&3&3&0&2\\
13&3&0&2&1&1&2&0&3\\
15&0&2&1&1&2&0&3&3
\end{array}
\]

\Article{18}
\begin{center}\emph{Theorie des biquadratischen Restes $-1-2i$.}\end{center}
Der Modulus $=m=a+bi$ soll so beschaffen sein, dass $a$ ungerade, $b$ gerade; auch setzen wir voraus, dass derselbe eine Primzahl sei.

Der Decident wird durch folgende Schemata vorgestellt, von deren Identität man sich leicht überzeugt:
\begin{center}\resizebox{\textwidth}{!}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (1860,500);
\begin{pgfinterruptboundingbox}
\draw[line width=2.8bp] (78,178) -- (102,167);
\draw[line width=2.8bp] (109,164) -- (207,117);
\draw[line width=2.8bp] (214,113) -- (350,50) -- (476,307) -- (213,441) -- (78,178);
\draw[line width=2.8bp] (215,122) -- (215,441);
\draw[line width=2.8bp] (350,50) -- (350,255);
\draw[line width=2.8bp] (350,288) -- (350,317);
\draw[line width=2.8bp] (350,337) -- (350,374);
\draw[line width=2.8bp] (78,178) -- (415,177);
\draw[line width=2.8bp] (142,307) -- (476,307);
\fill (83,53) circle[radius=3.8bp];
\fill (216,50) circle[radius=3.8bp];
\fill (350,50) circle[radius=3.8bp];
\fill (482,50) circle[radius=3.8bp];
\fill (78,178) circle[radius=3.8bp];
\fill (214,177) circle[radius=3.8bp];
\fill (350,177) circle[radius=3.8bp];
\fill (482,177) circle[radius=3.8bp];
\fill (79,310) circle[radius=3.8bp];
\fill (213,307) circle[radius=3.8bp];
\fill (351,307) circle[radius=3.8bp];
\fill (476,307) circle[radius=3.8bp];
\fill (78,439) circle[radius=3.8bp];
\fill (213,441) circle[radius=3.8bp];
\fill (351,443) circle[radius=3.8bp];
\fill (481,442) circle[radius=3.8bp];
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (180,159) {\scalebox{3.8}{\ensuremath{2}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (279,135) {\scalebox{3.8}{\ensuremath{3}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (382,161) {\scalebox{3.8}{\ensuremath{2}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (171,237) {\scalebox{3.8}{\ensuremath{1}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (277,244) {\scalebox{3.8}{\ensuremath{0}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (388,239) {\scalebox{3.8}{\ensuremath{1}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (192,334) {\scalebox{3.8}{\ensuremath{2}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (276,352) {\scalebox{3.8}{\ensuremath{3}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (382,338) {\scalebox{3.8}{\ensuremath{2}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (42,177) {\scalebox{3.6}{\ensuremath{\frac12 m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (210,468) {\scalebox{3.8}{\ensuremath{0}}};
\draw[line width=2.8bp] (738,179) -- (1007,49) -- (1137,313) -- (870,445) -- cycle;
\draw[line width=2.8bp] (738,169) -- (738,49) -- (1007,49);
\draw[line width=2.8bp] (870,445) -- (1139,447) -- (1137,313);
\draw[line width=2.8bp] (870,49) -- (870,112);
\draw[line width=2.8bp] (870,122) -- (870,445);
\draw[line width=2.8bp] (1007,49) -- (1007,447);
\draw[line width=2.8bp] (738,179) -- (1072,179);
\draw[line width=2.8bp] (805,313) -- (1137,313);
\fill (738,50) circle[radius=3.8bp];
\fill (870,49) circle[radius=3.8bp];
\fill (1007,49) circle[radius=3.8bp];
\fill (1138,49) circle[radius=3.8bp];
\fill (738,179) circle[radius=3.8bp];
\fill (870,177) circle[radius=3.8bp];
\fill (1007,177) circle[radius=3.8bp];
\fill (1140,181) circle[radius=3.8bp];
\fill (739,314) circle[radius=3.8bp];
\fill (872,310) circle[radius=3.8bp];
\fill (1007,310) circle[radius=3.8bp];
\fill (1137,313) circle[radius=3.8bp];
\fill (741,445) circle[radius=3.8bp];
\fill (870,445) circle[radius=3.8bp];
\fill (1007,447) circle[radius=3.8bp];
\fill (1139,447) circle[radius=3.8bp];
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (801,88) {\scalebox{3.8}{\ensuremath{1}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (843,158) {\scalebox{3.8}{\ensuremath{2}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (916,71) {\scalebox{3.8}{\ensuremath{2}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (944,134) {\scalebox{3.8}{\ensuremath{3}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (922,360) {\scalebox{3.8}{\ensuremath{-1}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (961,426) {\scalebox{3.8}{\ensuremath{-2}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1038,335) {\scalebox{3.8}{\ensuremath{-2}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1052,401) {\scalebox{3.8}{\ensuremath{-3}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (704,177) {\scalebox{3.6}{\ensuremath{\frac12 m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (867,469) {\scalebox{3.8}{\ensuremath{0}}};
\draw[line width=2.8bp] (1459,43) .. controls (1439,86) and (1448,138) .. (1452,181) .. controls (1458,222) and (1442,237) .. (1427,246) .. controls (1454,265) and (1456,287) .. (1453,333) .. controls (1448,380) and (1450,411) .. (1459,430);
\draw[line width=2.8bp] (1830,151) -- (1830,41) -- (1560,41) -- (1560,175) -- (1830,175) -- (1830,166);
\draw[line width=2.8bp] (1696,41) -- (1696,175);
\draw[line width=2.8bp] (1560,175) -- (1830,41);
\fill (1560,41) circle[radius=4.3bp];
\fill (1696,41) circle[radius=4.3bp];
\fill (1830,41) circle[radius=4.3bp];
\fill (1560,175) circle[radius=4.3bp];
\fill (1696,175) circle[radius=4.3bp];
\fill (1830,175) circle[radius=4.3bp];
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1619,89) {\scalebox{3.8}{\ensuremath{1}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1663,151) {\scalebox{3.8}{\ensuremath{2}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1737,66) {\scalebox{3.8}{\ensuremath{2}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1763,136) {\scalebox{3.8}{\ensuremath{3}}};
\draw[line width=2.8bp] (1563,305) -- (1830,305) -- (1830,438) -- (1563,438) -- cycle;
\draw[line width=2.8bp] (1696,305) -- (1696,438);
\draw[line width=2.8bp] (1563,438) -- (1830,305);
\fill (1563,305) circle[radius=4.3bp];
\fill (1696,305) circle[radius=4.3bp];
\fill (1830,305) circle[radius=4.3bp];
\fill (1563,438) circle[radius=4.3bp];
\fill (1696,438) circle[radius=4.3bp];
\fill (1830,438) circle[radius=4.3bp];
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1619,353) {\scalebox{3.8}{\ensuremath{1}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1663,415) {\scalebox{3.8}{\ensuremath{2}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1737,330) {\scalebox{3.8}{\ensuremath{2}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1763,400) {\scalebox{3.8}{\ensuremath{3}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1512,112) {\scalebox{4.5}{\ensuremath{-}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1512,367) {\scalebox{4.5}{\ensuremath{+}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1549,195) {\scalebox{3.8}{\ensuremath{0}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1545,456) {\scalebox{3.7}{\ensuremath{\frac12}}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}\end{center}

Der Kürze wegen bezeichnen wir $S(x,x+\alpha,x+\alpha+\beta,x+\beta)$ durch $[x,\alpha,\beta]$ so dass
\[
\begin{aligned}
[x,\alpha,\beta]&=-[x,\beta,\alpha]=[x+\alpha,\beta,-\alpha]\\
&=-[x+\alpha,-\alpha,\beta]\\
&=[x+\alpha+\beta,-\alpha,-\beta]\\
&=-[x+\alpha+\beta,-\beta,-\alpha]
\end{aligned}
\]

Setzt man ferner
\[
\frac{m}{-2-4i}=\frac{-a-2b}{10}+\frac{-b+2a}{10}i=Q
\]
\SourceLeaf{333}%
so besteht der Decident aus folgenden acht Theilen
\[
\begin{aligned}
\mathrm{I}&=[0,\tfrac12,-iQ]\\
-2\mathrm{II}&=-2[0,\tfrac12,Q]\\
\mathrm{III}&=+[Q,\tfrac12,-iQ]\\
\mathrm{IV}&=+[-iQ,\tfrac12,Q]\\
-3\mathrm{V}&=-3[Q,\tfrac12,Q]\\
-3\mathrm{VI}&=-3[2Q,\tfrac12,-iQ]\\
+2\mathrm{VII}&=+2[(1-i)Q,\tfrac12,Q]\\
+\mathrm{VIII}&=+[0,\tfrac12,\tfrac12im]
\end{aligned}
\]

Ist $F$ indefinite ein Elementarrest des Modulus $-1-2i$, so hat man
\[
\Sigma[2FQ,\tfrac12,iQ]=[0,-\tfrac12-i,\tfrac12im]
\]

Setzt man also für $F$: $0,1,i,-1,-i$ so hat man
\[
\begin{array}{rll}
0={}&[0,\tfrac12,iQ]&=\mathrm{IX}\\
&+[2Q,\tfrac12,iQ]&=\mathrm{X}\pdot\\
&+[2iQ,\tfrac12,iQ]&=\mathrm{XI}\\
&+[-2Q,\tfrac12,iQ]&=\mathrm{XII}\\
&+[-2iQ,\tfrac12,iQ]&=\mathrm{XIII}\\
&-[0,-\tfrac12-i,\tfrac12im]&=-\mathrm{XIV}
\end{array}
\]

Man setze dies zu dem vorigen Werth des Decident hinzu. Aus dieser Vereinigung fliessen folgende Resultate

(1) Da $(1+2i)Q+\frac12$ eine ganze Zahl ist, so wird
\[
\begin{aligned}
\mathrm{XI}&=[-Q-\tfrac12,\tfrac12,iQ]= -[-Q,-\tfrac12,iQ]\\
&=-[Q,\tfrac12,-iQ]
\end{aligned}
\]
also
\[
\mathrm{III}+\mathrm{XI}=0
\]

(2) Wir ziehen zusammen $\mathrm{IV},-3\mathrm{V},\mathrm{X},\mathrm{XIII}$ auf folgende Weise
\[
\begin{aligned}
\mathrm{IV}&=+[-2Q+\tfrac12i,\tfrac12,Q]=[-2iQ-\tfrac12,\tfrac12i,iQ]\\
\mathrm{V}^{\prime}&=-[2Q,+\tfrac12,-Q]=-[-2iQ,-\tfrac12i,iQ]\\
\mathrm{X}&=[+iQ-\tfrac12i,\tfrac12,iQ]\\
&=[-iQ+\tfrac12i,-\tfrac12,-iQ]=[-2iQ-\tfrac12+\tfrac12i,\tfrac12,iQ]\\
\mathrm{XIII}&=[-2iQ,\tfrac12,iQ]
\end{aligned}
\]

\SourceLeaf{334}%
Also die ganze Ausbeute aus diesen Theilen
\[
\begin{aligned}
&-4\mathrm{V}\\
&+R(-2iQ)-R(-iQ)-I(-2iQ)+I(-iQ)\\
&-\text{Quadr. }[-2iQ-\tfrac14+\tfrac14i]\\
&+\text{Quadr. }[-2iQ+\tfrac14-\tfrac14i]
\end{aligned}
\]

(3) $\mathrm{I},-2\mathrm{II},-3\mathrm{VI},+2\mathrm{VII},+\mathrm{IX},+\mathrm{XII}$ zusammengezogen geben folgendes
\[
\begin{aligned}
\mathrm{I}&=[0,\tfrac12,-iQ]\\
\mathrm{II}&=[0,-\tfrac12i,-iQ]\\
\mathrm{VI}&=[iQ-\tfrac12i,\tfrac12,-iQ]=[\tfrac12-\tfrac12i,-\tfrac12,iQ]\\
&=[-\tfrac12+\tfrac12i,\tfrac12,-iQ]\\
\mathrm{VII}&=[-Q-\tfrac12i,\tfrac12,Q]=[-\tfrac12+\tfrac12i,-\tfrac12,-Q]\\
&=[+\tfrac12+\tfrac12i,-\tfrac12i,-iQ]\\
\mathrm{IX}&=[0,-\tfrac12,-iQ]\\
\mathrm{XII}&=[-iQ+\tfrac12i,\tfrac12,iQ]=[\tfrac12+\tfrac12i,-\tfrac12,-iQ]
\end{aligned}
\]
\[
\begin{aligned}
={}&+4\mathrm{I}-4\mathrm{II}-4\mathrm{VI}+4\mathrm{XII}\\
&-I(\tfrac12i)+I(-iQ+\tfrac12i)+I0-I(-iQ)-2R0+2R(-iQ)\\
&+2\text{Quadr. }(-iQ+\tfrac14+\tfrac14i)\\
={}&4\mathrm{I}-4\mathrm{II}-4\mathrm{VI}+4\mathrm{XII}\\
&+R(-1-2i)Q-R(-2iQ)-I(-iQ)+2R(-iQ)\\
&+2\text{Quadr. }(-2iQ+\tfrac14+\tfrac14i)
\end{aligned}
\]

Dies Alles zusammen gibt folglich
\[
\begin{aligned}
&+4\mathrm{I}-4\mathrm{II}-4\mathrm{V}-4\mathrm{VI}+4\mathrm{XII}+\tfrac12(a-1)-\tfrac12b\\
&+\text{Quadr. }(-2iQ+\tfrac14-\tfrac14i)\\
&+2\text{Quadr. }(-2iQ+\tfrac14+\tfrac14i)\\
&-\text{Quadr. }(-2iQ-\tfrac14+\tfrac14i)
\end{aligned}
\]

Endlich gibt $\mathrm{VIII}-\mathrm{XIV}=\frac12(a-1)+\frac12b$
Also da die drei Quadrattheile dem Decident von $\frac{m}{-1-2i}$ gleich sind, so wird
\[
\text{Dec. }\frac{-1-2i}{m}\equiv a-1+\text{Dec. }\frac{m}{-1-2i}\quad\text{W. Z. B. W.}
\]

Wahrscheinlich wird der Beweis noch sehr dadurch vereinfacht werden können, dass
\[
\text{Dec. }\frac{1+2i}{m}=\vcenter{\hbox{\resizebox{.35\textwidth}{!}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (620,220);
\begin{pgfinterruptboundingbox}
\draw[line width=2.1bp] (147,35) -- (485,32) -- (213,173) -- cycle;
\node[inner sep=0pt,outer sep=0pt,anchor=east] at (138,34) {\scalebox{2.6}{\ensuremath{\frac12(1+i)m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=west] at (494,32) {\scalebox{2.6}{\ensuremath{(-1+i)m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (205,194) {\scalebox{3.6}{\ensuremath{0}}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}}}
\]

\SourceLeaf{335}%
\Article{19}
Durch Induction ist folgendes gefunden
\[
\begin{aligned}
\text{Dec. }\frac{a-bi}{a+bi}&\equiv\frac{aa+2ab-1}{4},& a&\equiv1\ (\mathrm{mod.}\ 4)\\
&\equiv\frac{aa+2ab+2bb-1}{4},&a+bi&\equiv1\ (\mathrm{mod.}\ 2+2i)
\end{aligned}
\]

Hiemit steht Folgendes in Verbindung:
Es sei $aa+bb=p$ (Primzahl) $a\equiv1\ (\mathrm{mod.}\ 4)$
\[
\begin{aligned}
1\pdot2\pdot3\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\tfrac14(p-1)&\equiv\alpha\ \mathrm{mod.}p\\
\tfrac14(p+3)\pdot\tfrac14(p+7)\ldots\tfrac12(p-1)&\equiv\beta\\
\tfrac12(p+1)\pdot\tfrac12(p+3)\ldots\tfrac34(p-1)&\equiv\gamma\\
\tfrac14(3p+1)\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.}\ p-1&\equiv\delta
\end{aligned}
\]
so ist
\[
\begin{aligned}
\alpha&\equiv\delta,&\beta&\equiv\gamma&\text{wenn }\tfrac12b\text{ gerade}\\
\alpha&\equiv-\delta,&\beta&\equiv-\gamma&\text{wenn }\tfrac12b\text{ ungerade}
\end{aligned}
\]
\[
\begin{gathered}
\pm\alpha\beta\equiv i,\quad\pm\beta\beta\equiv2b,\quad\frac\beta\alpha\equiv2a,\\
\frac\beta{1+\alpha\beta}\equiv\surd a,\quad\tfrac12\beta(1-\alpha\beta)\equiv\surd a
\end{gathered}
\]

Es wird demnach nur darauf ankommen die Decidenten bei reellen Resten zu bestimmen
\[
\begin{gathered}
a^{\frac14bb}\pdot b^{\frac14(aa-1)}\equiv1\ (\mathrm{mod.}\ (aa+bb))\\
\text{si }a\equiv1)(\mathrm{mod.}\ 4)\quad b\text{ par}\quad aa+bb\text{ primus}
\end{gathered}
\]

Will man bloss mit reellen Zahlen zu thun haben, so kommt es auf folgendes Haupttheorem an. Es sei $a-1$ durch $4$, $b$ durch $2$ theilbar; $a$ und $b$ ohne gemeinschaftlichen Divisor, $k$ bedeute die Zahlen $1,2,3\ldots aa+bb-1$.
Es sei
\begin{list}{}{\setlength{\labelwidth}{1.5em}\setlength{\leftmargin}{2em}}
\item[$\alpha$] die Zahl aller Werthe von $k$, wo die kleinsten Reste von $ak,\allowbreak bk,\quad\allowbreak aak,\quad\allowbreak abk$ alle zwischen $0$ und $\frac12(aa+bb)$ liegen
\item[$\beta$] $ak,bk,\quad aak,-abk$
\item[$\gamma$] $ak,bk,-aak,-abk$
\item[$\delta$] $ak,bk,-aak,\quad abk$
\end{list}
alsdann ist $\beta+2\gamma+3\delta-\frac14(aa-1)$ durch $4$ theilbar.
\BookRule{.35\textwidth}

\SourceLeaf{336}%
\section*{[II.]}
\begin{center}VORBEREITUNGEN ZUR ALLGEMEINEN THEORIE\\DER BIQUADRATISCHEN RESTE.\end{center}
\pdfbookmark[1]{II. Vorbereitungen zur allgemeinen Theorie der biquadratischen Reste}{orig-nachlass-biquadratic-II}
\BookRule{.15\textwidth}
\par\medskip\pdfbookmark[2]{(1.)}{orig-nachlass-biquadratic-II-prefatory-1}\centerline{(1.)}\smallskip
Es sei $P=x+iy$, wo weder $x$ noch $y$ eine ganze Zahl ist. Wir bezeichnen die. Zahl $+1$ durch $LP,L^{\prime}P,L^{\prime\prime}P,L^{\prime\prime\prime}P$, je nachdem $P$ im ersten, zweiten, dritten oder vierten Quadranten liegt (im ersten und zweiten Quadranten ist $[y]$ gerade, im dritten und vierten ungerade; im ersten und vierten ist $[x]$ gerade, im zweiten und dritten ungerade). In allen Fällen, wo diese Zeichen nicht $=1$ sind, werden sie $=0$ vorausgesetzt. Man hat dann folgende $24$ Relationen

\[
\begin{array}{lll}
L(P\pm1)=L^{\prime}P&L(P\pm i)=L^{\prime\prime\prime}P&L(P\pm1\pm i)=L^{\prime\prime}P\\
L^{\prime}(P\pm1)=LP&L^{\prime}(P\pm i)=L^{\prime\prime}P&L^{\prime}(P\pm1\pm i)=L^{\prime\prime\prime}P\\
L^{\prime\prime}(P\pm1)=L^{\prime\prime\prime}P&L^{\prime\prime}(P\pm i)=L^{\prime}P&L^{\prime\prime}(P\pm1\pm i)=LP\\
L^{\prime\prime\prime}(P\pm1)=L^{\prime\prime}P&L^{\prime\prime\prime}(P\pm i)=LP&L^{\prime\prime\prime}(P\pm1\pm i)=L^{\prime}P
\end{array}
\]
\[
\begin{array}{lll}
LiP=L^{\prime\prime\prime}P&L(-P)=L^{\prime\prime}P&L(-iP)=L^{\prime}P\\
L^{\prime}iP=LP&L^{\prime}(-P)=L^{\prime\prime\prime}P&L^{\prime}(-iP)=L^{\prime\prime}P\\
L^{\prime\prime}iP=L^{\prime}P&L^{\prime\prime}(-P)=LP&L^{\prime\prime}(-iP)=L^{\prime\prime\prime}P\\
L^{\prime\prime\prime}iP=L^{\prime\prime}P&L^{\prime\prime\prime}(-P)=L^{\prime}P&L^{\prime\prime\prime}(-iP)=LP
\end{array}
\]

\par\medskip\pdfbookmark[2]{(2.)}{orig-nachlass-biquadratic-II-prefatory-2}\centerline{(2.)}\smallskip
Durch $PP^{\prime}$ oder $z$ bezeichnen wir eine Linie, die von $P$ anfängt und in $P^{\prime}$ endigt. Sie braucht nicht gerade zu sein. Wir legen allen geraden Linien von $2x+2iy$ nach $2x+(2y+1)i$ gezogen (wo $x,y$ indefinite alle ganzen Zahlen bedeuten) eine positive und eine negative Seite bei; für jene wählen wir die rechte, für diese die linke. Durch $Tz$ bezeichnen wir die Anzahl aller Schnitte
\SourceLeaf{337}%
der Linie $z$ mit den eben gedachten Linien, als positiv gezählt diejenigen, wo $z$ von der negativen Seite auf die positive übergeht, als negativ die andern. Ferner setzen wir
\[
Tz-T(z-1)=Sz
\]

($z-1$ ist eine der $z$ parallele Linie, die von dem Punkte $P-1$ nach $P^{\prime}-1$ geht). Offenbar brauchen wir nur dem oben gedachten System von Linien noch die von $2x+1+2yi$ nach $2x+1+(2y+1)i$ gezogenen beizufügen und deren linke Seiten positiv und die rechten als negativ zu betrachten, um in $Sz$ die Anzahl aller Schnitte von $z$ mit diesem zweifachen System von Geraden zu erkennen. Wir haben nun ferner
\[
\begin{aligned}
T(-z)&=-T(z+i)\\
T(z)+T(z+i)&=[\tfrac12x]-[\tfrac12x^{\prime}]\\
S(z+1)&=-Sz\\
S(z+i)&=-Sz+LP+L^{\prime\prime\prime}P-LP^{\prime}-L^{\prime\prime\prime}P^{\prime}\\
S(z+1+i)&=Sz-LP+L^{\prime\prime\prime}P+LP^{\prime}+L^{\prime\prime\prime}P^{\prime}\\
Siz&=Sz-LP+LP^{\prime}\\
S(-z)&=Sz-LP-L^{\prime\prime\prime}P+LP^{\prime}+L^{\prime\prime\prime}P^{\prime}\\
S(-iz)&=Sz+L^{\prime}P-L^{\prime}P^{\prime}
\end{aligned}
\]

\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[2]{Art. #1}{orig-nachlass-biquadratic-II-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\Article{1}
Wir betrachten in der Ebene zwei Gattungen von Punkten; einmal die, denen ganze Zahlen entsprechen; dann diejenigen, welche durch Producte aus ganzen Zahlen in die Grösse $Q=\frac{m}{2M}$ bestimmt werden. Wir können dieselben durch die Benennungen Punkte der ersten und Punkte der zweiten Ordnung unterscheiden.

\Article{2}
Indem wir jeden Punkt der zweiten Ordnung mit seinen vier Nachbarn durch gerade Linien verbinden, die wir \emph{Ligaturen} nennen werden, theilt sich die ganze Ebene in unendlich viele Quadrate. Die Punkte der ersten Ordnung liegen theils innerhalb dieser Quadrate, theils auf den Ligaturen innerhalb der 
\SourceLeaf{338}%
Grenzen derselben, theils auf den Grenzen der Ligaturen, das letzte, wenn sie zugleich Punkte der zweiten Ordnung sind. Ist $kQ$ ein solcher Punkt, so muss insofern $m,M$ ohne gemeinschaftlichen Theiler und beide ungerade sind, $k$ durch $M$ theilbar sein.

\Article{3}
Bei den Ligaturen können wir zugleich einen Unterschied zwischen dem Anfangspunkte und Endpunkte machen, also $PQ$ von $QP$ unterscheiden, oder auch in einigen Fällen diesen Unterschied bei Seite setzen. Wir nennen zwei solche Ligaturen entgegengesetzte. Bezeichnen können wir überhaupt am bequemsten die Ligaturen durch ihren Anfangs- und Endpunkt, die man allenfalls in eine Klammer einschliessen mag. Einer Ligatur entgegengesetzte soll durch das doppelte Ueberstreichen angedeutet werden $QP=\overline{\overline{PQ}}$.

\Article{4}
Jedes der gedachten Quadrate wird von vier solchen Ligaturen einge\-schlossen
\[
\begin{gathered}
\{kQ,(k+1)Q\},\ \{(k+1)Q,(k+1+i)Q\},\\
\{(k+1+i)Q,(k+i)Q\},\ \{(k+i)Q,kQ\}\dotsfour\Omega
\end{gathered}
\]
denen es zur rechten liegt. Es ist wichtig hiebei auf die Form der Zahl $k$ zu sehen, und wir unterscheiden in dieser Beziehung viererlei Quadrate, je nachdem $k\equiv0,1,1+i,i\ (\mathrm{mod.}\ 2)$ ist, und bedienen uns dann der Zahlen $0,1,2,3$, die wir resp. die Intensoren der Quadrate nennen.

\Article{5}
Den Ligaturen legen wir dieselben Intensoren bei, welche die ihnen zur rechten liegenden Quadrate haben.

\Article{6}
Wir haben nun ein anderes grösseres Quadrat $\Omega^{\prime}$ zu betrachten, nemlich dasjenige. welches entsteht, wenn das in $4$ angezeigte für $k=0$, mit $M$ multiplicirt wird: dies wird also durch die geraden Linien $\mu,\mu^{\prime},\mu^{\prime\prime},\mu^{\prime\prime\prime}$ begrenzt
\[
\{0,\tfrac12m\},\ \{\tfrac12m,\tfrac12(1+i)m\},\ \{\tfrac12(1+i)m,\tfrac12im\},\ \{\tfrac12im,0\}
\]
Es besteht aus ganzen Quadraten $\Omega$ und Stücken solcher Quadrate; man zähle
\SourceLeaf{339}%
alle Punkte der ersten Ordnung innerhalb desselben zusammen, indem man für jeden Punkt den Intensor des Quadrats $\Omega$, worin er liegt, nimmt, diese Summe oder deren kleinster Rest nach dem Modulus $4$ heisst der Decident von $M$ für den Modulus $m$, und bestimmt die biquadratische Modalität von $M$ in Beziehung auf diesen Modulus.

\Article{7}
Wir zerlegen das Quadrat $\Omega^{\prime}$ in $5$ Stücke auf folgende Art. Man verbinde den Punkt $0$ mit $\frac14(1+i)(m-1)$ durch die Linie $\lambda$, die durch lauter Ligaturen innerhalb $\Omega^{\prime}$ gehe. Es sei
\[
\tfrac12m+i\lambda=\lambda^{\prime},\quad\tfrac12(1+i)m-\lambda=\lambda^{\prime\prime},\quad\tfrac12im-i\lambda=\lambda^{\prime\prime\prime}
\]
diese $4$ Linien gehen also von den Ecken des Quadrats $\Omega^{\prime}$ aus ins Innere und endigen sich an den vier Ecken des innersten Quadrats, dessen Intensor $0$ sein wird, wenn $m\equiv1\ (\mathrm{mod.}\ 2+2i)$; die Ligaturen dieses Quadrats seien $\nu,\nu^{\prime},\nu^{\prime\prime},\nu^{\prime\prime\prime}$.

Die $5$ Stücke werden also begrenzt sein
\[
\begin{array}{rll}
\mathrm{I}.&\ldots&\mu,\ \lambda^{\prime},\ \overline{\overline\nu},\ \overline{\overline\lambda}\\
\mathrm{II}.&\ldots&\mu^{\prime},\ \lambda^{\prime\prime},\ \overline{\overline{\nu^{\prime}}},\ \overline{\overline{\lambda^{\prime}}}\\
\mathrm{III}.&\ldots&\mu^{\prime\prime},\ \lambda^{\prime\prime\prime},\ \overline{\overline{\nu^{\prime\prime}}},\ \overline{\overline{\lambda^{\prime\prime}}}\\
\mathrm{IV}.&\ldots&\mu^{\prime\prime\prime},\ \lambda,\ \overline{\overline{\nu^{\prime\prime\prime}}},\ \overline{\overline{\lambda^{\prime\prime\prime}}}\\
\mathrm{V}.&\multicolumn{2}{l}{\text{das innere Quadrat }\nu,\ \nu^{\prime},\ \nu^{\prime\prime},\ \nu^{\prime\prime\prime}}
\end{array}
\]
Der Decident ist also die Aufzählung aller Punkte erster Ordnung in I. II. III. IV.

\Article{8}
Der Kürze wegen soll Intensor irgend eines Punkts der Intensor des Quadrats sein, in dem er liegt, und durch vorgesetztes $\Upsilon$ ausgedrückt werden.

\Article{9}
Der Decident ist also
\[
\Sigma\Upsilon P+\Sigma\Upsilon P^{\prime}+\Sigma\Upsilon P^{\prime\prime}+\Sigma\Upsilon P^{\prime\prime\prime}
\]
wo $P$ alle Punkte in I. u. s. w. bedeuten.

\SourceLeaf{340}%
\Article{10}
Wir betrachten nun noch den Raum $\mathrm{VI}=-i\mathrm{IV}$, welcher ausserhalb $\Omega^{\prime}$ liegt, sich aber durch $\mu$ an I anschliesst und mit ihm zusammen den Raum $\omega$ ausmacht, der aus $AA+BB$ vollständigen Quadraten besteht. Bedeutet $\Pi$ alle ganzen; $\Pi^{\prime}$ alle um $\frac12i$ vermehrten ganzen Punkte dieses Raumes, so lässt sich leicht beweisen, dass der Decident
\[
\begin{aligned}
={}&\Sigma\Upsilon\Pi-\Sigma\Upsilon\Pi^{\prime}+\text{Anzahl aller ganzen Punkte innerhalb VI}\\
&-\text{Anzahl aller halben Punkte innerhalb VI.}
\end{aligned}
\]

\Article{11}
Man denke sich von jedem ganzen Punkte $k$ nach $k+\frac12i$ gerade Linien gezogen, deren rechte Seite als positiv, die linke als negativ angesehen wird. Es sei $l$ eine Linie, und $Sl$ bezeichne die Summe aller Schnitte der $l$ mit jenem System von Linien, diejenigen als positiv angesehen, wo $l$ von der negativen auf die positive übergeht, die entgegengesetzten Schnitte als negativ. Man hat dann für den Decidenten folgenden Ausdruck
\[
\Sigma(\Upsilon l\pdot Sl)+\Sigma Sl^{\prime}-S\mu
\]

wo $l$ alle Ligaturen der Quadrate in $\omega$ bedeuten (immer so genommen, dass die Quadrate ihnen zur rechten liegen) und wo $l^{\prime}$ diejenigen Ligaturen bedeutet, die auf dem Umfange der Figur $\omega$ zwischen $0$ und $\frac12m$ liegen, also ausserhalb $\Omega^{\prime}$.

Alle Ligaturen $l$ bestehen aus
\begin{enumerate}
\item[1)] $l^{\prime}$
\item[2)] $l^{\prime\prime}$ die innerhalb $\Omega^{\prime}$ liegenden Grenzligaturen also $\lambda^{\prime},\overline{\overline\nu},\overline{\overline\lambda}$.
\item[3)] $l^{\prime\prime\prime}$ die im Innern von $\omega$ liegen.
\end{enumerate}
Verstände man unter $l$ indefin. alle Ligaturen, die sich innerhalb $\omega$ oder auf den Grenzen dieser Figur befinden, insofern sie von Punkten $\frac{km}{2M}$ ausgehen, so dass $k$ durch $1+i$ theilbar ist, so wäre der Decident
\[
=\Sigma\alpha\pdot Sl-S\mu
\]

\begin{list}{}{\setlength{\labelwidth}{5em}\setlength{\leftmargin}{5.5em}}
\item[wo $\alpha=1$] für alle Ligaturen im Innern von $\omega$
\item[$\alpha=\Upsilon l+1$] für alle Grenzligaturen ausserhalb $\Omega^{\prime}$, deren Richtung in der von $0$ nach $\frac12m$ gehenden Grenze liegt
\end{list}

\SourceLeaf{341}%
\begin{list}{}{\setlength{\labelwidth}{9em}\setlength{\leftmargin}{9.5em}}
\item[$\alpha=-(\Upsilon\overline{\overline\lambda}+1)=-\Upsilon l$] für alle auf dieser Grenze, die in entgegengesetztem Sinne laufen
\item[$\alpha=\Upsilon l$] für alle Grenzligaturen innerhalb $\Omega^{\prime}$, deren Richtung auf $0$ zugeht
\item[$\alpha=-\Upsilon l+1$] für alle Grenzligaturen innerhalb $\Omega^{\prime}$, deren Richtung von $0$ abwärts geht.
\end{list}

\Article{12}
Wir können nun die sämmtlichen vorkommenden $l$ (nach der letzten Manier) zu zweien combiniren, nemlich $l$ mit $\overline{\overline{\frac12m-l}}$, welche wir verbundene Ligaturen nennen wollen; eine einzige ist hiervon ausgenommen, welche isolirt steht oder mit ihrer verbundenen Ligatur identisch ist, nemlich diejenige, welche von
\[
\tfrac12(M-1)\pdot\frac{m}{2M}\quad\text{nach}\quad\tfrac12(M+1)\frac{m}{2M}\quad\text{läuft}
\]
für verbundene Ligaturen ist das $\alpha$ immer einerlei.
\BookRule{.3\textwidth}

\par\bigskip\Needspace{7\baselineskip}
\pdfbookmark[1]{Theorie der biquadratischen Reste. III}{orig-nachlass-biquadratic-III}
\begin{center}[III.]\par\medskip\textsc{Theorie der biquadratischen Reste.}\end{center}
\BookRule{.08\textwidth}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[2]{Art. #1}{orig-nachlass-biquadratic-III-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\Article{1}
Kleinste Reste des Modulus $m=a+bi$ heissen die ganzen Zahlen $\mu=\alpha+\beta i$, für welche $\frac{\mu}{m}=x+yi$ so beschaffen ist, dass $x$ und $y$ positiv und kleiner als $1$ sind. Es kommt noch dazu der Rest $0$\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{und wenn $a$ und $b$ etwa den gemeinschaftlichen Divisor $e$ haben, die Zahlen $\frac{m}{e},\frac{2m}{e},\frac{3m}{e}\dotstwo\frac{(e-1)m}{e}$. Jedoch wollen wir diesen Fall vorerst von der Untersuchung ausschliessen.}\endgroup. Ihre Anzahl ist $=aa+bb$.

\Article{2}
In sofern $aa+bb$ ungerade ist, wird $aa+bb$ von der Form $4n+1$ sein. Den kleinsten Rest $0$ ausgeschlossen, theilen sich die übrigen in vier Classen. Zur ersten Classe $f$ zählen wir diejenigen, wo $x$ und $y$ kleiner als $\frac12$ sind,
\SourceLeaf{342}%
\[
\begin{array}{lcll}
\text{die zweite}&f^{\prime}&\text{wo }x>\tfrac12,&y<\tfrac12\\
\text{dritte}&f^{\prime\prime}&x>\tfrac12,&y>\tfrac12\\
\text{vierte}&f^{\prime\prime\prime}&x<\tfrac12,&y>\tfrac12
\end{array}
\]
Man erhält alle Reste
\[
\begin{array}{rcl}
f^{\prime}&\text{aus}&if+m\\
f^{\prime\prime}&\text{aus}&-f+(1+i)m\\
f^{\prime\prime\prime}&\text{aus}&-if+im
\end{array}
\]

\Article{3}
Es sei $M$ eine andere Zahl, die mit $m$ keinen Factor gemein hat, so wird
\[
M^{aa+bb-1}\equiv1\ (\mathrm{mod.}\ m)
\]
sein: folglich $M^{\frac14(aa+bb-1)}$ entweder $\equiv1$, oder $\equiv i$, oder $\equiv-1$, oder $\equiv-i$ d.\,i. $\equiv i^{\varepsilon}$, wo $\varepsilon$ eine der vier Zahlen $0,1,2,3$ vorstellt. Im ersten Fall wird $M$ biquadratischer Rest von $m$ sein, mithin auch quadratischer. Im dritten ist $M$ quadratischer aber nicht biquadratischer Rest; im zweiten und vierten sowohl quadratischer als biquadratischer Nichtrest. Wir nennen dies $\varepsilon$, wovon die biquadratische Modalität der Zahl $M$ in Beziehung auf den Modulus $m$ abhängt, den Decidenten von $M$ beim Modulus $m$. Die Induction lehrt folgenden schönen Lehrsatz. „Sind $M$ und $m$ ungerade Primzahlen von der Form $1+(2+2i)\mu$, so dass $\mu$ eine ganze Zahl ist, so ist die Differenz der beiden Decidenten, von $M$ beim Modulus $m$, und von $m$ beim Modulus $M$ entweder $=0$ oder $=2$; das erstere, wenn wenigstens eine der Zahlen $m,M$ von der Form $1+4N$ ist; das andere, wenn beide von der Form $1+2i+4N$ sind.“ Dies Theorem der Reciprocität ist dem bei den Quadratischen Resten bei blos reellen Zahlen analog.

\Article{4}
Man multiplicire alle Zahlen $f$ mit $M$, und suche deren kleinste Reste nach dem Modulus $m$. Es seien darunter
\[
\begin{array}{cll}
\alpha&\text{zu }f&\text{gehörig}\\
\beta&f^{\prime}&\\
\gamma&f^{\prime\prime}&\\
\delta&f^{\prime\prime\prime}&
\end{array}
\]
so ist $\varepsilon\equiv\beta+2\gamma+3\delta\ (\mathrm{mod.}\ 4)$.

\SourceLeaf{343}%
Beweis. Der Inbegriff derjenigen Zahlen aus $f$, deren Producte mit $M$ Reste zu $f$ gehörig geben, sei $g$; der Inbegriff derjenigen, deren Producte Reste aus $f^{\prime}$ geben, sei $g^{\prime}$, und ebenso $g^{\prime\prime}\pdot g^{\prime\prime\prime}$; so werden die kleinsten Reste von
\[
-ig^{\prime}M,\quad -g^{\prime\prime}M,\quad ig^{\prime\prime\prime}M
\]
alle in $f$ enthalten, und sowohl unter sich als von den kleinsten Resten der Producte $gM$ verschieden sein, folglich das Product aus allen
\[
gM,\quad -ig^{\prime}M,\quad -g^{\prime\prime}M,\quad +ig^{\prime\prime\prime}M
\]
dem Producte aller $f$ congruent sein, mithin auch dem Producte aller $g,g^{\prime},g^{\prime\prime},g^{\prime\prime\prime}$. Jenes Product ist aber gleich dem Producte aus allen $g,g^{\prime},g^{\prime\prime},g^{\prime\prime\prime}$ in
\[
M^{\alpha}\pdot(-iM)^{\beta}\pdot(-M)^{\gamma}\pdot(iM)^{\delta}
\]
also dies letzte Product $\equiv1$
\[
\begin{aligned}
\text{folglich}\qquad&M^{\alpha+\beta+\gamma+\delta}(-i)^{\beta}(-1)^{\gamma}i^{\delta}\equiv1\\
\text{oder}\qquad&M^{\alpha+\beta+\gamma+\delta}\equiv i^{\beta}(-1)^{\gamma}(-i)^{\delta}\equiv i^{\beta+2\gamma+3\delta}
\end{aligned}
\]
woraus der Lehrsatz von selbst folgt.

\Article{5}
Die Entscheidung, ob der kleinste Rest einer Zahl $N$ nach dem Modulus $m$ zur Classe $f,f^{\prime},f^{\prime\prime}$ oder $f^{\prime\prime\prime}$ gehöre, ist leicht. Ist nemlich $\omega$ die in $\frac{N}{m}$ enthaltene ganze Zahl, so wird jener Rest $=N-\omega m$ sein, und also zu $f,f^{\prime},f^{\prime\prime}$ gehören, jenachdem
\[
\frac{N}{m}-\omega=x+iy
\]
gesetzt
\[
\begin{array}{ll}
x<\tfrac12,&y<\tfrac12\\
x>\tfrac12,&y<\tfrac12\\
x>\tfrac12,&y>\tfrac12\\
x<\tfrac12,&y>\tfrac12
\end{array}
\]
ist. In diesen $4$ Fällen wird der Reihe nach die in $\frac{2N}{m}$ enthaltene ganze Zahl folgende sein
\SourceLeaf{344}%
\[
\begin{array}{l}
2\omega\\
2\omega+1\\
2\omega+1+i\\
2\omega+i
\end{array}
\]
Hieraus ist klar, dass der kleinste Rest von $N$ nach dem Modulus $m$ zu $f,f^{\prime},f^{\prime\prime},f^{\prime\prime\prime}$ gehören werde, je nachdem die in $\frac{2N}{m}$ enthaltene ganze Zahl $=\xi+\eta i$ gesetzt
\[
\begin{array}{ll}
\xi\ \text{gerade}&\eta\ \text{gerade}\\
\xi\ \text{ungerade}&\eta\ \text{gerade}\\
\xi\ \text{ungerade}&\eta\ \text{ungerade}\\
\xi\ \text{gerade}&\eta\ \text{ungerade}
\end{array}
\]

\Article{6}
Hienach findet sich der Decident von $M$ nach dem Modulus $m$ auf folgende Art. Man suche die ganzen Zahlen, die in allen einzelnen $\frac{2fM}{m}$ enthalten sind. Diese allgemein durch $x+yi$ bezeichnet, lasse man ganz aus der Acht, diejenigen, wo $x$ und $y$ beide gerade sind, rechne für jede derjenigen, wo $x$ ungerade und $y$ gerade ist, eins, entnehme für jede derjenigen, wo $x$ und $y$ beide ungerade sind, zwei, und drei für jede von denen, wo $x$ gerade, $y$ ungerade ist. Von der Summe aller dieser Zahlen nehme man den kleinsten Rest nach $4$, welcher der verlangte Decident sein wird. Wir drücken dies so aus
\[
\mathrm{Dec.}\frac{M}{m}=\Sigma n
\]
wo $[\frac{2fM}{m}]=x+yi$, $n=0$ zu setzen ist, wenn $x$ gerade $y$ gerade
\[
\begin{array}{cll}
1&x\ \text{ungerade}&y\ \text{gerade}\\
2&x\ \text{ungerade}&y\ \text{ungerade}\\
3&x\ \text{gerade}&y\ \text{ungerade}
\end{array}
\]
Kürze halber wollen wir $n$ durch die Characteristik $\Theta$ bezeichnen, $n=\Theta\frac{2fM}{m}$\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Um zu entscheiden, in welche Classe $M$ in Beziehung auf $m$ gehört, wählt man diejenigen Werthe von $k$ (unter den Zahlen $1,2,3\ldots p-1$) aus, wodurch $[\frac{2km^{\prime}M}{p}]$ gerade wird, und addirt $-\Sigma[\frac{2km^{\prime}}{p}]^2$ Nimmt man $k$ nur bis $\frac12p$, so hat man zu summiren
\[
-\Sigma\{[\frac{2km^{\prime}M}{p}]^2+[\frac{2km^{\prime}}{p}]^2\}
\]
für diejenigen Werthe von $[\frac{2km^{\prime}M}{p}]$ die durch $1+i$ theilbar sind.}\endgroup.

\SourceLeaf{345}%
\par\medskip\Needspace{4\baselineskip}\pdfbookmark[2]{Art. 7. 8.}{orig-nachlass-biquadratic-III-art-7-8}\centerline{\textbf{7. 8.}}\nobreak\smallskip
Diese Regel ist allgemein, was für eine Zahl auch $M$ bedeute. Für den Fall, der zunächst den Gegenstand unserer Untersuchung ausmachen soll, wo $M$ ungerade und von der Form $1+(2+2i)N$ vorausgesetzt wird, ist eine etwas abgeänderte Vorschrift zweckmässiger.

Man denke sich die Zahlen $f$ wiederum in $4$ Classen zerlegt; in die erste setzt man die $(h)$, deren Doppeltes sich auch noch in $f$ findet; in die zweite $h^{\prime}$ zählen wir die, deren Doppelte $2h^{\prime}$ zu $f^{\prime}$ gehören, und ebenso $h^{\prime\prime}$ und $h^{\prime\prime\prime}$ bedeuten diejenigen, deren Doppelte zu $f^{\prime\prime}$ und $f^{\prime\prime\prime}$ gehören. Es ist also der Decident $\varepsilon$
\[
\varepsilon=\Sigma\Theta\frac{2hM}{m}+\Sigma\Theta\frac{2h^{\prime}M}{m}+\Sigma\Theta\frac{2h^{\prime\prime}M}{m}+\Sigma\Theta\frac{2h^{\prime\prime\prime}M}{m}
\]
Den Complexus aller $2h$ und $-2h^{\prime\prime}+(1+i)m$ nennen wir $H$

den von allen $-i(2h^{\prime}-m)$ und $i(2h^{\prime\prime\prime}-im)$ nennen wir $H^{\prime}$

$H$ und $H^{\prime}$ umfassen also alle $f$, jene sind die geraden, diese die ungeraden.

Ferner sind folgende Relationen in Anwendung zu bringen
\[
\begin{aligned}
\Theta iN&=1+\Theta N\\
\Theta(-N)&=2+\Theta N\\
\Theta(-iN)&=3+\Theta N\\
\Theta(N+1)&=1-\Theta N\\
\Theta(N+1+i)&=2+\Theta N\\
\Theta(N+i)&=3-\Theta N
\end{aligned}
\]
folglich
\[
\begin{aligned}
\Theta\frac{(-2h^{\prime}i+mi)M}{m}&=3-\Theta\frac{-2h^{\prime}iM}{m}=-\Theta\frac{2h^{\prime}M}{m}\\
\Theta\frac{(-2h^{\prime\prime}+m(1+i))M}{m}&=2+\Theta\frac{-2h^{\prime\prime}M}{m}=\Theta\frac{2h^{\prime\prime}M}{m}\\
\Theta\frac{(2h^{\prime\prime\prime}i+m)M}{m}&=1-\Theta\frac{2h^{\prime\prime\prime}iM}{m}=-\Theta\frac{2h^{\prime\prime\prime}M}{m}
\end{aligned}
\]
und
\[
\begin{aligned}
\varepsilon={}&\Sigma\Theta\frac{2hM}{m}-\Theta\frac{(-2h^{\prime}i+mi)M}{m}\\
&+\Theta\frac{(-2h^{\prime\prime}+m(1+i))M}{m}-\Theta\frac{(2h^{\prime\prime\prime}i+m)M}{m}\\
={}&\Sigma\Theta\frac{HM}{m}-\Sigma\Theta\frac{H^{\prime}M}{m}
\end{aligned}
\]

\SourceLeaf{346}%
oder
\[
\varepsilon=\Sigma\pm\Theta\frac{fM}{m}
\]
ubi signum superius accipiendum pro paribus $f$, inferius pro imparibus.

\Article{9}
Es sei nun allgemein $f=\xi+\eta i$. Die Zahlen $\xi,\eta$ sind durch die Bedingung, dass $f$ ein kleinster Rest von $m$ sein, oder $\frac{f}{m}=x+yi$ gesetzt, $x$ und $y$ zwischen den Grenzen $0$ und $\frac12$ liegen müssen, innerhalb gewisser Grenzen beschränkt, wofür sich durch Unterscheidung der verschiedenen Fälle leicht bestimmte Regeln geben liessen. Ertheilen wir $\eta$ einen bestimmten Werth, so wird wiederum $\xi$ seine bestimmten Grenzen haben. Z.\,B. wenn wir annehmen, dass $a$ negativ, $b$ positiv ist, so muss, da
\[
\begin{aligned}
x&=\frac{a\xi+b\eta}{aa+bb}\\
y&=\frac{a\eta-b\xi}{aa+bb}
\end{aligned}
\]
\[
\begin{array}{rll}
\mathrm{I.}&\text{damit }x\text{ positiv werde}&\xi<-\frac{b}{a}\eta\\[3pt]
\mathrm{II.}&\text{damit }y\text{ positiv werde}&\xi<\frac{a}{b}\eta\\[3pt]
\mathrm{III.}&\text{damit }x<\frac12\text{ werde}&\xi>\frac{aa+bb-2b\eta}{2a}\\[3pt]
\mathrm{IV.}&\text{damit }y<\frac12\text{ werde}&\xi>\frac{2a\eta-aa-bb}{2b}
\end{array}
\]

für positive $\eta$ schliesst die zweite Bedingung bereits die erste ein, für negative $\eta$ hingegen ist es umgekehrt; ebenso ist die dritte Bedingung schon in der vierten enthalten,
\[
\begin{array}{ll}
\text{wenn}&\eta<\tfrac12(a+b)\\
\text{und umgekehrt, wenn}&\eta>\tfrac12(a+b)
\end{array}
\]

Wir haben indessen nicht nöthig alle acht Fälle, die hier eintreten können, besonders zu betrachten, sondern bezeichnen nur für einen bestimmten Werth von $\eta$ die kleinere Grenze von $\xi$ durch $\xi^{0}$, die grössere durch $\xi^{00}$ und bemerken nur, dass bei diesen Grenzwerthen immer entweder $x=0,y=0,x=\frac12,y=\frac12$ ist, und zwar dass
\SourceLeaf{347}%
\[
\begin{array}{l|l|l}
\text{wenn}&\text{in der \emph{obern} Grenze}&\text{in der \emph{untern} Grenze}\\
a\text{ pos. }b\text{ positiv}&x=\frac12\text{ oder }y=0&x=0\text{ oder }y=\frac12\\
a\text{ neg. }b\text{ positiv}&x=0\text{ oder }y=0&x=\frac12\text{ oder }y=\frac12\\
a\text{ neg. }b\text{ negativ}&x=0\text{ oder }y=\frac12&x=\frac12\text{ oder }y=0\\
a\text{ pos. }b\text{ negativ}&x=\frac12\text{ oder }y=\frac12&x=0\text{ oder }y=0
\end{array}
\]
sein muss. Wir werden diese vier Fälle Kürze halber so unterscheiden, dass wir sagen, im ersten gehöre $m$ zum ersten Quadranten, im zweiten zum zweiten etc.

\Article{10}
Wir wollen nun das Aggregat aller $\pm\Theta\frac{fM}{m}$ näher betrachten, bei denen $\eta$ einen bestimmten Werth hat. Indem $\xi$ nach und nach stetig von dem kleinsten Werthe $\xi^{0}$ bis zum grössten $\xi^{00}$ wächst, wird sich
\[
\frac{(\xi+\eta i)M}{m}=X+Yi
\]
auch nach dem Gesetze der Stetigkeit ändern, und zwar wird, wenn $\frac{M}{m}$ im ersten Quadranten liegt, sowohl $X$ als $Y$ beständig wachsen; liegt $\frac{M}{m}$ im zweiten Quadranten, so wird $X$ beständig abnehmen und $Y$ zunehmen; im dritten Quadranten wird das umgekehrte vom ersten, im vierten das umgekehrte vom zweiten Statt finden. Allein die in $X+iY$ enthaltene ganze Zahl wird sich sprungsweise ändern, indem entweder $[X]$ oder $[Y]$ sich um Eine Einheit ändert. Es seien die Werthe von $\xi$, wo ein solcher Uebergang Statt findet, d.\,i. wo entweder $X$ oder $Y$ eine ganze Zahl wird, der Reihe nach folgende
\[
\xi^{\prime},\ \xi^{\prime\prime},\ \xi^{\prime\prime\prime}\dotsfour\xi^n
\]

Hier muss bemerkt werden, dass weder diese Werthe noch $\xi^{0}$ und $\xi^{00}$ ganze Zahlen sein können, ausgenommen für $\eta=0$, wo entweder $\xi^{0}$ oder $\xi^{00}=0$ wird. Es sei nun
\[
\begin{aligned}
\Theta\frac{(\xi^{\prime}+\eta i)M}{m}-\Theta\frac{(\xi^{0}+\eta i)M}{m}&=\delta^{\prime}\quad\text{(anders auszudrücken)}\\
\Theta\frac{(\xi^{\prime\prime}+\eta i)M}{m}-\Theta\frac{(\xi^{\prime}+\eta i)M}{m}&=\delta^{\prime\prime}\\
&\text{etc.}\\
\Theta\frac{(\xi^{00}+\eta i)M}{m}-\Theta\frac{(\xi^{n-1}+\eta i)M}{m}&=\delta^n
\end{aligned}
\]
\SourceLeaf{348}%
so sieht man leicht, weil zwischen $\xi^{0}$ und $\xi^{\prime}$ $[\frac12\xi^{\prime}]-[\frac12\xi^{0}]$ gerade und $[\frac12\xi^{\prime}+\frac12]-[\frac12\xi^{0}+\frac12]$ ungerade ganze Zahlen liegen etc., dass, blos den bestimmten Werth von $\eta$ betrachtet,
\[
\begin{aligned}
(\pm1)\Sigma\Theta\frac{fM}{m}
={}&\{[\tfrac12\xi^{\prime}]-[\tfrac12\xi^{0}]-[\tfrac12\xi^{\prime}+\tfrac12]+[\tfrac12\xi^{0}+\tfrac12]\}\\
&\qquad\pdot\Theta\frac{(\xi^{0}+\eta i)M}{m}\\
&+\{[\tfrac12\xi^{\prime\prime}]-[\tfrac12\xi^{\prime}]-[\tfrac12\xi^{\prime\prime}+\tfrac12]+[\tfrac12\xi^{\prime}+\tfrac12]\}\\
&\qquad\pdot\{\Theta\frac{(\xi^{0}+\eta i)M}{m}+\delta^{\prime}\}\\
&+\{[\tfrac12\xi^{\prime\prime\prime}]-[\tfrac12\xi^{\prime\prime}]-[\tfrac12\xi^{\prime\prime\prime}+\tfrac12]+[\tfrac12\xi^{\prime\prime}+\tfrac12]\}\\
&\qquad\pdot\{\Theta\frac{(\xi^{0}+\eta i)M}{m}+\delta^{\prime}+\delta^{\prime\prime}\}\\
&+\text{etc.}\\
&+\{[\tfrac12\xi^{00}]-[\tfrac12\xi^n]-[\tfrac12\xi^{00}+\tfrac12]+[\tfrac12\xi^n+\tfrac12]\}\\
&\qquad\pdot\{\Theta\frac{(\xi^{0}+\eta i)M}{m}+\delta^{\prime}+\delta^{\prime\prime}+\dotstwo+\delta^n\}
\end{aligned}
\]
\[
\begin{aligned}
={}&-([\tfrac12\xi^{0}]-[\tfrac12\xi^{0}+\tfrac12])\pdot\Theta\frac{(\xi^{0}+\eta i)M}{m}\\
&-([\tfrac12\xi^{\prime}]-[\tfrac12\xi^{\prime}+\tfrac12])\pdot\delta^{\prime}\\
&-([\tfrac12\xi^{\prime\prime}]-[\tfrac12\xi^{\prime\prime}+\tfrac12])\pdot\delta^{\prime\prime}\\
&-\text{etc.}\\
&-([\tfrac12\xi^n]-[\tfrac12\xi^n+\tfrac12])\pdot\delta^n\\
&+([\tfrac12\xi^{00}]-[\tfrac12\xi^{00}+\tfrac12])\pdot\Theta\frac{(\xi^{00}+\eta i)M}{m}
\end{aligned}
\]
(wo das obere Zeichen für gerade $\eta$, das untere für ungerade gilt.)

Die Zahlen $\delta^{\prime},\delta^{\prime\prime},\delta^{\prime\prime\prime}$ u.\,s.\,w. können keine andere Werthe haben als $+1$ und $-1$. Den Werth $+1$ bekommt $\delta^{\prime}$, wenn, die Werthe von $X,Y$, die zu $\xi^{\prime}$ gehören, durch $X^{\prime},Y^{\prime}$ bezeichnet,
\[
\begin{array}{l|l}
\frac{M}{m}\text{ im 1. Quadr.}&\frac{M}{m}\text{ im 2. Quadr.}\\
X^{\prime}\text{ ganze gerade Zahl}&X^{\prime}\text{ ganze gerade Zahl}\\
\text{und }[Y]\text{ ungerade}&[Y]\text{ gerade}\\\hline
Y^{\prime}\text{ ganze gerade Zahl}&Y^{\prime}\text{ ganze gerade Zahl}\\
\text{und }[X]\text{ gerade}&[X]\text{ gerade}
\end{array}
\]
\[
\begin{array}{l|l}
\frac{M}{m}\text{ im 3. Quadr.}&\frac{M}{m}\text{ im 4. Quadr.}\\
X^{\prime}\text{ ganze gerade Zahl}&X^{\prime}\text{ ganze gerade Zahl}\\
\text{und }[Y]\text{ gerade}&[Y]\text{ ungerade}\\\hline
Y^{\prime}\text{ ganze gerade Zahl}&Y^{\prime}\text{ ganze gerade Zahl}\\
\text{und }[X]\text{ ungerade}&[X]\text{ ungerade}
\end{array}
\]

\SourceLeaf{349}%
So oft sich eine dieser Bedingungen in die entgegengesetzte ändert, wird $\delta=-1$; so oft sich beide ändern, bleibt $\delta=+1$.

\Article{11}
Zur bequemern Uebersicht dieser Rechnungen dienen folgende Formeln:
\[
\begin{aligned}
\text{es ist }m&=a+bi,\qquad aa+bb=d\\
M&=A+Bi,\qquad AA+BB=D\\
\frac{dM}{m}&=\alpha+\beta i,\qquad\alpha=aA+bB,\quad\beta=aB-bA\\
\frac{\xi+i\eta}{m}&=x+iy,\qquad M(x+iy)=X+iY
\end{aligned}
\]

Ist gegeben $\eta$ und $X$, so wird
\[
\begin{array}{rl}
1.&\xi=\frac{\beta\eta}{\alpha}+\frac{dX}{\alpha}\\[3pt]
2.&Y=\frac{D\eta}{\alpha}+\frac{\beta X}{\alpha}
\end{array}
\]
Ist gegeben $\eta$ und $Y$, so wird
\[
\begin{array}{rl}
3.&\xi=-\frac{\alpha\eta}{\beta}+\frac{dY}{\beta}\\[3pt]
4.&X=-\frac{D\eta}{\beta}+\frac{\alpha Y}{\beta}
\end{array}
\]
Ist gegeben $\eta$ und $x$, so wird
\[
\begin{array}{rl}
5.&\xi=-\frac{b\eta}{a}+\frac{dx}{a}\\[3pt]
6.&X=-\frac{B\eta}{a}+\frac{\alpha x}{a}\\[3pt]
7.&Y=\frac{A\eta}{a}+\frac{\beta x}{a}
\end{array}
\]
Ist gegeben $\eta$ und $y$, so wird
\[
\begin{array}{rl}
8.&\xi=\frac{a\eta}{b}-\frac{dy}{b}\\[3pt]
9.&X=\frac{A\eta}{b}-\frac{\alpha y}{b}\\[3pt]
10.&Y=\frac{B\eta}{b}-\frac{\beta y}{b}
\end{array}
\]

\Article{12}
Die Regel des $10$. Art. lässt sich nun so ausdrücken. Indem $\eta$ einen bestimmten Werth erhält, ist
\[
\Sigma\pm\Theta\frac{fM}{m}=k^{0}\Theta(X^{0}+Y^{0}i)-k^{00}\Theta(X^{00}+Y^{00}i)+\Sigma k
\]

\SourceLeaf{350}%
Hier ist $k^{0}=0$, wenn $[\xi^{0}]$ gerade; $k^{0}=+1$, wenn $[\xi^{0}]$ ungerade und $\eta$ gerade; $k^{0}=-1$, wenn $[\xi^{0}]$ ungerade und $\eta$ ungerade ist; $k^{00}$ wird eben so durch $[\xi^{00}]$ und $\eta$ bestimmt. Endlich ist $\Sigma k$ ein Aggregat von so vielen Zahlen, als es zwischen $\xi=\xi^{0}$ und $\xi=\xi^{00}$ ganze Werthe von $X$ oder $Y$ gibt; jedesmal ist $k=0$, wenn das entsprechende $[\xi]$ gerade ist, hingegen $=\pm1$, wenn $[\xi]$ ungerade ist. Das Zeichen wird auf folgende Art bestimmt. Ist $X$ eine ganze Zahl, so wird $k=1$, wenn zugleich
\[
\begin{array}{ll}
\eta&\text{gerade}\\
X&\text{gerade}\\
\relax[Y]&\text{gerade}\\
\frac{M}{m}&\text{im zweiten oder dritten Quadranten d.\,i. }\alpha\text{ negativ}
\end{array}
\]

Ist eine oder drei dieser Bedingungen nicht vorhanden, so wird $k=-1$; fehlen zwei oder alle vier, so bleibt $k=1$. Ist hingegen $Y$ eine ganze Zahl, so wird $k=1$, wenn von den $4$ Bedingungen
\[
\begin{array}{ll}
\eta&\text{gerade}\\
Y&\text{gerade}\\
\relax[X]&\text{gerade}\\
\frac{M}{m}&\text{im ersten oder zweiten Quadranten d.\,i. }\beta\text{ positiv}
\end{array}
\]
alle oder zwei oder keine erfüllt ist.

\Article{13}
Jetzt haben wir noch die Fälle besonders zu betrachten, wo $\xi^{0}$ oder $\xi^{00}$ (oder $X^{0},Y^{0},X^{00},Y^{00}$) eine ganze Zahl ist. Es sind hier vier Fälle zu unterscheiden, indem wir $a$ und $A$ ungerade setzen.

I. Liegt $m$ im ersten Quadranten, so wird für $x=\frac12,y=0$; $\eta=\frac12b$ eine ganze Zahl; es ist dann $Y^{00}=\frac12B$ eine ganze Zahl und $\Theta(X^{00}+Y^{00}i)$ wird nur dann $=\Theta(\frac12A+\frac12Bi)$ sein, wenn $\beta$ negativ ist, bei einem positiven $\beta$ hingegen wird dafür $\Theta(\frac12A+(\frac12B-1)i)$ genommen werden.

II. Liegt $m$ im zweiten Quadranten, so wird für $x=0,y=0$; $\eta=0$. Hier wird für diesen Werth von $\eta$, $X^{00}=0,Y^{00}=0$. Man hat dann

\SourceLeaf{351}%
\[
\begin{array}{rll}
\Theta(X^{00}+Y^{00}i)=&2,&\text{je nachdem }\dfrac{M}{m}\text{ im }1.\\
&3,&\hfill2.\\
&0&\hfill3.\\
&1&\hfill4.\text{ Quadr. liegt, und }k^{00}=1
\end{array}
\]

III. Liegt $m$ im dritten Quadranten, so wird für $x=\frac12,y=0$; $\eta=\frac12b$ eine ganze Zahl, wofür $X^{0}+Y^{0}i=\frac12A+\frac12Bi$. Man setzt dann
\[
\Theta(X^{0}+Y^{0}i)=\Theta(\tfrac12A+(\tfrac12B-1)i)
\]
so oft $\beta$ negativ ist.

IV. Liegt $m$ im vierten Quadranten, so ist für $\eta=0$,
$\Theta(X^{0}+Y^{0}i=0,1,2,3$ zu setzen, je nachdem $\frac{M}{m}$ im $1.\ 2.\ 3.\ 4.$ Quadranten liegt
$k^{0}=0$.

\Article{14}
Aus den vorhergehenden Untersuchungen folgt nunmehr folgende Bestimmung des Decidenten.

Man sammle alle Werthe von $x$ und $y$, die \emph{innerhalb} der Grenzen $0$ und $\frac12$ liegen und wofür entweder $\eta$ und $X$ oder $\eta$ und $Y$ eine ganze Zahl ist, und bestimme für jedes $x+iy$ nach den Regeln des $12$. Art. den Werth von $k$.

Man sammle ferner alle Werthe auf den Grenzen d.\,i. wo entweder $x=0$ oder $\frac12$, während $y$ \emph{zwischen} $0$ und $\frac12$, oder $y=0$ oder $=\frac12$, während $x$ \emph{zwischen} $0$ und $\frac12$, die so beschaffen sind, dass $\eta$ eine ganze Zahl und $[\xi]$ ungerade, und bestimme das zugehörige $l$ auf folgende Weise. Es sei $\Theta M(x+yi)=\pm\theta$, das obere Zeichen für gerade, das untere für ungerade $\eta$
\[
\begin{array}{c|c|c|c|c}
&\multicolumn{4}{c}{\text{so ist für }m\text{ im}}\\
\text{für}&1.\text{ Quadr.}&2.\text{ Quadr.}&3.\text{ Quadr.}&4.\text{ Quadr.}\\
y=0&l=-\theta&l=-\theta&l=+\theta&l=+\theta\\
x=\frac12&l=-\theta&l=+\theta&l=+\theta&l=-\theta\\
y=\frac12&l=+\theta&l=+\theta&l=-\theta&l=-\theta\\
x=0&l=+\theta&l=-\theta&l=-\theta&l=+\theta
\end{array}
\]

\SourceLeaf{352}%
Kürzer so
\[
l=\pm\theta,
\]
\[
\begin{array}{ll}
\text{das Zeichen ist dasselbe wie das von }a&\text{wenn }x=0\\
\text{das entgegengesetzte}&\text{wenn }x=\frac12\\
\text{dasselbe wie das von }b&\text{wenn }y=\frac12\\
\text{das entgegengesetzte}&\text{wenn }y=0
\end{array}
\]

Zu $\Sigma k+\Sigma l$ kommt dann noch hinzu
\[
\left.\begin{array}{ll}
\text{wenn }m\text{ im zweiten Quadranten liegt:}&2,1,0,3\\
\text{wenn }m\text{ im vierten Quadranten liegt:}&0,
\end{array}\right\}
\begin{array}{l}\text{je nachdem }\frac{M}{m}\text{ im}\\1.\ 2.\ 3.\ 4.\text{ Quadr.}\end{array}
\]
wenn $m$ im ersten Quadranten liegt und $\frac12(a-1)$ ungerade ist
\[
\begin{array}{ll}
\Theta(\frac12A+(\frac12B-1)i)&\text{wenn }\beta\text{ positiv}\\
\Theta(\frac12A+\frac12Bi)&\text{wenn }\beta\text{ negativ}
\end{array}
\]
wenn $m$ im dritten Quadranten liegt und $\frac12(a-1)$ ungerade ist
\[
\begin{array}{ll}
-\Theta(\frac12A+\frac12Bi)&\text{wenn }\beta\text{ positiv}\\
-\Theta(\frac12A+(\frac12B-1)i)&\text{wenn }\beta\text{ negativ.}
\end{array}
\]
\BookRule{.3\textwidth}

\par\bigskip\pdfbookmark[0]{Zur Theorie der biquadratischen Reste. IV.}{orig-nachlass-biquadratic-IV}\hypertarget{orig-nachlass-biquadratic-IV}{}\zlabel{orig-nachlass-biquadratic-IV}\centerline{\textbf{[IV.]}}\medskip
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{orig-nachlass-biquadratic-IV-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\Article{1}
\[
\begin{array}{lll}
\text{Biquadratischer Rest?}&m=a+bi;&aa+bb=d\\[3pt]
\text{Modulus}&M=A+Bi,&AA+BB=D
\end{array}
\]
\[
\frac{mD}{M}=\mu\qquad
\mu=\alpha+\beta i,\quad\alpha=aA+bB,\quad\beta=Ab-Ba
\]
\[
\xi+\eta i=\pi;\quad\pi m=x+yi=p;\quad\pi M=X+Yi=P
\]
Relationen
\[
\begin{array}{lll}
x=a\xi-b\eta&d\xi=ax+by&D\xi=AX+BY\\
y=b\xi+a\eta&d\eta=-bx+ay&D\eta=-BX+AY\\
X=A\xi-B\eta&dX=\alpha x+\beta y&Dx=\alpha X-\beta Y\\
Y=B\xi+A\eta&dY=-\beta x+\alpha y&Dy=\beta X+\alpha Y
\end{array}
\]

\SourceLeaf{353}%
\[
\begin{aligned}
\varbeta\xi&=-Bx+bX=Ay-aY\\
\varbeta\eta&=-Ax+aX=-By+bY\\
\alpha\xi&=Ax+aY=By+aX\\
\alpha\eta&=-Bx+aY=Ay-bX
\end{aligned}
\]

Diejenigen $\pi$, wo $\xi$ und $\eta$ zwischen $0$ und $\frac12$ liegen, sollen durch $\pi^{0}$ bezeichnet werden, und die entsprechenden $p$ und $P$ durch $p^{0}$ und $P^{0}$; diejenigen $\pi$, wo $\eta=0$ und $\xi$ zwischen $0$ und $\frac12$, durch $\pi^{\prime}$; die, wo $\xi=\frac12$ und $\eta$ zwischen $0$ und $\frac12$, durch $\pi^{\prime\prime}$; diejenigen $\pi$, wo $\eta=\frac12$ und $\xi$ zwischen $0$ und $\frac12$, durch $\pi^{\prime\prime\prime}$; endlich die wo $\xi=0$ und $\eta$ zwischen $0$ und $\frac12$, durch $\pi^{\prime\prime\prime\prime}$.

Der Decident von $\frac{m}{M}$ wird so gefunden:

Man sammle alle \emph{ganzen} $P^{0}$, für welche mithin $x^{0}$ und $y^{0}$ gebrochen sein werden; die respectiven Intensoren von $p^{0}$ seien $t^{0}$ d.\,i. die Zahlen $0,1.\ 2,3$, je nachdem
\[
\begin{array}{lllll}
[x^{0}]&\text{gerade,}&\text{ungerade,}&\text{ungerade,}&\text{gerade}\\
\relax[y^{0}]&\text{gerade,}&\text{gerade,}&\text{ungerade,}&\text{ungerade}
\end{array}
\]
So ist der gesuchte Decident $=\Sigma\pm t^{0}$, wo das obere Zeichen für gerade $P^{0}$, das untere für die ungeraden zu nehmen ist.

Dies ist die \emph{erste} Methode.

\Article{2}
Wir wollen nun die einzelnen $P^{0}$ nach den Werthen von $Y^{0}$ zusammenordnen. Indem wir uns auf den Fall einschränken, wo $a,b,A,B$ positiv sind, ist der kleinste Werth von $Y^{0}\dotstwo+1$, der grösste $\frac12(A+B-1)$. Für jeden bestimmten Werth von $Y^{0}$ müssen die Werthe von $X^{0}$ zwischen bestimmten Grenzen liegen, nemlich

I. wenn $A-B$ positiv ist
\[
\begin{array}{c|c|c}
\text{wenn}&\text{zwischen}&\text{und}\\
Y<\frac12B&-\frac{BY^{0}}{A}&\frac{AY^{0}}{B}\\[5pt]
Y=\frac12B&-\frac{BB}{2A}&\frac12A\\[5pt]
Y>\frac12B\text{ und }<\frac12A&-\frac{BY^{0}}{A}&-\frac{BY^{0}}{A}+\frac{D}{2A}\\[5pt]
Y>\frac12A&\frac{AY^{0}}{B}-\frac{D}{2B^{0}}&-\frac{BY^{0}}{A}+\frac{D}{2A}
\end{array}
\]

\SourceLeaf{354}%
II. Wenn $A-B$ negativ ist,
\[
\begin{array}{c|c|c}
\text{wenn}&\text{zwischen}&\text{und}\\
Y<\frac12A&-\frac{BY^{0}}{A}&\frac{AY^{0}}{B}\\[5pt]
Y>\frac12A\text{ und }<\frac12B&\frac{AY^{0}}{B}-\frac{D}{2B}&\frac{AY^{0}}{B}\\[5pt]
Y=\frac12B&\frac{AB-D}{2B}&\frac12A\\[5pt]
Y>\frac12B&\frac{AY^{0}}{B}-\frac{D}{2B}&-\frac{BY^{0}}{A}+\frac{D}{2A}
\end{array}
\]

In den kleinern Grenzen ist entweder $\xi=0$ oder $\eta=\frac12$, in den grössern Grenzen hingegen entweder $\eta=0$ oder $\xi=\frac12$. Es lässt sich leicht beweisen, dass nie die Grenzen von $x$ ganze Zahlen sind.

\Article{3}
Wir wollen nun die Partialsummen für jedes bestimmte $Y^{0}$ auf eine andere Weise darstellen. Auf den Grenzen wird $p$ bestimmte Werthe haben, die durch $p^*,p^{**}$ bezeichnet werden mögen, und während $X$ stetig von der einen Grenze zur andern sich ändert, wird $p$ stetig von $p^*$ zu $p^{**}$ übergehen. Allein die in $[p]$ enthaltene ganze Zahl wird hiebei sprungsweise geändert, indem immer entweder der reelle oder der imaginäre Theil sich um Eine Einheit ändert. Es geschehen die Aenderungen bei den Werthen von $X$
\[
X^{\prime},\ X^{\prime\prime},\ X^{\prime\prime\prime}\ldots X^\mu
\]
die bereits nach ihrer Grösse geordnet sind und denen die Werthe von $p$
\[
p^{\prime},\ p^{\prime\prime}.\ p^{\prime\prime\prime}\ldots
\]
entsprechen.

Das letzte $X^\mu$ kann auch mit $X^{**}$ identisch sein, wenn $\beta$ positiv, oder $X^{\prime}$ mit $X^*$ identisch etc.

Die $x$ sind hier zunehmend, also wenn $x^{**}$ eine ganze Zahl, wird sie für $x^\mu$ gezählt.

Die $y$ sind zunehmend bei positiven $\beta$, da wird $y^{**}$ ganz mitgezählt
\begin{center}abnehmend bei negativen $\beta$, da wird $y^*$ mitgezählt.\end{center}

\SourceLeaf{355}%
Die Intensoren von $p^*,p^{**}$ seien $\lambda^*$ und $\lambda^{**}$
\[
\begin{array}{rll}
\text{der Intensor von }p^{\prime}&\text{an bis }p^{\prime\prime}\dotstwo&\lambda^*+\delta^{\prime}\\
p^{\prime\prime}&\text{bis }p^{\prime\prime\prime}\dotstwo&\lambda^*+\delta^{\prime}+\delta^{\prime\prime}\\
p^\mu&\text{bis }p^{**}\dotstwo&\lambda^*+\delta^{\prime}+\delta^{\prime\prime}\dotstwo+\delta^\mu=\lambda^{**}
\end{array}
\]
so wird die Partialsumme, in sofern $Y^{0}$ gerade,
\[
\begin{aligned}
={}&\lambda^*(g-h)+(\lambda^*+\delta^{\prime})(g^{\prime}-h^{\prime})\\
&+(\lambda^*+\delta^{\prime}+\delta^{\prime\prime})(g^{\prime\prime}-h^{\prime\prime})+\text{etc.}+\lambda^{**}(g^\mu-h^\mu)
\end{aligned}
\]
wo $g$ die Anzahl der geraden $X^{0}$ von $X^*$ bis $X^{\prime}$, $h$ die der ungeraden bedeutet.

\Article{4}
Diese Formel lässt sich auch so darstellen:
\[
\begin{aligned}
&\lambda^*\{[\tfrac12X^*-\tfrac12]-[\tfrac12X^*]\}\\
&+\delta^{\prime}\{[\tfrac12X^{\prime}-\tfrac12]-[\tfrac12X^{\prime}]\}\\
&+\delta^{\prime\prime}\{[\tfrac12X^{\prime\prime}-\tfrac12]-[\tfrac12X^{\prime\prime}]\}\\
&+\text{etc.}\\
&+\delta^\mu\{[\tfrac12X^\mu-\tfrac12]-[\tfrac12X^\mu]\}\\
&-\lambda^{**}\{[\tfrac12X^{**}-\tfrac12]-[\tfrac12X^{**}]\}
\end{aligned}
\]
oder durch
\[
\lambda^*\varepsilon^*+\delta^{\prime}\varepsilon^{\prime}+\delta^{\prime\prime}\varepsilon^{\prime\prime}+\text{etc.}+\delta^\mu\varepsilon^\mu-\lambda^{**}\varepsilon^{**}
\]
\[
\begin{array}{rll}
\text{wo allgemein }\varepsilon=0&\text{wenn }[X]\text{ ungerade}\\
\text{und }=-1&\text{wenn }[X]\text{ gerade ist und }Y\text{ gerade}\\
+1&\text{wenn }[X]\text{ gerade und }Y\text{ ungerade.}
\end{array}
\]

Für $\delta$ hingegen hat man die Werthe
\[
\begin{array}{ll|rr}
&&\multicolumn{2}{c}{\beta}\\
&&\text{positiv}&\text{negativ}\\
\text{wenn }x\text{ eine ganze gerade Zahl,}&[y]\text{ gerade}&-1&-1\\
&[y]\text{ ungerade}&+1&+1\\
x\text{ eine ganze ungerade Zahl,}&[y]\text{ gerade}&+1&+1\\
&[y]\text{ ungerade}&-1&-1\\
y\text{ eine ganze gerade Zahl,}&[x]\text{ gerade}&-3&+3\\
&[x]\text{ ungerade}&-1&+1\\
y\text{ eine ganze ungerade Zahl,}&[x]\text{ gerade}&+3&-3\\
&[x]\text{ ungerade}&+1&-1
\end{array}
\]

\SourceLeaf{356}%
\Article{5}
Hieraus leiten wir folgende zweite Methode den Decidenten zu bestimmen ab.

I. Man sammle alle Combinationen von ganzen Werthen von $Y$ und $x$, die folgende Eigenschaften haben
\begin{enumerate}
\item dass $\xi=\frac{Ax+bY}{\alpha}$ zwischen $0$ und $\frac12$ falle, wobei die zweite Grenze inclusive genommen wird
\item dass $\eta=\frac{-Bx+aY}{\alpha}$ zwischen $0$ und $\frac12$ falle, die erste Grenze inclusive genommen.
\end{enumerate}

II. Man berechne dafür
\[
\begin{aligned}
X&=\frac{Dx+\beta Y}{\alpha}\\[3pt]
y&=\frac{\beta x+dY}{\alpha}
\end{aligned}
\]

III. Man lasse alle diejenigen weg, wo $[X]$ eine ungerade Zahl ist, und theile die übrigen, wo $[X]$ gerade ist, in zwei Classen;

in die erste Classe setze man diejenigen, wo zugleich
\[
\begin{array}{l}
Y\text{ gerade, }x\text{ gerade, }[y]\text{ gerade}\\
\text{oder wo eine dieser Bedingungen Statt findet;}
\end{array}
\]
in die zweite Classe diejenigen, wo zwei dieser Bedingungen oder gar keine Statt hat,
\[
\begin{array}{rl}
\text{oder in I.}&\text{wo }[Y+x+y]\text{ gerade}\\
\text{II.}&\text{wo }[Y+x+y]\text{ ungerade}
\end{array}
\]
und nenne den Ueberschuss der Anzahl in der ersten Classe über die in der zweiten $c$.

IV. Man sammle alle Combinationen von ganzen Werthen von $Y$ und $y$, die folgende Eigenschaften haben:
\begin{enumerate}
\item dass $\xi=\frac{Ay-aY}{\beta}$ zwischen $0$ und $\frac12$ falle, die erste Grenze inclusive, wenn $\beta$ negativ, die zweite inclusive, wenn $\beta$ positiv;
\item dass $\eta=\frac{-By+bY}{\beta}$ zwischen $0$ und $\frac12$ falle, die erste Grenze inclusive bei positivem $\beta$, die zweite bei negativem.
\end{enumerate}
\BookRule{.3\textwidth}

\SourceLeaf{357}%
\par\bigskip\Needspace{7\baselineskip}
\pdfbookmark[1]{Zur Theorie der biquadratischen Reste. V.}{orig-nachlass-biquadratic-V}
\centerline{[V.]}\medskip
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[2]{Art. #1}{orig-nachlass-biquadratic-V-art-#1}\centerline{\textbf{[#1.]}}\nobreak\smallskip}
\Article{1}
\[
\begin{array}{lll}
\text{Modulus}&M=A+Bi&AA+BB=D\\
\text{Rest}&m=a+bi,&aa+bb=d
\end{array}
\]
\[
\frac{mD}{M}=\mu=\alpha+\beta i=aA+bB+(Ab-Ba)i
\]
\[
\xi+\eta i=\pi,\quad\pi m=p=x+yi;\quad\pi M=P=X+Yi
\]
$\omega$ eine unbestimmte unendlich kleine reelle positive Grösse.

\Article{2}
\begin{center}\emph{Vorbereitung.}\end{center}
I. Man sammle alle $\pi$, wo
\[
\begin{array}{l}
\xi\text{ nicht negativ und nicht grösser als }\frac12\\
\eta\text{ positiv und kleiner als }\frac12\\
\text{Entweder }x\text{ oder }y\text{ eine Ganze}\\
\text{Entweder }X\text{ oder }Y\text{ eine Ganze}
\end{array}
\]
und bestimme für jedes $\pi$ die Grösse $\varepsilon$ nach folgender Regel:
\[
\begin{array}{ll}
\text{Es sei }p^{0}&\text{die nächste Ganze durch }1+i\text{ theilbare bei }p\\
P^{0}&\text{die nächste Ganze durch }1+i\text{ theilbare bei }P
\end{array}
\]
und setze $\varepsilon=\pm1$, wo das Zeichen immer dasselbe ist wie das Zeichen des imaginären Theils der Grösse
\[
\frac{p-p^{0}}{P-P^{0}}(\alpha-\beta i)
\]

folgendes sind die Specialregeln: Erste Classe, $x$ und $X$ Ganze
\[
\begin{aligned}
\beta\xi&=-Bx+bX\\
\beta\eta&=-Ax+aX\\
\beta y&=-\alpha x+dX\\
\beta Y&=-Dx+\alpha X
\end{aligned}
\]

\SourceLeaf{358}%
$\varepsilon=-1$, wenn $\beta$ positiv, $x$ gerade, $[y]$ gerade, $X$ gerade, $[Y]$ gerade oder wenn nur eine ungerade Anzahl dieser Bedingungen gilt.

$\varepsilon=+1$, wenn keine oder eine gerade Anzahl dieser Bedingungen gilt.

Zweite Classe, $y$ und $Y$ Ganze
\[
\begin{aligned}
\beta\xi&=+Ay-aY\\
\beta\eta&=-By+bY\\
\beta x&=+\alpha y-dY\\
\beta X&=+Dy-\alpha Y
\end{aligned}
\]
$\varepsilon=-1$, wenn $\beta$ positiv, $[x]$ gerade, $y$ gerade, $[X]$ gerade, $Y$ gerade oder wenn eine ungerade Anzahl dieser Bedingungen gilt.

$\varepsilon=+1$, wenn keine oder eine gerade Anzahl gilt.

Dritte Classe, $y$ und $X$ Ganze
\[
\begin{aligned}
\alpha\xi&=+By+aX\\
\alpha\eta&=+Ay-bX\\
\alpha x&=-\beta y+dX\\
\alpha Y&=+Dy-\beta X
\end{aligned}
\]
$\varepsilon=-1$, wenn $\alpha$ positiv, $[x],y,X,[Y]$ alle Gerade oder wenn eine ungerade Anzahl dieser Bedingungen gilt.

$\varepsilon=+1$, wenn keine oder eine gerade Anzahl Statt hat.

Vierte Classe, $x$ und $Y$ Ganze
\[
\begin{aligned}
\alpha\xi&=+Ax+bY\\
\alpha\eta&=-Bx+aY\\
\alpha y&=+\beta x+dY\\
\alpha X&=+Dx+\beta Y
\end{aligned}
\]
$\varepsilon=+1$, wenn $\alpha$ positiv, $x,[y],[X],Y$ alle Gerade oder bei einer ungeraden Anzahl dieser Bedingungen.

$\varepsilon=-1$, bei keiner oder einer geraden Anzahl derselben.

\SourceLeaf{359}%
\Article{3}
II. Man sammle alle $\pi$, wo
\[
\begin{array}{l}
\xi\text{ positiv und kleiner als }\frac12\\
\eta=\omega\\
\text{und entweder }X\text{ oder }Y\text{ eine Ganze,}
\end{array}
\]
und setze $\varepsilon=\pm1$ so dass das Zeichen des imaginären Theils von
\[
\frac{M}{P-P^{0}}
\]
zu nehmen ist.

Specialregel: Erste Classe, $X$ ganz
\[
\begin{aligned}
A\xi&=+X+B\omega\\
Ax&=+aX-\beta\omega\\
Ay&=+bX-\alpha\omega\\
AY&=+BX+D\omega
\end{aligned}
\]
$\varepsilon=-1$, wenn $A$ positiv, $X$ und $[Y]$ gerade oder wenn nur eine Bedingung gilt.

$\varepsilon=+1$, wenn keine oder zwei gelten.

Zweite Classe, $Y$ ganz
\[
\begin{aligned}
B\xi&=+Y-A\omega\\
Bx&=+aY-\alpha\omega\\
By&=+bY-\beta\omega\\
BX&=+AY-D\omega
\end{aligned}
\]
$\varepsilon=+1$, wenn $B$ positiv, $[X]$ und $Y$ gerade oder wenn nur eine Bedingung gilt.

$\varepsilon=-1$, wenn keine oder zwei gelten.

\Article{4}
III. Man sammle alle $\pi$, wo
\begin{quote}
$\xi$ und $\eta$ denselben Bedingungen unterworfen sind wie in II.\par
entweder $x$ oder $y$ Ganze,
\end{quote}
und setze $\varepsilon=\pm1$ mit dem Zeichen des imaginären Theils von
\[
\frac{m}{p-p^{0}}
\]

\SourceLeaf{360}%
Specialregeln: Erste Classe, $x$ ganz
\[
\begin{aligned}
a\xi&=+x+b\omega\\
ay&=+bx+d\omega\\
aX&=+Ax+\beta\omega\\
aY&=+Bx+\alpha\omega
\end{aligned}
\]
$\varepsilon=-1$, wenn $a$ positiv, $x,[y]$ beide gerade oder wenn nur eine Bedingung gilt.

$\varepsilon=+1$, wenn keine oder zwei gelten.

Zweite Classe, $y$ ganz
\[
\begin{aligned}
b\xi&=+y-a\omega\\
bx&=+ay-d\omega\\
bX&=+Ay-\alpha\omega\\
bY&=+By+\beta\omega
\end{aligned}
\]
$\varepsilon=+1$, wenn $b$ positiv, $[x]$ und $y$ gerade oder wenn nur eine Bedingung gilt.

$\varepsilon=-1$, wenn keine gilt.

\Article{5}
IV. Man sammle alle $\pi$, wo
\[
\begin{array}{l}
\xi=\frac12+\frac12\omega\\
\eta\text{ positiv und kleiner als }\frac12\\
X\text{ oder }Y\text{ ganz,}
\end{array}
\]
und setze $\varepsilon=\pm1$ mit dem Zeichen des imaginären Theils von
\[
\frac{iM}{P-P^{0}}
\]
Specialregeln: Erste Classe $X$ eine Ganze,
\[
\begin{aligned}
2B\eta&=+A-2X+A\omega\\
2Bx&=-\beta+2bX-\beta\omega\\
2By&=+\alpha-2aX+\alpha\omega\\
2BY&=+D-2AX+D\omega
\end{aligned}
\]
$\varepsilon=+1$, wenn $B$ positiv, $X,[Y]$ gerade oder bei einer Bedingung,

$\varepsilon=-1$, bei keiner oder zwei Bedingungen.

\SourceLeaf{361}%
Zweite Classe, $Y$ eine Ganze
\[
\begin{aligned}
2A\eta&=-B+2Y-B\omega\\
2Ax&=+\alpha-2bY+\alpha\omega\\
2Ay&=+\beta+2aY+\beta\omega\\
2AX&=+D-2BY+D\omega
\end{aligned}
\]
\noindent $\varepsilon=+1$, wenn $A$ positiv, $[X],Y$ gerade, oder bei einer\par
\noindent $\varepsilon=-1$, bei keiner oder zwei Bedingungen.

\Article{6}
V. Man sammle alle $\pi$, wo
\[
\begin{gathered}
\xi,\eta\text{ denselben Bedingungen unterworfen sind wie in IV,}\\
\text{und wo }x\text{ oder }y\text{ eine ganze Zahl,}
\end{gathered}
\]
und setze $\varepsilon=\pm1$ mit dem Zeichen des imaginären Theils von
\[
\frac{im}{p-p^{0}}
\]

Specialregeln: Erste Classe, $x$ eine Ganze
\[
\begin{aligned}
2b\eta&=+a-2x+a\omega\\
2by&=+d-2ax+d\omega\\
2bX&=+\beta+2Bx+\beta\omega\\
2bY&=+\alpha-2Ax+\alpha\omega
\end{aligned}
\]
\noindent $\varepsilon=+1$, wenn $b$ positiv, $x,[y]$ gerade oder bei einer Bedingung,\par
\noindent $\varepsilon=-1$, bei keiner oder zwei Bedingungen.

Zweite Classe, $y$ eine Ganze
\[
\begin{aligned}
2a\eta&=-b+2y-b\omega\\
2ax&=+d-2by+d\omega\\
2aX&=+\alpha-2By+\alpha\omega\\
2aY&=-\beta+2Ay-\beta\omega
\end{aligned}
\]
\noindent $\varepsilon=+1$, wenn $a$ positiv, $[x],y$ gerade, oder bei einer Bedingung,\par
\noindent $\varepsilon=-1$, bei keiner oder zwei Bedingungen.

\SourceLeaf{362}%
\Article{7}
Die erste Methode gibt nun folgendes Resultat:
\[
\begin{aligned}
4\text{ Decident}={}&\mathrm{I}\quad\Sigma\varepsilon\text{ von allen}\\
&\phantom{\mathrm{I}\quad}{-}4\Sigma\varepsilon\text{ von denen, wo }y\text{ ganz }[x]\text{ gerade}\\[3pt]
&\mathrm{II.}\ {-}\Sigma\varepsilon\text{ von allen}\\
&\phantom{\mathrm{II.}\ }{+}4\Sigma\varepsilon\text{ von denen, wo }[x]\text{ gerade }[y]\text{ ungerade}\\[3pt]
&\mathrm{IV.}\ {+}4\Sigma\varepsilon\text{ von denen, wo nicht zugleich}\\
&\phantom{\mathrm{IV.}\ {+}4\Sigma\varepsilon\text{ von denen, wo }}[x]\text{ und }[y]\text{ gerade}\\
&\phantom{\mathrm{IV.}\ }{+}Q
\end{aligned}
\]

Hier ist
\[
\begin{array}{cc|l}
\text{für }A&B&Q=\\
+&+&-\text{Intens.}\ {+}\mu\omega i+\text{Int.}\ \frac12m-\mu\omega\\
+&-&-\text{Intens.}\ {+}\mu\omega+\text{Int.}\ \frac12mi-\mu\omega i\\
-&-&-\text{Intens.}\ {-}\mu\omega i-\text{Int.}\ \frac12m+\mu\omega\\
-&+&-\text{Intens.}\ {-}\mu\omega-\text{Int.}\ \frac12mi+\mu\omega i
\end{array}
\]
folgende Tabelle stellt dies dar

\[
\setlength{\arraycolsep}{4pt}
\begin{array}{cc|rr|rr|rr|rr}
\alpha&\beta& A&B&A&B&A&B&A&B\\
&&+&+&+&-&-&-&-&+\\ \cline{3-10}
+&+&+2&0&0&+2&-3&-5&-3&-5\\
+&-&0&+2&-2&0&-5&-3&-1&-3\\
-&-&-3&-1&-1&+1&-4&-2&0&-2\\
-&+&+1&-1&-1&+1&0&-2&-4&-6\\[3pt]
\multicolumn{2}{r}{\dfrac{m-1}{2}}&\text{par,}&\text{impar}&\multicolumn{6}{c}{}
\end{array}
\]

Pars prior ipsius
\[
2Q\dotstwo -3-(\alpha\beta AB)+(A\alpha)+(A\beta)+(B\alpha)-(B\beta)
\]
Das ganze $2Q$ für
\[
\begin{aligned}
\frac{m-1}{2}\text{ impar}\quad&-3+4(A)-(B)-(\beta)+(\alpha A)+(\alpha B)\\
&\quad +(\beta A)-(\beta B)-(\alpha\beta AB)\\[3pt]
\frac{m-1}{2}\text{ par}\quad&-3+2(A)+(B)+(\beta)+(\alpha A)+(\alpha B)\\
&\quad +(\beta A)-(\beta B)+2(\beta AB)-(\alpha\beta AB)
\end{aligned}
\]

\SourceLeaf{363}%
Beispiel
\[
\begin{array}{r|r}
m=+3-2i&13\\
M=-1-6i&37
\end{array}
\qquad
\begin{gathered}
(1+i)M+(-2+i)m=1\\
mM=-15-16i
\end{gathered}
\]
\[
\mu=+9+20i
\]

\[
\begin{array}{r|r|r|r}
+4+13i&+38+31i&+1&-1\\
+5+7i&+29+11i&0&+0\\
+6+i&+20-9i&0-i&-3\\
+10+14i&+58+22i&+1&+1\\
+11+8i&+49+2i&+1&-1\\
+12+2i&+40-18i&+1-i&+2\\
+16+15i&+78+13i&+2&-0\\
+17+9i&+69-7i&+1-i&+2\\
+18+3i&+60-27i&+1-i&-2\\ \cline{3-4}
\multicolumn{2}{c}{}&\multicolumn{2}{c}{\text{Decident}=-2}
\end{array}
\]
\[
\begin{array}{lrr}
\mathrm{I}\dotstwo&+1&0\\
\mathrm{II}\dotstwo&0&-4\\
\mathrm{IV}\dotstwo&&0\\
Q=&-5&\\ \hline
\multicolumn{3}{c}{-8}\\
\multicolumn{3}{c}{\text{Gut.}}
\end{array}
\]

\noindent I
\[
\begin{array}{r|r|r|r|r|r|r}
x&X&20\xi&20\eta&20y&20Y&\varepsilon\\
+1&0&6&1&-9&-37&-1\\
&+1&4&4&+4&-28&-1\\
&+2&2&7&+17&-19&-1\\
+2&+1&10&5&-5&-65&-1\\
&+2&8&8&+8&-56&+1\\
\multicolumn{6}{c}{}&-3
\end{array}
\]
\[
\begin{array}{r|r|r|r|r|r|r}
y&Y&20\xi&20\eta&20x&20X&\varepsilon\\
0&-1&3&2&+13&+9&+1^{*}\\
&-2&6&4&+26&+18&+1\\
&-3&9&6&+39&+27&+1\\
+1&-1&2&8&+22&+46&+1\\
\multicolumn{6}{c}{}&+4\\
\multicolumn{6}{c}{}&(+1)
\end{array}
\]

\[
\begin{array}{r|r|r|r|r|r|r}
y&X&9\xi&9\eta&9x&9Y&\varepsilon\\
0&+1&3&2&+13&-20&+1\\
-2&+2&0&3&+6&-3&-1^{*}\\
\multicolumn{6}{c}{}&0(-1)
\end{array}
\]
\[
\begin{array}{r|r|r|r|r|r|r}
x&Y&9\xi&9\eta&9y&9X&\varepsilon\\
+1&-1&1&3&+7&+17&-1\\
+2&-3&4&3&+1&+14&+1\\
\multicolumn{6}{c}{}&0
\end{array}
\]
\[
\mathrm{I}\pdot\pdot\pdot\;+1(0)
\]

\noindent II
\[
\begin{array}{r|r|l|r|r|r}
Y&6\xi&6x&6y&6X&\varepsilon\\
-1&+1&+3+9\omega&-2&-1&-1^{*}\\
-2&+2&+6+9\omega&-4&-2&+1\\
\multicolumn{5}{c}{}&0(-1)
\end{array}
\]
\noindent III
\[
\begin{array}{r|r|r|r|l|r}
x&3\xi&3y&3X&3Y&\varepsilon\\
+1&1&-2&-1&-6+9\omega&-1
\end{array}
\]

\noindent IV
\[
\begin{array}{r|r|l|r|r|r}
X&12\eta&12x&12y&12Y&\varepsilon\\
0&+1&+20+20\omega&-9&-37&-1^{*}\\
+1&+3&+24+20\omega&-3&-39&+1^{*}\\
+2&+5&+28+20\omega&+3&-41&-1\\
\multicolumn{5}{c}{}&-1(0)
\end{array}
\]
\noindent V
\[
\begin{array}{r|r|r|l|r|r}
x&4\eta&4y&4X&4Y&\varepsilon\\
+2&+1&-1&+4-20\omega&-13&+1
\end{array}
\]
\[
\begin{array}{r|r|r|r|r|r}
y&6\eta&6x&6X&6Y&\varepsilon\\
0&+2&+13&+9&-20&+1
\end{array}
\]

\SourceLeaf{364}%
\Article{8}
Wir wollen nunmehro das Resultat von I näher betrachten. Es sind vier Combinationen\par
\noindent $1^{0}$, wenn $x$ und $X$ Ganze sind. Man hat hier
\[
\begin{aligned}
\varbeta\xi&=-Bx+bX\\
\varbeta\eta&=-Ax+aX\\
\varbeta y&=-\alpha x+dX\\
\varbeta Y&=-Dx+\alpha X
\end{aligned}
\]

Es seien $y^{0}$ und $Y^{0}$ die absolut kleinsten Reste von $-\alpha x+dX$, $-Dx+\alpha X$ nach dem Modulus $\varbeta$ und $\varbeta y=\varbeta y^{\prime}+y^{0}$, $\varbeta Y=\varbeta Y^{\prime}+Y^{0}$ und man setze
\[
\begin{alignedat}{2}
\varbeta u&=-By^{0}+bY^{0}\qquad&y^{0}&=+au-bt\\
\varbeta t&=-Ay^{0}+aY^{0}&Y^{0}&=+Au-Bt
\end{alignedat}
\]
so werden $t,u$ ganze Zahlen sein, nemlich
\[
\begin{aligned}
-u+ti&=M(x+y^{\prime}i)-m(X+Y^{\prime}i)\;{}^*\\
i(t+ui)&=Mi(y^{\prime}-y)-mi(Y^{\prime}-Y)
\end{aligned}
\]

und man hat dann $\varepsilon=-1$, wenn\par
\noindent $t+u$ gerade, $\varbeta,y^{0},Y^{0}$ positiv, oder wenn zwei oder keine Bedingung gilt, sonst $\varepsilon=+1$\par
Wir setzen
\[
\begin{array}{rl}
t+ui=+\theta&\text{wenn }y^{0}\text{ und }Y^{0}\text{ beide positiv}\\
-\theta&y^{0}\text{ und }Y^{0}\text{ beide negativ}\\
+\theta^{\prime}&y^{0}\text{ positiv }Y^{0}\text{ negativ}\\
-\theta^{\prime}&y^{0}\text{ negativ }Y^{0}\text{ positiv}
\end{array}
\]
\[
\begin{array}{llr}
\text{jedem durch }1+i\text{ theilbaren}&\theta&\text{entspricht dann ein }\varepsilon=-1\\
\text{jedem durch }1+i\text{ theilbaren}&\theta^{\prime}&\varepsilon=+1\\
\text{jedem durch }1+i\text{ untheilbaren}&\theta&\varepsilon=+1\\
\text{jedem durch }1+i\text{ untheilbaren}&\theta^{\prime}&\varepsilon=-1
\end{array}
\]
insofern $\varbeta$ positiv.\par
Für negative $\varbeta$ ist es umgekehrt.

\SourceLeaf{365}%
\[
\setlength{\arraycolsep}{4pt}
\begin{array}{r|r|r|r|r|r|r|r}
x&X&y^{0}&Y^{0}&t+ui&\theta&\theta^{\prime}&\varepsilon\\
+1&0&-9&+3&0-3i&&0+3i&-1\\
&+1&+4&-8&-1+2i&&-1+2i&-1\\
&+2&-3&+1&0-i&&0+i&-1\\
+2&+1&-5&-5&-1-i&+1+i&&-1\\
&+2&+8&+4&+1+2i&+1+2i&&+1
\end{array}
\]

\Article{9}
$2^{0}$, wenn $y$ und $Y$ Ganze. Es seien hier $x^{\prime},X^{\prime}$ die nächsten Ganzen bei $x$ und $X$, und
\[
x-x^{\prime}=\frac{x^{0}}{\varbeta},\quad X-X^{\prime}=\frac{X^{0}}{\varbeta}
\]
und man setze
\[
\begin{gathered}
\varbeta(t+ui)=-Mx^{0}+mX^{0}=-Mp^{0}+mP^{0},\\
t+ui=Mp^{\prime}-mP^{\prime}
\end{gathered}
\]
d. i.
\[
\begin{alignedat}{2}
\varbeta t&=-Ax^{0}+aX^{0}\qquad&x^{0}&=-bt+au\\
\varbeta u&=-Bx^{0}+bX^{0}&X^{0}&=-Bt+Au
\end{alignedat}
\]

Man hat dann
\[
\begin{aligned}
\varepsilon=-1,&\text{ wenn }\varbeta\text{ positiv, }x^{0}\text{ positiv, }X^{0}\text{ positiv, }t+u\text{ gerade}\\
&\text{etc.}
\end{aligned}
\]
Wir setzen
\[
\begin{array}{rll}
&&\textit{besser}\\
t+ui=+\theta&\text{wenn }x^{0}\text{ und }X^{0}\text{ positiv}&+\theta^{\prime\prime}\\
=-\theta&\text{wenn beide negativ}&-\theta^{\prime\prime}\\
=+\theta^{\prime}&\text{wenn }x^{0}\text{ positiv, }X^{0}\text{ negativ}&-\theta\\
=-\theta^{\prime}&\text{wenn }x^{0}\text{ negativ, }X^{0}\text{ positiv}&+\theta
\end{array}
\]
wo für $\varepsilon$ dieselbe Regel gelten wird wie oben

\[
\setlength{\arraycolsep}{4pt}
\begin{array}{r|r|r|r|r|r|r|r}
y&Y&x^{0}&X^{0}&t+ui&\theta&\theta^{\prime}&\varepsilon\\
0&-1&-7&+9&+1-3i&&-1+3i&+1\\
&-2&+6&-2&0+2i&&0+2i&+1\\
&-3&-1&+7&+1-i&&-1+i&+1\\
+1&-1&+2&+6&+1&+1&&+1
\end{array}
\]

\SourceLeaf{366}%
Man kann nun beweisen
\begin{enumerate}\GaussNewcommand{\labelenumi}{\arabic{enumi})}
\item Dass alle $\theta$, die aus (1) und aus (2) hervorgegangen sind, unter einander verschieden sind. Ihr Complexus heisse $\Theta$.
\item Dass alle $\theta=T+Ui$ die Eigenschaft haben, dass
\[
\begin{gathered}
-bT+aU\\
-BT+AU
\end{gathered}
\]
positive Zahlen kleiner als $\frac12\beta$ sind
\item Dass wenn $T,U$ zwei der eben genannten Bedingungen unterworfene ganze Zahlen sind, $T+Ui$ sich gewiss in $\Theta$ findet.\par
(wie denn? es wird auf obige Gleichung $^*$ gegründet.)
\item Auf ähnliche Weise verhält es sich mit $\theta^{\prime}$, deren Complexus $\Theta^{\prime}$ aus denjenigen Zahlen $T^{\prime}+U^{\prime}i$ bestehen wird, für welche
\[
\begin{gathered}
-bT^{\prime}+aU^{\prime}\\
-(-BT^{\prime}+AU^{\prime})
\end{gathered}
\]
positive Zahlen kleiner als $\frac12\beta$.
\end{enumerate}

In unserm Falle ist
\[
\setlength{\arraycolsep}{4pt}
\begin{array}{r|r||r|r||r|r||r|r}
\theta&\varepsilon&\theta^{\prime}&\varepsilon&\theta^{\prime\prime}&\varepsilon&\theta^{\prime\prime\prime}&\varepsilon\\
+1&+1&0+i&-1&+2-i&+1&+1&-1\\
+1+i&-1&0+2i&+1&+3-i&-1&+2&+1\\
+1+2i&+1&0+3i&-1&\multicolumn{4}{c}{}\\
\multicolumn{2}{c||}{}&-1+i&+1&\multicolumn{4}{c}{}\\
\multicolumn{2}{c||}{}&-1+2i&-1&\multicolumn{4}{c}{}\\
\multicolumn{2}{c||}{}&-1+3i&+1&\multicolumn{4}{c}{}
\end{array}
\]

Hier ist
\[
\begin{aligned}
\theta&=-{}_*M+{}_*m\\
\theta^{\prime}&=-{}_*M-{}_*m\\
\theta^{\prime\prime}&=+{}_*Mi+{}_*m\\
\theta^{\prime\prime\prime}&=+{}_*Mi-{}_*m
\end{aligned}
\]

\SourceLeaf{367}%
\Article{10}
$3^{0}$. $y$ und $X$ Ganze. Es seien $x^{\prime},Y^{\prime}$ die nächsten Ganzen bei $x$ und $Y$, und
\[
x^{\prime}+yi=p^{\prime},\quad X+Y^{\prime}i=P^{\prime};\quad p-p^{\prime}=\frac{p^{0}}{\alpha},\quad P-P^{\prime}=\frac{P^{0}}{\alpha}
\]
und man setze
\[
\begin{aligned}
i(t+ui)&=Mp^{\prime}-mP^{\prime}=-\frac{Mp^{0}}{\alpha}+\frac{mP^{0}}{\alpha}\\
&=-\frac{Mx^{0}}{\alpha}+\frac{miY^{0}}{\alpha}\quad\text{d. i.}
\end{aligned}
\]
\[
\begin{alignedat}{3}
\alpha t&=-Bx^{0}+aY^{0}\quad&\text{so ist}\quad&x^{0}&=-bt+au\\
\alpha u&=+Ax^{0}+bY^{0}&&Y^{0}&=+At+Bu
\end{alignedat}
\]

Man hat dann
\[
\varepsilon=-1,\text{ wenn }\alpha\text{ positiv, }x^{0}\text{ positiv, }Y^{0}\text{ positiv, }t+u\text{ gerade etc.}
\]
Wir setzen
\[
\begin{array}{rll}
&&\textit{besser}\\
t+ui=+\theta^{\prime\prime}&\text{wenn }x^{0}\text{ positiv, }Y^{0}\text{ positiv}&+\theta^{\prime}\\
=+\theta^{\prime\prime\prime}&\text{wenn }x^{0}\text{ positiv, }Y^{0}\text{ negativ}&-\theta^{\prime\prime\prime}\\
-\theta^{\prime\prime}&\text{wenn }x^{0}\text{ negativ, }Y^{0}\text{ negativ}&-\theta^{\prime}\\
-\theta^{\prime\prime\prime}&\text{wenn }x^{0}\text{ negativ, }Y^{0}\text{ positiv}&+\theta^{\prime\prime\prime}
\end{array}
\]
\[
\begin{array}{lr}
\text{Es wird also für jedes}&\theta^{\prime\prime}\pdot\pdot\pdot\;\varepsilon=-1\\
&\theta^{\prime\prime\prime}\pdot\pdot\pdot\;\varepsilon=+1
\end{array}
\]
insofern $\theta^{\prime\prime}$ oder $\theta^{\prime\prime\prime}$ durch $1+i$ theilbar und $\alpha$ positiv.

\[
\setlength{\arraycolsep}{4pt}
\begin{array}{r|r|r|r|r|r|r|r}
y&X&x^{0}&X^{0}&t+ui&\theta^{\prime\prime}&\theta^{\prime\prime\prime}&\varepsilon\\
0&+1&+4&-2&+2&&+2&+1\\
+1&+2&-3&-3&-3+i&+3-i&&-1
\end{array}
\]

\Article{11}
$4^{\mathrm{te}}$ Classe $x$ und $Y$ Ganze. Nach ähnlichen Praemissen wie in 3 setze man
\[
\begin{aligned}
-(t+ui)&=Mp^{\prime}-mP^{\prime}=-\frac{Mp^{0}}{\alpha}+\frac{mP^{0}}{\alpha}\\
&=-\frac{Miy^{0}}{\alpha}+\frac{mX^{0}}{\alpha}
\end{aligned}
\]
\[
\begin{alignedat}{2}
\alpha t&=-By^{0}-aX^{0}\qquad&y^{0}&=-bt+au\\
\alpha u&=+Ay^{0}-bX^{0}&X^{0}&=-At-Bu
\end{alignedat}
\]
Man hat dann
\[
\varepsilon=+1\text{ wenn }\alpha\text{ positiv, }y^{0}\text{ positiv, }X^{0}\text{ positiv, }t+u\text{ gerade etc.}
\]

\SourceLeaf{368}%
Wir setzen
\[
\begin{array}{rl}
t+ui=+\theta^{\prime\prime}&\text{wenn }y^{0}\text{ positiv }X^{0}\text{ negativ}\\
+\theta^{\prime\prime\prime}&\text{wenn }y^{0}\text{ positiv }X^{0}\text{ positiv}\\
-\theta^{\prime\prime}&\text{wenn }y^{0}\text{ negativ }X^{0}\text{ positiv}\\
-\theta^{\prime\prime\prime}&\text{wenn }y^{0}\text{ negativ }X^{0}\text{ negativ}
\end{array}
\]
für $\varepsilon$ gilt dann die Regel, dass (wie oben in 3), insofern $\alpha$ positiv
\[
\begin{aligned}
\varepsilon=-1\text{ für jedes durch }1+i&\left\{\begin{array}{ll}\text{theilbare}&\theta^{\prime\prime}\\\text{untheilbare}&\theta^{\prime\prime\prime}\end{array}\right.\\[3pt]
\varepsilon=+1\text{ für jedes durch }1-i&\left\{\begin{array}{ll}\text{theilbare}&\theta^{\prime\prime\prime}\\\text{untheilbare}&\theta^{\prime\prime}\end{array}\right.
\end{aligned}
\]

\[
\setlength{\arraycolsep}{4pt}
\begin{array}{r|r|r|r|r|r|r|r}
x&Y&y^{0}&X^{0}&t+ui&\theta^{\prime\prime}&\theta^{\prime\prime\prime}&\varepsilon\\
+1&-1&-2&-1&-1&&+1&-1\\
+2&-3&+1&-4&+2-i&+2-i&&+1
\end{array}
\]

Der Complexus aller $\theta^{\prime\prime}$ aus 3 und 4, den wir durch $\Theta^{\prime\prime}$ bezeichnen, besteht also aus allen Zahlen $T+Ui$, wofür
\[
\left.\begin{array}{r}
-bT+aU\\
\text{und }+AT+BU
\end{array}\right\}\text{ positiv und kleiner als }\frac12\alpha
\]
der Complexus aller $\theta^{\prime\prime\prime}\pdot\pdot\pdot\;(\Theta^{\prime\prime\prime})$ aus denen, wo
\[
\left.\begin{array}{r}
-bT+aU\\
-AT-BU
\end{array}\right\}\text{ positiv und kleiner als }\frac12\alpha
\]

\Article{12}
Nach obiger Verbesserung heisst also die Regel so:\par
Es enthalte
\[
\begin{aligned}
\Theta\quad&\text{alle Zahlen }T+Ui,\text{ wo }+bT-aU\text{ positiv}\\
&\quad -BT+AU\text{ positiv und }<\tfrac12\beta\\
\Theta^{\prime}\quad&\text{alle Zahlen }T+Ui,\text{ wo }-bT+aU\text{ positiv}\\
&\quad +AT+BU\text{ positiv und }<\tfrac12\alpha\\
\Theta^{\prime\prime}\quad&\text{alle Zahlen }T+Ui,\text{ wo }-bT+aU\text{ positiv}\\
&\quad -BT+AU\text{ positiv und }<\tfrac12\beta\\
\Theta^{\prime\prime\prime}\quad&\text{alle Zahlen }T+Ui,\text{ wo }+bT-aU\text{ positiv}\\
&\quad +AT+BU\text{ positiv und }<\tfrac12\alpha
\end{aligned}
\]
insofern resp. $\beta$ oder $\alpha$ positiv.

\SourceLeaf{369}%
\[
\begin{array}{c|c|l}
\text{Für alle durch}&\text{ist dann}&\text{wenn}\\
1+i\text{ theilbaren}&\varepsilon=&\\
\theta&+1&\beta\text{ positiv}\\
\theta^{\prime}&-1&\alpha\text{ positiv}\\
\theta^{\prime\prime}&-1&\beta\text{ positiv}\\
\theta^{\prime\prime\prime}&+1&\alpha\text{ positiv}
\end{array}
\]

\[
\setlength{\arraycolsep}{4pt}
\begin{array}{r|r||r|r||r|r||r|r}
\multicolumn{2}{c||}{\Theta}&\multicolumn{2}{c||}{\Theta^{\prime}}&\multicolumn{2}{c||}{\Theta^{\prime\prime}}&\multicolumn{2}{c}{\Theta^{\prime\prime\prime}}\\
0-i&-1&+2-i&+1&+1&+1&-1&-1\\
0-2i&+1&+3-i&-1&+1+i&-1&-2&+1\\
0-3i&-1&\multicolumn{2}{c||}{}&+1+2i&+1&\multicolumn{2}{c}{}\\
+1-i&+1&\multicolumn{6}{c}{}\\
+1-2i&-1&\multicolumn{6}{c}{}\\
+1-3i&+1&\multicolumn{6}{c}{}
\end{array}
\]

\begin{center}
\resizebox{.86\textwidth}{!}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (1200,1640);
\begin{pgfinterruptboundingbox}
\draw[line width=3.1bp] (114,322) -- (425,119) -- (527,735) -- (220,941) -- (129,412);
\draw[line width=3.1bp] (128,405) -- (114,322);
\draw[line width=3.1bp] (636,322) -- (943,118) -- (1045,736) -- (733,943) -- (686,646);
\draw[line width=3.1bp] (685,635) -- (636,322);
\draw[line width=3.1bp] (109,1253) -- (418,1048) -- (1043,946) -- (730,1152) -- cycle;
\draw[line width=3.1bp] (111,1557) -- (420,1357) -- (1038,1255) -- (735,1459) -- cycle;
\fill (126.74,119.53) circle[radius=4.11bp];
\fill (223.57,117.53) circle[radius=4.03bp];
\fill (322.28,117.53) circle[radius=3.87bp];
\fill (425,119) circle[radius=4.5bp];
\draw[line width=3.2bp] (425,119) -- (425,106);
\draw[line width=3.2bp] (425,119) -- (435,109);
\draw[line width=3.2bp] (425,119) -- (438,119);
\draw[line width=3.2bp] (425,119) -- (435,127);
\draw[line width=3.2bp] (425,119) -- (425,132);
\draw[line width=3.2bp] (425,119) -- (415,129);
\draw[line width=3.2bp] (425,119) -- (412,119);
\draw[line width=3.2bp] (425,119) -- (416,110);
\fill (529.85,117.52) circle[radius=4.62bp];
\fill (632.28,117.53) circle[radius=3.87bp];
\fill (734.18,117.0) circle[radius=4.18bp];
\fill (839.18,117.0) circle[radius=4.18bp];
\fill (943,118) circle[radius=4.1bp];
\fill (1043.65,121.02) circle[radius=4.44bp];
\fill (1149.04,119.35) circle[radius=5.47bp];
\fill (125.57,214.53) circle[radius=4.03bp];
\fill (222.57,215.53) circle[radius=4.03bp];
\fill (325.57,213.53) circle[radius=4.03bp];
\fill (423.57,213.53) circle[radius=4.03bp];
\fill (530.28,216.53) circle[radius=3.87bp];
\fill (634.5,219.0) circle[radius=4.37bp];
\fill (734.88,217.95) circle[radius=3.66bp];
\fill (842.23,214.77) circle[radius=3.74bp];
\fill (944.98,217.41) circle[radius=3.95bp];
\fill (1045.66,219.5) circle[radius=4.51bp];
\fill (1149.91,221.44) circle[radius=4.65bp];
\fill (114,322) circle[radius=4.1bp];
\fill (223,321) circle[radius=3.2bp];
\draw[line width=2.5bp] (223,321) circle[radius=7.5bp];
\fill (323.57,320.53) circle[radius=4.03bp];
\fill (425.14,320.75) circle[radius=5.86bp];
\fill (530.88,319.73) circle[radius=3.95bp];
\fill (636,322) circle[radius=4.1bp];
\fill (733.74,320.53) circle[radius=4.11bp];
\fill (842.9,322.25) circle[radius=6.15bp];
\fill (942.28,325.53) circle[radius=3.87bp];
\fill (1045.57,327.53) circle[radius=4.03bp];
\fill (1149.8,329.21) circle[radius=4.92bp];
\fill (115.28,423.53) circle[radius=3.87bp];
\fill (219.57,423.53) circle[radius=4.03bp];
\fill (322.68,420.98) circle[radius=3.57bp];
\fill (423.88,423.79) circle[radius=3.7bp];
\fill (529.28,424.53) circle[radius=3.87bp];
\fill (638.28,428.53) circle[radius=3.87bp];
\fill (731.5,428.0) circle[radius=3.48bp];
\fill (843.94,427.35) circle[radius=4.03bp];
\fill (942.68,428.98) circle[radius=3.57bp];
\fill (1046.31,435.5) circle[radius=4.3bp];
\fill (1149.84,434.13) circle[radius=4.89bp];
\fill (118.5,526.0) circle[radius=3.48bp];
\fill (220.06,527.64) circle[radius=5.81bp];
\fill (324.18,525.0) circle[radius=4.18bp];
\fill (423,526) circle[radius=3.2bp];
\draw[line width=2.5bp] (423,526) circle[radius=7.5bp];
\fill (528.98,526.88) circle[radius=3.61bp];
\fill (634.67,528.98) circle[radius=3.57bp];
\fill (733.28,534.53) circle[radius=3.87bp];
\fill (841,536) circle[radius=3.2bp];
\draw[line width=2.5bp] (841,536) circle[radius=7.5bp];
\fill (940.5,536.0) circle[radius=3.48bp];
\fill (1044.31,539.1) circle[radius=4.44bp];
\fill (1150.09,537.81) circle[radius=4.51bp];
\fill (117.2,628.17) circle[radius=3.83bp];
\fill (219.5,630.0) circle[radius=4.37bp];
\fill (324.74,629.53) circle[radius=4.11bp];
\fill (423.74,629.53) circle[radius=4.11bp];
\fill (527.39,628.84) circle[radius=4.03bp];
\fill (634.5,630.0) circle[radius=4.37bp];
\fill (734.5,631.0) circle[radius=4.37bp];
\fill (840.57,631.54) circle[radius=3.34bp];
\fill (941.28,632.53) circle[radius=3.87bp];
\fill (1045.61,637.17) circle[radius=4.75bp];
\fill (1148.65,635.02) circle[radius=4.44bp];
\fill (115.82,732.21) circle[radius=4.62bp];
\fill (219,734) circle[radius=3.2bp];
\draw[line width=2.5bp] (219,734) circle[radius=7.5bp];
\fill (323.91,733.44) circle[radius=4.65bp];
\fill (426.06,732.64) circle[radius=5.81bp];
\fill (527,735) circle[radius=4.1bp];
\fill (633.46,736.2) circle[radius=3.83bp];
\fill (733.88,735.95) circle[radius=3.66bp];
\fill (841.81,736.62) circle[radius=5.67bp];
\fill (940.57,738.54) circle[radius=3.34bp];
\fill (1045,736) circle[radius=4.5bp];
\draw[line width=3.2bp] (1045,736) -- (1045,723);
\draw[line width=3.2bp] (1045,736) -- (1055,726);
\draw[line width=3.2bp] (1045,736) -- (1058,736);
\draw[line width=3.2bp] (1045,736) -- (1055,744);
\draw[line width=3.2bp] (1045,736) -- (1045,749);
\draw[line width=3.2bp] (1045,736) -- (1035,746);
\draw[line width=3.2bp] (1045,736) -- (1032,736);
\draw[line width=3.2bp] (1045,736) -- (1036,727);
\fill (1146.29,739.03) circle[radius=4.55bp];
\fill (117.91,832.44) circle[radius=4.65bp];
\fill (216.57,834.53) circle[radius=4.03bp];
\fill (324.5,831.0) circle[radius=4.37bp];
\fill (424.5,832.0) circle[radius=4.37bp];
\fill (525.67,838.98) circle[radius=3.57bp];
\fill (634.57,836.53) circle[radius=4.03bp];
\fill (733.76,837.59) circle[radius=3.43bp];
\fill (843.28,840.53) circle[radius=3.87bp];
\fill (943.57,838.53) circle[radius=4.03bp];
\fill (1044.61,842.17) circle[radius=4.75bp];
\fill (1146.5,843.0) circle[radius=4.37bp];
\fill (111.88,940.95) circle[radius=3.66bp];
\fill (220,941) circle[radius=4.1bp];
\fill (320.76,939.59) circle[radius=3.43bp];
\fill (418.05,940.12) circle[radius=3.61bp];
\fill (525.67,939.98) circle[radius=3.57bp];
\fill (632.98,936.2) circle[radius=3.61bp];
\fill (733,943) circle[radius=4.1bp];
\fill (841.5,945.0) circle[radius=4.37bp];
\fill (941.74,950.53) circle[radius=4.11bp];
\fill (1043,946) circle[radius=4.5bp];
\draw[line width=3.2bp] (1043,946) -- (1043,933);
\draw[line width=3.2bp] (1043,946) -- (1053,936);
\draw[line width=3.2bp] (1043,946) -- (1056,946);
\draw[line width=3.2bp] (1043,946) -- (1053,954);
\draw[line width=3.2bp] (1043,946) -- (1043,959);
\draw[line width=3.2bp] (1043,946) -- (1033,956);
\draw[line width=3.2bp] (1043,946) -- (1030,946);
\draw[line width=3.2bp] (1043,946) -- (1034,937);
\fill (1145.06,946.64) circle[radius=5.81bp];
\fill (113.57,1044.53) circle[radius=4.03bp];
\fill (216.57,1044.54) circle[radius=3.34bp];
\fill (322.22,1048.38) circle[radius=3.78bp];
\fill (418,1048) circle[radius=4.1bp];
\fill (523.57,1046.53) circle[radius=4.03bp];
\fill (629.74,1048.53) circle[radius=4.11bp];
\fill (733.57,1051.53) circle[radius=4.03bp];
\fill (839.88,1051.95) circle[radius=3.66bp];
\fill (939.02,1053.45) circle[radius=4.11bp];
\fill (1044.03,1051.71) circle[radius=4.69bp];
\fill (1144.61,1053.17) circle[radius=4.75bp];
\fill (109.65,1147.02) circle[radius=4.44bp];
\fill (215.28,1147.53) circle[radius=3.87bp];
\fill (319.68,1145.97) circle[radius=3.57bp];
\fill (419,1148) circle[radius=3.2bp];
\draw[line width=2.5bp] (419,1148) circle[radius=7.5bp];
\fill (526.88,1150.95) circle[radius=3.66bp];
\fill (631.84,1151.13) circle[radius=4.89bp];
\fill (730,1152) circle[radius=4.1bp];
\fill (836.11,1146.76) circle[radius=4.72bp];
\fill (939.65,1148.02) circle[radius=4.44bp];
\fill (1040.11,1147.76) circle[radius=4.72bp];
\fill (1144.3,1149.26) circle[radius=6.05bp];
\fill (109,1253) circle[radius=4.1bp];
\fill (214.68,1250.97) circle[radius=3.57bp];
\fill (320.5,1250.0) circle[radius=4.37bp];
\fill (421.28,1249.53) circle[radius=3.87bp];
\fill (525.57,1250.53) circle[radius=4.03bp];
\fill (633.28,1250.53) circle[radius=3.87bp];
\fill (730.02,1251.85) circle[radius=3.91bp];
\fill (838.65,1255.02) circle[radius=4.44bp];
\fill (938.5,1255.0) circle[radius=4.37bp];
\fill (1038,1255) circle[radius=4.1bp];
\fill (1141.22,1253.14) circle[radius=6.18bp];
\fill (109.65,1354.02) circle[radius=4.44bp];
\fill (215.57,1355.53) circle[radius=4.03bp];
\fill (320.65,1360.02) circle[radius=4.44bp];
\fill (420,1357) circle[radius=4.5bp];
\draw[line width=3.2bp] (420,1357) -- (420,1344);
\draw[line width=3.2bp] (420,1357) -- (430,1347);
\draw[line width=3.2bp] (420,1357) -- (433,1357);
\draw[line width=3.2bp] (420,1357) -- (430,1365);
\draw[line width=3.2bp] (420,1357) -- (420,1370);
\draw[line width=3.2bp] (420,1357) -- (410,1367);
\draw[line width=3.2bp] (420,1357) -- (407,1357);
\draw[line width=3.2bp] (420,1357) -- (411,1348);
\fill (522.57,1355.53) circle[radius=4.03bp];
\fill (629.65,1359.02) circle[radius=4.44bp];
\fill (731.28,1362.53) circle[radius=3.87bp];
\fill (838,1359) circle[radius=3.2bp];
\draw[line width=2.5bp] (838,1359) circle[radius=7.5bp];
\fill (938.65,1362.02) circle[radius=4.44bp];
\fill (1040.5,1360.0) circle[radius=4.37bp];
\fill (1142.22,1359.78) circle[radius=5.7bp];
\fill (107.57,1451.53) circle[radius=4.03bp];
\fill (218.74,1454.53) circle[radius=4.11bp];
\fill (321.57,1454.53) circle[radius=4.03bp];
\fill (414.88,1456.95) circle[radius=3.66bp];
\fill (526.28,1456.53) circle[radius=3.87bp];
\fill (628.41,1456.72) circle[radius=3.83bp];
\fill (735,1459) circle[radius=4.1bp];
\fill (839.05,1458.12) circle[radius=3.61bp];
\fill (939.65,1457.02) circle[radius=4.44bp];
\fill (1041.06,1458.08) circle[radius=4.44bp];
\fill (1141.65,1458.02) circle[radius=4.44bp];
\fill (111,1557) circle[radius=4.1bp];
\fill (214.65,1556.02) circle[radius=4.44bp];
\fill (318.44,1559.62) circle[radius=4.95bp];
\fill (415.65,1561.02) circle[radius=4.44bp];
\fill (526.58,1564.62) circle[radius=5.01bp];
\fill (624.87,1564.98) circle[radius=5.17bp];
\fill (726.65,1566.02) circle[radius=4.44bp];
\fill (832.91,1567.44) circle[radius=4.65bp];
\fill (935.87,1563.98) circle[radius=5.17bp];
\fill (1039.58,1563.62) circle[radius=5.01bp];
\fill (1141.86,1562.33) circle[radius=6.26bp];
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (47,524) {\scalebox{4.2}{\ensuremath{\theta}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (56,1130) {\scalebox{4.2}{\ensuremath{\theta^{\prime}}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (810,70) {\scalebox{4.2}{\ensuremath{\theta^{\prime\prime}}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (75,1425) {\scalebox{4.2}{\ensuremath{\theta^{\prime\prime\prime}}}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}
\end{center}

\SourceLeaf{370}%
\Article{13}
Hieraus fliesst folgende Regel. Es sei das Resultat aus den Vorschriften
\[
\mathrm{II}\pdot\pdot\pdot\;G,\quad
\mathrm{III}\pdot\pdot\pdot\;g,\quad
\mathrm{IV}\pdot\pdot\pdot\;H,\quad
\mathrm{V}\pdot\pdot\pdot\;h
\]
So ist
\[
\begin{aligned}
4\Theta&=R=0\\
4\Theta^{\prime}&=-g+G-h-H+R^{\prime}\\
4\Theta^{\prime\prime}&=-2g+2G+R^{\prime\prime}\\
4\Theta^{\prime\prime\prime}&=-g+G+h+H+R^{\prime\prime\prime}
\end{aligned}
\]

In unserm Beispiele ist
\[
\begin{gathered}
G=0,\quad g=-1,\quad H=-1,\quad h=+2,\\
R^{\prime}=0,\quad R^{\prime\prime}=+2,\quad R^{\prime\prime\prime}=-2\\
4\Theta=0,\quad4\Theta^{\prime}=+1-1+0=0,\\
4\Theta^{\prime\prime}=+2+2=+4,\quad4\Theta^{\prime\prime\prime}=+1+1-2=0
\end{gathered}
\]
und die Correctionen $R,R^{\prime}$ etc. werden so bestimmt: Es ist

\[
R=\left\{\begin{array}{l}
-(\beta)+\frac12(\alpha\beta)+\frac12(\alpha\beta abAB)\\
-\frac12(b)-\frac12(B)\\
+(\beta)-\frac12(\alpha\beta)-\frac12(\alpha\beta abAB)\\
+\frac12(b)+\frac12(B)
\end{array}\right.
\]

\[
R^{\prime}=\left\{\begin{array}{l}
+(\alpha)-\frac12(\alpha\beta)+\frac12(\alpha\beta abAB)\\
-\frac12(b)-\frac12(A)\\
0\\
-\frac12(a)+\frac12(B)
\end{array}\right.
\]

\[
R^{\prime\prime}=\left\{\begin{array}{l}
+(\beta)+\frac12(\alpha\beta)+\frac12(\alpha\beta abAB)\\
-\frac12(b)+\frac12(B)\\
+(\beta)+\frac12(\alpha\beta)+\frac12(\alpha\beta abAB)\\
-\frac12(b)+\frac12(B)
\end{array}\right.
\]

\[
R^{\prime\prime\prime}=\left\{\begin{array}{l}
-(\alpha)-\frac12(\alpha\beta)+\frac12(\alpha\beta abAB)\\
-\frac12(b)+\frac12(A)\\
0\\
+\frac12(a)+\frac12(B)
\end{array}\right.
\]
wo die in Parenthese stehenden Grössen blos die Zeichen hergeben.

\SourceLeaf{371}%
Es ist also
\[
R+R^{\prime}+R^{\prime\prime}+R^{\prime\prime\prime}=2(\alpha\beta abAB)-2(b)+2(B)+2(\beta)
\]
folglich
\[
\begin{aligned}
\Theta+\Theta^{\prime}+\Theta^{\prime\prime}+\Theta^{\prime\prime\prime}={}&-g+G+\tfrac12(\alpha\beta abAB)\\
&+\tfrac12(\beta)-\tfrac12(b)+\tfrac12(B)\\
={}&-g+G+S
\end{aligned}
\]

\begingroup\small\setlength{\arraycolsep}{2.6pt}
\[
\begin{array}{ccccc||ccc||ccc||ccc}
\multicolumn{2}{c}{ab}&\multicolumn{3}{c||}{+\quad+}&\multicolumn{3}{c||}{-\quad+}&\multicolumn{3}{c||}{-\quad-}&\multicolumn{3}{c}{+\quad-}\\\hline
A&B&\alpha&\beta&S&\alpha&\beta&S&\alpha&\beta&S&\alpha&\beta&S\\
+&+&+&+&+1&-&+&+1&-&-&+1&+&-&+1\\
&&+&-&-1&+&+&0&-&+&+1&-&-&0\\
-&+&+&-&0&+&+&+1&-&+&+2&-&-&+1\\
&&-&-&-1&+&-&-1&+&+&+1&-&+&+1\\
-&-&-&-&-1&+&-&-1&+&+&+1&-&+&+1\\
&&-&+&-1&-&-&-2&+&-&-1&+&+&0\\
+&-&-&+&0&-&-&-1&+&-&0&+&+&+1\\
&&+&+&-1&-&+&-1&-&-&-1&+&-&-1\\
\end{array}
\]
\endgroup

\Article{14}
Hienach bekommt nun die erste Regel folgende Gestalt:
\[
\begin{aligned}
4\,\text{Dec.}={}&\text{I.}\;-4\Sigma\varepsilon\ \text{von denen, wo }y\text{ ganz, }[x]\text{ gerade}\\
&\text{II.}\;+4\Sigma\varepsilon\ \text{von denen, wo }[x]\text{ gerade, }[y]\text{ ungerade}\\
&\text{III.}\;-\Sigma\varepsilon\ \text{von allen}\\
&\text{IV.}\;+4\Sigma\varepsilon\ \text{von denen, wo nicht zugleich}\\
&\qquad [x]\text{ und }[y]\text{ gerade}\\
&+Q+S
\end{aligned}
\]

In unserm Beispiel
\[
\begin{array}{rc}
\mathrm{I}\dotsfour&0\\
\mathrm{II}\dotsfour&-4\\
\mathrm{III}&+1\\
\mathrm{IV}&0\\
Q&-5\\
S&0\\\cline{2-2}
&-8
\end{array}
\]
Man denke sich nun in III diejenigen besonders bemerkt, wo $y$ ganz, $[x]$ gerade, so ist

\SourceLeaf{372}%
\[
\begin{gathered}
\left.\begin{array}{rl}
\mathrm{III.}&\Sigma\varepsilon\ \text{von allen}\\
&-4\Sigma\varepsilon\ \text{der besonderen}
\end{array}\right\}\\
={}\text{Intensor }(\tfrac12-\omega)m-\text{Intens. }\omega m=-W
\end{gathered}
\]
Hier ist
\[
W=\begin{array}{cc|rr}
a&b&&\\
+&+&-3&-1\\
-&+&-2&0\\
-&-&+2&0\\
-&+&+3&+1\\[3pt]
&&\frac{m-1}{2}&\frac{m-1}{2}\\
&&\text{par}&\text{impar}
\end{array}
\]

Also
\[
\begin{aligned}
4\,\text{Decident}={}&\text{I.}\;-4\Sigma\varepsilon\quad y\text{ ganz, }[x]\text{ gerade}\\
&\text{II.}\;+4\Sigma\varepsilon\quad[x]\text{ gerade, }[y]\text{ ungerade}\\
&\text{III.}\;-4\Sigma\varepsilon\quad y\text{ ganz, }[x]\text{ gerade}\\
&\text{IV.}\;+4\Sigma\varepsilon\quad\text{alle wo nicht zugleich }[x],[y]\text{ gerade}\\
&+Q+S+W
\end{aligned}
\]

\begin{center}Tabelle für $\frac14(Q+S+W)$\end{center}
\begingroup\small\setlength{\arraycolsep}{2pt}
\[
\begin{array}{cccccc|rr||cccccc|rr}
a&b&A&B&\alpha&\beta&&&a&b&A&B&\alpha&\beta&&\\
+&+&+&+&+&+&0&0&-&-&+&+&-&-&0&0\\
&&&&+&-&-1&0&&&&&-&+&+1&0\\
&&-&+&+&-&-1&-1&&&-&+&-&+&0&-1\\
&&&&-&-&-1&-1&&&&&+&+&0&-1\\
&&-&-&-&-&-2&-1&&&-&-&+&+&0&-1\\
&&&&-&+&-1&-1&&&&&+&-&-1&-1\\
&&+&-&-&+&-1&0&&&+&-&+&-&0&0\\
&&&&+&+&-1&0&&&&&-&-&0&0\\[3pt]
-&+&+&+&-&+&0&0&+&-&+&+&+&-&+1&+1\\
&&&&+&+&0&0&&&&&-&-&0&0\\
&&-&+&+&+&-1&-1&&&-&+&-&-&+1&0\\
&&&&+&-&-1&-1&&&&&-&+&0&-1\\
&&-&-&+&-&-2&-1&&&-&-&-&+&+1&0\\
&&&&-&-&-2&-1&&&&&+&+&0&-1\\
&&+&-&-&-&-1&0&&&+&-&+&+&+1&+1\\
&&&&-&+&-1&0&&&&&+&-&0&0\\
\end{array}
\]
\endgroup

\SourceLeaf{373}%
\Article{15}
Die zweite Methode ist folgende:
\[
\begin{aligned}
\text{Decident}={}&\text{I.}\;+\Sigma\varepsilon,\ \text{wo }Y\text{ ganz, }[X]\text{ gerade}\\
&-4\Sigma\varepsilon,\ \text{unter diesen, wo noch }y\text{ ganz, }[x]\text{ gerade}\\
&\text{II.}\;+\Sigma\lambda\varepsilon,\ \text{wo }Y\text{ ganz, }[X]\text{ gerade;}\\
&\qquad\lambda\text{ ist der Intensor von }p\\
&\text{II.}\;-\Sigma\lambda^{\prime}\varepsilon,\ \text{wo }X\text{ ganz, }[Y]\text{ ungerade}\\
&\qquad\lambda^{\prime}\text{ der Intensor von }ip=1,\,2,\,3,\,0\\
&\qquad\qquad\text{wenn }\lambda=0,\,1,\,2,\,3\\
&\text{IV.}\;+\Sigma\lambda\varepsilon,\ \text{wo }Y\text{ ganz, }[X]\text{ gerade,}\\
&\qquad\lambda\text{ der Intensor von }p\\
&\text{IV.}\;+\Sigma\lambda^{\prime}\varepsilon,\ \text{wo }X\text{ ganz, }[Y]\text{ gerade}\\
&\qquad\lambda^{\prime}\text{ der Intensor von }im-ip=0\quad3\quad2\quad1\\
&\qquad\qquad\text{wenn Int. }p=0\quad1\quad2\quad3\\
&+q
\end{aligned}
\]

Hier ist $q=0$, wenn $\frac{M-1}{2}$ ungerade i.\,e. nur durch $1+i$, nicht durch $2$ theilbar, und nicht zugleich $AB\,+\,-$, hingegen übrigens
\begingroup\small\setlength{\arraycolsep}{2pt}
\[
\begin{array}{cc|l||rr|rr|rr|rr}
&&&\alpha&\beta&\alpha&\beta&\alpha&\beta&\alpha&\beta\\
A&B&&+&+&-&+&-&-&+&-\\
+&+&\text{Int. }\frac12(m-\omega\mu)&+3&+1&+3&+1&+0&+2&+0&+2\\
-&+&0&\multicolumn{2}{c|}{0}&\multicolumn{2}{c|}{0}&\multicolumn{2}{c|}{0}&\multicolumn{2}{c}{0}\\
-&-&-\text{Int. }\frac12(m+\omega\mu)&-0&-2&-0&-2&-3&-1&-3&-1\\
+&-&-\text{Int. }\omega\mu&\multicolumn{2}{c|}{-0}&\multicolumn{2}{c|}{-1}&\multicolumn{2}{c|}{-2}&\multicolumn{2}{c}{-3}
\end{array}
\]
\endgroup
wo doppelte Zahlen stehen, gilt die erste für gerade $\frac{m-1}{2}$, die andere für ungerade.

In unserm Beispiele:
\[
\begin{array}{rc|r|r|r|r}
\mathrm{I.}&y&Y&20x&20Y&\varepsilon\\
&0&-1&+13&+9&+1^{*}\\
&0&-2&+26&+18&+1\\
&+1&-1&+22&+46&+1\\
&&&&&+3(+1)
\end{array}
\qquad
\begin{array}{r}
+3\\-4\\-1\\\hline
\text{Dec.}=-2
\end{array}
\]

II. desunt.
\begingroup\small\setlength{\arraycolsep}{2pt}
\[
\begin{array}{rc|r|r|r|r|r|r|r}
\mathrm{IV.}&X&12x&12y&12Y&\varepsilon&\lambda&\lambda^{\prime}&\lambda^{\prime}\varepsilon\\
&0&+20+20\omega&-9&-37&-1&2&2&-2\\
&+1&+24+20\omega&-3&-39&+1&3&1&+1\\
&+2&+28+20\omega&+3&-41&-1&0&0&0\\
&&&&&&&&-1
\end{array}
\]
\endgroup

\SourceLeaf{374}%
Was aus II genommen ist, vereinigt sich in folgendes Resultat
\[
\begin{aligned}
\mathrm{II.}\;&-\Sigma\varepsilon,\ \text{wo }Y\text{ ganz, }[X]\text{ gerade}\\
&+4\Sigma\varepsilon,\ \text{von eben diesen, wenn zugleich }[x]\text{ gerade,}\\
&\qquad[y]\text{ ungerade}\\
\mathrm{II.}\;&+\Sigma\lambda^{\prime}\varepsilon,\ \text{wo }Y\text{ ganz, }[X]\text{ gerade}\\
&-\Sigma\lambda^{\prime}\varepsilon,\ \text{wo }X\text{ ganz, }[Y]\text{ ungerade,}\\
&\qquad\lambda^{\prime}\text{ der Intensor von }ip
\end{aligned}
\]

Die beiden letzten Theile vereinigen sich wiederum in
\[
\begin{aligned}
\mathrm{III.}\;&+\Sigma\varepsilon,\ \text{wo }[X]\text{ gerade, }[Y]\text{ ungerade}\\
&-4\Sigma\varepsilon,\ \text{wenn zugleich }x\text{ eine Ganze, }[y]\text{ ungerade}\\
&+r+s
\end{aligned}
\]
wo $r=0$, wenn $AB\dotsfive\left\{\begin{array}{cc}+&+\\-&+\\-&-\end{array}\right.$

und $r=\text{Int. }\omega mi$, wenn $AB\dotstwo+\,-$
\[
\begin{gathered}
s=-\text{Int. }(\tfrac12-\omega)mi,\quad\text{wenn }\frac{M-1}{2}\text{ gerade und }B\text{ positiv,}\\
\text{in allen andern Fällen }=0
\end{gathered}
\]

In unserm Beispiele
\[
\text{III. Fällt aus.}\quad r=0,\ s=0
\]
Was aus IV genommen ist, vereinigt sich in folgendes Resultate
\[
\begin{aligned}
\mathrm{IV.}\;&+4\Sigma\varepsilon,\ \text{wo }Y\text{ ganz, }[X]\text{ gerade und nicht zugleich}\\
&\qquad[x]\text{ gerade, }[y]\text{ gerade}\\
&-\Sigma\lambda^{\prime}\varepsilon,\ \text{wo }Y\text{ ganz, }[X]\text{ gerade}\\
&+\Sigma\lambda^{\prime}\varepsilon,\ \text{wo }X\text{ ganz, }[Y]\text{ gerade}\\
&\qquad\text{wo }\lambda^{\prime}\text{ Int. von }im-ip
\end{aligned}
\]

Die zwei letzten Theile vereinigen sich wiederum zu
\[
\begin{aligned}
\mathrm{V.}\;&+\Sigma\varepsilon,\ \text{wo nicht zugleich }[X]\text{ und }[Y]\text{ gerade}\\
&-4\Sigma\varepsilon,\ \text{wo zugleich }x\text{ eine Ganze, }[y]\text{ gerade}\\
&+w
\end{aligned}
\]
Hier ist $w=0$, wenn $\frac{M-1}{2}$ gerade und $A$ positiv; in allen übrigen Fällen
\[
=-\text{Intensor }(\tfrac12i+\omega)m
\]

\SourceLeaf{375}%
In unserm Beispiele
\[
\begin{gathered}
\mathrm{V.}\\
\begin{array}{c|r|r|r|r}
y&6x&6X&6Y&\varepsilon\\
0&+13&+9&-20&+1
\end{array}\\
w=-2
\end{gathered}
\]

\begin{center}Tafel für $q,r,s,w$ und deren Summe.\end{center}
\begingroup\scriptsize\setlength{\arraycolsep}{1.1pt}\GaussNewcommand{\arraystretch}{1.12}
\[
\begin{array}{cccccc|rrrrr|rrrrr|rrrrr|rrrrr}
a&b&A&B&\alpha&\beta&\multicolumn{5}{c|}{\begin{array}{c}\frac{M-1}{2}\ \text{ger.}\\\frac{m-1}{2}\ \text{ger.}\end{array}}&\multicolumn{5}{c|}{\begin{array}{c}\frac{M-1}{2}\ \text{ung.}\\\frac{m-1}{2}\ \text{ger.}\end{array}}&\multicolumn{5}{c|}{\begin{array}{c}\frac{M-1}{2}\ \text{ger.}\\\frac{m-1}{2}\ \text{ung.}\end{array}}&\multicolumn{5}{c|}{\begin{array}{c}\frac{M-1}{2}\ \text{ung.}\\\frac{m-1}{2}\ \text{ung.}\end{array}}\\[4pt]
+&+&+&+&+&+&+3&0&0&0&+3&0&0&0&0&0&+1&0&-2&0&-1&0&0&0&-2&-2\\
&&&&+&-&0&0&0&0&0&0&0&0&0&0&+2&0&-2&0&0&0&0&0&-2&-2\\
&&-&+&+&-&0&0&0&0&0&0&0&0&0&0&0&0&-2&-2&-4&0&0&0&-2&-2\\
&&&&-&-&0&0&0&0&0&0&0&0&0&0&0&0&-2&-2&-4&0&0&0&-2&-2\\
&&-&-&-&-&-3&0&0&0&-3&0&0&0&0&0&-1&0&0&-2&-3&0&0&0&-2&-2\\
&&&&-&+&0&0&0&0&0&0&0&0&0&0&-2&0&0&-2&-4&0&0&0&-2&-2\\
&&+&-&-&+&-1&+1&0&0&0&-1&+1&0&0&0&-1&+1&0&0&0&-1&+1&0&-2&-2\\
&&&&+&+&0&+1&0&0&+1&0&+1&0&0&+1&0&+1&0&0&+1&0&+1&0&-2&-1\\[4pt]
-&+&+&+&-&+&+3&0&0&0&+3&0&0&0&-1&-1&+1&0&-2&0&-1&0&0&0&-3&-3\\
&&&&+&+&+3&0&0&0&+3&0&0&0&-1&-1&+1&0&-2&0&-1&0&0&0&-3&-3\\
&&-&+&+&+&0&0&0&-1&-1&0&0&0&-1&-1&0&0&-2&-3&-5&0&0&0&-3&-3\\
&&&&+&-&0&0&0&-1&-1&0&0&0&-1&-1&0&0&-2&-3&-5&0&0&0&-3&-3\\
&&-&-&+&-&-3&0&0&-1&-4&0&0&0&-1&-1&-1&0&0&-3&-4&0&0&0&-3&-3\\
&&&&-&-&-3&0&0&-1&-4&0&0&0&-1&-1&-1&0&0&-3&-4&0&0&0&-3&-3\\
&&+&-&-&-&-2&+2&0&0&0&-2&+2&0&-1&-1&-2&+2&0&0&0&-2&+2&0&-3&-3\\
&&&&-&+&-1&+2&0&0&+1&-1&+2&0&-1&0&-1&+2&0&0&+1&-1&+2&0&-3&-2\\[4pt]
-&-&+&+&-&-&0&0&-1&0&-1&0&0&0&-1&-1&+2&0&-3&0&-1&0&0&0&-3&-3\\
&&&&-&+&+3&0&-1&0&+2&0&0&0&-1&-1&+1&0&-3&0&-2&0&0&0&-3&-3\\
&&-&+&-&+&0&0&-1&-1&-2&0&0&0&-1&-1&0&0&-3&-3&-6&0&0&0&-3&-3\\
&&&&+&+&0&0&-1&-1&-2&0&0&0&-1&-1&0&0&-3&-3&-6&0&0&0&-3&-3\\
&&-&-&+&+&0&0&0&-1&-1&0&0&0&-1&-1&-2&0&0&-3&-5&0&0&0&-3&-3\\
&&&&+&-&-3&0&0&-1&-4&0&0&0&-1&-1&-1&0&0&-3&-4&0&0&0&-3&-3\\
&&+&-&+&-&-3&+3&0&0&0&-3&+3&0&-1&-1&-3&+3&0&0&0&-3&+3&0&-3&-3\\
&&&&-&-&-2&+3&0&0&+1&-2&+3&0&-1&0&-2&+3&0&0&+1&-2&+3&0&-3&-2\\[4pt]
+&-&+&+&+&-&0&0&-1&0&-1&0&0&0&0&0&+2&0&-3&0&-1&0&0&0&-2&-2\\
&&&&-&-&0&0&-1&0&-1&0&0&0&0&0&+2&0&-3&0&-1&0&0&0&-2&-2\\
&&-&+&-&-&0&0&-1&0&-1&0&0&0&0&0&0&0&-3&-2&-5&0&0&0&-2&-2\\
&&&&-&+&0&0&-1&0&-1&0&0&0&0&0&0&0&-3&-2&-5&0&0&0&-2&-2\\
&&-&-&-&+&0&0&0&0&0&0&0&0&0&0&-2&0&0&-2&-4&0&0&0&-2&-2\\
&&&&+&+&0&0&0&0&0&0&0&0&0&0&-2&0&0&-2&-4&0&0&0&-2&-2\\
&&+&-&+&+&0&0&0&0&0&0&0&0&0&0&0&0&0&0&0&0&0&0&-2&-2\\
&&&&+&-&-3&0&0&0&-3&-3&0&0&0&-3&-3&0&0&0&-3&-3&0&0&-2&-5\\
\end{array}
\]
\endgroup

\SourceLeaf{376}%
\Article{16}
Es ist folglich
\[
\text{Dec. }\frac mM-\text{Dec. }\frac Mm=
\]
\[
\begin{aligned}
\mathrm{I.}\;&-4\Sigma\varepsilon,\ \text{wo }y,Y\text{ ganz, }[x],[X]\text{ gerade}\\
\mathrm{II.}\;&+4\Sigma\varepsilon,\ Y\text{ ganz, }[X]\text{ gerade, }[x]\text{ gerade, }[y]\text{ ungerade}\\
\mathrm{III.}\;&-4\Sigma\varepsilon,\ x\text{ ganz, }[X]\text{ gerade, }[Y]\text{ ungerade,}\\
&\qquad [y]\text{ ungerade}\\
\mathrm{IV.}\;&+4\Sigma\varepsilon,\ Y\text{ ganz, }[X]\text{ gerade, und nicht zugleich }[x],[y]\text{ gerade}\\
\mathrm{V.}\;&-4\Sigma\varepsilon,\ x\text{ ganz, }[y]\text{ gerade und nicht zugleich }[X],[Y]\text{ gerade}\\
&+\psi
\end{aligned}
\]

Hier ist $\psi$ in folgender Tabelle dargestellt
\begingroup\small\setlength{\arraycolsep}{1.8pt}
\[
\begin{array}{cccccc|rrrr||cccccc|rrrr}
a&b&A&B&\alpha&\beta&\multicolumn{4}{c||}{\psi}&a&b&A&B&\alpha&\beta&\multicolumn{4}{c}{\psi}\\
+&+&+&+&+&+&+4&0&0&-2&-&-&+&+&-&-&0&0&0&-2\\
&&+&+&+&-&0&0&0&-2&&&+&+&-&+&+4&0&0&-2\\
&&-&+&+&-&0&-4&0&-2&&&-&+&-&+&0&-4&0&-2\\
&&-&+&-&-&0&-4&0&-2&&&-&+&+&+&0&-4&0&-2\\
&&-&-&-&-&-4&-4&0&-2&&&-&-&+&+&0&-4&0&-2\\
&&-&-&-&+&0&-4&0&-2&&&-&-&+&-&-4&-4&0&-2\\
&&+&-&-&+&0&0&0&-2&&&+&-&+&-&0&0&0&-2\\
&&+&-&+&+&0&0&0&-2&&&+&-&-&-&0&0&0&-2\\[4pt]
-&+&+&+&-&+&+4&0&0&-2&+&-&+&+&+&-&0&0&0&-2\\
&&+&+&+&+&+4&0&0&-2&&&+&+&-&-&0&0&0&-2\\
&&-&+&+&+&0&-4&0&-2&&&-&+&-&-&0&-4&0&-2\\
&&-&+&+&-&0&-4&0&-2&&&-&+&-&+&0&-4&0&-2\\
&&-&-&+&-&-4&-4&0&-2&&&-&-&-&+&0&-4&0&-2\\
&&-&-&-&-&-4&-4&0&-2&&&-&-&+&+&0&-4&0&-2\\
&&+&-&-&-&0&0&0&-2&&&+&-&+&+&0&0&0&-2\\
&&+&-&-&+&0&0&0&-2&&&+&-&+&-&-4&-4&-4&-6\\
\end{array}
\]
\endgroup

\[
\begin{array}{lll}
\text{Hier gelten die ersten beiden Columnen}&\text{für }\frac12(M-1)\text{ gerade}\\
\text{letzten beiden}&\text{für }\frac12(M-1)\text{ ungerade}\\
\text{die erste und dritte}&\text{für }\frac12(m-1)\text{ gerade}\\
\text{zweite und vierte}&\text{für }\frac12(m-1)\text{ ungerade}
\end{array}
\]

\SourceLeaf{377}%
\Article{17}
Die $128$ Fälle, welche in obiger Tafel bei der Bestimmung von $\psi$ unterschieden sind, lassen sich viel kürzer auf folgende Weise umfassen:
\[
\psi=k+l
\]
$k=-4$, wenn zugleich $a,A,\alpha,b,B,\beta$ die Zeichen $+\ +\ +\ -\ -\ -$ haben, sonst immer
\[
k=0
\]

\begingroup\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{ll|ll}
\frac12(M-1)\text{ gerade}&\frac12(m-1)\text{ gerade}&l=+4,&\text{wenn }AB\beta\text{ positiv}\\
&&-4,&\text{wenn }AB\beta\text{ negativ}\\
&&0,&\text{in allen übrigen Fällen}\\[3pt]
\frac12(M-1)\text{ gerade}&\frac12(m-1)\text{ ungerade}&l=-4,&\text{wenn }A\text{ negativ}\\
&&0,&\text{wenn }A\text{ positiv}\\[3pt]
\frac12(M-1)\text{ ungerade}&\frac12(m-1)\text{ gerade}&l=0&\\[3pt]
\frac12(M-1)\text{ ungerade}&\frac12(m-1)\text{ ungerade}&l=-2&
\end{array}
\]
\endgroup

Zu versuchen ist noch, ob es vortheilhafter ist, $A$ und $a$ positiv, dagegen aber $m\equiv1$, $M\equiv1$ nur nach mod.\ $2$ (nicht nach Modulus $2+2i$) zu nehmen. Das Endresultat muss werden
\[
\text{Dec. }\frac mM-\text{Dec. }\frac Mm\equiv
\]
\[
\begin{array}{r|rrrr}
&\multicolumn{4}{c}{M\equiv}\\
m\equiv&1&1+2i&3&3+2i\\\hline
1&0&0&0&0\\
1+2i&0&2&2&0\\
3&0&2&0&2\\
3+2i&0&0&2&2
\end{array}
\]
Alles nach Mod.\ $4$.
\BookRule{.3\textwidth}

\SourceLeaf{378}%
\par\bigskip\Needspace{9\baselineskip}
\pdfbookmark[1]{Theorie der biquadratischen Reste. VI.}{orig-nachlass-biquadratic-VI}
\centerline{[VI.]}\medskip
\begin{center}\large\scshape Theorie der biquadratischen Reste.\end{center}
\BookRule{.18\textwidth}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[2]{Art. #1}{orig-nachlass-biquadratic-VI-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\Article{1}
Eine Reihe ganzer complexer Zahlen $\varphi,\varphi^{\prime},\varphi^{\prime\prime}$ u.\,s.\,w. sei so beschaffen, dass erstlich sie unter einander alle incongruent sind nach dem Modulus $\mu=\alpha+\beta i$, $\alpha$ und $\beta$ ganze reelle Zahlen bezeichnend, zweitens dass jede ganze complexe Zahl einer von jenen nach dem Modulus $\mu$ congruent ist. Unter dieser Voraussetzung heisst der Inbegriff der Zahlen $\varphi,\varphi^{\prime},\varphi^{\prime\prime}$ u.\,s.\,w. ein vollständiges Restsystem für den Modulus $\mu$. Es ist bewiesen, dass die Anzahl der darin begriffenen Zahlen der Norm von $\mu$, d.\,i. der Zahl $\alpha\alpha+\beta\beta$ gleich ist, welche mit $\nu$ bezeichnet werden soll.

\Article{2}
Unter den Zahlen $\varphi,\varphi^{\prime},\varphi^{\prime\prime}$ u.\,s.\,w. ist Eine durch $\mu$ theilbare; wird dieselbe ausgeschlossen und der Inbegriff der übrigen mit $\chi$ bezeichnet, so bildet $\chi$ ein vollständiges System der durch den Modulus untheilbaren Reste, deren Anzahl $=\nu-1$. Beschränken wir die Untersuchung auf ungerade Modulen, so ist $\nu-1$ durch $4$ theilbar. Es werden dann ferner $f,if,-f,-if$ unter sich incongruent sein, folglich diejenigen Zahlen in $\chi$, welche resp.\ denen $if,-f,-if$ congruent sind, unter sich und von $f$ verschieden. (Associirte und zusammengesetzte Zahlen.)

Hieraus ergiebt sich eine Zerlegung von $\chi$ in vier Gruppen oder partielle Systeme $\kappa,\kappa^{\prime},\kappa^{\prime\prime},\kappa^{\prime\prime\prime}$. Man setzt eine beliebige Zahl aus $\chi$, z.\,B.\ $\varphi$ in die Gruppe $\kappa$, und die drei den Zahlen $i\varphi,-\varphi,-i\varphi$ congruenten Glieder von $\chi$, der Reihe nach in die Gruppen $\kappa^{\prime},\kappa^{\prime\prime},\kappa^{\prime\prime\prime}$. Nachdem diese vier Zahlen aus $\chi$ gestrichen sind, setzt man eine beliebige der übrigen wieder in $\kappa$, und die drei auf ähnliche Art davon abhängigen in $\kappa^{\prime},\kappa^{\prime\prime},\kappa^{\prime\prime\prime}$. So fährt man fort, bis das ganze System $\chi$ vertheilt ist. Die Gruppen $\kappa,\kappa^{\prime},\kappa^{\prime\prime},\kappa^{\prime\prime\prime}$ sollen zusammengehörige Viertelsysteme heissen. Es ist klar, dass sie folgende Eigenschaften haben:

\SourceLeaf{379}%
\begin{enumerate}
\GaussNewcommand{\labelenumi}{\arabic{enumi})}
\item Jedes Viertelsystem besteht aus $\frac14(\nu-1)=\frac14(\alpha\alpha+\beta\beta-1)$ Zahlen.
\item Das Charakteristische eines Viertelsystems ist, dass keine der darin befindlichen Zahlen weder selbst, noch ihr Product in $i,-1$, oder $-i$, einer andern aus demselben Viertelsystem congruent ist, jede durch $\mu$ nicht theilbare Zahl aber, entweder selbst oder ihr Product durch $i,-1$, oder $-i$ sich darin findet, oder einer daraus congruent ist.
\item So wie aus der Multiplication der Zahlen in $\kappa$ mit $i,-1$ und $-i$, resp.\ die Zahlen in $\kappa^{\prime},\kappa^{\prime\prime},\kappa^{\prime\prime\prime}$ entstehen, oder ihnen congruente, so reproducirt die Multiplication der Zahlen in $\kappa^{\prime}$, mit jenen Factoren, resp.\ die Zahlen in $\kappa^{\prime\prime},\kappa^{\prime\prime\prime},\kappa$; die Multiplication der Zahlen $\kappa^{\prime\prime}$ reproducirt auf ähnliche Weise die Zahlen $\kappa^{\prime\prime\prime},\kappa,\kappa^{\prime}$; endlich die Multiplication der Zahlen $\kappa^{\prime\prime\prime}$ reproducirt $\kappa,\kappa^{\prime},\kappa^{\prime\prime}$.
\end{enumerate}

Kürze halber kann diese gegenseitige Abhängigkeit der vier Viertelsysteme so ausgedrückt werden
\[
\begin{aligned}
\kappa^{\prime}&\equiv i\kappa,\\
\kappa^{\prime\prime}&\equiv-\kappa\equiv i\kappa^{\prime},\\
\kappa^{\prime\prime\prime}&\equiv i\kappa^{\prime\prime}\equiv-\kappa^{\prime}\equiv-i\kappa.
\end{aligned}
\]

\Article{3}
Wenn $m$ eine complexe ganze Zahl bedeutet, die mit $\mu$ keinen gemeinschaftlichen Divisor hat, und die sämmtlichen Zahlen eines Viertelsystems $\kappa$ mit $m$ multiplicirt werden, so bilden die Producte, oder beliebige ihnen congruente Zahlen ihrerseits auch ein Viertelsystem; und ebenso entstehen durch Multiplication der Zahlen der Systeme $\kappa^{\prime},\kappa^{\prime\prime},\kappa^{\prime\prime\prime}$ noch drei Viertelsysteme, die mit jenem zusammengehören werden. Der Beweis ist leicht zu führen. Diese vier neuen Systeme mögen mit $m\kappa,m\kappa^{\prime},m\kappa^{\prime\prime},m\kappa^{\prime\prime\prime}$ bezeichnet werden, gleichviel, ob die Producte selbst oder nur ihnen congruente Zahlen gewählt werden. Im letztern Fall kann dies so geschehen, dass man immer nur solche wählt, die sich in einem der Systeme $\kappa,\kappa^{\prime},\kappa^{\prime\prime},\kappa^{\prime\prime\prime}$ befinden. Auf diese Art ist also das System $\chi$, wenigstens allgemein zu reden, auf zwei verschiedene Arten in Viertelsysteme zerlegt. Nehmen wir an, dass $m\kappa$ gemeinschaftlich hat

\[
\begin{array}{rl}
\text{mit }\kappa\dotsfive&\lambda\text{ Zahlen}\\
\kappa^{\prime}\dotsfive&\lambda^{\prime}\text{ Zahlen}\\
\kappa^{\prime\prime}\dotsfive&\lambda^{\prime\prime}\text{ Zahlen}\\
\kappa^{\prime\prime\prime}\dotsfive&\lambda^{\prime\prime\prime}\text{ Zahlen}
\end{array}
\]
so wird auch $\kappa^{\prime}$ mit $m\kappa^{\prime}$, $\kappa^{\prime\prime}$ mit $m\kappa^{\prime\prime}$, $\kappa^{\prime\prime\prime}$ mit $m\kappa^{\prime\prime\prime}$ gemein haben $\lambda$ Glieder; %
\SourceLeaf{380}%
$\kappa^{\prime\prime}$ mit $m\kappa^{\prime}$, $\kappa^{\prime\prime\prime}$ mit $m\kappa^{\prime\prime}$, $\kappa$ mit $m\kappa^{\prime\prime\prime}$, $\lambda^{\prime}$ Glieder u.\,s.\,w. Es sei $\varepsilon$ der kleinste Rest von $\lambda^{\prime}+2\lambda^{\prime\prime}+3\lambda^{\prime\prime\prime}$ nach dem Modulus $4$, oder $\varepsilon$ eine der vier Zahlen $0,1,2,3$, je nachdem $\lambda^{\prime}+2\lambda^{\prime\prime}+3\lambda^{\prime\prime\prime}$ von der Form $4n,4n+1,4n+2,4n+3$ ist. Ich behaupte nun, dass $\varepsilon$ von der Anordnung des Viertelsystems $\kappa$ unabhängig ist.

Um die Beweisführung zu erleichtern, bediene ich mich folgender Bezeichnung. $\Pi\psi$ soll die Zahl $0,1,2,3$ bezeichnen, je nachdem die durch $\mu$ nicht theilbare Zahl $\psi$ sich (selbst oder durch Congruenz Repräsentation) in der Gruppe $\kappa,\kappa^{\prime},\kappa^{\prime\prime},\kappa^{\prime\prime\prime}$ befindet. Von selbst hat man daher die Folge

I.\quad $\Pi(i\psi)\equiv1+\Pi\psi\ (\text{mod. }4)$.

II.\quad Die Zahl $i^{-\Pi\psi}\pdot\psi$ findet sich, entweder selbst oder durch Congruenz Repräsentation in der Gruppe $\kappa$.

III.\quad $\Sigma\Pi m\varphi\equiv\varepsilon,\ (\text{mod. }4)$, wenn die Summation über alle in $\kappa$ befindliche Glieder $\varphi$ erstreckt wird.

Es sei nun $k$ ein anderes Viertelsystem, bestehend aus $f,f^{\prime},f^{\prime\prime}$ u.\,s.\,w., während $\kappa$ aus $\varphi,\varphi^{\prime},\varphi^{\prime\prime}$ u.\,s.\,w. besteht. Ich setze voraus, was erlaubt ist, da die \emph{Ordnung} der Glieder in $\kappa$ willkürlich, dass $f$ mit $\varphi$ identisch oder zusammenhängend ist, $f^{\prime}$ mit $\varphi^{\prime}$, $f^{\prime\prime}$ mit $\varphi^{\prime\prime}$ u.\,s.\,w. Die mit $k$ zusammenhängenden Viertelsgruppen seien $k^{\prime}(\equiv ik)$, $k^{\prime\prime}(\equiv-k)$, $k^{\prime\prime\prime}(\equiv-ik)$. Es habe ferner die Charakteristik $\mathrm{P}$ in Beziehung auf die Gruppen $k,k^{\prime},k^{\prime\prime},k^{\prime\prime\prime}$ dieselbe Bedeutung wie $\Pi$ in Beziehung auf $\kappa,\kappa^{\prime},\kappa^{\prime\prime},\kappa^{\prime\prime\prime}$, so dass $\mathrm{P}\psi=0,1,2,3$, je nachdem $\psi$ zu $k,k^{\prime},k^{\prime\prime},k^{\prime\prime\prime}$ gehört.

Es wird demnach, wenn man von der Vertheilung der $\chi$ in die Viertelsysteme $k,k^{\prime},k^{\prime\prime},k^{\prime\prime\prime}$ anstatt von $\kappa,\kappa^{\prime},\kappa^{\prime\prime},\kappa^{\prime\prime\prime}$ ausgeht, an die Stelle von $\varepsilon$ treten der kleinste Rest von $\mathrm{P}mf+\mathrm{P}mf^{\prime}+\mathrm{P}mf^{\prime\prime}+\mathrm{P}mf^{\prime\prime\prime}$ u.\,s.\,w. u.\,s.\,w. oder von $\Sigma\mathrm{P}mf$ nach dem Modulus $4$ und es handelt sich, zu beweisen, dass $\Sigma\mathrm{P}mf-\Sigma\Pi m\varphi$ durch $4$ theilbar ist.

Wir schreiben diese Grösse so
\[
\begin{array}{l}
\phantom{+}\mathrm{P}mf+\mathrm{P}mf^{\prime}+\mathrm{P}mf^{\prime\prime}+\mathrm{P}mf^{\prime\prime\prime}+\text{u.\,s.\,w.}\\
-\mathrm{P}m\varphi-\mathrm{P}m\varphi^{\prime}-\mathrm{P}m\varphi^{\prime\prime}-\mathrm{P}m\varphi^{\prime\prime\prime}-\\
+\mathrm{P}m\varphi+\mathrm{P}m\varphi^{\prime}+\mathrm{P}m\varphi^{\prime\prime}+\mathrm{P}m\varphi^{\prime\prime\prime}+\\
-\Pi m\varphi-\Pi m\varphi^{\prime}-\Pi m\varphi^{\prime\prime}-\Pi m\varphi^{\prime\prime\prime}-
\end{array}
\]

Da der Voraussetzung nach $f$ und $\varphi$ congruent sind oder zusammengehören, so gilt dasselbe auch von $mf$ und $m\psi$ und man hat

\SourceLeaf{381}%
\[
\left.\begin{aligned}
f&\equiv i^{-\mathrm{P}\varphi}\varphi\\
i^{-\mathrm{P}mf}mf&\equiv i^{-\mathrm{P}m\varphi}m\varphi
\end{aligned}\right\}\ \text{mod. }\mu
\]
woraus leicht folgt $\mathrm{P}mf-\mathrm{P}m\varphi\equiv-\mathrm{P}\varphi\ (\text{mod. }4)$ und das Aggregat der beiden obersten Reihen $\equiv-\Sigma\mathrm{P}\varphi$. Da nun ferner $\mathrm{P}m\varphi-\Pi m\varphi\equiv\mathrm{P}(i^{-\Pi m\varphi}m\varphi)$ ist, $m\varphi\pdot i^{-\Pi m\varphi}$ zu $\kappa$ gehört und der Inbegriff \emph{aller} $m\varphi\pdot i^{-\Pi m\varphi}$ ohne Rücksicht auf die Ordnung mit allen $\varphi$ übereinkommt, so wird das Aggregat \emph{aller} $\mathrm{P}(m\varphi\pdot i^{-\Pi m\varphi})$ aequal sein dem Aggregat aller $\mathrm{P}\varphi$; folglich das Aggregat der dritten und vierten Reihe $\equiv\Sigma\mathrm{P}\varphi\ (\text{mod. }4)$, also das Aggregat aller vier Reihen $\equiv0\ (\text{mod. }4)$ W.\ Z.\ B.\ W.

Da also $\varepsilon$, unabhängig von der Wahl der Viertelsysteme blos von $m$ und $\mu$ abhängt, so werden wir $\varepsilon$ den Character der Zahl $m$ in Beziehung auf den Modulus $\mu$ nennen und mit $\text{Ch. }m\ (\text{mod. }\mu)$ bezeichnen. Man sieht leicht, dass dies nur eine Generalisirung derjenigen Definition ist, die (Art.\ $\ldots$) für den Fall, wo $\mu$ eine Primzahl ist, gegeben ist, oder sie unter sich begreift.

\Article{4}
Ich gehe jetzt zu \emph{bestimmten} Anordnungen der Viertelsysteme über, und werde den mit $m$ zu bezeichnenden Modulus $=ea+ebi$ setzen, so dass die positive ganze Zahl $e$ den grössten reellen Divisor, oder den grössten Divisor, welchen die beiden Bestandtheile von $m$ haben, bedeutet, oder $a,b$ Primzahlen unter sich. Das am einfachsten angeordnete Viertelsystem wird das sein, dessen Glieder $x+iy$ so beschaffen sind, dass $ax+by$ positiv und kleiner als $\frac12e(aa+bb)$, $ay-bx$ nicht negativ, und gleichfalls kleiner als $\frac12e(aa+bb)$ wird; die letztere Bedingung wird geflissentlich so ausgedrückt, dass auch die Fälle, wo $ay-bx=0$ wird, darunter begriffen sind. Man sieht leicht, dass solcher Fälle zusammen $\frac12(e-1)$ sein werden, nemlich

\[
\begin{array}{rlrl}
x&=a,&y&=b\\
x&=2a,&y&=2b\\
x&=3a,&y&=3b\\
\multicolumn{4}{c}{\text{u.\,s.\,w. bis}}\\
x&=\frac12(e-1)a,&y&=\frac12(e-1)b
\end{array}
\]
also gar keine, wenn die Bestandtheile von $m$ keinen gemeinschaftlichen Divisor %
\SourceLeaf{382}%
haben. Nennen wir dieses Viertelsystem $k$, und $k^{\prime},k^{\prime\prime},k^{\prime\prime\prime}$ diejenigen, welche entstehen, indem man die zu $k$ gehörigen Zahlen mit $i,-1,-i$ multiplicirt, oder man mag auch setzen
\[
k^{\prime}=m+ik,\quad k^{\prime\prime}=(1+i)m-k,\quad k^{\prime\prime\prime}=im-ik
\]

Auf diese Art erhält man folgende Regel, um zu beurtheilen, ob eine beliebige vorgegebene durch $m$ nicht theilbare ganze Zahl $x+iy$ congruent sei einem Gliede von $k,k^{\prime},k^{\prime\prime}$ oder $k^{\prime\prime\prime}$, nemlich indem man kann $2(ax+by)$ in die Form $Pe(aa+bb)+Q$, $2(ay-bx)$ in die Form $Re(aa+bb)+S$ bringen, so dass $P,Q,R,S$ ganze reelle Zahlen und zwar

\begin{center}wenn $x+iy$ congruent ist einer Zahl aus\end{center}
\begingroup\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{l||l|l|l|l}
\text{so dass}&k&k^{\prime}&k^{\prime\prime}&k^{\prime\prime\prime}\\
P&\text{gerade}&\text{ungerade}&\text{ungerade}&\text{gerade}\\
R&\text{gerade}&\text{gerade}&\text{ungerade}&\text{ungerade}\\
Q&\text{positiv}&\text{positiv}&\text{positiv}&\text{nicht negativ}\\
e(aa+bb)-Q&\text{positiv}&\text{nicht negativ}&\text{positiv}&\text{positiv}\\
S&\text{nicht negativ}&\text{positiv}&\text{positiv}&\text{positiv}\\
e(aa+bb)-S&\text{positiv}&\text{positiv}&\text{nicht negativ}&\text{positiv}
\end{array}
\]
\endgroup

Man erleichtert sich die Uebersicht, wenn man die Fälle, wo keine der Zahlen $ax+by$, $ay-bx$ durch $e(aa+bb)$ theilbar ist, von den übrigen unterscheidet.

I. Im ersten Falle hat man für $P$ schlechthin die (algebraisch) kleinere der beiden ganzen Zahlen zu nehmen, zwischen welche (ausschliesslich) $\frac{2(ax+by)}{e(aa+bb)}$ fallen wird, und eben so für $R$ die kleinere der beiden, zwischen welche $\frac{2(ay-bx)}{e(aa+bb)}$ fällt.

II. Ist $ax+by$ durch $e(aa+bb)$ theilbar, so wird $ay-bx$ zwar durch $aa+bb$, nicht aber durch $e(aa+bb)$ theilbar sein (weil sonst $x+iy$ durch $ea+ebi$ theilbar sein würde). Ist nun $R$, d.\,i. die Zahl, welche zunächst kleiner ist als $\frac{2(ay-bx)}{e(aa+bb)}$, gerade, so wird $x+iy$ einer Zahl aus $k^{\prime}$ congruent sein nach dem Mod.\ $ea+ebi$, einer aus $k^{\prime\prime\prime}$ hingegen, wenn $R$ ungerade ist.

III. Ist $ay+bx$ durch $e(aa+bb)$ theilbar, nicht aber $ax+by$, so wird $x+iy$ einer Zahl aus $k$, oder aus $k^{\prime\prime}$ congruent sein, je nachdem die ganze Zahl, welche algebraisch zunächst kleiner ist als $\frac{2(ax+by)}{e(aa+bb)}$, gerade oder ungerade ist.

\SourceLeaf{383}%
\Article{5}
Man leitet aus obigem ohne Mühe folgende Methode ab zur Bestimmung des Characters einer gegebenen ganzen Zahl $M=A+Bi$ in Beziehung auf den ungeraden sie nicht messenden Modulus $m=ea+ebi$.

Zur Abkürzung bedienen wir uns folgender Bezeichnung. Wenn $p$ irgend eine gebrochene reelle Zahl vorstellt, soll durch $[p]$ diejenige ganze Zahl bezeichnet werden, die zugleich $p-[p]$ und $1+[p]-p$ positiv macht. Bei dieser Definition ist also die Anwendung der Bezeichnung auf ganze Zahlen ausgeschlossen. Fasste man die Definition so, dass weder $p-[p]$ noch $1+[p]-p$ negativ sein soll, so würde das Zeichen $[p]$ für den Fall, wo $p$ ganze Zahl ist, zweideutig sein. Man könnte auch, wie in einer früheren Abhandlung geschehen ist, die Bedingung so stellen, dass $1+[p]-p$ positiv und $p-[p]$ nur nicht negativ sein soll. Für unsern Zweck ist es etwas bequemer, sich an die erste Begriffsbestimmung zu halten.

Das Viertelsystem $k$ bilden hienach alle ganzen Zahlen $f$, wofür wenn man $\frac{2f}{m}=\xi+\eta i$ setzt, $\xi$ zwischen $0$ und $1$ ausschliesslich, $\eta$ zwischen $0$ und $1$, die $0$ eingeschlossen liegt, oder
\[
\begin{array}{lll}
&[\xi]=0,&[\eta]=0\\
\text{oder}&[\xi]=0,&\eta=0
\end{array}
\]

Setzt man nun für jedes $f$, $\frac{2fM}{m}=\xi+i\eta$ und nimmt
\begingroup\small\setlength{\arraycolsep}{2pt}
\[
\begin{array}{rl}
\Psi f=0&\text{wenn zugleich }[\xi]\text{ gerade und entweder }[\eta]\text{ gerade oder }\eta\text{ ganz}\\
1&[\eta]\text{ gerade und entweder }[\xi]\text{ ungerade oder }\xi\text{ ganz}\\
2&[\xi]\text{ ungerade und entweder }[\eta]\text{ ungerade oder }\eta\text{ ganz}\\
3&[\eta]\text{ ungerade und entweder }[\xi]\text{ gerade oder }\xi\text{ ganz}
\end{array}
\]
\endgroup

tabellarisch so
\[
\begin{array}{l|c|c|c}
&[\eta]\text{ gerade}&[\eta]\text{ ungerade}&\eta\text{ ganz}\\\hline
[\xi]\text{ gerade}&0&3&0\\
\relax[\xi]\text{ ungerade}&1&2&2\\
\xi\text{ ganz}&1&3&-\ \pdot
\end{array}
\]
was man durch $\nabla(\xi+i\eta)$ bezeichnen mag, so wird der gesuchte Character der Zahl $M$ in Beziehung auf den Modulus $m$ aequal dem kleinsten Reste von $\Sigma\Psi f$ nach dem Modulus $4$.

\SourceLeaf{384}%
\Article{6}
Die im vorhergehender Art.\ gegebene Vorschrift ist allgemein: für den Fall, wo $M$ ungerade ist, werden wir ihr aber eine andere Gestalt geben. Wir werden zugleich annehmen, dass die reellen Theile von $m$ und $M$ ungerade, also die imaginären gerade sind.

Wir lassen jeder zu dem Viertelsysteme $k$ gehörenden Zahl $f$ eine andere $g$ correspondiren, die aus $f$ auf folgende Art abgeleitet wird. Indem man $\frac{2f}{m}=\xi+i\eta$ setzt, unterscheidet man vier Fälle
\[
\begin{array}{ll}
\mathrm{I.}&\text{Wenn }[2\xi]=0\text{ und entweder }[2\eta]=0\text{ oder }\eta=0\\
\mathrm{II.}&\text{Wenn }[2\xi]=1\text{ und entweder }[2\eta]=0\text{ oder }\eta=0\\
\mathrm{III.}&\text{Wenn }[2\xi]=0\text{ und }[2\eta]=1\\
\mathrm{IV.}&\text{Wenn }[2\xi]=1\text{ und }[2\eta]=1
\end{array}
\]
Im ersten Falle wird man $g=2f$, im zweiten $g=im-2if$, im dritten $g=m+2if$, im vierten $g=(1+i)m-2f$ setzen. Man sieht leicht, dass der Inbegriff aller $g$ ein vollständiges Viertelsystem $l$ bildet; ihre Charakteristik ist, dass zugleich, wenn man $\frac gm=\xi+i\eta$ setzt

\[
\begin{array}{llll}
\text{entweder}&[\xi]=0,&[\eta]=0&\\
\text{oder}&\eta=0,&[\xi]=0&\text{und }g\text{ durch }1+i\text{ theilbar}\\
\text{oder}&\xi=0,&[\eta]=0&\text{und }g\text{ durch }1+i\text{ nicht theilbar}
\end{array}
\]
Daraus folgt, dass $l$ sich von $k$ nur dadurch unterscheidet, dass diejenigen Zahlen in $k$, für welche $\eta=0$, und die durch $1+i$ untheilbar sind, nemlich
\[
\begin{aligned}
&a+bi,\quad3(a+bi),\quad5(a+bi)\ldots\frac{e-3}{2}(a+bi)\\
&\text{oder bis }\frac{e-1}{2}(a+bi)
\end{aligned}
\]
je nachdem $e$ von der Form $4n+1$ oder $4n+3$, in $l$ fehlen und dagegen in letzterm Complex die Producte jener Zahlen in $i$ auftreten. Zugleich sieht man, dass für $e=1$, d.\,i. wenn $m$ durch keine reelle ganze Zahl theilbar ist, $k$ und $l$ ganz gleich sind.

Es kommt nun darauf an, $\Psi f$ unmittelbar aus dem dem $f$ entsprechenden $g$ abzuleiten. Das Resultat ist, dass für obige $4$ Fälle
\[
\begin{aligned}
\mathrm{I.}\quad&\Psi f=\nabla\frac{gM}{m}\\
\mathrm{II.}\quad&\Psi f=\left\{\begin{array}{ll}
-\nabla\frac{gM}{m}&\begin{gathered}\text{wenn weder reeller noch imaginärer Th.}\\\text{ von }\frac{gM}{m}\text{ ganz}\end{gathered}\\
1-\nabla\frac{gM}{m}&\text{wenn einer von beiden ganz}
\end{array}\right.
\end{aligned}
\]
III. wie II.\quad IV. wie I.
\BookRule{.3\textwidth}

\SourceLeaf{385}%
\par\bigskip\Needspace{8\baselineskip}
\pdfbookmark[1]{Bemerkungen zur Theorie der biquadratischen Reste}{orig-nachlass-biquadratic-bemerkungen}
\begin{center}\large\scshape Bemerkungen.\end{center}
\BookRule{.2\textwidth}
Die Bruchstücke, die hier im Druck mit I und II bezeichnet sind, gehören nach dem Orte zu urtheilen, den die betreffenden Handschriften in einem Notizbuche einnehmen, dem Jahre $1811$ oder der zunächst folgenden Zeit an. Von den vorangehenden Versuchen, den Beweis des Fundamentaltheorems für biquadratische Reste nach den hier für den Rest $1+i$ angewandten Methoden durchzuführen, ist eine Aufzeichnung vorhanden, welche den speciellen Fall des Restes $1+2i$ erledigt und von derjenigen Bestimmung des biquadratischen Characters ausgeht, die man als Note dem Art.\ $6$ des Bruchstücks III beigefügt hat. Im übrigen lassen sich die historischen Angaben, die \textsc{Gauss} in den Anzeigen seiner arithmetischen Abhandlungen veröffentlicht hat, mit Hülfe des Nachlasses dahin ergänzen, dass die in den Artt.\ $15$ bis $20$ der \emph{Theoria residuorum biquadrat.} aufgenommenen Lehrsätze schon vor der Ausarbeitung der \emph{Theoria motus corporum coel.} niedergeschrieben sind. Die in den Anzeigen erwähnten Untersuchungen über cubische Reste werden wohl nicht zur Ausarbeitung gelangt sein; aufgezeichnet finden sich davon die mit den Hülfsmitteln, welche die Abhandlung \emph{Disquisitionum circa aequationes puras ulterior evolutio} bietet, durchgeführten Beweise der Reciprocitätssätze für zwei Primzahlen, von denen die eine reell ist.

Die Bruchstücke III bis VI bilden in der Handschrift besondere Hefte und für die drei ersten derselben weist die Form der Schriftzüge auf eine Zeit, die der für die Bruchstücke I und II nicht fern liegt, während für das letzte, Nr.\ VI, ein bedeutend späterer Zeitpunkt angenommen werden muss.

\par\medskip
[I.] Art.\ $10$. Die Bestimmung der Anzahl der Ganzenpunkte in $(z,z^{\prime},z^{\prime}+\zeta,z+\zeta)$ ergiebt sich aus dem Satze: bedeuten $a$ und $b$ relative Primzahlen, so geht die von $\xi+\eta i$ nach $\xi+\eta i+a+bi$ gezogene Gerade durch Einen Ganzenpunkt, wenn der imaginäre Theil von $(\xi+\eta i)\pdot(-a+bi)$ eine ganze Zahl ist.

\SourceLeaf{386}%
[I.] Art.\ $17$. Die erste Umformung des letzten $S$ in dem Ausdrucke für $\Delta S$ erhält man, wenn man das betreffende Flächenstück in solche drei Theile zerlegt, dass jenes $S$ in
\[
\begin{aligned}
&S\bigl(\tfrac12m+\tfrac12-\tfrac12i,\ (\tfrac12+\tfrac12i)m,\\
&\qquad(\tfrac12+\tfrac12i)m+i,\ \tfrac12m+\tfrac12+\tfrac12i_{(+)}\bigr)\\
&-S\bigl(\tfrac12m,\ \tfrac12m+\tfrac12+\tfrac12i_{(+)},\ \tfrac12m+\tfrac12-\tfrac12i\bigr)\\
&-S\bigl((\tfrac12+\tfrac12i)m,\ \tfrac12m,\ \tfrac12m+\tfrac12-\tfrac12i\bigr)
\end{aligned}
\]
übergeht, und wenn man dann die Ganzepunkte in dem ersten Flächentheile mit Hülfe des Satzes in Art.\ $10$ auszählt und ferner berücksichtigt, dass in dem zweiten Flächentheile sich kein Ganzepunkt befindet.

Die zweite Umformung erhält man, wenn man die den Eckpunkten des dritten Flächentheils entsprechenden Grössen mit $i$ multiplicirt und um die ganze Zahl $(1-i)\frac{m-1}{2}$ vermehrt, endlich die dritte Umformung, wenn man mit der zuletzt entstandenen Figur nach Vorschrift des Art.\ $16$ diejenige vergleicht, die gegen jene die Ortsverschiedenheit $\frac{-1}{1+i}$ hat.

[I.] Art.\ $[18.]$ Eine Erläuterung zum ersten Schema findet man in dem später niedergeschriebenen hier mit [II.] bezeichneten Bruchstücke Art.\ $1$ bis $6$.

[I.] Art.\ $[18.]\ (2.)$ Die geometrische Deutung ergiebt mit Zuhülfenahme der beiden Systeme von Ganzepunkten
\[
[-2iQ-\tfrac12,\tfrac12,iQ]=[-2iQ+\tfrac12,\tfrac12,iQ]=\mathrm{IV}^{*}
\]
und
\[
-[-2iQ+\tfrac12i,-\tfrac12i,iQ]=-[-2iQ-\tfrac12i,-\tfrac12i,iQ]=\mathrm{X}^{*}
\]
die Gleichungen
\[
\begin{aligned}
\mathrm{IV}-\mathrm{IV}^{*}+[-2iQ,\tfrac12i,-\tfrac12]
&=-\mathrm{X}+\mathrm{X}^{*}+[-iQ,\tfrac12i,-\tfrac12]\\
\mathrm{XIII}+\mathrm{IV}^{*}&=[-2iQ,1,iQ]=-I(-2iQ)+I(-iQ)\\
\mathrm{V}+\mathrm{X}^{*}&=-[-2iQ,-i,iQ]=R(-2iQ)-R(-iQ)
\end{aligned}
\]
wenn allgemein $Rx$ und $Ix$ die grössten Ganzen des reellen Theils und des Coëfficienten des imaginären Theils von $x$ bedeuten.

$[-2iQ,\tfrac12i,-\tfrac12]$ ist aber die Anzahl der Ganzepunkte in dem Quadrate, dessen Mittelpunkt sich in $-2iQ-\tfrac14+\tfrac14i$ befindet und zwischen dessen Endpunkten die Ortsunterschiede $\tfrac12$ und $\tfrac12i$ Statt haben.

$[-iQ,\tfrac12i,-\tfrac12]$ oder $[-2iQ,-\tfrac12i,\tfrac12]$ ist die Anzahl der Ganzepunkte in einem gleichen Quadrate mit dem Mittelpunkte $-2iQ+\tfrac14-\tfrac14i$.

[I.] Art.\ $[18.]\ (3.)$ Mit Zuhülfenahme der Ganzepunkte $[0,\tfrac12i,-iQ]=-[-\tfrac12i,-\tfrac12i,-iQ]=\mathrm{I}^{*}$ erhält man

\SourceLeaf{387}%
\[
\begin{aligned}
\mathrm{VII}-\mathrm{XII}&=\mathrm{I}-\mathrm{I}^{*}+[-iQ,\tfrac12,\tfrac12i]-[0,\tfrac12,\tfrac12i]\\
&=\mathrm{I}-\mathrm{I}^{*}+[-2iQ,\tfrac12,\tfrac12i]\\
\mathrm{II}-\mathrm{I}^{*}&=[0,-i,-iQ]=-R0+R(-iQ)\\
\mathrm{IX}-\mathrm{I}&=[0,-1,-iQ]=I0-I(-iQ)\\
\mathrm{VI}-\mathrm{XII}&=-[\tfrac12i,-1,-iQ]=-I(\tfrac12i)+I(-iQ+\tfrac12i)\\
\mathrm{VIII}-\mathrm{XIV}&=-[\tfrac12,-1-i,\tfrac12im_{(-)}]=\frac{a-1}{2}+\frac b2
\end{aligned}
\]

[II.] Art.\ $10$. Es ist
\[
\begin{aligned}
\Upsilon P^{\prime}&\equiv-\Upsilon(-iP^{\prime}+\tfrac12im),\\
\Upsilon P^{\prime\prime}&\equiv-1-\Upsilon(P^{\prime\prime}-\tfrac12im),\\
\Upsilon P^{\prime\prime\prime}&\equiv1+\Upsilon(-iP^{\prime\prime\prime})\ (\text{mod. }4)
\end{aligned}
\]
und $-iP^{\prime}+\tfrac12im$, $P^{\prime\prime}-\tfrac12im$ sind die um $\tfrac12i$ vermehrten Ganzepunkte resp.\ in I, VI.

[III.] Art.\ $6$. Die in der Note angegebenen Regeln für die Bestimmung des $\mathrm{Dec.}\frac Mm$ habe ich der vorliegenden Abhandlung aus einem andern Orte der Handschriften beigefügt. Die erste dieser beiden Regeln, die wie leicht zu sehen mit der zweiten übereinstimmt, folgt aus der des Art.\ $6$, weil
\[
\begin{gathered}
k\equiv f\pdot i^{-n}\ (\text{mod. }m),\quad n=\Theta\frac{2fM}{m},\quad p=mm^{\prime},\\
\left[\frac{2km^{\prime}}p\right]^2\equiv\Theta\frac{2km^{\prime}}p\ (\text{mod. }2+2i)
\end{gathered}
\]
ist.

[III.] Art.\ $8$ enthält in der Handschrift ein Beispiel zu Art.\ $7$, nemlich die Bestimmung des Decidenten von $-1+2i$ für den Modulus $-11+4i$.

[III.] Art.\ $10$. In Bezug auf die Bemerkung ‘anders auszudrücken’ kann man Art.\ $3$ des folgenden Bruchstücks [IV] vergleichen.

[IV.] Die Art.\ $1$. $2$. $4$ enthalten in der Handschrift ausser dem hier Abgedruckten noch die Anwendung auf die beiden Beispiele für $m=5+8i$, $M=9+4i$ und für $m=9+4i$, $M=5+8i$.

[V.] Art.\ $[7.]$ Es bezeichnet hier $\mathrm{Dec.}\frac mM$ wie in Art.\ $1$ des vorhergehenden Bruchstücks [IV] den Werth von
\[
\Sigma(-1)^X\Sigma(-1)^Y\mathrm{Int.}\,p
\]
worin die Summation über alle ganze Zahlen $X$ und $Y$ auszudehnen ist, für welche die zugehörigen $\xi$ und $\eta$ innerhalb der Grenzen $0$ und $\tfrac12$ liegen.

Die Formeln für den Decidenten in Art.\ $7$ und $15$ sind nach der Angabe des Textes auf zwei be%
\SourceLeaf{388}%
sondern Wegen gefunden, um aber diese Erläuterungen nicht zu sehr auszudehnen, werden sie hier aus einer gemeinsamen Quelle abgeleitet.

Indem $X$ irgend einen bestimmten ganzzahligen Werth annimmt, sei $Y^{*}$ das kleinere, $Y^{**}$ das grössere der beiden $Y$, welche den Grenzwerthen von $\xi$, $\eta$ entsprechen. Die zu $Y^{*}$ und $Y^{**}$ zugehörigen Werthe von $p$ seien $p^{*}$ und $p^{**}$, die ebenso wie $Y^{*}$ und $Y^{**}$ einander nicht gleich werden können, weil die Summe $\Sigma$ sich nicht über die Grenzwerthe von $\xi$ und $\eta$ erstreckt.

Führt man auf dieselbe Weise wie in den beiden vorhergehenden Aufsätzen [III] und [IV] die Summation über alle bei demselben $X$ Statt habenden Werthe von $Y$ aus, setzt dabei für die Anzahl der zwischen $Y^{\prime}$ und $Y^{\prime\prime}$ liegenden ungeraden Zahlen $[\tfrac12Y^{\prime\prime}-\tfrac12]-[\tfrac12Y^{\prime}-\tfrac12]$ und fügt die Intensoren, die sich auf die Grenzen $\xi=0$ und $=\tfrac12$ beziehen, zwei Mal aber mit entgegengesetzten Zeichen hinzu, so erhält man für $\Sigma(-1)^Y\mathrm{Int.}\,p$ den aus sieben Theilen bestehenden Ausdruck
\[
\begin{gathered}
-\Sigma[-\mathrm{Int.}(p-\mu\omega i)+\mathrm{Int.}(p+\mu\omega i)]\\
\text{worin alle }p\text{ aufzunehmen, für welche }[Y]\text{ gerade,}\\
x\text{ oder }y\text{ ganz, incl. }\xi=0\text{ und }\tfrac12,\quad
\text{excl. }\eta=0\text{ und }\tfrac12
\end{gathered}
\]
\[
\left.\begin{aligned}
&-\mathrm{Int.}(p^{*}-\mu\omega i)\text{ wenn }[Y^{*}]\text{ gerade}\\
&+\mathrm{Int.}(p^{**}+\mu\omega i)\text{ wenn }[Y^{**}]\text{ gerade}
\end{aligned}\right\}\ \xi=0\text{ oder }\tfrac12,\quad0<\eta<\tfrac12
\]
\[
\left.\begin{aligned}
&-\mathrm{Int.}(p^{*}+\mu\omega i)\text{ wenn }[Y^{*}]\text{ gerade}\\
&+\mathrm{Int.}(p^{**}-\mu\omega i)\text{ wenn }[Y^{**}]\text{ gerade}
\end{aligned}\right\}\ 0<\xi<\tfrac12,\quad\eta=0\text{ oder }\tfrac12
\]
\[
\left.\begin{aligned}
&-\mathrm{Int.}(p^{*}+\mu\omega i)\text{ wenn }[Y^{*}]\text{ gerade}\\
&+\mathrm{Int.}(p^{**}-\mu\omega i)\text{ wenn }[Y^{**}-\omega]\text{ gerade}
\end{aligned}\right\}\ \xi=0\text{ oder }\tfrac12,\quad\eta=0\text{ oder }\tfrac12
\]
welcher mit $(-1)^X$ multiplicirt und über alle ganzzahligen $X$ summirt den Decidenten $\frac mM$ ergiebt.

Aus dem ersten Theil des Ausdrucks entsteht auf diese Weise von den nach Art.\ $2$ Vorschrift I gebildeten $\varepsilon$
\[
\begin{aligned}
&\Sigma\varepsilon\text{ wo }X\text{ ganz, }[Y]\text{ gerade}\\
&-\Sigma\varepsilon\text{ wo ausserdem }y\text{ ganz, }[x]\text{ gerade}
\end{aligned}
\]
Für die folgenden Theile kann
\[
\left.\begin{aligned}
&-(B)\mathrm{Int.}(p-B\mu\omega i)\text{ wenn }\xi=0\\
&+(B)\mathrm{Int.}(p+B\mu\omega i)\text{ wenn }\xi=\tfrac12
\end{aligned}\right\}\ X\text{ ganz, }[Y]\text{ gerade, }0<\eta<\tfrac12
\]
\[
\left.\begin{aligned}
&-(A)\mathrm{Int.}(p+A\mu\omega i)\text{ wenn }\eta=0\\
&+(A)\mathrm{Int.}(p-A\mu\omega i)\text{ wenn }\eta=\tfrac12
\end{aligned}\right\}\ X\text{ ganz, }[Y]\text{ gerade, }0<\xi<\tfrac12
\]
\[
\begin{gathered}
-\tfrac12[(A^{\prime})+(B^{\prime})]\mathrm{Int.}(p+A^{\prime}\mu\omega i)\\
\text{wenn }X\text{ ganz, }[Y+A^{\prime}\omega]\text{ gerade, }\xi\text{ und }\eta=0\text{ oder }\tfrac12
\end{gathered}
\]
gesetzt werden, worin $A^{\prime}=+A$ oder $-A$ ist, wenn $\eta=0$ oder $\tfrac12$, $B^{\prime}=+B$ oder $-B$, wenn $\xi=0$ oder $\tfrac12$, und worin z.\ B.\ $(A):+1$ oder $-1$ bezeichnet, jenachdem $A$ positiv oder negativ ist.

Multiplicirt man mit $(-1)^X$, führt die Summation über $X$ aus, lässt dabei in diesen Ausdrücken u.\ zwar im
\[
\begin{aligned}
\text{ersten}\quad&p-B\mu\omega i,\ P-BD\omega i,\ \pi-AB\omega i-BB\omega,\ X,\ [Y]\\
&\text{bez. in }ip,\ iP,\ i\pi,\ -Y,\ [X]\\[3pt]
\text{zweiten}\quad&p+B\mu\omega i,\ P+BD\omega i,\ \pi+AB\omega i+BB\omega,\ X,\ [Y]\\
&\dotstwo\quad p,\ P,\ \pi\quad X,\ [Y]\\[3pt]
\text{dritten}\quad&p+A\mu\omega i,\ P+AD\omega i,\ \pi+AA\omega i+AB\omega,\ X,\ [Y]\\
&\dotstwo\quad p,\ P,\ \pi\quad X,\ [Y]\\[3pt]
\text{vierten}\quad&p-A\mu\omega i,\ P-AD\omega i,\ \pi-AA\omega i-AB\omega,\ X,\ [Y]\\
&\dotstwo\text{ in }im-ip,\ iM-iP,\ i-i\pi,\ Y-B,\ A-1-[X]
\end{aligned}
\]

\SourceLeaf{389}%
übergehen und bezeichnet das aus dem fünften Ausdruck sich ergebende Resultat mit $Q_1$, so entsteht
\[
\begin{aligned}
&-\Sigma(-1)^Y(B)\mathrm{Int.}\,ip,\\
&\qquad\text{wo }Y\text{ ganz, }[X]\text{ gerade, }\eta=\omega,\ 0<\xi<\tfrac12\\
&+\Sigma(-1)^X(B)\mathrm{Int.}\,p,\\
&\qquad\text{wo }X\text{ ganz, }[Y]\text{ gerade, }\xi=\tfrac12+\omega,\ 0<\eta<\tfrac12\\
&-\Sigma(-1)^X(A)\mathrm{Int.}\,p,\\
&\qquad\text{wo }X\text{ ganz, }[Y]\text{ gerade, }\eta=\omega,\ 0<\xi<\tfrac12\\
&+\Sigma(-1)^Y(A)\mathrm{Int.}(im-ip),\\
&\qquad\text{wo }Y\text{ ganz, }[X]\text{ gerade, }\xi=\tfrac12+\omega,\ 0<\eta<\tfrac12\\
&+Q_1
\end{aligned}
\]

Die Untersuchung der einzelnen Fälle lässt erkennen, dass unter der Voraussetzung $M\equiv1\ (\text{mod. }2+2i)$
\[
\begin{aligned}
Q_1={}&-\mathrm{Int.}\,\mu\omega i\text{ ist, wenn }M\text{ im }1.\text{ Quadranten liegt}\\
&-\mathrm{Int.}(\tfrac12mi+\mu\omega i),\quad\text{wenn }M\text{ im }2.\text{ Quadr. und }\frac{M-1}{2}\text{ gerade}\\
&+\mathrm{Int.}(\tfrac12mi-\mu\omega i),\quad\text{wenn }M\text{ im }4.\text{ Quadr. und }\frac{M-1}{2}\text{ gerade}
\end{aligned}
\]
indem man eine complexe Zahl gerade oder ungerade nennt, je nachdem sie durch $2$ theilbar ist oder nicht.

Hiernach wird also bei Anwendung der in den Vorschriften II und IV bestimmten $\varepsilon$
\[
\begin{aligned}
\mathrm{Dec.}\frac mM={}&\mathrm{I},& &\Sigma\varepsilon,\ \text{wo }X\text{ ganz, }[Y]\text{ gerade}\\
&&&-4\Sigma\varepsilon,\ \text{wo noch }y\text{ ganz, }[x]\text{ gerade}\\
&\mathrm{II},&&-\Sigma\varepsilon\mathrm{Int.}\,ip,\ \text{wo }Y\text{ ganz, }[X]\text{ gerade}\\
&\mathrm{IV},&&+\Sigma\varepsilon\mathrm{Int.}\,p,\ \text{wo }X\text{ ganz, }[Y]\text{ gerade}\\
&\mathrm{II},&&+\Sigma\varepsilon\mathrm{Int.}\,p,\ \text{wo }X\text{ ganz, }[Y]\text{ gerade}\\
&\mathrm{IV},&&+\Sigma\varepsilon\mathrm{Int.}(im-ip),\ \text{wo }Y\text{ ganz, }[X]\text{ gerade}\\
&&&+Q_1
\end{aligned}
\]

In einer andern Form erhält man den Ausdruck für den Decidenten, wenn man zuerst nach $X$ summirt und dabei die Anzahl der zwischen $X^{\prime}$ und $X^{\prime\prime}$ liegenden ungeraden Zahlen durch $[\tfrac12X^{\prime\prime}+\tfrac12]-[\tfrac12X^{\prime}+\tfrac12]$ darstellt, nemlich
\[
\begin{aligned}
\mathrm{Dec.}\frac mM={}&\mathrm{I},& &\Sigma\varepsilon,\ \text{wo }Y\text{ ganz, }[X]\text{ ungerade}\\
&&&-4\Sigma\varepsilon,\ \text{wo noch }y\text{ ganz, }[x]\text{ gerade}\\
&\mathrm{II},&&-\Sigma\varepsilon\mathrm{Int.}\,ip,\ \text{wo }X\text{ ganz, }[Y]\text{ gerade}\\
&\mathrm{IV},&&+\Sigma\varepsilon\mathrm{Int.}\,p,\ \text{wo }Y\text{ ganz, }[X]\text{ ungerade}\\
&\mathrm{II},&&+\Sigma\varepsilon\mathrm{Int.}\,p,\ \text{wo }Y\text{ ganz, }[X]\text{ ungerade}\\
&\mathrm{IV},&&+\Sigma\varepsilon\mathrm{Int.}(im-ip),\ \text{wo }X\text{ ganz, }[Y]\text{ ungerade}\\
&&&+Q_2
\end{aligned}
\]
\[
\begin{aligned}
Q_2={}&-\mathrm{Int.}(-\mu\omega),\quad\text{wenn }M\text{ im }2.\text{ Quadr.}\\
&+\mathrm{Int.}(\tfrac12m-\mu\omega),\quad\text{wenn }M\text{ im }1.\text{ Quadr. und }\frac{M-1}{2}\text{ ungerade}\\
&-\mathrm{Int.}(\tfrac12m+\mu\omega),\quad\text{wenn }M\text{ im }3.\text{ Quadr. und }\frac{M-1}{2}\text{ ungerade}
\end{aligned}
\]

\SourceLeaf{390}%
Führt man die Summation nach $Y$ zuerst aus, wählt aber die zweite so eben angewandte Art der Bestimmung der Anzahl der zwischen zwei Werthen liegenden ungeraden Zahlen, so wird
\[
\begin{aligned}
\mathrm{Dec.}\frac mM={}&\mathrm{I},& &\Sigma\varepsilon,\ \text{wo }X\text{ ganz, }[Y]\text{ ungerade}\\
&&&-4\Sigma\varepsilon,\ \text{wo noch }y\text{ ganz, }[x]\text{ gerade}\\
&\mathrm{II},&&-\Sigma\varepsilon\mathrm{Int.}\,ip,\ \text{wo }Y\text{ ganz, }[X]\text{ ungerade}\\
&\mathrm{IV},&&+\Sigma\varepsilon\mathrm{Int.}\,p,\ \text{wo }X\text{ ganz, }[Y]\text{ ungerade}\\
&\mathrm{II},&&+\Sigma\varepsilon\mathrm{Int.}\,p,\ \text{wo }X\text{ ganz, }[Y]\text{ ungerade}\\
&\mathrm{IV},&&+\Sigma\varepsilon\mathrm{Int.}(im-ip),\ \text{wo }Y\text{ ganz, }[X]\text{ ungerade}\\
&&&+Q_3
\end{aligned}
\]
\[
\begin{aligned}
Q_3={}&-\mathrm{Int.}(-\mu\omega i),\quad\text{wenn }M\text{ im }3.\text{ Quadr.}\\
&-\mathrm{Int.}(\tfrac12mi+\mu\omega i),\quad\text{wenn }M\text{ im }2.\text{ Quadr. und }\frac{M-1}{2}\text{ ungerade}\\
&+\mathrm{Int.}(\tfrac12mi-\mu\omega i),\quad\text{wenn }M\text{ im }4.\text{ Quadr. und }\frac{M-1}{2}\text{ ungerade}
\end{aligned}
\]

Summirt man zuerst noch $X$ und gebraucht dabei die erste Art der Darstellung der Anzahl der zwischen zwei Werthen liegenden ungeraden Zahlen, so erhält man die in [V.] Art.\ $15$ angegebene Form für den Decidenten, wo die Grösse $q$ auch durch folgende Gleichung definirt werden kann
\[
\begin{aligned}
q={}&-\mathrm{Int.}\,\mu\omega,\quad\text{wenn }M\text{ im }4.\text{ Quadr.}\\
&+\mathrm{Int.}(\tfrac12m-\mu\omega),\quad\text{wenn }M\text{ im }1.\text{ Quadr. und }\frac{M-1}{2}\text{ gerade}\\
&-\mathrm{Int.}(\tfrac12m+\mu\omega),\quad\text{wenn }M\text{ im }3.\text{ Quadr. und }\frac{M-1}{2}\text{ gerade}
\end{aligned}
\]

Die Vereinigung dieser vier Ausdrücke für den Decidenten bildet das in [V.] Art.\ $7$ aufgestellte Resultat, weil $\mathrm{Int.}\,ip-\mathrm{Int.}\,p$ gleich $3$ wird für $[x]$ gerade $[y]$ ungerade, sonst aber gleich $1$, ferner $\mathrm{Int.}(im-ip)+\mathrm{Int.}\,p$ gleich $0$ für $[x]$ gerade $[y]$ gerade, in den übrigen Fällen aber gleich $4$.

[V.] Art.\ $[7.]$ Die erste Tafel für das Beispiel giebt in der ersten Spalte die zu jedem ganzzahligen $P$ zugehörigen Werthe von $\frac{37\pdot P}{M}$ oder $37(\xi+\eta i)$, wenn $0<\xi<\tfrac12$, $0<\eta<\tfrac12$ ist, in der zweiten $\frac{37\pdot Pm}{M}$ oder $37\pdot p$, in der dritten die in $p$ enthaltene grösste ganze Zahl, in der vierten $\pm\mathrm{Int.}\,p$, wo das obere Zeichen gilt, wenn $P$ durch $1+i$ theilbar, das untere, wenn $P$ nicht durch $1+i$ theilbar ist.

[V.] Art.\ $[9.]$. $[12.]$ Die verbesserte Bezeichnungsweise der $\theta$ ist nur bei der zweiten und dritten Classe Artt.\ $9$. $10$ angedeutet, aber auch auf die erste und vierte Artt.\ $8$. $11$ auszudehnen. Hiernach wird ein $\theta^\lambda=T+Ui$ denjenigen Index $\lambda,=0,1,2$ oder $3$ haben, für welchen die durch die Gleichungen

\SourceLeaf{391}%
\[
\begin{aligned}
i^\lambda M&=\mathfrak A+\mathfrak B i,\quad i^{-\lambda}\mu=\rho+\sigma i\\
\sigma\varphi^{0}&=-\text{Coëff. Img }\theta^\lambda(a-bi)=+bT-aU\\
\sigma\Phi^{0}&=+\text{Coëff. Img }\theta^\lambda(\mathfrak A-\mathfrak B i)=-\mathfrak B T+\mathfrak A U
\end{aligned}
\]
bestimmten Grössen $\varphi^{0}$ und $\Phi^{0}$ zwischen $0$ und $\tfrac12$ liegen.

Um nach den Andeutungen in Art.\ $9$ $(3)$ zu beweisen, dass, wenn $T$, $U$ zwei ganze reelle Zahlen sind, welche die so eben aufgestellten Bedingungen erfüllen, $T+Ui$ sich auch in dem bei einer der vier Combinationen Artt.\ $8$. $11$. bestimmten Complexus $\theta^\lambda$ befindet, bezeichne man mit $\varphi^{\prime}$, $\Phi^{\prime}$ diejenigen ganzen complexen Zahlen, für welche die Gleichung
\[
T+Ui=\varphi^{\prime}i^\lambda M+\Phi^{\prime}m
\]
Statt hat und für welche eine der vier Grössen $\pm\frac{\varphi^{\prime}-\varphi^{0}}{m}$, $\pm i\frac{\varphi^{\prime}-\varphi^{0}}{m}$ so beschaffen, dass der reelle Theil und der Coëfficient des imaginären Theils zwischen $0$ und $\tfrac12$ liegen (\textit{Theoria residuorum biquadr. artt.}\ $45,46$). Die betreffende Grösse ist dann, wie man aus der Untersuchung der in den vier Combinationen enthaltenen sechzehn einzelnen Fälle leicht ersieht, $\frac pm$ und die ihr entsprechende Grösse unter $\pm\frac{\Phi^{\prime}-\Phi^{0}}{m}$, $\pm i\frac{\Phi^{\prime}-\Phi^{0}}{M}$ ist $\frac PM$, weil $\frac{\Phi^{\prime}-\Phi^{0}}{M}=-\frac{\varphi^{\prime}-\varphi^{0}}{m}i^\lambda$ wird.

Aus dieser Art der Darstellung der Grössen $\frac pm$ oder $\frac PM$ folgt auch, dass $\mathrm I,\ \Sigma\varepsilon$ von allen aus $\Theta+\Theta^{\prime}+\Theta^{\prime\prime}+\Theta^{\prime\prime\prime}$ besteht, worin $\Theta^\lambda$ die Summe derjenigen $\varepsilon$ bedeutet, die für jeden Ganzepunkt $\theta$ innerhalb des Parallelogramms $0,\ \tfrac12m,\ \tfrac12m+\tfrac12i^\lambda M,\ \tfrac12i^\lambda M,$
\begin{itemize}
\item[] $=+1$ zu setzen sind, wenn $\theta$ durch $1+i$ theilbar und $\text{Coëff. Imag. }\mu i^{-\lambda}$ positiv oder wenn keine Bedingung gilt, dagegen
\item[] $=-1$ wenn nur eine gilt.
\end{itemize}

[V.] Art.\ $13$. Die Bestimmung von $\Theta^\lambda$ kann entweder durch die oben für $\mathrm{Dec.}\frac mM$ angewandten vier verschiedenen Summationsarten oder, was im Wesentlichen dasselbe ist, nach den in [II.] Art.\ $11$ angedeuteten Methoden ausgeführt werden, bei welchen dann die vier Constructionen zu Grunde zu legen sind, die durch Verbindung der Punkte, deren $\theta$ ein Vielfaches von $1+i$ ist, resp.\ mit den Punkten $\theta+1$, $\theta+i$, $\theta-1$ und $\theta-i$ entstehen.

Lässt man in der Begrenzung des zuvor erwähnten Parallelogramms allen den Punkten ein $\theta$ entsprechen, für welche der reelle oder imaginäre Theil von $\theta$ eine ganze Zahl wird, bezeichnet mit $\theta^{0}$ die nächste durch $1+i$ theilbare Ganze bei $\theta$, mit $l$ die Ortsverschiebung von einem Punkte des geraden Begrenzungsstückes, das den Punkt $\theta$ enthält, bis zu irgend einem nachfolgenden Punkte derselben Geraden, also z.\ B.\ bei jenem Parallelogramm der Reihe nach die Grössen $m,\ Mi^\lambda,\ -m,\ -Mi^\lambda$, und setzt
\[
\varepsilon=\pm1\text{ mit dem Zeichen des imaginären Theils von }\frac l{\theta-\theta^{0}}
\]
so ergiebt die Vereinigung der auf die eine oder andere Weise erhaltenen vier Resultate $4\Theta^\lambda=-\Sigma\varepsilon$.

Die gesonderte Bestimmung der den Eckpunkten entsprechenden $\theta$ und $\varepsilon$ wird umgangen, wenn man dies Parallelogramm durch ein anderes ersetzt, dessen Begrenzungen den Begrenzungen des erstern
\SourceLeaf{392}%
unendlich nahe sind, und welches die beiden Punkte $0$ und $\tfrac12m+\tfrac12i^\lambda M$ nicht einschliesst. Die Begrenzung eines solchen Parallelogramms erhält man, wenn man sie an die positiven Seiten der Linien
\[
\begin{gathered}
0\dotsfour\tfrac12m,\quad\tfrac12m+\tfrac12i^\lambda M\dotsfour\tfrac12m,\\
\tfrac12m+\tfrac12i^\lambda M\dotsfour\tfrac12i^\lambda M,\quad 0\dotsfour\tfrac12i^\lambda M
\end{gathered}
\]
legt. Lässt man den vier so entstandenen Geraden der Reihe nach die unendlich kleinen positiven Grössen $\omega_1,\omega_2,\omega_3,\omega_4$ entsprechen, so kann man für die auf ihnen liegenden Punkte $\theta$
\[
\begin{aligned}
\theta&=p=m(\xi+\omega_1i),\\
-\theta i^\lambda+\tfrac12mi^\lambda+\tfrac12M&=P=M(\xi+\omega_2i),\\
-\theta+\tfrac12m+\tfrac12Mi^\lambda&=p=m(\xi+\omega_3i),\\
\theta i^{-\lambda}&=P=M(\xi+\omega_4i)\quad\text{wenn }\lambda\text{ gerade}
\end{aligned}
\]
\[
\begin{aligned}
\theta&=p=m(\xi+\omega_1i),\\
\theta i^{1-\lambda}-\tfrac12mi^{1-\lambda}+\tfrac12M&=P=M(\tfrac12+\omega_2+\eta i),\\
\theta i+\tfrac12m-\tfrac12Mi^{1+\lambda}&=p=m(\tfrac12+\omega_3+\eta i),\\
\theta i^{-\lambda}&=P=M(\xi+\omega_4i)\quad\text{wenn }\lambda\text{ ungerade}
\end{aligned}
\]
setzen, worin $\xi$ und $\eta$ auch theilweise zur Schliessung der Figur das Gebiet der reellen Werthe von $0$ bis $\tfrac12$ um unendlich kleine Grössen überschreiten.

Bezeichnen $G$, $g$, $H$, $h$ die Summen der resp.\ nach den Vorschriften II, III, IV, V (in Artt.\ $3$ bis $6$) gebildeten $\varepsilon$, und umfassen $G^{\prime}$ oder $G_{\prime}$ und $g^{\prime}$ oder $g_{\prime}$ diejenigen $\varepsilon$, welche für die beim zweiten Parallelogramm etwa auftretenden unendlich kleinen Werthe von $\xi$ Statt haben, im Uebrigen aber resp.\ nach den Vorschriften II und III gebildet sind, beziehen sich ferner $G^{\prime\prime}$ oder $G_{\prime\prime}$ und $g^{\prime\prime}$ oder $g_{\prime\prime}$ ebenso auf dieselben Vorschriften aber auf die unendlich kleinen Werthe von $\tfrac12-\xi$, und endlich $H^{\prime},h_{\prime},H^{\prime\prime},h_{\prime\prime}$ resp.\ auf die Vorschriften IV, V, IV, V und die unendlich kleinen Werthe resp.\ von $\tfrac12-\eta,\tfrac12-\eta,\eta,\eta$, so wird
\[
\begin{aligned}
4\Theta^\lambda={}&-(g+g^{\prime}+g^{\prime\prime})-i^\lambda(G+G^{\prime}+G^{\prime\prime})\\
&+i^\lambda(g+g_{\prime}+g_{\prime\prime})+(G+G_{\prime}+G_{\prime\prime})\quad\text{wenn }\lambda\text{ gerade}\\
4\Theta^\lambda={}&-(g+g^{\prime}+g^{\prime\prime})-i^{1-\lambda}(H+H^{\prime}+H^{\prime\prime})\\
&-i^{\lambda-1}(h+h_{\prime}+h_{\prime\prime})+(G+G_{\prime}+G_{\prime\prime})\quad\text{wenn }\lambda\text{ ungerade}
\end{aligned}
\]

Für denjenigen Eckpunkt $\theta$ des Parallelogramms, welcher dem Punkte $0$ zunächst liegt, bezeichne $\xi_1$ den zugehörigen Werth von dem $\xi$ der ersten Seite, $\xi_4$ den zugehörigen Werth von dem $\xi$ der vierten Seite, so dass
\[
\theta=m(\xi_1+\omega_1i)=i^\lambda M(\xi_4+\omega_4i)
\]
wird, dann ergiebt sich dasjenige $\xi$, welchem auf der ersten Seite oder deren Verlängerung ein Punkt $p$ mit dem reellen Theile gleich $0$ entspricht, aus der Gleichung
\[
(\mathrm{Real.}\,p=0),\quad\xi-\xi_1=\sigma a\mathfrak A\omega_1-\sigma\omega_4
\]
worin die positiven Factoren der unendlich kleinen positiven Grössen durch die Einheit ersetzt sind und $\sigma$, $\mathfrak A$ die durch
\[
\rho+\sigma i=i^{-\lambda}(\alpha+\beta i),\quad\mathfrak A+\mathfrak B i=i^\lambda(A+Bi)
\]
bestimmten reellen Grössen bedeuten. Dieser Punkt $p$ liegt auf der ersten Seite selbst, wenn $\xi-\xi_1$ positiv, also, indem man $\omega_1$ unendlich klein gegen $\omega_4$ annimmt, wenn $\sigma$ negativ ist. Der dem Punkte $p$ zunächst liegende Punkt $p^{0}$, dessen darstellende Zahl durch $1+i$ getheilt wird, ist der Punkt $0$, also hat
\SourceLeaf{393}%
$\mathrm{Imag.}\frac m{p-p^{0}}$ oder $\mathrm{Imag.}\frac1{\xi+\omega_1i}$ das Minuszeichen. Man erhält daher für $\mathrm{Real.}\,p=0$:
\[
\varepsilon=-1\text{ wenn }(\sigma)=-1,\quad\varepsilon=0\text{ wenn }(\sigma)=+1,\quad\text{d. i. }\varepsilon=-\tfrac12+\tfrac12(\sigma)
\]
und auf dieselbe Weise für $\mathrm{Imag.}\,p=0$
\[
\begin{gathered}
\xi-\xi_1=\sigma b\mathfrak B\omega_1-\sigma\omega_4,\quad\mathrm{Imag.}\frac m{p-p^{0}}=\mathrm{Imag.}\frac1{\xi+\omega_1i},\\
\varepsilon=-\tfrac12+\tfrac12(\sigma)\quad\text{also }g^{\prime}=-1+(\sigma)
\end{gathered}
\]

In Bezug auf die vierte Seite wird $P^{0}=0$, $\mathrm{Imag.}\frac M{P-P^{0}}=\mathrm{Imag.}\frac1{\xi+\omega_4i}$
\[
\begin{aligned}
&\text{also für }\mathrm{Real.}(i^\lambda P)=0;&&\xi-\xi_4=-\sigma a\mathfrak A\omega_4+\sigma\omega_1,\\
&&&\varepsilon=-\tfrac12+\tfrac12(\sigma a\mathfrak A)\\
&\text{und für }\mathrm{Imag.}(i^\lambda P)=0;&&\xi-\xi_4=-\sigma b\mathfrak B\omega_4+\sigma\omega_1,\\
&&&\varepsilon=-\tfrac12+\tfrac12(\sigma b\mathfrak B)
\end{aligned}
\]
demnach $G_{\prime}=-1+\tfrac12(\sigma a\mathfrak A)+\tfrac12(\sigma b\mathfrak B)$ oder, weil $\rho=a\mathfrak A+b\mathfrak B$ ist, $G_{\prime}=-1+\tfrac12(\rho\sigma)+\tfrac12(\rho\sigma ab\mathfrak A\mathfrak B)$

Der Theil $R_1^\lambda$ von $4\Theta^\lambda$, der aus dem unendlich nahe bei dem Punkte $0$ liegenden Stücke der Begrenzung entsteht, ist also
\[
R_1^\lambda=+G_{\prime}-g^{\prime}=-(\sigma)+\tfrac12(\rho\sigma)+\tfrac12(\rho\sigma ab\mathfrak A\mathfrak B)
\]

Durch ähnliche Betrachtungen findet man für die Theile $R_2^\lambda$, $R_3^\lambda$, $R_4^\lambda$, welche ebensolche Beziehungen resp.\ zu den Punkten $\tfrac12m,\tfrac12m+\tfrac12Mi^\lambda,\tfrac12Mi^\lambda$ haben, wie $R_1^\lambda$ zum Punkte $0$, bei geradem $\lambda$
\[
\begin{aligned}
R_2^\lambda&=-g^{\prime\prime}-i^\lambda G^{\prime\prime}=-\tfrac12(b)-\tfrac12(\mathfrak B),\\
R_3^\lambda&=-i^\lambda G^{\prime}+i^\lambda g_{\prime}=i^\lambda(\sigma)-\tfrac12i^\lambda(\rho\sigma)-\tfrac12i^\lambda(\rho\sigma ab\mathfrak A\mathfrak B)\\
R_4^\lambda&=+i^\lambda g_{\prime\prime}+G_{\prime\prime}=\tfrac12i^\lambda(b)+\tfrac12i^\lambda(\mathfrak B)
\end{aligned}
\]
bei ungeradem $\lambda$
\[
\begin{aligned}
R_2^\lambda&=-g^{\prime\prime}-i^{1-\lambda}H^{\prime\prime}=-\tfrac12(b)-\tfrac12(\mathfrak B),\\
R_3^\lambda&=-i^{1-\lambda}H^{\prime}-i^{\lambda-1}h_{\prime}=0,\\
R_4^\lambda&=-i^{\lambda-1}h_{\prime\prime}+G_{\prime\prime}=\tfrac12i^{\lambda+1}(a)+\tfrac12i^{\lambda+1}(\mathfrak A)
\end{aligned}
\]

[V.] Art.\ $[14.]$ Die Auswerthung der Summen von den nach Vorschrift III gebildeten $\varepsilon$ ergiebt sich aus der durch die Definition der $\varepsilon$ leicht zu verificirenden Gleichung
\[
\begin{aligned}
&\mathrm{III},\quad\Sigma\varepsilon\text{ von allen }-4\Sigma\varepsilon\text{ von denen, wo }y\text{ ganz, }[x]\text{ gerade}\\
&=\mathrm{III},\quad\Sigma[-\mathrm{Int.}(p-m\omega)+\mathrm{Int.}(p+m\omega)]
\end{aligned}
\]
worin $p$ alle Werthe annimmt, die den unter Vorschrift III angegebenen Bedingungen genügen. Diese Intensoren lassen sich nemlich mit Ausnahme der beiden dem kleinsten $(\xi^{*})$ und dem grössten zulässigen Werthe $(\xi^{**})$ von $\xi$ entsprechenden Intensoren, welche resp.\ gleich
\[
\begin{gathered}
-\mathrm{Int.}(p^{*}-m\omega)\text{ und }+\mathrm{Int.}(p^{**}+m\omega)\text{ oder}\\
-\mathrm{Int.}(\omega m)\text{ und }+\mathrm{Int.}(\tfrac12-\omega)m
\end{gathered}
\]
sind, immer zu je zweien $+\mathrm{Int.}(p^{\prime}+m\omega)$ und $-\mathrm{Int.}(p^{\prime\prime}-m\omega)$ so zusammen ordnen, dass zwischen $\xi^{\prime}$ und $\xi^{\prime\prime}$, welche den Grössen $p^{\prime}$ und $p^{\prime\prime}$ entsprechen, kein Werth von $\xi$ liegt, der den reellen oder imaginären Theil von $p$ zu einer ganzen Zahl macht, so dass also die zwei Intensoren sich stets gegenseitig annulliren.

\SourceLeaf{394}%
[V.] Art.\ $[15.]$ Es ist
\[
\begin{aligned}
\mathrm{II},\quad&+\Sigma\varepsilon\mathrm{Int.}\,ip\text{ wo }Y\text{ ganz }[X]\text{ gerade},\\
&-\Sigma\varepsilon\mathrm{Int.}\,ip\text{ wo }X\text{ ganz }[Y]\text{ ungerade}\\
={}&\Sigma[-\mathrm{Int.}\,i(p-m\omega)+\mathrm{Int.}\,i(p+m\omega)]\\
&\text{für diejenigen }p,\text{ für welche }x\text{ oder }y\text{ ganz, }[X]\text{ gerade}\\
&Y\text{ ungerade, }0<\xi<\tfrac12,\quad\eta=\omega\\
&+\mathrm{Int.}\,i(p^{*}-m\omega)\text{ wenn }[X^{*}]\text{ gerade }[Y^{*}]\text{ ungerade}\\
&-\mathrm{Int.}\,i(p^{**}+m\omega)\text{ wenn }[X^{**}]\text{ gerade }[Y^{**}]\text{ ungerade}
\end{aligned}
\]
wie man sich leicht überzeugt, wenn man auf der zweiten Seite der Gleichung die Summation nach dem in der vorhergehenden Note angewandten Verfahren über jedes so kleine Intervall von $\xi_{\prime}$ bis $\xi_{\prime\prime}$ ausführt, dass es zwischen $\xi_{\prime}$ und $\xi_{\prime\prime}$ kein $\xi$ gibt, welches in dem zugehörigen $P$ den reellen oder imaginären Theil zu einer ganzen Zahl macht. Die Anwendung der nach Vorschrift III gebildeten $\varepsilon$ lässt die zweite Seite dieser Gleichung die in Art.\ $15$. aufgestellte Form annehmen.

[V.] Art.\ $[15.]$ Die Verwandlung der Summen von den nach Vorschrift IV gebildeten $\lambda^{\prime}\varepsilon$ in die Summen der $\varepsilon$ aus V ergiebt sich durch eben solche Betrachtungen wie die in der letzten Note angewandten, wenn noch die Gleichung
\[
\begin{aligned}
&\mathrm V,\quad\Sigma\varepsilon\text{ von allen, }-4\Sigma\varepsilon\text{ wo }x\text{ ganz }[y]\text{ gerade},\\
&=+\mathrm{Int.}(\tfrac12im+m\omega)-\mathrm{Int.}(\tfrac12im+\tfrac12-\omega m)
\end{aligned}
\]
zu Hülfe gezogen wird, die der zuvor ermittelten Auswerthung der Summe von den $\varepsilon$ in Vorschrift III entspricht.

[V.] Art.\ $[17.]$ Bestimmt man die Hülfsgrössen $U$, $T$, $L$, $V$ durch die Gleichungen
\[
\begin{aligned}
U={}&1-2(B)-(AB)+(\alpha a)+(\beta b)+(\alpha b)-(\beta a)\\
&+(\alpha\beta ab)-(\alpha\beta abAB)\quad\text{oder}\\
U={}&(1+(A))(1-(B))(1-(a\beta)+(b\beta)+(\alpha\beta))
\end{aligned}
\]
\[
\begin{gathered}
\text{weil }(\alpha a)+(\beta b)=(A)+(A\alpha\beta ab),\\
(\alpha b)-(\beta a)=(B)-(B\alpha\beta ab)\text{ ist},
\end{gathered}
\]
\[
\begin{aligned}
T&=-2+(a)+(b)-(\beta)-2(B)-(\alpha ab)\quad\text{oder}\\
T&=-2+(a)+(b)-(\beta)-2(B)-(aA)+(bB)-(\beta AB)\\
L&=(1+(A))(1+(B))(1+(\beta))-(1-(A))(1-(B))(1-(\beta))\\
V&=(1+(A))(1-(B))(-2(a)+2(\beta)+(ab)+(\alpha\beta))\quad\text{oder}\\
V&=(1+(A))(1-(B))(-(a)+(b)+(\beta)+(ab)-(\beta ab)+(\alpha\beta))
\end{aligned}
\]
\[
\text{weil }(a)+(b)=(\beta)+(\beta ab)\text{ wenn }A\text{ positiv }B\text{ negativ}
\]
und bezeichnet mit $W^{\prime}$, $S^{\prime}$, $Q^{\prime}$ die Grössen, in welche die $W$, $S$, $Q$ des Ausdrucks für den $\mathrm{Dec.}\frac mM$ in Art.\ $14$. übergehen, wenn man darin $m$ mit $M$ also $\alpha+\beta i$ mit $\alpha-\beta i$ vertauscht, so wird

\SourceLeaf{395}%
\[
\begin{aligned}
2W^{\prime}&=-5(B)-(AB)\quad\text{wenn }\frac{M-1}{2}\text{ gerade}\\
2W^{\prime}&=-(B)-(AB)\quad\text{wenn }\frac{M-1}{2}\text{ ungerade}\\
2S^{\prime}&=-(\alpha\beta abAB)-(\beta)-(B)+(b)\\
2Q^{\prime}+2S^{\prime}+2W^{\prime}&=2T+U\quad\text{wenn }\frac{M-1}{2}\text{ gerade}\\
2Q^{\prime}+2S^{\prime}+2W^{\prime}&=-4+4(a)+U\quad\text{wenn }\frac{M-1}{2}\text{ ungerade}\\
8\psi&=8(q+r+s+w)-(2Q^{\prime}+2S^{\prime}+2W^{\prime})
\end{aligned}
\]

Ersetzt man hier $8(q+r+s+w)$ durch dessen in Art.\ $15$ aufgestellten Werth, bringt ihn aber unter die Form
\[
\begin{array}{lll}
2T+4L+V&\text{wenn }\dfrac{M-1}{2}\text{ gerade}&\dfrac{m-1}{2}\text{ gerade}\\[4pt]
2T-16+16(A)+V&\text{wenn }\dfrac{M-1}{2}\text{ gerade}&\dfrac{m-1}{2}\text{ ungerade}\\[4pt]
-4+4(a)+V&\text{wenn }\dfrac{M-1}{2}\text{ ungerade}&\dfrac{m-1}{2}\text{ gerade}\\[4pt]
-20+4(a)+V&\text{wenn }\dfrac{M-1}{2}\text{ ungerade}&\dfrac{m-1}{2}\text{ ungerade}
\end{array}
\]
und beachtet, dass
\[
V-U=-\tfrac12(1+(a))(1+(A))(1+(\alpha))(1-(b))(1-(B))(1-(\beta))
\]
ist, so erhält man für $\psi$ die in Art.\ $17$ angegebene Bestimmungsart.

[VI.] Art.\ $3$. Das unvollständige Citat kann auf Art.\ $4$ des Bruchstücks III bezogen werden.
\begin{flushright}\textsc{Schering.}\end{flushright}
\BookRule{.3\textwidth}

\SourceLeaf{396}%

\SourceLeaf{397}%
\clearpage
\GaussNewcommand{\BookRunningTitle}{Zur Theorie der complexen Zahlen}
\pdfbookmark[0]{Zur Theorie der complexen Zahlen}{orig-nachlass-complexe-zahlen}\hypertarget{orig-nachlass-complexe-zahlen}{}\zlabel{orig-nachlass-complexe-zahlen}
\begin{center}\Large ZUR THEORIE DER COMPLEXEN ZAHLEN.\end{center}
\BookRule{.15\textwidth}
\pdfbookmark[1]{I. Neue Theorie der Zerlegung der Cuben}{orig-nachlass-complexe-I}
\begin{center}[I.]\par\medskip\large NEUE THEORIE DER ZERLEGUNG DER CUBEN.\end{center}

I. Wir nehmen an, es gebe eine Auflösung der Gleichung $x^3+y^3+z^3=0$, nemlich $x=a,\ y=b,\ z=c$, wo $a,b,c$ keinen gemeinschaftlichen Divisor haben, folglich auch unter sich Primzahlen sind. Wir setzen
\[
\begin{aligned}
b+c&=\alpha\\
c+a&=\beta\\
a+b&=\gamma
\end{aligned}
\]
wo nothwendig auch $\alpha,\beta,\gamma$ unter sich Primzahlen sein werden. Hätten nemlich $\alpha$ und $\beta$ einen gemeinschaftlichen Divisor, so würde dieser auch $a^3$ und $b^3$ messen, es müssten daher auch $a$ und $b$ einen gemeinschaftlichen Divisor haben.

Wir werden nun haben
\[
(\beta+\gamma-\alpha)^3+(\gamma+\alpha-\beta)^3+(\alpha+\beta-\gamma)^3=0
\]
allein es ist identisch
\[
\begin{aligned}
&(\beta+\gamma-\alpha)^3+(\gamma+\alpha-\beta)^3+(\alpha+\beta-\gamma)^3\\
&=(\alpha+\beta+\gamma)^3-24\alpha\beta\gamma
\end{aligned}
\]
Es wird folglich
\[
(\alpha+\beta+\gamma)^3=24\alpha\beta\gamma
\]

\SourceLeaf{398}%
Sind $\alpha,\beta,\gamma$ reelle Zahlen, so wird $\alpha+\beta+\gamma$ durch $3$ theilbar sein, also $\alpha+\beta+\gamma)^3$ durch $27$, folglich $\alpha\beta\gamma$ durch $9$. Es muss daher eine der Zahlen $\alpha,\beta,\gamma$ z.\ B.\ $\gamma$ durch $9$ theilbar sein, also $c^3$ ebenfalls, folglich $c$ durch $3$.

Sind hingegen $\alpha,\beta,\gamma$ imaginäre Zahlen, so schliessen wir, dass $\alpha+\beta+\gamma$ durch $1-\varepsilon$, folglich $24\alpha\beta\gamma$ durch $(1-\varepsilon)^3$, mithin $\alpha\beta\gamma$ durch $1-\varepsilon$ theilbar sein müsse. Es ist also eine der Zahlen $\alpha,\beta,\gamma$ durch $1-\varepsilon$ theilbar und folglich auch eine der Zahlen $a,b,c$.

II. Wir haben allgemein die identische Gleichung
\[
\begin{aligned}
&(p+q+r)^3+(p+q\varepsilon+r\varepsilon\varepsilon)^8+(p+q\varepsilon\varepsilon+r\varepsilon)^3\\
&=27pqr+3(p+q+r)(p+q\varepsilon+r\varepsilon\varepsilon)(p+q\varepsilon\varepsilon+r\varepsilon)
\end{aligned}
\]
Ist folglich $p+q+r=0$, so wird
\[
(p+q\varepsilon+r\varepsilon\varepsilon)^3+(p+q\varepsilon\varepsilon+r\varepsilon)^3-27pqr=0
\]

Sind hier $p,q,r,$ selbst Cuben, nemlich resp.\ $=a^3,b^3,c^3$; d.\ i.\ existirt eine Auflösung der Gleichung $x^3+y^3+z^3=0$, so wird
\[
\begin{aligned}
a^3+b^3\varepsilon+c^3\varepsilon\varepsilon&=a^{\prime}\\
a^3+b^3\varepsilon\varepsilon+c^3\varepsilon&=b^{\prime}\\
-3abc&=c^{\prime}
\end{aligned}
\]
gesetzt, auch $a^{\prime3}+b^{\prime3}+c^{\prime3}=0$ werden. Aus dieser neuen Auflösung kann man auf gleiche Weise eine dritte ableiten u.\ s.\ w. Man überzeugt sich leicht, dass wenn die erste Auflösung in reellen Zahlen ist, auch die dritte eine solche sein wird.

Es ist noch zu bemerken, dass wenn $a,b,c$ keinen Factor gemein haben, dasselbe auch von $a^{\prime},b^{\prime},c^{\prime}$ gelten wird, den Factor $1-\varepsilon$ abgerechnet. Es ist nemlich
\[
\begin{aligned}
\frac{a^{\prime}}{1-\varepsilon}&=-\varepsilon\varepsilon a^3+\varepsilon b^3=a^2-\varepsilon c^3=-b^3+\varepsilon\varepsilon c^3\\
\frac{b^{\prime}}{1-\varepsilon}&=a^3-\varepsilon b^3=-\varepsilon\varepsilon a^3+\varepsilon c^3=\varepsilon\varepsilon b^3-c^3\\
\frac{c^{\prime}}{1-\varepsilon}&=(\varepsilon\varepsilon-1)abc
\end{aligned}
\]
Die beiden ersten Zahlen haben also weder mit $a$, noch mit $b$, noch mit $c$ einen Factor gemein, können auch nicht durch $1-\varepsilon$ theilbar sein, wenn nicht $a,b,c$
\SourceLeaf{399}%
zugleich durch $1-\varepsilon$ theilbar sind: daher haben jene auch keinen Factor mit der dritten gemein.

III. Aber auch der umgekehrte Weg wird offen stehen. Wir haben gesehen, dass eine der Grössen durch $1-\varepsilon$ theilbar ist: dies mag $c$ sein. Da man statt $a$ auch $a\varepsilon$ oder $a\varepsilon\varepsilon$ substituiren kann, und ebenso statt $b$ auch $b\varepsilon$ oder $b\varepsilon\varepsilon$, so dürfen wir voraussetzen, dass $a$ entweder $\equiv1$ oder $\equiv-1$ sein wird; wir werden das erstere voraussetzen, da im andern Fall $b\equiv1$ sein würde und nur mit $a$ vertauscht zu werden brauchte. Wir setzen demnach
\[
\begin{aligned}
a&=1+3\alpha\\
b&=-1+3\beta
\end{aligned}
\]
und
\[
\begin{aligned}
\frac{a\varepsilon+b\varepsilon\varepsilon}{\varepsilon-\varepsilon\varepsilon}&=1+(\varepsilon\varepsilon-\varepsilon)(\alpha\varepsilon+\beta\varepsilon\varepsilon)=A\\
\frac{a\varepsilon\varepsilon+b\varepsilon}{\varepsilon-\varepsilon\varepsilon}&=-1+(\varepsilon\varepsilon-\varepsilon)(\alpha\varepsilon\varepsilon+\beta\varepsilon)=B\\
\frac{a+b}{\varepsilon-\varepsilon\varepsilon}&=(\varepsilon\varepsilon-\varepsilon)(\alpha+\beta)=C
\end{aligned}
\]
wo $A+B+C=0$ wird, und $ABC=\frac{a^3+b^3}{(\varepsilon-\varepsilon\varepsilon)^3}=\left(\frac c{\varepsilon\varepsilon-\varepsilon}\right)^3$

Da hier
\[
\begin{aligned}
a&=-\varepsilon A+\varepsilon\varepsilon B\\
b&=\varepsilon\varepsilon A-\varepsilon B
\end{aligned}
\]
so können $A$ und $B$ keinen Factor gemein haben, weil ein solcher sonst auch gemeinschaftlicher Factor von $a$ und $b$ sein würde. Wegen $A+B+C=0$ kann folglich auch $C$ keinen Factor weder mit $A$ noch mit $B$ gemein haben. Hieraus folgt leicht, dass $A$ und $B$ und mithin auch $C$ Cuben sind. Denn $\left(\frac c{\varepsilon\varepsilon-\varepsilon}\right)^3$ wird durch $\varepsilon-\varepsilon\varepsilon$, folglich auch durch $(\varepsilon-\varepsilon\varepsilon)^3$ theilbar sein oder $\alpha+\beta$ durch $3$, daher wird $A\equiv1$, $B\equiv-1\ (\text{mod. }3)$.

Setzen wir nun
\[
\begin{aligned}
A&=a^{\prime3}\\
B&=b^{\prime3}\\
C&=c^{\prime3}
\end{aligned}
\]
so haben wir aus der Auflösung der Gleichung $x^3+y^3+z^3=0$

\SourceLeaf{400}%
\[
\begin{aligned}
x&=a\\
y&=b\\
z&=c
\end{aligned}
\]
eine andere abgeleitet
\[
\begin{aligned}
x&=a^{\prime}\\
y&=b^{\prime}\\
z&=c^{\prime}
\end{aligned}
\]
\[
\text{wo }a^{\prime3}b^{\prime3}c^{\prime3}=\frac{c^3}{(\varepsilon\varepsilon-\varepsilon)^3}
\]
wo folglich $c^{\prime}$ den Factor $1-\varepsilon$ einmal weniger enthalten wird, als $c$. Dies ist aber absurd, wenn $c$ nur durch eine bestimmte Potenz von $1-\varepsilon$ theilbar, d.\ i.\ wenn $c$ von $0$ verschieden ist. Denn durch Fortsetzung dieser Operationen würde man sonst am Ende auf eine Auflösung kommen, wo $z$ gar nicht durch $1-\varepsilon$ theilbar wäre gegen (I).
\BookRule{.3\textwidth}

Einen ähnlichen Weg kann man für die $5^{\mathrm{ten}}$ Potenzen nehmen. Ist nemlich $a^5+b^5+c^5=0$, so setzt man $b+c=\alpha,\ c+a=\beta,\ a+b=\gamma$, so wird
\[
\begin{aligned}
0&=(2a)^5+(2b)^5+(2c)^5\\
&=(\beta+\gamma-\alpha)^5+(\gamma+\alpha-\beta)^5+(\alpha+\beta-\gamma)^5\\
&=(\alpha+\beta+\gamma)^5-80\alpha\beta\gamma(\alpha\alpha+\beta\beta+\gamma\gamma)
\end{aligned}
\]

Es kann aber nicht $(\alpha+\beta+\gamma)^5=80\alpha\beta\gamma(\alpha\alpha+\beta\beta+\gamma\gamma)$ werden ohne dass eine der Zahlen $\alpha,\beta,\gamma$ durch $1-\varepsilon$ theilbar sei. Denn wären sie alle nicht theilbar, so müsste sowohl $\alpha+\beta+\gamma$ als $\alpha\alpha+\beta\beta+\gamma\gamma$ durch $1-\varepsilon$ theilbar sein, folglich auch $2(\alpha\alpha+\beta\beta+\gamma\gamma)+2(\alpha+\beta+\gamma)(\alpha+\beta-\gamma)=(2\alpha+\beta)^2+3\beta\beta$, was unmöglich ist.

Man kann dies auch so darstellen. Ist $a^5+b^5+c^5=0$, so wird
\[
\begin{aligned}
4(a+b+c)^5&=5(b+c)(c+a)(a+b)\\
&\qquad[(a+2b+3c)^2+3(a+c)^2-8(a+b+c)c]\\
&=5(b+c)(c+a)(a+b)\\
&\qquad[(b-c)^2+3(b+c)^2+4(a+b+c)a]
\end{aligned}
\]
\[
4(a+b+c)^5+5abc[(b-c)^2+3(b+c)^2]=5(a+b+c)\{\dotsfour\}
\]
Uebrigens würde der Beweis dem vorigen sehr ähnlich.

Versucht man aber denselben Gang bei den siebenten Potenzen, so gelingt es nicht zu beweisen, dass bei einer gegebenen Auflösung

\SourceLeaf{401}%
\[
a^7+b^7+c^7=0
\]
nothwendig eine der Grössen $a,b,c$ durch $7$ theilbar sein müsse. Es folgt nemlich nur
\[
\begin{aligned}
(\alpha+\beta+\gamma)^7={}&5\alpha\beta\gamma\{3(\alpha^4+\beta^4+\gamma^4)\\
&\qquad+10(\alpha\alpha\beta\beta+\alpha\alpha\gamma\gamma+\beta\beta\gamma\gamma)\}
\end{aligned}
\]
welches bestehen kann, ohne dass $\alpha,\beta,\gamma$ durch $1-\varepsilon$ theilbar wäre.

Hoffentlich wird sich indessen dies in Zukunft aus der Natur der Determinanten und der Einheitszahlen ableiten lassen.
\BookRule{.3\textwidth}

\pdfbookmark[1]{II. Bestimmung der nächsten ganzen Zahl}{orig-complexe-II}
\begin{center}[II.]\par\medskip
BESTIMMUNG DER NACHSTEN GANZEN ZAHL.
\end{center}
Es sei
\[
\begin{aligned}
\varepsilon^3&=1,\quad m=a+b\varepsilon+c\varepsilon\varepsilon\\
2a-b-c&=A+\alpha\\
2b-c-a&=B+\beta\\
2c-a-b&=C+\gamma
\end{aligned}
\]
wo $A,B,C$ ganze Zahlen; $\alpha,\beta,\gamma$ positive echte Brüche sind. Man hat dann
\[
A+B+C+\alpha+\beta+\gamma=0
\]
also drei Fälle zu unterscheiden:

I. $\alpha+\beta+\gamma=0$, folglich $\alpha=0$, $\beta=0$, $\gamma=0$

1, $A\equiv B\equiv C\ (\text{mod. }3)$. Hier ist $m$ selbst eine ganze Zahl.

2, $A-B\equiv B-C\equiv C-A\equiv\pm1\ (\text{mod. }3)$. Hier ist $m\pm\frac{\varepsilon-\varepsilon\varepsilon}{3}\pdot\varepsilon^n$ eine ganze Zahl.

II. $\alpha+\beta+\gamma=1$.

Hier ist
\[
\begin{aligned}
&A+B\varepsilon+C\varepsilon\varepsilon+1\\
&A+B\varepsilon+C\varepsilon\varepsilon+\varepsilon\\
&A+B\varepsilon+C\varepsilon\varepsilon+\varepsilon\varepsilon
\end{aligned}
\]
\SourceLeaf{402}%
jedes durch $1-\varepsilon$ theilbar, und eine dieser Zahlen durch $3$. Der Quotient oder
\[
m+\frac{\varepsilon^n-\alpha-\beta\varepsilon-\gamma\varepsilon\varepsilon}{3}
\]
die gesuchte ganze Zahl.

III. $\alpha+\beta+\gamma=2$

Hier sind
\[
\begin{aligned}
&A+B\varepsilon+C\varepsilon\varepsilon+\varepsilon+\varepsilon\varepsilon\\
&A+B\varepsilon+C\varepsilon\varepsilon+\varepsilon\varepsilon+1\\
&A+B\varepsilon+C\varepsilon\varepsilon+1+\varepsilon
\end{aligned}
\]
durch $1-\varepsilon$ und eine dieser Zahlen durch $3$ theilbar. Der Quotient, oder
\[
m+\frac{\varepsilon^n(\varepsilon+\varepsilon\varepsilon)-\alpha-\beta\varepsilon-\gamma\varepsilon\varepsilon}{3}
\]
ist die gesuchte ganze Zahl.

In allen drei Fällen hat der Rest die Form
\[
x+y\varepsilon+z\varepsilon\varepsilon
\]
so dass $x,y,z$ ohne Rücksicht auf das Zeichen kleiner als $\frac13$ und $x+y+z=0$ wird. Dadurch wird aber nothwendig
\[
xx+yy+zz=2xx-2yz=2yy-2xz=2zz-2xy<\tfrac29
\]
weil von den drei Grössen $x,y,z$ nothwendig zwei einerlei Zeichen haben. Folglich ist der Determinant des Restes
\[
=\tfrac32(xx+yy+zz)<\tfrac13\qquad\text{Q. E. D.}
\]

Die Bestimmung der nächsten ganzen Zahl geschieht \emph{bequemer} auf folgende Art. Es sei vorgegeben $a+b\varepsilon+c\varepsilon\varepsilon=m$, man setze
\[
\begin{aligned}
b-a&=C+\gamma\\
c-b&=A+\alpha\\
a-c&=B+\beta
\end{aligned}
\]
wo $A,B,C$ die nächst kleinern ganzen Zahlen; $\alpha,\beta,\gamma$ positive Brüche sind.
Hier sind drei Fälle zu unterscheiden:

\SourceLeaf{403}%
I. $\alpha+\beta+\gamma=0$, so ist $m$ selbst ganze Zahl

II. $\alpha+\beta+\gamma=1$, so ist die nächste ganze Zahl
\[
\begin{array}{ll}
B+(B+C)\varepsilon&\text{wenn }\alpha\text{ der grösste Bruch ist.}\\
\qquad C\varepsilon+(A+C)\varepsilon\varepsilon&\qquad\beta\\
A+B\quad\pdot\quad+A\varepsilon\varepsilon&\qquad\gamma
\end{array}
\]

II. $\alpha+\beta+\gamma=2$, so ist die nächste ganze Zahl
\[
\begin{array}{ll}
B+1+(B+C+2)\varepsilon&\text{wenn }\alpha\text{ der kleinste Bruch ist.}\\
\qquad(C+1)\varepsilon+(A+C+2)\varepsilon\varepsilon&\qquad\beta\\
A+B+2\quad\pdot\quad+(A+1)\varepsilon\varepsilon&\qquad\gamma
\end{array}
\]
In II, $1$ ist der Rest $\beta+(\beta+\gamma)\varepsilon$, dessen Determinant
\[
\begin{aligned}
&=\beta\beta+\beta\gamma+\gamma\gamma\\
&=\tfrac13-\tfrac16[(\alpha-\beta)(1+3\beta)+(\alpha-\gamma)(1+3\gamma)]
\end{aligned}
\]

\emph{Noch einfacher so:}

Man ordne die Brüche $a-[a],b-[b],c-[c]$ nach ihrer Grösse: so heissen sie der Reihe nach $p,q,r$. Sind alle drei gleich gross, so ist $m$ eine ganze Zahl. Sind sie aber ungleich, so sei $t$ ein beliebiger Bruch zwischen
\[
\begin{array}{llll}
p\text{ und }q,&\text{jenachdem}&q-p&\text{am grössten ist}\\
q\text{ und }r&&r-q&\\
r\text{ und }1+p&&1+p-r&
\end{array}
\]
Sodann ist
\[
[a-t]+[b-t]\varepsilon+[c-t]\varepsilon\varepsilon
\]
die nächste ganze Zahl.
\BookRule{.3\textwidth}

\SourceLeaf{404}%
\pdfbookmark[1]{III.}{orig-complexe-III}
\begin{center}[III.]\end{center}
Es sei $\varepsilon^5=1$
\[
\begin{aligned}
a+b\varepsilon+c\varepsilon\varepsilon+d\varepsilon^2+e\varepsilon^4&=q^{\prime}\\
a+b\varepsilon^{-1}+c\varepsilon^{-2}+d\varepsilon^{-3}+e\varepsilon^{-4}&=q^{\prime\prime\prime\prime}
\end{aligned}
\]
\[
\begin{aligned}
(a-b)^2+(b-c)^2+(c-d)^2+(d-e)^2+(e-a)^2&=2p^{\prime}\\
(a-c)^2+(b-d)^2+(c-e)^2+(d-a)^2+(e-b)^2&=2p^{\prime\prime}
\end{aligned}
\]
\[
\begin{aligned}
q^{\prime}q^{\prime\prime\prime\prime}&=-p^{\prime}\varepsilon-p^{\prime\prime}\varepsilon\varepsilon-p^{\prime\prime}\varepsilon^3-p^{\prime}\varepsilon^4=P^{\prime}\\
q^{\prime\prime}q^{\prime\prime\prime}&=-p^{\prime}\varepsilon\varepsilon-p^{\prime\prime}\varepsilon^4-p^{\prime\prime}\varepsilon-p^{\prime}\varepsilon^3=P^{\prime\prime}
\end{aligned}
\]

\[
\text{Determinant}=P^{\prime}P^{\prime\prime}=-p^{\prime}p^{\prime}+3p^{\prime}p^{\prime\prime}-p^{\prime\prime}p^{\prime\prime}
\]
\[
\begin{aligned}
\text{Mensura}&=2p^{\prime}+2p^{\prime\prime}=2P^{\prime}+2P^{\prime\prime}\\
&=5(aa+bb+cc+dd+ee)-(a+b+c+d+e)^2
\end{aligned}
\]
Multiplicando per $1-\varepsilon$ fit mensura nova $=8p^{\prime}$
\[
\text{Höchste Mensur}=2\left(\frac{\sin72^{0}}{\sin36^{0}}+\frac{\sin36^{0}}{\sin72^{0}}\right)\surd D=4{,}472\surd D
\]

\emph{Modulus} $=1-\varepsilon$
\[
\begin{aligned}
1-\varepsilon&=x\\
\varepsilon&=1-x\\
\varepsilon\varepsilon&=1-2x+xx\\
\varepsilon^3&=1-3x+3xx-x^3\\
\varepsilon^4&=1-4x+6xx-4x^3+x^4\\
&=-4+6x-4xx+x^3
\end{aligned}
\]
Also
\[
\begin{aligned}
\frac{1-\varepsilon^n}{1-\varepsilon}&\equiv n\text{ mod. }(1-\varepsilon)\\
\varepsilon^n&\equiv1-nx\text{ mod. }(1-\varepsilon)^2\\
\left(\frac{\varepsilon+\varepsilon^4}{\varepsilon\varepsilon+\varepsilon^3}\right)^n&\equiv1+nxx\text{ mod. }(1-\varepsilon)^3
\end{aligned}
\]
Also eine Zahl, welche $\equiv1\text{ mod. }(1-\varepsilon)^3$ kann \emph{nur} dann eine Einzahl sein, wenn sie zugleich $\equiv1\ (\text{mod. }5)$.
\BookRule{.3\textwidth}

\SourceLeaf{405}%
\pdfbookmark[1]{IV. Einiges über die Mensur der Zahlen}{orig-complexe-IV}
\begin{center}[IV.]\par\medskip
EINIGES UBER DIE MENSUR DER ZAHLEN.
\end{center}
Es sei $\varepsilon^n=1$, $n$ Primzahl
\[
\begin{aligned}
m&=a+a^{\prime}\varepsilon+a^{\prime\prime}\varepsilon\varepsilon+a^{\prime\prime\prime}\varepsilon^3+\ldots+a^{(n-1)}\varepsilon^{n-1}=f\varepsilon\\
D&=f\varepsilon\pdot f\varepsilon\varepsilon\pdot f\varepsilon^3\ldots f\varepsilon^{n-1}\\
f\varepsilon\pdot f\varepsilon^{n-1}&=-b^{\prime}(\varepsilon+\varepsilon^{n-1})-b^{\prime\prime}(\varepsilon^2+\varepsilon^{-2})\\
&\qquad-b^{\prime\prime\prime}(\varepsilon^3+\varepsilon^{-3})\ldots
\end{aligned}
\]
so ist
\[
\begin{aligned}
2b^{\prime}&=(a-a^{\prime})^2+(a^{\prime}-a^{\prime\prime})^2+(a^{\prime\prime}-a^{\prime\prime\prime})^2+\text{etc.}\\
2b^{\prime\prime}&=(a-a^{\prime\prime})^2+(a^{\prime}-a^{\prime\prime\prime})^2+(a^{\prime\prime}-a^{\prime\prime\prime\prime})^2+\text{etc.}\\
&\text{etc.}
\end{aligned}
\]

hier sind also $b^{\prime},b^{\prime\prime},b^{\prime\prime\prime}\dotstwo$ lauter positive Grössen; sie heissen \emph{Partialmensuren} von $m$, so wie ihre Summe
\[
\begin{aligned}
b^{\prime}+b^{\prime\prime}+b^{\prime\prime\prime}+\text{etc.}={}&n(aa+a^{\prime}a^{\prime}+a^{\prime\prime}a^{\prime\prime}+\dotstwo)\\
&\qquad-(a+a^{\prime}+a^{\prime\prime}+\text{etc.})^2
\end{aligned}
\]
die \emph{Generalmensur}. Setzt man
\[
f\varepsilon\pdot f\varepsilon^{n-1}=c^{\prime},\quad f\varepsilon\varepsilon\pdot f\varepsilon^{n-2}=c^{\prime\prime}\quad\text{etc.}
\]
so ist
\[
\begin{aligned}
&c^{\prime}+c^{\prime\prime}+c^{\prime\prime\prime}+\text{etc.}+c^{\frac12(n-1)}\\
&\qquad=b^{\prime}+b^{\prime\prime}+b^{\prime\prime\prime}+\text{etc.}+b^{\frac12(n-1)}
\end{aligned}
\]
\[
\begin{aligned}
&c^{\prime}(\varepsilon+\varepsilon^{n-1})+c^{\prime\prime}(\varepsilon\varepsilon+\varepsilon^{n-2})+c^{\prime\prime\prime}(\varepsilon^3+\varepsilon^{n-3})+\text{etc.}\\
&\qquad=2(b^{\prime}+b^{\prime\prime}+b^{\prime\prime\prime}+\text{etc.}+b^{\frac12(n-1)})-nb^{\prime}
\end{aligned}
\]
\[
\begin{aligned}
&c^{\prime}(2-\varepsilon-\varepsilon^{n-1})+c^{\prime\prime}(2-\varepsilon\varepsilon-\varepsilon^{n-2})\\
&\qquad+c^{\prime\prime\prime}(2-\varepsilon^3-\varepsilon^{n-3})+\text{etc.}=nb^{\prime}
\end{aligned}
\]
\[
b^{\prime}>\frac{n-1}{2n}(nD)^{\frac2{n-1}},\quad b^{\prime}+b^{\prime\prime}+b^{\prime\prime\prime}+\text{etc.}>\frac{n-1}{2}\pdot D^{\frac2{n-1}}
\]

Ist allgemein
\[
f\varepsilon\pdot f\varepsilon^{n-1}=A+A^{\prime}\varepsilon+A^{\prime\prime}\varepsilon\varepsilon+A^{\prime\prime\prime}\varepsilon^3+\dotstwo
\]
so ist die Generalmensur $\triangle=-A-A^{\prime}-A^{\prime\prime}-\text{etc.}+nA$

Mensur von $(1+\varepsilon)f\varepsilon\ldots$
\[
\triangle^{\prime}=4\triangle-2n(A-A^{\prime})=4\triangle-2nb^{\prime}
\]
Ist $a+a^{\prime}+a^{\prime\prime}+\dotstwo=0$, so ist $\triangle=n(aa+a^{\prime}a^{\prime}+a^{\prime\prime}a^{\prime\prime}+\text{etc.})$

und ist $A+A^{\prime}+A^{\prime\prime}+\ldots=0$, so ist $\triangle=nA$, $\triangle^{\prime}=n(2A+2A^{\prime})$

Ist also einer der Coëfficienten $A^{\prime},A^{\prime\prime}$ etc. negativ und absolut grösser als $\frac12A$, so lässt sich die Mensur salvo determinante herabbringen.
\BookRule{.3\textwidth}

\SourceLeaf{406}%
\pdfbookmark[1]{V.}{orig-complexe-V}
\begin{center}[V.]\end{center}
Sollte sich bestätigen, dass jede Einheitszahl blos aus Factoren von der Form
\[
\frac{\varepsilon^\alpha-\varepsilon^\beta}{\varepsilon^\gamma-\varepsilon^\delta}
\]
zusammengesetzt wäre, so würde folgender Satz bewiesen sein:

\emph{Ist $f(\varepsilon)$ eine Einheitszahl, so ist}
\[
\frac{f(\varepsilon)}{f(\varepsilon^{-1})}=\varepsilon^n
\]

Auch ohne \emph{jenen} Satz \emph{vorauszusetzen} ist der Schlusssatz leicht zu beweisen.
Es sei
\[
\frac{f\varepsilon}{f\varepsilon^{-1}}=F\varepsilon
\]
so ist
\[
F\varepsilon\pdot F\varepsilon^{-1}=1
\]
woraus mit Hülfe der Lehre von der Mensur leicht gefolgert wird, dass
\[
F\varepsilon=\pm\varepsilon^n
\]
Das untere Zeichen ist aber unmöglich, weil sonst $f\varepsilon$ durch $1-\varepsilon$ theilbar sein müsste.

Dass der Determinant einer von $0$ verschiedenen Zahl nicht $=0$ sein könne, lässt sich leicht beweisen. Wenn der Determinant durch $m$ theilbar ist, so ist die Zahl selbst durch $1-\varepsilon$ theilbar; folglich wenn der Determinant durch $m^{m-1}$ theilbar ist, muss die Zahl selbst durch $m$ theilbar sein. Welches absurd ist, da beim Det. $0$ die Zahl erst salvo Det. so oft durch $m$ dividirt werden könnte, bis sie nicht mehr theilbar wäre. Der erste Satz aber erhellt so. Es sei die vorgegebene Zahl
\[
a+b\varepsilon+c\varepsilon\varepsilon+\text{etc.}\equiv a+b+c\dotstwo\text{ mod. }1-\varepsilon
\]
also Determinans $\equiv(a+b+c\dotstwo)^{m-1}\text{ mod. }1-\varepsilon$.
\BookRule{.3\textwidth}

\SourceLeaf{407}%
\pdfbookmark[1]{VI.}{orig-complexe-VI}
\begin{center}[VI.]\end{center}
Es sei $\varepsilon^n=1$
\[
\begin{aligned}
f\varepsilon&=a+b\varepsilon+c\varepsilon\varepsilon+d\varepsilon^3+\text{etc.}\\
m&=\text{Determinans dieser Zahl}\\
\frac{m}{f\varepsilon}&=f\varepsilon\varepsilon\pdot f\varepsilon^3\ldots f\varepsilon^{n-1}\\
&=A+B\varepsilon+C\varepsilon\varepsilon+\text{etc.}=F\varepsilon
\end{aligned}
\]
Der Zahl $f\varepsilon$ entspricht eine Wurzel der Congruenz $x^n\equiv1\ (\text{mod. }m.)$ Es sei dieselbe $r$. Man hat
\[
\begin{aligned}
nA&=F1+F\varepsilon+F\varepsilon\varepsilon+\dotstwo\\
nB&=F1+\varepsilon^{-1}F\varepsilon+\varepsilon^{-2}F\varepsilon\varepsilon+\dotstwo\\
nC&=F1+\varepsilon^{-2}F\varepsilon+\varepsilon^{-4}F\varepsilon\varepsilon+\dotstwo\\
&\text{etc.}
\end{aligned}
\]

also, da $F\varepsilon\varepsilon,F\varepsilon^3,F\varepsilon^4$ etc. durch $f\varepsilon$ theilbar sind,
\[
\begin{gathered}
nA-F1-\varepsilon(nB-F1)\\
nA-F1-\varepsilon\varepsilon(nC-F1)\\
nA-F1-\varepsilon^3(nD-F1)\\
\text{etc.}
\end{gathered}
\]
alle durch $f\varepsilon$ theilbar, oder auch
\[
\begin{gathered}
n(A-B)-\varepsilon n(B-C)\\
n(B-C)-\varepsilon n(C-D)\\
\text{etc.}
\end{gathered}
\]
durch $f\varepsilon$ theilbar; folglich [wenn $f\varepsilon$ durch $1-\varepsilon$, und $F\varepsilon$ durch eine ganze reelle Zahl nicht theilbar ist]
\[
\varepsilon\equiv\frac{A-B}{B-C}\equiv\frac{B-C}{C-D}\equiv\frac{C-D}{D-E}\text{ etc. }(\text{mod. }f\varepsilon)
\]
\BookRule{.3\textwidth}

\SourceLeaf{408}%
\pdfbookmark[1]{Bemerkungen zu den complexen Zahlen}{orig-complexe-Bemerkungen}
\begin{center}BEMERKUNGEN.\end{center}
\BookRule{.15\textwidth}
Die hier unter der gemeinsamen Ueberschrift, zur Theorie der complexen Zahlen, zusammengestellten Untersuchungen bilden zerstreute Notizen in der Handschrift. Sie enthalten die wesentlichen Momente des Beweises vom \textsc{Fermat}schen Satze für die dritte und fünfte Potenz. Die aus dritten Wurzeln der Einheit zusammengesetzten Zahlen sind in unvollständigen hier nicht abgedruckten Aufzeichnungen sowohl mit Hülfe der Theorie der binären quadratischen Formen, als auch der Kreistheilung untersucht. Bei Gelegenheit der Anwendung der letztern und zwar während der Ausarbeitung der Abhandlung \emph{Disquisitionum circa aequationes puras ulterior evolutio} ist noch die ternäre cubische Form aufgestellt, in welche $27\frac{x^n-1}{x-1}$ für eine Primzahl $n\equiv1\text{ mod. }3$ verwandelt werden kann, und zugleich die Theorie der Composition der mit jener verwandten Form $X^3+mY^3+mmZ^3-3mXYZ$ entwickelt.

Die in den Untersuchungen des Bruchstück [I] vorausgesetzte Eigenschaft der aus dritten Wurzeln der Einheit gebildeten ganzen Zahlen, dass jede nur auf Eine Weise in Primfactoren zerlegt werden kann, ergibt sich aus dem \textsc{Euclid}ischen Verfahren, die gemeinsamen Theiler zweier Zahlen zu bestimmen, wenn dabei der unter [II] abgeleitete Satz über die nächste ganze Zahl für irgend eine vorgegebene Bruchzahl in Anwendung gebracht wird.

Dass dieselbe Fundamentaleigenschaft auch den aus fünften Wurzeln der Einheit zusammengesetzten Zahlen zukommt, folgt daraus, dass der nach einer ganz analogen Regel wie in [II] gebildete Bruchrest entweder von $m$ oder doch von $m$ multiplicirt in eine geeignete Einheitszahl $E$ so beschaffen ist, dass er durch Subtraction von der vorgegebenen Zahl $mE$ eine ganze Zahl entstehen lässt und dass sein Determinant die Einheit nicht übertrifft. Die Einheitszahlen lassen sich aber, wie in [III] angedeutet, aus der Theorie der binären quadratischen Formen vom Determinant $5$ in Verbindung mit der Zerlegung irgend einer reellen Primzahl in vier Factoren (z. B. $11=\text{Det. }(2+\varepsilon)$) ableiten, nemlich als Producte der Potenzen von $\varepsilon$ und $1+\varepsilon$.
\begin{flushright}\textsc{Schering.}\end{flushright}
\BookRule{.3\textwidth}

\clearpage
\SourceLeaf{409}%
\GaussNewcommand{\BookRunningTitle}{Tafel des quadratischen Characters}
\pdfbookmark[0]{Tafel des quadratischen Characters}{orig-quadratic-character-table}\hypertarget{orig-quadratic-character-table}{}\zlabel{orig-quadratic-character-table}
\begin{center}
{\Large TAFEL}\par\bigskip
DES QUADRATISCHEN CHARACTERS\par\bigskip
DER PRIMZAHLEN VON 2 BIS 997 ALS RESTE\par\bigskip
IN BEZUG\par\bigskip
AUF DIE PRIMZAHLEN VON 3 BIS 503 ALS THEILER.
\end{center}
\clearpage

\SourceLeaf{410}%
\begin{center}\begingroup\fontsize{8}{10.5}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{r|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|r}
\hline
 & 2 & 3 & 5 & 7 & 11 & 13 & 17 & 19 & 23 & 29 & 31 & 37 & 41 & 43 & 47 & 53 & 59 & \\
\hline
3 &  & $-$ &  & $-$ &  & $-$ &  & $-$ &  &  & $-$ & $-$ &  & $-$ &  &  &  & 3\\
5 &  &  & $-$ &  & $-$ &  &  & $-$ &  & $-$ & $-$ &  & $-$ &  &  &  & $-$ & 5\\
7 & $-$ &  &  & $-$ & $-$ &  &  &  & $-$ & $-$ &  & $-$ &  & $-$ &  & $-$ &  & 7\\
11 &  & $-$ & $-$ &  & $-$ &  &  &  & $-$ &  & $-$ & $-$ &  &  & $-$ & $-$ & $-$ & 11\\
13 &  & $-$ &  &  &  & $-$ & $-$ &  & $-$ & $-$ &  &  &  & $-$ &  & $-$ &  & 13\\
17 & $-$ &  &  &  &  & $-$ & $-$ & $-$ &  &  &  &  &  & $-$ & $-$ & $-$ & $-$ & 17\\
19 &  &  & $-$ & $-$ & $-$ &  & $-$ & $-$ & $-$ &  &  &  &  & $-$ & $-$ &  &  & 19\\
\hline
\end{tabular}\endgroup\end{center}
\clearpage
\begin{center}\begingroup\fontsize{8}{10.5}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{r|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|r}
\hline
 & 61 & 67 & 71 & 73 & 79 & 83 & 89 & 97 & 101 & 103 & 107 & 109 & 113 & 127 & 131 & 137 & 139 & \\
\hline
3 & $-$ & $-$ &  & $-$ & $-$ &  &  & $-$ &  & $-$ &  & $-$ &  & $-$ &  &  & $-$ & 3\\
5 & $-$ &  & $-$ &  & $-$ &  & $-$ &  & $-$ &  &  & $-$ &  &  & $-$ &  & $-$ & 5\\
7 &  & $-$ & $-$ &  & $-$ &  &  &  &  &  & $-$ & $-$ & $-$ & $-$ &  & $-$ &  & 7\\
11 &  & $-$ & $-$ &  &  &  & $-$ & $-$ &  & $-$ &  &  & $-$ &  &  & $-$ &  & 11\\
13 & $-$ &  &  &  & $-$ &  &  &  & $-$ & $-$ & $-$ &  & $-$ & $-$ & $-$ &  & $-$ & 13\\
17 &  & $-$ &  &  &  & $-$ & $-$ &  & $-$ & $-$ &  &  &  & $-$ &  & $-$ &  & 17\\
19 & $-$ &  &  & $-$ &  & $-$ &  &  & $-$ &  &  &  &  &  & $-$ & $-$ & $-$ & 19\\
\hline
\end{tabular}\endgroup\end{center}

\clearpage
\SourceLeaf{411}%
\GaussNewcommand{\BookRunningTitle}{Tabula II. Disquiss. Arithm. (art. 99)}
\begin{center}\begingroup\fontsize{8}{10.5}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{r|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|r}
\hline
 & 2 & 3 & 5 & 7 & 11 & 13 & 17 & 19 & 23 & 29 & 31 & 37 & 41 & 43 & 47 & 53 & 59 & \\
\hline
229 &  & $-$ & $-$ &  & $-$ &  & $-$ & $-$ &  &  &  & $-$ &  & $-$ &  & $-$ &  & 229\\
233 & $-$ &  &  & $-$ &  & $-$ &  & $-$ & $-$ & $-$ & $-$ & $-$ &  &  &  &  &  & 233\\
239 & $-$ & $-$ & $-$ &  & $-$ &  & $-$ &  &  & $-$ & $-$ &  &  &  &  &  &  & 239\\
241 & $-$ & $-$ & $-$ &  &  &  &  &  &  & $-$ &  &  & $-$ &  & $-$ & $-$ & $-$ & 241\\
251 &  & $-$ & $-$ & $-$ &  & $-$ & $-$ &  & $-$ &  & $-$ &  & $-$ &  &  &  &  & 251\\
257 & $-$ &  &  &  & $-$ & $-$ & $-$ &  & $-$ & $-$ & $-$ &  &  &  &  &  & $-$ & 257\\
263 & $-$ & $-$ &  &  & $-$ & $-$ & $-$ &  & $-$ &  & $-$ & $-$ &  & $-$ &  &  &  & 263\\
\hline
\end{tabular}\endgroup\end{center}
\clearpage
\begin{center}\begingroup\fontsize{8}{10.5}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{r|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|r}
\hline
 & 61 & 67 & 71 & 73 & 79 & 83 & 89 & 97 & 101 & 103 & 107 & 109 & 113 & 127 & 131 & 137 & 139 & \\
\hline
229 & $-$ &  & $-$ &  &  & $-$ &  & $-$ &  & $-$ &  &  &  &  &  &  &  & 229\\
233 &  &  & $-$ &  &  &  & $-$ &  & $-$ &  & $-$ & $-$ & $-$ &  & $-$ &  &  & 233\\
239 & $-$ & $-$ & $-$ &  &  & $-$ &  &  & $-$ &  &  & $-$ & $-$ & $-$ &  &  &  & 239\\
241 & $-$ & $-$ &  &  & $-$ & $-$ &  & $-$ &  &  & $-$ &  & $-$ &  &  &  &  & 241\\
251 &  & $-$ &  & $-$ & $-$ & $-$ & $-$ &  & $-$ & $-$ &  &  & $-$ &  & $-$ &  &  & 251\\
257 & $-$ & $-$ &  & $-$ & $-$ &  & $-$ &  &  &  &  &  & $-$ &  &  & $-$ & $-$ & 257\\
263 & $-$ &  &  &  &  & $-$ & $-$ &  &  & $-$ &  & $-$ &  &  &  & $-$ &  & 263\\
\hline
\end{tabular}\endgroup\end{center}

\clearpage
\SourceLeaf{412}%
\begin{center}\begingroup\fontsize{8}{10.5}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{r|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|r}
\hline
 & 149 & 151 & 157 & 163 & 167 & 173 & 179 & 181 & 191 & 193 & 197 & 199 & 211 & 223 & 227 & 229 & 233 & \\
\hline
3 &  & $-$ & $-$ & $-$ &  &  &  & $-$ &  & $-$ &  & $-$ & $-$ & $-$ &  & $-$ &  & 3\\
5 & $-$ & $-$ &  &  &  &  & $-$ & $-$ & $-$ &  &  & $-$ & $-$ &  &  & $-$ &  & 5\\
7 & $-$ & $-$ &  & $-$ &  &  & $-$ &  & $-$ & $-$ & $-$ &  & $-$ &  &  &  & $-$ & 7\\
11 &  &  & $-$ & $-$ &  &  & $-$ & $-$ & $-$ &  &  & $-$ &  & $-$ &  & $-$ &  & 11\\
13 &  &  & $-$ &  &  & $-$ & $-$ & $-$ & $-$ &  &  & $-$ & $-$ &  &  &  & $-$ & 13\\
17 & $-$ & $-$ & $-$ &  &  &  & $-$ &  & $-$ &  &  &  &  & $-$ &  & $-$ &  & 17\\
19 & $-$ &  & $-$ & $-$ &  &  &  &  & $-$ &  & $-$ & $-$ &  &  &  & $-$ & $-$ & 19\\
\hline
\end{tabular}\endgroup\end{center}
\clearpage
\begin{center}\begingroup\fontsize{8}{10.5}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{r|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|r}
\hline
 & 239 & 241 & 251 & 257 & 263 & 269 & 271 & 277 & 281 & 283 & 293 & 307 & 311 & 313 & 317 & 331 & 337 & \\
\hline
3 &  & $-$ &  &  &  &  & $-$ & $-$ &  & $-$ &  & $-$ &  & $-$ &  & $-$ & $-$ & 3\\
5 & $-$ & $-$ & $-$ &  &  & $-$ & $-$ &  & $-$ &  &  &  & $-$ &  &  & $-$ &  & 5\\
7 & $-$ &  &  &  & $-$ &  &  & $-$ & $-$ &  &  &  &  &  & $-$ & $-$ & $-$ & 7\\
11 &  &  & $-$ & $-$ &  & $-$ &  &  &  &  &  &  & $-$ & $-$ & $-$ & $-$ &  & 11\\
13 &  &  & $-$ & $-$ & $-$ & $-$ &  & $-$ &  & $-$ &  &  & $-$ & $-$ &  &  & $-$ & 13\\
17 & $-$ &  & $-$ & $-$ & $-$ &  & $-$ &  & $-$ &  & $-$ & $-$ &  &  &  & $-$ &  & 17\\
19 & $-$ &  & $-$ &  & $-$ &  & $-$ & $-$ &  & $-$ &  &  & $-$ & $-$ &  &  &  & 19\\
\hline
\end{tabular}\endgroup\end{center}

\clearpage
\SourceLeaf{413}%
\begin{center}\begingroup\fontsize{8}{10.5}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{r|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|r}
\hline
 & 149 & 151 & 157 & 163 & 167 & 173 & 179 & 181 & 191 & 193 & 197 & 199 & 211 & 223 & 227 & 229 & 233 & \\
\hline
229 & $-$ & $-$ &  &  & $-$ & $-$ &  & $-$ &  & $-$ &  &  &  &  &  & $-$ & $-$ & 229\\
233 &  &  & $-$ &  & $-$ & $-$ &  & $-$ &  &  & $-$ &  &  &  &  & $-$ & $-$ & 233\\
239 &  &  & $-$ & $-$ &  &  &  &  &  & $-$ & $-$ &  & $-$ &  &  &  &  & 239\\
241 &  & $-$ &  &  &  &  &  & $-$ & $-$ & $-$ &  &  & $-$ & $-$ &  & $-$ & $-$ & 241\\
251 & $-$ &  &  &  &  & $-$ & $-$ & $-$ &  &  & $-$ &  & $-$ &  & $-$ &  & $-$ & 251\\
257 &  &  & $-$ &  &  & $-$ &  &  &  & $-$ & $-$ & $-$ & $-$ & $-$ & $-$ &  &  & 257\\
263 & $-$ & $-$ & $-$ &  &  & $-$ & $-$ & $-$ &  &  &  &  &  & $-$ &  &  & $-$ & 263\\
\hline
\end{tabular}\endgroup\end{center}
\clearpage
\begin{center}\begingroup\fontsize{8}{10.5}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{r|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|r}
\hline
 & 239 & 241 & 251 & 257 & 263 & 269 & 271 & 277 & 281 & 283 & 293 & 307 & 311 & 313 & 317 & 331 & 337 & \\
\hline
229 &  & $-$ &  &  &  &  & $-$ & $-$ &  &  & $-$ & $-$ & $-$ &  &  &  & $-$ & 229\\
233 &  & $-$ & $-$ &  & $-$ & $-$ & $-$ &  &  & $-$ & $-$ & $-$ &  &  &  & $-$ & $-$ & 233\\
239 & $-$ & $-$ & $-$ & $-$ & $-$ & $-$ & $-$ &  &  & $-$ & $-$ & $-$ & $-$ &  &  &  & $-$ & 239\\
241 & $-$ & $-$ & $-$ & $-$ &  &  & $-$ & $-$ & $-$ &  &  &  &  & $-$ &  & $-$ & $-$ & 241\\
251 &  & $-$ & $-$ &  & $-$ &  & $-$ &  &  &  &  &  & $-$ &  & $-$ & $-$ & $-$ & 251\\
257 & $-$ & $-$ &  & $-$ &  &  &  &  &  & $-$ & $-$ & $-$ &  &  & $-$ &  &  & 257\\
263 &  &  &  &  & $-$ & $-$ & $-$ &  & $-$ &  &  & $-$ & $-$ & $-$ & $-$ & $-$ & $-$ & 263\\
\hline
\end{tabular}\endgroup\end{center}

\clearpage
\SourceLeaf{414}%
\begin{center}\begingroup\fontsize{8}{10.5}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{r|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|r}
\hline
 & 347 & 349 & 353 & 359 & 367 & 373 & 379 & 383 & 389 & 397 & 401 & 409 & 419 & 421 & 431 & 433 & 439 & \\
\hline
3 &  & $-$ &  &  & $-$ & $-$ & $-$ &  &  & $-$ &  & $-$ &  & $-$ &  & $-$ & $-$ & 3\\
5 &  & $-$ &  & $-$ &  &  & $-$ &  & $-$ &  & $-$ & $-$ & $-$ & $-$ & $-$ &  & $-$ & 5\\
7 & $-$ &  &  & $-$ &  & $-$ & $-$ &  & $-$ &  & $-$ &  &  & $-$ & $-$ &  &  & 7\\
11 &  &  & $-$ &  & $-$ &  & $-$ & $-$ & $-$ & $-$ & $-$ &  & $-$ & $-$ &  & $-$ &  & 11\\
13 & $-$ &  &  &  & $-$ & $-$ &  &  & $-$ &  &  &  & $-$ &  &  & $-$ & $-$ & 13\\
17 &  & $-$ & $-$ & $-$ &  & $-$ &  & $-$ & $-$ &  &  & $-$ &  & $-$ &  & $-$ &  & 17\\
19 & $-$ & $-$ & $-$ & $-$ & $-$ &  &  &  & $-$ & $-$ &  &  & $-$ &  &  &  &  & 19\\
\hline
\end{tabular}\endgroup\end{center}
\clearpage
\begin{center}\begingroup\fontsize{8}{10.5}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{r|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|r}
\hline
 & 443 & 449 & 457 & 461 & 463 & 467 & 479 & 487 & 491 & 499 & 503 & 509 & 521 & 523 & 541 & 547 & 557 & \\
\hline
3 &  &  & $-$ &  & $-$ &  &  & $-$ &  & $-$ &  &  &  & $-$ & $-$ & $-$ &  & 3\\
5 &  & $-$ &  & $-$ &  &  & $-$ &  & $-$ & $-$ &  & $-$ & $-$ &  & $-$ &  &  & 5\\
7 & $-$ & $-$ & $-$ &  & $-$ &  &  & $-$ & $-$ & $-$ &  &  &  &  & $-$ & $-$ & $-$ & 7\\
11 & $-$ & $-$ &  &  & $-$ & $-$ &  & $-$ &  & $-$ &  & $-$ & $-$ &  &  &  &  & 11\\
13 & $-$ &  &  &  &  & $-$ &  &  & $-$ &  & $-$ &  & $-$ & $-$ &  & $-$ &  & 13\\
17 & $-$ &  & $-$ & $-$ & $-$ & $-$ &  &  & $-$ &  &  & $-$ &  & $-$ &  &  & $-$ & 17\\
19 & $-$ &  & $-$ & $-$ & $-$ & $-$ & $-$ &  & $-$ & $-$ & $-$ &  &  &  & $-$ &  & $-$ & 19\\
\hline
\end{tabular}\endgroup\end{center}

\clearpage
\SourceLeaf{415}%
\begin{center}\begingroup\fontsize{8}{10.5}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{r|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|r}
\hline
 & 347 & 349 & 353 & 359 & 367 & 373 & 379 & 383 & 389 & 397 & 401 & 409 & 419 & 421 & 431 & 433 & 439 & \\
\hline
229 & $-$ &  &  & $-$ & $-$ & $-$ &  & $-$ &  & $-$ & $-$ & $-$ &  & $-$ & $-$ & $-$ & $-$ & 229\\
233 &  & $-$ & $-$ & $-$ &  &  &  &  &  &  &  &  &  &  &  & $-$ &  & 233\\
239 & $-$ & $-$ &  & $-$ & $-$ & $-$ &  & $-$ & $-$ &  & $-$ & $-$ & $-$ & $-$ & $-$ &  & $-$ & 239\\
241 & $-$ & $-$ &  & $-$ &  &  &  &  &  &  & $-$ &  &  & $-$ &  & $-$ &  & 241\\
251 &  &  &  & $-$ &  & $-$ &  &  &  &  &  &  &  &  & $-$ &  &  & 251\\
257 &  & $-$ &  &  &  & $-$ & $-$ &  &  & $-$ & $-$ &  & $-$ &  &  & $-$ &  & 257\\
263 &  & $-$ &  & $-$ & $-$ &  &  &  &  &  & $-$ &  & $-$ &  &  &  & $-$ & 263\\
\hline
\end{tabular}\endgroup\end{center}
\clearpage
\begin{center}\begingroup\fontsize{8}{10.5}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{r|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|r}
\hline
 & 443 & 449 & 457 & 461 & 463 & 467 & 479 & 487 & 491 & 499 & 503 & 509 & 521 & 523 & 541 & 547 & 557 & \\
\hline
229 & $-$ & $-$ & $-$ & $-$ & $-$ & $-$ &  &  & $-$ &  & $-$ & $-$ &  &  & $-$ &  & $-$ & 229\\
233 & $-$ &  & $-$ &  &  & $-$ & $-$ &  & $-$ & $-$ & $-$ &  & $-$ &  &  & $-$ & $-$ & 233\\
239 & $-$ &  & $-$ &  &  &  & $-$ & $-$ &  &  & $-$ & $-$ &  & $-$ &  &  &  & 239\\
241 &  &  & $-$ &  &  & $-$ & $-$ & $-$ & $-$ &  &  & $-$ &  & $-$ & $-$ &  & $-$ & 241\\
251 & $-$ & $-$ &  &  &  &  &  &  & $-$ &  & $-$ & $-$ &  & $-$ & $-$ & $-$ &  & 251\\
257 &  &  & $-$ &  &  &  & $-$ &  & $-$ & $-$ & $-$ &  &  & $-$ &  &  &  & 257\\
263 &  & $-$ &  & $-$ & $-$ & $-$ & $-$ &  &  &  &  &  & $-$ &  &  &  & $-$ & 263\\
\hline
\end{tabular}\endgroup\end{center}

\clearpage
\SourceLeaf{416}%
\begin{center}\begingroup\fontsize{8}{10.5}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{r|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|r}
\hline
 & 563 & 569 & 571 & 577 & 587 & 593 & 599 & 601 & 607 & 613 & 617 & 619 & 631 & 641 & 643 & 647 & 653 & \\
\hline
3 &  &  & $-$ & $-$ &  &  &  & $-$ & $-$ & $-$ &  & $-$ & $-$ &  & $-$ &  &  & 3\\
5 &  & $-$ & $-$ &  &  &  & $-$ & $-$ &  &  &  & $-$ & $-$ & $-$ &  &  &  & 5\\
7 &  & $-$ & $-$ &  &  &  & $-$ &  &  & $-$ & $-$ &  & $-$ & $-$ &  &  & $-$ & 7\\
11 &  &  &  & $-$ & $-$ &  & $-$ &  &  &  & $-$ & $-$ & $-$ & $-$ & $-$ & $-$ & $-$ & 11\\
13 & $-$ & $-$ & $-$ &  &  &  & $-$ & $-$ & $-$ &  &  &  &  & $-$ &  & $-$ & $-$ & 13\\
17 & $-$ & $-$ &  & $-$ & $-$ & $-$ & $-$ &  &  & $-$ &  &  & $-$ &  &  & $-$ &  & 17\\
19 &  &  & $-$ & $-$ & $-$ & $-$ &  &  &  & $-$ & $-$ & $-$ & $-$ &  & $-$ & $-$ & $-$ & 19\\
\hline
\end{tabular}\endgroup\end{center}
\clearpage
\begin{center}\begingroup\fontsize{8}{10.5}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{r|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|r}
\hline
 & 659 & 661 & 673 & 677 & 683 & 691 & 701 & 709 & 719 & 727 & 733 & 739 & 743 & 751 & 757 & 761 & \\
\hline
3 &  & $-$ & $-$ &  &  & $-$ &  & $-$ &  & $-$ & $-$ & $-$ &  & $-$ & $-$ &  & 3\\
5 & $-$ & $-$ &  &  &  & $-$ & $-$ & $-$ & $-$ &  &  & $-$ &  & $-$ &  & $-$ & 5\\
7 & $-$ &  & $-$ &  & $-$ &  & $-$ & $-$ &  &  &  & $-$ & $-$ & $-$ & $-$ &  & 7\\
11 &  & $-$ &  &  & $-$ & $-$ &  & $-$ & $-$ & $-$ &  &  &  & $-$ & $-$ &  & 11\\
13 & $-$ &  & $-$ & $-$ &  &  & $-$ &  & $-$ & $-$ &  &  &  & $-$ & $-$ &  & 13\\
17 & $-$ & $-$ &  &  &  &  & $-$ &  &  & $-$ & $-$ & $-$ &  &  & $-$ & $-$ & 17\\
19 &  &  &  &  &  & $-$ & $-$ & $-$ & $-$ & $-$ & $-$ & $-$ &  &  & $-$ & $-$ & 19\\
\hline
\end{tabular}\endgroup\end{center}

\clearpage
\SourceLeaf{417}%
\begin{center}\begingroup\fontsize{8}{10.5}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{r|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|r}
\hline
 & 563 & 569 & 571 & 577 & 587 & 593 & 599 & 601 & 607 & 613 & 617 & 619 & 631 & 641 & 643 & 647 & 653 & \\
\hline
229 &  & $-$ &  &  & $-$ & $-$ &  &  & $-$ &  & $-$ & $-$ & $-$ & $-$ & $-$ &  &  & 229\\
233 &  &  & $-$ &  & $-$ &  & $-$ & $-$ & $-$ &  &  &  &  & $-$ & $-$ & $-$ & $-$ & 233\\
239 & $-$ & $-$ & $-$ & $-$ & $-$ &  & $-$ &  &  & $-$ &  &  & $-$ & $-$ & $-$ & $-$ &  & 239\\
241 & $-$ & $-$ &  &  &  &  &  & $-$ & $-$ &  & $-$ &  &  & $-$ & $-$ &  &  & 241\\
251 &  & $-$ & $-$ & $-$ & $-$ & $-$ &  &  & $-$ &  & $-$ & $-$ &  &  &  &  &  & 251\\
257 & $-$ &  & $-$ &  & $-$ & $-$ &  &  &  & $-$ &  &  & $-$ &  & $-$ & $-$ & $-$ & 257\\
263 & $-$ & $-$ &  & $-$ & $-$ &  &  & $-$ & $-$ &  &  & $-$ & $-$ &  & $-$ & $-$ &  & 263\\
\hline
\end{tabular}\endgroup\end{center}
\clearpage
\begin{center}\begingroup\fontsize{8}{10.5}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{r|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|r}
\hline
 & 659 & 661 & 673 & 677 & 683 & 691 & 701 & 709 & 719 & 727 & 733 & 739 & 743 & 751 & 757 & 761 & \\
\hline
229 &  & $-$ & $-$ &  & $-$ & $-$ & $-$ &  &  &  & $-$ &  & $-$ & $-$ & $-$ &  & 229\\
233 &  & $-$ & $-$ &  & $-$ & $-$ & $-$ &  &  & $-$ &  &  &  & $-$ & $-$ & $-$ & 233\\
239 &  & $-$ &  &  &  & $-$ &  &  & $-$ & $-$ & $-$ & $-$ &  & $-$ & $-$ & $-$ & 239\\
241 & $-$ &  & $-$ &  & $-$ & $-$ &  &  & $-$ & $-$ & $-$ & $-$ & $-$ &  &  &  & 241\\
251 &  &  &  & $-$ & $-$ & $-$ &  & $-$ & $-$ & $-$ &  & $-$ & $-$ & $-$ & $-$ &  & 251\\
257 &  &  & $-$ &  & $-$ &  & $-$ & $-$ & $-$ & $-$ &  & $-$ &  &  &  &  & 257\\
263 & $-$ &  & $-$ & $-$ & $-$ &  &  & $-$ &  &  & $-$ &  &  & $-$ &  & $-$ & 263\\
\hline
\end{tabular}\endgroup\end{center}

\clearpage
\SourceLeaf{418}%
\begin{center}\begingroup\fontsize{8}{10.5}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{r|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|r}
\hline
 & 769 & 773 & 787 & 797 & 809 & 811 & 821 & 823 & 827 & 829 & 839 & 853 & 857 & 859 & 863 & 877 & 881 & \\
\hline
3 & $-$ &  & $-$ &  &  & $-$ &  & $-$ &  & $-$ &  & $-$ &  & $-$ &  & $-$ &  & 3\\
5 & $-$ &  &  &  & $-$ & $-$ & $-$ &  &  & $-$ & $-$ &  &  & $-$ &  &  & $-$ & 5\\
7 &  &  &  &  & $-$ &  & $-$ & $-$ & $-$ &  &  &  &  &  & $-$ & $-$ &  & 7\\
11 &  & $-$ &  & $-$ &  &  &  & $-$ &  & $-$ & $-$ &  &  & $-$ & $-$ &  & $-$ & 11\\
13 &  &  &  & $-$ & $-$ &  &  & $-$ &  & $-$ &  &  & $-$ & $-$ &  &  & $-$ & 13\\
17 & $-$ & $-$ &  & $-$ &  &  &  &  &  & $-$ &  &  &  & $-$ & $-$ &  &  & 17\\
19 & $-$ &  &  &  & $-$ &  & $-$ & $-$ &  &  &  & $-$ &  & $-$ &  &  & $-$ & 19\\
\hline
\end{tabular}\endgroup\end{center}
\clearpage
\begin{center}\begingroup\fontsize{8}{10.5}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{r|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|r}
\hline
 & 883 & 887 & 907 & 911 & 919 & 929 & 937 & 941 & 947 & 953 & 967 & 971 & 977 & 983 & 991 & 997 & \\
\hline
3 & $-$ &  & $-$ &  & $-$ &  & $-$ &  &  &  & $-$ &  &  &  & $-$ & $-$ & 3\\
5 &  &  &  & $-$ & $-$ & $-$ &  & $-$ &  &  &  & $-$ &  &  & $-$ &  & 5\\
7 & $-$ &  & $-$ & $-$ & $-$ &  &  &  & $-$ & $-$ & $-$ &  & $-$ &  & $-$ &  & 7\\
11 & $-$ &  & $-$ & $-$ &  & $-$ &  &  & $-$ &  &  & $-$ & $-$ & $-$ & $-$ &  & 11\\
13 & $-$ & $-$ & $-$ & $-$ & $-$ &  & $-$ &  &  & $-$ &  & $-$ &  &  & $-$ & $-$ & 13\\
17 & $-$ &  &  &  & $-$ &  & $-$ &  &  & $-$ & $-$ & $-$ & $-$ &  &  &  & 17\\
19 & $-$ &  &  &  & $-$ & $-$ & $-$ &  & $-$ &  & $-$ &  &  &  &  & $-$ & 19\\
\hline
\end{tabular}\endgroup\end{center}

\clearpage
\SourceLeaf{419}%
\begin{center}\begingroup\fontsize{8}{10.5}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{r|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|r}
\hline
 & 769 & 773 & 787 & 797 & 809 & 811 & 821 & 823 & 827 & 829 & 839 & 853 & 857 & 859 & 863 & 877 & 881 & \\
\hline
229 & $-$ &  & $-$ &  &  &  & $-$ &  &  &  &  &  &  & $-$ & $-$ &  &  & 229\\
233 &  & $-$ &  & $-$ & $-$ & $-$ &  & $-$ & $-$ &  &  &  &  &  &  & $-$ & $-$ & 233\\
239 &  &  &  & $-$ &  &  &  &  & $-$ &  & $-$ & $-$ &  & $-$ &  & $-$ &  & 239\\
241 &  & $-$ & $-$ &  &  &  & $-$ & $-$ &  & $-$ & $-$ &  & $-$ &  &  & $-$ & $-$ & 241\\
251 & $-$ & $-$ &  &  &  & $-$ & $-$ &  & $-$ &  & $-$ & $-$ &  & $-$ & $-$ & $-$ &  & 251\\
257 & $-$ & $-$ & $-$ & $-$ &  &  & $-$ & $-$ &  & $-$ & $-$ &  &  & $-$ & $-$ &  &  & 257\\
263 & $-$ &  &  & $-$ &  & $-$ & $-$ & $-$ &  &  & $-$ & $-$ & $-$ & $-$ & $-$ & $-$ & $-$ & 263\\
\hline
\end{tabular}\endgroup\end{center}
\clearpage
\begin{center}\begingroup\fontsize{8}{10.5}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{r|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|r}
\hline
 & 883 & 887 & 907 & 911 & 919 & 929 & 937 & 941 & 947 & 953 & 967 & 971 & 977 & 983 & 991 & 997 & \\
\hline
229 & $-$ &  & $-$ & $-$ & $-$ &  &  & $-$ &  & $-$ & $-$ & $-$ & $-$ &  & $-$ & $-$ & 229\\
233 & $-$ &  & $-$ &  & $-$ &  &  & $-$ & $-$ &  &  &  &  & $-$ &  &  & 233\\
239 & $-$ & $-$ &  &  & $-$ &  & $-$ &  &  &  & $-$ & $-$ &  & $-$ &  &  & 239\\
241 & $-$ & $-$ &  & $-$ & $-$ &  & $-$ &  &  &  & $-$ &  &  &  & $-$ &  & 241\\
251 &  &  & $-$ &  &  &  &  &  & $-$ &  & $-$ & $-$ &  &  &  &  & 251\\
257 &  & $-$ & $-$ & $-$ &  & $-$ &  &  & $-$ &  & $-$ & $-$ &  &  &  & $-$ & 257\\
263 &  & $-$ &  & $-$ &  & $-$ & $-$ &  &  &  & $-$ &  &  &  &  & $-$ & 263\\
\hline
\end{tabular}\endgroup\end{center}


\clearpage\SourceLeaf{421}\thispagestyle{empty}
\pdfbookmark[0]{Tafel zur Verwandlung gemeiner Brüche in Decimalbrüche}{orig-decimal-table}\hypertarget{orig-decimal-table}{}\zlabel{orig-decimal-table}
\GaussNewcommand{\BookRunningTitle}{Verwandlung gemeiner Brüche in Decimalbrüche}
\begin{center}
\vspace*{1.0in}
{\LARGE T A F E L}\par\bigskip
{\large ZUR VERWANDLUNG}\par\bigskip
{\Large GEMEINER BRÜCHE MIT NENNERN AUS DEM ERSTEN TAUSEND}\par\bigskip
{\large IN DECIMALBRÜCHE.}
\end{center}

\clearpage\SourceLeaf{422}%
\begingroup\raggedright
\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{3}\enspace $(1)\dotstwo6$; $(0)\dotstwo3$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{7}\enspace $(0)\dotstwo428571$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{9}\enspace $(1)\dotstwo2$; $(2)\dotstwo4$; $(3)\dotstwo8$; $(4)\dotstwo7$; $(5)\dotstwo5$; $(0)\dotstwo1$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{11}\enspace $(1)\dotstwo81$; $(2)\dotstwo63$; $(3)\dotstwo27$; $(4)\dotstwo54$; $(0)\dotstwo90$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{13}\enspace $(1)\dotstwo615384$; $(0)\dotstwo769230$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{17}\enspace $(0)\dotstwo5882352941\;\allowbreak 176470$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{19}\enspace $(0)\dotstwo5263157894\;\allowbreak 73684210$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{23}\enspace $(0)\dotstwo4347826086\;\allowbreak 9565217391\;\allowbreak 30$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{27}\enspace $(1)\dotstwo740$; $(2)\dotstwo481$; $(3)\dotstwo962$; $(4)\dotstwo925$; $(5)\dotstwo851$; $(0)\dotstwo370$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{29}\enspace $(0)\dotstwo3448275862\;\allowbreak 0689655172\;\allowbreak 41379310$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{31}\enspace $(1)\dotstwo4838709677\;\allowbreak 41935$; $(0)\dotstwo3225806451\;\allowbreak 61290$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{37}\enspace $(1)\dotstwo351$; $(2)\dotstwo756$; $(3)\dotstwo783$; $(4)\dotstwo918$; $(5)\dotstwo594$; $(6)\dotstwo972$; $(7)\dotstwo864$; $(8)\dotstwo324$; $(9)\dotstwo621$; $(10)\dotstwo108$; $(11)\dotstwo540$; $(0)\dotstwo270$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{41}\enspace $(1)\dotstwo46341$; $(2)\dotstwo78048$; $(3)\dotstwo68292$; $(4)\dotstwo09756$; $(5)\dotstwo58536$; $(6)\dotstwo51219$; $(7)\dotstwo07317$; $(0)\dotstwo24390$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{43}\enspace $(1)\dotstwo5116279069\;\allowbreak 7674418604\;\allowbreak 6$; $(0)\dotstwo2325581395\;\allowbreak 3488372093\;\allowbreak 0$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{47}\enspace $(1)\dotstwo2127659574\;\allowbreak 4680851063\;\allowbreak 8297872340\;\allowbreak 4255319148\;\allowbreak 936170$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{49}\enspace $(0)\dotstwo2040816326\;\allowbreak 5306122448\;\allowbreak 9795918367\;\allowbreak 3469387755\;\allowbreak 10$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{53}\enspace $(1)\dotstwo9056603773\;\allowbreak 584$; $(2)\dotstwo5471698113\;\allowbreak 207$; $(3)\dotstwo2264150943\;\allowbreak 396$; $(0)\dotstwo1886792452\;\allowbreak 830$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{59}\enspace $(0)\dotstwo1694915254\;\allowbreak 2472881355\;\allowbreak 9322033898\;\allowbreak 3050847457\;\allowbreak 6271186440\;\allowbreak 67796610$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{61}\enspace $(0)\dotstwo1639344262\;\allowbreak 2950819672\;\allowbreak 1311475409\;\allowbreak 8360655737\;\allowbreak 7049180327\;\allowbreak 8688524590$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{67}\enspace $(1)\dotstwo7910447761\;\allowbreak 1940298507\;\allowbreak 4626865671\;\allowbreak 641$; $(0)\dotstwo1492537313\;\allowbreak 4328358208\;\allowbreak 9552238805\;\allowbreak 970$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{71}\enspace $(1)\dotstwo7323943661\;\allowbreak 9718309859\;\allowbreak 1549295774\;\allowbreak 64788$; $(0)\dotstwo1408450704\;\allowbreak 2253521126\;\allowbreak 7605633802\;\allowbreak 81690$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{73}\enspace $(1)\dotstwo68493150$; $(2)\dotstwo42465753$; $(3)\dotstwo12328767$; $(4)\dotstwo61643835$; $(5)\dotstwo08219178$; $(6)\dotstwo41095890$ $(7)\dotstwo05479452$; $(8)\dotstwo27397260$; $(0)\dotstwo13698630$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{79}\enspace $(1)\dotstwo6708860759\;\allowbreak 493$; $(2)\dotstwo4556962025\;\allowbreak 316$; $(3)\dotstwo2151898734\;\allowbreak 177$; $(4)\dotstwo2405063291\;\allowbreak 139$; $(5)\dotstwo9746835443\;\allowbreak 037$; $(0)\dotstwo1265822784\;\allowbreak 810$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{81}\enspace $(1)\dotstwo358024691$; $(2)\dotstwo938271604$; $(3)\dotstwo320987654$; $(4)\dotstwo530864197$; $(5)\dotstwo839506172$; $(0)\dotstwo123456790$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{83}\enspace $(1)\dotstwo0240963855\;\allowbreak 4216867469\;\allowbreak 8795180722\;\allowbreak 8915662650\;\allowbreak 6$; $(0)\dotstwo1204819277\;\allowbreak 1084337349\;\allowbreak 3975903614\;\allowbreak 4578313253\;\allowbreak 0$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{89}\enspace $(1)\dotstwo3707865168\;\allowbreak 5393258426\;\allowbreak 9662921348\;\allowbreak 3146067415\;\allowbreak 7303$; $(0)\dotstwo1123595505\;\allowbreak 6179775280\;\allowbreak 8988764044\;\allowbreak 9438202247\;\allowbreak 1910$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{97}\enspace $(0)\dotstwo1030927835\;\allowbreak 0515463917\;\allowbreak 5257731958\;\allowbreak 7628865979\;\allowbreak 3814432989\;\allowbreak 6907216494\;\allowbreak 8453608247\;\allowbreak 4226804123\;\allowbreak 7113402061\;\allowbreak 855670$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{101}\enspace $(1)\dotstwo1980$; $(2)\dotstwo3960$; $(3)\dotstwo7920$; $(4)\dotstwo5841$; $(5)\dotstwo1683$; $(6)\dotstwo3366$; $(7)\dotstwo6732$; $(8)\dotstwo3465$; $(9)\dotstwo6930$; $(10)\dotstwo3861$; $(11)\dotstwo7722$; $(12)\dotstwo5445$; $(13)\dotstwo0891$; $(14)\dotstwo1782$; $(15)\dotstwo3564$; $(16)\dotstwo7128$; $(17)\dotstwo4257$; $(18)\dotstwo8514$; $(19)\dotstwo7029$; $(20)\dotstwo4059$; $(21)\dotstwo8118$; $(22)\dotstwo6237$; $(23)\dotstwo2475$; $(24)\dotstwo4950$; $(0)\dotstwo0990$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{103}\enspace $(1)\dotstwo5825242718\;\allowbreak 4466019417\;\allowbreak 4757281553\;\allowbreak 3980$; $(2)\dotstwo4951456310\;\allowbreak 6796116504\;\allowbreak 8543689320\;\allowbreak 3883$ $(0)\dotstwo0970873786\;\allowbreak 4077669902\;\allowbreak 9126213592\;\allowbreak 2330$\par\smallskip

\par\endgroup

\SourceLeaf{423}%
\begingroup\raggedright
\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{107}\enspace $(1)\dotstwo8878504672\;\allowbreak 8971962616\;\allowbreak 8224299065\;\allowbreak 4205607476\;\allowbreak 6355140186\;\allowbreak 915$ $(0)\dotstwo0934579439\;\allowbreak 2523364485\;\allowbreak 9813084112\;\allowbreak 1495327102\;\allowbreak 8037383177\;\allowbreak 570$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{109}\enspace $(0)\dotstwo0917431192\;\allowbreak 6605504587\;\allowbreak 1559633027\;\allowbreak 5229357798\;\allowbreak 1651376146\;\allowbreak 7889908256\;\allowbreak 8807339449\;\allowbreak 5412844036\;\allowbreak 6972477064\;\allowbreak 2201834862\;\allowbreak 38532110$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{113}\enspace $(0)\dotstwo0884955752\;\allowbreak 2123893805\;\allowbreak 3097345132\;\allowbreak 7433628318\;\allowbreak 5840707964\;\allowbreak 6017699115\;\allowbreak 0442477876\;\allowbreak 1061946902\;\allowbreak 6548672566\;\allowbreak 3716814159\;\allowbreak 2920353982\;\allowbreak 30$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{121}\enspace $(1)\dotstwo8925619834\;\allowbreak 7107438016\;\allowbreak 52$; $(2)\dotstwo2396694214\;\allowbreak 8760330578\;\allowbreak 51$; $(3)\dotstwo3884297520\;\allowbreak 6611570247\;\allowbreak 93$; $(4)\dotstwo5950413223\;\allowbreak 1404958677\;\allowbreak 68$; $(0)\dotstwo0826446280\;\allowbreak 9917355371\;\allowbreak 90$;\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{127}\enspace $(1)\dotstwo3464566929\;\allowbreak 1338582677\;\allowbreak 1653543307\;\allowbreak 0866141732\;\allowbreak 28$; $(2)\dotstwo7244094488\;\allowbreak 1889763779\;\allowbreak 5275590551\;\allowbreak 1811023622\;\allowbreak 04$; $(0)\dotstwo0787401574\;\allowbreak 8031496062\;\allowbreak 9921259842\;\allowbreak 5196850393\;\allowbreak 70$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{131}\enspace $(0)\dotstwo0763358778\;\allowbreak 6259541984\;\allowbreak 7328244274\;\allowbreak 8091603053\;\allowbreak 4351145038\;\allowbreak 1679389312\;\allowbreak 9770992366\;\allowbreak 4122137404\;\allowbreak 5801526717\;\allowbreak 5572519083\;\allowbreak 9694656488\;\allowbreak 5496183206\;\allowbreak 1068702290$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{137}\enspace $(1)\dotstwo87591240$; $(2)\dotstwo51094890$; $(3)\dotstwo13138686$; $(4)\dotstwo57664233$; $(5)\dotstwo91970802$; $(6)\dotstwo03649635$; $(7)\dotstwo43795620$; $(8)\dotstwo25547445$; $(9)\dotstwo06569343$; $(10)\dotstwo78832116$; $(11)\dotstwo45985401$; $(12)\dotstwo51824817$; $(13)\dotstwo21897810$; $(14)\dotstwo62773722$; $(15)\dotstwo53284671$; $(16)\dotstwo39416058$; $(0)\dotstwo07299270$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{139}\enspace $(1)\dotstwo6187050359\;\allowbreak 7122302158\;\allowbreak 2733812949\;\allowbreak 6402877697\;\allowbreak 841726$; $(2)\dotstwo9208633093\;\allowbreak 5251798561\;\allowbreak 1510791366\;\allowbreak 9064748201\;\allowbreak 438848$; $(0)\dotstwo0719424460\;\allowbreak 4316546762\;\allowbreak 5899280575\;\allowbreak 5395683453\;\allowbreak 237410$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{149}\enspace $(0)\dotstwo0671140939\;\allowbreak 5973154362\;\allowbreak 4161073825\;\allowbreak 5033557046\;\allowbreak 9798657718\;\allowbreak 1208053691\;\allowbreak 2751677852\;\allowbreak 3489932885\;\allowbreak 9060402684\;\allowbreak 5637583892\;\allowbreak 6174496644\;\allowbreak 2953020134\;\allowbreak 2281879194\;\allowbreak 6308724832\;\allowbreak 21476510$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{151}\enspace $(1)\dotstwo5496688741\;\allowbreak 7218543046\;\allowbreak 3576158940\;\allowbreak 3973509933\;\allowbreak 7748344370\;\allowbreak 8609271523\;\allowbreak 1788079470\;\allowbreak 19867$ $(0)\dotstwo0662251655\;\allowbreak 6291390728\;\allowbreak 4768211920\;\allowbreak 5298013245\;\allowbreak 0331125827\;\allowbreak 8145695364\;\allowbreak 2384105960\;\allowbreak 26490$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{157}\enspace $(1)\dotstwo1464968152\;\allowbreak 8662420382\;\allowbreak 1656050955\;\allowbreak 4140127388\;\allowbreak 5350318471\;\allowbreak 3375796178\;\allowbreak 3439490445\;\allowbreak 85987261$ $(0)\dotstwo0636942675\;\allowbreak 1592356687\;\allowbreak 8980891719\;\allowbreak 7452229299\;\allowbreak 3630573248\;\allowbreak 4076433121\;\allowbreak 0191082802\;\allowbreak 54777070$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{163}\enspace $(1)\dotstwo2944785276\;\allowbreak 0736196319\;\allowbreak 0184049079\;\allowbreak 7546012269\;\allowbreak 9386503067\;\allowbreak 4846625766\;\allowbreak 8711656441\;\allowbreak 7177914110\;\allowbreak 4$ $(0)\dotstwo0613496932\;\allowbreak 5153374233\;\allowbreak 1288343558\;\allowbreak 2822085889\;\allowbreak 5705521472\;\allowbreak 3926380368\;\allowbreak 0981595092\;\allowbreak 0245398773\;\allowbreak 0$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{167}\enspace $(0)\dotstwo0598802395\;\allowbreak 2095808383\;\allowbreak 2335329341\;\allowbreak 3173652694\;\allowbreak 6107784431\;\allowbreak 1377245508\;\allowbreak 9820359281\;\allowbreak 4371257485\;\allowbreak 0299401197\;\allowbreak 6047904191\;\allowbreak 6167664670\;\allowbreak 6586826347\;\allowbreak 3053892215\;\allowbreak 5688622754\;\allowbreak 4910179640\;\allowbreak 7185628742\;\allowbreak 514970$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{169}\enspace $(1)\dotstwo1065088757\;\allowbreak 3964497041\;\allowbreak 4201183431\;\allowbreak 9526627218\;\allowbreak 9349112426\;\allowbreak 0355029585\;\allowbreak 7988165680\;\allowbreak 47337278$ $(0)\dotstwo0591715976\;\allowbreak 3313609467\;\allowbreak 4556213017\;\allowbreak 7514792899\;\allowbreak 4082840236\;\allowbreak 6863905325\;\allowbreak 4437869822\;\allowbreak 48520710$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{173}\enspace $(1)\dotstwo7398843930\;\allowbreak 6358381502\;\allowbreak 8901734104\;\allowbreak 0462427745\;\allowbreak 664$; $(2)\dotstwo6705202312\;\allowbreak 1387283236\;\allowbreak 9942196531\;\allowbreak 7919075144\;\allowbreak 508$; $(3)\dotstwo9826589595\;\allowbreak 3757225433\;\allowbreak 5260115606\;\allowbreak 9364161849\;\allowbreak 710$; $(0)\dotstwo0578034682\;\allowbreak 0809248554\;\allowbreak 9132947976\;\allowbreak 8786127167\;\allowbreak 630$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{179}\enspace $(0)\dotstwo0558659217\;\allowbreak 8770949720\;\allowbreak 6703910614\;\allowbreak 5251396648\;\allowbreak 0446927374\;\allowbreak 3016759776\;\allowbreak 5363128491\;\allowbreak 6201117318\;\allowbreak 4357541899\;\allowbreak 4413407821\;\allowbreak 2290502793\;\allowbreak 2960893854\;\allowbreak 7486033519\;\allowbreak 5530726256\;\allowbreak 9832402234\;\allowbreak 6368715083\;\allowbreak 7988826815\;\allowbreak 64245810$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{181}\enspace $(0)\dotstwo0552486187\;\allowbreak 8453038674\;\allowbreak 0331491712\;\allowbreak 7071823204\;\allowbreak 4198895027\;\allowbreak 6243093922\;\allowbreak 6519337016\;\allowbreak 5745856353\;\allowbreak 5911602209\;\allowbreak 9447513812\;\allowbreak 1546961325\;\allowbreak 9668508287\;\allowbreak 2928176795\;\allowbreak 5801104972\;\allowbreak 3756906077\;\allowbreak 3480662983\;\allowbreak 4254143646\;\allowbreak 4088397790$\par\smallskip

\par\endgroup

\SourceLeaf{424}%
\begingroup\raggedright
\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{191}\enspace $(1)\dotstwo2198952879\;\allowbreak 5811518324\;\allowbreak 6073298429\;\allowbreak 3193717277\;\allowbreak 4869109947\;\allowbreak 6439790575\;\allowbreak 9162303664\;\allowbreak 9214659685\;\allowbreak 8638743455\;\allowbreak 49738$; $(0)\dotstwo0523560209\;\allowbreak 4240837696\;\allowbreak 3350785340\;\allowbreak 3141361256\;\allowbreak 5445026178\;\allowbreak 0104712041\;\allowbreak 8848167539\;\allowbreak 2670157068\;\allowbreak 0628272251\;\allowbreak 30890$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{193}\enspace $(0)\dotstwo0518134715\;\allowbreak 0259067357\;\allowbreak 5129533678\;\allowbreak 7564766839\;\allowbreak 3782383419\;\allowbreak 6891191709\;\allowbreak 8445595854\;\allowbreak 9222797927\;\allowbreak 4611398963\;\allowbreak 7305699481\;\allowbreak 8652849740\;\allowbreak 9326424870\;\allowbreak 4663212435\;\allowbreak 2331606217\;\allowbreak 6165803108\;\allowbreak 8082901554\;\allowbreak 4041450777\;\allowbreak 2020725388\;\allowbreak 6010362694\;\allowbreak 30$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{197}\enspace $(1)\dotstwo7055837563\;\allowbreak 4517766497\;\allowbreak 4619289340\;\allowbreak 1015228426\;\allowbreak 3959390862\;\allowbreak 9441624365\;\allowbreak 4822335025\;\allowbreak 3807106598\;\allowbreak 9847715736\;\allowbreak 04060913$; $(0)\dotstwo0507614213\;\allowbreak 1979695431\;\allowbreak 4720812182\;\allowbreak 7411167512\;\allowbreak 6903553299\;\allowbreak 4923857868\;\allowbreak 0203045685\;\allowbreak 2791878172\;\allowbreak 5888324873\;\allowbreak 09644670$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{199}\enspace $(1)\dotstwo3819095477\;\allowbreak 3869346733\;\allowbreak 6683417085\;\allowbreak 4271356783\;\allowbreak 9195979899\;\allowbreak 4974874371\;\allowbreak 8592964824\;\allowbreak 1206030150\;\allowbreak 7537688442\;\allowbreak 211055276$; $(0)\dotstwo0502512562\;\allowbreak 8140703517\;\allowbreak 5879396984\;\allowbreak 9246231155\;\allowbreak 7788944723\;\allowbreak 6180904522\;\allowbreak 6130653266\;\allowbreak 3316582914\;\allowbreak 5728643216\;\allowbreak 080402010$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{211}\enspace $(1)\dotstwo3317535545\;\allowbreak 0236966824\;\allowbreak 6445497630$; $(2)\dotstwo3222748815\;\allowbreak 1658767772\;\allowbreak 5118483412$; $(3)\dotstwo2559241706\;\allowbreak 1611374407\;\allowbreak 5829383886$; $(4)\dotstwo7914691943\;\allowbreak 1279620853\;\allowbreak 0805687203$; $(5)\dotstwo5402843601\;\allowbreak 8957345971\;\allowbreak 5639810426$; $(6)\dotstwo7819905213\;\allowbreak 2701421800\;\allowbreak 9478672985$; $(0)\dotstwo0473933649\;\allowbreak 2890995260\;\allowbreak 6635071090$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{223}\enspace $(0)\dotstwo0448430493\;\allowbreak 2735426008\;\allowbreak 9686098654\;\allowbreak 7085201793\;\allowbreak 7219730941\;\allowbreak 7040358744\;\allowbreak 3946188340\;\allowbreak 8071748878\;\allowbreak 9237668161\;\allowbreak 4349775784\;\allowbreak 7533632286\;\allowbreak 9955156950\;\allowbreak 6726457399\;\allowbreak 1031390134\;\allowbreak 5291479820\;\allowbreak 6278026905\;\allowbreak 8295964125\;\allowbreak 5605381165\;\allowbreak 9192825112\;\allowbreak 1076233183\;\allowbreak 8565022421\;\allowbreak 5246636771\;\allowbreak 30$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{227}\enspace $(1)\dotstwo1806167400\;\allowbreak 8810572687\;\allowbreak 2246696035\;\allowbreak 2422907488\;\allowbreak 9867841409\;\allowbreak 6916299559\;\allowbreak 4713656387\;\allowbreak 6651982378\;\allowbreak 8546255506\;\allowbreak 6079295154\;\allowbreak 1850220264\;\allowbreak 317$; $(0)\dotstwo0440528634\;\allowbreak 3612334801\;\allowbreak 7621145374\;\allowbreak 4493392070\;\allowbreak 4845814977\;\allowbreak 9735682819\;\allowbreak 3832599118\;\allowbreak 9427312775\;\allowbreak 3303964757\;\allowbreak 7092511013\;\allowbreak 2158590308\;\allowbreak 370$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{229}\enspace $(0)\dotstwo0436681222\;\allowbreak 7074235807\;\allowbreak 8602620087\;\allowbreak 3362445414\;\allowbreak 8471615720\;\allowbreak 5240174672\;\allowbreak 4890829694\;\allowbreak 3231441048\;\allowbreak 0349344978\;\allowbreak 1659388646\;\allowbreak 2882096069\;\allowbreak 8689956331\;\allowbreak 8777292576\;\allowbreak 4192139737\;\allowbreak 9912663755\;\allowbreak 4585152838\;\allowbreak 4279475982\;\allowbreak 5327510917\;\allowbreak 0305676855\;\allowbreak 8951965065\;\allowbreak 5021834061\;\allowbreak 1353711790\;\allowbreak 39301310$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{233}\enspace $(0)\dotstwo0429184549\;\allowbreak 3562231759\;\allowbreak 6566523605\;\allowbreak 1502145922\;\allowbreak 7467811158\;\allowbreak 7982832618\;\allowbreak 0257510729\;\allowbreak 6137339055\;\allowbreak 7959914163\;\allowbreak 0901287553\;\allowbreak 6480686695\;\allowbreak 2789799570\;\allowbreak 8154506437\;\allowbreak 7682403433\;\allowbreak 4763948497\;\allowbreak 8540772532\;\allowbreak 1888412017\;\allowbreak 1673819742\;\allowbreak 4892703862\;\allowbreak 6609442060\;\allowbreak 0858369098\;\allowbreak 7124463519\;\allowbreak 3133047210\;\allowbreak 30$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{239}\enspace $(1)\dotstwo4644351$; $(2)\dotstwo2552301$; $(3)\dotstwo9330543$; $(4)\dotstwo6569037$; $(5)\dotstwo9916317$; $(6)\dotstwo7071129$; $(7)\dotstwo7489539$; $(8)\dotstwo2133891$; $(9)\dotstwo4686192$; $(10)\dotstwo4016736$; $(11)\dotstwo0585774$; $(12)\dotstwo0502092$; $(13)\dotstwo7573221$; $(14)\dotstwo5062761$; $(15)\dotstwo7196652$; $(16)\dotstwo1882845$; $(17)\dotstwo5899581$; $(18)\dotstwo6485355$; $(19)\dotstwo6987447$; $(20)\dotstwo4560669$; $(21)\dotstwo9623430$; $(22)\dotstwo6820083$; $(23)\dotstwo8702928$; $(24)\dotstwo4602510$; $(25)\dotstwo1087866$; $(26)\dotstwo8075313$; $(27)\dotstwo2635983$; $(28)\dotstwo2259414$; $(29)\dotstwo9079497$; $(30)\dotstwo7782426$; $(31)\dotstwo2384937$; $(32)\dotstwo3472803$; $(33)\dotstwo1548117$; $(0)\dotstwo0418410$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{241}\enspace $(1)\dotstwo5809128630\;\allowbreak 7053941908\;\allowbreak 7136929460$; $(2)\dotstwo1327800829\;\allowbreak 8755186721\;\allowbreak 9917012448$; $(3)\dotstwo8589211618\;\allowbreak 2572614107\;\allowbreak 8838174273$; $(4)\dotstwo0248962655\;\allowbreak 6016597510\;\allowbreak 3734439834$; $(5)\dotstwo3485477178\;\allowbreak 4232365145\;\allowbreak 2282157676$; $(6)\dotstwo8796680497\;\allowbreak 9253112033\;\allowbreak 1950207468$; $(7)\dotstwo3153526970\;\allowbreak 9543568464\;\allowbreak 7302904564$; $(0)\dotstwo0414937759\;\allowbreak 3360995850\;\allowbreak 6224066390$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{243}\enspace $(1)\dotstwo6748971193\;\allowbreak 4156378600\;\allowbreak 8230452$; $(3)\dotstwo8683127572\;\allowbreak 0164609053\;\allowbreak 4979423$; $(3)\dotstwo4403292181\;\allowbreak 0699588477\;\allowbreak 3662551$; $(4)\dotstwo6213991769\;\allowbreak 5473251028\;\allowbreak 8065843$; $(5)\dotstwo3909465020\;\allowbreak 5761316872\;\allowbreak 4279835$; $(0)\dotstwo0411522633\;\allowbreak 7448559670\;\allowbreak 7818930$\par\smallskip

\par\endgroup

\SourceLeaf{425}%
\begingroup\raggedright
\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{251}\enspace $(1)\dotstwo4223107569\;\allowbreak 7211155378\;\allowbreak 4860557768\;\allowbreak 9243027888\;\allowbreak 4462151394$; $(2)\dotstwo8764940239\;\allowbreak 0438247011\;\allowbreak 9521912350\;\allowbreak 5976095617\;\allowbreak 5298804780$; $(3)\dotstwo2908366533\;\allowbreak 8645418326\;\allowbreak 6932270916\;\allowbreak 3346613545\;\allowbreak 8167330677$; $(4)\dotstwo2828685258\;\allowbreak 9641434262\;\allowbreak 9482071713\;\allowbreak 1474103585\;\allowbreak 6573705179$; $(0)\dotstwo0398406374\;\allowbreak 5019920318\;\allowbreak 7250996015\;\allowbreak 9362549800\;\allowbreak 7968127490$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{257}\enspace $(0)\dotstwo0389105058\;\allowbreak 3657587548\;\allowbreak 6381322957\;\allowbreak 1984435797\;\allowbreak 6653696498\;\allowbreak 0544747081\;\allowbreak 7120622568\;\allowbreak 0933852140\;\allowbreak 0778210116\;\allowbreak 7315175097\;\allowbreak 2762645914\;\allowbreak 3968871595\;\allowbreak 3307392996\;\allowbreak 1089494163\;\allowbreak 4241245136\;\allowbreak 1867704280\;\allowbreak 1556420233\;\allowbreak 4630350194\;\allowbreak 5525291828\;\allowbreak 7937743190\;\allowbreak 6614785992\;\allowbreak 2178988326\;\allowbreak 8482490272\;\allowbreak 3735408560\;\allowbreak 3112840466\;\allowbreak 926070$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{263}\enspace $(0)\dotstwo0380228136\;\allowbreak 8821292775\;\allowbreak 6653992395\;\allowbreak 4372623574\;\allowbreak 1444866920\;\allowbreak 1520912547\;\allowbreak 5285171102\;\allowbreak 6615969581\;\allowbreak 7490494296\;\allowbreak 5779467680\;\allowbreak 6083650190\;\allowbreak 1140684410\;\allowbreak 6463878326\;\allowbreak 9961977186\;\allowbreak 3117870722\;\allowbreak 4334600760\;\allowbreak 4562737642\;\allowbreak 5855513307\;\allowbreak 9847908745\;\allowbreak 2471482889\;\allowbreak 7338403041\;\allowbreak 8250950570\;\allowbreak 3422053231\;\allowbreak 9391634980\;\allowbreak 9885931558\;\allowbreak 9353612167\;\allowbreak 30$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{269}\enspace $(0)\dotstwo0371747211\;\allowbreak 8959107806\;\allowbreak 6914498141\;\allowbreak 2639405204\;\allowbreak 4609665427\;\allowbreak 5092936802\;\allowbreak 9739776951\;\allowbreak 6728624535\;\allowbreak 3159851301\;\allowbreak 1152416356\;\allowbreak 8773234200\;\allowbreak 7434944237\;\allowbreak 9182156133\;\allowbreak 8289962825\;\allowbreak 2788104089\;\allowbreak 2193308550\;\allowbreak 1858736059\;\allowbreak 4795539033\;\allowbreak 4572490706\;\allowbreak 3197026022\;\allowbreak 3048327137\;\allowbreak 5464684014\;\allowbreak 8698884758\;\allowbreak 3643122676\;\allowbreak 5799256505\;\allowbreak 5762081784\;\allowbreak 38661710$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{271}\enspace $(1)\dotstwo22140$; $(2)\dotstwo32841$; $(3)\dotstwo97047$; $(4)\dotstwo82287$; $(5)\dotstwo93726$; $(6)\dotstwo62361$; $(7)\dotstwo74169$; $(8)\dotstwo45018$; $(9)\dotstwo70110$; $(10)\dotstwo20664$; $(11)\dotstwo23985$; $(12)\dotstwo43911$; $(13)\dotstwo63468$; $(14)\dotstwo80811$; $(15)\dotstwo84870$; $(16)\dotstwo09225$; $(17)\dotstwo55350$; $(18)\dotstwo32103$; $(19)\dotstwo92619$; $(20)\dotstwo55719$; $(21)\dotstwo34317$; $(22)\dotstwo05904$; $(23)\dotstwo35424$; $(24)\dotstwo12546$; $(25)\dotstwo75276$; $(26)\dotstwo51660$; $(27)\dotstwo09963$; $(28)\dotstwo59778$; $(29)\dotstwo58671$; $(30)\dotstwo52029$; $(31)\dotstwo12177$; $(32)\dotstwo73062$; $(33)\dotstwo38376$; $(34)\dotstwo30258$; $(35)\dotstwo81549$; $(36)\dotstwo89298$; $(37)\dotstwo35793$; $(38)\dotstwo14760$; $(39)\dotstwo88560$; $(40)\dotstwo31365$; $(41)\dotstwo88191$; $(42)\dotstwo29151$; $(43)\dotstwo74907$; $(44)\dotstwo49446$; $(45)\dotstwo96678$; $(46)\dotstwo80073$; $(47)\dotstwo80442$; $(48)\dotstwo82656$; $(49)\dotstwo95940$; $(50)\dotstwo75645$; $(51)\dotstwo53874$; $(52)\dotstwo23447$; $(53)\dotstwo39483$; $(0)\dotstwo03690$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{277}\enspace $(1)\dotstwo8880866425\;\allowbreak 9927797833\;\allowbreak 9350180505\;\allowbreak 4151624548\;\allowbreak 7364620938\;\allowbreak 6281588447\;\allowbreak 653429602$ $(2)\dotstwo0469314079\;\allowbreak 4223826714\;\allowbreak 8014440433\;\allowbreak 2129963898\;\allowbreak 9169675090\;\allowbreak 2527075812\;\allowbreak 274368231$ $(3)\dotstwo7545126353\;\allowbreak 7906137184\;\allowbreak 1155234657\;\allowbreak 0397111913\;\allowbreak 3574007220\;\allowbreak 2166064981\;\allowbreak 949458483$ $(0)\dotstwo0361010830\;\allowbreak 3249097472\;\allowbreak 9241877256\;\allowbreak 3176895306\;\allowbreak 8592057761\;\allowbreak 7328519855\;\allowbreak 595667870$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{281}\enspace $(1)\dotstwo9217081850\;\allowbreak 5338078291\;\allowbreak 81494661$; $(2)\dotstwo7722419928\;\allowbreak 8256227758\;\allowbreak 00711743$; $(3)\dotstwo7010676156\;\allowbreak 5836298932\;\allowbreak 38434163$; $(4)\dotstwo8576512455\;\allowbreak 5160142348\;\allowbreak 75444839$; $(5)\dotstwo3131672597\;\allowbreak 8647686832\;\allowbreak 74021352$; $(6)\dotstwo9110320284\;\allowbreak 6975088967\;\allowbreak 97153024$; $(7)\dotstwo1957295373\;\allowbreak 6654804270\;\allowbreak 46263345$; $(8)\dotstwo5693950177\;\allowbreak 9359430604\;\allowbreak 98220640$; $(9)\dotstwo7473309608\;\allowbreak 5409252669\;\allowbreak 03914590$; $(0)\dotstwo0355871886\;\allowbreak 1209964412\;\allowbreak 81138790$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{283}\enspace $(1)\dotstwo1519434628\;\allowbreak 9752650176\;\allowbreak 6784452296\;\allowbreak 8197879858\;\allowbreak 6572438162\;\allowbreak 5441696113\;\allowbreak 0742049469\;\allowbreak 9646643109\;\allowbreak 5406360424\;\allowbreak 0282685512\;\allowbreak 3674911660\;\allowbreak 7773851590\;\allowbreak 1060070671\;\allowbreak 3780918727\;\allowbreak 9$ $(0)\dotstwo0353356890\;\allowbreak 4593639575\;\allowbreak 9717314487\;\allowbreak 6325088339\;\allowbreak 2226148409\;\allowbreak 8939929328\;\allowbreak 6219081272\;\allowbreak 0848056537\;\allowbreak 1024734982\;\allowbreak 3321554770\;\allowbreak 3180212014\;\allowbreak 1342756183\;\allowbreak 7455830388\;\allowbreak 6925795053\;\allowbreak 0$\par\smallskip

\par\endgroup

\SourceLeaf{426}%
\begingroup\raggedright
\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{289}\enspace $(0)\dotstwo0346020761\;\allowbreak 2456747404\;\allowbreak 8442906574\;\allowbreak 3944636678\;\allowbreak 2006920415\;\allowbreak 2249134948\;\allowbreak 0968858131\;\allowbreak 4878892733\;\allowbreak 5640138408\;\allowbreak 3044982698\;\allowbreak 9619377162\;\allowbreak 6297577854\;\allowbreak 6712802768\;\allowbreak 1660899653\;\allowbreak 9792387543\;\allowbreak 2525951557\;\allowbreak 0934256055\;\allowbreak 3633217993\;\allowbreak 0795847750\;\allowbreak 8650519031\;\allowbreak 1418685121\;\allowbreak 1072664359\;\allowbreak 8615916955\;\allowbreak 0173010380\;\allowbreak 6228373702\;\allowbreak 4221453287\;\allowbreak 1972318339\;\allowbreak 10$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{293}\enspace $(1)\dotstwo0375426621\;\allowbreak 1604095563\;\allowbreak 1399317406\;\allowbreak 1433447098\;\allowbreak 9761092150\;\allowbreak 1706484641\;\allowbreak 6382252559\;\allowbreak 7269624573\;\allowbreak 3788395904\;\allowbreak 4368600682\;\allowbreak 5938566552\;\allowbreak 9010238907\;\allowbreak 8498293515\;\allowbreak 3583617747\;\allowbreak 440273$ $(0)\dotstwo0341296928\;\allowbreak 3276450511\;\allowbreak 9453924914\;\allowbreak 6757679180\;\allowbreak 8873720136\;\allowbreak 5187713310\;\allowbreak 5802047781\;\allowbreak 5699658703\;\allowbreak 0716723549\;\allowbreak 4880546075\;\allowbreak 0853242320\;\allowbreak 8191126279\;\allowbreak 8634812286\;\allowbreak 6894197952\;\allowbreak 218430$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{307}\enspace $(1)\dotstwo4951140065\;\allowbreak 1465798045\;\allowbreak 6026058631\;\allowbreak 9218241042\;\allowbreak 3452768729\;\allowbreak 6416938110\;\allowbreak 7491856677\;\allowbreak 5244299674\;\allowbreak 2671009771\;\allowbreak 9869706840\;\allowbreak 3908794788\;\allowbreak 2736156351\;\allowbreak 7915309446\;\allowbreak 2540716612\;\allowbreak 3778501628\;\allowbreak 664$ $(0)\dotstwo0325732899\;\allowbreak 0228013029\;\allowbreak 3159609120\;\allowbreak 5211726384\;\allowbreak 3648208469\;\allowbreak 0553745928\;\allowbreak 3387622149\;\allowbreak 8371335504\;\allowbreak 8859934853\;\allowbreak 4201954397\;\allowbreak 3941368078\;\allowbreak 1758957654\;\allowbreak 7231270358\;\allowbreak 3061889250\;\allowbreak 8143322475\;\allowbreak 570$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{311}\enspace $(1)\dotstwo2958199356\;\allowbreak 9131832797\;\allowbreak 4276527331\;\allowbreak 1897106109\;\allowbreak 3247588424\;\allowbreak 4372990353\;\allowbreak 6977491961\;\allowbreak 4147909967\;\allowbreak 8456591639\;\allowbreak 8713826366\;\allowbreak 5594855305\;\allowbreak 4662379421\;\allowbreak 2218649517\;\allowbreak 6848874598\;\allowbreak 0707395498\;\allowbreak 39228$ $(0)\dotstwo0321543408\;\allowbreak 3601286173\;\allowbreak 6334405144\;\allowbreak 6945337620\;\allowbreak 5787781350\;\allowbreak 4823151125\;\allowbreak 4019292604\;\allowbreak 5016077170\;\allowbreak 4180064308\;\allowbreak 6816720257\;\allowbreak 2347266881\;\allowbreak 0289389067\;\allowbreak 5241157556\;\allowbreak 2700964630\;\allowbreak 2250803858\;\allowbreak 52090$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{313}\enspace $(0)\dotstwo0319488817\;\allowbreak 8913738019\;\allowbreak 1693290734\;\allowbreak 8242811501\;\allowbreak 5974440894\;\allowbreak 5686900958\;\allowbreak 4664536741\;\allowbreak 2140575079\;\allowbreak 8722044728\;\allowbreak 4345047923\;\allowbreak 3226837060\;\allowbreak 7028753993\;\allowbreak 6102236421\;\allowbreak 7252396166\;\allowbreak 1341853035\;\allowbreak 1437699680\;\allowbreak 5111821086\;\allowbreak 2619808306\;\allowbreak 7092651757\;\allowbreak 1884984025\;\allowbreak 5591054313\;\allowbreak 0990415335\;\allowbreak 4632587859\;\allowbreak 4249201277\;\allowbreak 9552715654\;\allowbreak 9520766773\;\allowbreak 1629392971\;\allowbreak 2460063897\;\allowbreak 7635782747\;\allowbreak 6038338658\;\allowbreak 1469648562\;\allowbreak 30$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{317}\enspace $(1)\dotstwo2397476340\;\allowbreak 6940063091\;\allowbreak 4826498422\;\allowbreak 7129337539\;\allowbreak 4321766561\;\allowbreak 5141955835\;\allowbreak 9621451104\;\allowbreak 100946372$ $(2)\dotstwo0220820189\;\allowbreak 2744479495\;\allowbreak 2681388012\;\allowbreak 6182965299\;\allowbreak 6845425867\;\allowbreak 5078864353\;\allowbreak 3123028391\;\allowbreak 167192429$ $(3)\dotstwo5678233438\;\allowbreak 4858044164\;\allowbreak 0378548895\;\allowbreak 8990536277\;\allowbreak 6025236593\;\allowbreak 0599369085\;\allowbreak 1735015772\;\allowbreak 870662460$ $(0)\dotstwo0315457413\;\allowbreak 2492113564\;\allowbreak 6687697160\;\allowbreak 8832807570\;\allowbreak 9779179810\;\allowbreak 7255520504\;\allowbreak 7318611987\;\allowbreak 381703470$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{331}\enspace $(1)\dotstwo1178247734\;\allowbreak 1389728096\;\allowbreak 6767371601\;\allowbreak 2084592145\;\allowbreak 0151057401\;\allowbreak 8126888217\;\allowbreak 5226586102\;\allowbreak 7190332326\;\allowbreak 2839879154\;\allowbreak 0785498489\;\allowbreak 4259818731$ $(2)\dotstwo3595166163\;\allowbreak 1419939577\;\allowbreak 0392749244\;\allowbreak 7129909365\;\allowbreak 5589123867\;\allowbreak 0694864048\;\allowbreak 3383685800\;\allowbreak 6042296072\;\allowbreak 5075528700\;\allowbreak 9063444108\;\allowbreak 7613293051$ $(0)\dotstwo0302114803\;\allowbreak 6253776435\;\allowbreak 0453172205\;\allowbreak 4380664652\;\allowbreak 5679758308\;\allowbreak 1570996978\;\allowbreak 8519637462\;\allowbreak 2356495468\;\allowbreak 2779466193\;\allowbreak 3534743202\;\allowbreak 4169184290$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{337}\enspace $(0)\dotstwo0296735905\;\allowbreak 0445103857\;\allowbreak 5667655786\;\allowbreak 3501483679\;\allowbreak 5252225519\;\allowbreak 2878338278\;\allowbreak 9317507418\;\allowbreak 3976261127\;\allowbreak 5964391691\;\allowbreak 3946587537\;\allowbreak 0919881305\;\allowbreak 6379821958\;\allowbreak 4569732937\;\allowbreak 6854599406\;\allowbreak 5281899109\;\allowbreak 7922848664\;\allowbreak 6884272997\;\allowbreak 0326409495\;\allowbreak 5489614243\;\allowbreak 3234421364\;\allowbreak 9851632047\;\allowbreak 4777448071\;\allowbreak 2166172106\;\allowbreak 8249258160\;\allowbreak 2373887240\;\allowbreak 3560830860\;\allowbreak 5341246290\;\allowbreak 8011869436\;\allowbreak 2017804154\;\allowbreak 3026706231\;\allowbreak 4540059347\;\allowbreak 1810089020\;\allowbreak 7715133531\;\allowbreak 157270$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{343.}\enspace $(0)\dotstwo0291545189\;\allowbreak 5043731778\;\allowbreak 4256559766\;\allowbreak 7638483965\;\allowbreak 0145772594\;\allowbreak 7521865889\;\allowbreak 2128279883\;\allowbreak 3819241982\;\allowbreak 5072886297\;\allowbreak 3760932944\;\allowbreak 6064139941\;\allowbreak 6909620991\;\allowbreak 2536443148\;\allowbreak 6880466472\;\allowbreak 3032069970\;\allowbreak 8454810495\;\allowbreak 6268221574\;\allowbreak 3440233236\;\allowbreak 1516034985\;\allowbreak 4227405247\;\allowbreak 8134110787\;\allowbreak 1720116618\;\allowbreak 0758017492\;\allowbreak 7113702623\;\allowbreak 9067055393\;\allowbreak 5860058309\;\allowbreak 0379008746\;\allowbreak 3556851311\;\allowbreak 9533527696\;\allowbreak 7930$\par\smallskip

\par\endgroup

\SourceLeaf{427}%
\begingroup\raggedright
\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{347}\enspace $(1)\dotstwo6023054755\;\allowbreak 0432276657\;\allowbreak 0605187319\;\allowbreak 8847262247\;\allowbreak 8386167146\;\allowbreak 9740634005\;\allowbreak 7636887608\;\allowbreak 0691642651\;\allowbreak 2968299711\;\allowbreak 8155619596\;\allowbreak 5417867435\;\allowbreak 1585014409\;\allowbreak 2219020172\;\allowbreak 9106628242\;\allowbreak 0749279538\;\allowbreak 9048991354\;\allowbreak 4668587896\;\allowbreak 253$ $(0)\dotstwo0288184438\;\allowbreak 0403458213\;\allowbreak 2564841498\;\allowbreak 5590778097\;\allowbreak 9827089337\;\allowbreak 1757925072\;\allowbreak 0461095100\;\allowbreak 8645533141\;\allowbreak 2103746397\;\allowbreak 6945244956\;\allowbreak 7723342939\;\allowbreak 4812680115\;\allowbreak 2737752161\;\allowbreak 3832853025\;\allowbreak 9365994236\;\allowbreak 3112391930\;\allowbreak 8357348703\;\allowbreak 170$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{.349}\enspace $(1)\dotstwo3037249283\;\allowbreak 6676217765\;\allowbreak 0429799426\;\allowbreak 9340974212\;\allowbreak 0343839541\;\allowbreak 5472779369\;\allowbreak 6275071633\;\allowbreak 2378223495\;\allowbreak 7020057306\;\allowbreak 5902578796\;\allowbreak 5616045845\;\allowbreak 272206$ $(2)\dotstwo8194842406\;\allowbreak 8767908309\;\allowbreak 4555873925\;\allowbreak 5014326647\;\allowbreak 5644699140\;\allowbreak 4011461318\;\allowbreak 0515759312\;\allowbreak 3209169054\;\allowbreak 4412607449\;\allowbreak 8567335243\;\allowbreak 5530085959\;\allowbreak 885386$ $(0)\dotstwo0286532951\;\allowbreak 2893982808\;\allowbreak 0229226361\;\allowbreak 0315186246\;\allowbreak 4183381088\;\allowbreak 8252148997\;\allowbreak 1346704871\;\allowbreak 0601719197\;\allowbreak 7077363896\;\allowbreak 8481375358\;\allowbreak 1661891117\;\allowbreak 478510$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{353}\enspace $(1)\dotstwo7932011331\;\allowbreak 4447592067\;\allowbreak 9886685552\;\allowbreak 40$; $(2)\dotstwo2096317280\;\allowbreak 4532577903\;\allowbreak 6827195467\;\allowbreak 42$; $(3)\dotstwo8696883852\;\allowbreak 6912181303\;\allowbreak 1161473087\;\allowbreak 81$; $(4)\dotstwo3512747875\;\allowbreak 3541076487\;\allowbreak 2521246458\;\allowbreak 92$; $(5)\dotstwo8356940509\;\allowbreak 9150141643\;\allowbreak 0594900849\;\allowbreak 85$; $(6)\dotstwo3994334277\;\allowbreak 6203966005\;\allowbreak 6657223796\;\allowbreak 03$; $(7)\dotstwo1841359773\;\allowbreak 3711048158\;\allowbreak 6402266288\;\allowbreak 95$; $(8)\dotstwo1558073654\;\allowbreak 3909348441\;\allowbreak 9263456090\;\allowbreak 65$; $(9)\dotstwo3626062322\;\allowbreak 9461756373\;\allowbreak 9376770538\;\allowbreak 24$; $(10)\dotstwo1529745042\;\allowbreak 4929178470\;\allowbreak 2549575070\;\allowbreak 82$; $(0)\dotstwo0283286118\;\allowbreak 9801699716\;\allowbreak 7138810198\;\allowbreak 30$;\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{359}\enspace $(1)\dotstwo3286908077\;\allowbreak 9944289693\;\allowbreak 5933147632\;\allowbreak 3119777158\;\allowbreak 7743732590\;\allowbreak 5292479108\;\allowbreak 6350974930\;\allowbreak 3621169916\;\allowbreak 4345403899\;\allowbreak 7214484679\;\allowbreak 6657381615\;\allowbreak 5988857938\;\allowbreak 7186629526\;\allowbreak 4623955431\;\allowbreak 7548746518\;\allowbreak 1058485821\;\allowbreak 7270194986\;\allowbreak 072423398$ $(0)\dotstwo0278551532\;\allowbreak 0334261838\;\allowbreak 4401114206\;\allowbreak 1281337047\;\allowbreak 3537604456\;\allowbreak 8245125348\;\allowbreak 1894150417\;\allowbreak 8272980501\;\allowbreak 3927576601\;\allowbreak 6713091922\;\allowbreak 0055710306\;\allowbreak 4066852367\;\allowbreak 6880222841\;\allowbreak 2256267409\;\allowbreak 4707520891\;\allowbreak 3649025069\;\allowbreak 6378830083\;\allowbreak 565459610$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{361}\enspace $(0)\dotstwo0277008310\;\allowbreak 2493074792\;\allowbreak 2437673130\;\allowbreak 1939058171\;\allowbreak 7451523545\;\allowbreak 7063711911\;\allowbreak 3573407202\;\allowbreak 2160664819\;\allowbreak 9445983379\;\allowbreak 5013850415\;\allowbreak 5124653739\;\allowbreak 6121883656\;\allowbreak 5096952908\;\allowbreak 5872576177\;\allowbreak 2853185595\;\allowbreak 5678670360\;\allowbreak 1108033240\;\allowbreak 9972299168\;\allowbreak 9750692520\;\allowbreak 7756232686\;\allowbreak 9806094182\;\allowbreak 8254847645\;\allowbreak 4293628808\;\allowbreak 8642659279\;\allowbreak 7783933518\;\allowbreak 0055401662\;\allowbreak 0498614958\;\allowbreak 4487534626\;\allowbreak 0387811634\;\allowbreak 3490304709\;\allowbreak 1412742382\;\allowbreak 2714681440\;\allowbreak 4432132963\;\allowbreak 9889196675\;\allowbreak 90$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{367}\enspace $(0)\dotstwo0272479564\;\allowbreak 0326975476\;\allowbreak 8392370572\;\allowbreak 2070844686\;\allowbreak 6485013623\;\allowbreak 9782016348\;\allowbreak 7738419618\;\allowbreak 5286103542\;\allowbreak 2343324250\;\allowbreak 6811989100\;\allowbreak 8174386920\;\allowbreak 9809264305\;\allowbreak 1771117166\;\allowbreak 2125340599\;\allowbreak 4550408719\;\allowbreak 3460490463\;\allowbreak 2152588555\;\allowbreak 8583106267\;\allowbreak 0299727520\;\allowbreak 4359673024\;\allowbreak 5231607629\;\allowbreak 4277929155\;\allowbreak 3133514986\;\allowbreak 3760217983\;\allowbreak 6512261580\;\allowbreak 3814713896\;\allowbreak 4577656675\;\allowbreak 7493188010\;\allowbreak 8991825613\;\allowbreak 0790190735\;\allowbreak 6948228882\;\allowbreak 8337874659\;\allowbreak 4005449591\;\allowbreak 2806539509\;\allowbreak 5367847411\;\allowbreak 4441416893\;\allowbreak 732970$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{373}\enspace $(1)\dotstwo1983914209\;\allowbreak 1152815013\;\allowbreak 4048257372\;\allowbreak 6541554959\;\allowbreak 7855227882\;\allowbreak 0375335120\;\allowbreak 6434316353\;\allowbreak 8873994638\;\allowbreak 0697050938\;\allowbreak 3378016085\;\allowbreak 7908847184\;\allowbreak 9865951742\;\allowbreak 6273458445\;\allowbreak 0402144772\;\allowbreak 1179624664\;\allowbreak 8793565683\;\allowbreak 6461126005\;\allowbreak 3619302949\;\allowbreak 061662$ $(0)\dotstwo0268096514\;\allowbreak 7453083109\;\allowbreak 9195710455\;\allowbreak 7640750670\;\allowbreak 2412868632\;\allowbreak 7077747989\;\allowbreak 2761394101\;\allowbreak 8766756032\;\allowbreak 1715817694\;\allowbreak 3699731903\;\allowbreak 4852546916\;\allowbreak 8900804289\;\allowbreak 5442359249\;\allowbreak 3297587131\;\allowbreak 3672922252\;\allowbreak 0107238605\;\allowbreak 8981233243\;\allowbreak 9678284182\;\allowbreak 305630$\par\smallskip

\par\endgroup

\SourceLeaf{428}%
\begingroup\raggedright
\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{379}\enspace $(0)\dotstwo0263852242\;\allowbreak 7440633245\;\allowbreak 3825857519\;\allowbreak 7889182058\;\allowbreak 0474934036\;\allowbreak 9393139841\;\allowbreak 6886543535\;\allowbreak 6200527704\;\allowbreak 4854881266\;\allowbreak 4907651715\;\allowbreak 0395778364\;\allowbreak 1160949868\;\allowbreak 0738786279\;\allowbreak 6833773087\;\allowbreak 0712401055\;\allowbreak 4089709762\;\allowbreak 5329815303\;\allowbreak 4300791556\;\allowbreak 7282321899\;\allowbreak 7361477572\;\allowbreak 5593667546\;\allowbreak 1741424802\;\allowbreak 1108179419\;\allowbreak 5250659630\;\allowbreak 6068601583\;\allowbreak 1134564643\;\allowbreak 7794722955\;\allowbreak 1451187335\;\allowbreak 0923482849\;\allowbreak 6042216358\;\allowbreak 8390501319\;\allowbreak 2612137203\;\allowbreak 1662269129\;\allowbreak 2875989445\;\allowbreak 9102902374\;\allowbreak 6701846965\;\allowbreak 6992084432\;\allowbreak 71767810$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{383}\enspace $(0)\dotstwo0261096605\;\allowbreak 7441253263\;\allowbreak 7075718015\;\allowbreak 6657963446\;\allowbreak 4751958224\;\allowbreak 5430809399\;\allowbreak 4778067885\;\allowbreak 1174934725\;\allowbreak 8485639686\;\allowbreak 6840731070\;\allowbreak 4960835509\;\allowbreak 1383812010\;\allowbreak 4438642297\;\allowbreak 6501305483\;\allowbreak 0287206266\;\allowbreak 3185378590\;\allowbreak 0783289817\;\allowbreak 2323759791\;\allowbreak 1227154046\;\allowbreak 9973890339\;\allowbreak 4255874673\;\allowbreak 6292428198\;\allowbreak 4334203655\;\allowbreak 3524804177\;\allowbreak 5456919060\;\allowbreak 0522193211\;\allowbreak 4882506527\;\allowbreak 4151436031\;\allowbreak 3315926892\;\allowbreak 9503916449\;\allowbreak 0861618798\;\allowbreak 9556135770\;\allowbreak 2349869451\;\allowbreak 6971279373\;\allowbreak 3681462140\;\allowbreak 9921671018\;\allowbreak 2767624020\;\allowbreak 8877284595\;\allowbreak 30$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{389}\enspace $(0)\dotstwo0257069408\;\allowbreak 7403598971\;\allowbreak 7223650385\;\allowbreak 6041131105\;\allowbreak 3984575835\;\allowbreak 4755784061\;\allowbreak 6966580976\;\allowbreak 8637532133\;\allowbreak 6760925449\;\allowbreak 8714652956\;\allowbreak 2982005141\;\allowbreak 3881748071\;\allowbreak 9794344473\;\allowbreak 0077120822\;\allowbreak 6221079691\;\allowbreak 5167095115\;\allowbreak 6812339331\;\allowbreak 6195372750\;\allowbreak 6426735218\;\allowbreak 5089974293\;\allowbreak 0591259640\;\allowbreak 1028277634\;\allowbreak 9614395886\;\allowbreak 8894601542\;\allowbreak 4164524421\;\allowbreak 5938303341\;\allowbreak 9023136246\;\allowbreak 7866323907\;\allowbreak 4550128534\;\allowbreak 7043701799\;\allowbreak 4858611825\;\allowbreak 1928020565\;\allowbreak 5526992287\;\allowbreak 9177377892\;\allowbreak 0308483290\;\allowbreak 4884318766\;\allowbreak 0668380462\;\allowbreak 7249357326\;\allowbreak 47814910$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{397}\enspace $(1)\dotstwo3501259445\;\allowbreak 8438287153\;\allowbreak 6523929471\;\allowbreak 0327455919\;\allowbreak 3954659949\;\allowbreak 6221662468\;\allowbreak 5138539042\;\allowbreak 8211586901\;\allowbreak 7632241813\;\allowbreak 602015113$; $(2)\dotstwo5667506297\;\allowbreak 2292191435\;\allowbreak 7682619647\;\allowbreak 3551637279\;\allowbreak 5969773299\;\allowbreak 7481108312\;\allowbreak 3425692695\;\allowbreak 2141057934\;\allowbreak 5088161209\;\allowbreak 068010075$; $(3)\dotstwo3778337531\;\allowbreak 4861460957\;\allowbreak 1788413098\;\allowbreak 2367758186\;\allowbreak 3979848866\;\allowbreak 4987405541\;\allowbreak 5617128463\;\allowbreak 4760705289\;\allowbreak 6725440806\;\allowbreak 045340050$; $(0)\dotstwo0251889168\;\allowbreak 7657430730\;\allowbreak 4785894206\;\allowbreak 5491183879\;\allowbreak 0931989924\;\allowbreak 4332493702\;\allowbreak 7707808564\;\allowbreak 2317380352\;\allowbreak 6448362720\;\allowbreak 303022670$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{401}\enspace $(1)\dotstwo7381546134\;\allowbreak 6633416458\;\allowbreak 8528678304\;\allowbreak 2394014962\;\allowbreak 5935162094\;\allowbreak 7630922693\;\allowbreak 2668329177\;\allowbreak 0573566084\;\allowbreak 7880299251\;\allowbreak 8703241895\;\allowbreak 2618453865\;\allowbreak 3366583541\;\allowbreak 1471321695\;\allowbreak 7605985037\;\allowbreak 4064837905\;\allowbreak 2369077306\;\allowbreak 7331670822\;\allowbreak 9426433915\;\allowbreak 2119700748\;\allowbreak 1296758104$ $(0)\dotstwo0249376558\;\allowbreak 6034912718\;\allowbreak 2044887780\;\allowbreak 5486284289\;\allowbreak 2768079800\;\allowbreak 4987531172\;\allowbreak 0698254364\;\allowbreak 0897755610\;\allowbreak 9725685785\;\allowbreak 5361596009\;\allowbreak 9750623441\;\allowbreak 3965087281\;\allowbreak 7955112219\;\allowbreak 4513715710\;\allowbreak 7231920199\;\allowbreak 5012468827\;\allowbreak 9301745635\;\allowbreak 9102244389\;\allowbreak 0274314214\;\allowbreak 4638403990$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{409}\enspace $(1)\dotstwo2542787286\;\allowbreak 0635696821\;\allowbreak 5158924205\;\allowbreak 3789731051\;\allowbreak 3447432762\;\allowbreak 8361858190\;\allowbreak 7090464547\;\allowbreak 6772616136\;\allowbreak 9193154034\;\allowbreak 2298288508\;\allowbreak 5574572127\;\allowbreak 1393643031\;\allowbreak 7848410757\;\allowbreak 9462102689\;\allowbreak 4865525672\;\allowbreak 3716381418\;\allowbreak 0929095354\;\allowbreak 5232273838\;\allowbreak 6308068459\;\allowbreak 6577017114\;\allowbreak 9144$ $(0)\dotstwo0244498777\;\allowbreak 5061124694\;\allowbreak 3765281173\;\allowbreak 5941320293\;\allowbreak 3985330073\;\allowbreak 3496332518\;\allowbreak 3374083129\;\allowbreak 5843520782\;\allowbreak 3960880195\;\allowbreak 5990220048\;\allowbreak 8997555012\;\allowbreak 2249388753\;\allowbreak 0562347188\;\allowbreak 2640586797\;\allowbreak 0660146699\;\allowbreak 2665036674\;\allowbreak 8166259168\;\allowbreak 7041564792\;\allowbreak 1760391198\;\allowbreak 0440097799\;\allowbreak 5110$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{419}\enspace $(0)\dotstwo0238663484\;\allowbreak 4868735083\;\allowbreak 5322195704\;\allowbreak 0572792362\;\allowbreak 7684964200\;\allowbreak 4773269689\;\allowbreak 7374701670\;\allowbreak 6443914081\;\allowbreak 1455847255\;\allowbreak 3699284009\;\allowbreak 5465393794\;\allowbreak 7494033412\;\allowbreak 8878281622\;\allowbreak 9116945107\;\allowbreak 3985680190\;\allowbreak 9307875894\;\allowbreak 9880668257\;\allowbreak 7565632458\;\allowbreak 2338902147\;\allowbreak 9713603818\;\allowbreak 6157517899\;\allowbreak 7613365155\;\allowbreak 1312649164\;\allowbreak 6778042959\;\allowbreak 4272076372\;\allowbreak 3150357995\;\allowbreak 2267303102\;\allowbreak 6252983293\;\allowbreak 5560859188\;\allowbreak 5441527446\;\allowbreak 3007159904\;\allowbreak 5346062052\;\allowbreak 5059665871\;\allowbreak 1217183770\;\allowbreak 8830548926\;\allowbreak 0143198090\;\allowbreak 6921241050\;\allowbreak 1183317422\;\allowbreak 4343675417\;\allowbreak 6610978520\;\allowbreak 2863961813\;\allowbreak 84248210$\par\smallskip

\par\endgroup

\SourceLeaf{429}%
\begingroup\raggedright
\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{421}\enspace $(1)\dotstwo2826603325\;\allowbreak 4156769596\;\allowbreak 1995249406\;\allowbreak 1757719714\;\allowbreak \mathord{.}9643705463\;\allowbreak 1828978622\;\allowbreak 3277909738\;\allowbreak 7173396674\;\allowbreak 5843230403\;\allowbreak 8004750593\;\allowbreak 8242280285\;\allowbreak 0356294536\;\allowbreak 8171021377\;\allowbreak 6722090261$ $(2)\dotstwo2636579572\;\allowbreak 4465558194\;\allowbreak 7743467933\;\allowbreak 4916864608\;\allowbreak 0760095011\;\allowbreak 8764845605\;\allowbreak 7007125890\;\allowbreak 7363420427\;\allowbreak 5534441805\;\allowbreak 2256532066\;\allowbreak 5083135391\;\allowbreak 9239904988\;\allowbreak 1235154394\;\allowbreak 2992874109$ $(0)\dotstwo0237529691\;\allowbreak 2114014251\;\allowbreak 7814726840\;\allowbreak 8551068883\;\allowbreak 6104513064\;\allowbreak 1330166270\;\allowbreak 7838479809\;\allowbreak 9762470308\;\allowbreak 7885985748\;\allowbreak 2185273159\;\allowbreak 1448931116\;\allowbreak 3895486935\;\allowbreak 8669833729\;\allowbreak 2161520190$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{431}\enspace $(1)\dotstwo4872389791\;\allowbreak 1832946635\;\allowbreak 7308584686\;\allowbreak 7749419953\;\allowbreak 5962877030\;\allowbreak 1624129930\;\allowbreak 3944315545\;\allowbreak 2436194895\;\allowbreak 5916473317\;\allowbreak 8654292343\;\allowbreak 3874709976\;\allowbreak 7981438515\;\allowbreak 0812064965\;\allowbreak 1972197772\;\allowbreak 6218097447\;\allowbreak 7958236658\;\allowbreak 9327146171\;\allowbreak 6937354988\;\allowbreak 3990719257\;\allowbreak 5406032482\;\allowbreak 5986078886\;\allowbreak 31090$ $(0)\dotstwo0232018561\;\allowbreak 4849187935\;\allowbreak 0348027842\;\allowbreak 2273781902\;\allowbreak 5522041763\;\allowbreak 3410672853\;\allowbreak 8283062645\;\allowbreak 0116009280\;\allowbreak 7424593967\;\allowbreak 5174013921\;\allowbreak 1136890951\;\allowbreak 2761020881\;\allowbreak 6705336426\;\allowbreak 9141531322\;\allowbreak 5058004640\;\allowbreak 3712296983\;\allowbreak 7587006960\;\allowbreak 5568445475\;\allowbreak 6380510440\;\allowbreak 8352668213\;\allowbreak 4570765661\;\allowbreak 25290$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{433}\enspace $(0)\dotstwo0230946882\;\allowbreak 2170900692\;\allowbreak 8406466512\;\allowbreak 7020785219\;\allowbreak 3995381062\;\allowbreak 3556581986\;\allowbreak 1431870669\;\allowbreak 7459584295\;\allowbreak 6120092378\;\allowbreak 7528868360\;\allowbreak 2771362586\;\allowbreak 6050808314\;\allowbreak 0877598152\;\allowbreak 4249422632\;\allowbreak 7944572748\;\allowbreak 2678983833\;\allowbreak 7182448036\;\allowbreak 9515011547\;\allowbreak 3441108545\;\allowbreak 0346420323\;\allowbreak 3256351039\;\allowbreak 2609699769\;\allowbreak 0531177829\;\allowbreak 0993071593\;\allowbreak 5334872979\;\allowbreak 2147806004\;\allowbreak 6189376443\;\allowbreak 4180138568\;\allowbreak 1293302540\;\allowbreak 4157043879\;\allowbreak 9076212471\;\allowbreak 1316397228\;\allowbreak 6374133949\;\allowbreak 1916859122\;\allowbreak 4018475750\;\allowbreak 5773672055\;\allowbreak 4272517321\;\allowbreak 0161662817\;\allowbreak 5519630484\;\allowbreak 9884526558\;\allowbreak 8914549653\;\allowbreak 5796766743\;\allowbreak 6489607390\;\allowbreak 30$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{439}\enspace $(1)\dotstwo4920273348\;\allowbreak 5193621867\;\allowbreak 8815489749\;\allowbreak 4305239179\;\allowbreak 9544419134\;\allowbreak 3963553530\;\allowbreak 7517084282\;\allowbreak 4601366742\;\allowbreak 5968109339\;\allowbreak 4077448747\;\allowbreak 1526195899\;\allowbreak 7722095671\;\allowbreak 9817767653\;\allowbreak 7585421412\;\allowbreak 3006833712\;\allowbreak 9840546697\;\allowbreak 0387243735\;\allowbreak 7630979498\;\allowbreak 8610478359\;\allowbreak 9088838268\;\allowbreak 7927107061\;\allowbreak 503416856$ $(0)\dotstwo0227790432\;\allowbreak 8018223234\;\allowbreak 6241457858\;\allowbreak 7699316628\;\allowbreak 7015945330\;\allowbreak 2961275626\;\allowbreak 4236902050\;\allowbreak 1138952164\;\allowbreak 0091116173\;\allowbreak 1207289293\;\allowbreak 8496583143\;\allowbreak 5079726651\;\allowbreak 4806378132\;\allowbreak 1184510250\;\allowbreak 5694760820\;\allowbreak 0455580865\;\allowbreak 6036446469\;\allowbreak 2482915717\;\allowbreak 5398633257\;\allowbreak 4031890660\;\allowbreak 5922551252\;\allowbreak 847380410$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{443}\enspace $(1)\dotstwo4176072234\;\allowbreak 7629796839\;\allowbreak 7291196388\;\allowbreak 2618510158\;\allowbreak 0135440180\;\allowbreak 5869574492\;\allowbreak 0993227990\;\allowbreak 9706546275\;\allowbreak 3950338600\;\allowbreak 4514672686\;\allowbreak 2302483069\;\allowbreak 9774266365\;\allowbreak 6884875846\;\allowbreak 5011286681\;\allowbreak 7155756207\;\allowbreak 6749435665\;\allowbreak 9142212189\;\allowbreak 6162528216\;\allowbreak 7042889390\;\allowbreak 5191873589\;\allowbreak 1647855530\;\allowbreak 4740406320\;\allowbreak 5$ $(0)\dotstwo0225733634\;\allowbreak 3115124153\;\allowbreak 4988713318\;\allowbreak 2844243792\;\allowbreak 3250564334\;\allowbreak 0857787810\;\allowbreak 3837471783\;\allowbreak 2957110609\;\allowbreak 4808126410\;\allowbreak 8352144469\;\allowbreak 5259593679\;\allowbreak 4582392776\;\allowbreak 5237020316\;\allowbreak 0270880361\;\allowbreak 1738148984\;\allowbreak 1986455981\;\allowbreak 9413092550\;\allowbreak 7900677200\;\allowbreak 9029345372\;\allowbreak 4604966139\;\allowbreak 9548532731\;\allowbreak 3769751693\;\allowbreak 0$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{449}\enspace $(1)\dotstwo7572383073\;\allowbreak 4966592427\;\allowbreak 6169265033\;\allowbreak 40$; $(2)\dotstwo7461024498\;\allowbreak 8864142538\;\allowbreak 9755011135\;\allowbreak 85$; $(3)\dotstwo3674832962\;\allowbreak 1380846325\;\allowbreak 1670378619\;\allowbreak 15$; $(4)\dotstwo4944320712\;\allowbreak 6948775055\;\allowbreak 6792873051\;\allowbreak 22$; $(5)\dotstwo8106904231\;\allowbreak 6258351893\;\allowbreak 0957683741\;\allowbreak 64$; $(6)\dotstwo5634743875\;\allowbreak 2783964365\;\allowbreak 2561247216\;\allowbreak 03$; $(7)\dotstwo1581291759\;\allowbreak 4654788418\;\allowbreak 7082405345\;\allowbreak 21$; $(8)\dotstwo3763919821\;\allowbreak 8262806236\;\allowbreak 0801781737\;\allowbreak 19$; $(9)\dotstwo7973273942\;\allowbreak 0935412026\;\allowbreak 7260579064\;\allowbreak 58$; $(10)\dotstwo1091314031\;\allowbreak 1804008908\;\allowbreak 6859688195\;\allowbreak 99$; $(11)\dotstwo7104677060\;\allowbreak 1336302895\;\allowbreak 3229398663\;\allowbreak 69$; $(12)\dotstwo1559020044\;\allowbreak 5434298440\;\allowbreak 9799554565\;\allowbreak 70$; $(13)\dotstwo3006681514\;\allowbreak 4766146993\;\allowbreak 3184855233\;\allowbreak 85$; $(0)\dotstwo0222717149\;\allowbreak 2204899777\;\allowbreak 2828507795\;\allowbreak 10$\par\smallskip

\par\endgroup

\SourceLeaf{430}%
\begingroup\raggedright
\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{457}\enspace $(1)\dotstwo7768052516\;\allowbreak 4113785557\;\allowbreak 9868708971\;\allowbreak 5536105032\;\allowbreak 8227571115\;\allowbreak 9737417943\;\allowbreak 1072210065\;\allowbreak 6455142231\;\allowbreak 9474835886\;\allowbreak 2144420131\;\allowbreak 2910284463\;\allowbreak 8949671772\;\allowbreak 4288840262\;\allowbreak 5820568927\;\allowbreak 7899343544\;\allowbreak 85$ $(2)\dotstwo0765864332\;\allowbreak 6039387308\;\allowbreak 5339168490\;\allowbreak 1531728665\;\allowbreak 2078774617\;\allowbreak 0678336980\;\allowbreak 3063457330\;\allowbreak 4157549234\;\allowbreak 1356673960\;\allowbreak 6126914660\;\allowbreak 8315098468\;\allowbreak 2713347921\;\allowbreak 2253829321\;\allowbreak 6630196936\;\allowbreak 5426695842\;\allowbreak 45$ $(0)\dotstwo0218818380\;\allowbreak 7439824945\;\allowbreak 2954048140\;\allowbreak 0437636761\;\allowbreak 4879649890\;\allowbreak 5908096280\;\allowbreak 0875273522\;\allowbreak 9759299781\;\allowbreak 1816192560\;\allowbreak 1750547045\;\allowbreak 9518599562\;\allowbreak 3632385120\;\allowbreak 3501094091\;\allowbreak 9037199124\;\allowbreak 7264770240\;\allowbreak 70$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{461}\enspace $(0)\dotstwo0216919739\;\allowbreak 6963123644\;\allowbreak 2516268980\;\allowbreak \mathord{.}4772234273\;\allowbreak 3188720173\;\allowbreak 5357917570\;\allowbreak 4989154013\;\allowbreak 0151843817\;\allowbreak 7874186550\;\allowbreak 9761388286\;\allowbreak 3340563991\;\allowbreak 3232104121\;\allowbreak 4750542299\;\allowbreak 3492407809\;\allowbreak 1106290672\;\allowbreak 4511930585\;\allowbreak 6832971800\;\allowbreak 4338394793\;\allowbreak 9262472885\;\allowbreak 0325379609\;\allowbreak 5444685466\;\allowbreak 3774403470\;\allowbreak 7158351409\;\allowbreak 9783080260\;\allowbreak 3036876355\;\allowbreak 7483731019\;\allowbreak 5227765726\;\allowbreak 6811279826\;\allowbreak 4642082429\;\allowbreak 5010845986\;\allowbreak 9848156182\;\allowbreak 2125813449\;\allowbreak 0238611713\;\allowbreak 6659436008\;\allowbreak 6767895878\;\allowbreak 5249457700\;\allowbreak 6507592190\;\allowbreak 8893709327\;\allowbreak 5488069414\;\allowbreak 3167028199\;\allowbreak 5661605206\;\allowbreak 0737527114\;\allowbreak 9674620390\;\allowbreak 4555314533\;\allowbreak 6225596529\;\allowbreak 2841648590$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{463}\enspace $(1)\dotstwo7580993520\;\allowbreak 5183585313\;\allowbreak 1749460043\;\allowbreak 1965442764\;\allowbreak 5788336933\;\allowbreak 0453563714\;\allowbreak 9028077753\;\allowbreak 7796976241\;\allowbreak 9006479481\;\allowbreak 6414686825\;\allowbreak 0539956803\;\allowbreak 4557235421\;\allowbreak 1663066954\;\allowbreak 6436285097\;\allowbreak 1922246220\;\allowbreak 3023$ $(2)\dotstwo9092872570\;\allowbreak 1943844492\;\allowbreak 4406047516\;\allowbreak 1987041036\;\allowbreak 7170626349\;\allowbreak 8920086393\;\allowbreak 0885529157\;\allowbreak 6673866090\;\allowbreak 7127429805\;\allowbreak 6155507559\;\allowbreak 3952483801\;\allowbreak 2958963282\;\allowbreak 9373650107\;\allowbreak 9913606911\;\allowbreak 4470842332\;\allowbreak 6133$ $(0)\dotstwo0215982721\;\allowbreak 3822894168\;\allowbreak 4665226781\;\allowbreak 8574514038\;\allowbreak 8768898488\;\allowbreak 1209503239\;\allowbreak 7408207343\;\allowbreak 4125269978\;\allowbreak 4017278617\;\allowbreak 7105831533\;\allowbreak 4773218142\;\allowbreak 5485961123\;\allowbreak 1101511879\;\allowbreak 0496760259\;\allowbreak 1792656587\;\allowbreak 4730$\par\smallskip

\par\begingroup\small\setlength{\arraycolsep}{1.4pt}
\[\left[\begin{array}{l*{18}{r}}
\text{Theiler . . . . . . } & 3 & 9 & 11 & 13 & 27 & 31 & 37 & 41 & 43 & 53 & 67 & 71 & 73 & 79 & 81 & 83 & 89 & 101\\
\text{Primitivwurzel . .} & 2 & 2 & 2 & 6 & 2 & 17 & 5 & 6 & 28 & 26 & 12 & 62 & 5 & 29 & 11 & 50 & 30 & 2
\end{array}\right.\]
\endgroup

\par\begingroup\small\setlength{\arraycolsep}{1.4pt}
\[\begin{array}{l*{15}{r}}
\text{Theiler . . . . . } & 103 & 107 & 121 & 127 & 137 & 139 & 151 & 157 & 163 & 169 & 173 & 191 & 197 & 199 & 211\\
\text{Primitivwurzel . .} & 6 & 63 & 35 & 106 & 12 & 92 & 114 & 18 & 70 & 137 & 82 & 157 & 73 & 127 & 7
\end{array}\]
\endgroup

\par\begingroup\small\setlength{\arraycolsep}{1.4pt}
\[\begin{array}{l*{15}{r}}
\text{Theiler . . . . . } & 227 & 239 & 241 & 243 & 251 & 271 & 277 & 281 & 283 & 293 & 307 & 311 & 317 & 331 & 347\\
\text{Primitivwurzel . .} & 163 & 35 & 14 & 65 & 111 & 6 & 80 & 54 & 259 & 89 & 138 & 258 & 71 & 37 & 125
\end{array}\]
\endgroup

\par\begingroup\small\setlength{\arraycolsep}{1.4pt}
\[\left.\begin{array}{l*{14}{r}}
\text{Theiler . . . . . } & 349 & 353 & 359 & 373 & 397 & 401 & 409 & 421 & 431 & 439 & 443 & 449 & 457 & 463\\
\text{Primitivwurzel . .} & 220 & 28 & 299 & 82 & 133 & 190 & 174 & 54 & 21 & 285 & 240 & 34 & 264 & 174
\end{array}\right]\]
\endgroup

\par\endgroup

\SourceLeaf{431}%
\begingroup\raggedright
\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{467}\enspace $2141327623\;\allowbreak 1263383297\;\allowbreak 6445396145\;\allowbreak 6102783725\;\allowbreak 9100642398\;\allowbreak 2869379014\;\allowbreak 9892933618\;\allowbreak 8436830835\;\allowbreak 1177730192\;\allowbreak 7194860813\;\allowbreak 7044967880\;\allowbreak 0856531049\;\allowbreak 2505353319\;\allowbreak 0578158458\;\allowbreak 2441113490\;\allowbreak 3640256959\;\allowbreak 3147751605\;\allowbreak 9957173447\;\allowbreak 5374732334\;\allowbreak 0471092077\;\allowbreak 0877944325\;\allowbreak 4817987152\;\allowbreak 0342612419\;\allowbreak 700\underline{2141327}\quad\mathinner{.\,.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{479}\enspace $2087682672\;\allowbreak 2338204592\;\allowbreak 9018789144\;\allowbreak 0501043841\;\allowbreak 3361169102\;\allowbreak 2964509394\;\allowbreak 5720250521\;\allowbreak 9206680584\;\allowbreak 5511482254\;\allowbreak 6972860125\;\allowbreak 2609603340\;\allowbreak 2922755741\;\allowbreak 1273486430\;\allowbreak 0626304801\;\allowbreak 6701461377\;\allowbreak 8705636743\;\allowbreak 2150313152\;\allowbreak 4008350730\;\allowbreak 6889352818\;\allowbreak 3716075156\;\allowbreak 5762004175\;\allowbreak 3653444676\;\allowbreak 4091858037\;\allowbreak 578288100\underline{2}\quad\mathinner{.\,.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{487}\enspace $2053388090\;\allowbreak 3490759753\;\allowbreak 5934291581\;\allowbreak 1088295687\;\allowbreak 8850102669\;\allowbreak 4045174537\;\allowbreak 9876796714\;\allowbreak 5790554414\;\allowbreak 7843942505\;\allowbreak 1334702258\;\allowbreak 7268993839\;\allowbreak 8357289527\;\allowbreak 7207392197\;\allowbreak 1252566735\;\allowbreak 1129363449\;\allowbreak 6919917864\;\allowbreak 4763860369\;\allowbreak 6098562628\;\allowbreak 3367556468\;\allowbreak 1724845995\;\allowbreak 8932238193\;\allowbreak 0184804928\;\allowbreak 1314163377\;\allowbreak 8234086242\;\allowbreak 2997946611\;\allowbreak 9096509240\;\allowbreak 2464065708\;\allowbreak 4188911704\;\allowbreak 3121149897\;\allowbreak 3305954825\;\allowbreak 4620123203\;\allowbreak 2854209445\;\allowbreak 5852156057\;\allowbreak 4948665297\;\allowbreak 7412731006\;\allowbreak 1601642710\;\allowbreak 4722792607\;\allowbreak 8028747433\;\allowbreak 2648870636\;\allowbreak 5503080082\;\allowbreak 1355236139\;\allowbreak 6303901437\;\allowbreak 3716632443\;\allowbreak 5318275154\;\allowbreak 0041067761\;\allowbreak 8069815195\;\allowbreak 0718685831\;\allowbreak 6221765913\;\allowbreak 757700\underline{2053}\quad\mathinner{.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{491}\enspace $2036659877\;\allowbreak 8004073319\;\allowbreak 7556008146\;\allowbreak 6395112016\;\allowbreak 2932790224\;\allowbreak 0325865580\;\allowbreak 4480651731\;\allowbreak 1608961303\;\allowbreak 4623217922\;\allowbreak 6069246435\;\allowbreak 8452138492\;\allowbreak 8716904276\;\allowbreak 9857433808\;\allowbreak 5539714867\;\allowbreak 6171079429\;\allowbreak 7352342158\;\allowbreak 8594704684\;\allowbreak 3177189409\;\allowbreak 3686354378\;\allowbreak 8187372708\;\allowbreak 7576374745\;\allowbreak 4175152749\;\allowbreak 4908350305\;\allowbreak 4989816700\;\allowbreak 6109979633\;\allowbreak 4012219959\;\allowbreak 2668024439\;\allowbreak 9185336048\;\allowbreak 8798370672\;\allowbreak 0977596741\;\allowbreak 3441955193\;\allowbreak 4826883910\;\allowbreak 3869653767\;\allowbreak 8207739307\;\allowbreak 5356415478\;\allowbreak 6150712830\;\allowbreak 9572301425\;\allowbreak 6619144602\;\allowbreak 8513238289\;\allowbreak 2057026476\;\allowbreak 5784114052\;\allowbreak 9531568228\;\allowbreak 1059063136\;\allowbreak 4562118126\;\allowbreak 2729124236\;\allowbreak 2525458248\;\allowbreak 4725050916\;\allowbreak 4969450101\;\allowbreak 8329938900\quad\mathinner{.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{499}\enspace $2004008016\;\allowbreak 0320641282\;\allowbreak 5651302605\;\allowbreak 2104208416\;\allowbreak 8336673346\;\allowbreak 6933867735\;\allowbreak 4709418837\;\allowbreak 6753507014\;\allowbreak 0280561122\;\allowbreak 2444889779\;\allowbreak 5591182364\;\allowbreak 7294589178\;\allowbreak 3567134268\;\allowbreak 5370741482\;\allowbreak 9659318637\;\allowbreak 2745490981\;\allowbreak 9639278557\;\allowbreak 1142284569\;\allowbreak 1382765531\;\allowbreak 0621242484\;\allowbreak 9699398797\;\allowbreak 5951903807\;\allowbreak 6152304609\;\allowbreak 2184368737\;\allowbreak 4749498997\;\allowbreak 9959919839\;\allowbreak 6793587174\;\allowbreak 3486973947\;\allowbreak 8957915831\;\allowbreak 6633266533\;\allowbreak 0661322645\;\allowbreak 2905811623\;\allowbreak 2464929859\;\allowbreak 7194388777\;\allowbreak 5551102204\;\allowbreak 4088176352\;\allowbreak 7054108216\;\allowbreak 4328657314\;\allowbreak 6292585170\;\allowbreak 3406813627\;\allowbreak 2545090180\;\allowbreak 3607214428\;\allowbreak 8577154308\;\allowbreak 6172344689\;\allowbreak 3787575150\;\allowbreak 3006012024\;\allowbreak 0480961923\;\allowbreak 8476953907\;\allowbreak 8156312625\;\allowbreak 2505010020\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{503}\enspace $1988071570\;\allowbreak 5765407554\;\allowbreak 6719681908\;\allowbreak 5487077534\;\allowbreak 7912524850\;\allowbreak 8946322067\;\allowbreak 5944333996\;\allowbreak 0238568588\;\allowbreak 4691848906\;\allowbreak 5606361829\;\allowbreak 0258449304\;\allowbreak 1749502982\;\allowbreak 1073558648\;\allowbreak 1113320079\;\allowbreak 5228628230\;\allowbreak 6163021868\;\allowbreak 7872763419\;\allowbreak 4831013916\;\allowbreak 5009940357\;\allowbreak 8528827037\;\allowbreak 7733598409\;\allowbreak 5427435387\;\allowbreak 6739562624\;\allowbreak 2544731610\;\allowbreak 3379721669\;\allowbreak 9801192842\;\allowbreak 9423459244\;\allowbreak 5328031809\;\allowbreak 1451292246\;\allowbreak 5208747514\;\allowbreak 9105367793\;\allowbreak 2405566600\;\allowbreak 3976143141\;\allowbreak 1530815109\;\allowbreak 3439363817\;\allowbreak 0974155069\;\allowbreak 5825049701\;\allowbreak 7892644135\;\allowbreak 1888667992\;\allowbreak 0477137176\;\allowbreak 9383697813\;\allowbreak 1212723658\;\allowbreak 0516898608\;\allowbreak 3499005964\;\allowbreak 2147117296\;\allowbreak 2226640159\;\allowbreak 0457256461\;\allowbreak 2326043737\;\allowbreak 5745526838\;\allowbreak 9662027833\;\allowbreak 00\underline{19880715}\quad\mathinner{.\,.\,.\,.\,.}$\par\smallskip

\par\endgroup

\SourceLeaf{432}%
\begingroup\raggedright
\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{509}\enspace $1964636542\;\allowbreak 2396856581\;\allowbreak 5324165029\;\allowbreak 4695481335\;\allowbreak 9528487229\;\allowbreak 8624754420\;\allowbreak 4322200392\;\allowbreak 9273084479\;\allowbreak 3713163064\;\allowbreak 8330058939\;\allowbreak 0962671905\;\allowbreak 6974459724\;\allowbreak 9508840864\;\allowbreak 4400785854\;\allowbreak 6168958742\;\allowbreak 6326129666\;\allowbreak 0117878192\;\allowbreak 5343811394\;\allowbreak 8919449901\;\allowbreak 7681728880\;\allowbreak 1571709233\;\allowbreak 7917485265\;\allowbreak 2259332023\;\allowbreak 5756385068\;\allowbreak 7622789783\;\allowbreak 8899803536\;\allowbreak 3457760314\;\allowbreak 3418467583\;\allowbreak 4970530451\;\allowbreak 8664047151\;\allowbreak 2770137524\;\allowbreak 5579567779\;\allowbreak 9607072691\;\allowbreak 5520628683\;\allowbreak 6935166994\;\allowbreak 1060903732\;\allowbreak 8094302554\;\allowbreak 0275049115\;\allowbreak 9135559921\;\allowbreak 4145383104\;\allowbreak 1257367387\;\allowbreak 0333988212\;\allowbreak 1807465618\;\allowbreak 8605108055\;\allowbreak 0098231827\;\allowbreak 1119842829\;\allowbreak 0766208251\;\allowbreak 4734774066\;\allowbreak 7976424361\;\allowbreak 4931237721\;\allowbreak 02161100\underline{19}\quad\mathinner{.\,.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{521}\enspace $1919385796\;\allowbreak 5451055662\;\allowbreak 1880998080\;\allowbreak 6142034548\;\allowbreak 9443378119\;\allowbreak 00\underline{19}19\underline{3857}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{523}\enspace $1912045889\;\allowbreak 1013384321\;\allowbreak 2237093690\;\allowbreak 2485659655\;\allowbreak 8317399617\;\allowbreak 5908221797\;\allowbreak 3231357552\;\allowbreak 5812619502\;\allowbreak 8680688336\;\allowbreak 5200764818\;\allowbreak 3556405353\;\allowbreak 7284894837\;\allowbreak 4760994263\;\allowbreak 8623326959\;\allowbreak 8470363288\;\allowbreak 7189292543\;\allowbreak 0210325047\;\allowbreak 8011472275\;\allowbreak 3346080305\;\allowbreak 9273422562\;\allowbreak 1414913957\;\allowbreak 9349904397\;\allowbreak 7055449330\;\allowbreak 7839388145\;\allowbreak 3154875717\;\allowbreak 0172084130\;\allowbreak 0\underline{191204588}\quad\mathinner{.\,.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{529}\enspace $1890359168\;\allowbreak 2419659735\;\allowbreak 3497164461\;\allowbreak 2476370510\;\allowbreak 3969754253\;\allowbreak 3081285444\;\allowbreak 2344045368\;\allowbreak 6200378071\;\allowbreak 8336483931\;\allowbreak 9470699432\;\allowbreak 8922495274\;\allowbreak 1020793950\;\allowbreak 8506616257\;\allowbreak 0888468809\;\allowbreak 0737240075\;\allowbreak 6143667296\;\allowbreak 7863894139\;\allowbreak 8865784499\;\allowbreak 0548204158\;\allowbreak 7901701323\;\allowbreak 2514177693\;\allowbreak 7618147448\;\allowbreak 0151228733\;\allowbreak 4593572778\;\allowbreak 8279773156\;\allowbreak 8998109640\;\allowbreak 8317580340\;\allowbreak 2646502835\;\allowbreak 5387523629\;\allowbreak 4896030245\;\allowbreak 7466918714\;\allowbreak 5557655954\;\allowbreak 6313799621\;\allowbreak 9281663516\;\allowbreak 0680529300\;\allowbreak 5671077504\;\allowbreak 7258979206\;\allowbreak 0491493383\;\allowbreak 7429111531\;\allowbreak 1909262759\;\allowbreak 9243856332\;\allowbreak 7032136105\;\allowbreak 8601134215\;\allowbreak 5009451795\;\allowbreak 8412098298\;\allowbreak 6767485822\;\allowbreak 3062381852\;\allowbreak 5519848771\;\allowbreak 2665406427\;\allowbreak 2211720226\;\allowbreak 843100\underline{1890}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{541}\enspace $1848428835\;\allowbreak 4898336414\;\allowbreak 0480591497\;\allowbreak 2273567467\;\allowbreak 6524953789\;\allowbreak 2791127541\;\allowbreak 5896487985\;\allowbreak 2125693160\;\allowbreak 8133086876\;\allowbreak 1552680221\;\allowbreak 8114602587\;\allowbreak 8003696857\;\allowbreak 6709796672\;\allowbreak 8280961182\;\allowbreak 9944547134\;\allowbreak 9353049907\;\allowbreak 5785582255\;\allowbreak 0831792975\;\allowbreak 9704251386\;\allowbreak 3216266173\;\allowbreak 7523105360\;\allowbreak 4436229205\;\allowbreak 1756007393\;\allowbreak 7153419593\;\allowbreak 3456561922\;\allowbreak 3659889094\;\allowbreak 2698706099\;\allowbreak 8151571164\;\allowbreak 5101663385\;\allowbreak 9519408502\;\allowbreak 7726432532\;\allowbreak 3475046210\;\allowbreak 7208872458\;\allowbreak 4103512014\;\allowbreak 7874306839\;\allowbreak 1866913123\;\allowbreak 8447319778\;\allowbreak 1885397412\;\allowbreak 1996303142\;\allowbreak 3290203327\;\allowbreak 1719038817\;\allowbreak 0055452865\;\allowbreak 0646950092\;\allowbreak 4214417744\;\allowbreak 9168207024\;\allowbreak 0295748613\;\allowbreak 6783733826\;\allowbreak 2476894639\;\allowbreak 5563770794\;\allowbreak 8243992606\;\allowbreak 2846580406\;\allowbreak 6543438077\;\allowbreak 6340110905\;\allowbreak 7301293900\;\allowbreak \underline{1}848428835\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{547}\enspace $1828153564\;\allowbreak 8994515539\;\allowbreak 3053016453\;\allowbreak 3820840950\;\allowbreak 6398537477\;\allowbreak 1480804387\;\allowbreak 5685557586\;\allowbreak 8372943327\;\allowbreak 2394881170\;\allowbreak 0\underline{1}828153\underline{56}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{557}\enspace $1795332136\;\allowbreak 4452423698\;\allowbreak 3842010771\;\allowbreak 9928186714\;\allowbreak 5421903052\;\allowbreak 0646319569\;\allowbreak 1202872531\;\allowbreak 4183123877\;\allowbreak 9174147217\;\allowbreak 2351885098\;\allowbreak 7432675044\;\allowbreak 8833034111\;\allowbreak 3105924596\;\allowbreak 0502692998\;\allowbreak 2046678635\;\allowbreak 5475763016\;\allowbreak 1579892280\;\allowbreak 0718132854\;\allowbreak 5780969479\;\allowbreak 3536804308\;\allowbreak 7971274685\;\allowbreak 8168761220\;\allowbreak 8258527827\;\allowbreak 6481149012\;\allowbreak 5673249551\;\allowbreak 1669658886\;\allowbreak 8940754039\;\allowbreak 49730700\underline{17}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{563}\enspace $1776198934\;\allowbreak 2806394316\;\allowbreak 1634103019\;\allowbreak 5381882770\;\allowbreak 8703374777\;\allowbreak 9751332149\;\allowbreak 2007104795\;\allowbreak 7371225577\;\allowbreak 2646536412\;\allowbreak 0781527531\;\allowbreak 0834813499\;\allowbreak 1119005328\;\allowbreak 5968028419\;\allowbreak 1829484902\;\allowbreak 3090586145\;\allowbreak 6483126110\;\allowbreak 1243339253\;\allowbreak 9964476021\;\allowbreak 3143872113\;\allowbreak 6767317939\;\allowbreak 6092362344\;\allowbreak 5825932504\;\allowbreak 4404973357\;\allowbreak 0159857904\;\allowbreak 0852575488\;\allowbreak 4547069271\;\allowbreak 7584369449\;\allowbreak 3783303730\;\allowbreak 0\underline{1}7761989\underline{3}\quad\mathinner{.\,.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{569}\enspace $1757469244\;\allowbreak 2882249560\;\allowbreak 6326889279\;\allowbreak 4376098418\;\allowbreak 2776801405\;\allowbreak 9753954305\;\allowbreak 7996485061\;\allowbreak 5114235500\;\allowbreak 8787346221\;\allowbreak 4411247803\;\allowbreak 1634446397\;\allowbreak 1880492091\;\allowbreak 3884007029\;\allowbreak 8769771528\;\allowbreak 9982425307\;\allowbreak 5571177504\;\allowbreak 3936731107\;\allowbreak 2056239015\;\allowbreak 8172231985\;\allowbreak 9402460456\;\allowbreak 9420035149\;\allowbreak 3848857644\;\allowbreak 9912126537\;\allowbreak 7855887521\;\allowbreak 9683655536\;\allowbreak 0281195079\;\allowbreak 0861159929\;\allowbreak 7012302284\;\allowbreak 7100\underline{175746}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\endgroup

\SourceLeaf{433}%
\begingroup\raggedright
\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{571}\enspace $1751313485\;\allowbreak 1138353765\;\allowbreak 3239929947\;\allowbreak 4605954465\;\allowbreak 8493870402\;\allowbreak 8021015761\;\allowbreak 8213660245\;\allowbreak 1838879159\;\allowbreak 3695271453\;\allowbreak 5901926444\;\allowbreak 8336252189\;\allowbreak 1418563922\;\allowbreak 9422066549\;\allowbreak 9124343257\;\allowbreak 4430823117\;\allowbreak 3380035026\;\allowbreak 2697022767\;\allowbreak 0753064798\;\allowbreak 5989492119\;\allowbreak 0893169877\;\allowbreak 4080560420\;\allowbreak 3152364273\;\allowbreak 2049036777\;\allowbreak 5831873905\;\allowbreak 4290718038\;\allowbreak 5288966725\;\allowbreak 0437828371\;\allowbreak 2784588441\;\allowbreak 3309982486\;\allowbreak 8651488616\;\allowbreak 4623467600\;\allowbreak 7005253940\;\allowbreak 4553415061\;\allowbreak 2959719789\;\allowbreak 8423817863\;\allowbreak 3975481611\;\allowbreak 2084063047\;\allowbreak 2854640980\;\allowbreak 7355516637\;\allowbreak 4781085814\;\allowbreak 3607705779\;\allowbreak 3345008756\;\allowbreak 5674255691\;\allowbreak 7688266199\;\allowbreak 6497373029\;\allowbreak 7723292469\;\allowbreak 3520140105\;\allowbreak 0788091068\;\allowbreak 3012259194\;\allowbreak 3957968476\;\allowbreak 3572679509\;\allowbreak 6322241681\;\allowbreak 2609457092\;\allowbreak 8196147110\;\allowbreak 3327495621\;\allowbreak 7162872154\;\allowbreak 1155866900\;\allowbreak \underline{1}751313485\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{577}\enspace $1733102253\;\allowbreak 0329289428\;\allowbreak 0762564991\;\allowbreak 3344887348\;\allowbreak 3535528596\;\allowbreak 1871750433\;\allowbreak 2755632582\;\allowbreak 3223570190\;\allowbreak 6412478336\;\allowbreak 2218370883\;\allowbreak 8821490467\;\allowbreak 9376083188\;\allowbreak 9081455805\;\allowbreak 8925476603\;\allowbreak 1195840554\;\allowbreak 5927209705\;\allowbreak 3726169844\;\allowbreak 0207972270\;\allowbreak 3639514731\;\allowbreak 3691507798\;\allowbreak 9601386481\;\allowbreak 8024263431\;\allowbreak 5424610051\;\allowbreak 9930675909\;\allowbreak 8786828422\;\allowbreak 8769497400\;\allowbreak 3466204506\;\allowbreak 0658578856\;\allowbreak 1525129982\;\allowbreak 6689774696\;\allowbreak 7071057192\;\allowbreak 3743500866\;\allowbreak 5511265164\;\allowbreak 6447140381\;\allowbreak 2824956672\;\allowbreak 4436741767\;\allowbreak 7642980935\;\allowbreak 8752166377\;\allowbreak 8162911611\;\allowbreak 7850953206\;\allowbreak 2391681109\;\allowbreak 1854419410\;\allowbreak 7452339688\;\allowbreak 0415944540\;\allowbreak 7279029462\;\allowbreak 7383015597\;\allowbreak 9202772963\;\allowbreak 6048526863\;\allowbreak 0849220103\;\allowbreak 9861351819\;\allowbreak 7573656845\;\allowbreak 7538994800\;\allowbreak 6932409012\;\allowbreak 1317157712\;\allowbreak 3050259965\;\allowbreak 3379549393\;\allowbreak 4142114384\;\allowbreak 748700\underline{1}733\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{587}\enspace $1703577512\;\allowbreak 7768313458\;\allowbreak 2623509369\;\allowbreak 1763202725\;\allowbreak 7240204429\;\allowbreak 3015332197\;\allowbreak 6149914821\;\allowbreak 1243611584\;\allowbreak 3270868824\;\allowbreak 5315161839\;\allowbreak 8637137989\;\allowbreak 7785349233\;\allowbreak 3901192504\;\allowbreak 2589437819\;\allowbreak 4207836456\;\allowbreak 5587734241\;\allowbreak 9080068143\;\allowbreak 1005110732\;\allowbreak 5383304940\;\allowbreak 3747870528\;\allowbreak 1090289608\;\allowbreak 1771720613\;\allowbreak 2879045996\;\allowbreak 5928449744\;\allowbreak 4633730834\;\allowbreak 7529812606\;\allowbreak 4735945485\;\allowbreak 5195911413\;\allowbreak 9693356047\;\allowbreak 7001703577\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{593}\enspace $1686340640\;\allowbreak 8094435075\;\allowbreak 8853288364\;\allowbreak 2495784148\;\allowbreak 3979763912\;\allowbreak 3102866779\;\allowbreak 0893760539\;\allowbreak 6290050590\;\allowbreak 2192242833\;\allowbreak 0522765598\;\allowbreak 6509274873\;\allowbreak 5244519392\;\allowbreak 9173693086\;\allowbreak 0033726812\;\allowbreak 8161888701\;\allowbreak 5177065767\;\allowbreak 2849915682\;\allowbreak 9679595278\;\allowbreak 2462057335\;\allowbreak 5817875210\;\allowbreak 7925801011\;\allowbreak 8043844856\;\allowbreak 6610455311\;\allowbreak 9730185497\;\allowbreak 4704890387\;\allowbreak 8583473861\;\allowbreak 7200674536\;\allowbreak 2563237774\;\allowbreak 0303541315\;\allowbreak 3456998313\;\allowbreak 6593591905\;\allowbreak 5649241146\;\allowbreak 7116357504\;\allowbreak 2158516020\;\allowbreak 2360876897\;\allowbreak 1332209106\;\allowbreak 2394603709\;\allowbreak 9494097807\;\allowbreak 7571669477\;\allowbreak 2344013490\;\allowbreak 7251264755\;\allowbreak 4806070826\;\allowbreak 3069139966\;\allowbreak 2731871838\;\allowbreak 1112984822\;\allowbreak 9342327150\;\allowbreak 0843170320\;\allowbreak 4047217537\;\allowbreak 9426644182\;\allowbreak 1247892074\;\allowbreak 1989881956\;\allowbreak 1551433389\;\allowbreak 5446880269\;\allowbreak 8145025295\;\allowbreak 1096121416\;\allowbreak 5261382799\;\allowbreak 3254637436\;\allowbreak 7622259696\;\allowbreak 4586846543\;\allowbreak 001686340\underline{6}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{599}\enspace $1669449081\;\allowbreak 8030050083\;\allowbreak 4724540901\;\allowbreak 5025041736\;\allowbreak 2270450751\;\allowbreak 2520868113\;\allowbreak 5225375626\;\allowbreak 0434056761\;\allowbreak 2687813021\;\allowbreak 7028380634\;\allowbreak 3906510851\;\allowbreak 4190317195\;\allowbreak 3255425709\;\allowbreak 5158597662\;\allowbreak 7712854757\;\allowbreak 9298831385\;\allowbreak 6427378964\;\allowbreak 9415692821\;\allowbreak 3689482470\;\allowbreak 7846410684\;\allowbreak 4741235392\;\allowbreak 3205342237\;\allowbreak 0617696160\;\allowbreak 2671118530\;\allowbreak 8848080133\;\allowbreak 5559265442\;\allowbreak 4040066777\;\allowbreak 9632721202\;\allowbreak 0033388981\;\allowbreak 636060100\underline{1}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{601}\enspace $1663893510\;\allowbreak 8153078202\;\allowbreak 9950083194\;\allowbreak 6755407653\;\allowbreak 9101497504\;\allowbreak 1597337770\;\allowbreak 3826955074\;\allowbreak 8752079866\;\allowbreak 8885191347\;\allowbreak 7537437603\;\allowbreak 9933444259\;\allowbreak 5673876871\;\allowbreak 8801996672\;\allowbreak 2129783693\;\allowbreak 8435940099\;\allowbreak 8336106489\;\allowbreak 1846921797\;\allowbreak 0049916805\;\allowbreak 3244592346\;\allowbreak 0898502495\;\allowbreak 8402662229\;\allowbreak 6173044925\;\allowbreak 1247920133\;\allowbreak 1114808652\;\allowbreak 2462562396\;\allowbreak 0066555740\;\allowbreak 4326123128\;\allowbreak 1198003327\;\allowbreak 7870216306\;\allowbreak 1564059900\;\allowbreak \underline{1}\underline{6}63893510\quad\mathinner{.\,.\,.}$\par\smallskip

\par\endgroup

\begingroup\raggedright
\par\noindent\SourceLeaf{434}\hangindent=3em\hangafter=1\makebox[2.4em][r]{607}\enspace $1647446457\;\allowbreak 9901153212\;\allowbreak 5205930807\;\allowbreak 2487644151\;\allowbreak 5650741350\;\allowbreak 9060955518\;\allowbreak 9456342668\;\allowbreak 8632619439\;\allowbreak 8682042833\;\allowbreak 6079077429\;\allowbreak 9835255354\;\allowbreak 2009884678\;\allowbreak 7479406919\;\allowbreak 2751235584\;\allowbreak 8434925864\;\allowbreak 9093904448\;\allowbreak 1054365733\;\allowbreak 1136738056\;\allowbreak 0131795716\;\allowbreak 6392092257\;\allowbreak 00\underline{1}6474464\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{613}\enspace $1631321370\;\allowbreak 3099510603\;\allowbreak 5889070146\;\allowbreak 8189233278\;\allowbreak 9559543230\;\allowbreak 0\underline{16313}21\underline{37}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{617}\enspace $1620745542\;\allowbreak 9497568881\;\allowbreak 6855753646\;\allowbreak 6774716369\;\allowbreak 5299837925\;\allowbreak 4457050243\;\allowbreak 1118314424\;\allowbreak 6353322528\;\allowbreak 36304700\underline{16}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{619}\enspace $1615508885\;\allowbreak 2988691437\;\allowbreak 8029079159\;\allowbreak 9353796445\;\allowbreak 8804523424\;\allowbreak 8788368336\;\allowbreak 0258481421\;\allowbreak 6478190630\;\allowbreak 0484652665\;\allowbreak 5896607431\;\allowbreak 3408723747\;\allowbreak 9806138933\;\allowbreak 7641357027\;\allowbreak 4636510500\;\allowbreak 8077544426\;\allowbreak 4943457189\;\allowbreak 0145395799\;\allowbreak 6768982229\;\allowbreak 4022617124\;\allowbreak 3941841680\;\allowbreak 1292407108\;\allowbreak 2390953150\;\allowbreak 2423263327\;\allowbreak 9483037156\;\allowbreak 7043618739\;\allowbreak 9030694668\;\allowbreak 8206785137\;\allowbreak 3182552504\;\allowbreak 0387722132\;\allowbreak 4717235945\;\allowbreak 0726978998\;\allowbreak 3844911147\;\allowbreak 0113085621\;\allowbreak 9709208400\;\allowbreak 6462035541\;\allowbreak 1954765751\;\allowbreak 2116316639\;\allowbreak 7415185783\;\allowbreak 5218093699\;\allowbreak 5153473344\;\allowbreak 1033925686\;\allowbreak 5912762520\;\allowbreak 1938610662\;\allowbreak 3586429725\;\allowbreak 3634894991\;\allowbreak 9224555735\;\allowbreak 0565428109\;\allowbreak 8546042003\;\allowbreak 2310177705\;\allowbreak 9773828756\;\allowbreak 0581583198\;\allowbreak 7075928917\;\allowbreak 6090468497\;\allowbreak 5767366720\;\allowbreak 5169628432\;\allowbreak 9563812600\;\allowbreak 9693053311\;\allowbreak 7932148626\;\allowbreak 8174474959\;\allowbreak 6122778675\;\allowbreak 2827140549\;\allowbreak 27302100\underline{16}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{631}\enspace $1584786053\;\allowbreak 8827258320\;\allowbreak 1267828843\;\allowbreak 1061806656\;\allowbreak 1014263074\;\allowbreak 4849445324\;\allowbreak 8811410459\;\allowbreak 5879556259\;\allowbreak 9049128367\;\allowbreak 6703645007\;\allowbreak 9239302694\;\allowbreak 1362916006\;\allowbreak 3391442155\;\allowbreak 3090332805\;\allowbreak 0713153724\;\allowbreak 2472266244\;\allowbreak 0570522979\;\allowbreak 3977812995\;\allowbreak 2456418383\;\allowbreak 5182250396\;\allowbreak 1965134706\;\allowbreak 8145800316\;\allowbreak 9572107765\;\allowbreak 4516640253\;\allowbreak 5657686212\;\allowbreak 3613312202\;\allowbreak 8526148969\;\allowbreak 8890649762\;\allowbreak 2820919175\;\allowbreak 9112519809\;\allowbreak 8256735340\;\allowbreak 72900\underline{15847}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{641}\enspace $1560062402\;\allowbreak 4960998439\;\allowbreak 9375975039\;\allowbreak 001560\underline{0624}\quad\mathinner{.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{643}\enspace $1555209953\;\allowbreak 3437013996\;\allowbreak 8895800933\;\allowbreak 1259720062\;\allowbreak 2083981337\;\allowbreak 4805598755\;\allowbreak 8320373250\;\allowbreak 3888024883\;\allowbreak 3592534992\;\allowbreak 2239502332\;\allowbreak 814930015\underline{5}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{647}\enspace $1545595054\;\allowbreak 0958268933\;\allowbreak 5394126738\;\allowbreak 7944358578\;\allowbreak 0525502318\;\allowbreak 3925811437\;\allowbreak 4034003091\;\allowbreak 1901081916\;\allowbreak 5378670788\;\allowbreak 2534775888\;\allowbreak 7171561051\;\allowbreak 0046367851\;\allowbreak 6228748068\;\allowbreak 0061823802\;\allowbreak 1638330757\;\allowbreak 3415765069\;\allowbreak 5517774343\;\allowbreak 1221020092\;\allowbreak 7357032457\;\allowbreak 4961360123\;\allowbreak 6476043276\;\allowbreak 6615146831\;\allowbreak 5301391035\;\allowbreak 5486862442\;\allowbreak 0401854714\;\allowbreak 0649149922\;\allowbreak 7202472952\;\allowbreak 0865533230\;\allowbreak 2936630602\;\allowbreak 7820710973\;\allowbreak 7248840803\;\allowbreak 7094281298\;\allowbreak 2998454404\;\allowbreak 9459041731\;\allowbreak 0664605873\;\allowbreak 2612055641\;\allowbreak 4219474497\;\allowbreak 6816074188\;\allowbreak 5625965996\;\allowbreak 9088098918\;\allowbreak 0834621329\;\allowbreak 2117465224\;\allowbreak 1112828438\;\allowbreak 9489953632\;\allowbreak 1483771251\;\allowbreak 9319938176\;\allowbreak 1978361669\;\allowbreak 2426584234\;\allowbreak 9304482225\;\allowbreak 6568778979\;\allowbreak 9072642967\;\allowbreak 5425038639\;\allowbreak 8763523956\;\allowbreak 7233384853\;\allowbreak 1684698608\;\allowbreak 9644513137\;\allowbreak 5579598145\;\allowbreak 2859350850\;\allowbreak 0772797527\;\allowbreak 0479134466\;\allowbreak 7697063369\;\allowbreak 3972179289\;\allowbreak 0262751159\;\allowbreak 1962905718\;\allowbreak 701700154\underline{5}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{653}\enspace $1531393568\;\allowbreak 1470137825\;\allowbreak 4211322312\;\allowbreak 4042879019\;\allowbreak 9081163859\;\allowbreak 1117917304\;\allowbreak 7473200612\;\allowbreak 5574272588\;\allowbreak 0551301684\;\allowbreak 5329249617\;\allowbreak 1516079632\;\allowbreak 4655436447\;\allowbreak 1669218989\;\allowbreak 2802450229\;\allowbreak 7090352220\;\allowbreak 5206738131\;\allowbreak 6998468606\;\allowbreak 4318529862\;\allowbreak 1745788667\;\allowbreak 6875957120\;\allowbreak 9800918836\;\allowbreak 1408882082\;\allowbreak 6952526799\;\allowbreak 3874425727\;\allowbreak 4119448698\;\allowbreak 3154670750\;\allowbreak 3828483920\;\allowbreak 3675344563\;\allowbreak 5528330781\;\allowbreak 0107197549\;\allowbreak 7702909647\;\allowbreak 7794793261\;\allowbreak 8683001\underline{531}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\endgroup

\begingroup\raggedright
\par\noindent\SourceLeaf{435}\hangindent=3em\hangafter=1\makebox[2.4em][r]{659}\enspace $1517450682\;\allowbreak \mathord{\cdot}\,8528072837\;\allowbreak 6327769347\;\allowbreak 4962063732\;\allowbreak 9286798179\;\allowbreak 0591805766\;\allowbreak 3125948406\;\allowbreak 6767830045\;\allowbreak 5235204855\;\allowbreak 8421851289\;\allowbreak 8330804248\;\allowbreak 8619119878\;\allowbreak 6039453717\;\allowbreak 7541729893\;\allowbreak 7784522003\;\allowbreak 0349013657\;\allowbreak 0561456752\;\allowbreak 6555386949\;\allowbreak 9241274658\;\allowbreak 5735963581\;\allowbreak 1836115326\;\allowbreak 2518968133\;\allowbreak 5356600910\;\allowbreak 4704097116\;\allowbreak 8437025796\;\allowbreak 6616084977\;\allowbreak 2382397572\;\allowbreak 0789074355\;\allowbreak 0834597875\;\allowbreak 5690440060\;\allowbreak 6980273141\;\allowbreak 1229135053\;\allowbreak 1107738998\;\allowbreak 4825493171\;\allowbreak 4719271623\;\allowbreak 6722306525\;\allowbreak 0379362670\;\allowbreak 7132018209\;\allowbreak 4081942336\;\allowbreak 8740515933\;\allowbreak 2321699544\;\allowbreak 7647951441\;\allowbreak 5781487101\;\allowbreak 6691957511\;\allowbreak 3808801213\;\allowbreak 9605462822\;\allowbreak 4582701062\;\allowbreak 2154779969\;\allowbreak 6509863429\;\allowbreak 4385432473\;\allowbreak 4446130500\;\allowbreak 7587253414\;\allowbreak 2640364188\;\allowbreak 1638846737\;\allowbreak 4810318664\;\allowbreak 6433990895\;\allowbreak 2959028831\;\allowbreak 5629742033\;\allowbreak 3839150227\;\allowbreak 6176024279\;\allowbreak 2109256449\;\allowbreak 1654021244\;\allowbreak 3095599393\;\allowbreak 0197268588\;\allowbreak 7708649468\;\allowbreak 89226100\underline{15}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{661}\enspace $1512859304\;\allowbreak 0847201210\;\allowbreak 2874432677\;\allowbreak 7609682299\;\allowbreak 5461422087\;\allowbreak 7458396369\;\allowbreak 1376701966\;\allowbreak 7170953101\;\allowbreak 3615733736\;\allowbreak 7624810892\;\allowbreak 5869894099\;\allowbreak 8487140695\;\allowbreak 9152798789\;\allowbreak 7125567322\;\allowbreak 2390317700\;\allowbreak 4538577912\;\allowbreak 2541603630\;\allowbreak 8623298033\;\allowbreak 2829046898\;\allowbreak 6384266263\;\allowbreak 2375189107\;\allowbreak 4130105900\;\allowbreak \underline{15}12859304\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{673}\enspace $1485884101\;\allowbreak 0401188707\;\allowbreak 2808320950\;\allowbreak 9658246656\;\allowbreak 7607726597\;\allowbreak 3254086181\;\allowbreak 2778603268\;\allowbreak 9450222882\;\allowbreak 6151560178\;\allowbreak 3060921248\;\allowbreak 1426448736\;\allowbreak 9985141158\;\allowbreak 9895988112\;\allowbreak 9271916790\;\allowbreak 4903417533\;\allowbreak 4323922734\;\allowbreak 0267459138\;\allowbreak 1872213967\;\allowbreak 3105497771\;\allowbreak 1738484398\;\allowbreak 2169390787\;\allowbreak 5185735512\;\allowbreak 6300148588\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{677}\enspace $1477104874\;\allowbreak 4460856720\;\allowbreak 8271787296\;\allowbreak 8980797636\;\allowbreak 6322008862\;\allowbreak 6292466765\;\allowbreak 1403249630\;\allowbreak 7237813884\;\allowbreak 7858197932\;\allowbreak 0531757754\;\allowbreak 8005908419\;\allowbreak 4977843426\;\allowbreak 8833087149\;\allowbreak 1875923190\;\allowbreak 5465288035\;\allowbreak 4505169867\;\allowbreak 0605612998\;\allowbreak 5228951255\;\allowbreak 5391432791\;\allowbreak 7282127031\;\allowbreak 0192023633\;\allowbreak 6779911373\;\allowbreak 7075332348\;\allowbreak 5967503692\;\allowbreak 7621861152\;\allowbreak 1418020679\;\allowbreak 4682422451\;\allowbreak 9940915805\;\allowbreak 0221565731\;\allowbreak 1669128508\;\allowbreak 1240768094\;\allowbreak 5347119645\;\allowbreak 4948301329\;\allowbreak 39438700\underline{14}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{683}\enspace $1464128843\;\allowbreak 3382137628\;\allowbreak 1112737920\;\allowbreak 9370424597\;\allowbreak 3645680819\;\allowbreak 9121522693\;\allowbreak 9970717423\;\allowbreak 1332357247\;\allowbreak 4377745241\;\allowbreak 5812591508\;\allowbreak 0527086383\;\allowbreak 6017569546\;\allowbreak 1200585651\;\allowbreak 5373352855\;\allowbreak 0512445095\;\allowbreak 1683748169\;\allowbreak 8389458272\;\allowbreak 3279648609\;\allowbreak 0775988286\;\allowbreak 9692532942\;\allowbreak 8989751098\;\allowbreak 0966325036\;\allowbreak 6032210834\;\allowbreak 5534407027\;\allowbreak 8184480234\;\allowbreak 2606149341\;\allowbreak 1420204978\;\allowbreak 0380673499\;\allowbreak 2679355783\;\allowbreak 3089311859\;\allowbreak 4436310395\;\allowbreak 3147877013\;\allowbreak 1771595900\;\allowbreak 4392386530\;\allowbreak \underline{0146412884}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{691}\enspace $1447178002\;\allowbreak 8943560057\;\allowbreak 8871201157\;\allowbreak 7424023154\;\allowbreak 8480463096\;\allowbreak 9609261939\;\allowbreak 2185238784\;\allowbreak 3704775687\;\allowbreak 4095513748\;\allowbreak 1910274963\;\allowbreak 8205499276\;\allowbreak 4109985528\;\allowbreak 2199710564\;\allowbreak 3994211287\;\allowbreak 9884225759\;\allowbreak 7684515195\;\allowbreak 3690303907\;\allowbreak 3806078147\;\allowbreak 6121562952\;\allowbreak 2431259044\;\allowbreak 8625180897\;\allowbreak 2503617945\;\allowbreak 0072358900\;\allowbreak 1447178022\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{701}\enspace $1426533523\;\allowbreak 5378031383\;\allowbreak 7375178316\;\allowbreak 6904422253\;\allowbreak 9229671897\;\allowbreak 2895863052\;\allowbreak 7817403708\;\allowbreak 9871611982\;\allowbreak 8815977175\;\allowbreak 4636233951\;\allowbreak 4978601997\;\allowbreak 1469329529\;\allowbreak 2439372325\;\allowbreak 2496433666\;\allowbreak 1911554921\;\allowbreak 5406562054\;\allowbreak 2082738944\;\allowbreak 3651925820\;\allowbreak 2567760342\;\allowbreak 3680456490\;\allowbreak 7275320970\;\allowbreak 0427960057\;\allowbreak 0613409415\;\allowbreak 1212553495\;\allowbreak 0071326676\;\allowbreak 1768901569\;\allowbreak 1868758915\;\allowbreak 8345221112\;\allowbreak 6961483594\;\allowbreak 8644793152\;\allowbreak 6390870185\;\allowbreak 4493580599\;\allowbreak 1440798858\;\allowbreak 7731811697\;\allowbreak 5748930099\;\allowbreak 8573466476\;\allowbreak 4621968616\;\allowbreak 2624821683\;\allowbreak 3095577746\;\allowbreak 0770328102\;\allowbreak 7104136947\;\allowbreak 2182596291\;\allowbreak 0128388017\;\allowbreak 1184022824\;\allowbreak 5363766048\;\allowbreak 5021398002\;\allowbreak 8530670470\;\allowbreak 7560627674\;\allowbreak 7503566333\;\allowbreak 8088445078\;\allowbreak 4593437945\;\allowbreak 7917261055\;\allowbreak 6348074179\;\allowbreak 7432239657\;\allowbreak 6319543509\;\allowbreak 2724679029\;\allowbreak 9572039942\;\allowbreak 9386590584\;\allowbreak 8787446504\;\allowbreak 9928673323\;\allowbreak 8231098430\;\allowbreak 8131241084\;\allowbreak 1654778887\;\allowbreak 3038516405\;\allowbreak 1355206847\;\allowbreak 3609129814\;\allowbreak 5506419400\;\allowbreak 8559201141\;\allowbreak 2268188302\;\allowbreak 4251069900\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\endgroup

\begingroup\raggedright
\par\noindent\SourceLeaf{436}\hangindent=3em\hangafter=1\makebox[2.4em][r]{709}\enspace $1410437235\;\allowbreak 5430183356\;\allowbreak 8406205923\;\allowbreak 8363892806\;\allowbreak 7700987306\;\allowbreak 0648801128\;\allowbreak 3497884344\;\allowbreak 1466854724\;\allowbreak 9647390691\;\allowbreak 1142454160\;\allowbreak 7898448519\;\allowbreak 0409026798\;\allowbreak 3074753173\;\allowbreak 4837799717\;\allowbreak 9125528913\;\allowbreak 9633286318\;\allowbreak 7588152327\;\allowbreak 2214386459\;\allowbreak 8025387870\;\allowbreak 2397743300\;\allowbreak 4231311706\;\allowbreak 6290550070\;\allowbreak 5218617771\;\allowbreak 5091678420\;\allowbreak 3102961918\;\allowbreak 1946403385\;\allowbreak 0493653032\;\allowbreak 4400564174\;\allowbreak 8942172073\;\allowbreak 3427362482\;\allowbreak 3695345557\;\allowbreak 1227080394\;\allowbreak 9224259520\;\allowbreak 4513399153\;\allowbreak 7376586741\;\allowbreak 8899858956\;\allowbreak 2764456981\;\allowbreak 6643159379\;\allowbreak 4076163610\;\allowbreak 7193229901\;\allowbreak 2693935119\;\allowbreak 8871650211\;\allowbreak 5655853314\;\allowbreak 5275035260\;\allowbreak 9308885754\;\allowbreak 5839210155\;\allowbreak 1480959097\;\allowbreak 3201692524\;\allowbreak 6826516220\;\allowbreak 0282087447\;\allowbreak 1086036671\;\allowbreak 3681241184\;\allowbreak 7672778561\;\allowbreak 3540197461\;\allowbreak 2129760225\;\allowbreak 6699576868\;\allowbreak 8293370944\;\allowbreak 9929478138\;\allowbreak 2228490832\;\allowbreak 1579689703\;\allowbreak 8081805359\;\allowbreak 6614950634\;\allowbreak 6967559943\;\allowbreak 5825105782\;\allowbreak 7926657263\;\allowbreak 7517630465\;\allowbreak 4442877291\;\allowbreak 9605077574\;\allowbreak 0479548660\;\allowbreak 0846262341\;\allowbreak 32581100\underline{14}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{719}\enspace $1390320584\;\allowbreak 1446453407\;\allowbreak 5104311543\;\allowbreak 8108484005\;\allowbreak 5632823365\;\allowbreak 7858136300\;\allowbreak 4172461752\;\allowbreak 4339360222\;\allowbreak 5312934631\;\allowbreak 4325452016\;\allowbreak 6898470097\;\allowbreak 3574408901\;\allowbreak 2517385257\;\allowbreak 3018080667\;\allowbreak 5938803894\;\allowbreak 2976356050\;\allowbreak 0695410292\;\allowbreak 0723226703\;\allowbreak 7552155771\;\allowbreak 9054242002\;\allowbreak 7816411682\;\allowbreak 8929068150\;\allowbreak 2086230876\;\allowbreak 2169680111\;\allowbreak 2656467315\;\allowbreak 7162726008\;\allowbreak 3449235048\;\allowbreak 6787204450\;\allowbreak 6258692628\;\allowbreak 6509040333\;\allowbreak 7969401947\;\allowbreak 1488178025\;\allowbreak 0347705146\;\allowbreak 0361613351\;\allowbreak 8776077885\;\allowbreak 952712100\underline{1}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{727}\enspace $1375515818\;\allowbreak 4319119669\;\allowbreak 8762035763\;\allowbreak 4112792297\;\allowbreak 1114167812\;\allowbreak 9298486932\;\allowbreak 5997248968\;\allowbreak 3631361760\;\allowbreak 6602475928\;\allowbreak 4731774415\;\allowbreak 4057771664\;\allowbreak 3741403026\;\allowbreak 1348005502\;\allowbreak 0632737276\;\allowbreak 4786795048\;\allowbreak 1430536451\;\allowbreak 1691884456\;\allowbreak 6712517193\;\allowbreak 9477303988\;\allowbreak 9958734525\;\allowbreak 4470426409\;\allowbreak 9037138927\;\allowbreak 0976616231\;\allowbreak 0866574965\;\allowbreak 6121045392\;\allowbreak 0220082530\;\allowbreak 9491059147\;\allowbreak 1801925722\;\allowbreak 1458046767\;\allowbreak 5378266850\;\allowbreak 0687757909\;\allowbreak 2159559834\;\allowbreak 9381017881\;\allowbreak 7056396148\;\allowbreak 5557083906\;\allowbreak 4649243466\;\allowbreak 2998624484\;\allowbreak 1815680880\;\allowbreak 3301237964\;\allowbreak 2365887207\;\allowbreak 7028885832\;\allowbreak 1870701513\;\allowbreak 0674002751\;\allowbreak 0316368638\;\allowbreak 2393397524\;\allowbreak 0715268225\;\allowbreak 5845942228\;\allowbreak 3356258596\;\allowbreak 9738651994\;\allowbreak 4979367262\;\allowbreak 7235213204\;\allowbreak 9518569463\;\allowbreak 5488308115\;\allowbreak 5433287482\;\allowbreak 8060522696\;\allowbreak 0110041265\;\allowbreak 4745529573\;\allowbreak 5900962861\;\allowbreak 0729023383\;\allowbreak 7689133425\;\allowbreak 0343878954\;\allowbreak 6079779917\;\allowbreak 4690508940\;\allowbreak 8528198074\;\allowbreak 2778541953\;\allowbreak 2324621733\;\allowbreak 1499312242\;\allowbreak 0907840440\;\allowbreak 1650618982\;\allowbreak 1182943603\;\allowbreak 8514442916\;\allowbreak 0935350756\;\allowbreak 533700\underline{1375}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{729}\enspace $1371742112\;\allowbreak 4828532235\;\allowbreak 9396433470\;\allowbreak 5075445816\;\allowbreak 1865569272\;\allowbreak 9766803840\;\allowbreak 8779149519\;\allowbreak 8902606310\;\allowbreak 0\underline{137174211}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{733}\enspace $1364256480\;\allowbreak 2182810368\;\allowbreak 3492496589\;\allowbreak 3587994542\;\allowbreak 9740791268\;\allowbreak 7585266030\;\allowbreak 0\underline{136425648}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{739}\enspace $1353179972\;\allowbreak 9364005412\;\allowbreak 7198917456\;\allowbreak 0216508795\;\allowbreak 6698240866\;\allowbreak 0351826792\;\allowbreak 9634641407\;\allowbreak 3071718538\;\allowbreak 5656292286\;\allowbreak 8741542625\;\allowbreak 1691474966\;\allowbreak 1705006765\;\allowbreak 8998646820\;\allowbreak 0270635994\;\allowbreak 5872801082\;\allowbreak 5439783491\;\allowbreak 2043301759\;\allowbreak 1339648173\;\allowbreak 2070365358\;\allowbreak 5926928281\;\allowbreak 4614343707\;\allowbreak 7131258457\;\allowbreak 3748308525\;\allowbreak 0338294993\;\allowbreak 234100\underline{1353}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{743}\enspace $1345895020\;\allowbreak 1884253028\;\allowbreak 2637954239\;\allowbreak 5693135935\;\allowbreak 3970390309\;\allowbreak 5558546433\;\allowbreak 3781965006\;\allowbreak 7294751009\;\allowbreak 4212651413\;\allowbreak 1897711978\;\allowbreak 4656796769\;\allowbreak 8519515477\;\allowbreak 7927321668\;\allowbreak 9098250336\;\allowbreak 4737550471\;\allowbreak 0632570659\;\allowbreak 4885598923\;\allowbreak 2839838492\;\allowbreak 5975773889\;\allowbreak 6366083445\;\allowbreak 4912516823\;\allowbreak 6877523553\;\allowbreak 1628532974\;\allowbreak 4279946164\;\allowbreak 1991924629\;\allowbreak 8788694481\;\allowbreak 8304172274\;\allowbreak 5625841184\;\allowbreak 3876177658\;\allowbreak 1426648721\;\allowbreak 3997308209\;\allowbreak 9596231493\;\allowbreak 9434724091\;\allowbreak 5208613728\;\allowbreak 1292059219\;\allowbreak 3808882907\;\allowbreak 1332436069\;\allowbreak 9865410497\;\allowbreak 9811574697\;\allowbreak 1736204576\;\allowbreak 0430686406\;\allowbreak 4602960969\;\allowbreak 0444145356\;\allowbreak 6621803499\;\allowbreak 3270524899\;\allowbreak 0578734858\;\allowbreak 6810228802\;\allowbreak 1534320323\;\allowbreak 0148048452\;\allowbreak 2207267833\;\allowbreak 1090174966\;\allowbreak 3526244952\;\allowbreak 8936742934\;\allowbreak 0511440107\;\allowbreak 6716016150\;\allowbreak 7402422611\;\allowbreak 0363391655\;\allowbreak 4508748317\;\allowbreak 6312247644\;\allowbreak 6837146702\;\allowbreak 5572005383\;\allowbreak 5800807537\;\allowbreak 0121130551\;\allowbreak 8169582772\;\allowbreak 5437415881\;\allowbreak 5612382234\;\allowbreak 1857335127\;\allowbreak 8600269179\;\allowbreak 0040376850\;\allowbreak 6056527590\;\allowbreak 8479138627\;\allowbreak 1870794078\;\allowbreak 0619111709\;\allowbreak 2866756393\;\allowbreak 00\underline{13458}950\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\endgroup

\begingroup\raggedright
\par\noindent\SourceLeaf{437}\hangindent=3em\hangafter=1\makebox[2.4em][r]{751}\enspace $1331557922\;\allowbreak 7696404793\;\allowbreak 6085219707\;\allowbreak 0572569906\;\allowbreak 7909454061\;\allowbreak 2516644474\;\allowbreak 0346205059\;\allowbreak 9201065246\;\allowbreak 3382157123\;\allowbreak 8348868175\;\allowbreak 7656458055\;\allowbreak 9254327563\;\allowbreak 24900\underline{13315}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{757}\enspace $1321003963\;\allowbreak 0118890356\;\allowbreak 6710700\underline{132}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{761}\enspace $1314060446\;\allowbreak 7805519053\;\allowbreak 8764783180\;\allowbreak 0262812089\;\allowbreak 3561103810\;\allowbreak 7752956636\;\allowbreak 0052562417\;\allowbreak 8712220762\;\allowbreak 1550591327\;\allowbreak 2010512483\;\allowbreak 5742444152\;\allowbreak 4310118265\;\allowbreak 4402102496\;\allowbreak 7148488830\;\allowbreak 4862023653\;\allowbreak 0880420499\;\allowbreak 3429697766\;\allowbreak 0972404730\;\allowbreak 6176084099\;\allowbreak 8685939553\;\allowbreak 2194480946\;\allowbreak 1235216819\;\allowbreak 9737187910\;\allowbreak 6438896189\;\allowbreak 2247043363\;\allowbreak 9947437582\;\allowbreak 1287779237\;\allowbreak 8449408672\;\allowbreak 7989487516\;\allowbreak 4257555847\;\allowbreak 5689881734\;\allowbreak 5597897503\;\allowbreak 2851511169\;\allowbreak 5137976346\;\allowbreak 9119579500\;\allowbreak 6570302233\;\allowbreak 9027595269\;\allowbreak 3823915900\;\allowbreak \underline{1}3\underline{1}4\underline{060446}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{769}\enspace $1300390117\;\allowbreak 0351105331\;\allowbreak 5994798439\;\allowbreak 5318595578\;\allowbreak 6736020806\;\allowbreak 2418725617\;\allowbreak 6853055916\;\allowbreak 7750325097\;\allowbreak 5292587776\;\allowbreak 3328998699\;\allowbreak 6098829648\;\allowbreak 8946684005\;\allowbreak 2015604681\;\allowbreak 4044213263\;\allowbreak 9791937581\;\allowbreak 2743823146\;\allowbreak 9440832249\;\allowbreak 6749024707\;\allowbreak 4122236671\;\allowbreak 00\underline{1300}390\underline{1}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{773}\enspace $1293661060\;\allowbreak 8020698576\;\allowbreak 9728331177\;\allowbreak 2315653298\;\allowbreak 8357050452\;\allowbreak 7813712807\;\allowbreak 2445019404\;\allowbreak 9159120310\;\allowbreak 4786545924\;\allowbreak 9676584734\;\allowbreak 7994825355\;\allowbreak 7567917205\;\allowbreak 6921096675\;\allowbreak 2910737386\;\allowbreak 8046571798\;\allowbreak 1888745148\;\allowbreak 7710219922\;\allowbreak 3803363518\;\allowbreak 7580853816\;\allowbreak 300\underline{1293661}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{787}\enspace $1270648030\;\allowbreak 4955527318\;\allowbreak 9326556543\;\allowbreak 8373570520\;\allowbreak 9656925031\;\allowbreak 7662007623\;\allowbreak 8881829733\;\allowbreak 1639135959\;\allowbreak 3392630241\;\allowbreak 4231257941\;\allowbreak 5501905972\;\allowbreak 0457433290\;\allowbreak 9783989834\;\allowbreak 8157560355\;\allowbreak 7814485387\;\allowbreak 5476493011\;\allowbreak 4358322744\;\allowbreak 5997458703\;\allowbreak 9390088945\;\allowbreak 3621346886\;\allowbreak 9123252858\;\allowbreak 9580686149\;\allowbreak 9364675984\;\allowbreak 7522236340\;\allowbreak 5336721728\;\allowbreak 0813214739\;\allowbreak 5171537484\;\allowbreak 1168996188\;\allowbreak 0559085133\;\allowbreak 4180432020\;\allowbreak 3303684879\;\allowbreak 2884371029\;\allowbreak 2249047013\;\allowbreak 9771283354\;\allowbreak 5108005082\;\allowbreak 5921219822\;\allowbreak 1092757306\;\allowbreak 2261753494\;\allowbreak 2820838627\;\allowbreak 700\underline{12}70648\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{797}\enspace $1254705144\;\allowbreak 2910915934\;\allowbreak 7553324968\;\allowbreak 6323713927\;\allowbreak 2271016311\;\allowbreak 1668757841\;\allowbreak 9071518193\;\allowbreak 2245922208\;\allowbreak 2810539523\;\allowbreak 2120451693\;\allowbreak 8519447929\;\allowbreak 7365119196\;\allowbreak 9887076537\;\allowbreak 0138017565\;\allowbreak 8720200752\;\allowbreak 8230865746\;\allowbreak 5495608531\;\allowbreak 9949811794\;\allowbreak 2283563362\;\allowbreak 609786700\underline{1}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{809}\enspace $1236093943\;\allowbreak 1396786155\;\allowbreak 7478368355\;\allowbreak 9950556242\;\allowbreak 2744128553\;\allowbreak 7700865265\;\allowbreak 7601977750\;\allowbreak 3090234857\;\allowbreak 8491965389\;\allowbreak 3695920889\;\allowbreak 9876390605\;\allowbreak 6860321384\;\allowbreak 4252163164\;\allowbreak 4004944375\;\allowbreak 7725587144\;\allowbreak 6229913473\;\allowbreak 4239802224\;\allowbreak 9690976514\;\allowbreak 2150803461\;\allowbreak 0630407911\;\allowbreak 00\underline{12360939}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{811}\enspace $1233045622\;\allowbreak 6880394574\;\allowbreak 5992601726\;\allowbreak 2638717632\;\allowbreak 5524044389\;\allowbreak 6424167694\;\allowbreak 2046855733\;\allowbreak 6621454993\;\allowbreak 8347718865\;\allowbreak 5980271270\;\allowbreak 0369913686\;\allowbreak 8064118372\;\allowbreak 3797780517\;\allowbreak 8791615289\;\allowbreak 7657213316\;\allowbreak 8927250308\;\allowbreak 2614056720\;\allowbreak 0986436498\;\allowbreak 1504315659\;\allowbreak 6794081381\;\allowbreak 0110974106\;\allowbreak 0419235511\;\allowbreak 7139334155\;\allowbreak 3637484586\;\allowbreak 9297163995\;\allowbreak 0678175092\;\allowbreak 4784217016\;\allowbreak 0295930949\;\allowbreak 4451294697\;\allowbreak 9038224414\;\allowbreak 3033292231\;\allowbreak 8125770653\;\allowbreak 5141800246\;\allowbreak 6091245376\;\allowbreak 0789149198\;\allowbreak 5203452527\;\allowbreak 7435265104\;\allowbreak 8088779284\;\allowbreak 8335388409\;\allowbreak 3711467324\;\allowbreak 2909987669\;\allowbreak 5437731196\;\allowbreak 0542540073\;\allowbreak 9827373612\;\allowbreak 8236744759\;\allowbreak 5561035758\;\allowbreak 3230579531\;\allowbreak 4426633785\;\allowbreak 4500616522\;\allowbreak 8113440197\;\allowbreak 2872996300\;\allowbreak 8631319358\;\allowbreak 8162762022\;\allowbreak 1948212083\;\allowbreak 8471023427\;\allowbreak 8668310727\;\allowbreak 4969173859\;\allowbreak 4327990135\;\allowbreak 6350184956\;\allowbreak 8434032059\;\allowbreak 1861898890\;\allowbreak 2589395807\;\allowbreak 6448828606\;\allowbreak 6584463625\;\allowbreak 1541307028\;\allowbreak 3600493218\;\allowbreak 2490752157\;\allowbreak 8298397040\;\allowbreak 6905055487\;\allowbreak 0530209617\;\allowbreak 7558569667\;\allowbreak 0776818742\;\allowbreak 2934648581\;\allowbreak 9975339087\;\allowbreak 5462392108\;\allowbreak 5080147965\;\allowbreak 4747225647\;\allowbreak 3489519112\;\allowbreak 2071516646\;\allowbreak 1159062885\;\allowbreak 3267570900\;\allowbreak 123\underline{304}5\underline{662}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\endgroup

\begingroup\raggedright
\par\noindent\SourceLeaf{438}\hangindent=3em\hangafter=1\makebox[2.4em][r]{821}\enspace $1218026796\;\allowbreak 5895249695\;\allowbreak 4933008526\;\allowbreak 1875761266\;\allowbreak 7478684531\;\allowbreak 0596833130\;\allowbreak 3288672350\;\allowbreak 7917174177\;\allowbreak 8319123020\;\allowbreak 7064555420\;\allowbreak 2192448233\;\allowbreak 8611449451\;\allowbreak 8879415347\;\allowbreak 1376370280\;\allowbreak 1461632155\;\allowbreak 9074299634\;\allowbreak 5919610231\;\allowbreak 4250913520\;\allowbreak 0974421437\;\allowbreak 2716199756\;\allowbreak 3946406820\;\allowbreak 9500609013\;\allowbreak 3982947624\;\allowbreak 8477466504\;\allowbreak 2630937880\;\allowbreak 6333739342\;\allowbreak 2655298416\;\allowbreak 5651644336\;\allowbreak 1753958587\;\allowbreak 0889159561\;\allowbreak 5103532277\;\allowbreak 7101096224\;\allowbreak 1169305724\;\allowbreak 7259439707\;\allowbreak 6735688185\;\allowbreak 1400730816\;\allowbreak 0779537149\;\allowbreak 8172959805\;\allowbreak 1157125456\;\allowbreak 7600487210\;\allowbreak 7186358099\;\allowbreak 8781973203\;\allowbreak 4104750304\;\allowbreak 5066991473\;\allowbreak 8124238733\;\allowbreak 2521315468\;\allowbreak 9403166869\;\allowbreak 6711327649\;\allowbreak 2082825822\;\allowbreak 1680876979\;\allowbreak 2935444579\;\allowbreak 7807551766\;\allowbreak 1388550548\;\allowbreak 1120584652\;\allowbreak 8623629719\;\allowbreak 8538367844\;\allowbreak 0925700365\;\allowbreak 4080389768\;\allowbreak 5749086479\;\allowbreak 9025578562\;\allowbreak 7283800243\;\allowbreak 6053593179\;\allowbreak 0499390986{}^{\mathord{\cdot}}\;\allowbreak 6017052375\;\allowbreak 1522533495\;\allowbreak 7369062119\;\allowbreak 3666260657\;\allowbreak 7344701583\;\allowbreak 4348355663\;\allowbreak 8246041412\;\allowbreak 9110840438\;\allowbreak 4896467722\;\allowbreak 2898903775\;\allowbreak 8830694275\;\allowbreak 2740560292\;\allowbreak 3264311814\;\allowbreak 8599269183\;\allowbreak 9220462850\;\allowbreak 1827040194\;\allowbreak 8842874543\;\allowbreak 2399512789\;\allowbreak 2813641900\;\allowbreak \underline{1218026796}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{823}\enspace $1215066828\;\allowbreak 6755771567\;\allowbreak 4362089914\;\allowbreak 9453219927\;\allowbreak 0959902794\;\allowbreak 6537059538\;\allowbreak 2746051032\;\allowbreak 8068043742\;\allowbreak 4058323207\;\allowbreak 7764277035\;\allowbreak 2369380315\;\allowbreak 9173754556\;\allowbreak 5006075334\;\allowbreak 1433778857\;\allowbreak 8371810449\;\allowbreak 5747266099\;\allowbreak 6354799513\;\allowbreak 9732685297\;\allowbreak 6913730255\;\allowbreak 1640340218\;\allowbreak 7120291616\;\allowbreak 0388821385\;\allowbreak 1761846901\;\allowbreak 5795868772\;\allowbreak 7825030376\;\allowbreak 6707168894\;\allowbreak 2891859052\;\allowbreak 2478736330\;\allowbreak 4981773997\;\allowbreak 5698663426\;\allowbreak 4884568651\;\allowbreak 2758201701\;\allowbreak 0935601458\;\allowbreak 0801944106\;\allowbreak 9258809234\;\allowbreak 5078979343\;\allowbreak 8639125151\;\allowbreak 8833535844\;\allowbreak 4714459295\;\allowbreak 2612393681\;\allowbreak 6524908869\;\allowbreak 9878493317\;\allowbreak 1324422843\;\allowbreak 2563791008\;\allowbreak 5054678007\;\allowbreak 2904009720\;\allowbreak 5346294046\;\allowbreak 1725394896\;\allowbreak 7193195625\;\allowbreak 7594167679\;\allowbreak 2223572296\;\allowbreak 4763061968\;\allowbreak 4082624544\;\allowbreak 3499392466\;\allowbreak 5856622114\;\allowbreak 2162818955\;\allowbreak 0425273390\;\allowbreak 0364520048\;\allowbreak 6026731470\;\allowbreak 2308626974\;\allowbreak 4835965978\;\allowbreak 1287970838\;\allowbreak 3961117861\;\allowbreak 4823815309\;\allowbreak 8420413122\;\allowbreak 7217496962\;\allowbreak 3329283110\;\allowbreak 5710814094\;\allowbreak 7752126366\;\allowbreak 9501822600\;\allowbreak 2430133657\;\allowbreak 3511543134\;\allowbreak 8724179829\;\allowbreak 8906439854\;\allowbreak 1919805589\;\allowbreak 3074119076\;\allowbreak 5492102065\;\allowbreak 6136087484\;\allowbreak 8116646415\;\allowbreak 5528554070\;\allowbreak 4738760631\;\allowbreak 8347509113\;\allowbreak 00\underline{12150668}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{827}\enspace $1209189842\;\allowbreak 8053204353\;\allowbreak 0834340991\;\allowbreak 5356711003\;\allowbreak 6275695284\;\allowbreak 1596130592\;\allowbreak 5030229746\;\allowbreak 0701330108\;\allowbreak 8270858524\;\allowbreak 7883917775\;\allowbreak 0906892382\;\allowbreak 1039903264\;\allowbreak 8125755743\;\allowbreak 6517533252\;\allowbreak 7206771463\;\allowbreak 1197097944\;\allowbreak 3772672309\;\allowbreak 5525997581\;\allowbreak 6203143893\;\allowbreak 5912938331\;\allowbreak 3180169286\;\allowbreak 5779927448\;\allowbreak 6094316807\;\allowbreak 7388149939\;\allowbreak 5405078597\;\allowbreak 3397823458\;\allowbreak 2829504232\;\allowbreak 1644498186\;\allowbreak 2152357920\;\allowbreak 1934703748\;\allowbreak 4885126964\;\allowbreak 9334945586\;\allowbreak 4570737605\;\allowbreak 8041112454\;\allowbreak 6553808948\;\allowbreak 0048367593\;\allowbreak 7122128174\;\allowbreak 1233373639\;\allowbreak 6614268440\;\allowbreak 1451027811\;\allowbreak 3663845223\;\allowbreak 700\underline{1209189}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{829}\enspace $1206272617\;\allowbreak 6115802171\;\allowbreak 2907117008\;\allowbreak 4439083232\;\allowbreak 8106151990\;\allowbreak 3498190591\;\allowbreak 0735826296\;\allowbreak 7430639324\;\allowbreak 4873341375\;\allowbreak 1507840772\;\allowbreak 0144752714\;\allowbreak 1133896260\;\allowbreak 5548854041\;\allowbreak 0132689987\;\allowbreak 9372738238\;\allowbreak 8419782870\;\allowbreak 9288299155\;\allowbreak 6091676718\;\allowbreak 9384800965\;\allowbreak 0180940892\;\allowbreak 6417370325\;\allowbreak 6936067551\;\allowbreak 2665862484\;\allowbreak 9215922798\;\allowbreak 5524728588\;\allowbreak 6610373944\;\allowbreak 5114595898\;\allowbreak 673100\underline{1206}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{839}\enspace $1191895113\;\allowbreak 2300357568\;\allowbreak 5339690107\;\allowbreak 2705601907\;\allowbreak 0321811680\;\allowbreak 5721096543\;\allowbreak 5041716328\;\allowbreak 9630512514\;\allowbreak 8986889153\;\allowbreak 7544696066\;\allowbreak 7461263408\;\allowbreak 8200238379\;\allowbreak 0226460071\;\allowbreak 5137067938\;\allowbreak 0214541120\;\allowbreak 3814064362\;\allowbreak 3361144219\;\allowbreak 3087008343\;\allowbreak 2657926102\;\allowbreak 5029797377\;\allowbreak 8307508939\;\allowbreak 2133492252\;\allowbreak 6817640047\;\allowbreak 6758045292\;\allowbreak 0143027413\;\allowbreak 5876042908\;\allowbreak 2240762812\;\allowbreak 8724672228\;\allowbreak 8438617401\;\allowbreak 6686531585\;\allowbreak 2205005959\;\allowbreak 4755661501\;\allowbreak 7878426698\;\allowbreak 4505363528\;\allowbreak 0095351609\;\allowbreak 0584028605\;\allowbreak 4827175208\;\allowbreak 5816448152\;\allowbreak 5625744934\;\allowbreak 4457687723\;\allowbreak 4803337306\;\allowbreak 317044100\underline{1}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\endgroup

\begingroup\raggedright
\par\noindent\SourceLeaf{439}\hangindent=3em\hangafter=1\makebox[2.4em][r]{841}\enspace $1189060642\;\allowbreak 0927467300\;\allowbreak 8323424494\;\allowbreak 6492271105\;\allowbreak 8263971462\;\allowbreak 5445897740\;\allowbreak 7847800237\;\allowbreak 8121284185\;\allowbreak 4934601664\;\allowbreak 6848989298\;\allowbreak 4542211652\;\allowbreak 7942925089\;\allowbreak 1795481569\;\allowbreak 5600475624\;\allowbreak 2568370986\;\allowbreak 9203329369\;\allowbreak 7978596908\;\allowbreak 4423305588\;\allowbreak 5850178359\;\allowbreak 0963139120\;\allowbreak 0951248513\;\allowbreak 6741973840\;\allowbreak 6658739595\;\allowbreak 7193816884\;\allowbreak 6611177170\;\allowbreak 0356718192\;\allowbreak 6278240190\;\allowbreak 2497027348\;\allowbreak 3947681331\;\allowbreak 7479191438\;\allowbreak 7633769322\;\allowbreak 2354340071\;\allowbreak 3436385255\;\allowbreak 6480380499\;\allowbreak 4054696789\;\allowbreak 5362663495\;\allowbreak 8382877526\;\allowbreak 7538644470\;\allowbreak 8680142687\;\allowbreak 2770511296\;\allowbreak 0760998810\;\allowbreak 9393579072\;\allowbreak 5326991676\;\allowbreak 5755053507\;\allowbreak 7288941736\;\allowbreak 0285374554\;\allowbreak 1022592152\;\allowbreak 1997621878\;\allowbreak 7158145065\;\allowbreak 3983353151\;\allowbreak 0107015457\;\allowbreak 7883472057\;\allowbreak 0749108204\;\allowbreak 5184304399\;\allowbreak 5243757431\;\allowbreak 6290130796\;\allowbreak 6706302021\;\allowbreak 4030915576\;\allowbreak 6944114149\;\allowbreak 8216409036\;\allowbreak 8608799048\;\allowbreak 7514863258\;\allowbreak 0261593341\;\allowbreak 2604042806\;\allowbreak 1831153388\;\allowbreak 8228299643\;\allowbreak 2818073721\;\allowbreak 7598097502\;\allowbreak 9726516052\;\allowbreak 3186682520\;\allowbreak 8085612366\;\allowbreak 2306777645\;\allowbreak 6599286563\;\allowbreak 6147443519\;\allowbreak 6195005945\;\allowbreak 3032104637\;\allowbreak 3365041617\;\allowbreak 1224732461\;\allowbreak 3555291319\;\allowbreak 8573127229\;\allowbreak 4887039239\;\allowbreak 00\underline{1189}0\underline{606}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{853}\enspace $1172332942\;\allowbreak 5556858147\;\allowbreak 7139507620\;\allowbreak 1641266119\;\allowbreak 5779601406\;\allowbreak 7995310668\;\allowbreak 2297772567\;\allowbreak 4091441969\;\allowbreak 5193434935\;\allowbreak 5216881594\;\allowbreak 3728018757\;\allowbreak 3270808909\;\allowbreak 7303634232\;\allowbreak 1219226260\;\allowbreak 2579132473\;\allowbreak 6225087924\;\allowbreak 9706916764\;\allowbreak 3610785463\;\allowbreak 0715123094\;\allowbreak 9589683470\;\allowbreak 1055099648\;\allowbreak 300\underline{1172}33\underline{2}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{857}\enspace $1166861143\;\allowbreak 5239206534\;\allowbreak 4224037339\;\allowbreak 5565927654\;\allowbreak 6091015169\;\allowbreak 1948658109\;\allowbreak 6849474912\;\allowbreak 4854142357\;\allowbreak 0595099183\;\allowbreak 1971995332\;\allowbreak 5554259043\;\allowbreak 1738623103\;\allowbreak 8506417736\;\allowbreak 2893815635\;\allowbreak 9393232205\;\allowbreak 3675612602\;\allowbreak 1003500583\;\allowbreak 4305717619\;\allowbreak 6032672112\;\allowbreak 0186697782\;\allowbreak 9638273045\;\allowbreak 5075845974\;\allowbreak 3290548424\;\allowbreak 7374562427\;\allowbreak 0711785297\;\allowbreak 5495915985\;\allowbreak 9976662777\;\allowbreak 1295215869\;\allowbreak 3115519253\;\allowbreak 2088681446\;\allowbreak 9078179696\;\allowbreak 6161026837\;\allowbreak 8063010501\;\allowbreak 7502917152\;\allowbreak 8588098016\;\allowbreak 3360560093\;\allowbreak 3488914819\;\allowbreak 1365227537\;\allowbreak 9229871645\;\allowbreak 2742123687\;\allowbreak 2812135355\;\allowbreak 8926487747\;\allowbreak 9579929988\;\allowbreak 3313885647\;\allowbreak 6079346557\;\allowbreak 7596266044\;\allowbreak 3407234539\;\allowbreak 0898483080\;\allowbreak 5134189031\;\allowbreak 5052508751\;\allowbreak 4585764294\;\allowbreak 0490081680\;\allowbreak 2800466744\;\allowbreak 4574095682\;\allowbreak 6137689614\;\allowbreak 9358226371\;\allowbreak 0618436406\;\allowbreak 0676779463\;\allowbreak 2438739789\;\allowbreak 9649941656\;\allowbreak 9428238039\;\allowbreak 6732788798\;\allowbreak 1330221703\;\allowbreak 6172695449\;\allowbreak 2415402567\;\allowbreak 0945157526\;\allowbreak 2543757292\;\allowbreak 8821470245\;\allowbreak 0408401400\;\allowbreak 2333722287\;\allowbreak 0478413068\;\allowbreak 8448074679\;\allowbreak 1131855309\;\allowbreak 2182030338\;\allowbreak 3897316219\;\allowbreak 3698949824\;\allowbreak 9708284714\;\allowbreak 1190198366\;\allowbreak 3943990665\;\allowbreak 1108518086\;\allowbreak 3477246207\;\allowbreak 7012835472\;\allowbreak 5787631271\;\allowbreak 8786464410\;\allowbreak 7351225204\;\allowbreak 200700\underline{1166}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{859}\enspace $1164144353\;\allowbreak 8998835855\;\allowbreak 646100\underline{1164}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{863}\enspace $1158748551\;\allowbreak 5643105446\;\allowbreak 1181923522\;\allowbreak 5955967555\;\allowbreak 0405561993\;\allowbreak 0475086906\;\allowbreak 1413673232\;\allowbreak 9084588644\;\allowbreak 2641946697\;\allowbreak 5666280417\;\allowbreak 1494785631\;\allowbreak 5179606025\;\allowbreak 4924681344\;\allowbreak 1483198146\;\allowbreak 0023174971\;\allowbreak 0312862108\;\allowbreak 9223638470\;\allowbreak 4519119351\;\allowbreak 1008111239\;\allowbreak 8609501738\;\allowbreak 1228273464\;\allowbreak 6581691772\;\allowbreak 8852838933\;\allowbreak 9513325608\;\allowbreak 3429895712\;\allowbreak 6303592120\;\allowbreak 5098493626\;\allowbreak 8829663962\;\allowbreak 9200463499\;\allowbreak 4206257242\;\allowbreak 1784472769\;\allowbreak 4090382387\;\allowbreak 0220162224\;\allowbreak 7972190034\;\allowbreak 7624565469\;\allowbreak 2931633835\;\allowbreak 4577056778\;\allowbreak 6790266512\;\allowbreak 1668597914\;\allowbreak 2526071842\;\allowbreak 4101969872\;\allowbreak 5376593279\;\allowbreak 2584009269\;\allowbreak 9884125144\;\allowbreak 8435689455\;\allowbreak 3881807647\;\allowbreak 7404403244\;\allowbreak 4959443800\;\allowbreak 6952491309\;\allowbreak 3858632676\;\allowbreak 7091541135\;\allowbreak 5735805330\;\allowbreak 2433371958\;\allowbreak 2850521436\;\allowbreak 8482039397\;\allowbreak 4507531865\;\allowbreak 5851680185\;\allowbreak 3997682502\;\allowbreak 8968713789\;\allowbreak 1077636152\;\allowbreak 9548088064\;\allowbreak 8899188876\;\allowbreak 0139049826\;\allowbreak 1877172653\;\allowbreak 5341830822\;\allowbreak 7114716106\;\allowbreak 6048667439\;\allowbreak 1657010438\;\allowbreak 7369640787\;\allowbreak 9490150637\;\allowbreak 3117033603\;\allowbreak 7079953650\;\allowbreak 0579374275\;\allowbreak 7821552723\;\allowbreak 0590961761\;\allowbreak 2977983777\;\allowbreak 5202780996\;\allowbreak 5237543453\;\allowbreak 0706836616\;\allowbreak 4542294322\;\allowbreak 1320973348\;\allowbreak 7833140208\;\allowbreak 5747392815\;\allowbreak 7589803012\;\allowbreak 7462340672\;\allowbreak 0741599073\;\allowbreak 00\underline{11587485}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\endgroup

\begingroup\raggedright
\par\noindent\SourceLeaf{440}\hangindent=3em\hangafter=1\makebox[2.4em][r]{877}\enspace $1140250855\;\allowbreak 1881413911\;\allowbreak 0604332953\;\allowbreak 2497149372\;\allowbreak 8620296465\;\allowbreak 2223489167\;\allowbreak 6168757126\;\allowbreak 5678449258\;\allowbreak 8369441277\;\allowbreak 0809578107\;\allowbreak 1835803876\;\allowbreak 8529076396\;\allowbreak 8072976054\;\allowbreak 7320410490\;\allowbreak 3078677309\;\allowbreak 0079817559\;\allowbreak 8631698973\;\allowbreak 7742303306\;\allowbreak 7274800456\;\allowbreak 1003420752\;\allowbreak 5655644241\;\allowbreak 7331812998\;\allowbreak 8597491448\;\allowbreak 1185860889\;\allowbreak 3956670467\;\allowbreak 5028506271\;\allowbreak 3797035347\;\allowbreak 7765108323\;\allowbreak 8312428734\;\allowbreak 3215507411\;\allowbreak 6305587229\;\allowbreak 1904218928\;\allowbreak 1641961231\;\allowbreak 4709236031\;\allowbreak 9270239452\;\allowbreak 6795895096\;\allowbreak 9213226909\;\allowbreak 9201824401\;\allowbreak 3683010262\;\allowbreak 2576966932\;\allowbreak 7251995438\;\allowbreak 9965792474\;\allowbreak 3443557582\;\allowbreak 66818700\underline{11}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{881}\enspace $1135073779\;\allowbreak 7956867196\;\allowbreak 3677639046\;\allowbreak 5380249716\;\allowbreak 2315550510\;\allowbreak 7832009080\;\allowbreak 5902383654\;\allowbreak 9375709421\;\allowbreak 1123723041\;\allowbreak 9977298524\;\allowbreak 4040862656\;\allowbreak 0726447219\;\allowbreak 0692395005\;\allowbreak 6753688989\;\allowbreak 7843359818\;\allowbreak 3881952326\;\allowbreak 9012485811\;\allowbreak 5777525539\;\allowbreak 1600454029\;\allowbreak 5119182746\;\allowbreak 8785471055\;\allowbreak 6186152099\;\allowbreak 8864926220\;\allowbreak 2043132803\;\allowbreak 6322360953\;\allowbreak 4619750283\;\allowbreak 7684449489\;\allowbreak 2167990919\;\allowbreak 4097616345\;\allowbreak 0624290578\;\allowbreak 8876276958\;\allowbreak 0022701475\;\allowbreak 5959137343\;\allowbreak 9273552780\;\allowbreak 9307604994\;\allowbreak 3246311010\;\allowbreak 2156640181\;\allowbreak 6118047673\;\allowbreak 0987514188\;\allowbreak 4222474460\;\allowbreak 8399545970\;\allowbreak 4880817253\;\allowbreak 1214528944\;\allowbreak 3813847900\;\allowbreak \underline{1}135\underline{0}73779\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{883}\enspace $1132502831\;\allowbreak 2570781426\;\allowbreak 9535673839\;\allowbreak 1845979614\;\allowbreak 9490373725\;\allowbreak 9343148357\;\allowbreak 8708946772\;\allowbreak 3669309173\;\allowbreak 2729331823\;\allowbreak 3295583238\;\allowbreak 9580973952\;\allowbreak 4348810872\;\allowbreak 0271800679\;\allowbreak 5016987542\;\allowbreak 4688561721\;\allowbreak 4043035107\;\allowbreak 5877689694\;\allowbreak 2242355605\;\allowbreak 8890147225\;\allowbreak 3680634201\;\allowbreak 5855039637\;\allowbreak 5990939977\;\allowbreak 3499433748\;\allowbreak 5843714609\;\allowbreak 2865232163\;\allowbreak 0804077010\;\allowbreak 1925754813\;\allowbreak 1370328425\;\allowbreak 8210645526\;\allowbreak 6138165345\;\allowbreak 4133635334\;\allowbreak 0883352208\;\allowbreak 3805209513\;\allowbreak 0237825594\;\allowbreak 5639864099\;\allowbreak 6602441506\;\allowbreak 2287655719\;\allowbreak 1392978482\;\allowbreak 4462061155\;\allowbreak 1528878822\;\allowbreak 1970554926\;\allowbreak 3873159682\;\allowbreak 8992072480\;\allowbreak 1812004530\;\allowbreak 0\underline{11325028}3\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{887}\enspace $1127395715\;\allowbreak 8962795941\;\allowbreak 3754227733\;\allowbreak 9346110484\;\allowbreak 7801578354\;\allowbreak 0022547914\;\allowbreak 3179255918\;\allowbreak 8275084554\;\allowbreak 6786922209\;\allowbreak 6956031567\;\allowbreak 0800450958\;\allowbreak 2863585118\;\allowbreak 3765501691\;\allowbreak 0935738444\;\allowbreak 1939120631\;\allowbreak 3416009019\;\allowbreak 1657271702\;\allowbreak 3675310033\;\allowbreak 8218714768\;\allowbreak 8838782412\;\allowbreak 6268320180\;\allowbreak 3833145434\;\allowbreak 0473506200\;\allowbreak 6764374295\;\allowbreak 3776775648\;\allowbreak 2525366403\;\allowbreak 6076662908\;\allowbreak 6809470124\;\allowbreak 0135287485\;\allowbreak 9075535512\;\allowbreak 9650507328\;\allowbreak 0721533258\;\allowbreak 1736189402\;\allowbreak 4802705749\;\allowbreak 7181510710\;\allowbreak 2593010146\;\allowbreak 5614430665\;\allowbreak 1634723788\;\allowbreak 0496054114\;\allowbreak 9943630214\;\allowbreak 2051860202\;\allowbreak 9312288613\;\allowbreak 3032694475\;\allowbreak 7609921082\;\allowbreak 2998872604\;\allowbreak 2841037204\;\allowbreak 0586245772\;\allowbreak 2660653889\;\allowbreak 5152198421\;\allowbreak 6459977452\;\allowbreak 0856820744\;\allowbreak 0811724915\;\allowbreak 4453213077\;\allowbreak 7903043968\;\allowbreak 4329199549\;\allowbreak 0417136414\;\allowbreak 8816234498\;\allowbreak 3089064261\;\allowbreak 5558060879\;\allowbreak 3686583990\;\allowbreak 9808342728\;\allowbreak 2976324689\;\allowbreak 9661781285\;\allowbreak 2311161217\;\allowbreak 5873731679\;\allowbreak 8196166854\;\allowbreak 5659526493\;\allowbreak 7993235625\;\allowbreak 7046223224\;\allowbreak 3517474633\;\allowbreak 5963923337\;\allowbreak 0913190529\;\allowbreak 8759864712\;\allowbreak 5140924464\;\allowbreak 4870349492\;\allowbreak 6719278466\;\allowbreak 7418263810\;\allowbreak 5975197294\;\allowbreak 2502818489\;\allowbreak 2897406989\;\allowbreak 8534385569\;\allowbreak 3348365276\;\allowbreak 2119503945\;\allowbreak 8850056369\;\allowbreak 7857948139\;\allowbreak 7970687711\;\allowbreak 3866967305\;\allowbreak 5242390078\;\allowbreak 917700\underline{1127}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{907}\enspace $1102535832\;\allowbreak 4145534729\;\allowbreak 8787210584\;\allowbreak 3439911797\;\allowbreak 1334068357\;\allowbreak 2216097023\;\allowbreak 1532524807\;\allowbreak 0562293274\;\allowbreak 5314222712\;\allowbreak 2381477398\;\allowbreak 0154355016\;\allowbreak 5380374862\;\allowbreak 1830209481\;\allowbreak 8081587651\;\allowbreak 5986769570\;\allowbreak 0\underline{110253583}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{911}\enspace $1097694840\;\allowbreak 8342480790\;\allowbreak 3402854006\;\allowbreak 5861690450\;\allowbreak 0548847420\;\allowbreak 4171240395\;\allowbreak 1701427003\;\allowbreak 2930845225\;\allowbreak 0274423710\;\allowbreak 2085620197\;\allowbreak 5850713501\;\allowbreak 6465422612\;\allowbreak 5137211855\;\allowbreak 1042810098\;\allowbreak 7925356750\;\allowbreak 8232711306\;\allowbreak 2568605927\;\allowbreak 5521405049\;\allowbreak 3962678375\;\allowbreak 4116355653\;\allowbreak 1284302963\;\allowbreak 7760702524\;\allowbreak 6981339187\;\allowbreak 7058177826\;\allowbreak 5642151481\;\allowbreak 8880351262\;\allowbreak 3490669593\;\allowbreak 8529088913\;\allowbreak 2821075740\;\allowbreak 9440175631\;\allowbreak 1745334796\;\allowbreak 9264544456\;\allowbreak 6410537870\;\allowbreak 4720087815\;\allowbreak 5872667398\;\allowbreak 4632272228\;\allowbreak 3205268935\;\allowbreak 2360043907\;\allowbreak 7936333699\;\allowbreak 2316136114\;\allowbreak 1602634467\;\allowbreak 6180021953\;\allowbreak 8968166849\;\allowbreak 6158068057\;\allowbreak 0801317233\;\allowbreak 80900\underline{10}9\underline{76}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\endgroup

\begingroup\raggedright
\par\noindent\SourceLeaf{441}\hangindent=3em\hangafter=1\makebox[2.4em][r]{919}\enspace $1088139281\;\allowbreak 8280739934\;\allowbreak 7116430903\;\allowbreak 1556039173\;\allowbreak 0141458106\;\allowbreak 6376496191\;\allowbreak 5125136017\;\allowbreak 4102285092\;\allowbreak 4918389553\;\allowbreak 8628944504\;\allowbreak 8966267682\;\allowbreak 2633297062\;\allowbreak 0239390642\;\allowbreak 0021762785\;\allowbreak 6365614798\;\allowbreak 6942328618\;\allowbreak 0631120783\;\allowbreak 4602829162\;\allowbreak 1327529923\;\allowbreak 8302502720\;\allowbreak 3482045701\;\allowbreak 8498367791\;\allowbreak 0772578890\;\allowbreak 0979325353\;\allowbreak 6452665941\;\allowbreak 2404787812\;\allowbreak 8400435255\;\allowbreak 7127312295\;\allowbreak 9738846572\;\allowbreak 3612622415\;\allowbreak 6692056583\;\allowbreak 2426550598\;\allowbreak 4766050054\;\allowbreak 4069640914\;\allowbreak 0369967355\;\allowbreak 8215451577\;\allowbreak 8019586507\;\allowbreak 0729053318\;\allowbreak 8248095756\;\allowbreak 2568008705\;\allowbreak 1142546245\;\allowbreak 9194776931\;\allowbreak 4472252448\;\allowbreak 3133841131\;\allowbreak 6648531011\;\allowbreak 9695321001\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{929}\enspace $1076426264\;\allowbreak 8008611410\;\allowbreak 1184068891\;\allowbreak 2809472551\;\allowbreak 1302475780\;\allowbreak 4090419806\;\allowbreak 2432723358\;\allowbreak 4499461786\;\allowbreak 8675995694\;\allowbreak 2949407965\;\allowbreak 5543595263\;\allowbreak 7244348762\;\allowbreak 1097954790\;\allowbreak 0968783638\;\allowbreak 3207750269\;\allowbreak 1065662002\;\allowbreak 1528525296\;\allowbreak 0172228202\;\allowbreak 3681377825\;\allowbreak 6189451022\;\allowbreak 6049515608\;\allowbreak {}^{\mathord{\cdot}}\!1808396124\;\allowbreak 8654467168\;\allowbreak 9989235737\;\allowbreak 3519913885\;\allowbreak 8988159311\;\allowbreak 0871905274\;\allowbreak 4886975242\;\allowbreak 1959095801\;\allowbreak 9375672766\;\allowbreak 4155005382\;\allowbreak 1313240043\;\allowbreak 0570505920\;\allowbreak 3444564047\;\allowbreak 3627556512\;\allowbreak 3789020452\;\allowbreak 0990312163\;\allowbreak 6167922497\;\allowbreak 3089343379\;\allowbreak 9784714747\;\allowbreak 0398277717\;\allowbreak 9763186221\;\allowbreak 7438105489\;\allowbreak 7739504843\;\allowbreak 9181916038\;\allowbreak 7513455328\;\allowbreak 3100107642\quad\mathinner{.\,.\,.\,.}{}^{\mathord{\cdot}}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{937}\enspace $1067235859\;\allowbreak 1248665955\;\allowbreak 1760939167\;\allowbreak 5560298826\;\allowbreak 0405549626\;\allowbreak 4674493062\;\allowbreak 9669156883\;\allowbreak 6712913553\;\allowbreak 8954108858\;\allowbreak 0576307363\;\allowbreak 9274279615\;\allowbreak 7950907150\;\allowbreak 4802561366\;\allowbreak 0618996798\;\allowbreak 2924226254\;\allowbreak 0021344717\;\allowbreak 1824973319\;\allowbreak 1035218783\;\allowbreak 3511205976\;\allowbreak 5208110992\;\allowbreak 5293489861\;\allowbreak 2593383137\;\allowbreak 6734258271\;\allowbreak 0779082177\;\allowbreak 1611526147\;\allowbreak 2785485592\;\allowbreak 3159018143\;\allowbreak 0096051227\;\allowbreak 3212379935\;\allowbreak 9658484525\;\allowbreak 0800426894\;\allowbreak 3436499466\;\allowbreak 3820704375\;\allowbreak 6670224119\;\allowbreak 5304162219\;\allowbreak 8505869797\;\allowbreak 2251867662\;\allowbreak 7534685165\;\allowbreak 4215581643\;\allowbreak 5432230522\;\allowbreak 9455709711\;\allowbreak 8463180362\;\allowbreak 8601921024\;\allowbreak 5464247598\;\allowbreak 7193169690\;\allowbreak 5016008537\;\allowbreak 8868729989\;\allowbreak 3276414087\;\allowbreak 5133404482\;\allowbreak 3906083244\;\allowbreak 3970117395\;\allowbreak 9445037353\;\allowbreak 2550693703\;\allowbreak 3084311632\;\allowbreak 8708644610\;\allowbreak 4589114194\;\allowbreak 2369263607\;\allowbreak 2572038420\;\allowbreak 4909284951\;\allowbreak 9743863393\;\allowbreak 8100320170\;\allowbreak 7577374599\;\allowbreak 7865528281\;\allowbreak 7502668089\;\allowbreak 6478121664\;\allowbreak 8879402347\;\allowbreak 9188900747\;\allowbreak 0651013874\;\allowbreak 0661686232\;\allowbreak 6574172892\;\allowbreak 2091782283\;\allowbreak 8847385272\;\allowbreak 1451440768\;\allowbreak 4098185699\;\allowbreak 0394877267\;\allowbreak 8762006403\;\allowbreak 4151547491\;\allowbreak 9957310565\;\allowbreak 6350053361\;\allowbreak 7929562433\;\allowbreak 2977588046\;\allowbreak 9583778014\;\allowbreak 9413020277\;\allowbreak 4813233724\;\allowbreak 6531483457\;\allowbreak 8441835645\;\allowbreak 6776947705\;\allowbreak 4429028815\;\allowbreak 3681963713\;\allowbreak 9807897545\;\allowbreak 3575240128\;\allowbreak 0683030949\;\allowbreak 8399146211\;\allowbreak 312700\underline{1067}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{941}\enspace $1062699256\;\allowbreak 1105207226\;\allowbreak 3549415515\;\allowbreak 4091392136\;\allowbreak 0255047821\;\allowbreak 4665249734\;\allowbreak 3251859723\;\allowbreak 6981934112\;\allowbreak 6461211477\;\allowbreak 1519659936\;\allowbreak 2380446333\;\allowbreak 6875664187\;\allowbreak 0350690754\;\allowbreak 5164718384\;\allowbreak 6971307120\;\allowbreak 0850159404\;\allowbreak 8884165781\;\allowbreak 0839532412\;\allowbreak 3273113708\;\allowbreak 8204038257\;\allowbreak 1732199787\;\allowbreak 4601487778\;\allowbreak 9585547290\;\allowbreak 1168969181\;\allowbreak 7215727948\;\allowbreak 9904357066\;\allowbreak 9500531349\;\allowbreak 6280552603\;\allowbreak 6131774707\;\allowbreak 7577045696\;\allowbreak 0680127523\;\allowbreak 9107332624\;\allowbreak 8671625929\;\allowbreak 8618490967\;\allowbreak 0563230605\;\allowbreak 7385759829\;\allowbreak 9681190223\;\allowbreak 1668437832\;\allowbreak 0935175345\;\allowbreak 3772582359\;\allowbreak 1923485653\;\allowbreak 5600425079\;\allowbreak 7024442082\;\allowbreak 8905419766\;\allowbreak 2061636556\;\allowbreak 8544102019\;\allowbreak 1285866099\;\allowbreak 8937300743\;\allowbreak 8894792773\;\allowbreak 6450584484\;\allowbreak 5908607863\;\allowbreak 9744952178\;\allowbreak 5334750265\;\allowbreak 6748140276\;\allowbreak 3018065887\;\allowbreak 3538788522\;\allowbreak 8480340063\;\allowbreak 7619553666\;\allowbreak 3124335812\;\allowbreak 9649309245\;\allowbreak 4835281615\;\allowbreak 3028692879\;\allowbreak 9149840595\;\allowbreak 1115834218\;\allowbreak 9160467587\;\allowbreak 6726886291\;\allowbreak 1795961742\;\allowbreak 8267800212\;\allowbreak 5398512221\;\allowbreak 0414452709\;\allowbreak 8831030818\;\allowbreak 2784272051\;\allowbreak 0095642933\;\allowbreak 0499468650\;\allowbreak 3719447396\;\allowbreak 3868225292\;\allowbreak 2422954303\;\allowbreak 9319872476\;\allowbreak 0892667375\;\allowbreak 1328374070\;\allowbreak 1381509032\;\allowbreak 9436769394\;\allowbreak 2614240170\;\allowbreak 0318809776\;\allowbreak 8331562167\;\allowbreak 9064824654\;\allowbreak 6227417640\;\allowbreak 8076514346\;\allowbreak 4399574920\;\allowbreak 2975557917\;\allowbreak 1094580233\;\allowbreak 7938363443\;\allowbreak 1455897980\;\allowbreak 8714133900\;\allowbreak 1062699256\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\endgroup

\begingroup\raggedright
\par\noindent\SourceLeaf{442}\hangindent=3em\hangafter=1\makebox[2.4em][r]{947}\enspace $1055966209\;\allowbreak 0813093980\;\allowbreak 9926082365\;\allowbreak 3643083421\;\allowbreak 3305174234\;\allowbreak 4244984160\;\allowbreak 5068637803\;\allowbreak 5902851108\;\allowbreak 7645195353\;\allowbreak 7486800422\;\allowbreak 3864836325\;\allowbreak 2375923970\;\allowbreak 4329461457\;\allowbreak 2333685322\;\allowbreak 0696937697\;\allowbreak 9936642027\;\allowbreak 4551214361\;\allowbreak 1404435058\;\allowbreak 0781414994\;\allowbreak 7201689545\;\allowbreak 9345300950\;\allowbreak 3695881731\;\allowbreak 7845828933\;\allowbreak 4741288278\;\allowbreak 7750791974\;\allowbreak 6568109820\;\allowbreak 4857444561\;\allowbreak 7740232312\;\allowbreak 5659978880\;\allowbreak 6758183738\;\allowbreak 1203801478\;\allowbreak 3526927138\;\allowbreak 3315733896\;\allowbreak 5153115100\;\allowbreak 3167898627\;\allowbreak 2439281942\;\allowbreak 9778247096\;\allowbreak 0929250263\;\allowbreak 9915522703\;\allowbreak 2734952481\;\allowbreak 5205913410\;\allowbreak 7708553326\;\allowbreak 2935586061\;\allowbreak 2460401267\;\allowbreak 1594508975\;\allowbreak 7127771911\;\allowbreak 2988384371\;\allowbreak 700\underline{1055966}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{953}\enspace $1049317943\;\allowbreak 3368310598\;\allowbreak 1112277019\;\allowbreak 9370409233\;\allowbreak 9979013641\;\allowbreak 1332633788\;\allowbreak 0377754459\;\allowbreak 6012591815\;\allowbreak 3200419727\;\allowbreak 1773347324\;\allowbreak 2392444910\;\allowbreak 8079748163\;\allowbreak 6935991605\;\allowbreak 4564533053\;\allowbreak 5152151101\;\allowbreak 7838405036\;\allowbreak 7261280167\;\allowbreak 8908709338\;\allowbreak 9296956977\;\allowbreak 9643231899\;\allowbreak 2654774396\;\allowbreak 6421825813\;\allowbreak 2214060860\;\allowbreak 4407135362\;\allowbreak 0146904512\;\allowbreak 0671563483\;\allowbreak 7355718782\;\allowbreak 7911857292\;\allowbreak 7597061909\;\allowbreak 7586568730\;\allowbreak 3252885624\;\allowbreak 3441762854\;\allowbreak 1448058761\;\allowbreak 8048268625\;\allowbreak 3934942287\;\allowbreak 5131164742\;\allowbreak 9171038824\;\allowbreak \mathord{.}\!7639034627\;\allowbreak 4921301154\;\allowbreak 2497376705\;\allowbreak 1416579223\;\allowbreak 5047219307\;\allowbreak 4501573976\;\allowbreak 9150052465\;\allowbreak 8971668415\;\allowbreak 5299055613\;\allowbreak 8509968520\;\allowbreak 4616998950\;\allowbreak 6820566631\;\allowbreak 6894018887\;\allowbreak 7229800629\;\allowbreak 5907660020\;\allowbreak 9863588667\;\allowbreak 3662119622\;\allowbreak 2455403987\;\allowbreak 4081846799\;\allowbreak 5802728226\;\allowbreak 6526757607\;\allowbreak 5550891920\;\allowbreak 2518363064\;\allowbreak 0083945435\;\allowbreak 4669464847\;\allowbreak 8488982161\;\allowbreak 5949632738\;\allowbreak 7198321091\;\allowbreak 2906610703\;\allowbreak 0430220356\;\allowbreak 7681007345\;\allowbreak 2256033578\;\allowbreak 1741867785\;\allowbreak 9391395592\;\allowbreak 8646379853\;\allowbreak 0954879328\;\allowbreak 4365162644\;\allowbreak 2812172088\;\allowbreak 1427072402\;\allowbreak 9380902413\;\allowbreak 4312696747\;\allowbreak 1143756558\;\allowbreak 2371458551\;\allowbreak 9412381951\;\allowbreak 7313746065\;\allowbreak 0577124868\;\allowbreak 8352570828\;\allowbreak 9611752360\;\allowbreak 9653725078\;\allowbreak 6988457502\;\allowbreak 6232948583\;\allowbreak 4207764952\;\allowbreak 7806925498\;\allowbreak 4260230849\;\allowbreak 9475341028\;\allowbreak 3315844700\;\allowbreak 9443861490\;\allowbreak 0314795383\;\allowbreak 00\underline{10493179}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{961}\enspace $1040582726\;\allowbreak 3267429760\;\allowbreak 6659729448\;\allowbreak 4911550468\;\allowbreak 2622268470\;\allowbreak 3433922996\;\allowbreak 8782518210\;\allowbreak 1977107180\;\allowbreak 0208116545\;\allowbreak 2653485952\;\allowbreak 1331945889\;\allowbreak 6982310093\;\allowbreak 6524453694\;\allowbreak 0686784599\;\allowbreak 3756503642\;\allowbreak 0395421436\;\allowbreak 0041623309\;\allowbreak 0530697190\;\allowbreak 4266389177\;\allowbreak 9396462018\;\allowbreak 7304890738\;\allowbreak 8137356919\;\allowbreak 8751300728\;\allowbreak 4079084287\;\allowbreak 2008324661\;\allowbreak 8106139438\;\allowbreak 0853277835\;\allowbreak 5879292403\;\allowbreak 7460978147\;\allowbreak 7627471383\;\allowbreak 9750260145\;\allowbreak 6815816857\;\allowbreak 4401664932\;\allowbreak 3621227887\;\allowbreak 6170655567\;\allowbreak 1175858480\;\allowbreak 7492195629\;\allowbreak 5525494276\;\allowbreak 7950052029\;\allowbreak 1363163371\;\allowbreak 4880332986\;\allowbreak 4724245577\;\allowbreak 5234131113\;\allowbreak 4235171696\;\allowbreak 1498439125\;\allowbreak 9105098855\;\allowbreak 35900\underline{1040}5\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{967}\enspace $1034126163\;\allowbreak 3919338159\;\allowbreak 2554291623\;\allowbreak 5780765253\;\allowbreak 3609100310\;\allowbreak 2378490175\;\allowbreak 8014477766\;\allowbreak 2874870734\;\allowbreak 2295760082\;\allowbreak 7300930713\;\allowbreak 5470527404\;\allowbreak 3433298862\;\allowbreak 4612202688\;\allowbreak 7280248190\;\allowbreak 2792140641\;\allowbreak 1582213029\;\allowbreak 9896587383\;\allowbreak 6608066184\;\allowbreak 0744570837\;\allowbreak 6421923474\;\allowbreak 6639089968\;\allowbreak 9762150982\;\allowbreak 4198552223\;\allowbreak 3712512926\;\allowbreak 5770423991\;\allowbreak 7269966928\;\allowbreak 6452947259\;\allowbreak 5656670113\;\allowbreak 7538779731\;\allowbreak 1271975180\;\allowbreak 9720785935\;\allowbreak 8841778697\;\allowbreak 00\underline{10341261}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\endgroup

\begingroup\raggedright
\par\noindent\SourceLeaf{443}\hangindent=3em\hangafter=1\makebox[2.4em][r]{971}\enspace $1029866117\;\allowbreak 4047373841\;\allowbreak 4006179196\;\allowbreak 7044284243\;\allowbreak 0484037075\;\allowbreak 1802265705\;\allowbreak 4582904222\;\allowbreak 4510813594\;\allowbreak 2327497425\;\allowbreak 3347064881\;\allowbreak 5653964984\;\allowbreak 5520082389\;\allowbreak 2893923789\;\allowbreak 9073120494\;\allowbreak 3357363542\;\allowbreak 7394438722\;\allowbreak 9660144181\;\allowbreak 2564366632\;\allowbreak 3377960865\;\allowbreak 0875386199\;\allowbreak 7940267765\;\allowbreak 1905252317\;\allowbreak 1987641606\;\allowbreak 5911431513\;\allowbreak 9031925849\;\allowbreak 6395468589\;\allowbreak 0834191555\;\allowbreak 0978372811\;\allowbreak 5345005149\;\allowbreak 3305870236\;\allowbreak 8692070030\;\allowbreak 8959835221\;\allowbreak 4212152420\;\allowbreak 1853759011\;\allowbreak 3285272914\;\allowbreak 5211122554\;\allowbreak 0679711637\;\allowbreak 4871266735\;\allowbreak 3244078269\;\allowbreak 8249227600\;\allowbreak 4119464469\;\allowbreak 6189495365\;\allowbreak 6024716786\;\allowbreak 8177136972\;\allowbreak 1936148300\;\allowbreak 7209062821\;\allowbreak 8331616889\;\allowbreak 8043254376\;\allowbreak 9309989701\;\allowbreak 3388259526\;\allowbreak 2615859938\;\allowbreak 2080329557\;\allowbreak 1575695159\;\allowbreak 6292481977\;\allowbreak 3429454170\;\allowbreak 9577754891\;\allowbreak 8640576725\;\allowbreak 0257466529\;\allowbreak 3511843460\;\allowbreak 3501544799\;\allowbreak 1761071060\;\allowbreak 7621009268\;\allowbreak 7950566426\;\allowbreak 3645726055\;\allowbreak 6127703398\;\allowbreak 5581874356\;\allowbreak 3336766220\;\allowbreak 3913491246\;\allowbreak 1380020597\;\allowbreak 3223480947\;\allowbreak 4768280123\;\allowbreak 5839340885\;\allowbreak 6848609680\;\allowbreak 7415036045\;\allowbreak 3141091658\;\allowbreak 0844490216\;\allowbreak 2718846549\;\allowbreak 9485066941\;\allowbreak 2976313079\;\allowbreak 2996910401\;\allowbreak 6477857878\;\allowbreak 4757981462\;\allowbreak 4098867147\;\allowbreak 2708547888\;\allowbreak 7744593202\;\allowbreak 8836251287\;\allowbreak 3326467559\;\allowbreak 2173017507\;\allowbreak 7239958805\;\allowbreak 3553038105\;\allowbreak 0463439752\;\allowbreak 8321318228\;\allowbreak 6302780638\;\allowbreak 5169927909\;\allowbreak 3717816683\;\allowbreak 8311019567\;\allowbreak 4562306900\;\allowbreak \underline{1029866117}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{977}\enspace $1023541453\;\allowbreak 4288638689\;\allowbreak 8669396110\;\allowbreak 5424769703\;\allowbreak 1729785056\;\allowbreak 2947799385\;\allowbreak 8751279426\;\allowbreak 8167860798\;\allowbreak 3623336745\;\allowbreak 1381780962\;\allowbreak 1289662231\;\allowbreak 3203684749\;\allowbreak 2323439099\;\allowbreak 2835209825\;\allowbreak 9979529178\;\allowbreak 9314227226\;\allowbreak 2026612077\;\allowbreak 7891504605\;\allowbreak 9365404298\;\allowbreak 8741044012\;\allowbreak 2824974411\;\allowbreak 4636642784\;\allowbreak 0327533265\;\allowbreak 0972364380\;\allowbreak 7574206755\;\allowbreak 3735926305\;\allowbreak 0153531218\;\allowbreak 0143295803\;\allowbreak 4800409416\;\allowbreak 5813715455\;\allowbreak 4759467758\;\allowbreak 4442169907\;\allowbreak 8812691914\;\allowbreak 0225179119\;\allowbreak 7543500511\;\allowbreak 7707267144\;\allowbreak 3193449334\;\allowbreak 6980552712\;\allowbreak 3848515864\;\allowbreak 8925281473\;\allowbreak 8996929375\;\allowbreak 6397134083\;\allowbreak 9303991811\;\allowbreak 6683725690\;\allowbreak 8904810644\;\allowbreak 8311156601\;\allowbreak 8423746161\;\allowbreak 7195496417\;\allowbreak 6049129989\;\allowbreak 7645854657\;\allowbreak 1136131013\;\allowbreak 3060388945\;\allowbreak 7523029682\;\allowbreak 7021494370\;\allowbreak 5220061412\;\allowbreak 4872057318\;\allowbreak 3213920163\;\allowbreak 7666325486\;\allowbreak 1821903787\;\allowbreak 1033776867\;\allowbreak 9631525076\;\allowbreak 7656090071\;\allowbreak 6479017400\;\allowbreak 2047082906\;\allowbreak 8577277379\;\allowbreak 7338792221\;\allowbreak 0849539406\;\allowbreak 3459570112\;\allowbreak 5895598771\;\allowbreak 7502558853\;\allowbreak 6335721596\;\allowbreak 7246673490\;\allowbreak 2763561924\;\allowbreak 2579324462\;\allowbreak 6407369498\;\allowbreak 4646878198\;\allowbreak 5670419651\;\allowbreak 9959058341\;\allowbreak 8628454452\;\allowbreak 4053224155\;\allowbreak 5783009211\;\allowbreak 8730808597\;\allowbreak 7482088024\;\allowbreak 5649948822\;\allowbreak 9273285568\;\allowbreak 0655066530\;\allowbreak 1944728761\;\allowbreak 5148413510\;\allowbreak 7471852610\;\allowbreak 0307062436\;\allowbreak 0286591606\;\allowbreak 9600818833\;\allowbreak 1627430910\;\allowbreak 9518935516\;\allowbreak 8884339815\;\allowbreak 7625383828\;\allowbreak 0450358239\;\allowbreak 508700\underline{1023}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{983}\enspace $1017293997\;\allowbreak 9654120040\;\allowbreak 6917599186\;\allowbreak 1648016276\;\allowbreak 7039674465\;\allowbreak 9206510681\;\allowbreak 5869786368\;\allowbreak 2604272634\;\allowbreak 7914547304\;\allowbreak 1709053916\;\allowbreak 5818921668\;\allowbreak 3621566632\;\allowbreak 7568667344\;\allowbreak 8626653102\;\allowbreak 7466937945\;\allowbreak 0661241098\;\allowbreak 6775178026\;\allowbreak 4496439471\;\allowbreak 0071210579\;\allowbreak 8575788402\;\allowbreak 8484231943\;\allowbreak 0315361159\;\allowbreak 3692777212\;\allowbreak 6144455747\;\allowbreak 7110885045\;\allowbreak 7782299084\;\allowbreak 4354018311\;\allowbreak 2919633774\;\allowbreak 1607324516\;\allowbreak 7853509664\;\allowbreak 2929806714\;\allowbreak 1403865717\;\allowbreak 1922685656\;\allowbreak 1546286876\;\allowbreak 9074262461\;\allowbreak 8514750762\;\allowbreak 9704984740\;\allowbreak 5900305188\;\allowbreak 1993896236\;\allowbreak 0122075279\;\allowbreak 7558494404\;\allowbreak 8830111902\;\allowbreak 3397761953\;\allowbreak 2044760935\;\allowbreak 9104781281\;\allowbreak 7904374364\;\allowbreak 1912512716\;\allowbreak 1749745676\;\allowbreak 5005086469\;\allowbreak 9898270600\;\allowbreak 2034587995\;\allowbreak 9308240081\;\allowbreak 3835198372\;\allowbreak 3296032553\;\allowbreak 4079348931\;\allowbreak 8413021363\;\allowbreak 1739572736\;\allowbreak 5208545269\;\allowbreak 5829094608\;\allowbreak 3418107833\;\allowbreak 1637843336\;\allowbreak 7243133265\;\allowbreak 5137334689\;\allowbreak 7253306205\;\allowbreak 4933875890\;\allowbreak 1322482197\;\allowbreak 3550556052\;\allowbreak 8992878942\;\allowbreak 0142421159\;\allowbreak 7151576805\;\allowbreak 6968463886\;\allowbreak 0630722278\;\allowbreak 7385554425\;\allowbreak 2288911495\;\allowbreak 4221770091\;\allowbreak 5564598168\;\allowbreak 8708036622\;\allowbreak 5839267548\;\allowbreak 3214649033\;\allowbreak 5707019328\;\allowbreak 5859613428\;\allowbreak 2807731434\;\allowbreak 3845371312\;\allowbreak 3092573753\;\allowbreak 8148524923\;\allowbreak 7029501525\;\allowbreak 9409969481\;\allowbreak 1800610376\;\allowbreak 3987792472\;\allowbreak 0244150559\;\allowbreak 5116988809\;\allowbreak 7660223804\;\allowbreak 6795523906\;\allowbreak 4089521871\;\allowbreak 8209562563\;\allowbreak 5808748728\;\allowbreak 3825025432\;\allowbreak 3499491353\;\allowbreak 00\underline{10172939}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\endgroup

\begingroup\small\raggedright
\par\noindent\SourceLeaf{444}\hangindent=3em\hangafter=1\makebox[2.4em][r]{991}\enspace $1009081735\;\allowbreak 6205852674\;\allowbreak 0665993945\;\allowbreak 5095862764\;\allowbreak 8839556004\;\allowbreak 0363269424\;\allowbreak 8234106962\;\allowbreak 6639757820\;\allowbreak 3834510595\;\allowbreak 3582240161\;\allowbreak 4530776992\;\allowbreak 9364278506\;\allowbreak 5590312815\;\allowbreak 3380423814\;\allowbreak 3289606458\;\allowbreak 1231079717\;\allowbreak 4571140262\;\allowbreak 3612512613\;\allowbreak 5216952573\;\allowbreak 1584258324\;\allowbreak 9243188698\;\allowbreak 9845610494\;\allowbreak 4500504540\;\allowbreak 8678102926\;\allowbreak 3370332996\;\allowbreak 9727547931\;\allowbreak 3824419778\;\allowbreak 0020181634\;\allowbreak 7124117053\;\allowbreak 4813319878\;\allowbreak 9101917255\;\allowbreak 2976791120\;\allowbreak 0807265388\;\allowbreak 4964682139\;\allowbreak 2532795156\;\allowbreak 4076690211\;\allowbreak 9071644803\;\allowbreak 2290615539\;\allowbreak 8587285570\;\allowbreak 1311806256\;\allowbreak 3067608476\;\allowbreak 2865792129\;\allowbreak 1624621594\;\allowbreak 3491422805\;\allowbreak 2472250252\;\allowbreak 2704339051\;\allowbreak 4631685166\;\allowbreak \mathord{.}\!4984863773\;\allowbreak 9656912209\;\allowbreak 88900\underline{10090}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{997}\enspace $1003009027\;\allowbreak 0812437311\;\allowbreak 9358074222\;\allowbreak 6680040120\;\allowbreak 3610832497\;\allowbreak 4924774322\;\allowbreak 9689067201\;\allowbreak 6048144433\;\allowbreak 2998996990\;\allowbreak 9729187562\;\allowbreak 6880641925\;\allowbreak 7773319959\;\allowbreak 8796389167\;\allowbreak 5025075225\;\allowbreak 6770310932\;\allowbreak 7983951855\;\allowbreak 566700\underline{1003}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\endgroup

\clearpage
\SourceLeaf{445}%
\pdfbookmark[0]{Tafel der Frequenz der Primzahlen}{orig-prime-frequency-table}\hypertarget{orig-prime-frequency-table}{}\zlabel{orig-prime-frequency-table}
\GaussNewcommand{\BookRunningTitle}{Tafel der Frequenz der Primzahlen}
\begin{center}
{\large TAFEL DER}\\[3pt]
{\large FREQUENZ DER PRIMZAHLEN.}
\end{center}

\begingroup\fontsize{10}{10.5}\selectfont\setlength{\tabcolsep}{1.45pt}
\GaussNewcommand{\arraystretch}{1.0}\centering
\noindent\begin{tabular}{@{}rr|rr|rr|rr|rr|rr|rr|rr|rr|rr@{}}\hline
\SourceLeaf{446}1 & 168 & 51 & 89 & 101 & 81 & 151 & 85 & 201 & 77 & 251 & 71 & 301 & 85 & 351 & 74 & 401 & 70 & 451 & 92 \\
2 & 135 & 52 & 97 & 102 & 93 & 152 & 90 & 202 & 87 & 252 & 88 & 302 & 83 & 352 & 80 & 402 & 71 & 452 & 76 \\
3 & 127 & 53 & 89 & 103 & 87 & 153 & 88 & 203 & 78 & 253 & 78 & 303 & 72 & 353 & 82 & 403 & 76 & 453 & 63 \\
4 & 120 & 54 & 92 & 104 & 80 & 154 & 77 & 204 & 78 & 254 & 81 & 304 & 84 & 354 & 79 & 404 & 75 & 454 & 72 \\
5 & 119 & 55 & 90 & 105 & 91 & 155 & 84 & 205 & 77 & 255 & 76 & 305 & 88 & 355 & 87 & 405 & 70 & 455 & 74 \\
6 & 114 & 56 & 93 & 106 & 82 & 156 & 85 & 206 & 85 & 256 & 87 & 306 & 80 & 356 & 79 & 406 & 83 & 456 & 82 \\
7 & 117 & 57 & 99 & 107 & 92 & 157 & 76 & 207 & 83 & 257 & 72 & 307 & 82 & 357 & 67 & 407 & 67 & 457 & 73 \\
8 & 107 & 58 & 91 & 108 & 76 & 158 & 88 & 208 & 87 & 258 & 78 & 308 & 73 & 358 & 80 & 408 & 81 & 458 & 77 \\
9 & 110 & 59 & 90 & 109 & 91 & 159 & 87 & 209 & 85 & 259 & 86 & 309 & 76 & 359 & 83 & 409 & 79 & 459 & 75 \\
10 & 112 & 60 & 94 & 110 & 88 & 160 & 85 & 210 & 88 & 260 & 76 & 310 & 80 & 360 & 71 & 410 & 82 & 460 & 68 \\[1pt]
11 & 106 & 61 & 88 & 111 & 83 & 161 & 85 & 211 & 84 & 261 & 77 & 311 & 79 & 361 & 68 & 411 & 73 & 461 & 77 \\
12 & 103 & 62 & 87 & 112 & 84 & 162 & 84 & 212 & 86 & 262 & 73 & 312 & 69 & 362 & 79 & 412 & 81 & 462 & 69 \\
13 & 109 & 63 & 88 & 113 & 81 & 163 & 81 & 213 & 69 & 263 & 79 & 313 & 86 & 363 & 76 & 413 & 74 & 463 & 74 \\
14 & 105 & 64 & 93 & 114 & 88 & 164 & 83 & 214 & 81 & 264 & 84 & 314 & 86 & 364 & 84 & 414 & 69 & 464 & 77 \\
15 & 102 & 65 & 80 & 115 & 82 & 165 & 77 & 215 & 86 & 265 & 80 & 315 & 76 & 265 & 77 & 415 & 90 & 465 & 85 \\
16 & 108 & 66 & 98 & 116 & 93 & 166 & 80 & 216 & 74 & 266 & 78 & 316 & 77 & 366 & 77 & 416 & 80 & 466 & 74 \\
17 & 98 & 67 & 84 & 117 & 81 & 167 & 81 & 217 & 76 & 267 & 87 & 317 & 84 & 367 & 85 & 417 & 67 & 467 & 69 \\
18 & 104 & 68 & 99 & 118 & 90 & 168 & 83 & 218 & 80 & 268 & 94 & 318 & 84 & 368 & 79 & 418 & 82 & 468 & 83 \\
19 & 94 & 69 & 80 & 119 & 79 & 169 & 73 & 219 & 84 & 269 & 75 & 319 & 81 & 369 & 72 & 419 & 85 & 469 & 85 \\
20 & 102 & 70 & 81 & 120 & 87 & 170 & 87 & 220 & 91 & 270 & 78 & 320 & 86 & 370 & 68 & 420 & 75 & 470 & 72 \\[1pt]
21 & 98 & 71 & 98 & 121 & 88 & 171 & 87 & 221 & 78 & 271 & 84 & 321 & 79 & 371 & 70 & 421 & 75 & 471 & 87 \\
22 & 104 & 72 & 95 & 122 & 86 & 172 & 81 & 222 & 80 & 272 & 78 & 322 & 80 & 372 & 76 & 422 & 73 & 472 & 78 \\
23 & 100 & 73 & 90 & 123 & 88 & 173 & 89 & 223 & 81 & 273 & 83 & 323 & 81 & 373 & 81 & 423 & 77 & 473 & 73 \\
24 & 104 & 74 & 83 & 124 & 88 & 174 & 79 & 224 & 80 & 274 & 71 & 324 & 71 & 374 & 73 & 424 & 83 & 474 & 78 \\
25 & 94 & 75 & 92 & 125 & 83 & 175 & 83 & 225 & 83 & 275 & 80 & 325 & 87 & 375 & 82 & 425 & 81 & 475 & 80 \\
26 & 98 & 76 & 91 & 126 & 84 & 176 & 75 & 226 & 84 & 276 & 83 & 326 & 85 & 376 & 85 & 426 & 74 & 476 & 86 \\
27 & 101 & 77 & 83 & 127 & 83 & 177 & 95 & 227 & 76 & 277 & 83 & 327 & 73 & 377 & 80 & 427 & 71 & 477 & 75 \\
28 & 94 & 78 & 95 & 128 & 86 & 178 & 73 & 228 & 80 & 278 & 74 & 328 & 86 & 378 & 71 & 428 & 78 & 478 & 69 \\
29 & 98 & 79 & 84 & 129 & 89 & 179 & 89 & 229 & 89 & 279 & 81 & 329 & 73 & 379 & 77 & 429 & 71 & 479 & 85 \\
30 & 92 & 80 & 91 & 130 & 83 & 180 & 94 & 230 & 88 & 280 & 73 & 330 & 81 & 380 & 83 & 430 & 89 & 480 & 71 \\[1pt]
31 & 95 & 81 & 88 & 131 & 85 & 181 & 71 & 231 & 84 & 281 & 87 & 331 & 80 & 381 & 72 & 431 & 76 & 481 & 77 \\
32 & 92 & 82 & 92 & 132 & 83 & 182 & 79 & 232 & 78 & 282 & 85 & 332 & 82 & 382 & 76 & 432 & 79 & 482 & 78 \\
33 & 106 & 83 & 89 & 133 & 87 & 183 & 91 & 233 & 76 & 283 & 77 & 333 & 72 & 383 & 74 & 433 & 84 & 483 & 82 \\
34 & 100 & 84 & 84 & 134 & 82 & 184 & 79 & 234 & 71 & 284 & 72 & 334 & 80 & 384 & 81 & 434 & 80 & 484 & 75 \\
35 & 94 & 85 & 87 & 135 & 80 & 185 & 83 & 235 & 87 & 285 & 90 & 335 & 77 & 385 & 78 & 435 & 85 & 485 & 65 \\
36 & 92 & 86 & 85 & 136 & 89 & 186 & 91 & 236 & 73 & 286 & 77 & 336 & 77 & 386 & 80 & 436 & 82 & 486 & 63 \\
37 & 99 & 87 & 88 & 137 & 96 & 187 & 79 & 237 & 76 & 287 & 71 & 337 & 84 & 387 & 78 & 437 & 73 & 487 & 82 \\
38 & 94 & 88 & 93 & 138 & 80 & 188 & 87 & 238 & 73 & 288 & 71 & 338 & 80 & 388 & 69 & 438 & 70 & 488 & 78 \\
39 & 90 & 89 & 76 & 139 & 85 & 189 & 80 & 239 & 87 & 289 & 85 & 339 & 77 & 389 & 75 & 439 & 75 & 489 & 83 \\
40 & 96 & 90 & 94 & 140 & 84 & 190 & 88 & 240 & 79 & 290 & 84 & 340 & 68 & 390 & 84 & 440 & 75 & 490 & 78 \\[1pt]
41 & 88 & 91 & 89 & 141 & 87 & 191 & 75 & 241 & 80 & 291 & 84 & 341 & 84 & 391 & 81 & 441 & 79 & 491 & 78 \\
42 & 101 & 92 & 85 & 142 & 87 & 192 & 81 & 242 & 91 & 292 & 77 & 342 & 77 & 392 & 79 & 442 & 72 & 492 & 76 \\
43 & 102 & 93 & 97 & 143 & 82 & 193 & 89 & 243 & 76 & 293 & 78 & 343 & 77 & 393 & 86 & 443 & 85 & 493 & 67 \\
44 & 85 & 94 & 86 & 144 & 77 & 194 & 84 & 244 & 77 & 294 & 68 & 344 & 80 & 394 & 87 & 444 & 88 & 494 & 82 \\
45 & 96 & 95 & 87 & 145 & 79 & 195 & 74 & 245 & 78 & 295 & 85 & 345 & 80 & 395 & 75 & 445 & 82 & 495 & 80 \\
46 & 86 & 96 & 95 & 146 & 85 & 196 & 85 & 246 & 80 & 296 & 75 & 346 & 76 & 396 & 72 & 446 & 68 & 496 & 87 \\
47 & 90 & 97 & 84 & 147 & 84 & 197 & 76 & 247 & 84 & 297 & 82 & 347 & 80 & 397 & 75 & 447 & 68 & 497 & 68 \\
48 & 95 & 98 & 82 & 148 & 83 & 198 & 87 & 248 & 79 & 298 & 73 & 348 & 82 & 398 & 75 & 448 & 73 & 498 & 81 \\
49 & 89 & 99 & 87 & 149 & 83 & 199 & 96 & 249 & 88 & 299 & 73 & 349 & 77 & 399 & 82 & 449 & 70 & 499 & 72 \\
50 & 98 & 100 & 87 & 150 & 91 & 200 & 77 & 250 & 80 & 300 & 78 & 350 & 82 & 400 & 81 & 450 & 80 & 500 & 81 \\
\hline\end{tabular}\par\endgroup

\clearpage
\begingroup\fontsize{10}{10.5}\selectfont\setlength{\tabcolsep}{1.45pt}
\GaussNewcommand{\arraystretch}{1.0}\centering
\noindent\begin{tabular}{@{}rr|rr|rr|rr|rr|rr|rr|rr|rr|rr@{}}\hline
\SourceLeaf{447}501 & 78 & 551 & 79 & 601 & 75 & 651 & 61 & 701 & 75 & 751 & 68 & 801 & 85 & 851 & 70 & 901 & 74 & 951 & 76 \\
502 & 74 & 552 & 75 & 602 & 73 & 652 & 74 & 702 & 71 & 752 & 85 & 802 & 66 & 852 & 77 & 902 & 73 & 952 & 70 \\
503 & 67 & 553 & 71 & 603 & 83 & 653 & 85 & 703 & 81 & 753 & 73 & 803 & 70 & 853 & 74 & 903 & 70 & 953 & 78 \\
504 & 76 & 554 & 80 & 604 & 76 & 654 & 69 & 704 & 71 & 754 & 71 & 804 & 69 & 854 & 66 & 904 & 63 & 954 & 65 \\
505 & 76 & 555 & 77 & 605 & 73 & 655 & 78 & 705 & 87 & 755 & 83 & 805 & 78 & 855 & 71 & 905 & 81 & 955 & 73 \\
506 & 83 & 556 & 61 & 606 & 74 & 656 & 73 & 706 & 68 & 756 & 70 & 806 & 79 & 856 & 73 & 906 & 70 & 956 & 76 \\
507 & 76 & 557 & 88 & 607 & 72 & 657 & 71 & 707 & 82 & 757 & 66 & 807 & 68 & 857 & 78 & 907 & 80 & 957 & 58 \\
508 & 71 & 558 & 68 & 608 & 78 & 658 & 70 & 708 & 74 & 758 & 68 & 808 & 70 & 858 & 76 & 908 & 80 & 958 & 69 \\
509 & 76 & 559 & 74 & 609 & 78 & 659 & 79 & 709 & 77 & 759 & 79 & 809 & 69 & 859 & 69 & 909 & 79 & 959 & 77 \\
510 & 75 & 560 & 77 & 610 & 80 & 660 & 73 & 710 & 77 & 760 & 77 & 810 & 78 & 860 & 71 & 910 & 82 & 960 & 69 \\[1pt]
511 & 72 & 561 & 86 & 611 & 73 & 661 & 83 & 711 & 78 & 761 & 77 & 811 & 78 & 861 & 77 & 911 & 62 & 961 & 68 \\
512 & 82 & 562 & 61 & 612 & 71 & 662 & 70 & 712 & 76 & 762 & 80 & 812 & 72 & 862 & 74 & 912 & 81 & 962 & 88 \\
513 & 70 & 563 & 83 & 613 & 76 & 663 & 74 & 713 & 72 & 763 & 68 & 813 & 69 & 863 & 83 & 913 & 71 & 963 & 71 \\
514 & 77 & 564 & 67 & 614 & 79 & 664 & 77 & 714 & 73 & 764 & 79 & 814 & 72 & 864 & 60 & 914 & 54 & 964 & 74 \\
515 & 81 & 565 & 77 & 615 & 71 & 665 & 77 & 715 & 66 & 765 & 72 & 815 & 78 & 865 & 80 & 915 & 73 & 965 & 74 \\
516 & 66 & 566 & 78 & 616 & 75 & 666 & 77 & 716 & 83 & 766 & 82 & 816 & 69 & 866 & 80 & 916 & 70 & 966 & 70 \\
517 & 85 & 567 & 72 & 617 & 85 & 667 & 73 & 717 & 69 & 767 & 78 & 817 & 75 & 867 & 68 & 917 & 72 & 967 & 73 \\
518 & 83 & 568 & 72 & 618 & 81 & 668 & 73 & 718 & 65 & 768 & 68 & 818 & 75 & 868 & 78 & 918 & 79 & 968 & 66 \\
519 & 76 & 569 & 71 & 619 & 67 & 669 & 66 & 719 & 67 & 769 & 77 & 819 & 62 & 869 & 80 & 919 & 75 & 969 & 75 \\
520 & 78 & 570 & 80 & 620 & 73 & 670 & 74 & 720 & 74 & 770 & 74 & 820 & 83 & 870 & 73 & 920 & 71 & 970 & 73 \\[1pt]
521 & 73 & 571 & 85 & 621 & 77 & 671 & 75 & 721 & 78 & 771 & 77 & 821 & 75 & 871 & 79 & 921 & 72 & 971 & 76 \\
522 & 83 & 572 & 72 & 622 & 70 & 672 & 76 & 722 & 77 & 772 & 75 & 822 & 72 & 872 & 58 & 922 & 72 & 972 & 78 \\
523 & 79 & 573 & 85 & 623 & 74 & 673 & 76 & 723 & 73 & 773 & 70 & 823 & 84 & 873 & 76 & 923 & 72 & 973 & 74 \\
524 & 69 & 574 & 72 & 624 & 75 & 674 & 77 & 724 & 86 & 774 & 76 & 824 & 78 & 874 & 65 & 924 & 81 & 974 & 63 \\
525 & 77 & 575 & 70 & 625 & 68 & 675 & 69 & 725 & 75 & 775 & 72 & 825 & 71 & 875 & 75 & 925 & 76 & 975 & 85 \\
526 & 79 & 576 & 77 & 626 & 69 & 676 & 75 & 726 & 69 & 776 & 67 & 826 & 81 & 876 & 80 & 926 & 80 & 976 & 70 \\
527 & 84 & 577 & 78 & 627 & 70 & 677 & 74 & 727 & 76 & 777 & 70 & 827 & 78 & 877 & 75 & 927 & 74 & 977 & 66 \\
528 & 72 & 578 & 77 & 628 & 70 & 678 & 63 & 728 & 75 & 778 & 76 & 828 & 69 & 878 & 67 & 928 & 63 & 978 & 60 \\
529 & 70 & 579 & 76 & 629 & 71 & 679 & 82 & 729 & 76 & 779 & 81 & 829 & 69 & 879 & 68 & 929 & 70 & 979 & 80 \\
530 & 78 & 580 & 77 & 630 & 75 & 680 & 83 & 730 & 75 & 780 & 71 & \({}^{\mathord{\cdot}}\!830\) & 68 & 880 & 75 & 930 & 80 & 980 & 65 \\[1pt]
531 & 80 & 581 & 73 & 631 & 67 & 681 & 75 & 731 & 69 & 781 & 70 & 831 & 76 & 881 & 80 & 931 & 69 & 981 & 67 \\
532 & 68 & 582 & 79 & 632 & 81 & 682 & 78 & 732 & 76 & 782 & 82 & 832 & 79 & 882 & 69 & 932 & 69 & 982 & 75 \\
533 & 79 & 583 & 73 & 633 & 77 & 683 & 66 & 733 & 71 & 783 & 68 & 833 & 82 & 883 & 72 & 933 & 76 & 983 & 70 \\
534 & 74 & 584 & 78 & 634 & 70 & 684 & 78 & 734 & 75 & 784 & 74 & 834 & 68 & 884 & 73 & 934 & 68 & 984 & 70 \\
535 & 72 & 585 & 72 & 635 & 82 & 685 & 72 & 735 & 74 & 785 & 75 & 835 & 67 & 885 & 69 & 935 & 81 & 985 & 74 \\
536 & 71 & 586 & 81 & 636 & 78 & 686 & 74 & 736 & 79 & 786 & 77 & 836 & 73 & 886 & 77 & 936 & 68 & 986 & 76 \\
537 & 87 & 587 & 79 & 637 & 73 & 687 & 74 & 737 & 69 & 787 & 70 & 837 & 71 & 887 & 76 & 937 & 71 & 987 & 76 \\
538 & 67 & 588 & 87 & 638 & 74 & 688 & 82 & 738 & 78 & 788 & 73 & 838 & 64 & 888 & 71 & 938 & 71 & 988 & 63 \\
539 & 78 & 589 & 73 & 639 & 59 & 689 & 74 & 739 & 70 & 789 & 80 & 839 & 80 & 889 & 77 & 939 & 72 & 989 & 71 \\
540 & 71 & 590 & 68 & 640 & 72 & 690 & 79 & 740 & 81 & 790 & 68 & 840 & 69 & 890 & 68 & 940 & 68 & 990 & 72 \\[1pt]
541 & 73 & 591 & 71 & 641 & 77 & 691 & 60 & 741 & 67 & 791 & 78 & 841 & 70 & 891 & 68 & 941 & 74 & 991 & 71 \\
542 & 77 & 592 & 67 & 642 & 71 & 692 & 79 & 742 & 74 & 792 & 71 & 842 & 69 & 892 & 80 & 942 & 79 & 992 & 79 \\
543 & 78 & 593 & 80 & 643 & 68 & 693 & 77 & 743 & 73 & 793 & 82 & 843 & 83 & 893 & 69 & 943 & 72 & 993 & 65 \\
544 & 81 & 594 & 77 & 644 & 70 & 694 & 73 & 744 & 67 & 794 & 71 & 844 & 68 & 894 & 72 & 944 & 76 & 994 & 68 \\
545 & 68 & 595 & 78 & 645 & 86 & 695 & 76 & 745 & 64 & 795 & 73 & 845 & 78 & 895 & 74 & 945 & 73 & 995 & 78 \\
546 & 68 & 596 & 77 & 646 & 75 & 696 & 77 & 746 & 67 & 796 & 79 & 846 & 70 & 896 & 80 & 946 & 66 & 996 & 69 \\
547 & 73 & 597 & 79 & 647 & 74 & 697 & 73 & 747 & 76 & 797 & 77 & 847 & 69 & 897 & 64 & 947 & 72 & 997 & 69 \\
548 & 76 & 598 & 73 & 648 & 79 & 698 & 79 & 748 & 71 & 798 & 72 & 848 & 77 & 898 & 75 & 948 & 66 & 998 & 83 \\
549 & 77 & 599 & 72 & 649 & 73 & 699 & 62 & 749 & 76 & 799 & 71 & 849 & 75 & 899 & 76 & 949 & 67 & 999 & 74 \\
550 & 78 & 600 & 73 & 650 & 84 & 700 & 72 & 750 & 72 & 800 & 81 & 850 & 68 & 900 & 61 & 950 & 75 & 1000 & 65 \\
\hline\end{tabular}\par\endgroup

\clearpage
\noindent\begin{minipage}{\linewidth}\centering
\SourceLeaf{448}
\pdfbookmark[1]{1000000...1100000}{orig-primefreq-1000000}
\(1000000\mathinner{.\,.\,.}1100000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $0$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ &  \\ \hline
$1$ & $1$ &  &  &  &  &  &  &  &  &  & $1$ \\
$2$ &  & $1$ &  &  &  & $1$ &  & $1$ & $1$ &  & $4$ \\
$3$ &  & $4$ & $2$ & $2$ & $3$ & $1$ & $2$ & $3$ & $3$ & $1$ & $21$ \\
$4$ & $\mathord{.}\!2$ & $8$ & $5$ & $4$ & $3$ & $6$ & $9$ & $4$ & $5$ & $8$ & $54$ \\
$5$ & $11$ & $10$ & $8$ & $18$ & $12$ & $10$ & $10$ & $12$ & $15$ & $8$ & $114$ \\
$6$ & $14$ & $14$ & $18$ & $21$ & $\mathord{\cdot}\!16$ & $22$ & $19$ & $15$ & $17$ & $15$ & $171$ \\
$7$ & $26$ & $17$ & $23$ & $23$ & $24$ & $24$ & $17$ & $22$ & $20$ & $21$ & $217$ \\
$8$ & $19$ & $19$ & $21$ & $7$ & $14$ & $15$ & $20$ & $17$ & $15$ & $17$ & $164$ \\
$9$ & $11$ & $13$ & $9$ & $13$ & $14$ & $14$ & $12$ & $13$ & $11$ & $16$ & $126$ \\
$10$ & $8$ & $6$ & $8$ & $5$ & $9$ & $5$ & $5$ & $9$ & $7$ & $9$ & $71$ \\
$11$ & $6$ & $6$ & $4$ & $6$ & $3$ & $1$ & $3$ & $1$ & $4$ & $5$ & $39$ \\
$12$ & $1$ & $1$ & $2$ & $1$ & $1$ & $1$ & $2$ & $2$ & $1$ &  & $12$ \\
$13$ & $1$ & $1$ &  &  & $1$ &  & $1$ & $1$ & $1$ &  & $6$ \\
$14$ &  &  &  &  &  &  &  &  &  &  &  \\
$15$ &  &  &  &  &  &  &  &  &  &  &  \\
$16$ &  &  &  &  &  &  &  &  &  &  &  \\
\hline
 & $752$ & $719$ & $732$ & $700$ & $731$ & $698$ & $713$ & $722$ & $706$ & $737$ & $7210$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=7212{,}99\]
\end{minipage}

\par\medskip
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{1100000...1200000}{orig-primefreq-1100000}
\(1100000\mathinner{.\,.\,.}1200000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $0$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ &  \\ \hline
$0$ &  &  &  &  &  &  &  &  &  &  & $0$ \\
$1$ &  &  &  &  & $1$ &  &  &  &  &  & $1$ \\
$2$ &  &  & $1$ &  &  &  & $1$ & $1$ &  & $2$ & $5$ \\
$3$ & $4$ & $3$ & $3$ & $3$ & $3$ & $3$ & $3$ & $2$ &  & $1$ & $25$ \\
$4$ & $5$ & $6$ & $7$ & $5$ & $9$ & $4$ & $4$ & $5$ & $6$ & $6$ & $57$ \\
$5$ & $8$ & $13$ & $10$ & $12$ & $11$ & $11$ & $9$ & $12$ & $12$ & $9$ & $107$ \\
$6$ & $14$ & $20$ & $17$ & $20$ & $17$ & $17$ & $18$ & $16$ & $17$ & $14$ & $170$ \\
$7$ & $21$ & $19$ & $22$ & $19$ & $21$ & $21$ & $20$ & $18$ & $29$ & $27$ & $217$ \\
$8$ & $22$ & $13$ & $10$ & $12$ & $18$ & $20$ & $17$ & $19$ & $9$ & $20$ & $160$ \\
$9$ & $13$ & $14$ & $16$ & $17$ & $7$ & $11$ & $16$ & $14$ & $12$ & $11$ & $131$ \\
$10$ & $9$ & $6$ & $10$ & $10$ & $8$ & $9$ & $6$ & $8$ & $3$ & $8$ & $77$ \\
$11$ & $1$ & $4$ & $2$ & $2$ & $2$ & $1$ & $4$ & $5$ & $9$ & $2$ & $32$ \\
$12$ & $1$ & $1$ & $1$ &  & $2$ & $3$ & $1$ &  & $2$ &  & $11$ \\
$13$ & $1$ & $1$ & $1$ &  &  &  & $1$ &  & $1$ &  & $5$ \\
$14$ & $1$ &  &  &  & $1$ &  &  &  &  &  & $2$ \\
\hline
 & $736$ & $710$ & $716$ & $713$ & $697$ & $725$ & $729$ & $723$ & $735$ & $710$ & $7194$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=7165{,}911\]
\end{minipage}

\clearpage
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{1200000...1300000}{orig-primefreq-1200000}
\(1200000\mathinner{.\,.\,.}1300000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $0$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ &  \\ \hline
$0$ &  &  &  &  &  &  &  &  &  &  &  \\
$1$ &  &  &  &  &  &  &  & $1$ & $1$ &  & $2$ \\
$2$ & $2$ &  & $2$ & $1$ &  &  &  &  &  & $1$ & $6$ \\
$3$ & $3$ & $2$ & $4$ & $5$ & $4$ & $3$ & $1$ & $4$ & $3$ & $3$ & $32$ \\
$4$ & $7$ & $7$ & $7$ & $3$ & $5$ & $7$ & $12$ & $2$ & $3$ & $10$ & $63$ \\
$5$ & $15$ & $12$ & $12$ & $15$ & $10$ & $14$ & $9$ & $15$ & $6$ & $12$ & $120$ \\
$6$ & $16$ & $14$ & $13$ & $19$ & $17$ & $16$ & $16$ & $15$ & $20$ & $14$ & $160$ \\
$7$ & $24$ & $15$ & $25$ & $24$ & $21$ & $20$ & $15$ & $22$ & $24$ & $24$ & $214$ \\
$8$ & $17$ & $19$ & $16$ & $11$ & $17$ & $15$ & $22$ & $18$ & $19$ & $14$ & $168$ \\
$9$ & $8$ & $12$ & $7$ & $10$ & $12$ & $13$ & $14$ & $13$ & $13$ & $9$ & $111$ \\
$10$ & $3$ & $11$ & $10$ & $8$ & $10$ & $4$ & $5$ & $3$ & $9$ & $10$ & $73$ \\
$11$ & $3$ & $6$ & $3$ & $2$ & $3$ & $5$ & $3$ & $6$ & $1$ & $3$ & $35$ \\
$12$ & $\mathord{\cdot}\!1$ & $1$ & $1$ &  &  & $1$ & $3$ & $1$ & $1$ &  & $9$ \\
$13$ & $1$ & $1$ &  & $1$ &  & $2$ &  &  &  &  & $5$ \\
$14$ &  &  &  & $1$ &  &  &  &  &  &  & $1$ \\
$16$ &  &  &  &  & $1$ &  &  &  &  &  & $1$ \\
\hline
 & $676$ & $744$ & $693$ & $693$ & $724$ & $713$ & $718$ & $709$ & $722$ & $689$ & $7081$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=7123{,}35\]
\end{minipage}

\par\medskip
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{1300000...1400000}{orig-primefreq-1300000}
\(1300000\mathinner{.\,.\,.}1400000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $0$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ &  \\ \hline
$1$ &  &  &  &  &  & $1$ &  &  &  &  & $1$ \\
$2$ &  & $1$ & $1$ &  & $1$ & $1$ & $1$ & $2$ & $1$ & $1$ & $9$ \\
$3$ & $3$ & $1$ & $1$ & $3$ & $2$ & $2$ & $2$ &  & $5$ &  & $19$ \\
$4$ & $3$ & $10$ & $7$ & $11$ & $6$ & $8$ & $7$ & $6$ & $6$ & $5$ & $69$ \\
$5$ & $17$ & $13$ & $11$ & $11$ & $15$ & $12$ & $8$ & $8$ & $14$ & $10$ & $119$ \\
$6$ & $15$ & $14$ & $17$ & $14$ & $20$ & $18$ & $23$ & $17$ & $16$ & $19$ & $173$ \\
$7$ & $22$ & $18$ & $26$ & $18$ & $21$ & $16$ & $16$ & $28$ & $19$ & $23$ & $207$ \\
$8$ & $14$ & $22$ & $14$ & $16$ & $14$ & $13$ & $21$ & $17$ & $15$ & $15$ & $161$ \\
$9$ & $17$ & $11$ & $12$ & $14$ & $12$ & $9$ & $12$ & $7$ & $13$ & $13$ & $120$ \\
$10$ & $5$ & $6$ & $2$ & $11$ & $5$ & $15$ & $5$ & $8$ & $6$ & $7$ & $70$ \\
$11$ & $4$ & $2$ & $7$ & $1$ & $1$ & $3$ & $3$ & $6$ & $3$ & $3$ & $33$ \\
$12$ &  & $1$ & $2$ & $1$ & $2$ & $2$ & $2$ & $1$ & $1$ & $3$ & $15$ \\
$13$ &  & $1$ &  &  & $1$ &  &  &  & $1$ &  & $3$ \\
$14$ &  &  &  &  &  &  &  &  &  & $1$ & $1$ \\
\hline
 & $709$ & $702$ & $713$ & $705$ & $692$ & $713$ & $709$ & $723$ & $695$ & $737$ & $7098$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=7084{,}48\]
\end{minipage}

\clearpage
\noindent\begin{minipage}{\linewidth}\centering
\SourceLeaf{449}
\pdfbookmark[1]{1400000...1500000}{orig-primefreq-1400000}
\(1400000\mathinner{.\,.\,.}1500000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $141$ & $142$ & $143$ & $144$ & $145$ & $146$ & $147$ & $148$ & $149$ & $150$ &  \\ \hline
$0$ &  &  &  &  &  &  &  &  &  &  & $0$ \\
$1$ &  &  & $1$ &  & $1$ & $1$ & $1$ &  &  & $1$ & $5$ \\
$2$ &  & $1$ & $1$ &  & $2$ &  &  &  & $2$ & $1$ & $7$ \\
$3$ & $3$ & $3$ & $0$ & $2$ & $1$ & $2$ & $2$ & $4$ & $2$ & $0$ & $19$ \\
$4$ & $8$ & $8$ & $8$ & $4$ & $6$ & $7$ & $9$ & $9$ & $5$ & $8$ & $72$ \\
$5$ & $17$ & $9$ & $7$ & $14$ & $13$ & $11$ & $14$ & $15$ & $16$ & $13$ & $129$ \\
$6$ & $21$ & $23$ & $20$ & $18$ & $20$ & $19$ & $11$ & $16$ & $16$ & $19$ & $183$ \\
$7$ & $17$ & $23$ & $18$ & $18$ & $13$ & $24$ & $18$ & $11$ & $15$ & $22$ & $179$ \\
$8$ & $12$ & $16$ & $28$ & $17$ & $24$ & $14$ & $17$ & $18$ & $23$ & $14$ & $183$ \\
$9$ & $12$ & $11$ & $4$ & $15$ & $6$ & $10$ & $13$ & $12$ & $7$ & $8$ & $98$ \\
$10$ & $7$ & $2$ & $7$ & $7$ & $9$ & $7$ & $8$ & $9$ & $8$ & $9$ & $73$ \\
$11$ & $2$ & $2$ & $2$ & $4$ & $2$ & $3$ & $6$ & $5$ & $4$ & $4$ & $34$ \\
$12$ & $1$ & $2$ & $3$ & $1$ & $2$ & $2$ & $1$ & $1$ & $2$ & $1$ & $16$ \\
$13$ &  &  & $1$ &  & $1$ &  &  &  &  &  & $2$ \\
\hline
 & $679$ & $680$ & $717$ & $723$ & $703$ & $701$ & $716$ & $705$ & $706$ & $698$ & $7028$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=7048{,}78186\]
\end{minipage}

\par\medskip
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{1500000...1600000}{orig-primefreq-1500000}
\(1500000\mathinner{.\,.\,.}1600000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $151$ & $152$ & $153$ & $154$ & $155$ & $156$ & $157$ & $158$ & $159$ & $160$ &  \\ \hline
$0$ &  &  &  &  &  &  &  &  &  &  & $0$ \\
$1$ &  &  &  &  &  & $1$ & $1$ &  &  &  & $2$ \\
$2$ &  &  & $1$ & $1$ & $2$ &  & $2$ &  & $1$ & $3$ & $10$ \\
$3$ & $2$ &  & $4$ & $2$ & $2$ & $3$ & $5$ & $3$ & $6$ & $1\mathord{.}$ & $28$ \\
$4$ & $8$ & $5$ & $5$ & $7$ & $9$ & $13$ & $6$ & $10$ & $7$ & $7$ & $77$ \\
$5$ & $8$ & $19$ & $9$ & $13$ & $11$ & $9$ & $12$ & $15$ & $11$ & $17$ & $124$ \\
$6$ & $16$ & $20$ & $25$ & $21$ & $20$ & $12$ & $26$ & $14$ & $23$ & $22$ & $199$ \\
$7$ & $19$ & $21$ & $18$ & $19$ & $18$ & $15$ & $12$ & $19$ & $11$ & $20$ & $172$ \\
$8$ & $19$ & $12$ & $15$ & $18$ & $15$ & $17$ & $10$ & $17$ & $15$ & $11$ & $149$ \\
$9$ & $16$ & $14$ & $16$ & $12$ & $8$ & $17$ & $15$ & $6$ & $11$ & $9$ & $124$ \\
$10$ & $8$ & $3$ & $5$ & $4$ & $9$ & $7$ & $5$ & $10$ & $10$ & $2$ & $63$ \\
$11$ &  & $5$ & $2$ & $2$ & $3$ & $3$ & $3$ & $2$ & $4$ & $5$ & $29$ \\
$12$ & $4$ &  &  & $1$ & $3$ & $1$ & $1$ & $4$ & $1$ & $2$ & $17$ \\
$13$ &  & $1$ &  &  &  & $2$ & $2$ &  &  & $1$ & $6$ \\
\hline
 & $731$ & $702$ & $691$ & $686$ & $698$ & $714$ & $680$ & $701$ & $693$ & $675$ & $6971$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=7015{,}78776\]
\end{minipage}

\clearpage
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{1600000...1700000}{orig-primefreq-1600000}
\(1600000\mathinner{.\,.\,.}1700000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $161$ & $162$ & $163$ & $164$ & $165$ & $166$ & $167$ & $168$ & $169$ & $170$ &  \\ \hline
$0$ &  &  &  &  &  &  &  & $1$ &  &  & $1$ \\
$1$ &  &  &  &  &  & $2$ &  &  &  &  & $2$ \\
$2$ & $1$ & $3$ & $1$ &  & $1$ & $1$ & $2$ &  &  & $2$ & $11$ \\
$3$ & $3$ & $3$ & $3$ & $4$ & $4$ & $2$ & $2$ & $4$ & $4$ &  & $29$ \\
$4$ & $\mathord{\cdot}\!7$ & $4$ & $9$ & $7$ & $7$ & $10$ & $4$ & $4$ & $10$ & $6$ & $68$ \\
$5$ & $10$ & $11$ & $8$ & $12$ & $11$ & $11$ & $13$ & $12$ & $18$ & $14$ & $120$ \\
$6$ & $18$ & $22$ & $15$ & $19$ & $15$ & $11$ & $14$ & $19$ & $10$ & $16$ & $159$ \\
$7$ & $22$ & $15$ & $14$ & $21$ & $25$ & $18$ & $22$ & $24$ & $24$ & $18$ & $203$ \\
$8$ & $14$ & $23$ & $25$ & $15$ & $17$ & $16$ & $17$ & $15$ & $13$ & $19$ & $174$ \\
$9$ & $8$ & $12$ & $18$ & $12$ & $12$ & $21$ & $12$ & $8$ & $14$ & $13$ & $130$ \\
$10$ & $7$ & $2$ & $5$ & $8$ & $4$ & $6$ & $11$ & $7$ & $4$ & $9$ & $63$ \\
$11$ & $7$ & $3$ & $1$ & $1$ & $3$ & $1$ & $3$ & $2$ & $2$ & $3$ & $26$ \\
$12$ & $2$ & $1$ & $1$ & $1$ &  &  &  & $4$ &  &  & $9$ \\
$13$ & $1$ &  &  &  & $1$ &  &  &  & $1$ &  & $3$ \\
$14$ &  & $1$ &  &  &  &  &  &  &  &  & $1$ \\
$15$ &  &  &  &  &  & $1$ &  &  &  &  & $1$ \\
\hline
 & $719$ & $694$ & $710$ & $692$ & $692$ & $700$ & $716$ & $702$ & $675$ & $712$ & $7012$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=6985{,}13714\]
\end{minipage}

\par\medskip
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{1700000...1800000}{orig-primefreq-1700000}
\(1700000\mathinner{.\,.\,.}1800000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $171$ & $172$ & $173$ & $174$ & $175$ & $176$ & $177$ & $178$ & $179$ & $180$ &  \\ \hline
$0$ &  &  &  &  &  &  &  &  &  &  & $0$ \\
$1$ &  &  &  & $1$ &  &  &  &  &  &  & $1$ \\
$2$ & $1$ &  &  &  &  & $2$ & $1$ &  &  & $1$ & $5$ \\
$3$ & $3$ & $4$ &  & $3$ & $3$ & $4$ & $3$ & $5$ & $3$ & $2$ & $30$ \\
$4$ & $7$ & $9$ & $6$ & $6$ & $5$ & $8$ & $6$ & $6$ & $10$ & $7$ & $70$ \\
$5$ & $13$ & $15$ & $19$ & $16$ & $12$ & $15$ & $21$ & $13$ & $13$ & $15$ & $152$ \\
$6$ & $17$ & $16$ & $22$ & $22$ & $20$ & $14$ & $15$ & $13$ & $18$ & $17$ & $174$ \\
$7$ & $23$ & $21$ & $22$ & $15$ & $22$ & $19$ & $19$ & $21$ & $17$ & $15$ & $194$ \\
$8$ & $11$ & $16$ & $11$ & $15$ & $16$ & $15$ & $13$ & $18$ & $19$ & $13$ & $147$ \\
$9$ & $18$ & $11$ & $8$ & $11$ & $15$ & $10$ & $12$ & $14$ & $10$ & $15$ & $124$ \\
$10$ & $3$ & $1$ & $8$ & $7$ & $2$ & $9$ & $6$ & $9$ & $5$ & $11$ & $61$ \\
$11$ & $1$ & $3$ & $3$ & $1$ & $3$ & $4$ & $4$ & $1$ & $4$ & $2$ & $26$ \\
$12$ & $2$ & $3$ &  & $1$ & $1$ &  &  &  & $1$ & $2$ & $10$ \\
$13$ & $1$ & $1$ & $1$ & $2$ &  &  &  &  &  &  & $5$ \\
$14$ &  &  &  &  &  &  &  &  &  &  &  \\
$15$ &  &  &  &  &  &  &  &  &  &  & $1$ \\
\hline
 & $695$ & $685$ & $691$ & $689$ & $706$ & $684$ & $679$ & $700$ & $689$ & $713$ & $6931$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=6956{,}53562\]
\end{minipage}

\clearpage
\noindent\begin{minipage}{\linewidth}\centering
\SourceLeaf{450}
\pdfbookmark[1]{1800000...1900000}{orig-primefreq-1800000}
\(1800000\mathinner{.\,.\,.}1900000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $181$ & $182$ & $183$ & $184$ & $185$ & $186$ & $187$ & $188$ & $189$ & $190$ &  \\ \hline
$0$ &  &  &  &  &  &  &  &  &  &  &  \\
$1$ &  &  &  &  &  &  &  &  &  &  &  \\
$2$ & $1$ & $1$ & $2$ & $1$ &  & $2$ &  &  &  & $3$ & $10$ \\
$3$ & $3$ & $2$ & $1$ & $5$ & $1$ & $1$ & $1$ & $2$ & $3$ & $3$ & $22$ \\
$4$ & $6$ & $5$ & $10$ & $12$ & $7$ & $6$ & $5$ & $5$ & $8$ & $7$ & $71$ \\
$5$ & $14$ & $15$ & $10$ & $11$ & $11$ & $12$ & $19$ & $17$ & $12$ & $14$ & $135$ \\
$6$ & $13$ & $20$ & $14$ & $15$ & $21$ & $19$ & $16$ & $19$ & $23$ & $15$ & $175$ \\
$7$ & $25$ & $26$ & $18$ & $17$ & $21$ & $21$ & $20$ & $22$ & $19$ & $17$ & $206$ \\
$8$ & $15$ & $19$ & $13$ & $18$ & $22$ & $15$ & $19$ & $15$ & $11$ & $14$ & $161$ \\
$9$ & $10$ & $7$ & $19$ & $13$ & $9$ & $8$ & $10$ & $12$ & $10$ & $15$ & $113$ \\
$10$ & $9$ & $4$ & $8$ & $6$ & $6$ & $13$ & $4$ & $6$ & $8$ & $10$ & $74$ \\
$11$ & $2$ &  & $4$ &  &  & $3$ & $5$ & $2$ & $5$ & $2$ & $23$ \\
$12$ & $2$ & $1$ & $1$ & $2$ & $2$ &  & $1$ &  & $1$ &  & $10$ \\
$13$ &  &  &  &  &  &  &  &  &  &  &  \\
$14$ &  &  &  &  &  &  &  &  &  &  &  \\
\hline
 & $704$ & $672$ & $718$ & $674$ & $700$ & $707$ & $703$ & $689$ & $697$ & $691$ & $6955$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=6929{,}73917\]
\end{minipage}

\par\medskip
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{1900000...2000000}{orig-primefreq-1900000}
\(1900000\mathinner{.\,.\,.}2000000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $191$ & $192$ & $193$ & $194$ & $195$ & $196$ & $197$ & $198$ & $199$ & $200$ &  \\ \hline
$0$ &  &  &  &  &  &  &  &  &  &  &  \\
$1$ & $1$ &  &  &  &  &  &  &  &  &  & $1$ \\
$2$ &  &  & $1$ &  &  & $1$ & $2$ &  & $1$ &  & $5$ \\
$3$ & $4$ & $3$ & $1$ & $2$ & $10$ & $1$ & $3$ & $4$ & $4$ & $2$ & $34$ \\
$4$ & $5$ & $4$ & $4$ & $6$ & $4$ & $9$ & $7$ & $10$ & $11$ & $7$ & $67$ \\
$5$ & $12$ & $18$ & $15$ & $18$ & $11$ & $12$ & $11$ & $16$ & $11$ & $12$ & $136$ \\
$6$ & $19$ & $20$ & $18$ & $16$ & $17$ & $24$ & $20$ & $20$ & $18$ & $10$ & $182$ \\
$7$ & $21$ & $20$ & $23$ & $27$ & $20$ & $16$ & $25$ & $17$ & $21$ & $31$ & $221$ \\
$8$ & $16$ & $10$ & $16$ & $14$ & $14$ & $18$ & $17$ & $15$ & $8$ & $20$ & $148$ \\
$9$ & $15$ & $14$ & $8$ & $8$ & $9$ & $12$ & $8$ & $8$ & $15$ & $6$ & $103$ \\
$10$ & $5$ & $6$ & $8$ & $6$ & $11$ & $4$ & $5$ & $5$ & $6$ & $6$ & $62$ \\
$11$ & $2$ & $4$ & $6$ & $2$ & $3$ & $2$ & $1$ & $3$ & $2$ & $5$ & $30$ \\
$12$ &  & $1$ &  & $1$ &  &  &  & $2$ & $1$ &  & $5$ \\
$13$ &  &  &  &  & $1$ &  & $1$ &  & $1$ &  & $3$ \\
$14$ &  &  &  &  &  & $1$ &  &  & $1$ & $1$ & $3$ \\
\hline
 & $689$ & $697$ & $711$ & $683$ & $692$ & $685$ & $673$ & $670$ & $688$ & $714$ & $6902$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=6904{,}54424\]
\end{minipage}

\clearpage
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{2000000...2100000}{orig-primefreq-2000000}
\(2000000\mathinner{.\,.\,.}2100000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $201$ & $202$ & $203$ & $204$ & $205$ & $206$ & $207$ & $208$ & $209$ & $210$ &  \\ \hline
$0$ &  &  &  &  &  &  &  &  &  &  &  \\
$1$ &  &  &  &  & $2$ & $1$ &  &  &  &  & $3$ \\
$2$ &  &  & $2$ & $2$ & $1$ &  &  & $2$ & $2$ & $1$ & $10$ \\
$3$ & $3$ & $3$ & $5$ & $2$ & $2$ & $3$ & $4$ & $5$ & $2$ & $3$ & $32$ \\
$4$ & $7$ & $8$ & $9$ & $4$ & $8$ & $5$ & $6$ & $7$ & $9$ & $6$ & $69$ \\
$5$ & $13$ & $10$ & $9$ & $15$ & $13$ & $10$ & $12$ & $13$ & $9$ & $15$ & $119$ \\
$6$ & $25$ & $20$ & $13$ & $16$ & $26$ & $23$ & $25$ & $14$ & $17$ & $18$ & $197$ \\
$7$ & $10$ & $22$ & $23$ & $25$ & $13$ & $23$ & $18$ & $23$ & $25$ & $22$ & $204$ \\
$8$ & $13$ & $17$ & $15$ & $22$ & $12$ & $13$ & $12$ & $16$ & $18$ & $19$ & $157$ \\
$9$ & $16$ & $15$ & $11$ & $4$ & $11$ & $12$ & $11$ & $14$ & $11$ & $10$ & $115$ \\
$10$ & $10$ & $2$ & $8$ & $6$ & $11$ & $7$ & $7$ & $3$ & $3$ & $6$ & $63$ \\
$11$ & $2$ & $1$ & $5$ & $3$ &  & $1$ & $3$ & $3$ & $3$ &  & $21$ \\
$12$ &  & $2$ &  &  & $1$ & $2$ & $2$ &  & $1$ &  & $8$ \\
$13$ & $1$ &  &  & $1$ &  &  &  &  &  &  & $2$ \\
\hline
 & $705$ & $691$ & $693$ & $690$ & $671$ & $696$ & $694$ & $674$ & $686$ & $674$ & $6874$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=6880{,}780\]
\end{minipage}

\par\medskip
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{2100000...2200000}{orig-primefreq-2100000}
\(2100000\mathinner{.\,.\,.}2200000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $211$ & $212$ & $213$ & $214$ & $215$ & $216$ & $217$ & $218$ & $219$ & $220$ &  \\ \hline
$0$ &  &  &  &  &  &  &  &  &  &  &  \\
$1$ &  & $1$ &  &  &  &  & $1$ &  &  &  & $2$ \\
$2$ & $1$ & $1$ & $1$ &  &  & $1$ & $1$ & $1$ & $1$ & $2$ & $9$ \\
$3$ & $5$ & $3$ & $3$ & $1$ & $4$ &  & $2$ & $3$ & $2$ & $4$ & $27$ \\
$4$ & $7$ & $7$ & $2$ & $13$ & $5$ & $3$ & $9$ & $6$ & $9$ & $8$ & $69$ \\
$5$ & $12$ & $14$ & $20$ & $16$ & $16$ & $12$ & $17$ & $13$ & $12$ & $14$ & $146$ \\
$6$ & $12$ & $20$ & $17$ & $14$ & $16$ & $25$ & $16$ & $23$ & $21$ & $19$ & $183$ \\
$7$ & $19$ & $14$ & $18$ & $23$ & $26$ & $22$ & $18$ & $22$ & $22$ & $17$ & $201$ \\
$8$ & $22$ & $21$ & $20$ & $20$ & $12$ & $16$ & $20$ & $10$ & $12$ & $15$ & $168$ \\
$9$ & $12$ & $10$ & $8$ & $7$ & $9$ & $10$ & $7$ & $13$ & $16$ & $17$ & $109$ \\
$10$ & $6$ & $5$ & $6$ & $2$ & $7$ & $7$ & $8\mathord{\cdot}$ & $5$ & $2$ & $4$ & $52$ \\
$11$ & $3$ & $2$ & $3$ & $1$ & $4$ & $2$ & $1$ &  & $2$ &  & $18$ \\
$12$ & $1$ & $1$ & $1$ & $1$ & $1$ & $2$ &  & $2$ &  &  & $9$ \\
$13$ &  & $1$ & $1$ & $1$ &  &  &  &  & $1$ &  & $4$ \\
$14$ &  &  &  & $1$ &  &  &  & $2$ &  &  & $3$ \\
\hline
 & $699$ & $683$ & $697$ & $673$ & $693$ & $712$ & $666$ & $691$ & $679$ & $664$ & $6857$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=6858{,}292\]
\end{minipage}

\clearpage
\noindent\begin{minipage}{\linewidth}\centering
\SourceLeaf{451}
\pdfbookmark[1]{2200000...2300000}{orig-primefreq-2200000}
\(2200000\mathinner{.\,.\,.}2300000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $221$ & $222$ & $223$ & $224$ & $225$ & $226$ & $227$ & $228$ & $229$ & $230$ &  \\ \hline
$1$ &  &  &  &  & $1$ &  &  &  & $1$ &  & $2$ \\
$2$ &  &  & $1$ & $1$ &  & $2$ &  &  & $3$ & $2$ & $9$ \\
$3$ & $5$ & $2$ & $4$ & $7$ & $2$ & $1$ & $2$ & $2$ & $2$ & $2$ & $29$ \\
$4$ & $8$ & $9$ & $5$ & $5$ & $10$ & $7$ & $7$ & $7$ & $6$ & $9$ & $73$ \\
$5$ & $12$ & $24$ & $16$ & $13$ & $11$ & $10$ & $14$ & $14$ & $15$ & $9$ & $138$ \\
$6$ & $17$ & $18$ & $12$ & $18$ & $18$ & $20$ & $16$ & $17$ & $21$ & $22$ & $179$ \\
$7$ & $19$ & $17$ & $25$ & $21$ & $18$ & $20$ & $23$ & $25$ & $19$ & $18$ & $205$ \\
$8$ & $12$ & $12$ & $19$ & $15$ & $18$ & $24$ & $13$ & $17$ & $16$ & $22$ & $168$ \\
$9$ & $14$ & $9$ & $6$ & $9$ & $19$ & $11$ & $16$ & $9$ & $13$ & $7$ & $113$ \\
$10$ & $7$ & $6$ & $6$ & $6$ & $1$ & $3$ & $7$ & $5$ &  & $3$ & $44$ \\
$11$ & $5$ & $2$ & $4$ & $4$ & $2$ & $2$ & $2$ & $2$ & $2$ & $5$ & $30$ \\
$12$ & $1$ & $1$ & $2$ & $1$ &  &  &  & $2$ & $2$ & $1$ & $10$ \\
\hline
 & $701$ & $660$ & $695$ & $680$ & $683$ & $688$ & $701$ & $694$ & $662$ & $685$ & $6849$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=6836{,}977\]
\end{minipage}

\par\medskip
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{2300000...2400000}{orig-primefreq-2300000}
\(2300000\mathinner{.\,.\,.}2400000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $231$ & $232$ & $233$ & $234$ & $235$ & $236$ & $237$ & $238$ & $239$ & $240$ &  \\ \hline
$1$ & $1$ & $1$ & $1$ &  & $1$ &  &  &  &  &  & $4$ \\
$2$ &  &  & $1$ &  & $2$ & $2$ & $1$ & $2$ & $1$ & $2$ & $11$ \\
$3$ & $4$ & $1$ & $2$ & $3$ & $4$ & $3$ & $2$ & $6$ & $4$ & $3$ & $32$ \\
$4$ & $8$ & $12$ & $10$ & $9$ & $8$ & $7$ & $3$ & $13$ & $7$ & $9$ & $86$ \\
$5$ & $13$ & $18$ & $13$ & $14$ & $17$ & $12$ & $10$ & $13$ & $10$ & $16$ & $136$ \\
$6$ & $15$ & $16$ & $21$ & $20$ & $16$ & $21$ & $26$ & $11$ & $14$ & $16$ & $176$ \\
$7$ & $22$ & $25$ & $20$ & $20$ & $13$ & $16$ & $26$ & $18$ & $19$ & $15$ & $194$ \\
$8$ & $13$ & $9$ & $16$ & $21$ & $17$ & $15$ & $15$ & $15$ & $21$ & $16$ & $158$ \\
$9$ & $13$ & $9$ & $6$ & $7$ & $14$ & $14$ & $8$ & $13$ & $14$ & $14$ & $112$ \\
$10$ & $7$ & $5$ & $3$ & $2$ & $5$ & $5$ & $8$ & $7$ & $8$ & $5$ & $55$ \\
$11$ & $3$ & $3$ & $4$ & $3$ & $3$ & $5$ & $1$ & $2$ & $2$ & $2$ & $28$ \\
$12$ & $1$ &  & $3$ & $1\mathord{\cdot}$ &  &  &  &  &  & $2$ & $7$ \\
$13$ &  & $1$ &  &  &  &  &  &  &  &  & $1$ \\
\hline
 & $690$ & $662$ & $672$ & $671$ & $666$ & $690$ & $691$ & $660$ & $705$ & $680$ & $6787$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=6816{,}706\]
\end{minipage}

\clearpage
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{2400000...2500000}{orig-primefreq-2400000}
\(2400000\mathinner{.\,.\,.}2500000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $241$ & $242$ & $243$ & $244$ & $245$ & $246$ & $247$ & $248$ & $249$ & $250$ &  \\ \hline
$1$ &  &  &  &  &  &  &  &  & $1$ &  & $1$ \\
$2$ & $2$ &  &  &  &  &  & $1$ & $1$ & $2$ & $3$ & $9$ \\
$3$ & $4$ & $6$ & $4$ & $4$ & $1$ & $5$ & $3$ & $5$ & $3$ & $2$ & $37$ \\
$4$ & $12$ & $8$ & $7$ & $7$ & $9$ & $7$ & $10$ & $8$ & $6$ & $4$ & $78$ \\
$5$ & $13$ & $14$ & $17$ & $19$ & $15$ & $12$ & $18$ & $11$ & $11$ & $17$ & $147$ \\
$6$ & $18$ & $16$ & $21$ & $20$ & $18$ & $22$ & $18$ & $18$ & $20$ & $22$ & $193$ \\
$7$ & $21$ & $16$ & $19$ & $20$ & $17$ & $17$ & $21$ & $22$ & $19$ & $17$ & $189$ \\
$8$ & $10$ & $16$ & $14$ & $14$ & $21$ & $17$ & $10$ & $17$ & $16$ & $16$ & $151$ \\
$9$ & $8$ & $13$ & $9$ & $11$ & $7$ & $12$ & $6$ & $11$ & $12$ & $13$ & $102$ \\
$10$ & $9$ & $6$ & $5$ & $4$ & $6$ & $4$ & $8$ & $6$ & $7$ & $3$ & $58$ \\
$11$ & $2$ & $4$ & $3$ & $1$ & $4$ & $1$ & $4$ & $1$ & $2$ & $1$ & $23$ \\
$12$ & $1$ &  & $1$ &  & $1$ & $1$ & $1$ &  &  & $2$ & $7$ \\
$13$ &  & $1$ &  &  & $1$ & $2$ &  &  & $1$ &  & $5$ \\
\hline
 & $660$ & $690$ & $672$ & $657$ & $701$ & $687$ & $666$ & $672$ & $687$ & $674$ & $6766$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=6797{,}394\]
\end{minipage}

\par\medskip
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{2500000...2600000}{orig-primefreq-2500000}
\(2500000\mathinner{.\,.\,.}2600000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $251$ & $252$ & $253$ & $254$ & $255$ & $256$ & $257$ & $258$ & $259$ & $260$ &  \\ \hline
$1$ &  & $1$ & $1$ &  &  &  &  &  &  & $1$ & $3$ \\
$2$ & $1$ & $2$ &  & $1$ & $1$ &  &  &  &  &  & $5$ \\
$3$ & $4$ &  & $6$ & $6$ & $2$ & $2$ & $1$ & $2$ & $8$ & $4$ & $35$ \\
$4$ & $7$ & $18$ & $9$ & $7$ & $8$ & $6$ & $10$ & $7$ & $8$ & $8$ & $88$ \\
$5$ & $10$ & $11$ & $7$ & $15$ & $15$ & $23$ & $16$ & $16$ & $10$ & $13$ & $136$ \\
$6$ & $22$ & $14$ & $20$ & $21$ & $20$ & $15$ & $18$ & $19$ & $20$ & $25$ & $194$ \\
$7$ & $24$ & $17$ & $12$ & $20$ & $22$ & $22$ & $23$ & $15$ & $13$ & $12$ & $180$ \\
$8$ & $18$ & $15$ & $20$ & $9$ & $16$ & $18$ & $16$ & $20$ & $19$ & $19$ & $170$ \\
$9$ & $8$ & $10$ & $13$ & $7$ & $9$ & $7$ & $6$ & $12$ & $6$ & $10$ & $88$ \\
$10$ & $2$ & $5$ & $8$ & $10$ & $5$ & $4$ & $7$ & $4$ & $9$ & $4$ & $58$ \\
$11$ & $1$ & $5$ & $3$ & $2$ & $2$ & $1$ & $2$ & $3$ & $5$ &  & $24$ \\
$12$ & $1$ & $1$ & $1$ & $2$ &  & $2$ & $1$ & $2$ & $1$ & $2$ & $13$ \\
$13$ & $2$ & $1$ &  &  &  &  &  &  & $1$ & $2$ & $6$ \\
\hline
 & $677$ & $675$ & $696$ & $670$ & $670$ & $671$ & $678$ & $698$ & $693$ & $676$ & $6804$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=6778{,}960\]
\end{minipage}

\clearpage
\noindent\begin{minipage}{\linewidth}\centering
\SourceLeaf{452}
\pdfbookmark[1]{2600000...2700000}{orig-primefreq-2600000}
\(2600000\mathinner{.\,.\,.}2700000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $261$ & $262$ & $263$ & $264$ & $265$ & $266$ & $267$ & $268$ & $269$ & $270$ &  \\ \hline
$0$ &  &  &  & $1$ &  &  &  &  &  &  & $1$ \\
$1$ &  &  & $2$ &  &  &  &  & $2$ &  &  & $4$ \\
$2$ & $1$ & $2$ & $1$ &  & $2$ &  & $1$ & $2$ & $1$ &  & $10$ \\
$3$ & $3$ & $6$ & $2$ & $2$ & $4$ &  & $3$ & $3$ & $3$ & $2$ & $28$ \\
$4$ & $9$ & $6$ & $6$ & $12$ & $3$ & $7$ & $7$ & $8$ & $6$ & $7$ & $71$ \\
$5$ & $11$ & $15$ & $14$ & $11$ & $13$ & $17$ & $22$ & $16$ & $18$ & $21$ & $158$ \\
$6$ & $26$ & $17$ & $14$ & $18$ & $23$ & $19$ & $20$ & $24$ & $19$ & $15$ & $195$ \\
$7$ & $23$ & $11$ & $27$ & $20$ & $21$ & $21$ & $21$ & $14$ & $22$ & $21$ & $201$ \\
$8$ & $14$ & $23$ & $16$ & $13$ & $15$ & $16$ & $12$ & $8$ & $12$ & $13$ & $142$ \\
$9$ & $9$ & $10$ & $13$ & $16$ & $10$ & $10$ & $5$ & $10$ & $5$ & $8$ & $96$ \\
$10$ & $3$ & $6$ & $5$ & $4$ & $2$ & $8$ & $2$ & $5$ & $8$ & $10$ & $53$ \\
$11$ & $1$ & $1$ &  & $1$ & $3$ & $1$ & $4$ & $4$ & $5$ & $2$ & $22$ \\
$12$ &  & $3$ &  & $2$ & $4$ & $1$ & $1$ & $4$ & $1$ & $1$ & $17$ \\
$13$ &  &  &  &  &  &  & $1$ &  &  &  & $1$ \\
$14$ &  &  &  &  &  &  & $1$ &  &  &  & $1$ \\
\hline
 & $653$ & $681$ & $672$ & $680$ & $689$ & $695$ & $660$ & $665$ & $681$ & $686$ & $6762$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=6761{,}332\]
\end{minipage}

\par\medskip
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{2700000...2800000}{orig-primefreq-2700000}
\(2700000\mathinner{.\,.\,.}2800000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $271$ & $272$ & $273$ & $274$ & $275$ & $276$ & $277$ & $278$ & $279$ & $280$ &  \\ \hline
$1$ &  &  &  &  &  & $1$ &  &  & $1$ &  & $2$ \\
$2$ & $2$ &  & $2$ &  &  & $2$ &  &  & $1$ &  & $7$ \\
$3$ & $4$ & $5$ & $6$ & $5$ & $4$ & $4$ & $4$ & $3$ & $3$ & $5$ & $43$ \\
$4$ & $9$ & $7$ & $16$ & $7$ & $8$ & $9$ & $8$ & $8$ & $12$ & $11$ & $95$ \\
$5$ & $10$ & $14$ & $13$ & $14$ & $13$ & $12$ & $13$ & $17$ & $11$ & $18$ & $135$ \\
$6$ & $24$ & $18$ & $15$ & $28$ & $19$ & $20$ & $15$ & $21$ & $18$ & $17$ & $195$ \\
$7$ & $18$ & $22$ & $15$ & $20$ & $24$ & $16$ & $23$ & $19$ & $22$ & $9$ & $188$ \\
$8$ & $13$ & $10$ & $13$ & $12$ & $15$ & $13$ & $20$ & $19$ & $15$ & $15$ & $145$ \\
$9$ & $9$ & $9$ & $10$ & $4$ & $11$ & $12$ & $9$ & $7$ & $8$ & $8$ & $87$ \\
$10$ & $6$ & $9$ & $6$ & $7$ & $5$ & $8$ & $7$ & $2$ & $7$ & $10$ & $67$ \\
$11$ & $3$ & $3$ & $4$ & $2$ &  & $2$ &  & $3$ & $1$ & $6$ & $24$ \\
$12$ & $1$ & $3$ &  & $1$ & $1$ & $1$ &  &  & $1$ & $1$ & $9$ \\
$13$ &  &  &  &  &  &  & $1$ & $1$ &  &  & $2$ \\
$14$ &  &  &  &  &  &  &  &  &  &  &  \\
$15$ &  &  &  &  &  &  &  &  &  &  &  \\
$16$ &  &  &  &  &  &  &  &  &  &  &  \\
$17$ & $1$ &  &  &  &  &  &  &  &  &  & $1$ \\
\hline
 & $679$ & $695$ & $644$ & $657$ & $672$ & $671$ & $684$ & $666$ & $662$ & $684$ & $6714$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=6744{,}430\]
\end{minipage}

\clearpage
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{2800000...2900000}{orig-primefreq-2800000}
\(2800000\mathinner{.\,.\,.}2900000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $281$ & $282$ & $283$ & $284$ & $285$ & $286$ & $287$ & $288$ & $289$ & $290$ &  \\ \hline
$1$ &  &  &  &  & $1$ &  & $1$ &  &  &  & $2$ \\
$2$ &  & $2$ & $4$ &  & $5$ & $2$ &  & $1$ & $1$ &  & $15$ \\
$3$ & $2$ & $4$ & $4$ & $3$ & $4$ & $3$ & $1$ & $3$ & $2$ & $4$ & $30$ \\
$4$ & $9$ & $7$ & $6$ & $9$ & $7$ & $8$ & $10$ & $11$ & $10$ & $8$ & $85$ \\
$5$ & $14$ & $7$ & $14$ & $14$ & $7$ & $16$ & $19$ & $16$ & $18$ & $15$ & $140$ \\
$6$ & $18$ & $17$ & $20$ & $13$ & $23$ & $18$ & $16$ & $18$ & $15$ & $21$ & $179$ \\
$7$ & $24$ & $22$ & $21$ & $20$ & $20$ & $27$ & $22$ & $23$ & $21$ & $22$ & $222$ \\
$8$ & $13$ & $18$ & $9$ & $20$ & $13$ & $12$ & $9$ & $12$ & $12$ & $14$ & $132$ \\
$9$ & $10$ & $17$ & $12$ & $12$ & $8$ & $6$ & $14$ & $9$ & $10$ & $11$ & $109$ \\
$10$ & $7$ & $4$ & $6$ & $3$ & $5$ & $7$ & $5$ & $5$ & $8$ & $3$ & $53$ \\
$11$ &  & $1$ & $3$ & $3$ & $5$ &  & $1$ & $2$ & $1$ & $2$ & $18$ \\
$12$ & $2$ & $1$ &  &  &  & $1$ & $2$ &  & $2$ &  & $8$ \\
$13$ &  &  & $1$ & $2$ & $2$ &  &  &  &  &  & $5$ \\
$14$ & $1$ &  &  & $1$ &  &  &  &  &  &  & $2$ \\
\hline
 & $690$ & $695$ & $667$ & $704$ & $671$ & $654$ & $672$ & $653$ & $676$ & $662$ & $6744$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=6728{,}220\]
\end{minipage}

\par\medskip
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{2900000...3000000}{orig-primefreq-2900000}
\(2900000\mathinner{.\,.\,.}3000000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $291$ & $292$ & $293$ & $294$ & $295$ & $296$ & $297$ & $298$ & $299$ & $300$ &  \\ \hline
$1$ &  & $1$ &  &  &  &  &  &  & $1$ &  & $2$ \\
$2$ &  & $1$ & $2$ & $1$ & $2$ & $2$ &  & $1$ & $1$ & $3$ & $13$ \\
$3$ & $3$ & $3$ & $5$ & $2$ & $8$ & $6$ & $4$ & $4$ & $5$ & $4$ & $44$ \\
$4$ & $7$ & $7$ & $6$ & $6$ & $7$ & $9$ & $6$ & $6$ & $6$ & $4$ & $64$ \\
$5$ & $20$ & $11$ & $14$ & $18$ & $12$ & $15$ & $17$ & $19$ & $16$ & $11$ & $153$ \\
$6$ & $17$ & $21$ & $22$ & $18$ & $18$ & $16$ & $11$ & $26$ & $21$ & $17$ & $187$ \\
$7$ & $19$ & $30$ & $18$ & $22$ & $22$ & $25$ & $27$ & $13$ & $15$ & $23$ & $214$ \\
$8$ & $14$ & $11$ & $12$ & $12$ & $17$ & $11$ & $13$ & $11$ & $14$ & $19$ & $134$ \\
$9$ & $10$ & $9$ & $12$ & $13$ & $9$ & $6$ & $12$ & $12$ & $9$ & $11$ & $103$ \\
$10$ & $6$ & $4$ & $5$ & $6$ & $3$ & $6$ & $8$ & $7$ & $9$ & $4$ & $58$ \\
$11$ & $2$ & $1$ & $3$ & $1$ &  & $2$ & $1$ &  & $1$ & $4$ & $15$ \\
$12$ & $2$ & $1$ &  & $1$ & $2$ & $2$ &  & $1$ & $2$ &  & $11$ \\
$13$ &  &  & $1$ &  &  &  &  &  &  &  & $1$ \\
$14$ &  &  &  &  &  &  &  &  &  &  &  \\
$15$ &  &  &  &  &  &  & $1$ &  &  &  & $1$ \\
\hline
 & $680$ & $663$ & $671$ & $680$ & $649$ & $652$ & $694$ & $658$ & $671$ & $687$ & $6705$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=6712{,}64\]
\end{minipage}

\clearpage
\noindent\begin{minipage}{\linewidth}\centering
\SourceLeaf{453}
\pdfbookmark[1]{1000000...2000000}{orig-primefreq-summary-1000000}
\(1000000\mathinner{.\,.\,.}2000000\)\par\smallskip
\begingroup\fontsize{10}{10.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $110$ & $120$ & $130$ & $140$ & $150$ & $160$ & $170$ & $180$ & $190$ & $200$ &  \\ \hline
$0$ &  &  &  &  &  &  & $1$ &  &  &  & $1$ \\
$1$ & $1$ & $1$ & $2$ & $1$ & $5$ & $2$ & $2$ & $1$ &  & $1$ & $16$ \\
$2$ & $4$ & $5$ & $6$ & $9$ & $7$ & $10$ & $11$ & $5$ & $10$ & $5$ & $72$ \\
$3$ & $21$ & $25$ & $32$ & $19$ & $19$ & $28$ & $29$ & $30$ & $22$ & $34$ & $259$ \\
$4$ & $54$ & $57$ & $63$ & $69$ & $72$ & $77$ & $68$ & $70$ & $71$ & $67$ & $668$ \\
$5$ & $114$ & $107$ & $120$ & $119$ & $129$ & $124$ & $120$ & $152$ & $135$ & $136$ & $1256$ \\
$6$ & $171$ & $170$ & $160$ & $173$ & $183$ & $199$ & $159$ & $174$ & $175$ & $182$ & $1746$ \\
$7$ & $217$ & $217$ & $214$ & $207$ & $179$ & $172$ & $203$ & $194$ & $206$ & $221$ & $2030$ \\
$8$ & $164$ & $160$ & $168$ & $161$ & $183$ & $149$ & $174$ & $147$ & $161$ & $148$ & $1615$ \\
$9$ & $126$ & $131$ & $111$ & $120$ & $98$ & $124$ & $130$ & $124$ & $113$ & $103$ & $1180$ \\
$10$ & $71$ & $77$ & $73$ & $70$ & $73$ & $63$ & $63$ & $61$ & $74$ & $62$ & $687$ \\
$11$ & $39$ & $32$ & $35$ & $33$ & $34$ & $29$ & $26$ & $26$ & $23$ & $30$ & $307$ \\
$12$ & $12$ & $11$ & $9$ & $15$ & $16$ & $17$ & $9$ & $10$ & $10$ & $5$ & $114$ \\
$13$ & $6$ & $5$ & $5$ & $3$ & $2$ & $6$ & $3$ & $5$ &  & $3$ & $38$ \\
$14$ &  & $2$ & $1$ & $1$ &  &  & $1$ &  &  & $3$ & $8$ \\
$15$ &  &  &  &  &  &  & $1$ & $1$ &  &  & $2$ \\
$16$ &  &  & $1$ &  &  &  &  &  &  &  & $1$ \\
\hline
 & $7210$ & $7194$ & $7081$ & $7098$ & $7028$ & $6971$ & $7012$ & $6931$ & $6955$ & $6902$ & $70382$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=70427{,}78\]
\end{minipage}

\par\medskip
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{2000000...3000000}{orig-primefreq-summary-2000000}
\(2000000\mathinner{.\,.\,.}3000000\)\par\smallskip
\begingroup\fontsize{10}{10.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $210$ & $220$ & $230$ & $240$ & $250$ & $260$ & $270$ & $280$ & $290$ & $300$ &  \\ \hline
$0$ &  &  &  &  &  &  & $1$ &  &  &  & $1$ \\
$1$ & $3$ & $2$ & $2$ & $4$ & $1$ & $3$ & $4$ & $2$ & $2$ & $2$ & $25$ \\
$2$ & $10$ & $9$ & $9$ & $11$ & $9$ & $5$ & $10$ & $7$ & $15$ & $13$ & $98$ \\
$3$ & $32$ & $27$ & $29$ & $32$ & $37$ & $35$ & $28$ & $43$ & $30$ & $44$ & $337$ \\
$4$ & $69$ & $69$ & $73$ & $86$ & $78$ & $88$ & $71$ & $95$ & $85$ & $64$ & $778$ \\
$5$ & $119$ & $146$ & $138$ & $136$ & $147$ & $136$ & $158$ & $135$ & $140$ & $153$ & $1408$ \\
$6$ & $197$ & $183$ & $179$ & $176$ & $193$ & $194$ & $195$ & $195$ & $179$ & $187$ & $1878$ \\
$7$ & $204$ & $201$ & $205$ & $194$ & $189$ & $180$ & $201$ & $188$ & $222$ & $214$ & $1998$ \\
$8$ & $157$ & $168$ & $168$ & $158$ & $151$ & $170$ & $142$ & $145$ & $132$ & $134$ & $1525$ \\
$9$ & $115$ & $109$ & $113$ & $112$ & $102$ & $88$ & $96$ & $87$ & $109$ & $103$ & $1034$ \\
$10$ & $63$ & $52$ & $44$ & $55$ & $58$ & $58$ & $53$ & $67$ & $53$ & $58$ & $561$ \\
$11$ & $21$ & $18$ & $30$ & $28$ & $23$ & $24$ & $22$ & $24$ & $18$ & $15$ & $223$ \\
$12$ & $8$ & $9$ & $10$ & $7$ & $7$ & $13$ & $17$ & $9$ & $8$ & $11$ & $99$ \\
$13$ & $2$ & $4$ &  & $1$ & $5$ & $6$ & $1$ & $2$ & $5$ & $1$ & $27$ \\
$14$ &  & $3$ &  &  &  &  & $1$ &  & $2$ &  & $6$ \\
$15$ &  &  &  &  &  &  &  &  &  & $1$ & $1$ \\
$16$ &  &  &  &  &  &  &  &  &  &  &  \\
$17$ &  &  &  &  &  &  &  & $1$ &  &  & $1$ \\
\hline
 & $6874$ & $6857$ & $6849$ & $6787$ & $6766$ & $6804$ & $6762$ & $6714$ & $6744$ & $6705$ & $67862$ \\ \hline
\end{tabular}\par\endgroup
\noindent Die \(26379^{\mathrm{te}}\) Centade enthält keine Primzahl\par
\noindent Die \(27050^{\mathrm{te}}\) Centade enthält \(17\) Primzahlen.\par
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=67915{,}733\]
\end{minipage}

\clearpage
\SourceLeaf{454}%
\pdfbookmark[0]{Gauss an Enke}{orig-gauss-an-enke-1849}\hypertarget{orig-gauss-an-enke-1849}{}\zlabel{orig-gauss-an-enke-1849}
\GaussNewcommand{\BookRunningTitle}{Gauss an Enke}
\begingroup
\ifcsname l@german\endcsname
\language=\csname l@german\endcsname
\typeout{SOURCE-LETTER-GERMAN-LANGUAGE=\the\language}
\else\PackageError{Gauss source}{German language patterns unavailable}{Load the historical German hyphenation patterns before continuing this build.}\fi
\begin{center}{\large GAUSS AN ENKE.}\end{center}
\BookRule{.20\textwidth}
\begin{center}Hochzuverehrender Freund!\end{center}

— — Die gütige Mittheilung Ihrer Bemerkungen über die Frequenz der Primzahlen ist mir in mehr als einer Beziehung interessant gewesen. Sie haben mir meine eigenen Beschäftigungen mit demselben Gegenstande in Erinnerung gebracht, deren erste Anfänge in eine sehr entfernte Zeit fallen, ins Jahr 1792 oder 1793, wo ich mir die \textsc{Lambert}’schen Supplemente zu den Logarithmentafeln angeschafft hatte. Es war noch ehe ich mit feineren Untersuchungen aus der höhern Arithmetik mich befasst hatte eines meiner ersten Geschäfte, meine Aufmerksamkeit auf die abnehmende Frequenz der Primzahlen zu richten, zu welchem Zweck ich dieselben in den einzelnen Chiliaden abzählte, und die Resultate auf einem der angehefteten weissen Blätter verzeichnete. Ich erkannte bald, dass unter allen Schwankungen diese Frequenz durchschnittlich nahe dem Logarithmen verkehrt proportional sei, so dass die Anzahl aller Primzahlen unter einer gegebenen Grenze $n$ nahe durch das Integral
\[
\int\frac{\mathrm{d}n}{\log n}
\]
ausgedrückt werde, wenn der hyperbolische Logarithm. verstanden werde. In späterer Zeit, als mir die in \textsc{Vega}’s Tafeln (von 1796) abgedruckte Liste bis 400031 bekannt wurde, dehnte ich meine Abzählung weiter aus, was jenes Verhältniss bestätigte. Eine grosse Freude machte mir 1811 die Erscheinung von \textsc{Chernac}’s
\SourceLeaf{455}%
cribrum, und ich habe (da ich zu einer anhaltenden Abzählung der Reihe nach keine Geduld hatte) sehr oft einzelne unbeschäftigte Viertelstunden verwandt, um bald hie bald dort eine Chiliade abzuzählen; ich liess jedoch zuletzt es ganz liegen, ohne mit der Million ganz fertig zu werden. Erst später benutzte ich \textsc{Goldschmidt}’s Arbeitsamkeit, theils die noch gebliebenen Lücken in der ersten Million auszufüllen, theils nach \textsc{Burck\-hardt}’s Tafeln die Abzählung weiter fortzusetzen So sind (nun schon seit vielen Jahren) die drei ersten Millionen abgezählt, und mit dem Integralwerth verglichen. Ich setze hier nur einen kleinen Extract her:

\begin{center}
\begingroup\fontsize{10}{11.5}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{r|r|rr|rr}
Unter & \shortstack{gibt es\\Primzahlen} & \shortstack{Integral\\$\displaystyle\int\frac{\mathrm{d}n}{\log n}$} & Abweich. & \shortstack{Ihre\\Formel} & Abweich. \\
500000 & 41556 & $41606{,}4$ & $+50{,}4$ & $41596{,}9$ & $+40{,}9$ \\
1000000 & 78501 & $79627{,}5$ & $+126{,}5$ & $78672{,}7$ & $+171{,}7$ \\
1500000 & 114112 & $114263{,}1$ & $+151{,}1$ & $114374{,}0$ & $+264{,}0$ \\
2000000 & 148883 & $149054{,}8$ & $+171{,}8$ & $149233{,}0$ & $+350{,}0$ \\
2500000 & 183016 & $183245{,}0$ & $+229{,}0$ & $183495{,}1$ & $+479{,}1$ \\
3000000 & 216745 & $216970{,}6$ & $+225{,}6$ & $217308{,}5$ & $+563{,}5$
\end{tabular}\endgroup
\end{center}

Dass \textsc{Legendre} sich auch mit diesem Gegenstande beschäftigt hat, war mir nicht bekannt, auf Veranlassung Ihres Briefes habe ich in seiner \textit{Théorie des Nombres} nachgesehen, und in der zweiten Ausgabe einige darauf bezügliche Seiten gefunden, die ich früher übersehen (oder seitdem vergessen) haben muss. \textsc{Legendre} gebraucht die Formel
\[
\frac{n}{\log n-A}
\]
wo $A$ eine Constante sein soll, für welche er $1{,}08366$ setzt. Nach einer flüchtigen Rechnung finde ich danach in obigen Fällen die Abweichung
\[
\begin{array}{r}
-23{,}3\\
+42{,}2\\
+68{,}1\\
+92{,}8\\
+159{,}1\\
+167{,}6
\end{array}
\]

Diese Differenzen sind noch kleiner als die mit dem Integral, sie scheinen aber bei zunehmendem $n$ schneller zu wachsen als diese, so dass leicht möglich
\SourceLeaf{456}%
wäre, dass bei viel weiterer Fortsetzung jene die letztern überträfen. Um Zählung und Formel in Uebereinstimmung zu bringen, müsste man respective anstatt $A=1{,}08366$ setzen
\[
\begin{array}{r}
1{,}09040\\
1{,}07682\\
1{,}07582\\
1{,}07529\\
1{,}07179\\
1{,}07297
\end{array}
\]

Es scheint, dass bei wachsendem $n$ der (Durchschnitts-)Werth von $A$ abnimmt, ob aber die Grenze beim Wachsen des $n$ ins Unendliche $1$ oder eine von $1$ verschiedene Grösse sein wird, darüber wage ich keine Vermuthung. Ich kann nicht sagen, dass eine Befugniss da ist, einen ganz einfachen Grenzwerth zu erwarten; von der andern Seite könnte der Ueberschuss des $A$ über $1$ ganz füglich eine Grösse von der Ordnung $\frac{1}{\log n}$ sein. Ich würde geneigt sein zu glauben, dass das Differential der betreffenden Function einfacher sein muss, als die Function selbst. Indem ich für jene $\frac{\mathrm{d}n}{\log n}$ vorausgesetzt habe, würde \textsc{Legendre}’s Formel eine Differentialfunction voraussetzen, die etwa $\frac{\mathrm{d}n}{\log n-(A-1)}$ wäre. Ihre Formel übrigens würde für ein sehr grosses $n$ als mit
\[
\frac{n}{\log n-\frac{1}{2k}}
\]
übereinstimmend betrachtet werden können, wo $k$ der Modulus der \textsc{Brig\-gi}’schen Logarithmen ist, also mit \textsc{Legendre}’s Formel, wenn man
\[
A=\tfrac{1}{2k}=1{,}1513\ \text{setzt.}
\]

Endlich will ich noch bemerken, dass ich zwischen Ihren Abzählungen und den meinigen ein Paar Differenzen bemerkt habe.
\begin{center}
\begin{tabular}{lrlrlrlr}
Zwischen & 59000 & u. & 60000 & haben Sie & 95 & ich & 94\\
 & 101000 & & 102000 & & 94 & & 93
\end{tabular}
\end{center}
Die erste Differenz hat vielleicht ihren Grund darin, dass in \textsc{Lambert}’s Suppl. die Primzahl 59023 zweimal aufgeführt ist. Die Chiliade von 101000—102000 wimmelt in \textsc{Lambert}’s Supplementen von Fehlern, ich habe in meinem Exemplare 7 Zahlen angestrichen, die keine Primzahlen sind, und dagegen 2 fehlende ein%
\SourceLeaf{457}%
geschaltet. Könnten Sie nicht den jungen \textsc{Dase} veranlassen, dass er die Primzahlen in den folgenden Millionen aus denjenigen bei der Akademie befindlichen Tafeln abzählte, die wie ich fürchte das Publicum nicht besitzen soll? Für diesen Fall bemerke ich, dass in der 2. und 3. Million die Abzählung auf meine Vorschrift nach einem besondern Schema gemacht ist, welches ich selbst auch schon bei einem Theile der ersten Million angewandt hatte. Die Abzählungen von je 100000 stehen auf Einer (klein) Octavseite in 10 Columnen, jede sich auf Eine Myriade beziehend; dazu kommt noch eine Columne davor (links) und eine dahinter rechts; als Beispiel hier eine Verticalcolumne und die beiden Zusatzcolumnen aus dem Intervall $1000000\mathinner{.\,.\,.}1100000$ \mbox{— — —}

Zur Erläuterung diene z. B. die 1. Verticalreihe. In der Myriade 1000000 bis 1010000 sind 100 Hecatontaden; darunter ist 1 die nur eine Primzahl enthält; gar keine mit 2 oder 3; 2 Stück mit je 4 Primzahlen; 11 Stück mit je 5 u. s. w. alle zusammen geben $752=1\pdot1+4\pdot2+5\pdot11+6\pdot14+\dotstwo$ Die letzte Columne enthält die Aggregate aus den 10 einzelnen. Die Zahlen 14. 15. 16 in der ersten Verticalreihe stehen hier nur zum Ueberfluss, da keine Hecatontaden mit so vielen Primzahlen vorkommen; aber auf den folgenden Blättern bekommen sie Geltung. Zuletzt werden wieder die 10 Seiten in 1 vereinigt, und umfassen so die ganze 2te Million.

Doch es ist Zeit abzubrechen. \mbox{— — —} Unter herzlichen Wünschen für Ihr Wohlbefinden
\begin{center}Stets der Ihrige\end{center}
\noindent Göttingen, 24. December 1849.\hfill C. F. \textsc{Gauss}.
\BookRule{.25\textwidth}
\par\endgroup

\clearpage
\SourceLeaf{459}%
\pdfbookmark[0]{Tafel der Anzahl der Classen binarer quadratischer Formen}{orig-class-count-table}\hypertarget{orig-class-count-table}{}\zlabel{orig-class-count-table}
\GaussNewcommand{\BookRunningTitle}{Anzahl der Classen binarer quadratischer Formen}
\begin{center}
{\large TAFEL}\\[3pt]
{DER ANZAHL DER CLASSEN}\\[3pt]
{BINARER QUADRATISCHER FORMEN.}
\end{center}
\noindent
\begin{minipage}[t]{.49\textwidth}
\SourceLeaf{460}%
\pdfbookmark[1]{Centas 1.}{orig-class-count-centas-1}
\begingroup\fontsize{10}{10.5}\selectfont\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.0}
\begin{tabular}{@{}rl@{}}
\multicolumn{2}{@{}l}{Centas 1.}\\
\multicolumn{2}{@{}l}{G. I\(\mathinner{.\,.\,.\,.}\)(17)\(\mathinner{.\,.}\)(61)}\\
1. & 1. 2. 3.\\
 & 4. 7\\
3 & 11. 19. 23.\\
 & 27. 31. 43.\\
 & 67\\
5 & 47. 79\\
7 & 71\\
9 & 59. 83\\
\multicolumn{2}{@{}l}{G. II\(\mathinner{.\,.}\)(58)\(\mathinner{.\,.}\)(280)}\\
1 & 5. 6. 8.\\
 & 9. 10. 12.\\
 & 13. 15. 16.\\
 & 18. 22. 25.\\
 & 28. 37. 58.\\
2 & 14. 17. 20.\\
 & 32. 34. 36.\\
 & 39. 46. 49.\\
 & 52. 55. 63.\\
 & 64. 73. 82.\\
 & 97. 100\\
3 & 26. 29. 35.\\
 & 38. 44. 50.\\
 & 51. 53. 54.\\
 & 61. 75. 76.\\
 & 81. 87. 91.\\
 & 92. 99\\
4 & 41. 62. 68.\\
 & 94. 95. 98\\
5 & 74. 86\\
6 & 89\\
\multicolumn{2}{@{}l}{G. IV\(\mathinner{.\,.}\)(25)\(\mathinner{.\,.}\)(136)}\\
1 & 21. 24. 30.\\
 & 33. 40. 42.\\
 & 45. 48. 57.\\
 & 60. 70. 72.\\
 & 78. 85. 88.\\
 & 93\\
2 & 56. 65. 66.\\
 & 69. 77. 80.\\
 & 84. 90. 96\\
\cline{2-2}\noalign{\vskip2pt}
\multicolumn{2}{@{}l}{Summa 233\(\mathinner{.\,.\,.}\)477}\\
\multicolumn{2}{@{}l}{Irreg. 0\qquad Impr. 74}
\end{tabular}\endgroup
\end{minipage}\hfill%
\begin{minipage}[t]{.49\textwidth}
\pdfbookmark[1]{Centas 2.}{orig-class-count-centas-2}
\begingroup\fontsize{10}{10.5}\selectfont\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.0}
\begin{tabular}{@{}rl@{}}
\multicolumn{2}{@{}l}{Centas 2.}\\
\multicolumn{2}{@{}l}{G. I\(\mathinner{.\,.\,.\,.\,.}\)(11)\(\mathinner{.\,.}\)(101)}\\
3 & 163\\
5 & 103. 127\\
7 & 151\\
9 & 107. 139. 199\\
11 & 167\\
13 & 191\\
15 & 131. 179\\
\multicolumn{2}{@{}l}{G. II\(\mathinner{.\,.\,.\,.\,.}\)(46)\(\mathinner{.\,.}\)(406)}\\
2 & 142. 148. 193\\
3 & 106. 108. 109.\\
 & 115. 118. 121.\\
 & 123. 124. 135.\\
 & 147. 157. 162.\\
 & 169. 172. 175.\\
 & 187\\
4 & 111. 113. 128.\\
 & 137. 158. 178.\\
 & 183. 196\\
5 & 119. 122. 125.\\
 & 143. 159. 166.\\
 & 181. 188. 197\\
6 & 116. 155. 171\\
7 & 101. 134. 149.\\
 & 173\\
8 & 146. 164\\
10 & 194\\
\multicolumn{2}{@{}l}{G. IV\(\mathinner{.\,.\,.\,.}\)(39)\(\mathinner{.\,.}\)(356)}\\
1 & 102. 112. 130.\\
 & 133. 177. 190\\
2 & 114. 117. 126.\\
 & 132. 136. 138.\\
 & 141. 144. 145.\\
 & 150. 153. 154.\\
 & 156. 160. 180.\\
 & 184. 192. 198\\
3 & 104. 110. 129.\\
 & 140. 152. 170.\\
 & 174. 176. 182.\\
 & 186. 189. 195.\\
 & 200\\
4 & 161. 185\\
\multicolumn{2}{@{}l}{G. VIII\(\mathinner{.\,.\,.}\)(4)\(\mathinner{.\,.\,.}\)(32)}\\
1 & 105. 120. 165.\\
 & 168\\
\cline{2-2}\noalign{\vskip2pt}
\multicolumn{2}{@{}l}{Summa 291\(\mathinner{.\,.\,.}\)895}\\
\multicolumn{2}{@{}l}{Irreg. 0}
\end{tabular}\endgroup
\end{minipage}\par
\clearpage
\noindent
\begin{minipage}[t]{.49\textwidth}
\pdfbookmark[1]{Centas 3.}{orig-class-count-centas-3}
\begingroup\fontsize{10}{10.5}\selectfont\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.0}
\begin{tabular}{@{}rl@{}}
\multicolumn{2}{@{}l}{Centas 3.}\\
\multicolumn{2}{@{}l}{G. I\(\mathinner{.\,.\,.\,.\,.\,.\,.}\)(9)\(\mathinner{.\,.\,.\,.\,.}\)(109)}\\
7 & 223\\
9 & 211. 243(${}^{*}3^{*}$). 283\\
11 & 271\\
13 & 263\\
15 & 227. 239\\
21 & 251\\
\multicolumn{2}{@{}l}{G. II\(\mathinner{.\,.\,.\,.\,.\,.}\)(42)\(\mathinner{.\,.\,.\,.\,.}\)(482)}\\
3 & 202. 207. 214. 235.\\
 & 247. 262. 267. 268.\\
 & 277. 298\\
4 & 226. 256. 289. 292.\\
 & 295\\
5 & 218. 229. 242. 250\\
6 & 203. 212. 219. 233.\\
 & 241. 244. 259. 274.\\
 & 275. 279. 291\\
7 & 215. 278. 284. 287\\
8 & 254. 257\\
9 & 236. 293\\
10 & 206. 281\\
11 & 269\\
12 & 299\\
\multicolumn{2}{@{}l}{G. IV\(\mathinner{.\,.\,.\,.\,.}\)(43)\(\mathinner{.\,.\,.\,.\,.}\)(512)}\\
1 & 232. 253\\
2 & 205. 208. 213. 217.\\
 & 220. 225. 228. 238.\\
 & 252. 258. 265. 282.\\
 & 288\\
3 & 201. 204. 216. 222.\\
 & 231. 234. 237. 245.\\
 & 246. 249. 255. 261.\\
 & 270. 286. 294. 297.\\
 & 300\\
4 & 221. 224. 248. 260.\\
 & 272. 276\\
5 & 209. 230. 266. 290.\\
 & 296\\
\multicolumn{2}{@{}l}{G. VIII\(\mathinner{.\,.\,.\,.}\)(6)\(\mathinner{.\,.\,.\,.\,.\,.}\)(64)}\\
1 & 210. 240. 273. 280.\\
2 & 264. 285\\
\cline{2-2}\noalign{\vskip2pt}
\multicolumn{2}{@{}l}{Summa 313\(\mathinner{.\,.\,.\,.\,.}\)1167}\\
\multicolumn{2}{@{}l}{Irreg. 1\qquad Impr. 183.}
\end{tabular}\endgroup
\end{minipage}\hfill%
\begin{minipage}[t]{.49\textwidth}
\pdfbookmark[1]{Centas 4.}{orig-class-count-centas-4}
\begingroup\fontsize{10}{10.5}\selectfont\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.0}
\begin{tabular}{@{}rl@{}}
\multicolumn{2}{@{}l}{Centas 4.}\\
\multicolumn{2}{@{}l}{G. I\(\mathinner{.\,.\,.\,.\,.\,.\,.}\)(9)\(\mathinner{.\,.\,.\,.\,.}\)(113)}\\
7 & 343\\
9 & 307(${}^{*}3^{*}$). 331. 367.\\
 & 379\\
15 & 347\\
17 & 383\\
19 & 311. 359\\
\multicolumn{2}{@{}l}{G. II\(\mathinner{.\,.\,.\,.\,.\,.}\)(40)\(\mathinner{.\,.\,.\,.\,.}\)(554)}\\
3 & 358. 397\\
4 & 313. 337. 382. 388\\
5 & 303. 316. 317. 319.\\
 & 346. 361. 373. 375.\\
 & 394\\
6 & 302. 323. 324. 327.\\
 & 334. 351. 355. 363.\\
 & 387\\
7 & 338. 349. 391\\
8 & 353\\
9 & 332. 335. 339(${}^{*}3^{*}$).\\
 & 362\\
10 & 386. 398\\
11 & 326. 389\\
12 & 356. 371. 395\\
13 & 314\\
\multicolumn{2}{@{}l}{G. IV\(\mathinner{.\,.\,.\,.\,.}\)(43)\(\mathinner{.\,.\,.\,.\,.}\)(608)}\\
2 & 301. 310. 322. 328.\\
 & 333. 340. 352. 372.\\
 & 400\\
3 & 304. 309. 315. 318.\\
 & 325. 342. 348. 364.\\
 & 366. 368. 370. 378.\\
 & 393. 396\\
4 & 305. 306. 308. 320.\\
 & 350. 354. 369. 376.\\
 & 377. 380. 384. 392.\\
 & 399\\
5 & 321. 344. 365. 381.\\
6 & 329\\
7 & 341. 374\\
\multicolumn{2}{@{}l}{G. VIII\(\mathinner{.\,.\,.\,.}\)(8)\(\mathinner{.\,.\,.\,.\,.\,.}\)(88)}\\
1 & 312. 330. 345. 357.\\
 & 385\\
2 & 336. 360. 390\\
\cline{2-2}\noalign{\vskip2pt}
\multicolumn{2}{@{}l}{Summa 325\(\mathinner{.\,.\,.\,.\,.}\)1363}\\
\multicolumn{2}{@{}l}{Irreg. 2\qquad Impr. 229}
\end{tabular}\endgroup
\end{minipage}\par

\clearpage
\SourceLeaf{461}%
\GaussNewcommand{\BookRunningTitle}{Determinantes negativi}
\pdfbookmark[1]{Determinantes negativi}{orig-class-count-negative}
\begin{center}DETERMINANTES NEGATIVI.\end{center}
\noindent
\begin{minipage}[t]{.49\textwidth}
\pdfbookmark[2]{Centas 5.}{orig-class-count-centas-5}
\begingroup\fontsize{10}{10.5}\selectfont\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.0}
\endgroup
Multitudo integra omnium
\[
\begin{aligned}
\text{generum}&=3277\\
\text{classium }p.p.p&=15467\\
\surd 1+\surd 2+\mathinner{.\,.}+\surd 1000&=21097{,}661\\
\text{Quotiens}&=0{,}733
\end{aligned}
\]
Irreg. 11, 5(${}^{*}2^{*}$), 6(${}^{*}3^{*}$)

\SourceLeaf{477}
\pdfbookmark[2]{Millias III.}{orig-class-count-millias-iii}
\par\medskip
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}r>{\raggedright\arraybackslash}p{.80\textwidth}r@{}}
\multicolumn{3}{@{}l}{Millias III.}\\*
\multicolumn{3}{@{}l}{G. I\(\mathinner{.\,.\,.\,.\,.\,.}\)(64)\(\mathinner{.\,.\,.\,.\,.}\)(2470)}\\*
13 & 2143 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 1\\
15 & 2203. 2347. 2647. 2683 \(\mathinner{.\,.}\) & 4\\
21 & 2011. 2083. 2179. 2251. 2467. 2503. 2707. 2767 \(\mathinner{.\,.}\) & 8\\
23 & 2671 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 1\\
25 & 2887 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 1\\
27 & 2003. 2187${}^{*}$. 2803 \(\mathinner{.\,.\,.\,.}\) & 3\\
29 & 2287. 2311. 2383 \(\mathinner{.\,.\,.\,.\,.}\) & 3\\
31 & 2927 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 1\\
33 & 2027. 2267. 2423. 2539. 2731. 2851. 2971 \(\mathinner{.\,.\,.\,.\,.}\) & 7\\
35 & 2087. 2239. 2543 \(\mathinner{.\,.\,.\,.\,.}\) & 3\\
37 & 2447 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 1\\
39 & 2131. 2207. 2371. 2659. 2791. 2963 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.}\) & 6\\
41 & 2551. 2719 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.}\) & 2\\
43 & 2663 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 1\\
45 & 2039. 2063. 2243${}^{*}$. 2699${}^{*}$. 2843 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 5\\
49 & 2111 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 1\\
51 & 2531. 2687 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.}\) & 2\\
53 & 2711 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 1\\
57 & 2099. 2339. 2459. 2591. 2879 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 5\\
59 & 2399. 2903 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.}\) & 2\\
63 & 2351. 2579. 2819 \(\mathinner{.\,.\,.\,.\,.}\) & 3\\
69 & 2411 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 1\\
73 & 2999 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 1\\
87 & 2939 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 1\\
\hline
\multicolumn{3}{@{}l}{Irreg. 3}
\end{longtable}\endgroup
\par\medskip
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}r>{\raggedright\arraybackslash}p{.80\textwidth}r@{}}
\multicolumn{3}{@{}l}{G. II\(\mathinner{.\,.\,.\,.}\)(311)\(\mathinner{.\,.\,.\,.\,.}\)(11646)}\\*
6 & 2017. 2062 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.}\) & 2\\
7 & 2293. 2335 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.}\) & 2\\
8 & 2095. 2113. 2137. 2302. 2308. 2377. 2578. 2878. 2962 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 9\\
9 & 2023. 2038. 2047. 2053. 2122. 2167. 2188. 2221. 2227. 2283. 2403(${}^{*}3^{*}$). 2437(${}^{*}3^{*}$). 2443. 2458. 2515. 2557. 2563(${}^{*}3^{*}$). 2566. 2572. 2787. 2797. 2902. 2923. 2998, \(\mathinner{.\,.\,.\,.}\) & 24\\
10 & 2164. 2281. 2407. 2452. 2473. 2487. 2500. 2527. 2638. 2722. 2743. 2818. 2836. 2857. 2983 \(\mathinner{.\,.\,.\,.\,.}\) & 15\\
11 & 2182. 2215. 2263. 2326. 2374. 2623. 2662. 2677. 2815. 2863. 2917. 2935 \(\mathinner{.\,.}\) & 12\\
12 & 2059. 2098. 2107. 2116. 2209. 2307. 2323. 2395. 2419. 2468. 2479. 2587. 2593. 2611. 2689. 2692. 2713. 2827. 2947. 2953. 2995 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 21\\
\end{longtable}\endgroup
\par\medskip
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}r>{\raggedright\arraybackslash}p{.80\textwidth}r@{}}
\multicolumn{3}{@{}l}{G. IV\(\mathinner{.\,.\,.}\)(430)\(\mathinner{.\,.\,.\,.\,.}\)(16232)}\\*
3 & 2608 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 1\\
4 & 2020. 2077. 2212. 2242. 2248. 2272. 2332. 2353. 2368. 2410. 2533. 2542(${}^{*}2^{*}$) 2605. 2773. 2788. 2842. 2893 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 17\\
5 & 2032. 2073. 2074. 2101. 2118. 2125. 2152. 2158. 2173. 2178. 2202. 2230. 2247. 2290. 2398. 2422. 2433, 2494. 2577. 2641. 2776. 2830. 2853. 2965 \(\mathinner{.\,.}\) & 24\\
6 & 2022. 2025. 2028. 2035. 2050. 2052. 2067. 2068. 2082. 2086. 2096. 2104. 2115. 2132. 2139. 2148. 2157. 2163. 2172. 2223. 2257. 2260. 2268. 2275. 2278. 2305. 2317. 2322. 2338. 2358. 2388. 2412. 2413. 2425. 2451. 2475. 2482. 2488. 2493. 2512. 2517. 2538. 2545. 2548. 2592. 2598. 2620. 2629. 2650. 2653. 2658. 2667. 2668. 2676. 2682. 2695. 2698. 2704. 2710. 2715. 2718. 2725. 2740. 2748. 2752. 2755. 2758. 2794. & \\
\end{longtable}\endgroup

\SourceLeaf{478}
\par\medskip
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}r>{\raggedright\arraybackslash}p{.80\textwidth}r@{}}
 & 2802. 2872. 2892. 2907. 2914. 2938. 2977. 2997 \(\mathinner{.\,.}\) & 76\\
7 & 2008. 2033. 2044. 2055. 2058. 2094. 2110. 2140. 2146. 2149. 2165. 2217. 2238. 2270. 2314. 2382. 2416. 2431. 2438. 2497. 2502. 2509. 2535. 2536. 2556. 2583. 2607. 2703. 2761. 2766. 2782. 2812. 2881. 2913. 2930.. 2941. 2973 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 37\\
8 & 2004. 2005. 2034. 2041. 2056. 2134. 2176(${}^{*}2^{*}$). 2192. 2236. 2245. 2254(${}^{*}2^{*}$). 2286. 2292. 2298. 2304. 2312. 2313. 2329(${}^{*}2^{*}$). 2343. 2350. 2356. 2454. 2506. 2513. 2528. 2560. 2569. 2589. 2601. 2628(${}^{*}2^{*}$). 2655. 2674. 2686. 2733. 2742. 2775. 2785. 2817. 2845. 2847. 2848(${}^{*}2^{*}$) 2868. 2884. 2944. 2946. 2949. 2980(${}^{*}2^{*}$) \(\mathinner{.\,.\,.\,.\,.}\) & 47\\
9 & 2014. 2049. 2060. 2076. 2079. 2091. 2106. 2108. 2117. 2124. 2133(${}^{*}3^{*}$). 2175. 2181. 2198. 2214. 2221. 2235(${}^{*}3^{*}$). 2241. 2253. 2266. 2295. 2300. 2318. 2344. 2349. 2355. 2361. 2387. 2430(${}^{*}3^{*}$). 2461. 2522 2555. 2581. 2595. 2626. 2634. 2635. 2637. 2646(${}^{*}3^{*}$). 2673. 2700(${}^{*}3^{*}$). 2716. 2770. 2778. 2781. 2795. 2806. 2828. 2835(${}^{*}3^{*}$). 2862. 2887. 2888. 2890. 2895. 2950. 2955. 2988. 2989 \(\mathinner{.\,.}\) & 58\\
10 & 2057. 2061. 2150. 2154. 2166. 2177. 2249. 2250. 2255. 2282. 2449. 2514. 2529. 2532. 2596. 2656. 2678. 2724. 2751. 2810. 2844. 2869. 2871. 2874. 2896. 2919. 2929. 2948. 2975 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 29\\
11 & 2135. 2204. 2216. 2334. 2364. 2421. 2489. 2492. 2570. 2573. 2645. 2648. 2649. 2672. 2757. 2841. 2922. 2933. 3934. 2967 \(\mathinner{.\,.}\) & 20\\
\end{longtable}\endgroup
\par\medskip
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}r>{\raggedright\arraybackslash}p{.80\textwidth}r@{}}
\multicolumn{3}{@{}l}{G. VIII\(\mathinner{.\,.\,.}\)(184)\(\mathinner{.\,.\,.\,.}\)(6344)}\\*
2 & 2002. 2013. 2080. 2088. 2128. 2170. 2233. 2277. 2392. 2632. 2737. 2832. 2068 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 13\\
3 & 2037. 2065. 2160. 2185. 2190. 2193. 2200. 2205. 2220. 2262. 2325. 2346. 2352. 2370. 2373. 2380. 2418. 2424. 2440. 2457. 2472. 2485. 2508. 2530. 2550. 2553. 2562. 2590. 2613. 2622. 2680. 2685. 2697. 2728. 2800. 2808. 2860. 2905. 2920. 2937. 2970. 2982. 2992 \(\mathinner{.\,.\,.\,.}\) & 43\\
4 & 2010. 2016. 2046. 2072. 2100. 2112(${}^{*}2^{*}$). 2130. 2142. 2208. 2232. 2244. 2256. 2265. 2289. 2296. 2320. 2328. 2337. 2340. 2365. 2385(${}^{*}2^{*}$). 2397. 2400(${}^{*}2^{*}$). 2436. 2442. 2445. 2448(${}^{*}2^{*}$). 2464. 2465. 2470. 2478. 2490. 2496. 2568. 2580. 2584. 2652. 2665. 2688. 2706. 2709. 2717. 2745. 2772. 2790. 2793. 2821. 2829. 2850(${}^{*}2^{*}$). 2865. 2880. 2898. 2928. 2940. 2952. 2958. 2985 \(\mathinner{.\,.\,.\,.\,.\,.\,.}\) & 57\\
5 & 2030. 2070. 2085. 2093. 2109. 2121. 2136. 2226. 2288. 2360. 2394. 2405. 2409. 2415. 2460. 2505. 2541. 2544. 2552. 2585. 2610. 2618. 2625. 2664. 2670. 2712. 2769. 2814. 2838. 2877. 2886. 2904. 2910. 2926. 2990: 3000 \(\mathinner{.\,.}\) & 36\\
6 & 2001. 2064. 2090. 2240. 2301. 2376. 2408. 2480. 2564. 2574. 2600. 2604. 2660. 2720. 2736. 2784. 2820. 2912. 2925. 2961. 2964. 2976 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.}\) & 22\\
7 & 2024. 2120. 2210. 2345. 2616. 2765. 2870 \(\mathinner{.\,.\,.\,.\,.}\) & 7\\
8 & 2576. 2840. 2849. 2945. 2960 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 5\\
9 & 2261 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 1\\
\hline
\multicolumn{3}{@{}l}{Irreg. 5 (2)}
\end{longtable}\endgroup
\par\medskip
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}r>{\raggedright\arraybackslash}p{.80\textwidth}r@{}}
\multicolumn{3}{@{}l}{G. XVI\(\mathinner{.\,.\,.\,.}\)(11)\(\mathinner{.\,.\,.\,.\,.}\)(400)}\\*
2 & 2040. 2145. 2280. 2310. 2520. 2640. 2730. 2760 \(\mathinner{.\,.}\) & 8\\
3 & 2184. 2805. 2856 \(\mathinner{.\,.\,.\,.\,.}\) & 3\\
\end{longtable}\endgroup
\par\medskip\noindent Summa omnium
\begin{center}\begin{tabular}{@{}lrlr@{}}
gener. $p.p.p$ & $=4054$ & exsp. & $4051{,}3$\\
class. $p.p.p$ & $=37092$ & $\mathinner{.\,.}$ & $37074{,}3$\\
$\mathinner{.\,.}$ impr. $p.p$ & $=6182$ & &\\
\end{tabular}\end{center}
\noindent Irreg. 18(${}^{*}2^{*}$). 19(${}^{*}3^{*}$). Sa$=37$

\SourceLeaf{479}
\pdfbookmark[2]{Millias X.}{orig-class-count-millias-x}
\par\medskip
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}r>{\raggedright\arraybackslash}p{.80\textwidth}r@{}}
\multicolumn{3}{@{}l}{Millias X.}\\*
\multicolumn{3}{@{}l}{Genera I.}\\*
27 & 9067 & \\
33 & 9283. 9403. 9643 & \\
35 & 9007 & \\
39 & 9547. 9739. 9787. 9967 & \\
41 & 9319 & \\
45 & 9043. 9463. 9907(${}^{*}3^{*}$) & \\
49 & 9871 & \\
51 & 9199. 9343. 9883 & \\
55 & 9391 & \\
57 & 9103. 9127. 9619\textsuperscript{\textquotesingle} & \\
63 & 9091. 9187. 9811(${}^{*}3^{*}$). 9859 & \\
67 & 9151 & \\
69 & 9511. 9587. 9931 & \\
71 & 9679 & \\
75 & 9227. 9439. 9887. 9923 & \\
77 & 9631 & \\
87 & 9323 & \\
89 & 9767 & \\
91 & 9431. 9839 & \\
93 & 9203 & \\
95 & 9623 & \\
97 & 9311 & \\
99 & 9011 & \\
101 & 9479 & \\
105 & 9419. 9743 & \\
111 & 9059. 9803 & \\
119 & 9791 & \\
123 & 9467 & \\
129 & 9551 & \\
133 & 9719 & \\
135 & 9491. 9851 & \\
139 & 9239 & \\
147 & 9371 & \\
165 & 9539 & \\
\hline
\multicolumn{3}{@{}l}{\(\mathinner{.}\)57\(\mathinner{.\,.\,.}\)4401.}\\
\end{longtable}\endgroup
\par\medskip
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}r>{\raggedright\arraybackslash}p{.80\textwidth}r@{}}
\multicolumn{3}{@{}l}{Genera II.}\\*
12 & 9667 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 1\\
13 & 9157. 9277 \(\mathinner{.\,.\,.\,.\,.\,.\,.}\) & 2\\
14 & 9172 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 1\\
15 & 9013. 9307. 9388 \(\mathinner{.\,.\,.\,.}\) & 3\\
16 & 9433. 9508. 9991 \(\mathinner{.\,.\,.\,.}\) & 3\\
17 & 9223. 9535. 9703 \(\mathinner{.\,.\,.\,.}\) & 3\\
18 & 9003(${}^{*}3^{*}$). 9055. 9241. 9298. 9355. 9475. 9523. 9583. 9748(${}^{*}3^{*}$). 9783. 9934(${}^{*}3^{*}$) \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.}\) & 11\\
\end{longtable}\endgroup
\par\medskip
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}r>{\raggedright\arraybackslash}p{.80\textwidth}r@{}}
\multicolumn{3}{@{}l}{Genera IV.}\\*
6 & 9823 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 1\\
7 & 9178. 9262. 9340. 9367. 9718. 9802. 9937 \(\mathinner{.\,.\,.\,.\,.\,.}\) & 7\\
8 & 9087. 9088. 9118(${}^{*}2^{*}$). 9193. 9202. 9208. 9232. 9412(${}^{*}2^{*}$). 9457(${}^{*}2^{*}$). 9472. 9538. 9562. 9577. 9865 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 14\\
9 & 9022. 9037. 9073. 9097. 9132. 9139. 9162. 9163(${}^{*}3^{*}$). 9342(${}^{*}3^{*}$). 9370. 9493. 9612(${}^{*}3^{*}$). 9615. 9622. 9678. 9772. 9832. 9843. 9853. 9898. 9925. 9958. 9997 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 23\\
10 & 9025. 9058. 9190. 9238. 9289. 9517. 9553. 9573. 9628. 9732. 9793. 9808. 9837. 9850. 9913. 9942. 9948. 10000 \(\mathinner{.\,.\,.\,.\,.\,.\,.}\) & 18\\
11 & 9052. 9237. 9258. 9304. & \\
\end{longtable}\endgroup

\SourceLeaf{480}
\par\medskip
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}r>{\raggedright\arraybackslash}p{.80\textwidth}r@{}}
 & 9322. 9402. 9447. 9496. 9670. 9738. 9753. 9813. 9970 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 13\\
12 & 9018. 9027. 9028. 9121. 9142. 9153. 9186. 9207. 9219. 9220(${}^{*}2^{*}$). 9228. 9243(${}^{*}2^{*}$). 9268. 9292. 9295. 9297. 9378. 9387. 9445. 9469. 9483. 9498. 9505. 9522. 9526. 9550. 9580. 9595(${}^{*}2^{*}$). 9652. 9673(${}^{*}2^{*}$). 9676. 9682. 9700. 9706. 9745. 9762. 9835. 9872. 9916. 9922. 9952. 9955(${}^{*}2^{*}$). 9972(${}^{*}2^{*}$) & 43\\
13 & 9082. 9117. 9249. 9255. 9313. 9318. 9415. 9418. 9448. 9454. 9468. 9478. 9514. 9549. 9557. 9637. 9712. 9713. 9846. 9993 \(\mathinner{.\,.}\) & 20\\
14 & 9017. 9032. 9066. 9217. 9226. 9253. 9353. 9354. 9436. 9501. 9529. 9542. 9642. 9658. 9664. 9757. 9775. 9784. 9820. 9878. 9988 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 21\\
15 & 9033. 9051. 9063. 9106. 9136. 9195. 9196. 9212. 9250. 9276. 9325. 9331. 9339. 9443. 9452. 9582. 9639. 9766. 9777. 9795. 9822. 9882. 9904. 9921. 9969. 9978 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.}\) & 26\\
16 & 9214(${}^{*}2^{*}$). 9216(${}^{*}2^{*}$). 9248(${}^{*}2^{*}$). 9252. 9301. 9316(${}^{*}2^{*}$). 9544. 9610. 9736. 9797. 9807. 9814. 9848. 9961. 9985 \(\mathinner{.\,.\,.\,.\,.}\) & 15\\
17 & 9002. 9057. 9070. 9158. 9254. 9303. 9410. 9564. 9606. 9711. 9852. 9893. 9897. 9919. 9965 \(\mathinner{.\,.\,.\,.\,.}\) & 15\\
18 & 9012. 9015. 9069(${}^{*}3^{*}$). 9075(${}^{*}3^{*}$). 9154. 9234. 9315(${}^{*}3^{*}$). 9357. 9362. 9376. 9385(${}^{*}3^{*}$). 9396. 9398. 9444. 9477. 9482. 9495. 9558. 9603. 9675(${}^{*}3^{*}$). 9693(${}^{*}3^{*}$). 9715. 9723. 9782. 9801(${}^{*}3^{*}$). 9844. 9873. 9891. 9910. 9915. 9964 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 31\\
\end{longtable}\endgroup
\par\medskip
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}r>{\raggedright\arraybackslash}p{.80\textwidth}r@{}}
\multicolumn{3}{@{}l}{Genera VIII.}\\*
4 & 9108. 9310. 9328. 9373. 9430. 9568. 9640. 9982. & \\
5 & 9010. 9102. 9160. 9333. 9417. 9592. 9618. 9625. 9685. 9688. 9717. 9730. 9877. 9976 \(\mathinner{.\,.\,.\,.\,.\,.\,.}\) & 14\\
6 & 9040. 9042. 9045. 9072. 9085. 9100. 9112. 9130. 9145. 9150. 9206. 9213. 9265. 9270. 9288. 9300. 9352. 9408. 9432. 9438. 9465. 9492. 9552. 9585. 9597. 9648. 9696. 9760. 9790. 9804. 9810. 9828. 9867. 9888. 9900. 9928. 9940. 9990 \(\mathinner{.\,.\,.\,.\,.\,.\,.}\) & 38\\
7 & 9078. 9080. 9090. 9093. 9174. 9256. 9321. 9361. 9381. 9453. 9462. 9528. 9633. 9646. 9724. 9752. 9805. 9858. 9885. 9906 \(\mathinner{.\,.}\) & 20\\
8 & 9016(${}^{*}2^{*}$). 9024. 9060. 9135. 9144. 9156. 9168. 9184. 9192. 9198. 9222. 9225. 9273. 9280(${}^{*}2^{*}$). 9285. 9312(${}^{*}2^{*}$). 9348. 9372. 9393. 9394. 9400. 9424. 9460. 9485. 9486. 9490. 9510(${}^{*}2^{*}$). 9513(${}^{*}2^{*}$). 9537. 9540(${}^{*}2^{*}$). 9588. 9600(${}^{*}2^{*}$). 9645. 9669. 9702(${}^{*}2^{*}$). 9729. 9735. 9758. 9780. 9792(${}^{*}2^{*}$). 9816. 9856. 9860. 9930. 9975. 9984 \(\mathinner{.\,.\,.\,.\,.\,.\,.}\) & 46\\
9 & 9061. 9064. 9105. 9114. 9180. 9185. 9200. 9272. 9390. 9420. 9450(${}^{*}3^{*}$). 9471. 9541. 9548. 9555(${}^{*}3^{*}$). 9630. 9657. 9705. 9709. 9720(${}^{*}3^{*}$). 9825(${}^{*}3^{*}$). 9849(${}^{*}3^{*}$). 9889 \(\mathinner{.\,.\,.}\) & 23\\
10 & 9020. 9128. 9152. 9210. 9330. 9338. 9366. 9440. 9525. 9534. 9594. 9620. 9636. 9741. 9750. 9798. 9821. 9834. 9918 \(\mathinner{.\,.\,.\,.}\) & 19\\
11 & 9006. 9129. 9170. 9230. 9306. 9309. 9336. 9429. 9456. 9681. 9737. 9786. 9894. 9968 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.}\) & 14\\
12 & 9021. 9065. 9141. 9204. 9264. 9324. 9425. 9435. 9461. 9504. 9516(${}^{*}2^{*}$). & \\
\end{longtable}\endgroup

\SourceLeaf{481}
\par\medskip
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}r>{\raggedright\arraybackslash}p{.80\textwidth}r@{}}
 & 9560. 9605. 9632. 9680(${}^{*}2^{*}$). 9900. 9861. 9864. 9905. 9920. 9936. 9954. 9996 \(\mathinner{.\,.}\) & 23\\
13 & 9545. 9594. 9842. 9966 \(\mathinner{.\,.}\) & 4\\
14 & 9096. 9269. 9296. 9350. 9380. 9416. 9581. 9789. 9944 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 9\\
15 & 9246. 9320. 9512. 9590. 9624. 9776. 9785 \(\mathinner{.\,.\,.\,.}\) & 7\\
16 & 9401. 9614. 9845 \(\mathinner{.\,.\,.\,.}\) & 3\\
17 & 9086. 9890 \(\mathinner{.\,.\,.\,.\,.\,.\,.}\) & 2\\
18 & 9044. 9656 \(\mathinner{.\,.\,.\,.\,.\,.\,.}\) & 2\\
19 & 9176 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 1\\
\hline
\multicolumn{3}{@{}l}{Summa 233\(\mathinner{.\,.}\)16680}\\
\multicolumn{3}{@{}l}{Irreg. 11(${}^{*}2^{*}$), 5(${}^{*}3^{*}$)}\\
\end{longtable}\endgroup
\par\medskip
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}r>{\raggedright\arraybackslash}p{.80\textwidth}r@{}}
\multicolumn{3}{@{}l}{Genera XVI.}\\*
3 & 9030. 9048. 9177. 9281. 9384. 9480. 9520. 9570. 9672. 9870. 9933 \(\mathinner{.\,.\,.\,.}\) & 11\\
4 & 9120. 9165. 9345. 9360. 9405. 9690. 9744. 9765. 9768. 9880. 9912. 9945. 9960 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 13\\
5 & 9009. 9576. 9660. 9840 \(\mathinner{.\,.}\) & 4\\
\hline
\multicolumn{3}{@{}l}{28\(\mathinner{.\,.\,.}\)1680.}\\
\end{longtable}\endgroup
\par\medskip
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}r>{\raggedright\arraybackslash}p{.80\textwidth}r@{}}
\multicolumn{3}{@{}l}{Genera XXXII.}\\*
2 & 9240 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 1\\
\hline
\multicolumn{3}{@{}l}{1\(\mathinner{.\,.\,.}\)64}\\
\end{longtable}\endgroup
\par\medskip\noindent Summam omnium
\begin{center}\begin{tabular}{@{}lr@{}}
classium $p.p.p.$ & $72549$\\
\quad exsp. & $72572$\\
\quad $\Sigma\gamma\surd D$ & $72775$\\
generum $p.p.p.$ & $4595$\\
\quad exsp. & $4594{,}9$
\end{tabular}\end{center}
\noindent Irreg. 31(${}^{*}2^{*}$). 32(${}^{*}3^{*}$)\(\mathinner{.\,.\,.}\)63
\par\noindent Quotiens maximus
\par\noindent\quad $1{,}729662$ ex $9434$. IV, $42$
\par\noindent minimus
\par\noindent\quad $0{,}2421048$ ex $9823$. IV, $6$
\par\noindent Multitudo classium
\begin{center}\begin{tabular}{@{}lr@{}}
minor quam semissis radicis & $244$\\
\shortstack[l]{minor quam radix\\\quad maior semissi} & $566$\\
maior radice & $199$
\end{tabular}\end{center}
\par\medskip
\pdfbookmark[2]{Octingenti determ. neg.}{orig-class-count-octingenti-15n7}
\noindent Octingenti determ. neg.\par\noindent formae $-(15n+7)$.
\par\medskip
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}r>{\raggedright\arraybackslash}p{.80\textwidth}r@{}}
\multicolumn{3}{@{}l}{G. I\(\mathinner{.\,.\,.\,.\,.\,.}\)(93)\(\mathinner{.\,.\,.\,.\,.}\)(2793)}\\*
1 & 7 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 1\\
3 & 67 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 1\\
5 & 127 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 1\\
7 & 487 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 1\\
9 & 307(${}^{*}3^{*}$). 367. 547. 907. 1087 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 5\\
11 & 967 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 1\\
13 & 607.\textsuperscript{.}727 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 2\\
\end{longtable}\endgroup
\par\medskip
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}r>{\raggedright\arraybackslash}p{.80\textwidth}r@{}}
\multicolumn{3}{@{}l}{G. II\(\mathinner{.\,.\,.\,.\,.}\)(343)\(\mathinner{.\,.\,.\,.}\)(10010)}\\*
1 & 22. 37 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 2\\
2 & 52. 82. 97. 142 \(\mathinner{.\,.\,.\,.}\) & 4\\
3 & 157. 172. 187. 202. 247. 262. 277. 397. 427. 652 \(\mathinner{.\,.}\) & 10\\
4 & 292. 337. 382. 457. 562. 577. 772. 862 \(\mathinner{.\,.\,.\,.\,.\,.\,.}\) & 8\\
5 & 412. 757. 847. 877. 982 \(\mathinner{.\,.}\) & 5\\
6 & 622. 667. 802. 1027. 1042. 1282. 1297. 1387. 1507. 1807. 2017. 2062 \(\mathinner{.\,.\,.\,.\,.}\) & 12\\
7 & 502. 892. 997. 1117. 1237. 1372. 1402. 1597. 1642. 1852 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.}\) & 10\\
\end{longtable}\endgroup

\SourceLeaf{482}
\par\medskip
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}r>{\raggedright\arraybackslash}p{.80\textwidth}r@{}}
 & 7057. 7267(${}^{*}3^{*}$). 7732. 7807. 8107(${}^{*}3^{*}$). 8212. 8347. 8407. 8482. 8737. 8767. 10747(${}^{*}3^{*}$). 10882. 11257. 11347. 11707 \(\mathinner{.\,.\,.}\) & 24\\
19 & 4252. 4597. 4822. 5722. 6172. 9487. 9727. 10597. 10837. 11062. 11197. 11677 & 12\\
20 & 3442. 4177. 7012. 8542. 9442. 9697. 9892. 10162. 10177 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 9\\
21 & 5242. 5932. 6487. 7147. 7447. 8182. 8332. 9397. 9427. 9607. 9862. 10012. 10102. 10342. 10927. 11002. 11227. 11317. 11767. 11962 & 20\\
22 & 6082. 6772. 7297. 7537. 7822. 9742. 9847. 11167 \(\mathinner{.}\) & 8\\
23 & 6277. 6397. 7237. 7717. 8902. 9382. 10522. 10762 \(\mathinner{.}\) & 8\\
24 & 7747. 7972. 8377. 9502. 9817. 10372. 10657. 10807. 10852. 10942. 11107. 11422. 11812 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 13\\
25 & 10477 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 1\\
26 & 7342. 7762. 9337. 11647 \(\mathinner{.}\) & 4\\
27 & 8587. 9247. 10357. 10447. 11212 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 5\\
28 & 11497 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 1\\
29 & 9532. 11722 \(\mathinner{.\,.\,.\,.\,.\,.\,.}\) & 2\\
30 & 10027. 11182. 11602. 11947 & 4\\
32 & 11332 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 1\\
34 & 10702 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 1\\
35 & 11437 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 1\\
\hline
\multicolumn{3}{@{}l}{Irreg. 6}\\
\end{longtable}\endgroup
\par\medskip
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}r>{\raggedright\arraybackslash}p{.80\textwidth}r@{}}
\multicolumn{3}{@{}l}{G. IV\(\mathinner{.\,.\,.\,.}\)(310)\(\mathinner{.\,.\,.\,.}\)(9688)}\\*
1 & 112. 232 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.}\) & 2\\
2 & 217. 322. 352. 442. 532. 592. 697. 742. 1012 \(\mathinner{.\,.\,.}\) & 9\\
3 & 472. 517. 637. 682. 817. 1072. 1162. 1177. 1192. 1222. 1432. 1612 \(\mathinner{.\,.\,.\,.}\) & 12\\
4 & 712. 832. 1057. 1312(${}^{*}2^{*}$). 1357. 1417. 1462. 1477. 1537. 1552. 1582(${}^{*}2^{*}$). 1717. 1792. 1897. 1912. 1957. 2077. 2212. 2242. 2272. 2332. 2542(${}^{*}2^{*}$). 2842. 3172(${}^{*}2^{*}$). 3322. 3502(${}^{*}2$). 3712 \(\mathinner{.\,.\,.\,.}\) & 27\\
5 & 1102. 1342. 1702. 2032: 2152. 2422. 3082. 3367. 3382. 3397. 3817. 3922. 4102. 4342. 5272. 5377 \(\mathinner{.\,.}\) & 16\\
6 & 1837. 1972. 2257. 2317. 2482. 2512. 2752. 2872. 2977. 3052. 3232. 3337. 3577. 3592. 3652. 3892. 3937. 3997. 4012. 4117. 4192. 4237. 4417. 4432. 4477. 4537. 4552. 4642. 4717. 4792. 4942. 4972. 5317. 5362. 5467. 5497. 5842. 6157. 6262. 6307. 6352. 6472. 6682. 6862. 7282. 7837. 10432 \(\mathinner{.\,.\,.\,.}\) & 47\\
7 & 2497. 2782. 2812. 3097. 3112. 3277. 3352. 3562. 3982. 4582. 4732. 5122. 5137. 5302. 5902. 5977. 6142. 6517. 7792. 9262. 9367. 9802. 9937 \(\mathinner{.\,.\,.\,.}\) & 23\\
\end{longtable}\endgroup
\par\medskip
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}r>{\raggedright\arraybackslash}p{.80\textwidth}r@{}}
\multicolumn{3}{@{}l}{G. VIII\(\mathinner{.\,.\,.\,.}\)(54)\(\mathinner{.\,.\,.\,.}\)(1856)}\\*
2 & 952. 1672. 2002. 2392. 2632. 2737 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.}\) & 6\\
3 & 2992. 3157. 3952. 4522. 5032. 5797. 6097. 6232. 6832. 7912 \(\mathinner{.\,.\,.\,.\,.\,.\,.}\) & 10\\
4 & 3472. 4312. 5152(${}^{*}2^{*}$). 5992. 6622. 6952. 7072(${}^{*}2^{*}$). 7672(${}^{*}2^{*}$). 8437. 8512. 8932. 9982. 11152. 11872 & 14\\
5 & 5512. 7192. 7462. 7657. 7777. 8632. 9592. 9877. 11242. 11362. 11557 \(\mathinner{.\,.\,.}\) & 11\\
6 & 8272. 9112. 9352. 10192. 10582. 10792. 10912. 11032. 11077. 11137. 11752. 11977 & 12\\
7 & 8602 \(\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\) & 1\\
\hline
\multicolumn{3}{@{}l}{Irreg. 3}\\
\end{longtable}\endgroup
\par\medskip\noindent Omnia gen. $2451$ exsp. $2445{,}10$
\par\noindent omnes class. $24347$ exsp. $24358{,}82$
\[
\begin{aligned}
&\left.\begin{gathered}
\left.\begin{array}{@{}lr@{}}8n\mathinner{.\,.\,.\,.\,.}&3068\\8n+4\mathinner{.\,.}&3010\end{array}\right\}6078\\[4pt]
\left.\begin{array}{@{}lr@{}}8n+2\mathinner{.\,.}&3062\\8n+6\mathinner{.\,.}&3034\end{array}\right\}6096
\end{gathered}\right\}12174\\[8pt]
&\left.\begin{gathered}
\left.\begin{array}{@{}lr@{}}8n+1\mathinner{.\,.}&3076\\8n+5\mathinner{.\,.}&3026\end{array}\right\}6102\\[4pt]
\left.\begin{array}{@{}lr@{}}8n+3\mathinner{.\,.}&3033\\8n+7\mathinner{.\,.}&3038\end{array}\right\}6071
\end{gathered}\right\}12173
\end{aligned}
\]
\begin{center}\begin{tabular}{@{}lrr@{}}
$7n\mathinner{.\,.\,.\,.\,.}$ & $115\mathinner{.\,.}$ & $3411$\\
$7n+1\mathinner{.\,.}$ & $115\mathinner{.\,.}$ & $3009$\\
$7n+2\mathinner{.\,.}$ & $114\mathinner{.\,.}$ & $2975$\\
$7n+4\mathinner{.\,.}$ & $114\mathinner{.\,.}$ & $2993$\\
$R\,7\mathinner{.\,.\,.}$ & $343\mathinner{.\,.}$ & $8977$\\
$7n+3\mathinner{.\,.}$ & $114\mathinner{.\,.}$ & $3979$\\
$7n+5\mathinner{.\,.}$ & $114\mathinner{.\,.}$ & $3998$\\
$7n+6\mathinner{.\,.}$ & $114\mathinner{.\,.}$ & $3982$\\
$N\,7\mathinner{.\,.\,.}$ & $342\mathinner{.\,.}$ & $11959$
\end{tabular}\end{center}
\noindent Classes impr. $4049$
\par\noindent Propriae cum impropriis
\par\noindent\quad $28396$ exsp. $28418{,}62$

\SourceLeaf{483}
\par\medskip
\pdfbookmark[2]{Octingenti det. neg.}{orig-class-count-octingenti-15n13}
\noindent Octingenti det. neg.\par\noindent formae $-(15n+13)$
\par\medskip
\begingroup\small
\setlength{\tabcolsep}{4pt}
%
\end{center}
\par\medskip
\pdfbookmark[2]{Det. in cent. 10000}{orig-class-count-cent10000-15n}
\noindent [Det. in cent. $10000$ formae $15n$]
\begin{center}
\begin{tabular}{@{}rl@{}}
\multicolumn{2}{@{}l}{G. VIII\(\mathinner{.\,.\,.\,.}\)(3)\(\mathinner{.\,.\,.\,.\,.}\)(1464)}\\*
48 & 999975\\
63 & 999945\\
72 & 999930\\
\end{tabular}\par\smallskip
\begin{tabular}{@{}rl@{}}
\multicolumn{2}{@{}l}{G. XVI\(\mathinner{.\,.\,.\,.}\)(3)\(\mathinner{.\,.\,.\,.\,.}\)(2224)}\\*
39 & 999915\\
${}^{*}$44 & 999900\\
56 & 999990(${}^{*}2^{*}$)\\
\end{tabular}\par\smallskip
\begin{tabular}{@{}rl@{}}
\multicolumn{2}{@{}l}{G. XXXII\(\mathinner{.\,.}\)(1)\(\mathinner{.\,.\,.\,.\,.\,.}\)(576)}\\*
18 & 999960\\
\end{tabular}\par\smallskip
\noindent $104$\(\mathinner{.\,.\,.\,.\,.\,.}\)$4264$
\par\noindent Impr. $592$
\end{center}
\par\medskip
\noindent [Quotiens\qquad $<\frac12<\quad<1<$]
\begin{longtable}{@{}rrrrr@{}}
in Cent. 11 Det. & 24. & 1. & 56\(\mathinner{.\,.}\) & 19\\
12 & 28 &  & 51 & 21\\
13 & 21 &  & 58 & 21\\
14 & 27 &  & 57 & 16\\
15 & 21 &  & 62 & 17\\
16 & 22 &  & 56 & 22\\
17 & 29 &  & 52 & 19\\
18 & 25. &  & 57 & 18\\
19 & 22 &  & 64 & 14\\
20 & 21 &  & 61 & 18\\
21 & 18 &  & 62 & 20\\
22 & 18 &  & 63 & 19\\
23 & 19 &  & 61 & 20\\
24 & 27 &  & 55 & 18\\
25 & 31 &  & 51 & 18\\
26 & 26 &  & 54 & 20\\
27 & 30 &  & 51 & 19\\
28 & 27 &  & 53 & 20\\
29 & 23 &  & 57 & 20\\
30 & 24 &  & 58 & 18\\
117 & 24 &  & 56 & 20\\
118 & 20 &  & 61 & 19\\
119 & 24 &  & 61 & 15\\
120 & 29 &  & 52 & 19\\
\end{longtable}

\SourceLeaf{485}
\par\medskip
\begin{center}Determinantes negativi.\end{center}
\begin{longtable}{@{}rllr@{}}
\multicolumn{4}{@{}l}{in Cent. Quotiens}\\*
1 & max. & $1{,}271998$ & ex det. 89\\*
 & min. & $0{,}2626128$ & 58\\
2 &  & $1{,}435917$ & 194\\*
 &  & $0{,}2349782$ & 163\\
22 &  & $1{,}685723$ & 2141\\*
 &  & $0{,}2808228$ & 2143\\
23 &  & $1{,}645848$ & 2246\\*
 &  & $0{,}2923654$ & 2293\\
24 &  & $1{,}479278$ & 2369\\*
 &  & $0{,}2897240$ & 2335\\
27 &  & $1{,}6445315$ & 2609\\*
 &  & $0{,}2895883$ & 2683\\
28 &  & $1{,}5527075$ & 2789\\*
 &  & $0{,}3030216$ & 2783\\
29 &  & $1{,}5778996$ & 2834\\*
 &  & $0{,}2974718$ & 2893\\
30 &  & $1{,}604748$ & 2939\\*
 &  & $0{,}2936893$ & 2968\\
91 &  & $1{,}684117$ & 9026\\*
 &  & $0{,}2835515$ & 9067\\
92 &  & $1{,}586777$ & 9176\\*
 &  & $0{,}2717044$ & 9157\\
93 &  & $1{,}660820$ & 9281\\*
 &  & $0{,}2699414$ & 9277\\
94 &  & $1{,}518533$ & 9371\\*
 &  & $0{,}2893063$ & 9367\\
95 &  & $1{,}729662$ & 9434\\*
 &  & $0{,}3287980$ & 9472\\
96 &  & $1{,}689400$ & 9539\\*
 &  & $0{,}3269906$ & 9577\\
97 &  & $1{,}707014$ & 9686\\*
 &  & $0{,}2440986$ & 9667\\
99 &  & $1{,}650848$ & 9869\\*
 &  & $0{,}2420048$ & 9823\\
100 &  & $1{,}702214$ & 9974\\*
 &  & $0{,}2808862$ & 9937\\
117 &  & $1{,}6654535$ & 11681\\*
 &  & $0{,}2964744$ & 11650\\
118 &  & $1{,}810938$ & 11714\\*
 &  & $0{,}294621$ & 11797\\
119 &  & $1{,}579112$ & 11864\\*
 &  & $0{,}2846194$ & 11863\\
120 &  & $1{,}5326965$ & 11921\\*
 &  & $0{,}3287433$ & 11992\\
\end{longtable}
\par\medskip
\pdfbookmark[1]{Determinantes positivi.}{orig-class-count-positive}
\begin{center}Determinantes positivi.\end{center}
\pdfbookmark[2]{Centas 1.}{orig-positive-centas-1}
\noindent Centas 1.
\par\noindent Excidunt determinantes quadrati 10.
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}r>{\raggedright\arraybackslash}p{.85\textwidth}@{}}
\multicolumn{2}{@{}l}{G. I\(\mathinner{.\,.\,.\,.}\)(12)}\\*
1 & 2. 5. 13. 17. 29. 41. 53. 61. 73. 89. 97\\
3 & 37\\
\multicolumn{2}{@{}l}{G. II\(\mathinner{.\,.\,.\,.}\)(51)}\\*
1 & 3. 6. 7. 8. 10. 11. 12. 14. 18. 19. 20. 21. 22. 23. 26. 27. 28. 31. 32. 33. 38. 43. 44. 45. 46. 47. 50. 52. 54. 57. 58. 59. 62. 65. 67. 68. 69. 71. 74. 76. 77. 83. 85. 86. 92. 93. 94. 98\\
2 & 34. 82\\
3 & 79\\
\multicolumn{2}{@{}l}{G. IV\(\mathinner{.\,.\,.}\)(27)}\\*
1 & 15. 24. 30. 35. 39. 40. 42. 48. 51. 55. 56. 60. 63. 66. 70. 72. 75. 78. 80. 84. 87. 88. 90. 91. 95. 96. 99\\
\end{longtable}\endgroup
\par\medskip
\pdfbookmark[2]{Centas 2.}{orig-positive-centas-2}
\noindent Centas 2.
\par\noindent Excidunt 4.
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}r>{\raggedright\arraybackslash}p{.85\textwidth}@{}}
\multicolumn{2}{@{}l}{G. I\(\mathinner{.\,.\,.\,.}\)(11)}\\*
1 & 109. 113. 125. 137. 149. 157. 173. 181. 193\\
3 & 101. 197\\
\multicolumn{2}{@{}l}{G. II\(\mathinner{.\,.\,.\,.}\)(41)}\\*
1 & 103. 106. 107. 108. 116. 117. 118. 122. 124. 127. 128. 129. 131. 133. 134. 139. 142. 151. 153. 158. 161. 162. 163. 164. 166. 167. 172. 174. 177. 179. 185. 188. 191. 199\\
2 & 145. 146. 178. 194\\
3 & 141. 148. 189\\
\multicolumn{2}{@{}l}{G. IV\(\mathinner{.\,.\,.}\)(40)}\\*
1 & 102. 104. 105. 110. 111. 112. 114. 115. 119. 123. 126. 130. 132. 135. 136. 138. 140. 143. 147. 152. 154. 155. 156. 159. 160. 165. 170. 171. 175. 176. 180. 182. 183. 184. 186. 187. 190. 192. 198. 200\\
\multicolumn{2}{@{}l}{G. VIII\(\mathinner{.\,.\,.}\)(4)}\\*
1 & 120. 150. 168. 195\\
\end{longtable}\endgroup
\par\medskip
\pdfbookmark[2]{Centas 3.}{orig-positive-centas-3}
\noindent Centas 3.
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}r>{\raggedright\arraybackslash}p{.85\textwidth}@{}}
\multicolumn{2}{@{}l}{G. I}\\*
1 & 233. 241. 277. 281. 293\\
3 & 229. 257. 269\\
\multicolumn{2}{@{}l}{G. II}\\*
1 & 201. 202. 206. 211. 212. 213. 214. 217. 218. 229. 236. 237. 239. 242. 243. 244. 245. 249. 250. 251. 253. 261. 262. 263. 265. 268. 271. 278. 283. 284. 292. 297. 298\\
2 & 205. 221. 274\\
3 & 223. 226. 254. 291\\
\multicolumn{2}{@{}l}{G. IV}\\*
1 & 203. 204. 207. 215. 216. 222. 228. 230. 232. 234. 238. 246. 247. 248. 252. 258. 259. 260. 266. 267. 270. 272. 273. 275. 276. 279. 282. 285. 286. 287. 290. 294. 295. 296. 299. 300\\
2 & 219. 220. 224. 288\\
3 & 235\\
\multicolumn{2}{@{}l}{G. VIII}\\*
1 & 210. 231. 240. 255. 264. 280\\
\end{longtable}%
\endgroup

\clearpage
\SourceLeaf{487}%
\pdfbookmark[0]{Tafel zur Cyklotechnie}{orig-cyklotechnie}\hypertarget{orig-cyklotechnie}{}\zlabel{orig-cyklotechnie}
\GaussNewcommand{\BookRunningTitle}{Tafel zur Cyklotechnie}
\begin{center}
{\large TAFEL}\\[3pt]
{ZUR}\\[3pt]
{CYKLOTECHNIE.}
\end{center}
\SourceLeaf{488}%
\pdfbookmark[1]{Zerlegbare aa+1}{orig-cyklotechnie-aa-plus-one}
\GaussNewcommand{\BookRunningTitle}{Tafel zur Cyklotechnie}
\begingroup\small\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}r|l@{\qquad}r|l@{}}
2 & $5$ & 3 & $5$\\
4 & $17$ & 5 & $13$\\
6 & $37$ & 7 & $5\pdot 5$\\
8 & $5\pdot 13$ & 9 & $41$\\
10 & $101$ & 11 & $61$\\
12 & $5\pdot 29$ & 13 & $5\pdot 17$\\
14 & $197$ & 15 & $113$\\
17 & $5\pdot 29$ & 18 & $5\pdot 5\pdot 13$\\
\end{longtable}%
\endgroup
\par\medskip\begin{center}\rule{0.25\linewidth}{0.3pt}\end{center}

\clearpage
\GaussNewcommand{\BookRunningTitle}{Circuli quadratura nova}
\SourceLeaf{507}%
\pdfbookmark[0]{Circuli quadratura nova}{orig-circuli-quadratura-nova}\hypertarget{orig-circuli-quadratura-nova}{}\zlabel{orig-circuli-quadratura-nova}
\begin{center}\textbf{CIRCULI QUADRATURA NOVA.}\end{center}
\begin{center}I.\quad $\operatorname{Acotg}.5=(2)-(13).$\end{center}
\begingroup\fontsize{8.5}{11}\selectfont\setlength{\tabcolsep}{2pt}
\begin{longtable}{@{}rrrrrrr@{}}
\hline
$26684971$ & $0210071265$ & $7279572372$ & $8848455203$ & $4183360499$ & $1499728341$ & $833$\\
 & $364$ & $7220869565$ & $2173913043$ & $4782608695$ & $6521739130$ & $434$\\
 &  & $4977954329$ & $5694145758$ & $6618876941$ & $4575866188$ & $769$\\
 &  & \multicolumn{2}{r}{$(43)\mathinner{.\,.\,.\,.\,.\,.\,.}204560302$} & $8420465116$ & $2790697674$ & $418$\\
 &  & \multicolumn{2}{r}{$(47)\mathinner{.\,.\,.\,.\,.\,.\,.}299441$} & $4645858042$ & $5531914893$ & $617$\\
 &  & \multicolumn{2}{r}{$(51)\mathinner{.\,.\,.\,.\,.\,.\,.}441$} & $5293752324$ & $0156862745$ & $098$\\
 &  &  & \multicolumn{2}{r}{$(55)\mathinner{.\,.\,.\,.\,.\,.\,.\,.}6550690367$} & $0843578181$ & $818$\\
 &  &  & \multicolumn{2}{r}{$(59)\mathinner{.\,.\,.\,.\,.\,.\,.\,.}9770521$} & $2254817540$ & $338$\\
 &  &  & \multicolumn{2}{r}{$(63)\mathinner{.\,.\,.\,.\,.\,.\,.}14640$} & $2730743726$ & $600$\\
 &  &  & \multicolumn{2}{r}{$(67)\mathinner{.\,.\,.\,.\,.\,.\,.}22$} & $0259630730$ & $860$\\
 &  &  &  & \multicolumn{2}{r}{$(71)\mathinner{.\,.\,.\,.\,.\,.\,.\,.}332561019$} & $920$\\
 &  &  &  & \multicolumn{2}{r}{$(75)\mathinner{.\,.\,.\,.\,.\,.\,.}503719$} & $091$\\
 &  &  &  & \multicolumn{2}{r}{$(79)\mathinner{.\,.\,.\,.\,.\,.\,.}765$} & $142$\\
 &  &  &  & \multicolumn{2}{r}{$(83)\mathinner{.\,.\,.\,.\,.\,.}1$} & $165$\\
 &  &  &  &  & \multicolumn{2}{r}{$(87)\mathinner{.\,.\,.\,.\,.\,.\,.}1$}\\
\hline
$26684971$ & $0210071630$ & $9478396268$ & $6921374192$ & $0505397169$ & $7498644659$ & $104$\\
\hline
$0{,}2000640569$ & $5190437336$ & $8654456654$ & $4566544566$ & $5445665445$ & $6654456654$ & $456$\\
 & $7710131$ & $0688316235$ & $2941176470$ & $5882352941$ & $1764705882$ & $352$\\
 &  & $185127900$ & $6896551724$ & $1379310344$ & $8275862068$ & $965$\\
 &  & $266673$ & $0412205651$ & $4831745270$ & $7696610135$ & $634$\\
 &  &  & $7830238$ & $1276333963$ & $9002267573$ & $696$\\
 &  & \multicolumn{2}{r}{$(53)\mathinner{.\,.\,.\,.\,.\,.\,.}16$} & $9947155749$ & $8300377358$ & $490$\\
 &  &  & \multicolumn{2}{r}{$(57)\mathinner{.\,.\,.\,.\,.\,.\,.\,.}252833663$} & $2909752140$ & $350$\\
 &  &  & \multicolumn{2}{r}{$(61)\mathinner{.\,.\,.\,.\,.\,.\,.\,.}378007$} & $0506907695$ & $003$\\
 &  &  & \multicolumn{2}{r}{$(65)\mathinner{.\,.\,.\,.\,.\,.\,.}567$} & $5921253449$ & $092$\\
 &  &  &  & \multicolumn{2}{r}{$(69)\mathinner{.\,.\,.\,.\,.\,.\,.\,.}8555011744$} & $329$\\
 &  &  &  & \multicolumn{2}{r}{$(73)\mathinner{.\,.\,.\,.\,.\,.\,.}12937990$} & $364$\\
 &  &  &  & \multicolumn{2}{r}{$(77)\mathinner{.\,.\,.\,.\,.\,.}19625$} & $419$\\
 &  &  &  & \multicolumn{2}{r}{$(81)\mathinner{.\,.\,.\,.\,.\,.}29$} & $850$\\
 &  &  &  &  & \multicolumn{2}{r}{$(85)\mathinner{.\,.\,.\,.\,.\,.\,.}45$}\\
\hline
$0{,}2000640569$ & $5198147467$ & $9528161463$ & $4824308667$ & $9015775954$ & $9600162348$ & $045$\\
$26684971$ & $0210071630$ & $9478396268$ & $6921374192$ & $0505397169$ & $7498644659$ & $104$\\
\hline
$0{,}1973955598$ & $4988075837$ & $0049765194$ & $7902934475$ & $8510378785$ & $2101517688$ & $941$\\
\end{longtable}\endgroup

\par\Needspace{40\baselineskip}
\SourceLeaf{508}%
\pdfbookmark[1]{II. Acotg.70}{orig-circuli-quadratura-ii}
\begin{center}II.\quad $\operatorname{Acotg}.70=2(2)-2(13)-(29)$\end{center}
\begingroup\fontsize{8.5}{11}\selectfont\setlength{\tabcolsep}{2pt}
\begin{longtable}{@{}rrrrrrr@{}}
\hline
$0{,}0142857142$ & $8571428571$ & $4285714285$ & $7142857142$ & $8571428571$ & $4285714285$ & $714$\\
$3)\quad 29154$ & $5189504373$ & $1778425655$ & $9766763848$ & $3965014577$ & $2594752186$ & $588$\\
$5)\quad 5$ & $9499018266$ & $1986077229$ & $7257095257$ & $9282441839$ & $7096447908$ & $609$\\
\multicolumn{2}{r}{$7)\quad 12142656$} & $7890201240$ & $2509644305$ & $1546792335$ & $0693284989$ & $369$\\
\multicolumn{2}{r}{$9)\quad 2478$} & $0932222490$ & $0490308090$ & $6745213631$ & $0887896588$ & $773$\\
 & \multicolumn{2}{r}{$11)\quad 5057333106$} & $6306222511$ & $8552396982$ & $3736915897$ & $263$\\
 & \multicolumn{2}{r}{$13)\quad 1032108$} & $7972715555$ & $6146643346$ & $3229334064$ & $468$\\
 & \multicolumn{2}{r}{$15)\quad 210$} & $6344484227$ & $6644111559$ & $8665965170$ & $217$\\
 &  & \multicolumn{2}{r}{$17)\quad 429866221$} & $2709519206$ & $4407891013$ & $300$\\
 &  & \multicolumn{2}{r}{$19)\quad 87727$} & $8002593779$ & $4298858753$ & $268$\\
 &  & \multicolumn{2}{r}{$21)\quad 17$} & $9036327059$ & $9549856909$ & $949$\\
 &  &  & \multicolumn{2}{r}{$23)\quad 36538025$} & $9306030583$ & $042$\\
 &  &  & \multicolumn{2}{r}{$25)\quad 7456$} & $7399858373$ & $588$\\
 &  &  & \multicolumn{2}{r}{$27)\quad 1$} & $5217836705$ & $790$\\
 &  &  &  & \multicolumn{2}{r}{$29)\quad 3105680$} & $960$\\
 &  &  &  & \multicolumn{2}{r}{$31)\quad 633$} & $812$\\
 &  &  &  &  & \multicolumn{2}{r}{$33)\quad 128$}\\
\hline
$9718$ & $1729834791$ & $0592808551$ & $9922254616$ & $1321671525$ & $7531584062$ & $196$\\
 & $1734665$ & $2555743034$ & $3215663472$ & $1649541762$ & $1527612141$ & $338$\\
 &  & $459757555$ & $1482383864$ & $7141126998$ & $3976083263$ & $387$\\
 &  & $14$ & $0422965615$ & $1776274103$ & $9911064344$ & $681$\\
 &  &  & $4617$ & $2526452304$ & $1805203092$ & $277$\\
 &  &  &  & $1588609$ & $8230696981$ & $871$\\
 &  &  &  &  & $563623581$ & $695$\\
 &  &  &  &  & $20$ & $447$\\
\hline
$9718$ & $1731569456$ & $3608309155$ & $5043272185$ & $4416655304$ & $3545867487$ & $890$\\
\hline
$0{,}0142857142$ & $8571428571$ & $4285714285$ & $7142857142$ & $8571428571$ & $4285714285$ & $714$\\
$1$ & $1899803653$ & $2397215445$ & $9451419051$ & $5856488367$ & $9419289581$ & $721$\\
 & $275$ & $3436913610$ & $0054478676$ & $7416134847$ & $8987544065$ & $419$\\
 &  & $79392$ & $9844055042$ & $7395895642$ & $0248410312$ & $651$\\
 &  &  & $25286248$ & $3100559953$ & $3200464177$ & $252$\\
 &  &  &  & $8525539383$ & $8073802709$ & $997$\\
 &  &  &  & $298$ & $2695994334$ & $943$\\
 &  &  &  &  & $107092$ & $446$\\
 &  &  &  &  &  & $3$\\
\hline
$0{,}0142857144$ & $0471232500$ & $0119922734$ & $6518096163$ & $0866047064$ & $6911326560$ & $146$\\
$9718$ & $1731569456$ & $3608309155$ & $5043272185$ & $4416655304$ & $3545867487$ & $890$\\
\hline
$0{,}0142847425$ & $8739663043$ & $6511613579$ & $1474823977$ & $6449391760$ & $3365459072$ & $256$\\
\end{longtable}\endgroup

\par\Needspace{40\baselineskip}
\SourceLeaf{509}%
\pdfbookmark[1]{III. Acotg.99}{orig-circuli-quadratura-iii}
\begin{center}III.\quad $\operatorname{Acotg}.99=-(2)+2(13)-(29).$\end{center}
\begingroup\fontsize{8.5}{11}\selectfont\setlength{\tabcolsep}{2pt}
\begin{longtable}{@{}rrrrrrr@{}}
\hline
$0{,}0101010101$ & $0101010101$ & $0101010101$ & $0101010101$ & $0101010101$ & $0101010101$ & $010$\\
$3)\quad 10306$ & $1015212836$ & $4555667892$ & $0621375472$ & $9212335579$ & $0228548210$ & $397$\\
$5)\quad 1$ & $0515357128$ & $1335022514$ & $8344109925$ & $0559046254$ & $0127571528$ & $232$\\
\multicolumn{2}{r}{$7)\quad 1072886$} & $1471414653$ & $8633643925$ & $1020361090$ & $3228255032$ & $295$\\
\multicolumn{2}{r}{$9)\quad 109$} & $4670081768$ & $6617552662$ & $3737477845$ & $2290911973$ & $781$\\
 & \multicolumn{2}{r}{$11)\quad 111689631$} & $8506950061$ & $4898861083$ & $3430495960$ & $817$\\
 & \multicolumn{2}{r}{$13)\quad 11395$} & $7383788077$ & $7534424942$ & $4633550708$ & $689$\\
 & \multicolumn{2}{r}{$15)\quad 1$} & $1627118027$ & $5561425816$ & $2373699984$ & $767$\\
 &  & \multicolumn{2}{r}{$17)\quad 1186319$} & $5620402145$ & $2725474308$ & $742$\\
 &  & \multicolumn{2}{r}{$19)\quad 121$} & $0406654464$ & $0491044329$ & $589$\\
 &  &  & \multicolumn{2}{r}{$21)\quad 123498281$} & $2431434654$ & $048$\\
 &  &  & \multicolumn{2}{r}{$23)\quad 12600$} & $5796595391$ & $761$\\
 &  &  & \multicolumn{2}{r}{$25)\quad 1$} & $2856422466$ & $625$\\
 &  &  &  & \multicolumn{2}{r}{$27)\quad 1311745$} & $991$\\
 &  &  &  & \multicolumn{2}{r}{$29)\quad 133$} & $837$\\
 &  &  &  &  & \multicolumn{2}{r}{$31)\quad 13$}\\
\hline
$3435$ & $3671737612$ & $1518555964$ & $0207125157$ & $6404111859$ & $6776182736$ & $799$\\
 & $153269$ & $4495916379$ & $1233377703$ & $5860051584$ & $3318322147$ & $470$\\
 &  & $10153602$ & $8955177278$ & $3172623734$ & $8493681450$ & $983$\\
 &  &  & $775141201$ & $8370761721$ & $0824913332$ & $317$\\
 &  &  & $6$ & $3705613392$ & $8446897069$ & $978$\\
 &  &  &  & $547$ & $8512895451$ & $815$\\
 &  &  &  &  & $48583$ & $184$\\
\hline
$3435$ & $3671890881$ & $6024625946$ & $1170821347$ & $7513162840$ & $6372940772$ & $546$\\
\hline
$0{,}0101010101$ & $0101010101$ & $0101010101$ & $0101010101$ & $0101010101$ & $0101010101$ & $010$\\
 & $2103071425$ & $6267004502$ & $9668821985$ & $0111809250$ & $8025514305$ & $646$\\
 & $12$ & $1630099085$ & $4068616962$ & $4859719760$ & $5810101330$ & $420$\\
 &  & $876$ & $5952599082$ & $9041109610$ & $9587196208$ & $360$\\
 &  &  & $69783$ & $5036494243$ & $8395616135$ & $808$\\
 &  &  &  & $5880870$ & $5353877840$ & $668$\\
 &  &  &  &  & $514256898$ & $665$\\
 &  &  &  &  & $4$ & $615$\\
\hline
$0{,}0101010101$ & $2204081538$ & $7998024565$ & $9791117914$ & $9156023837$ & $7787572825$ & $192$\\
$3435$ & $3671890881$ & $6024625946$ & $1170821347$ & $7513162840$ & $6372940772$ & $546$\\
\hline
$0{,}0101006665$ & $8532190657$ & $1973398619$ & $8620296567$ & $1642860997$ & $1414632052$ & $646$\\
\end{longtable}\endgroup

\par\Needspace{35\baselineskip}
\SourceLeaf{510}%
\pdfbookmark[1]{IV. Acotg.307}{orig-circuli-quadratura-iv}
\begin{center}IV.\quad $\operatorname{Acotg}.307=-3(2)+3(5)+(13)+(29).$\end{center}
\begingroup\fontsize{8.5}{11}\selectfont\setlength{\tabcolsep}{2pt}
\begin{longtable}{@{}rrrrrrrr@{}}
\hline
 & $0{,}0032573289$ & $9022801302$ & $9315960912$ & $0521172638$ & $4364820846$ & $9055374592$ & $833$\\
 & $3)\quad 345$ & $6088648397$ & $3443000295$ & $0769987174$ & $1094169326$ & $1556823471$ & $597$\\
 & \multicolumn{2}{r}{$5)\quad 36669764$} & $6489336152$ & $1087234559$ & $3817877050$ & $8899421286$ & $416$\\
 & \multicolumn{2}{r}{$7)\quad 389$} & $0732490417$ & $2580304164$ & $8671007839$ & $6274855960$ & $501$\\
 &  & \multicolumn{2}{r}{$9)\quad 41281419$} & $3298311709$ & $4522474201$ & $4009658191$ & $131$\\
 &  & \multicolumn{2}{r}{$11)\quad 438$} & $0037913381$ & $6985798496$ & $2620441698$ & $672$\\
 &  &  & \multicolumn{2}{r}{$13)\quad 46473043$} & $8878046300$ & $7405517516$ & $808$\\
 &  &  & \multicolumn{2}{r}{$15)\quad 493$} & $0879254719$ & $3742187243$ & $551$\\
 &  &  &  & \multicolumn{2}{r}{$17)\quad 52317576$} & $3638805103$ & $367$\\
 &  &  &  & \multicolumn{2}{r}{$19)\quad 555$} & $9995380734$ & $067$\\
 &  &  &  &  & \multicolumn{2}{r}{$21)\quad 58897127$} & $616$\\
 &  &  &  &  & \multicolumn{2}{r}{$23)\quad 624$} & $909$\\
\hline
$0{,}0032$ & $115$ & $2029549465$ & $7814333365$ & $0256662391$ & $3698056442$ & $0518941157$ & $199$\\
 &  & $55$ & $5818927202$ & $4654329166$ & $4095858262$ & $8039265137$ & $214$\\
 &  &  & $39$ & $8185264852$ & $8816890772$ & $3874585608$ & $970$\\
 &  &  &  & $32$ & $8725283647$ & $9582812482$ & $903$\\
 &  &  &  &  & $29$ & $2157651617$ & $582$\\
 &  &  &  &  &  & $27$ & $169$\\
\hline
 & $115$ & $2029549521$ & $3633260607$ & $3096256443$ & $5336089154$ & $4173256031$ & $037$\\
\hline
 & $0{,}0032573289$ & $9022801302$ & $9315960912$ & $0521172638$ & $4364820846$ & $9055374592$ & $833$\\
 &  & $7333952$ & $9297867230$ & $4217446911$ & $8763575410$ & $1779884257$ & $283$\\
 &  &  & $4586824$ & $3699812412$ & $1613608244$ & $6001073132$ & $347$\\
 &  &  &  & $3574849$ & $5298311253$ & $9031193655$ & $139$\\
 &  &  &  &  & $3077504$ & $4919929711$ & $962$\\
 &  &  &  &  &  & $2804625$ & $124$\\
\hline
 & $0{,}0032573289$ & $9030135255$ & $8618414966$ & $8442006812$ & $0043393260$ & $0790259974$ & $688$\\
 & $115$ & $2029549521$ & $3633260607$ & $3096256443$ & $5336089154$ & $4173256031$ & $037$\\
\hline
 & $0{,}0032573174$ & $7000585734$ & $4985154359$ & $5345750368$ & $4707304105$ & $6617003943$ & $651$\\
\end{longtable}\endgroup
\par\Needspace{14\baselineskip}
\pdfbookmark[1]{Tabula arcuum tangentibus primis datis respondentium}{orig-circuli-tabula-arcuum}
\begin{center}\small TABULA ARCUUM TANGENTIBUS PRIMIS DATIS RESPONDENTIUM\\
IN PARTIBUS RADII AD $110$ FIGURAS.\end{center}
\begingroup\fontsize{8.5}{11}\selectfont\setlength{\tabcolsep}{1.5pt}
\begin{longtable}{@{}r|rrrrrrrr@{}}
\hline
$2$ & $0{,}7853981633$ & $9744830961$ & $5660845819$ & $8757210492$ & $9234984377$ & $6455243736$ & $1480769541$ & \\
$5$ & $0{,}4636476090$ & $0080611621$ & $4256231461$ & $2144020285$ & $3705428612$ & $0263810933$ & $0887201978$ & $6$\\
$13$ & $0{,}5880026035$ & $4756755124$ & $5611080625$ & $0854276017$ & $0724605592$ & $4353726047$ & $2072$ & \\
$17$ & $0{,}2449786631$ & $2686415417$ & $2082481211$ &  &  &  &  & \\
$29$ & $0{,}3805063771$ & $1236486630$ & $3587916810$ & $4331044974$ & $0571365810$ & $0837576305$ & $623$ & \\
$37$ & $0{,}1651486774$ & $1462683827$ & $9128289643$ & $9435540983$ & $8$ &  &  & \\
\end{longtable}\endgroup

\clearpage
\SourceLeaf{511}%
\GaussNewcommand{\BookRunningTitle}{Zur Berechnung der gemeinen Logarithmen}
\pdfbookmark[0]{Zur Berechnung der gemeinen Logarithmen}{orig-gemeine-logarithmen}\hypertarget{orig-gemeine-logarithmen}{}\zlabel{orig-gemeine-logarithmen}
\begin{center}\Large ZUR BERECHNUNG DER GEMEINEN LOGARITHMEN.\end{center}
Man suche die Logarithmen von
\[
\begin{aligned}
\log\frac{1025}{*}&=a\\
\log\frac{1024^2}{*}&=b\\
\log\frac{81^2}{*}&=c\\
\log\frac{125^2}{*}&=d\\
\log\frac{99^2}{*}&=e
\end{aligned}
\]
($*$ zeigt einen um $1$ kleinern Nenner als Zähler an) so ist, wovon man sich leicht überzeugen kann:
\[
\log 2=\frac{14\frac34+\frac54a+2b-\frac34c-2d+e}{49}=f
\]
Noch kann man leicht herleiten
\[
\begin{aligned}
\log 41&=a+12f-2=g\\
\log 3&=\frac{1+c+4f+g}{8}
\end{aligned}
\]
$\log 11\pdot31$ und $\log\frac{11}{7}$ und also auch $\log 7\pdot31$\par\medskip\noindent\rule{.32\textwidth}{.3pt}

\par\SourceLeaf{512}%
\[
\begin{array}{c|}
\begin{array}{cc}\dfrac7{23\pdot73}&\dfrac{1680^2}{*}\end{array}\\[4pt]
\begin{array}{cc|}\dfrac{17}{23\pdot73}&\dfrac{136000}{*}\\[4pt]\dfrac{7\pdot73}{17}&\dfrac{511^2}{*}\end{array}\quad\text{aus diesen }\frac7{23}
\end{array}\quad\begin{gathered}\text{hieraus }73\\[3pt]\left[\text{und }\frac7{23},\ \frac7{17}\right]\end{gathered}
\]
\[
\begin{gathered}
\begin{array}{cc|}7\pdot7\pdot43&\dfrac{512001}{*}\\[4pt]17\pdot43&\dfrac{730^2}{*}\end{array}\quad
\frac{7\pdot7}{17}\ \text{hieraus und }\frac7{17}\left[\text{und }\frac7{23}\right]\\[3pt]
\text{wird }7,\ 17,\ 23,\ 43
\end{gathered}
\]\par\medskip\noindent\rule{.32\textwidth}{.3pt}
\begingroup\GaussNewcommand{\arraystretch}{2.15}
\begin{longtable}{@{}llrr@{}}
$a,$ & $\frac{81}{8}$ & $\frac{81}{80}$ & \\
$b,$ & $\frac{41}{4}$ & $\frac{6561}{6560}$ & \\
$c,$ & $2$ & $\frac{1025}{1024}$ & \\
$d,$ & $7$ & $\frac{2401}{2400}$ & \\
$e,$ & $29$ & $\frac{1681^2}{1680\pdot 1682}$ & \\
$f,$ & $43$ & $\frac{512001}{512000}$ & \\
$g,$ & $23\pdot 73$ & $\frac{1680^2}{1679\pdot 1681}$ & \\
$h,$ & $17$ & $\frac{136000}{135999}$ & \\
$i,$ & $73$ & $\frac{511^2}{510\pdot 512}$ &  $\frac{730^2}{729\pdot 731}$\\
$k,$ & $13$ & $\frac{729^2}{728\pdot 730}$ & \\
$l,$ & $19$ & $\frac{512^2}{511\pdot 513}$ & \\
$m,$ & $47$ & $\frac{2116^2}{2115\pdot 2117}$ & \\
$n,$ & $61$ & $\frac{2500^2}{2499\pdot 2501}$ & \\
$o,$ & $31$ & $\frac{17081^2}{17080\pdot 17082}$ & \\
$p,$ & $11$ & $\frac{1024^2}{1023\pdot 1025}$ &  $\frac{2001^2}{2000\pdot 2002}$\\
$q,$ & $71$ & $\frac{10935^2}{10934\pdot 10936}$ & \\
$r,$ & $53$ & $\frac{788800}{788799}$ & \\
$s,$ & $67$ & $\frac{274700}{274699}$ &  $\frac{3751^2}{*}$\\
$t,$ & $37$ & $\frac{1000000}{999999}$ &  $\frac{1331^2}{1330\pdot 1332}$\\
$u,$ & $59$ & $\frac{3481^2}{3480\pdot 3481}$ & \\
$v,$ & $89$ & $\frac{4095^2}{4094\pdot 4096}$ & \\
$w,$ & $83$ & $\frac{6889^2}{6888\pdot 6890}$ & \\
$x,$ & $79$ & $\frac{3879^2}{3880\pdot 3882}$ & \\
$y,$ & $97$ & $\frac{13871^2}{13870\pdot 13872}$ &  $\frac{46656^2}{46655\pdot 46657}$\\
\end{longtable}\endgroup
[Die Anwendung dieser Brüche zur Bestimmung der Logarithmen der nebenstehenden kleinen Primzahlen mit Hülfe der noch wachsenden Potenzen von $\frac1x$ fortschreitenden sehr rasch convergirenden Reihen für $\log\frac{x}{x-1}$ ergibt sich unmittelbar aus dem zu Anfang ausgeführten Beispiel.\par
Es lassen sich übrigens zur Bestimmung der Logarithmen der kleinsten Primzahlen $2$, $3$, $7$ noch vortheilhaftere Reihen aufstellen wenn man diese \textsc{Gauss}ischen Zahlen auf geeignete Weise mit den von \textsc{Huyghens} (\textsc{Hugenii}, Opera varia, Lugduni $1724$ pag. $457$) angegebenen verbindet:
\begingroup\GaussNewcommand{\arraystretch}{1.15}
\begin{longtable}{@{}rl@{}}
$2$ & $1000$\\
 & $1024=2^{10}$\\
$3$ & $32805=3^8\pdot 5$\\
 & $32768=2^{15}$\\
$7$ & $2400=100\pdot 2^3\pdot 3$\\
 & $2401=7^4$\\
$11$ & $9800=100\pdot 2\pdot 7^2$\\
 & $9801=3^4\pdot 11^2$\\
$13$ & $123200=100\pdot 2^4\pdot 7\pdot 11$\\
 & $123201=3^6\pdot 13$\\
$17$ & $2600=100\pdot 2\pdot 13$\\
 & $2601=3^2\pdot 17^2$\\
$19$ & $28899=3^2\pdot 13^2\pdot 19$\\
 & $28900=100\pdot 17^2$\\
$23$ & $25920=10\pdot 2^5\pdot 3^4$\\
 & $25921=7^2\pdot 23^2$\\
$29$ & $613088=2^5\pdot 7^2\pdot 17\pdot 23$\\
 & $613089=3^6\pdot 29^2$\\
\end{longtable}\endgroup

\par\SourceLeaf{513}%
\begingroup\GaussNewcommand{\arraystretch}{1.08}
\begin{longtable}{@{}rl@{}}
$31$ & $116280=10\pdot 2^{2}\pdot 3^{2}\pdot 17\pdot 19\pdot$\\
 & $116281=11^{2}\pdot 31$\\
$37$ & $165648=2^{4}\pdot 3\pdot 7\pdot 17\pdot 29$\\
 & $165649=11^{2}\pdot 37$\\
$41$ & $1413720=10\pdot 2^{2}\pdot 3^{3}\pdot 7\pdot 11\pdot 17$\\
 & $1413721=29^{2}\pdot 41^{2}$\\
$43$ & $978120=10\pdot 2^{2}\pdot 3^{2}\pdot 11\pdot 13\pdot 19$\\
 & $978121=23^{2}\pdot 43^{2}$\\
$47$ & $664848=2^{5}\pdot 3^{6}\pdot 7\pdot 13$\\
 & $664849=31^{2}\pdot 47^{2}$\\
$53$ & $3059000=100\pdot 7\pdot 19\pdot 23$\\
 & $3059001=3^{2}\pdot 11^{2}\pdot 53^{2}$\\
$59$ & $5851560=10\pdot 2^{2}\pdot 3\pdot 11^{2}\pdot 13\pdot 31$\\
 & $5851561=41^{2}\pdot 59^{2}$\\
$61$ & $3575880=10\pdot 2^{2}\pdot 3^{3}\pdot 7\pdot 11\pdot 43$\\
 & $3575881=31^{2}\pdot 61^{2}$\\
$67$ & $1620528=2^{4}\pdot 3\pdot 7^{2}\pdot 13$\\
 & $1620529=19^{2}\pdot 67^{2}$\\
$71$ & $2016399=3\pdot 7^{2}\pdot 11\pdot 29\pdot 43$\\
 & $2016400=100\pdot 2^{2}\pdot 71^{2}$\\
$73$ & $5116644=2^{2}\pdot 3^{2}\pdot 13^{2}\pdot 29^{2}$\\
 & $5116645=7\pdot 17\pdot 19\pdot 31\pdot 73$\\
$79$ & $5997600=100\pdot 2^{3}\pdot 3^{2}\pdot 7^{2}\pdot 17$\\
 & $5997601=31^{2}\pdot 79^{2}$\\
$83$ & $1164240=10\pdot 2^{3}\pdot 3^{3}\pdot 7^{2}\pdot 11$\\
 & $1164241=13^{2}\pdot 83^{2}$\\
$89$ & $2859480=10\pdot 2^{2}\pdot 3^{2}\pdot 13^{2}\pdot 47$\\
 & $2859481=19^{2}\pdot 89^{2}\pdot$\\
$97$ & $1138488=2^{3}\pdot 3\pdot 13\pdot 41\pdot 89$\\
 & $1138489=11^{2}\pdot 97^{2}$\\
\end{longtable}\endgroup
Zur Bestimmung der Logarithmen für alle die Primzahlen, welche kleiner als $200$ sind, kann man mit Vortheil die in den Tabellen für Cyklotechnie gefundenen Zerlegungen von $aa+1$, $a+2$, $..\,aa+81$ benutzen, wenn man sich auf diejenigen Zahlen $a$ beschränkt, welche selbst nur Primzahlen unter $200$ als Theiler enthalten. Die übrigen $a$ lassen sich dann zur Bestimmung der Logarithmen der darin vorkommenden grösseren Primtheiler verwerthen.]
\par\nobreak\smallskip\noindent\hfill\rule{.32\textwidth}{.3pt}\hfill\mbox{}\par

\clearpage\SourceLeaf{514}%
\GaussNewcommand{\BookRunningTitle}{Quadratorum myrias prima}
\pdfbookmark[0]{Quadratorum myrias prima}{orig-quadratorum-myrias-prima}\hypertarget{orig-quadratorum-myrias-prima}{}\zlabel{orig-quadratorum-myrias-prima}
\begin{center}\textbf{NACHLASS.\quad QUADRATORUM MYRIAS PRIMA.}\end{center}
\begingroup\fontsize{8.5}{10}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1}
\begin{longtable}{@{}r|r|r|r|r|r|r|r|r|r|r@{}}
\hline
 & $10$ & $20$ & $30$ & $40$ & $50$ & $60$ & $70$ & $80$ & $90$ & \\
\hline\endhead
$00$ & $1000$ & $4000$ & $9000$ & $16000$ & $25000$ & $36000$ & $49000$ & $64000$ & $81000$ & $000$\\
$1$ & $02$ & $04$ & $06$ & $08$ & $10$ & $12$ & $14$ & $16$ & $18$ & $001$\\
$2$ & $04$ & $08$ & $12$ & $16$ & $20$ & $24$ & $28$ & $32$ & $36$ & $004$\\
$3$ & $06$ & $12$ & $18$ & $24$ & $30$ & $36$ & $42$ & $48$ & $54$ & $009$\\
$4$ & $08$ & $16$ & $24$ & $32$ & $40$ & $48$ & $56$ & $64$ & $72$ & $016$\\
$5$ & $10$ & $20$ & $30$ & $40$ & $50$ & $60$ & $70$ & $80$ & $81090$ & $025$\\
$6$ & $12$ & $24$ & $36$ & $48$ & $60$ & $72$ & $84$ & $64096$ & $81108$ & $036$\\
$7$ & $14$ & $28$ & $42$ & $56$ & $70$ & $84$ & $49098$ & $64112$ & $26$ & $049$\\
$8$ & $16$ & $32$ & $48$ & $64$ & $80$ & $36096$ & $49112$ & $28$ & $44$ & $064$\\
$09$ & $18$ & $36$ & $54$ & $72$ & $25090$ & $36108$ & $26$ & $44$ & $62$ & $081$\\
$10$ & $20$ & $40$ & $60$ & $80$ & $25100$ & $20$ & $40$ & $60$ & $80$ & $100$\\
$1$ & $22$ & $44$ & $66$ & $88$ & $10$ & $32$ & $54$ & $76$ & $81198$ & $121$\\
$2$ & $24$ & $48$ & $72$ & $16096$ & $20$ & $44$ & $68$ & $64192$ & $81216$ & $144$\\
$3$ & $26$ & $52$ & $78$ & $16104$ & $30$ & $56$ & $82$ & $64208$ & $34$ & $169$\\
$4$ & $28$ & $56$ & $84$ & $12$ & $40$ & $68$ & $49196$ & $24$ & $52$ & $196$\\
$5$ & $30$ & $60$ & $90$ & $20$ & $50$ & $80$ & $49210$ & $40$ & $70$ & $225$\\
$6$ & $32$ & $64$ & $9096$ & $28$ & $60$ & $36192$ & $24$ & $56$ & $81288$ & $256$\\
$7$ & $34$ & $68$ & $9102$ & $36$ & $70$ & $36204$ & $38$ & $72$ & $81306$ & $289$\\
$8$ & $36$ & $72$ & $08$ & $44$ & $80$ & $16$ & $52$ & $64288$ & $24$ & $324$\\
$19$ & $38$ & $76$ & $14$ & $52$ & $25190$ & $28$ & $66$ & $64304$ & $42$ & $361$\\
$20$ & $40$ & $80$ & $20$ & $60$ & $25200$ & $40$ & $80$ & $20$ & $60$ & $400$\\
$1$ & $42$ & $84$ & $26$ & $68$ & $10$ & $52$ & $49294$ & $36$ & $78$ & $441$\\
$2$ & $44$ & $88$ & $32$ & $76$ & $20$ & $64$ & $49308$ & $52$ & $81396$ & $484$\\
$3$ & $46$ & $92$ & $38$ & $84$ & $30$ & $76$ & $22$ & $68$ & $81414$ & $529$\\
$4$ & $1048$ & $4096$ & $44$ & $16192$ & $40$ & $36288$ & $36$ & $64384$ & $32$ & $576$\\
$5$ & $50$ & $4100$ & $50$ & $16200$ & $50$ & $36300$ & $50$ & $64400$ & $50$ & $625$\\
$6$ & $52$ & $04$ & $56$ & $08$ & $60$ & $12$ & $64$ & $16$ & $68$ & $676$\\
$7$ & $54$ & $08$ & $62$ & $16$ & $70$ & $24$ & $78$ & $32$ & $81486$ & $729$\\
$8$ & $56$ & $12$ & $68$ & $24$ & $80$ & $36$ & $49392$ & $48$ & $81504$ & $784$\\
$29$ & $58$ & $16$ & $74$ & $32$ & $25290$ & $48$ & $49406$ & $64$ & $22$ & $841$\\
$30$ & $60$ & $20$ & $80$ & $40$ & $25300$ & $60$ & $20$ & $80$ & $40$ & $900$\\
$1$ & $62$ & $24$ & $86$ & $48$ & $10$ & $72$ & $34$ & $64496$ & $58$ & $961$\\
$2$ & $65$ & $29$ & $93$ & $57$ & $21$ & $85$ & $49$ & $64513$ & $77$ & $024$\\
$3$ & $67$ & $33$ & $9199$ & $65$ & $31$ & $36397$ & $63$ & $29$ & $81595$ & $089$\\
$4$ & $69$ & $37$ & $9205$ & $73$ & $41$ & $36409$ & $77$ & $45$ & $81613$ & $156$\\
$5$ & $71$ & $41$ & $11$ & $81$ & $51$ & $21$ & $49491$ & $61$ & $31$ & $225$\\
$6$ & $73$ & $45$ & $17$ & $89$ & $61$ & $33$ & $49505$ & $77$ & $49$ & $296$\\
$7$ & $75$ & $49$ & $23$ & $16297$ & $71$ & $45$ & $19$ & $64593$ & $67$ & $369$\\
$8$ & $77$ & $53$ & $29$ & $16305$ & $81$ & $57$ & $33$ & $64609$ & $81685$ & $444$\\
$39$ & $79$ & $57$ & $35$ & $13$ & $25391$ & $69$ & $47$ & $25$ & $81703$ & $521$\\
$40$ & $81$ & $61$ & $41$ & $21$ & $25401$ & $81$ & $61$ & $41$ & $21$ & $600$\\
$1$ & $83$ & $65$ & $47$ & $29$ & $11$ & $36493$ & $75$ & $57$ & $39$ & $681$\\
$2$ & $85$ & $69$ & $53$ & $37$ & $21$ & $36505$ & $49589$ & $73$ & $57$ & $764$\\
$3$ & $87$ & $73$ & $59$ & $45$ & $31$ & $17$ & $49603$ & $64689$ & $75$ & $849$\\
$4$ & $89$ & $77$ & $65$ & $53$ & $41$ & $29$ & $17$ & $64705$ & $81793$ & $936$\\
$5$ & $92$ & $82$ & $72$ & $62$ & $52$ & $42$ & $32$ & $22$ & $81812$ & $025$\\
$6$ & $94$ & $86$ & $78$ & $70$ & $62$ & $54$ & $46$ & $38$ & $30$ & $116$\\
$7$ & $96$ & $90$ & $84$ & $78$ & $72$ & $66$ & $60$ & $54$ & $48$ & $209$\\
$8$ & $1098$ & $94$ & $90$ & $86$ & $82$ & $78$ & $74$ & $70$ & $66$ & $304$\\
$94$ & $1100$ & $4198$ & $9296$ & $16394$ & $25492$ & $36590$ & $49688$ & $64786$ & $81884$ & $401$\\
\hline\end{longtable}\endgroup
\clearpage
\begingroup\fontsize{8.5}{10}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1}
\begin{longtable}{@{}r|r|r|r|r|r|r|r|r|r@{}}
\hline
$11$ & $21$ & $31$ & $41$ & $51$ & $61$ & $71$ & $81$ & $91$ & \\
\hline\endhead
$1210$ & $4410$ & $9610$ & $16810$ & $26010$ & $37210$ & $50410$ & $65610$ & $82810$ & $000$\\
$12$ & $14$ & $16$ & $18$ & $20$ & $22$ & $24$ & $26$ & $28$ & $201$\\
$14$ & $18$ & $22$ & $26$ & $30$ & $34$ & $38$ & $42$ & $46$ & $404$\\
$16$ & $22$ & $28$ & $34$ & $40$ & $46$ & $52$ & $58$ & $64$ & $609$\\
$18$ & $26$ & $34$ & $42$ & $50$ & $58$ & $66$ & $74$ & $82882$ & $816$\\
$21$ & $31$ & $41$ & $51$ & $61$ & $71$ & $81$ & $65691$ & $82901$ & $025$\\
$23$ & $35$ & $47$ & $59$ & $71$ & $83$ & $50495$ & $65707$ & $19$ & $236$\\
$25$ & $39$ & $53$ & $67$ & $81$ & $37295$ & $50509$ & $23$ & $37$ & $449$\\
$27$ & $43$ & $59$ & $75$ & $26091$ & $37307$ & $23$ & $39$ & $55$ & $664$\\
$29$ & $47$ & $65$ & $83$ & $26101$ & $19$ & $37$ & $55$ & $73$ & $881$\\
$32$ & $52$ & $72$ & $16892$ & $12$ & $32$ & $52$ & $72$ & $82992$ & $100$\\
$34$ & $56$ & $78$ & $16900$ & $22$ & $44$ & $66$ & $65788$ & $83010$ & $321$\\
$36$ & $60$ & $84$ & $08$ & $32$ & $56$ & $80$ & $65804$ & $28$ & $544$\\
$38$ & $64$ & $90$ & $16$ & $42$ & $68$ & $50594$ & $20$ & $46$ & $769$\\
$40$ & $68$ & $9696$ & $24$ & $52$ & $80$ & $50608$ & $36$ & $64$ & $996$\\
$43$ & $73$ & $9703$ & $33$ & $63$ & $37393$ & $23$ & $53$ & $83083$ & $225$\\
$45$ & $77$ & $09$ & $41$ & $73$ & $37405$ & $37$ & $69$ & $83101$ & $456$\\
$47$ & $81$ & $15$ & $49$ & $83$ & $17$ & $51$ & $65885$ & $19$ & $689$\\
$49$ & $85$ & $21$ & $57$ & $26193$ & $29$ & $65$ & $65901$ & $37$ & $924$\\
$52$ & $90$ & $28$ & $66$ & $26204$ & $42$ & $80$ & $18$ & $56$ & $161$\\
$1254$ & $94$ & $34$ & $74$ & $14$ & $54$ & $50694$ & $34$ & $74$ & $400$\\
$56$ & $4498$ & $40$ & $82$ & $24$ & $66$ & $50708$ & $50$ & $83192$ & $641$\\
$58$ & $4502$ & $46$ & $90$ & $34$ & $78$ & $22$ & $66$ & $83210$ & $884$\\
$61$ & $07$ & $53$ & $16999$ & $45$ & $37491$ & $37$ & $83$ & $29$ & $129$\\
$63$ & $11$ & $59$ & $17007$ & $55$ & $37503$ & $51$ & $65999$ & $47$ & $376$\\
$65$ & $15$ & $65$ & $15$ & $65$ & $15$ & $65$ & $66015$ & $65$ & $625$\\
$67$ & $19$ & $71$ & $23$ & $75$ & $27$ & $79$ & $31$ & $83283$ & $876$\\
$70$ & $24$ & $78$ & $32$ & $86$ & $40$ & $50794$ & $48$ & $83302$ & $129$\\
$72$ & $28$ & $84$ & $40$ & $26296$ & $52$ & $50808$ & $64$ & $20$ & $384$\\
$74$ & $32$ & $90$ & $48$ & $26306$ & $64$ & $22$ & $80$ & $38$ & $641$\\
$76$ & $36$ & $9796$ & $56$ & $16$ & $76$ & $36$ & $66096$ & $56$ & $900$\\
$79$ & $41$ & $9803$ & $65$ & $27$ & $37589$ & $51$ & $66113$ & $75$ & $161$\\
$81$ & $45$ & $09$ & $73$ & $37$ & $37601$ & $65$ & $29$ & $83393$ & $424$\\
$83$ & $49$ & $15$ & $81$ & $47$ & $13$ & $79$ & $45$ & $83411$ & $689$\\
$85$ & $53$ & $21$ & $89$ & $57$ & $25$ & $50893$ & $61$ & $29$ & $956$\\
$88$ & $58$ & $28$ & $17098$ & $68$ & $38$ & $50908$ & $78$ & $48$ & $225$\\
$90$ & $62$ & $34$ & $17106$ & $78$ & $50$ & $22$ & $66194$ & $66$ & $496$\\
$93$ & $66$ & $40$ & $14$ & $88$ & $62$ & $36$ & $66210$ & $83484$ & $769$\\
$95$ & $71$ & $47$ & $23$ & $26399$ & $75$ & $51$ & $27$ & $83503$ & $044$\\
$1297$ & $75$ & $53$ & $31$ & $26409$ & $87$ & $65$ & $43$ & $21$ & $321$\\
$1299$ & $79$ & $59$ & $39$ & $19$ & $37699$ & $79$ & $59$ & $39$ & $600$\\
$1301$ & $83$ & $65$ & $47$ & $29$ & $37711$ & $50993$ & $75$ & $57$ & $881$\\
$04$ & $88$ & $72$ & $56$ & $40$ & $24$ & $51008$ & $66292$ & $76$ & $164$\\
$06$ & $92$ & $78$ & $64$ & $50$ & $36$ & $22$ & $66308$ & $83594$ & $449$\\
$08$ & $4596$ & $84$ & $72$ & $60$ & $48$ & $36$ & $24$ & $83612$ & $736$\\
$11$ & $4601$ & $91$ & $81$ & $71$ & $61$ & $51$ & $41$ & $31$ & $025$\\
$13$ & $05$ & $9897$ & $89$ & $81$ & $73$ & $65$ & $57$ & $49$ & $316$\\
$15$ & $09$ & $9903$ & $17197$ & $26491$ & $85$ & $79$ & $73$ & $67$ & $609$\\
$17$ & $13$ & $09$ & $17205$ & $26501$ & $37797$ & $51093$ & $66389$ & $83685$ & $904$\\
$1320$ & $4618$ & $9916$ & $17214$ & $26512$ & $37810$ & $51108$ & $66406$ & $83704$ & $201$\\
\hline\end{longtable}\endgroup

\clearpage\SourceLeaf{515}
\begingroup\fontsize{8.5}{10}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1}
\begin{longtable}{@{}r|r|r|r|r|r|r|r|r|r|r@{}}
\hline
 & $10$ & $20$ & $30$ & $40$ & $50$ & $60$ & $70$ & $80$ & $90$ & \\
\hline\endhead
$50$ & $1102$ & $4202$ & $9302$ & $16402$ & $25502$ & $36602$ & $49702$ & $64802$ & $81902$ & $500$\\
$1$ & $04$ & $06$ & $08$ & $10$ & $12$ & $14$ & $16$ & $18$ & $20$ & $601$\\
$2$ & $06$ & $10$ & $14$ & $18$ & $22$ & $26$ & $30$ & $34$ & $38$ & $704$\\
$3$ & $08$ & $14$ & $20$ & $26$ & $32$ & $38$ & $44$ & $50$ & $56$ & $809$\\
$4$ & $10$ & $18$ & $26$ & $34$ & $42$ & $50$ & $58$ & $66$ & $74$ & $916$\\
$5$ & $13$ & $23$ & $33$ & $43$ & $53$ & $63$ & $73$ & $83$ & $81993$ & $025$\\
$6$ & $15$ & $27$ & $39$ & $51$ & $63$ & $75$ & $49787$ & $64899$ & $82011$ & $136$\\
$7$ & $17$ & $31$ & $45$ & $59$ & $73$ & $87$ & $49801$ & $64915$ & $29$ & $249$\\
$8$ & $19$ & $35$ & $51$ & $67$ & $83$ & $36699$ & $15$ & $31$ & $47$ & $364$\\
$59$ & $21$ & $39$ & $57$ & $75$ & $25593$ & $36711$ & $29$ & $47$ & $65$ & $481$\\
$60$ & $23$ & $43$ & $63$ & $83$ & $25603$ & $23$ & $43$ & $63$ & $82083$ & $600$\\
$1$ & $25$ & $47$ & $69$ & $91$ & $13$ & $35$ & $57$ & $79$ & $82101$ & $721$\\
$2$ & $27$ & $51$ & $75$ & $16499$ & $23$ & $47$ & $71$ & $64995$ & $19$ & $844$\\
$3$ & $29$ & $55$ & $81$ & $16507$ & $33$ & $59$ & $49885$ & $65011$ & $37$ & $969$\\
$4$ & $32$ & $60$ & $88$ & $16$ & $44$ & $72$ & $49900$ & $28$ & $56$ & $096$\\
$5$ & $34$ & $64$ & $9394$ & $24$ & $54$ & $84$ & $14$ & $44$ & $74$ & $225$\\
$6$ & $36$ & $68$ & $9400$ & $32$ & $64$ & $36796$ & $28$ & $60$ & $82192$ & $356$\\
$7$ & $38$ & $72$ & $06$ & $40$ & $74$ & $36808$ & $42$ & $76$ & $82210$ & $489$\\
$8$ & $40$ & $76$ & $12$ & $48$ & $84$ & $20$ & $56$ & $65092$ & $28$ & $624$\\
$69$ & $42$ & $80$ & $18$ & $56$ & $25694$ & $32$ & $70$ & $65108$ & $46$ & $761$\\
$70$ & $1144$ & $84$ & $24$ & $64$ & $25704$ & $44$ & $84$ & $24$ & $64$ & $900$\\
$1$ & $47$ & $89$ & $31$ & $73$ & $15$ & $57$ & $49999$ & $41$ & $82283$ & $041$\\
$2$ & $49$ & $93$ & $37$ & $81$ & $25$ & $69$ & $50013$ & $57$ & $82301$ & $184$\\
$3$ & $51$ & $4297$ & $43$ & $89$ & $35$ & $81$ & $27$ & $73$ & $19$ & $329$\\
$4$ & $53$ & $4301$ & $49$ & $16597$ & $45$ & $36893$ & $41$ & $65189$ & $37$ & $476$\\
$5$ & $55$ & $05$ & $55$ & $16605$ & $55$ & $36905$ & $55$ & $65205$ & $55$ & $625$\\
$6$ & $57$ & $09$ & $61$ & $13$ & $65$ & $17$ & $69$ & $21$ & $73$ & $776$\\
$7$ & $59$ & $13$ & $67$ & $21$ & $75$ & $29$ & $83$ & $37$ & $82391$ & $929$\\
$8$ & $62$ & $18$ & $74$ & $30$ & $86$ & $42$ & $50098$ & $53$ & $82409$ & $084$\\
$79$ & $64$ & $22$ & $80$ & $38$ & $25796$ & $54$ & $50112$ & $70$ & $28$ & $241$\\
$80$ & $66$ & $26$ & $86$ & $46$ & $25806$ & $66$ & $26$ & $65286$ & $46$ & $400$\\
$1$ & $68$ & $30$ & $92$ & $54$ & $16$ & $78$ & $40$ & $65302$ & $64$ & $561$\\
$2$ & $70$ & $34$ & $9498$ & $62$ & $26$ & $36990$ & $54$ & $18$ & $82482$ & $724$\\
$3$ & $72$ & $38$ & $9504$ & $70$ & $36$ & $37002$ & $68$ & $34$ & $82500$ & $889$\\
$4$ & $75$ & $43$ & $11$ & $79$ & $47$ & $15$ & $83$ & $51$ & $19$ & $056$\\
$5$ & $77$ & $47$ & $17$ & $87$ & $57$ & $27$ & $50197$ & $67$ & $37$ & $225$\\
$6$ & $79$ & $51$ & $23$ & $16695$ & $67$ & $39$ & $50211$ & $83$ & $55$ & $396$\\
$7$ & $81$ & $55$ & $29$ & $16703$ & $77$ & $51$ & $25$ & $65399$ & $73$ & $569$\\
$8$ & $83$ & $59$ & $35$ & $11$ & $87$ & $63$ & $39$ & $65415$ & $82591$ & $744$\\
$89$ & $85$ & $63$ & $41$ & $19$ & $25897$ & $75$ & $53$ & $31$ & $82609$ & $921$\\
$90$ & $88$ & $68$ & $48$ & $28$ & $25908$ & $37088$ & $68$ & $48$ & $28$ & $100$\\
$1$ & $90$ & $72$ & $54$ & $36$ & $18$ & $37100$ & $82$ & $64$ & $46$ & $281$\\
$2$ & $92$ & $76$ & $60$ & $44$ & $28$ & $12$ & $50296$ & $80$ & $64$ & $464$\\
$3$ & $94$ & $80$ & $66$ & $52$ & $38$ & $24$ & $50310$ & $65496$ & $82682$ & $649$\\
$4$ & $96$ & $84$ & $72$ & $60$ & $48$ & $36$ & $24$ & $65512$ & $82700$ & $836$\\
$5$ & $1199$ & $89$ & $79$ & $69$ & $59$ & $49$ & $39$ & $29$ & $19$ & $025$\\
$6$ & $1201$ & $93$ & $85$ & $77$ & $69$ & $61$ & $53$ & $45$ & $37$ & $216$\\
$7$ & $03$ & $4397$ & $91$ & $85$ & $79$ & $73$ & $67$ & $61$ & $55$ & $409$\\
$8$ & $05$ & $4401$ & $9597$ & $16793$ & $89$ & $85$ & $81$ & $77$ & $73$ & $604$\\
$9$ & $1207$ & $4405$ & $9603$ & $16801$ & $25999$ & $37197$ & $50395$ & $65693$ & $82791$ & $801$\\
\hline\end{longtable}\endgroup
\clearpage
\begingroup\fontsize{8.5}{10}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1}
\begin{longtable}{@{}r|r|r|r|r|r|r|r|r|r@{}}
\hline
$11$ & $21$ & $31$ & $41$ & $51$ & $61$ & $71$ & $81$ & $91$ & \\
\hline\endhead
$1322$ & $4622$ & $9922$ & $17222$ & $26522$ & $37822$ & $51122$ & $66422$ & $83722$ & $500$\\
$24$ & $26$ & $28$ & $30$ & $32$ & $34$ & $36$ & $38$ & $40$ & $801$\\
$27$ & $31$ & $35$ & $39$ & $43$ & $47$ & $51$ & $55$ & $59$ & $104$\\
$29$ & $35$ & $41$ & $47$ & $53$ & $59$ & $65$ & $71$ & $77$ & $409$\\
$31$ & $39$ & $47$ & $55$ & $63$ & $71$ & $79$ & $66487$ & $83795$ & $716$\\
$34$ & $44$ & $54$ & $64$ & $74$ & $84$ & $51194$ & $66504$ & $83814$ & $025$\\
$36$ & $48$ & $60$ & $72$ & $84$ & $37896$ & $51208$ & $20$ & $32$ & $336$\\
$38$ & $52$ & $66$ & $80$ & $26594$ & $37908$ & $22$ & $36$ & $50$ & $649$\\
$40$ & $56$ & $72$ & $88$ & $26604$ & $20$ & $36$ & $52$ & $68$ & $964$\\
$43$ & $61$ & $79$ & $17297$ & $15$ & $33$ & $51$ & $69$ & $83887$ & $281$\\
$45$ & $65$ & $85$ & $17305$ & $25$ & $45$ & $65$ & $66585$ & $83905$ & $600$\\
$47$ & $69$ & $91$ & $13$ & $35$ & $57$ & $79$ & $66601$ & $23$ & $921$\\
$50$ & $74$ & $9998$ & $22$ & $46$ & $70$ & $51294$ & $18$ & $42$ & $244$\\
$52$ & $78$ & $10004$ & $30$ & $56$ & $82$ & $51308$ & $34$ & $60$ & $569$\\
$54$ & $82$ & $10$ & $38$ & $66$ & $37994$ & $22$ & $50$ & $78$ & $896$\\
$57$ & $87$ & $17$ & $47$ & $77$ & $38007$ & $37$ & $67$ & $83997$ & $225$\\
$1359$ & $91$ & $23$ & $55$ & $87$ & $19$ & $51$ & $83$ & $84015$ & $556$\\
$1361$ & $4695$ & $29$ & $63$ & $26697$ & $31$ & $65$ & $66699$ &  & $889$\\
$64$ & $4700$ & $36$ & $72$ & $26708$ & $44$ & $80$ & $66716$ &  & $224$\\
$66$ & $04$ & $42$ & $80$ & $18$ & $56$ & $51394$ & $32$ &  & $561$\\
$68$ & $08$ & $48$ & $88$ & $28$ & $68$ & $51408$ &  &  & $900$\\
$71$ & $13$ & $55$ & $17397$ & $39$ & $81$ & $23$ &  &  & $241$\\
$73$ & $17$ & $61$ & $17405$ & $49$ & $38093$ & $37$ &  &  & $584$\\
$75$ & $21$ & $67$ & $13$ & $59$ & $38105$ & $51$ &  &  & $929$\\
$78$ & $26$ & $74$ & $22$ & $70$ & $18$ & $66$ &  &  & $276$\\
$80$ & $30$ & $80$ & $30$ & $80$ & $30$ & $80$ &  &  & $625$\\
$82$ & $34$ & $86$ & $38$ & $26790$ & $42$ & $51494$ &  &  & $976$\\
$85$ & $39$ & $93$ & $47$ & $26801$ & $55$ & $51509$ &  &  & $329$\\
$87$ & $43$ & $10099$ & $55$ & $11$ & $67$ & $23$ &  &  & $684$\\
$90$ & $48$ & $10106$ & $64$ & $22$ & $80$ & $38$ &  &  & $041$\\
$92$ & $52$ & $12$ & $72$ & $32$ & $38192$ & $52$ &  &  & $400$\\
$94$ & $56$ & $18$ & $80$ & $42$ & $38204$ & $66$ &  &  & $761$\\
$97$ & $61$ & $25$ & $89$ & $53$ & $17$ & $81$ &  &  & $124$\\
$1399$ & $65$ & $31$ & $17497$ & $63$ & $29$ & $51595$ &  &  & $489$\\
$1401$ & $69$ & $37$ & $17505$ & $73$ & $41$ & $51609$ &  &  & $856$\\
$04$ & $74$ & $44$ & $14$ & $84$ & $54$ & $24$ &  &  & $225$\\
$06$ & $78$ & $50$ & $22$ & $26894$ & $66$ & $38$ &  &  & $596$\\
$08$ & $82$ & $56$ & $30$ & $26904$ & $78$ & $52$ &  &  & $969$\\
$11$ & $87$ & $63$ & $39$ & $15$ & $38291$ & $67$ &  &  & $344$\\
$13$ & $91$ & $69$ & $47$ & $25$ & $38303$ & $81$ &  &  & $721$\\
$16$ & $4796$ & $76$ & $56$ & $36$ & $16$ & $51696$ &  &  & $100$\\
$18$ & $4800$ & $82$ & $64$ & $46$ & $28$ & $51710$ &  &  & $481$\\
$20$ & $04$ & $88$ & $72$ & $56$ & $40$ & $24$ &  &  & $864$\\
$23$ & $09$ & $10195$ & $81$ & $67$ & $53$ & $39$ &  &  & $249$\\
$25$ & $13$ & $10201$ & $89$ & $77$ & $65$ & $53$ &  &  & $636$\\
$28$ & $18$ & $08$ & $17598$ & $88$ & $78$ & $68$ &  &  & $025$\\
$30$ & $22$ & $14$ & $17606$ & $26998$ & $38390$ & $82$ &  &  & $416$\\
$32$ & $26$ & $20$ & $14$ & $27008$ & $38402$ & $51796$ &  &  & $809$\\
$35$ & $31$ & $27$ & $23$ & $19$ & $15$ & $51811$ &  &  & $204$\\
$1437$ & $4835$ & $10233$ & $17631$ & $27029$ & $38427$ & $51825$ &  &  & $601$\\
\hline\end{longtable}\endgroup

\clearpage\SourceLeaf{516}
\GaussNewcommand{\BookRunningTitle}{Indices der Primzahlen im höhern Zahlenreiche}
\pdfbookmark[0]{Indices der Primzahlen im höhern Zahlenreiche}{orig-indices-primes-higher}\hypertarget{orig-indices-primes-higher}{}\zlabel{orig-indices-primes-higher}
\begin{center}\textbf{NACHLASS\quad INDICES DER PRIMZAHLEN IM HÖHERN ZAHLENREICHE.}\end{center}
\begingroup\fontsize{8.5}{10}\selectfont\setlength{\tabcolsep}{1.1pt}\GaussNewcommand{\arraystretch}{1}
\begin{longtable}{@{}r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r@{}}
\hline
 & \rotatebox{90}{$-1+2i$} & \rotatebox{90}{$-1-2i$} & \rotatebox{90}{$-3$} & \rotatebox{90}{$3+2i$} & \rotatebox{90}{$3-2i$} & \rotatebox{90}{$1+4i$} & \rotatebox{90}{$1-4i$} & \rotatebox{90}{$-5+2i$} & \rotatebox{90}{$-5-2i$} & \rotatebox{90}{$-1+6i$} & \rotatebox{90}{$-1-6i$} & \rotatebox{90}{$5+4i$} & \rotatebox{90}{$5-4i$} & \rotatebox{90}{$-7$} & \rotatebox{90}{$7+2i$} & \rotatebox{90}{$7-2i$} & \rotatebox{90}{$-5+6i$} & \rotatebox{90}{$-5-6i$} & \rotatebox{90}{$-3+8i$} & \rotatebox{90}{$-3-8i$} & \rotatebox{90}{$5+8i$} & \rotatebox{90}{$5-8i$} & \rotatebox{90}{$9+4i$} & \rotatebox{90}{$9-4i$}\\
\hline
 & \rotatebox{90}{$i$} & \rotatebox{90}{$i$} & \rotatebox{90}{$1-i$} & \rotatebox{90}{$-1-i$} & \rotatebox{90}{$+1-i$} & \rotatebox{90}{$+1-2i$} & \rotatebox{90}{$+1-2i$} & \rotatebox{90}{$+1+i$} & \rotatebox{90}{$-1+i$} & \rotatebox{90}{$+1+i$} & \rotatebox{90}{$-1+i$} & \rotatebox{90}{$+2-i$} & \rotatebox{90}{$+1-2i$} & \rotatebox{90}{$+1-2i$} & \rotatebox{90}{$-1+i$} & \rotatebox{90}{$1+i$} & \rotatebox{90}{$1-i$} & \rotatebox{90}{$-1-i$} & \rotatebox{90}{$1+i$} & \rotatebox{90}{$-1-i$} & \rotatebox{90}{$1-i$} & \rotatebox{90}{$1-i$} & \rotatebox{90}{$1+i$} & \rotatebox{90}{$1+4i$}\\
\hline\endhead
$i$ & $1$ & $1$ & $2$ & $3$ & $3$ & $4$ & $4$ & $7$ & $7$ & $9$ & $9$ & $10$ & $10$ & $12$ & $13$ & $13$ & $15$ & $15$ & $18$ & $18$ & $22$ & $22$ & $24$ & $24$\\
$1+i$ & $2$ & $3$ & $3$ & $7$ & $4$ & $7$ & $5$ & $1$ & $22$ & $1$ & $28$ & $32$ & $2$ & $46$ & $40$ & $1$ & $16$ & $31$ & $1$ & $37$ & $23$ & $23$ & $1$ & $7$\\
$1-i$ & $1$ & $2$ & $1$ & $4$ & $1$ & $3$ & $1$ & $22$ & $15$ & $28$ & $19$ & $22$ & $32$ & $34$ & $27$ & $40$ & $1$ & $16$ & $55$ & $19$ & $1$ & $1$ & $73$ & $79$\\
$-1+2i$ & $\ast$ & $3$ & $7$ & $4$ & $5$ & $9$ & $2$ & $18$ & $12$ & $13$ & $6$ & $27$ & $21$ & $25$ & $19$ & $10$ & $35$ & $9$ & $68$ & $65$ & $10$ & $40$ & $20$ & $63$\\
$-1-2i$ & $1$ & $\ast$ & $5$ & $11$ & $4$ & $14$ & $15$ & $12$ & $18$ & $6$ & $31$ & $31$ & $17$ & $31$ & $10$ & $45$ & $39$ & $5$ & $11$ & $68$ & $40$ & $54$ & $81$ & $44$\\
$-3$ & $3$ & $1$ & $\ast$ & $2$ & $2$ & $3$ & $5$ & $17$ & $3$ & $16$ & $16$ & $25$ & $35$ & $16$ & $21$ & $47$ & $12$ & $12$ & $6$ & $42$ & $51$ & $29$ & $14$ & $50$\\
$3+2i$ & $2$ & $1$ & $6$ & $\ast$ & $1$ & $13$ & $9$ & $13$ & $23$ & $14$ & $35$ & $26$ & $33$ & $3$ & $4$ & $44$ & $28$ & $52$ & $9$ & $44$ & $79$ & $38$ & $36$ & $23$\\
$3-2i$ & $3$ & $2$ & $2$ & $7$ & $\ast$ & $15$ & $11$ & $9$ & $27$ & $17$ & $14$ & $3$ & $6$ & $21$ & $44$ & $4$ & $52$ & $28$ & $44$ & $27$ & $82$ & $57$ & $89$ & $60$\\
$1+4i$ & $1$ & $2$ & $3$ & $9$ & $7$ & $\ast$ & $6$ & $15$ & $20$ & $21$ & $2$ & $8$ & $9$ & $29$ & $22$ & $24$ & $38$ & $11$ & $23$ & $52$ & $27$ & $81$ & $78$ & $1$\\
$1-4i$ & $2$ & $3$ & $1$ & $1$ & $3$ & $10$ & $\ast$ & $20$ & $1$ & $2$ & $3$ & $19$ & $8$ & $11$ & $24$ & $22$ & $41$ & $38$ & $52$ & $5$ & $15$ & $5$ & $79$ & $18$\\
$-5+2i$ & $0$ & $2$ & $1$ & $3$ & $11$ & $11$ & $12$ & $\ast$ & $25$ & $5$ & $28$ & $29$ & $24$ & $30$ & $51$ & $41$ & $19$ & $36$ & $71$ & $66$ & $8$ & $75$ & $91$ & $58$\\
$-5-2i$ & $2$ & $0$ & $3$ & $5$ & $9$ & $4$ & $13$ & $11$ & $\ast$ & $28$ & $23$ & $24$ & $39$ & $18$ & $15$ & $25$ & $36$ & $49$ & $30$ & $53$ & $53$ & $8$ & $70$ & $85$\\
$-1+6i$ & $3$ & $0$ & $4$ & $8$ & $3$ & $5$ & $10$ & $19$ & $22$ & $\ast$ & $29$ & $33$ & $5$ & $22$ & $27$ & $33$ & $34$ & $59$ & $39$ & $67$ & $65$ & $12$ & $39$ & $32$\\
$-1-6i$ & $0$ & $1$ & $4$ & $9$ & $8$ & $6$ & $3$ & $22$ & $5$ & $11$ & $\ast$ & $15$ & $3$ & $10$ & $7$ & $1$ & $29$ & $34$ & $49$ & $21$ & $12$ & $87$ & $32$ & $9$\\
$5+4i$ & $3$ & $3$ & $5$ & $6$ & $11$ & $4$ & $3$ & $5$ & $16$ & $25$ & $15$ & $\ast$ & $32$ & $9$ & $16$ & $9$ & $46$ & $32$ & $69$ & $13$ & $26$ & $55$ & $4$ & $43$\\
$5-4i$ & $1$ & $1$ & $7$ & $5$ & $6$ & $5$ & $12$ & $16$ & $19$ & $33$ & $7$ & $32$ & $\ast$ & $15$ & $35$ & $16$ & $32$ & $46$ & $31$ & $15$ & $33$ & $70$ & $37$ & $28$\\
$-7$ & $1$ & $3$ & $4$ & $7$ & $1$ & $1$ & $7$ & $10$ & $10$ & $10$ & $10$ & $1$ & $11$ & $\ast$ & $28$ & $28$ & $23$ & $53$ & $51$ & $33$ & $83$ & $61$ & $11$ & $5$\\
$7+2i$ & $1$ & $0$ & $1$ & $10$ & $12$ & $2$ & $8$ & $21$ & $9$ & $1$ & $25$ & $36$ & $7$ & $44$ & $\ast$ & $43$ & $55$ & $26$ & $37$ & $10$ & $87$ & $85$ & $27$ & $89$\\
$7-2i$ & $0$ & $3$ & $3$ & $2$ & $10$ & $8$ & $14$ & $23$ & $7$ & $7$ & $19$ & $37$ & $36$ & $20$ & $17$ & $\ast$ & $26$ & $25$ & $46$ & $55$ & $19$ & $65$ & $23$ & $21$\\
$-5+6i$ & $1$ & $1$ & $0$ & $6$ & $10$ & $10$ & $1$ & $25$ & $6$ & $4$ & $27$ & $2$ & $4$ & $43$ & $37$ & $8$ & $\ast$ & $31$ & $21$ & $43$ & $85$ & $2$ & $45$ & $29$\\
$-5-6i$ & $3$ & $3$ & $0$ & $10$ & $6$ & $7$ & $6$ & $6$ & $11$ & $9$ & $4$ & $4$ & $22$ & $13$ & $8$ & $11$ & $1$ & $\ast$ & $25$ & $39$ & $46$ & $19$ & $83$ & $3$\\
$-3+8i$ & $0$ & $3$ & $6$ & $5$ & $4$ & $15$ & $18$ & $7$ & $26$ & $3$ & $33$ & $9$ & $31$ & $23$ & $1$ & $6$ & $33$ & $13$ & $\ast$ & $26$ & $28$ & $24$ & $73$ & $13$\\
$-3-8i$ & $1$ & $0$ & $2$ & $4$ & $11$ & $8$ & $19$ & $26$ & $21$ & $15$ & $21$ & $21$ & $19$ & $17$ & $6$ & $27$ & $43$ & $3$ & $62$ & $\ast$ & $24$ & $28$ & $67$ & $7$\\
$5+8i$ & $2$ & $0$ & $7$ & $7$ & $10$ & $11$ & $15$ & $4$ & $5$ & $9$ & $8$ & $38$ & $13$ & $19$ & $39$ & $7$ & $25$ & $2$ & $24$ & $56$ & $\ast$ & $30$ & $77$ & $79$\\
$5-8i$ & $0$ & $2$ & $5$ & $10$ & $1$ & $9$ & $13$ & $19$ & $4$ & $8$ & $27$ & $23$ & $18$ & $37$ & $33$ & $13$ & $2$ & $55$ & $56$ & $24$ & $74$ & $\ast$ & $1$ & $35$\\
$9+4i$ & $0$ & $1$ & $2$ & $8$ & $5$ & $14$ & $7$ & $11$ & $14$ & $35$ & $4$ & $28$ & $25$ & $39$ & $3$ & $39$ & $21$ & $7$ & $1$ & $11$ & $49$ & $1$ & $\ast$ & $90$\\
$9\quad4i$ & $3$ & $0$ & $6$ & $11$ & $8$ & $1$ & $2$ & $14$ & $25$ & $4$ & $17$ & $35$ & $28$ & $33$ & $13$ & $29$ & $37$ & $51$ & $65$ & $19$ & $23$ & $71$ & $6$ & $\ast$\\
$-1+10i$ & $2$ & $2$ & $5$ & $2$ & $0$ & $7$ & $7$ & $16$ & $17$ & $31$ & $17$ & $21$ & $10$ & $5$ & $46$ & $35$ & $50$ & $45$ & $39$ & $34$ & $57$ & $42$ & $10$ & $54$\\
$-1-10i$ & $2$ & $2$ & $7$ & $0$ & $2$ & $1$ & $1$ & $3$ & $16$ & $35$ & $13$ & $30$ & $31$ & $35$ & $9$ & $46$ & $15$ & $50$ & $70$ & $21$ & $86$ & $79$ & $42$ & $22$\\
$3+10i$ & $1$ & $3$ & $2$ & $0$ & $9$ & $6$ & $5$ & $14$ & $24$ & $23$ & $24$ & $17$ & $18$ & $38$ & $49$ & $50$ & $54$ & $56$ & $14$ & $2$ & $69$ & $51$ & $65$ & $31$\\
$3-10i$ & $1$ & $3$ & $6$ & $3$ & $0$ & $3$ & $10$ & $24$ & $14$ & $24$ & $5$ & $38$ & $27$ & $26$ & $50$ & $23$ & $56$ & $54$ & $38$ & $50$ & $29$ & $3$ & $49$ & $47$\\
$-7+8i$ & $3$ & $2$ & $7$ & $1$ & $9$ & $14$ & $9$ & $22$ & $9$ & $7$ & $22$ & $7$ & $15$ & $12$ & $5$ & $23$ & $48$ & $6$ & $4$ & $47$ & $11$ & $68$ & $58$ & $82$\\
$-7-8i$ & $2$ & $1$ & $5$ & $3$ & $7$ & $15$ & $2$ & $23$ & $22$ & $22$ & $25$ & $5$ & $37$ & $36$ & $49$ & $31$ & $6$ & $48$ & $29$ & $4$ & $68$ & $77$ & $46$ & $70$\\
$-11$ & $2$ & $2$ & $0$ & $11$ & $5$ & $5$ & $3$ & $1$ & $15$ & $24$ & $24$ & $37$ & $7$ & $40$ & $12$ & $12$ & $15$ & $45$ & $61$ & $7$ & $16$ & $16$ & $94$ & $34$\\
$-11+4i$ & $0$ & $1$ & $3$ & $4$ & $3$ & $7$ & $15$ & $14$ & $27$ & $29$ & $13$ & $36$ & $29$ & $26$ & $32$ & $21$ & $57$ & $29$ & $54$ & $30$ & $41$ & $18$ & $9$ & $38$\\
$-11-4i$ & $3$ & $0$ & $1$ & $9$ & $4$ & $9$ & $1$ & $13$ & $14$ & $31$ & $11$ & $39$ & $36$ & $38$ & $47$ & $32$ & $59$ & $27$ & $66$ & $18$ & $62$ & $63$ & $26$ & $39$\\
$7+10i$ & $3$ & $1$ & $3$ & $3$ & $4$ & $12$ & $0$ & $3$ & $1$ & $26$ & $10$ & $23$ & $20$ & $4$ & $6$ & $12$ & $44$ & $22$ & $29$ & $31$ & $47$ & $14$ & $12$ & $75$\\
$7-10i$ & $3$ & $1$ & $1$ & $4$ & $9$ & $0$ & $4$ & $15$ & $17$ & $10$ & $26$ & $20$ & $13$ & $28$ & $12$ & $6$ & $22$ & $44$ & $13$ & $47$ & $58$ & $25$ & $69$ & $84$\\
$11+6i$ & $2$ & $3$ & $4$ & $11$ & $7$ & $0$ & $12$ & $17$ & $4$ & $20$ & $12$ & $7$ & $14$ & $17$ & $18$ & $49$ & $8$ & $29$ & $43$ & $18$ & $13$ & $11$ & $75$ & $20$\\
$11-6i$ & $1$ & $2$ & $4$ & $1$ & $5$ & $4$ & $0$ & $4$ & $3$ & $12$ & $20$ & $34$ & $37$ & $23$ & $23$ & $18$ & $59$ & $8$ & $54$ & $25$ & $77$ & $35$ & $44$ & $69$\\
$-23+2i$ & $1$ & $0$ & $7$ & $2$ & $8$ & $15$ & $4$ & $27$ & $1$ & $20$ & $18$ & $18$ & $32$ & $7$ & $33$ & $36$ & $24$ & $7$ & $26$ & $28$ & $72$ & $66$ & $38$ & $77$\\
$-23-2i$ & $0$ & $3$ & $5$ & $8$ & $2$ & $12$ & $9$ & $15$ & $13$ & $18$ & $20$ & $32$ & $38$ & $1$ & $36$ & $7$ & $37$ & $24$ & $28$ & $62$ & $22$ & $72$ & $35$ & $26$\\
$-9+20i$ & $0$ & $0$ & $2$ & $11$ & $1$ & $3$ & $6$ & $8$ & $16$ & $19$ & $3$ & $20$ & $37$ & $15$ & $42$ & $37$ & $5$ & $42$ & $53$ & $59$ & $39$ & $56$ & $61$ & $16$\\
$-9-10i$ & $0$ & $0$ & $6$ & $7$ & $5$ & $10$ & $5$ & $16$ & $8$ & $21$ & $1$ & $7$ & $20$ & $9$ & $11$ & $42$ & $42$ & $35$ & $41$ & $71$ & $56$ & $17$ & $16$ & $19$\\
$-7+12i$ & $2$ & $1$ & $4$ & $0$ & $11$ & $9$ & $4$ & $12$ & $13$ & $1$ & $14$ & $11$ & $22$ & $20$ & $30$ & $5$ & $42$ & $19$ & $59$ & $50$ & $81$ & $64$ & $87$ & $87$\\
\hline\end{longtable}\endgroup

\clearpage\SourceLeaf{517}
\GaussNewcommand{\BookRunningTitle}{Hülfstafel bei Auflösung der unbestimmten Gleichung}
\pdfbookmark[0]{Hülfstafel bei Auflösung der unbestimmten Gleichung}{orig-hulfstafel-ausschliessung}\hypertarget{orig-hulfstafel-ausschliessung}{}\zlabel{orig-hulfstafel-ausschliessung}
\begin{center}
\textbf{HÜLFSTAFEL}\\[.7em]
BEI AUFLÖSUNG DER UNBESTIMMTEN GLEICHUNG
\[
A=fxx+gyy
\]
VERMITTELST DER AUSSCHLIESSUNGSMETHODE.
\end{center}
\BookRule{.18\textwidth}
Es wird vorausgesetzt, dass man zum Excludens eine Primzahl $p$ gewählt habe, durch welche keine der Zahlen $A$, $f$, $g$ theilbar ist. Auch beschränkt sich die Tafel auf die zwei Fälle, da der Werth des Ausdrucks $\frac{A}{f}(\mathrm{mod}.p)$ entweder ein bestimmter quadratischer Rest (allemal $1$), oder ein bestimmter quadratischer Nichtrest des Modulus $p$ ist. Endlich hat man sich begnügt, die Tafel nur für den Fall einzurichten, wo $fg$ ein quadratischer Rest von $p$ ist, und den entgegengesetzten ganz übergangen. Der sechste Abschnitt der \textit{Disquisitiones Arithmeticae} gibt hinlängliche Belehrung, wie man das, was die Tafel nicht unmittelbar enthält, leicht aus derselben ableiten könne.
\par\medskip\textit{Beispiele.} Es sei die aufzulösende Gleichung $21680143=xx+78yy$
\par\medskip\noindent 1) Excludens $=5$\hfill $fg=\mathrm{N},\quad \frac{A}{f}\equiv3\equiv2\pdot2^2$
\par\noindent Ex tabula $1,4$ pro $fg=R$ adeoque $0,2,3$ pro $fg=\mathrm{N}$,
et pro cas upr. $0,1,4$ sive excl. $5n\pm2$
\par\medskip\noindent 2) Excludens $=7$\hfill $fg=R,\quad \frac{A}{f}\equiv2\equiv1,3^2$
\par\noindent Ex tabula $0,1,2,5,6$ Pro casu praes. $0,3,6,1,4$ et excl. $7n\pm2$
\par\medskip\noindent 3) Excludens $=11$\hfill $fg=R,\quad \frac{A}{f}\equiv1$
\par\noindent habentur itaque $0,1,3,5,6,8,10$ excl. $11n\pm2,4$
\par\medskip\noindent 4) Excludens $=17$\hfill $fg=\mathrm{N},\quad \frac{A}{f}\equiv9\equiv1\pdot3^1$
\[
\begin{gathered}
0\pdot1\pdot3\pdot4\pdot6\\
0\pdot3\pdot8\pdot5\pdot1\\
0,2,3,4,6,7\\
\text{Excludens}\quad\pm1,5,8
\end{gathered}
\]

\clearpage\SourceLeaf{518}
\begingroup\fontsize{9.5}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.10}
\begin{longtable}{r|c|p{262pt}}
\hline
$p$ & \shortstack{Werth von\\$\dfrac{A}{f}(\mathrm{mod}.p)$} & Zahlen denen positiv oder negativ genommen $x$ nach dem Modulus $p$ congruent sein muss.\\\hline
\endfirsthead
$p$ & \shortstack{Werth von\\$\dfrac{A}{f}(\mathrm{mod}.p)$} & Zahlen denen positiv oder negativ genommen $x$ nach dem Modulus $p$ congruent sein muss.\\\hline
\endhead
$3$ & $1$ & $0,1$\\
 & $2$ & $1$\\
$5$ & $1$ & $0,1$\\
 & $2$ & $1$\\
$7$ & $1$ & $0,1,2$\\
 & $6$ & $2,3$\\
$11$ & $1$ & $0,1,3,5$\\
 & $10$ & $1,3,4$\\
$13$ & $1$ & $0,1,2,6$\\
 & $2$ & $1,4,5$\\
$17$ & $1$ & $0,1,3,4,6$\\
 & $3$ & $1,2,4,6$\\
$19$ & $1$ & $0,1,2,3,4,7$\\
 & $18$ & $1,3,6,7,8$\\
$23$ & $1$ & $0,1,4,8,9,10,11$\\
 & $22$ & $1,2,3,4,6,8$\\
$29$ & $1$ & $0,1,5,6,8,9,11,13$\\
 & $2$ & $1,3,5,6,8,13,14$\\
$31$ & $1$ & $0,1,2,4,5,7,10,11,13$\\
 & $30$ & $4,5,6,8,11,12,13,14$\\
$37$ & $1$ & $0,1,2,7,8,10,11,14,16,18$\\
 & $2$ & $1,3,6,7,8,14,15,17,18$\\
$41$ & $1$ & $0,1\pdot 3,9,12,13,14,16,17,18,19$\\
 & $3$ & $1,2,6,7,8,9,11,12,13,17$\\
$43$ & $1$ & $0,1,2,3,7,8,9,11,13,17,18,20$\\
 & $42$ & $1,2,5,6,7,8,9,16,17,19,21$\\
$47$ & $1$ & $0,1,4,6,9,10,11,16,18,19,20,22,23$\\
 & $46$ & $2,3,5,9,13,15,16,18,19,21,22,23$\\
$53$ & $1$ & $0,1,4,5,8,10,12,13,14,16,19,20,21,22$\\
 & $2$ & $1,3,7,8,11,12,15,16,18,21,24,25,26$\\
$59$ & $1$ & $0,1,3,5,10,11,13,14,15,17,19,22,23,24,25,29$\\
 & $58$ & $1,3,6$\\
\end{longtable}\endgroup
\clearpage
\begingroup\fontsize{8.3}{9.2}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.00}
\begin{longtable}{r|r|r|p{113pt}|p{29pt}|p{120pt}}
\hline
\shortstack{Exclu-\\dens\\$p$} & $\dfrac{A}{f}$ & $\dfrac{f}{A}$ & \multicolumn{3}{c}{$fg\,R\,p$}\\\cline{4-6}
& & & \multicolumn{2}{c|}{Admittuntur} & Excluduntur\\\hline
\endfirsthead
\shortstack{Exclu-\\dens\\$p$} & $\dfrac{A}{f}$ & $\dfrac{f}{A}$ & \multicolumn{3}{c}{$fg\,R\,p$}\\\cline{4-6}
& & & \multicolumn{2}{c|}{Admittuntur} & Excluduntur\\\hline
\endhead
$3$ & $1$ & $1$ & $0$ & $1\pdot 2$ & \\
 & $2$ & $2$ & $1\pdot 2$ &  & $0$\\
$5$ & $1$ & $1$ & $0$ & $1\pdot 4$ & $2\pdot 3$\\
 & $2$ & $3$ & $1\pdot 4$ &  & $0\pdot 2\pdot 3$\\
 & $3$ & $2$ & $2\pdot 3$ &  & $0\pdot 1\pdot 4$\\
 & $4$ & $4$ & $0$ & $2\pdot 3$ & $1\pdot 4$\\
$7$ & $1$ & $1$ & $0\pdot 2\pdot 5$ & $1\pdot 6$ & $3\pdot 4$\\
 & $2$ & $4$ & $0\pdot 1\pdot 6$ & $3\pdot 4$ & $2\pdot 5$\\
 & $3$ & $5$ & $1\pdot 3\pdot 4\pdot 6$ &  & $0\pdot 2\pdot 5$\\
 & $4$ & $2$ & $0\pdot 3\pdot 4$ & $2\pdot 5$ & $1\pdot 6$\\
 & $5$ & $3$ & $1\pdot 2\pdot 5\pdot 6$ &  & $0\pdot 3\pdot 4$\\
 & $6$ & $6$ & $2\pdot 3\pdot 4\pdot 5$ &  & $0\pdot 1\pdot 6$\\
$11$ & $1$ & $1$ & $0\pdot 3\pdot 5\pdot 6\pdot 8$ & $1\pdot 10$ & $2\pdot 4\pdot 7\pdot 9$\\
 & $2$ & $6$ & $1\pdot 2\pdot 3\pdot 8\pdot 9\pdot 10$ &  & $0\pdot 4\pdot 5\pdot 6\pdot 7$\\
 & $3$ & $4$ & $0\pdot 3\pdot 4\pdot 7\pdot 8$ & $5\pdot 6$ & $1\pdot 2\pdot 9\pdot 10$\\
 & $4$ & $3$ & $0\pdot 1\pdot 5\pdot 6\pdot 10$ & $2\pdot 9$ & $3\pdot 4\pdot 7\pdot 8$\\
 & $5$ & $9$ & $0\pdot 1\pdot 2\pdot 9\pdot 10$ & $4\pdot 7$ & $3\pdot 5\pdot 6\pdot 8$\\
 & $6$ & $2$ & $1\pdot 4\pdot 5\pdot 6\pdot 7\pdot 10$ &  & $0\pdot 2\pdot 3\pdot 8\pdot 9$\\
 & $7$ & $8$ & $2\pdot 3\pdot 5\pdot 6\pdot 8\pdot 9$ &  & $0\pdot 1\pdot 4\pdot 7\pdot 10$\\
 & $8$ & $7$ & $2\pdot 4\pdot 5\pdot 6\pdot 7\pdot 9$ &  & $0\pdot 1\pdot 3\pdot 8\pdot 10$\\
 & $9$ & $5$ & $0\pdot 2\pdot 4\pdot 7\pdot 9$ & $3\pdot 8$ & $1\pdot 5\pdot 6\pdot 10$\\
 & $10$ & $10$ & $1\pdot 3\pdot 4\pdot 7\pdot 8\pdot 10$ &  & $0\pdot 2\pdot 5\pdot 6\pdot 9$\\
$13$ & $1$ & $1$ & $0\pdot 2\pdot 6\pdot 7\pdot 11$ & $1\pdot 12$ & $3\pdot 4\pdot 5\pdot 8\pdot 9\pdot 10$\\
 & $2$ & $7$ & $1\pdot 4\pdot 5\pdot 8\pdot 9\pdot 12$ &  & $0\pdot 2\pdot 3\pdot 6\pdot 7\pdot 10\pdot 11$\\
 & $3$ & $9$ & $0\pdot 2\pdot 5\pdot 8\pdot 11$ & $4\pdot 9$ & $1\pdot 3\pdot 6\pdot 7\pdot 10\pdot 12$\\
 & $4$ & $10$ & $0\pdot 1\pdot 4\pdot 9\pdot 12$ & $2\pdot 11$ & $3\pdot 5\pdot 6\pdot 7\pdot 8\pdot 10$\\
 & $5$ & $8$ & $1\pdot 2\pdot 3\pdot 10\pdot 11\pdot 12$ &  & $0\pdot 4\pdot 5\pdot 6\pdot 7\pdot 8\pdot 9$\\
 & $6$ & $11$ & $3\pdot 4\pdot 6\pdot 7\pdot 9\pdot 10$ &  & $0\pdot 1\pdot 2\pdot 5\pdot 8\pdot 11\pdot 12$\\
 & $7$ & $2$ & $2\pdot 4\pdot 6\pdot 7\pdot 9\pdot 11$ &  & $0\pdot 1\pdot 3\pdot 5\pdot 8\pdot 10\pdot 12$\\
 & $8$ & $5$ & $2\pdot 3\pdot 5\pdot 8\pdot 10\pdot 11$ &  & $0\pdot 1\pdot 4\pdot 6\pdot 7\pdot 9\pdot 12$\\
 & $9$ & $3$ & $0\pdot 5\pdot 6\pdot 7\pdot 8$ & $3\pdot 10$ & $1\pdot 2\pdot 4\pdot 9\pdot 11\pdot 12$\\
 & $10$ & $4$ & $0\pdot 1\pdot 3\pdot 10\pdot 12$ & $6\pdot 7$ & $2\pdot 4\pdot 5\pdot 8\pdot 9\pdot 11$\\
 & $11$ & $6$ & $1\pdot 5\pdot 6\pdot 7\pdot 8\pdot 12$ &  & $0\pdot 2\pdot 3\pdot 4\pdot 9\pdot 10\pdot 11$\\
 & $12$ & $12$ & $0\pdot 3\pdot 4\pdot 9\pdot 10$ & $5\pdot 8$ & $1\pdot 2\pdot 6\pdot 7\pdot 11\pdot 12$\\
$17$ & $1$ & $1$ & $0\pdot 3\pdot 4\pdot 6\pdot 11\pdot 13\pdot 14$ & $1\pdot 16$ & $2\pdot 5\pdot 7\pdot 8\pdot 9\pdot 10\pdot 12\pdot 15$\\
 & $2$ & $9$ & $0\pdot 1\pdot 2\pdot 7\pdot 10\pdot 15\pdot 16$ & $6\pdot 11$ & $3\pdot 4\pdot 5\pdot 8\pdot 9\pdot 12\pdot 13\pdot 14$\\
 & $3$ & $6$ & $1\pdot 2\pdot 4\pdot 6\pdot 11\pdot 13\pdot 15\pdot 16$ &  & $0\pdot 3\pdot 5\pdot 7\pdot 8\pdot 9\pdot 10\pdot 12\pdot 14$\\
 & $4$ & $13$ & $0\pdot 5\pdot 6\pdot 8\pdot 9\pdot 11\pdot 12$ & $2\pdot 15$ & $1\pdot 3\pdot 4\pdot 7\pdot 10\pdot 13\pdot 14\pdot 16$\\
 & $5$ & $7$ & $1\pdot 2\pdot 3\pdot 8\pdot 9\pdot 14\,15\pdot 16$ &  & $0\pdot 4\pdot 5\pdot 6\pdot 7\pdot 10\pdot 11\pdot 12\pdot 13$\\
 & $6\pdot $ & $3$ & $2\pdot 5\pdot 6\pdot 7\pdot 10\pdot 11\pdot 12\pdot 15$ &  & $0\pdot 1\pdot 3\pdot 4\pdot 8\pdot 9\pdot 13\pdot 14\pdot 16$\\
 & $7$ & $5$ & $3\pdot 4\pdot 5\pdot 7\pdot 10\pdot 12\pdot 13\pdot 14$ &  & $0\pdot 1\pdot 2\pdot 6\pdot 8\pdot 9\pdot 11\pdot 15\pdot 16$\\
 & $8$ & $15$ & $0\pdot 2\pdot 3\pdot 4\pdot 13\pdot 14\pdot 15$ & $5\pdot 12$ & $1\pdot 6\pdot 7\pdot 8\pdot 9\pdot 10\pdot 11\pdot 16$\\
 & $9$ & $2$ & $0\pdot 1\pdot 5\pdot 8\,9\pdot 12\pdot 16$ & $3\pdot 14$ & $2\pdot 4\pdot 6\pdot 7\pdot 10\pdot 11\pdot 13\pdot 15$\\
 & $10$ & $12$ & $1\pdot 3\pdot 5\pdot 6\pdot 11\pdot 12\pdot 14\pdot 16$ &  & $0\pdot 2\pdot 4\pdot 7\pdot 8\pdot 9\pdot 10\pdot 13\pdot 15$\\
 & $11$ & $14$ & $3\pdot 6\pdot 7\pdot 8\pdot 9\pdot 10\pdot 11\pdot 14$ &  & $0\pdot 1\pdot 2\pdot 4\pdot 5\pdot 12\pdot 13\pdot 15\pdot 16$\\
 & $12$ & $10$ & $2\pdot 4\pdot 5\pdot 8\pdot 9\pdot 12\pdot 13\pdot 15$ &  & $0\pdot 1\pdot 3\pdot 6\pdot 7\pdot 10\pdot 11\pdot 14\pdot 16$\\
 & $13$ & $4$ & $0\pdot 2\pdot 3\pdot 7\pdot 10\pdot 14\pdot 15$ & $8\pdot 9$ & $1\pdot 4\pdot 5\pdot 6\pdot 11\pdot 12\pdot 13\pdot 16$\\
 & $14$ & $11$ & $1\pdot 4\pdot 7\pdot 8\pdot 9\pdot 10\pdot 13\pdot 16$ &  & $0\pdot 2\pdot 3\pdot 5\pdot 6\pdot 11\pdot 12\pdot 14\pdot 15$\\
 & $15$ & $8$ & $0\pdot 4\pdot 6\pdot 8\pdot 9\pdot 11\pdot 13$ & $\pdot 7\pdot 10$ & $1\pdot 2\pdot 3\pdot 5\pdot 12\pdot 14\pdot 15\pdot 16$\\
 & $16$ & $16$ & $0\pdot 1\pdot 5\pdot 7\pdot 10\pdot 12\pdot 16$ & $4\pdot 13$ & $2\pdot 3\pdot 6\pdot 8\pdot 9\pdot 11\pdot 14\pdot 15$\\
\hline
$p$ & $\dfrac{A}{f}$ & $\dfrac{f}{A}$ & Excluduntur & & Admittuntur\\\cline{4-4}\cline{6-6}
& & & \multicolumn{3}{c}{$fg\,N\,p$}\\
\end{longtable}\endgroup

\clearpage\SourceLeaf{519}
\GaussNewcommand{\BookRunningTitle}{Hülfstafel zur Auflösung der Gleichung}
\begin{center}\small
\textbf{NACHLASS. HÜLFSTAFEL ZUR AUFLÖSUNG DER GLEICHUNG}\\[.4em]
$A=fxx+gyy.$
\end{center}
\begingroup\fontsize{8.7}{10.4}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.00}
\begin{longtable}{r|r|r|p{125pt}|p{28pt}|p{125pt}}
\hline
\shortstack{Exclu-\\dens\\$p$} & $\dfrac{A}{f}$ & $\dfrac{f}{A}$ & \multicolumn{3}{c}{$fg\,R\,p$}\\\cline{4-6}
& & & \multicolumn{2}{c|}{Admittuntur} & Excluduntur\\\hline
\endfirsthead
\shortstack{Exclu-\\dens\\$p$} & $\dfrac{A}{f}$ & $\dfrac{f}{A}$ & \multicolumn{3}{c}{$fg\,R\,p$}\\\cline{4-6}
& & & \multicolumn{2}{c|}{Admittuntur} & Excluduntur\\\hline
\endhead
$19$ & $1$ & $1$ & $0\mspace{8mu}2\pdot 3\pdot 4\pdot 7\pdot 12\pdot 15\pdot 16\pdot 17$ & $1\pdot 18$ & $5\pdot 6\pdot 8\mspace{8mu}9\pdot 10\pdot 11\pdot 13\pdot 14$\\
 & $2$ & $10$ & $1\pdot 2\pdot 4\pdot 6\pdot 9\pdot 10\pdot 13\pdot 15\pdot 17\pdot 18$ &  & $0\pdot 3\pdot 5\pdot 7\pdot 8\pdot 11\pdot 12\pdot 14\pdot 16$\\
 & $3$ & $13$ & $4\pdot 5\pdot 6\pdot 7\pdot 9\pdot 10\pdot 12\pdot 13\pdot 14\pdot 15$ &  & $0\pdot 1\pdot 2\pdot 3\pdot 8\pdot 11\pdot 16\pdot 17\pdot 18$\\
 & $4$ & $5$ & $0\pdot 4\pdot 5\pdot 6\pdot 8\pdot 11\pdot 13\pdot 14\pdot 15$ & $2\pdot 17$ & $1\pdot 3\pdot 7\pdot 9\pdot 10\pdot 12\pdot 16\pdot 18$\\
 & $5$ & $4$ & $0\pdot 1\pdot 2\pdot 6\pdot 8\pdot 11\pdot 13\pdot 17\pdot 18$ & $9\pdot 10$ & $3\mspace{8mu}4\pdot 5\pdot 7\pdot 12\pdot 14\pdot 15\pdot 16$\\
 & $6$ & $16$ & $0\pdot 1\pdot 3\pdot 4\pdot 9\pdot 10\pdot 15\pdot 16\pdot 18$ & $5\pdot 14$ & $2\mspace{8mu}6\pdot 7\pdot 8\pdot 11\pdot 12\pdot 13\pdot 17$\\
 & $7$ & $11$ & $0\pdot 1\pdot 3\pdot 5\pdot 6\pdot 13\pdot 14\pdot 16\pdot 18$ & $8\pdot 11$ & $2\pdot 4\pdot 7\pdot 9\pdot 10\pdot 12\pdot 13\pdot 15$\\
 & $8$ & $12$ & $1\pdot 2\pdot 4\pdot 7\pdot 8\pdot 11\pdot 12\pdot 15\pdot 17\pdot 18$ &  & $0\pdot 3\pdot 5\pdot 6\mspace{8mu}9\pdot 10\pdot 13\mspace{8mu}14\pdot 16$\\
 & $9$ & $17$ & $0\pdot 2\pdot 6\pdot 7\pdot 9\pdot 10\pdot 12\pdot 13\pdot 17$ & $3\pdot 16$ & $1\pdot 4\pdot 5\pdot 8\pdot 11\pdot 14\pdot 15\pdot 18$\\
 & $10$ & $2$ & $1\pdot 2\pdot 3\pdot 5\pdot 9\pdot 10\pdot 14\pdot 16\pdot 17\pdot 18$ &  & $0\pdot 4\pdot 6\pdot 7\pdot 8\pdot 11\pdot 12\pdot 13\pdot 15$\\
 & $11$ & $7$ & $0\pdot 2\mspace{8mu}5\pdot 8\pdot 9\pdot 10\pdot 11\pdot 14\pdot 17$ & $7\pdot 12$ & $1\pdot 3\pdot 4\mspace{8mu}6\pdot 13\pdot 15\pdot 16\pdot 18$\\
 & $12$ & $8$ & $1\mathbin{\raisebox{.4ex}{.}} 5\pdot 7\pdot 8\pdot 9\pdot 10\pdot 11\pdot 12\pdot 14\pdot 18$ &  & $0\pdot 2\pdot 3\pdot 4\pdot 6\pdot 13\pdot 15\pdot 16\pdot 17$\\
 & $13$ & $3$ & $2\pdot 3\pdot 4\pdot 5\pdot 8\pdot 11\pdot 14\pdot 15\pdot 16\pdot 17$ &  & $0\pdot 1\pdot 6\pdot 7\pdot 9\pdot 10\pdot 12\pdot 13\pdot 18$\\
 & $14$ & $15$ & $3\pdot 4\pdot 6\pdot 8\pdot 9\pdot 10\pdot 11\pdot 13\pdot 15\pdot 16$ &  & $0\pdot 1\pdot 2\mspace{8mu}5\pdot 7\pdot 12\pdot 14\pdot 17\pdot 18$\\
 & $15$ & $14$ & $2\pdot 3\pdot 5\pdot 6\pdot 7\pdot 12\pdot 13\pdot 14\pdot 16\pdot 17$ &  & $0\pdot 1\pdot 4\pdot 8\pdot 9\pdot 10\pdot 11\pdot 15\pdot 18$\\
 & $16$ & $6$ & $0\pdot 3\pdot 7\pdot 8\pdot 9\pdot 10\pdot 11\pdot 12\pdot 16$ & $4\pdot 15$ & $1\pdot 2\pdot 5\pdot 6\pdot 13\pdot 14\pdot 17\pdot 18$\\
 & $17$ & $9$ & $0\pdot 1\pdot 4\pdot 5\pdot 6\pdot 13\pdot 14\pdot 15\pdot 18$ & $6\pdot 13$ & $2\pdot 3\pdot 8\pdot 9\pdot 10\pdot 11\pdot 16\pdot 17$\\
 & $18$ & $18$ & $1\pdot 3\pdot 6\pdot 7\pdot 8\pdot 11\pdot 12\pdot 13\pdot 16\pdot 18$ &  & $0\pdot 2\pdot 4\pdot 5\pdot 9\pdot 10\pdot 14\pdot 15\pdot 17$\\
$23$ & $1$ & $1$ & $0\pdot 4\pdot 8\pdot 9\pdot 10\pdot 11\pdot 12\pdot 13\pdot 14\pdot 15\pdot 19$ & $1\pdot 22$ & $2\pdot 3\pdot 5\pdot 6\pdot 7\pdot 16\pdot 17\pdot 18\pdot 20\pdot 21$\\
 & $2$ & $12$ & $0\pdot 1\pdot 3\pdot 4\pdot 6\mspace{8mu}9\pdot 14\pdot 17\pdot 19\pdot 20\pdot 22$ & $5\pdot 18$ & $2\pdot 7\pdot 8\pdot 10\pdot 11\pdot 12\pdot 13\pdot 15\pdot 16\pdot 21$\\
 & $3$ & $8$ & $0\pdot 1\pdot 5\pdot 6\pdot 8\pdot 10\pdot 13\pdot 15\pdot 17\pdot 18\pdot 22$ & $7\pdot 16$ & $2\pdot 3\pdot 4\pdot 9\pdot 11\pdot 12\pdot 14\pdot 19\pdot 20\pdot 21$\\
 & $4$ & $6$ & $0\pdot 1\pdot 3\pdot 5\pdot 7\pdot 8\pdot 15\pdot 16\pdot 18\pdot 20\pdot 22$ & $2\pdot 21$ & $4\pdot 6\pdot 9\pdot 10\pdot 11\pdot 12\pdot 13\pdot 14\pdot 17\pdot 19$\\
 & $5$ & $14$ & $1\pdot 2\pdot 4\pdot 5\pdot 7\pdot 9\pdot 14\pdot 16\pdot 18\pdot 19\pdot 21\pdot 22$ &  & $0\pdot 3\pdot 6\pdot 8\pdot 10\pdot 11\pdot 12\pdot 13\pdot 15\pdot 17\pdot 20$\\
 & $6$ & $4$ & $0\pdot 2\pdot 4\pdot 5\pdot 6\pdot 7\pdot 16\pdot 17\pdot 18\pdot 19\pdot 21$ & $11\pdot 12$ & $1\pdot 3\pdot 8\pdot 9\pdot 10\pdot 13\pdot 14\pdot 15\pdot 20\pdot 22$\\
 & $7$ & $10$ & $1\pdot 2\pdot 7\pdot 8\pdot 9\pdot 11\mspace{8mu}12\pdot 14\pdot 15\pdot 16\pdot 21\pdot 22$ &  & $0\pdot 3\mspace{8mu}4\pdot 5\pdot 6\pdot 10\pdot 13\pdot 17\pdot 18\pdot 19\pdot 20$\\
 & $8$ & $3$ & $0\pdot 2\pdot 5\pdot 6\pdot 8\pdot 11\pdot 12\pdot 15\mspace{8mu}17\pdot 18\pdot 21$ & $10\pdot 13$ & $1\pdot 3\pdot 4\pdot 7\pdot 9\pdot 14\pdot 16\pdot 19\pdot 20\pdot 22$\\
 & $9$ & $18$ & $0\pdot 1\pdot 4\mspace{8mu}7\pdot 10\pdot 11\pdot 12\pdot 13\pdot 16\pdot 19\pdot 22$ & $3\pdot 20$ & $2\pdot 5\pdot 6\pdot 8\pdot 9\pdot 14\pdot 15\pdot 17\pdot 18\pdot 21$\\
 & $10$ & $7$ & $1\pdot 2\pdot 3\pdot 5\pdot 10\pdot 11\pdot 12\pdot 13\pdot 18\pdot 20\pdot 21\pdot 22$ &  & $0\pdot 4\pdot 6\pdot 7\pdot 8\pdot 9\pdot 14\pdot 15\pdot 16\pdot 17\pdot 19$\\
 & $11$ & $21$ & $3\pdot 4\pdot 5\pdot 7\pdot 8\pdot 10\mspace{8mu}13\pdot 15\pdot 16\pdot 18\pdot 19\pdot 20$ &  & $0\pdot 1\pdot 2\pdot 6\pdot 9\pdot 11\pdot 12\pdot 14\pdot 17\pdot 21\pdot 22$\\
 & $12$ & $2$ & $0\pdot 2\pdot 3\pdot 7\pdot 10\pdot 11\pdot 12\pdot 13\pdot 16\pdot 20\pdot 21$ & $9\pdot 14$ & $1\pdot 4\pdot 5\pdot 6\pdot 8\pdot 15\pdot 17\pdot 18\pdot 19\pdot 22$\\
 & $13$ & $16$ & $0\pdot 1\pdot 2\pdot 3\pdot 8\pdot 9\pdot 14\pdot 15\pdot 20\pdot 21\pdot 22$ & $6\pdot 17$ & $4\pdot 5\pdot 7\pdot 10\pdot 11\pdot 12\pdot 13\pdot 16\pdot 18\pdot 19$\\
 & $14$ & $5$ & $1\pdot 5\pdot 6\pdot 9\pdot 10\mspace{8mu}11\pdot 12\pdot 13\mspace{8mu}14\pdot 17\pdot 18\pdot 22$ &  & $0\pdot 2\pdot 3\pdot 4\pdot 7\pdot 8\pdot 15\pdot 16\pdot 19\pdot 20\pdot 21$\\
 & $15$ & $20$ & $3\pdot 5\pdot 6\pdot 7\pdot 9\pdot 11\pdot 12\pdot 14\pdot 16\pdot 17\pdot 18\pdot 20$ &  & $0\pdot 1\pdot 2\pdot 4\pdot 8\pdot 10\pdot 13\mspace{8mu}15\pdot 19\pdot 21\pdot 22$\\
 & $16$ & $13$ & $0\pdot 2\pdot 6\pdot 7\pdot 9\pdot 10\pdot 13\pdot 14\pdot 16\pdot 17\mspace{8mu}21$ & $4\pdot 19$ & $1\pdot 3\pdot 5\pdot 8\pdot 11\pdot 12\pdot 15\pdot 18\pdot 20\pdot 22$\\
 & $17$ & $19$ & $1\pdot 2\pdot 3\pdot 4\pdot 6\pdot 10\pdot 13\pdot 17\pdot 19\pdot 20\pdot 21\pdot 22$ &  & $0\pdot 5\pdot 7\pdot 8\pdot 9\pdot 11\pdot 12\pdot 14\pdot 15\pdot 16\pdot 18$\\
 & $18$ & $9$ & $0\pdot 3\pdot 4\pdot 5\pdot 9\pdot 11\pdot 12\pdot 14\pdot 18\pdot 19\pdot 20$ & $8\pdot 15$ & $1\pdot 2\pdot 6\pdot 7\pdot 10\pdot 13\pdot 16\pdot 17\pdot 21\pdot 22$\\
 & $19$ & $17$ & $1\pdot 4\pdot 6\pdot 7\pdot 8\pdot 11\pdot 12\pdot 15\pdot 16\pdot 17\pdot 19\pdot 22$ &  & $0\pdot 2\pdot 3\pdot 5\pdot 9\pdot 10\pdot 13\pdot 14\pdot 18\pdot 20\pdot 21$\\
 & $20$ & $15$ & $2\pdot 4\pdot 5\pdot 8\pdot 9\pdot 10\pdot 13\pdot 14\pdot 15\pdot 18\mspace{8mu}19\pdot 21$ &  & $0\pdot 1\pdot 3\pdot 6\pdot 7\pdot 11\pdot 12\pdot 16\pdot 17\pdot 20\pdot 22$\\
 & $21$ & $11$ & $3\pdot 6\pdot 7\pdot 8\pdot 9\pdot 10\pdot 13\pdot 14\pdot 15\pdot 16\pdot 17\pdot 20$ &  & $0\pdot 1\pdot 2\pdot 4\pdot 5\pdot 11\pdot 12\pdot 18\pdot 19\pdot 21\pdot 22$\\
 & $22$ & $22$ & $2\pdot 3\pdot 4\pdot 6\mspace{8mu}8\pdot 11\pdot 12\pdot 15\pdot 17\pdot 19\pdot 20\pdot 21$ &  & $0\pdot 1\pdot 5\pdot 7\pdot 9\pdot 10\pdot 13\pdot 14\pdot 16\pdot 18\pdot 22$\\*
\hline
$p$ & $\dfrac{A}{f}$ & $\dfrac{f}{A}$ & Excluduntur & & Admittuntur\\*\cline{4-4}\cline{6-6}
& & & \multicolumn{3}{c}{$fg\,N\,p$}\\
\end{longtable}\endgroup

\clearpage\SourceLeaf{520}
\GaussNewcommand{\BookRunningTitle}{Sectio octava.}
\pdfbookmark[0]{Sectio octava. Quarundam disquisitionum ad circuli sectionem pertinentium uberior consideratio.}{orig-sectio-octava}\hypertarget{orig-sectio-octava}{}\zlabel{orig-sectio-octava}
\begin{center}
\textbf{SECTIO OCTAVA.}\\[1em]
QUARUNDAM DISQUISITIONUM AD CIRCULI SECTIONEM PERTINENTIUM UBERIOR CONSIDERATIO.
\end{center}
\BookRule{.18\textwidth}
\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{367.}{orig-sectio-octava-art-367}\centerline{\textbf{367.}}\nobreak\smallskip
Quae in posteriore Sectionis septimae parte inde ab art $355$ tradidimus, gravia utique specimina exhibent de magna theoriae sectionis circuli fertilitate, nec non de nexu miro, qui hanc disciplinam cum variis disquisitionibus \textit{arithmeticis} iungit. Illic vero, spatii temporisque angustia nimis coarctati, leviter tantum huncce campum stringere potuimus, qui quo ulterius in eo progredimur, eo largiore messe conatus nostros remuneratur. Propositum itaque nobis est, unam alteramve quaestionum ibi inceptarum hic denuo resumere copiosiusque pertractare: certoque lectores non sine magna admiratione plurium problematum arithmeticorum, quae toto hinc coelo dissita esse quisque expectavisset, solutionem huic fundamento inniti videbunt.
\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{368.}{orig-sectio-octava-art-368}\centerline{\textbf{368.}}\nobreak\smallskip
Argumentum fertilissimum suppeditat disquisitio in art. $356$ inchoata, ubi complexu radicum aequationis $x^n-1=0$ (unitate exclusa) in duas classes discerpto, aggregatum in utraque classe definire docuimus, quae scilicet prodierunt $=-\frac12+\frac12\surd n$ et $-\frac12-\frac12\surd n$ pro casu ubi $n$ est formae $4n+1$, aut $=-\frac12+\frac12\surd -n$ et $-\frac12-\frac12\surd -n$ pro casu ubi $n$ est formae $4n+3$. Attamen illic non solum limitationem ad casum ubi $n$ est \textit{numerus primus} nobis \SourceLeaf{521}imposueramus, sed etiam, quod multo adhuc gravioris erat momenti, \textit{signum} quantitatis radicalis indefinitum reliquimus, seu potius hanc determinationem paucis addigitatam demonstratione solida fulcire negleximus. Hos itaque defectus ante omnia supplere oportebit.
\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{369.}{orig-sectio-octava-art-369}\centerline{\textbf{.369.}}\nobreak\smallskip
Jam sit itaque $n$ numerus integer positivus quicunque, $R$ radix aequationis $x^n-1\pdot=0$ talis, cuius nulla potestas inferior quam $n^{\mathrm{ta}}$ unitati aequalis fiat (V. art. $359$, II.), designemusque per $[\lambda]$, ut in Sect. VII potestatem $R^\lambda$, ita ut $[0]=1$, $[1]$, $[2]$, $[3]\dotsfour[n-1]$ omnes radices aequationis $x^n-1=0$ exhibeant. Porro denotemus aggregatum
\[
{}[0]+[1]+[4]+[9]+\dotsfour+[(n-1)^2]\quad\text{per }\Sigma[\mathfrak{Q}]
\]
et generalius
\[
{}[0]+[\lambda]+[4\lambda]+[9\lambda]\dotsfour+[\lambda(n-1)^2]\quad\text{per }\Sigma[\mathfrak{Q}\lambda]
\]
ita ut $\mathfrak{Q}$ indefinite quadrata numerorum $0,1,2,3\dotsfour n-1$ indicet. Patet igitur, sicut generaliter est $[\lambda]=[\mu]$, si $\lambda$, $\mu$ sunt integri quicunque (positivi seu negativi) secundum $n$ congrui, ita etiam fore $\Sigma[\mathfrak{Q}\lambda]=\Sigma[\mathfrak{Q}\mu]$, si $\lambda\equiv\mu$. His ita praeparatis habemus sequens.
\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{370.}{orig-sectio-octava-art-370}\centerline{\textbf{370.}}\nobreak\smallskip
\textsc{Problema.} \textit{Productum e duobus aggregatis $\Sigma[\mathfrak{Q}]$ et $\Sigma[-\mathfrak{Q}]$ assignare.}
\par\noindent\textit{Solutio.} Quum sit $nn\equiv0$, $(n+1)^2\equiv1$, $(n+2)^2\equiv4$ etc. $(\mathrm{mod}.n)$, facile patet fieri $\Sigma[\mathfrak{Q}]$
\[
\begin{aligned}
&=[1]+[4]+[9]+[16]\dotsfive+[nn]\\
&=[4]+[9]+[16]+[25]\dotsfive+[(n+1)]^2\\
&=[9]+[16]+[25]+[36]\dotsfive+[(n+2)^2]
\end{aligned}
\]
\centerline{etc.\quad aut generaliter}
\[
{}=[kk]+[(k+1)^2]+[(k+2)^2]+[(k+3)^2]\dotsfour+[(n+k-1)^2]
\]
Hinc $[-kk]\times\Sigma[\mathfrak{Q}]$
\[
{}=[0]+[2k+1]+[4k+4]+[6k+9]\dotsfive+[(n-1)^2+2(n-1)k]
\]

\SourceLeaf{522}Hinc evolvitur $\Sigma[-\mathfrak{Q}]\times\Sigma[\mathfrak{Q}]$ in
\[
\begin{aligned}
&-[0]+[1]+[4]+[9]\dotsfive+[(n-1)^2]\\
&+[0]+[3]+[8]+[15]\dotsfive+[nn-1]\\
&+[0]+[5]+[12]+[21]\dotsfive+[nn+2n-3]\\
&+[0]+[7]+[16]+[27]\dotsfive+[nn+4n-5]\\
&+\text{etc.}\\
&+[0]+[2n-1]+[4n]+[6n+3]\dotsfive+[3nn-6n+3]
\end{aligned}
\]
Quas partes \textit{verticaliter} summando prodit
\[
\begin{aligned}
&n[0]+[1]\times\frac{1-[2n]}{1-[2]}+[4]\frac{1-[4n]}{1-[4]}+[9]\frac{1-[6n]}{1-[6]}\\
&\qquad+\text{etc.}+[(n-1)^2]\times\frac{1-[2nn-2n]}{1-[2n-2]}
\end{aligned}
\]
in qua expressione omnes partes praeter primam evanescunt, quoties $n$ est impar; tunc enim omnes $1-[2n]$, $1-[4n]$, $1-[6n]$ etc. fiunt $=0$, nullus vero denominatorum $1-[2]$, $1-[4]$, $1-[6]$, $1-[8]$ etc. usque ad $1-[2n-2]$. Quando vero $n$ est par, etiam inter denominatores unus est $=0$ puta $1-[n]$, cui respondet terminus $[\frac14nn]\times\frac{1-[nn]}{1-[n]}$; summa partium autem ex quibus hic ortus est fit $=n[\frac14nn]$. Hic denuo duo casus sunt distinguendi. Quando $n$ est pariter par, fit $\frac14nn\equiv0\, (\mathrm{mod}.n)$ adeoque $[\frac14nn]=1$; quando vero $n$ est impariter par, fit $\frac14nn\equiv\frac12n\, (\mathrm{mod}.n)$ adeoque necessario $[\frac14nn]=-1$. Hinc denique colligitur
\par\noindent 1) pro valore impari ipsius $n$ fit productum quaesitum $=n$
\par\noindent 2) pro valore pariter pari fit productum $=2n$
\par\noindent 3) pro valore impariter pari fit $=0$.\quad Q. E. I.
\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{371.}{orig-sectio-octava-art-371}\centerline{\textbf{371.}}\nobreak\smallskip
Operae iam pretium erit, indolem aggregati $\Sigma[\mathfrak{Q}]$ propius considerare.
\par I. Quum pro quadratis $0$, $1$, $4$, $9$, $16$ etc. ipsorum residua minima secundum modulum $n$ substituere liceat, patet si $M$ designet indefinite residua quadratica numeri $n$ a $0$ usque ad $n-1$, atque $m$ multitudinem radicum congruentiae $xx\equiv M(\mathrm{mod}.m)$, fieri $\Sigma[\mathfrak{Q}]=\Sigma m[M]$. Numerum $m$ in articulis $104$, $105$ determinare docuimus.
\par II. Si $n$ est numerus primus (impar), erit pro $M=0$, $m=1$, pro quovis autem alio valore ipsius $M$, $m=2$. Si autem $n$ est potestas numeri primi imparis $=p^\nu$, erit $m=2$ pro quovis valore ipsius $M$ per $p$ non divisibili\quad\textemdash
\par\nobreak\noindent\hbox to\linewidth{\textemdash\hfil\textemdash\hfil\textemdash\hfil\textemdash\hfil\textemdash\hfil\textemdash\hfil\textemdash\hfil\textemdash\hfil\textemdash\hfil\textemdash\hfil\textemdash\hfil\textemdash\hfil\textemdash\hfil\textemdash\hfil\textemdash\hfil\textemdash\hfil\textemdash}\par

\SourceLeaf{523}\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{372.}{orig-sectio-octava-art-372}\centerline{\textbf{372.}}\nobreak\smallskip
Si $n$ est numerus primus (impar), residua $m$ consistent ex cifra, pro qua $M=1$, et ex $\frac12(n-1)$ aliis numeris, pro quibus $M=2$. Designando haec residua (excluso residuo $0$) indefinite per $\mu$, erit progressio nostra $=1+2\Sigma r^\mu$. Porro si per $\nu$ designantur indefinite omnes reliqui numeri infra $n$, quorum multitudo quoque erit $\frac12(n-1)$ et qui omnia non-residua quadratica ipsius $n$ infra $n$ complectentur, manifesto erit
\[
1+\Sigma r^\mu+\Sigma r^\nu=1+r+rr+r^3\dotsfour+r^{n-1}=\frac{1-r^n}{1-r}=0
\]
Quare ponendo summam progressionis nostrae sive $1+2\Sigma r^\mu=A$, erit $1+2\Sigma r^\nu=-A$, nec non $\Sigma r^\mu-\Sigma r^\nu=A$.
\par Per art. $356$ fit itaque $A=\pm\surd n$ vel $\pm\surd{-n}$, prout $n$ est $\equiv1$ vel $\equiv3\, (\mathrm{mod}.4)$. Sed signum radicis hinc nondum determinatur.
\par Si in progressione nostra, quam per $\Pi$ designabimus, pro $r$ substituitur alia similis radix aequationis $x^n-1=0$, puta $r^{\prime}=r^\lambda$, supponamus inde prodire $\Pi^{\prime}$.
\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{373.}{orig-sectio-octava-art-373}\centerline{\textbf{373.}}\nobreak\smallskip
Si $n$ est quadratum altiorve potestas numeri primi, puta $=p^\pi$, residua $m$ quaedam consistent e numeris per $p$ non divisibilibus, alia erunt divisibilia per $pp$ neque per altiorem potestatem ipsius $p$, alia per $p^4$ neque vero. per $p^5$ dividi poterunt et sic porro usque ad ea quae per $p^{\pi-2}$ neque vero per $p^{\pi-1}$ divisibilia sunt, sive per $p^{\pi-1}$ neque vero per $p^\pi$, prout $\pi$ par est sive impar; his denique accedit residuum $0$, quod est unicum per $p^\pi$ divisibile (conf. art. $102$). Iam designando per $\mu$ indefinite residua quadratica numeri $p$ infra $p$ cifra exclusa (quorum multitudo $=\frac12(p-1)$), illae diversae residuorum classes sequenti modo exhibebuntur. Prima, quae per $p$ non sunt divisibilia, repraesentantur per $\mu+kp$, ubi pro $k$ substituendi sunt omnes integri a $0$ usque ad $p^{\pi-1}-1$, ita ut omnium residuorum in hac forma contentorum multitudo sit $=\frac12(p-1)p^{\pi-1}$; pro his singulis fit $M=2$. Summa autem omnium terminorum in $\Pi$ his residuis respondentium erit
\[
\begin{aligned}
&=2\Sigma r^{\mu+kp}=2\Sigma r^\mu\pdot\Sigma r^{kp}\\
&=2\Sigma r^\mu\pdot\frac{r^{p^\pi}-1}{r^p-1}=0
\end{aligned}
\]
Secunda residuorum classis exhibetur per $\mu pp+kp^3$ ubi pro $k$ substituendi sunt omnes integri a $0$ usque ad $p^{\pi-3}-1$ ita ut omnium residuorum in hac

\SourceLeaf{524}forma contentorum multitudo sit $=\frac12(p-1)p^{\pi-3}$; pro singulis autem fit $M=2p$. Summa terminorum in $\Pi$ hinc oriundorum fit
\[
\begin{aligned}
&=2p\Sigma r^{\mu pp+kp^3}=2p\Sigma r^{\mu pp}\pdot\Sigma r^{kp^3}\\
&=2p\Sigma r^{\mu pp}\pdot\frac{r^{p^\pi}-1}{r^{p^3}-1}=0
\end{aligned}
\]
siquidem $\pi>3$. Similiter classis tertia, quarta etc. exhibebitur per $\mu p^4+kp^5$, $\mu p^6+kp^7$ etc. ubi pro $k$ omnes integri a $0$ usque ad $p^{\pi-5}-1$, $p^{\pi-7}-1$ etc. accipi debent; pro his fit $M=2pp$, $M=2p^3$ etc. Et summa terminorum in $\Pi$ e classe tertia, quarta etc. ortorum evanescet, siquidem $\pi>5$, $\pi>7$ etc.. resp.
\par Hinc colligitur, pro casu ubi $\pi$ par est, in $\Pi$ eos tantummodo terminos remanere, qui residuo $0$ respondent, qui sunt $=1$; pro his vero fit $M=p^{\frac12\pi}$, ita ut summa omnium terminorum in $\Pi$ fiat $=p^{\frac12\pi}$.
\BookRule{.27\textwidth}
\clearpage\GaussNewcommand{\BookRunningTitle}{Gauss an Dirichlet.}
\begingroup\fontsize{10.5}{12}\selectfont
\pdfbookmark[0]{Gauss an Dirichlet.}{orig-gauss-an-dirichlet}\hypertarget{orig-gauss-an-dirichlet}{}\zlabel{orig-gauss-an-dirichlet}
\begin{center}\textbf{GAUSS AN DIRICHLET.}\end{center}
\begin{center}
\begin{tabular}{ll}
\hline
A Monsieur&\\
\quad Monsieur \textsc{Lejeune Dirichlet}&\quad à Paris.\\
\hline
\end{tabular}
\end{center}
Schon früher würde ich Ihnen meinen Dank für die mir gütigst übersandte Abhandlung und das grosse Vergnügen welches Sie mir dadurch gemacht haben, bezeugt haben, wenn ich nicht gewünscht hätte, erst etwas von dem Erfolg dessen zu erfahren, was ich in Beziehung auf Ihre, und ich kann hinzusetzen meine eigenen Wünsche in Berlin zu thun versucht habe. Ich freue mich ungemein jetzt aus einem von dem Secretair der Akademie in Berlin erhaltenen Briefe zu sehen, dass wir hoffen können, dass man Ihnen bald im Vaterlande eine angemessene Fixirung zu verschaffen geneigt sein wird.

\par\SourceLeaf{525}Es ist mir eine um so erfreulichere Erscheinung, dass Sie mit grosser Neigung demjenigen Theile der Mathematik anhängen, der von jeher mein Lieblingsstudium gewesen ist, je seltener dieselbe ist. Ich wünsche Ihnen herzlich eine äussere Lage, wo Sie soviel als möglich Herr Ihrer Zeit und der Wahl Ihrer Arbeiten bleiben. Ich selbst wurde gleich nach dem Erscheinen meiner Disquisitiones durch andersartige Beschäftigungen, und später, durch meine äussern Verhältnisse sehr gehindert, meiner Neigung in dem Maasse nachzuhängen wie ich gewünscht hätte. Anstatt eines zweiten Theils jenes Werks, den ich früher beabsichtigte, werde ich mich aller Wahrscheinlichkeit nach darauf beschränken müssen, von Zeit zu Zeit ein Memoire über einen einzelnen Gegenstand zu liefern.
Die drei Abhandlungen dieser Art, die bisher im 16. Band der hiesigen Commentationen, und im ersten und vierten der Commentationes recentiores erschienen sind, enthalten aber (einen Theil der zweiten abgerechnet) keine von den Gegenständen, die ich schon 1801 zur Fortsetzung im Auge hatte, sondern neue; und so beziehen sich auch meine spätern Arbeiten dieser Art gleichfalls auf einen neuen Gegenstand, namentlich die Theorie der Biquadratischen Reste, die ich etwa in drei Abhandlungen zu geben denke; die erste davon wird in kurzem für den sechsten Band der Comment. rec. gedruckt werden, und die Hauptmaterialien für das Uebrige sowie für die ähnliche Theorie der cubischen Reste, ist, obgleich noch wenig davon ordentlich zu Papier gebracht ist, im Wesentlichen als abgemacht zu betrachten.
\par Empfehlen Sie mich gefälligst dem Herrn von \textsc{Humboldt}, falls er noch in Paris ist, und entschuldigen mich, dass ich jetzt nicht an ihn selbst schreibe, mit der Besorgniss, dass mein Brief ihn nicht treffen möchte, da er, wie ich höre, Paris zu verlassen die Absicht hatte.
\par\Needspace{5\baselineskip}Mit aufrichtiger Hochschätzung
\par\nobreak\noindent\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}r@{}}
&Ihr ergebenster\\
Göttingen den 13. September 1826.&C. F. \textsc{Gauss}.\\
\end{tabular*}
\BookRule{.25\textwidth}
\par\endgroup

\clearpage\SourceLeaf{526}\pdfbookmark[1]{Für Ihr gütiges Schreiben}{orig-gauss-dirichlet-fur-ihr-gutiges-schreiben}
Für Ihr gütiges Schreiben, und die gefällige Uebersendung Ihrer beiden Abhandlungen statte ich Ihnen, mein hochgeschätzter Freund, meinen verbindlichsten Dank ab. Ich sehe mit Vergnügen das steigende Interesse, welches man gegenwärtig an den Untersuchungen der Höhern Arithmetik zu nehmen anfängt. Die glückliche Art, wie Sie das zweite auf die biquadratische Residualität der Zahl 2 aus dem ersten ableiten, hat mir sehr wohl gefallen.
\par Vermuthlich hat jetzt der 6. Band unsrer Commentationen seinen Weg nach Breslau gefunden, und meine Commentatio prima über die biquadratischen Reste wird Ihnen also wol gegenwärtig bekannt sein: wenn sich eine Gelegenheit darbieten sollte, würde ich auch mit Vergnügen Ihnen einen besondern Abdruck derselben übersenden. Ich hätte unter mehrern Beweisarten für das darin vorkommende Theorem wählen können; es wird Ihnen aber nicht entgehen, warum ich den daselbst ausgeführten hier vorgezogen habe, hauptsächlich nemlich, weil die Classification von 2 bei denjenigen Moduln, für welche es quadratischer Nichtrest ist (unter $B$ oder $D$) als ein wesentlicher integrirender Theil des Theorems betrachtet werden muss, auf welchen die meisten andern Beweisarten nicht anwendbar scheinen.
\par Die ganze Untersuchung, deren Stoff ich schon seit 23 Jahren vollständig besitze, die Beweise der Haupttheoreme aber (zu welchen das in der ersten Commentation noch \textit{nicht} zu rechnen ist) seit etwa 14 Jahren \textemdash{} (obwol ich wünsche und hoffe, an letztern, den Beweisen, noch einiges vereinfachen zu können) \textemdash{} habe ich auf ungefähr 3 Abhandlungen berechnet. Mit der Abfassung der zweiten habe ich bereits jetzt einen Anfang gemacht, und hoffe sie in nicht langer Zeit zu vollenden, falls nicht die neuerdings mir wieder aufgetragenen Messungsgeschäfte dabei noch einige Verzögerung verursachen.
\par Das Schlusstheorem $b\equiv\frac12rr\, (\mathrm{mod}.p)$ hatte ich schon vor drei Jahren in den hiesigen gel. Anzeigen mit bekannt, und auf den merkwürdigen dabei noch zu lösenden Knoten aufmerksam gemacht; ich habe aber bisher nicht gehört, dass jemand einen Versuch dazu gemacht hätte. Vor einigen Tagen ist es mir nun mit der \textit{einen Hälfte} wirklich gelungen, und dieser Fund hat mir um so mehr Vergnügen gemacht, da er sich gar nicht auf Induction gründet \textemdash{} denn ich gestehe, dass ich gerade \textit{diesen} Zusammenhang nicht erwartet hätte \textemdash{} sondern a priori auf die Combination anderweitiger \textit{sehr verschlungener} und interessanter, schon 28 Jahr alter, aber noch gar nicht bekannt gemachter Untersuchungen,

\SourceLeaf{527}wovon eine leise Andeutung in der Schlussanmerkung der Disquis. Arithm. S. 668 [\textsc{Gauss} Werke B. I. S. 466] gegeben ist.
\par Es ist dies nemlich ein ausreichendes Criterium für den Fall, wo $p$ von der Form $8n+5$ ist.
\par Es sei die Anzahl der Classen, welche die binären Formen in jeder der beiden Gattungen für den Determinant $-p$ bilden $=k$. Der Anfang einer von mir bis zu dem Determinant $-3000$ construirten Tafel steht Disquis. Arithm. p. 520. [art. 303.] Auch ist noch zu bemerken, dass für ein $p$ von der angenommenen Form, allemahl $k=2m+1$ wird, wenn $m$ die Anzahl der Zerlegungen von $p$ in drei positive Quadrate bedeutet (ich sage positiver, um $0$ auszuschliessen), wie \textsc{Legendre} durch Induction gefunden, und in den Disquis. Arithm. zuerst aus der Theorie der \textit{ternären} Formen bewiesen ist. Man hat z. B.
\begingroup\fontsize{8.7}{11}\selectfont\setlength{\arraycolsep}{2pt}
\[
\begin{array}{r*{10}{c}l}
\text{für }p=&5,&13,&29,&37,&53,&61,&101,&109,&149,&157&\text{u. s. w.}\\
k=&1,&1,&3,&1,&3,&3,&7,&3,&7,&3&\\
m=&0,&0,&1,&0,&1,&1,&3,&1,&3,&1&\\[5pt]
&&&\overline{\begin{array}{c}4\\9\\16\end{array}}&\overline{\vphantom{\begin{array}{c}0\\0\\0\end{array}}\hspace{1em}}&\overline{\begin{array}{c}1\\16\\36\end{array}}&\overline{\begin{array}{c}9\\16\\36\end{array}}&\SourceVectorBrace{\begin{array}{ccc}1&4&16\\36&16&36\\64&81&49\end{array}}&\overline{\begin{array}{c}9\\36\\64\end{array}}&\SourceVectorBrace{\begin{array}{ccc}1&4&36\\4&64&64\\144&81&49\end{array}}&\overline{\begin{array}{c}4\\9\\144\end{array}}&
\end{array}
\]
\endgroup
Dies vorausgesetzt, ist allemahl derjenige Werth von $b$, welcher $\equiv\frac12rr\, (\mathrm{mod}.p)$ ist,
\[
{}\equiv2k+a-1\equiv4m+a+1\ (\mathrm{mod}.8)
\]
wodurch das Zeichen von $b$ vollkommen bestimmt ist. Sehen Sie hier 22 Beispiele, indem ich die Ausdehnung der am Schluss der Abhandlung gegebenen Tafel verdopple.
\begin{center}
\begin{tabular}{r|r|r|r||r|r|r|r}
$p$&$k$&$a$&$b$&$p$&$k$&$a$&$b$\\\hline
$5$&$1$&$+1$&$+2$&$181$&$5$&$+9$&$+10$\\
$13$&$1$&$-3$&$-2$&$197$&$5$&$+1$&$-14$\\
$29$&$3$&$+5$&$+2$&$229$&$5$&$-15$&$+2$\\
$37$&$1$&$+1$&$-6$&$269$&$11$&$+13$&$+10$\\
$53$&$3$&$-7$&$-2$&$277$&$3$&$+9$&$+14$\\
$61$&$3$&$+5$&$-6$&$293$&$9$&$+17$&$+2$\\
$101$&$7$&$+1$&$-10$&$317$&$5$&$-11$&$+14$\\
$109$&$3$&$-3$&$+10$&$349$&$7$&$+5$&$+18$\\
$149$&$7$&$-7$&$-10$&$373$&$5$&$-7$&$+18$\\
$157$&$3$&$-11$&$-6$&$389$&$11$&$+17$&$-10$\\
$173$&$7$&$+13$&$+2$&$397$&$3$&$-19$&$-6$\\
\end{tabular}
\end{center}

\par\SourceLeaf{528}Man kann die Vorschrift also auch so ausdrücken; (immer voraussetzend $p\equiv5\ (\mathrm{mod}.8)$)
\[
\begin{aligned}
\text{Es ist }b&\equiv a+1\ (\mathrm{mod}.8),&\quad&\text{wenn }m\text{ gerade}\\
b&\equiv a+5&&\text{wenn }m\text{ ungerade.}
\end{aligned}
\]
Ich wage noch keine Vermuthung, ob ein noch einfacheres Criterium möglich ist, woran man den Fall des geraden $m$ von dem des ungeraden \textit{im Voraus} unterscheiden könnte, d. i. ohne den Werth von $m$ selbst zu kennen, da, wie ich schon oben bemerkt habe, dies Rapprochement noch ganz neu ist.
\par Für den Fall $p\equiv1\ (\mathrm{mod}.8)$, bleibt zwar obige Congruenz $b\equiv2k+a-1\ (\mathrm{mod}.8)$ richtig, entscheidet aber nicht mehr über das Zeichen von $b$, da sie dem positiven und negativen Werthe von $b$ zugleich genug thut. Es ist hier nemlich $k$ immer gerade, $=2m$ (wenn die Bedeutung von $m$ eben so ausgesprochen wird wie oben) oder $=2m+2$, wenn man unter $m$ die Anzahl der Zerlegungen von $p$ in 3 positive \textit{ungleiche} Quadrate versteht, und $b\equiv0\ (\mathrm{mod}.4)$, oder $b\equiv-b\ (\mathrm{mod}.8)$. Ich vermuthe dass der Fall $p\equiv1\ (\mathrm{mod}.8)$ oder $b\equiv0\ (\mathrm{mod}.4)$ altioris indaginis ist und vielleicht wieder
\[
\begin{aligned}
b&\equiv4\ (\mathrm{mod}.8)&&\text{leichter als }b\equiv0\ (\mathrm{mod}.8)\\
b&\equiv8\ (\mathrm{mod}.16)&&\text{leichter als }b\equiv0\ (\mathrm{mod}.16)
\end{aligned}
\]
u. s. w.
\par\Needspace{5\baselineskip}Mit ausgezeichneter Hochachtung beharre ich
\par\nobreak\noindent\hfill Ihr freundschaftlich ergebenster
\par\nobreak\noindent Göttingen den 30. Mai 1828.\hfill C. F. \textsc{Gauss}.
\BookRule{.25\textwidth}

\clearpage\SourceLeaf{529}\GaussNewcommand{\BookRunningTitle}{Bemerkungen.}
\pdfbookmark[0]{Bemerkungen.}{orig-bemerkungen-second-impression}\hypertarget{orig-bemerkungen-second-impression}{}\zlabel{orig-bemerkungen-second-impression}
\begin{center}\textbf{BEMERKUNGEN.}\end{center}
\BookRule{.16\textwidth}
Diesem zweiten Bande von \textsc{Gauss} Werken habe ich alle Abhandlungen, Aufsätze und Tafeln aus dem Gebiete der Höhern Arithmetik, soweit die sieben Sectionen der \textit{Disqu. Arithm.} sie nicht schon umfassen, einverleibt, und zwar die in den ‘\textit{Commentationes societatis regiae scientiarum Gottingensis}’ (in Quart) veröffentlichten fünf Abhandlungen, die in den ‘\textit{Göttingischen Gelehrten Anzeigen}’ (in Octav) erschienenen (von \textsc{Gauss} nicht unterzeichneten, aber durch die Acten der Göttinger Universitäts-Bibliothek in Betreff der Autorschaft verificirten) Anzeigen sowohl dieser eignen als auch einiger anderer nichteigner Schriften, und eine Auswahl aus dem Handschriftlichen Nachlasse.
\par Beim zweiten Abdruck habe ich noch die Tabellen ‘Circuli quadratura nova’ ‘Zur Berechnung der Logarithmen’ ‘Quadratorum myrias prima’ ‘Indices der Primzahlen im höhern Zahlenreiche’ ‘Hülfstafel zur Auflösung der unbestimmten Gleichung $A=fxx+gyy$ vermittelst der Ausschliessungsmethode’ ferner ‘Sectio octava’, so weit sie aufgeschrieben ist und endlich zwei Briefe von \textsc{Gauss} an \textsc{Dirichlet} als wesentliche Stücke der Geschichte der Höhern Arithmetik hinzugefügt.
\par Zur bessern Uebersicht der Gegenstände in einem so umfangreichen Bande sind die Lehrsätze auf gleiche Weise durch den Druck ausgezeichnet. Zum leichtern Gebrauch sowohl der ältern Ausgaben wie der vorliegenden ist bei den Verweisungen auf die Disq. Arithm. statt der Nummer der Seite die der Artikel gesetzt, so wie bei den Angaben von Abhandlungen statt des Orts ihrer Veröffentlichung deren eigner Titel. Die Note, die dem Art. 2 der Abhandlung ‘\textit{Theorematis arithmetici demonstratio nova}’ ursprünglich

\SourceLeaf{530}beigegeben war und die eine Berichtigung des Art. 139 Disqu. Arithm. enthielt, ist dort der betreffenden Stelle eingefügt. Die Note auf Seite 91 ist einer handschriftlichen Notiz entlehnt. Ausserdem unterscheidet sich die vorliegende Ausgabe von den früheren nur durch die Berichtigung einiger Druckfehler. Die von mir hinzugefügten Einschaltungen sind durch eckige Klammern [\,] kenntlich gemacht.
\par Die \textit{Tafel des quadratischen Characters der Primzahlen} ist nach der Weise der in Art. 99 beschriebenen und (in Art. 331) zur Zerlegung der Zahlen vorzugsweise angewandten Tabula II der Disqu. Arithm. gedruckt. Die Handschrift unter dem Titel ‘\textit{Quadratorum numeris primis divisorum residua lateralia}’ hat in den Schriftzügen am meisten Aehnlichkeit mit der des zweiten Theiles der Tafel zur Verwandlung gemeiner Brüche in Decimalbrüche, sie enthält an der Stelle der den Quadratischen Rest anzeigenden horizontalen Striche kleine Kreise, von denen immer diejenigen durch Linien verbunden sind, die in benachbarten horizontalen oder verticalen Reihen vorkommen. Bei der Correctur wurde ich auf mehrere Fehler aufmerksam, habe dann bei einer einmaligen Vergleichung mit \textsc{Jacobi}’s \textit{Canon Arithmeticus} 190 Abweichungen in den Angaben der Charactere und nach directer Bestimmung diese in Uebereinstimmung mit jenen gedruckten Tafeln gefunden, dem entsprechend ist hier die Ausgabe berichtigt.
\par Von der \textit{Tafel zur Verwandlung gemeiner Brüche in Decimalbrüche} ist hier der erste Theil der Tabula III. der Disqu. Arithm. ähnlich eingerichtet, er enthält für die Primzahlen und deren Potenzen $p^\pi$, welche zwischen 3 und 463 liegen, die Mantissen $(1)$, $(2)\dotstwo(0)$ der Decimalbrüche von $\frac{10\pdot r}{p^\pi}$, $\frac{10\pdot rr}{p^\pi}\dotstwo\frac{10}{p^\pi}$, worin $r$ die Einheit bedeutet, also $(1)=(2)=\dotstwo(0)$ wird, wenn 10 Primitivwurzel von $p^\pi$ ist, sonst aber $r$ die kleinste unter denjenigen Primitivwurzeln von $p^\pi$ bezeichnet, für welche als Basis der Index von 10 den kleinsten Werth annimmt. Die von 1 verschiedenen Werthe von $r$ habe ich zur Erleichterung des Gebrauchs auf Seite 420 der Tafel beigefügt. Die Handschrift, in der auch noch nicht die Unterscheidungsziffern der verschiedenen Perioden angegeben sind, entspricht äusserlich am meisten der Analysis residuorum und scheint in der Zeit dem hier als zweiten Theil der ganzen Tafel hingestellten Stücke voraufzugehen.
Dieser zweite Theil enthält für die Primzahlen und deren Potenz $p^\pi$ zwischen 467 und 997 die Mantissen der Decimalbrüche von $\frac{100}{p^\pi}$. Die Handschrift gibt die Theiler in abnehmender Reihenfolge und schliesst mit den Worten: \textit{Explicitus October} 11. 1795. Im Drucke habe ich beim Theiler 191 Periode $(1)$ die 71\textsuperscript{ste} Ziffer hinzugefügt und beim Theiler 829 eine zwischen der 151 und 152\textsuperscript{sten} Ziffer stehende Zahl fortgelassen.
\par Die von \textsc{Gauss} selbst in einem Briefe (Seite 444) erläuterte \textit{Tafel der Frequenz der Primzahlen} besteht für ihren ersten Theil, welche die Anzahl der Primzahlen in jedem der 1000 ersten Chiliaden gibt in einer Handschrift von \textsc{Gauss}, es finden sich im Nachlass aber nicht die in dem Briefe angedeuteten Abzählungen der der ersten Million angehörenden Hunderte, die eine bestimmte Anzahl von Primzahlen enthalten. Der andere Theil der Tafel nemlich für die zweite und dritte Million ist einer von \textsc{Goldschmidt} allein herrührenden Handschrift entlehnt. Herr \textsc{Meissel} hat durch Abzählung und durch seine Formel die folgenden Berichtigungen zu Seite 436 und 437 gefunden:

\SourceLeaf{531}
\begin{center}
\begin{tabular}{rrr@{\hspace{2em}}rrr}
Chilias & \textsc{Gauss} & Wahrer Werth & Chilias & \textsc{Gauss} & Wahrer Werth \\
$20$ & $102$ & $104$ & $546$ & $68$ & $69$ \\
$159$ & $87$ & $77$ & $601$ & $75$ & $76$ \\
$199$ & $96$ & $86$ & $625$ & $68$ & $78$ \\
$206$ & $85$ & $83$ & $668$ & $73$ & $74$ \\
$245$ & $78$ & $88$ & $675$ & $69$ & $73$ \\
$289$ & $85$ & $77$ & $784$ & $74$ & $75$ \\
$290$ & $84$ & $85$ & $800$ & $81$ & $71$ \\
$334$ & $80$ & $81$ & $879$ & $68$ & $78$ \\
$352$ & $80$ & $81$ & $985$ & $74$ & $70$ \\
$501$ & $78$ & $79$ &  &  &  \\
\end{tabular}
\end{center}
\par Die in dem Briefe von \textsc{Gauss} an \textsc{Encke} erwähnte Formel \textsc{Encke}’s scheint die folgende
\[
\frac{n}{\log n}\overset{2\log n}{\surd}10
\]
zu sein, welche \textsc{Encke} in einem Briefe an \textsc{Gauss} vom 4. Dec. 1849 mittheilt.
\par Die \textit{Tafel der Anzahl der Classen binärer quadratischer Formen} gibt die Anzahl der Genera und Classen so wie den Index der Irregularität für die negativen Determinanten in den Hunderten 1 bis 30, 43, 51, 61, 62, 63, 91 bis 100, 117 bis 120, dann noch in einer besondern Zusammenstellung für die des 1. 3. und 10\textsuperscript{ten} Tausend, für die 800 ersten von der Form $-(15n+7)$ und $-(15n+13)$, sowie für einige sehr grosse Determinanten, ferner für die positiven Determinanten des 1. 2. 3. 9. 10\textsuperscript{ten} Hundert und für einige andere. Die Handschrift besteht aus einzelnen Zetteln, auf denen die Tafeln verschiedenartig eingerichtet sind, z. B. ist bei den ältern das Wort Ordo statt Genus gebraucht, so bei den einzelnen Centaden mit Ausnahme der 9. und 10. positiver Determinanten, dann aber auch bei einzelnen vorläufigen Zusammenstellungen in Chiliaden.
Zur leichtern Uebersicht ist hier überall die Bezeichnung der Disqu. Arithm. gewählt, auch die grössten und kleinsten Quotienten aus der Anzahl der Classen dividirt durch den Determinanten, sowie die Anzahl der Determinanten, für welche der Quotient innerhalb gewisser Grenzen fällt, sind wegen Mangel an Raum nicht unter die einzelnen Centaden gesetzt sondern am Ende der Tafel für die negativen Determinanten zusammengestellt. Aus einigen übrig gebliebenen Aufzeichnungen scheint hervorzugehen, dass \textsc{Gauss} zuerst die Classen für die Determinanten berechnet hat, die demselben Hundert und demselben Reste bei dem Theiler 15 angehören. Die Determinanten dieser Abtheilungen sind dann nach der Anzahl der Genera und Classen und zuletzt alle die demselben Hundert angehörigen auf die hier wiedergegebene Weise geordnet.
Den Tafeln der einzelnen Centaden sind manche spätere Berichtigungen eingefügt, nicht aber den Zusammenstellungen in Tausenden. Zeitbestimmungen enthalten nur die beiden Tafeln mit den Determinanten der Form $-(15n+7)$ und $-(15n+13)$ nemlich resp. ‘\textit{Expl. In. Febr. 1801}’ und ‘\textit{Expl. 27 Febr. 1807.}’
\par In diesen Tafeln habe ich unter andern die folgenden Fehler bemerkt, denen ich hier zur leichtern Controle die Periodenzahlen der Fundamentalclassen wie z. B. $4\pdot\ 4\pdot\ 2$ bei dem Determinanten

\SourceLeaf{532}$-11713$ und die durch Formen der resp. Fundamentalclassen dargestellten Zahlen wie $31\pdot\ 37\pdot\ 2$ beifüge, indem, wie in meiner Abhandlung Band 14 der Abhandlungen der Königlichen Gesellschaft der Wissenschaften zu Göttingen, als Fundamentalclassen solche Classen genommen werden, die in Vereinigung mit den Classen ihrer Perioden durch Composition jede eigentlich primitive Classe des Determinanten einmal und nur einmal hervorbringen.
\par\needspace{5\baselineskip}Es sind schon die Angaben fortgelassen:
\begin{longtable}{rcrl}
Centas 9 & G. IV $\mathinner{.\,.\,.}$ & $3\pdot,$ & $-827[21::3]$ \\
26 & IV & $14$ & $-2587[24::11]$ \\
26 & VIII & $6$ & $-2564[56::3]$ \\
91 & I & $111$ & $-9059[117::5]$ \\
120 & IV & $32$ & $-11956{}^{*}2^{*}[36\pdot2::11\pdot49]$ \\
1 & I & $2$ & $+37[3::3]$ \\
2 & I & $2$ & $+101[3::4]$ \\
\end{longtable}
\par\needspace{5\baselineskip}und hinzugefügt:
\begin{longtable}{rcrl}
Centas 9 & G. IV $\mathinner{.\,.\,.}$ & $3\dotstwo$ & $-828[6\pdot2::31\pdot23]$ \\
26 & IV & $14$ & $-2586[28\pdot2::7\pdot2]$ \\
26 & VIII & $6$ & $-2565[12\pdot2\pdot2::7\pdot2\pdot5]$ \\
91 & I & $117$ & $-9059[117::5]$ \\
120 & IV & $32$ & $-11966{}^{*}2^{*}[32\pdot4::5\pdot83]$ \\
1 & I & $3$ & $+37[3::3]$ \\
2 & I & $3$ & $+101[3::4]$ \\
\end{longtable}
\par Bei der Tafel für Centas 3 und der letzten auf Seite 476, welche in der Handschrift mit einer von der hier abgedruckten äusserlich verschiedenen Aufzeichnung der Centas 1 und 2 vereinigt vorkommen, sind die zwölf Abtheilungen statt mit I. Ordo unicus. 1; I. O. 2; I. O. 3; I. O. 4; II. Ordines duo. 1. 1; II. O. 1. 2; II. O. 2. 2; II. O. 3. 3; III. Ordines quatuor. 1. 1. 1. 1; III. O. 1. 1. 2. 2; III. O. 2. 2. 2. 2; IV. Ordines octo 1. 1. 1. 1. 1. 1. 1. 1; hier auf die sonst angewandte Weise mit G. I. 1; G. I. 3; G. I. 5; G. I. 7; G. II. 1; G. II. 2; G. II. 3; G. II. 5; G. IV. 1; G. IV. 2; G. IV. 3; G. VIII. 1; bezeichnet. Die Rechnung ergibt nemlich z. B. 269. I. $3\ [3::4]$; 235. IV. $3\ [6\pdot2::3\pdot5]$; 401. I. $5\ [5::9]$; 577. I. $7\ [7::3]$; 727. II. $5\ [10::3]$. (Genera I statt Genus I auf Seite 469 ist ein Druckfehler).
\par\needspace{5\baselineskip}In Folge von Druckfehlern ist auszulassen:
\begin{longtable}{rcrl}
Centas 27. & G. IV $\dotsfour$ & $16\mathinner{.\,.\,.}$ & $-2624{}^{*}3^{*}$ \\
93 & IV & $16$ & $-9216$ \\
118 & VIII & $4$ & $-11713{}^{*}3^{*}$ \\
\end{longtable}
\par\needspace{5\baselineskip}und hinzuzufügen:
\begin{longtable}{rcrl}
Centas 27. & G. IV $\dotsfour$ & $16\mathinner{.\,.\,.}$ & $-2624{}^{*}2^{*}[16\pdot4::3\pdot16]$ \\
93 & IV & $16$ & $-9216{}^{*}2^{*}[16\pdot4::5\pdot9]$ \\
118 & VIII & $4$ & $-11713{}^{*}2^{*}[4\pdot4\pdot2::31\pdot37\pdot2]$ \\
\end{longtable}
\par\needspace{5\baselineskip}Nach meiner Berechnung ist noch auszulassen:
\begin{longtable}{rcrl}
Centas 10. & G. II $\dotsfour$ & $9\mathinner{.\,.\,.}$ & $-972[6\pdot3::7\pdot13]$ \\
17 & IV & $4$ & $-1660[10\pdot2::11\pdot5]$ \\
20 & IV & $12$ & $-1982[24::3]$ \\
21 & IV & $6$ & $-2096[30\pdot2::3\pdot4]$ \\
23 & IV & $9$ & $-2221[18::10]$ \\
24 & IV & $12$ & $-2376[12\pdot2\pdot2::5\pdot8\pdot8]$ \\
29 & IV & $9$ & $-2887[25::8]$ \\
61 & IV & $7$ & $-6028[12\pdot2::13\pdot4]$ \\
96 & VIII & $13$ & $-9594[20\pdot2\pdot2::31\pdot2\pdot13]$ \\
118 & IV & $25$ & $-11780[16\pdot4\pdot2::3\pdot8\pdot19]$ \\
118 & VIII & $16$ & $-11780[16\pdot4\pdot2::3\pdot8\pdot19]$ \\
119 & VIII & $16$ & $-11840[24\pdot2\pdot2::5\pdot9\pdot7]$ \\
\noalign{\SourceLeaf{533}}
Millias I & G. II $\mathinner{.\,.\,.}$ & $3\mathinner{.\,.\,.}$ & $-541[10::11]$ \\
I & II & $4$ & $-415[10::13]$ \\
I & II & $8$ & $-527[18::3]$ \\
I & II & $8$ & $-722[18::3]$ \\
I & II & $9$ & $-194[20::5]$ \\
I & II & $9$ & $-459[6\pdot3::5\pdot9]$ \\
I & II & $9$ & $-972[6\pdot3::7\pdot13]$ \\
I & II & $11$ & $-842[26::13]$ \\
I & IV & $3$ & $-784[8\pdot2::5\pdot4]$ \\
I & IV & $4$ & $-532[4\pdot2::13\pdot7]$ \\
I & IV & $5$ & $-425[12\pdot2::3\pdot17]$ \\
I & IV & $5$ & $-608[12\pdot2::13\pdot27]$ \\
I & IV & $5$ & $-629[18\pdot2::5\pdot2]$ \\
III & II & $15$ & $-2578[16::13]$ \\
X & I & $111$ & $-9059[117::5]$ \\
\multicolumn{2}{l}{formae $-(15n+13)$ IV} & $4$ & $-2788{}^{*}2^{*}[8\pdot2::19\pdot17]$ \\
\end{longtable}
\par\needspace{5\baselineskip}und hinzuzufügen:
\begin{longtable}{rcrl}
Centas 10. & G. II $\dotsfour$ & $9$ & $-972{}^{*}3^{*}[6\pdot3::7\pdot13]$ \\
17 & IV & $12$ & $-1700[24\pdot2::3\pdot17]$ \\
20 & IV & $12$ & $-1937[24\pdot2::7\pdot2]$ \\
21 & IV & $6$ & $-2097[12\pdot2::47\pdot2]$ \\
23 & IV & $9$ & $-2224[18\pdot2::5\pdot16]$ \\
24 & IV & $12$ & $-2366[24\pdot2::3\pdot2]$ \\
29 & IV & $9$ & $-2885[18\pdot2::3\pdot5]$ \\
61 & IV & $6$ & $-6028[12\pdot2::13\pdot4]$ \\
96 & VIII & $13$ & $-9546[26\pdot2\pdot2::5\pdot3\pdot37]$ \\
118 & IV & $25$ & $-11750[50\pdot2::3\pdot47]$ \\
118 & VIII & $16$ & $-11780{}^{*}2^{*}[16\pdot4\pdot2::3\pdot8\pdot19]$ \\
119 & VIII & $16$ & $-11840{}^{*}2^{*}[16\pdot4\pdot2::3\pdot16\pdot5]$ \\
Millias I. & G. II $\dotsfour$ & $5\mathinner{.\,.\,.}$ & $-415[10::13]$ \\
I & II & $5$ & $-541[10::11]$ \\
I & II & $9$ & $-459{}^{*}3^{*}[6\pdot3::5\pdot9]$ \\
I & II & $9$ & $-527[18::3]$ \\
I & II & $9$ & $-722[18::3]$ \\
I & II & $9$ & $-972{}^{*}3^{*}[6\pdot3::7\pdot13]$ \\
I & II & $10$ & $-194[20::5]$ \\
I & II & $13$ & $-842[26::13]$ \\
I & IV & $2$ & $-532[4\pdot2::13\pdot7]$ \\
I & IV & $4$ & $-784[8\pdot2::5\pdot4]$ \\
I & IV & $6$ & $-425[12\pdot2::3\pdot17]$ \\
I & IV & $6$ & $-608[12\pdot2::13\pdot27]$ \\
I & IV & $9$ & $-629[18\pdot2::5\pdot2]$ \\
III & II & $15$ & $-2518[30::19]$ \\
X & I & $117$ & $-9059[117::5]$ \\
\multicolumn{2}{l}{formae $-(15n+13)$ IV} & $4$ & $-2788[8\pdot2::19\pdot17]$ \\
\end{longtable}
\par Die Tafeln \textit{zur Cyklotechnie} geben für 2452 Zahlen von der Form $aa+1$, $aa+4$, $aa+9$, $\dotsfour aa+81$ die sämmtlichen ungeraden Primtheiler $p$ neben dem zugehörigen $a$ und zwar in solchen Fällen, wo die Primtheiler alle unter 200 liegen, nur dann werden $aa+1$ u. s. f. zerlegbar genannt.
\par Zur leichtern Uebersicht beim Gebrauche hat \textsc{Gauss} für jede Tafel, aus der sich die vollständigen Zerlegungen von Zahlen einer der besonderen Formen bestimmen lassen, eine Hülfstafel aufgestellt, die neben jeder Primzahl $p$ solche Zahlen $a$ enthält, deren um 1 oder $4\mathinner{.\,.\,.}$ vermehrtes Quadrat die Zahl $p$ zum grössten Primtheiler hat.
\par Der Hauptzweck der Tafeln ist die Erleichterung, die sie für die genaue Berechnung der Bögen gewähren, deren Cotangenten gegebene rationale Zahlen sind. Zunächst können nemlich mit ihrer Hülfe die Bögen für kleine Cotangenten aus den Bögen für grosse Cotangenten zusammengesetzt und dadurch die noch erforderlichen Berechnungen der Reihen, welche die Bögen in ihren Cotangenten ausdrücken, auf ein sehr geringes Maass beschränkt werden. Die hierauf hinzielenden Entwickelungen, die sich in dem handschriftlichen Nachlass finden, sind wenig ausgedehnt, die folgende ist die am weitesten fortgeführte. Es bezeichnen darin
\[
\begin{array}{l}
[2]\ [5]\ [13]\ [17]\ [29]\ [37]\ [41]\ [53]\ [61]\mathinner{.\,.\,.}[197]\\
(18)\ (57)\ (239)\ \left(\frac{79}{3}\right)\mathinner{.\,.\,.}
\end{array}
\]
die Bögen der Cotangenten
\[
1\quad2\quad\frac{3}{2}\quad4\quad\frac{5}{2}\quad6\quad\frac{5}{4}\quad\frac{7}{2}\quad\frac{6}{5}\mathinner{.\,.\,.}14\quad18\quad57\quad239\quad\frac{79}{3}\mathinner{.\,.\,.}
\]
Mit Hülfe der Tafeln ist durch Zerlegung von $18+i$, $57+i$, $239+i$ in ihre complexe Primfactoren
\[
\begin{aligned}
(18)&=2[2]-2[5]-[13]\\
(57)&=-[2]+3[5]-[13]\\
(239)&=3[2]\phantom{-2[5]}-4[13]
\end{aligned}
\]

\SourceLeaf{534}gefunden und hieraus
\[
\begin{aligned}
[2]&=12(18)+8(57)-5(239)\\
{}[5]&=7(18)+5(57)-3(239)\\
{}[13]&=9(18)+6(57)-4(239)
\end{aligned}
\]
ferner mit Hülfe der Tafeln
\[
\begin{aligned}
(268)&=-2[5]+2[13]-[17]\quad\raisebox{.4ex}{$\pdot$}\\
(38)&=-[5]\phantom{+2[13]}+2[17]
\end{aligned}
\]
und hieraus durch Elimination von $[17]$ und Einsetzen der zuvor erhaltenen Werthe von $[5]$, $[13]$
\[
(38)+2(268)=(18)-(57)-(239)
\]
Die Elimination von $(18)$ hat dann die neue Bestimmung ergeben
\[
\begin{aligned}
[2]&=12(38)+20(57)+7(239)+24(268)\\
{}[5]&=7(38)+12(57)+4(239)+14(268)\\
{}[13]&=9(38)+15(57)+5(239)+18(268)\\
{}[17]&=4(38)+6(57)+2(239)+7(268)
\end{aligned}
\]
\par Nach folgeweiser Anwendung der Cotangenten 117, 327, 882, 18543, 307, 278, 378, 829, 993, 2943, 447, 606, 931, 1143, 1772, 6118, 34208, 44179, 85353, 485298, 17772, 9466, 330182, 5257, 114669, 12943 sind endlich $[2][5]\mathinner{.\,.\,.}[61]$ durch $(5257)$, $(9466)\mathinner{.\,.\,.}(485298)$ ausgedrückt und deren Coëfficienten in den folgenden Spalten zusammengestellt:
\begingroup\fontsize{9.5}{12}\selectfont\setlength{\tabcolsep}{2.3pt}
\begin{center}
\begin{tabular}{r|r|r|r|r|r|r|r|r|r}
 & $5257$ & $9466$ & $12943$ & $34208$ & $44179$ & $85353$ & $114669$ & $330182$ & $485298$ \\\hline
$2$ & $+2805$ & $-398$ & $+1950$ & $+1850$ & $+2021$ & $+2097$ & $+1484$ & $+1389$ & $+808$ \\
$5$ & $+1656$ & $-235$ & $+1151$ & $+1092$ & $+1193$ & $+1238$ & $+876$ & $+820$ & $+477$ \\
$13$ & $+2100$ & $-298$ & $+1460$ & $+1385$ & $+1513$ & $+1570$ & $+1111$ & $+1040$ & $+605$ \\
$17$ & $+875$ & $-124$ & $+608$ & $+577$ & $+630$ & $+654$ & $+463$ & $+433$ & $+252$ \\
$29$ & $+1359$ & $-193$ & $+945$ & $+896$ & $+979$ & $+1016$ & $+719$ & $+673$ & $+391$ \\
$37$ & $+590$ & $-84$ & $+410$ & $+389$ & $+425$ & $+441$ & $+312$ & $+292$ & $+170$ \\
$41$ & $+2410$ & $-342$ & $+1675$ & $+1589$ & $+1736$ & $+1802$ & $+1275$ & $+1193$ & $+694$ \\
$53$ & $+994$ & $-141$ & $+691$ & $+655$ & $+716$ & $+743$ & $+526$ & $+492$ & $+286$ \\
$61$ & $+2481$ & $-352$ & $+1725$ & $+1637$ & $+1788$ & $+1855$ & $+1313$ & $+1229$ & $+715$ \\
\end{tabular}
\end{center}\endgroup
\par Von der Richtigkeit dieser Gleichungen, welche zur Bestimmung von $[2][5]\dotsfour[61]$ dienen können, überzeugt man sich unmittelbar durch die aus obigen Tafeln sich ergebenden Zerlegungen
\begingroup\fontsize{10}{13}\selectfont\setlength{\arraycolsep}{1.3pt}
\[
\begin{array}{r@{\;}rrrrrrrrr}
(5257)={} & [2] & +2[5] & -[13] & +[17] & \pdot & \pdot & -[41] & \pdot & -[61] \\
(9466)={} & 2[2] & \pdot & \pdot & \pdot & -[29] & -3[37] & \pdot & \pdot & -[61] \\
(12943)={} & [2] & -4[5] & +3[13] & \pdot & \pdot & \pdot & \pdot & \pdot & -[61] \\
(34208)={} & 2[2] & -[5] & -2[13] & +[17] & +[29] & \pdot & \pdot & -2[53] & \pdot \\
(44179)={} & 3[2] & \pdot & -3[13] & -2[17] & -[29] & \pdot & \pdot & +[53] & \pdot \\
(85353)={} & -[2] & -[5] & +[13] & -[17] & \pdot & -[37] & +2[41] & -[53] & \pdot \\
(114669)={} & -3[2] & \pdot & \pdot & +[17] & \pdot & +[37] & \pdot & +2[53] & +2[61] \\
(330182)={} & -4[2] & +5[5] & +[13] & \pdot & +[29] & -[37] & -[41] & \pdot & +[61] \\
(485298)={} & -2[2] & -[5] & +4[13] & \pdot & -2[29] & +[37] & \pdot & +[53] & \pdot \\
\end{array}
\]
\endgroup

\SourceLeaf{535}\par Die von den Rechnern bis jetzt angewandten Arten zur Bestimmung von $\frac{\pi}{4}=(1)$ stellt \textsc{Gauss} in der folgenden Uebersicht zusammen
\begingroup\fontsize{10}{13}\selectfont\setlength{\tabcolsep}{3pt}
\begin{longtable}{@{}l p{.74\linewidth}@{}}
\textsc{Machin} & $(1)=4(5)-(239)$\par auch \textsc{Clausen} \\[3pt]
\textsc{Euler} & ${}=(2)+(3)$\par (\textsc{Euler} à \textsc{Goldbach} 1746 Mai 28) \\[3pt]
\textsc{Vega} & ${}=5(7)+2(\frac{79}{3})$\par (\textsc{Vega} Thesaurus logar. p. 633) \\[3pt]
\textsc{Vega} & ${}=2(3)+(7)$\par auch \textsc{Clausen} (Astr. Nachr. B. 25. S. 209) \\[3pt]
\textsc{Rutherford} & ${}=4(5)-(70)+(99)$\par (Philos. Trans. 1841. p. 283) \\[3pt]
\textsc{Dase} & ${}=(2)+(5)+(8)$\par (\textsc{Crelle} Journal. B. 27. S. 198) \\[3pt]
\textsc{Gauss}. 1. & ${}=12(18)+8(57)-5(239)$ \\[3pt]
\textsc{Gauss}. 2. & ${}=12(38)+20(57)+7(239)+24(268)$ \\[3pt]
\end{longtable}\endgroup
\par Die ersten Rechnungen für die Tafeln gehören der Zeit der Ausarbeitung der \textit{Disquiss. Arr.} an, sie sind dann besonders in den Jahren 1846 und 47 gefördert. Am 21. Juli 1847 waren 2283 Zerlegungen nach der hier wiedergegebenen Ordnung in Tafeln gebracht, die übrigen 169 sind später berechnet, und ich habe sie diesem Abdruck (der sich vom Original in der Einrichtung nur durch die des leichtern Satzes wegen statt der Potenzen angewandte Schreibweise der Wiederholung der Factoren unterscheidet) mit eingeordnet.
\par Die Manuscripte mit diesen letzten Rechnungen scheinen die Resultate in der Form zu enthalten, wie sie unmittelbar gefunden wurden. Die Reihenfolge, in welcher dabei die Zahlen $a$ auftreten, lässt vermuthen, dass nur für die kleinern die Theiler von $aa+1$ u.\,s.\,f. aufgesucht wurden, und dass die grössern Zahlen sich aus diesen durch Anwendung besonderer Kunstgriffe ergeben haben. Aufgezeichnet ist aber nur folgende Regel: \textit{Aus drei Zahlen $a$, $2a-n$, $2a+n$ findet sich eine vierte}
\[
\frac{4a^3-(nn-3)a}{nn+1}
\]
\textit{Diese ist immer eine ganze Zahl für $n=0$ und $n=1$, sonst nur}
\[
\begin{aligned}
&\textit{für}\quad a\equiv0\quad\textit{und}\quad\equiv\pm\surd-1\quad mod(nn+1)\quad\textit{wenn }n\textit{ gerade}\\
&\textit{und für}\quad a\equiv0\quad\textit{und}\quad\equiv\pm\surd-1\quad mod\frac{nn+1}{2}\quad\textit{wenn }n\textit{ ungerade}
\end{aligned}
\]
\begin{center}
\begin{tabular}{lrrr}
\textit{Beispiele} & $a=253,$ & $n=6,$ & $1750507$\\
 & $a=294,$ & $n=11,$ & $832902$\\
 & $a=119,$ & $n=1,$ & $3370437$\\
 & $a=57,$ & $n=3,$ & $74043$\\
 & $a=123,$ & $n=9,$ & $90657$
\end{tabular}
\end{center}
\par Zu der vierten Zahl gehören nemlich keine andern Primtheiler als zu den ersten dreien und davon sind auch nur diejenigen ungeraden Primtheiler ausgeschlossen, welche der Zahl $n$ zugehören.
\par Die Tabelle ‘\textit{Quadratorum myrias prima}’ enthält in der Zeile der Überschrift die Tausende und Hunderte, in der ersten senkrechten Spalte die Zehner und Einer der Grundzahl ferner in der letzten

\SourceLeaf{536}senkrechten Spalte jeder einzelnen Tabelle die drei niedrigsten Ziffern des Quadrates und in dem Innern die vier oder fünf höheren Ziffern des Quadrates.
\par Die Tabelle ‘\textit{Indices der Primzahlen im Höhern Zahlenreiche}’ enthält in der obersten horizontalen Reihe den jedesmaligen Modulus, in der zweiten Reihe die zur Anwendung gekommene Basis, in der ersten senkrechten Spalte die Restzahlen und im Innern die Indices. Die Sterne $*$ bezeichnen die Reste Null.
\par Die Handschrift des Bruchstückes der ‘\textit{Sectio octava. Quarundam disquisitionum ad circuli sectionem pertinentium uberior consideratio}’ scheint der Zeit der Umarbeitung der ‘Analysis residuorum’ in die ‘Disquisitiones arithmeticae’ anzugehören. Die Briefe von \textsc{Gauss} an \textsc{Dirichlet} bestätigen die Ansicht, dass \textsc{Gauss} auch in der höheren Arithmetik erheblich mehr entdeckt hat als im Nachlasse sich findet.
\begin{flushright}\textsc{Schering}.\end{flushright}
\BookRule{.25\textwidth}

\clearpage
\GaussNewcommand{\BookRunningTitle}{Inhalt.}
\SourceLeaf{537}\pdfbookmark[0]{Inhalt.}{orig-historical-contents}\hypertarget{orig-historical-contents}{}\zlabel{orig-historical-contents}
\begin{center}\Large INHALT.\par\medskip
\large GAUSS WERKE BAND II. HÖHERE ARITHMETIK.
\end{center}
\BookRule{.25\textwidth}
\par\medskip\Needspace{5\baselineskip}\textit{Abhandlungen.}
\begingroup\fontsize{10}{13}\selectfont
\begin{longtable}{@{}p{.60\linewidth}@{\quad}p{.24\linewidth}@{\quad}r@{}}
Theorematis arithmetici demonstratio nova .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 1808 Jan. .\,. & Seite 1 \\[3pt]
Summatio quarumdam serierum singularium .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 1808 Aug. .\,. & — 9 \\[3pt]
Theorematis fundamentalis in doctrina de residuis quadraticis demonstrationes et ampliationes novae .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 1817 Febr. . & — 47 \\[3pt]
Theoria residuorum biquadraticorum. Commentatio prima .\kern.1em.\kern.4em.\,.\,.\,.\,.\,. & 1825 Apr. . & — 65 \\[3pt]
Theoria residuorum biquadraticorum. Commentatio secunda .\,.\,.\,.\,.\,. & 1831 Apr. . & — 93 \\[3pt]
\end{longtable}\endgroup
\par\medskip\Needspace{5\baselineskip}\textit{Anzeigen eigner Schriften.}
\begingroup\fontsize{10}{13}\selectfont
\begin{longtable}{@{}p{.60\linewidth}@{\quad}p{.24\linewidth}@{\quad}r@{}}
Theorematis arithmetici demonstratio nova .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 1808 Mai .\,. & — 151 \\[3pt]
Summatio quarumdam serierum singularium .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 1808 Sept. . & — 155 \\[3pt]
Theorematis fundamentalis in doctrina de residuis etc. .\,.\,.\,.\,.\,.\,.\,. & 1817 März . & — 159 \\[3pt]
Theoria residuorum biquadraticorum. Comm. I. .\,.\,.\,.\,.\,.\,.\,.\,.\,. & 1825 April . & — 165 \\[3pt]
Theoria residuorum biquadraticorum. Comm. II. .\,.\,.\,.\,.\,.\,.\,.\,.\,. & 1831 April . & — 169 \\[3pt]
\end{longtable}\endgroup
\par\medskip\Needspace{5\baselineskip}\textit{Anzeigen nicht eigner Schriften.}
\begingroup\fontsize{10}{13}\selectfont
\begin{longtable}{@{}p{.60\linewidth}@{\quad}p{.24\linewidth}@{\quad}r@{}}
[\textsc{Dalberg}] Recherches sur l’irréductibilité Arithmétique et Géométrique des nombres et de leurs puissances .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 1809 März . & — 181 \\[3pt]
\textsc{Chernac}. Cribrum Arithmeticum .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 1812 März . & — 181 \\[3pt]
\textsc{Burckhardt}. Tables des diviseurs .\,.\,.\,.\,.\,.\,. & 1814 Nov. 1816 Nov. 1817 Aug. . & — 183 \\[3pt]
\textsc{Erchinger}. Construction des Siebenzehnecks .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 1825 Dec. . & — 186 \\[3pt]
\textsc{Seeber}. Untersuchungen über die Eigenschaften der positiven ternären quadratischen Formen .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 1831 Juli .\,. & — 188 \\[3pt]
\end{longtable}\endgroup

\SourceLeaf{538}\par\medskip\Needspace{5\baselineskip}\textit{Nachlass.}
\begingroup\fontsize{10}{13}\selectfont
\begin{longtable}{@{}p{.86\linewidth}@{\quad}r@{}}
\multicolumn{2}{@{}l}{Analysis residuorum:}\\[3pt]
Caput sextum. Pars prior. Solutio congruentiae $x^m-1\equiv0$ .\,.\,.\,.\,.\,.\,.\,.\,. & Seite 199 \\[3pt]
Caput octavum. Disquisitiones generales de congruentiis .\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 212 \\[3pt]
Disquisitionum circa aequationes puras ulterior evolutio .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 243 \\[3pt]
Démonstration de quelques théorèmes concernants les périodes des classes des formes binaires du second degré .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 266 \\[3pt]
De nexu inter multitudinem classium in quas formae binariae secundi gradus distribuuntur earumque determinantem. I. II\,.\,. X .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 269 \\[3pt]
Geometrische Seite der ternären Formen .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 305 \\[3pt]
Zur Theorie der biquadratischen Reste. I.\,.\,. VI .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 313 \\[3pt]
Zur Theorie der complexen Zahlen. I.\,.\,. VI .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 387 \\[3pt]
Tafel des quadratischen Characters der Primzahlen .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 399 \\[3pt]
Tafel zur Verwandlung gemeiner Brüche in Decimalbrüche .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 411 \\[3pt]
Tafel der Frequenz der Primzahlen .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 435 \\[3pt]
Tafel der Anzahl der Classen binärer quadratischer Formen .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 449 \\[3pt]
Tafel zur Cyklotechnie .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 477 \\[3pt]
Circuli quadratura nova .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,-\,.\,.\,.\,.\,.\,.\,. & — . 497 \\[3pt]
Zur Berechnung der Logarithmen .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 501 \\[3pt]
Quadratorum myrias prima .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 504 \\[3pt]
Indices der Primzahlen im höhern Zahlenreiche .\,.\,.\,.\,.\,.\,.\,.\,.\,,\,.\,.\,.\,.\,. & — 506 \\[3pt]
Hülfstafel zur Auflösung der Gleichung $A=fxx+gyy$ .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 509 \\[3pt]
Sectio octava. Quarundam disquisitionum ad circuli sectionem pertinentium uberior consideratio.  & — 510 \\[3pt]
Briefe von \textsc{Gauss} an \textsc{Dirichlet} .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\kern.6em.\,.\,.\,. & — 514 \\[3pt]
\end{longtable}\endgroup
\begingroup\fontsize{10}{13}\selectfont
\begin{longtable}{@{}p{.86\linewidth}@{\quad}r@{}}
\textit{Bemerkungen} .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 519 \\[3pt]
\end{longtable}\endgroup
\BookRule{.25\textwidth}
\begin{center}
GÖTTINGEN,\par\smallskip
DRUCK DER DIETRICHSCHEN UNIVERSITÄTS-BUCHDRUCKEREI.\par\smallskip
W. FR. KAESTNER.
\end{center}

\clearpage
\endgroup
\clearpage
\markboth{}{}
\renewcommand{\EdPrefix}{en-}
\pdfbookmark[-1]{Part II. English translation}{en-edition}
\hypertarget{part-en}{}\zlabel{part-en}
\begingroup
\def\BookRunningTitle{A New Proof of an Arithmetical Theorem}
\setlength{\parindent}{1.2em}
\setlength{\parskip}{0pt plus .3pt}
\setlength{\emergencystretch}{1.4em}
\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small\nouppercase{\BookRunningTitle}}
\fancyfoot[C]{\thepage}
\GaussNewcommand{\headrulewidth}{.25pt}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{native-#1}{}\label{native-#1}}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{paper-one-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\GaussNewcommand{\BookRule}[1]{\par\smallskip\centerline{\rule{#1}{.35pt}}\smallskip}
\GaussNewcommand{\dotsfour}{\mathinner{.\,.\,.\,.}}
\GaussNewcommand{\dotstwo}{\mathinner{.\,.}}
\GaussNewcommand{\dotsfive}{\mathinner{.\,.\,.\,.\,.}}
\GaussNewcommand{\pdot}{\mathbin{.}}
\GaussNewcommand{\gbr}[1]{\left[#1\right]}
\providecommand{\GaussBetaFont}{}
\GaussNewcommand{\varbeta}{\mathord{\text{\GaussGlyph{03D0}{GaussBetaSymbol.pdf}}}}
\widowpenalty=10000\clubpenalty=10000\displaywidowpenalty=10000
\raggedbottom
\ifdefined\SourceBraceBox\else\newsavebox{\SourceBraceBox}\fi
\GaussNewcommand{\SourceVectorBrace}[1]{\begingroup
\sbox{\SourceBraceBox}{$\displaystyle #1$}%
\vcenter{\offinterlineskip\hbox{\resizebox{\wd\SourceBraceBox}{4pt}{%
\setlength{\unitlength}{1pt}\begin{picture}(100,8)
\linethickness{.45pt}
\qbezier(0,0)(0,4)(5,4)\put(5,4){\line(1,0){40}}
\qbezier(45,4)(50,4)(50,8)\qbezier(50,8)(50,4)(55,4)
\put(55,4){\line(1,0){40}}\qbezier(95,4)(100,4)(100,0)
\end{picture}}}\kern1pt\hbox{\usebox{\SourceBraceBox}}}\endgroup}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}

\frontmatter
\begin{titlepage}\centering
\vspace*{1cm}{\Large Carl Friedrich Gauss\par}\bigskip
{\huge Arithmetical Papers\par}\bigskip
{\Large English translation\par}\medskip
{\large Volume II: arithmetical papers, reviews and manuscript studies\par}\bigskip\vfill
{\small AI-translated into English using OpenAI GPT-6.1 Sol at reasoning effort max.\par}
\clearpage\thispagestyle{empty}
\begin{minipage}{0.90\linewidth}\small
This selection contains the historical title matter and first five complete papers of Volume II: A New Proof of an Arithmetical Theorem (Articles 1–7); Summation of Certain Special Series (Articles 1–36); New Proofs and Extensions of the Fundamental Theorem in the Theory of Quadratic Residues, with its introduction, fifth proof (Articles 1–3), sixth proof (Articles 1–6) and new algorithm (Articles 1–6); and both papers on the Theory of Biquadratic Residues (Articles 1–23 and 24–76). Five self-reviews from 1808–1831 and seven reviews of other writings from 1809–1831 follow. The latter concern irrational radicals, the factor tables of Chernac and Burckhardt, Erchinger’s construction of the regular seventeen-sided polygon, and Seeber’s positive ternary quadratic forms.

The manuscript studies include Solution of a Pure Congruence, Analysis of Residues, Chapter VI, first part (Articles 237–252); General Investigations of Congruences, Chapter VIII (Articles 330–375 as printed, including the unfinished ending of Article 375), with R. Dedekind’s historical remarks; and Further Development of the Investigations of Pure Equations, complete as printed (Articles 1–19), with Dedekind’s remarks. The fragment Proof of Some Theorems Concerning the Periods of Classes of Binary Quadratic Forms follows, with both theorems, the unfinished ending of the second proof, and Stern’s historical remark.

The texts marked [I.] and [II.] of On the Connection between the Number of Classes into Which Binary Quadratic Forms Are Distributed and Their Determinant, First Paper, follow in full as printed, each with its title and Articles 1–8. The text marked [II.] was presented in 1837. Fragments III–X follow, with their historical editorial notes. Historical remarks on [I.]–[X.] follow. Geometrical Aspect of Ternary Forms follows with its two diagrams, crystallographic tables and Schering’s historical remarks.

\end{minipage}\clearpage\thispagestyle{empty}
\begin{minipage}{0.98\linewidth}\small
Originally German title matter, reviews, the manuscript division title, Fragments III–IV and VIII–X, the geometric notes and the historical remarks are rendered in modern German in the German reader. Their historical originals are supplied separately. The posthumous On the Theory of Biquadratic Residues, text [I.], is included in full as printed, Articles 1–19, with all five diagrams. Text [II.], Preparations for the General Theory of Biquadratic Residues, follows in full as printed, with both preparatory sections and Articles 1–12. Text [III.], Theory of Biquadratic Residues, follows in full as printed, with its title and Articles 1–14, including the joint heading 7–8. Text [IV.] follows in full as printed, Articles 1–5; its second method ends after the fourth step. Text [V.] follows in full as printed, Articles 1–17, with its editable lattice diagram. Text [VI.] follows in full as printed, Articles 1–6. Schering’s complete historical remarks on texts [I.]–[VI.] follow. The originally German prose of these texts is rendered in modern German in the German reader; the historical originals are supplied separately. On the Theory of Complex Numbers follows in full as printed: six fragments [I.]–[VI.] on the decomposition of cubes, the nearest integer, measures of numbers, units and congruences, followed by Schering’s historical remarks. The originally German passages are rendered in modern German in the German reader, and their historical originals are supplied separately. The complete historical table of the quadratic character of the primes from 2 to 997 as residues with respect to the primes from 3 to 503 as divisors follows. The complete historical table for converting common fractions with denominators from the first thousand into decimal fractions follows. The complete historical table of the frequency of prime numbers follows, including its matrices and closing observations. The complete letter from Gauss to Enke of 24 December 1849 follows, including its tables and discussion of prime-number frequency. The German reader renders the originally German letter in modern German; its historical original is supplied separately. The complete historical table of the number of classes of binary quadratic forms follows, with its negative and positive determinants and all printed summaries. Its historical values and abbreviations are retained. The German title is rendered in modern German in the German reader; the historical source is supplied separately. \end{minipage}\clearpage\thispagestyle{empty}
\begin{minipage}{0.98\linewidth}\small
The complete historical Table for Circle Division follows, with all nine factor tables and their printed index lists. Its originally German title and headings are rendered in modern German in the German reader; the historical source is supplied separately. A New Quadrature of the Circle follows with its four complete printed calculations and the arc table, including its historical blanks. On Calculating Common Logarithms follows in full as printed, with its tables and bracketed historical editorial account. Its German original is supplied separately; the German reader gives a modern German rendering. The First Ten Thousand Squares, Indices of Primes in the Higher Number Domain, and the Auxiliary Table for Solving the Indeterminate Equation by the Method of Exclusion follow in full as printed. The original German texts are supplied separately; the German reader gives modern German renderings. The Eighth Section, A Fuller Consideration of Certain Investigations Concerning Circle Division, follows through its whole printed ending in Article 373, including the interruption in Article 371. Both letters from Gauss to Dirichlet, dated 13 September 1826 and 30 May 1828, follow in full with their numerical tables. Their German originals are supplied separately; the German reader gives modern German renderings. Other volumes of Gauss’s works lie outside this reader. Complete Volume I accompanies it in the collected reader.

Historical source: Carl Friedrich Gauss, Werke, Volume II, second printing, Göttingen, 1876.

AI-translated into English using OpenAI GPT-6.1 Sol at reasoning effort max.

\par  Schering’s complete historical closing remarks, the historical contents and the Göttingen imprint follow. Originally German passages are rendered in modern German in the German reader; their historical originals are supplied separately.
\end{minipage}\end{titlepage}

\clearpage
\newcount\SavedTranslationPage
\SavedTranslationPage=\value{page}
\hypersetup{pageanchor=false}
\begingroup
\pagestyle{empty}\thispagestyle{empty}
\pdfbookmark[0]{Translation sources and terminology}{en-translation-sources-II}\hypertarget{en-translation-sources-II}{}\zlabel{en-translation-sources-II}
\noindent{\Large\bfseries Translation sources and terminology\par}\medskip
\small\raggedright
Historical text: Carl Friedrich Gauss, \emph{Werke}, Volume II, second printing, Göttingen, 1876. Historical editorial contributions retain their own authorship and signatures. Originally German passages are rendered in modern German in the German reader; their historical originals are supplied separately.

These English and German editions are AI-translated using OpenAI GPT-6.1 Sol at reasoning effort max, with AI-produced typesetting. The following named human translations and writings are scholarly references for the terminology and usage specified below. Gauss's original-language text remains the mathematical source.

\par\medskip\noindent\textbf{H. Maser.}\par\nobreak\smallskip\noindent German translator and editor, \emph{Carl Friedrich Gauss' Untersuchungen über höhere Arithmetik}, Berlin: Julius Springer, 1889. Corresponding arithmetical passages and German mathematical terminology.\par
\url{https://archive.org/details/carlfriedrichga00gausgoog}
\par\medskip\noindent\textbf{James Caddall Morehead and Adam Miller Hiltebeitel.}\par\nobreak\smallskip\noindent Translators of Gauss's \emph{General Investigations of Curved Surfaces of 1827 and 1825}, Princeton University Library, 1902; Project Gutenberg 36856, TeX edition. Related English geometrical terminology and usage.\par
\url{https://www.gutenberg.org/ebooks/36856}
\par\medskip\noindent\textbf{Paul Taylor; Bernard Leak.}\par\nobreak\smallskip\noindent Taylor's English translation of Gauss's second proof of the fundamental theorem of algebra, with corrections by Leak, 1983. Related English algebraic terminology. The consulted online edition identifies the translation as December 1983, its LaTeX version as August 2003, and the underlying source as last modified on 8 June 2007. Its acknowledgements credit Mark Wainwright for returning Taylor’s notes and Nikita Danilov for typo corrections.\par
\url{https://www.paultaylor.eu/misc/gauss.html}
\par\medskip\noindent\textbf{Ulrich Görtz.}\par\nobreak\smallskip\noindent \emph{Algebra}, WS 2021/22, 3.1.1–3.1.3 and opening of 3.1.4; \emph{Lineare Algebra II}, SS 2021, 18.4. Contemporary German arithmetic and algebraic usage.\par
\url{https://math.ug/a-ws2122/sect0006.html}\par
\url{https://math.ug/la2-ss21/sec-quotient-ring.html}
\par\medskip\noindent\textbf{Nikolay Moshchevitin.}\par\nobreak\smallskip\noindent \emph{Eine Bemerkung über positiv definite quadratische Formen und rationale Punkte}, arXiv:1510.06214v3. Related contemporary German terminology for quadratic forms.\par
\url{https://arxiv.org/abs/1510.06214v3}
\par\medskip\noindent\textbf{Ian O. Angell and Moreton Moore.}\par\nobreak\smallskip\noindent \emph{Projections of cubic crystals}, IUCr, Table 2. English crystallographic nomenclature.\par
\href{https://www.iucr.org/what-we-do/education/pamphlets/projections-of-cubic-crystals}{IUCr: Projections of cubic crystals, Table 2}
\Needspace{7\baselineskip}
\par\medskip\noindent\textbf{Th. Hahn, H. Klapper, U. Müller and M. I. Aroyo.}\par\nobreak\smallskip\noindent \emph{Point groups and crystal classes}, \emph{International Tables for Crystallography A}, 2016, chapter 3.2. Crystal-form names.\par
\url{https://doi.org/10.1107/97809553602060000930}

\Needspace{18\baselineskip}

\clearpage\endgroup\clearpage
\setcounter{page}{\the\SavedTranslationPage}
\hypersetup{pageanchor=true}

\thispagestyle{empty}\SourceLeaf{7}
\pdfbookmark[0]{Collected Works. Volume II}{en-half-title}\hypertarget{en-half-title}{}\zlabel{en-half-title}
\begin{center}
\vspace*{1.8in}
{\Large CARL FRIEDRICH GAUSS COLLECTED WORKS\par}
\vspace{.5in}
{\large VOLUME II.\par}
\end{center}
\clearpage
\thispagestyle{empty}\SourceLeaf{9}
\pdfbookmark[0]{Second printing. 1876}{en-volume-title}\hypertarget{en-volume-title}{}\zlabel{en-volume-title}
\begin{center}
{\Large CARL FRIEDRICH GAUSS\par}
\vspace{.35in}{\Huge COLLECTED WORKS\par}
\vspace{.35in}{\large SECOND VOLUME.\par}
\vspace{.2in}\includegraphics[width=1.6in]{en_title_profile_contrast.png}\par
\vspace{.3in}{\large SECOND PRINTING\par}
\vspace{.2in}PUBLISHED\par
\smallskip{\small BY THE\par}
\medskip{\small ROYAL SOCIETY OF SCIENCES\par}
\smallskip{\small AT\par}
\medskip{\large GÖTTINGEN\par}
\smallskip1876.
\end{center}
\clearpage
\thispagestyle{empty}\SourceLeaf{11}
\pdfbookmark[0]{A new proof of an arithmetical theorem}{en-paper-one-title}\hypertarget{en-paper-one-title}{}\zlabel{en-paper-one-title}
\begin{center}
\vspace*{.8in}
{\Large A NEW PROOF\par}
\bigskip{\large OF AN ARITHMETICAL THEOREM\par}
\vspace{.6in}BY\par
\bigskip{\large CARL FRIEDRICH GAUSS\par}
\vspace{.3in}{\small PRESENTED TO THE ROYAL SOCIETY OF SCIENCES JANUARY 15, 1808.\par}
\vspace{.65in}\rule{.85\linewidth}{.3pt}\par
\smallskip{\small Commentationes societatis regiae scientiarum Gottingensis. Vol. \textsc{xvi}.\par}
{\small Gottingae \textsc{mdcccviii}.\par}
\smallskip\rule{.85\linewidth}{.3pt}
\end{center}
\clearpage

\mainmatter
\SourceLeaf{13}
\begin{center}\Large A NEW PROOF\end{center}

\begin{center}\large OF AN ARITHMETICAL THEOREM.\end{center}

\BookRule{35mm}

\Article{1}

Questions in higher arithmetic very often present a singular phenomenon, which occurs much more rarely in analysis and contributes greatly to their charm. In analytic investigations we usually cannot reach new truths unless we have first thoroughly mastered the principles on which they rest and which must, as it were, open the way to them. In arithmetic, by contrast, most elegant new truths very frequently spring forth through induction and a kind of unexpected good fortune; their proofs lie so deeply hidden and are wrapped in such darkness that they elude every attempt and deny access to the keenest investigations. Moreover, so great and so wonderful is the connection among arithmetical truths that at first sight seem utterly different, that quite often, while we are seeking something quite different, we at last most happily reach the proof so greatly desired and previously sought in vain through long reflection, by a path far different from the one expected. Usually, however, truths of this kind are of such a nature that they can be approached by several very different paths, and the paths that first present themselves are not always the shortest. It must therefore certainly be highly valued if, after such a truth has long been investigated in vain, and has then indeed been proved, but by rather obscure detours, we finally succeed in discovering the simplest and genuine path.

\Article{2}

Among the questions discussed in the preceding article, a distinguished place is held by the theorem containing almost the whole theory of quadratic residues, which in the \emph{Arithmetical Investigations} (Section IV) is distinguished by the name of the \emph{fundamental theorem}\SourceLeaf{14}. The illustrious \textsc{Legendre} must undoubtedly be regarded as the \emph{first} discoverer of this most elegant theorem, after the great geometers \textsc{Euler} and \textsc{Lagrange} had, long before, already discovered several of its special cases by induction. I do not pause here to enumerate these men's attempts at a proof; those who wish may consult the work just mentioned. Let me add only, in confirmation of what was said in the preceding article, what concerns my own attempts. I came upon the theorem itself independently in the year 1795, when I was entirely ignorant of everything that had already been worked out in higher arithmetic and wholly cut off from access to the literature. But for an entire year it tormented me and eluded my most strenuous efforts, until at last I obtained the proof given in the fourth section of that work. Afterwards three others, resting on wholly different principles, presented themselves to me; I gave one in the fifth section, and the others, not inferior to it in elegance, I shall make public on another occasion. But all these proofs, although they seem to leave nothing to be desired in rigour, are derived from principles that are too different in kind, perhaps excepting the first, which nevertheless proceeds by more laborious reasoning and is burdened by rather lengthy operations. I therefore do not hesitate to declare that a \emph{genuine} proof has so far been lacking. Let the experts now judge whether the one that I recently succeeded in discovering, and that the following pages present, deserves to be honoured with this name.

\Article{3}

\textsc{Theorem.} \emph{Let $p$ be a positive prime number; $k$ any integer not divisible by $p$;} \emph{use the following definitions:}

\[
\begin{aligned}
A &\quad \text{\emph{collection of the numbers}}\quad 1,\ 2,\ 3\ \dotsfour\ \tfrac12(p-1)\\
B &\quad \text{\emph{collection of these}}\quad \tfrac12(p+1),\ \tfrac12(p+3),\ \tfrac12(p+5)\ \dotsfour\ p-1
\end{aligned}
\]

\emph{Take the products of $k$ by the individual numbers in $A$, and their least positive residues modulo $p$, which are evidently all distinct and belong partly to $A$, partly to} \emph{$B$. Now if altogether $B$ contains $\mu$ of the residues, $k$ will be either a quadratic residue or a quadratic nonresidue of $p$, according as $\mu$ is even or odd.}

\emph{Proof.} Let the residues belonging to $A$ be $a,\ a^{\prime}\ a^{\prime\prime}\ \dotsfour$, and the remaining ones, belonging to $B$, be $b,b^{\prime},b^{\prime\prime}\dotsfour$. It is clear that the complements of the latter, $p-b,p-b^{\prime},p-b^{\prime\prime}\dotsfour$, are all distinct from the numbers $a,\ a^{\prime},\ a^{\prime\prime}\ \dotsfour$, but together with these fill out the collection\SourceLeaf{15} $A$. Thus we have

\[
\begin{aligned}
1\pdot2\pdot3\ \dotsfour\ \tfrac12(p-1)=aa^{\prime} a^{\prime\prime}\ \dotsfour\ (p-b)(p-b^{\prime})(p-b^{\prime\prime})\ \dotsfour
\end{aligned}
\]

But the latter product evidently becomes

\[
\begin{aligned}
&\equiv(-1)^\mu aa^{\prime} a^{\prime\prime}\ \dotsfour\ bb^{\prime} b^{\prime\prime}\ \dotsfour\ \equiv(-1)^\mu k\pdot2k\pdot3k\ \dotsfour\ \tfrac12(p-1)k\\
&\equiv(-1)^\mu k^{\frac12(p-1)}\,1\pdot2\pdot3\ \dotsfour\ \tfrac12(p-1) (\mathrm{mod.}p)
\end{aligned}
\]

Hence we have

\[
\begin{aligned}
1\equiv(-1)^\mu k^{\frac12(p-1)}
\end{aligned}
\]

or $k^{\frac12(p-1)}\equiv\pm1$, according as $\mu$ is even or odd; our theorem follows immediately.

\Article{4}

We can greatly shorten the following reasoning by introducing some suitable notation. Thus the symbol $(k,p)$ will denote for us the number of products among

\[
\begin{aligned}
k,\ 2k,\ 3k\ \dotsfour\ \tfrac12(p-1)k,
\end{aligned}
\]

whose least positive residues modulo $p$ exceed half of it. Further, when $x$ is any noninteger quantity, we shall use the symbol $[x]$ to denote the integer immediately smaller than $x$ itself, so that $x-[x]$ is always a positive quantity lying between the limits $0$ and $1$. The following relations are now obtained with little trouble:

I. $[x]+[-x]=-1.$

II. $[x]+h=[x+h]$, whenever $h$ is an integer.

III. $[x]+[h-x]=h-1.$

IV. If $x-[x]$ is a fraction smaller than $\tfrac12$, then $[2x]-2[x]=0$; but if $x-[x]$ is greater than $\tfrac12$, then $[2x]-2[x]=1.$

V. Thus, when the least positive residue of the integer $h$ modulo $p$ lies below $\tfrac12p$, we have $\gbr{\frac{2h}{p}}-2\gbr{\frac{h}{p}}=0$; but when that residue lies above $\tfrac12p$, we have $\gbr{\frac{2h}{p}}-2\gbr{\frac{h}{p}}=1.$

\SourceLeaf{16}
VI. It follows at once that $(k,p)=$

\[
\begin{aligned}
&\gbr{\frac{2k}{p}}+\gbr{\frac{4k}{p}}+\gbr{\frac{6k}{p}}\dotsfour+\gbr{\frac{(p-1)k}{p}}\\
&-2\gbr{\frac{k}{p}}-2\gbr{\frac{2k}{p}}-2\gbr{\frac{3k}{p}}\dotsfour-2\gbr{\frac{\frac12(p-1)k}{p}}.
\end{aligned}
\]

VII. From VI and I we obtain without difficulty

\[
\begin{aligned}
(k,p)+(-k,p)=\tfrac12(p-1)
\end{aligned}
\]

It follows that $-k$ has either the same or the opposite relation to $p$ (insofar as it is a quadratic residue or nonresidue of it) as $+k$, according as $p$ is of the form $4n+1$ or of the form $4n+3$. In the former case $-1$ is evidently a residue, in the latter a nonresidue, of $p$.

\Needspace{10\baselineskip}VIII. We shall transform the formula given in VI as follows. By III we have

\[
\begin{aligned}
\gbr{\frac{(p-1)k}{p}}&=k-1-\gbr{\frac{k}{p}},\\
\gbr{\frac{(p-3)k}{p}}&=k-1-\gbr{\frac{3k}{p}},\\
\gbr{\frac{(p-5)k}{p}}&=k-1-\gbr{\frac{5k}{p}}\dotsfour
\end{aligned}
\]

Applying these substitutions to the last $\frac{p\mp1}{4}$ terms of the upper series in that expression, we have

\Needspace{8\baselineskip}\emph{first}, whenever $p$ is of the form $4n+1$

\[
\begin{aligned}
(k,p)&=\tfrac14(k-1)(p-1)\\
& -2\left\{\gbr{\frac{k}{p}}+\gbr{\frac{3k}{p}}+\gbr{\frac{5k}{p}}\dotsfour+\gbr{\frac{\frac12(p-3)k}{p}}\right\}\\
&\qquad-\left\{\gbr{\frac{k}{p}}+\gbr{\frac{2k}{p}}+\gbr{\frac{3k}{p}}\dotsfour+\gbr{\frac{\frac12(p-1)k}{p}}\right\}
\end{aligned}
\]

\Needspace{8\baselineskip}\emph{second}, whenever $p$ is of the form $4n+3$

\[
\begin{aligned}
(k,p)&=\tfrac14(k-1)(p+1)\\
& -2\left\{\gbr{\frac{k}{p}}+\gbr{\frac{3k}{p}}+\gbr{\frac{5k}{p}}\dotsfour+\gbr{\frac{\frac12(p-1)k}{p}}\right\}\\
&\qquad-\left\{\gbr{\frac{k}{p}}+\gbr{\frac{2k}{p}}+\gbr{\frac{3k}{p}}\dotsfour+\gbr{\frac{\frac12(p-1)k}{p}}\right\}
\end{aligned}
\]

IX. For the special case $k=+2$, the formulas just given yield $(2,p)=\tfrac14(p\mp1)$, taking the upper or lower sign according as $p$ is of the form $4n+1$ or $4n+3$. Thus $(2,p)$ is even, and hence $2Rp$, whenever $p$ is of the form $8n+1$ or $8n+7$; on the other hand, $(2,p)$ is odd and $2Np$, whenever $p$ is of the form $8n+3$ or $8n+5$.

\SourceLeaf{17}
\Needspace{14\baselineskip}\Article{5}

\textsc{Theorem.} \emph{Let $x$ be a positive noninteger quantity, among whose multiples $x$, $2x$,} \emph{$3x\dotsfour$ up to $nx$ none is an integer; put $[nx]=h$, from which it is easily concluded} \emph{that among the multiples of the reciprocal quantity $\frac1x$, $\frac2x$, $\frac3x\dotsfive$ up to $\frac hx$ an integer is likewise not} \emph{found. Then I say that we have}

\[
\begin{aligned}
\left.\begin{aligned}
&[x]+[2x]+[3x]\dotstwo+[nx]\\
&+\gbr{\frac1x}+\gbr{\frac2x}+\gbr{\frac3x}\dotsfour+\gbr{\frac hx}
\end{aligned}\right\}=nh.
\end{aligned}
\]

\emph{Proof.} In the series $[x]+[2x]+[3x]\dotsfour+[nx]$, which we shall put $=\Omega$, the first terms up to and including the term in position $\gbr{\frac1x}$ are evidently all $=0$; the following ones up to the term in position $\gbr{\frac2x}$ are all $=1$; the following ones up to the term in position $\gbr{\frac3x}$ are all $=2$, and so on. Hence we have

\[
\begin{aligned}
\left.\begin{aligned}
\Omega={}&0\times\gbr{\frac1x}\\
&+1\times\left\{\gbr{\frac2x}-\gbr{\frac1x}\right\}\\
&+2\times\left\{\gbr{\frac3x}-\gbr{\frac2x}\right\}\\
&+3\times\left\{\gbr{\frac4x}-\gbr{\frac3x}\right\}\\
&\hspace{12mm}\text{etc.}\\
&+(h-1)\left\{\gbr{\frac hx}-\gbr{\frac{h-1}{x}}\right\}\\
&+h\left\{n-\gbr{\frac hx}\right\}
\end{aligned}\right\}=hn-\gbr{\frac1x}-\gbr{\frac2x}-\gbr{\frac3x}\dotsfour-\gbr{\frac hx}
\end{aligned}
\]

Q. E. D.

\Needspace{12\baselineskip}\Article{6}

\textsc{Theorem.} \emph{If $k,p$ denote any positive odd numbers relatively prime to each other, we have}

\[
\begin{aligned}
\left.\begin{aligned}
&\gbr{\frac kp}+\gbr{\frac{2k}{p}}+\gbr{\frac{3k}{p}}\dotsfour+\gbr{\frac{\frac12(p-1)k}{p}}\\
&+\gbr{\frac pk}+\gbr{\frac{2p}{k}}+\gbr{\frac{3p}{k}}\dotsfour+\gbr{\frac{\frac12(k-1)p}{k}}
\end{aligned}\right\}=\tfrac14(k-1)(p-1).
\end{aligned}
\]

\emph{Proof.} Supposing, as we may, that $k<p$, we have $\frac{\frac12(p-1)k}{p}$ less than $\frac12 k$, but greater than $\frac12(k-1)$, and therefore $\gbr{\frac{\frac12(p-1)k}{p}}=\frac12(k-1)$. Thus the present theorem evidently follows immediately from the preceding one by putting there $\frac kp=x$, $\frac12(p-1)=n$, and hence $\frac12(k-1)=h$.

\SourceLeaf{18}
\Needspace{8\baselineskip}Moreover, it can be proved in a similar manner that, if $k$ is an \emph{even} number relatively prime to $p$, we have

\[
\begin{aligned}
\left.\begin{aligned}
&\gbr{\frac kp}+\gbr{\frac{2k}{p}}+\gbr{\frac{3k}{p}}\dotsfour+\gbr{\frac{\frac12(p-1)k}{p}}\\
&+\gbr{\frac pk}+\gbr{\frac{2p}{k}}+\gbr{\frac{3p}{k}}\dotsfour+\gbr{\frac{\frac12 kp}{k}}
\end{aligned}\right\}=\tfrac14 k(p-1)
\end{aligned}
\]

But we do not dwell on this proposition, which is not needed for our purpose.

\clearpage\Article{7}

The fundamental theorem now follows immediately by combining the preceding theorem with proposition VIII of Article 4. Namely, if $k,p$ denote any unequal positive prime numbers, and we put

\[
\begin{aligned}
(k,p)+\gbr{\frac kp}+\gbr{\frac{2k}{p}}+\gbr{\frac{3k}{p}}\dotsfour+\gbr{\frac{\frac12(p-1)k}{p}}&=L\\
(p,k)+\gbr{\frac pk}+\gbr{\frac{2p}{k}}+\gbr{\frac{3p}{k}}\dotsfour+\gbr{\frac{\frac12(k-1)p}{k}}&=M
\end{aligned}
\]

it is clear from VIII of Article 4 that $L$ and $M$ are always even numbers. But by the theorem of Article 6 we have

\[
\begin{aligned}
L+M=(k,p)+(p,k)+\tfrac14(k-1)(p-1)
\end{aligned}
\]

Thus whenever $\frac14(k-1)(p-1)$ is even, which happens if either both $k,p$ or at least one of them is of the form $4n+1$, $(k,p)$ and $(p,k)$ must necessarily be either both even or both odd. But whenever $\frac14(k-1)(p-1)$ is odd, which happens if both $k,p$ are of the form $4n+3$, one of the numbers $(k,p)$, $(p,k)$ must necessarily be even and the other odd. Thus in the former case the relation of $k$ to $p$ and the relation of $p$ to $k$ (insofar as one is a residue or nonresidue of the other) are identical, and in the latter case opposite.

Q. E. D.

\BookRule{35mm}

\clearpage
\def\BookRunningTitle{Summation of Certain Special Series}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{en-paper-two-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\clearpage\thispagestyle{empty}\SourceLeaf{19}
\pdfbookmark[0]{Summation of certain special series}{en-paper-two-title}\hypertarget{en-paper-two-title}{}\zlabel{en-paper-two-title}
\begin{center}
\vspace*{.6in}{\large SUMMATION\par}
\bigskip{\Large OF CERTAIN\par}
\bigskip{\large SPECIAL SERIES\par}
\vspace{.65in}BY\par
\bigskip{\large CARL FRIEDRICH GAUSS\par}
\vspace{.3in}{\small PRESENTED TO THE SOCIETY AUGUST XXIV, MDCCCVIII.\par}
\vspace{.6in}\rule{.85\linewidth}{.3pt}\par
\smallskip{\small Commentationes societatis regiae scientiarum Gottingensis recentiores. Vol. \textsc{i}.\par}
{\small Gottingae \textsc{mdcccxi}.\par}
\smallskip\rule{.85\linewidth}{.3pt}
\end{center}

\clearpage
\SourceLeaf{21}
\begin{center}\Large SUMMATION\end{center}

\begin{center}\large OF CERTAIN SPECIAL SERIES.\end{center}

\BookRule{22mm}

\Article{1}

Among the more notable truths to which the theory of circle division has opened the way, the summation proposed in Disquiss. Arithmet., Article 356, holds a distinguished place. This is due both to its particular elegance and remarkable fruitfulness, which another investigation will later give us occasion to discuss more fully, and to the unusual difficulties that beset its rigorous and complete proof.\quad These difficulties should have been all the less expected because they concern a certain restriction of the theorem more than the theorem itself: once this restriction is disregarded, a proof is immediately available and follows very easily from the theory developed in that work.\quad The theorem was given there in the following form.\quad Suppose that $n$ is a prime number. Represent all the quadratic residues of $n$ between $1$ and $n-1$ inclusive by $a$, and all the nonresidues between the same limits by $b$; finally, let $\omega$ be the arc $\frac{360^{0}}{n}$, and $k$ any fixed integer not divisible by $n$. Then we have

I.\quad for a value of $n$ of the form $4m+1$,

\[
\begin{aligned}
\Sigma\cos ak\omega&=-\tfrac12\pm\tfrac12\surd n\\
\Sigma\cos bk\omega&=-\tfrac12\mp\tfrac12\surd n,\ \text{and hence}\\
\Sigma\cos ak\omega-\Sigma\cos bk\omega&=\pm\surd n\\
\Sigma\sin ak\omega&=0\\
\Sigma\sin bk\omega&=0
\end{aligned}
\]

\SourceLeaf{22}
II.\quad for a value of $n$ of the form $4m+3$,

\[
\begin{aligned}
\Sigma\cos ak\omega&=-\tfrac12\\
\Sigma\cos bk\omega&=-\tfrac12\\
\Sigma\sin ak\omega&=\pm\tfrac12\surd n\\
\Sigma\sin bk\omega&=\mp\tfrac12\surd n\\
\Sigma\sin ak\omega-\Sigma\sin bk\omega&=\pm\surd n
\end{aligned}
\]

These summations were proved with full rigor in the place cited, and the only difficulty that remains here is to determine the \emph{sign} to be placed before the radical.\quad It can indeed be shown without difficulty that this sign depends on the number $k$ to the following extent: the \emph{same} sign must hold for all values of $k$ that are quadratic residues of $n$, and the opposite sign for all values of $k$ that are quadratic nonresidues of $n$.\quad Thus the whole question turns on the value $k=1$: as soon as the sign for this value is known, the signs for all the other values of $k$ are immediately available as well.\quad Yet this very question, which at first seems to be among the easier ones, presents us with unforeseen difficulties, and the method that had guided us this far without impediment utterly refuses any further help.

\Article{2}

Before proceeding further, it will be useful to work out some examples of our summation numerically; we should, however, first make a few general observations.

I.\quad In the case where $n$ is a prime number of the form $4m+1$, let all the quadratic residues of $n$ between $1$ and $\frac12(n-1)$ inclusive be represented by $a^{\prime}$, and all the nonresidues between the same limits by $b^{\prime}$. All the $n-a^{\prime}$ are known to be among the $a$, and all the $n-b^{\prime}$ among the $b$. Since all the $a^{\prime}$, $b^{\prime}$, $n-a^{\prime}$, $n-b^{\prime}$ together evidently make up the entire collection of numbers $1$, $2$, $3\dotsfour$ $n-1$, all the $a^{\prime}$ together with all the $n-a^{\prime}$ comprise all the $a$; likewise all the $b^{\prime}$ together with all the $n-b^{\prime}$ comprise all the $b$.\quad Hence

\SourceLeaf{23}
\[
\begin{aligned}
\Sigma\cos ak\omega&=\Sigma\cos a^{\prime}k\omega+\Sigma\cos(n-a^{\prime})k\omega\\
\Sigma\cos bk\omega&=\Sigma\cos b^{\prime}k\omega+\Sigma\cos(n-b^{\prime})k\omega\\
\Sigma\sin ak\omega&=\Sigma\sin a^{\prime}k\omega+\Sigma\sin(n-a^{\prime})k\omega\\
\Sigma\sin bk\omega&=\Sigma\sin b^{\prime}k\omega+\Sigma\sin(n-b^{\prime})k\omega
\end{aligned}
\]

Now, since $\cos(n-a^{\prime})k\omega=\cos a^{\prime}k\omega$, $\cos(n-b^{\prime})k\omega=\cos b^{\prime}k\omega$, $\sin(n-a^{\prime})k\omega=-\sin a^{\prime}k\omega$, $\sin(n-b^{\prime})k\omega=-\sin b^{\prime}k\omega$, it follows at once that

\[
\begin{aligned}
\Sigma\sin ak\omega&=\Sigma\sin a^{\prime}k\omega-\Sigma\sin a^{\prime}k\omega=0\\
\Sigma\sin bk\omega&=\Sigma\sin b^{\prime}k\omega-\Sigma\sin b^{\prime}k\omega=0
\end{aligned}
\]

The summation of the cosines takes the form

\[
\begin{aligned}
\Sigma\cos ak\omega&=2\Sigma\cos a^{\prime}k\omega\\
\Sigma\cos bk\omega&=2\Sigma\cos b^{\prime}k\omega
\end{aligned}
\]

so that we must have

\[
\begin{aligned}
1+4\Sigma\cos a^{\prime}k\omega&=\pm\surd n\\
1+4\Sigma\cos b^{\prime}k\omega&=\mp\surd n\\
2\Sigma\cos a^{\prime}k\omega-2\Sigma\cos b^{\prime}k\omega&=\pm\surd n
\end{aligned}
\]

\Needspace{9\baselineskip}II.\quad In the case where $n$ is of the form $4m+3$, the complement of any residue $a$ to $n$ is a nonresidue, and the complement of any $b$ is a residue. Thus all the $n-a$ coincide with all the $b$, and all the $n-b$ with all the $a$. This gives

\[
\begin{aligned}
\Sigma\cos ak\omega=\Sigma\cos(n-b)k\omega=\Sigma\cos bk\omega
\end{aligned}
\]

Since all the $a$ and $b$ together make up all the numbers $1$, $2$, $3\dotsfour n-1$, and hence $\Sigma\cos ak\omega+\Sigma\cos bk\omega=\cos k\omega+\cos2k\omega+\cos3k\omega+\text{etc.}$ $+\cos(n-1)k\omega=-1$, the summations

\[
\begin{aligned}
\Sigma\cos ak\omega&=-\tfrac12\\
\Sigma\cos bk\omega&=-\tfrac12
\end{aligned}
\]

follow immediately.\quad Likewise,

\[
\begin{aligned}
\Sigma\sin ak\omega=\Sigma\sin(n-b)k\omega=-\Sigma\sin bk\omega
\end{aligned}
\]

\SourceLeaf{24}
which shows how the two summations

\[
\begin{aligned}
2\Sigma\sin ak\omega&=\pm\surd n\\
2\Sigma\sin bk\omega&=\mp\surd n
\end{aligned}
\]

depend on one another.

\Article{3}

Here are the numerical calculations for several examples:

I.\quad For $n=5$ there is one value of $a^{\prime}$, namely $a^{\prime}=1$, and one value of $b^{\prime}$, namely $b^{\prime}=2$. We have

\[
\begin{aligned}
\cos\omega=+0{,}3090169944\qquad\cos2\omega=-0{,}8090169944
\end{aligned}
\]

and hence $1+4\cos\omega=+\surd5$,\quad $1+4\cos2\omega=-\surd5$.

II.\quad For $n=13$ there are three values of $a^{\prime}$, namely $1$, $3$, $4$, and as many values of $b^{\prime}$, namely $2$, $5$, $6$. We calculate

{\small\setlength{\arraycolsep}{2.5pt}\GaussNewcommand{\arraystretch}{1.15}
\[
\begin{array}{rclcrcl}
\cos\omega&=&+0{,}8854560257&\qquad&\cos2\omega&=&+0{,}5680647467\\
\cos3\omega&=&+0{,}1205366803&\qquad&\cos5\omega&=&-0{,}7485107482\\
\cos4\omega&=&-0{,}3546048870&\qquad&\cos6\omega&=&-0{,}9709418174\\\cline{1-3}\cline{5-7}
\text{Sum}&=&+0{,}6513878190&\qquad&\text{Sum}&=&-1{,}1513878189
\end{array}
\]
}

Hence $1+4\Sigma\cos a^{\prime}\omega=+\surd13$,\quad $1+4\Sigma\cos b^{\prime}\omega=-\surd13$.

\Needspace{13\baselineskip}III.\quad For $n=17$ we have four values of $a^{\prime}$, namely $1$, $2$, $4$, $8$, and as many values of $b^{\prime}$, namely $3$, $5$, $6$, $7$.\quad The cosines are therefore calculated as follows:

{\small\setlength{\arraycolsep}{2.5pt}\GaussNewcommand{\arraystretch}{1.15}
\[
\begin{array}{rclcrcl}
\cos\omega&=&+0{,}9324722294&\qquad&\cos3\omega&=&+0{,}4457383558\\
\cos2\omega&=&+0{,}7390089172&\qquad&\cos5\omega&=&-0{,}2736629901\\
\cos4\omega&=&+0{,}0922683595&\qquad&\cos6\omega&=&-0{,}6026346364\\
\cos8\omega&=&-0{,}9829730997&\qquad&\cos7\omega&=&-0{,}8502171357\\\cline{1-3}\cline{5-7}
\text{Sum}&=&+0{,}7807764064&\qquad&\text{Sum}&=&-1{,}2807764065
\end{array}
\]
}

Hence $1+4\Sigma\cos a^{\prime}\omega=+\surd17$,\quad $1+4\Sigma\cos b^{\prime}\omega=-\surd17$.

\SourceLeaf{25}
IV.\quad For $n=3$ there is just one value of $a$, namely $a=1$, to which corresponds

\[
\begin{aligned}
\sin\omega=+0{,}8660254038
\end{aligned}
\]

Hence $2\sin\omega=+\surd3$.

V.\quad For $n=7$ there are three values of $a$, namely $1$, $2$, $4$. These give the sines

{\small\setlength{\arraycolsep}{2.5pt}\GaussNewcommand{\arraystretch}{1.15}
\[
\begin{array}{rcll}
\sin\omega&=&+0{,}7818314825&\\
\sin2\omega&=&+0{,}9749279122&\\
\sin4\omega&=&-0{,}4338837391&\\\cline{1-3}
\text{Sum}&=&+1{,}3228756556,&\text{and hence }2\Sigma\sin a\omega=+\surd7.
\end{array}
\]
}

VI.\quad For $n=11$ the values of $a$ are $1$, $3$, $4$, $5$, $9$, to which correspond the sines

{\small\setlength{\arraycolsep}{2.5pt}\GaussNewcommand{\arraystretch}{1.15}
\[
\begin{array}{rcll}
\sin\omega&=&+0{,}5406408175&\\
\sin3\omega&=&+0{,}9898214419&\\
\sin4\omega&=&+0{,}7557495744&\\
\sin5\omega&=&+0{,}2817325568&\\
\sin9\omega&=&-0{,}9096319954&\\\cline{1-3}
\text{Sum}&=&+1{,}6583123952,&\text{and hence }2\Sigma\sin a\omega=+\surd11.
\end{array}
\]
}

\Needspace{19\baselineskip}VII.\quad For $n=19$ the values of $a$ are $1$, $4$, $5$, $6$, $7$, $9$, $11$, $16$, $17$, to which correspond the sines

{\small\setlength{\arraycolsep}{2.5pt}\GaussNewcommand{\arraystretch}{1.15}
\[
\begin{array}{rcll}
\sin\omega&=&+0{,}3246994692&\\
\sin4\omega&=&+0{,}9694002659&\\
\sin5\omega&=&+0{,}9965844930&\\
\sin6\omega&=&+0{,}9157733267&\\
\sin7\omega&=&+0{,}7357239107&\\
\sin9\omega&=&+0{,}1645945903&\\
\sin11\omega&=&-0{,}4759473930&\\
\sin16\omega&=&-0{,}8371664783&\\
\sin17\omega&=&-0{,}6142127127&\\\cline{1-3}
\text{Sum}&=&+2{,}1794494718,&\text{and hence }2\Sigma\sin a\omega=+\surd19.
\end{array}
\]
}

\SourceLeaf{26}
\Article{4}

In all these examples the radical takes the positive sign. This is also easily confirmed for the larger values $n=23$, $n=29$, etc., and already makes it highly probable that the same holds in general.\quad But a proof of this phenomenon cannot be drawn from the principles set out in the place cited, and it must with full justification be regarded as a matter for deeper investigation.\quad The purpose of this paper is therefore to present a rigorous proof of this most elegant theorem, attempted in vain in various ways over several years and finally achieved through unusual and quite subtle considerations. At the same time we shall bring the theorem to a far greater degree of generality, preserving, or rather increasing, its elegance.\quad Finally, as a crowning addition, we shall show the remarkable and very close connection between this summation and another arithmetical theorem of the greatest importance.\quad We hope that these investigations will themselves be welcome to geometers, and that the methods by which we have accomplished all this, and which may also be useful on other occasions, will be considered worthy of their attention.

\Article{5}

Our proof comes from considering a special kind of series whose terms depend on expressions such as

\[
\begin{aligned}
\frac{(1-x^m)\,(1-x^{m-1})\,(1-x^{m-2})\dotsfour(1-x^{m-\mu+1})}{(1-x)\,(1-xx)\,(1-x^3)\dotsfive(1-x^\mu)}
\end{aligned}
\]

For brevity we shall denote such a fraction by $(m,\mu)$, and first make a few general observations about functions of this kind.

\Needspace{19\baselineskip}I.\quad Whenever $m$ is a positive integer less than $\mu$, the function $(m,\mu)$ evidently vanishes, since the numerator contains the factor $1-x^{0}$.\quad For $m=\mu$, the factors in the numerator are identical, in reverse order, to those in the denominator, so that $(\mu,\mu)=1$. Finally, for the case where $m$ is a positive integer greater than $\mu$, we have the formulas

\[
\begin{aligned}
(\mu+1,\mu)&=\frac{1-x^{\mu+1}}{1-x}=(\mu+1,1)\\
(\mu+2,\mu)&=\frac{(1-x^{\mu+2})\,(1-x^{\mu+1})}{(1-x)\qquad(1-xx)}=(\mu+2,2)\\
(\mu+3,\mu)&=\frac{(1-x^{\mu+3})(1-x^{\mu+2})(1-x^{\mu+1})}{(1-x)\qquad(1-xx)\qquad(1-x^3)}=(\mu+3,3)\ \text{etc.}
\end{aligned}
\]

\SourceLeaf{27}
or, in general,

\[
\begin{aligned}
(m,\mu)=(m,m-\mu)
\end{aligned}
\]

II.\quad Further, it is easily confirmed that in general

\[
\begin{aligned}
(m,\mu+1)=(m-1,\mu+1)+x^{m-\mu-1}(m-1,\mu)
\end{aligned}
\]

and since we likewise have

\[
\begin{aligned}
(m-1,\mu+1)&=(m-2,\mu+1)+x^{m-\mu-2}(m-2,\mu)\\
(m-2,\mu+1)&=(m-3,\mu+1)+x^{m-\mu-3}(m-3,\mu)\\
(m-3,\mu+1)&=(m-4,\mu+1)+x^{m-\mu-4}(m-4,\mu),\ \text{etc.}
\end{aligned}
\]

and can continue this series as far as

\[
\begin{aligned}
(\mu+2,\mu+1)&=(\mu+1,\mu+1)+x(\mu+1,\mu)\\
&=(\mu,\mu)+x(\mu+1,\mu)
\end{aligned}
\]

provided that $m$ is a positive integer greater than $\mu+1$, we obtain

\[
\begin{aligned}
(m,\mu+1)&=(\mu,\mu)+x(\mu+1,\mu)+xx(\mu+2,\mu)\\
&\qquad+x^3(\mu+3,\mu)+\text{etc.}\\
&\qquad+x^{m-\mu-1}(m-1,\mu)
\end{aligned}
\]

\Needspace{16\baselineskip}This shows that if, for some fixed value of $\mu$, every function $(m,\mu)$ is a polynomial whenever $m$ is a positive integer, then every function $(m,\mu+1)$ must also be a polynomial.\quad Since that supposition holds for $\mu=1$, it therefore also holds for $\mu=2$, and hence for $\mu=3$, etc. That is, in general, for any positive integral value of $m$, $(m,\mu)$ is a polynomial, or equivalently the product

\[
\begin{aligned}
(1-x^m)(1-x^{m-1})(1-x^{m-2})\dotsfour(1-x^{m-\mu+1})
\end{aligned}
\]

is divisible by

\[
\begin{aligned}
(1-x)(1-x^2)(1-x^3)\dotsfour(1-x^\mu)
\end{aligned}
\]

\clearpage\Needspace{14\baselineskip}\Article{6}

We shall now consider two series, both of which can lead to our goal.\quad The first series is

\SourceLeaf{28}
\[
\begin{aligned}
&1-\frac{1-x^m}{1-x}+\frac{(1-x^m)\,(1-x^{m-1})}{(1-x)\,(1-xx)}\\
&\qquad-\frac{(1-x^m)(1-x^{m-1})(1-x^{m-2})}{(1-x)\quad(1-xx)\quad(1-x^3)}+\text{etc.}
\end{aligned}
\]

or

\[
\begin{aligned}
1-(m,1)+(m,2)-(m,3)+(m,4)-\text{etc.}
\end{aligned}
\]

which for brevity we shall denote by $f(x,m)$.\quad First, it is immediately evident that whenever $m$ is a positive integer this series \emph{terminates} after its term in position $m+1$ (with $=\pm1$), and that in this case its sum must therefore be a finite polynomial in $x$.\quad Further, Article 5, II, shows that in general, for any value of $m$,

\[
\begin{aligned}
1&=1\\
-(m,1)&=-(m-1,1)-x^{m-1}\\
+(m,2)&=+(m-1,2)+x^{m-2}(m-1,1)\\
-(m,3)&=-(m-1,3)-x^{m-3}(m-1,2),\ \text{etc.}
\end{aligned}
\]

and hence

\[
\begin{aligned}
f(x,m)&=1-x^{m-1}-(1-x^{m-2})(m-1,1)\\
&\qquad+(1-x^{m-3})(m-1,2)\\
&\qquad-(1-x^{m-4})(m-1,3)+\text{etc.}
\end{aligned}
\]

But evidently

\[
\begin{aligned}
(1-x^{m-2})(m-1,1)&=(1-x^{m-1})(m-2,1)\\
(1-x^{m-3})(m-1,2)&=(1-x^{m-1})(m-2,2)\\
(1-x^{m-4})(m-1,3)&=(1-x^{m-1})(m-2,3),\ \text{etc.}
\end{aligned}
\]

from which we deduce the equation

\[
\begin{aligned}
f(x,m)=(1-x^{m-1})f(x,m-2)\ .\ .\ .\ .\ .\ .\ .\ .\ [1]
\end{aligned}
\]

\clearpage\Needspace{11\baselineskip}\Article{7}

Since for $m=0$ we have $f(x,m)=1$, the formula just found gives

\[
\begin{aligned}
f(x,2)&=1-x\\
f(x,4)&=(1-x)(1-x^3)\\
f(x,6)&=(1-x)(1-x^3)(1-x^5)\\
f(x,8)&=(1-x)(1-x^3)(1-x^5)(1-x^7),\ \text{etc.}
\end{aligned}
\]

or, in general, for any even value of $m$,

\[
\begin{aligned}
f(x,m)=(1-x)(1-x^3)(1-x^5)\dotsfour(1-x^{m-1})\ .\ .\ .\ [2].
\end{aligned}
\]

\SourceLeaf{29}
On the other hand, since for $m=1$ we have $f(x,m)=0$, we also have

\[
\begin{aligned}
f(x,3)&=0\\
f(x,5)&=0\\
f(x,7)&=0\ \text{etc.}
\end{aligned}
\]

\Needspace{5\baselineskip}or, in general, for any odd value of $m$,

\[
\begin{aligned}
f(x,m)=0
\end{aligned}
\]

The latter summation could, moreover, already have been derived from the fact that in the series

\[
\begin{aligned}
1-(m,1)+(m,2)-(m,3)+\text{etc.}+(m,m-1)-(m,m)
\end{aligned}
\]

the last term cancels the first, the next to last cancels the second, etc.

\Article{8}

For our purpose the case where $m$ is a positive odd integer is sufficient. But the unusual nature of the matter makes it worthwhile to add a few remarks about the cases where $m$ is fractional or negative.\quad Our series then evidently no longer terminates, but continues to infinity; it is also easily seen that it becomes divergent whenever $x$ is given a value less than $1$, so that its summation must be restricted to values of $x$ greater than $1$.

\Needspace{13\baselineskip}By formula [1] of Article 6 we have

\[
\begin{aligned}
f(x,-2)&=\frac{1}{1-\frac1x}\\[8pt]
f(x,-4)&=\frac{1}{1-\frac1x}\pdot\frac{1}{1-\frac1{x^3}}\\[8pt]
f(x,-6)&=\frac{1}{1-\frac1x}\pdot\frac{1}{1-\frac1{x^3}}\pdot\frac{1}{1-\frac1{x^5}},\ \text{etc.}
\end{aligned}
\]

so that the value of the function $f(x,m)$ can also be given in finite terms for a negative even integral value of $m$.\quad For the remaining values of $m$, however, we shall convert the function $f(x,m)$ into an \emph{infinite product} as follows.

As $m$ tends to a negative \emph{infinite} value, the function $f(x,m)$ becomes

\SourceLeaf{30}
\[
\begin{aligned}
&1+\frac1{x-1}+\frac1{x-1}\pdot\frac1{xx-1}\\
&\qquad+\frac1{x-1}\pdot\frac1{xx-1}\pdot\frac1{x^3-1}+\text{etc.}
\end{aligned}
\]

This series is therefore equal to the infinite product

\[
\begin{aligned}
\frac1{1-\frac1x}\pdot\frac1{1-\frac1{x^3}}\pdot\frac1{1-\frac1{x^5}}\pdot\frac1{1-\frac1{x^7}}\;\text{etc. to infinity.}
\end{aligned}
\]

Further, since in general

\[
\begin{aligned}
f(x,m)&=f(x,m-2\lambda)\pdot(1-x^{m-1})(1-x^{m-3})\\
&\qquad(1-x^{m-5})\dotstwo(1-x^{m-2\lambda+1})
\end{aligned}
\]

we have

\[
\begin{aligned}
f(x,m)&=f(x,-\infty)\pdot(1-x^{m-1})(1-x^{m-3})(1-x^{m-5})\\
&\qquad\text{etc. to infinity.}\\
&=\frac{1-x^{m-1}}{1-x^{-1}}\pdot\frac{1-x^{m-3}}{1-x^{-3}}\pdot\frac{1-x^{m-5}}{1-x^{-5}}\pdot\frac{1-x^{m-7}}{1-x^{-7}}\\
&\qquad\text{etc. to infinity.}
\end{aligned}
\]

whose factors evidently converge ever more closely to unity as they continue.

The case $m=-1$ deserves particular attention. Here

\[
\begin{aligned}
f(x,-1)=1+x^{-1}+x^{-3}+x^{-6}+x^{-10}+\text{etc.}
\end{aligned}
\]

\Needspace{9\baselineskip}This series is therefore equal to the infinite product

\[
\begin{aligned}
\frac{1-x^{-2}}{1-x^{-1}}\pdot\frac{1-x^{-4}}{1-x^{-3}}\pdot\frac{1-x^{-6}}{1-x^{-5}}\;\text{etc.}
\end{aligned}
\]

or, writing $x$ for $x^{-1}$, we obtain

\[
\begin{aligned}
1+x+x^3+x^6+\text{etc.}&=\frac{1-xx}{1-x}\pdot\frac{1-x^4}{1-x^3}\pdot\frac{1-x^6}{1-x^5}\\
&\qquad\pdot\frac{1-x^8}{1-x^7}\;\text{etc.}
\end{aligned}
\]

This equality between two rather intricate expressions, to which we shall return on another occasion, is certainly very remarkable.

\Needspace{15\baselineskip}\Article{9}

Secondly, we shall consider the series

\[
\begin{aligned}
&1+x^{\frac12}\frac{1-x^m}{1-x}+x\frac{(1-x^m)(1-x^{m-1})}{(1-x)(1-xx)}\\
&\qquad+x^{\frac32}\frac{(1-x^m)(1-x^{m-1})(1-x^{m-2})}{(1-x)(1-xx)(1-x^3)}+\text{etc.}
\end{aligned}
\]

or

\[
\begin{aligned}
1+x^{\frac12}(m,1)+x(m,2)+x^{\frac32}(m,3)+xx(m,4)+\text{etc.}
\end{aligned}
\]

which we shall denote by $F(x,m)$.\quad We restrict this investigation to the case where $m$ is a positive integer, so that this series too always ends
\SourceLeaf{31}
at its term in position $m+1$ (with $=x^{\frac12m}(m,m)$).\quad Since

\[
\begin{aligned}
(m,m)=1,\quad(m,m-1)=(m,1),\quad(m,m-2)=(m,2),\;\text{etc.}
\end{aligned}
\]

the series can also be written as follows:

\[
\begin{aligned}
F(x,m)&=x^{\frac12m}+x^{\frac12(m-1)}(m,1)\\&\qquad+x^{\frac12(m-2)}(m,2)+x^{\frac12(m-3)}(m,3)+\text{etc.}
\end{aligned}
\]

This gives

\[
\begin{aligned}
(1+x^{\frac12m+\frac12})F(x,m)&=1+x^{\frac12}(m,1)+x(m,2)\\&\qquad+x^{\frac32}(m,3)+\text{etc.}\\
&+x^{\frac12}\pdot x^m+x\pdot x^{m-1}(m,1)\\&\qquad+x^{\frac32}\pdot x^{m-2}(m,2)+\text{etc.}
\end{aligned}
\]

Since we have (Article 5, II)

\[
\begin{aligned}
(m,1)+x^m&=(m+1,1)\\
(m,2)+x^{m-1}(m,1)&=(m+1,2)\\
(m,3)+x^{m-2}(m,2)&=(m+1,3),\;\text{etc.}
\end{aligned}
\]

we obtain

\[
\begin{aligned}
(1+x^{\frac12m+\frac12})F(x,m)=F(x,m+1)\ .\; .\; .\; .\; .\; .\; .\ [3]
\end{aligned}
\]

But $F(x,0)=1$, so that

\[
\begin{aligned}
F(x,1)&=1+x^{\frac12}\\
F(x,2)&=(1+x^{\frac12})(1+x)\\
F(x,3)&=(1+x^{\frac12})(1+x)(1+x^{\frac32}),\;\text{etc.}
\end{aligned}
\]

or, in general,

\[
\begin{aligned}
F(x,m)&=(1+x^{\frac12})(1+x)(1+x^{\frac32})\\&\qquad\dotsfour(1+x^{\frac12m})\ .\; .\; .\; .\quad[4]
\end{aligned}
\]

\Needspace{12\baselineskip}\Article{10}

With these preliminary investigations in place, let us now come closer to our aim.\quad For a prime value of $n$, the squares $1$, $4$, $9\dotsfour(\frac12(n-1))^2$ are all incongruent to one another modulo $n$; their least residues for this modulus must therefore be identical to the numbers $a$, and hence

\[
\begin{aligned}
\Sigma\cos ak\omega&=\cos k\omega+\cos4k\omega+\cos9k\omega\\&\qquad+\text{etc.}+\cos(\tfrac12(n-1))^2k\omega\\
\Sigma\sin ak\omega&=\sin k\omega+\sin4k\omega+\sin9k\omega\\&\qquad+\text{etc.}+\sin(\tfrac12(n-1))^2k\omega
\end{aligned}
\]

Likewise, since the same squares $1$, $4$, $9\dotsfour(\frac12(n-1))^2$, in reverse order, are congruent to $(\frac12(n+1))^2$, $(\frac12(n+3))^2$, $(\frac12(n+5))^2\dotsfive(n-1)^2$, we also have

\SourceLeaf{32}

\[
\begin{aligned}
\Sigma\cos ak\omega&=\cos(\tfrac12(n+1))^2k\omega\\&\qquad+\cos(\tfrac12(n+3))^2k\omega+\text{etc.}+\cos(n-1)^2k\omega\\
\Sigma\sin ak\omega&=\sin(\tfrac12(n+1))^2k\omega\\&\qquad+\sin(\tfrac12(n+3))^2k\omega+\text{etc.}+\sin(n-1)^2k\omega
\end{aligned}
\]

\Needspace{9\baselineskip}Thus, putting

\[
\begin{aligned}
T&=1+\cos k\omega+\cos4k\omega+\cos9k\omega\\&\qquad+\text{etc.}+\cos(n-1)^2k\omega\\
U&=\phantom{1+}\sin k\omega+\sin4k\omega+\sin9k\omega\\&\qquad+\text{etc.}+\sin(n-1)^2k\omega
\end{aligned}
\]

we obtain

\[
\begin{aligned}
1+2\Sigma\cos ak\omega&=T\\
2\Sigma\sin ak\omega&=U
\end{aligned}
\]

This shows that the summations proposed in Article 1 depend on summing the series $T$ and $U$. We shall therefore leave the former aside and direct our investigation to these, carrying it out generally enough to include both prime values of $n$ and any composite values.\quad We shall, however, suppose that the number $k$ is relatively prime to $n$: the case where $k$ and $n$ have a common divisor can be reduced to this one without difficulty.

\Needspace{12\baselineskip}\Article{11}

Let us denote the imaginary quantity $\surd{-1}$ by $i$ and put

\[
\begin{aligned}
\cos k\omega+i\sin k\omega=r
\end{aligned}
\]

Then $r^n=1$, or $r$ is a root of the equation $r^n-1=0$.\quad It is easy to see that all the numbers $k$, $2k$, $3k\dotsfour(n-1)k$ are not divisible by $n$ and are incongruent to one another modulo $n$. Thus the powers of $r$

\[
\begin{aligned}
1,\;r,\;rr,\;r^3\dotsfour r^{n-1}
\end{aligned}
\]

are all unequal, while each also satisfies the equation $x^n-1=0$. For this reason these powers represent \emph{all} the roots of the equation $x^n-1=0$.

These conclusions would not hold if $k$ had a common divisor with $n$. For if $\nu$ were such a common divisor, $k\pdot\dfrac n\nu$ would be divisible by $n$, and hence a power lower than $r^n$, namely $r^{\frac n\nu}$, would equal unity.\quad In this case, therefore, the powers of $r$ represent at most $\dfrac n\nu$ roots of the equation $x^n-1=0$, and indeed give that many distinct roots if $\nu$ is the \emph{greatest} common divisor of the numbers\SourceLeaf{33}
$k$, $n$.\quad In our case, where $k$ and $n$ are supposed relatively prime, $r$ can conveniently be called a \emph{proper root} of the equation $x^n-1=0$. In the other case, where $k$ and $n$ have a (greatest) common divisor $\nu$, $r$ would be called an \emph{improper root} of that equation. Then, however, the same $r$ would evidently be a proper root of the equation $x^{\frac n\nu}-1=0$.\quad The simplest improper root is unity, and when $n$ is a prime number there are no other improper roots at all.

\Needspace{13\baselineskip}\Article{12}

Now, if we put

\[
\begin{aligned}
W=1+r+r^4+r^9+\text{etc.}+\text{etc.}+r^{(n-1)^2}
\end{aligned}
\]

we evidently have $W=T+iU$, so that $T$ is the real part of $W$, and $U$ is obtained from the imaginary part of $W$ by removing the factor $i$.\quad The whole question is therefore reduced to finding the sum $W$. For this purpose we can use either the series considered in Article 6 or the one we showed how to sum in Article 9; the former, however, is less suitable when $n$ is even.\quad Nevertheless, we hope that readers will welcome our treating the case where $n$ is odd by two methods.

First, then, suppose that $n$ is an odd number, that $r$ denotes any proper root of the equation $x^n-1=0$, and that in the function $f(x,m)$ we put $x=r$ and $m=n-1$.\quad We evidently obtain

\[
\begin{aligned}
\frac{1-x^m}{1-x}&=\frac{1-r^{-1}}{1-r}=-r^{-1}\\
\frac{1-x^{m-1}}{1-xx}&=\frac{1-r^{-2}}{1-rr}=-r^{-2}\\
\frac{1-x^{m-2}}{1-x^3}&=\frac{1-r^{-3}}{1-r^3}=-r^{-3},\;\text{etc.}
\end{aligned}
\]

as far as

\[
\begin{aligned}
\frac{1-x}{1-x^m}=\frac{1-r^{-m}}{1-r^m}=-r^{-m}
\end{aligned}
\]

(It is worth pointing out that these equations hold only insofar as $r$ is supposed to be a proper root: if $r$ were an improper root, the numerator and denominator of some of these fractions would vanish together, and the fractions would therefore become indeterminate).

From this we deduce the following equation

\SourceLeaf{34}

\[
\begin{aligned}
f(r,n-1)&=1+r^{-1}+r^{-3}+r^{-6}+\text{etc.}+r^{-\frac12(n-1)n}\\
&=(1-r)(1-r^3)(1-r^5)\dotsfive(1-r^{n-2})
\end{aligned}
\]

The same equation still holds if we replace $r$ by $r^\lambda$, where $\lambda$ denotes any integer relatively prime to $n$: for then $r^\lambda$ too is a proper root of the equation $x^n-1=0$.\quad Let us therefore replace $r$ by $r^{n-2}$, or equivalently $r^{-2}$. We obtain

\[
\begin{aligned}
&1+r^2+r^6+r^{12}+\text{etc.}+r^{(n-1)n}\\&\qquad=(1-r^{-2})(1-r^{-6})(1-r^{-10})\ldots(1-r^{-2(n-2)})
\end{aligned}
\]

Let us multiply both sides of this equation by

\[
\begin{aligned}
r\pdot r^3\pdot r^5\dotsfour r^{(n-2)}=r^{\frac14(n-1)^2}
\end{aligned}
\]

\Needspace{13\baselineskip}and, since

\[
\begin{aligned}
r^{2+\frac14(n-1)^2}&=r^{\frac14(n-3)^2},\\r^{(n-1)n+\frac14\,n-1)^2}=r^{\frac14(n+1)^2}\\
r^{6+\frac14(n-1)^2}&=r^{\frac14(n-5)^2},\\r^{(n-2)(n-1)+\frac14(n-1)^2}=r^{\frac14(n+3)^2}\\
r^{12+\frac14(n-1)^2}&=r^{\frac14(n-7)^2},\\r^{(n-3)(n-2)+\frac14(n-1)^2}=r^{\frac14(n+5)^2},\;\text{etc.}
\end{aligned}
\]

the following equation results:

\[
\begin{aligned}
&r^{\frac14(n-1)^2}+r^{\frac14(n-3)^2}+r^{\frac14(n-5)^2}+\text{etc.}+r+1\\
&+r^{\frac14(n+1)^2}+r^{\frac14(n+3)^2}+r^{\frac14(n+5)^2}\\&\qquad+\text{etc.}+r^{\frac14(2n-2)^2}\\
&\qquad=(r-r^{-1})(r^3-r^{-3})(r^5-r^{-5})\dotsfour(r^{n-2}-r^{-n+2})
\end{aligned}
\]

\Needspace{7\baselineskip}or, arranging the terms on the left side differently,

\[
\begin{aligned}
&1+r+r^4+\text{etc.}+r^{(n-1)^2}\\&\qquad=(r-r^{-1})(r^3-r^{-3})\ldots(r^{n-2}-r^{-n+2})\quad\dotstwo\quad[5]
\end{aligned}
\]

\Needspace{16\baselineskip}
\Article{13}

The factors on the right side of equation $[5]$ can also be written as follows:

\[
\begin{aligned}
r-r^{-1}&=-(r^{n-1}-r^{-n+1})\\
r^3-r^{-3}&=-(r^{n-3}-r^{-n+3})\\
r^5-r^{-5}&=-(r^{n-5}-r^{-n+5}),\;\text{etc.}
\end{aligned}
\]

up to

\[
\begin{aligned}
r^{n-2}-r^{-n+2}=-(r^2-r^{-2})
\end{aligned}
\]

The equation then takes this form:

\SourceLeaf{35}

\[
\begin{aligned}
W&=(-1)^{\frac12(n-1)}(r^2-r^{-2})(r^4-r^{-4})(r^6-r^{-6})\\&\qquad\dotsfour(r^{n-1}-r^{-n+1})
\end{aligned}
\]

Multiplying this equation by $[5]$ in its original form gives

\[
\begin{aligned}
W^2&=(-1)^{\frac12(n-1)}(r-r^{-1})(r^2-r^{-2})(r^3-r^{-3})\\&\qquad\dotsfour(r^{n-1}-r^{-n+1})
\end{aligned}
\]

where $(-1)^{\frac12(n-1)}$ is either $=+1$ or $=-1$, according as $n$ is of the form $4\mu+1$ or of the form $4\mu+3$.\quad Hence

\[
\begin{aligned}
W^2&=\pm r^{\frac12n(n-1)}(1-r^{-2})(1-r^{-4})(1-r^{-6})\\&\qquad\dotsfour(1-r^{-2(n-1)})
\end{aligned}
\]

But it is easy to see that $r^{-2}$, $r^{-4}$, $r^{-6}\dotsfour r^{-2n+2}$ give all the roots of the equation $x^n-1=0$ except the root $x=1$. The following identity must therefore hold for an indeterminate:

\[
\begin{aligned}
&(x-r^{-2})(x-r^{-4})(x-r^{-6})\dotsfour(x-r^{-2n+2})\\&\qquad=x^{n-1}+x^{n-2}+x^{n-3}+\text{etc.}+x+1
\end{aligned}
\]

Thus, putting $x=1$, we obtain

\[
\begin{aligned}
(1-r^{-2})(1-r^{-4})(1-r^{-6})\dotsfour(1-r^{-2n+2})=n
\end{aligned}
\]

and since evidently $r^{\frac12n(n-1)}=1$, our equation becomes

\[
\begin{aligned}
W^2=\pm n\  .\  .\  .\  .\  .\  .\  .\  .\  .\  .\ [6]
\end{aligned}
\]

Thus, in the case where $n$ is of the form $4\mu+1$, we have

\[
\begin{aligned}
W=\pm\surd n,\quad\text{and hence}\quad T=\pm\surd n,\quad U=0
\end{aligned}
\]

In the other case, where $n$ is of the form $4\mu+3$, we instead have

\[
\begin{aligned}
W=\pm i\surd n,\quad\text{and so}\quad T=0,\quad U=\pm\surd n
\end{aligned}
\]

\Needspace{13\baselineskip}
\Article{14}

The method of the preceding article gives only the absolute value of the sums $T$, $U$, and leaves it uncertain whether $T$ in the first case and $U$ in the second should be set $=+\surd n$ or $=-\surd n$.\quad But, at least for the case where $k=1$, this can be decided from equation $[5]$ as follows.\quad Since, for $k=1$,

\SourceLeaf{36}

\[
\begin{aligned}
r-r^{-1}&=2i\sin\omega\\
r^3-r^{-3}&=2i\sin3\omega\\
r^5-r^{-5}&=2i\sin5\omega\;\text{etc.}
\end{aligned}
\]

that equation becomes

\[
\begin{aligned}
W=(2i)^{\frac12(n-1)}\sin\omega\sin3\omega\sin5\omega\ldots\sin(n-2)\omega
\end{aligned}
\]

Now, in the case where $n$ is of the form $4\mu+1$, the sequence of odd numbers

\[
\begin{aligned}
1,\;3,\;5,\;7\dotsfour\tfrac12(n-3),\quad\tfrac12(n+1)\dotsfour(n-2)
\end{aligned}
\]

contains $\frac14(n-1)$ numbers smaller than $\frac12n$, to which positive sines evidently correspond. The remaining $\frac14(n-1)$, on the other hand, are greater than $\frac12n$, and negative sines correspond to them. The product of all the sines must therefore equal a positive quantity multiplied by $(-1)^{\frac14(n-1)}$. Thus $W$ will equal a positive real quantity multiplied by $i^{n-1}$, or by $1$, since $i^4=1$ and $n-1$ is divisible by $4$: that is, $W$ will be real and positive. Hence we must have

\[
\begin{aligned}
W=+\surd n,\quad T=+\surd n
\end{aligned}
\]

In the other case, where $n$ is of the form $4\mu+3$, in the sequence of odd numbers

\[
\begin{aligned}
1,\;3,\;5,\;7\dotsfour\tfrac12(n-1),\quad\tfrac12(n+3)\dotsfour(n-2)
\end{aligned}
\]

the first $\frac14(n+1)$ will be smaller than $\frac12n$, but the remaining $\frac14(n-3)$ will be greater.\quad Thus, among the sines of the arcs $\omega$, $3\omega$, $5\omega\dotsfour(n-2)\omega$, there will be $\frac14(n-3)$ negative ones, and so $W$ will be the product of $i^{\frac12(n-1)}$, a positive real quantity and $(-1)^{\frac14(n-3)}$. The third factor is $=i^{\frac12(n-3)}$, which, multiplied by the first, gives $i^{n-2}=i$, since $i^{n-3}=1$.\quad We must therefore have

\[
\begin{aligned}
W=+i\surd n,\quad\text{and}\quad U=+\surd n
\end{aligned}
\]

\Needspace{15\baselineskip}
\Article{15}

We shall now show how the same conclusions can be derived from the series considered in Article $9$.\quad In equation $[4]$, replace $x^{\frac12}$ by $-y^{-1}$; we then obtain

\SourceLeaf{37}

\[
\begin{aligned}
&1-y^{-1}\frac{1-y^{-2m}}{1-y^{-2}}+y^{-2}\frac{(1-y^{-2m})(1-y^{-2m+2})}{(1-y^{-2})(1-y^{-4})}\\&\qquad-y^{-3}\frac{(1-y^{-2m})(1-y^{-2m+2})(1-y^{-2m+4})}{(1-y^{-2})(1-y^{-4})(1-y^{-6})}+\text{etc.}
\end{aligned}
\]

up to the term in position $m+1$

\[
\begin{aligned}
&=(1-y^{-1})(1+y^{-2})(1-y^{-3})(1+y^{-4})\\&\qquad\ldots(1\pm y^{-m})\  .\  .\  .\  .\ [7]
\end{aligned}
\]

If we take for $y$ a proper root of the equation $y^n-1=0$, say $r$, and at the same time put $m=n-1$, we obtain

\[
\begin{aligned}
\frac{1-y^{-2m}}{1-y^{-2}}&=\frac{1-r^2}{1-r^{-2}}=-r^2\\
\frac{1-y^{-2m+2}}{1-y^{-4}}&=\frac{1-r^4}{1-r^{-4}}=-r^4\\
\frac{1-y^{-2m+4}}{1-y^{-6}}&=\frac{1-r^6}{1-r^{-6}}=-r^6
\end{aligned}
\]

up to

\[
\begin{aligned}
\frac{1-y^{-2}}{1-y^{-2m}}=\frac{1-r^{2n-2}}{1-r^{-2n+2}}=-r^{2n-2}
\end{aligned}
\]

Here we should note that none of the denominators $1-r^{-2}$, $1-r^{-4}$, etc. becomes $=0$.\quad Equation $[7]$ therefore takes this form:

\[
\begin{aligned}
&1+r+r^4+r^9+\text{etc.}+r^{(n-1)^2}\\&\qquad=(1-r^{-1})(1+r^{-2})(1-r^{-3})\dotsfour(1+r^{-n+1})
\end{aligned}
\]

Multiplying, on the right side of this equation, the first term by the last, the second by the next to last, etc., we obtain

\[
\begin{aligned}
(1-r^{-1})(1+r^{-n+1})&=r-r^{-1}\\
(1+r^{-2})(1-r^{-n+2})&=r^{n-2}-r^{-n+2}\\
(1-r^{-3})(1+r^{-n+3})&=r^3-r^{-3}\\
(1+r^{-4})(1-r^{-n+4})&=r^{n-4}-r^{-n+4}\;\text{etc.}
\end{aligned}
\]

\Needspace{8\baselineskip}
It is easy to see that these partial products combine to form the product

\[
\begin{aligned}
&(r-r^{-1})(r^3-r^{-3})(r^5-r^{-5})\\&\qquad\dotsfour(r^{n-4}-r^{-n+4})(r^{n-2}-r^{-n+2})
\end{aligned}
\]

which will therefore be

\[
\begin{aligned}
=1+r+r^4+r^9+\text{etc.}+r^{(n-1)^2}=W
\end{aligned}
\]

This equation is identical with equation $[5]$, derived in Article $12$ from the first series; the remaining arguments are then established in the same way as in Articles $13$ and $14$.

\SourceLeaf{38}

\Needspace{16\baselineskip}
\Article{16}

We turn to the other case, where $n$ is an even number.\quad First let $n$ be of the form $4\mu+2$, or twice an odd number. It is clear that the numbers $\frac14nn$, $(\frac12n+1)^2-1$, $(\frac12n+2)^2-4$, etc., or in general $(\frac12n+\lambda)^2-\lambda\lambda$, give odd quotients when divided by $\frac12n$, and are therefore congruent, modulo $n$, to $\frac12n$.\quad It follows that, if $r$ is a proper root of the equation $x^n-1=0$, and hence $r^{\frac12n}=-1$, we have

\[
\begin{aligned}
r^{(\frac12n)^2}&=-1\\
r^{(\frac12n+1)^2}&=-r\\
r^{(\frac12n+2)^2}&=-r^4\\
r^{(\frac12n+2)^2}&=-r^9\;\text{etc.}
\end{aligned}
\]

Thus, in the series

\[
\begin{aligned}
1+r+r^4+r^9+\text{etc.}+r^{(n-1)^2}
\end{aligned}
\]

the term $r^{(\frac12n)^2}$ cancels the first, the next cancels the second, etc., so that

\[
\begin{aligned}
W=0,\quad T=0,\quad U=0
\end{aligned}
\]

\Needspace{16\baselineskip}
\Article{17}

The case remains where $n$ is of the form $4\mu$, or divisible by four.\quad Here, in general, $(\frac12n+\lambda)^2-\lambda\lambda$ is divisible by $n$, and therefore

\[
\begin{aligned}
r^{(\frac12n+\lambda)^2}=r^{\lambda\lambda}
\end{aligned}
\]

Thus, in the series

\[
\begin{aligned}
1+r+r^4+r^9+\text{etc.}+r^{(n-1)^2}
\end{aligned}
\]

the term $r^{(\frac12n)^2}$ equals the first, the next equals the second, etc., so that

\[
\begin{aligned}
W=2(1+r+r^4+r^9+\text{etc.}+r^{(\frac12n-1)^2})
\end{aligned}
\]

Now suppose that in equation $[7]$ of Article 15 we put $m=\frac12n-1$, and take for $y$ a proper root of the equation $y^n-1=0$, say $r$.\quad Then, just as in Article 15, the equation takes the following form:

\[
\begin{aligned}
&1+r+r^4+\text{etc.}+r^{(\frac12n-1)^2}\\&\qquad=(1-r^{-1})(1+r^{-2})(1-r^{-3})\dotsfour(1-r^{-\frac12n+1})
\end{aligned}
\]

\SourceLeaf{39}

or

\[
\begin{aligned}
W&=2(1-r^{-1})(1+r^{-2})(1-r^{-3})(1+r^{-4})\\&\qquad\ldots(1-r^{-\frac12n+1})\quad\dotstwo\quad[8]
\end{aligned}
\]

\Needspace{10\baselineskip}
Further, since $r^{\frac12n}=-1$, and therefore

\[
\begin{aligned}
1+r^{-2}&=-r^{\frac12n-2}(1-r^{-\frac12n+2})\\
1+r^{-4}&=-r^{\frac12n-4}(1-r^{-\frac12n+4})\\
1+r^{-6}&=-r^{\frac12n-6}(1-r^{-\frac12n+6})\;\text{etc.}
\end{aligned}
\]

and the product of the factors $-r^{\frac12n-2}$, $-r^{\frac12n-4}$, $-r^{\frac12n-6}$, etc., up to $-r^2$ is $=(-1)^{\frac14n-1}\,r^{\frac1{16}nn-\frac14n}$, the preceding equation can also be written as

\[
\begin{aligned}
W&=2(-1)^{\frac14n-1}\,r^{\frac1{16}nn-\frac14n}(1-r^{-1})(1-r^{-2})\\&\qquad(1-r^{-3})(1-r^{-4})\dotsfour(1-r^{-\frac12n+1})
\end{aligned}
\]

\Needspace{10\baselineskip}
Since we have

\[
\begin{aligned}
1-r^{-1}&=-r^{-1}(1-r^{-n+1})\\
1-r^{-2}&=-r^{-2}(1-r^{-n+2})\\
1-r^{-3}&=-r^{-3}(1-r^{-n+3})\;\text{etc.}
\end{aligned}
\]

we obtain

\[
\begin{aligned}
&(1-r^{-1})(1-r^{-2})(1-r^{-3})\ldots(1-r^{-\frac12n+1})\\
&\quad=(-1)^{\frac12n-1}\,r^{-\frac18nn+\frac14n}(1-r^{-\frac12n-1})\\&\qquad(1-r^{-\frac12n-2})(1-r^{-\frac12n-3})\ldots(1-r^{-n+1})
\end{aligned}
\]

and hence

\[
\begin{aligned}
W&=2(-1)^{\frac34n-2}\,r^{-\frac1{16}nn}(1-r^{-\frac12n-1})\\&\qquad(1-r^{-\frac12n-2})(1-r^{-\frac12n-3})\dotsfour(1-r^{-n+1})
\end{aligned}
\]

Multiplying this value of $W$ by the one found earlier, and introducing the factor $1-r^{-\frac12n}$ on both sides, gives

\[
\begin{aligned}
(1-r^{-\frac12n})W^2&=4(-1)^{n-3}r^{-\frac14n}(1-r^{-1}\mathord{.})\\&\qquad(1-r^{-2})(1-r^{-3})\dotsfour(1-r^{-n+1})
\end{aligned}
\]

But we have

\[
\begin{aligned}
1-r^{-\frac12n}&=2\\
(-1)^{n-3}&=-1\\
r^{-\frac14n}&=-r^{\frac14n}
\end{aligned}
\]

\[
\begin{aligned}
(1-r^{-1})(1-r^{-2})(1-r^{-3})\dotsfour(1-r^{-n+1})=n
\end{aligned}
\]

\Needspace{10\baselineskip}
From this we finally conclude

\SourceLeaf{40}

\[
\begin{aligned}
W^2=2r^{\frac14n}n\  .\  .\  .\  .\  .\  .\  .\  .\  .\ [9]
\end{aligned}
\]

Now it is easy to see that $r^{\frac14n}$ is either $=+i$ or $=-i$, according as $k$ is of the form $4\mu+1$ or of the form $4\mu+3$.\quad And since

\[
\begin{aligned}
2i=(1+i)^2,\quad -2i=(1-i)^2
\end{aligned}
\]

in the case where $k$ is of the form $4\mu+1$, we have

\[
\begin{aligned}
W=\pm(1+i)\surd n,\quad\text{and so}\quad T=U=\pm\surd n
\end{aligned}
\]

but in the other case, where $k$ is of the form $4\mu+3$,

\[
\begin{aligned}
W=\pm(1-i)\surd n,\quad\text{and so}\quad T=-U=\pm\surd n
\end{aligned}
\]

\Needspace{13\baselineskip}
\Article{18}

The method of the preceding article supplied the absolute values of the functions $T$, $U$, and specified the conditions under which they must be given equal or opposite signs; but it does not yet determine the signs themselves.\quad For the case where $k=1$, we shall supply what is missing as follows.

Let us put $\rho=\cos\frac12\omega+i\sin\frac12\omega$, so that $r=\rho\rho$. Since $\rho^n=-1$, it is clear that equation $[8]$ can be written as

\[
\begin{aligned}
W&=2(1+\rho^{n-2})(1+\rho^{-4})(1+\rho^{n-6})(1+\rho^{-8})\\&\qquad\ldots(1+\rho^{-n+4})(1+\rho^2)
\end{aligned}
\]

\Needspace{6\baselineskip}
or, with the factors arranged in a different order,

\[
\begin{aligned}
W&=2(1+\rho^2)(1+\rho^{-4})(1+\rho^6)(1+\rho^{-8})\\&\qquad\ldots(1+\rho^{-n+4})(1+\rho^{n-2})
\end{aligned}
\]

Now we have

\[
\begin{aligned}
1+\rho^2&=2\rho\cos\frac12\omega\\
1+\rho^{-4}&=2\rho^{-2}\cos\omega\\
1+\rho^{-6}&=2\rho^3\cos\frac32\omega\\
1+\rho^{-8}&=2\rho^{-4}\cos2\omega,\;\text{etc.}
\end{aligned}
\]

up to

\[
\begin{aligned}
1+\rho^{-n+4}&=2\rho^{-\frac12n+2}\mathord{,}\cos(\frac14n-1)\omega\\
1+\rho^{n-2}&=2\rho^{\frac12n-1}\cos(\frac14n-\frac12)\omega
\end{aligned}
\]

Thus we have

\SourceLeaf{41}

\[
\begin{aligned}
W&=2^{\frac12n}\rho^{\frac14n}\cos\frac12\omega\cos\omega\,\frac32\omega\\&\qquad\dotsfour\cos(\frac14n-\frac12)\omega
\end{aligned}
\]

\Needspace{8\baselineskip}
The cosines entering this product are evidently all positive, while the factor $\rho^{\frac14n}$ is $=\cos45^{0}+i\sin45^{0}=(1+i)\surd\frac12$.\quad From this we conclude that $W$ is the product of $1+i$ and a positive real quantity, so that necessarily

\[
\begin{aligned}
W=(1+i)\surd n,\quad T=+\surd n,\quad U=+\surd n
\end{aligned}
\]

\Needspace{20\baselineskip}
\Article{19}

It will be worthwhile to collect all the summations developed so far into a single overview here.\quad In general, we have

\[
\begin{array}{c|c|c}
T=&U=&\text{for }n\text{ of the form}\\\hline
\pm\surd n&\pm\surd n&4\mu\\
\pm\surd n&0&4\mu+1\\
0&0&4\mu+2\\
0&\pm\surd n&4\mu+3
\end{array}
\]

and, when we set $k$ $=1$, the radical must be given the positive sign.\quad What we observed by induction in Article 3 for prime values of $n$ has therefore now been proved with full rigor. Nothing remains except to show how to determine the signs in every case, for any values of $k$.\quad But before we can tackle this task in full generality, we must first consider more closely the cases where $n$ is a prime number or a power of a prime number.

\Needspace{14\baselineskip}
\Article{20}

First let $n$ be an odd prime number. From what we set out in Article 10, it is clear that $W=1+2\Sigma r^a=1+2\Sigma R^{ak}$ if we put $R=\cos\omega+i\sin\omega$, with $a$, as there, denoting indefinitely all the quadratic residues of $n$ lying between $1$ and $n-1$.\quad If we likewise use $b$ to denote indefinitely all the quadratic nonresidues between the same limits, we readily see that all the numbers $ak$ are congruent modulo $n$ either to all the $a$ or to all the $b$ (without regard to order), according as $k$ is a residue or a nonresidue.\quad Thus, in the first case, we have

\SourceLeaf{42}

\[
\begin{aligned}
W=1+2\Sigma R^a=1+R+R^4+R^9+\text{etc.}+R^{(n-1)^2}
\end{aligned}
\]

and hence $W=+\surd n$ if $n$ is of the form $4\mu+1$, and $W=+i\surd n$ if $n$ is of the form $4\mu+3$.

In the other case, where $k$ is a nonresidue of $n$, we have

\[
\begin{aligned}
W=1+2\Sigma R^b
\end{aligned}
\]

\Needspace{12\baselineskip}
Since all the $a$, $b$ evidently make up the complete collection of numbers $1$, $2$, $3$ $\ldots$, and therefore

\[
\begin{aligned}
\Sigma R^a+\Sigma R^b=R+R^2+R^3+\text{etc.}+R^{n-1}=-1
\end{aligned}
\]

we obtain

\[
\begin{aligned}
W=-1-2\Sigma R^a=-(1+R+R^4+R^9+\text{etc.}+R^{(n-1)^2})
\end{aligned}
\]

and hence $W=-\surd n$ if $n$ is of the form $4\mu+1$, and $W=-i\surd n$ if $n$ is of the form $4\mu+3$.

\Needspace{20\baselineskip}
From this we conclude:

\emph{first}, if $n$ is of the form $4\mu+1$ and $k$ is a quadratic residue of $n$,

\[
\begin{aligned}
T=+\surd n,\quad U=0
\end{aligned}
\]

\emph{second}, if $n$ is of the form $4\mu+1$ and $k$ is a nonresidue of $n$,

\[
\begin{aligned}
T=-\surd n,\quad U=0
\end{aligned}
\]

\emph{third}, if $n$ is of the form $4\mu+3$ and $k$ is a residue of $n$,

\[
\begin{aligned}
T=0,\quad U=+\surd n
\end{aligned}
\]

\emph{fourth}, if $n$ is of the form $4\mu+3$ and $k$ is a nonresidue of $n$,

\[
\begin{aligned}
T=0,\quad U=-\surd n
\end{aligned}
\]

\Needspace{17\baselineskip}
\Article{21}

Second, let $n$ be the square or a higher power of an odd prime number $p$, and put $n=p^{2\varkappa}q$, with $q$ either $=1$ or $=p$.\quad Here we should first note that, if $\lambda$ is any integer not divisible by $p^\varkappa$, we have

\SourceLeaf{43}

\[
\begin{aligned}
&r^{\lambda\lambda}+r^{(\lambda+p^\varkappa q)^2}+r^{(\lambda+2p^\varkappa q)^2}+r^{(\lambda+3p^\varkappa q)^2}\\&\qquad+\text{etc.}+r^{(\lambda+n-p^\varkappa q)^{3}}\\
&\quad=r^{\lambda\lambda}\{1+r^{2\lambda p^\varkappa q}+r^{4\lambda p^\varkappa q}\\&\qquad+r^{6\lambda p^\varkappa q}+\text{etc.}+r^{2\lambda(n-p^\varkappa q)}\}\\&\quad=\frac{r^{\lambda\lambda}(1-r^{2\lambda n})}{1-r^{2\lambda p^\varkappa q}}=0
\end{aligned}
\]

It is then easy to see that

\[
\begin{aligned}
W=1+r^{p^{2\varkappa}}+r^{4p^{2\varkappa}}+r^{9p^{2\varkappa}}+\text{etc.}+r^{(n-p^\varkappa)^2}
\end{aligned}
\]

\Needspace{6\baselineskip}
For the remaining terms of the series

\[
\begin{aligned}
1+r+r^4+r^9+\text{etc.}+r^{(n-1)^2}
\end{aligned}
\]

can be divided into $(p^\varkappa-1)q$ partial series, each with $p^\varkappa$ terms, whose sums vanish under the transformation just given.

It follows that in the case where $q=1$, or where $n$ is a power of a prime number with an even exponent, we have

\[
\begin{aligned}
W=p^\varkappa=+\surd n,\;\text{and so}\;T=+\surd n,\quad U=0
\end{aligned}
\]

In the other case, where $q=p$, or where $n$ is a power of a prime number with an odd exponent, we shall put $r^{p^{2\varkappa}}=\rho$. Then $\rho$ is a proper root of the equation $x^p-1=0$, namely $\rho=\cos\frac{k}{p}360^{0}+i\sin\frac{k}{p}360^{0}$, and we obtain

\[
\begin{aligned}
W&=1+\rho+\rho^4+\rho^9+\text{etc.}+\rho^{(p^{\varkappa+1}-1)^2}\\&=p^\varkappa(1+\rho+\rho^4+\rho^9+\text{etc.}+\rho^{(p-1)^2})
\end{aligned}
\]

But the sum of the series $1+\rho+\rho^4+\rho^9+\text{etc.}+\rho^{(p-1)^2}$ is determined by the preceding article. It follows directly that

\[
\begin{aligned}
W&=\pm\surd n=T,\quad\text{if }p\text{ is of the form }4\mu+1\\
W&=\pm i\surd n=iU,\quad\text{if }p\text{ is of the form }4\mu+3
\end{aligned}
\]

with the positive or negative sign, according as $k$ is a residue or a nonresidue of $p$.

\Needspace{12\baselineskip}
\Article{22}

What we set out in Articles 20 and 21 also readily gives the following proposition, which will be of considerable use to us below.\quad Put

\[
\begin{aligned}
W^{\prime}=1+r^h+r^{4h}+r^{9h}+\text{etc.}+r^{h(n-1)^2}
\end{aligned}
\]

\SourceLeaf{44}

with $h$ denoting any integer not divisible by $p$. Then, in the case where $n=p$, or where $n$ is a power of $p$ with an odd exponent, we have

\[
\begin{aligned}
W^{\prime}&=W,\;\text{if }h\text{ is a quadratic residue of }p\\
W^{\prime}&=-W,\;\text{if }h\text{ is a quadratic nonresidue of }p
\end{aligned}
\]

For $W^{\prime}$ evidently arises from $W$ if, for $k$, we substitute $kh$. In the first case, $k$ and $kh$ are alike, and in the second they are unlike, with respect to being residues or nonresidues of $p$.

But in the case where $n$ is a power of $p$ with an even exponent, we evidently have $W^{\prime}=+\surd n$, and therefore always $W^{\prime}=W$.

\Needspace{13\baselineskip}
\Article{23}

In Articles 20, 21 and 22 we considered odd prime numbers and powers of such numbers. The case therefore remains where $n$ is a power of two.

For $n=2$, we evidently have $W=1+r=0$.

For $n=4$, we obtain $W=1+r+r^4+r^9=2+2r$. Thus $W=2+2i$ whenever $k$ is of the form $4\mu+1$, and $W=2-2i$ whenever $k$ is of the form $4\mu+3$.

For $n=8$, we have $W=1+r+r^4+r^9+r^{16}+r^{25}+r^{36}+r^{49}=2+4r+2r^4$ $=4r$.\quad Hence

\[
\begin{aligned}
W&=(1+i)\surd8,\quad\text{whenever }k\text{ is of the form }8\mu+1\\
W&=(-1+i)\surd8,\quad\text{whenever }k\text{ is of the form }8\mu+3\\
W&=(-1-i)\surd8,\quad\text{whenever }k\text{ is of the form }8\mu+5\\
W&=(1-i)\surd8,\quad\text{whenever }k\text{ is of the form }8\mu+7
\end{aligned}
\]

If $n$ is a higher power of two, put $n=2^{2\varkappa}q$, with $q$ either $=1$ or $=2$, and $\varkappa$ greater than $1$.\quad Here we must first observe that, if $\lambda$ is any integer not divisible by $2^{\varkappa-1}$, we have

\[
\begin{aligned}
&r^{\lambda\lambda}+r^{(\lambda+2^\varkappa q)^2}+r^{(\lambda+2\pdot2^\varkappa q)^2}+r^{(\lambda+3\pdot2^\varkappa q)^2}\\&\qquad+\text{etc.}+r^{(\lambda+n-2^\varkappa q)^2}\\
&\quad=r^{\lambda\lambda}\{1+r^{2^{\varkappa+1}\lambda q}+r^{2\pdot2^{\varkappa+1}\lambda q}\\&\qquad+r^{3\pdot2^{\varkappa+1}\lambda q}+\text{etc.}+r^{(2n-2^{\varkappa+1}q)\lambda}\}\\&\quad=\frac{r^{\lambda\lambda}(1-r^{2\lambda n})}{1-r^{2^{\varkappa+1}\lambda q}}=0
\end{aligned}
\]

It is then easy to see that

\[
\begin{aligned}
W=1+r^{2^{2\varkappa-2}}+r^{4\pdot2^{2\varkappa-2}}+r^{9\pdot2^{2\varkappa-2}}+\text{etc.}+r^{(n-2^{\varkappa-1})^2}
\end{aligned}
\]

\SourceLeaf{45}

Put $r^{2^{2\varkappa-2}}=\rho$. Then $\rho$ is a root of the equation $x^{4q}-1=0$, namely $\rho=\cos\frac{k}{4q}360^{0}+i\sin\frac{k}{4q}360^{0}$; we then obtain

\[
\begin{aligned}
W&=1+\rho+\rho^4+\rho^9+\text{etc.}+\rho^{(2^{\varkappa+1}q-1)^2}\\
&=2^{\varkappa-1}(1+\rho+\rho^4+\rho^9+\text{etc.}+\rho^{(4q-1)^2})
\end{aligned}
\]

\Needspace{14\baselineskip}
But the sum of the series $1+\rho+\rho^4+\rho^9+\text{etc.}+\rho^{(4q-1)^2}$ is determined by what we explained for the cases $n=4$, $n=8$. From this we conclude

that in the case where $q=1$, or where $n$ is a power of the number $4$, we have

\[
\begin{aligned}
W&=(1+i)2^\varkappa=(1+i)\surd n,\quad\text{if }k\text{ is of the form }4\mu+1\\
W&=(1-i)2^\varkappa=(1-i)\surd n,\quad\text{if }k\text{ is of the form }4\mu+3
\end{aligned}
\]

these are exactly the formulas given for $n=4$;

but in the case where $q=2$, or where $n$ is a power of two with an odd exponent greater than $3$, we have

\[
\begin{aligned}
W&=(1+i)2^\varkappa\surd2=(1+i)\surd n,\quad\text{if }k\text{ is of the form }8\mu+1\\
W&=(-1+i)2^\varkappa\surd2=(-1+i)\surd n,\quad\text{if }k\text{ is of the form }8\mu+3\\
W&=(-1-i)2^\varkappa\surd2=(-1-i)\surd n,\quad\text{if }k\text{ is of the form }8\mu+5\\
W&=(1-i)2^\varkappa\surd2=(1-i)\surd n,\quad\text{if }k\text{ is of the form }8\mu+7
\end{aligned}
\]

these too agree exactly with those we gave for $n=8$.

\Needspace{12\baselineskip}
\Article{24}

Here too it will be worthwhile to determine the ratio of the sum of the series

\[
\begin{aligned}
W^{\prime}=1+r^h+r^{4h}+r^{9h}+\text{etc.}+r^{h(n-1)^2}
\end{aligned}
\]

to $W$, where $h$ denotes any odd integer.\quad Since $W^{\prime}$ arises from $W$ by changing $k$ into $kh$, the value of $W^{\prime}$ depends on the form of the number $kh$ in the same way as $W$ depends on the form of $k$.\quad Put $\frac{W^{\prime}}{W}=l$. It is clear that

I.\quad in the case where $n=4$, or it is a higher power of two with an even exponent, we have

\[
\begin{aligned}
l&=1,\quad\text{if }h\text{ is of the form }4\mu+1\\
l&=-i,\quad\text{if }h\text{ is of the form }4\mu+3,\;\text{and }k\text{ is of the form }4\mu+1\\
l&=+i,\quad\text{if }h\text{ is of the form }4\mu+3,\;\text{and }k\text{ is of the same form.}
\end{aligned}
\]

\SourceLeaf{46}

\Needspace{15\baselineskip}
II.\quad in the case where $n=8$, or it is a higher power of two with an odd exponent, we have

\[
\begin{aligned}
l&=1,\ \text{if}\  h\text{ is of the form }8\mu+1,\\
l&=-1,\ \text{if}\  h\text{ is of the form }8\mu+5,\\
l&=+i,\ \text{if either }h\text{ is of the form }8\mu+3,\;\text{and }k\text{ is of the form }4\mu+1,\\
&\phantom{=+i,}\text{or }h\text{ is of the form }8\mu+7,\;\text{and }k\text{ is of the form }4\mu+3,\\
l&=-i,\ \text{if either }h\text{ is of the form }8\mu+3,\;\text{and }k\text{ is of the form }4\mu+3,\\
&\phantom{=+i,}\text{or }h\text{ is of the form }8\mu+7,\;\text{and }k\text{ is of the form }4\mu+1.
\end{aligned}
\]

The preceding articles have completely determined the sum $W$ for the cases where $n$ is a prime number or a power of a prime number. It therefore remains to complete the cases where $n$ is composed of several prime numbers; the following theorem will prepare the way for us:

\Needspace{15\baselineskip}
\Article{25}

\textsc{Theorem.}\quad \textit{Let $n$ be the product of two coprime positive integers $a$, $b$,} \textit{and put}

\[
\begin{aligned}
P&=1+ r^{aa}+r^{4aa}+r^{9aa}+\text{etc.}+r^{(b-1)^2aa}\\
Q&=1+r^{bb}+r^{4bb}+r^{9bb}+\text{etc.}+r^{(a-1)^2bb}
\end{aligned}
\]

\textit{Then I claim that $W=PQ$.}

\textit{Proof.}\quad Let $\alpha$ denote indefinitely the numbers $0,1,2,3\dotsfour a-1$, $\beta$ the numbers $0,1,2,3\dotsfour b-1$, and $\nu$ the numbers $0,1,2,3\dotsfour n-1$.\quad Then evidently

\[
\begin{aligned}
P=\Sigma r^{aa\beta\beta},\quad Q=\Sigma r^{bb\alpha\alpha},\quad W=\Sigma r^{\nu\nu}
\end{aligned}
\]

Thus $PQ=\Sigma r^{aa\beta\beta+bb\alpha\alpha}$, on substituting all the values of $\alpha$ and $\beta$, combined with one another in every way. Further, since $2ab\alpha\beta=2\alpha\beta n$, we have $PQ=\Sigma r^{(a\beta+b\alpha)^2}$. But it is easy to see that the individual values of $a\beta+b\alpha$ are different from one another and equal to some value of $\nu$.\quad Hence $PQ=\Sigma r^{\nu\nu}=W$.

It should also be noted that $r^{aa}$ is a proper root of the equation $x^b-1=0$, and $r^{bb}$ a proper root of the equation $x^a-1=0$.

\SourceLeaf{47}

\Needspace{10\baselineskip}
\Article{26}

Now let $n$ be the product of three pairwise coprime numbers $a,b,c$. It is clear that, on putting $bc=b^{\prime}$, $a$ and $b^{\prime}$ will also be coprime; hence $W$ is the product of the two factors

\[
\begin{aligned}
&1+r^{aa}+r^{4aa}+r^{9aa}+\text{etc.}+r^{(b^{\prime}-1)^2aa}\\
&1+r^{b^{\prime}b^{\prime}}+r^{4b^{\prime}b^{\prime}}+r^{9b^{\prime}b^{\prime}}+\text{etc.}+r^{(a-1)^2b^{\prime}b^{\prime}}
\end{aligned}
\]

But since $r^{aa}$ is a proper root of the equation $x^{bc}-1=0$, the first factor itself will be the product of

\[
\begin{aligned}
&1+\rho^{bb}+\rho^{4bb}+\rho^{9bb}+\text{etc.}+\rho^{(c-1)^2bb}\\
&1+\rho^{cc}+\rho^{4cc}+\rho^{9cc}+\text{etc.}+\rho^{(b-1)^2cc}
\end{aligned}
\]

if we put $r^{aa}=\rho$.\quad It is therefore clear that $W$ is the product of the three factors

\[
\begin{aligned}
&1+r^{bbcc}+r^{4bbcc}+r^{9bbcc}+\text{etc.}+r^{(a-1)^2bbcc}\\
&1+r^{aacc}+r^{4aacc}+r^{9aacc}+\text{etc.}+r^{(b-1)^2aacc}\\
&1+r^{aabb}+r^{4aabb}+r^{9aabb}+\text{etc.}+r^{(c-1)^2aabb}
\end{aligned}
\]

where $r^{bbcc}$, $r^{aacc}$, $r^{aabb}$ are respectively proper roots of the equations $x^a-1=0$, $x^b-1=0$, $x^c-1=0$.

\Needspace{12\baselineskip}
\Article{27}

It is easy to conclude in general that, if $n$ is the product of any number of pairwise coprime factors $a,b,c$, etc., $W$ is the product of the same number of factors, namely

\[
\begin{aligned}
&1+r^{\frac{nn}{aa}}+r^{\frac{4nn}{aa}}+r^{\frac{9nn}{aa}}+\text{etc.}+r^{\frac{(a-1)^2nn}{aa}}\\
&1+r^{\frac{nn}{bb}}+r^{\frac{4nn}{bb}}+r^{\frac{9nn}{bb}}+\text{etc.}+r^{\frac{(b-1)^2nn}{bb}}\\
&1+r^{\frac{nn}{cc}}+r^{\frac{4nn}{cc}}+r^{\frac{9nn}{cc}}+\text{etc.}+r^{\frac{(c-1)^2nn}{cc}},\;\text{etc.}
\end{aligned}
\]

where $r^{\frac{nn}{aa}}$, $r^{\frac{nn}{bb}}$, $r^{\frac{nn}{cc}}$, etc. are proper roots of the equations $x^a-1=0$, $x^b-1=0$. $x^c-1=0$, etc.

\Needspace{14\baselineskip}
\Article{28}

These principles now make the transition to a complete determination of $W$ for any value of $n$ immediately clear.\quad Specifically, resolve $n$ into factors
\SourceLeaf{48}
$a,b,c$, etc., that are either distinct prime numbers or powers of distinct prime numbers, and put $r^{\frac{nn}{aa}}=A$, $r^{\frac{nn}{bb}}=B$, $r^{\frac{nn}{cc}}=C$, etc. Then $A,B,C$, etc. will be proper roots of the equations $x^a-1=0$, $x^b-1=0$, $x^c-1=0$, etc., and $W$ the product of the factors

\[
\begin{aligned}
&1+A+A^4+A^9+\text{etc.}+A^{(a-1)^2}\\
&1+B+B^4+B^9+\text{etc.}+B^{(b-1)^2}\\
&1+C+C^4+C^9+\text{etc.}+C^{(c-1)^2}
\end{aligned}
\]

Each of these factors can be determined from what we showed in Articles $20,21,23$, so the value of the product will also become known.\quad It will be useful to collect the rules for determining these factors in a single overview here.\quad Since the root $A$ is $=\frac{kn}{a}\pdot\frac{360^{0}}{a}$, the sum $1+A+A^4+A^9+\text{etc.}+A^{(a-1)^2}$, which we shall denote by $L$, will be determined by the number $\frac{kn}{a}$ in the same way as $W$ is determined by $k$ in our general investigation.\quad Twelve cases must now be distinguished.

I.\quad If $a$ is a prime number of the form $4\mu+1$, say $=p$, or a power of such a prime number with an odd exponent, and $\frac{kn}{a}$ is a quadratic residue of $p$, then $L=+\surd a$.

II.\quad If the other conditions remain unchanged and $\frac{kn}{a}$ is a quadratic nonresidue of $p$, then $L=-\surd a$.

III.\quad If $a$ is a prime number of the form $4\mu+3$, say $=p$, or a power of such a prime number with an odd exponent, and $\frac{kn}{a}$ is a quadratic residue of $p$, then $L=+i\surd a$.

IV.\quad If, with the other conditions as in III, $\frac{kn}{a}$ is a quadratic nonresidue of $p$, then $L=-i\surd a$.

V.\quad If $a$ is the square, or a higher power with an even exponent, of an (odd) prime number, then $L=+\surd a$.

VI.\quad If $a=2$, then $L=0$.

VII.\quad If $a=4$, or it is a higher power of two with an even exponent, and $\frac{kn}{a}$ is of the form $4\mu+1$, then $L=(1+i)\surd a$.

VIII.\quad If, with the other conditions as in VII, $\frac{kn}{a}$ is of the form $4\mu+3$, then $L=(1-i)\surd a$.

IX.\quad If $a=8$, or it is a higher power of two with an odd exponent, and $\frac{kn}{a}$ is of the form $8\mu+1$, then $L=(1+i)\surd a$.

\SourceLeaf{49}

X.\quad If, with the other conditions as in IX, $\frac{kn}{a}$ is of the form $8\mu+3$, then $L=(-1+i)\surd a$.

XI.\quad If the other conditions remain unchanged and $\frac{kn}{a}$ is of the form $8\mu+5$, then $L=(-1-i)\surd a$.

XII.\quad If the other conditions remain unchanged and $\frac{kn}{a}$ is of the form $8\mu+7$, then $L=(1-i)\surd a$.

\Needspace{17\baselineskip}
\Article{29}

For example, let $n=2520=8\pdot9\pdot5\pdot7$ and $k=13$.\quad Here we obtain

{\small
\[
\begin{aligned}
&\text{for }a=8,\;\text{by case XII,}\quad L=(1-i)\surd8\\
&\text{for the factor }9,\;\text{by case V, the corresponding sum is }=\surd9\\
&\text{for the factor }5,\;\text{by case II, the corresponding sum is }=-\surd5\\
&\text{for the factor }7,\;\text{by case III, the corresponding sum is }=+i\surd7\mathord{.}
\end{aligned}
\]
}

Thus $W=(1-i)\pdot(-i)\pdot\surd2520=(-1-i)\surd2520$.

For the same value of $n$, let $k=1$; then the corresponding sums are

\[
\begin{aligned}
&\text{for the factor }8\;\text{the sum }(-1+i)\surd8\\
&\text{for the factor }9\;\text{the sum }\surd9\\
&\text{for the factor }5\;\text{the sum }\surd5\\
&\text{for the factor }7\;\text{the sum }-i\surd7
\end{aligned}
\]

This gives the product $W=(1+i)\surd2520$.

\Needspace{14\baselineskip}
\Article{30}

Another method for determining the sum $W$ in general follows from what we set out in Articles $22.\ 24$.\quad Put $\cos\omega+i\sin\omega=\rho$, and

\[
\begin{aligned}
\rho^{\frac{nn}{aa}}=\alpha,\quad\rho^{\frac{nn}{bb}}=\beta,\quad\rho^{\frac{nn}{cc}}=\gamma\;\text{etc.}
\end{aligned}
\]

so that $r=\rho^k$, $A=\alpha^k$, $B=\beta^k$, $C=\gamma^k$ etc.\quad Then

\[
\begin{aligned}
1+\rho+\rho^4+\rho^9+\text{etc.}+\rho^{(n-1)^2}
\end{aligned}
\]

is the product of the factors

\[
\begin{aligned}
&1+\alpha+\alpha^4+\alpha^9+\text{etc.}+\alpha^{(a-1)^2}\\
&1+\beta+\beta^4+\beta^9+\text{etc.}+\beta^{(b-1)^2}\\
&1+\gamma+\gamma^4+\gamma^9+\text{etc.}+\gamma^{(c-1)^2},\;\text{etc.}
\end{aligned}
\]

\SourceLeaf{50}

\Needspace{12\baselineskip}
and therefore $W$ is the product of the factors

\[
\begin{aligned}
w&=1+\rho+\rho^4+\rho^9+\text{etc.}+\rho^{(n-1)^2}\\[2pt]
\mathfrak A&=\frac{1+A+A^4+A^9+\text{etc.}+A^{(a-1)^2}}{1+\alpha+\alpha^4+\alpha^9+\text{etc.}+\alpha^{(a-1)^2}}\\[2pt]
\mathfrak B&=\frac{1+B+B^4+B^9+\text{etc.}+B^{(b-1)^2}}{1+\beta+\beta^4+\beta^9+\text{etc.}+\beta^{(b-1)^2}}\\[2pt]
\mathfrak C&=\frac{1+C+C^4+C^9+\text{etc.}+C^{(c-1)^2}}{1+\gamma+\gamma^4+\gamma^9+\text{etc.}+\gamma^{(c-1)^2}}
\end{aligned}
\]

The first factor $w$ has already been determined by the investigations given above (Article $19$); the remaining factors $\mathfrak A,\mathfrak B,\mathfrak C$ etc. follow from the formulas of Articles $22.\ 24$, which we collect here again to have everything together\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Clearly, what were $k$ and $h$ there are here $\frac{n}{a}$ and $k$ for the second factor, $\frac{n}{b}$ and $k$ for the third factor, etc.}\endgroup.\quad Twelve cases must be distinguished here, namely

I.\quad If $a$ is an (odd) prime number $=p$, or a power of such a number with an odd exponent, and $k$ is a quadratic residue of $p$, the corresponding factor is $\mathfrak A=+1$.

II.\quad If the other conditions remain unchanged and $k$ is a quadratic nonresidue of $p$, then $\mathfrak A=-1$.

III.\quad If $a$ is the square of an odd prime number, or a higher power of it with an even exponent, then $\mathfrak A=+1$.

IV.\quad If $a$ is $=4$, or a higher power of two with an even exponent, and $k$ is of the form $4\mu+1$, then $\mathfrak A=+1$.

V.\quad If, with the other conditions as in IV, $k$ is of the form $4\mu+3$ and $\frac{n}{a}$ of the form $4\mu+1$, then $\mathfrak A=-i$.

VI.\quad If, with the other conditions as in IV, $k$ is of the form $4\mu+3$ and $\frac{n}{a}$ of the form $4\mu+3$, then $\mathfrak A=+i$.

VII.\quad If $a$ is $=8$, or a higher power of two with an odd exponent, and $k$ is of the form $8\mu+1$, then $\mathfrak A=+1$.

VIII.\quad If, with the other conditions as in VII, $k$ is of the form $8\mu+5$, then $\mathfrak A=-1$.

IX.\quad If, with the other conditions as in VII, $k$ is of the form $8\mu+3$ and $\frac{n}{a}$ of the form $4\mu+1$, then $\mathfrak A=+i$.

\SourceLeaf{51}

X.\quad If, with the other conditions as in VII, $k$ is of the form $8\mu+3$ and $\frac{n}{a}$ of the form $4\mu+3$, then $\mathfrak A=-i$.

XI.\quad If, with the other conditions as in VII, $k$ is of the form $8\mu+7$ and $\frac{n}{a}$ of the form $4\mu+1$, then $\mathfrak A=-i$.

XII.\quad If, with the other conditions as in VII, $k$ is of the form $8\mu+7$ and $\frac{n}{a}$ of the form $4\mu+3$, then $\mathfrak A=+i$.

We omit the case where $a=2$; here $\mathfrak A$ would indeed be $=\frac00$, or indeterminate, but then we always have $W=0$.

The remaining factors $\mathfrak B,\mathfrak C$ etc. depend on $b,c$ etc. in the same way as $\mathfrak A$ depends on $a$, insofar as these enter into their determination.

\Needspace{14\baselineskip}
\Article{31}

By this second method, the first example of Article $29$ runs as follows:

{\small
\[
\begin{aligned}
&\text{The factor }w\text{ is }=(1+i)\surd2520\\
&\text{For }a=8\text{ the corresponding factor }\mathfrak A\text{ is, by case VIII, }=-1\\
&\text{For the second factor of }n\text{, }9\text{, the corresponding factor is }+1\;\text{(by case III.)}\\
&\text{For the factor }5\text{ the corresponding factor is }-1\;\text{(by case II.)}\\
&\text{For the factor }7\text{ the corresponding factor is }-1\;\text{(by case II.)}
\end{aligned}
\]
}

This gives the product $W=(-1-i)\surd2520$, as in Article $29$.

\Needspace{18\baselineskip}
\Article{32}

Since the value of $W$ can be determined by \textit{two} methods, one of which rests on the relations of the numbers $\frac{nk}{a}$, $\frac{nk}{b}$, $\frac{nk}{c}$ etc. to the numbers $a,b,c$ etc., while the other depends on the relations of $k$ to the numbers $a,b,c$ etc., there must be a conditional connection among all these relations, so that any one can be determined from the others.\quad Suppose that all the numbers $a,b,c$ etc. are odd prime numbers, and take $k$ $=1$. Divide the factors $a,b,c$ etc. into two classes: one contains those of the form $4\mu+1$, denoted by $p,p^{\prime},p^{\prime\prime}$ etc.; the other consists of those of the form $4\mu+3$, denoted by $q,q^{\prime},q^{\prime\prime}$ etc. We shall denote the number of the latter by $m$. With this done, we first observe that $n$ is of the form $4\mu+1$ if $m$ is even (this also includes the case where there are no factors at all in the second class, or $m=0$), whereas $n$ is of the form $4\mu+3$ if $m$ is odd.\quad Now the determination\SourceLeaf{52} of $W$ by the first method is carried out as follows.\quad Let the numbers $P,P^{\prime}\;P^{\prime\prime}$ etc., $Q,Q^{\prime},Q^{\prime\prime}$ etc. depend on the relations of the numbers $\frac{n}{p}$, $\frac{n}{p^{\prime}}$, $\frac{n}{p^{\prime\prime}}$ etc., $\frac{n}{q}$, $\frac{n}{q^{\prime}}$, $\frac{n}{q^{\prime\prime}}$ etc. to the numbers $p,p^{\prime},p^{\prime\prime}$ etc., $q,q^{\prime},q^{\prime\prime}$ etc., respectively, in such a way that we put

\[
\begin{aligned}
P&=+1,\;\text{if }\frac{n}{p}\text{ is a quadratic residue of }p\\
P&=-1,\;\text{if }\frac{n}{p}\text{ is a quadratic nonresidue of }p
\end{aligned}
\]

and similarly for the others.\quad Then $W$ will be the product of the factors $P\surd p$, $P^{\prime}\surd p^{\prime}$, $P^{\prime\prime}\surd p^{\prime\prime}$ etc. $iQ\surd q$, $iQ^{\prime}\surd q^{\prime}$, $iQ^{\prime\prime}\surd q^{\prime\prime}$ etc., and therefore

\[
\begin{aligned}
W=PP^{\prime}P^{\prime\prime}\ldots QQ^{\prime}Q^{\prime\prime}\ldots i^m\surd n
\end{aligned}
\]

\Needspace{10\baselineskip}
By the second method, or rather directly from the rules of Article $19$, we have

\[
\begin{aligned}
W&=+\surd n,\;\text{if }n\text{ is of the form }4\mu+1,\\&\qquad\text{or equivalently, if }m\text{ is even}\\
W&=+i\surd n,\;\text{if }n\text{ is of the form }4\mu+3,\\&\qquad\text{or if }m\text{ is odd.}
\end{aligned}
\]

Both cases can be combined in the following formula:

\[
\begin{aligned}
W=i^{mm}\surd n
\end{aligned}
\]

It therefore follows that

\[
\begin{aligned}
PP^{\prime}P^{\prime\prime}\ldots QQ^{\prime}Q^{\prime\prime}\ldots=i^{mm-m}
\end{aligned}
\]

But $i^{mm-m}$ is $=1$ whenever $m$ is of the form $4\mu$ or $4\mu+1$, and $=-1$ whenever $m$ is of the form $4\mu+2$ or $4\mu+3$. From this we deduce the following most elegant

\textsc{Theorem.}\quad \textit{Let $a,b,c$ etc. denote distinct positive odd prime numbers, and put their product $=n$. Let $m$ of them be of the form $4\mu+3$, and the rest of the form $4\mu+1$. The number of those among $a,b,c$ etc. for which $\frac{n}{a}$, $\frac{n}{b}$, $\frac{n}{c}$ etc., respectively, are nonresidues will be even whenever $m$ is of the form $4\mu$ or $4\mu+1$, but odd whenever $m$ is of the form $4\mu+2$ or $4\mu+3$.}

Thus, for example, putting $a=3$, $b=5$, $c=7$, $d=11$, we have three numbers of the form $4\mu+3$, namely $3$, $7$ and $11$; and $5\pdot7\pdot11\,R3$; $3\pdot7\pdot11\,R5$; $3\pdot5\pdot11\,R7$; $3\pdot5\pdot7\,N11$, so that only $\frac{n}{d}$ is a nonresidue of $d$.

\Needspace{12\baselineskip}
\Article{33}

The celebrated \textit{fundamental theorem} about quadratic residues is nothing other than a special case of the theorem just developed.\quad Specifically, by limiting the number\SourceLeaf{53} of the numbers $a,b,c$ etc. to \textit{two}, it is clear that, if just one of them, or neither, is of the form $4\mu+3$, we must have either both $aRb$, $bRa$, or both $aNb$, $bNa$; but if both are of the form $4\mu+3$, one must be a nonresidue of the other, and the latter a residue of the former.\quad Here, then, is a \textit{fourth} proof of this most important theorem, whose first and second proofs we gave in the Disquisitiones Arithmeticae, and the third recently in a separate paper (\textit{Commentt. T. XVI}); we shall later set out two others, again resting on entirely different principles.\quad It is certainly most remarkable that this most beautiful theorem, which at first so stubbornly eluded every attempt, could later be reached by so many paths, worlds apart from one another.

\Needspace{14\baselineskip}
\Article{34}

The remaining theorems, which form a kind of supplement to the fundamental theorem, namely those by which we distinguish the prime numbers for which $-1,+2$ and $-2$ are residues or nonresidues, can also be derived from the same principles. We shall begin with the residue $+2$.

Putting $n=8a$, with $a$ a prime number, and $k=1$, the method of Article $28$ makes $W$ the product of two factors. One of them will be $+\surd a$, or $+i\surd a$, if $8$, or equivalently $2$, is a quadratic residue of $a$; but $-\surd a$ or $-i\surd a$ if $2$ is a nonresidue of $a$.\quad The second factor is

\[
\begin{aligned}
&(1+i)\surd8,\quad\text{if }a\text{ is of the form }8\mu+1\\
&(-1+i)\surd8,\quad\text{if }a\text{ is of the form }8\mu+3\\
&(-1-i)\surd8,\quad\text{if }a\text{ is of the form }8\mu+5\\
&(1-i)\surd8,\quad\text{if }a\text{ is of the form }8\mu+7
\end{aligned}
\]

But by Article $18$ we always have $W=(1+i)\surd n$; dividing this value by the four values of the second factor shows that the first factor must be

\[
\begin{aligned}
&+\surd a,\quad\text{if }a\text{ is of the form }8\mu+1\\
&-i\surd a,\quad\text{if }a\text{ is of the form }8\mu+3\\
&-\surd a,\quad\text{if }a\text{ is of the form }8\mu+5\\
&+i\surd a,\quad\text{if }a\text{ is of the form }8\mu+7
\end{aligned}
\]

It follows immediately that $2$ must be a residue of $a$ in the first and fourth cases, but a nonresidue in the second and third.

\SourceLeaf{54}

\Needspace{14\baselineskip}
\Article{35}

The prime numbers for which $-1$ is a residue or a nonresidue are easily distinguished with the aid of the following theorem, which is also quite remarkable in itself.

\textsc{Theorem.}\quad \textit{The product of the two factors}

\[
\begin{aligned}
W^{\prime}&=1+r^{-1}+r^{-4}+\text{etc.}+r^{-(n-1)^2}\\
W&=1+r+r^4+\text{etc.}+r^{(n-1)^2}
\end{aligned}
\]

\textit{is $=n$ if $n$ is odd; or $=0$ if $n$ is twice an odd number; or $=2n$ if $n$ is divisible by four.}

\Needspace{12\baselineskip}
\textit{Proof.}\quad Since we evidently have

\[
\begin{aligned}
W&=r+r^4+r^9+\text{etc.}+r^{nn}\\
&=r^4+r^9+\text{etc.}+r^{(n+1)^2}\\
&=r^9+\text{etc.}+r^{(n+2)^2}\quad\text{etc.}
\end{aligned}
\]

the product $WW^{\prime}$ can also be written as follows:

\[
\begin{aligned}
&1+r+r^4+r^9+\text{etc.}+r^{(n-1)^2}\\
+{}&r^{-1}(r+r^4+r^9+r^{16}+\text{etc.}+r^{nn})\\
+{}&r^{-4}(r^4+r^9+r^{16}+r^{25}+\text{etc.}+r^{(n+1)^2})\\
+{}&r^{-9}(r^9+r^{16}+r^{25}+r^{36}+\text{etc.}+r^{(n+2)^2})\\
&\text{etc.}\\
+{}&r^{-(n-1)^2}(r^{(n-1)^2}+r^{nn}+r^{(n+1)^2}\\&\qquad+r^{(n+2)^2}+\text{etc.}+r^{(2n-2)^2})
\end{aligned}
\]

Summing this expression vertically gives

\[
\begin{aligned}
&n\\
+{}&r(1+rr+r^4+r^6+\text{etc.}+r^{2n-2})\\
+{}&r^4(1+r^4+r^8+r^{12}+\text{etc.}+r^{4n-4})\\
+{}&r^9(1+r^6+r^{12}+r^{18}+\text{etc.}+r^{6n-6})\\
+{}&\text{etc.}\\
+{}&r^{(n-1)^2}(1+r^{2n-2}+r^{4n-4}\\&\qquad+r^{6n-6}+\text{etc.}+r^{2(n-1)^2})
\end{aligned}
\]

Now, if $n$ is odd, each part of this expression, except the first, $n$, will be $=0$; for the second is evidently $\frac{r(1-r^{2n})}{1-rr}$, the third $\frac{r^4(1-r^{4n})}{1-r^4}$ etc. Whenever $n$ is even, however, we must also except the part

\SourceLeaf{55}

\[
\begin{aligned}
r^{\frac14nn}(1+r^n+r^{2n}+r^{3n}+\text{etc.}+r^{nn-n})
\end{aligned}
\]

which is $=nr^{\frac14nn}$. In the first case, therefore, $WW^{\prime}=n$, but in the second $=n+nr^{\frac14nn}$; now $r^{\frac14nn}$ is $=+1$ if $n$ is divisible by four, and then we obtain $WW^{\prime}=2n$; on the other hand, $r^{\frac14nn}=-1$ if $n$ is twice an odd number, in which case $WW^{\prime}=0$. Q. E. D.

\Needspace{10\baselineskip}
\Article{36}

Article 22 establishes that, if $n$ is an odd prime number, $\frac{W^{\prime}}{W}$ is $=+1$ or $=-1$ according as $-1$ is a residue or a nonresidue of $n$. Hence in the first case we must have $W^2=+n$, and in the second $W^2=-n$; by Article 13 we therefore conclude that the first case can occur only when $n$ is of the form $4\mu+1$, and the second when $n$ is of the form $4\mu+3$.

Finally, combining the conditions found for the residues $+2$ and $-1$ immediately shows that $-2$ is a residue of every prime number of the form $8\mu+1$ or $8\mu+3$, and a nonresidue of every prime number of the form $8\mu+5$ or $8\mu+7$.

\BookRule{42mm}

\clearpage
\def\BookRunningTitle{New Proofs and Extensions}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{en-paper-three-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\clearpage\thispagestyle{empty}\SourceLeaf{57}
\pdfbookmark[0]{New Proofs and Extensions of the Fundamental Theorem in the Theory of Quadratic Residues}{en-paper-three-title}\hypertarget{en-paper-three-title}{}\zlabel{en-paper-three-title}
\begin{center}
\vspace*{.5in}{\large NEW PROOFS AND EXTENSIONS\par}
\medskip OF THE\par
\bigskip{\Large FUNDAMENTAL THEOREM\par}
\bigskip{\large IN THE THEORY OF QUADRATIC RESIDUES\par}
\vspace{.55in}BY\par
\bigskip{\large CARL FRIEDRICH GAUSS\par}
\vspace{.25in}{\small PRESENTED TO THE ROYAL SOCIETY OF SCIENCES ON FEBRUARY 10, 1817.\par}
\vspace{.5in}\rule{.9\linewidth}{.3pt}\par
\smallskip{\small Commentationes societatis regiae scientiarum Gottingensis recentiores. Vol. \textsc{iv}.\par}
{\small Gottingae \textsc{mdcccxviii}.\par}
\smallskip\rule{.9\linewidth}{.3pt}
\end{center}

\clearpage
\SourceLeaf{59}
\begin{center}
{\large NEW PROOFS AND EXTENSIONS\par}
\smallskip OF THE\par
\smallskip{\large FUNDAMENTAL THEOREM\par}
\medskip IN THE THEORY OF QUADRATIC RESIDUES.\par
\end{center}
\BookRule{20mm}
The fundamental theorem about quadratic residues, which ranks among the most beautiful truths of higher arithmetic, was readily discovered by induction, but proved with far greater difficulty. It often happens in this field that the proofs of the simplest truths, which seem to offer themselves to the investigator through induction of their own accord, lie deeply hidden and can finally be brought to light only after many unsuccessful attempts, perhaps by a path very different from the one along which they were sought. Then it often happens that, once one path has been found, \textit{several} others gradually open up, leading to the same goal: some more briefly and directly, others as if by a roundabout way, starting from very different principles between which and the question at hand one would scarcely have suspected any connection. This remarkable connection among more hidden truths not only gives these investigations a particular charm; it also deserves careful study and unravelling, since it often yields new resources or advances for the science itself.

Although the arithmetical theorem considered here might therefore seem, through the earlier efforts that supplied four entirely different proofs\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Two are given in the fourth and fifth sections of the \textit{Disquisitiones Arithmeticae}; the third in a separate paper (\textit{Commentt. Soc. Gotting. Vol. XVI}), and the fourth in the paper \textit{Summatio quarundam serierum singularium} (\textit{Commentt. Recentiores, Vol. I}).}\endgroup, to have been fully\SourceLeaf{60} dealt with, I nevertheless return to the same subject and add two further proofs, which will certainly shed new light on it. The first is related to the third in a certain respect, since it starts from the same lemma; it then follows a different path, however, so that it can rightly be regarded as a new proof, which in elegance will seem, if not superior to that third proof, at least by no means inferior. The sixth proof rests on an entirely different and subtler principle, and gives a new example of the remarkable connection between arithmetical truths that at first sight seem very far apart. These two proofs are accompanied by a very simple new algorithm for deciding whether a given integer is a quadratic residue or a nonresidue of a given prime number.

\newpage
There was another reason that led me to publish now, in particular, the new proofs promised nine years ago. When I began in 1805 to investigate the theory of cubic and biquadratic residues, a far more difficult subject, I experienced much the same course of events as before in the theory of quadratic residues. The theorems that completely settle these questions, and display a remarkable analogy with the theorems about quadratic residues, were immediately discovered by induction as soon as they were sought along a suitable path; but all attempts to obtain proofs complete in every respect remained unsuccessful for a long time. This was precisely what prompted me to strive so eagerly to add more and more proofs to those already known for quadratic residues, sustained by the hope that, among many different methods, one or another might help to illuminate the related subject. This hope was by no means in vain, and tireless work was finally followed by good results. Soon it will be possible to bring the fruits of my nights of work before the public; but before I undertake this arduous task, I have resolved to return once more to the theory of quadratic residues, complete everything that still remains to be done in it, and thus, as it were, take leave of this part of higher arithmetic.

\clearpage
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{en-paper-three-fifth-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\SourceLeaf{61}
\begin{center}
\textit{FIFTH PROOF OF THE FUNDAMENTAL THEOREM}\par
\textit{IN THE THEORY OF QUADRATIC RESIDUES.}
\end{center}

\Article{1}

We have already stated in the introduction that the fifth and third proofs start from the same lemma. For convenience, we have thought it appropriate to repeat it here in notation adapted to the present investigation.

\textsc{Lemma.}\quad \textit{Let $m$ be a prime number (positive and odd), and $M$ an integer not divisible by $m$. Take the least positive residues of the numbers}

\[
\begin{aligned}
M,\ 2M,\ 3M,\ 4M\ \mathinner{.\,.\,.\,.\,.\,.}\ \tfrac12(m-1)M
\end{aligned}
\]

\textit{modulo $m$. Some will be less than $\tfrac12m$, and others greater; let the number of the latter be $=n$. Then $M$ is a quadratic residue or a nonresidue of $m$, according as $n$ is even or odd.}

\textsc{Proof.}\quad Let those of these residues which are less than $\tfrac12m$ be $a,b,c,d$ etc., and the remaining ones, greater than $\tfrac12m$, be $a^{\prime},\ b^{\prime},\ c^{\prime},\ d^{\prime}$ etc. The complements of the latter to $m$, namely $m-a^{\prime},\ m-b^{\prime},\ m-c^{\prime},\ m-d^{\prime}$ etc., are evidently all less than $\tfrac12m$ and distinct both from one another and from the residues $a,\ b,\ c,\ d$ etc. Thus, taken together with these, they are precisely all the numbers $1,\ 2,\ 3,\ 4\dotsfour\tfrac12(m-1)$, though in a different order. Putting the product

\[
\begin{aligned}
1\pdot2\pdot3\pdot4\dotsfive\tfrac12(m-1)=P
\end{aligned}
\]

we therefore have

\[
\begin{aligned}
P=abcd\dotsfour\times(m-a^{\prime})(m-b^{\prime})(m-c^{\prime})(m-d^{\prime})\dotsfour
\end{aligned}
\]

and hence

\[
\begin{aligned}
(-1)^nP=abcd\dotsfour\times(a^{\prime}-m)(b^{\prime}-m)(c^{\prime}-m)(d^{\prime}-m)\dotsfour
\end{aligned}
\]

Furthermore, modulo $m$, we have

\[
\begin{aligned}
PM^{\frac12(m-1)}&\equiv abcd\dotstwo\times a^{\prime}b^{\prime}c^{\prime}d^{\prime}\dotstwo\\&\equiv abcd\dotstwo\times(a^{\prime}-m)(b^{\prime}-m)(c^{\prime}-m)(d^{\prime}-m)\dotstwo
\end{aligned}
\]

and hence

\[
\begin{aligned}
PM^{\frac12(m-1)}\equiv P(-1)^n
\end{aligned}
\]

It follows that $M^{\frac12(m-1)}\equiv\pm1$, taking the upper or lower sign according as $n$ is even or odd. With the aid of the theorem proved in Article 106 of the \textit{Disquisitiones Arithmeticae}, the lemma follows immediately.

\SourceLeaf{62}
\Article{2}

\textsc{Theorem.}\quad \textit{Let $m,M$ be positive odd integers coprime to one another, and let $n$ be the number of those among the least positive residues of the numbers}

\[
\begin{aligned}
M,\ 2M,\ 3M\dotsfive\tfrac12(m-1)M
\end{aligned}
\]

\textit{modulo $m$ which are greater than $\frac12m$. Likewise, let $N$ be the number of those among the least positive residues of the numbers}

\[
\begin{aligned}
m,\ 2m,\ 3m\dotsfive\tfrac12(M-1)m
\end{aligned}
\]

\textit{modulo $M$ which are greater than $\frac12M$.\quad Then the three numbers $n,N$, $\frac14(m-1)(M-1)$ are either all even, or one is even and the other two odd.}

\textsc{Proof.}\quad Let us denote

{\small
\begin{center}\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lll@{}}
by $f$ & the collection of numbers & $1,\ 2,\ 3\dotsfive\frac12(m-1)\mathord{.}$ \\
by $f^{\prime}$ & the collection of numbers & $m-1,\ m-2,\ m-3\dotsfive\frac12(m+1)$ \\
by $F$ & the collection of numbers & $1,\ 2,\ 3\dotsfive\frac12(M-1)$ \\
by $F^{\prime}$ & the collection of numbers & $M-1,\ M-2,\ M-3\dotsfive\frac12(M+1)$
\end{tabular}\end{center}
}

Thus $n$ indicates how many numbers $Mf$ have their least positive residues modulo $m$ in the collection $f^{\prime}$. Likewise, $N$ indicates how many numbers $mF$ have their least positive residues modulo $M$ in the collection $F^{\prime}$. Finally, let

{\small
\begin{center}\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lll@{}}
$\varphi$ & denote the collection of numbers & $1,\ 2,\ 3\dotsfive\frac12(mM-1)$ \\
$\varphi^{\prime}$ & denote the collection of numbers & $mM-1,\ mM-2,\ mM-3\dotsfive\frac12(mM+1)$
\end{tabular}\end{center}
}

Every integer not divisible by $m$ must be congruent modulo $m$ either to a residue from $f$ or to one from $f^{\prime}$. Likewise, every integer not divisible by $M$ is congruent modulo $M$ either to a residue from $F$ or to one from $F^{\prime}$. Thus all the numbers in $\varphi$, among which evidently none is divisible by both $m$ and $M$, can be divided into eight classes as follows.

I.\quad The first class contains the numbers congruent modulo $m$ to a number from $f$, and modulo $M$ to a number from $F$.\quad We shall denote their number by $\alpha$.

\SourceLeaf{63}
II.\quad The numbers congruent modulo $m,M$, respectively, to numbers from $f,F^{\prime}$; we put their number $=\beta$.

III.\quad The numbers congruent modulo $m,M$, respectively, to numbers from $f^{\prime},F$; we put their number $=\gamma$.

IV.\quad The numbers congruent modulo $m,M$, respectively, to numbers from $f^{\prime},F^{\prime}$; let their number be $=\delta$.

V.\quad The numbers divisible by $m$, but congruent modulo $M$ to residues from $F$.

VI.\quad The numbers divisible by $m$, but congruent modulo $M$ to residues from $F^{\prime}$.

VII.\quad The numbers divisible by $M$, but congruent modulo $m$ to residues from $f$.

VIII.\quad The numbers divisible by $M$, but congruent modulo $m$ to residues from $f^{\prime}$.

Evidently classes V and VI together contain all the numbers $mF$. The number contained in VI is $=N$, so the number contained in V is $\frac12(M-1)-N$.\quad Likewise, classes VII and VIII together contain all the numbers $Mf$; class VIII contains $n$ numbers, and class VII contains $\frac12(m-1)-n$.

In just the same way, all the numbers in $\varphi^{\prime}$ are divided into eight classes IX\,.\,.\,XVI. If we keep the same order in doing this, it is easy to see that the numbers in the classes

\begin{center}IX, X, XI, XII, XIII, XIV, XV, XVI\end{center}

are, respectively, the complements to $mM$ of the numbers in the classes

\begin{center}IV, III, II, I, VI, V, VIII, VII\end{center}

so that class IX contains $\delta$ numbers, class X contains $\gamma$, and so on.\quad It is now clear that, if all the numbers of the first class are combined with all those of the ninth, we obtain all the numbers below $mM$ which are congruent modulo $m$ to a number from $f$, and modulo $M$ to a number from $F$. It is easy to see that their number equals the number of all combinations of each individual $f$ with each individual $F$.\quad We therefore have

\[
\begin{aligned}
\alpha+\delta=\tfrac14(m-1)(M-1)
\end{aligned}
\]

\SourceLeaf{64}
and by a similar argument we also have

\[
\begin{aligned}
\beta+\gamma=\tfrac14(m-1)(M-1)
\end{aligned}
\]

Combining all the numbers of classes II, IV and VI evidently gives all the numbers below $\frac12mM$ which are congruent to a residue from $F^{\prime}$ modulo $M$.\quad These same numbers can also be written as follows:

\[
\begin{aligned}
F^{\prime},\ M+F^{\prime},\ 2M+F^{\prime},\ 3M+F^{\prime}\dotsfour\tfrac12(m-3)M+F^{\prime}
\end{aligned}
\]

Their total number is therefore $=\frac14(m-1)(M-1)$, or we have

\[
\begin{aligned}
\beta+\delta+N=\tfrac14(m-1)(M-1)
\end{aligned}
\]

Likewise, combining all of classes III, IV and VIII gives

\[
\begin{aligned}
\gamma+\delta+n=\tfrac14(m-1)(M-1)
\end{aligned}
\]

\Needspace{9\baselineskip}
These four equations give the following:

\[
\begin{aligned}
2\alpha&=\tfrac14(m-1)(M-1)+n+N\\
2\beta&=\tfrac14(m-1)(M-1)+n-N\\
2\gamma&=\tfrac14(m-1)(M-1)-n+N\\
2\delta&=\tfrac14(m-1)(M-1)-n-N
\end{aligned}
\]

each of which establishes the theorem.

\Article{3}

If we now suppose that $m$ and $M$ are prime numbers, the fundamental theorem follows immediately by combining the preceding theorem with the lemma of Article 1.\quad For it is clear that

I.\quad whenever the numbers $m,M$ both have the form $4k+1$, or just one of them does, the number $\frac14(m-1)(M-1)$ is even. Thus $n$ and $N$ are either both even or both odd, and consequently either each of $m$ and $M$ is a quadratic residue of the other, or each is a quadratic nonresidue of the other.

II.\quad Whenever both numbers $m,M$ are of the form $4k+3$, however, \mbox{$\frac14(m-1)(M-1)$} is odd. Hence one of the numbers $n,N$ is even and the other odd, and consequently one of the numbers $m,M$ is a quadratic residue of the other, and the other a quadratic nonresidue of the first. Q. E. D.

\clearpage
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{en-paper-three-sixth-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\SourceLeaf{65}
\begin{center}
\textit{SIXTH PROOF OF THE FUNDAMENTAL THEOREM}\par
\textit{IN THE THEORY OF QUADRATIC RESIDUES.}
\end{center}

\Article{1}

\textsc{Theorem.}\quad \textit{Let $p$ denote a prime number (positive and odd), $n$ a positive integer not divisible by $p$, and $x$ an indeterminate quantity. Then the function}

\[
\begin{aligned}
1+x^n+x^{2n}+x^{3n}+\text{etc.}+x^{np-n}
\end{aligned}
\]

\textit{is divisible by}

\[
\begin{aligned}
1+x+xx+x^3+\text{etc.}+x^{p-1}
\end{aligned}
\]

\textsc{Proof.}\quad Take a positive integer $g$ such that $gn\equiv1\quad(\text{mod. }p)$, and put $gn=1+hp$.\quad Then we have

{\small
\[
\begin{aligned}
\frac{1+x^n+x^{2n}+x^{3n}+\text{etc.}\,x^{np-n}}{1+x+xx+x^3+\text{etc.}\,x^{p-1}} &=\frac{(1-x^{np})(1-x)}{(1-x^n)(1-x^p)}\\&=\frac{(1-x^{np})(1-x^{gn}-x+x^{hp+1})}{(1-x^n)(1-x^p)}\\
&=\frac{1-x^{np}}{1-x^p}\cdot\frac{1-x^{gn}}{1-x^n}-\frac{x(1-x^{np})}{1-x^n}\cdot\frac{1-x^{hp}}{1-x^p}
\end{aligned}
\]
}

which is evidently a polynomial.\quad Q. E. D.

Thus every polynomial in $x$ divisible by $\frac{1-x^{np}}{1-x^n}$ is also divisible by $\frac{1-x^p}{1-x}$.

\Article{2}

Let $\alpha$ denote a positive primitive root modulo $p$; that is, let $\alpha$ be a positive integer such that the least positive residues of the powers $1,\alpha,\alpha\alpha,\alpha^3\dotsfive\alpha^{p-2}$ modulo $p$ are precisely the numbers $1,2,3,4\dotsfive p-1$, without regard to order.\quad Further, denoting by $fx$ the function

\[
\begin{aligned}
x+x^\alpha+x^{\alpha\alpha}+x^{\alpha^3}+\text{etc.}+x^{\alpha^{p-2}}+1
\end{aligned}
\]

it is clear that $fx-1- x-xx-x^3-\text{etc.}-x^{p-1}$ is divisible by $1-x^p$, and therefore all the more by $\frac{1-x^p}{1-x}=1+x+xx+x^3+\text{etc.}+x^{p-1}$. This last function therefore also divides $fx$ itself.\quad Since $x$ represents an indeterminate quantity, it follows that $f(x^n)$ is also divisible by $\frac{1-x^{np}}{1-x^n}$, and hence, by the preceding article, by $\frac{1-x^p}{1-x}$, whenever $n$ is an integer not divisible by $p$. If, on the other hand, $n$ is an integer divisible by $p$, the individual terms of the function $f(x^n)$, each decreased by\SourceLeaf{66} one, are divisible by $1-x^p$. In this case, therefore, $f(x^n)-p$ is also divisible by $1-x^p$, and hence by $\frac{1-x^p}{1-x}$.

\Article{3}

\textsc{Theorem.}\quad \textit{Putting}

\[
\begin{aligned}
x-x^\alpha+x^{\alpha\alpha}-x^{\alpha^3}+x^{\alpha^4}-\text{etc.}-x^{\alpha^{p-2}}=\xi
\end{aligned}
\]

\textit{then $\xi\xi\mp p$ is divisible by $\frac{1-x^p}{1-x}$, taking the upper sign whenever $p$ is of the form $4k+1$, and the lower whenever $p$ is of the form $4k+3$.}

\textsc{Proof.}\quad It is easy to see that, of the following $p-1$ functions

\[
\begin{aligned}
&+x\xi-xx+x^{\alpha+1}-x^{\alpha\alpha+1}\\&\qquad+\text{etc.}+x^{\alpha^{p-2}+1}\\
&-x^\alpha\xi-x^{2\alpha}+x^{\alpha\alpha+\alpha}-x^{\alpha^3+\alpha}\\&\qquad+\text{etc.}+x^{\alpha^{p-1}+\alpha}\\
&+x^{\alpha\alpha}\xi-x^{2\alpha\alpha}+x^{\alpha^3+\alpha\alpha}-x^{\alpha^4+\alpha\alpha}\\&\qquad+\text{etc.}+x^{\alpha^p+\alpha\alpha}\\
&-x^{\alpha^3}\xi-x^{2\alpha^3}+x^{\alpha^4+\alpha^3}-x^{\alpha^5+\alpha^3}\\&\qquad+\text{etc.}+x^{\alpha^{p+1}+\alpha^3}
\end{aligned}
\]

etc., as far as

\[
\begin{aligned}
-x^{\alpha^{p-2}}\xi-x^{2\alpha^{p-2}}+x^{\alpha^{p-1}+\alpha^{p-2}}-x^{\alpha^p+\alpha^{p-2}}\\&\qquad+\text{etc.}+x^{\alpha^{2p-4}+\alpha^{p-2}}
\end{aligned}
\]

the first is $=0$, while each of the others is divisible by $1-x^p$. Their sum is therefore also divisible by $1-x^p$, and is found to be

\[
\begin{aligned}
&=\xi\xi-(f(xx)-1)+(f(x^{\alpha+1})-1)-(f(x^{\alpha\alpha+1})-1)\\&\qquad+(f(x^{\alpha^3+1})-1)-\text{etc.}\\
&\qquad+(f(x^{\alpha^{p-2}+1})-1)\\
&=\xi\xi-f(xx)+f(x^{\alpha+1})-f(x^{\alpha\alpha+1})\\&\qquad+f(x^{\alpha^3+1})-\text{etc.}+f(x^{\alpha^{p-2}+1})=\Omega
\end{aligned}
\]

\Needspace{13\baselineskip}
Thus this expression $\Omega$ is also divisible by $\frac{1-x^p}{1-x}$. Now, among the exponents $2,\ \alpha+1,\ \alpha\alpha+1,\ \alpha^3+1\dotsfive\alpha^{p-2}+1$, only one is divisible by $p$, namely $\alpha^{\frac12(p-1)}+1$. Hence, by the preceding article, the following individual parts of the expression $\Omega$

\[
\begin{aligned}
f(xx),\quad f(x^{\alpha+1}),\quad f(x^{\alpha\alpha+1}),\quad (fx^{\alpha^3+1})\quad\text{etc.}
\end{aligned}
\]

with the sole exception of the term $f(x^{\alpha^{\frac12(p-1)}+1})$, are divisible by $\frac{1-x^p}{1-x}$. Those parts may therefore be removed, leaving the following function still divisible by $\frac{1-x^p}{1-x}$:

\[
\begin{aligned}
\xi\xi\mp f(x^{\alpha^{\frac12(p-1)}+1})
\end{aligned}
\]

\SourceLeaf{67} Here the upper or lower sign applies according as $p$ is of the form $4k+1$ or of the form $4k+3$. Since, moreover, $f(x^{\alpha^{\frac12(p-1)}+1})-p$ is divisible by $\frac{1-x^p}{1-x}$, $\xi\xi\mp p$ is also divisible by $\frac{1-x^p}{1-x}$. Q. E. D.

To prevent any ambiguity from the double sign, we shall use $\varepsilon$ to denote the number $+1$ or $-1$, according as $p$ is of the form $4k+1$ or $4k+3$. Thus $\frac{(1-x)(\xi\xi-\varepsilon p)}{1-x^p}$ is a polynomial in $x$, which we shall denote by $Z$.

\Article{4}

Let $q$ be a positive odd number, so that $\frac12(q-1)$ is an integer. Then $(\xi\xi)^{\frac12(q-1)}-(\varepsilon p)^{\frac12(q-1)}$ is divisible by $\xi\xi-\varepsilon p$, and hence also by $\frac{1-x^p}{1-x}$. Let us put $\varepsilon^{\frac12(q-1)}=\delta$, and

\[
\begin{aligned}
\xi^{q-1}-\delta p^{\frac12(q-1)}=\frac{1-x^p}{1-x}\cdot Y
\end{aligned}
\]

Then $Y$ is a polynomial in $x$, and $\delta=\mathord{.}+1$ whenever one of the numbers $p,q$, or indeed both, is of the form $4k+1$. On the other hand, $\delta=-1$ whenever both $p,q$ are of the form $4k+3$.

\newpage
\Article{5}

Let us now suppose that $q$ too is a prime number, different from $p$. It is clear from the theorem proved in Article 51 of the \textit{Disquisitiones Arithmeticae} that

\[
\begin{aligned}
\mathord{.}\quad\xi^q-(x^q-x^{q\alpha}+x^{q\alpha\alpha}-x^{q\alpha^3}+\text{etc.}-x^{q\alpha^{p-2}})
\end{aligned}
\]

is divisible by $q$, or is of the form $qX$, where $X$ is a polynomial in $x$ whose numerical coefficients are also integers (as is also to be understood of the other polynomials $Z,Y,W$ occurring here). For the modulus $p$ and primitive root $\alpha$, let us denote the index of the number $q$ by $\mu$; that is, let $q\equiv\alpha^\mu\ (\mathrm{mod.}\ p)$. The numbers $q,\ q\alpha,\ q\alpha\alpha,\ q\alpha^3\dotsfive q\alpha^{p-2}$ are therefore congruent modulo $p$, respectively, to the numbers $\alpha^\mu,\allowbreak\ \alpha^{\mu+1},\allowbreak\ \alpha^{\mu+2}\dotsfour\alpha^{p-2},\allowbreak\ 1,\allowbreak\ \alpha,\allowbreak\ \alpha\alpha\dotsfour\alpha^{\mu-1}$, so that

\[
\begin{aligned}
&x^q-x^{\alpha^\mu}\\
&x^{q\alpha}-x^{\alpha^{1+1}}\\
&x^{q\alpha\alpha}-x^{\alpha^{\mu+2}}\\
&x^{q\alpha^3}-x^{\alpha^{\mu+3}}\\
&\hspace{9mm}\begin{gathered}.\\.\\.\\.\end{gathered}
\end{aligned}
\]

\SourceLeaf{68}
\[
\begin{aligned}
&x^{q\alpha^{p-\mu-2}}-x^{\alpha^{p-2}}\\
&x^{q\alpha^{p-\mu-1}}-x\\
&x^{q\alpha^{p-\mu}}-x^\alpha\\
&x^{q\alpha^{p-\mu+1}}-x^{\alpha\alpha}\\
&\hspace{9mm}\begin{gathered}.\\.\\.\\.\end{gathered}\\
&x^{q\alpha^{p-2}}-x^{\alpha^{\mu-1}}
\end{aligned}
\]

\Needspace{14\baselineskip}
are divisible by $1-x^p$. Taking these quantities alternately with positive and negative signs and adding them shows that $1-x^p$ divides the function

\[
\begin{aligned}
x^q-x^{q\alpha}+x^{q\alpha\alpha}-x^{q\alpha^3}+\text{etc.}-x^{q\alpha^{p-2}}\mp\xi
\end{aligned}
\]

with the upper or lower sign applying according as $\mu$ is even or odd; that is, according as $q$ is a quadratic residue or a nonresidue of $p$. We shall therefore put

\[
\begin{aligned}
x^q-x^{q\alpha}+x^{q\alpha\alpha}- x^{q\alpha^3}+\text{etc.}-x^{q\alpha^{p-2}}-\gamma\xi\\&=(1-x^p)W
\end{aligned}
\]

taking $\gamma=+1$ or $\gamma=-1$, according as $q$ is a quadratic residue or a nonresidue of $p$. It is clear that $W$ is a polynomial.

\Needspace{13\baselineskip}
\Article{6}

With these preparations, we combine the preceding equations to obtain

\[
\begin{aligned}
q\xi X=\varepsilon p(\delta p^{\frac12(q-1)}-\gamma)\\&\qquad+\frac{1-x^p}{1-x}\cdot(Z(\delta p^{\frac12(q-1)}-\gamma)\\&\qquad+Y\xi\xi-W\xi(1-x))
\end{aligned}
\]

Let us suppose that dividing the function $\xi X$ by

\[
\begin{aligned}
x^{p-1}+x^{p-2}+x^{p-3}+\text{etc.}+x+1
\end{aligned}
\]

yields the quotient $U$ with remainder $T$, or that we have

\[
\begin{aligned}
\xi X=\frac{1-x^p}{1-x}\cdot U+T
\end{aligned}
\]

where $U,T$ are polynomials whose numerical coefficients are also integers, and $T$ is certainly of lower degree than the divisor. We therefore have

\[
\begin{aligned}
qT-\varepsilon p(\delta p^{\frac12(q-1)}-\gamma)\\&=\frac{1-x^p}{1-x}\cdot(Z(\delta p^{\frac12(q-1)}-\gamma)\\&\qquad+Y\xi\xi-W\xi(1-x)-qU)
\end{aligned}
\]

This equation evidently cannot hold unless the left side and the right side each vanish separately. Thus $\varepsilon p(\delta p^{\frac12(q-1)}-\gamma)$ is divisible by $q$\SourceLeaf{69}, as is $\delta p^{\frac12(q-1)}-\gamma$; and therefore, since $\delta\delta=1$, the number $p^{\frac12(q-1)}-\gamma\delta$ is also divisible by $q$.

\Needspace{8\baselineskip}
Now, if $\beta$ denotes unity taken positively or negatively, according as $p$ is a quadratic residue or a quadratic nonresidue of the number $q$, then $p^{\frac12(q-1)}-\beta$ is divisible by $q$, and hence so is $\beta-\gamma\delta$. This cannot happen unless $\beta=\gamma\delta$. The fundamental theorem follows immediately. Namely,

I. Whenever the numbers $p,q$ both have the form $4k+1$, or just one of them does, so that $\delta=+1$, we have $\beta=\gamma$. Consequently either $q$ is a quadratic residue of $p$ and at the same time $p$ a quadratic residue of $q$; or $q$ is a nonresidue of $p$ and at the same time $p$ a nonresidue of $q$.

II. Whenever both $p,q$ are of the form $4k+3$, so that $\delta=-1$, we have $\beta=-\gamma$. Consequently either $q$ is a quadratic residue of $p$ and at the same time $p$ a nonresidue of $q$; or $q$ is a nonresidue of $p$ and at the same time $p$ a residue of $q$.

Q. E. D.

\clearpage
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{en-paper-three-algorithm-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\begin{center}\textit{A new algorithm for deciding whether a given positive integer is a quadratic residue or a nonresidue of a given positive prime number.}\end{center}

\Article{1}

Before presenting a new solution to this problem, we shall briefly recall the solution given in the \textit{Disquisitiones Arithmeticae}. It can be carried out quite readily with the help of the fundamental theorem and the following known theorems:

I. The relation of the number $a$ to the number $b$ (whether the former is a quadratic residue or a nonresidue of the latter) is the same as that of the number $c$ to $b$, if $a\equiv c\ (\mathrm{mod.}\ b)$.

II. If $a$ is the product of the factors $\alpha,\beta,\gamma,\delta$ etc., and $b$ is prime, the relation of $a$ to $b$ depends on the relations of these factors to $b$ as follows: $a$ is a quadratic residue of $b$ or a nonresidue according as an even or an odd number of those factors are nonresidues of $b$. Thus a factor that is a square can be disregarded entirely in this examination; if a factor is an integer raised to an odd power, that integer itself can take its place.

III. The number 2 is a quadratic residue of every prime of the form $8m+1$ or $8m+7$, and a nonresidue of every prime of the form $8m+3$ or $8m+5$.

\SourceLeaf{70}%
Suppose, then, that a number $a$ is given whose relation to a prime $b$ is sought. If $a$ is greater than $b$, first replace it by its least positive residue modulo $b$. Once this residue has been resolved into prime factors, theorem II reduces the question to finding the relation of each factor to $b$. The relation of the factor $2$ (if it occurs once, three times, five times, etc.) is known from theorem III; by the fundamental theorem, the relation of each remaining factor depends on the relation of $b$ itself to that factor. Thus, in place of the single relation of the given number to the prime $b$, we must now investigate several relations of the number $b$ to other odd primes smaller than $b$. These problems are reduced in the same way to smaller moduli, and these successive reductions must evidently come to an end.

\Article{2}

To illustrate this solution, suppose that the relation of the number $103$ to $379$ is sought. Since $103$ is already less than $379$ and is itself prime, the fundamental theorem applies immediately: it tells us that the required relation is opposite to that of the number $379$ to $103$. This in turn is the same as the relation of the number $70$ to $103$, which itself depends on the relations of $2,\ 5,\ 7$ to $103$. The first of these is known from theorem III. By the fundamental theorem, the second depends on the relation of the number $103$ to $5$, which by theorem I is the same as that of $3$ to $5$; this in turn depends, by the fundamental theorem, on the relation of $5$ to $3$, which by theorem I is the same as that of $2$ to $3$, known from theorem III. Likewise, by the fundamental theorem, the relation of $7$ to $103$ depends on that of $103$ to $7$, which by theorem I is the same as that of $5$ to $7$; this in turn depends, by the fundamental theorem, on the relation of $7$ to $5$, which by theorem I is the same as that of $2$ to $5$, known from theorem III. If we now wish to turn this analysis into a synthesis, the decision is reduced to fourteen steps. We give them all here, so that the greater elegance of the new solution may stand out more clearly.

{\raggedright\hangindent=2.2em\hangafter=1\noindent 1.\quad The number $2$ is a quadratic residue of the number $103$ \mbox{(theorem III)}.\par}

{\raggedright\hangindent=2.2em\hangafter=1\noindent 2.\quad The number $2$ is a quadratic nonresidue of the number $3$ \mbox{(theorem III)}.\par}

{\raggedright\hangindent=2.2em\hangafter=1\noindent 3.\quad The number $5$ is a quadratic nonresidue of the number $3$ \mbox{(from I and 2)}.\par}

{\raggedright\hangindent=2.2em\hangafter=1\noindent 4.\quad The number $3$ is a quadratic nonresidue of the number $5$ \mbox{(the fundamental theorem and 3)}.\par}

{\raggedright\hangindent=2.2em\hangafter=1\noindent 5.\quad The number $103$ is a quadratic nonresidue of the number $5$ \mbox{(I and 4)}.\par}

\SourceLeaf{71}%
{\raggedright\hangindent=2.2em\hangafter=1\noindent 6.\quad The number $5$ is a quadratic nonresidue of the number $103$ \mbox{(the fundamental theorem and 5)}.\par}

{\raggedright\hangindent=2.2em\hangafter=1\noindent 7.\quad The number $2$ is a quadratic nonresidue of the number $5$ \mbox{(theorem III)}.\par}

{\raggedright\hangindent=2.2em\hangafter=1\noindent 8.\quad The number $7$ is a quadratic nonresidue of the number $5$ \mbox{(I and 7)}.\par}

{\raggedright\hangindent=2.2em\hangafter=1\noindent 9.\quad The number $5$ is a quadratic nonresidue of the number $7$ \mbox{(the fundamental theorem and 8)}.\par}

{\raggedright\hangindent=2.2em\hangafter=1\noindent 10.\quad The number $103$ is a quadratic nonresidue of the number $7$ \mbox{(I and 9)}.\par}

{\raggedright\hangindent=2.2em\hangafter=1\noindent 11.\quad The number $7$ is a quadratic residue of the number $103$ \mbox{(the fundamental theorem and 10)}.\par}

{\raggedright\hangindent=2.2em\hangafter=1\noindent 12.\quad The number $70$ is a quadratic nonresidue of the number $103$ \mbox{(II, 1, 6, 11)}.\par}

{\raggedright\hangindent=2.2em\hangafter=1\noindent 13.\quad The number $379$ is a quadratic nonresidue of the number $103$ \mbox{(I and 12)}.\par}

{\raggedright\hangindent=2.2em\hangafter=1\noindent 14.\quad The number $103$ is a quadratic residue of the number $379$ \mbox{(the fundamental theorem and 13)}.\par}

For brevity, in what follows we shall use the notation introduced in \textit{Comment. Gotting. Vol. XVI}. By $[x]$ we shall mean the quantity $x$ itself when $x$ is an integer, and the greatest integer below $x$ when $x$ is not an integer. Thus $x-[x]$ is always nonnegative and less than unity.

\Article{3}

\textsc{Problem.}\quad \textit{Let $a,\ b$ be positive integers coprime to one another, and put $[\frac12a]=a^{\prime}$. Find the sum}

\[
\gbr{\frac ba}+\gbr{\frac{2b}a}+\gbr{\frac{3b}a}+\gbr{\frac{4b}a}+\text{etc.}+\gbr{\frac{a^{\prime}b}a}
\]

\Needspace{9\baselineskip}
\textsc{Solution.}\quad For brevity, let us denote such a sum by $\varphi(a,b)$, so that we also have

\[
\varphi(b,a)=\gbr{\frac ab}+\gbr{\frac{2a}b}+\gbr{\frac{3a}b}+\text{etc.}+\gbr{\frac{b^{\prime}a}b}
\]

if we put $[\frac12b]=b^{\prime}$. In the third proof of the fundamental theorem it was shown that, when $a$ and $b$ are odd,

\[
\varphi(a,b)+\varphi(b,a)=a^{\prime}b^{\prime}
\]

By following the same method, the truth of this proposition extends easily to the case in which one of the numbers $a,\ b$ is odd, as we already indicated there. Divide $a$ by $b$, as in the method for finding the greatest common divisor of two integers, and let $\beta$ be the quotient and $c$ the remainder; then divide $b$ by $c$, and so on, obtaining the equations

\SourceLeaf{72}%
\[
\begin{aligned}
a&=\beta b+c\\
b&=\gamma c+d\\
c&=\delta d+e\\
d&=\varepsilon e+f\ \text{etc.}
\end{aligned}
\]

In this way the continually decreasing sequence of numbers $b,c,d,e,f$ etc. will eventually reach unity, since by hypothesis $a$ and $b$ are coprime. The last equation is therefore

\[
k=\lambda l+1
\]

Since evidently

\[
\begin{aligned}
\gbr{\frac ab}&=\gbr{\varbeta+\frac cb}=\varbeta+\gbr{\frac cb}\\
\gbr{\frac{2a}b}&=\gbr{2\varbeta+\frac{2c}b}=2\varbeta+\gbr{\frac{2c}b}\\
\gbr{\frac{3a}b}&=\gbr{3\varbeta+\frac{3c}b}=3\varbeta+\gbr{\frac{3c}b}
\end{aligned}
\]

etc.. we have

\[
\varphi(b,a)=\varphi(b,c)+\tfrac12\varbeta(b^{\prime}b^{\prime}+b^{\prime})
\]

and consequently

\[
\varphi(a,b)=a^{\prime}b^{\prime}-\tfrac12\varbeta(b^{\prime}b^{\prime}+b^{\prime})-\varphi(b,c)
\]

\Needspace{10\baselineskip}
By similar reasoning, on putting $[\frac12c]=c^{\prime},\ [\frac12d]=d^{\prime}\ [\frac12e]=e^{\prime}$ etc., we obtain

\[
\begin{aligned}
\varphi(b,c)&=b^{\prime}c^{\prime}-\tfrac12\gamma(c^{\prime}c^{\prime}+c^{\prime})-\varphi(c,d)\\
\varphi(c,d)&=c^{\prime}d^{\prime}-\tfrac12\delta(d^{\prime}d^{\prime}+d^{\prime})-\varphi(d,e)\mathord{.}\\
\varphi(d,e)&=d^{\prime}e^{\prime}-\tfrac12\varepsilon(e^{\prime}e^{\prime}+e^{\prime})-\varphi(e,f)
\end{aligned}
\]

etc., as far as

\[
\varphi(k,l)=k^{\prime}l^{\prime}-\tfrac12\lambda(l^{\prime}l^{\prime}+l^{\prime})-\varphi(l,1)
\]

Since evidently $\varphi(l,1)=0$, we obtain from this the formula

\[
\begin{aligned}
\varphi(a,b)&=a^{\prime}b^{\prime}-b^{\prime}c^{\prime}+c^{\prime}d^{\prime}-d^{\prime}e^{\prime}+\text{etc.}\pm k^{\prime}l^{\prime}\\
&\quad-\tfrac12\beta(b^{\prime}b^{\prime}+b^{\prime})+\tfrac12\gamma(c^{\prime}c^{\prime}+c^{\prime})-\tfrac12\delta(d^{\prime}d^{\prime}+d^{\prime})\\
&\quad+\tfrac12\varepsilon(e^{\prime}e^{\prime}+e^{\prime})-\text{etc.}\mp\tfrac12\lambda(l^{\prime}l^{\prime}+l^{\prime})
\end{aligned}
\]

\Article{4}

It now follows easily from the third proof that the relation of the number $b$ to $a$, whenever $a$ is prime, can be read directly from the value of the sum\SourceLeaf{73} $\varphi(a,2b)$. According as this sum is even or odd, $b$ is a quadratic residue of $a$ or a nonresidue. The sum $\varphi(a,b)$ itself can also be used for the same purpose, provided that we distinguish the case in which $b$ is odd from that in which it is even. Namely,

I.\quad When $b$ is odd, $b$ is a quadratic residue or a nonresidue of $a$ according as $\varphi(a,b)$ is even or odd.

II.\quad When $b$ is even, the same rule holds if, in addition, $a$ is of the form $8n+1$ or $8n+7$; but if, for an even value of $b$, the modulus $a$ is of the form $8n+3$ or $8n+5$, the opposite rule must be applied: $b$ is a quadratic residue of $a$ if $\varphi(a,b)$ is odd, and a nonresidue if $\varphi(a,b)$ is even.

All this follows very easily from Article 4 of the third proof.

\newpage
\Article{5}

\textit{Example.} To find the relation of the number $103$ to the prime $379$, we have, for calculating the sum $\varphi(379,103)$,

\[
\begin{array}{r|r|l}
a=379&a^{\prime}=189&\\
b=103&b^{\prime}=51&\beta=3\\
c=70&c^{\prime}=35&\gamma=1\\
d=33&d^{\prime}=16&\delta=2\\
e=4&e^{\prime}=2&\varepsilon=8
\end{array}
\]

and hence

\[
\begin{aligned}
\varphi(379,103)&=9639-1785+560-32-3978+630-272+24\\
&=4786
\end{aligned}
\]

so $103$ is a quadratic residue of the number $379$. If we prefer to use the sum $(379,206)$ for the same purpose, we have the following scheme:

\[
\begin{array}{r|r|l}
379&189&\\
206&103&1\\
173&86&1\\
33&16&5\\
8&4&4
\end{array}
\]

from which we obtain

\SourceLeaf{74}%
\[
\begin{aligned}
\varphi(379,206)&=19467-8858+1376-64-5356+3741-680+40\\
&=9666
\end{aligned}
\]

Thus $103$ is a quadratic residue of the number $379$.

\Needspace{28\baselineskip}
\Article{6}

To determine the relation of the number $b$ to $a$, it is not necessary to calculate the individual terms of the sum $\varphi(a,b)$; it is enough to know how many of them are odd. Our rule can therefore also be stated as follows:

As above, take $a=\beta b+c,\ b=\gamma c+d,\ c=\delta d+e$ etc., until the sequence of numbers $a,\ b,\ c,\ d,\ e$ etc. reaches unity. Put $[\frac12a]=a^{\prime},\ [\frac12b]=b^{\prime},\ [\frac12c]=c^{\prime}$ etc., and let $\mu$ count the odd numbers in the sequence $a^{\prime},b^{\prime},c^{\prime}$ etc. that are immediately followed by an odd number. Further, let $\nu$ count the odd numbers in the sequence $\beta,\gamma,\delta$ etc. whose corresponding numbers in the sequence $b^{\prime},c^{\prime},d^{\prime}$ etc., respectively, have the form $4n+1$ or $4n+2$. Then $b$ is a quadratic residue or a nonresidue of $a$ according as $\mu+\nu$ is even or odd, with the sole exception that, when $b$ is even and $a$ is of the form $8n+3$ or $8n+5$, the opposite rule holds.

In our example the sequence $a^{\prime},b^{\prime},c^{\prime},d^{\prime},e^{\prime}$ has two instances in which an odd entry is immediately followed by an odd entry, so $\mu=2$; the sequence $\beta^{\prime},\gamma^{\prime},\delta^{\prime},\varepsilon^{\prime}$ does contain two odd numbers, but their corresponding numbers in the sequence $b^{\prime},c^{\prime},d^{\prime},e^{\prime}$ have the form $4n+3$, so $\nu=0$. Thus $\mu+\nu$ is even, and consequently $103$ is a quadratic residue of the number $379$.

\BookRule{42mm}

\clearpage
\def\BookRunningTitle{Theory of Biquadratic Residues}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{en-paper-four-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\clearpage\thispagestyle{empty}\SourceLeaf{75}
\pdfbookmark[0]{Theory of Biquadratic Residues: First Paper}{en-paper-four-title}\hypertarget{en-paper-four-title}{}\zlabel{en-paper-four-title}
\begin{center}
\vspace*{.55in}{\large THEORY\par}
\bigskip{\Large OF BIQUADRATIC RESIDUES\par}
\vspace{.4in}{\large FIRST PAPER\par}
\vspace{.6in}BY\par
\bigskip{\large CARL FRIEDRICH GAUSS\par}
\vspace{.35in}{\small PRESENTED TO THE ROYAL SOCIETY ON APRIL 5, 1825.\par}
\vspace{.55in}\rule{.9\linewidth}{.3pt}\par
\smallskip{\small Commentationes societatis regiae scientiarum Gottingensis recentiores. Vol. \textsc{vi}.\par}
{\small Göttingen \textsc{mdcccxxviii}.\par}
\smallskip\rule{.9\linewidth}{.3pt}
\end{center}

\clearpage
\SourceLeaf{77}%
\begin{center}
{\large THEORY OF BIQUADRATIC RESIDUES.\par}
\bigskip FIRST PAPER.
\end{center}
\BookRule{28mm}

\Article{1}
The theory of quadratic residues reduces to a few fundamental theorems that rank among the most beautiful jewels of higher arithmetic. As is well known, these were first easily discovered through inductive observation and then proved in many different ways, leaving nothing further to be desired.

The theory of cubic and biquadratic residues, however, requires much deeper investigation. When we began to explore it in 1805, besides the results that lie, as it were, at the threshold, some special theorems presented themselves, remarkable both for their simplicity and for the difficulty of their proofs. But we soon found that the principles of arithmetic used up to then were wholly insufficient to establish the general theory. Rather, the theory necessarily requires the field of higher arithmetic to be enlarged, as it were, infinitely many times over. What this means will become entirely clear as these investigations continue. As soon as we entered this new field, inductive observation immediately opened a path to knowledge of the simplest theorems encompassing the entire theory. Their proofs, however, lay so deeply hidden that only after many unsuccessful attempts could they finally be brought to light.

Now that we are preparing to publish these studies, we shall begin with the theory of biquadratic residues. In this first paper\space\SourceLeaf{78}%
 we shall present the investigations that could already be completed on this side of the enlarged field of arithmetic. They pave the way to that field, as it were, and also contribute some new developments to the theory of the division of the circle.

\Article{2}
We introduced the notion of a biquadratic residue in Article 115 of the \emph{Disquisitiones Arithmeticae}: an integer $a$, positive or negative, is called a biquadratic residue of the integer $p$ if $a$ can be congruent to a fourth power modulo $p$, and a biquadratic nonresidue if no such congruence exists. Throughout the following investigations, unless we expressly state otherwise, we shall assume that the modulus $p$ is an odd positive prime and that $a$ is not divisible by $p$, since all the remaining cases can very easily be reduced to this one.

\Article{3}
Clearly, every biquadratic residue of $p$ is also a quadratic residue of the same number, and hence every quadratic nonresidue is also a biquadratic nonresidue. The converse also holds whenever $p$ is a prime of the form $4n+3$. For if, in this case, $a$ is a quadratic residue of $p$, let us put $a\equiv bb\; (\mathrm{mod.}\,p)$. Here $b$ is either a quadratic residue of $p$ or a nonresidue. In the first case, let us put $b\equiv cc$, giving $a\equiv c^4$; that is, $a$ is a biquadratic residue of $p$. In the second case, $-b$ is a quadratic residue of $p$ (since $-1$ is a nonresidue of every prime of the form $4n+3$). Putting $-b\equiv cc$ again gives $a\equiv c^4$, and $a$ is a biquadratic residue of $p$. It is also easy to see that in this case the congruence $x^4\equiv a\; (\mathrm{mod.}\,p)$ has no solutions besides $x\equiv c$ and $x\equiv-c$. Since these evident propositions exhaust the entire theory of biquadratic residues for prime moduli of the form $4n+3$, we shall exclude these moduli altogether from our investigation, restricting it to prime moduli of the form $4n+1$.

\Article{4}
Thus, when $p$ is a prime of the form $4n+1$, the converse of the proposition in the preceding article does not hold: there can be quadratic residues that are not also biquadratic residues. This happens whenever a quadratic residue is congruent to the square of a quadratic nonresidue. For put $a\equiv bb$, with $b$ a quadratic \SourceLeaf{79}%
nonresidue of $p$. If the congruence $x^4\equiv a$ could be satisfied by a value $x\equiv c$, we would have $c^4\equiv bb$, so that the product $(cc-b)(cc+b)$ would be divisible by $p$. Then $p$ would have to divide either the factor $cc-b$ or the other factor $cc+b$; that is, either $+b$ or $-b$ would be a quadratic residue of $p$, and therefore both would be (since $-1$ is a quadratic residue), contrary to the hypothesis.

All integers not divisible by $p$ could therefore be divided into three classes: the first would contain the biquadratic residues, the second the biquadratic nonresidues that are also quadratic residues, and the third the quadratic nonresidues. Clearly it suffices to classify only the numbers $1,2,3\dotsfive p-1$. Half would belong to the third class, while the other half would be divided between the first and second classes.

\newpage\Article{5}
It will be better, however, to establish four classes as follows.

Let $A$ be the collection of all biquadratic residues of $p$ between $1$ and $p-1$, inclusive, and let $e$ be any chosen quadratic nonresidue of $p$. Further, let $B$ be the collection of the least positive residues of the products $eA$ modulo $p$, and let $C,D$ respectively be the collections of the least positive residues of the products $eeA$, $e^3A$ modulo $p$. It is then easy to see that the individual numbers in $B$ are distinct, as are those in $C$ and those in $D$; zero cannot occur among any of these numbers. Also, all numbers in $A$ and $C$ are quadratic residues of $p$, while all those in $B$ and $D$ are quadratic nonresidues. Thus neither of the collections $A,C$ can have a number in common with $B$ or $D$. But neither can $A$ have a number in common with $C$, nor $B$ with $D$. For suppose

I. that some number in $A$, say $a$, also occurs in $C$, where it arises from the congruent product $eea^{\prime}$, with $a^{\prime}$ a number in $A$. Put $a\equiv\alpha^4$, $a^{\prime}\equiv\alpha^{\prime4}$, and choose an integer $\Theta$ such that $\Theta\alpha^{\prime}\equiv1$. We then have $ee\alpha^{\prime4}\equiv\alpha^4$, and multiplying by $\Theta^4$ gives

\[
ee\equiv\alpha^4\Theta^4
\]

That is, $ee$ is a biquadratic residue, and hence $e$ a quadratic residue, contrary to the hypothesis.

\SourceLeaf{80}%
II. Similarly, suppose that a number belongs to both collections $B,D$, arising from the products $ea$, $e^3a^{\prime}$, with $a,a^{\prime}$ numbers in $A$. The congruence $ea\equiv e^3a^{\prime}$ would imply $a\equiv eea^{\prime}$. We would thus have a number arising from the product $eea^{\prime}$ that belonged to both $C$ and $A$, which we have just proved impossible.

It is also easy to prove that \emph{all} quadratic residues of $p$ between $1$ and $p-1$, inclusive, must occur either in $A$ or in $C$, and all quadratic nonresidues of $p$ between those limits must occur either in $B$ or in $D$. For

I. Every such quadratic residue that is also a biquadratic residue belongs to $A$ by hypothesis.

II. Write a quadratic residue $h$ (less than $p$) that is also a biquadratic nonresidue as $\equiv gg$, where $g$ is a quadratic nonresidue. Choose an integer $\gamma$ such that $e\gamma\equiv g$. Then $\gamma$ is a quadratic residue of $p$, which we write as $\equiv kk$. Hence

\[
h\equiv gg\equiv ee\gamma\gamma\equiv eek^4
\]

Since the least residue of $k^4$ belongs to $A$, the number $h$, which arises by multiplying it by $ee$, must belong to $C$.

III. Let $h$ denote a quadratic nonresidue of $p$ between $1$ and $p-1$. Find an integer $g$ between the same limits such that $eg\equiv h$. Then $g$ is a quadratic residue and so belongs to either $A$ or $C$. In the first case, $h$ evidently belongs to $B$, and in the second to $D$.

All this shows that the numbers $1,2,3\dotsfive p-1$ are distributed among the four lists $A,B,C,D$ so that each occurs in one of them; each list must therefore contain $\tfrac14(p-1)$ numbers. In this classification, the numbers belonging to $A$ and $C$ are intrinsic to those classes. The distinction between $B$ and $D$, however, is arbitrary insofar as it depends on the choice of $e$, which itself always belongs to $B$. Thus, if a number from $D$ is chosen instead, the classes $B,D$ are interchanged.

\Article{6}
Since $-1$ is a quadratic residue of $p$, let us put $-1\equiv ff\; (\mathrm{mod.}\,p)$. The four roots of the congruence $x^4\equiv1$ are then $1,f,-1,-f$. Thus if\space%
\SourceLeaf{81}%
a is a biquadratic residue of $p$, say $\equiv\alpha^4$, the four roots of the congruence $x^4\equiv a$ are $\alpha,f\alpha,-\alpha,-f\alpha$, which are easily seen to be pairwise incongruent. Hence, if we collect the least positive residues of the fourth powers $1,16,81,256\dotsfour(p-1)^4$, they are always equal in groups of four, giving $\tfrac14(p-1)$ distinct biquadratic residues that form the collection $A$. If we collect the least residues of the fourth powers only as far as $(\tfrac12p-\tfrac12)^4$, each occurs twice.

\Article{7}
The product of two biquadratic residues is clearly a biquadratic residue: multiplying two numbers from class $A$ always gives a product whose least positive residue belongs to the same class. Similarly, the product of a number from $B$ and one from $D$, or of a number from $C$ and one from $C$, has its least residue in $A$.

In $B$ lie the residues of the products $A.B$ and $C.D$; in $C$ those of $A.C$, $B.B$ and $D.D$; and finally in $D$ those of $A.D$ and $B.C$.

The proofs are so evident that it suffices to indicate one. Let, for example, $c$ and $d$ be numbers from $C$ and $D$, and put $c\equiv eea$, $d\equiv e^3a^{\prime}$, with $a,a^{\prime}$ numbers from $A$. Then $e^4aa^{\prime}$ is a biquadratic residue, so its least residue belongs to $A$. For the product we have $cd$\relax$\equiv e.e^4aa^{\prime}$, so its least residue belongs to $B$.

We can now also easily decide which class contains a product of several factors. Assign to the classes $A,B,C,D$ the characters $0,1,2,3$, respectively. The character of a product is then either the sum of the characters of its individual factors or the least residue of that sum modulo $4$.

\Article{8}
It seemed worthwhile to develop these elementary propositions without using the theory of power residues. With its help, everything can be proved much more easily still.

\Needspace{16\baselineskip}Let $g$ be a primitive root for the modulus $p$: a number such that in the sequence of powers $g,gg,g^3\dotsfour$, none before $g^{p-1}$ is congruent to unity modulo $p$. Then the least positive residues of the numbers $1,g,gg,g^3\dotsfour g^{p-2}$ agree, apart from their order, with $1,2,3\dotsfive p-1$, and are distributed among four classes as follows:

\SourceLeaf{82}%
\[
\begin{array}{c|l}
\text{to}&\text{least residues of the numbers}\\\hline
A&1,\ g^4,g^8,g^{12}\dotsfive g^{p-5}\\
B&g,\ g^5,g^9,g^{13}\dotsfive g^{p-4}\\
C&gg,g^6,g^{10},g^{14}\dotsfive g^{p-3}\\
D&g^3,g^7,g^{11},g^{15}\dotsfive g^{p-2}
\end{array}
\]

All the preceding propositions follow directly from this.

Just as the numbers $1,2,3\dotsfour p-1$ have here been divided among four classes, whose collections we denote by $A,B,C,D$, we may assign \emph{any} integer not divisible by $p$ to one of these classes according to its least residue modulo $p$.

\Article{9}
We denote by $f$ the least residue of the power $g^{\frac14(p-1)}$ modulo $p$. Since $ff\equiv g^{\frac12(p-1)}\equiv-1$ (\emph{Disquis. Arithm.}, Article 62), the symbol $f$ clearly has the same meaning here as in Article 6. Thus the power $g^{\frac14\lambda(p-1)}$, with $\lambda$ a positive integer, is congruent modulo $p$ to $1,f,-1,-f$, according as $\lambda$ has the form $4m,4m+1,4m+2,4m+3$, respectively, or according as the least residue of $g^\lambda$ belongs to $A,B,C,D$, respectively. This gives us a very simple criterion for deciding which class contains a given number $h$ not divisible by $p$: $h$ belongs to $A,B,C$ or $D$ according as the power $h^{\frac14(p-1)}$ is congruent modulo $p$ to $1,f,-1$ or $-f$.

As a corollary, $-1$ always belongs to class $A$ when $p$ has the form $8n+1$, and to class $C$ when $p$ has the form $8n+5$. A proof of this theorem independent of the theory of power residues can easily be obtained from what we established in Article 115, III of the \emph{Disquisitiones Arithmeticae}.

\Article{10}
Since \emph{all} primitive roots for the modulus $p$ arise as residues of the powers $g^\lambda$, on taking for $\lambda$ all numbers coprime to $p-1$, it is easy to see that these roots are equally divided between $B$ and $D$, with the base $g$ always in $B$. If we replace $g$ as base by another primitive root from $B$, the classification remains the same; if we use a primitive root from $D$ as base, the classes $B$ and $D$ are interchanged.

\SourceLeaf{83}%
If the classification is based on the criterion in the preceding article, the distinction between $B$ and $D$ depends on which root of the congruence $xx\equiv-1\; (\mathrm{mod.}\,p)$ we choose as the characteristic number $f$.

\Article{11}
To make it easier to illustrate by examples the subtler investigations that we are about to undertake, we give here the construction of the classes for all moduli below $100$. For each modulus we have chosen the least primitive root.

\[
\begin{gathered}
p=5\\
g=2,\ f=2\\[3pt]
\begin{array}{c|l}
A&1\\
B&2\\
C&4\\
D&3
\end{array}
\end{gathered}
\]

\[
\begin{gathered}
p=13\\
g=2,\ f=8\\[3pt]
\begin{array}{c|l}
A&1,3,9\\
B&2,5,6\\
C&4,10,12\\
D&7,8,11
\end{array}
\end{gathered}
\]

\[
\begin{gathered}
p=17\\
g=3,\ f=13\\[3pt]
\begin{array}{c|l}
A&1,4,13,16\\
B&3,5,12,14\\
C&2,8,9,15\\
D&6,7,10,11
\end{array}
\end{gathered}
\]

\[
\begin{gathered}
p=29\\
g=2,\ f=12\\[3pt]
\begin{array}{c|l}
A&1,7,16,20,23,24,25\\
B&2,3,11,14,17,19,21\\
C&4,5,6,9,13,22,28\\
D&8,10,12,15,18,26,27
\end{array}
\end{gathered}
\]

\SourceLeaf{84}%
\[
\begin{gathered}
p=37\\
g=2,\ f=31\\[3pt]
\begin{array}{c|l}
A&1,7,9,10,12,16,26,33,34\\
B&2,14,15,18,20,24,29,31,32\\
C&3,4,11,21,25,27,28,30,36\\
D&5,6,8,13,17,19,22,23,35
\end{array}
\end{gathered}
\]

\[
\begin{gathered}
p=41\\
g=6,\ f=32\\[3pt]
\begin{array}{c|l}
A&1,4,10,16,18,23,25,31,37,40\\
B&6,14,15,17,19,22,24,26,27,35\\
C&2,5,8,9,20,21,32,33,36,39\\
D&3,7,11,12,13,28,29,30,34,38
\end{array}
\end{gathered}
\]

\[
\begin{gathered}
p=53\\
g=2,\ f=30\\[3pt]
\begin{array}{c|l}
A&1,10,13,15,16,24,28,36,42,44,46,47,49\\
B&2,3,19,20,26,30,31,32,35,39,41,45,48\\
C&4,6,7,9,11,17,25,29,37,38,40,43,52\\
D&5,8,12,14,18,21,22,23,27,33,34,50,51
\end{array}
\end{gathered}
\]

\[
\begin{gathered}
p=61\\
g=2,\ f=11\\[3pt]
\begin{array}{c|l}
A&1,9,12,13,15,16,20,22,25,34,42,47,56,57,58\\
B&2,7,18,23,24,26,30,32,33,40,44,50,51,53,55\\
C&3,4,5,14,19,27,36,39,41,45,46,48,49,52,60\\
D&6,8,10,11,17,21,28,29,31,35,37,38,43,54,59
\end{array}
\end{gathered}
\]

\[
\begin{gathered}
p=73\\
g=5,\ f=27\\[3pt]
\begin{array}{c|l}
A&1,2,4,8,9,16,18,32,36,37,41,55,57,64,65,69,71,72\\
B&5,7,10,14,17,20,28,33,34,39,40,45,53,56,59,63,66,68\\
C&3,6,12,19,23,24,25,27,35,38,46,48,49,50,54,61,67,70\\
D&11,13,15,21,22,26,29,30,31,42,43,44,47,51,52,58,60,62
\end{array}
\end{gathered}
\]

\SourceLeaf{85}%
\[
\begin{gathered}
p=89\\
g=3,\ f=34\\[3pt]
\begin{array}{c|l}
A&1,2,4,8,11,16,22,25,32,39,44\mathpunct{.}\,45,\\
&50,57,64,67,73,78,81,85,87,88\\
B&3,6,7,12,14,23,24,28,33,41,43,46,\\
&48,56,61,65,66,75,77,82,83,86\\
C&5,9,10,17,18,20,21,34,36,40,42,47,\\
&49,53,55,68,69,71,72,79,80,84\\
D&13,15\mathpunct{.}\,19,26,27,29\mathpunct{.}\,30,31,35,37,38\mathpunct{.}\,51,\\
&52,54,58,59,60,62,63,70,74,76
\end{array}
\end{gathered}
\]

\[
\begin{gathered}
p=97\\
g=5,\ f=22\\[3pt]
\begin{array}{c|l}
A&1,4,6,9,16,22,24,33,35,36,43,47,\\
&50,54,61,62,64,73,75,81,88,91,93,96\\
B&5,13,14,17,19,20,21,23,29,30,41,45,\\
&52,56,67,68,74,76,77,78,80,83,84,92\\
C&2,3,8,11,12,18,25,27,31,32,44,48,\\
&49,53,65\mathpunct{.}\,66,70,72,79,85,86,89,94,95\\
D&7,10,15,26,28,34,37,38,39\mathpunct{.}\,40,42,46,\\
&51,55,57,58,59,60,63,69,71,82,87,90
\end{array}
\end{gathered}
\]

\Article{12}
Since $2$ is a quadratic residue of every prime of the form $8n+1$, but a nonresidue of every prime of the form $8n+5$, for prime moduli of the first form $2$ belongs to class $A$ or $C$, and for moduli of the second form to $B$ or $D$. The distinction between $B$ and $D$ is not intrinsic, depending only on the choice of $f$, so we shall set moduli of the form $8n+5$ aside for a while. An \emph{inductive investigation} of moduli of the form $8n+1$ gives $2$ in $A$ for $p=73,89,113,233,257,281,337,353$, etc.; in contrast, $2$ belongs to $C$ for $p=17,41,97,137,193,241,313,401,409,433,449,457$, etc.

Since, moreover, for a prime modulus of the form $8n+1$, $-1$ is a biquadratic residue, $-2$ clearly always belongs to the same class as $+2$.

\clearpage
\SourceLeaf{86}%
\Article{13}
When we compare the examples in the preceding article, at least at first sight no simple criterion seems to offer itself for distinguishing the first moduli from the second. Nevertheless, there are \emph{two} such criteria, remarkable for their elegance and simplicity. The following considerations will prepare the way to one of them.

The modulus $p$, being a prime of the form $8n+1$, can be expressed in the form $aa+2bb$ in exactly one way (\emph{Disquiss. Arithm.}, Article 182, II). We assume that the roots $a,b$ are taken positive. Clearly $a$ is odd and $b$ even; let us put $b=2^\lambda c$, with $c$ odd. We now observe:

I. Since $p\equiv aa\ (\mathrm{mod.}\ c)$, $p$ is a quadratic residue of $c$, and hence also of each prime factor into which $c$ is resolved. Conversely, by the fundamental theorem, each of these prime factors is a quadratic residue of $p$, and so their product $c$ is also a quadratic residue of $p$. Since this also holds for $2$, $b$ is clearly a quadratic residue of $p$, and hence both $bb$ and $-bb$ are biquadratic residues.

II. Thus $-2bb$ must belong to the same class as $2$. Since $aa\equiv-2bb$, $2$ clearly belongs to class $A$ or $C$ according as $a$ is a quadratic residue of $p$ or a quadratic nonresidue.

III. Now suppose that $a$ has been resolved into prime factors. Denote those of the form $8m+1$ or $8m+7$ by $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$, etc., and those of the form $8m+3$ or $8m+5$ by $\varbeta,\varbeta^{\prime},\varbeta^{\prime\prime}$, etc.; let the number of the latter be $=\mu$. Since $p\equiv2bb\ (\mathrm{mod.}\ a)$, $p$ is a quadratic residue of those prime factors of $a$ of which $2$ is a quadratic residue, that is, of $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$, etc.; it is a quadratic nonresidue of those factors of which $2$ is a quadratic nonresidue, that is, of $\beta,\beta^{\prime},\beta^{\prime\prime}$, etc. Conversely, by the fundamental theorem, each of $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$, etc., is a quadratic residue of $p$, while each of $\beta,\beta^{\prime},\beta^{\prime\prime}$, etc., is a quadratic nonresidue. We therefore conclude that their product $a$ is a quadratic residue of $p$ or a nonresidue according as $\mu$ is even or odd.

IV. It is easy to verify that the product of all $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$, etc., has the form $8m+1$ or $8m+7$, and that the same holds for the product of all $\beta,\beta^{\prime},\beta^{\prime\prime}$, etc., when their number is even. In this case the product $a$ must therefore also have the form $8m+1$ or $8m+7$. In contrast, the product of all $\beta,\beta^{\prime},\beta^{\prime\prime}$, etc.,\space%
\SourceLeaf{87}%
when their number is odd, has the form $8m+3$ or $8m+5$, and the same therefore holds for the product $a$ in this case.

From all this we obtain the elegant theorem:

\emph{Whenever $a$ has the form $8m+1$ or $8m+7$, $2$ belongs to $A$; whenever $a$ has the form $8m+3$ or $8m+5$, $2$ belongs to $C$.}

\Needspace{11\baselineskip}\begingroup\rightskip=0pt plus1fil\relax The examples listed in the preceding article confirm this. The first moduli decompose as follows: \mbox{$73=1+2\pdot36$}, \mbox{$89=81+2\pdot4$}, \mbox{$113=81+2\pdot16$}, \mbox{$233=225+2\pdot4$}, \mbox{$257=225+2\pdot16$}, \mbox{$281=81+2\pdot100$}, \mbox{$337=49+2\pdot144$}, \mbox{$353=225+2\pdot64$}; the second as follows: \mbox{$17=9+2\pdot4$}, \mbox{$41=9+2\pdot16$}, \mbox{$97=25+2\pdot36$}, \mbox{$137=9+2\pdot64$}, \mbox{$193=121+2\pdot36$}, \mbox{$241=169+2\pdot36$}, \mbox{$313=25+2\pdot144$}, \mbox{$401=9+2\pdot196$}, \mbox{$409=121+2\pdot144$}, \mbox{$433=361+2\pdot36$}, \mbox{$449=441+2\pdot4$}, \mbox{$457=169+2\pdot144$}.\par\endgroup

\Article{14}
The decomposition of $p$ into a square and twice a square has revealed such a remarkable connection with the classification of $2$ that it seems worthwhile to ask whether a decomposition into two squares, which $p$ is also known to admit, might give a similar result. Here are the decompositions of the numbers $p$ for which $2$ belongs to class
\[
\begin{array}{c|c}
A&C\\\hline
9+64&1+16\\
25+64&25+16\\
49+64&81+16\\
169+64&121+16\\
1+256&49+144\\
25+256&225+16\\
81+256&169+144\\
289+64&1+400\\
&9+400\\
&289+144\\
&49+400\\
&441+16
\end{array}
\]

\SourceLeaf{88}%
First we observe that, of the two squares into which $p$ decomposes, one must be odd, which we put $=aa$, and the other even, which we put $=bb$. Since $aa$ has the form $8n+1$, values of $b$ that are twice an odd number clearly correspond to values of $p$ of the form $8n+5$, which are excluded from our inductive investigation here, since they would have $2$ in class $B$ or $D$. For values of $p$ of the form $8n+1$, however, $b$ must be divisible by four. If we may trust the inductive evidence presented by this table, $2$ belongs to class $A$ for every modulus for which $b$ has the form $8n$, and to class $C$ for every modulus for which $b$ has the form $8n+4$. This theorem, however, requires much deeper investigation than the one obtained in the preceding article. Its proof must be preceded by several preliminary investigations concerning the order in which the numbers in $A,B,C,D$ follow one another.

\Needspace{22\baselineskip}\Article{15}
Let us denote the number of numbers in $A$ immediately followed by a number in $A,B,C,D$, respectively, by $(00),(01),(02),(03)$; likewise the number of numbers in $B$ followed by a number in $A,B,C,D$, respectively, by $(10),(11),(12),(13)$. Similarly, let $C$ contain respectively $(20),(21),(22),(23)$ numbers, and $D$ contain $(30),(31),(32),(33)$ numbers, followed by a number in $A,B,C,D$. We propose to determine these sixteen counts a priori. To help readers compare the general reasoning with examples, it seemed useful to give here the numerical values of the entries in the scheme $(S)$
\[
\begin{array}{llll}
(00),&(01),&(02),&(03)\\
(10),&(11),&(12),&(13)\\
(20).&(21),&(22),&(23)\\
(30),&(31),&(32),&(33)
\end{array}
\]
for each modulus whose classification we gave in Article 11.

\[
\begin{array}{c|c|c|c}
\begin{gathered}
p=5\\[3pt]
\begin{array}{l}
0,1,0\mathpunct{.}\,0\\
0,0,0,1\\
0,0,0,0\\
0,0,1,0
\end{array}
\end{gathered}&
\begin{gathered}
p=13\\[3pt]
\begin{array}{l}
0,1,2,0\\
1,1,0,1\\
0,1,0,1\\
1,0,1,1
\end{array}
\end{gathered}&
\begin{gathered}
p=17\\[3pt]
\begin{array}{l}
0,2,1,0\\
2,0,1,1\\
1,1,1,1\\
0,1,1,2
\end{array}
\end{gathered}&
\begin{gathered}
p=29\\[3pt]
\begin{array}{l}
2\mathpunct{.}\,3,0\mathpunct{.}\,2\\
1,1,2,3\\
2,1,2\mathpunct{.}\,1\\
1,2,3,1
\end{array}
\end{gathered}
\end{array}
\]

\SourceLeaf{89}%
\[
\begin{array}{c|c|c|c}
\begin{gathered}
p=37\\[3pt]
\begin{array}{l}
2,1,2,4\\
2,2,4,1\\
2,2,2,2\\
2,4,1,2
\end{array}
\end{gathered}&
\begin{gathered}
p=41\\[3pt]
\begin{array}{l}
0,4,3,2\\
4,2,2,2\\
3,2,3,2\\
2,2,2,4
\end{array}
\end{gathered}&
\begin{gathered}
p=53\\[3pt]
\begin{array}{l}
2,3,6,2\\
4,4,2,3\\
2,4,2,4\\
4,2,3,4
\end{array}
\end{gathered}&
\begin{gathered}
p=61\\[3pt]
\begin{array}{l}
4,3,2,6\\
3,3,6,3\\
4,3,4,3\\
3,6,3,3
\end{array}
\end{gathered}
\end{array}
\]

\[
\begin{array}{c|c|c}
\begin{gathered}
p=73\\[3pt]
\begin{array}{l}
5,6,4,2\\
6,2,5,5\\
4,5,4,5\\
2,5,5,6
\end{array}
\end{gathered}&
\begin{gathered}
p=89\\[3pt]
\begin{array}{l}
3,8,6,4\\
8,4,5,5\\
6,5,6,5\\
4,5,5,8
\end{array}
\end{gathered}&
\begin{gathered}
p=97\\[3pt]
\begin{array}{l}
2,6,7,8\\
6,8,5,5\\
7,5,7,5\\
8,5,5,6
\end{array}
\end{gathered}
\end{array}
\]

Since moduli of the forms $8n+1$ and $8n+5$ behave differently, we must treat them separately. We begin with the first.

\Article{16}
The symbol $(00)$ indicates how many different ways the equation $\alpha+1=\alpha^{\prime}$ can be satisfied, with $\alpha,\alpha^{\prime}$ denoting arbitrary numbers in $A$. For a modulus of the form $8n+1$, as understood here, $\alpha^{\prime}$ and $p-\alpha^{\prime}$ belong to the same collection. We may therefore say more elegantly that $(00)$ expresses the number of different ways of satisfying the equation $1+\alpha+\alpha^{\prime}=p$. Clearly the congruence $1+\alpha+\alpha^{\prime}\equiv0\ (\mathrm{mod.}\ p$ can also take the place of this equation.

Likewise,
\begin{center}
\begin{minipage}{\linewidth}
$(01)$ indicates the number of solutions of the congruence $1+\alpha+\beta\equiv0\ (\mathrm{mod.}\ p)$\par
$(02)$ the number of solutions of the congruence $1+\alpha+\gamma\equiv0$\par
$(03)$ the number of solutions of the congruence $1+\alpha+\delta\equiv0$\par
$(11)$ the number of solutions of the congruence $1+\beta+\beta^{\prime}\equiv0$, etc.
\end{minipage}
\end{center}
where $\beta$ and $\beta^{\prime}$ denote arbitrary numbers in $B$, $\gamma$ numbers in $C$, and $\delta$ numbers in $D$. We immediately obtain the following six equations:
\[
\begin{gathered}
(01)=(10),\quad(02)=(20),\quad(03)=(30),\\
(12)=(21),\quad(13)=(31),\quad(23)=(32)
\end{gathered}
\]

From any given solution of the congruence $1+\alpha+\beta\equiv0$ we obtain a solution of $1+\delta+\delta^{\prime}\equiv0$ by taking for $\delta$ the number between $1\dotsfour p-1$\space%
\SourceLeaf{90}%
that satisfies $\beta\delta\equiv1$ (which clearly belongs to $D$), and for $\delta^{\prime}$ the least positive residue of the product $\alpha\delta$ (which likewise belongs to $D$). The reverse passage from a given solution of $1+\delta+\delta^{\prime}\equiv0$ to a solution of $1+\alpha+\beta\equiv0$ is equally clear: choose $\beta$ so that $\beta\delta\equiv1$, and at the same time put $\alpha\equiv\beta\delta^{\prime}$. Thus the two congruences have the same number of solutions, or $(01)=(33)$.

Similarly, from the congruence $1+\alpha+\gamma\equiv0$ we derive $\gamma^{\prime}+\gamma^{\prime\prime}+1\equiv0$ by choosing $\gamma^{\prime}$ in $C$ so that $\gamma\gamma^{\prime}\equiv1$, and $\gamma^{\prime\prime}$ in the same collection congruent to the product $\alpha\gamma^{\prime}$. It follows easily that these two congruences admit the same number of solutions, or $(02)=(22)$.

Likewise, from $1+\alpha+\delta\equiv0$ we derive $\beta+\beta^{\prime}+1\equiv0$ by choosing $\beta,\beta^{\prime}$ so that $\beta\delta\equiv1$, $\beta\alpha\equiv\beta^{\prime}$, giving $(03)=(11)$.

Finally, from $1+\beta+\gamma\equiv0$ we similarly derive both $\delta+1+\beta^{\prime}\equiv0$ and $\gamma^{\prime}+\delta^{\prime}+1\equiv0$, and conclude that $(12)=(13)=(23)$.

We have thus obtained eleven equations among our sixteen unknowns, reducing them to five. The scheme $S$ can therefore be written as
\[
\begin{array}{llll}
h,&i,&k,&l\\
i,&l,&m,&m\\
k,&m,&k,&m\\
l,&m,&m,&i
\end{array}
\]

Three further equations of condition can easily be added. Every number in $A$, except the last, $p-1$, must be followed by a number in one of the collections $A,B,C$ or $D$. Thus
\[
(00)+(01)+(02)+(03)=2n-1
\]
and likewise
\[
\begin{aligned}
(10)+(11)+(12)+(13)&=2n\\
(20)+(21)+(22)+(23)&=2n\\
(30)+(31)+(32)+(33)&=2n
\end{aligned}
\]
In the notation just introduced, the first three equations give
\[
\begin{aligned}
h+i+k+l&=2n-1\\
i+l+2m&=2n\\
k+m&=n
\end{aligned}
\]

\SourceLeaf{91}%
The fourth is identical to the second. These equations allow us to eliminate three unknowns, so that all sixteen have now been reduced to two.

\Article{17}
To determine them completely, it will be useful to investigate the number of solutions of the congruence
\[
1+\alpha+\varbeta+\gamma\equiv0\ (\mathrm{mod.}\ p)
\]
where $\alpha,\varbeta,\gamma$ denote arbitrary numbers in $A,B,C$. Clearly $\alpha=p-1$ is inadmissible, since $\varbeta+\gamma\equiv0$ cannot hold. Substituting the remaining values for $\alpha$ in turn gives $h,i,k,l$ values of $1+\alpha$ belonging to $A,B,C,D$, respectively. For each \emph{given} value of $1+\alpha$ belonging to $A$, say $1+\alpha=\alpha^{0}$, the congruence $\alpha^{0}+\varbeta+\gamma\equiv0$ admits as many solutions as $1+\varbeta^{\prime}+\gamma^{\prime}\equiv0$ (put $\varbeta\equiv\alpha^{0}\varbeta^{\prime}$, $\gamma\equiv\alpha^{0}\gamma^{\prime}$), that is, $(12)=m$ solutions. Likewise, for each given value of $1+\alpha$ belonging to $B$, say $1+\alpha=\varbeta^{0}$, the congruence $\varbeta^{0}+\varbeta+\gamma\equiv0$ has as many solutions as $1+\alpha^{\prime}+\varbeta^{\prime}\equiv0$ (put $\varbeta\equiv\varbeta^{0}\alpha^{\prime}$, $\gamma\equiv\varbeta^{0}\varbeta^{\prime}$), that is, $(01)=i$ solutions. Similarly, for each given value of $1+\alpha$ belonging to $C$, say $1+\alpha=\gamma^{0}$, the congruence $\gamma^{0}+\varbeta+\gamma\equiv0$ can be solved in as many different ways as $1+\delta+\alpha^{\prime}\equiv0$ (put $\varbeta\equiv\gamma^{0}\delta$, $\gamma\equiv\gamma^{0}\alpha^{\prime}$), so the number of solutions is $(03)=l$. Finally, for each given value of $1+\alpha$ belonging to $D$, say $1+\alpha=\delta^{0}$, the congruence $\delta^{0}+\varbeta+\gamma\equiv0$ has as many solutions as $1+\gamma^{\prime}+\delta^{\prime}\equiv0$ (put $\varbeta\equiv\delta^{0}\gamma^{\prime}$, $\gamma\equiv\delta^{0}\delta^{\prime}$), that is, $(23)=m$ solutions. Adding all these counts, the congruence $1+\alpha+\varbeta+\gamma\equiv0$ clearly admits
\[
hm+ii+kl+lm
\]
different solutions.

In exactly the same way we find that, on substituting for $\beta$ the numbers in $B$ in turn, the sum $1+\beta$ takes respectively $(10),(11),(12),(13)$, or $i,l,m,m$, values belonging to $A,B,C,D$. For each \emph{given} value of $1+\beta$ belonging to these collections, the congruence $1+\beta+\alpha+\gamma\equiv0$ admits respectively $(02),(31),(20),(13)$, or $k,m,k,m$, different solutions. The total number of solutions is therefore
\SourceLeaf{92}%
\[
=ik+lm+km+mm
\]
We obtain the same value by basing the calculation on the values of the sum $1+\gamma$.

\Article{18}
These two expressions for the same count give the equation
\[
0=hm+ii+kl-ik-km-mm
\]
and hence, eliminating $h$ by means of $h=2m-k-1$,
\[
0=(k-m)^2+ii+kl-ik-kk-m
\]
The last two equations of Article 16 give $k=\frac12(l+i)$. Substituting this value turns $ii+kl-ik-kk$ into $\frac14(l-i)^2$, so the preceding equation, multiplied by $4$, becomes
\[
0=4(k-m)^2+(l-i)^2-4m
\]
Since $4m=2(k+m)-2(k-m)=2n-2(k-m)$, it follows that
\[
2n=4(k-m)^2+2(k-m)+(l-i)^2
\]
or
\[
8n+1=(4(k-m)+1)^2+4(l-i)^2
\]
Thus, putting
\[
4(k-m)+1=a,\quad2l-2i=b
\]
we have
\[
p=aa+bb
\]

It is known that $p$ can be decomposed into two squares in exactly one way, with the odd square taken as $aa$ and the even square as $bb$, so $aa,bb$ are completely determined numbers. But $a$ itself is also completely determined: the square root must be taken positive or negative according as the positive root has the form $4M+1$ or $4M+3$. We shall shortly discuss how to determine the sign of $b$.

Combining these new equations with the last three equations of Article 16 completely determines the five numbers $h,i,k,l,m$ in terms of $a,b$ and $n$, as follows:
\SourceLeaf{93}%
\[
\begin{aligned}
8h&=4n-3a-5\\
8i&=4n+a-2b-1\\
8k&=4n+a-1\\
8l&=4n+a+2b-1\\
8m&=4n-a+1
\end{aligned}
\]

If, in place of $n$, we prefer to use the modulus $p$, the scheme $S$, with every entry multiplied by $16$ to avoid fractions, is
\[
\begin{array}{l|l|l|l}
p-6a-11&p+2a-4b-3&p+2a-3&p+2a+4b-3\\
p+2a-4b-3&p+2a+4b-3&p-2a+1&p-2a+1\\
p+2a-3&p-2a+1&p+2a-3&p-2a+1\\
p+2a+4b-3&p-2a+1&p-2a+1&p+2a-4b-3
\end{array}
\]

\Article{19}
It remains to show how to choose the sign of $b$. In Article 10 we pointed out that the distinction between $B$ and $D$, which is not intrinsic, depends on the choice of $f$, for which either root of $xx\equiv-1$ must be taken, and that the two collections are interchanged when one root is replaced by the other. Inspection of the scheme just given shows that a similar interchange accompanies a change in the sign of $b$. We can therefore foresee that there must be a connection between the sign of $b$ and $f$. To find it, we first observe that, if $\mu$ denotes a nonnegative integer and $z$ takes all the values $1,2,3\dotsfour p-1$, then modulo $p$ we have either $\Sigma z^\mu\equiv0$ or $\Sigma z^\mu\equiv-1$, according as $\mu$ is not divisible by $p-1$ or is divisible by it. The latter part of the theorem follows from the fact that for a value of $\mu$ divisible by $p-1$, $z^\mu\equiv1$. We prove the former part as follows. Let $g$ denote a primitive root. All the values of $z$ coincide with the least residues of all $g^y$ when $y$ takes all the values $0,1,2,3\dotsfour p-2$, and hence $\Sigma z^\mu\equiv\Sigma g^{\mu\pdot y}$. Now
\[
\begin{gathered}
\Sigma g^{\mu y}=\frac{g^{\mu(p-1)}-1}{g^\mu-1},\quad\text{and hence}\\
(g^\mu-1)\Sigma z^\mu\equiv g^{\mu(p-1)}-1\equiv0
\end{gathered}
\]
For a value of $\mu$ not divisible by $p-1$, $g^\mu$ cannot be congruent to $1$, or equivalently $g^\mu-1$ cannot be divisible by $p$. Hence $\Sigma z^\mu\equiv0$. Q. E. D.

\newpage\SourceLeaf{94}%
Now expand the power $(z^4+1)^{\frac14(p-1)}$ by the binomial theorem. The preceding lemma gives
\[
\Sigma(z^4+1)^{\frac14(p-1)}\equiv-2\ (\mathrm{mod.}\ p)
\]
The least residues of all $z^4$ give all the numbers in $A$, each occurring four times. Among the least residues of $z^4+1$ we therefore have
\[
\begin{array}{rl}
4(00)&\text{to }A\\
4(01)&\text{to }B\\
4(02)&\text{to }C\\
4(03)&\text{to }D
\end{array}
\]
belonging to those classes, and four are $=0$ (namely, when $z^4\equiv p-1$). Using the criteria for the collections $A,B,C,D$, we obtain
\[
\begin{aligned}
\Sigma(z^4+1)^{\frac14(p-1)}\equiv{}&4(00)+4f(01)\\
&-4(02)-4f(03)
\end{aligned}
\]
and hence
\[
-2\equiv4(00)+4f(01)-4(02)-4f(03)
\]
or, substituting for $(00),(01)$, etc., the values found in the preceding article,
\[
-2\equiv-2a-2-2bf
\]
We therefore conclude that we must always have $a+bf\equiv0$, or, multiplying by $f$,
\[
b\equiv af
\]
This congruence determines the sign of $b$ when $f$ has already been chosen, or determines $f$ when the sign of $b$ is prescribed in some other way.

\clearpage
\Article{20}
Having completely solved our problem for moduli of the form $8n+1$, we turn to the other case, where $p$ has the form $8n+5$. We can treat it more briefly, since all the arguments differ little from the preceding ones.

Since, for such a modulus, $-1$ belongs to class $C$, the numbers in the collections $A,B,C,D$ have their complements to the sum $p$ in the classes $C,D,A,B$, respectively. It follows readily that

\SourceLeaf{95}%
\begin{center}
\begin{tabular}{c|l}
symbol&\shortstack{denotes the number of\\solutions of the congruence}\\\hline
$(00)$&$1+\alpha+\gamma\equiv0$\\
$(01)$&$1+\alpha+\delta\equiv0$\\
$(02)$&$1+\alpha+\alpha^{\prime}\equiv0$\\
$(03)$&$1+\alpha+\beta\equiv0$\\
$(10)$&$1+\beta+\gamma\equiv0$\\
$(11)$&$1+\beta+\delta\equiv0$\\
$(12)$&$1+\beta+\alpha\equiv0$\\
$(13)$&$1+\beta+\beta^{\prime}\equiv0$\\
$(20)$&$1+\gamma+\gamma^{\prime}\equiv0$\\
$(21)$&$1+\gamma+\delta\equiv0$\\
$(22)$&$1+\gamma+\alpha\equiv0$\\
$(23)$&$1+\gamma+\beta\equiv0$\\
$(30)$&$1+\delta+\gamma\equiv0$\\
$(31)$&$1+\delta+\delta^{\prime}\equiv0$\\
$(32)$&$1+\delta+\alpha\equiv0$\\
$(33)$&$1+\delta+\beta\equiv0$
\end{tabular}
\end{center}
from which we immediately obtain six equations:
\[
\begin{gathered}
(00)=(22),\quad(01)=(32),\quad(03)=(12),\\
(10)=(23),\quad(11)=(33),\quad(21)=(30)
\end{gathered}
\]

Multiplying the congruence $1+\alpha+\gamma\equiv0$ by a number $\gamma^{\prime}$ from the collection $C$, chosen so that $\gamma\gamma^{\prime}\equiv1$, and taking for $\gamma^{\prime\prime}$ the least residue of the product $\alpha\gamma^{\prime}$, which must evidently also belong to the collection $C$, gives $\gamma^{\prime}+\gamma^{\prime\prime}+1\equiv0$, from which we conclude that $(00)=(20)$.

In exactly the same way we obtain the equations $(01)=(13)$, $(03)=(31)$, $(10)=(11)=(21)$.

With these eleven equations we can reduce our sixteen unknowns to five and write the scheme $S$ as follows:
\[
\begin{array}{llll}
h,&i,&k,&l\\
m,&m,&l,&i\\
h,&m,&h,&m\\
m,&l,&i,&m
\end{array}
\]

\SourceLeaf{96}%
We also have the equations
\[
\begin{aligned}
(00)+(01)+(02)+(03)&=2n+1\\
(10)+(11)+(12)+(13)&=2n+1\\
(20)+(21)+(22)+(23)&=2n\\
(30)+(31)+(32)+(33)&=2n+1
\end{aligned}
\]
or, using the notation just introduced, these three (I):
\[
\begin{aligned}
h+i+k+l&=2n+1\\
2m+i+l&=2n+1\\
h+m&=n
\end{aligned}
\]
With their help we can therefore now reduce our unknowns to two.

We shall derive the remaining equations by considering the number of solutions of the congruence $1+\alpha+\beta+\gamma\equiv0$ (here too, $\alpha,\beta,\gamma$ denote unspecified numbers from the collections $A,B,C$, respectively). Consider \emph{first} that $1+\alpha$ gives $h,i,k,l$ numbers belonging to $A,B,C,D$, respectively, and that for each given value of $\alpha$ in these four cases there are $m,l,i,m$ solutions, respectively. The total number of solutions will be
\[
=hm+il+ik+lm
\]
\emph{Second}, since $1+\beta$ gives $m,m,l,i$ numbers belonging to $A,B,C,D$, and for each \emph{given} value of $\beta$ in these four cases there are $h,m,h,m$ solutions, the total number of solutions will be
\[
=hm+mm+hl+im
\]
From this we derive the equation
\[
0=mm+hl+im-il-ik-lm
\]
which, using the equation $k=2m-h$ obtained from (I), becomes
\[
0=mm+hl+hi-il-im-lm
\]
Now from equations I we also have $l+i=1+2h$, and hence
\[
\begin{aligned}
2i&=1+2h+(i-l)\\
2l&=1+2h-(i-l)
\end{aligned}
\]

\SourceLeaf{97}%
Substituting these values into the preceding equation gives
\[
0=4mm-4m-1-8hm+4hh+(i-l)^2
\]
If, finally, we replace $4m$ here with $2(h+m)-2(h-m)$, or, by the last equation in I, with $2n-2(h-m)$, we obtain
\[
0=4(h-m)^2-2n+2(h-m)-1+(i-l)^2
\]
and hence
\[
8n+5=(4(h-m)+1)^2+4(i-l)^2
\]
Thus, putting
\[
4(h-m)+1=a,\quad2i-2l=b
\]
gives
\[
p=aa+bb
\]

Since here too $p$ can be split in only one way into two squares, one even and the other odd, $aa$ and $bb$ will be completely determined numbers: evidently $aa$ must be set equal to the odd square and $bb$ to the even one. Moreover, the \emph{sign} of $a$ must be chosen so that $a\equiv1\ (\mathrm{mod.}\ 4)$, and the sign of $b$ so that $b\equiv af\ (\mathrm{mod.}\ p)$, as is readily proved by arguments entirely similar to those used in the preceding article.

With these preliminaries, the five numbers $h,i,k,l,m$ are determined in terms of $a,b$ and $n$ as follows:
\[
\begin{aligned}
8h&=4n+a-1\\
8i&=4n+a+2b+3\\
8k&=4n-3a+3\\
8l&=4n+a-2b+3\\
8m&=4n-a+1
\end{aligned}
\]
Or, if we prefer expressions in terms of $p$, the terms of the scheme $S$, multiplied by $16$, will be as follows:
\[
\begin{array}{l|l|l|l}
p+2a-7&p+2a+4b+1&p-2a+1&p+2a-4b+1\\
p-2a-3&p-2a-3&p+2a-4b+1&p+2a+4b+1\\
p+2a-7&p-2a-3&p+2a-7&p-2a-3\\
p-2a-3&p+2a-4b+1&p+2a+4b+1&p-2a-3
\end{array}
\]

\clearpage
\SourceLeaf{98}%
\Article{21}
Having solved our problem, we return to the main investigation, now undertaking the complete determination of the collection to which the number $2$ belongs.

I. Whenever $p$ has the form $8n+1$, we already know that the number $2$ lies either in the collection $A$ or in the collection $C$. In the former case we readily see that the numbers $\frac12(p-1)$, $\frac12(p+1)$ also belong to $A$, and in the latter to $C$. Now consider that, if $\alpha$ and $\alpha+1$ are consecutive numbers in the collection $A$, then $p-\alpha-1$, $p-\alpha$ are also such numbers; or, equivalently, numbers in the collection $A$ that are followed by a number in the same collection are always paired ($\alpha$ and $p-1-\alpha$). Their number, $(00)$, will therefore always be even, unless one is paired with itself, that is, unless $\frac12(p-1)$ belongs to $A$, in which case their number will be odd. From this we conclude that $(00)$ is odd whenever $2$ belongs to the collection $A$, and even whenever $2$ belongs to $C$. But we have
\[
16(00)=aa+bb-6a-11
\]
or, putting $a=4q+1$, $b=4r$ (see Article 14),
\[
(00)=qq-q+rr-1
\]
Since $qq-q$ is evidently always even, $(00)$ will be odd or even according as $r$ is even or odd. Thus $2$ will belong to $A$ or to $C$ according as $b$ has the form $8m$ or the form $8m+4$. This is precisely the theorem found by inductive investigation in Article 14.

II. We can treat the other case, where $p$ has the form $8n+5$, just as completely. Here the number $2$ belongs either to $B$ or to $D$. We readily see that in the former case $\frac12(p-1)$ belongs to $B$ and $\frac12(p+1)$ to $D$, whereas in the latter $\frac12(p-1)$ belongs to $D$ and $\frac12(p+1)$ to $B$. Now consider that, if $\beta$ is a number from $B$ followed by a number from $D$, then $p-\beta-1$ will also be a number from $B$ and $p-\beta$ from $D$; that is, numbers with this property always occur in pairs. Their number, $(13)$, will therefore be even, except when one of them is paired with itself, that is, when $\frac12(p-1)$ belongs to $B$ and $\frac12(p+1)$ to $D$; in this case $(13)$ will be odd. From this we conclude that $(13)$ is even whenever $2$ belongs to $D$, and odd whenever $2$ belongs to $B$. But we have
\[
16(13)=aa+bb+2a+4b+1
\]

\SourceLeaf{99}%
or, putting $a=4q+1$, $b=4r+2$,
\[
(13)=qq+q+rr+2r+1
\]
Thus $(13)$ will be odd whenever $r$ is even; conversely, $(13)$ will be even whenever $r$ is odd. From this we conclude that $2$ belongs to $B$ whenever $b$ has the form $8m+2$, and to $D$ whenever $b$ has the form $8m+6$.

The result of these investigations can be stated as follows:

\emph{The number $2$ belongs to the collection $A,B,C$ or $D$ according as the number $\frac12b$ has the form $4m$, $4m+1$, $4m+2$ or $4m+3$.}

\Article{22}
In the \emph{Disquisitiones Arithmeticae} we explained the general theory of circle division and of the solution of the equation $x^p-1=0$. Among other things, we showed that, if $\mu$ is a divisor of the number $p-1$, the function $\frac{x^p-1}{x-1}$ can be split into $\mu$ factors of degree $\frac{p-1}{\mu}$ with the help of an auxiliary equation of degree $\mu$. Besides the general theory of this factorization, we separately considered the special cases where $\mu=2$ or $\mu=3$ in Articles 356--358 of that work, and showed how to give the auxiliary equation a priori, that is, without working out the scheme of least residues of the powers of a primitive root for the modulus $p$. Even without our pointing it out, attentive readers will readily see the very close connection between the next case of that theory, namely $\mu=4$, and the investigations developed here in Articles 15--20, with whose help that case too can be treated completely without difficulty. But we reserve this treatment for another occasion, and accordingly have preferred to carry out the investigation in this paper in a purely arithmetical form, without bringing in the theory of the equation $x^p-1=0$ at all. Instead, as a finishing touch, we shall add some further new, purely arithmetical theorems very closely connected with the subject treated so far.

\clearpage
\Article{23}
If the power $(x^4+1)^{\frac12(p-1)}$ is expanded by the binomial theorem, there will be three terms in which the exponent of $x$ is divisible by $p-1$, namely
\[
x^{2(p-1)},\quad Px^{p-1}\quad\text{and }1
\]
\SourceLeaf{100}%
where $P$ denotes the middle coefficient
\[
\frac{\frac12(p-1)\pdot\frac12(p-3)\pdot\frac12(p-5)\dotsfive\frac14(p+3)}{1\pdot2\pdot3\dotsfive\frac14(p-1)}
\]
Thus, substituting for $x$ the numbers $1,2,3\dotsfour p-1$ in turn, we obtain by the lemma in Article 19
\[
\Sigma(x^4+1)^{\frac12(p-1)}\equiv-2-P
\]
But, considering what we explained in Article 19, and also that the numbers in the collections $A,B,C,D$, raised to the power with exponent $\frac12(p-1)$, are congruent modulo $p$ to the numbers $+1,-1,+1,-1$, respectively, we readily see that
\[
\Sigma(x^4+1)^{\frac12(p-1)}\equiv4(00)-4(01)+4(02)-4(03)
\]
and hence, by the schemes given at the ends of Articles 18, 20,
\[
\Sigma(x^4+1)^{\frac12(p-1)}\equiv-2a-2
\]
Comparing these two values gives a particularly elegant theorem: we have
\[
P\equiv2a\ (\mathrm{mod.}\ p)
\]

Denoting the four products
\[
\begin{array}{l}
1\pdot2\pdot3\mathpunct{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\frac14(p-1)\\
\frac14(p+3)\pdot\frac14(p+7)\pdot\frac14(p+11)\dotsfive\frac12(p-1)\\
\frac12(p+1)\pdot\frac12(p+3)\pdot\frac12(p+5)\dotsfive\frac34(p-1)\\
\frac14(3p+1)\pdot\frac14(3p+5)\pdot\frac14(3p+9)\dotsfive(p-1)
\end{array}
\]
by $q,r,s,t$, respectively, we can write the preceding theorem as
\[
2a\equiv\frac rq\ (\mathrm{mod.}\ p)
\]

\Needspace{18\baselineskip}
Since each factor of $q$ has its complement to $p$ in $t$, we have $q\equiv t\ (\mathrm{mod.}\ p)$ whenever the number of factors is even, that is, whenever $p$ has the form $8m+1$, and $q\equiv-t$ whenever the number of factors is odd, or $p$ has the form $8m+5$. Likewise, in the former case $r\equiv s$, and in the latter $r\equiv-s$. In both cases $qr\equiv st$, and since we know that $qrst\equiv-1$, we have $qqrr\equiv-1$,
\SourceLeaf{101}%
and hence $qr\equiv\pm f\ (\mathrm{mod.}\ p)$. Combining this congruence with the theorem just found gives $rr\equiv\pm2af$, and thus, by Articles \mbox{19, 20},
\[
2b\equiv\pm rr\ (\mathrm{mod.}\ p)\text{*)}
\]
\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotetext{and $\{(a\mp b)q\}^2\equiv a\equiv\left(\frac{r-qrr}{2}\right)^2$}\endgroup

It is very remarkable that the splitting of the number $p$ into two squares can be found by entirely direct operations: the root of the odd square will be the least absolute residue of $\frac r{2q}$, and the root of the even square the least absolute residue of $\frac12rr$ modulo $p$. The expression $\frac r{2q}$, whose value for $p=5$ is $=1$, can also be written as follows for larger values of $p$:
\[
\frac{6\pdot10\pdot14\pdot18\dotsfive(p-3)}{2\pdot3\pdot4\pdot5\dotsfive\frac14(p-1)}
\]

But since we also know the sign with which this formula gives the root of the odd square, namely the sign that always makes it of the form $4m+1$, it deserves particular attention that a similar general criterion for the sign of the root of the even square has not yet been found. If anyone finds such a criterion and communicates it to us, we shall be very grateful. Meanwhile, it seemed appropriate to include here the values of the numbers $a,b,f$ obtained, for values of $p$ below $200$, from the least residues of the expressions $\frac r{2q}$, $\frac12rr$, $qr$.

\SourceLeaf{102}%
\[
\begin{array}{r|r|r|r}
p&a&b&f\\\hline
5&+1&+2&2\\
13&-3&-2&5\\
17&+1&-4&13\\
29&+5&+2&12\\
37&+1&-6&31\\
41&+5&+4&9\\
53&-7&-2&23\\
61&+5&-6&11\\
73&-3&-8&27\\
89&+5&-8&34\\
97&+9&+4&22\\
101&+1&-10&91\\
109&-3&+10&33\\
113&-7&+8&15\\
137&-11&+4&37\\
149&-7&-10&44\\
157&-11&-6&129\\
173&+13&+2&80\\
181&+9&+10&162\\
193&-7&+12&81\\
197&+1&-14&183
\end{array}
\]
\BookRule{.28\linewidth}

\clearpage
\SourceLeaf{103}%
\thispagestyle{empty}
\pdfbookmark[0]{Theory of Biquadratic Residues: Second Paper}{en-paper-five-title}\hypertarget{en-paper-five-title}{}\zlabel{en-paper-five-title}
\begin{center}
\vspace*{.55in}{\large THEORY\par}
\bigskip{\Large OF BIQUADRATIC RESIDUES\par}
\vspace{.4in}{\large SECOND PAPER\par}
\vspace{.6in}BY\par
\bigskip{\large CARL FRIEDRICH GAUSS\par}
\vspace{.35in}{\small PRESENTED TO THE ROYAL SOCIETY ON APRIL 15, 1831.\par}
\vspace{.55in}\rule{.9\linewidth}{.3pt}\par
\smallskip{\small Commentationes societatis regiae scientiarum Gottingensis recentiores. Vol. \textsc{vii}.\par}
{\small Göttingen \textsc{mdcccxxxii}.\par}
\smallskip\rule{.9\linewidth}{.3pt}
\end{center}

\clearpage
\SourceLeaf{105}%

\GaussNewcommand{\BookRunningTitle}{Theory of Biquadratic Residues}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Article #1}{en-paper-five-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\begin{center}
\textbf{THEORY OF BIQUADRATIC RESIDUES.}\par
\bigskip SECOND PAPER.
\end{center}
\BookRule{.16\linewidth}
\Article{24}
In the first paper we completely dealt with everything required for the biquadratic classification of the number $+2$. Namely, we think of all numbers not divisible by the modulus $p$ (assumed to be a prime number of the form $4n+1$) as distributed among four collections $A,B,C,D$, according as each, raised to the power with exponent $\frac14(p-1)$, becomes congruent modulo $p$ to $+1$, $+f$, $-1$, $-f$, with $f$ denoting either root of the congruence $ff\equiv-1\ (\mathrm{mod.}\ p)$. We found that the decision as to which collection the number $+2$ belongs to depends on splitting the number $p$ into two squares: if we put $p=aa+bb$, with $aa$ denoting the odd square and $bb$ the even one, and further assume that the \emph{signs} of $a,b$ are chosen so that $a\equiv1\ (\mathrm{mod.}\ 4)$, $b\equiv af\ (\mathrm{mod.}\ p)$, then the number $+2$ must belong to the collection $A,B,C,D$ according as $\frac12b$ has the form $4n$, $4n+1$, $4n+2$, $4n+3$, respectively.

A rule for classifying the number $-2$ also follows immediately. Since $-1$ belongs to class $A$ when $\frac12b$ is even, and to class $C$ when it is odd, the theorem in Article 7 shows that the number $-2$ belongs to class $A,B,C,D$ according as $\frac12b$ has the form $4n$, $4n+3$, $4n+2$, $4n+1$, respectively.

These theorems can also be expressed as follows:

\SourceLeaf{106}%
\begin{center}
\begin{tabular}{c|c|c}
Belongs&$+2$&$-2$\\\hline
to the collection&\multicolumn{2}{c}{if $b$, modulo $8$, is congruent to}\\\hline
$A$&$0$&$0$\\
$B$&$2a$&$6a$\\
$C$&$4a$&$4a$\\
$D$&$6a$&$2a$
\end{tabular}
\end{center}

We readily see that, stated in this way, the theorems no longer depend on the condition $a\equiv1\ (\mathrm{mod.}\ 4)$, but still hold if $a\equiv3\ (\mathrm{mod.}\ 4)$, provided that the other condition, $af\equiv b\ (\mathrm{mod.}\ p)$, is maintained.

It is equally easy to see that the content of these theorems can be elegantly condensed into a single formula, namely:
\begin{quote}\itshape if $a$ and $b$ are taken positive, we always have\end{quote}
\[
b^{\frac12ab}\equiv a^{\frac12ab}\,2^{\frac14(p-1)}\ (\mathrm{mod.}\ p)
\]

\Article{25}
Let us now see how far inductive investigation points towards the classification of the number $3$. The table in Article 11, continued further (always taking the least primitive root), shows that $+3$ belongs
\begin{center}to the collection\end{center}
\[
\begin{array}{r|r|r||r|r|r||r|r|r||r|r|r}
\multicolumn{3}{c||}{A\ \text{for}}&\multicolumn{3}{c||}{B\ \text{for}}&\multicolumn{3}{c||}{C\ \text{for}}&\multicolumn{3}{c}{D\ \text{for}}\\
p&a&b&p&a&b&p&a&b&p&a&b\\
13&-3&+2&17&+1&-4&37&+1&-6&5&+1&+2\\
109&-3&+10&29&+5&+2&61&+5&-6&41&+5&-4\\
181&+9&+10&53&-7&+2&73&-3&-8&149&-7&+10\\
193&-7&-12&89&+5&-8&97&+9&+4&173&+13&+2\\
229&-15&+2&101&+1&+10&157&-11&-6&&&\\
277&+9&+14&113&-7&-8&241&-15&-4&&&\\
&&&137&-11&-4&&&&&&\\
&&&197&+1&-14&&&&&&\\
&&&233&+13&+8&&&&&&\\
&&&257&+1&-16&&&&&&\\
&&&269&+13&+10&&&&&&\\
&&&281&+5&+16&&&&&&\\
&&&293&+17&+2&&&&&&
\end{array}
\]

\SourceLeaf{107}%
At least at first sight, we see no simple connection between the values of the numbers $a,b$ to which the same collection corresponds. But, considering that a similar decision in the theory of quadratic residues is made by a simpler rule for the number $-3$ than for the number $+3$, we may hope for equally favourable success in the theory of biquadratic residues. We find that $-3$ belongs to the collection
\[
\begin{array}{r|r|r||r|r|r||r|r|r||r|r|r}
\multicolumn{3}{c||}{A\ \text{for}}&\multicolumn{3}{c||}{B\ \text{for}}&\multicolumn{3}{c||}{C\ \text{for}}&\multicolumn{3}{c}{D\ \text{for}}\\
p&a&b&p&a&b&p&a&b&p&a&b\\
37&+1&-6&5&+1&+2&13&-3&+2&29&+5&+2\\
61&+5&-6&17&+1&-4&73&-3&-8&41&+5&-4\\
157&-11&-6&89&+5&-8&97&+9&+4&53&-7&+2\\
193&-7&-12&113&-7&-8&109&-3&+10&101&+1&+10\\
&&&137&-11&-4&181&+9&+10&197&+1&-14\\
&&&149&-7&+10&229&-15&+2&269&+13&+10\\
&&&173&+13&+2&241&-15&-4&293&+17&+2\\
&&&233&+13&+8&277&+9&+14&&&\\
&&&257&+1&-16&&&&&&\\
&&&281&+5&+16&&&&&&
\end{array}
\]
where the law suggested by inductive investigation presents itself at once. Namely, $-3$ belongs to the collection
\[
\begin{array}{ll}
A,&\text{whenever }b\text{ is divisible by }3\text{, equivalently }b\equiv0\ (\mathrm{mod.}\ 3)\\
B,&\text{whenever }a+b\text{ is divisible by }3\text{, equivalently }b\equiv2a\ (\mathrm{mod.}\ 3)\\
C,&\text{whenever }a\text{ is divisible by }3\text{, equivalently }a\equiv0\ (\mathrm{mod.}\ 3)\\
D,&\text{whenever }a-b\text{ is divisible by }3\text{, equivalently }b\equiv a\ (\mathrm{mod.}\ 3)
\end{array}
\]

\Article{26}
We find that the number $+5$ is to be assigned to the collection
\[
\begin{array}{ll}
A\text{ for }p=&101,\ 109,\ 149,\ 181,\ 269\\
B\text{ for }p=&13,\ 17,\ 73,\ 97,\ 157,\ 193,\ 197,\ 233,\ 277,\ 293\\
C\text{ for }p=&29,\ 41,\ 61,\ 89,\ 229,\ 241,\ 281\\
D\text{ for }p=&37,\ 53,\ 113,\ 137,\ 173,\ 257
\end{array}
\]
Considering the values of the numbers $a,b$ corresponding to each $p$, we find the law here as readily as for the classification of the number $-3$. Namely, we arrive at the collection

\SourceLeaf{108}%
\[
\begin{array}{ll}
A,&\text{whenever }b\equiv0\ (\mathrm{mod.}\ 5)\\
B,&\text{whenever }b\equiv a\\
C,&\text{whenever }a\equiv0\\
D,&\text{whenever }b\equiv4a
\end{array}
\]

These rules evidently cover all cases, since for $b\equiv2a$ or $b\equiv3a\ (\mathrm{mod.}\ 5)$ we would have $aa+bb\equiv0$, Q. E. A., since by hypothesis $p$ is a prime number different from $5$.

\Article{27}
Likewise, inductive investigation applied to the numbers $-7$, $-11$, $+13$, $+17$, $-19$, $-23$ and carried far enough points to the following rules:
\begin{center}For the number $-7$\end{center}
\[
\begin{array}{c|l}
A&a\equiv0,\quad\text{or }b\equiv0\ (\mathrm{mod.}\ 7)\\
B&b\equiv4a,\ \text{or }b\equiv5a\\
C&b\equiv a,\quad\text{or }b\equiv6a\\
D&b\equiv2a,\ \text{or }b\equiv3a
\end{array}
\]

\begin{center}For the number $-11$.\end{center}
\[
\begin{array}{c|l}
A&b\equiv0,\ 5a,\ \text{or }6a\ (\mathrm{mod.}\ 11)\\
B&b\equiv a,\ 3a\text{ or }4a\\
C&a\equiv0,\ \text{or }b\equiv2a\text{ or }9a\\
D&b\equiv7a,\ 8a\text{ or }10a
\end{array}
\]

\begin{center}For the number $+13$.\end{center}
\[
\begin{array}{c|l}
A&b\equiv0,\ 4a,\ 9a\ (\mathrm{mod.}\ 13)\\
B&b\equiv6a,\ 11a,\ 12a\\
C&a\equiv0;\ b\equiv3a,\ 10a\\
D&b\equiv a,\ 2a,\ 7a
\end{array}
\]

\begin{center}For the number $+17$.\end{center}
\[
\begin{array}{c|l}
A&a\equiv0;\ b\equiv0,\ a,\ 16a\ (\mathrm{mod.}\ 17)\\
B&b\equiv2a,\ 6a,\ 8a,\ 14a\\
C&b\equiv5a,\ 7a,\ 10a,\ 12a\\
D&b\equiv3a,\ 9a,\ 11a,\ 15a
\end{array}
\]

\SourceLeaf{109}%
\begin{center}For the number $-19$.\end{center}
\[
\begin{array}{c|l}
A&b\equiv0,\ 2a,\ 5a,\ 14a,\ 17a\ (\mathrm{mod.}\ 19)\\
B&b\equiv3a,\ 7a,\ 11a,\ 13a,\ 18a\\
C&a\equiv0;\ b\equiv4a,\ 9a,\ 10a,\ 15a\\
D&b\equiv a,\ 6a,\ 8a,\ 12a,\ 16a
\end{array}
\]

\begin{center}For the number $-23$.\end{center}
\[
\begin{array}{c|l}
A&a\equiv0;\ b\equiv0,\ 7a,\ 10a,\ 13a,\ 16a\ (\mathrm{mod.}\ 23)\\
B&b\equiv2a,\ 3a,\ 4a,\ 11a,\ 15a,\ 17a\\
C&b\equiv a,\ 5a,\ 9a,\ 14a,\ 18a,\ 22a\\
D&b\equiv6a,\ 8a,\ 12a,\ 19a,\ 20a,\ 21a
\end{array}
\]

\Article{28}
The special theorems obtained in this way by inductive investigation are found to be confirmed as far as that investigation is continued, and reveal a particularly beautiful form of the criteria. But when they are compared with one another to draw general conclusions, the following observations immediately present themselves.

The criteria for deciding which collection the prime number $\pm q$ belongs to (taking the upper or lower sign according as $q$ has the form $4n+1$ or $4n+3$) depend on the forms of the numbers $a,b$ compared with one another with respect to the modulus $q$. Namely,

\Needspace{11\baselineskip}
I. Whenever $a\equiv0\ (\mathrm{mod.}\ q)$, $\pm q$ belongs to a definite collection, which is $A$ for $q=7,\ 17,\ 23$, and $C$ for $q=3,\ 11,\ 13,\ 19$. This suggests the conjecture that the former case holds generally whenever $q$ has the form $8n\pm1$, and the latter whenever $q$ has the form $8n\pm3$. Moreover, the collections $B$ and $D$ can already be excluded without inductive investigation when the value of $a$ is divisible by $q$, in which case $p\equiv bb\ (\mathrm{mod.}\ q)$, that is, $p$ is a quadratic residue of $q$; hence, by the fundamental theorem, $\pm q$ must be a quadratic residue of $p$.

II. When $a$ is not divisible by $q$, the criterion depends on the value of the expression $\frac ba\ (\mathrm{mod.}\ q)$. This expression does admit $q$ different values, namely $0,\ 1,\ 2,\ 3\dotsfour q-1$; but whenever $q$ has the form $4n+1$, the two
\SourceLeaf{110}%
values of the expression $\surd-1\ (\mathrm{mod.}\ q)$ must be excluded. They evidently cannot be values of the expression $\frac ba\ (\mathrm{mod.}\ q)$, since $p=aa+bb$ is always assumed to be a prime number different from $q$. The number of admissible values of the expression $\frac ba\ (\mathrm{mod.}\ q)$ is therefore $=q-2$ for $q\equiv1\ (\mathrm{mod.}\ 4)$, while it remains $=q$ for $q\equiv3\ (\mathrm{mod.}\ 4)$.

These values are now distributed among four classes: some, to be denoted without further specification by $\alpha$, correspond to the collection $A$; others, denoted by $\beta$, to the collection $B$; others, $\gamma$, to the collection $C$; and finally the rest, $\delta$, to the collection $D$. Thus $\pm q$ is to be assigned to the collection $A,B,C,D$ according as $b\equiv\alpha a$, $b\equiv\beta a$, $b\equiv\gamma a$, $b\equiv\delta a\ (\mathrm{mod.}\ q)$.

But the \emph{law} of this distribution seems more deeply hidden, although some general features are readily noticed. The number of values in three of the classes is found to be the same, namely $=\frac14(q-1)$ or $\frac14(q+1)$, while in one (specifically, the one corresponding to the collection with the criterion $a\equiv0$) it is smaller by one. Thus the total number of different criteria for each collection is the same, namely $=\frac14(q-1)$ or $\frac14(q+1)$. We further observe that $0$ is always found in the first class (among the $\alpha$), and that the complements of the numbers $\alpha,\beta,\gamma,\delta$ to $q$, namely $q-\alpha$, $q-\beta$, $q-\gamma$, $q-\delta$, are found in the first, fourth, third and second classes, respectively. Finally, we see that the values of the expressions $\frac1\alpha$, $\frac1\beta$, $\frac1\gamma$, $\frac1\delta\ (\mathrm{mod.}\ q)$ belong to the first, fourth, third and second classes whenever the criterion $a\equiv0$ corresponds to the collection $A$, but to the third, second, first and fourth classes, respectively, whenever the criterion $a\equiv0$ refers to the collection $C$. But this is about the limit of what can be reached by inductive investigation, unless we rather boldly presume to anticipate what will later be drawn from the genuine sources.

\Article{29}
Before going further, we should note that the criteria for prime numbers (taken positively when they have the form $4n+1$, negatively when they have the form $4n+3$) suffice to decide the question for all other numbers, provided that the theorem of Article 7 and the criteria for $-1$ and $\pm2$ are also used. Thus, for example, if criteria for the number $+3$ are wanted, the criteria given in Article 25, which concern $-3$, will also hold for $+3$ whenever $\frac12b$ is even. The collections $A,B,C,D$ must instead be exchanged with the collections $C,D,A,B$ whenever $\frac12b$ is odd, giving the following rules:

\SourceLeaf{111}%
\begin{center}$+3$ belongs\end{center}
{\small
\[
\begin{array}{c|l}
\substack{\text{to the}\\\text{collection}}&\text{if}\\
A&\begin{aligned}b\equiv0\ (\mathrm{mod.}\ 12);\\\text{or simultaneously }a\equiv0\ (\mathrm{mod.}\ 3),\ b\equiv2\ (\mathrm{mod.}\ 4)\end{aligned}\\
B&b\equiv8a\text{ or }10a\ (\mathrm{mod.}\ 12)\\
C&\begin{aligned}b\equiv6a\ (\mathrm{mod.}\ 12);\\\text{or simultaneously }a\equiv0\ (\mathrm{mod.}\ 3),\ b\equiv0\ (\mathrm{mod.}\ 4)\end{aligned}\\
D&b\equiv2a\text{ or }4a\ (\mathrm{mod.}\ 12)
\end{array}
\]
}

Likewise, the criteria for $\pm6$ are obtained by combining the criteria for $\mp2$ and $-3$; namely,
\begin{center}$+6$ belongs\end{center}
{\small
\[
\begin{array}{c|l}
\substack{\text{to the}\\\text{collection}}&\text{if}\\
A&\begin{aligned}b\equiv0,\quad2a,22a\ (\mathrm{mod.}\ 24);\\\text{or simultaneously }a\equiv0\ (\mathrm{mod.}\ 3),\ b\equiv4a\ (\mathrm{mod.}\ 8)\end{aligned}\\
B&\begin{aligned}b\equiv4a,\quad6a,\quad8a\ (\mathrm{mod.}\ 24);\\\text{or simultaneously }a\equiv0\ (\mathrm{mod.}\ 3),\ b\equiv2a\ (\mathrm{mod.}\ 8)\end{aligned}\\
C&\begin{aligned}b\equiv10a,12a,14a\ (\mathrm{mod.}\ 24);\\\text{or simultaneously }a\equiv0\ (\mathrm{mod.}\ 3),\ b\equiv0\ (\mathrm{mod.}\ 8)\end{aligned}\\
D&\begin{aligned}b\equiv16a,18a,20a\ (\mathrm{mod.}\ 24);\\\text{or simultaneously }a\equiv0\ (\mathrm{mod.}\ 3),\ b\equiv6a\ (\mathrm{mod.}\ 8)\end{aligned}
\end{array}
\]
}

\begin{center}while $-6$ belongs\end{center}
{\small
\[
\begin{array}{c|l}
\substack{\text{to the}\\\text{collection}}&\text{if}\\
A&\begin{aligned}b\equiv0,\quad10a,14a\ (\mathrm{mod.}\ 24);\\\text{or simultaneously }a\equiv0\ (\mathrm{mod.}\ 3),\ b\equiv4a\ (\mathrm{mod.}\ 8)\end{aligned}\\
B&\begin{aligned}b\equiv4a,\quad8a,18a\ (\mathrm{mod.}\ 24);\\\text{or simultaneously }a\equiv0\ (\mathrm{mod.}\ 3),\ b\equiv6a\ (\mathrm{mod.}\ 8)\end{aligned}\\
C&\begin{aligned}b\equiv2a,12a,22a\ (\mathrm{mod.}\ 24);\\\text{or simultaneously }a\equiv0\ (\mathrm{mod.}\ 3),\ b\equiv0\ (\mathrm{mod.}\ 8)\end{aligned}\\
D&\begin{aligned}b\equiv6a,16a,20a\ (\mathrm{mod.}\ 24);\\\text{or simultaneously }a\equiv0\ (\mathrm{mod.}\ 3),\ b\equiv2a\ (\mathrm{mod.}\ 8)\end{aligned}
\end{array}
\]
}

In the same way, the criteria for the number $+21$ will be assembled from the criteria for $-3$ and $-7$; the criteria for $-105$ from those for $-1$, $-3$, $+5$, $-7$, etc.

\Article{30}
Inductive investigation thus opens up a very rich harvest of particular theorems related to the theorem for the number $2$. But a common bond is lacking, rigorous proofs are lacking, since the method by which we completed the treatment of the number $2$ in the first paper admits no further application. There are indeed various methods by which proofs could be obtained for particular cases, especially those concerning the distribution of quadratic residues between the collections $A,C$. We do not dwell on them, however, since a general\ \SourceLeaf{112}%
 theory embracing \emph{all} cases must be our aim. Having begun to devote our thoughts to this matter in $1805$, we soon became convinced that the true source of the general theory must be sought in an extension of the domain of arithmetic, as we already indicated in Article 1.

While higher arithmetic, in the questions treated so far, deals only with real integers, the theorems on biquadratic residues shine in their full simplicity and genuine beauty only when the domain of arithmetic is extended to \emph{imaginary} quantities. Its objects are then, without restriction, numbers of the form $a+bi$, where $i$ denotes, as usual, the imaginary quantity $\surd-1$, and $a,b$ range without restriction over all real integers between $-\infty$ and $+\infty$. We shall call such numbers \emph{complex integers}, treating real numbers as a species contained within the complex numbers rather than as opposed to them. The present paper will set out both the elementary theory of complex numbers and the first beginnings of the theory of biquadratic residues, which we shall undertake to complete in every respect in a subsequent continuation\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{We should at least mention here in passing that the domain thus defined is particularly suited to the theory of biquadratic residues. The theory of cubic residues must similarly be built on the consideration of numbers of the form $a+bh$, where $h$ is an imaginary root of the equation $h^3-1=0$, say $h=-\frac12+\surd\frac34\pdot i$; and likewise the theory of residues of higher powers will require the introduction of other imaginary quantities.}\endgroup.

\clearpage
\Article{31}
First we introduce some names that will help us to be brief and clear.

The domain of complex numbers $a+bi$ contains
\begin{list}{}{\setlength{\leftmargin}{1.6em}\setlength{\labelwidth}{1.4em}\setlength{\labelsep}{.2em}}
\item[I.] real numbers, where $b=0$, and among these, according to the nature of $a$,
\begin{list}{}{\setlength{\leftmargin}{1.7em}\setlength{\labelwidth}{1.5em}\setlength{\labelsep}{.2em}}
\item[1)] zero,
\item[2)] positive numbers,
\item[3)] negative numbers;
\end{list}
\item[II.] imaginary numbers, where $b$ is unequal to zero. Here we distinguish in turn
\begin{list}{}{\setlength{\leftmargin}{1.7em}\setlength{\labelwidth}{1.5em}\setlength{\labelsep}{.2em}}
\item[1)] imaginary numbers without a real part, that is, where $a=0$;
\item[2)] imaginary numbers with a real part, where $b$ is nonzero and $a=0$ also does not hold.
\end{list}
\end{list}
The former may, if desired, be called pure imaginary numbers, and the latter mixed imaginary numbers.

\SourceLeaf{113}%
In this theory we use four units, $+1$, $-1$, $+i$, $-i$, which will be called simply positive, negative, positive imaginary and negative imaginary.

We shall call the three products of any complex number by $-1$, $+i$, $-i$ its \emph{companions} or \emph{numbers associated with it}. Thus, except for zero (which is associated with itself), four \emph{distinct} numbers are always associated.

By contrast, we call the number obtained from a complex number by exchanging $i$ with $-i$ its \emph{conjugate}. Among imaginary numbers, therefore, two \emph{distinct} numbers are always conjugate, while real numbers are their own conjugates, if we choose to extend the name to them.

We call the product of a complex number and its conjugate the \emph{norm} of each. The square of a real number is therefore to be taken as its norm.

In general we have eight related numbers, namely,
\[
\begin{array}{r|r}
a+bi&a-bi\\
-b+ai&-b-ai\\
-a-bi&-a+bi\\
b-ai&b+ai
\end{array}
\]
in which we see two groups of four associated numbers and four pairs of conjugates; their common norm is $aa+bb$. But the eight numbers reduce to four distinct ones whenever either $a=\pm b$, or $a,b=0$ for one of the two numbers.

\Needspace{5\baselineskip}
The following results follow immediately from these definitions:

The conjugate of the product of two complex numbers is the product of their conjugates.

The same holds for a product of more factors, and also for quotients.

The norm of the product of two complex numbers is equal to the product of their norms.

This theorem also extends to products of any number of factors and to quotients.

The norm of any complex number (except zero, an exception that from now on we shall generally leave understood) is a \emph{positive} number.

Moreover, nothing prevents us from extending our definitions to fractional or even irrational values of $a,b$; but $a+bi$ will be called a complex integer only when \emph{each} of $a,b$ is an integer, and rational only when \emph{each} of $a,b$ is rational.

\SourceLeaf{114}%
\Article{32}
The rules for arithmetic operations on complex numbers are well known: introducing the norm reduces division to multiplication, since
\[
\frac{a+bi}{c+di}=(a+bi)\pdot\frac{c-di}{cc+dd}=\frac{ac+bd}{cc+dd}+\frac{bc-ad}{cc+dd}\pdot i
\]

The square root is extracted with the help of the formula
\[
\surd(a+bi)=\pm\left(\surd\frac{\surd(aa+bb)+a}{2}+i\surd\frac{\surd(aa+bb)-a}{2}\right)
\]
if $b$ is positive, or of the formula
\[
\surd(a+bi)=\pm\left(\surd\frac{\surd(aa+bb)+a}{2}-i\surd\frac{\surd(aa+bb)-a}{2}\right)
\]
if $b$ is negative. There is no need to dwell here on how transforming the complex quantity $a+bi$ into $r(\cos\varphi+i\sin\varphi)$ makes calculations easier.

\Needspace{17\baselineskip}
\Article{33}
We call a complex integer that can be resolved into two factors different from the units\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Or, equivalently, factors whose norms are greater than unity.}\endgroup\ a composite complex number; a number that admits no such factorization will be called a complex prime. It follows immediately that every real composite number is also a composite complex number. But a real prime may be a composite complex number, and this holds for the number $2$ and all positive real primes of the form $4n+1$ (except the number $1$), since they are known to be decomposable into two positive squares. For example, $2=(1+i)(1-i)$, $5=(1+2i)(1-2i)$, $13=(3+2i)(3-2i)$, $17=(1+4i)(1-4i)$, etc.

On the other hand, positive real primes of the form $4n+3$ are always complex primes. For if such a number $q$ were $=(a+bi)(\alpha+\beta i)$, we should also have $q=(a-bi)(\alpha-\beta i)$, and therefore $qq=(aa+bb)(\alpha\alpha+\beta\beta)$. But $qq$ can be resolved into positive factors greater than unity in only one way, namely into $q\times q$, so we should have to have $q=aa+bb=\alpha\alpha+\beta\beta$, \mbox{Q. E. A.}; for the sum of two squares cannot have the form $4n+3$.

\SourceLeaf{115}%
Negative real numbers evidently retain the same names as positive ones, and the same holds for pure imaginary numbers.

It therefore remains to show how to distinguish composites from primes among mixed imaginary numbers. This is done by the following

\textsc{Theorem.}\quad\emph{Every mixed imaginary integer $a+bi$ is a complex prime or a composite number according as its norm is a real prime or a composite number.}

\emph{Proof.} I. Since the norm of a composite complex number is always composite, a complex number whose norm is a real prime must evidently be a complex prime. \mbox{Q. E. P.}

II. If, however, the norm $aa+bb$ is composite, let $p$ be a positive real prime dividing it. We must now distinguish two cases.

1) If $p$ has the form $4n+3$, we know that $aa+bb$ cannot be divisible by $p$ unless $p$ divides both $a,b$, so that $a+bi$ will be composite.

\begingroup\postdisplaypenalty=10000\relax
2) If $p$ does not have the form $4n+3$, it can certainly be decomposed into two squares. We therefore put $p=\alpha\alpha+\beta\beta$. Since
\[
(a\alpha+b\beta)(a\alpha-b\beta)=aa(\alpha\alpha+\beta\beta)-\beta\beta(aa+bb)
\]
and this is therefore divisible by $p$, $p$ must divide one of the factors $a\alpha+b\beta$, $a\alpha-b\beta$. Moreover, since
\[
(a\alpha+b\beta)^2+(b\alpha-a\beta)^2=(a\alpha-b\beta)^2+(b\alpha+a\beta)^2=(aa+bb)(\alpha\alpha+\beta\beta)
\]
and this is therefore divisible by $pp$, in the first case $b\alpha-a\beta$, and in the second $b\alpha+a\beta$, must also be divisible by $p$. Thus in the first case
\[
\frac{a+bi}{\alpha+\beta i}=\frac{a\alpha+b\beta}{p}+\frac{b\alpha-a\beta}{p}\pdot i
\]
will be a complex integer, while in the second
\[
\frac{a+bi}{\alpha-\beta i}=\frac{a\alpha-b\beta}{p}+\frac{b\alpha+a\beta}{p}\pdot i
\]
will be an integer. Since the given number is therefore divisible by $\alpha+\beta i$ or by $\alpha-\beta i$, and the norm of the quotient $=\frac{aa+bb}{p}$ differs from unity by hypothesis, $a+bi$ is evidently a composite complex number in either case. \mbox{Q. E. S.}\endgroup

\SourceLeaf{116}%
\Article{34}
The following four kinds therefore exhaust the entire range of complex primes:

\begin{list}{}{\setlength{\leftmargin}{1.7em}\setlength{\labelwidth}{1.5em}\setlength{\labelsep}{.2em}}
\item[1)] the four units, $1,+i,-1,-i$, which, however, we shall usually leave understood to be excluded when discussing prime numbers;
\item[2)] the number $1+i$ with its three associates $-1+i$, $-1-i$, $1-i$;
\item[3)] the positive real primes of the form $4n+3$ with their three associates each;
\item[4)] the complex numbers whose norms are real primes of the form $4n+1$ greater than unity. To each given norm of this kind there always correspond eight complex primes and no more, since such a norm can be decomposed into two squares in only one way.
\end{list}

\Article{35}
Just as real integers are divided into even and odd, and the former in turn into those divisible by four and those that are twice an odd number, an equally essential distinction presents itself among complex numbers. They are either

not divisible by $1+i$, namely numbers $a+bi$ in which one of the numbers $a,b$ is odd and the other even;

or divisible by $1+i$ but not by $2$, whenever both $a,b$ are odd;

or divisible by $2$, whenever both $a,b$ are even.

The numbers of the first class may suitably be called \emph{odd complex numbers}, those of the second \emph{half-even}, and those of the third \emph{even}.

A product of several complex factors will always be odd when all the factors are odd; half-even when one factor is half-even and the others odd; and even when the factors include at least two half-even ones or at least one even one.

The norm of any odd complex number has the form $4n+1$; the norm of a half-even number has the form $8n+2$; finally, the norm of an even number is the product of a number of the form $4n+1$ and the number $4$ or a higher power of two.

\Needspace{18\baselineskip}
\Article{36}
Since the relation between four associated complex numbers is analogous to that between two opposite real numbers (that is, numbers equal in absolute value and bearing opposite signs), and the positive one of these is usually and rightly regarded as primary,\ \SourceLeaf{117}%
the question arises whether a similar distinction can be established among four associated complex numbers, and whether it should be considered useful. To decide this, we must consider that the principle of distinction must be such that the product of two numbers regarded as primary among their respective associates always becomes primary among its own associates. But we soon become convinced that no such principle exists at all unless the distinction is restricted to integers; indeed, a \emph{useful} distinction must be limited to odd numbers. For these, however, the proposed aim can be reached in two ways. Namely,

I. The product of two numbers $a+bi,a^{\prime}+b^{\prime}i$ such that $a,a^{\prime}$ have the form $4n+1$ and $b,b^{\prime}$ are even will have the same property: the real part will be $\equiv1\ (\mathrm{mod.}\ 4)$, and the imaginary part even. And it is easy to see that among four associated odd numbers only one has that form.

II. If a number $a+bi$ is such that $a-1$ and $b$ are either both divisible by four or both twice an odd number, its product with a complex number of the same form will have the same form; and it is easy to see that only one of four associated odd numbers has this form.

\Needspace{11\baselineskip}
Of these two principles, which are almost equally suitable, we shall adopt the latter: among four associated odd complex numbers we shall regard as primary the one congruent to the positive unit modulo $2+2i$. This will let us state several notable theorems more concisely. For example, the complex primes $-1+2i$, $-1-2i$, $+3+2i$, $+3-2i$, $+1+4i$, $+1-4i$, etc., are primary, as are the real numbers $-3$, $-7$, $-11$, $-19$, etc., which must evidently always be taken with a negative sign. The conjugate of an odd primary complex number will also be primary.

For half-even and even numbers in general, a similar distinction would be too arbitrary and of little use. Of the associated primes $1+i$, $1-i$, $-1+i$, $-1-i$, we can indeed choose one as primary in preference to the others, but we shall not extend such a distinction to composites.

\Article{37}
If some factors of a composite complex number are themselves composite, and these in turn are resolved into their factors, we evidently arrive eventually at prime factors; that is, every composite number can be resolved into prime factors. If any of these are not primary, replace each by\ \SourceLeaf{118}%
the product of its primary associate and $i,-1$ or $-i$. In this way, every composite complex number $M$ can evidently be reduced to the form
\[
M=i^\mu A^\alpha B^\beta C^\gamma\dotsfour
\]
where $A,B,C$, etc., are distinct primary complex primes, and $\mu=0,1,2$ or $3$. Concerning this factorization, we have the theorem that it can be carried out in only one way. On a passing consideration this theorem might seem evident in itself, but it certainly needs a proof. The following paves the way to that proof.

\textsc{Theorem.}\quad\emph{The product $M=A^\alpha B^\beta C^\gamma\dotsfour$, where $A,B,C$, etc., denote distinct primary complex primes, cannot be divisible by any primary complex prime that does not occur among $A,B,C$, etc.}

\emph{Proof.} Let $P$ be a primary complex prime not contained among $A,B,C$, etc., and let $p,a,b,c$, etc., be the norms of the numbers $P,A,B,C$, etc. It follows readily that the norm of $M$ will be $=a^\alpha b^\beta c^\gamma$, etc.; hence, if $M$ were divisible by $P$, this number would have to be divisible by $p$. Since the individual norms are either real primes (from the sequence $2,5,13,17$, etc.) or squares of real primes (from the sequence $9,49,121$, etc.), this evidently cannot happen unless $p$ is identical with one of the norms $a,b,c$, etc. We therefore suppose $p=a$. But since $P,A$ are distinct primary complex primes by hypothesis, it is easy to see that these conditions cannot hold together unless $P,A$ are conjugate imaginary complex numbers, and consequently $p=a$ is an odd real prime (not the square of a prime). We therefore suppose $A=k+li$, $P=k-li$. Hence, extending the notion and notation of congruence to complex integers, we have $A\equiv2k\ (\mathrm{mod.}\ P)$, from which it follows readily that
\[
M\equiv2^\alpha k^\alpha B^\beta C^\gamma\dotsfour\ (\mathrm{mod.}\ P)
\]
Therefore, if $M$ is assumed divisible by $P$, then
\[
2^\alpha k^\alpha B^\beta C^\gamma\dotsfour
\]
will also be divisible by $P$, and consequently the norm of this number, which is
\[
=2^{2\alpha}k^{2\alpha}b^\beta c^\gamma\dotsfour
\]
will be divisible by $p$. But since $2$ and $k$ are certainly not divisible by $p$, it follows\ \SourceLeaf{119}%
that $p$ must be identical with one of the numbers $b,c$, etc.; \mbox{let, for example, $p=b$.} From this, however, we conclude that either $B=k+li$ or $B=k-li$, that is, either $B=A$ or $B=P$, both contrary to the hypothesis.

The other theorem, that factorization into primes can be carried out in only one way, follows very easily from this theorem, by reasoning entirely analogous to that which we used for real numbers in the \emph{Disquisitiones Arithmeticae} (Article 16). It would therefore be superfluous to dwell on it here.

\Article{38}
We now turn to the congruence of numbers with respect to complex moduli. At the outset of this investigation, however, we should indicate how the domain of complex quantities can be made visible to intuition.

Every real quantity can be expressed by a segment of a line infinite in both directions, taken from an arbitrary starting point and measured against an arbitrary segment adopted as the unit. It can thus be represented by the other endpoint, with points on one side of the starting point representing positive quantities and those on the other negative quantities. In the same way, any complex quantity can be represented by a point in an infinite plane in which a fixed line corresponds to the real quantities: the complex quantity $x+iy$ by the point with abscissa $=x$ and ordinate, taken positively on one side of the line of abscissas and negatively on the other, $=y$. In this way we may say that any complex quantity measures the difference between the position of the point to which it corresponds and that of the starting point. The positive unit denotes an arbitrary fixed displacement in an arbitrary fixed direction; the negative unit an equally large displacement in the opposite direction; and the imaginary units equally large displacements in the two perpendicular lateral directions.

This sheds considerable light on the metaphysics of the quantities we call imaginary. If the starting point is denoted by $(0)$, and two complex quantities $m,m^{\prime}$ correspond to points $M,M^{\prime}$, whose positions relative to $(0)$ they express, the difference $m-m^{\prime}$ is nothing other than the position of $M$ relative to $M^{\prime}$. On the other hand, if the product $mm^{\prime}$ represents the position of $N$ relative to $(0)$, it is easy to see that this position is determined by the position of $M$ relative to $(0)$ in the same way as the position of $M^{\prime}$ is determined by the position of the point corresponding to the positive unit. Thus we may aptly say that the positions of the points corresponding to the complex quantities $mm^{\prime}$
\SourceLeaf{120}%
$m,m^{\prime},1$ form a \emph{proportion}. But we reserve a fuller treatment of this matter for another occasion. The difficulties in which the theory of imaginary quantities is thought to be entangled have largely arisen from unsuitable names (some have even used the discordant name of impossible quantities). Had we started from the concepts offered by two-dimensional manifolds, as seen in their greatest purity in our intuitions of space, and called positive quantities direct, negative quantities inverse and imaginary quantities lateral, simplicity would have taken the place of complications, and clarity the place of darkness.

\Article{39}
What was set out in the preceding article concerns continuous complex quantities. In arithmetic, which deals only with integers, the representation of complex numbers will be a system of equally spaced points arranged on equally spaced lines so as to divide the infinite plane into infinitely many equal squares. All numbers divisible by a given complex number $a+bi=m$ will likewise form infinitely many squares with sides $=\surd(aa+bb)$, or areas $=aa+bb$. The latter squares will be inclined to the former whenever neither of the numbers $a,b$ is $=0$. Each number not divisible by the modulus $m$ will correspond to a point either inside such a square or on a side shared by two squares; the latter case, however, cannot occur unless $a,b$ have a common divisor. It is also clear that numbers congruent modulo $m$ occupy corresponding positions in their squares. Hence, if we collect all the numbers lying inside a specified square, together with all those that may lie on two of its non-opposite sides, and finally add a number divisible by $m$, we readily obtain a complete system of incongruent residues modulo $m$: every integer must be congruent to one of them, and to only one. Nor would it be difficult to show that the number of these residues equals the norm of the modulus, namely $=aa+bb$. But it seems advisable to prove this very important theorem in another, purely arithmetical way.

\Article{40}
\textsc{Theorem.}\quad\emph{For a given complex modulus $m=a+bi$, whose norm is $aa+bb=p$ and for which $a,b$ are relatively prime, every complex integer will be congruent to a residue in the sequence $0,1,2,3\dotsfour p-1$, and to no more than one.}

\SourceLeaf{121}%
\emph{Proof.} I. Let $\alpha,\beta$ be integers such that $\alpha a+\beta b=1$. Then
\[
i=\alpha b-\beta a+m(\beta+\alpha i)
\]
Thus, for a given complex integer $A+Bi$, we have
\[
A+Bi=A+(\alpha b-\beta a)B+m(\beta B+\alpha Bi)
\]
Denote by $h$ the least positive residue of $A+(\alpha b-\beta a)B$ modulo $p$, and put
\[
A+(\alpha b-\beta a)B=h+kp=h+m(ak-bki)
\]
Then
\[
A+Bi=h+m(\beta B+ak+(\alpha B-bk)i)
\]
or
\[
A+Bi\equiv h(\mathrm{mod.}\ m).\qquad\text{Q. E. P.}
\]

II. Whenever two real numbers $h,h^{\prime}$ are congruent to the same complex number modulo $m$, they are also congruent to each other. We therefore put $h-h^{\prime}=m(c+di)$, giving
\[
(h-h^{\prime})(a-bi)=p(c+di)
\]
and hence
\[
(h-h^{\prime})a=pc,\quad(h-h^{\prime})b=-pd
\]
and also, since $a\alpha+b\beta=1$,
\[
h-h^{\prime}=p(c\alpha-d\beta),\ \text{i. e.}\ h\equiv h^{\prime}(\mathrm{mod.}\ p)
\]
Thus $h$ and $h^{\prime}$, if distinct, cannot both belong to the collection of numbers $0,1,2,3\dotsfour p-1$. Q. E. S.

\newpage
\Article{41}
\textsc{Theorem.}\quad\emph{For a complex modulus $m=.\,a+bi$, whose norm is $aa+bb=p$ and for which $a,b$ are not relatively prime but have greatest common divisor $\lambda$ (which we suppose taken positively), every complex number is congruent to a residue $x+yi$ such that $x$ is one of the numbers $0,1,2,3\dotsfour\frac p\lambda-1$ and $y$ one of the numbers $0,1,2,3\dotsfour\lambda-1$, and to exactly one of all the $p$ residues of this form.}

\SourceLeaf{122}%
\emph{Proof.} I. Taking integers $\alpha,\beta$ such that $\alpha a+\beta b=\lambda$, we have $\lambda i=\alpha b-\beta a+m(\beta+\alpha i)$. Now let $A+Bi$ be a given complex number, $y$ the least positive residue of $B$ modulo $\lambda$, and $x$ the least positive residue of $A+(\alpha b-\beta a)\pdot\frac{B-y}{\lambda}$ modulo $\frac p\lambda$, and put
\[
A+(\alpha b-\beta a)\pdot\frac{B-y}{\lambda}=x+\frac p\lambda\pdot k
\]
Then
\[
\begin{aligned}
A+Bi-(x+yi)&=\frac p\lambda\pdot k+(B-y)i-(\alpha b-\beta a)\frac{B-y}{\lambda}\\
&=\frac p\lambda\pdot k+\frac{B-y}{\lambda}\pdot m(\beta+\alpha i)\\
&=\left(\frac a\lambda-\frac b\lambda\pdot i\right)km+\frac{B-y}{\lambda}(\beta+\alpha i)m
\end{aligned}
\]
which is divisible by $m$; equivalently, $A+Bi\equiv x+yi(\mathrm{mod.}\ m)$ Q. E. P.

II. Suppose that, modulo $m$, two numbers $x+yi,x^{\prime}+y^{\prime}i$ are congruent to the same complex number, and therefore also to each other modulo $m$. All the more, they are congruent modulo $\lambda$, so $y\equiv y^{\prime}(\mathrm{mod.}\lambda)$. If both $y,y^{\prime}$ are therefore assumed to belong to the numbers $0,1,2,3\dotsfour\lambda-1$, we must have $y=y^{\prime}$. We then also have $x\equiv x^{\prime}(\mathrm{mod.}\ m)$: $x-x^{\prime}$ is divisible by $m$, and consequently the integer $\frac{x-x^{\prime}}\lambda$ is divisible by $\frac a\lambda+\frac b\lambda\pdot i$, or
\[
\frac{x-x^{\prime}}\lambda\equiv0\left(\mathrm{mod.}\frac a\lambda+\frac b\lambda\pdot i\right)
\]
But since $\frac a\lambda,\frac b\lambda$ are relatively prime, the second part of the theorem in the preceding article shows that $\frac{x-x^{\prime}}\lambda$ is also divisible by the norm of $\frac a\lambda+\frac b\lambda\pdot i$, that is, by the number $\frac p{\lambda\lambda}$, and consequently $x-x^{\prime}$ by $\frac p\lambda$. Thus, if both $x,x^{\prime}$ are also assumed to belong to the collection of numbers $0,1,2,3\dotsfour\frac p\lambda-1$, we must have $x=x^{\prime}$, or the residues $x+yi,x^{\prime}+y^{\prime}i$ are identical. Q. E. S.

It is also evident that this includes the case where the modulus is real, namely $b=0$ and consequently $\lambda=\pm a$, as well as the case where it is purely imaginary, namely $a=0$ and consequently $\lambda=\pm b$. In either case we have $\frac p\lambda=\lambda$.

\SourceLeaf{123}%
\Article{42}
Thus, assigning complex numbers congruent to one another modulo a given modulus to the same class, and incongruent numbers to different classes, we obtain altogether $p$ classes exhausting the whole range of integers, where $p$ denotes the norm of the modulus. A collection of that many numbers, one taken from each class, gives a complete system of incongruent residues, such as we specified in Articles 40, 41. In that system, the choice of residues representing their classes was based on the principle of adopting in each class a residue $x+yi$ for which $y$ has its least value and, among all those with that same least value of $y$, the one for which $x$ has its least value, excluding negative values for both $x$ and $y$. But other purposes will call for other principles. In particular, we should note the method of choosing residues that give the simplest quotients when divided by the modulus. If $\alpha+\beta i,\alpha^{\prime}+\beta^{\prime}i,\alpha^{\prime\prime}+\beta^{\prime\prime}i$, etc., are quotients obtained by dividing congruent numbers by the modulus, the differences among $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$, etc., are evidently integers, as are the differences among $\beta,\beta^{\prime},\beta^{\prime\prime}$, etc. It is clear that there is always one residue for which $\alpha$ and $\beta$ lie between the bounds $0$ and $1$, the former included and the latter excluded. We simply call such a residue a least residue. If preferred, the bounds $-\frac12$ and $+\frac12$ may be adopted instead, one included and the other excluded; we shall call a residue satisfying this restriction \emph{absolutely least}.

Concerning\textperiodcentered these least residues, the following problems arise.

\Article{43}
The least residue of a given complex number $A+Bi$ modulo $a+bi$, of norm $=p$, is found as follows. If $x+yi$ is the required least residue, $(x+yi)(a-bi)$ will be the least residue of the product $(A+Bi)(a-bi)$ modulo $(a+bi)(a-bi)$, that is, modulo $p$. Put
\[
aA+bB=Fp+f,\quad aB-bA=Gp+g
\]
so that $f,g$ are the least residues of $aA+bB,aB-bA$ modulo $p$. Then
\SourceLeaf{124}%
\[
x+yi=\frac{f+gi}{a-bi}
\]
or
\[
\begin{aligned}
x&=\frac{af-bg}{p}=A-aF+bG\\
y&=\frac{ag+bf}{p}=B-aG-bF
\end{aligned}
\]
Evidently, the least residues $f,g$ must be taken either between the bounds $0$ and $p-1$ or between $-\frac12p$ and $+\frac12p$, according as the complex number's simply least or absolutely least residue is required.

\Article{44}
A complete system of least residues for a given modulus can be constructed in several ways. The first method begins by determining the bounds within which the real terms must lie, and then, for each value within those bounds, assigning bounds to the imaginary parts. The general criterion for a least residue $x+yi$ modulo $a+bi$ is that both $ax+by=\xi$ and $ay-bx=\eta$ lie between the bounds $0$ and $aa+bb$ when simply least residues are considered, or between $-\frac12(aa+bb)$ and $+\frac12(aa+bb)$ when absolutely least residues are required, one bound being excluded. Special rules would require distinguishing the cases arising from the different signs of the numbers $a,b$. Since developing that distinction presents no difficulty, we refrain from dwelling on it here; it will suffice to show the nature of the method by a single example.

\Needspace{12\baselineskip}
For the modulus $5+2i$, the simply least residues $x+yi$ must be such that both $5x+2y=\xi$ and $5y-2x=\eta$ equal one of the numbers $0,1,2,3\dotsfour28$. The equation $29x=5\xi-2\eta$ shows that positive values of $x$ cannot exceed $\frac{5\pdot28}{29}$, and negative values, disregarding their sign, cannot exceed $\frac{2\pdot28}{29}$. All admissible values of $x$ are therefore $-1,0,1,2,3,4$. For $x=-1$, $2y$ must equal one of the numbers $5,6,7\dotsfour33$, and $5y$ one of the numbers $-2,-1,0,1\dotsfour26$; hence the least value of $y$ is $+3$ and the greatest $+5$. Treating the remaining values of $x$ in the same way gives the following table of all the least residues:

\SourceLeaf{125}%
\[
\begin{array}{r|l}
x&y\\\hline
-1&3,4,5\\
0&0,1,2,3,4,5\\
+1&1,2,3\pdot4,5\pdot6\\
+2&1,2,3,4,5,6\\
+3&2,3,4\pdot5,6\\
+4&2,3,4
\end{array}
\]

\Needspace{19\baselineskip}
Similarly, for absolutely least residues, $\xi$ and $\eta$ must equal one of the numbers $-14,-13,-12\dotsfour+14$. Hence $29x$ cannot lie outside the bounds $-7\pdot14$ and $+7\pdot14$, so $x$ must equal one of the numbers $-3,-2,-1,0,1,2,3$. For $x=-3$, $2y=\xi-5x=\xi+15$ will equal one of the numbers $1,2,3\dotsfour29$, while $5y=\eta+2x=\eta-6$ will equal one of the numbers $-20,-19,-18\dotsfour+8$; this gives for $y$ the single value $+1$. Treating the remaining values of $x$ in the same way, we have the table of all the absolutely least residues:

\[
\begin{array}{r|l}
x&y\\\hline
-3&+1\\
-2&-2,-1,0,+1,+2\\
-1&-3,-2,-1,0,+1,+2\\
0&-2,-1,0,+1,+2\\
+1&-2,-1,0,+1,+2,+3\\
+2&-2,-1,0,+1,+2\\
+3&-1
\end{array}
\]

\Article{45}
In applying the second method, it will be useful to distinguish two cases.

In the first case, where $a$ and $b$ have no common divisor, put $a\alpha+\beta b=1$, and let $k$ be the least positive residue of $\beta a-\alpha b$ modulo $p$. The identities
\[
\begin{aligned}
a(\beta a-\alpha b)&=\beta p-b(\alpha a+\beta b),\\
b(\beta a-\alpha b)&=-\alpha p+a(\alpha a+\beta b)
\end{aligned}
\]
then show that $ak\equiv-b,bk\equiv a(\mathrm{mod.}\ p)$. Thus, putting as above $ax+by=\xi$,

\SourceLeaf{126}%
$ay-bx=\eta$, we have $\eta\equiv k\xi$, $\xi\equiv-k\eta(\mathrm{mod.}\ p)$. All the numbers $\xi+\eta i$ to which simply least residues $x+yi$ correspond are therefore obtained by taking either for $\xi$, successively, the values $0,1,2,3\dotsfour p-1$, and for $\eta$ the least positive residues of the products $k\xi$ modulo $p$, or, in another order, for $\eta$ those values and for $\xi$ the least residues of the products $-k\eta$. From each $\xi+\eta i$ the corresponding $x+yi$ is then found by the formula
\[
x+yi=\frac{\xi+\eta i}{a-bi}=\frac{a\xi-b\eta}{p}+\frac{a\eta+b\xi}{p}\pdot i
\]

It is also clear that $\eta$, as $\xi$ increases by one, either increases by $k$ or decreases by $p-k$, and consequently $x+yi$ undergoes
\[
\begin{aligned}
&\text{either the change }\frac{a-kb}{p}+\frac{ak+b}{p}\pdot i\\
&\text{or this one }\frac{a-kb}{p}+b+\left(\frac{ak+b}{p}-a\right)i
\end{aligned}
\]
This observation serves to make the construction easier.

Finally, if absolutely least residues $x+yi$ are required, these instructions evidently change only in that $\xi$ must successively be given values between the bounds $-\frac12p$ and $+\frac12p$, while for $\eta$ we must take the absolutely least residues of the products $k\xi$. Here is a table of least residues for the modulus $5+2i$, arranged in this way:

\Needspace{15\baselineskip}
\begin{center}Simply least residues.\end{center}
{\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{r|r||r|r||r|r}
\xi+\eta i&x+yi&\xi+\eta i&x+yi&\xi+\eta i&x+yi\\\hline
0&0&10+25i&+5i&20+21i&+2+5i\\
1+17i&-1+3i&11+13i&+1+3i&21+9i&+3+3i\\
2+5i&+i&12+i&+2+i&22+26i&+2+6i\\
3+22i&+1+4i&13+18i&+1+4i&23+14i&+3+4i\\
4+10i&+2i&14+6i&+2+2i&24+2i&+4+2i\\
5+27i&-1+5i&15+23i&+1+5i&25+19i&+3+5i\\
6+15i&+3i&16+11i&+2+3i&26+7i&+4+3i\\
7+3i&+1+i&17+28i&+1+6i&27+24i&+3+6i\\
8+20i&+4i&18+16i&+2+4i&28+12i&+4+4i\\
9+8i&+1+2i&19+4i&+3+2i&&
\end{array}
\]
}

\SourceLeaf{127}%
\begin{center}Absolutely least residues.\end{center}
{\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{r|r||r|r||r|r}
\xi+\eta i&x+yi&\xi+\eta i&x+yi&\xi+\eta i&x+yi\\\hline
-14-6i&-2-2i&-4-10i&-2i&+5-2i&+1\\
-13+11i&-3+i&-3+7i&-1+i&+6-14i&+2-2i\\
-12-i&-2-i&-2-5i&-i&+7+3i&+1+i\\
-11-13i&-1-3i&-1+12i&-1+2i&+8-9i&+2-i\\
-10+4i&-2&0&0&+9+8i&+1+2i\\
-9-8i&-1-2i&+1-12i&+1-2i&+10-4i&+2\\
-8+9i&-2+i&+2+5i&+i&+11+13i&+1+3i\\
-7-3i&-1-i&+3-7i&+1-i&+12+i&+2+i\\
-6+14i&-2+2i&+4+10i&+2i&+13-11i&+3-i\\
-5+2i&-1&&&+14+6i&+2+2i
\end{array}
\]
}

The second case, where $a,b$ are not relatively prime, can easily be reduced to the preceding one. Let $\lambda$ be the greatest common divisor of $a,b$, and let $a=\lambda a^{\prime}$, $b=\lambda b^{\prime}$. Let $F$ denote any least residue modulo $\lambda$, with the modulus regarded as a complex number: that is, let it represent any number $x+yi$ such that $x,y$ lie either between the bounds $0$ and $\lambda$ or between $-\frac12\lambda$ and $+\frac12\lambda$, according as simply least or absolutely least residues are considered. Further, let $F^{\prime}$ denote any least residue modulo $a^{\prime}+b^{\prime}i$. Then $(a^{\prime}+b^{\prime}i)F+F^{\prime}$ will represent any least residue modulo $a+bi$, and a complete system of these residues results when all values of $F$ are combined with all values of $F^{\prime}$.

\Article{46}
Two complex numbers are called relatively prime if they have no common divisors other than the units. Whenever such common divisors do exist, those whose norm is greatest are called greatest common divisors.

If the factorization of two given numbers into prime factors is available, the greatest common divisor is determined in exactly the same way as for real numbers (\emph{Disquiss. Ar.} Article 18). This also shows that every common divisor of two given numbers must divide their greatest common divisor found in this way. Since it is already evident that its three associates are also common divisors, there will always be four numbers, and no
\SourceLeaf{128}%
more, that are to be called greatest common divisors; their norm will be a multiple of the norm of any other common divisor.

If the factorization of two given numbers into simple factors is not available, the greatest common divisor is found by an algorithm similar to that for real numbers. Let $m,m^{\prime}$ be the two given numbers, and form by repeated division the sequence $m^{\prime\prime},m^{\prime\prime\prime}$, etc., so that $m^{\prime\prime}$ is the absolutely least residue of $m$ modulo $m^{\prime}$, then $m^{\prime\prime\prime}$ the absolutely least residue of $m^{\prime}$ modulo $m^{\prime\prime}$, and so on. Denoting the norms of $m,m^{\prime},m^{\prime\prime},m^{\prime\prime\prime}$, etc., respectively by $p,p^{\prime},p^{\prime\prime},p^{\prime\prime\prime}$, etc., $\frac{p^{\prime\prime}}{p^{\prime}}$ will be the norm of the quotient $\frac{m^{\prime\prime}}{m^{\prime}}$ and thus, by the definition of an absolutely least residue, certainly no greater than $\frac12$; the same holds for $\frac{p^{\prime\prime\prime}}{p^{\prime\prime}}$, etc. The positive real integers $p^{\prime},p^{\prime\prime},p^{\prime\prime\prime}$, etc., will therefore form a steadily decreasing sequence, so that a term $0$ must eventually be reached. Equivalently, in the sequence $m,m^{\prime},m^{\prime\prime},m^{\prime\prime\prime}$, etc., we shall eventually reach a term that divides the preceding term without a remainder. Let this be $m^{(n+1)}$, and put
\[
\begin{aligned}
m&=km^{\prime}+m^{\prime\prime}\\
m^{\prime}&=k^{\prime}m^{\prime\prime}+m^{\prime\prime\prime}\\
m^{\prime\prime}&=k^{\prime\prime}m^{\prime\prime\prime}+m^{\prime\prime\prime\prime}
\end{aligned}
\]
and so on, as far as
\[
m^{(n)}=k^{(n)}m^{(n+1)}
\]

Going through these equations in reverse order shows that $m^{(n+1)}$ divides each preceding term $m^{(n)}\dotsfour m^{\prime\prime},m^{\prime},m$; going through the same equations in forward order makes it clear that every common divisor of $m,m^{\prime}$ also divides each subsequent term. The first conclusion shows that $m^{(n+1)}$ is a common divisor of $m,m^{\prime}$; the second, that this divisor is greatest.

Whenever the last residue $m^{(n+1)}$ equals one of the four units $1,-1,i,-i$, this will show that $m$ and $m^{\prime}$ are relatively prime.

\Needspace{22\baselineskip}
\Article{47}
If the equations of the preceding article, omitting the last, are combined so as to eliminate $m^{\prime\prime},\allowbreak m^{\prime\prime\prime},\allowbreak m^{\prime\prime\prime\prime}\dotsfour\allowbreak m^{(n)}$, an equation of the following form results:
\[
m^{(n+1)}=hm+h^{\prime}m^{\prime}
\]
\SourceLeaf{129}%
where $h,h^{\prime}$ are integers; more specifically, if we use the notation introduced in \emph{Disquiss. Ar.} Article 27,
\[
\begin{aligned}
h&=\pm[k^{\prime},k^{\prime\prime},k^{\prime\prime\prime}\dotsfour k^{(n-1)}]\\
&=\pm[k^{(n-1)},k^{(n-2)}\dotsfour k^{\prime\prime},k^{\prime}]\\
h^{\prime}&=\mp[k,k^{\prime},k^{\prime\prime},k^{\prime\prime\prime}\dotsfour k^{(n-1)}]\\
&=\mp[k^{(n-1)},k^{(n-2)}\dotsfour k^{\prime\prime},k^{\prime},k]
\end{aligned}
\]
the upper or lower signs applying according as $n$ is even or odd. We state this theorem as follows:

\emph{A greatest common divisor of two complex numbers $m,m^{\prime}$ can be put in the form $hm+h^{\prime}m^{\prime}$, with $h,h^{\prime}$ integers.}

This evidently holds for the greatest common divisor to which the algorithm of the preceding article led, and also for its three associates. For these, the coefficients $h,h^{\prime}$ must be replaced either by $hi,h^{\prime}i$, by $-h,-h^{\prime}$ or by $-hi,-h^{\prime}i$.

Thus, whenever the numbers $m,m^{\prime}$ are relatively prime, the following equation can be satisfied:
\[
1=hm+h^{\prime}m^{\prime}
\]

\Needspace{24\baselineskip}
For example, let the given numbers be $31+6i=m$, $11-20i=m^{\prime}$. Here we find
\[
\begin{aligned}
k&=i,&m^{\prime\prime}&=+11-5i\\
k^{\prime}&=+1-i,&m^{\prime\prime\prime}&=+5-4i\\
k^{\prime\prime}&=+2,&m^{\prime\prime\prime\prime}&=+1+3i\\
k^{\prime\prime\prime}&=-1-2i,&m^{\prime\prime\prime\prime\prime}&=+i\\
k^{\prime\prime\prime\prime}&=+3-i
\end{aligned}
\]
and hence
\[
\begin{aligned}
\relax[k^{\prime},k^{\prime\prime},k^{\prime\prime\prime}]&=-6-5i\\
[k,k^{\prime},k^{\prime\prime},k^{\prime\prime\prime}]&=+4-10i
\end{aligned}
\]
and therefore
\[
m^{\prime\prime\prime\prime\prime}=i=(6+5i)m+(4-10i)m^{\prime}
\]
as well as
\[
1=(5-6i)m+(-10-4i)m^{\prime}
\]
which is confirmed by carrying out the calculation.

\Article{48}
The foregoing has prepared everything required for the theory of congruences of the first degree in the arithmetic of complex numbers. But since this theory
\SourceLeaf{130}%
does not differ essentially from the one that applies to the arithmetic of real numbers and has been set out at length in the \emph{Disquisitiones Arithmeticae}, it will suffice to set down the main points here.

I. The congruence $mt\equiv1\ (\mathrm{mod.}\ m^{\prime})$ is equivalent to the indeterminate equation $mt+m^{\prime}u=1$. If this equation is satisfied by the values $t=h,u=h^{\prime}$, the general solution of the congruence is expressed by $t\equiv h(\mathrm{mod.}\ m^{\prime})$. The condition for solvability is that the modulus $m^{\prime}$ and the coefficient $m$ have no common divisor.

II. The solution of the congruence $ax+b\equiv c(\mathrm{mod.}\ M)$, in the case where $a,M$ are relatively prime, depends on the solution of
\[
at\equiv1\ (\mathrm{mod.}\ M)
\]
If $t=h$ satisfies this congruence, the general solution of the former is contained in the formula
\[
x\equiv(c-b)h\ (\mathrm{mod.}\ M)
\]

\Needspace{12\baselineskip}\begingroup\postdisplaypenalty=10000\relax
III, The congruence $ax+b\equiv c(\mathrm{mod.}\ M)$, in the case where $a,M$ have a common divisor $\lambda$, is equivalent to
\[
\frac a\lambda\pdot x\equiv\frac{c-b}\lambda\ \left(\mathrm{mod.}\frac M\lambda\right)
\]
Thus, when $\lambda$ is taken to be the greatest common divisor of $a,M$, the solution of the given congruence is reduced to the preceding case. It is clear that the necessary and sufficient condition for solvability is that $\lambda$ also divide the difference $c-b$.\endgroup

\Article{49}
So far we have touched only on elementary matters, which nevertheless could not be omitted for the sake of the connection. In deeper investigations, the arithmetic of complex numbers resembles the arithmetic of real numbers in that more elegant and simpler theorems result when we admit only moduli that are prime numbers. Indeed, extending them to composite moduli usually involves more length than difficulty, and more work than ingenuity. The following discussion will therefore deal chiefly with prime moduli.

\Article{50}
Let $X$ denote a function of the indeterminate $x$ of the following form:
\[
Ax^n+Bx^{n-1}+Cx^{n-2}+\text{etc.}+Mx+N;
\]

\SourceLeaf{131}%
where $n$ is a positive real integer, $A,B,C$, etc., real or imaginary integers, and $m$ a complex integer. Here too we shall call any integer a \emph{root} of the congruence $X\equiv0\pmod m$ if, when substituted for $x$, it gives $X$ a value divisible by the modulus $m$. We shall not regard solutions given by roots congruent modulo the modulus as different.

Whenever the modulus is a prime number, here too such a congruence of degree $n$ cannot have more than $n$ different solutions. Let $\alpha$ denote any fixed integer (complex). $X$ can be put by division by $x-\alpha$, with the indeterminate left free, in the form $X=(x-\alpha)X^{\prime}+h$, where $h$ is a fixed integer and $X^{\prime}$ a function of degree $n-1$ with integer coefficients. Whenever $\alpha$ is a root of the congruence $X\equiv0\pmod m$, $h$ is evidently divisible by $m$; equivalently, with the indeterminate left free, we have $X\equiv(x-\alpha)X^{\prime}\pmod m$.

Similarly, if $\beta$ denotes a fixed integer and $X^{\prime}$ is put in the form $(x-\beta)X^{\prime\prime}+h^{\prime}$, $X^{\prime\prime}$ will be a function of degree $n-2$ with integer coefficients. If $\beta$ is supposed to be a root of the congruence $X\equiv0$, it must also satisfy $(\beta-\alpha)X^{\prime}\equiv0$, and also $X^{\prime}\equiv0$ if the roots $\alpha,\beta$ are incongruent. We conclude that $h^{\prime}$ must also be divisible by $m$; equivalently, with the indeterminate left free, $X\equiv(x-\alpha)(x-\beta)X^{\prime\prime}\pmod m$.

\Needspace{7\baselineskip}
In the same way, on adding a third root $\gamma$, incongruent to the preceding ones, we shall have, with the indeterminate left free, $X\equiv(x-\alpha)(x-\beta)(x-\gamma)X^{\prime\prime\prime}$, where $X^{\prime\prime\prime}$ is a function of degree $n-3$ with integer coefficients. We may continue in the same way. It is also clear that the coefficient of the highest term in each function is $=A$, which we may suppose not divisible by $m$, since otherwise the congruence $X\equiv0$ would essentially have to be assigned a lower degree. Thus, whenever there are $n$ incongruent roots, say $\alpha,\beta,\gamma\dotsfour\nu$, we have, with the indeterminate left free,
\[
X\equiv A(x-\alpha)(x-\beta)(x-\gamma)\dotsfour(x-\nu)\pmod m
\]
Consequently, substituting a new value incongruent to each of $\alpha,\beta,\gamma\dotsfour\nu$ would certainly give $X$ a value not divisible by $m$, from which the theorem follows at once.

This proof essentially agrees with the one we gave in \emph{Disq. Ar.} Article~43, every step of which applies to complex numbers just as it does to real numbers.

\SourceLeaf{132}%
\Article{51}
Most of what was given in the third section of the \emph{Disquisitiones Arithmeticae} concerning residues of powers also holds in the arithmetic of complex numbers, with slight changes; indeed, the proofs of the theorems could generally be retained. So that nothing is missing, however, we shall present the principal theorems supported by concise proofs. Throughout, the modulus is to be understood to be a prime number.

\textsc{Theorem.} \emph{If $k$ denotes an integer not divisible by the modulus $m$, of norm $=p$, then $k^{p-1}\equiv1\pmod m$.}

\emph{Proof.} Let $a,b,c$, etc., form a complete system of incongruent residues modulo $m$, but with the residue divisible by $m$ omitted, so that the number of these numbers, whose collection we denote by $C$, is $=p-1$. Further, let $C^{\prime}$ be the collection of products $ka,kb,kc$, etc. By hypothesis, none of these products is divisible by $m$, so each has a congruent residue in the collection $C$: we may thus have $ak\equiv a^{\prime},bk\equiv b^{\prime},ck\equiv c^{\prime}$, etc., $(\operatorname{mod.}m)$, where the numbers $a^{\prime},b^{\prime},c^{\prime}$, etc., themselves occur in the collection $C$. Denote the collection of $a^{\prime},b^{\prime},c^{\prime}$, etc., by $C^{\prime\prime}$. Let $P,P^{\prime},P^{\prime\prime}$ be the products of the individual numbers in the collections $C,C^{\prime},C^{\prime\prime}$, respectively; that is,
\[
\begin{aligned}
P&=abc\dotsfour\\
P^{\prime}&=k^{p-1}abc\dotsfour=k^{p-1}P\\
P^{\prime\prime}&=a^{\prime}b^{\prime}c^{\prime}\dotsfour
\end{aligned}
\]
\Needspace{9\baselineskip}
Since the numbers in $C^{\prime\prime}$ are congruent, in succession, to the numbers in $C^{\prime}$, we have $P^{\prime\prime}\equiv P^{\prime}$, or $P^{\prime\prime}\equiv k^{p-1}P$. But any two numbers in $C^{\prime\prime}$ are readily seen to be incongruent, and therefore all are distinct. The numbers in $C^{\prime\prime}$ must consequently coincide exactly with those in $C$, with only their order changed, giving $P^{\prime\prime}=P$. Thus $(k^{p-1}-1)P$ is divisible by $m$. Since $m$ is a prime number dividing none of the individual factors of $P$, $k^{p-1}-1$ must necessarily be divisible by $m$. Q.~E.~D.

\Article{52}
\textsc{Theorem.} \emph{If $k$, as in the preceding article, denotes an integer not divisible by the modulus $m$, and $t$ the least exponent (apart from $0$) for which $k^t\equiv1\pmod m$, then $t$ divides every other exponent $u$ for which $k^u\equiv1\pmod m$.}

\SourceLeaf{133}%
\emph{Proof.} If $t$ did not divide $u$, let $gt$ be the multiple of $u$ next greater than $u$, so that $gt-u$ is a positive integer less than $t$. From $k^t\equiv1,k^u\equiv1$ it follows that $0\equiv k^{gt}-k^u\equiv k^u(k^{gt-u}-1)$, and hence $k^{gt-u}\equiv1$: there is a power of $k$ with an exponent less than $t$ that is congruent to unity, contrary to the hypothesis.

It follows as a corollary that $t$ certainly divides $p-1$.

Here too we shall call numbers $k$ for which $t=p-1$ \emph{primitive roots} for. the modulus $m$. We shall now show that such numbers really exist.

\Article{53}
Factor the number $p-1$ into its prime factors, so that
\[
p-1=a^\alpha b^\beta c^\gamma\dotsfour
\]
where $a,b,c$, etc., denote distinct positive real prime numbers. Let $A,B,C$, etc., be integers (complex) not divisible by $m$, and respectively \emph{not} satisfying the congruences
\[
x^{\frac{p-1}a}\equiv1,\quad x^{\frac{p-1}b}\equiv1,\quad x^{\frac{p-1}c}\equiv1\quad\text{etc.}
\]
modulo $m$. The existence of such numbers is clear from the theorem of Article~50. Finally, let $h$ be congruent modulo $m$ to the product
\[
A^{\frac{p-1}{a^\alpha}}B^{\frac{p-1}{b^\beta}}C^{\frac{p-1}{c^\gamma}}\dotsfour
\]
Then I say that $h$ will be a primitive root.

\emph{Proof.} Denoting by $t$ the exponent of the lowest power $h^t$ congruent to unity, if $h$ were not a primitive root, $t$ would be a proper divisor of $p-1$; that is, $\frac{p-1}t$ would be an integer greater than unity. This integer evidently has its real prime factors among $a,b,c$, etc. Let us therefore suppose, as we may, that $\frac{p-1}t$ is divisible by $a$, and put $p-1=atu$. Since $h^t\equiv1$, we then also have $h^{tu}\equiv1$, or
\[
A^{\frac{p-1}{a^\alpha}\pdot\frac{p-1}a}B^{\frac{p-1}{b^\beta}\pdot\frac{p-1}a}C^{\frac{p-1}{c^\gamma}\pdot\frac{p-1}a}\dotsfour\equiv1
\]
But $\frac{p-1}{ab^\beta}$ is evidently an integer, so
\[
B^{\frac{p-1}{b^\beta}\pdot\frac{p-1}a}=(B^{p-1})^{\frac{p-1}{ab^\beta}}\equiv1
\]
and similarly
\SourceLeaf{134}%
$C^{\frac{p-1}{c^\gamma}\pdot\frac{p-1}a}\equiv1$, and so on; consequently we must have \mbox{$A^{\frac{p-1}{a^\alpha}\pdot\frac{p-1}a}\equiv1$}
Now determine a positive integer $\lambda$ such that
\[
\lambda b^\beta c^\gamma\dotsfour\equiv1\pmod a
\]
This can be done, since the prime number $a$ does not divide $b^\beta c^\gamma\dotsfour$; put $\lambda b^\beta c^\gamma\dotsfour=1+a\mu$. Evidently $A^{\lambda\pdot\frac{p-1}{a^\alpha}\pdot\frac{p-1}a}\equiv1$; or, since $\lambda\pdot\frac{p-1}{a^\alpha}\pdot\frac{p-1}a=(1+a\mu)\frac{p-1}a=(p-1)\mu+\frac{p-1}a$, we have $A^{(p-1)\mu}\pdot A^{\frac{p-1}a}\equiv1$. Hence, since $A^{(p-1)\mu}\equiv1$ holds of itself, we also have $A^{\frac{p-1}a}\equiv1$, contrary to the hypothesis. The supposition that $t$ is a proper divisor of $p-1$ therefore cannot stand, and $h$ must necessarily be a primitive root.

\newpage
\Article{54}
Let $h$ be a primitive root for the modulus $m$, of norm $=p$. The terms of the progression
\[
1,h,hh,h^3\dotsfour h^{p-2}
\]
will be incongruent to one another. It follows easily that every integer not divisible by the modulus must be congruent to one of them: this sequence gives a complete system of incongruent residues with zero excluded. The exponent of the power to which a given number is congruent may be called its \emph{index}, while $h$ is regarded as the \emph{base}. Here are some examples, in which we have placed the absolutely least residue beside each index.

\begin{center}\emph{First example.}\end{center}
\[
m=5+4i,\quad p=41,\quad h=1+2i
\]
\begingroup\small
\[
\setlength{\arraycolsep}{2pt}
\begin{array}{r|r||r|r||r|r||r|r||r|r}
\text{Ind.}&\text{Residue}&\text{Ind.}&\text{Residue}&\text{Ind.}&\text{Residue}&\text{Ind.}&\text{Residue}&\text{Ind.}&\text{Residue}\\\hline
0&+1&8&-4&16&-2+2i&24&+2i&32&+1+i\\
1&+1+2i&9&-3+i&17&-1+2i&25&-3i&33&+1+3i\\
2&+1-i&10&-i&18&+4i&26&+2+2i&34&+2\\
3&+3+i&11&+2-i&19&+1+3i&27&+2+i&35&-3\\
4&-2i&12&-1-i&20&-1&28&+4&36&+2-2i\\
5&+3i&13&+1-3i&21&-1-2i&29&+3-i&37&+1-2i\\
6&-2-2i&14&-2&22&-1+i&30&+i&38&-4i\\
7&-2-i&15&+3&23&-3-i&31&-2+i&39&-1-3i
\end{array}
\]
\endgroup

\SourceLeaf{135}%
\begin{center}\emph{Second example.}\end{center}
\[
m=7,\quad p=49,\quad h=1+2i
\]
\begingroup\small
\[
\setlength{\arraycolsep}{2pt}
\begin{array}{r|r||r|r||r|r||r|r||r|r}
\text{Ind.}&\text{Residue}&\text{Ind.}&\text{Residue}&\text{Ind.}&\text{Residue}&\text{Ind.}&\text{Residue}&\text{Ind.}&\text{Residue}\\\hline
0&+1&10&-1-i&20&+2i&30&+2-2i&40&+3\\
1&+1+2i&11&+1-3i&21&+3+2i&31&-1+2i&41&+3-i\\
2&-3-3i&12&-i&22&-1+i&32&+2&42&-2-2i\\
3&+3-2i&13&+2-i&23&-3-i&33&+2-3i&43&+2+i\\
4&-3i&14&-3+3i&24&-1&34&+1+i&44&-2i\\
5&-1-3i&15&-2-3i&25&-1-2i&35&-1+3i&45&-3-2i\\
6&-2+2i&16&-3&26&+3+3i&36&+i&46&+1-i\\
7&+1-2i&17&-3+i&27&-3+2i&37&-2+i&47&+3+i\\
8&-2&18&+2+2i&28&+3i&38&+3-3i&&\\
9&-2+3i&19&-2-i&29&+1+3i&39&+2+3i&&
\end{array}
\]
\endgroup

\Article{55}
We add some observations about primitive roots and the calculation of indices, omitting their proofs because they are easy.

I. In a given system, indices congruent modulo $p-1$ correspond to residues congruent modulo $m$, and conversely.

II. Residues corresponding to indices relatively prime to $p-1$ are themselves primitive roots, and conversely.

III. Suppose that, with a primitive root $h$ taken as the base, the index of another primitive root $h^{\prime}$ is $t$, and, conversely, $t^{\prime}$ is the index of $h$ when $h^{\prime}$ is taken as the base. Then $tt^{\prime}\equiv1\pmod{p-1}$. Under the same assumptions, if the indices of some other number in these two systems are respectively $u,u^{\prime}$, then $tu^{\prime}\equiv u,t^{\prime}u\equiv u^{\prime}\pmod{p-1}$.

IV. Excluding the numbers $1,1+i$ and their three associates each, as being too trivial, from the moduli we consider leaves the prime numbers that we placed third and fourth in Article~34. The norms of the latter are real prime numbers of the form $4n+1$; those of the former, however, are squares of odd real prime numbers. Thus, in either case, $p-1$ is divisible by $4$.

V. Denote the index of $-1$ by $u$. Then $2u\equiv0\pmod{p-1}$, so either $u\equiv0$ or $u\equiv\frac12(p-1)$. But since the index $0$ corresponds to the residue $+1$, the index of $-1$ must be $\frac12(p-1)$.

\begingroup\rightskip=0pt plus 1fil\relax
VI. Similarly, denoting by $u$ the index of $i$, we have \mbox{$2u\equiv\frac12(p-1)\pmod{p-1}$}, and therefore either $u\equiv\frac14(p-1)$ or $u\equiv\frac34(p-1)$. Here, however, the ambiguity depends on the choice of primitive root. Specifically, if, with the primitive root $h$ taken as the base,
\SourceLeaf{136}%
the index of $i$ is $\frac14(p-1)$, the index becomes $\frac34(p-1)$ when $h^\mu$ is taken as the base, where $\mu$ denotes a positive integer of the form $4n+3$ relatively prime to $p-1$, for example the number $p-2$ itself; and conversely. Thus one half of the primitive roots gives $i$ the index $\frac14(p-1)$, and the other half the index $\frac34(p-1)$. Evidently, for the former bases $-i$ has the index $\frac34(p-1)$, and for the latter the index $\frac14(p-1)$.
\par\endgroup
VII. Whenever the modulus is a positive real prime number of the form $4n+3$, say $=q$, so that $p=qq$, the indices of all real numbers are divisible by $q+1$. For, if $t$ denotes the index of the real number $k$, then, because $k^{q-1}\equiv\pmod q$, we have $(q-1)t\equiv0\pmod{qq-1}$, and consequently $\frac{t}{q+1}$ is an integer. Similarly, the indices of purely imaginary numbers such as $ki$ are divisible by $\frac12(q+1)$. Thus primitive roots for such moduli must evidently be sought only among mixed numbers.

VIII. For a modulus $m$ that is a mixed complex prime number, however, whose norm $p$ is consequently a real prime number of the form $4n+1$, any primitive roots may also be chosen among real numbers, among which a complete system of incongruent residues can indeed be exhibited (Article~40). Every real number that is a primitive root for the complex modulus $m$ is evidently also, in the arithmetic of real numbers, a primitive root for the modulus $p$, and conversely.

\Article{56}
Although the theory of quadratic residues and nonresidues in the arithmetic of complex numbers is contained within the theory of biquadratic residues itself, we shall present its principal theorems separately here before turning to the latter. For brevity, however, we shall discuss only the principal case, where the modulus is an odd complex prime number.

Let $m$ be such a modulus, and $p$ its norm. Evidently, any integer not divisible by $m$, a condition always to be understood here, can or cannot be congruent to a square modulo $m$, according as its index, with some primitive root taken as the base, is even or odd. In the former case that integer is called a quadratic residue of $m$, and in the latter a nonresidue. It follows that, among $p-1$ numbers forming a complete system of incongruent residues not divisible by $m$, one half belongs to the quadratic residues and the other half to the quadratic nonresidues. Any other number outside this system must be assigned the same
\SourceLeaf{137}%
character in this respect as the number in the system congruent to it.

It also follows that the product of two quadratic residues, as well as the product of two nonresidues, is a quadratic residue, whereas the product of a quadratic residue and a nonresidue is a nonresidue. In general, a product of any number of factors is a quadratic residue or a nonresidue according as the number of nonresidues among its factors is even or odd.

The following general criterion for distinguishing quadratic residues from nonresidues presents itself at once:

A number $k$ not divisible by the modulus is a quadratic residue or a nonresidue of it according as $k^{\frac12(p-1)}\equiv1$ or $k^{\frac12(p-1)}\equiv-1\pmod m$.

This theorem follows at once from the fact that, with any primitive root taken as the base, the index of the power $k^{\frac12(p-1)}$ becomes either $\equiv0$ or $\equiv\frac12(p-1)$, according as the index of $k$ is even or odd.

\Article{57}
For a given modulus, it is easy to divide a complete system of incongruent residues into two classes, quadratic residues and nonresidues. This also assigns all the remaining numbers to their respective classes. But a much deeper investigation is needed to find criteria distinguishing the moduli for which a given number is a quadratic residue from those for which it is a nonresidue.

As for the real units $+1$ and $-1$, these are actual squares in the arithmetic of complex numbers, and therefore quadratic residues for \emph{every} modulus. It follows just as easily from the criterion in the preceding article that $i$, and likewise $-i$, is a quadratic residue of every modulus whose norm $p$ has the form $8n+1$, but a nonresidue of every modulus whose norm has the form $8n+5$. Since it evidently makes no difference whether $m$ or one of its associates $im,-m,-im$ is taken as the modulus, we may suppose that the modulus is the primary one among its associates (Article~36, II). Thus, putting the modulus $=a+bi$, we may suppose $a$ odd and $b$ even. We then always have $aa\equiv1\pmod8$, while $bb$ is either $\equiv0$ or $\equiv4\pmod8$, according as $b$ is divisible by four or twice an odd number. Thus $+i$ and $-i$ are evidently quadratic residues of the modulus in the former case and nonresidues in the latter.

\SourceLeaf{138}%
\Article{58}
Since the character of a composite number, whether it is a quadratic residue or a nonresidue, depends on the characters of its factors, it evidently suffices to restrict the development of criteria distinguishing the moduli for which a given number $k$ is a quadratic residue from those for which it is a nonresidue to values of $k$ that are prime numbers and, moreover, primary among their associates. In this investigation, \emph{examining examples} immediately supplies very elegant theorems.

Let us begin with $1+i$, which is found to be a quadratic residue of the moduli
\[
\begin{gathered}
-1+2i,\ +3-2i,\ -5-2i,\ -1-6i,\ +5+4i,\ +5-4i,\\
-7,\ +7+2i,\ -5+6i,\quad\text{etc.}
\end{gathered}
\]
but a quadratic nonresidue of the following:
\[
\begin{gathered}
-1-2i,\ -3,\ +3+2i,\ +1+4i,\ +1-4i,\ -5+2i,\\
-1+6i,\ +7-2i,\ -5-6i,\ -3+8i,\ -3-8i,\\
+5+8i,\ +5-8i,\ +9+4i,\ +9-4i\quad\text{etc.}
\end{gathered}
\]

Examining this list carefully, in which we have always entered the primary one of each four associated moduli, we readily notice that all the moduli $a+bi$ in the first class satisfy $a+b$ $\equiv+1\pmod8$, while those in the second satisfy $a+b\equiv-3\pmod8$. If, in place of the primary modulus $m$, we take its associate $-m$, this criterion must evidently change so that $a+b\equiv-1$ for moduli in the first class, and $\equiv+3\pmod8$ for those in the second. Thus, provided our examination of examples has not misled us, in general, if $a+bi$ denotes a prime number in which $a$ is odd. $b$ even, $1+i$ is a quadratic residue or a quadratic nonresidue of it according as $a+b\equiv\pm1$ or $\equiv\pm3\pmod8$.

The same rule holds for $-1-i$ as for $1+i$. On the other hand, considering $1-i$ as the product of $-i$ and $1+i$, $1-i$ evidently has the same character as must be assigned to $1+i$ whenever $b$ is divisible by four, but the opposite character whenever $b$ is twice an odd number. It follows easily that $1-i$ is a quadratic residue of the prime number $a+bi$ whenever $a-b\equiv\pm1$, but a nonresidue whenever $a-b\equiv\pm3\pmod8$, always supposing $a$ odd and $b$ even.

This second proposition can also be deduced from the first with the help of a more general theorem, which we state as follows:

\SourceLeaf{139}%
In the theory of quadratic residues, the character of $\alpha+\beta i$ with respect to the modulus $a+bi$ is the same as that of $\alpha-\beta i$ with respect to the modulus $a-bi$.

The proof of this theorem follows from the fact that both moduli have the same norm $p$, and that whenever $(\alpha+\beta i)^{\frac12(p-1)}-1$ is divisible by $a+bi$, $(\alpha-\beta i)^{\frac12(p-1)}-1$ is also divisible by $a-bi$, while whenever $(\alpha+\beta i)^{\frac12(p-1)}+1$ is divisible by $a+bi$, $(\alpha-\beta i)^{\frac12(p-1)}+1$ must also be divisible by $a-bi$.

\Article{59}
Let us proceed to odd prime numbers.

We find that $-1+2i$ is a quadratic residue of the moduli $+3+2i$, $+1-4i$, $-5+2i$, $-5-2i$, $-1-6i$, $+7-2i$, $-3+8i$, $+5+8i$, $+5-8i$, $+9+4i$, etc.,

but a nonresidue of the moduli $-1-2i$, $-3$, $+3-2i$, $+1+4i$, $-1+6i$, $+5+4i$, $+5-4i$, $-7$, $+7+2i$, $-5+6i$, $-5-6i$, $-3-8i$, $+9-4i$, etc.

Reducing the moduli of the first class to their absolutely least residues modulo $-1+2i$, we find only $+1$ and $-1$, namely $+3+2i\equiv-1$, $+1-4i\equiv-1$, $-5+2i\equiv+1$, $-5-2i\equiv-1$, etc.

On the other hand, all moduli of the second class are found to be congruent modulo $-1+2i$ either to $+i$ or to $-i$.

But $+1,-1$ are themselves quadratic residues of the modulus $-1+2i$, while $+i$ and $-i$ are its nonresidues. Thus, as far as the examination of examples can be trusted, the following theorem emerges: $-1+2i$ is a quadratic residue or a quadratic nonresidue of the prime number $a+bi$ according as the latter is a quadratic residue or a quadratic nonresidue of $-1+2i$, provided that $a+bi$ is the primary one of its four associates, or rather, that $a$ is odd and $b$ even.

Analogous theorems concerning $+1-2i$, $-1-2i$, $+1+2i$ follow directly from this theorem.

\Article{60}
Examining examples similarly for $-3$ or $+3$, we find that each is a quadratic residue of the moduli $+3+2i$, $+3-2i$,
\SourceLeaf{140}%
$-1+6i$, $-1-6i$, $-7$, $-5+6i$, $-5-6i$, $-3+8i$, $-3-8i$, $+9+4i$, $+9-4i$, etc.,

but a nonresidue of $-1+2i$, $-1-2i$, $+1+4i$, $+1-4i$, $-5+2i$, $-5-2i$, $+5+4i$, $+5-4i$, $+7+2i$, $+7-2i$, $+5+8i$, $+5-8i$, etc.

\begingroup\rightskip=0pt plus 1fil\relax
The former are congruent modulo $3$ to one of the four numbers $+1,-1,+i,-i$, the latter to one of $+1+i,+1-i,-1+i,-1-i$. The former are precisely the quadratic residues of $3$, and the latter its nonresidues.\par\endgroup

Thus this examination of examples shows that the prime number $a+bi$, supposing $a$ odd and $b$ even, has the same relation to $-3$, and also to $+3$, as the latter has to it, in respect of whether one is a quadratic residue or a nonresidue of the other.

Extending a similar examination to other prime numbers, we find this most elegant law of reciprocity confirmed everywhere, and are led to the following fundamental theorem about quadratic residues in the arithmetic of complex numbers:

\emph{If $a+bi,A+Bi$ denote prime numbers such that $a,A$ are odd and $b,B$ even, either each is a quadratic residue of the other, or each is a nonresidue of the other.}

Yet despite the theorem's great simplicity, its proof is beset by great difficulties. We shall not dwell on these here, however, since the theorem itself is only a special case of a more general theorem that, as it were, exhausts the substance of the theory of biquadratic residues. Let us now turn to that theory.

\newpage
\Article{61}
We extend to the arithmetic of complex numbers what was said in Article~2 of the preceding paper about the notion of a biquadratic residue and nonresidue. Here, as there, we restrict the investigation to moduli that are prime numbers. It will also usually be tacitly understood that the modulus is chosen to be primary among its associates, that is, $\equiv1$ modulo $2+2i$, and that the numbers whose character, as biquadratic residues or nonresidues, is under consideration are not divisible by the modulus.

For a given modulus, therefore, the numbers not divisible by it could be divided into three classes: the first containing biquadratic residues; the second, those biquadratic nonresidues that are quadratic residues; and the third, quadratic nonresidues.

\SourceLeaf{141}%
But here too it is better to establish two classes in place of the third, so that there are four in all.

With any primitive root taken as the base, biquadratic residues will have indices divisible by $4$, or of the form $4n$; those nonresidues that are quadratic residues will have indices of the form $4n+2$; finally, the indices of quadratic nonresidues will be partly of the form $4n+1$, partly of the form $4n+3$. Four classes do arise in this way, but the distinction between the latter two would not be absolute: it would depend on the choice of the primitive root taken as the base. For it is easy to see that one half of the primitive roots gives a given quadratic nonresidue an index of the form $4n+1$, and the other half an index of the form $4n+3$. To remove this ambiguity, we shall always suppose that a primitive root is chosen for which the index $\frac14(p-1)$ belongs to the number $+i$ (compare Article~55, VI). This gives a classification that we can state more concisely, independently of primitive roots, as follows.

\Needspace{10\baselineskip}
Let the \emph{first} class contain those numbers $k$ for which $k^{\frac14(p-1)}\equiv1$; these numbers are biquadratic residues of the modulus.

Let the \emph{second} class contain those for which $k^{\frac14(p-1)}\equiv i$.

The \emph{third}, those for which $k^{\frac14(p-1)}\equiv-1$.

Finally, the \emph{fourth}, those for which $k^{\frac14(p-1)}\equiv-i$.

The third class will contain those biquadratic nonresidues that are quadratic residues; quadratic nonresidues will be distributed between the second and fourth classes.

We shall assign to the numbers in these classes the \emph{biquadratic characters} $0,1,2,3$, respectively. If we define the character $\lambda$ of a number $k$ modulo $m$ as the exponent of that power of $i$ to which $k^{\frac14(p-1)}$ is congruent, then evidently characters congruent modulo $4$ must be regarded as equivalent. For the time being, this notion is restricted to moduli that are prime numbers: in a continuation of these investigations we shall show how it can also be applied to composite moduli.

\Article{62}
To make an extensive examination of examples concerning the characters of numbers easier, we append a compact table here. With its help, the character of any given number with respect to a modulus whose norm does not exceed $157$ is obtained with little work, provided that the following observations are taken into account.

\SourceLeaf{142}%
Since the character of a composite number is equal to, or congruent modulo $4$ to, the sum of the characters of its individual factors, it suffices if we can assign the characters of prime numbers for a given modulus. Further, since the characters of the units $-1,i,-i$ are evidently congruent to the numbers $\frac12(p-1),\frac14(p-1),\frac34(p-1)$ modulo $4$, it will also suffice to give the characters of numbers that are primary among their associates. Finally, since moduli congruent modulo $m$ have the same character, it suffices to enter in the table the characters of numbers contained in a system of absolutely least residues. In addition, reasoning similar to that in Article~58 shows that, if for the modulus $a+bi$ the character of $A+Bi$ is $\lambda$, while for the modulus $a-bi$ $\lambda^{\prime}$ is the character of $A-Bi$, then we always have $\lambda\equiv-\lambda^{\prime}\pmod4$, or, equivalently, $\lambda+\lambda^{\prime}$ is divisible by $4$. It therefore suffices to enter in the table moduli in which $b$ is either $0$ or positive.

\Needspace{16\baselineskip}
Thus, for example, if the character of $11-6i$ with respect to the modulus $-5-6i$ is sought, we substitute the numbers $11+6i,-5+6i$ for them. We then determine (Article~43) the absolutely least residue of $11+6i$ modulo $-5+6i$, which is $-1-4i=-1\times(1+4i)$. Since for the modulus $-5+6i$ the character of $-1$ is $30$, while the character of $1+4i$, from the table, is $2$, we obtain $32$, or $0$, as the character of $11+6i$ for the modulus $-5+6i$; and, by the last observation, this is also the character of $11-6i$ for the modulus $-5-6i$. Likewise, if the character of $-5+6i$ with respect to the modulus $11+6i$ is sought, its absolutely least residue $1-5i$ is factored into $-i\;1+i,\;3-2i$, to which the characters $117,0,1$ correspond. Hence the character sought will be $118$, or $2$; the same character must also be assigned to $-5-6i$ with respect to the modulus $11-6i$.

\[
\begin{array}{r|c|l}
\text{Modulus.}&\text{Character.}&\text{Numbers.}\\\hline
-3&3&1+i\\
+3+2i&3&1+i\\
+1+4i&1&-1+2i\\
&3&1+i\\
-5+2i&0&-1-2i\\
&1&1+i\\
&2&-1+2i\\
-1+6i&0&-3\\
&1&1+i,\ -1+2i
\end{array}
\]

\SourceLeaf{143}%
\[
\begin{array}{r|c|l}
\text{Modulus.}&\text{Character.}&\text{Numbers.}\\\hline
-1+6i&2&-1-2i\\
+5+4i&0&1+i\\
&1&-3\\
&3&-1+2i,\ -1-2i\\
-7&0&-3\\
&1&-1+2i,\ 3-2i\\
&2&1+i\\
&3&-1-2i,\ 3+2i\\
+7+2i&0&1+i,\ 3+2i,\ 3-2i,\ 1-4i\\
&1&-3\\
&2&-1-2i,\ 1+4i\\
&3&-1+2i\\
-5+6i&0&1+i,\ -3,\ 3+2i,\ 3-2i\\
&1&1-4i\\
&2&1+4i\\
&3&-1+2i,\ -1-2i\\
-3+8i&0&-1+2i,\ 3-2i,\ 1-4i\\
&1&1+i,\ 3+2i\\
&2&-3\\
&3&-1-2i,\ 1+4i,\ -5+2i\\
+5+8i&0&-1-2i\\
&1&-5-2i,\ -1+6i\\
&2&-1+2i,\ 3-2i\\
&3&1+i,\ -3,\ 3+2i,\ 1+4i,\ 1-4i\\
+9+4i&0&-1+2i,\ 3+2i\\
&1&1+i,\ -1-2i,\ 3-2i\\
&2&-3,\ 1+4i\\
&3&1-4i,\ -5+2i\\
-1+10i&0&1+i,\ -1+2i,\ -1-2i,\ 3+2i\\
&1&-3\\
&2&3-2i,\ -5+2i,\ 5-4i\\
&3&1+4i,\ 1-4i
\end{array}
\]

\SourceLeaf{144}%
\[
\begin{array}{r|c|l}
\text{Modulus.}&\text{Character.}&\text{Numbers.}\\\hline
+3+10i&1&1+i,\ -1-2i,\ 1-4i\\
&2&-3,\ 3+2i,\ 1+4i,\ -5-2i\\
&3&-1+2i,\ 3-2i\\
-7+8i&0&1+i,\ -7\\
&1&3+2i,\ 3-2i,\ 1-4i,\ -5-2i\\
&2&-1-2i,\ 1+4i,\ -5+2i,\ -1-6i\\
&3&-1+2i,\ -3,\ -1+6i\\
-11&0&-3\\
&1&1+i,\ 3-2i,\ 1+4i,\ -5+2i,\ 5+4i\\
&2&-1+2i,\ -1-2i\\
&3&3+2i,\ 1-4i,\ -5-2i,\ 5-4i\\
-11+4i&0&1+i,\ -1+2i,\ 3+2i,\ 5+4i\\
&1&-1-2i,\ -1+6i\\
&2&-5+2i\\
&3&-3,\ 3-2i,\ 1+4i,\ 1-4i,\ -5-2i\\
+7+10i&0&1+4i,\ 1-4i,\ -1+6i,\ -1-6i\\
&1&-1+2i,\ 3+2i,\ -5+2i\\
&2&1+i,\ 3-2i\\
&3&-1-2i,\ -3,\ -5-2i\\
+11+6i&0&1+i,\ -1+2i,\ -3,\ 1+4i,\ 1-4i,\ -7\\
&1&-1-2i,\ 3+2i,\ 3-2i\\
&2&-5-2i,\ -1+6i,\ 5-4i\\
&3&-5+2i,\ 5+4i,\ 7-2i.
\end{array}
\]

\Article{63}
We shall now seek, by examining examples, common criteria for the moduli for which a given prime number has the same character. We always suppose the moduli to be primary among their associates, that is, numbers $a+bi$ for which either $a\equiv1,b\equiv0$ or $a\equiv3,b\equiv2\pmod4$.

\Needspace{15\baselineskip}
For the number $1+i$, with which we begin, the rule suggested by the examples is more easily grasped if we separate moduli of the first kind, for which $a\equiv1,b\equiv0$, from moduli of the second kind, for which $a\equiv3,b\equiv2$. With the help of the table in the preceding article, we find the following correspondences:
\SourceLeaf{145}%
\[
\begin{array}{c|l}
\text{Character}&\text{Moduli of the first kind.}\\\hline
0&5+4i,\ -7+8i,\ -7-8i,\ -11+4i\\
1&1-4i,\ -3+8i,\ -3-8i,\ 9+4i,\ -11\\
2&5-4i,\ -7,\ -11-4i\\
3&-3,\ 1+4i,\ 5+8i,\ 5-8i,\ 9-4i
\end{array}
\]
If we consider these seventeen examples carefully, in all of them we find the character $\equiv\frac14(a-b-1)\pmod4$.

Likewise, the correspondences are
\[
\begin{array}{c|l}
\text{Character}&\text{Moduli of the second kind.}\\\hline
0&3-2i,\ -1-6i,\ 7+2i,\ -5+6i,\ -1+10i,\ 11+6i\\
1&-5+2i,\ -1+6i,\ 7-2i,\ -1-10i,\ 3+10i\\
2&-1+2i,\ -5-2i,\ 3-10i,\ 7+10i\\
3&-1-2i,\ 3+2i,\ -5-6i,\ 7-10i,\ 11-6i
\end{array}
\]
In all these twenty examples, with a little attention, the character is found to be $\equiv\frac14(a-b-5)\pmod4$.

These two rules can easily be combined into one valid for both kinds of moduli, if we consider that $\frac14bb$ is $\equiv0$ for moduli of the first kind and $\equiv1\pmod4$ for those of the second. Thus the character of $1+i$ with respect to any prime modulus that is primary among its associates is $\equiv\frac14(a-b-1-bb)\pmod4$.

We should note in passing that, since $(b+1)^2$ always has the form $8n+1$, or, equivalently, $\frac14(2b+bb)$ is even, this character is always even or odd according as $\frac14(a+b-1)$ is even or odd. This agrees with the rule for the quadratic character stated in Article~58.

Since $\frac14(a-b-1),\frac14(a-b+3)$ are integers, one even and the other odd, their product will be even, or, equivalently, $\frac18(a-b-1)(a-b+3)\equiv0\pmod4$. Hence the following expression can also be used in place of the one given for the biquadratic character:
\[
\frac14(a-b-1-bb)-\frac18(a-b-1)(a-b+3)=\frac18(-aa+2ab-3bb+1)
\]
This form also has the advantage that it is not restricted to primary moduli, but supposes only that $a$ is odd and $b$ even. For under this supposition either $a+bi$ or $-a-bi$ will evidently be primary among its associates, and the value of that formula is the same for either modulus.

\Article{64}
\SourceLeaf{146}%
Starting from the last rule obtained in the preceding article, we find
\[
\begin{array}{c|l}
\text{Number}&\text{Character}\equiv\\\hline
-1+i&\frac18(aa+2ab-bb-1)\\
-1-i&\frac18(-aa+2ab+bb+1)\\
+1-i&\frac18(aa+2ab+3bb-1)
\end{array}
\]

This follows at once from the fact that the character of $i$ is $\frac14(aa+bb-1)$, while that of $-1$ is $\frac12(aa+bb-1)\equiv\frac12bb$, since $aa-1$ always has the form $8n$. These four rules, although so far obtained by examining examples, are evidently connected in such a way that, as soon as the proof of one has been completed, the other three will have been proved at the same time. It is scarcely necessary to point out that these rules too suppose only that $a$ is odd and $b$ even.

If we are willing to use formulas restricted to primary moduli, we can use the following form:
\[
\begin{array}{c|l}
\text{Number}&\text{Character}\equiv\\\hline
-1+i&\frac14(-a-b+1-bb)\\
-1-i&\frac14(a-b-1+bb)\\
+1-i&\frac14(-a-b+1+bb)
\end{array}
\]

The simplest formulas result if, as we did at the beginning of our examination of examples, we distinguish moduli of the first and second kinds. The characters are
\[
\begin{array}{c|c|c}
\text{Number}&\text{For moduli of the first kind}&\text{For moduli of the second kind}\\\hline
-1+i&\frac14(-a-b+1)&\frac14(-a-b-3)\\
-1-i&\frac14(a-b-1)&\frac14(a-b+3)\\
+1-i&\frac14(-a-b+1)&\frac14(-a-b+5)
\end{array}
\]

\Article{65}
For the number $-1+2i$, to which we now proceed, we shall likewise use the same distinction between those moduli $a+bi$ for which $a\equiv1,b\equiv0$ and those for which $a\equiv3,b\equiv2$. The table in Article~62 shows that, with respect to that number, the following correspondences hold:
\SourceLeaf{147}%
\[
\begin{array}{c|l}
\text{Character}&\text{Moduli of the first kind}\\\hline
0&-3+8i,\ +5-8i,\ +9+4i,\ -11+4i\\
1&+1+4i,\ +5-4i,\ -7,\ -3-8i\\
2&+1-4i,\ +5+8i,\ -7-8i,\ -11\\
3&-3,\ +5+4i,\ +9-4i,\ -7+8i,\ -11-4i
\end{array}
\]

Reducing each of these moduli to its absolutely least residue modulo $-1+2i$, we observe that all those to which character $0$ corresponds are $\equiv1$; those to which character $1$ corresponds are $\equiv i$; those whose character is $2$ become $\equiv-1$; finally, all those whose character is $3$ become $\equiv-i$. But the characters of $1,i,-1,-i$ for the modulus $-1+2i$ are themselves $0,1,2,3$, respectively. Thus, in all these $17$ examples, the character of $-1+2i$ with respect to a modulus $a+bi$ of the first kind is identical with the character of that number with respect to the modulus $-1+2i$.

Likewise, with the help of the table, we find the correspondences
\[
\begin{array}{c|l}
\text{Character}&\text{Moduli of the second kind}\\\hline
0&+3+2i,\ -5-2i,\ -1+10i,\ -1-10i,\ +11+6i\\
1&+3-2i,\ -1+6i,\ -5-6i,\ +7+10i,\ +7-10i\\
2&-5+2i,\ -1-6i,\ +7-2i\\
3&-1-2i,\ +7+2i,\ -5+6i,\ +3+10i,\ +3-10i,\ +11-6i
\end{array}
\]

Reducing these moduli to their least residues modulo $-1+2i$, all those to which the characters $0,1,2,3$ respectively correspond are found congruent to $-1,-i,+1,+i$. But when, conversely, $-1+2i$ is taken as the modulus, these very numbers have the characters $2,3,0,1$, respectively. Consequently, in all these $19$ examples, the character of $-1+2i$ with respect to a modulus of the second kind differs by two units from the character of that number with respect to $-1+2i$ taken as the modulus.

Moreover, it is readily seen that entirely similar results will hold for $-1-2i$.

\Article{66}
For the number $-3$, we omit the distinction between moduli of the first and second kinds, since the result shows that it is superfluous here. Thus the correspondences are
\SourceLeaf{148}%
\[
\begin{array}{c|l}
\text{Character}&\text{Moduli}\\\hline
0&\begin{gathered}-1+6i,\ -1-6i,\ -7,\ -5+6i,\\-5-6i,\ -11,\ 11+6i,\ 11-6i\end{gathered}\\[3pt]
1&\begin{gathered}-1-2i,\ 1-4i,\ -5+2i,\ 5+4i,\ 7+2i,\\5-8i,\ -1+10i,\ -7-8i,\ -11-4i,\ 7-10i\end{gathered}\\[3pt]
2&\begin{gathered}3+2i,\ 3-2i,\ -3+8i,\ -3-8i,\\9+4i,\ 3+10i,\ 3-10i\end{gathered}\\[3pt]
3&\begin{gathered}-1+2i,\ 1+4i,\ -5-2i,\ 5-4i,\ 7-2i,\\5+8i,\ -1-10i,\ -7+8i,\ -11+4i,\ 7+10i\end{gathered}
\end{array}
\]

\Needspace{12\baselineskip}
Reducing these moduli to their least residues modulo $3$, we see that those to which character $0$ corresponds are partly $\equiv1$, partly $\equiv-1$; those whose character is $1$ become either $\equiv1-i$ or $\equiv-1+i$; those whose character is $2$ become either $\equiv i$ or $\equiv-i$; finally, those to which character $3$ belongs are either $\equiv1+i$ or $\equiv-1-i$. From this examination of examples we therefore conclude that the character of $-3$ for a modulus that is a prime number primary among its associates is identical with the character of that very number when $3$, or equivalently $-3$, is considered as the modulus.

\Article{67}
Examining examples similarly for other prime numbers, we find that $3\pm2i,-1\pm6i,7\pm2i,-5\pm6i$, etc., give theorems similar to the one reached in Article~65 for $-1+2i$, whereas $1\pm4i,5\pm4i,-3\pm8i,5\pm8i,9\pm4i$, etc., behave in the same way as $-3$. The examination of examples thus leads to a most elegant theorem,. which, by analogy with the theory of quadratic residues in the arithmetic of real numbers, may be called the \textsc{Fundamental Theorem} of the theory of biquadratic residues, namely:

\emph{Let $a+bi,a^{\prime}+b^{\prime}i$ denote distinct prime numbers, primary among their respective associates, that is, congruent to unity modulo $2+2i$. The biquadratic character of $a+bi$ with respect to the modulus $a^{\prime}+b^{\prime}i$ will be identical with the character of $a^{\prime}+b^{\prime}i$ with respect to the modulus $a+bi$, if either both numbers $a+bi,a^{\prime}+b^{\prime}i$, or at least one of them, belong to the first kind, that is, are congruent to unity modulo $4$. On the other hand, those characters will differ from one another by two units if neither number $a+bi,a^{\prime}+b^{\prime}i$ belongs to the first kind, that is, if each is congruent modulo $4$ to $3+2i$.}

\SourceLeaf{149}%
Yet despite the great simplicity of this theorem, its proof must be counted among the most deeply hidden mysteries of higher arithmetic. At least as matters now stand, it can be unravelled only through the most subtle investigations, which would go far beyond the limits of the present paper. We therefore reserve the publication of this proof, as well as the development of the connection between this theorem and those that we had begun to establish by examining examples at the beginning of this paper, for a third paper. Nevertheless, by way of conclusion, we shall give here what is required to prove the theorems proposed in Articles~63.~64.

\Needspace{15\baselineskip}
\Article{68}
We begin with prime numbers $a+bi$ for which $b=0$ (the third species in Article~34). Here, for the number to be primary among its associates, $a$ must therefore be a negative real prime number of the form $-(4n+3)$, for which we shall write $-q$, such as $-3,-7,-11,-19$, etc. Denoting by $\lambda$ the character of $1+i$, with that number taken as the modulus, we must have
\[
i^\lambda\equiv(1+i)^{\frac14(qq-1)}\equiv2^{\frac18(qq-1)}\pdot i^{\frac18(qq-1)}\pmod q
\]
But it is known that $2$ is a quadratic residue or a quadratic nonresidue of $q$ according as $q$ has the form $8n+7$ or the form $8n+3$. From this we conclude that, in general,
\[
2^{\frac12(q-1)}\equiv(-1)^{\frac14(q+1)}\equiv i^{\frac12(q+1)}\pmod q
\]
and consequently, raising to the power with exponent $\frac14(q+1)$,
\[
2^{\frac18(qq-1)}\equiv i^{\frac18(q+1)^2}\pmod q
\]
The preceding equation therefore takes the form
\[
i^\lambda\equiv i^{\frac18(q+1)^2+\frac18(qq-1)}\equiv i^{\frac14(qq+q)}\pmod q
\]
whence it follows that
\[
\lambda\equiv\frac14(qq+q)\equiv\frac14(q+1)^2-\frac14(q+1)\pmod4
\]
or, since $\frac14(q+1)^2\equiv0\pmod4$, $\lambda\equiv-\frac14(q+1)\equiv\frac14(a-1)\pmod4$. This is precisely the theorem of Article~63 for the case $b=0$.

\SourceLeaf{150}%

\newpage
\Article{69}
Moduli $a+bi$ for which $b=0$ does not hold (numbers of the fourth species in Art.~34) are much harder to deal with, however, and several investigations must come first. We shall denote the norm $aa+bb$, which will be a real prime of the form $4n+1$, by $p$.

Let $S$ denote the collection of all simply least residues for the modulus $a+bi=m$, with zero excluded, so that the count of the numbers contained in $S$ is $=p-1$. Let $x+yi$ denote any number of this system, and put $ax+by=\xi,ay-bx=\eta$. Then $\xi,\eta$ will be integers lying between the bounds $0$ and $p$, \emph{excluding the bounds}. For in the present case, where $a,b$ are relatively prime, the formulas of Art.~45, namely $\eta\equiv k\xi,\xi\equiv-k\eta\pmod p$, show that neither of the numbers $\xi,\eta$ can be $=0$ unless the other vanishes at the same time, so that $x=0,y=0$, a combination we have already excluded. Thus the criterion for a number $x+yi$ to be contained in $S$ is that the four numbers $\xi,\eta,p-\xi,p-\eta$ be positive.

We further observe that $\xi=\eta$ cannot hold for any such number. For it would follow that $p(x+y)=a(\xi+\eta)+b(\xi-\eta)=2a\xi$, which is absurd, since none of the factors $2,a,\xi$ is divisible by $p$. Similarly, the equation $p(x-y+a+b)=2a\xi+(a+b)(p-\xi-\eta)$ shows that $\xi+\eta=p$ cannot hold. Since the numbers $\xi-\eta,p-\xi-\eta$ must therefore be either positive or negative, we obtain from this a subdivision of the system $S$ into four collections $C,C^{\prime},C^{\prime\prime},C^{\prime\prime\prime}$, assigning the numbers as follows:
\[
\begin{array}{c|ll}
\text{Into collection}&\multicolumn{2}{c}{\text{Numbers for which}}\\\hline
C&\xi-\eta\text{ positive},&p-\xi-\eta\text{ positive}\\
C^{\prime}&\xi-\eta\text{ positive},&p-\xi-\eta\text{ negative}\\
C^{\prime\prime}&\xi-\eta\text{ negative},&p-\xi-\eta\text{ negative}\\
C^{\prime\prime\prime}&\xi-\eta\text{ negative},&p-\xi-\eta\text{ positive}
\end{array}
\]

The criterion for a number of the collection $C$ is thus, strictly speaking, sixfold: the six numbers $\xi,\eta,p-\xi,p-\eta,\xi-\eta,p-\xi-\eta$ must be positive. But conditions $2,5$ and $6$ evidently already imply the others. The same applies to the collections $C^{\prime},C^{\prime\prime},C^{\prime\prime\prime}$, so that the complete criteria are threefold, namely:
\SourceLeaf{151}%
\[
\begin{array}{c|lll}
\text{For collection}&\multicolumn{3}{c}{\text{The following numbers must be positive}}\\\hline
C&\eta,&\xi-\eta,&p-\xi-\eta\\
C^{\prime}&p-\xi,&\xi-\eta,&\xi+\eta-p\\
C^{\prime\prime}&p-\eta,&\eta-\xi,&\xi+\eta-p\\
C^{\prime\prime\prime}&\xi,&\eta-\xi,&p-\xi-\eta
\end{array}
\]

\Needspace{10\baselineskip}
Even without our pointing it out, anyone will readily understand that, in the geometric representation of complex numbers (see Art.~39), the numbers of the system $S$ lie inside the square whose sides join the points representing the numbers $0,a+bi,(1+i)(a+bi),i(a+bi)$, and that the subdivision of the system $S$ corresponds to the division of the square by its diagonals. Here, however, we have preferred to use purely arithmetical reasoning, leaving illustration by a geometric representation to the experienced reader for the sake of brevity.

\Needspace{22\baselineskip}
\Article{70}
If four complex numbers $r=x+yi,r^{\prime}=x^{\prime}+y^{\prime}i,r^{\prime\prime}=x^{\prime\prime}+y^{\prime\prime}i,r^{\prime\prime\prime}=x^{\prime\prime\prime}+y^{\prime\prime\prime}i$ are related in such a way that $r^{\prime}=m+ir,r^{\prime\prime}=m+ir^{\prime}=(1+i)m-r,r^{\prime\prime\prime}=m+ir^{\prime\prime}=im-ir$, and the first, $r$, is supposed to belong to the collection $C$, then the others $r^{\prime},r^{\prime\prime},r^{\prime\prime\prime}$ will belong respectively to the collections $C^{\prime},C^{\prime\prime},C^{\prime\prime\prime}$. For, putting $\xi=ax+by,\eta=ay-bx,\xi^{\prime}=ax^{\prime}+by^{\prime},\eta^{\prime}=ay^{\prime}-bx^{\prime},\xi^{\prime\prime}=ax^{\prime\prime}+by^{\prime\prime},\eta^{\prime\prime}=ay^{\prime\prime}-bx^{\prime\prime},\xi^{\prime\prime\prime}=ax^{\prime\prime\prime}+by^{\prime\prime\prime},\eta^{\prime\prime\prime}=ay^{\prime\prime\prime}-bx^{\prime\prime\prime}$, we find
\[
\begin{aligned}
\eta&=p-\xi^{\prime}=p-\eta^{\prime\prime}=\xi^{\prime\prime\prime}\\
\xi-\eta&=\xi^{\prime}+\eta^{\prime}-p=\eta^{\prime\prime}-\xi^{\prime\prime}=p-\xi^{\prime\prime\prime}-\eta^{\prime\prime\prime}\\
p-\xi-\eta&=\xi^{\prime}-\eta^{\prime}=\xi^{\prime\prime}+\eta^{\prime\prime}-p=\eta^{\prime\prime\prime}-\xi^{\prime\prime\prime}
\end{aligned}
\]
from which the truth of the theorem follows at once by the criteria. Since $r=m+ir^{\prime\prime\prime}$ holds again, it is easy to see that, if $r$ is supposed to belong to $C^{\prime}$, the numbers $r^{\prime},r^{\prime\prime},r^{\prime\prime\prime}$ belong respectively to $C^{\prime\prime},C^{\prime\prime\prime},C$; if it belongs to $C^{\prime\prime}$, they belong to $C^{\prime\prime\prime},C,C^{\prime}$; and finally, if it belongs to $C^{\prime\prime\prime}$, they belong to $C,C^{\prime},C^{\prime\prime}$.

At the same time, we conclude that the individual collections $C,C^{\prime},C^{\prime\prime},C^{\prime\prime\prime}$ contain equally many numbers, namely $\frac14(p-1)$.

\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. 37}{en-paper-five-native151-art37}\centerline{\textbf{37.}}\nobreak\smallskip
\textsc{Theorem.} \emph{Let $k$ denote an integer not divisible by $m$. If each number of the collection $C$ is multiplied by $k$, and the simply least residues of the products modulo
\SourceLeaf{152}%
$m$ are distributed among the collections $C,C^{\prime},C^{\prime\prime},C^{\prime\prime\prime}$, with the counts of the residues belonging to these individual collections denoted respectively by $c,c^{\prime},c^{\prime\prime},c^{\prime\prime\prime}$, then the character of the number $k$ with respect to the modulus $m$ will be $\equiv c^{\prime}+2c^{\prime\prime}+3c^{\prime\prime\prime}\pmod4$.}

\Needspace{22\baselineskip}
\emph{Proof.} Let those $c$ least residues belonging to $C$ be $\alpha,\beta,\gamma,\delta$, etc.; next, let the $c^{\prime}$ residues belonging to $C^{\prime}$ be $m+i\alpha^{\prime},m+i\beta^{\prime},m+i\gamma^{\prime},m+i\delta^{\prime}$, etc.; further, let the $c^{\prime\prime}$ residues belonging to $C^{\prime\prime}$ be $(1+i)m-\alpha^{\prime\prime},(1+i)m-\beta^{\prime\prime},(1+i)m-\gamma^{\prime\prime},(1+i)m-\delta^{\prime\prime}$, etc.; and finally, let the $c^{\prime\prime\prime}$ residues belonging to $C^{\prime\prime\prime}$ be $im-i\alpha^{\prime\prime\prime},im-i\beta^{\prime\prime\prime},im-i\gamma^{\prime\prime\prime},im-i\delta^{\prime\prime\prime}$, etc. Now consider four products, namely:
\begin{enumerate}
\GaussNewcommand{\labelenumi}{\arabic{enumi})}
\item the product of all $\frac14(p-1)$ numbers constituting the collection $C$:
\item the product of the products obtained by multiplying each of these numbers by $k$;
\item the product of the least residues of these products, namely of the numbers $\alpha,\beta,\gamma,\delta$, etc., $m+i\alpha^{\prime},m+i\beta^{\prime}$, etc., etc.
\item the product of all $c+c^{\prime}+c^{\prime\prime}+c^{\prime\prime\prime}$ numbers $\alpha,\beta,\gamma,\delta$, etc., $\alpha^{\prime},\beta^{\prime},\gamma^{\prime},\delta^{\prime}$, etc., $\alpha^{\prime\prime},\beta^{\prime\prime},\gamma^{\prime\prime},\delta^{\prime\prime}$, etc.
\end{enumerate}
Denoting these four products in order by $P,P^{\prime},P^{\prime\prime},P^{\prime\prime\prime}$, we evidently have
\[
\begin{gathered}
P^{\prime}=k^{\frac14(p-1)}P,\quad P^{\prime}\equiv P^{\prime\prime},\quad
P^{\prime\prime}\equiv P^{\prime\prime\prime}i^{c^{\prime}+2c^{\prime\prime}+3c^{\prime\prime\prime}}\pmod m
\end{gathered}
\]
and therefore
\[
Pk^{\frac14(p-1)}\equiv P^{\prime\prime\prime}i^{c^{\prime}+2c^{\prime\prime}+3c^{\prime\prime\prime}}\pmod m
\]

It is easy to see, however, that the numbers $\alpha^{\prime},\allowbreak\beta^{\prime},\allowbreak\gamma^{\prime},\allowbreak\delta^{\prime}$, etc., $\alpha^{\prime\prime},\allowbreak\beta^{\prime\prime},\allowbreak\gamma^{\prime\prime},\allowbreak\delta^{\prime\prime}$, etc., $\alpha^{\prime\prime\prime},\allowbreak\beta^{\prime\prime\prime},\allowbreak\gamma^{\prime\prime\prime},\allowbreak\delta^{\prime\prime\prime}$, etc., all belong to the collection $C$, and are distinct both from one another and from the numbers $\alpha,\allowbreak\beta,\allowbreak\gamma,\allowbreak\delta$, etc., just as the latter themselves are distinct from one another. All these numbers taken together, disregarding their order, must therefore be exactly the same as all the numbers constituting the collection $C$. Hence we conclude that $P=P^{\prime\prime\prime}$, and consequently
\[
Pk^{\frac14(p-1)}\equiv Pi^{c^{\prime}+2c^{\prime\prime}+3c^{\prime\prime\prime}}\pmod m
\]
Finally, since none of the individual factors of the product $P$ is divisible by $m$, we conclude that
\[
k^{\frac14(p-1)}\equiv i^{c^{\prime}+2c^{\prime\prime}+3c^{\prime\prime\prime}}\pmod m
\]
so that $c^{\prime}+2c^{\prime\prime}+3c^{\prime\prime\prime}$ will be the character of the number $k$ with respect to the modulus $m$. Q.~E.~D.

\SourceLeaf{153}%
\Article{72}
To apply the general theorem of the preceding article to the number $1+i$, we must subdivide the collection $C$ again into two smaller collections $G$ and $G^{\prime}$. We shall assign to the collection $G$ those numbers $x+yi$ for which $ax+by=\xi$ is less than $\frac12p$, and to the other collection $G^{\prime}$ those for which $\xi$ is greater than $\frac12p$. We shall denote the counts of the numbers contained in the collections $G,G^{\prime}$ respectively by $g,g^{\prime}$, so that $g+g^{\prime}=\frac14(p-1)$.

The complete criterion for numbers belonging to $G$ is therefore that the three numbers $\eta,\xi-\eta,p-2\xi$ be positive. For the third condition for the collection $C$, requiring $p-\xi-\eta$ to be positive, is already implicitly contained in these conditions, since $p-\xi-\eta=(\xi-\eta)+(p-2\xi)$. Similarly, the complete criterion for numbers belonging to $G^{\prime}$ consists in positive values of the three numbers $\eta,p-\xi-\eta,2\xi-p$.

It follows easily that the product of any number of the collection $G$ by the number $1+i$ belongs to the collection $C^{\prime\prime\prime}$. For, putting
\[
\begin{gathered}
(x+yi)(1+i)=x^{\prime}+y^{\prime}i,\quad\text{and}\quad ax^{\prime}+by^{\prime}=\xi^{\prime},\ ay^{\prime}-bx^{\prime}=\eta^{\prime},\ \text{we find}\\
\xi^{\prime}=\xi-\eta,\quad\eta^{\prime}-\xi^{\prime}=2\eta,\quad p-\xi^{\prime}-\eta^{\prime}=p-2\xi
\end{gathered}
\]
that is, the criterion for the number $x+yi$ to belong to the collection $G$ is identical with the criterion for the number $x^{\prime}+y^{\prime}i$ to belong to the collection $C^{\prime\prime\prime}$.

In precisely the same way, it is shown that the product of any number of the collection $G^{\prime}$ by $1+i$ belongs to the collection $C^{\prime\prime}$.

\Needspace{12\baselineskip}
Thus, if in the preceding article we give $k$ the value $1+i$, we have $c=0,c^{\prime}=0,c^{\prime\prime}=g^{\prime},c^{\prime\prime\prime}=g$, and the character of the number $1+i$ becomes $3g+2g^{\prime}=\frac12(p-1)+g$. Since the characters of the numbers $i,-1$ are $\frac14(p-1),\frac12(p-1)$, the characters of the numbers $-1+i,-1-i,1-i$ will respectively be $\frac34(p-1)+g,g,\frac14(p-1)+g$. The whole matter now turns, therefore, on determining the number $g$.

\newpage
\Article{73}
What we have set out in Arts.~69---72 is, strictly speaking, independent of the assumption that $m$ is a primary number. From now on, however, we shall at least suppose that $a$ is odd and $b$ even, and further that $a,b$ and $a-b$ are positive numbers. First of all, we must establish the bounds on the values of $x$ in the collection $G$.

\SourceLeaf{154}%
Putting $ay-bx=\eta,(a+b)x-(a-b)y=\zeta,p-2ax-2by=\theta$, the criterion for numbers $x+yi$ to belong to the collection $G$ consists in the three conditions that $\eta,\zeta,\theta$ be positive numbers. Since $px=(a-b)\eta+a\zeta,p(a-2x)=a\theta+2b\eta$, it is evident that $x$ and $2a-x$ must be positive numbers, or that $x$ must equal one of the numbers $1,2,3\ldots\frac12(a-1)$. Further, since $(a-b)\theta=2b\zeta+p(a-b-2x)$, it is clear that, as long as $x$ is less than $\frac12(a-b)$, the second condition (requiring $\zeta$ to be positive) already implies the third (that $\theta$ must be positive). Conversely, whenever $x$ is greater than $\frac12(a-b)$, the second condition is already contained in the third. Thus, for the values $x$ takes in $1,2,3\ldots\frac12(a-b-1)$, we need only ensure that $\eta$ and $\zeta$ are positive, or that $y$ is greater than $\frac{bx}{a}$ and less than $\frac{(a+b)x}{a-b}$. For such a given value of $x$, the total count of numbers $x+yi$ is therefore
\[
\left[\frac{(a+b)x}{a-b}\right]-\left[\frac{bx}{a}\right]
\]
if we use the brackets in the same sense in which we have already used them repeatedly elsewhere (compare \emph{Theorematis arithm. dem. nova}, Art.~4, and \emph{Theorematis fund. in doctr. de residuis quadr.} etc., \emph{Algorithm. nov.}, Art.~3). For the values $x$ takes in $\frac12(a-b+1),\frac12(a-b+3)\dotsfour\frac12(a-1)$, on the other hand, it suffices to give $\eta$ and $\theta$ positive values, or to make $y$ greater than $\frac{bx}{a}$ and less than $\frac{p-2ax}{2b}$, or $\frac12b+\frac{aa-2ax}{2b}$. Thus, for such a given value of $x$, the total count of numbers $x+yi$ is
\[
\left[\frac12b+\frac{aa-2ax}{2b}\right]-\left[\frac{bx}{a}\right]
\]
Hence we conclude that the count of numbers in the collection $G$ is
\[
g=\Sigma\left[\frac{(a+b)x}{a-b}\right]+\Sigma\left[\frac12b+\frac{aa-2ax}{2b}\right]-\Sigma\left[\frac{bx}{a}\right]
\]
where the first sum extends over all integer values of $x$ from $1$ to $\frac12(a-b-1)$, the second from $\frac12(a-b+1)$ to $\frac12(a-1)$, and the third from $1$ to $\frac12(a-1)$.

\Needspace{14\baselineskip}
If we use the symbol $\varphi$ in the same sense as in the place cited (\emph{Theorematis fund.} etc., \emph{Algor. nov.}, Art.~3), namely so that
\[
\varphi(t,u)=\left[\frac{u}{t}\right]+\left[\frac{2u}{t}\right]+\left[\frac{3u}{t}\right]\dotsfour+\left[\frac{t^{\prime}u}{t}\right]
\]
where $t,u$ denote any positive numbers and $t^{\prime}$ the number $[\frac12t]$, then the first term becomes $=\varphi(a-b,a+b)$, and the third $=-\varphi(a,b)$; the second, however, becomes
\SourceLeaf{155}%
\[
=\frac14bb+\Sigma\left[\frac{aa-2ax}{2b}\right]
\]
But, writing the terms in reverse order, we have
\[
\begin{aligned}
\Sigma\left[\frac{aa-2ax}{2b}\right]&=\left[\frac{a}{2b}\right]+\left[\frac{3a}{2b}\right]+\left[\frac{5a}{5b}\right]+\dotsfour+\left[\frac{(b-1)a}{2b}\right]\\
&=\varphi(2b,a)-\varphi(b,a)
\end{aligned}
\]
Our formula therefore takes the following form:
\[
g=\varphi(a-b,a+b)+\varphi(2b,a)-\varphi(a,b)-\varphi(b,a)+\frac14bb
\]

Let us first consider the term $\varphi(a-b,a+b)$, which immediately changes into $\varphi(a-b,2b)+1+2+3+\text{ etc. }+\frac12(a-b-1)$, or into
\[
\varphi(a-b,2b)+\frac18((a-b)^2-1)
\]

Next, since the general theorem gives $\varphi(t,u)+\varphi(u,t)=[\frac12t]\pdot[\frac12u]$ when $t,u$ are relatively prime positive integers, we have
\[
\varphi(a-b,2b)=\frac12b(a-b-1)-\varphi(2b,a-b)
\]
and consequently
\[
\varphi(a-b,a+b)=\frac18(aa+2ab-3bb-4b-1)-\varphi(2b,a-b)
\]

Let us arrange the parts of $\varphi(2b,a-b)$ as follows:
\[
\begin{aligned}
&\left[\frac{a-b}{2b}\right]+\left[\frac{3(a-b)}{2b}\right]+\left[\frac{5(a-b)}{2b}\right]+\text{ etc. }+\left[\frac{(b-1)(a-b)}{2b}\right]\\
&+\left[\frac{a-b}{b}\right]+\left[\frac{2(a-b)}{b}\right]+\left[\frac{3(a-b)}{b}\right]+\text{ etc. }+\left[\frac{\frac12b(a-b)}{b}\right]
\end{aligned}
\]
The second series evidently becomes
\[
\begin{aligned}
&=\varphi(b,a-b)=\varphi(b,a)-1-2-3-\text{ etc. }-\frac12b\\
&=\varphi(b,a)-\frac18(bb+2b)
\end{aligned}
\]
We write the first series, with the order of its terms reversed, as follows:
\[
\begin{aligned}
&\left[\frac12(a+1-b)-\frac{a}{2b}\right]+\left[\frac12(a+3-b)-\frac{3a}{2b}\right]\\
&+\left[\frac12(a+5-b)-\frac{5a}{2b}\right]+\text{etc.}+\left[\frac12(a-1)-\frac{(b-1)a}{2b}\right]
\end{aligned}
\]
This expression. Since, with $t$ denoting an integer and $u$ a fraction, we generally have $[t-u]=t-1-[u]$, it changes into the following:
\[
\begin{aligned}
&\frac18b(2a-4-b)-\left[\frac{a}{2b}\right]-\left[\frac{3a}{2b}\right]-\left[\frac{5a}{2b}\right]-\text{ etc. }-\left[\frac{(b-1)a}{2b}\right]\\
&=\frac18b(2a-4-b)-\varphi(2b,a)+\varphi(b,a)
\end{aligned}
\]

\SourceLeaf{156}%
Hence
\[
\varphi(2b,a-b)=2\varphi(b,a)-\varphi(2b,a)+\frac14b(a-3-b)
\]
and therefore
\[
\varphi(a-b,a+b)=\varphi(2b,a)-2\varphi(b,a)+\frac18(aa-bb+2b-1)
\]
Substituting this value in the formula for $g$ given above, and also substituting $\varphi(a,b)+\varphi(b,a)=\frac14b(a-1)$, we obtain
\[
g=2\varphi(2b,a)-2\varphi(b,a)+\frac18(aa-2ab+bb+4b-1)
\]

\newpage
\Article{74}
Precisely similar reasoning deals with the case where $a$, $b$ remain positive but $a-b$ is negative, or $b-a$ positive. The equations $p(a-2x)=2b\eta+a\theta$, $p(b-a+2x)=2b\zeta+(b-a)\theta$ show that $\frac12a-x$ and $x+\frac12(b-a)$ must be positive, and hence that $x$ must equal one of the numbers $-\frac12(b-a-1),-\frac12(b-a-3),-\frac12(b-a-5)\dotsfour+\frac12(a-1)$. Further, the equation $px+(b-a)\eta=a\zeta$ shows that, for negative values of $x$, the condition requiring $\eta$ to be positive is already contained in the condition requiring $\zeta$ to be positive, whereas the reverse holds whenever $x$ is given a positive value. Thus the values of $y$, for a fixed negative value of $x$, must lie between $\frac{(a+b)x}{a-b}$ and $\frac{p-2ax}{2b}$, whereas for a positive value of $x$ they must lie between $\frac{bx}{a}$ and $\frac{p-2ax}{2b}$. For $x=0$, these bounds are evidently $0$ and $\frac{p-2ax}{2b}$, with the value $y=0$ itself excluded. Hence
\[
g=-\Sigma\left[\frac{(a+b)x}{a-b}\right]+\Sigma\left[\frac12b+\frac{aa-2ax}{2b}\right]-\Sigma\left[\frac{bx}{a}\right]
\]
where the first sum extends over all negative values of. $x$ from $-1$ to $-\frac12(b-a-1)$; the second over all values of $x$ from $-\frac12(b-a-1)$ to $\frac12(a-1)$; and the third over all positive values of $x$ from $+1$ to $\frac12(a-1)$. In this way the first sum gives $-\varphi(b-a,b+a)$, the second, as in the preceding article, $\frac14bb+\varphi(2b,a)-\varphi(b,a)$, and finally the third $-\varphi(a,b)$; thus we have
\[
g=-\varphi(b-a,b+a)+\varphi(2b,a)-\varphi(b,a)-\varphi(a,b)+\frac14bb
\]
Now, in the same way as in the preceding article, we obtain
\SourceLeaf{157}%
\[
\begin{aligned}
\varphi(b-a,b+a)&=\varphi(b-a,2b)-\frac18((b-a)^2-1)\\
&=\frac18(3bb-2ab-aa-4b+1)-\varphi(2b,b-a)
\end{aligned}
\]
as well as
\[
\varphi(2b,b-a)=\varphi(2b,a)-2\varphi(b,a)+\frac14b(b-1-a)
\]
and consequently
\[
\varphi(b-a,b+a)=2\varphi(b,a)-\varphi(2b,a)+\frac18(bb-aa-2b+1)
\]
and finally
\[
g=2\varphi(2b,a)-2\varphi(b,a)+\frac18(aa-2ab+bb+4b-1)
\]
It is therefore proved that the same formula for $g$ holds whether $a-b$ is positive or negative, provided that $a$, $b$ are positive.

\Article{75}
To obtain a further reduction, we put
\[
\begin{aligned}
L&=\left[\frac{a}{2b}\right]+\left[\frac{2a}{2b}\right]+\left[\frac{3a}{2b}\right]+\text{etc.}+\left[\frac{\frac12ba}{2b}\right]\\
M&=\left[\frac{(\frac12b+1)a}{2b}\right]+\left[\frac{(\frac12b+2)a}{2b}\right]+\left[\frac{(\frac12b+3)a}{2b}\right]+\text{etc.}+\left[\frac{ba}{2b}\right]\\
N&=\left[\frac{a+b}{2b}\right]+\left[\frac{2a+b}{2b}\right]+\left[\frac{3a+b}{2b}\right]+\text{etc.}+\left[\frac{\frac12ba+b}{2b}\right]
\end{aligned}
\]
It is easy to see that $[u]+[u+\frac12]=[2u]$ holds in general, whatever real quantity $u$ denotes. Thus $L+N=\varphi(b,a)$, and since evidently $L+M=\varphi(2b,a)$, we have
\[
\varphi(2b,a)-\varphi(b,a)=M-N
\]

Further, it is evident that the sum of the first term of the series $N$ and the next-to-last term of the series $M$, namely $\left[\frac{a+b}{2b}\right]+\left[\frac{(b-1)a}{2b}\right]$, is $=\frac12(a-1)$, and that the same sum is formed by the second term of the series $N$ and the third-to-last term of the series $M$, and so on. Since the last term of the series $M$ is also $=\frac12(a-1)$, while the last term of the series $N$ is $=\left[\frac{a+2}{4}\right]=\frac14(a\mp1)$, with the upper or lower sign applying according as $a$ is of the form $4n+1$ or $4n-1$, we have
\[
M+N=\frac14(a-1)b+\frac14(a\mp1)
\]
and therefore
\[
\varphi(2b,a)-\varphi(b,a)=\frac14(a-1)b+\frac14(a\mp1)-2N
\]

\SourceLeaf{158}%
Thus the formula for $g$ found in Arts.~73 and 74 becomes
\[
g=\frac18((a+b)^2-1)+2n-4N
\]
putting $a\mp1=4n$, where $n$ will be an integer. Since this gives $1=16nn-8an+aa$, this formula can also be written as follows:
\[
g=\frac18(-aa+2ab+bb+1)+4(\frac12(a+1)n-nn-N)
\]
Since $g$ is the character of the number $-1-i$ for the modulus $a+bi$, this character is therefore $\equiv\frac18(-aa+2ab+bb+1)\pmod4$. This is precisely the theorem found above (Art.~64) by examining examples, and the theorems concerning the characters of the numbers $1+i$, $1-i$, $-1+i$ follow from it at once. Thus these four theorems have now been rigorously proved for the case where $a$ and $b$ are positive.

\Needspace{16\baselineskip}
\Article{76}
If $a$ remains positive and $b$ is negative, put $b=-b^{\prime}$, so that $b^{\prime}$ is positive. It is now proved that, for the modulus $a+b^{\prime}i$, the character of the number $-1-i$ is $\equiv\frac18(-aa+2ab^{\prime}+b^{\prime}b^{\prime}+1)\pmod4$. Hence the character of the number $-1+i$ for the modulus $a-b^{\prime}i$, by the theorem stated in Art.~62, is $\equiv\frac18(aa-2ab^{\prime}-b^{\prime}b^{\prime}-1)$, that is, the character of the number $-1+i$ for the modulus $a+bi$ becomes $\equiv\frac18(aa+2ab-bb-1)$. This is precisely the theorem stated in Art.~64, from which the other three concerning the characters of the numbers $1+i$, $1-i$, $-1-i$ follow at once. Thus these theorems are also proved for the case where $b$ is negative, that is, for all cases where $a$ is positive.

Finally, if $a$ is negative, put $a=-a^{\prime}$, $b=-b^{\prime}$. By what has already been proved, the character of the number $1+i$ with respect to the modulus $a^{\prime}+b^{\prime}i$ is $\equiv\frac18(-a^{\prime}a^{\prime}+2a^{\prime}b^{\prime}-3b^{\prime}b^{\prime}+1)\pmod4$, and it makes no difference whether we take the number $a^{\prime}+b^{\prime}i$ or its opposite $-a^{\prime}-b^{\prime}i$ as the modulus. Thus the character of the number $1+i$ with respect to the modulus $a+bi$ is evidently $\equiv\frac18(-aa+2ab-3bb+1)$, and the same applies to the characters of the numbers $1-i$, $-1+i$, $-1-i$.

We therefore conclude that the proof of the theorems concerning the characters of the numbers $1+i$, $1-i$, $-1+i$, $-1-i$ (Arts.~63. 64) is no longer subject to any restriction.
\BookRule{.28\linewidth}

\clearpage\SourceLeaf{159}%
\thispagestyle{empty}
\pdfbookmark[0]{Reviews of His Own Writings}{en-notices-title}\hypertarget{en-notices-title}{}\zlabel{en-notices-title}
\begin{center}
\vspace*{1in}{\Large REVIEWS\par}
\vspace{.4in}{\large OF HIS OWN\par}
\vspace{.4in}{\Large WRITINGS.\par}
\end{center}

\clearpage\SourceLeaf{161}%
\GaussNewcommand{\BookRunningTitle}{Reviews of His Own Writings}
\pdfbookmark[1]{Theorematis arithmetici demonstratio nova. Review 1808 May 12}{en-notice-1808-05-12}
\begin{center}
\rule{.86\linewidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 1808 May 12.\par
\rule{.86\linewidth}{.3pt}
\end{center}

A paper submitted by Professor \textsc{Gauss} to the Royal Society of Sciences on January 15 of this year,
\begin{center}\emph{Theorematis arithmetici demonstratio nova},\end{center}
an account of whose contents we still owe here, concerns the famous fundamental theorem in the theory of quadratic residues, which plays so important a role both throughout \emph{higher arithmetic} and in the neighbouring parts of analysis. As is well known, an integer $a$ is called a \emph{quadratic residue} of the integer $b$ if there are numbers of the form $xx-a$ divisible by $b$, while in the opposite case $a$ is called a \emph{quadratic nonresidue} of $b$. The number $a$ may be positive or negative, whereas $b$ is always regarded as positive. Higher arithmetic teaches that all prime numbers $b$ for which a given number $a$ is a quadratic residue are included in certain linear forms, while other linear forms contain all the primes of which $a$ is a nonresidue. Thus, for example, $-1$ is a quadratic residue of all primes of the form $4n+1$ and a quadratic nonresidue of all primes of the form $4n+3$; further, $+2$ is a quadratic residue of all primes of the forms $8n+1$, $8n+7$, but a quadratic nonresidue of all primes of the forms $8n+3$, $8n+5$. There are infinitely many similar special theorems, but all can be derived by combining the two just mentioned
\SourceLeaf{162}%
with the following general theorem: Two distinct positive (odd) primes, $p$, $q$, always bear the \emph{same} relation to each other (that is, one is a quadratic residue or nonresidue of the other according as the other is a residue or nonresidue of the first) if either both have the form $4n+1$, or at least one does. Their mutual relation is opposite, however (that is, one is a nonresidue of the other if the latter is a residue of the former, and conversely), whenever \emph{both} have the form $4n+3$. This is the fundamental theorem mentioned above, which can be expressed in more than one form. The form chosen here is the one in which it is newly proved in Professor \textsc{Gauss}'s paper.

The most beautiful theorems of higher arithmetic, especially those discussed here, have the peculiarity that they are easily discovered by examining examples, whereas their proofs lie extremely well hidden and can be found only through very deep investigations. This is precisely what gives higher arithmetic the magical appeal that has made it the favourite field of the foremost mathematicians, quite apart from its inexhaustible wealth, in which it so far surpasses every other part of pure mathematics. The two special theorems mentioned above were already known to \textsc{Fermat}, who claimed also to possess their proofs. Whether he was mistaken in this we cannot decide, since he never published anything about them; but we can certainly regard it as possible, since there are several examples of self-deception among other great mathematicians, notably \textsc{Euler}, \textsc{Legendre}, and also \textsc{Fermat} himself. \textsc{Euler} gave the first proof of the first of these theorems. But this great mathematician did not succeed in proving the other, despite his devoted efforts over many years; it was left to \textsc{Lagrange} to fill that gap. Both mathematicians also proved various other special theorems, but a greater number, which they found by examining examples, always eluded their attempts at proof. It is, however, a remarkable twist of chance that neither mathematician discovered in this way the general fundamental theorem, which admits of so simple a statement. It was first presented, though in a somewhat different form, by \textsc{Legendre} in the \emph{Histoire de l'Académie des Sciences de Paris} 1785. Both there and later in his \emph{Essai d'une théorie des nombres},
\SourceLeaf{163}%
this excellent analyst sought to base the proof on very ingenious investigations, which nevertheless failed to reach the desired goal; and, unless we are mistaken, that goal could not have been reached by this route either.

The author of the paper to which this review is devoted entered the field of higher arithmetic at a time when all earlier work by other mathematicians in this subject was entirely unknown to him. It is chiefly to this circumstance that we must attribute his having followed a wholly distinctive course throughout. He found that fundamental theorem very early by examining examples, but only a whole year later, after many difficulties and unsuccessful attempts, did he succeed in finding the first completely rigorous proof, developed in the fourth section of his \emph{Disquisitiones Arithmeticae}. This proof, however, rests on very laborious and lengthy arguments. He subsequently found three other proofs, which are free of that inconvenience but instead require other very deep investigations, wholly different in content. One of these proofs is also given in the cited work, Art.~262; the other two will be made known in due course. The wish therefore remained that it might be possible to discover a shorter proof, independent of investigations of an unrelated kind. The author thus hopes that friends of higher arithmetic will take pleasure in a fifth proof, presented in the present paper in fewer than five pages, which seems to leave nothing to be desired in any respect. Given the concentrated brevity of this proof, we can admittedly give only an imperfect idea of its course here. Anything more would be all the more unnecessary, since Volume XVI of the \emph{Commentationes}, in which it has already been printed, will appear shortly.

\Needspace{30\baselineskip}
The proof rests on the following new theorem: Let $p$ denote a (positive odd) prime and $k$ any integer not divisible by $p$. Suppose further that, among the remainders obtained by dividing the $\frac12(p-1)$ products $k$, $2k$, $3k\dotsfour\frac12(p-1)k$ by $p$, there are in all $\mu$ remainders greater than $\frac12p$ (and hence $\frac12(p-1)-\mu$ less than $\frac12p$). Then $k$ will be a quadratic residue of $p$ if $\mu$ is even, but a quadratic nonresidue if $\mu$ is odd. The number $\mu$, which depends only on $k$
\SourceLeaf{164}%
and $p$, may be represented by the symbol $(k,p)$. A sequence of deductions that cannot be abridged now shows that, if $k$ and $p$ are two relatively prime odd numbers, $(k,p)+(p,k)+\frac14(k-1)(p-1)$ is always an \emph{even} number. It follows that, whenever $k$ and $p$ both have the form $4n+3$, one of the numbers $(k,p)$, $(p,k)$ must be even and the other odd; in all other cases, that is, whenever both numbers $k$ and $p$, or at least one of them, have the form $4n+1$, either .$(k,p)$, $(p,k)$ must both be even or both must be odd. Combined with the theorem above, this immediately gives the truth of the fundamental theorem.---The same route by which these results are obtained also gives, in the paper, a new proof of the two special theorems mentioned above. It is easy to show that $(-1,p)=\frac12(p-1)$, hence even or odd according as $p$ has the form $4n+1$ or $4n+3$; similarly, $(2,p)=\frac14(p-1)$ if $p$ has the form $4n+1$, and $(2,p)=\frac14(p+1)$ if $p$ has the form $4n+3$. Thus $(2,p)$ is even whenever $p$ has the form $8n+1$ or $8n+7$, but odd whenever $p$ has the form $8n+3$ or $8n+5$.
\BookRule{.28\linewidth}

\clearpage\SourceLeaf{165}%
\pdfbookmark[1]{Summatio quarumdam serierum singularium. Review 1808 September 19}{en-notice-1808-09-19}
\begin{center}
\rule{.98\linewidth}{.3pt}\par
Göttingische Gelehrte Anzeigen.\quad 1808 September 19.\par
\rule{.98\linewidth}{.3pt}
\end{center}

A lecture submitted by Professor \textsc{Gauss} to the Royal Society of Sciences,
\begin{center}\emph{Summatio quarumdam serierum singularium},\end{center}
aims to develop more fully and in greater generality a remarkable investigation concerning the division of the circle, whose foundation had already been laid in the \emph{Disquisitionibus Arithmeticis}, to provide it with complete proofs, and to show its unexpected connection with other important truths. Let $n$ denote a prime, $k$ any integer not divisible by $n$, and $\omega$ the arc $\frac1n360^{0}$. Among the numbers $1,2,3,4,\dotsfour n-1$, let the distinct quadratic residues of $n$ be represented by $a,a^{\prime},a^{\prime\prime}$, and so on, while the numbers remaining after these have been excluded, or the quadratic nonresidues of $n$, are represented by $b,b^{\prime},b^{\prime\prime}$, and so on. It is proved in the cited work, Art.~356, that, when $n$ has the form $4n+1$,
\[
\left.\begin{aligned}
&\cos ak\omega+\cos a^{\prime}k\omega+\cos a^{\prime\prime}k\omega+\text{etc.}\\
&-\cos bk\omega-\cos b^{\prime}k\omega-\cos b^{\prime\prime}k\omega-\text{etc.}
\end{aligned}\right\}=\pm\surd n.
\]
and
\[
\left.\begin{aligned}
&\sin ak\omega+\sin a^{\prime}k\omega+\sin a^{\prime\prime}k\omega+\text{etc.}\\
&-\sin bk\omega-\sin b^{\prime}k\omega-\sin b^{\prime\prime}k\omega-\text{etc.}
\end{aligned}\right\}=0
\]
\SourceLeaf{166}%
whereas, when $n$ has the form $4m+3$, the sum of the first series becomes $=0$ and that of the second $=\pm\surd n$. The sign to be placed before the radical depends on the value of the number $k$, or rather on its relation to $n$, and is easily determined for \emph{all} values of $k$ at a given value of $n$ once it is determined for \emph{one}. For it can be shown that \emph{the same} sign applies to all values of $k$ that are quadratic residues of $n$, and the opposite sign to all those that are quadratic nonresidues of $n$. Since the investigation had already been carried this far in the cited work, and only the determination of the sign for any one value of $k$ remained, one would have thought that, with the main matter settled, this further determination could easily be supplied. This seemed all the more likely because examining examples immediately gives an extremely simple result: for $k=1$, or for all values that are quadratic residues of $n$, the radical in the formulas above must always be taken \emph{positively}. Yet in seeking a proof of this observation we encounter wholly unexpected difficulties, and the procedure that led so satisfactorily to the absolute value of those series proves entirely inadequate when the complete determination of the signs is required. The \emph{metaphysical} reason for this phenomenon (to use the expression customary among French mathematicians) must be sought in the fact that, in dividing the circle, analysis makes no distinction between the arcs $\omega,2\omega,3\omega\ldots(n-1)\omega$, but treats them all alike. As this gives the investigation a new interest, Professor \textsc{Gauss} found in it, as it were, an invitation to leave nothing untried in overcoming the difficulty. Only after many and varied unsuccessful attempts did he succeed, by a route remarkable in itself. He starts from the summation of certain series whose terms have the following form:
\[
\frac{(1-x^m)(1-x^{m-1})(1-x^{m-2})\ldots(1-x^{m-\mu+1})}{(1-x)\ (1-xx)\ (1-x^3)\dotsfour(1-x^\mu)}
\]
If, for brevity, we denote such a function by $(m,\mu)$, which, as the paper shows, is always a \emph{polynomial} in $x$, then the series
\SourceLeaf{167}%
\[
1-(m,1)+(m,2)-(m,3)+\text{etc.}
\]
\[
1+x^{\frac12}(m,1)+x(m,2)+x^{\frac32}(m,3)+\text{etc.}
\]
terminate after the term in position $m+1$, provided that $m$ denotes a positive integer. For even values of $m$ the sum of the first series becomes
\[
=(1-x)(1-x^3)(1-x^5)\ldots(1-x^{m-1})
\]
and $=0$ for odd values of $m$, whereas the sum of the second series always becomes
\[
=(1+x^{\frac12})(1+x)(1+x^{\frac32})\ldots(1+x^{\frac12m})
\]
For fractional and negative values of $m$, too, the summation of these series leads to interesting results, though they are not needed for the present purpose. We content ourselves with giving just one of them here. The infinite series
\[
1+x+x^3+x^6+x^{10}+\text{etc.}
\]
whose exponents are the triangular numbers is the product of the factors
\[
\frac{1-xx}{1-x}\times\frac{1-x^4}{1-x^3}\times\frac{1-x^6}{1-x^5}\times\frac{1-x^8}{1-x^7}\ \text{etc.}
\]
or, if preferred, of
\[
(1+x)^2(1+xx)^2(1+x^3)^2(1+x^4)^2\ \text{etc.}
\]
multiplied by
\[
(1-x)(1-xx)1-x^3)(1-x^4)\ \text{etc.}
\]

An account of how these summations are applied to the main subject would take us too far here. We may refer readers to the paper itself all the more readily since it will soon appear in print. The summations quoted above are only a special application of the summation of the following series:
\[
1+\cos k\omega+\cos4k\omega+\cos9k\omega+\text{etc.}+\cos(n-1)^2k\omega=T
\]
\[
\sin k\omega+\sin4k\omega+\sin9k\omega+\text{etc.}+\sin(n-1)^2k\omega=U
\]
which the paper gives for all values of $k$, and without the restriction
\SourceLeaf{168}%
that $n$ be prime. It is shown that
\[
T=\pm\surd n,\quad T=\pm\surd n,\quad T=0,\quad T=0
\]
and
\[
U=\pm\surd n,\quad U=0,\quad U=0,\quad U=\pm\surd n
\]
according as $n$ has the forms $4m,4m+1,4m+2,4m+3$, respectively. Here again the sign of the radical depends on $k$. Its determination requires many individual cases to be distinguished, and is developed and proved by two different routes in such a way that nothing will remain to be desired. Comparing these two routes also leads to the following very remarkable theorem: Let $n$ be the product of any number of distinct odd primes $a,b,c,d$, and so on, of which altogether $\mu$ have the form $4m+3$. Suppose further that among those factors there are altogether $\nu$ for each of which the product of the others (respectively $\frac na,\frac nb,\frac nc,\frac nd$, and so on) is a quadratic nonresidue. Then $\nu$ will be even whenever $\mu$ has the form $4m$ or $4m+1$, but odd whenever $\mu$ has the form $4m+2$ or $4m+3$. The known fundamental theorem concerning quadratic residues is only a special case of this theorem; conversely, the theorem just stated is easily derived from that fundamental theorem. Thus these investigations also provide a fourth proof of this important theorem, which the author first proved by two entirely different routes in the \emph{Disquisitionibus Arithmeticis}, and recently by a third, equally different route in a separate paper.
\BookRule{.28\linewidth}

\clearpage
\SourceLeaf{169}%
\pdfbookmark[0]{Göttingische gelehrte Anzeigen. 1817 March 10.}{en-notice1817march10}\hypertarget{en-notice1817march10}{}\zlabel{en-notice1817march10}
\begin{center}
\rule{.82\linewidth}{.35pt}\par
Göttingische gelehrte Anzeigen.\quad 1817 March 10.\par
\rule{.82\linewidth}{.35pt}
\end{center}
On 10 February Court Councillor \textsc{Gauss} submitted a lecture to the Royal Society, entitled:
\begin{center}\itshape
Theorematis fundamentalis in doctrina de residuis quadraticis demonstrationes et ampliationes novae.
\end{center}

A distinctive feature of higher arithmetic is that so many of its most beautiful theorems can be discovered with the greatest ease by examining examples, while their proofs are far from readily apparent. Often they are found only after many unsuccessful attempts, through deeply probing investigations and fortunate combinations. This remarkable phenomenon arises from the often wonderful interconnection between the different branches of this part of mathematics. For the same reason, theorems for which a proof was initially sought in vain for years can often later be proved in several entirely different ways. Once a new theorem has been discovered through examples, finding \emph{some} proof must of course be the first requirement; but after this has succeeded, in higher arithmetic we must not always regard the investigation as finished and the search for other proofs as a needless luxury. For one thing, we do not usually find the most beautiful and simplest
\SourceLeaf{170}%
proofs first; for another, insight into the wonderful interconnection of the truth of higher arithmetic is precisely one of the chief attractions of this study, and not infrequently leads in turn to the discovery of new truths. For these reasons, finding new proofs of truths already known must here often be considered at least as important as discovering the truth itself. These reflections are familiar to those who know higher arithmetic: much of \textsc{Euler}'s contribution to it is known to consist in finding proofs of theorems which \textsc{Fermat} had already discovered, apparently through examples.

The theory of quadratic residues provides a clear illustration of these remarks. It rests chiefly on the so-called fundamental theorem, which states that the mutual relations of two (odd positive) primes to one another (insofar as one is a quadratic residue or nonresidue of the other) are the same whenever one or both primes have the form $4k+1$, but opposite whenever both primes have the form $4k+3$. For readers less familiar with higher arithmetic, we recall that an integer is called a quadratic residue of another if adding a multiple of the latter to the former can give a square; it is called a nonresidue if this is impossible. We do not intend to repeat the whole history of this beautiful theorem, so easily discovered through examples. We merely observe that the author of the present paper, after investigations initially pursued in vain for quite some time, has already given, one after another, four entirely different proofs. Two are contained in the \emph{Disquisitionibus Arithmeticis}; the third is the subject of a separate paper in the sixteenth volume of the Commentationes; and the fourth is interwoven with the paper \emph{summatio quarumdam serierum singularium} in the first volume of the \emph{Commentationes recentiores}. For these two papers readers may consult our reviews of 1808, May 12 and September 19, which also give fuller historical references. That the author did not stop at these four proofs, although each leaves nothing to be desired as regards rigour, needs no justification among the friends of higher arithmetic. Still, he would probably not have worked so eagerly to add further proofs if
\SourceLeaf{171}%
a particular circumstance had not prompted him to do so, and this must be mentioned here. In the year 1805 he began to study the theories of cubic and biquadratic residues, which are much richer and more interesting still than the theory of quadratic residues. These investigations revealed the same phenomena as the latter theory, only, as it were, on a larger scale. As soon as the right path was taken, examining examples immediately yielded a number of extremely simple theorems which exhaust those theories, bear a surprising resemblance to the theorems for quadratic residues, and in particular also provide a counterpart to the fundamental theorem. But the difficulty of finding entirely satisfactory proofs of these theorems proved greater still, and only after many attempts, continued over a considerable number of years, did the author finally reach his goal. The close analogy between the theorems for quadratic and higher residues suggested that there must also be analogous proofs for the two. Yet the methods of proof first found for quadratic residues could not be applied to the higher residues at all; this was precisely what led him to keep seeking further new proofs for the former. The author therefore wishes the present paper, which opens up some further resources for the theory of quadratic residues, to be regarded as a precursor to the theory of cubic and biquadratic residues. He intends to publish that theory in the future; its subjects are among the most difficult in higher arithmetic.

The present paper consists of three independent parts. It contains the fifth and sixth proofs of the fundamental theorem, and a new method, connected with the third proof,\textperiodcentered\ for deciding whether a given integer is a quadratic residue or nonresidue of a given prime. Of the first four proofs, the third was unquestionably the one that combined the greatest simplicity with independence from investigations of a different kind; \textsc{Legendre} therefore also included it in the new edition of his \emph{Essai d'une théorie des nombres}. The \emph{fifth} proof seems at least to equal the third in both respects. The two proofs are related insofar as they start from the same theorem, but in their subsequent development they are completely different from \SourceLeaf{172}%
one another. \Needspace{12\baselineskip}The theorem is as follows. Let $m$ be a (positive odd) prime and $M$ an integer not divisible by $m$. If, among the remainders obtained by dividing the products
\[
M,\ 2M,\ 3M,\ 4M\mathinner{.\,.\,.\,.\,.\,.}\tfrac12(m-1)M
\]
by $m$, the number of those greater than $\frac12m$ is denoted by $n$, then $M$ is a quadratic residue or nonresidue of $m$ according as $n$ is even or odd. To obtain a proof of the fundamental theorem, it is now assumed that $M$, too, is an odd positive prime, and that $N$ has the same meaning with respect to $M$ and $m$ as $n$ has with respect to $m$ and $M$. Thus whether $N$ is even or odd determines whether $m$ is a quadratic residue or nonresidue of $M$. By a very short chain of arguments the author shows that the number of all positive integers which are less than $\frac12mM$ and at the same time on division by $m$ leave a remainder less than $\frac12m$, and on division by $M$ a remainder less than $\frac12M$,
\[
=\tfrac18(m-1)(M-1)+\tfrac12n+\tfrac12N
\]
and consequently that
\[
\tfrac14(m-1)(M-1)+n+N
\]
is always an even number. Thus, whenever at least one of the numbers $m,M$ has the form $4k+1$, so that $\frac14(m-1)(M-1)$ is even, $n+N$ will also be even; hence $n$ and $N$ are either both even or both odd. If, on the other hand, both $m$ and $M$ have the form $4k+3$, then $n+N$ must be odd, so one of the numbers $n,N$ is even and the other odd. Together with the theorem above, this gives the fundamental theorem at once.

The \emph{sixth} proof is as short and elegant as the fifth, but rests on somewhat more intricate combinations. The limited space of these pages allows us only to touch on its main point, omitting the details. Let the following symbols denote:
\begin{description}
\item[$p,q$] two (distinct positive odd) primes,
\item[$\alpha$] a so-called \emph{primitive root} for the modulus $p$, that is, an integer not divisible by $p$ (here taken positive), such that no power lower than $\alpha^{p-1}$ is congruent to one modulo $p$
\item[$x$] an indeterminate quantity
\SourceLeaf{173}%
\item[$\xi$] the function
\[
x-x^\alpha+x^\zeta-x^\eta+x^\theta-\text{etc.}-x^\lambda
\]
where, for convenience in printing, $\zeta,\eta,\theta\ldots\lambda$ stand for the numbers $\alpha\alpha,\allowbreak \alpha^3,\allowbreak \alpha^4\ldots\allowbreak \alpha^{p-2}$;
\item[$\varepsilon$] one, taken positively if $p$ has the form $4k+1$, negatively if $p$ has the form $4k+3$;
\item[$\delta$] one, taken positively if at least one of the numbers $p,q$ has the form $4k+1$, negatively if both have the form $4k+3$;
\item[$\gamma$] one, taken positively if $q$ is a quadratic residue of $p$, negatively if $q$ is a quadratic nonresidue of $p$;
\item[$\beta$] one, taken positively if $p$ is a quadratic residue of $q$, negatively if $p$ is a quadratic nonresidue of $q$.
\end{description}

With these preparations it follows readily from Article 51 of the \emph{Disquisitiones Arithmeticae} that the function
\[
\xi^q-x^q+x^{q\alpha}-x^{q\zeta}+x^{q\eta}-x^{q\theta}+\text{etc.}+x^{q\lambda}
\]
has, when expanded, coefficients all divisible by $q$. Hence, if this function is set $=qX$, then $X$ is a \emph{polynomial} whose coefficients, too, are integers. By arguments which it would take too much space to discuss here, the paper proves that dividing the function $qX\xi$ by $x^{p-1}+x^{p-2}+x^{p-3}+x^{p-4}+\text{etc.}+x+1$ leaves the remainder
\[
\varepsilon p(\delta p^{\frac12(q-1)}-\gamma)
\]
and therefore that dividing the function $X\xi$ by the same divisor leaves the remainder
\[
\frac{\varepsilon p(\delta p^{\frac12(q-1)}-\gamma)}{q}
\]
This quantity must therefore be an integer. Since $\delta\delta=1$, it follows readily that
\[
p^{\frac12(q-1)}-\gamma\delta
\]
must be divisible by $q$. A known theorem also gives that $p^{\frac12(q-1)}-\beta$ is divisible by $q$, so necessarily $\beta=\gamma\delta$, from which the fundamental theorem again follows at once.

\clearpage\SourceLeaf{174}%
The fundamental theorem, together with some known theorems, can indeed provide a fairly short way of deciding whether a given positive integer is a quadratic residue or nonresidue of a given prime, as the paper shows in detail. But further reflection on the third proof of the fundamental theorem led the author to a much more flexible solution. This forms the paper's third part; here we give only its final rule, omitting the reasoning behind it for brevity. To decide whether the positive integer $b$, not divisible by the prime $a$, is a quadratic residue or nonresidue of that prime, form, in just the same way as when finding the greatest common divisor of $a$ and $b$, the equations
\[
\begin{aligned}
a&=\beta b+c\\
b&=\gamma c+d\\
c&=\delta d+e\\
d&=\varepsilon e+f\text{ etc.}
\end{aligned}
\]
until the sequence of numbers $a,b,c,d,e,f$ and so on reaches .the unit. Let. the numbers $\frac12a,\frac12b,\frac12c,\frac12d$ and so on, with their fractional part $\frac12$ discarded whenever any of the numbers $a,b,c,d$ and so on is odd, be denoted by $a^{\prime},b^{\prime},c^{\prime},d^{\prime}$ and so on. Let $\mu$ be the number of occurrences of two odd numbers immediately following one another in the sequence $a^{\prime},b^{\prime},c^{\prime},d^{\prime}$ and so on. Finally, let $\nu$ be the number of odd numbers in the sequence $\beta,\gamma,\delta,\varepsilon$ and so on to which, in the sequence $b^{\prime},c^{\prime},d^{\prime},e^{\prime}$ and so on, a number of the form $4k+1$ or $4k+2$ respectively corresponds. Then $b$ is a quadratic residue or nonresidue of $a$ according as $\mu+\nu$ is even or odd, except in the single case where $b$ is even and $a$ has the form $8k+3$ or $8k+5$. In that case the rule is reversed: an even $\mu+\nu$ indicates that $b$ is a quadratic nonresidue of $a$, while an odd $\mu+\nu$ indicates that $b$ is a quadratic residue of $a$.
\BookRule{.28\linewidth}

\clearpage
\SourceLeaf{175}%
\pdfbookmark[0]{Göttingische gelehrta Anzeigen. 1825 April 11.}{en-notice1825april11}\hypertarget{en-notice1825april11}{}\zlabel{en-notice1825april11}
\begin{center}
\rule{.82\linewidth}{.35pt}\par
.Göttingische gelehrta Anzeigen.\quad 1825 April 11.\par
\rule{.82\linewidth}{.35pt}
\end{center}
On 5 April Court Councillor \textsc{Gauss} presented a lecture to the Royal Society, entitled:
\begin{center}\itshape
Theoria Residuorum Biquadraticorum, Commentatio prima.
\end{center}

The theory of quadratic residues is known to form one of the most interesting parts of higher arithmetic. After repeated investigations it can now be regarded as complete and closed. Accounts of its history can be found in these pages for 1808 May 12 and September 19, and 1817 March 10. The last of these also gave some preliminary information about the investigations which the author of the present paper had been pursuing since the year 1805 into the related theory of cubic and biquadratic residues, equally fruitful and interesting but far more difficult. Although he already possessed the essential elements of this theory at that time, other work has so far prevented him from publishing anything about it. Only now has he been able to begin writing up part of these investigations. He has begun with the theory of biquadratic residues, which is more closely related to the theory of quadratic residues than is that of cubic residues. The present paper, however, is
\SourceLeaf{176}%
by no means intended to exhaust this exceptionally rich subject. The development of the \emph{general} theory, which requires a quite distinctive extension of the domain of higher arithmetic, is reserved for a future continuation. This first paper contains those investigations which could be set out completely without such an extension. Only some of the results can be selected for this review.

An integer $a$ is called a biquadratic residue of the integer $p$ if there are numbers of the form $x^4-a$ divisible by $p$; a biquadratic nonresidue if no numbers of that form can be divisible by $p$. Clearly all biquadratic residues of $p$ are also quadratic residues of the same number, and hence all quadratic nonresidues are also biquadratic nonresidues. But not all quadratic residues are also biquadratic residues. It suffices to restrict the investigations to the case where $p$ is a prime of the form $4n+1$ and $a$ is not divisible by $p$, since all other cases can easily be reduced to this one.

The investigations of this subject divide into two parts, according as $p$ or $a$ is regarded as given. The first is much less difficult than the second and, compared with it, is to be regarded as entirely elementary. The paper contains a complete account of everything essential to be said about it.

From the second part, by contrast, only a few special cases are treated here. These could be dealt with without too much preparation and can serve as preliminaries to the general theory to be given in the future. They are the cases where $a=-1$ and $a=\pm2$ are set. \Needspace{10\baselineskip}The first presents no difficulty at all: the \emph{Disquisitiones Arithmeticae} had already shown that $-1$ is a biquadratic residue of $p$ whenever $p$ has the form $8n+1$, but only a quadratic residue and a biquadratic nonresidue of $p$ when $p$ has the form $8n+5$. The case $a=\pm2$ is quite different. It has long been known that $+2$ and $-2$ are quadratic, and therefore also biquadratic, nonresidues of $p$ when $p$ has the form $8n+5$, and at least quadratic residues when $p$ has the form $8n+1$. It is also known that for this form of $p$, $+2$ and $-2$ are either both biquadratic residues or both biquadratic nonresidues:
\SourceLeaf{177}%
but deciding which of these two cases occurs is an investigation of a much higher order. The paper develops two different criteria for this purpose.

The first criterion is connected with the decomposition of the number $p$ into one square plus twice another, which, as is known (since, as already remarked, $p$ is assumed to be prime), is always possible and possible in only one way. If we set $p=gg+2hh$, then $\pm2$ is a biquadratic residue of $p$ when $g$ has the form $8n+1$ or $8n+7$, but a biquadratic nonresidue when $g$ has the form $8n+3$ or $8n+5$.

The second criterion is connected with the decomposition of the number $p$ into two squares, which is also known to be always possible and possible in only one way. If we set $p=ee+ff$ and suppose that $ee$ denotes the odd square and $ff$ the even square, then the assumed form $p=8n+1$ already implies that $\frac12f$, too, is even. Thus $f$ has either the form $8m$ or the form $8m+4$: in the first case $\pm2$ is a biquadratic residue, in the other a biquadratic nonresidue of $p$.

We only touch here on an observation for which higher arithmetic so often provides an occasion: it is not so much the beauty and simplicity of the theorems themselves as the difficulty of proving them that makes them especially remarkable. Once there is reason to suspect a connection between the behaviour of the number $\pm2$ and the two decompositions of the number $p$ just described, it is extremely easy to discover that connection by examining examples. But even for the first criterion its proof is not quite easy; for the second it lies much deeper, closely bound up with other subtle auxiliary investigations, which in turn lead to a remarkable extension of the theory of circle division. It is chiefly this wonderful interconnection of truths. that, as has often been observed, gives higher arithmetic such a distinctive appeal. Naturally these proofs themselves cannot be excerpted here; readers must consult the paper itself. But a couple of other new arithmetical theorems, also closely connected with the proof of the second criterion, deserve to be singled out here because of their simplicity.

\Needspace{24\baselineskip}Let $p$ be a prime of the form $4k+1$, and put this number $=ee+ff$
\SourceLeaf{178}%
so that $ee$ denotes the odd square and $ff$ the even square. If we further set
\[
1\pdot2\pdot3\mathinner{.\,.\,.\,.\,.\,.}\ k=q
\]
\[
(k+1)(k+2)(k+3)\dotsfive2k=r
\]
then $\pm e$ is always the least remainder obtained by dividing $\frac r{2q}$ by $p$, and $\pm f$ the least remainder obtained by dividing $\frac12rr$ by $p$ (where the least remainder is always understood to be taken between the bounds $-\frac12p$ and $+\frac12p$). The number $\frac r{2q}$, whose value for $p=5$ is $1$, can for larger values of $p$ also be put in the following form:
\[
\frac{6\pdot10\pdot14\pdot18\dotsfive(p-3)}{2\pdot3\pdot4\pdot5\dotsfive k}
\]
It is very remarkable that the decomposition of the number $p$ into two squares can thus be obtained quite directly. But an accompanying circumstance is almost more remarkable still. This procedure always gives the root of the odd square, $e$, with a positive sign if $e$, taken positively, has the form $4m+1$, and with a negative sign if $e$, taken positively, has the form $4m+3$. By contrast, no general rule whatever has yet been found for the sign with which the root of the even square, $f$, emerges from this operation, either a priori or by examining examples. At the end of the paper the author therefore recommends this subject to the friends of higher arithmetic for further investigation, convinced that success would also open up a fruitful source of new extensions of this beautiful part of mathematics.
\BookRule{.28\linewidth}

\clearpage
\SourceLeaf{179}
\pdfbookmark[0]{Göttingische gelehrte Anzeigen. 1831, April 23.}{en-notice1831april23}\hypertarget{en-notice1831april23}{}\zlabel{en-notice1831april23}
\begin{center}
\rule{.82\linewidth}{.35pt}\par
Göttingische gelehrte Anzeigen.\quad 1831, April 23.\par
\rule{.82\linewidth}{.35pt}
\end{center}
A paper presented to the Royal Society on April 15 by Court Councillor \textsc{Gauss}:
\begin{center}\itshape
Theoria residuorum biquadraticorum, commentatio secunda,
\end{center}
continues the paper already printed in the sixth volume of the \emph{Commentationes novae}, which was also reviewed in these pages at the time, in 1825, on April 11. Even this continuation, although more than twice as long as the first paper, does not yet exhaust this exceptionally rich subject, and completion of the whole will remain reserved for a future third paper.

Although the basic concepts of these theories and the contents of the first paper may be assumed known to everyone who has made higher arithmetic a subject of study, we nevertheless wish to recall those concepts briefly here for the convenience of readers interested in this part of mathematics who do not have the first paper immediately to hand. With respect to any integer $p$, another integer $k$ is called a biquadratic residue if there are numbers of the form $x^4-k$ that are divisible by $p$; in the opposite case it is called a biquadratic nonresidue of $p$. It is sufficient here to restrict attention to the case where $p$ is a prime of the form $4n+1$, and $k$ is not divisible by
\SourceLeaf{180}
that prime, since all other cases are either clear in themselves or can be reduced to this one.

For such a \emph{given} value of $p$, all numbers not divisible by $p$ fall into \emph{four} classes. One contains the biquadratic residues, a second contains those biquadratic nonresidues that are quadratic residues of $p$, and the biquadratic nonresidues that are also quadratic nonresidues are divided between the remaining two. The principle of this division is that either $k^n-1$, or $k^n+1$, or $k^n-f$, or $k^n+f$ will always be divisible by $p$, where $f$ denotes an integer that makes $ff+1$ divisible by $p$. Anyone familiar with the elementary terminology will see how these verbal definitions can be expressed in it.

The theory of this classification is completed in the first paper, both for the immediately evident case $k=-1$ and for the cases $k=\pm2$, which require subtle auxiliary investigations. The beginning of the present paper now proceeds to larger values of $k$. At first, however, only values that are themselves primes need be considered, and the outcome shows that the results take their simplest form when the values are taken positively or negatively according as their absolute values have the form $4m+1$ or $4m+3$. Examining examples immediately yields a rich harvest of new theorems with great ease; we give only a few of them here. The numbering of the classes as $1,2,3,4$ refers to the cases where $k^n$ is congruent to $1,f,-1,-f$, respectively. At the same time, the value always chosen for $f$ is the one that makes $a+bf$ divisible by $p$, where $aa+bb$ represents the decomposition of $p$ into an odd and an even square. Thus examining examples shows that $-3$ always belongs to class $1,2,3,4$ according as $b,a+b,a,a-b$, respectively, is divisible by $3$; that $+5$ belongs to these classes in order according as $b,a-b,a,a+b$, respectively, is divisible by $5$; and that $-7$ falls into class $1$ when $a$ or $b$; into class $2$ when $a-2b$ or $a-3b$; into class $3$ when $a-b$ or $a+b$; and into class $4$ when $a+2b$ or $a+3b$ is divisible by $7$, divisibility being the condition in each of these cases. Similar theorems result for $-11,+13,+17,-19,-23$, and so on. Yet, easy as it is to discover all such particular theorems by examining examples, it seems difficult
\SourceLeaf{181}
to find a general law for these forms by that route, even though some common features soon become apparent; and finding proofs of these theorems is much more difficult still. The methods used for $+2$ and $-2$ in the first paper no longer apply here. Although other methods might also settle what concerns the first and third classes, they prove inadequate for establishing \emph{complete} proofs.

One therefore soon recognizes that this rich region of higher arithmetic can be entered only by entirely new routes. In the first paper, the author had already indicated that a particular extension of the whole field of higher arithmetic was essential for this purpose, without then explaining more closely what it consisted in. The present paper is intended to bring this subject to light.

This consists in nothing other than the following: to give the theory of biquadratic residues its true foundation, the field of higher arithmetic, which had otherwise been extended only to the real integers, must also be extended to the imaginary ones, and these must be granted entirely equal rights of citizenship with the former. Once this is understood, that theory appears in an entirely new light, and its results acquire a most surprising simplicity.

Before the theory of biquadratic residues itself can be developed in this extended domain of numbers, however, the preceding parts of higher arithmetic, which have so far been treated only in relation to real numbers, must share in this extension. We can mention only a few of these preliminary investigations here. The author calls a quantity $a+bi$, where $a$ and $b$ denote real quantities and $i$ is written for $\surd-1$ for brevity, a complex integer when $a$ and $b$ are both integers. Complex quantities thus do not stand opposed to real ones: they include them as the special case where $b=0$. For convenient use, several concepts relating to complex quantities needed particular names, but we shall try to avoid those names in this review.

Just as the arithmetic of real numbers speaks of only two units, the positive and the negative, so in the arithmetic of
\SourceLeaf{182}
complex numbers we have four units, $+1$, $-1$, $+i$, $-i$. A complex integer is called \emph{composite} if it is the product of two integer factors that are not units; a complex number that does not admit \emph{such} a factorization is called a complex prime. For example, the real number $3$ is prime even when considered as a complex number, whereas $5$ is composite as a complex number $=(1+2i)(1-2i)$. Just as in the higher arithmetic of real numbers, primes play a principal role in this extended field of the science.

If a complex integer $a+bi$ is taken as modulus, one can give $aa+bb$ pairwise incongruent complex numbers, and no more, to one of which any given complex integer must be congruent; these can be called a complete system of incongruent residues. The so-called least and absolutely least residues in the arithmetic of real numbers have their exact counterparts here as well. For example, for the modulus $1+2i$, the complete system of absolutely least residues consists of $0$, $1$, $i$, $-1$ and $-i$. Almost all the investigations in the first four sections of the \emph{Disquisitiones Arithmeticae} also have their place, with some modifications, in the extended arithmetic. The celebrated theorem of \textsc{Fermat}, for example, takes the following form here: if $a+bi$ is a complex prime, and $k$ a complex number not divisible by it, then always $k^{aa+bb-1}\equiv1$ for the modulus $a+bi$. Especially remarkable, however, is that the Fundamental Theorem for quadratic residues has its exact counterpart in the arithmetic of complex numbers, in an even simpler form: if $a+bi$, $A+Bi$ are complex primes, with $a$ and $A$ odd, $b$ and $B$ even, then the first is a quadratic residue of the second if the second is a quadratic residue of the first, whereas the first is a quadratic nonresidue of the second if the second is a quadratic nonresidue of the first.

After these preliminary investigations, the paper turns to the theory of biquadratic residues itself. In place of the mere distinction between biquadratic residues and nonresidues, it first establishes a division of the numbers not divisible by the modulus into four classes. If the modulus is a complex prime $a+bi$, with $a$ always assumed odd and $b$ even, and $p$ written for $aa+bb$ for brevity, and if $k$ is a complex number not divisible by $a+bi$, then $k^{\frac14(p-1)}$ will always be
\SourceLeaf{183}
congruent to one of $+1,+i,-1,-i$. This establishes a division of all numbers not divisible by $a+bi$ into four classes, to which the biquadratic characters $0,1,2,3$ are assigned in order. Clearly, character $0$ refers to the biquadratic residues, the others to the biquadratic nonresidues, with character $2$ also corresponding to quadratic\textperiodcentered\ residues, and characters $1$ and $3$ to quadratic nonresidues.

It is easy to see that the main task is to determine this character only for values of $k$ that are themselves complex primes, and here examining examples immediately leads to exceedingly simple results.

If first $k=1+i$, the character of this number is always found to be $\equiv\frac18(-aa+2ab-3bb+1)(\mathrm{mod.}\ 4)$, and similar expressions are found for the cases $k=1-i$, $k=-1+i$, $k=-1-i$.

If, on the other hand, $k=\alpha+\beta i$ is a prime with $\alpha$ odd and $\beta$ even, examining examples very easily yields a law of reciprocity entirely analogous to the Fundamental Theorem for quadratic residues. It can be expressed most simply as follows:

If both $\alpha+\beta-1$ and $a+b-1$ are divisible by $4$ (all other cases can easily be reduced to this one), and the character of $\alpha+\beta i$ with respect to the modulus $a+bi$ is denoted by $\lambda$, whereas the character of $a+bi$ with respect to the modulus $\alpha+\beta i$ is denoted by $l$, then $\lambda=l$ if one of $\beta,b$ (or both) is divisible by $4$. whereas $\lambda=l\pm2$ if neither of $\beta,b$ is divisible by $4$.

These theorems contain essentially everything of substance in the theory of biquadratic residues. Yet, easy as it was to discover them by examining examples, it is difficult to give rigorous proofs of them, especially of the second, the Fundamental Theorem of biquadratic residues. Because of the great length the present paper has already reached, the author was compelled to leave the presentation of the proof of the latter theorem, which he has possessed for $20$ years, for a future third paper. The present paper does, however, give the complete proof of the former theorem concerning $1+i$ (on which the
\SourceLeaf{184}
other theorems for $1-i$, $-1+i$, $-1-i$ depend), and this can already give some idea of the subject's complexity.

We still have a few general remarks to add. Moving the theory of biquadratic residues into the domain of complex numbers might seem objectionable and unnatural to someone less familiar with the nature of imaginary quantities and caught up in false ideas about them. It might suggest that the investigation is thereby left, as it were, hanging in the air, becomes unstable, and moves entirely beyond intuitive understanding. Nothing could be less well founded than such an opinion. On the contrary, the arithmetic of complex numbers admits the clearest visual representation. Although the author has followed a purely arithmetical treatment in this presentation, he has also given the necessary indications for this visual representation, which makes understanding more vivid and is therefore highly to be recommended. these will suffice for readers who think for themselves. Just as absolute integers are represented by a row of equally spaced points on a straight line, in which the starting point represents $0$, the next point $1$, and so on; and just as representing negative numbers then requires only an unbounded extension of this row on the opposite side of the starting point: so representing complex integers requires only the addition that this row be regarded as lying in a fixed unbounded plane, and that an unlimited number of similar rows be taken parallel to it on both sides, at equal distances from one another. In place of a row of points, we then have a system of points that can be arranged as rows of rows in two ways, and that serves to divide the whole plane into equal squares. The point nearest $0$ in the first adjacent row on one side of the row representing the real numbers then corresponds to $i$, just as the point nearest $0$ in the first adjacent row on the other side corresponds to $-i$, and so on. With this representation, the execution of arithmetical operations on complex quantities, congruence, the formation of a complete system of incongruent numbers for a given modulus, and so on, admit a visual representation that leaves nothing to be desired.

\SourceLeaf{185}
On the other hand, this places the true metaphysics of imaginary quantities in a new, bright light.

Our general arithmetic, whose scope far surpasses the geometry of the ancients, is entirely a creation of modern times. Starting originally from the concept of absolute integers, it has extended its domain step by step: fractions were added to integers, irrational numbers to rational numbers, negative numbers to positive numbers, imaginary numbers to real numbers. Yet each advance was initially made with timid, hesitant steps. The first algebraists still called the negative roots of equations false roots, and they are indeed such when the problem to which they relate is presented in a form where the nature of the quantity sought admits no opposite. But just as there is no hesitation about including fractions in \emph{general} arithmetic, although there are so many countable things for which a fraction has no meaning, so negative numbers could not be denied equal rights with positive ones in that arithmetic because countless things admit no opposite: the reality of negative numbers is sufficiently justified, since they find an adequate substrate in countless other cases. All this has, of course, long been understood. But imaginary quantities, set against real ones---formerly. and here and there even now, though inappropriately, called \emph{impossible}---are still more tolerated than naturalized as citizens. They thus appear more like a play of signs empty of content in itself, to which any conceivable substrate is unconditionally denied, without anyone wishing to spurn the rich tribute this play of signs ultimately contributes to the treasury of relations among real quantities.

For many years the author has viewed this highly important part of mathematics from a different standpoint, from which imaginary quantities can be given an object just as well as negative ones. Until now, however, there has been no occasion to state it explicitly in public, although attentive readers will readily find traces of it in the paper on equations published in $1799$ and in the prize essay on the transformation of surfaces. The present paper briefly indicates its main features, which are as follows.

Positive and negative numbers can have an application only where
\SourceLeaf{186}
what is counted has an opposite that, conceived as combined with it, is equivalent to cancellation. Strictly considered, this condition holds only where what is counted consists of relations between pairs of objects, rather than substances (objects conceivable in themselves). It is postulated that these objects are arranged in a row in a definite way, for example $A,B,C,D\dotsfour$, and that the relation of $A$ to $B$ can be regarded as equal to the relation of $B$ to $C$, and so on. Here the concept of opposition requires nothing more than \emph{interchanging} the members of the relation, so that if the relation (or transition) from $A$ to $B$ counts as $+1$, the relation from $B$ to $A$ must be represented by $-1$. Thus, insofar as such a row is unbounded on both sides, every real integer represents the relation of a member chosen arbitrarily as starting point to a definite member of the row.

But if the objects are of a kind that cannot be arranged in a single row, even an unbounded one, and can only be arranged in rows of rows, or, equivalently, form a manifold of two dimensions; and if the relations of one row to another, or the transitions from one to another, behave similarly to the earlier transitions from one member of a row to another member of the same row, then measuring the transition from one member of the system to another clearly requires, besides the former units $+1$ and $-1$, two further units $+i$ and $-i$, likewise opposite to one another. But it must also be postulated that the unit $i$ always denotes the transition from a given member of a row to a \emph{definite} member of the immediately adjacent row. In this way the system can therefore be arranged as rows of rows in two ways.

The mathematician abstracts entirely from the nature of the objects and the content of their relations; the sole concern is to count the relations and compare them with one another. In this respect, just as the relations denoted by $+1$ and $-1$, considered in themselves, are taken to be of the same kind, the mathematician is entitled to extend this to all four elements $+1$, $-1$, $+i$ and $-i$.

These relations can be brought within intuition only by a representation
\SourceLeaf{187}
in space. The simplest case is where there is no reason to arrange the symbols of the objects in any way other than a square pattern: an unbounded plane is divided into squares by two systems of parallel lines crossing at right angles, and the intersections are chosen as the symbols. Each such point $A$ has four neighbours. If the relation of $A$ to one neighbouring point is denoted by $+1$, the relation to be denoted by $-1$ is thereby determined, whereas either of the other two may be chosen for $+i$, or the point corresponding to $+i$ may be taken at will to the \emph{right} or to the \emph{left}. Once forward and backward \emph{in} the plane, and above and below with respect to its two sides, have been fixed (at will), this distinction between right and left is entirely determined \emph{in itself}, although we can communicate our intuition of this distinction to others \emph{only} by pointing to actually existing material things\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{\textsc{Kant} has already made both observations, but one cannot understand how this perceptive philosopher could believe he found in the first a proof of his opinion that space is \emph{only} the form of our outer intuition, since the second so clearly proves the opposite, and that space must have a real meaning independent of our mode of intuition.}\endgroup. Even after we have decided the latter point, however, we see that it depended on our arbitrary choice which of the two rows crossing at a point we wished to regard as the principal row, and which direction in it as corresponding to positive numbers. We also see that if we wish to take the relation previously treated as $+i$ for $+1$, we must necessarily take the relation previously denoted by $-1$ for $+i$. In mathematical language, this says that $+i$ is a mean proportional between $+1$ and $-1$, or corresponds to the sign $\surd-1$: we deliberately do not say \emph{the} mean proportional, for $-i$ clearly has an equal claim. The possibility of giving $\surd-1$ an intuitive meaning is thus fully justified here, and nothing more is required to admit this quantity into the domain of the objects of arithmetic.

We believed that this brief presentation of the main points of a new theory of so-called imaginary quantities would serve readers interested in mathematics. If this subject has hitherto been viewed from a mistaken standpoint and mysterious obscurity has been found in it,
\SourceLeaf{188}
this is largely attributable to the unsuitable names. Had $+1$, $-1$, $\surd-1$ been called direct, inverse and lateral units, for example, instead of positive, negative and imaginary (or even impossible) units, such obscurity could scarcely have been spoken of. The author has reserved a fuller treatment of the subject, which is really touched on only incidentally in the present paper, for the future. The question why relations among things that form a manifold of more than two dimensions cannot yield further kinds of quantities admissible in general arithmetic will then also receive its answer.
\BookRule{.28\linewidth}

\clearpage
\SourceLeaf{189}
\thispagestyle{empty}
\pdfbookmark[0]{Reviews of Other Authors' Writings}{en-other-notices-title}\hypertarget{en-other-notices-title}{}\zlabel{en-other-notices-title}
\begin{center}
\vspace*{1in}{\Large REVIEWS\par}
\vspace{.4in}{\large OF OTHER AUTHORS'\par}
\vspace{.4in}{\Large WRITINGS.\par}
\end{center}

\clearpage
\SourceLeaf{191}
\GaussNewcommand{\BookRunningTitle}{Reviews of Other Authors' Writings}
\pdfbookmark[1]{Recherches sur l'irréductibilité. Review, 1809, March 11}{en-notice-1809-03-11}
\begin{center}
\rule{.86\linewidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 1809, March 11.\par
\rule{.86\linewidth}{.3pt}
\end{center}
\begin{center}
\emph{Recherches sur l'irréductibilité Arithmétique et Géométrique des nombres et de leurs puissances.}\quad 1808.\quad (No place of publication.\quad 25 pages in large quarto.)
\end{center}

A work whose aim is to represent irrational radical quantities in the form of rational quantities. We must content ourselves with having drawn the attention of readers interested in mathematics to this little work, since the limits of these pages do not allow us to give a fuller account and examination here of the author's distinctive standpoint and treatment of radical quantities, which departs entirely from the usual one.

\Needspace{8\baselineskip}
\pdfbookmark[1]{Chernac, Cribrum Arithmeticum. Review, 1812, March 23}{en-notice-1812-03-23}
\begin{center}
\rule{.86\linewidth}{.3pt}\par
Göttingische Gelehrte Anzeigen.\quad 1812, March 23.\par
\rule{.86\linewidth}{.3pt}
\end{center}
\emph{Cribrum Arithmeticum, sive tabula continens numeros primos a compositis segregatos, occurrentes in serie numerorum ab unitate progredientium usque ad decies centena milia et ultra haec ad viginti millia} $(1020000)$. \emph{Numeris compositis, per} $2$, $3$, $5$ \emph{non dividuis, adscripti sunt divisores simplices, non minimi tantum, sed omnino}
\SourceLeaf{192}
\emph{omnes. Confecit} \textsc{Ladislaus Chernac}, \emph{Pannonius, A. L. M. Philos. et Medic. Doctor, in almo lyceo Daventriensi philosophiae professor. Daventriae} 1811. (At the author's expense, printed by J. H. Lange.\quad XXII and 1022 pages, large quarto.)

The full title of this important and highly meritorious work already sufficiently indicates its contents: it is a table of all the prime factors of all numbers not divisible by $2$, $3$ and $5$, from $1$ to $1020000$, calculated through several years of work as careful as it was laborious, and printed neatly and, as far as we have found by occasional checks, very correctly. Anyone who frequently carries out calculations with larger numbers can readily judge the value of such a gift to arithmetic. The author deserves double thanks: both for the exceedingly laborious work itself, by which he has placed his name beside the unforgettable names of \textsc{Rhaeticus}, \textsc{Pitiscus}, \textsc{Brigg}, \textsc{Vlacq}, \textsc{Wolfram}, \textsc{Taylor} and others, and for the certainly very considerable expense incurred in printing it, for which a publisher would otherwise scarcely have been found. Such tables have often been calculated before, though mostly on a smaller scale, but have either remained entirely in manuscript or have not been completely printed. As is well known, \textsc{Lambert} formerly did all he could to encourage the continuation of \textsc{Pell}'s often reprinted table, which extends to $100000$. According to a report by \textsc{Bernoulli} in \textsc{Lambert}'s correspondence, \textsc{Oberreit} had extended it to $500000$, and a copy had come into \textsc{Schulze}'s hands. \textsc{Anton Felkel}, as reported in the Monatl. Correspondenz, volume 2, page 223, had completed it in manuscript up to two million and intended later to provide it up to $2460000$; but what had already been printed in Vienna at public expense was used for cartridges in the Turkish war because no buyers could be found! Thus many years of meritorious work were lost to the public: all the more, therefore, we considered it our duty to announce the publication of the present work here. The first million is now available for everyone's use; anyone with the opportunity and enthusiasm for this subject may therefore direct their efforts to what follows.

\SourceLeaf{193}
\Needspace{8\baselineskip}
\pdfbookmark[1]{Burckhardt, deuxième million. Review, 1814, November 3}{en-notice-1814-11-03}
\begin{center}
\rule{.86\linewidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 1814, November 3.\par
\rule{.86\linewidth}{.3pt}
\end{center}
\emph{Tables des diviseurs pour tous les nombres du deuxième million, ou plus exactement depuis} $1020000$ \emph{à} $2028000$, \emph{avec les nombres premiers qui s'y trouvent. Par} \textsc{J. Ch. Burckhardt}, \emph{membre de l'institut impérial, du bureau des longitudes de France, et de plusieurs autres sociétés savantes. Paris}, 1814. \emph{M\textsuperscript{me} V\textsuperscript{e} Courcier}. (VIII. and 112 pages in folio.)

Sooner than we would have dared to hope when reviewing \textsc{Chernac}'s factor table covering the first million, we can already report the completion and publication of a similar table for the second million. Through this laborious work the distinguished author, whose name itself guarantees the greatest care and accuracy, has placed all those interested in arithmetic deeply in his debt. \textsc{Chernac}'s table for the first million gives all the prime factors; \textsc{Burckhardt}'s for the second, however, gives only the least divisor in each case. The complete factorization of a number in the second million therefore requires division by the least divisor and looking up the quotient in \textsc{Chernac}'s table. But this small effort is of no significance compared with the great advantage of having the table occupy so much less space, while the prospect remains of seeing it extended in time to ten million. The author made it possible to fit the table into this small volume partly by restricting it to the least divisor and partly by printing it as economically as possible. If $a$ stands for any of the eighty numbers below $300$ that are not divisible by $2$, $3$ and $5$, then every number not divisible by $2$, $3$ and $5$ is included in the form $300n+a$. All eighty numbers for which $n$ has the same value are found in a single vertical column, and each page contains thirty such columns. Thus each page includes, out of nine thousand numbers proceeding in their natural order, all those not divisible by $2$, $3$ or $5$.

\Needspace{6\baselineskip}
The method by which Mr. \textsc{Burckhardt} constructed his table deserves special mention here. He had a grid engraved on copper, in which $81$ horizontal and $78$ vertical lines formed a rectangle divided into $80\times77$, that is, $6160$ small squares, and had the necessary number of impressions made from it. At the side, the eighty values
\SourceLeaf{194}
of $a$ could also be engraved immediately; the values of $300n$, in continuous order, were written with a pen above the $77$ vertical columns. Thus each sheet represents all the numbers not divisible by $2$, $3$ and $5$ found among each set of $23100$ numbers proceeding in their natural order, and $44$ sheets suffice to cover a whole million. It is easy to see that the numbers whose least divisor is $7$ or $11$ recur in the same order on every following sheet. These divisors could therefore be engraved directly on the copperplate and consequently appeared automatically in their proper places on every sheet. To enter the following divisors, for example $13$, Mr. B. took only $13$ columns across the width of a spare sheet and, treating it as the beginning of his table, cut out all the squares that had to contain the divisor $13$. He therefore needed only to lay this stencil over the first thirteen columns of the first sheet, then over the next thirteen, and so on, to see at once all the places that had to be filled, insofar as they did not already contain $7$ or $11$, with $13$. The same procedure was then used for the divisor $17$, and so on. The spare sheets sufficed in this way up to the divisor $73$; for the larger divisors $79$, $83$, and so on, Mr. B. appears to have assembled the frame from two or more pieces. For divisors exceeding $500$, however, Mr. B. preferred to find the multiples by addition, needing to take only primes for the other factor. We find this whole procedure highly suitable, and would recommend it for imitation to anyone inclined to extend the table further. For the third and fourth millions, the author himself has meanwhile already carried out a large part of the calculations, so we have good reason to hope to see these too made available in print soon.

\Needspace{22\baselineskip}
\pdfbookmark[1]{Burckhardt, troisième million. Review, 1816, November 7}{en-notice-1816-11-07}
\begin{center}
\rule{.86\linewidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 1816, November 7.\par
\rule{.86\linewidth}{.3pt}
\end{center}
\emph{Tables des diviseurs pour tous les nombres du troisième million, ou plus exactement, depuis} $2028000$ \emph{à} $3036000$, \emph{avec les nombres premiers qui s'y trouvent; par} \textsc{J. Chr. Burckhardt}, \emph{membre de l'académie royale des sciences, du bureau des }
\SourceLeaf{195}
\emph{longitudes de France et de plusieurs autres sociétés savantes. Paris} 1816. \emph{M\textsuperscript{me} V\textsuperscript{e} Courcier}. (112 pages in folio.)

Since in our review of the table of factors for the second million we have already described in detail both the method of calculation used by the distinguished author and the arrangement of the table itself, we can here content ourselves with announcing the publication of the table for the third million. Shortly we may also expect from the author the table for the \emph{first} million, presented in the same way, so that the whole table extending beyond three million will then occupy only a moderately sized volume. For this the author deserves the thanks of all those interested in arithmetic, who see this laborious work meeting a need on a scale far exceeding anything one could have dared to hope for only a few years ago.

\Needspace{8\baselineskip}
\pdfbookmark[1]{Burckhardt, premier million. Review, 1817, August 9}{en-notice-1817-08-09}
\begin{center}
\rule{.86\linewidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 1817, August 9.\par
\rule{.86\linewidth}{.3pt}
\end{center}
\emph{Tables des diviseurs, pour tous les nombres du premier million, ou plus exactement depuis} $1$ \emph{à} $1020000$, \emph{avec les nombres premiers qui s'y trouvent; par} \textsc{J. Chr. Burckhardt}, \emph{membre de l'académie des sciences dans l'institut royal, du bureau des longitudes de France, et de plusieurs autres sociétés savantes. Paris} 1817. \emph{M\textsuperscript{me} V\textsuperscript{e} Courcier}. (114 pages in folio.)

Referring here to our reviews of the tables for the second and third millions, we now merely announce the actual\textperiodcentered\ publication of these factor tables for the first million. We thus now possess a connected whole for the first three millions. For the present first million, the author used partly \textsc{Chernac}'s \emph{Cribrum Arithmeticum} and partly a manuscript table by \textsc{Schenmark} held by the library of the Royal Institute. The latter had not, however, been constructed with quite all the care one could wish for, and deciding which was right in cases where the two disagreed was often rather laborious. Only a very small number of errors were found in \textsc{Chernac}'s table, which Mr. \textsc{Burckhardt} has reported here.

\SourceLeaf{196}
The author also already has most of the materials ready for the fourth, fifth and sixth millions, and offers to supply this continuation if the publisher is encouraged by sufficient sales of the first three millions. It would indeed be very regrettable if the fruits of such laborious and useful work were withheld from the world.

\clearpage
\SourceLeaf{196-erchinger}
\Needspace{8\baselineskip}
\pdfbookmark[1]{Erchinger, seventeen-sided polygon. Review of December 19, 1825}{en-notice-1825-12-19}
\begin{center}
\rule{.86\linewidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad December 19, 1825.\par
\rule{.86\linewidth}{.3pt}
\end{center}
A short paper has been presented to the Royal Society on behalf of Mr. \textsc{Erchinger} of Thuningen in the Kingdom of Würtemberg, on the
\begin{center}\emph{Geometric Construction of the Regular Seventeen-sided Polygon}.\end{center}
As is well known, the general theory of regular polygons has acquired a new form and a wider scope through its close connection with higher arithmetic. The theory of those polygons that can be constructed geometrically is one part of it, though a comparatively small one. Since the time of the Greeks it had been known that the triangle, pentagon, fifteen-sided polygon and all polygons obtained from these by doubling or repeatedly doubling the number of sides have this property, and it was believed, and sometimes expressly asserted, that these were the only ones. Higher arithmetic has shown this to be an error: by laying open the true sources of the entirely general theory, it revealed of itself that, besides the polygons mentioned, there are countless others that can be constructed geometrically, of which the seventeen-sided polygon is the simplest. This shows in the clearest light the superiority of analysis, which encompasses the most general and the particular with equal ease, over geometry, which must always remain with the particular, is held back by ever greater complications as it advances from simpler cases to more complex ones, and would hardly ever have reached, without help from elsewhere, that next case after the known ones. Nevertheless, it remains important, interesting and desirable that purely geometric treatments should also continue to be cultivated, and that
\SourceLeaf{197}
geometry should take possession of at least part of the new fields conquered by analysis. The reviewer knows of no one who has so far publicly treated the construction of the seventeen-sided polygon except Mr. \textsc{Pauker}, in the writings of the Courland Society and in his geometry. Mr. \textsc{Erchinger}'s construction differs from this and is carried out more in the purely geometric spirit. It is as follows. (Anyone can draw the accompanying figure: a straight line on which the points $DBGAIFCE$ lie in that order.) Take any straight line $AB$ and extend it backwards and forwards to $C$ and $D$, so that $AC\times BC=AD\times BD=4AB\times AB$; next determine the points $E$, $G$ on the two sides of the extended line $CA$, so that $AE\times EC=AG\times CG=AB\times AB$, and the point $F$ on the $A$ side of the extended line $BA$, so that $AF\times DF=AB\times AB$; finally divide $AE$ at $I$, so that $AI\times EI=AB\times AF$, where $AI$ is the smaller and $EI$ the larger part of $AE$. Then construct a triangle in which two sides are each $=AB$, and the third $=AI$. If a circle is drawn around this triangle, $AI$ will be the side of the regular seventeen-sided polygon inscribed in that circle.

If one checks the correctness of this construction by comparing it with the theory of the seventeen-sided polygon given as an example in Article 354 of the \emph{Disquisitiones Arithmeticae}, one readily sees that it is simply the geometric translation of the equations to which the application of the general theory leads. Indeed, the distances of the points $C$, $D$, $E$, $F$, $G$, $I$ from $A$ are precisely the quantities denoted there by $(8\pdot1)$, $(8\pdot3)$, $(4\pdot1)$, $(4\pdot3)$, $(4\pdot9)$, $(2\pdot1)$, if positive and negative signs are expressed by position, and the distance of the point $B$ from $A$, taken in the same sense, is set $=-1$. But the real merit of Mr. \textsc{Erchinger}'s paper lies less in setting out the construction itself, since analysis had already marked out the simplest path, than in giving a purely geometric proof of its correctness. This is carried out with such exemplary, painstaking care to avoid everything that is not purely elementary that it does the author credit, and prompts the wish that his indeed uncommon mathematical talent may receive every encouragement.

\clearpage
\SourceLeaf{198}
\Needspace{8\baselineskip}
\pdfbookmark[1]{Seeber, positive ternary quadratic forms. Review of July 9, 1831}{en-notice-1831-07-09}
\begin{center}
\rule{.86\linewidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad July 9, 1831.\par
\rule{.86\linewidth}{.3pt}
\end{center}
\emph{Investigations into the Properties of Positive Ternary Quadratic Forms, by} \textsc{Ludwig August Seeber}, \emph{Doctor of Philosophy, Full Professor of Physics at the University in Freiburg. Freiburg im Breisgau} 1831. (248 pages in 4.)

Functions of two indeterminate quantities $x$ and $y$ of the form $axx+2bxy+cyy$, where $a,b,c$ denote specified integers, are known as \emph{quadratic forms}, or, when a further distinction is needed, \emph{binary quadratic forms}. They form one of the most interesting and richest subjects of higher arithmetic. The problems that arise first are these: to decide whether a given form of this kind contains another, $a^{\prime}x^{\prime}x^{\prime}+2b^{\prime}x^{\prime}y^{\prime}+c^{\prime}y^{\prime}y^{\prime}$, that is, whether it can be transformed into that form by a substitution $x=\alpha x^{\prime}+\beta y^{\prime}$, $y=\gamma x^{\prime}+\delta y^{\prime}$, in which $\alpha,\beta,\gamma,\delta$ are integers; whether such a relation between two forms is mutual, in which case the forms are called equivalent; further, in both cases, to give all possible transformations of one into the other; and finally, to find all possible representations of a given integer by a given form with integer values of the indeterminate quantities. These problems are completely solved in the \emph{Disquisitiones Arithmeticae}, but constitute by far the smaller part of that work's section on quadratic forms. The finer investigations that follow require\textsuperscript{.} in part a preliminary treatment of a field one level higher and presenting much greater difficulties: the theory of similar functions of three indeterminate quantities $x,y,z$, which therefore have the form $axx+byy+czz+2a^{\prime}yz+2b^{\prime}xz+2c^{\prime}xy$ and are called ternary quadratic forms. The solution of the principal problems concerning these ternary forms is developed in the work mentioned, though only as far as was necessary for the stated purpose. After an interval of thirty years, the author of the present work has now been the first to take up these investigations again and, for one principal kind of ternary form, namely the positive forms, has brought to completion what was left unfinished in the \emph{Disquisitiones }
\SourceLeaf{199}
\emph{Arithmeticae}. For those who have studied higher arithmetic more deeply, we could describe in a few words what is newly achieved in the present work. But to be understood by others too, we must allow ourselves somewhat more detail, and we do this all the more willingly because these investigations have an interest of their own outside higher arithmetic as well.

The properties of a binary form $axx+2bxy+cyy$ depend chiefly on the number $bb-ac$, which is therefore called the determinant of that form. Two equivalent forms always have equal determinants. But not all forms having a given determinant are therefore equivalent. Rather, such forms fall into a smaller or larger, but always finite, number of classes, with the forms belonging to one class equivalent to one another, and those belonging to different classes not equivalent. Forms whose determinant is positive can represent positive and negative numbers alike; forms with a negative determinant, however, can represent only numbers having the same sign as $a$ and $c$, so that positive and negative forms are distinguished here. The simplest forms in each class have definite criteria, are called reduced forms, and can be regarded as representatives of the whole class.

Similar relations concerning ternary forms are established in the \emph{Disquisitiones Arithmeticae}. The determinant of the ternary form
\[
axx+byy+czz+2a^{\prime}yz+2b^{\prime}xz+2c^{\prime}xy
\]
is the number
\[
aa^{\prime}a^{\prime}+bb^{\prime}b^{\prime}+cc^{\prime}c^{\prime}-abc-2a^{\prime}b^{\prime}c^{\prime}
\]
Here too, equality of determinants is necessary for two forms to be equivalent, but is not sufficient. Rather, all forms with a specified determinant fall into a finite number of classes, in each of which the simplest forms may be called reduced and may, as it were, represent all the others. The distinction between positive and negative forms, however, behaves differently here than for binary forms. For every given determinant, whether positive or negative, there are some forms that can represent
\SourceLeaf{200}
positive and negative numbers alike (indifferent forms), and others that can represent either only positive or only negative numbers (positive or negative forms). But positive forms exist only for negative determinants, and negative forms only for positive ones. It is evident, moreover, that a form's character as indifferent, positive or negative belongs at the same time to the whole class to which it belongs. The present work is confined to positive forms, whose determinants must therefore be negative. Everything that holds for these evidently transfers of itself to negative forms, whereas the indifferent forms, entirely excluded from the work, require a quite different treatment.

As already mentioned, the theory of ternary forms in the \emph{Disquisitiones Arithmeticae} was developed only as far as was needed for its purpose there. Consequently, the problem of deciding whether two given ternary forms are equivalent had not yet been solved in full generality. It was indeed shown there how to find, for any given form, an equivalent form of the simplest kind, and that there can be only finitely many such reduced forms for any given determinant. But since each class contains several such reduced forms, which do not in all cases turn out \emph{immediately} to be equivalent, a criterion was still lacking by which their equivalence or non-equivalence could be determined with certainty. The author of the present work has now met this need for positive forms completely and with exemplary thoroughness. His procedure is, however, presented somewhat differently from the account we have just given, and from how the matter would stand if the concept of reduced positive forms included only the essential conditions of greatest simplicity. For positive forms, these conditions are that the numbers $a,b,c$, which are positive by their nature, must be no smaller than, respectively, $b^{\prime}$ or $c^{\prime}$, $a^{\prime}$ or $c^{\prime}$, and $a^{\prime}$ or $b^{\prime}$, without regard to signs. Mr. \textsc{Seeber} has added further qualifications to the concept of reduced forms such that each class can contain only one form of this kind, and must contain one. In view of a beautiful theorem found by Mr. \textsc{Seeber} from observed cases, to be mentioned further below, we give here the principal conditions that Mr. S. has incorporated into the concept of reduced forms:
\SourceLeaf{201}
1) among the numbers $a^{\prime},b^{\prime},c^{\prime}$, no two may have opposite signs; 2) without regard to sign, $2b^{\prime}$ and $2c^{\prime}$ must be no greater than $a$, further $a$ and $2a^{\prime}$ no greater than $b$, and $b$ no greater than $c$; 3) when $a^{\prime},b^{\prime},c^{\prime}$ are all negative, twice the sum of these numbers must be no greater than $a+b$. We may omit here the remaining qualifications that must be added for certain special cases.

The principal content of the work consists first in solving the problem of finding, for any given positive form, an equivalent form having the character of a reduced form according to the established definition; and then in the rigorous proof of the theorem that two non-identical reduced forms cannot be equivalent, or, what is the same thing, that each class contains only one reduced form. We must do full justice to the spirit of thoroughness with which these matters are carried through. And although we must regret the very great length of treatment involved, perhaps discouraging to some, since the solution of the problem takes 41 pages and the proof of the theorem 91 pages, we would by no means have this taken as a criticism. When a difficult problem or theorem is to be solved or proved, the first step, always to be acknowledged with due thanks, is that a solution or proof should be found at all. The question whether this could have been done more easily and simply remains idle so long as the possibility is not at the same time established by actually doing it. We therefore consider it premature to dwell on this question here. --- The remainder of the work chiefly contains equally thorough solutions of the following problems: to decide whether a given form contains another given form not equivalent to it; to find all possible transformations of a given form into a given equivalent form or one merely contained in it; and finally, for a given determinant, to give all possible classes of positive ternary forms.

We must also note that Mr. \textsc{Seeber} has expressed ternary forms somewhat differently from the \emph{Disquisitiones Arithmeticae}, where the coefficients of the products $yz$, $xz$, $xy$ were deliberately assumed to be even integers, whereas Mr. S. also allows odd ones, and therefore
\SourceLeaf{202}
denotes by $a^{\prime},b^{\prime},c^{\prime}$ what was denoted above by $2a^{\prime}$, $2b^{\prime}$, $2c^{\prime}$. The greater generality obtained in this way is evidently only apparent, or at least unnecessary, since everything that can be said about such forms with odd coefficients also follows of itself if their doubles are considered instead. We therefore cannot approve this change, which also entails some loss of simplicity. One consequence has been that what Mr. \textsc{Seeber} calls the determinant is always four times the number bearing that name in the \emph{Disquisitiones Arithmeticae}. In the present review we have retained the terminology of the \emph{Disquisitiones Arithmeticae}.

For the last-mentioned problem (to give all possible reduced forms for each given determinant), Mr. \textsc{Seeber} used a theorem to obtain bounds for the first three coefficients. According to this theorem, their product $abc$ cannot exceed three times the determinant. Mr. \textsc{Seeber} rigorously proves this theorem. In the preface, however, he remarks that among more than 600 cases he examined, he found not a single one in which that product exceeded twice the determinant. He therefore considers it highly probable that this tighter bound holds universally, but says that he did not succeed in finding a rigorous proof. Since this theorem, found by Mr. \textsc{Seeber} from observed cases, is both remarkable in itself and important for shortening the solution of the stated problem, we wish to add a very simple proof here, so that we too may contribute in this review to the further development of the theory. Two cases must be distinguished.

I. If none of the numbers $a^{\prime},b^{\prime},c^{\prime}$ is negative, put
\[
\begin{aligned}
b-2a^{\prime}&=d,&c-2b^{\prime}&=e,&a-2c^{\prime}&=f\\
c-2a^{\prime}&=g,&a-2b^{\prime}&=h,&b-2c^{\prime}&=i
\end{aligned}
\]
The definition of reduced positive forms immediately implies that if
\[
axx+byy+czz+2a^{\prime}yz+2b^{\prime}xz+2c^{\prime}xy
\]
is such a form, none of those six numbers is negative; it is also evident that $a,b,c$ are positive. If we now denote the form's (negative)
\SourceLeaf{203}
determinant by $-D$, we have the identity, readily checked by expansion,
\[
2D-abc=aa^{\prime}d+bb^{\prime}e+cc^{\prime}f+a^{\prime}hi+b^{\prime}gi+c^{\prime}gh+ghi
\]
in which none of the seven terms on the right can be negative, and consequently $abc$ is no greater than $2D$. The same conclusion follows in the same way from the identity
\[
2D-abc=aa^{\prime}g+bb^{\prime}h+cc^{\prime}i+a^{\prime}ef+b^{\prime}df+c^{\prime}de+def
\]

\Needspace{23\baselineskip}II. If none of the numbers $a^{\prime},b^{\prime},c^{\prime}$ is positive, put
\[
\begin{aligned}
b+2a^{\prime}&=d,&c+2b^{\prime}&=e,&a+2c^{\prime}&=f\\
c+2a^{\prime}&=g,&a+2b^{\prime}&=h,&b+2c^{\prime}&=i
\end{aligned}
\]
\[
\begin{aligned}
b+c+2a^{\prime}+2b^{\prime}+2c^{\prime}&=k\\
a+c+2a^{\prime}+2b^{\prime}+2c^{\prime}&=l\\
a+b+2a^{\prime}+2b^{\prime}+2c^{\prime}&=m
\end{aligned}
\]
and take the determinant of the form, as before, $=-D$. By the definition of reduced positive forms, none of the nine numbers $d,\allowbreak e,\allowbreak f,\allowbreak g,\allowbreak h,\allowbreak i,\allowbreak k,\allowbreak l,\allowbreak m$ can be negative. Thus the identity
\[
\begin{aligned}
6D-3abc={}&-aa^{\prime}(d+2k)-bb^{\prime}(e+2l)-cc^{\prime}(f+2m)\\
&-a^{\prime}hi-b^{\prime}gi-c^{\prime}gh+def+2ghi
\end{aligned}
\]
in which all terms on the right are positive or zero, since $a^{\prime},b^{\prime},c^{\prime}$ are not positive but negative or zero, shows that $3abc$ cannot exceed $6D$, or $abc$ exceed $2D$. The same conclusion follows likewise from the identity
\[
\begin{aligned}
6D-3abc={}&-aa^{\prime}(g+2k)-bb^{\prime}(h+2l)-cc^{\prime}(i+2m)\\
&-a^{\prime}ef-b^{\prime}df-c^{\prime}de+2def+ghi
\end{aligned}
\]
Both equations are symmetric. If full symmetry is given up, the proof can be carried out with an even smaller number of terms, for example by the identity
\[
\begin{aligned}
8D-4abc={}&-2aa^{\prime}(g+k)-2bb^{\prime}(e+l)-4cc^{\prime}m\\
&+(c+e)df+(c+g)hi
\end{aligned}
\]

\SourceLeaf{204}
We now wish to add a few remarks on the meaning of positive binary and ternary quadratic forms outside higher arithmetic. It is unnecessary to treat negative forms separately, while indifferent forms lie wholly outside this treatment.

The positive binary form $axx+2bxy+cyy$ represents, in general, the square of the distance between two unspecified points in a plane whose coordinates, relative to two axes inclined to one another at an angle with cosine $=\frac{b}{\surd ac}$, differ by $x\surd a$, $y\surd c$. If $x$ and $y$ are to mean only \emph{integers}, the form therefore refers to a system of points arranged in parallelograms, lying at the intersections of two systems of parallel lines. The lines in each system are equally spaced: the spacings in one, measured parallel to the lines in the second, are $=\surd a$, and the spacings in the other, measured parallel to the lines in the first, $=\surd c$; the inclination of the two systems is the one given above. The plane thus appears divided entirely into equal parallelograms whose vertices make up the system of points, with none of these points lying inside a parallelogram. The determinant taken with positive sign, thus $ac-bb$, is the square of the area of an elementary parallelogram. One and the same system of such points can be divided into parallelograms in infinitely many different ways and thus referred to equally many different forms. All these different forms are, however, what is technically called equivalent, and the area of an elementary parallelogram always remains the same. Two forms that are not equivalent, but of which one contains the other, refer to the same system of points: the first form to the whole system, the second to a part. Two forms that are technically called improperly equivalent (improprie aequivalentes) refer to two equal but oppositely placed systems of points, the plane being thought of as turned over, and so on.

In the same way, the positive ternary form
\[
axx+byy+czz+2a^{\prime}yz+2b^{\prime}xz+2c^{\prime}xy
\]
represents, in general, the square of the distance between two unspecified points in space whose coordinates relative to three axes (1), (2), (3) give the differences $x\surd a$, $y\surd b$, $z\surd c$:
\SourceLeaf{205}
the cosines of the angles between axes (2) and (3), (1) and (3), and (1) and (2) are respectively $\frac{a^{\prime}}{\surd bc}$, $\frac{b^{\prime}}{\surd ac}$, $\frac{c^{\prime}}{\surd ab}$. If $x,y,z$ are to mean only integers, the form refers to a system of points arranged in parallelepipeds, that is, points arising as the intersections of three systems of parallel, equally spaced planes. The whole space thus appears divided into equal parallelepipeds whose vertices make up that system of points, and the square of the volume of an elementary parallelepiped equals the determinant of the ternary form taken with positive sign\textsuperscript{.}. Equivalent forms represent one and the same system of points, referred only to other axes or fundamental planes. In the same way, all the other principal aspects of the theory of ternary forms find their geometric meaning here: one form being contained in another; the representation of a specified number or an indeterminate binary form by a ternary form; the theory of the adjoint ternary forms (formae adiunctae); the disappearance of the distinction between proper and improper equivalence; the nature of reduced forms; and so on. We must, however, confine ourselves to the indications above, especially since the present work, which considers ternary forms solely from a purely arithmetic standpoint, has given only indirect occasion for them. One will at least see from this what a rich field is opened here to investigations that have great theoretical interest in themselves and can also be used for a treatment of all relations among crystal forms that is both convenient and general. This is not the place to enter into the details of this application. We must nevertheless observe that, although $a,b,c,a^{\prime},b^{\prime},c^{\prime}$ were originally assumed to denote integers, the greater part of the theory of ternary forms, and in particular what is required for that application, remains valid independently of this assumption. Indeed, \textsc{Haüy}'s specifications lead, for most kinds of crystal, to very simple integer values of the coefficients in the ternary forms referring to the corresponding arrangement of the system of points. But the more accurate later measurements of \textsc{Wollaston}, \textsc{Malus}, \textsc{Biot}, \textsc{Kupffer} and others contradict this and make it doubtful whether rational ratios of those coefficients agree with nature in every case. In any case, however, if one does not wish to drop from the theory the
\SourceLeaf{206}
restriction to integer values of the coefficients, integers can always be found that come as close as one wishes to the results of measurement, since what matters here is their ratios to one another, rather than their absolute values.

Finally, we wish to give the geometric meaning of \textsc{Seeber}'s theorem mentioned above. If a parallelepiped is such that none of its twelve edges (of which four at a time are equal) is greater than any of the twelve face diagonals (which are equal in pairs) or any of the four diagonals of the parallelepiped, then its volume multiplied by $\surd2$ is no smaller than the volume of a rectangular parallelepiped formed from the same edges.
\BookRule{.28\linewidth}

\clearpage
\SourceLeaf{207}
\GaussNewcommand{\BookRunningTitle}{Manuscript Papers}
\thispagestyle{empty}
\pdfbookmark[0]{Manuscript Papers}{en-handschriftlicher-nachlass}\hypertarget{en-handschriftlicher-nachlass}{}\zlabel{en-handschriftlicher-nachlass}
\vspace*{.25\textheight}
\begin{center}
{\Large MANUSCRIPT}\par\vspace{2.8cm}
{\Huge PAPERS.}
\end{center}
\vfill

\clearpage
\SourceLeaf{209}
\GaussNewcommand{\BookRunningTitle}{Manuscript Papers. Analysis of Residues}
\pdfbookmark[0]{Solution of a Pure Congruence. Analysis of Residues}{en-analysis-residuorum-pars-prior}\hypertarget{en-analysis-residuorum-pars-prior}{}\zlabel{en-analysis-residuorum-pars-prior}
\begin{center}
{\large SOLUTION OF THE CONGRUENCE $X^m-1\equiv0$.}\par\medskip
ANALYSIS OF RESIDUES. CHAPTER SIX. FIRST PART.
\end{center}
\BookRule{.18\linewidth}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{en-analysis-residuorum-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\Article{237}
In Chapter \textsc{iii} we showed that the congruence $x^n\equiv1$, when a prime number $p$ is taken as modulus, has $\mu$ roots, where $\mu$ is the greatest common divisor of the numbers $n$ and $p-1$, and that these roots agree exactly with the roots of the congruence $x^\mu\equiv1$. It therefore suffices to consider the case in which $n$ is a divisor of $p-1$. That the solution not only of the congruence $x^n-1\equiv0$ but of any other congruence for arbitrary moduli can be derived from its solution for prime moduli has already been shown at various places and will be developed more fully below (Chapter \textsc{viii}).

\Article{238}
But there is no need to stop even here. In the same Chapter \textsc{iii} we explained that the solution of the congruence $x^n\equiv1$ depends on the solution of similar congruences $x^a\equiv1$, $x^b\equiv1$, and so on, where $a,b$, and so on, are primes or powers of primes, and $n$ is the product of these numbers. Namely, if $A,B$, and so on, are respectively any roots of the congruences $x^a\equiv1$, $x^b\equiv1$, and so on, their product $AB\ldots$ will be one of the roots of the congruence $x^n\equiv1$. Our investigations will therefore be confined to solving the congruence $x^n\equiv1\;(\mathrm{mod.}\,p)$, where $p$ is a prime, and $n$ a prime or a power of a prime and also a divisor of $p-1$.

\SourceLeaf{210}
\Article{239}
Furthermore, Chapter \textsc{iii} shows that among the roots of the congruence $x^n\equiv1$ there are always some whose powers can represent all the others. Thus, if $r$ denotes a root of this kind (we called it \emph{primitive} above when $n=p-1$, and shall retain this expression here, though in a broader sense), all the roots of the proposed congruence will be
\[
1,\ r,\ rr,\ r^3\quad\dotsfive\quad r^{n-1}
\]
We must therefore direct every effort towards finding roots of this kind, since once they have been found the others will become evident of themselves. For brevity we denote any power of $r$ by its exponent enclosed in parentheses, so that $(0)$ denotes unity, $(1)$ any primitive root of the congruence $x^n\equiv1$, $(2)$ the square of $(1)$, and so on. Thus the sequence $(0),\ (1),\ (2),\ (3),\dotsfour(n-1)$ includes all the roots. It is also known that $(k)$ will always be such a primitive root whenever $k$ is coprime to $n$; that is, in our case, where $n$ is a power of the prime $t$, $=t^\nu$, whenever $t$ does not divide $k$. The symbols $(1)$, $(2)$, and so on, are evidently undetermined in themselves; but as soon as a definite value is assigned to $(1)$, all the others become determined.

\Article{240}
Since our aim is to investigate primitive roots before the others, we must first separate them from the rest. This is done by removing from the sequence $(0),(1),(2)\ldots(n-1)$ all terms $(k)$ for which $k$ is divisible by $t$. If $n$ is prime, or $\nu=1$, only $(0)$ is to be removed. Before proceeding to investigate the remaining roots, however, we earnestly advise the reader to work out several examples, so as to see concretely everything that might otherwise seem too general. We give one example; but this will not make it unnecessary to work out others independently.

Let $p=29$; $n=7$. The seven roots of the congruence $x^7\equiv1\;(\mathrm{mod.}\,29)$ will be $1,7,16,20,23,24,25$. Since $n$ is prime, all these roots except $1$ will be primitive. Thus, if $7=(1)$, the symbols will have the following meanings:
\[
\begin{array}{ccccccc}
(0)&(1)&(2)&(3)&(4)&(5)&(6)\\
1&7&20&24&23&16&25
\end{array}
\]

\SourceLeaf{211}
Everyone will also remember that the symbols $(n)$ and $(0)$, $(n+1)$ and $(1)$, and so on, and in general $(a)$ and $(b)$, are equivalent whenever $a\equiv b\;(\mathrm{mod.}\,n)$.

\Article{241}
For our purpose, however, we must proceed in yet another way. We retain only those terms $(k)$ for which $k$ is not divisible by $t$, whose number is $\frac{t-1}{t}\pdot n=\lambda$. All these numbers, or numbers congruent to them modulo $n$, can be represented by successive powers of some number. Let this be $=\rho$; then all the primitive roots of the congruence $x^n\equiv1$ will be denoted as follows:
\[
(1)\quad(\rho)\quad(\rho^2)\quad(\rho^3)\ \dotsfour\ (\rho^{\lambda-1})
\]
By this device we completely exclude all nonprimitive roots; the reasons and advantages will become clearer below. In our example we may therefore put $\rho=3$, and the primitive roots of the congruence $x^7\equiv1$ are arranged as follows:
\[
\begin{array}{rcccccc}
&(1)&(3)&(3^2)&(3^3)&(3^4)&(3^5)\\
\text{or}&(1)&(3)&(2)&(6)&(4)&(5)\\
\text{which are}&7&24&20&25&23&16
\end{array}
\]

\Needspace{10\baselineskip}\Article{242}
To let the reader know the aim of the following investigations, it will be useful to state the theorem that we propose to prove and clarify.

\emph{If the number $\lambda$, which is $=t^{\nu-1}\pdot t-1$, has prime factors $a,b,c,d$, and so on, and $\lambda=a^\alpha b^\beta c^\gamma\ldots$, the solution of the congruence $x^n-1\equiv0$ depends on solving $\alpha+\beta+\dotstwo$ congruences of lower degree, of which $\alpha$ have degree $a$, $\beta$ degree $b$, $\gamma$ degree $c$, and so on.}

Thus, in our example, solving the congruence $x^7\equiv1$ depends on a congruence of degree two and another of degree three; and it is apparent in general that the degrees of these congruences never depend on the modulus $p$. To reach the proof of this theorem, however, we must first give some propositions concerning the connection between congruences and their roots, although these investigations properly belong to Chapter eight, where they are to be pursued further.

\SourceLeaf{212}
\Article{243}
\textsc{Theorem.}\quad\emph{Suppose the congruence}
\[
x^m+Ax^{m-1}+Bx^{m-2}+\dotsfour+N\equiv0\;(\text{prime modulus})
\]
\emph{is such that, when the product of the $m$ factors $x-r$, $x-r^{\prime}$, $x-r^{\prime\prime}$, $x-r^{\prime\prime\prime}\ldots$ is expanded to give $x^m+ax^{m-1}+bx^{m-2}\ldots+n$, we have $A\equiv a$, $B\equiv b$, $C\equiv c$, and so on, modulo $p$. Then the quantities $r,r^{\prime},r^{\prime\prime}\ldots$ will be roots of the proposed congruence, and it will have no others.}

\emph{Proof.}\quad I. We always have
\[
\begin{aligned}
&x^m+Ax^{m-1}+Bx^{m-2}+\ldots\\
&\qquad\equiv x^m+ax^{m-1}+bx^{m-2}+\ldots\;(\mathrm{mod.}\,p)
\end{aligned}
\]
But the latter side of the congruence becomes $=0$ on setting $x=r$, $x=r^{\prime}$, $x=r^{\prime\prime}$, and so on; therefore, for these values of $x$, the former side becomes $\equiv0\;(\mathrm{mod.}\,p)$. This proves the first part.

II. If another value $\rho$, congruent to none of $r,r^{\prime}$, and so on, also satisfied the proposed congruence, we would have
\[
\begin{aligned}
0&\equiv\rho^m+A\rho^{m-1}+B\rho^{m-2}+\ldots\\
&\equiv\rho^m+a\rho^{m-1}+b\rho^{m-2}+\ldots\\
&\equiv(\rho-r)(\rho-r^{\prime})(\rho-r^{\prime\prime})(\rho-r^{\prime\prime\prime})\ldots
\end{aligned}
\]
But since none of the factors $\rho-r$, $\rho-r^{\prime}$, $\rho-r^{\prime\prime}$, and so on, is $\equiv0$, their product being $\equiv0$ is impossible, because $p$ is prime. There are therefore no roots besides $r,r^{\prime}$, and so on. This proves the second part.

\Needspace{12\baselineskip}\Article{244}
\textsc{Problem.}\quad\emph{Let $r,r^{\prime},r^{\prime\prime}\ldots$ be unknown quantities, whose number is $=m$, whose sum is $=\alpha$, sum of squares $=\beta$, sum of cubes $=\gamma\ldots$, and sum of powers with exponent $m$ is $=\mu$. Suppose that these numbers, also $=m$ in number, are not themselves given, but instead other numbers $\alpha^{\prime},\beta^{\prime},\gamma^{\prime}$, and so on, congruent to them individually modulo $p$, where this is a prime and $>m$. Find a congruence of degree $m$ whose roots are $r,r^{\prime},r^{\prime\prime}$, and so on.}

\emph{Solution.}\quad Regard $r,r^{\prime},r^{\prime\prime}$, and so on, as the roots of an equation
\[
x^m+Ax^{m-1}+Bx^{m-2}+Cx^{m-3}+\ldots=0
\]
and determine its coefficients $A,B,C$, and so on, by the known method, using congruence in place of equality; namely, put
\SourceLeaf{213}
\[
\begin{aligned}
-A&\equiv\alpha^{\prime}\\
-2B&\equiv\beta^{\prime}+A\alpha^{\prime}\\
-3C&\equiv\gamma^{\prime}+A\beta^{\prime}+B\alpha^{\prime}\\
-4D&\equiv\delta^{\prime}+A\gamma^{\prime}+B\beta^{\prime}+C\alpha^{\prime}\\
&\text{etc.}\\
-mN&\equiv\mu^{\prime}+A\lambda^{\prime}+\text{etc.}
\end{aligned}
\]
\begingroup\rightskip=0pt plus2em\relax These coefficients cannot be undetermined, since all the numbers \mbox{$1,2,3\ldots m<p$}. I say that the congruence
\[
x^m+Ax^{m-1}+Bx^{m-2}+\ldots+N\equiv0
\]
is the one required.\par\endgroup

\emph{Proof.}\quad Let the equation whose roots are $r,r^{\prime},r^{\prime\prime},r^{\prime\prime\prime}$, and so on, be
\[
x^m+ax^{m-1}+bx^{m-2}+\ldots=0
\]
Then
\[
\begin{aligned}
-a&=\alpha\\
-2b&=\beta+a\alpha\\
-3c&=\gamma+a\beta+b\alpha\\
-4d&=\delta+a\gamma+b\beta+c\alpha\\
&\text{etc.}
\end{aligned}
\]
\Needspace{12\baselineskip}It will be evident to everyone from this that
\[
a\equiv A,\quad b\equiv B,\quad c\equiv C\ \text{etc.}\;(\mathrm{mod.}\,p)
\]
so, by the preceding section, the numbers $r,r^{\prime},r^{\prime\prime}$, and so on, which are roots of the \emph{equation}
\[
x^m+ax^{m-1}+bx^{m-2}+\ldots=0
\]
will also be roots of the \emph{congruence}
\[
x^m+Ax^{m-1}+Bx^{m-2}+\ldots\equiv0\qquad\text{Q. E. D.}
\]
We leave the construction of examples to the readers.

\Article{245}
We return to our purpose. Retaining the symbols used in sections 242 and earlier, we undertake to show that, if $\lambda$ is the product of any factors
\SourceLeaf{214}
$efg$, and so on, the primitive roots of the congruence $x^n\equiv1$, whose number is $\lambda$, can be divided into $e$ classes in such a way that the sums of the roots assigned to each class are given by a congruence of degree $e$. Once these are taken as known, each class can be subdivided into $f$ groups so that the sum of each group is given by a congruence of degree $f$. These groups can be subdivided again, and so on, until the individual roots are reached.

\Article{246}
\emph{Definition.}\quad We shall call the collection of \emph{all} terms contained in a form $(\rho^{ke+\alpha})$ of this kind (section 241) a \emph{complete period}, or simply a \emph{period}. Here $e$ denotes any divisor of $\lambda$; $\alpha$ any given number; and $k$ all integers from $0$ to $\frac{\lambda}{e}-1$. For brevity we denote such a period by $(e\ast\alpha)$. Thus, in our example, the terms
\[
\begin{array}{rclcl}
&(1),(2),(4)&\text{form the periods}&(2\ast0)&\text{,}\\
&(3),(6),(5)&&(2\ast1)&\\
\text{and}&(1),(6)&\text{form these}&(3\ast0)&\\
&(3),(4)&&(3\ast1)&\\
&(2),(5)&&(3\ast2)&
\end{array}
\]

\emph{Now, if all terms are distributed into periods in any way, and each period is again divided into smaller periods, and so on, we say that what we promised in the preceding section is achieved.}

Before entering into this exposition itself, however, we shall show that, although the formation of such a period depends on the two somewhat arbitrary quantities $r,\rho$, it contains nothing indeterminate: however these quantities are chosen, the same terms always come together in the same period, provided that the number of terms the period is to contain has been prescribed.

The criterion that two terms $A,B$ belong to the same period is that each is contained in a form $(\rho^{ke+\alpha})$ of this kind, or that $A\equiv r^{\rho^{ke+\alpha}}$, $B\equiv r^{\rho^{k^{\prime}e+\alpha}}\;(\mathrm{mod.}\,p)$. Here $r$ is a primitive root of the congruence $x^n\equiv1\;(\mathrm{mod.}\,p)$, and $\rho$ a primitive root of the congruence $x^\lambda\equiv1\;(\mathrm{mod.}\,n)$; see above.

We must show that, if, in place of the numbers $r,\rho$, other numbers, say $s,\sigma$, are chosen, then $A$ and $B$ are contained in similar forms $s^{\sigma^{le+\beta}}$, $s^{\sigma^{l^{\prime}e+\beta}}$.

\SourceLeaf{215}
Let $s^m\equiv r\;(\mathrm{mod.}\,p)$; $\sigma^\mu\equiv\rho\;(\mathrm{mod.}\,n)$ and $m\equiv\sigma^\zeta\;(\mathrm{mod.}\,n)$, which is possible because $r,\rho$ are primitive roots. Moreover, $m$ will be coprime to $n$, and $\mu$ to $\lambda$ (Chapter \textsc{iii}). By the appropriate substitutions we obtain
\[
A\equiv s^{\sigma^{\mu ke+\mu\alpha+\zeta}},\qquad B=s^{\sigma^{\mu k^{\prime}e+\mu\alpha+\zeta}}\qquad\text{Q. E. D.}
\]

\Article{247}
\textsc{Theorem.}\quad\emph{The product of two similar periods can be formed, independently of the number $p$, by adding similar periods and given numbers.}

(We call periods similar when they contain equally many terms, or when the number $e$ is the same.)

Example. Let $n=7$. The product of the periods $(1)+(6)$ and $(2)+(5)$ is, because $(a)\times(b)=(a+b)$, $(3)+(6)+(8)+(11)$, or it consists of the periods $(3)+(4)$ and $(1)+(6)$.

\emph{Proof.}\quad Let $\frac{\lambda}{e}=f$, and let the given periods be $(e\ast\alpha)$ and $(e\ast\beta)$, or the sums
\[
\begin{aligned}
&(\rho^\alpha)+(\rho^{\alpha+e})+(\rho^{\alpha+2e})+\ldots+(\rho^{\alpha+(f-1)e})\ \dotsfive\ P\\
&(\rho^\beta)+(\rho^{\beta+e})+(\rho^{\beta+2e})+\ldots+(\rho^{\beta+(f-1)e})\ \dotsfive\ Q
\end{aligned}
\]

The product $PQ$ consists of $f^2$ terms. Arrange them as follows. Form $f$ rows, each consisting of $f$ terms. Let the first contain the product of $P$ with $(\rho^\beta)$, the second the product $P\pdot(\rho^{\beta+e})$, and so on, and so on. In the first row let the product arising from the term $(\rho^\alpha)$ occupy the first place, that from $(\rho^{\alpha+e})$ the second, and the others follow in succession. In the second row assign the first place to the product arising from $(\rho^{\alpha+e})$, the second to that from $(\rho^{\alpha+2e})$, and so on, and finally the last place to that from $(\rho^\alpha)$. Let the third begin with the product arising from $(\rho^{\alpha+2e})$, and continue in this way, following the product from the last term with the products from the first and second terms, and so on, and so on. Thus, denoting the successive terms of the period $P$ by $1,2,3\ldots z$ and those of the period $Q$ by $\mathrm{I},\mathrm{II},\mathrm{III},\dotsfour Z$, arrange the terms of $PQ$ as
\[
\begin{aligned}
&1\pdot\mathrm{I}+2\pdot\mathrm{I}+3\pdot\mathrm{I}+4\pdot\mathrm{I}+\dotstwo+z\pdot\mathrm{I}\\
&2\pdot\mathrm{II}+3\pdot\mathrm{II}+4\pdot\mathrm{II}+\dotsfour+1\pdot\mathrm{II}\\
&3\pdot\mathrm{III}+4\pdot\mathrm{III}+\ldots+1\pdot\mathrm{III}+2\pdot\mathrm{III}\\
&\qquad\text{etc.}\quad\text{etc.}
\end{aligned}
\]

Now collect all terms occupying the same place in the individual rows into $f$ groups; and I say
\SourceLeaf{216}
\par\noindent $1^{\circ}$ if any term is $\equiv1$, all the other terms in the same group will also be $\equiv1$

\noindent $2^{\circ}$ every group in which no term is $\equiv1$ forms a period. --- Once these statements have been proved, we will evidently have achieved our purpose.

\Needspace{12\baselineskip}The general form of such a group is
\[
\begin{gathered}
(\rho^{\alpha+ke}+\rho^\beta),\quad(\rho^{\alpha+(k+1)e}+\rho^{\beta+e}),\quad(\rho^{\alpha+(k+2)e}+\rho^{\beta+2e}),\\
\ldots\ (\rho^{\alpha+(k+f-1)e}+\rho^{\beta+(f-1)e})
\end{gathered}
\]
Indeed, in place of $\rho^{\alpha+(k-1)e}$ one can also write $\rho^{\alpha+(k+f-1)e}$, since $ef=\lambda$ and $\rho^\lambda\equiv1\;(\mathrm{mod.}\,n)$, and similarly for the preceding terms. Put $\rho^{\alpha+ke}+\rho^\beta\equiv\rho^\chi\;(\mathrm{mod.}\,n)$, which is permissible unless $\rho^{\alpha+ke}+\rho^\beta$ happens to be divisible by $n$\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{The proposition will have to be expressed somewhat differently if $n$ denotes a power of a prime in general; when it is a prime number, however, nothing needs changing.}\endgroup. The group can then be represented as $(\rho^\chi)$, $(\rho^{\chi+e})$, $(\rho^{\chi+2e})\ldots(\rho^{\chi+(f-1)e})$, which is evidently the period $(e\ast\chi)$. But if $\rho^{\alpha+ke}+\rho^\beta$ is divisible by $n$, all terms of the group will be $\equiv(0)$, that is, $\equiv1$. Q.\,E.\,D.

\emph{Note.} This proof also gives a very easy method of expanding the product. We shall give another below which lacks this advantage, but seems worthy of consideration for its simplicity.

\Article{248}
We call all the smaller periods that make up a larger period a system of periods. Thus this name will be given to the periods
\[
(ef\ast\alpha),\quad(ef\ast f+\alpha),\quad(ef\ast2f+\alpha)\ \dotsfour\ (ef\ast(e-1)f+\alpha)
\]
that make up the period $(f\ast\alpha)$. It will be \emph{properly ordered} if the numbers placed after the sign $\ast$, here $\alpha$, $f+\alpha$, $2f+\alpha$, follow an arithmetic progression with difference $f$. Finally, systems are \emph{similar} if both their smaller and their larger periods are similar.

\textsc{Theorem.} \emph{If the periods of two similar, properly ordered systems are multiplied together, namely the first by the first, the second by the second, the third by the third, and so on, the sum of all the products can be formed from given numbers and periods similar to the larger period.}

\emph{Proof.} Let the systems be
\[
\begin{gathered}
(ef\ast\alpha),\quad(ef\ast\alpha+f),\quad(ef\ast\alpha+2f)\ldots\\
(ef\ast\beta),\quad(ef\ast\beta+f),\quad(ef\ast\beta+2f)\ldots
\end{gathered}
\]

\SourceLeaf{217}
The products of the individual periods of the first system with the corresponding periods of the second consist, by the preceding section, of integers and similar periods. A little attention to how these periods arise shows that, if $(ef\ast\alpha)\times(ef\ast\beta)$ consists of an integer $N$ and periods $(ef\ast A)$, $(ef\ast B)$, $(ef\ast C)$, and so on, the products are then formed as follows:
\[
\begin{aligned}
&(ef\ast\alpha+f)\times(ef\ast\beta+f)\text{ from }N\text{ and periods}\\
&\hspace{2em}(ef\ast A+f),\quad(ef\ast B+f),\quad(ef\ast C+f)\text{ etc.}\\
&(ef\ast\alpha+2f)\times(ef\ast\beta+2f)\text{ from }N\text{ and periods}\\
&\hspace{2em}(ef\ast A+2f),\quad(ef\ast B+2f),\quad(ef\ast C+2f)\text{ etc.}
\end{aligned}
\]
and in general
\[
\begin{aligned}
&(ef\ast\alpha+\mu f)\times(ef\ast\beta+\mu f)\text{ from }N\text{ and periods}\\
&\hspace{2em}(ef\ast A+\mu f),\quad(ef\ast B+\mu f),\quad(ef\ast C+\mu f)\text{ etc.}
\end{aligned}
\]
It follows directly that the sum of all the periods will be
\[
eN+(f\ast A)+(f\ast B)+(f\ast C)\text{ etc.}\qquad\text{Q.\,E.\,D.}
\]
This proof also supplies a method for finding that sum.

\Article{249}
It is easy to make this theorem still more general. Namely, if there are any number of similar, properly ordered systems, and the products of all the first periods, all the second periods, and so on, are formed, the sum of all these products consists of numbers and larger periods. If all these systems are taken to be equal, the sum of powers of all the periods, whatever the exponent, will consist of numbers and periods similar to the larger one. The aim of these results is now apparent. Let $\lambda=efgh\ldots$. Divide all the primitive roots into $e$ periods $A,A^{\prime},A^{\prime\prime}$, and so on, each of these again into $f$: $B,B^{\prime},B^{\prime\prime}$, and so on, and each of these into $g$: $C,C^{\prime},C^{\prime\prime}$, and so on. The sum of all the periods is given: it is $\equiv-1$. But according to what we have just said, we shall also have
\[
\begin{gathered}
(A)^2+(A^{\prime})^2+(A^{\prime\prime})^2+(A^{\prime\prime\prime})^2+\text{etc.}\\
(A)^3+(A^{\prime})^3+(A^{\prime\prime})^3+(A^{\prime\prime\prime})^3+\text{etc.}\\
\text{etc. etc.}
\end{gathered}
\]

Hence, by section 244, a congruence of degree $e$ can be found whose roots are $A,A^{\prime},A^{\prime\prime}$, and so on. Taking these as known, let each period be divided into smaller ones:
\SourceLeaf{218}
\[
\begin{array}{rclll}
A&\text{into}&B,&B^{\prime},&B^{\prime\prime}\ldots\\
A^{\prime}&\text{into}&B^{(n)},&B^{(n+1)},&B^{(n+2)}\ldots\\
&\text{etc.}
\end{array}
\]
Thus $B+B^{\prime}+B^{\prime\prime}+\ldots\equiv A$ is given. But
\[
\begin{gathered}
(B)^2+(B^{\prime})^2+(B^{\prime\prime})^2+\ldots\\
(B)^3+(B^{\prime})^3+(B^{\prime\prime})^3+\ldots\\
\text{etc.}
\end{gathered}
\]
consists of units and the periods $A,A^{\prime},A^{\prime\prime}$, and so on. Therefore $B,B^{\prime},B^{\prime\prime}$, and so on, will be given by a congruence of degree $f$, from which they can be found; and similarly the periods making up $A^{\prime},A^{\prime\prime}$, and so on, can be determined. Anyone will now see that every period can be subdivided into smaller ones by precisely the same method, until the roots themselves are reached.

\Article{250}
But a difficulty occurs in applying these rules, and we must remove it. Since each congruence has several roots, we must decide which label to assign to each, so that they can be properly distinguished from one another. The labels of the periods depend on the numbers $r,\rho$, which can be chosen at will, so their labelling must also involve something arbitrary. The number $\rho$ must, however, be fixed at the outset. The main feature of our method is that we derive smaller periods from larger ones. But this cannot be done without the proper order of the periods, which we have obtained through their \emph{labels}. We must therefore ensure that all periods are distinguished by their labels as soon as they have been found.

Let the period $A$ be denoted by $(e\ast\alpha)$ and divided into $f$ periods $B,C,D$, and so on, which must be labelled. Each is clearly contained in a form $(ef\ast ke+\alpha)$ of this kind. But I say that, for one of them, $B$, the number $k$ can be chosen at will, and the placement of the others derived from it.

Let $R$ be any primitive root of the congruence $x^n\equiv1$, and let $B$ consist of the terms $R^\mu+R^\nu+\text{etc.}$. Put $\frac1\mu\rho^{ke+\alpha}\equiv\frac1\upsilon\;(\mathrm{mod.}\,n)$, and, since the value of $r$ is arbitrary, provided only that $A$ receives the label $(e\ast\alpha)$, which evidently happens of itself, put $r\equiv R^\upsilon\;(\mathrm{mod.}\,p)$. Then the first term of $B$ will be $r^{\rho^{ke+\alpha}}$, and $B$ may be denoted by
\SourceLeaf{219}
$(ef\ast ke+\alpha)$. If, in place of $R^\mu$, we had considered the term $R^\nu$, we would have obtained a different value of $r$. But it is readily seen that, for any root $\rho$, the root $r$ can have $\frac\lambda{ef}$ different values.

\Needspace{15\baselineskip}\Article{251}
Let us now see how, once one period is labelled, the others are distinguished by their labels. For this purpose, however, we must seek another method of finding the remaining periods: insofar as they, like $A$ itself, are roots of a congruence, no order is discernible among them. Suppose that $A$ is denoted by $(ef\ast0)$. It follows from the preceding discussion that
\[
\begin{aligned}
A^2&\text{ has the form }M+N(ef\ast0)+O(ef\ast1)+P(ef\ast2)+\ldots\\
A^3&\text{ has the form }M^{\prime}+N^{\prime}(ef\ast0)+O^{\prime}(ef\ast1)+\ldots\\
&\text{etc.}\\
A^{ef-1}&\text{ has the form }M^\ast+N^\ast(ef\ast0)+O^\ast(ef\ast1)+\ldots
\end{aligned}
\]
To these is added the congruence
\[
(ef\ast0)+(ef\ast1)+\ldots+(ef\ast ef-1)\equiv-1
\]
We thus have $cf-1$ linear congruences and the same number of unknown quantities, which can therefore be determined by elimination.

\Needspace{6\baselineskip}\emph{Note.} A case may occur in which the unknown quantities are given by expressions of the form $\frac{V}{Wp}$. We shall show below how this difficulty can be remedied. Since this case can occur only very rarely, we do not wish to dwell on it here.

\Article{252}
Let this suffice in general for solving pure congruences. Much more will be said about them at various places below; in particular, many things can be taken over from the solution of pure equations, which we shall not neglect to note in their proper places. We add another example: comparing it with the rules will make everything clearer to those with less experience.

Let $n=31$, $p=311$; that is, we seek the roots of the congruence $x^{31}-1\equiv0\;(\mathrm{mod.}\,311)$. We must first find a primitive root of the congruence $y^{30}-1\equiv\;(\mathrm{mod.}\,31)$, such as $y\equiv3$. Thus put $\rho\equiv3$, and first divide all the primitive roots of the proposed congruence into $5$ periods, namely
\SourceLeaf{220}
\[
\begin{array}{rl}
(5\ast0)\ \dotsfive&(1)+(26)+(25)+(30)+(5)+(6)\\
(5\ast1)\ \dotsfive&(3)+(16)+(13)+(28)+(15)+(18)\\
(5\ast2)\ \dotsfive&(9)+(17)+(8)+(22)+(14)+(23)\\
(5\ast3)\ \dotsfive&(27)+(20)+(24)+(4)+(11)+(7)\\
(5\ast4)\ \dotsfive&(19)+(29)+(10)+(12)+(2)+(21)
\end{array}
\]

The required calculations give the sum of the periods $\equiv-1$, of their squares $\equiv25$, cubes $\equiv26$, fourth powers $\equiv249$, and fifth powers $\equiv564$.

Thus the periods will be the roots of the congruence
\[
x^5+x^4-12x^3-21x^2+x+5\equiv0
\]

Further, one finds
\[
\begin{aligned}
(5\ast0)^2&\equiv6+2(5\ast0)+2(5\ast3)+(5\ast4)\\
(5\ast0)^3&\equiv12+15(5\ast0)+4(5\ast1)+3(5\ast2)+6(5\ast3)+6(5\ast4)\\
(5\ast0)^4&\equiv90+60(5\ast0)+28(5\ast1)+26(5\ast2)+49(5\ast3)+38(5\ast4)
\end{aligned}
\]
and hence, by elimination,
\[
\begin{aligned}
5(5\ast1)&\equiv3(5\ast0)^4-(5\ast0)^3-33(5\ast0)^2-24(5\ast0)+15\\
5(5\ast2)&\equiv-2(5\ast0)^4-(5\ast0)^3+22(5\ast0)^2+31(5\ast0)\\
5(5\ast3)&\equiv(5\ast0)^4-2(5\ast0)^3\\
5(5\ast4)&\equiv-2(5\ast0)^4+4(5\ast0)^3
\end{aligned}
\]

One root of the congruence found above is $\equiv17$. Thus, if $(5\ast0)\equiv17$, then $(5\ast1)\equiv183$, $(5\ast2)\equiv263$, $(5\ast3)\equiv91$, $(5\ast4)\equiv67$.

Now divide each of the periods found into three again, namely
\[
\begin{array}{rl}
(5\ast0)&\text{into }(15\ast0),\ (15\ast5),\ (15\ast10)\\
&\text{or into }(1)+(30),\ (26)+(5),\ (25)+(6)\\
(5\ast1)&\text{into }(15\ast1),\ (15\ast6),\ (15\ast11)\\
&\text{or into }(3)+(28),\ (16)+(15),\ (13)+(18)\\
&\text{etc.}\qquad\text{etc.}
\end{array}
\]

Suppose that the periods into which the following are divided are roots of the respective congruences:
\[
\begin{array}{rll}
(5\ast0)&\text{are roots of}&x^3+Ax^2+Bx+C\equiv0\\
(5\ast1)&&x^3+A^{\prime}x^2+B^{\prime}x+C^{\prime}\equiv0\\
(5\ast2)&&x^3+A^{\prime\prime}x^2+B^{\prime\prime}x+C^{\prime\prime}\equiv0\\
&\text{etc.}
\end{array}
\]

\SourceLeaf{221}
Then
\[
\begin{array}{lll}
A\equiv-(5\ast0),&B\equiv(5\ast0)+(5\ast3),&C\equiv-2-(5\ast4)\\
A^{\prime}\equiv-(5\ast1),&B^{\prime}\equiv(5\ast1)+(5\ast4),&C^{\prime}\equiv-2-(5\ast0)\\
\text{etc.}&\text{etc.}&\text{etc.}
\end{array}
\]

Therefore
\[
\begin{array}{lll}
(15\ast0),\ (15\ast5),\ (15\ast10)&\begin{gathered}\text{will be roots}\\\text{of congruences}\end{gathered}&x^3-17x^2+108x-60\equiv0\\
(15\ast1),\ (15\ast6),\ (15\ast11)&&\\
(15\ast2),\ (15\ast7),\ (15\ast12)&&\\
(15\ast3),\ (15\ast8),\ (15\ast13)&&\\
(15\ast4),\ (15\ast9),\ (15\ast14)&&
\end{array}
\]

Here, however, we have
\[
\begin{gathered}
(15\ast0)^3-3(15\ast0)\equiv(15\ast1)\\
(15\ast1)^3-3(15\ast1)\equiv(15\ast2)\\
\text{etc.}
\end{gathered}
\]

Hence, if one of the roots of the first congruence, $10$, is taken as $(15\ast0)$, we have
\[
\begin{array}{rlrlrl}
(15\ast0)\equiv&10&(15\ast5)\equiv&& (15\ast10)\equiv&\\
(15\ast1)\equiv&37&(15\ast6)\equiv&& (15\ast11)\equiv&\\
(15\ast2)\equiv&-151&(15\ast7)\equiv&& (15\ast12)\equiv&\\
(15\ast3)\equiv&-39&(15\ast8)\equiv&& (15\ast13)\equiv&\\
(15\ast4)\equiv&-112&(15\ast9)\equiv&& (15\ast14)\equiv&
\end{array}
\]

Finally, take the terms making up each of these periods. Then
\[
\begin{array}{lll}
(1),\ (30)&\text{roots of congruences}&x^2-(15\ast0)x+1\equiv0\\
(3),\ (28)&&x^2-(15\ast1)x+1\equiv0\\
&\text{etc.}
\end{array}
\]

The roots of the first congruence are $126$ and $195$, which will therefore be primitive roots of the congruence $x^{31}\equiv1$, and from these the remaining roots can readily be derived.
\BookRule{.28\linewidth}

\clearpage
\par\bigskip\Needspace{9\baselineskip}
\SourceLeaf{222}
\GaussNewcommand{\BookRunningTitle}{Manuscript Papers. General Investigations of Congruences}
\pdfbookmark[0]{General Investigations of Congruences}{en-disquisitiones-generales-de-congruentiis}\hypertarget{en-disquisitiones-generales-de-congruentiis}{}\zlabel{en-disquisitiones-generales-de-congruentiis}
\begin{center}
{\large GENERAL INVESTIGATIONS OF CONGRUENCES.}\par\medskip
ANALYSIS OF RESIDUES, CHAPTER EIGHT.
\end{center}
\BookRule{.18\linewidth}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{en-disquisitiones-generales-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\Article{330}
The results on congruences presented in the preceding sections concern only the simplest cases and were mostly obtained by particular methods. In this section we shall try to bring the theory of congruences under higher principles, as far as is yet possible, much as the theory of \emph{equations} is usually treated. As we have observed several times, there is a remarkable analogy between the two. Since all algebraic congruences involving a single unknown can be reduced to the form
\[
X\equiv0
\]
where $X$ is an algebraic function of the unknown $x$ involving no fractions, functions of this kind must be considered first.

\Article{331}
If $P,Q$ are functions of the indeterminate $x$ of the forms
\[
\begin{gathered}
A+Bx+Cxx+Dx^3+\ldots\\
H+Ix+Kxx+Lx^3+\ldots
\end{gathered}
\]
(which we shall henceforth always mean when we simply say \emph{functions}), and the coefficients of like powers of $x$ in the two functions are congruent for any given modulus,
\SourceLeaf{223}
the \emph{functions will be called congruent for that modulus}. Congruent functions clearly take congruent values when equal or congruent values are substituted for the indeterminate. Most of what we proved about \emph{numbers} in Chapters \textsc{i} and \textsc{ii} also holds for functions. Thus, if $P\equiv P^{\prime}$, $Q\equiv Q^{\prime}$, $R\equiv R^{\prime}$, and so on, we clearly have $P+Q+R\text{ etc.}\equiv P^{\prime}+Q^{\prime}+R^{\prime}+\text{etc.}$; $P-Q\equiv P^{\prime}-Q^{\prime}$; $PQ\equiv P^{\prime}Q^{\prime}$; $PQR\text{ etc.}\equiv P^{\prime}Q^{\prime}R^{\prime}\text{ etc.}$ The proofs are very easy and can be given in the same way as in Chapter $\mathrm{I}$.

If $PQ\equiv R$, we shall denote the function $Q$ by $\frac RP$, with the modulus indicated, and say that $Q$ is the quotient when $R$ is divided by $P$ for this modulus. All functions congruent to $Q$ can clearly be taken in its place; we shall regard them all as a \emph{single} value. Below, however, we shall show in which cases such a quotient can have several values, that is, incongruent ones.

\Needspace{14\baselineskip}
\Article{332}
If the modulus is a prime number and the divisor $Q$ contains just one term $Hx^h$ whose coefficient $H$ is not divisible by the modulus, that is, provided only that $H$ is not $\equiv0$, the quotient cannot have several values. For if $QA\equiv P$ and $QB\equiv P$, we would have $Q(A-B)\equiv0$. Now let
\[
Q\equiv\dotstwo+Hx^h+Ix^{h+1}+\text{etc.}
\]
where $H$ is not divisible by $p$, and
\[
A-B\equiv Lx^l+Mx^{l+1}+\text{etc.}
\]
where $L$ is not divisible by $p$ (the function $A-B$ will have this form because we assume that $A$ is not $\equiv B$). We would then have $Q(A-B)\equiv HLx^{h+l}+\text{etc.}\equiv0$, which is absurd, since $HL$ is not $\equiv0$.

Rules for dividing the function $P$ by $Q$, when this is possible, are now easily given. Let
\[
\begin{aligned}
P&\equiv ax^\alpha+bx^{\alpha+1}+cx^{\alpha+2}+\text{etc.}+kx^\kappa\\
Q&\equiv mx^\mu+nx^{\mu+1}+qx^{\mu+2}+\text{etc.}+tx^\tau
\end{aligned}
\]
where $a,k,m,t$ are not divisible by the modulus. We must have $\alpha$ not $<\mu$, and $\kappa$ not $<\tau$. Division can be carried out as in ordinary algebraic calculation, provided that an integer is always taken for the quotient; namely, the quotient will always
\SourceLeaf{224}
have the form $\frac rm$, which must be determined for the modulus. Now, if a remainder is left after $\kappa+\mu-\alpha-\tau+1$ terms have been found, it will have the form
\[
Ax^{\kappa+\mu-\tau+1}+Bx^{\kappa+\mu-\tau+2}+\dotstwo+Cx^\kappa
\]
and if not all the coefficients $A,B,C\dotstwo$ are $\equiv0$, then $P$ cannot be divided by $Q$.

It is also clear that division could have begun with the terms of highest degree, $kx^\kappa$, $tx^\tau$. The calculation will be easier if $Q$ is put in the form
\[
mx^\mu(1+qx+rxx+\text{etc.})
\]
which, on putting $mv\equiv1$, gives
\[
\frac PQ\equiv\frac{vP:x^\mu}{1+qx+\text{etc.}}
\]
Division can then be completed by the usual methods.

\Article{333}
\textsc{Theorem.} \emph{If $x\equiv a$ is a root of the congruence $\xi\equiv0$, then $\xi$ can be divided by $x-a$ for the modulus of the congruence.}

\emph{Proof.} For if it could not be divided, we would have $\xi\equiv(x-a)\xi^{\prime}+b$, where $b$ could not be divided by the modulus. Now, if $x$ is set $\equiv a$, then $\xi$ becomes $\equiv0$ by hypothesis, so $(x-a)\xi^{\prime}+b\equiv0$. But then also $(x-a)\xi^{\prime}\equiv0$, and therefore $b$ must be $\equiv0$.

\Article{334}
\textsc{Problem.} \emph{Given two functions, find their common divisor (of greatest degree) for a given modulus.}

\emph{Solution.} Let the functions be $A,B$, and let the degree of $A$ be at least that of $B$. Divide $A$ by $B$. If this is possible without a remainder, $B$ will be the common divisor sought. If a remainder $C$ is left, it will have lower degree than $B$. Thus let
\[
A\equiv aB+C,\quad B\equiv bC+D,\quad C\equiv cD+E,\quad\text{etc.}
\]
where $A,B,C,D,a,b,c$, and so on, are functions, and the degrees of the functions $A,B,C,D$, and so on, form a decreasing sequence. If some division eventually succeeds, for example $D\equiv dE$, the last divisor will be the common divisor sought. If none succeeds, a remainder will eventually be reached which has no degree,
\SourceLeaf{225}
that is, a \emph{number}; in this case, however, the functions $A,B$ have no common divisor.

\emph{Proof.} If the divisor $E$ divides the preceding function without a remainder, it is easily seen to divide all the preceding ones. Hence $E$ will be a common divisor of the functions $A,B$, proving the first assertion. But if there were a divisor of higher degree, say $E^{\prime}$, then, because $C\equiv A-aB$, it would also divide $C$, and by the same argument $D$, and so on, and therefore $E$: a function of higher degree would divide one of lower degree. This is absurd, proving the second assertion. It is also clear from this that, if a common divisor of any degree exists, a remainder with no degree cannot be reached. Otherwise a function with no degree would be divided by a function of some degree, which is absurd.

\Article{335}
\textsc{Theorem.} \emph{If $A,B$ are coprime functions for the modulus $p$, and $A$ has degree $\alpha$, while $B$ has degree $\beta$, then functions $P,Q$ can be found whose degrees are respectively $<\beta$, $<\alpha$, such that}
\[
PA+QB\equiv1\;(\mathit{mod.}\,p)
\]

\Needspace{12\baselineskip}
\emph{Proof.} For in this case we have
\[
A\equiv aB+C,\quad B\equiv bC+D,\quad\text{etc.}\quad K\equiv kL+M
\]
where the degrees of the functions $A,B,C,D,\dotstwo K,L,M$ continually decrease, and $M$ has no degree. Now form the sequences
\[
\begin{gathered}
a,\quad a^{\prime},\quad a^{\prime\prime},\quad a^{\prime\prime\prime},\ldots a^{(\kappa)}\\
1,\quad b,\quad b^{\prime},\quad b^{\prime\prime},\ldots b^{(\kappa-1)}
\end{gathered}
\]
so that
\[
\begin{array}{llll}
a^{\prime}\equiv ba+1&a^{\prime\prime}\equiv ca^{\prime}+a&a^{\prime\prime\prime}\equiv da^{\prime\prime}+a^{\prime}&\text{etc.}\\
b^{\prime}\equiv cb+1&b^{\prime\prime}\equiv db^{\prime}+b&b^{\prime\prime\prime}\equiv eb^{\prime\prime}+b^{\prime}&\text{etc.}
\end{array}
\]
We then have
\[
A-aB\equiv+C,\quad bA-a^{\prime}B\equiv-D,\quad b^{\prime}A-a^{\prime\prime}B\equiv+E,\quad\text{etc.}
\]
as is readily seen, and hence, finally,
\[
b^{(\kappa-1)}A-a^{(\kappa)}B\equiv\pm M
\]
Now let $\frac1{\pm M}\equiv\mu$. Then, on putting $P\equiv\mu b^{(\kappa-1)}$, $Q\equiv-\mu a^{(\kappa)}$, we obtain
\SourceLeaf{226}
\[
PA+QB\equiv1
\]
Further, it is clear that
\[
\begin{aligned}
\text{degree of }B+\text{degree of }a&=\text{degree of }A.\\
\text{degree of }C+\text{degree of }b&=\pdot\text{degree of }B\\
&\text{etc.}\\
\text{degree of }L+\text{degree of }k&=\text{degree of }K
\end{aligned}
\]
Therefore
\[
\text{degree of }L+\text{sum of the degrees of }a,b,\dotstwo k=\text{degree of }A
\]
The degree of $a^{(\kappa)}$ is evident, and hence also
\[
\text{degree of }Q=\text{sum of the degrees of }a,b,c,\dotstwo\text{ that is, }=\alpha-\text{degree of }L
\]
Thus
\[
\text{degree of }P=\beta-\text{degree of }L\qquad\text{Q. E. D.}
\]

\Article{336}
It follows that, if $M$ is the common divisor of greatest degree of the functions $A,B$, we can always put
\[
AP+BQ\equiv M
\]

\Needspace{9\baselineskip}
For brevity I omit examples of the preceding theorem, but readers will not neglect to gain skill in handling problems of this kind by working through examples. It is also worth pointing out that the preceding theorem holds for functions considered without a modulus, provided their coefficients are rational numbers. This will be evident from the method of proof itself. We cannot, however, dwell on this matter. The reader will observe similar things in what follows even without being prompted.

If $A$ has no common divisor of any degree with either $B$ or $C$, it will also have no common divisor with the product $BC$. For let
\[
PA+QB\equiv1,\quad\text{then}\quad PAC+QBC\equiv C
\]
Now, if $A$ had with $BC$ a common divisor $M$, this would also divide $C$, contrary to the hypothesis. Thus, in general, if a function $A$ is coprime to $B,C,D$, and so on, it will also be coprime to the product of them all.

If $A,B,C,D$, and so on, have no divisor common to them all, we can obtain
\SourceLeaf{227}
\[
PA+QB+RC+SD+\text{etc.}\equiv1
\]
Let the common divisor of greatest degree of $A$ and $B$ be $M$; that of $M$ and $C$ be $M^{\prime}$; that of $M^{\prime}$ and $D$ be $M^{\prime\prime}$, and so on. The last term of this sequence clearly has no degree, by hypothesis. We can therefore put
\[
aA+bB\equiv M,\quad mM+cC\equiv M^{\prime},\quad m^{\prime}M^{\prime}+dD\equiv M^{\prime\prime},\quad\text{etc.}
\]
and after substitution the truth of the theorem is apparent.

\Article{337}
\textsc{Theorem.} \emph{If $A,B,C$, and so on, are functions coprime to one another (any two of them having no common divisor) for the modulus $p$, and the function $M$ is divisible by each of them for the same modulus, it will also be divisible by the product of them all.}

\emph{Proof.} For we can put $PA+QB\equiv1$, so that
\[
\frac MA Q+\frac MB P\equiv\frac M{AB}
\]
Now, since $C$ is coprime to $AB$, the function $M$ will also be divisible by $ABC$, and by the same reasoning by $ABCD$, and so on.

\Article{338}
If the congruence $\xi\equiv0$ has roots $x\equiv a$, $x\equiv b$, $x\equiv c$, and so on, then $\xi$ can be divided by the product of $(x-a)$, $(x-b)$, $(x-c)$, and so on. For, since $a,b,c\pdot$, and so on, are assumed incongruent, the functions $x-a,x-b,x-c$, and so on, will be coprime to one another. Since $\xi$ is divisible by each of them, it will also be divisible by their product. Thus the number of roots cannot exceed the degree of the congruence: this is the proof of the theorem that we promised.

\Needspace{14\baselineskip}
At the same time, however, this shows how the solution of congruences forms only one part of a much deeper investigation, namely the factorization of functions. The congruence $\xi\equiv0$ clearly has no real roots if $\xi$ has no factors of degree one. Yet nothing prevents $\xi$ from being resolved into factors of degree two, three or more, from which roots that are, as it were, \emph{imaginary} could be attributed to it. Indeed, had we wished to take a freedom similar to that taken by recent mathematicians and to introduce such imaginary quantities,
\SourceLeaf{228}
we could have shortened all our following investigations incomparably. Nevertheless, we preferred to derive everything from principles\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Perhaps on another occasion we shall explain our opinion on this matter more fully.}\endgroup.

\Article{339}
\emph{Functions} are called \emph{prime} for a given modulus when they cannot be divided by any functions of lower degree for that modulus.

Thus all functions of degree one will be prime, while functions of degree two will either be prime or be composed of two of degree one. Hence $\xi$ will be a prime function of degree two if the congruence $\xi\equiv0$ admits no real roots. For example, $xx+x+1$ is prime for the modulus $5$, because
\[
xx+x+1\equiv(x-2)^2-3\;(\mathrm{mod.}\,5)
\]
and $3$ is a quadratic nonresidue of $5$.

These prime functions demand our attention above all. Although those other than functions of degree one cannot serve to find real roots, a fuller study of them recommends itself both for their remarkable properties and for other excellent truths to be deduced from them.

\Needspace{20\baselineskip}
\Article{340}
\textsc{Theorem.} \emph{Every function is either prime or composed of prime functions; in the latter case it can be composed of prime functions in only one way.}

\emph{Proof.} For unless the proposed function $A$ is prime, it will be divisible by another function $B$ of lower degree. If $B$ is not a prime function, it will be divisible by another function $C$ of lower degree. Continuing in this way, a prime function must eventually be reached. Otherwise this sequence would be infinite, which is absurd, since the degrees continually decrease. Now, if the last prime function is $L$, it will divide all the preceding ones. Hence $A\equiv LA^{\prime}$, and $A^{\prime}$ has lower degree than $A$. Repeating this, $A^{\prime}\equiv L^{\prime}A^{\prime\prime}$, and so on, a prime function must clearly eventually be reached. Thus $A$ will be $\equiv$ a product of prime functions $L,L^{\prime},L^{\prime\prime}$, and so on. $\pdot$ This proves the first assertion.

\Needspace{10\baselineskip}
Now, if we also had $A\equiv MM^{\prime}M^{\prime\prime}$, and so on, and the functions $L,L^{\prime},L^{\prime\prime}$, and so on, were not all the same as $M,M^{\prime},M^{\prime\prime}$, and so on, remove those common to both sequences.
\SourceLeaf{229}
Let $\lambda,\lambda^{\prime},\lambda^{\prime\prime}\dotstwo$; $\mu,\mu^{\prime},\mu^{\prime\prime},\ldots$ remain. Then $\mu$ will be coprime to $\lambda,\lambda^{\prime},\lambda^{\prime\prime}$, and so on, and hence also to the product $\lambda\lambda^{\prime}\lambda^{\prime\prime}$, and so on. Yet we must have
\[
\lambda\lambda^{\prime}\lambda^{\prime\prime}\dotstwo\equiv\mu\mu^{\prime}\mu^{\prime\prime}\dotstwo\text{ that is, }\frac{\lambda\lambda^{\prime}\lambda^{\prime\prime}\dotstwo}{\mu}\equiv\mu^{\prime}\mu^{\prime\prime}\dotstwo\quad\text{a contradiction}
\]

\Article{341}
The first main task of these investigations will be to determine the number of prime functions of any given degree. For a given modulus, the number of all different (incongruent) functions of any given degree is finite. Some of these are composed of prime functions of lower degrees, while others are prime; hence the number of the latter is also finite. A rigorous development of this matter is rather delicate; we shall begin with simpler cases.

With the modulus set $=p$, the number of all different functions of degree $n$ of the form
\[
x^n+Ax^{n-1}+Bx^{n-2}+Cx^{n-3}+\text{etc.}
\]
will be $p^n$. For the number of coefficients $\pdot A,B\pdot C$, and so on, is $n$, and each can independently of the others be $\equiv0,1,2,3\dotstwo(p-1)(\mathrm{mod.}\,p)$. The theory of combinations therefore gives $p^n$ different combinations, which determine the collection of all different functions of this degree.

Thus there will be $p$ functions of degree one, namely $x,x+1,x+2$ up to $x+p-1$; there will be $pp$ functions of degree two, and so on.

\Article{342}
We have already pointed out that all functions of degree one must be regarded as prime. If, therefore, as is sufficient for our purpose, we restrict ourselves to functions whose highest term has coefficient $1$, there will be $p$ functions of the first degree, or of one dimension.

All functions of degree two are either composed of two of degree one or are prime. The theory of combinations shows that $p$ different things, with repetitions allowed, can be combined in $\frac{p\pdot p+1}{1\pdot2}$ different ways. Thus there will be that many functions composed of two prime functions of degree one, and hence $pp-\frac{p\pdot p+1}{1\pdot2}=\frac12(pp-p)$ prime functions of degree two.

\SourceLeaf{230}
\Needspace{7\baselineskip}
Similarly, from all functions of degree three, whose number is $p^3$, we must exclude those composed of three prime functions of degree one, whose number is $\frac{p\pdot p+1\pdot p+2}{1\pdot2\pdot3}$, and also those composed of a prime function of degree one and another of degree two, whose number is $p\pdot\frac12(pp-p)$. Removing these leaves $\frac13(p^3-p)$; this, then, is the number of prime functions of degree three. Clearly we can always continue in this way.

\Article{343}
To carry out these operations more easily and at the same time prepare the way for developing the general law, we shall consider the matter generally. For brevity we denote by $(1)$ the number of prime functions of degree one, by $(2)$ the number of prime functions of degree two, and further by $(1^2)$ the number of functions composed of two prime functions of degree one, and so on, and so on. In general, $(1^\alpha2^\beta3^\gamma\ldots)$ denotes the number of all functions composed of prime functions, namely $\alpha$ of degree one, $\beta$ of degree two, $\gamma$ of degree three, and so on. Their degree will therefore be $\alpha+2\beta+3\gamma+\text{etc.}$ It follows from the preceding results and the theory of combinations that
\[
(1^\alpha2^\beta3^\gamma4^\delta\ldots)=(1^\alpha)(2^\beta)(3^\gamma)(4^\delta)\dotstwo
\]
\[
(1^\alpha)=\frac{(1)\pdot(1)+1\pdot(1)+2\pdot(1)+3\ldots(1)+\alpha-1}{1\pdot2\pdot3\pdot4\ldots\alpha}
\]
or, in general,
\[
(a^\alpha)=\frac{(a)\pdot(a)+1\pdot(a)+2\pdot(a)+3\ldots(a)+\alpha-1}{1\pdot2\pdot3\pdot4\ldots\alpha}
\]

\Needspace{11\baselineskip}
Finally, if all the different ways of composing the number $n$ by addition from the numbers $1,2,3,\ldots$ are collected, and these ways are denoted by $\alpha\pdot1+\beta\pdot2+\gamma\pdot3+\text{etc.}$, then the sum of all these expressions $(1^\alpha2^\beta3^\gamma\dotstwo)$ is clearly equal to the number of all functions of degree $n$, that is, $=p^n$. Thus
\[
\begin{aligned}
p&=(1)\\
pp&=(1^2)+(2)\\
p^3&=(1^3)+(1\pdot2)+(3)\\
p^4&=(1^4)+(1^2\pdot2)+(1\pdot3)+(2^2)+(4)\\
&\text{etc.}
\end{aligned}
\]

The expression $p^n$ clearly contains, besides the quantities $(1),(2),(3)$, and so on,
\SourceLeaf{231}
also $(n)$, which shows how all these quantities are to be determined from the preceding ones. Thus we find
\[
\begin{array}{lll}
(1)=p&(4)=\frac14(p^4-pp)&(7)=\frac17(p^7-p)\\
(2)=\frac12(pp-p)&(5)=\frac15(p^5-p)&(8)=\frac18(p^8-p^4)\\
(3)=\frac13(p^3-p)&(6)=\frac16(p^6-p^3-pp+p)&\text{etc.}
\end{array}
\]

\Article{344--346}
From the beginning of this sequence we observe that the highest term of the expression $(n)$ is $\frac1n p^n$. If $n$ is prime, $-\frac1n p$ is added to it; if $n$ is composite, however, the law is less evident. But if we consider the matter more closely, we see that
\[
\begin{array}{ll}
p=(1)&p^5=5(5)+(1)\\
pp=2(2)+(1)&p^6=6(6)+3(3)+2(2)+(1)\\
p^3=3(3)+(1)&p^7=7(7)+(1)\\
p^4=4(4)+2(2)+(1)&p^8=8(8)+4(4)+2(2)+(1)\text{ etc.}
\end{array}
\]
Here the law of progression is apparent: if all the divisors of the number $n$ are $\alpha,\beta,\gamma,\delta$, and so on, then
\[
p^n=\alpha(\alpha)+\beta(\beta)+\gamma(\gamma)+\delta(\delta)+\text{etc.}
\]

We now set out to prove that this observation holds in general.

\Needspace{16\baselineskip}
We showed that the sum of all expressions of the form $(1^\alpha)(2^\beta)(3^\gamma)\ldots$, where always $\alpha+2\beta+3\gamma+\ldots=n$, exhausts all functions of degree $n$ and is therefore $=p^n$. It follows that, \textemdash\ \textemdash\ \textemdash. If
\[
\left(\frac1{1-x}\right)^{(1)}\left(\frac1{1-xx}\right)^{(2)}\left(\frac1{1-x^3}\right)^{(3)}\ldots
\]
is expanded into the series $1+Ax+Bx^2\ldots=P$, then
\[
A=p,\quad B=p^2,\quad C=p^3\text{ etc.}
\]
\[
\frac{x\,\mathrm{d}P}{P\,\mathrm{d}x}=\frac{(1)x}{1-x}+\frac{2(2)x^3}{1-x^2}+\frac{3(3)x^3}{1-x^3}\ldots
\]
\noindent\hspace*{.28\linewidth}\textemdash\ \textemdash\ \textemdash\ \textemdash

[From this, on substituting $\frac{px}{1-px}$ for $\frac{x\,\mathrm{d}P}{P\,\mathrm{d}x}$ and expanding the individual fractions into infinite series, the truth of the theorem follows of itself.]

\SourceLeaf{232}
\Article{347}
This theorem can also be expressed in another way. If all the divisors of the number $n$ are $n,1,\delta,\delta^{\prime},\delta^{\prime\prime},\delta^{\prime\prime\prime}$, and so on, the theorem states that
\[
p^n=n(n)+(1)+\delta(\delta)+\delta^{\prime}(\delta^{\prime})+\text{etc.}
\]
Now the product of the $(n)$ prime functions of degree $n$ clearly has degree $n(n)$, and likewise for the others. Hence

\emph{The product of all prime functions of degree one and of degrees $n,\delta,\delta^{\prime}$, and so on, will have degree $p^n$.}

\Needspace{12\baselineskip}
It is now easy to deduce the value of the expression $(n)$ itself from this theorem, but for brevity we omit the analysis, which is not difficult. Let $n=a^\alpha b^\beta c^\gamma$, and so on, where $a,b,c$, and so on, are distinct prime numbers. Then
\[
n(n)=p^n-\Sigma p^{\frac na}+\Sigma p^{\frac n{ab}}-\Sigma p^{\frac n{abc}}\text{ etc.}
\]
Here $\Sigma p^{\frac n{abc\dotstwo}}$ denotes the collection of all expressions similar to $p^{\frac n{abc\dotstwo}}$ when the quantities $a,b,c\dotstwo$ are permuted among themselves in every way. Thus for $n=36$ we have $36(36)=p^{36}-p^{18}-p^{12}+p^6$.

Let us add one more observation. If $n$ has the form $a^\alpha$, and $a$ is prime, then $n(n)=p^n-p^{\frac na}$. Since $(n)$ must be an integer, we therefore have, whatever $p$ may be,
\[
p^n\equiv p^{\frac na}\;(\mathrm{mod.}\,n)
\]
Thus, if $p$ is coprime to $a$,
\[
p^{n-\frac na}\equiv1\;(\mathrm{mod.}\,n)
\]
and for $\alpha=1$,
\[
p^{a-1}\equiv1\;(\mathrm{mod.}\,a)
\]
It is remarkable that these theorems can be obtained in such different ways.

\clearpage
\Article{348}
\textsc{Problem.} \emph{Given the equation}
\[
x^m+Ax^{m-1}+Bx^{m-2}+Cx^{m-3}+\text{etc.}+M=0
\]
\emph{whose roots are $x=a$, $x=b$, $x=c$, and so on, find an equation whose roots are $x=a^\tau$, $x=b^\tau$, $x=c^\tau$, and so on.}

\SourceLeaf{233}
\emph{First solution.} Find, by the known theorem, the sums of the roots of the given equation, of their squares, cubes, and so on, through the power with exponent $m\tau$. This also gives the sums of the roots of the required equation, and of their squares, and so on, namely $\Sigma a^\tau$, $\Sigma a^{2\tau}$, and so on. The coefficients can then be determined by the same theorem.

For practical calculation this solution is easier; but the following is better suited to our purpose, and also to showing that the coefficients of the required equation will be integers if the coefficients of the given equation are integers.

\Needspace{23\baselineskip}
\emph{Second solution.} Let $\theta$ be a primitive root of the equation $x^\tau=1$, and form the product of
\[
\begin{aligned}
&x^m+Ax^{m-1}+Bx^{m-2}+\text{etc.}\\
&x^m+A\theta x^{m-1}+B\theta\theta x^{m-2}+\text{etc.}\\
&x^m+A\theta\theta x^{m-1}+B\theta^4x^{m-2}+\text{etc.}\\
&\text{etc.}\\
&x^m+A\theta^{\tau-1}x^{m-1}+B\theta^{2\tau-2}x^{m-2}+\text{etc.}
\end{aligned}
\]
The roots of this product will therefore be
\[
\begin{array}{llll}
a,&\theta a,&\theta\theta a&\text{etc.}\\
b,&\theta b,&\theta\theta b&\text{etc.}\\
c,&\theta c,&\theta\theta c&\text{etc.}
\end{array}
\]
that is, the product will equal
\[
(x^\tau-a^\tau)(x^\tau-b^\tau)(x^\tau-c^\tau)\ldots
\]
and hence have the form
\[
x^{\tau m}+A^{\prime}x^{\tau(m-1)}+B^{\prime}x^{\tau(m-2)}+\text{etc.}
\]
\Needspace{14\baselineskip}
Now, replacing $x^\tau$ by $x$, we have
\[
x^m+A^{\prime}x^{m-1}+B^{\prime}x^{m-2}+\text{etc.}=(x-a^\tau)(x-b^\tau)(x-c^\tau)\ldots
\]
and hence
\[
x^m+A^{\prime}x^{m-1}+B^{\prime}x^{m-2}+\text{etc.}=0
\]
is the required equation. That $A^{\prime},B^{\prime}$, and so on, are not only rational numbers but also integers follows easily from the theory of the equation $x^\tau=1$.

Since we shall often use this operation below, by $(P,\rho^\tau)$
\SourceLeaf{234}
we shall denote the function which, on being set equal to zero, gives an equation whose roots are the powers with exponent $\tau$ of the roots of the equation $P=0$.

If $P\equiv Q$ for any modulus, then also $(P,\rho^\tau)\equiv(Q,\rho^\tau)$ for the same modulus.

\Needspace{10\baselineskip}
\Article{349}
\textsc{Theorem.} \emph{The coefficient of the term $x^n$ in $(P,\rho^\tau)$ is congruent, modulo $\tau$, to the coefficient of the term $x^{\tau n}$ in $P^\tau$, provided that $\tau$ is a prime number} (which, in this case, gives a third solution of the preceding problem).

\emph{Proof.} It follows from Chapter Six that every coefficient of the product
\[
(x^m+Ax^{m-1}+\text{etc.})(x^m+A\theta x^{m-1}+\text{etc.})\ldots
\]
has the following form after $\theta^\tau$ is replaced by unity:
\[
E+(1+\theta+\theta\theta+\text{etc.}+\theta^{\tau-1})F
\]
Now, if $\theta$ is regarded as a primitive root of the equation $x^\tau=1$, the whole product becomes $E$; but if $\theta=1$, the whole product becomes $P^\tau=E+\tau F$. Thus the coefficient of the term $x^{n\tau}$ in $P^\tau$ is congruent, modulo $\tau$, to the coefficient of the term $x^{n\tau}$ in $E$, that is, to the coefficient of the term $x^n$ in $(P,\rho^\tau)$.

\Needspace{10\baselineskip}
\Article{350}
\textsc{Theorem.} \emph{If $\tau$ is a prime number, then}
\[
(P,\rho^\tau)\equiv P\;(\mathit{mod.}\,\tau)
\]

\begingroup\postdisplaypenalty=10000\relax \emph{Proof.} Let the coefficient of the term $x^n$ in $(P,\rho^\tau)$ be $=N^{\prime}$, and let the coefficient of the same term in $P$ be $=N$. Then, on putting
\[
P=x^m+Ax^{m-1}+\text{etc.}+Nx^n+\text{etc.}
\]
we have
\[
P^\tau\equiv x^{m\tau}+A^\tau x^{(m-1)\tau}+\text{etc.}+N^\tau x^{n\tau}+\text{etc.}\;(\mathrm{mod.}\,\tau)
\]
and hence, by the preceding article, $N^{\prime}\equiv N^\tau\;(\mathrm{mod.}\,\tau)$. Thus, since $N^\tau\equiv N$, we obtain $N^{\prime}\equiv N$. Q.\,E.\,D.\par\endgroup

It is also clear from this that $(P,\rho^\alpha)\equiv(P,\rho^{\alpha\tau})$ and $(P,\rho^\tau)\equiv(P,\rho^{\tau\tau})$, whence, in general,
\[
(P,\rho^\alpha)\equiv(P,\rho^{\alpha\tau^k})\;(\mathrm{mod.}\,\tau)
\]

\SourceLeaf{235}
\Needspace{10\baselineskip}
\Article{351}
\textsc{Theorem.} \emph{There is a value of the number $\nu$ less than $p^m$ such that the function $x^\nu-1$ can be divided by the given function $P$ of degree $m$, whose lowest term does not involve the indeterminate $x$, modulo $p$.}

\emph{Proof.} Divide by $P$ the sequence of functions $1,x,xx\ldots$ through $x^{p^m-1}$ as soon as their degree exceeds $m$. Since none can be divided by $P$ without a remainder, all the remainders can be put in the form
\[
Ax^{m-1}+Bx^{m-2}+\dotstwo+N
\]
with all coefficients positive and $<p$. But since they can never all be $=0$, there are clearly only $p^m-1$ functions, one of which each remainder must equal. Since, through the power of $x$ whose exponent is $p^m-1$, there are $p^m$ remainders, at least two must necessarily be the same. Let the same remainder result when $x^a$ and $x^{a+\nu}$ are divided by $P$, with $a+\nu<p^m$. Thus $x^{a+\nu}-x^a$ can be divided by $P$. Since, by hypothesis, $x$, and hence also $x^a$, is a function coprime to $P$, it follows that $x^\nu-1$ can also be divided by $P$. Q.\,E.\,D.

\emph{Corollary.} If $x^\nu-1$ can be divided by $P$, then $x^{k\nu}-1$ can also be divided by $P$, where $k$ denotes any integer.

\Needspace{10\baselineskip}
\Article{352}
\textsc{Theorem.} \emph{Keeping the notation of the preceding article, if $P$ is a prime function and $x^\nu$ is the lowest power which, after unity is subtracted, can be divided by $P$, then $\nu$ is either $=p^m-1$ or a divisor of this number, with the sole exception of the case $P=x$.}

\Needspace{26\baselineskip}
\emph{Proof.} Since $P$ is a prime function of degree $m$, there are $p^m-1$ different functions of degree less than $m$ (excluding the function $0$ from the total), all of which are coprime to $P$. Now, since $x^\nu$ is assumed to be the lowest power which leaves unity as remainder on division by $P$, it is clear that dividing all lower powers, from $1,x,\dotstwo$ through $x^{\nu-1}$, by $P$ gives $\nu$ different remainders, which we denote generally by $A$. If these exhaust all possible remainders, the theorem is proved; but if some are still absent from their number, let $B$ be any one of them. It is clear that the function $Bx^\nu$, divided by $P$, gives remainder $B$, and that, in general, $Bx^{\nu+k}\equiv Bx^k(\mathrm{mod.}\,P)$. But all the functions from $B$ through $Bx^{\nu-1}$
\SourceLeaf{236}
give remainders different from one another and from the remainders $A$. For if $Bx^\lambda\equiv Bx^{\lambda+\delta}(\mathrm{mod.}\,P)$, we would also have $1\equiv x^\delta(\mathrm{mod.}\,P)$, with $\delta<\nu$, contrary to the hypothesis; while if $Bx^\lambda\equiv x^\mu(\mathrm{mod.}\,P)$, we would have $B\equiv x^{\mu+\nu-\lambda}(\mathrm{mod.}\,P)$, and hence $B$ would be one of the remainders $A$, contrary to the hypothesis. We thus clearly have $\nu$ further new remainders. We may proceed in the same way (exactly as above, \textsection.\ .), and it will become apparent that the number $p^m-1$ of all possible remainders is either $=\nu$, or $=2\nu$, or $=3\nu$, or, in general, a multiple of the number $\nu$. Q. E. D.

\Needspace{10\baselineskip}
\Article{353}
It follows from the preceding theorem and the corollary to \textsection.\ 351 that every prime function of degree $n$ divides the function $x^{p^n-1}-1$ modulo $p$. Thus all functions of degree one, except the single one which is $\equiv x$, divide $x^{p-1}-1$, which is \textsc{Fermat's theorem}; all prime functions of degree two, that is, of the form $xx+Ax+B$, divide the function $x^{pp-1}-1$, and so on. Now let all divisors of the number $n$ be $n,\delta,\delta^{\prime},\delta^{\prime\prime}$, and so on, .\ $1$. It is clear that $p^n-1$ is also divisible by $p^\delta-1$, $p^{\delta^{\prime}}-1$, $p^{\delta^{\prime\prime}}-1$, and so on, $p-1$. Hence the function $x^{p^n-1}-1$ can be divided by \emph{all prime functions of degrees $n,\delta,\delta^{\prime},\delta^{\prime\prime}$, and so on, down to the prime functions of degree one (excluding the function $x$)}, and therefore also, since all these functions are prime in themselves and hence coprime to one another, by \emph{the product of them all}. But this same product has degree $p^n-1$ (\textsection.\ 347), because the one function $x$ is absent. Thus it is clear that \emph{this product itself must be congruent to $x^{p^n-1}-1\;(\mathrm{mod.}\,p)$.}

\Needspace{20\baselineskip}
\Article{354}
\textsc{Theorem.} \emph{If the function $x^\nu-1$ is divisible by the function $P$, then}
\[
(P,\rho^{k\nu+t})\equiv(P,\rho^t)
\]
\emph{where $k,t$ denote any integers.}

\Needspace{29\baselineskip}
\emph{Proof.} Let
\[
P=x^m+Ax^{m-1}+Bx^{m-2}+\text{etc.}
\]
It is known that, if
\[
\frac{mx^{m-1}+(m-1)Ax^{m-2}+\text{etc.}}{x^m+Ax^{m-1}+\text{etc.}}
\]
is expanded in an infinite series of the form
\[
m\frac1x+\alpha\frac1{xx}+\beta\frac1{x^3}+\gamma\frac1{x^4}+\text{etc.}
\]
\SourceLeaf{237}
then $\alpha$ is the sum of the roots of the equation $P=0$, $\beta$ the sum of their squares, and so on. From this it follows without difficulty that the sums of the powers with exponents $\nu+1$, $\nu+2$, and so on, are congruent to the sum of the roots, of their squares, and so on. Hence, unless the modulus is equal to or less than the degree of the function $P$, we have
\[
(P,\rho^{\nu+1})\equiv P,\quad(P,\rho^{\nu+2})\equiv(P,\rho^2),\quad(P,\rho^{\nu+3})\equiv(P,\rho^3)\text{ etc.}
\]
We shall consider that case below.

\Needspace{20\baselineskip}
\Article{355}
\textsc{Theorem.} \emph{If, in the sequence}
\[
(P,\rho^{0}),\quad(P,\rho)\quad(P,\rho^2),\quad(P,\rho^3)\text{ etc.}
\]
\emph{the terms following the term in position $\nu$ are successively congruent to the first terms, then $x^\nu-1$ can be divided by $P$, provided that $P$ contains no factor more than once.}

\emph{Proof.} On putting $\frac{\mathrm{d}P}{\mathrm{d}x}=Q$, $Q$ will be a function coprime to $P$. Let
\[
\frac QP\equiv\frac Ax+\frac B{xx}+\frac C{x^3}+\text{etc.}
\]
Then, after the term $\frac N{x^\nu}$, there follows, by hypothesis,
\[
\frac A{x^{\nu+1}}+\frac B{x^{\nu+2}}+\frac C{x^{\nu+3}}+\text{etc.}
\]
Thus
\[
\frac QP\equiv\frac{Ax^{\nu-1}+Bx^{\nu-2}+\text{etc.}}{x^\nu-1}
\]
which shows that the function $x^\nu-1$ can be divided by $P$. Q. E. D.

\Needspace{16\baselineskip}
\Article{356}
\textsc{Theorem.} \emph{If $P$ is a prime function of $x$ of degree $m$, and $X$ is a function of $x,x^p,x^{pp},x^{p^3}\dotstwo x^{p^{m-1}}$ in which all these quantities occur in the same way, that is, which remains unchanged however they are permuted among themselves, then dividing the function $X$ by $P$ gives a remainder which is a number.}

\emph{Proof.} Let the remainder be
\[
Ax^{m-1}+Bx^{m-2}+\dotstwo+N\equiv\xi
\]
All coefficients $A,B,C\ldots$ up to, but excluding, $N$ will be $\equiv0$. This is proved as follows. Since $X-\xi$ is divisible by $P$, $X^p-\xi^p$ can also be divided by $P$.
\SourceLeaf{238}
But it is easy to see that $X^p$ is what $X$ becomes when $x$ is replaced by $x^p$, $x^p$ by $x^{pp}$, and so on, .\ and $x^{p^{m-1}}$ by $x^{p^m}$, or, equivalently, $x$. Thus it is clear that $X^p\equiv X\;(\mathrm{mod.}\,P)$; hence, since $X^p\equiv\xi^p$ and $X\equiv\xi(\mathrm{mod.}\,P)$, we also have $\xi^p\equiv\xi(\mathrm{mod.}\,P$, or
\[
\xi^p-\xi\equiv0(\mathrm{mod.}\,P)
\]
But $\xi^p-\xi$ is congruent, modulo $p$, to the product of $\xi,\xi+1,\xi+2,\dotstwo$ through $\xi+p-1$. These factors are all coprime to $P$ unless $\xi$ is simply a number. Hence $\xi^p-\xi$ cannot be divisible by $P$ in any other way. Q. E. D.

Functions of this kind are the sum of all the quantities, the sum of their squares, cubes, and so on, and the sums of their products taken two at a time, three at a time, and so on. We shall determine what that number is in the following article:

\clearpage
\Article{357}
\textsc{Theorem.} \emph{Let the prime function of the preceding article be}
\[
P\equiv x^m-Ax^{m-1}+Bx^{m-2}-Cx^{m-3}+\text{etc.}
\]
\emph{Then the remainder when the sum of the quantities $x,x^p$, and so on, $x^{p^{m-1}}$ is divided by $P$ is $\equiv A$; for the sum of their products taken two at a time it is $\equiv B$; for the sum of their products taken three at a time it is $\equiv C$, and so on.}

\emph{Proof.} Let those functions be $X,Y,Z$, and so on, and let their remainders be the numbers $A^{\prime},B^{\prime},C^{\prime}$, and so on, in their respective order. It is easy to see that $x,x^p,x^{pp}$, and so on, are roots of the equation
\[
z^m-Xz^{m-1}+Yz^{m-2}-Zz^{m-3}+\text{etc.}=0
\]
Thus, on putting $z=x$, we have
\[
x^m-Xx^{m-1}+Yx^{m-2}-Zx^{m-3}+\text{etc.}=0
\]
But the functions $X-A^{\prime}$, $Y-B^{\prime}$, $Z-C^{\prime}$, and so on, are divisible by $P$, and hence so is the function
\[
x^m-A^{\prime}x^{m-1}+B^{\prime}x^{m-2}-C^{\prime}x^{m-3}+\text{etc.}
\]
This cannot happen unless $A^{\prime}\equiv A$, $B^{\prime}\equiv B$, $C^{\prime}\equiv C$, and so on. Q. E. D.

It is also known that any other function $X$ of $x,x^p$, and so on, [in which all these quantities occur in the same way,] can always be derived from these. Thus
\SourceLeaf{239}
\[
x^2+x^{2p}+x^{3pp}+\text{etc.}\equiv AA-2B(\mathrm{mod.}\,P)\text{ etc. etc.}
\]
Example. Let $p=5$ and $P\equiv x^2+2x+3$. Then the function $x+x^5$, divided by $P$, gives $\equiv-2$, and $x^6\equiv3$, and so on, and so on.

\clearpage
\Article{358.\ 359}
\textsc{Theorem.} \emph{Let $P$ be a prime function and $x^\nu$ the lowest power of $x$ which, divided by $P$, gives remainder $1$. Further, let $P\equiv(P,\rho^n)$. Then $n$ is congruent to some power of the number $p$ modulo $\nu$.}

\emph{Proof.} We showed above that, if $P$
\[
=x^m+Ax^{m-1}+Bx^{m-2}+\text{etc.}
\]
then
\[
\begin{aligned}
z^m+Az^{m-1}+Bz^{m-2}+\text{etc.}\qquad\qquad\qquad\qquad&\\
{}-(z-x)(z-x^p)\dotstwo(z-x^{p^{m-1}})&
\end{aligned}
\]
is divisible by $P$. In the same way it would follow that
\[
\begin{aligned}
z^m+Az^{m-1}+Bz^{m-3}+\text{etc.}\qquad\qquad\qquad\qquad&\\
{}-(z-x^n)(z-x^{np})\dotstwo(z-x^{np^{m-1}})&
\end{aligned}
\]
is divisible by $P$. Since these factors are coprime to one another, the individual factors must necessarily be congruent to the corresponding individual factors modulo $P,p$. Thus $z-x^n$ must be $\equiv z-x^{p^\kappa}$, that is, $p^\kappa\equiv n(\mathrm{mod.}\,\nu)$. Q. E. D.\begingroup\interfootnotelinepenalty=10000\relax\GaussNewcommand{\thefootnote}{*)}\footnote{If $(P,\rho^a)\equiv(P,\rho^b)(\mathrm{mod.}\,p)$, then $a\equiv p^\kappa b(\mathrm{mod.}\,\nu)$.

\emph{Proof.} Let $z^m+Az^{m-1}+Bz^{m-2}+\dotstwo=\Pi$. Then $(\Pi,\rho^a)\equiv(\Pi,\rho^b)(\mathrm{mod.}\,P)$; but
\[
\begin{aligned}
(\Pi,\rho^a)&\equiv(z-x^a)(z-x^{ap})(z-x^{app})\dotstwo(z-x^{ap^{m-1}}),\\
(\Pi,\rho^b)&\equiv(z-x^b)(z-x^{bp})(z-x^{bpp})\dotstwo(z-x^{bpm-1})
\end{aligned}
\]
which establishes the proposition.

The product of $\Pi,(\Pi,\rho^2),(\Pi,\rho^3)$, and so on, $(\Pi,\rho^\nu)$ is $\equiv(z^\nu-1)^m(\mathrm{mod.}\,P)$, for
\[
\begin{aligned}
(z-x)(z-x^2)(z-x^3)\ldots(z-x^\nu)&\\
{}\equiv(z-x^p)(z-x^{2p})(z-x^{3p})\dotstwo(z-x^{\nu p})&\equiv\text{etc.}\equiv z^\nu-1
\end{aligned}
\]
In the sequence $P,(P,\rho^2),(P,\rho^3)$, and so on, $\dotsfour(P,\rho^\nu)$, all prime divisors of the function $x^\nu-1$ occur, each $m$ times. It follows that the product of them all is $\equiv(x^\nu-1)^m$.}\endgroup

\par\medskip\Needspace{5\baselineskip}
\begin{center}\emph{Finding the prime divisors of the function $x^\nu-1$ for a prime modulus.}\end{center}
\Article{360}
If $\nu$ is divisible by the modulus $p$ or by one of its powers, put $\nu=p^k\lambda$. Then
\[
x^\nu-1\equiv(x^\lambda-1)^{p^k}(\mathrm{mod.}\,p)
\]
This makes it clear that only the case where $\nu$ is not divisible by $p$ needs to be considered.

\SourceLeaf{240}
If $p^m\equiv1(\mathrm{mod.}\,\nu)$, with $m$ as small as possible, then $x^{p^m-1}-1$ is clearly divisible by $x^\nu-1$. Thus $x^\nu-1$ cannot have any divisors other than those of $x^{p^m-1}-1$. But this expression has prime divisors of degree $m$ and others whose degrees divide the number $m$. Thus $x^\nu-1$ also has divisors of these kinds. We shall show how many it has of each kind by an example, from which the general law can easily be deduced.

Let $\nu=63$ and $p=13$. Then $m=6$. Thus $x^{63}-1$ has prime factors of degrees six, three, two and one modulo $13$. It is clear that the product of the factors of degree one is the common divisor of greatest degree of the functions $x^{63}-1$ and $x^{12}-1$, that is, $x^3-1$; hence there are three prime factors of degree one. The product of all prime factors of degrees two and one is the common divisor of the functions $x^{63}-1$ and $x^{168}-1$, that is, $x^{21}-1$; hence there are $\frac{21-3}2$, or $9$, factors of degree two. The product of the prime factors of degrees three and one is the common divisor of the functions $x^{63}-1$ and $x^{2196}-1$, that is, $x^9-1$; hence there are $\frac{9-3}3$, that is, $2$, divisors of degree three. Finally, the remaining ones have degree six, and their number is therefore $=\frac{63-6-18-3}6$, that is, $6$.

\Needspace{12\baselineskip}
Careful consideration of this matter easily gives the following general rule:

\emph{Let $\delta$ be a divisor of $m$, and let all divisors of the number $\delta$ less than $\delta$ be $\delta^{\prime},\delta^{\prime\prime},\delta^{\prime\prime\prime}$, and so on. Let the greatest common divisors of $\nu$ with $p^\delta-1$, $p^{\delta^{\prime}}-1$, $p^{\delta^{\prime\prime}}-1$, and so on, be $\mu,\mu^{\prime},\mu^{\prime\prime}$, and so on, respectively. Put $\frac\mu{\mu^{\prime}};\frac\mu{\mu^{\prime\prime}},\frac\mu{\mu^{\prime\prime\prime}}$, and so on, $=\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}$, and so on. Then $x^\nu-1$ has $\frac1\delta$ times as many prime divisors of degree $\delta$ as there are numbers below $\mu$ divisible by none of the numbers $\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}$, and so on.}

\Needspace{10\baselineskip}
\Article{361}
\textsc{Theorem.} \emph{If a function $X$ of the indeterminate $x$ is divisible by another function $\xi$, and $X$, when $x$ is replaced by $x^k$, becomes $X^{\prime}$, then $X^{\prime}$ is divisible by $(\xi,\rho^{\frac1k})$.}

\emph{Proof.} Let $X\equiv\xi\upsilon$, and let $\xi,\upsilon$ become $\xi^{\prime},\upsilon^{\prime}$ when $x$ is replaced by $x^k$. It is clear that $X^{\prime}\equiv\xi^{\prime}\upsilon^{\prime}$. But $\xi^{\prime}$ is divisible by $(\xi,\rho^{\frac1k})$. Hence so is $X^{\prime}$. \mbox{Q. E. D.}

\clearpage
\Article{362}
With these principles established, we can easily determine the prime divisors of the function $x^\nu-1$. We assume that all those divisors which also divide some function
\SourceLeaf{241}
$x^\nu-1$, where $\nu^{\prime}<\nu$, have already been found, and propose to investigate the remaining ones. They can all be included in the expression $(P,\rho^k)$, if $P$ is one of them and $k$ takes all values less than $\nu$ and coprime to it.

In Chapter \textsc{vi} we showed how the primitive roots of the equation $x^\nu=1$ can be divided into classes so that, when all are expressed as powers of one of them, the same division into classes results whichever primitive root is taken as the base; we called such collections of roots \emph{periods}. It is clear that the functions $x,x^\alpha,x^\beta,x^\gamma$, and so on, where $\alpha,\beta,\gamma$, and so on, denote all numbers coprime to $\nu$, can be divided into periods in the same way, and each larger period again into smaller ones, until periods of the form $x^k,x^{kp},x^{kpp}\dotstwo x^{kp^{m-1}}$ are finally reached. Once this is done, the following is clear:

$1$. Since every period is composed of smallest periods of the form $x^k+x^{kp}+\text{etc.}$, division by any prime function of degree $m$ gives a remainder which is a number.

$2$. Since all terms of a period can always be put in the form $x^{\kappa\pdot a^\alpha b^\beta c^\gamma}\dotstwo$, where $\kappa.\ a,b,c\dotstwo$ are fixed numbers, while all values may be substituted for $\alpha,\beta,\gamma\dotstwo$, it is clear that the period becomes itself when $x$ is replaced by $x^k$ and $k$ has the form $a^\alpha b^\beta c^\gamma\dotstwo(\mathrm{mod.}\,\nu)$. From this it is easy to see that all the functions $P,(P\;\rho^k)$, and so on, with $k$ denoting a number of this kind, give the same remainder when the period is divided by them.

$3$. Thus, after such a remainder has been subtracted, the period can be divided by the product of all the functions $(P,\rho^k)$.

\Article{363}
The main task is to determine these remainders. First, find the remainder that the largest period gives on division by the product of all the appropriate prime functions. If this product is
\[
\equiv x^\lambda-Ax^{\lambda-1}+\text{etc.}
\]
then this remainder is $\equiv A$. The form of this product is readily found, and Chapter \textsc{vi} shows that $A=0$ if $\nu$ is divisible by a square; otherwise $A$ is either $=+1$ or $=-1$, according as the number of prime factors of $\nu$ is even or odd.

Now split this largest period into smaller periods, and represent the terms of any one period by $x^{kp^\pi u}$, so that $k$ is a number
\SourceLeaf{242}
fixed within each period but varying between periods, while $\pi$ and $u$ vary within each period and can take in the other periods the same values that they take in any one period. For the moment, take some prime function $P$ as the base, and let the periods $\Sigma x^{p^\pi u}$, $\Sigma x^{k^{\prime}p^\pi u}$, etc., on division by it, give the remainders $A,A^{\prime}$, etc., respectively. Then $\Sigma x^{p^\pi u}-A$ is divisible by the product of all the functions $(P,\rho^u)$; $\Sigma x^{k^{\prime}p^\pi u}-A^{\prime}$ by the product of all the functions $(P,\rho^{k^{\prime}u})$; etc., etc. It is readily seen that the quantities $A,A^{\prime}$, etc., are roots of a known congruence. Namely, let the periods of the roots of the equation $x^\nu=1$ corresponding to the preceding periods be roots of the equation $Q=0$; then $A,A^{\prime}$, etc., will be roots of the congruence $Q\equiv0$. For we have
\[
\begin{aligned}
A+A^{\prime}+\text{etc.}&\equiv\text{the sum of the periods},\\
AA+A^{\prime}A^{\prime}+\text{etc.}&\equiv\text{the sum of the squares of the periods}
\end{aligned}
\]
etc., etc. The calculation is entirely similar to the one we set out in Chapter \textsc{vi}, if in place of $\rho$ we substitute $x$, since here too we can put unity for $x^\nu$, as we did there for $\rho^\nu$.

Once the roots $A,A^{\prime}$, etc., have been found, choose one as the remainder of the period $\Sigma x^{p^\pi u}$, and use it to order the remainders of the others in the same way as in Chapter \textsc{vi}. This choice is left free here too, since the function $P$ is still entirely undetermined. The subsequent calculation is wholly analogous to the one we treated in Chapter \textsc{vi}; setting out every detail would take us too far. Finally, once we have reached $\Sigma x^{p^\pi}$, the main task is complete. For, on putting
\[
P\equiv x^m+ax^{m-1}+bx^{m-2}+\text{etc.}
\]
we have $-a\equiv\Sigma x^{p^\pi}$. The second coefficient of the other functions $(P,\rho^k)$ is obtained in the same way, and from this the remaining coefficients of $P$ can be determined. It may often happen that we reach identical congruences from which nothing seems to follow. How this difficulty can be met will be shown below.

\Article{364}
An example will make all this much clearer. The proposed task is to resolve the function $x^{15}-1$ into factors modulo $17$. We have $m=4$, and since the product of all the elementary functions is
\[
\equiv\frac{x^{15}-1\pdot x-1}{x^3-1\pdot x^5-1}=x^8-x^7+x^5-x^4+x^3-x+1
\]

\SourceLeaf{243}
there will therefore be only two prime factors of degree four, $P$ and $P^{\prime}$. Now distribute $x,xx,x^4,x^7,x^8,x^{11},x^{13},x^{14}$ into these two periods:
\[
\begin{aligned}
\Sigma x^{17^\alpha}&\equiv x+xx+x^4+x^8,\\
\Sigma x^{7\pdot17^\alpha}&\equiv x^7+x^{11}+x^{13}+x^{14}
\end{aligned}
\]
Modulo one of the functions $P,P^{\prime}$, let
\[
\Sigma x^{17^\alpha}\equiv A,\quad\Sigma x^{7\pdot17^\alpha}\equiv A^{\prime}
\]
Then
\[
\begin{aligned}
A+A^{\prime}&\equiv1\\
AA&\equiv\Sigma x^{2\pdot17^\alpha}+\Sigma x^{3\pdot17^\alpha}+\Sigma x^{5\pdot17^\alpha}+\Sigma x^{9\pdot17^\alpha}\\
A^{\prime}A^{\prime}&\equiv\Sigma x^{14\pdot17^\alpha}+\Sigma x^{6\pdot17^\alpha}+\Sigma x^{5\pdot17^\alpha}+\Sigma x^{3\pdot17^\alpha}
\end{aligned}
\]
and hence
\[
\begin{aligned}
AA+A^{\prime}A^{\prime}&\equiv\Sigma x^{17^\alpha}+\Sigma x^{7\pdot17^\alpha}+4\Sigma x^{3\pdot17^\alpha}+2\Sigma x^{5\pdot17^\alpha}\\
&\equiv1-4-4\equiv-7
\end{aligned}
\]
Thus $A$ and $A^{\prime}$ will be the roots of the congruence
\[
xx-x+4\equiv0\;(\mathrm{mod.}\,17)
\]
which are $6,12$. It follows that $P$ divides
\[
x^8+x^4+xx+x-6
\]
and is
\[
\equiv x^4-6x^3-2xx-12x+1
\]
Further, $P^{\prime}$ will be $\equiv(P,\rho^7)$, and will be
\[
\equiv x^4-12x^3-2xx-6x+1
\]

\Article{365}
It is enough for us here to have shown the possibility of these solutions. For brevity, we pass over many devices that can ease these operations. But we cannot omit some very important consequences.

What precedes proves that all the auxiliary equations for solving the equation $x^\nu=1$, if converted into congruences, have possible roots when the period
\SourceLeaf{244}
\[
x+x^p+x^{pp}+\dotstwo+x^{p^{m-1}}
\]
has not yet been split. Let us stay with the case where $\nu$ is prime; then $m$ is a divisor of $\nu-1$. Here, therefore, the auxiliary congruences have real roots if the number of periods found through them is a divisor of $\frac{\nu-1}m$. Thus, if $\frac{\nu-1}m$ is even, that is, if $m$ is a divisor of $\frac{\nu-1}2$, or equivalently if $p^{\frac{\nu-1}2}\equiv1\;(\mathrm{mod.}\,\nu)$, or equivalently if $p$ is a quadratic residue of the prime $\nu$, the quadratic equation that divides the roots into two periods will have real roots modulo $p$. But in Chapter \textsc{vi} we showed that, on putting $\nu=4n\pm1$, this equation is always $xx+x\mp n=0$. Hence we have the notable

\Needspace{12\baselineskip}\textsc{Theorem.} \emph{If the prime $p$ is a quadratic residue of the prime $4n\pm1$, the congruence}
\[
xx+x\mp n\equiv0(\mathrm{mod.}\,p)
\]
\emph{will have real roots, and therefore so will the congruence}
\[
4xx+4x\mp4n\equiv0\quad\text{or}\quad(2x+1)^2\mp\nu\equiv0
\]
\emph{that is, $\pm\nu$ will be a quadratic residue of $p$.}

\Article{366}
This, then, is the third complete proof of the fundamental theorem of Chapter \textsc{iv}, all the more worthy of attention because the principles from which it is drawn are entirely different from those we used for the earlier proofs.\ .But from this same source, by the opposite route, let us derive a fourth. Namely, let $\nu$ be a prime of the form $4n\pm1$, let $p$ be any other prime, and let $\pm\nu$ be a quadratic residue of the prime $p$; we shall prove that $p$ is a quadratic residue of $\nu$.

Let $p^m$ be the least power of $p$ that is $\equiv1(\mathrm{mod.}\,\nu)$. The elementary divisors of the function $\frac{x^\nu-1}{x-1}$ modulo $p$ will have degree $m$, so their total number will be $=\frac{\nu-1}m$. Now, since $\pm\nu Rp$, the congruence
\[
xx+x\mp n\equiv0(\mathrm{mod.}\,p)
\]
will be solvable; let its roots be $A,A^{\prime}$. Distribute the functions $x,xx,\dotstwo x^{\nu-1}$ into two classes, denoted by $\xi,\xi^{\prime}$. We have
\SourceLeaf{245}
\[
\begin{aligned}
\xi+\xi^{\prime}&\equiv A+A^{\prime}+(1+x+xx+\dotstwo+x^{\nu-1})\\
\xi\xi^{\prime}&\equiv AA^{\prime}+\lambda(1+x+xx+\dotstwo+x^{\nu-1})
\end{aligned}
\]
so that
\[
(z-\xi)(z-\xi^{\prime})-(z-A)(z-A^{\prime})
\]
will be divisible by every elementary divisor of the function $\frac{x^\nu-1}{x-1}$. Each of these elementary divisors will therefore divide either $\xi-A$ and $\xi^{\prime}-A^{\prime}$, or $\xi-A^{\prime}$ and $\xi^{\prime}-A$. It follows (since $A$ is not $\equiv A^{\prime}$) that, if in place of $x$ we substitute $x^p$, then $\xi$ and $\xi^{\prime}$ do not change. For if $\xi$ passed into $\xi^{\prime}$, and conversely, then $\xi-A$ and $\xi-A^{\prime}$ would be divisible by the same prime function. Q.\ E.\ A. Finally, it follows that $\frac{\nu-1}2$ is divisible by $m$, or equivalently that $p^{\frac{\nu-1}2}-1$ is divisible by $\nu$. Thus $p$ is a quadratic residue of $\nu$. Q.\ E.\ D.

It is easy to derive all cases of the fundamental theorem from the two theorems.

\Article{367}
Although we have restricted ourselves here to the case where $\nu$ is prime, analogous theorems can also be determined without much difficulty when $\nu$ is composite; brevity does not now allow us to set this out more fully.

It is evident that similar observations can also be made about a greater number of periods. Thus, if $\frac{\nu-1}m$ is divisible by $3$, that is, if $p$ is a cubic residue of the prime $\nu$, the equation that distributes the roots of the equation $x^\nu=1$ into three periods, and whose determination a priori we taught in Chapter \textsc{vi}, will be solvable modulo $p$, and conversely. For example, the congruence $x^3+xx-2x-1\equiv0$ can be solved modulo any prime of the form $7n\pm1$, but cannot if it has another form.

It would not be difficult for us to enrich this chapter with many other observations, if the limits within which we must keep did not prevent it. For those who wish to go further, these principles can at least point the way.

\Article{368}
We say that a congruence $S\equiv0$ has \emph{equal} roots, or more generally equal divisors, if it is divisible by a power of some function.

\SourceLeaf{246}
Whether a given congruence has equal divisors is decided in the same way as in the theory of equations. Put
\[
X\equiv\xi^mP
\]
Clearly,
\[
\frac{\mathrm{d}X}{\mathrm{d}x}\equiv\xi^{m-1}\left(mP\frac{\mathrm{d}\xi}{\mathrm{d}x}+\xi\frac{\mathrm{d}P}{\mathrm{d}x}\right)
\]
so $\frac{\mathrm{d}X}{\mathrm{d}x}$ is divisible by $\xi^{m-1}$. More generally, let
\[
X\equiv A^aB^bC^c\text{ etc.}
\]
where $A,B,C$, etc., denote distinct prime functions. Then
\[
\frac{\mathrm{d}X}{\mathrm{d}x}\equiv X\left(\frac{a\,\mathrm{d}A}{A\,\mathrm{d}x}+\frac{b\,\mathrm{d}B}{B\,\mathrm{d}x}+\frac{c\,\mathrm{d}C}{C\,\mathrm{d}x}+\text{etc.}\right)
\]
It follows that, unless one of the numbers $a,b,c$, etc., is divisible by the modulus, $\frac{\mathrm{d}X}{\mathrm{d}x}$ is divisible by $A^{a-1}B^{b-1}C^{c-1}$, etc., but not by $A^a,B^b,C^c$, etc. Hence the following

\textsc{Theorem.} \emph{If the common divisor of greatest degree of the functions $X$ and $\frac{\mathrm{d}X}{\mathrm{d}x}$ is $\xi$, all the prime factors of $\xi$ will also occur in $X$, each with a multiplicity $+1$ greater than in $\xi$. Thus, if $X$ and $\frac{\mathrm{d}X}{\mathrm{d}x}$ are coprime functions, $X$ will have no equal factors.}

\Needspace{17\baselineskip}\Article{369}
Example I. We ask whether the function
\[
x^5+3x^4-6x^3+3x-4\ldots(X)
\]
has equal divisors modulo $17$. We have
\[
\frac{\mathrm{d}X}{\mathrm{d}x}\equiv5x^4-5x^3-xx+3
\]
From this we find that the functions $X$ and $\frac{\mathrm{d}X}{\mathrm{d}x}$ are coprime, so $X$ has no equal divisors.

Example II. Let
\[
X\equiv x^5+6x^4-3x^3-4xx+2x-3(\mathrm{mod.}\,13)
\]
Then
\[
\frac{\mathrm{d}X}{\mathrm{d}x}\equiv5x^4-2x^3+4xx+5x+2
\]
The greatest common divisor of the functions $X,\frac{\mathrm{d}X}{\mathrm{d}x}$ is $\equiv5xx+7x+7$, or,
\SourceLeaf{247}
on multiplication by $8$: $xx+4x+4$. Since this divisor is $\equiv(x+2)^2$, the function $X$ is divisible by $(x+2)^3$, and the quotient (which is $xx+11$) contains no further double divisor.

\Article{370.\ 371}
If, by the preceding sections, the function $X$ has been expressed as $A^aB^bC^c$, etc., with $A,B,C$, etc., coprime and the numbers $a,b,c$, etc., unequal, the resolution can be carried further. Let $X$, then, be a function containing no further equal divisors. We saw above that $x^p-x$ is the product of all prime functions of degree one. Let $\xi$ be the common divisor of greatest degree of the functions $X$ and $x^p-x$; then $\xi$ is the product of all divisors of $X$ of degree one, and $\frac X\xi$ has no further divisors of this kind. If, however, the functions $X$ and $x^p-x$ are found to be coprime, $X$ will have no divisor of degree one, and hence the congruence $X\equiv0$ will have no real roots. Further, since $x^{pp}-x$ is the product of all prime functions of degrees two and one, the common divisor of greatest degree of the functions $x^{pp}-x$ and $\frac X\xi$, namely $\xi^{\prime}$, contains all divisors of $X$ of degree two. Continuing in this way, we see that $X$ is thus resolved into factors $\xi,\xi^{\prime},\xi^{\prime\prime}$, etc., which contain all divisors of degrees one, two, three, etc., respectively.

\Article{372}
But if a product of several prime functions of the same degree is given, the individual functions must be found by trial. This problem is closely analogous to that of finding the factors of composite numbers. Here, however, it is determined a priori whether the given function can still be split into factors. Since here too the number of all possible factors is finite, we can use an aid similar to the one above. But we do not wish to dwell on this matter, for an experienced calculator who has thoroughly grasped the principles will readily find particular devices when needed.

We proceed to another topic, namely the consideration of congruences when the modulus is not a prime number, as we have always assumed up to now. Here the case where the modulus is a power of a prime number especially deserves attention, both in itself and because it is needed to remove certain doubts (\textsection.\textsection.\ .\ .).

\SourceLeaf{248}
\Article{373}
\textsc{Problem.} \emph{If the function $X$ has been resolved modulo $p$ into coprime factors $\xi,\xi^{\prime},\xi^{\prime\prime}$, etc., resolve $X$ modulo $pp$ into similar factors $\Xi,\Xi^{\prime},\Xi^{\prime\prime}$, etc., so that}
\[
\xi\equiv\Xi,\quad\xi^{\prime}\equiv\Xi^{\prime},\quad\xi^{\prime\prime}\equiv\Xi^{\prime\prime},\text{ etc.}\;(\mathrm{mod.}\,p)
\]

\emph{Solution.} Let $X\equiv\xi\psi(\mathrm{mod.}\,p)$, or equivalently $X=\xi\psi+p\Sigma$. Put
\[
\Xi=\xi+p\varphi,\quad\Psi=\psi+p\omega
\]
Then
\[
\Xi\Psi=X-p\Sigma+(\varphi\psi+\xi\omega)p+pp\varphi\omega
\]
Thus, if $\Xi\Psi$ is to be $\equiv X(\mathrm{mod.}\,pp)$, $\varphi\psi+\xi\omega-\Sigma$ must necessarily be divisible by $p$. But since $\psi$ and $\xi$ are coprime functions modulo $p$, $\varphi$ and $\omega$ can be determined so that this condition is fulfilled (\textsection.\ 336), and moreover so that the degrees of $\varphi$ and $\omega$ are respectively one less than the degrees of the functions $\xi,\psi$. Hence $X\equiv\Xi\Psi(\mathrm{mod.}\,pp)$. It is clear that $\Psi$ can again be split in the same way into factors $\Xi^{\prime}\Omega$, with the factor $\Xi^{\prime}$ being $\equiv\xi^{\prime}(\mathrm{mod.}\,p)$, and so on, until finally
\[
X\equiv\Xi\,\Xi^{\prime}\,\Xi^{\prime\prime}\text{ etc.}\;(\mathrm{mod.}\,pp).\quad\text{Q. E. Fac.}
\]

\Needspace{20\baselineskip}\Article{374}
From this it is easy to prove that the function $X$ can also be resolved into factors modulo $p^3,p^4$, etc. More generally, let
\[
X\equiv PQ(\mathrm{mod.}\,p^m)\quad\text{or}\quad X=PQ+p^mR
\]
and let the function $P$ be coprime to $Q$ modulo $p$. On putting
\[
P^{\prime}=P+Ap^m,\quad Q^{\prime}=Q+Bp^m
\]
we have
\[
P^{\prime}Q^{\prime}=X-p^mR+(AQ+BP)p^m+ABp^{2m}
\]
Hence, for any modulus $p^\nu$ (with $\nu$ being $>m$ and $<2m+1$), we have
\[
P^{\prime}Q^{\prime}\equiv X,\quad\text{if}\quad R\equiv AQ+BP(\mathrm{mod.}\,p^{\nu-m})
\]

\SourceLeaf{249}
From this we see that, if the function $X$ has no equal divisors modulo $p$, it can be split into factors modulo $p^k$ in the same way as modulo $p$. But if $X$ has equal divisors, the matter becomes much more complicated and cannot even be fully dealt with by the preceding principles. Since we cannot communicate everything belonging to this subject, we shall consider only one case, which occurs very often and whose resolution is needed to settle certain doubts in what precedes. This is the case where only equal factors of degree one are considered. It can also be used directly to find the roots of congruences. We shall treat the matter in general on another occasion.

\Article{375}
Let, then, $X\equiv X^{\prime}(x-a)^m(\mathrm{mod.}\,p)$, and let the function $X^{\prime}$ be coprime to $x-a$: we seek all divisors of degree one congruent to $x-a$ modulo $p$ that divide $X$ modulo $pp,p^3$, etc. (We assume that the function $X$ is not divisible by $x-a$ without a modulus; otherwise $x-a$ would divide the function $X$ modulo every modulus.) If we substitute $z+a$ for $x$, we obtain
\[
Z\equiv Z^{\prime}z^m(\mathrm{mod.}\,p)\quad\text{or}\quad Z=Z^{\prime}z^m+pA
\]
Now, if $Z$ is divisible modulo $pp$ by some divisor of the form $z+\alpha p$, then $A$ must be of the form $zZ^{\prime\prime}+pB$. Unless this is so, the investigation is already finished. Let us therefore put
\[
\begin{aligned}
Z&\equiv Z^{\prime}z^m+pZ^{\prime\prime}z(\mathrm{mod.}\,pp)\\
&\text{or}\quad Z=Z^{\prime}z^m+pZ^{\prime\prime}z+ppB
\end{aligned}
\]
It is clear that $Z$ is divisible by $z$ and by every other divisor congruent to it modulo $p$.

To fix our attention, we put $m=4$; it is easy to see that every other case can be treated in a similar way. Now, if $Z$ is divisible modulo $p^3$ by some divisor of the form $z+\alpha p$, we have
\[
\begin{aligned}
0&\equiv-\alpha ppZ^{\prime\prime}+ppB(\mathrm{modd.}\,z+\alpha p,p^3)\\
&\text{or}\quad\alpha Z^{\prime\prime}\equiv B(\mathrm{modd.}\,z,p)
\end{aligned}
\]
There can now be three cases

1) If $Z^{\prime\prime}\equiv0(\mathrm{modd.}\,z,p)$ and $B$ is not $\equiv0$, then clearly no value of $\alpha$ satisfies the congruence, and hence $Z$ has, modulo $p^3$, no divisor of the form $z+\alpha p$. The investigation is therefore finished

\SourceLeaf{250}
\Needspace{14\baselineskip}2) If neither $Z^{\prime\prime}$ nor $B$ is $\equiv0(\mathrm{modd.}\,z,p)$, then $\alpha$ has a unique value, namely
\[
\alpha\equiv\frac B{Z^{\prime\prime}}(\mathrm{modd.}\,z,p).
\]
Thus there is a unique divisor $\equiv z+\alpha p(\mathrm{mod.}\,pp)$ of $Z$ modulo $p^3$, and we have
\[
Z\equiv V(z+\alpha p)+p^3W
\]
Now let the divisor of $Z(\mathrm{mod.}\,p^4)$ be $z+\alpha p+\beta pp$; then
\[
0\equiv\qquad\qquad
\]
\BookRule{.28\linewidth}

\clearpage\par\bigskip\Needspace{6\baselineskip}
\pdfbookmark[0]{Remarks on the Analysis Residuorum}{en-bemerkungen-analysis-residuorum}\hypertarget{en-bemerkungen-analysis-residuorum}{}\zlabel{en-bemerkungen-analysis-residuorum}
\begin{center}\large\bfseries REMARKS ON THE ANALYSIS RESIDUORUM.\end{center}
\BookRule{.09\linewidth}
\GaussNewcommand{\BookRunningTitle}{Historical Editor's Remarks on the Analysis Residuorum}

The two preceding treatises are taken from an extensive manuscript entitled Analysis Residuorum, which probably dates from 1797 or 1798; a complete revision of it later gave rise to the Disquisitiones Arithmeticae. The full title of Chapter Six reads:

Solution of the congruence $x^m-1\equiv0$ and the equation $x^m-1=0$; with elucidations on the theory of regular polygons.

The essential content of its second part (\textsection\textsection.\ 253--278) passed into the seventh section of the Disqq. Arithm.

Chapter Seven is also partly preserved: Various Applications of Certain Preceding Investigations (\textsection\textsection.\ 279--302). It is divided into the following subsections:

On Transformations of Common Fractions (\textsection\textsection.\ 279--281).

On the Conversion of Common Fractions into Decimals (\textsection\textsection.\ 282--292).

On the Solution of the Indeterminate Equation $xx=a+by$ (\textsection\textsection.\ 293--297).

On the Solution of the Indeterminate Equation $axx+byy=c$ (\textsection\textsection.\ 298--301).

On Finding the Divisors of Numbers (\textsection.\ 302; the following sheets are missing).

All this was incorporated almost word for word into the sixth section of the Disqq. Arithm.

The two sections given here treat the subjects which, as appears from the preface and Articles 11, 44, 61, 62, 65, 84 of the Disqq. Arithm., were intended to form the eighth section of that work. It should, however, be noted that this plan was later changed again: among the manuscripts is a fragment headed Section Eight: A Fuller Consideration of Certain Investigations Concerning the Division of the Circle. This fragment
\SourceLeaf{251}
begins with Art.\ 367 and was therefore intended to continue the Disqq.\ Arithm.; but the content of the few articles still preserved later passed into the treatise Summatio quarundam serierum singularium, and for this reason the fragment is excluded from the present edition.

In the preceding printing of the two parts of the Analysis Residuorum, the original text has essentially been retained faithfully, although its form cannot be called ready for printing; the following remarks indicate the most important alterations and add some elucidations.

\textsection.\ 237.\ Compare Disqq.\ Arithm.\ artt.\ 61, 62.

\textsection.\ 239.\ Compare Disqq.\ Arithm.\ artt.\ 53, 54, 65.

\textsection.\ 241.\ If $n=2^\nu$ and $\nu\geqq3$, there is indeed no number $\rho$ of the stated kind, but this does not substantially change the investigation as a whole.

\textsection.\ 251.\ The difficulty noted here was presumably to be removed by introducing higher powers of $p$ as moduli. Compare \textsection\textsection.\ 363, 372, 373.

\textsection.\ 332.\ The assumption that the modulus is a prime number is retained through \textsection.\ 372 inclusive.

\textsection.\ 338.\ The incomplete citation may refer to Disqq.\ Arithm.\ art.\ 44.

\textsection\textsection.\ 344--346.\ Of the two proofs present in the manuscript, the first, introduced by the words ``we now set about proving'' and based on a closer examination of the expressions $(1^\alpha2^\beta3^\gamma\ldots)$, has here been omitted entirely in accordance with the author's own instruction (``The whole preceding proof, together with another proof of the preceding theorem which we intended to add, is to be suppressed, because we have discovered another that is infinitely simpler. It rests on this foundation''); moreover, in the printing above the second proof has been shortened by considering the expansion of $\frac{x\,\mathrm{d}P}{P\,\mathrm{d}x}$ instead of that of $\frac{x\,\mathrm{d}P}{\mathrm{d}x}$, thus also avoiding a reference in the original to the suppressed first proof.

\textsection.\ 348.\ The expression radix prima is to be understood here in the same sense as radix propria in the treatise Summatio quarundam serierum singularum, art.\ 11. --- The assertion that the coefficients $A^{\prime}.B^{\prime}\ldots$ of the expanded product are rational integers refers to Chapter Six, where, however, the theory of the equation $x^\tau-1=0$ is treated only for the case where $\tau$ is prime; the form of the proof in \textsection.\ 349 first leads to the following supplement. If the expanded product is put into the form (valid for all roots of the equation $\theta^\tau=1$)
\[
S=E+F\theta+\ldots+N\theta^{\tau-1}
\]
then the coefficients $E,F\ldots N$ are polynomials in $x$ with rational integer coefficients. Further, since the product remains unchanged when $\theta$ is replaced by $\theta^k$, where $k$ is any number coprime to $\tau$, the same holds for the expression $S$. It follows without difficulty that all powers occurring in $S$ of $\theta$ whose exponents $s$ have one and the same greatest common divisor with $\tau$ must also have identical coefficients. Finally, since every sum of such powers $\theta^s$ is always an integer, it is evident that the expression $S$, and hence also the product in question, is a polynomial in $x$ with integer coefficients, as was to be shown. This consideration also establishes the correctness of the remark at the end of the paragraph. Other reasons nevertheless suggest that the author already knew at that time the general theorem on the transformation of symmetric functions (Demonstratio nova altera theorematis omnem functionem etc.\ art.\ 4), from which the propositions above follow immediately.

\textsection.\ 352.\ The notation $R\equiv S(\mathrm{mod.}\,P)$, or also $R\equiv S(\mathrm{mod.}\,P,p)$, means here and in what
\SourceLeaf{252}
follows that the difference $R-S$ has, modulo $p$, the divisor $P$. --- The incomplete citation may refer to Disqq.\ Arithm.\ art.\ 49.

\Needspace{10\baselineskip}\textsection.\ 354.\ Multiplication by $x^\nu-1$ shows that the sums of equal powers of the roots of the two equations $(P,\rho^{k\nu+t})=0$, $(P,\rho^t)=0$ are congruent to one another $(\mathrm{mod.}\,p)$, and from this follows the congruence $(P,\rho^{k\nu+t})\equiv(P,\rho^t)(\mathrm{mod.}\,p)$ as soon as $m<p$ (compare \textsection.\ 244). But if $m\geqq p$, the coefficient of the power $x^{m-p}$ in an equation can no longer be determined modulo $p$ from the given power sums of its roots, because it carries the factor $p$ in the formulas of \textsc{Newton} used for this purpose. Indeed, from the congruence of each pair of equal power sums of the roots of the equations $A=0$, $B=0$, one may in general infer only that $A\equiv\mathfrak A^p\mathfrak C$, $B=\mathfrak B^p\mathfrak C(\mathrm{mod.}\,p)$, where $\mathfrak C$ denotes the greatest common divisor of the two functions $A,B$ modulo the prime number $p$, while $\mathfrak A$ and $\mathfrak B$ are entirely undetermined functions. Presumably the author derived the general validity of the proposition from the theory of the transformation of symmetric functions, and specifically from the following proposition: if, with respect to any modulus $p$, the difference $R(x)-S(x)$ is divisible by the function $P(x)$, and $a,b,c\ldots$ are the roots of the equation $P(x)=0$, then the functions
\[
\begin{gathered}
(x-R(a))(x-R(b))(x-R(c))\ldots\quad\text{and}\\
(x-S(a))(x-S(b))(x-S(c))\ldots
\end{gathered}
\]
are congruent to one another modulo $p$.

\textsection.\ 355.\ It is shown in \textsection.\ 368 that $P$ and $\frac{\mathrm{d}P}{\mathrm{d}x}$ have no common divisor if $P$ contains no factor more than once.

\textsection\textsection.\ 358, 359.\ The note placed below the text is taken from a separate sheet, which was probably intended to replace \textsection.\ 359, already crossed out in the manuscript.

\textsection.\ 360.\ An inaccuracy in the manuscript has been corrected in the statement of the theorem.

\textsection.\ 361.\ Here the exponent $\frac1k$ in the notation $(\xi,\rho^{\frac1k})$ means any positive integer $k^{\prime}$ such that $kk^{\prime}\equiv1(\mathrm{mod.}\,\nu)$, where $\nu$ is the least positive integer for which $x^\nu-1$ is divisible by $\xi$ modulo $p$; it must be assumed here that $\xi$ is not divisible by $x$ modulo $p$, and also that $k$ is coprime to $\nu$. The correctness of the assertion that $\xi^{\prime}$ is divisible by $(\xi,\rho^{\frac1k})$ $(\mathrm{mod.}\,p)$ follows from \textsection.\ 354.

\textsection.\ 363.\ The concluding remark presumably concerns the introduction of moduli that are powers of the prime number $p$; compare \textsection\textsection.\ 251, 372, 373.

\Needspace{14\baselineskip}\textsection.\ 367.\ The roots of the equation $x^3+xx-2x-1=0$ are the periods of two terms into which the roots of the equation $\frac{x^7-1}{x-1}=0$ divide. The same example also occurs on a separate sheet, where the principal result of \textsection\textsection.\ 362, 363 is stated under the title ``the golden theorem''.

\textsection.\ 371.\ This paragraph was intended to contain an example, but it was not worked out.
\begin{flushright}R.\ \textsc{Dedekind}.\end{flushright}
\BookRule{.28\linewidth}

\clearpage\SourceLeaf{253}
\par\bigskip\Needspace{9\baselineskip}
\pdfbookmark[0]{Further Development of the Investigations of Pure Equations}{en-aequationes-purae}\hypertarget{en-aequationes-purae}{}\zlabel{en-aequationes-purae}
\begin{center}\large\bfseries FURTHER DEVELOPMENT OF THE INVESTIGATIONS\par\medskip OF PURE EQUATIONS.\end{center}
\BookRule{.12\linewidth}
\GaussNewcommand{\BookRunningTitle}{Further Investigations of Pure Equations}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{en-purae-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}

\Article{1}
The method by which, in Article~360 of the \emph{Disquiss.\ Arithm.}, we showed how to solve the equation \mbox{$x^n-1=0$} forms a most fruitful and important theory, of which we could touch on only the first elements in that work. We therefore hope that mathematicians will welcome our taking up this subject here again, treating more fully what was only briefly sketched, in part with the proofs omitted, and pursuing in greater depth the developments made since that time.

The exponent $n$ is assumed to be a prime number, and the number $n-1$ to be resolved into the factors $\alpha\times\beta\times\gamma$; further, we denote by $g$ any primitive root modulo $n$. Let $r$ denote an arbitrary root of the equation \mbox{$x^n-1=0$}, and $R$ an arbitrary root of the equation \mbox{$x^\beta-1=0$}. Thus, denoting the circumference of the circle whose radius $=1$ by $P$, and the imaginary quantity $\mathord{\surd}{-1}$ by $i$, all the roots of the equation \mbox{$x^\beta-1=0$}, or all the values of $R$, will be represented by the formula
\[
\cos\frac{kP}{\theta}+i\sin\frac{kP}{\theta}
\]
where $k$ ranges over the integers $0,1,2,3\ldots\beta-1$. Further, all powers of any root $R$ are evidently themselves roots, and if $R$ is the root corresponding to a value of $k$ coprime to $\beta$, all the powers $R^{0},R,R^2,R^3\ldots R^{\beta-1}$ are distinct from one another and thus exhaust the entire collection of roots. In this case we shall call $R$ a \emph{proper} root of the equation \mbox{$x^\beta-1=0$}; conversely, a root $R$
\SourceLeaf{254}
corresponding to a value of $k$ that is not coprime to $\beta$ will be called \emph{improper}. It is readily seen that, if $\delta$ is the greatest common divisor of the numbers $k$ and $\beta$, then $R^{\frac\beta\delta .}=1$, while all the powers $R^{0},R,R^2,R^3\ldots R^{\frac\beta\delta-1}$ are distinct from one another, so that $R$ is a proper root of the equation $x^{\frac\beta\delta}-1=0$. The same holds for the equation \mbox{$x^n-1=0$}, but all its roots are necessarily proper except for the root $1$.

\Needspace{20\baselineskip}\Article{2}
With these preliminaries, our investigation will chiefly concern functions of the following form, consisting of $\beta\gamma$ terms,
\[
r+Rr^{g^\alpha}+R^2r^{g^{2\alpha}}+R^3r^{g^{3\alpha}}\ldots+R^{\beta\gamma-1}r^{g^{\alpha\beta\gamma-\alpha}}
\]
which for brevity we shall denote by the symbol $[r,R]$. The individual terms of such an expression are products of powers of $r$ and powers of $R$; the exponents of the former form a geometric progression, and those of the latter an arithmetic progression. The exponents
\[
1,\quad g^\alpha,\quad g^{2\alpha},\quad g^{3\alpha}\ldots\ldots g^{\alpha\beta\gamma-\alpha}
\]
are all incongruent to one another modulo $n$, and hence those powers of $r$ are distinct from one another; continued further, however, they would begin the same series again, since $g^{\alpha\beta\gamma}\equiv1(\mathrm{mod.}\,n)$, and hence $r^{g^{\alpha\beta\gamma}}=r$. The other factors,
\[
1,\quad R,\quad R^2,\quad R^3\dotsfour R^{\beta\gamma-1}
\]
form $\gamma$ equal periods, since $R^\beta=1$, $R^{\beta-1}=R$, etc. It follows that the function $[r,R]$ can also be represented as
\[
\begin{aligned}
&r+r^{g^{\alpha\beta}}+r^{g^{2\alpha\beta}}\ldots\ldots+r^{g^{\alpha\beta\gamma-\alpha\beta}}\\
&{}+R\bigl(r^{g^\alpha}+r^{g^{\alpha\beta+\alpha}}+r^{g^{2\alpha\beta+\alpha}}\ldots\ldots+r^{g^{\alpha\beta\gamma-\alpha\beta+\alpha}}\bigr)\\
&{}+R^2\bigl(r^{g^{2\alpha}}+r^{g^{\alpha\beta+2\alpha}}+r^{g^{2\alpha\beta+2\alpha}}\ldots\ldots+r^{g^{\alpha\beta\gamma-\alpha\beta+2\alpha}}\bigr)\\
&{}+\text{etc.}\\
&{}+R^{\beta-1}\bigl(r^{g^{\alpha\beta-\alpha}}+r^{g^{2\alpha\beta-\alpha}}+r^{g^{3\alpha\beta-\alpha}}\ldots\ldots+r^{g^{\alpha\beta\gamma-\alpha}}\bigr).
\end{aligned}
\]
or, introducing the notation of Article~343 of the Disq.\ Ar.,
\[
[r,R]=(\gamma,1)+R(\gamma,g^\alpha)+R^2(\gamma,g^{2\alpha})\ldots+R^{\beta-1}(\gamma,g^{\alpha\beta-\alpha})
\]

\SourceLeaf{255}
\Needspace{20\baselineskip}\Article{3}
If we take unity for the root $r$, we have
\[
[1,R]=1+R+R^2+R^3\ldots+R^{\beta\gamma-1}=\gamma(1+R+R^2+R^3\ldots+R^{\beta-1})
\]
whose value will be $=\beta\gamma$ if $R$ is also taken to be the root $1$, but $=0$ for every other value of $R$. Conversely, leaving $r$ indeterminate and putting $R=1$, we obtain $[r,1]=r+r^{g^\alpha}+r^{g^{2\alpha}}+r^{g^{3\alpha}}\ldots+r^{g^{\alpha\beta\gamma-\alpha}}$, or, using the notation introduced in the Disq.\ Ar., $[r,1]=(\beta\gamma,1)$; that is, it will consist of a period of $\beta\gamma$ roots, one of which is $r$ itself. Whenever $\alpha=1$, this period will contain all the roots $r,r^2,r^3\ldots r^{n-1}$, with only their order changed.

Note also the following relations, whose reason is evident:
\[
[r,R]=R[r^{g^\alpha},R]=R^2[r^{g^{2\alpha}},R]\quad\text{or generally}\quad=R^k[r^{g^{\alpha k}},R]
\]
where $k$ denotes any positive integer. It follows that the function $[r^m,R]$ either is $=[1,R]$, namely if $m$ is divisible by $n$, or can be reduced in the remaining cases to the form $R^\mu[r^{g^\nu},R]$, with $\nu<\alpha$. For if $m$ is not divisible by $n$, it will be congruent modulo $n$ to some power of $g$, whose exponent is conveniently expressed by $\mathrm{ind.}\,m$, as in the Disq.\ Ar.; thus, putting $\mathrm{ind.}\,m=\lambda\alpha+\nu$, which can evidently be done with $\nu<\alpha$, we obtain $[r^m,R]=[r^{g^{\lambda\alpha+\nu}},R]=R^{-\lambda}[r^{g^\nu},R]$. We must therefore set $\mu=-\lambda$ or, if you want a positive exponent, $\mu\equiv-\lambda(\mathrm{mod.}\,\varbeta)$.

\Article{4}
\textsc{Theorem.} \emph{If $r^{\prime}$, like $r$, denotes an arbitrary root of the equation \mbox{$x^n-1=0$}, and $R^{\prime}$, like $R$, an arbitrary root of the equation \mbox{$x^{\varbeta}-1=0$}, the product will be}
\[
\begin{aligned}
&[r,R]\times[r^{\prime},R^{\prime}]=\\
&\quad[rr^{\prime},RR^{\prime}]+R[r^{g^\alpha}r^{\prime},RR^{\prime}]+R^2[r^{g^{2\alpha}}r^{\prime},RR^{\prime}]\\
&\quad{}+R^3[r^{g^{3\alpha}}r^{\prime},RR^{\prime}]\ldots+R^{\varbeta\gamma-1}[r^{g^{\alpha\varbeta\gamma-\alpha}}r^{\prime},RR^{\prime}]
\end{aligned}
\]

\emph{Proof.} By multiplying $[r,R]$ by the individual terms of $[r^{\prime},R^{\prime}]$, the product can be represented in the form
\[
\begin{aligned}
&[r,R]r^{\prime}+RR^{\prime}[r^{g^\alpha},R]r^{\prime g^\alpha}+R^2R^{\prime2}[r^{g^{2\alpha}},R]r^{\prime g^{2\alpha}}\\
&{}+R^3R^{\prime3}[r^{g^{3\alpha}},R]r^{\prime g^{3\alpha}}\ldots\\
&{}+R^{\beta\gamma-1}R^{\prime\beta\gamma-1}[r^{g^{\alpha\beta\gamma-\alpha}},R]r^{\prime g^{\alpha\beta\gamma-\alpha}}
\end{aligned}
\]

\SourceLeaf{256}
\Needspace{7\baselineskip}Then collecting the first terms of the individual parts, after duly expanding them, gives $[rr^{\prime},RR^{\prime}]$; similarly, collecting the second terms gives $R[r^{g^\alpha}r^{\prime},RR^{\prime}]$, and so on, finally producing the stated form of the product. Q.\ E.\ D.

Moreover, simply interchanging $r,R$ with $r^{\prime},R^{\prime}$ shows that the same product can also be put in the form
\[
\begin{aligned}
&[rr^{\prime},RR^{\prime}]+R^{\prime}[rr^{\prime g^\alpha},RR^{\prime}]+R^{\prime2}[rr^{\prime g^{2\alpha}},RR^{\prime}]\\
&{}+R^{\prime3}[rr^{\prime g^{3\alpha}},RR^{\prime}]\dotsfour+R^{\prime\varbeta\gamma-1}[rr^{\prime g^{\alpha\varbeta\gamma-\alpha}},RR^{\prime}]
\end{aligned}
\]

\Needspace{16\baselineskip}It follows further that, if $r^{\prime\prime},r^{\prime\prime\prime}$, etc., also denote arbitrary roots of the equation \mbox{$x^n-1=0$}, and $R^{\prime\prime},R^{\prime\prime\prime}$, etc., arbitrary roots of the equation \mbox{$x^{\varbeta}-1=0$}, the product of the functions $[r,R],[r^{\prime},R^{\prime}],[r^{\prime\prime},R^{\prime\prime}],[r^{\prime\prime\prime},R^{\prime\prime\prime}]$, etc., however many there are, will equal the sum
\[
\begin{gathered}
\Sigma R^{\prime k^{\prime}}R^{\prime\prime k^{\prime\prime}}R^{\prime\prime\prime k^{\prime\prime\prime}}\text{ etc.}\\
{}[rr^{\prime g^{\alpha k^{\prime}}}r^{\prime\prime g^{\alpha k^{\prime\prime}}}r^{\prime\prime\prime g^{\alpha k^{\prime\prime\prime}}}\text{ etc.},\ RR^{\prime}R^{\prime\prime}R^{\prime\prime\prime}\text{ etc.}]
\end{gathered}
\]
For $k^{\prime},k^{\prime\prime},k^{\prime\prime\prime}$, etc., we substitute all the numbers $0,1,2,3\ldots\varbeta\gamma-1$, combined with one another in every possible different way. This gives altogether $\varbeta^{\mu-1}\gamma^{\mu-1}$ terms, if $\mu$ denotes the number of those functions multiplied together.

\Article{5}
The formula by which we expressed the product of any number of functions in the preceding article is general and assumes no relation between the roots $r,r^{\prime},r^{\prime\prime},r^{\prime\prime\prime}$, etc., or between $R,R^{\prime},R^{\prime\prime},R^{\prime\prime\prime}$, etc. We can readily deduce that, if the roots $r^{\prime},r^{\prime\prime},r^{\prime\prime\prime}$, etc., may be regarded as powers of $r$, and the roots $R^{\prime},R^{\prime\prime},R^{\prime\prime\prime}$, etc., as powers of $R$, each term of the product will have the form $R^M[r^m,R^\lambda]$, where the exponent $\lambda$ is the same for every term, namely $R^\lambda=RR^{\prime}R^{\prime\prime}R^{\prime\prime\prime}$, etc. Thus, by what we noted in Article~3, such a product reduces to the following form:
\[
\begin{aligned}
&A[1,R^\lambda]+B[r,R^\lambda]+B^{\prime}[r^g,R^\lambda]+B^{\prime\prime}[r^{g^2},R^\lambda]+B^{\prime\prime\prime}[r^{g^3},R^\lambda]+\text{etc.}\\
&\hspace{5em}{}+B^{(\alpha-1)}[r^{g^{\alpha-1}},R^\lambda]
\end{aligned}
\]
where each of the coefficients $A,B,B^{\prime},B^{\prime\prime},B^{\prime\prime\prime}$, etc., will have the form
\[
h+h^{\prime}R+h^{\prime\prime}R^2+h^{\prime\prime\prime}R^3+\text{etc.}+h^{(\beta-1)}R^{\beta-1}
\]
and $h,h^{\prime},h^{\prime\prime},h^{\prime\prime\prime}$, etc., denote fixed integers.

\SourceLeaf{257}
The simplest case is that in which we put $r=r^{\prime}=r^{\prime\prime}=r^{\prime\prime\prime}$, etc., and also $R=R^{\prime}=R^{\prime\prime}=R^{\prime\prime\prime}$, etc.; our product then becomes the power $[r,R]^\lambda$, which therefore always reduces to the form given above.

\Article{6}
Thus, putting $\lambda=\beta$, the power $[r,R]^\beta$ takes the form
\[
\begin{aligned}
&A[1,1]+B[r,1]+B^{\prime}[r^g,1]+\text{etc.}+B^{\alpha-1)}[r^{g^{\alpha-1}},1]\\
&{}=\beta\gamma A+B(\beta\gamma,1)+B^{\prime}(\beta\gamma,g)+B^{\prime\prime}(\beta\gamma,g^2)+\text{etc.}\\
&\qquad{}+B^{(\alpha-1)}(\beta\gamma,g^{\alpha-1})=\theta^{\prime}
\end{aligned}
\]

If, then, not only the value of the root $R$ (and hence the values of the coefficients $A,B,B^{\prime}$, etc.) but also the values of the individual sums of $\beta\gamma$ terms $(\beta\gamma,1),(\beta\gamma,g)$, etc., are assumed known, the value of $\theta^{\prime}$ will be known at once, and from it $[r,R]$ can be found by the formula ${}^{\beta}\!\surd\theta^{\prime}$. This expression admits $\beta$ distinct values, so it might seem doubtful which one should be taken; but it is easily shown that this choice is entirely arbitrary whenever $R$ is a \emph{proper} root of the equation $x^\beta-1=0$. For in this case those $\beta$ values of the radical expression ${}^{\beta}\!\surd\theta^{\prime}$ are evidently
\[
[r,R],\quad[r^{g^\alpha},R],\quad[r^{g^{2\alpha}},R]\dotsfour[r^{g^{\alpha\beta-\alpha}},R]
\]
since, by Article~3, the powers of these functions with exponent $\beta$ are equal to one another, while the functions themselves are proportional to the $\beta$ distinct roots of the equation $x^\beta-1=0$. But as long as only the sums of $\beta\gamma$ terms $(\beta\gamma,1),(\beta\gamma,g)$, etc., are known, the root $r$ itself is determined only to the extent that it must lie in the collection $(\beta\gamma,1)$, and it remains arbitrary which member of this collection we take for $r$. These roots are $r,r^{g^\alpha},r^{g^{2\alpha}}$, etc., and therefore we can also take any of the functions $[r,R],[r^{g^\alpha},R],[r^{g^{2\alpha}},R]$, etc., for $[r,R]$.

These conclusions would not hold if $R$ were not a proper root of the equation $x^\beta-1=0$. For if $R$ is assumed to be a proper root of the equation $x^{\beta^{\prime}}-1=0$, with $\beta^{\prime}$ a divisor of $\beta$, it is readily seen that
\[
[r,R]=[r^{g^{\alpha\beta^{\prime}}},R],\quad[r^{g^\alpha},R]=[r^{g^{\alpha\beta^{\prime}+\alpha}},R]\text{ etc.}
\]
so that in the collection of $\beta$ functions $[r,R],[r^{g^\alpha},R]\ldots[r^{g^{\alpha\beta-\alpha}},R]$ only $\beta^{\prime}$ distinct functions occur, and therefore among the values of the expression ${}^{\beta}\!\surd\theta^{\prime}$ no more than $\beta^{\prime}$ are admissible, while the remaining $\beta-\beta^{\prime}$ are extraneous. It is readily seen, however, that in this case we need not go as far as the power with exponent $\beta$ of the function $[r,R]$
\SourceLeaf{258}
since already the power $[r,R]^{\beta^{\prime}}$ reduces to our form
\[
\beta\gamma A+B(\beta\gamma,1)+B^{\prime}(\beta\gamma,g)+B^{\prime\prime}(\beta\gamma,g^2)\text{ etc.}
\]
Thus we shall obtain $[r,R]$ by an expression such as ${}^{\beta^{\prime}}\!\surd\theta$, and it will make no difference which value of this expression we take.

\Article{7}
In the same way as $[r,R]$, we can also determine the functions $[r,R^2]$, $[r,R^3]$, etc., or in general $[r,R^k]$. For if substituting in $\theta^{\prime}$, in place of $R$, the powers $R^2,R^3$, etc., $R^k$, is assumed to give the functions $\theta^{\prime\prime},\theta^{\prime\prime\prime}$, etc., $\theta^{(k)}$, then evidently $[r,R^2]^\beta=\theta^{\prime\prime}$, $[r,R^3]^\beta=\theta^{\prime\prime\prime}$, etc., and in general $[r,R^k]^\beta=\theta^{(k)}$; hence these functions too can be expressed by radicals, $[r,R^2]={}^{\beta}\!\surd\theta^{\prime\prime}$, etc. But it is not suitable to use these radical expressions when a quantity is to be expressed by a function of $[r,R]$, $[r,R^2]$, etc. For since their individual values are not fully determined, it would remain doubtful which values could be combined with one another; yet this is evidently by no means arbitrary. It is readily seen that, as soon as a definite value is taken for $[r,R]$, all of $[r,R^2]$, $[r,R^3]$, etc., must also acquire fully determined values, which the radical expressions do not indicate. We must therefore set these expressions aside and seek others by which $[r,R^2]$, $[r,R^3]$, etc., can be expressed \emph{rationally} in terms of $[r,R]$ and known quantities. We readily accomplish this as follows.

By the theorem of Article~4 and what we showed in Article~5, the product $[r,R^k]\times[r,R]^{\beta-k}$ also reduces to a form such as
\[
\begin{aligned}
&\beta\gamma A+B(\beta\gamma,1)+B^{\prime}(\beta\gamma,g)+B^{\prime\prime}(\beta\gamma,g^2)+\text{etc.}\\
&\qquad{}+B^{(\alpha-1)}(\beta\gamma,g^{\alpha-1})
\end{aligned}
\]
where $A,B,B^{\prime},B^{\prime\prime}$, etc., are rational functions of $R$. Thus, putting the products
\[
\begin{aligned}
\relax[r,R^2]\times[r,R]^{\beta-2}&=\vartheta^{\prime\prime}\\
\relax[r,R^3]\times[r,R]^{\beta-3}&=\vartheta^{\prime\prime\prime}\\
\relax[r,R^4]\times[r,R]^{\beta-4}&=\beta^{\prime\prime\prime\prime}\\
&\text{etc.}
\end{aligned}
\]
the quantities $\vartheta^{\prime\prime},\vartheta^{\prime\prime\prime},\vartheta^{\prime\prime\prime\prime}$, etc., can also be determined rationally, and
\SourceLeaf{259}
\[
\begin{aligned}
\relax[r,R^2]&=\frac{\vartheta^{\prime\prime}}{\theta^{\prime}}[r,R]^2\\
\relax[r,R^3]&=\frac{\vartheta^{\prime\prime\prime}}{\theta^{\prime}}[r,R]^3\\
\relax[r,R^4]&=\frac{\vartheta^{\prime\prime\prime\prime}}{\theta^{\prime}}[r,R]^4\\
&\text{etc.}
\end{aligned}
\]

These expressions therefore give the values of the functions $[r,R^2]$, $[r,R^3]$, etc., rationally, provided that we do not have $[r.R]=0$; if this equality held, they would become indeterminate. But we can rigorously prove that $[r,R]=0$ can never occur whenever $r$ denotes a root different from $1$, although we must reserve the presentation of this proof for another occasion, so as not to become too lengthy here.

\Article{8}
What we set out in the preceding articles is useful when the aim is to descend from periods of $\beta\gamma$ terms to periods of $\gamma$ terms. For it is readily seen that, if $R$ denotes a proper root, we have
\[
\begin{aligned}
\beta(\gamma,1)&=(\beta\gamma,1)+[r,R]+[r,R^2]+[r,R^3]+\text{etc.}+[r,R^{\beta-1}]\\
\beta(\gamma,g^\alpha)&=(\beta\gamma,1)+R^{\beta-1}[r,R]+R^{\beta-2}[r,R^2]\\
&\qquad{}+R^{\beta-3}[r,R^3]+\text{etc.}+R[r,R^{\beta-1}]\\
\beta(\gamma,g^{2\alpha})&=(\beta\gamma,1)+R^{2\beta-2}[r,R]+R^{2\beta-4}[r,R^2]\\
&\qquad{}+R^{2\beta-6}[r,R^3]+\text{etc.}+R^2[r,R^{\beta-1}]\\
&\text{etc.}
\end{aligned}
\]

If here, for the individual $[r,R]$, $[r,R^2]$, etc., we took the radical expressions ${}^{\beta}\!\surd\theta^{\prime}$, ${}^{\beta}\!\surd\theta^{\prime\prime}$, etc., the value of each series would be uncertain among $\beta^{\beta-1}$ values; by contrast, when the rational expressions for $[r,R^2]$, etc., are taken, it will be subject to no ambiguity other than that which is unavoidable by the nature of the matter. This observation seems to have escaped the attention of the illustrious \textsc{Lagrange}, who thought he had \emph{simplified} our method given in Article~360 of the Disquis.\ arithm., where we had deliberately passed over radical expressions and proposed only rational ones, by substituting the former for the latter (Traité de la résolution numérique des équations; edition $2$, p.\ 311).

Moreover, it hardly needs mentioning here that, as soon as the values of the periods $(\gamma,1)$, $(\gamma,g^\alpha)$, etc., or of just one of them, have been found, the values of all the remaining periods of $\gamma$ terms can be deduced rationally from them. Thus the descent from periods of $\beta\gamma$ terms to periods of $\gamma$ terms requires solving the equations $x^\beta=1$, $x^\beta=\theta^{\prime}$, and the remaining operations are performed rationally.

\SourceLeaf{260}
\clearpage
\Article{9}
All this had already been treated in almost the same way in the Disquis.\ Ar.; some things, however, had been added there with their proof omitted, and we think it appropriate to supply that proof here. We stated there that finding the value of the radical quantity ${}^{\beta}\!\surd\theta^{\prime}$, which, since $\theta^{\prime}$ is an imaginary quantity, seems to require dividing both a ratio and an angle into $\beta$ parts, depends on the latter alone, and that the former can always be reduced to extracting a single square root. We prove this as follows.

Denoting the imaginary quantity $\surd-1$ by $i$, as above, and writing $\theta^{\prime}=P+iQ$ and ${}^{\beta}\!\surd\theta^{\prime}=p+iq$, using any one value of the radical and taking $P,Q,p,q$ to be real, it is known that, if the positive quantities $E,e$ and the angles $F,f$ are determined so that $P=E\cos F$, $Q=E\sin F$, $p=e\cos f$, $q=e\sin f$, then $e={}^{\beta}\!\surd E$, and $f$ equals one of the angles
\[
\frac1\beta F,\quad\frac1\beta(F+360^{0}),\quad\frac1\beta(F+720^{0})\dotsfour\frac1\beta(F+(\beta-1)360^{0})
\]
Thus $f$\textsuperscript{.}\ ger is determined by division of the angle $F$ into $\beta$ parts, but we can avoid extracting the root ${}^{\beta}\!\surd E$ as follows. Every product $r^kR^K$ has the same real part as $r^{-k}R^{-K}$, while the imaginary parts containing the factor $i$ in these products are equal and opposite. It follows at once that $[r^{-1},R^{-1}]=p-iq=e(\cos f-i\sin f)$, and hence
\[
[r,R]\times[r^{-1},R^{-1}]=e^2
\]

But by the theorem of Article~4 this product becomes
\[
\begin{aligned}
&{}=[1,1]+R[r^{g^\alpha-1},1]+R^2[r^{g^{2\alpha}-1},1]+\text{etc.}\\
&\qquad{}+R^{\beta\gamma-1}[r^{g^{\alpha\beta\gamma-\alpha}-1},1]\\
&{}=\beta\gamma+R(\beta\gamma,g^\alpha-1)+R^2(\beta\gamma,g^{2\alpha}-1)+\text{etc.}\\
&\qquad{}+R^{\beta\gamma-1}(\beta\gamma,g^{\alpha\beta\gamma-\alpha}-1)
\end{aligned}
\]
This quantity can be determined if $R$ and all the periods of $\beta\gamma$ terms are assumed known. Determining $e$ therefore requires only the extraction of a square root.

In the special case $\alpha=1$, the individual periods $(\beta\gamma,g^\alpha-1)$, $(\beta\gamma,g^{2\alpha}-1)$, etc., are evidently $=r+r^2+r^3+r^4+\text{etc.}+r^{n-1}$, and hence
\[
\begin{aligned}
ee&=\beta\gamma+(R+R^2+R^3+\text{etc.}+R^{\beta\gamma-1})(r+r^2+r^3+\text{etc.}+r^{n-1})\\
&=\beta\gamma+1=n
\end{aligned}
\]
\SourceLeaf{261}
provided that $r$ and $R$ are assumed to denote roots different from $1$, and therefore we always have $e=\surd n$ (Disq. arithm., end of Article~360).

\Needspace{19\baselineskip}
\Article{10}
So far we have conducted our investigation in the greatest generality, to cover all values of the numbers $\alpha,\beta,\gamma$; from now on, however, we shall pass to the more restricted case $\alpha=1$, which will open the way to most fruitful and elegant investigations. Thus the symbol $[r,R]$ will denote the function
\[
r+Rr^g+R^2r^{g^2}+R^3r^{g^3}+\text{etc.}+R^{n-2}r^{g^{n-2}}
\]
where $n$ is a prime number, $r$ an arbitrary root of the equation $x^n-1=0$ (the root $1$ not excluded), $R$ an arbitrary root of the equation $x^\beta-1=0$, with $\beta$ denoting a given divisor of $n-1$, and finally $g$ an integer that is a fixed primitive root modulo $n$. For brevity we shall also write
\[
\begin{aligned}
1+r+r^2+r^3+\text{etc.}+r^{n-1}&=s\\
1+R+R^2+R^3+\text{etc.}+R^{n-2}&=S
\end{aligned}
\]
from which it is evident that $s$ becomes $=n$ for $r=1$, but $s=0$ for every other value of $r$, and similarly $S=n-1$ for $R=1$, but $S=0$ for every other value of $R$.

By Article~3 we therefore have $[1,R]=S$, $[r,1]=s-1$; further, for every integer value of $m$ not divisible by $n$, $[r^m,R]=R^{-\operatorname{ind}m}[r,R]$, or more generally $[r^m,R^M]=R^{-M\operatorname{ind}m}[r,R^M]$, where $\operatorname{ind}m$ is the exponent of the power of $g$ congruent modulo $n$ to $m$. Applying this transformation to what we showed in Article~5, we find that a product of two or more functions such as $[r^h,R^H]$ reduces to the form
\[
A[1,R^\lambda]+B[r,R^\lambda]
\]
where $A$ and $B$ are rational functions of $R$ with integer coefficients, and $\lambda$ is the sum of all the values of $H$. It will be of great importance to put such transformations into an efficient algorithm; for this purpose we must first consider more closely the nature of the product of two functions.

\clearpage
\Article{11}
The product $[r,R^\mu]\times[r,R^\nu]$ becomes, by the theorem of Article~4, $=$
\SourceLeaf{262}
\[
\begin{aligned}
&[r^2,R^{\mu+\nu}]+R^\mu[r^{g+1},R^{\mu+\nu}]+R^{2\mu}[r^{g^2+1},R^{\mu+\nu}]\\
&\qquad+R^{3\mu}[r^{g^3+1},R^{\mu+\nu}]+\text{etc.}+R^{(n-2)\mu}[r^{g^{n-2}+1},R^{\mu+\nu}]
\end{aligned}
\]
Among the $n-1$ exponents $2,g+1,g^2+1,g^3+1$, etc., $g^{n-2}+1$, exactly one is divisible by $n$, namely $g^{\frac12(n-1)}+1$, so that the corresponding term of our sum will be $R^{\frac12(n-1)\mu}[1,R^{\mu+\nu}]$. This term will be $=0$ whenever we do not have $R^{\mu+\nu}=1$, and $=(n-1)R^{\frac12(n-1)\mu}=\pm(n-1)$ for $R^{\mu+\nu}=1$. The remaining parts of our sum, whose sum we shall put $=\Omega$, are transformed as follows:
\[
\begin{aligned}
\relax[r^2,R^{\mu+\nu}]&=R^{-(\mu+\nu)\operatorname{ind}2}[r,R^{\mu+\nu}]\\
R^\mu[r^{g+1},R^{\mu+\nu}]&=R^{\mu-(\mu+\nu)\operatorname{ind}(g+1)}[r,R^{\mu+\nu}]\\
R^{2\mu}[r^{g^2+1},R^{\mu+\nu}]&=R^{2\mu-(\mu+\nu)\operatorname{ind}(g^2+1)}[r,R^{\mu+\nu}]\\
R^{3\mu}[r^{g^3+1},R^{\mu+\nu}]&=R^{3\mu-(\mu+\nu)\operatorname{ind}(g^3+1)}[r.R^{\mu+\nu}]\\
&\text{etc.}
\end{aligned}
\]

\Needspace{9\baselineskip}
From this we obtain
\begingroup\postdisplaypenalty=10000
\[
\text{I.}\qquad\Omega=[r,R^{\mu+\nu}]\times\Sigma R^{\mu\operatorname{ind}x-(\mu+\nu)\operatorname{ind}(x+1)}
\]
\endgroup
if for $x$ we successively substitute the values $1,g,g^2,g^3\dotsfour g^{n-2}$, except for $g^{\frac12(n-1)}$, or, which evidently amounts to the same thing, if for $x$ we substitute the values $1,2,3,4\dotsfour n-2$, since these values are congruent to those modulo $n$, though their order is changed.

Taking the integer $y$ inverse to $x$ modulo $n$, that is, determined so that $xy\equiv1\pmod n$, we have $\operatorname{ind}x\equiv-\operatorname{ind}y\pmod{n-1}$ and $\operatorname{ind}(x+1)+\operatorname{ind}y\equiv\operatorname{ind}(xy+y)\equiv\operatorname{ind}(1+y)\pmod{n-1}$; hence
\[
\begin{aligned}
\mu\operatorname{ind}x-(\mu+\nu)\operatorname{ind}(x+1)&\equiv-\mu\operatorname{ind}y-(\mu+\nu)\{\operatorname{ind}(y+1)-\operatorname{ind}y\}\\
&\equiv\nu\operatorname{ind}y-(\mu+\nu)\operatorname{ind}(y+1)
\end{aligned}
\]
Therefore, since the inverses of $1,2,3\dots n-2$ coincide with these same numbers, with only their order changed, we also have
\[
\text{II.}\qquad\Omega=[r,R^{\mu+\nu}]\times\Sigma R^{\nu\operatorname{ind}y-(\mu+\nu)\operatorname{ind}(y+1)}
\]
substituting for $y$ successively the numbers $1,2,3\dots n-2$. The same formula follows directly from I, since the numbers $\mu,\nu$ can evidently be interchanged.

Finally, taking the integer $z$ inverse to $x+1$ modulo
\SourceLeaf{263}
$n$, or $xz+z\equiv1\pmod n$, we have $\operatorname{ind}(1-z)\equiv\operatorname{ind}x+\operatorname{ind}z\pmod{n-1}$, $\operatorname{ind}(x+1)\equiv-\operatorname{ind}z\pmod{n-1}$, and hence
\[
\begin{aligned}
\mu\operatorname{ind}x-(\mu+\nu)\operatorname{ind}(x+1)&\equiv\mu(\operatorname{ind}(1-z)-\operatorname{ind}z)+(\mu+\nu)\operatorname{ind}z\\
&\equiv\mu\operatorname{ind}(1-z)+\nu\operatorname{ind}z
\end{aligned}
\]
Thus, as $x$ runs through the values $1,2,3\dots n-2$, the number $z$ must run through the values $2,3,4\dots n-1$, though in another order, and we obtain the third expression
\begingroup\postdisplaypenalty=10000
\[
\text{III.}\qquad\Omega=[r,R^{\mu+\nu}]\times\Sigma R^{\mu\operatorname{ind}(1-z)+\nu\operatorname{ind}z}
\]
\endgroup
substituting for $z$ successively the values $2,3,4\dots n-1$, or, if you prefer,
\[
\begin{aligned}
\text{IV.}\qquad\Omega&=[r,R^{\mu+\nu}]\times\Sigma R^{\mu\operatorname{ind}(n+1-z)+\nu\operatorname{ind}z}\\
&=[r,R^{\mu+\nu}]\times\Sigma R^{\mu\operatorname{ind}z+\nu\operatorname{ind}(n+1-z)}
\end{aligned}
\]
Since $\operatorname{ind}(1-z)=\frac12(n-1)+\operatorname{ind}(z-1)$, our product can also be represented as follows:
\[
\begin{aligned}
\relax[r,R^\mu]\times[r,R^\nu]&=R^{\frac12(n-1)\mu}\{[1,R^{\mu+\nu}]+[r,R^{\mu+\nu}]\times\Sigma R^{\mu\operatorname{ind}(z-1)+\nu\operatorname{ind}z}\}\\
&=R^{\frac12(n-1)\nu}\{[1,R^{\mu+\nu}]+[r,R^{\mu+\nu}]\times\Sigma R^{\mu\operatorname{ind}z+\nu\operatorname{ind}(z-1)}\}
\end{aligned}
\]
where $z$ is always understood to take the values $2,3,4\dotsfour n-1$.

Moreover, in all these formulas the numbers
\[
\mu\operatorname{ind}x-(\mu+\nu)\operatorname{ind}(x+1),\quad\nu\operatorname{ind}y-(\mu+\nu)\operatorname{ind}(y+1),\quad\mu\operatorname{ind}(1-z)+\nu\operatorname{ind}z
\]
etc., can evidently be replaced by their least residues modulo $\beta$.

If $\mu+\nu\equiv0\pmod\beta$, we have
\[
\begin{aligned}
\relax[r,R^\mu][r,R^\nu]&=(n-1)R^{\frac12(n-1)\mu}\\
&\quad+(r+r^2+r^3+\dots+r^{n-1})\\
&\qquad\times(1+R^\mu+R^{2\mu}+R^{3\mu}+\dots+R^{(n-2)\mu}-R^{\frac12(n-1)\mu})
\end{aligned}
\]

\clearpage
\Article{12}
The product $[1,R^\mu]\times[r,R^\nu]$ becomes, by the theorem of Article~4,
\[
\begin{aligned}
&=[r,R^{\mu+\nu}]+R^\mu[r,R^{\mu+\nu}]+R^{2\mu}[r,R^{\mu+\nu}]+\text{etc.}+R^{(n-2)\mu}[r,R^{\mu+\nu}]\\
&=[r,R^{\mu+\nu}]\times(1+R^\mu+R^{2\mu}+R^{3\mu}+\text{etc.}+R^{(n-2)\mu})\\
&=[r,R^{\mu+\nu}]\times\frac{n-1}\beta(1+R^\mu+R^{2\mu}+R^{3\mu}+\text{etc.}+R^{(\beta-1)\mu})
\end{aligned}
\]

\SourceLeaf{264}
From this the product $[1,R^\mu]\times[1,R^\nu]$ expands into
\[
\frac{n-1}\beta[1,R^{\mu+\nu}]\times(1+R^\mu+R^{2\mu}+R^{3\mu}+\text{etc.}+R^{(\beta-1)\mu})
\]
The general product $[r^m,R^\mu]\pdot[r^{m^{\prime}},R^{\mu^{\prime}}]$ can now be found without difficulty. For $[r^m,R^\mu]=R^{-\mu\operatorname{ind}m}[r,R^\mu]$ when the value of $m$ is not divisible by $n$, and $=[1,R^\mu]$ when it is divisible; and since a similar transformation holds for the other factor $[n^{m^{\prime}},R^{\mu^{\prime}}]$, the multiplication reduces either to the problem of the preceding article or to the cases considered in this article.

\clearpage
\hypertarget{native-264-pure13}{}\label{native-264-pure13}
\Article{13}
Now that we have shown how to expand a product of two factors, expanding a product of more factors will present no difficulty. Once the product $[r,R^\mu]\times[r,R^\nu]$ has been reduced to the form $A[1,R^{\mu+\nu}]+B[r,R^{\mu+\nu}]$, it is evident that, on introducing a third factor $[r,R^\pi]$, the product becomes $=C[1,R^{\mu+\nu+\pi}]+D[r,R^{\mu+\nu+\pi}]$ if we put
\[
[r,R^{\mu+\nu}][r,R^\pi]=c[1,R^{\mu+\nu+\pi}]+d[r,R^{\mu+\nu+\pi}]
\]
and
\[
\begin{aligned}
C&=Bc\\
D&=Bd+A\{1+R^{\mu+\nu}+R^{2\mu+2\nu}+\text{etc.}+R^{(n-2)(\mu+\nu)}\}
\end{aligned}
\]
Thus $[r,R]^\lambda$ can easily be reduced to the form $A[1,R^\lambda]+B[r,R^\lambda]$.

As an example, we shall expand the powers of the function $[r,R]$ for $n=11$, $\beta=5$, setting $g=2$. The following indices then correspond to the numbers:
\[
\begin{array}{r@{\quad}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r}
\text{numbers}&1&2&3&4&5&6&7&8&9&10\\
\text{indices}&0&1&8&2&4&9&7&3&6&5
\end{array}
\]
Thus, to expand the square $[r,R]^2$ by formula I of Article~11, we have
\[
\mu=1,\quad\nu=1
\]
\[
\begin{array}{l@{\quad}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r}
\text{values of }x\ \ldots&1&2&3&4&5&6&7&8&9\\
\operatorname{ind}x\ \ldots&0&1&8&2&4&9&7&3&6\\
2\operatorname{ind}(x+1)\ \ldots&2&16&4&8&18&14&6&12&10\\
\multicolumn{10}{l}{\text{Least residues of }\operatorname{ind}x-2\operatorname{ind}(x+1)}\\
\quad\text{modulo }5\ \ldots&3&0&4&4&1&0&1&1&1
\end{array}
\]
from which we deduce
\SourceLeaf{265}
\[
\Omega=[r,R^2]\times\{2+4R+R^3+2R^4\}
\]
and
\[
1^{\circ}.\qquad[r,R]^2=[1,R^2]+[r,R^2]\times\{2+4R+R^3+2R^4\}
\]
The same expression follows from formula III of Article~11, namely
\[
\begin{array}{l@{\quad}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r}
\text{values of }z\ \ldots&2&3&4&5&6&7&8&9&10\\
\operatorname{ind}z\ \ldots&1&8&2&4&9&7&3&6&5\\
\operatorname{ind}(n+1-z)\ \ldots&5&6&3&7&9&4&2&8&1\\
\multicolumn{10}{l}{\text{least residues of }\operatorname{ind}z+\operatorname{ind}(n+1-z)}\\
\quad\text{modulo }5\ \ldots&1&4&0&1&3&1&0&4&1
\end{array}
\]

In exactly the same way we find
\[
\begin{aligned}
2^{\circ}.\qquad[r,R^2]\pdot[r,R]&=[1,R^3]+[r,R^3]\times\{2+R+4R^2+2R^3\}\\
3^{\circ}.\qquad[r,R^3]\pdot[r,R]&=[1,R^4]+[r,R^4]\times\{2+4R+R^3+2R^4\}
\end{aligned}
\]
Finally, we obtain
\[
4^{\circ}.\qquad[r,R^4]\pdot[r,R]=[1,1]+[r,1]\times\{1+2R+2R^2+2R^3+2R^4\}
\]
Multiplying equation $1^{\circ}$ by $[r,R]$ and substituting for $[r,R^2]\pdot[r,R]$ its value from $2^{\circ}$, and using
\[
[1,R^2]\pdot[r,R]=[r,R^3]\pdot\{2+2R+2R^2+2R^3+2R^4\}
\]
we deduce
\[
\begin{aligned}
\relax[r,R]^3&=[1,R^3]\times\{2+4R+R^3+2R^4\}\\
&\quad+[r,R^3]\times\{12+22R+18R^2+24R^3+15R^4\}
\end{aligned}
\]
and in the same way
\[
\begin{aligned}
\relax[r,R]^4&=[1,R^4]\times\{12+22R+18R^2+24R^3+15R^4\}\\
&\quad+[r,R^4]\times\{164+170R+205R^2+180R^3+190R^4\}\\
\relax[r,R]^5&=[1,1]\times\{164+170R+205R^2+180R^3+190R^4\}\\
&\quad+[r,1]\times\{1836+1830R+1795R^2+1820R^3+1810R^4\}\\
&=1640+1700R+2050R^2+1800R^3+1900R^4\\
&\quad+(1836+1830R+1795R^2+1820R^3+1810R^4)(s-1)\\
&=918Ss-98S-(6R+41R^2+16R^3+26R^4)s\\
&\quad+66R+451R^2+176R^3+286R^4
\end{aligned}
\]

\SourceLeaf{266}
\Needspace{25\baselineskip}
\Article{14}
The calculation in the preceding articles\textsuperscript{'} was carried out so that it could be extended to all values of $r$ and $R$. It becomes considerably shorter if we regard $R$ from the outset as a proper root of the equation $x^\beta-1=0$. Under this assumption the product $[r,R^\mu]\times[r,R^\nu]$ reduces to the form $B[r,R^{\mu+\nu}]$ whenever $\mu+\nu$ is not divisible by $\beta$; but when $\mu+\nu$ is divisible by $\beta$, that product becomes $=(n-1)R^{\frac12(n-1)\mu}+[r,1]\Sigma R^{\mu\operatorname{ind}x}$, substituting for $\operatorname{ind}x$ all the numbers $0,1,2,3\dotsfour n-2$ except $\frac12(n-1)$. It follows easily that in this case, if $\mu$ and therefore also $\nu$ are not divisible by $\beta$, we have
\[
[r,R^\mu]\pdot[r,R^\nu]=R^{\frac12(n-1)\mu}\{n-1-[r,1]\}
\]
and hence $=0$ for $r=1$, and $=nR^{\frac12(n-1)\mu}$ for every other value of $r$. Moreover, since $R^{\frac12(n-1)\mu}$ becomes $=+1$ or $=-1$ according as $\frac{n-1}\beta\pdot\mu$ is even or odd, our product becomes $=n$ in the former case and $=-n$ in the latter.

It further follows that we can put
\[
\begin{aligned}
\relax[r,R]^2&=A^{\prime}[r,R^2]\\
\relax[r,R^2]\pdot[r,R]&=A^{\prime\prime}[r,R^3]\\
\relax[r,R^3]\pdot[r,R]&=A^{\prime\prime\prime}[r,R^4]
\end{aligned}
\]
and so on, up to
\[
[r,R^{\beta-2}]\pdot[r,R]=A^{(\beta-2)}[r,R^{\beta-1}]
\]
from which we have
\[
\begin{aligned}
\relax[r,R]^2&=A^{\prime}[r,R^2]\\
\relax[r,R]^3&=A^{\prime}A^{\prime\prime}[r,R^3]\\
\relax[r,R]^4&=A^{\prime}A^{\prime\prime}A^{\prime\prime\prime}[r,R^4]
\end{aligned}
\]
and so on. Finally,
\[
[r,R]^\beta=\pm nA^{\prime}A^{\prime\prime}A^{\prime\prime\prime}\dots A^{(\beta-2)}
\]
where the upper or lower sign is to be taken according as $\frac{n-1}\beta$ is even or odd.

It is therefore evident that, once the value of $[r,R]$ has been found, the remaining functions
\[
[r,R^2]=\frac{[r,R]^2}{A^{\prime}},\quad[r,R^3]=\frac{[r,R]^3}{A^{\prime}A^{\prime\prime}}\quad\text{etc.}
\]
can be determined here much more readily than in the cases where the condition $\alpha$ $=1$ does not hold,
\SourceLeaf{267}
as we already noted in the \emph{Disq. Ar.} (Article~360, \textsc{iii}). A fuller consideration of the nature of the functions $A^{\prime},A^{\prime\prime}$, etc., makes these operations still easier.

\Article{15}
In Article~9 we showed that the value of the function $[r,R]$ can be reduced to the form $\surd n(\cos f+i\sin f)$, and in the same way the functions $[r,R^2]$, $[r,R^3]$, etc., up to $[r,R^{\beta-1}]$, can be reduced to a similar form. Let us put
\[
\begin{aligned}
\relax[r,R]&=\surd n(\cos f^{\prime}+i\sin f^{\prime})\\
\relax[r,R^2]&=\surd n(\cos f^{\prime\prime}+i\sin f^{\prime\prime})\\
\relax[r,R^3]&=\surd n(\cos f^{\prime\prime\prime}+i\sin f^{\prime\prime\prime})\\
&\text{etc.}
\end{aligned}
\]
Then
\[
\begin{aligned}
A^{\prime}&=\surd n(\cos(2f^{\prime}-f^{\prime\prime})+i\sin(2f^{\prime}-f^{\prime\prime}))\\
A^{\prime\prime}&=\surd n(\cos(f^{\prime}+f^{\prime\prime}-f^{\prime\prime\prime})+i\sin(f^{\prime}+f^{\prime\prime}-f^{\prime\prime\prime}))\\
A^{\prime\prime\prime}&=\surd n(\cos(f^{\prime}+f^{\prime\prime\prime}-f^{\prime\prime\prime\prime})+i\sin(f^{\prime}+f^{\prime\prime\prime}-f^{\prime\prime\prime\prime}))\\
&\text{etc.}
\end{aligned}
\]
It is evident from this that, if the functions $A^{\prime},A^{\prime\prime},A^{\prime\prime\prime}$, etc., are reduced to the forms
\[
\begin{aligned}
A^{\prime}&=a^{\prime}(\cos b^{\prime}+i\sin b^{\prime})\\
A^{\prime\prime}&=a^{\prime\prime}(\cos b^{\prime\prime}+i\sin b^{\prime\prime})\\
A^{\prime\prime\prime}&=a^{\prime\prime\prime}(\cos b^{\prime\prime\prime}+i\sin b^{\prime\prime\prime})\\
&\text{etc.}
\end{aligned}
\]
with all of $a^{\prime},a^{\prime\prime},a^{\prime\prime\prime}$, etc., positive, we shall have
\[
\begin{aligned}
a^{\prime}&=a^{\prime\prime}=a^{\prime\prime\prime}\text{ etc.}=\surd n\\
f^{\prime}&=\frac1\beta(b^{\prime}+b^{\prime\prime}+b^{\prime\prime\prime}+\text{etc.}+b^{(\beta-2)})
\end{aligned}
\]
if $\frac{n-1}\beta$ is even, or
\[
f^{\prime}=\frac1\beta(180^{0}+b^{\prime}+b^{\prime\prime}+\text{etc.}+b^{(\beta-2)})
\]
if $\frac{n-1}\beta$ is odd, and then
\[
\begin{aligned}
\relax[r,R]&=\surd n(\cos f^{\prime}+i\sin f^{\prime})\\
\relax[r,R^2]&=\surd n(\cos(2f^{\prime}-b^{\prime})+i\sin(2f^{\prime}-b^{\prime}))\\
\relax[r,R^3]&=\surd n(\cos(3f^{\prime}-b^{\prime}-b^{\prime\prime})+i\sin(3f^{\prime}-b^{\prime}-b^{\prime\prime}))\\
&\text{etc.}
\end{aligned}
\]
\SourceLeaf{268}
Finally, by the formulas of Article~8,
\[
\begin{aligned}
\left(\frac{n-1}\beta,1\right)&=-\frac1\beta+\frac{\surd n}\beta\{\cos f^{\prime\prime}+\cos(2f^{\prime}-b^{\prime})+\cos(3f^{\prime}-b^{\prime}-b^{\prime\prime})+\text{etc.}\\
&\qquad+\cos((\beta-1)f^{\prime}-b^{\prime}-b^{\prime\prime}-b^{\prime\prime\prime}-\text{etc.}-b^{(\beta-2)})\}\\
&\quad+\frac{i\surd n}\beta\{\sin f^{\prime}+\sin(2f^{\prime}-b^{\prime})+\sin(3f^{\prime}-b^{\prime}-b^{\prime\prime})+\text{etc.}\}
\end{aligned}
\]
and similarly we obtain the values of the functions $\left(\frac{n-1}\beta,g\right)$, $\left(\frac{n-1}\beta,g^2\right)$, $\left(\frac{n-1}\beta,g^3\right)$, etc., if in this formula $f^{\prime}$ is replaced respectively by $f^{\prime}-\frac{360^{0}k}\beta$, $f^{\prime}-2\frac{360^{0}k}\beta$, $f^{\prime}-3\frac{360^{0}k}\beta$, etc., assuming $R=\cos\frac{360^{0}k}\beta+i\sin\frac{360^{0}k}\beta$.

\clearpage
\Article{16}
A further simplification follows from the observation below. Since by Article~14 we have
\[
\pm[r,R][r,R^{\beta-1}]=[r,R^2][r,R^{\beta-2}]=\pm[r,R^3][r,R^{\beta-3}]\text{ etc.}=n
\]
taking [in the first, third, etc., product] the upper or lower sign according as $\frac{n-1}\beta$ is even or odd, in the former case we must have
\[
\cos(f^{\prime}+f^{(\beta-1)})=\cos(f^{\prime\prime}+f^{(\beta-2)})=\cos(f^{\prime\prime\prime}+f^{(\beta-3)})\text{ etc.}=1
\]
in the latter
\[
-\cos(f^{\prime}+f^{(\beta-1)})=\cos(f^{\prime\prime}+f^{(\beta-2)})=-\cos(f^{\prime\prime\prime}+f^{(\beta-3)})\text{ etc.}=1
\]
and in both cases
\[
\sin(f^{\prime}+f^{(\beta-1)})=\sin(f^{\prime\prime}+f^{(\beta-2)})=\sin(f^{\prime\prime\prime}+f^{(\beta-3)})\text{ etc.}=0
\]
We may therefore put, in the former case,
\[
f^{(\beta-1)}=-f^{\prime},\quad f^{(\beta-2)}=-f^{\prime\prime},\quad f^{(\beta-3)}=-f^{\prime\prime\prime}\quad\text{etc.}
\]
in the latter
\[
f^{(\beta-1)}=180^{0}-f^{\prime},\quad f^{(\beta-2)}=-f^{\prime\prime},\quad f^{(\beta-3)}=180^{0}-f^{\prime\prime\prime}\quad\text{etc.}
\]
From this it follows that, in the former case,
\[
\begin{aligned}
b^{(\beta-2)}&=b^{\prime},&b^{(\beta-3)}&=b^{\prime\prime},&b^{(\beta-4)}&=b^{\prime\prime\prime}\quad\text{etc.}\\
A^{(\beta-2)}&=A^{\prime},&A^{(\beta-3)}&=A^{\prime\prime},&A^{(\beta-4)}&=A^{\prime\prime\prime}\quad\text{etc.}
\end{aligned}
\]
\Needspace{21\baselineskip}
and in the latter
\SourceLeaf{269}
\[
\begin{aligned}
b^{(\beta-2)}&=b^{\prime}-180^{0},&b^{(\beta-3)}&=b^{\prime\prime}+180^{0},&b^{(\beta-4)}&=b^{\prime\prime\prime}-180^{0}\quad\text{etc.}\\
A^{(\beta-2)}&=-A^{\prime},&A^{(\beta-3)}&=-A^{\prime\prime},&A^{(\beta-4)}&=-A^{\prime\prime\prime}\quad\text{etc.}
\end{aligned}
\]
so that the number of functions $A^{\prime},A^{\prime\prime},A^{\prime\prime\prime}$, etc., is reduced by half. It further follows that, in the former case,
\begingroup\postdisplaypenalty=10000
\[
f^{\prime}=\frac1\beta(2b^{\prime}+2b^{\prime\prime}+\text{etc.}+2b^{(\frac12\beta-1)})
\]
\endgroup
\begingroup\postdisplaypenalty=10000
\[
\begin{aligned}
\left(\frac{n-1}\beta,1\right)&=-\frac1\beta+\frac{\surd n}\beta\{2\cos f^{\prime}+2\cos(2f^{\prime}-b^{\prime})\\
&\qquad+2\cos(3f^{\prime}-b^{\prime}-b^{\prime\prime})+\text{etc.}\\
&\qquad+2\cos((\tfrac12\beta-1)f^{\prime}-b^{\prime}-b^{\prime\prime}-\text{etc.}-b^{(\frac18\beta-2)})\\
&\qquad+\cos(\tfrac12\beta f^{\prime}-b^{\prime}-b^{\prime\prime}-\text{etc.}-b^{(\frac12\beta-1)})\}
\end{aligned}
\]
\endgroup
(where the last term is evidently $=\cos0=1$) or
\begingroup\postdisplaypenalty=10000
\[
f^{\prime}=\frac1\beta(2b^{\prime}+2b^{\prime\prime}+\text{etc.}+2b^{(\frac12(\beta-3))}+b^{(\frac12(\beta-1))})
\]
\endgroup
\[
\begin{aligned}
\left(\frac{n-1}\beta,1\right)&=-\frac1\beta+\frac{\surd n}\beta\{2\cos f^{\prime}+2\cos(2f^{\prime}-b^{\prime})\\
&\qquad+2\cos(3f^{\prime}-b^{\prime}-b^{\prime\prime})+\text{etc.}\\
&\qquad+2\cos(\tfrac12(\beta-1)f^{\prime}-b^{\prime}-b^{\prime\prime}-\text{etc.}-b^{(\frac12(\beta-3))})\}
\end{aligned}
\]
according as $\beta$ is even or odd; and in the latter case,

\begingroup\postdisplaypenalty=10000
\[
f^{\prime}=\frac1\beta(2b^{\prime}+2b^{\prime\prime}+\text{etc.}+2b^{(\frac12\beta-1)})
\]
\endgroup
\[
\begin{aligned}
\left(\frac{n-1}\beta,1\right)&=-\frac1\beta+\frac{\surd n}\beta\{2\cos(2f^{\prime}-b^{\prime})+2\cos(4f^{\prime}-b^{\prime}-b^{\prime\prime}-b^{\prime\prime\prime})+\text{etc.}\\
&\qquad+2\cos((\tfrac12\beta-2)f^{\prime}-b^{\prime}-b^{\prime\prime}-\text{etc.}-b^{(\frac12\beta-3)})\\
&\qquad+\cos(\tfrac12\beta f^{\prime}-b^{\prime}-b^{\prime\prime}-\text{etc.}-b^{(\frac12\beta-1)})\}\\
&\quad+i\frac{\surd n}\beta\{2\sin f^{\prime}+2\sin(3f^{\prime}-b^{\prime}-b^{\prime\prime})+\text{etc.}\\
&\qquad+2\sin((\tfrac12\beta-1)f^{\prime}-b^{\prime}-b^{\prime\prime}-\text{etc.}-b^{(\frac12\beta-2)})\}
\end{aligned}
\]
\Needspace{32\baselineskip}
or
\[
f^{\prime}=\frac1\beta(2b^{\prime}+2b^{\prime\prime}+\text{etc.}+2b^{(\frac12\beta-1)}+180^{0})
\]
\[
\begin{aligned}
\left(\frac{n-1}\beta,1\right)&=-\frac1\beta+\frac{\surd n}\beta\{2\cos(2f^{\prime}-b^{\prime})+2\cos(4f^{\prime}-b^{\prime}-b^{\prime\prime}-b^{\prime\prime\prime})+\text{etc.}\\
&\qquad+2\cos((\tfrac12\beta-1)f^{\prime}-b^{\prime}-b^{\prime\prime}-\text{etc.}-b^{(\frac12\beta-2)})\}\\
&\quad+i\frac{\surd n}\beta\{2\sin f^{\prime}+2\sin(3f^{\prime}-b^{\prime}-b^{\prime\prime})+\text{etc.}\\
&\qquad+2\sin((\tfrac12\beta-2)f^{\prime}-b^{\prime}-b^{\prime\prime}-\text{etc.}-b^{(\frac12\beta-3)})\\
&\qquad+\sin(\tfrac12\beta f^{\prime}-b^{\prime}-b^{\prime\prime}-\text{etc.}-b^{(\frac12\beta-1)})\}
\end{aligned}
\]
according as $\frac12\beta$ is even or odd. What we noted above also holds for the remaining periods of $\frac{n-1}\beta$ terms. In general, therefore, we conclude that determining these periods requires the division of the whole circle into $\beta$ parts, on which the
\SourceLeaf{270}
construction of the angles $b^{\prime},b^{\prime\prime},b^{\prime\prime\prime}$, etc., depends rationally; then the division of the angle $b^{\prime}+b^{\prime\prime}+b^{\prime\prime\prime}+\text{etc.}$ into $\beta$ parts; and finally the square root $\surd n$. If we set $\beta=\frac12(n-1)$ at once, those periods evidently coincide with twice the cosines of the angles $\frac{360^{0}}n$, $2\frac{360^{0}}n$, $3\frac{360^{0}}n$, etc., up to $\frac12(n-1)\frac{360^{0}}n$, so that dividing the circle into $n$ parts depends on dividing the whole circle into $\frac12(n-1)$ parts, dividing an angle that can be constructed after that division into $\frac12(n-1)$ parts, and the radical quantity $\surd n$. If we intend to proceed as far as the sines of the angles $\frac{360^{0}}n$, etc., one further operation will be needed.

\clearpage
\hypertarget{native-270-pure17}{}\label{native-270-pure17}
\Article{17}
For a clearer illustration, let us return to the example of Article~13, where we found
\[
\begin{aligned}
A^{\prime}=A^{\prime\prime\prime}&=2+4R+R^3+2R^4=2R-2R^2-R^3\\
A^{\prime\prime}&=2+R+4R^2+2R^3=-R+2R^2-2R^4
\end{aligned}
\]
Taking $R$ to have the value $\cos72^{0}+i\sin72^{0}$, we obtain
\[
\begin{aligned}
A^{\prime}=A^{\prime\prime\prime}&=2\cos72^{0}-3\cos144^{0}+i(2\sin72^{0}-\sin144^{0})\\
A^{\prime\prime}&=-3\cos72^{0}+2\cos144^{0}+i(\sin72^{0}+2\sin144^{0})
\end{aligned}
\]
The angles $b^{\prime},b^{\prime\prime}$ will therefore be determined by the equations
\[
\begin{aligned}
1)\qquad\sin b^{\prime}&=\frac{2\sin72^{0}-\sin144^{0}}{\surd11}\\
2)\qquad\cos b^{\prime}&=\frac{2\cos72^{0}-3\cos144^{0}}{\surd11}\\
3)\qquad\operatorname{tang}b^{\prime}&=\frac{2\sin72^{0}-\sin144^{0}}{2\cos72^{0}-3\cos144^{0}}\\
4)\qquad\sin b^{\prime\prime}&=\frac{\sin72^{0}+2\sin144^{0}}{\surd11}\\
5)\qquad\cos b^{\prime\prime}&=\frac{-3\cos72^{0}+2\cos144^{0}}{\surd11}\\
6)\qquad\operatorname{tang}b^{\prime\prime}&=\frac{\sin72^{0}+2\sin144^{0}}{-3\cos72^{0}+2\cos144^{0}}
\end{aligned}
\]
Any one of the equations $1,2,3$ suffices to determine the angle $b^{\prime}$, provided the quadrant in which it is to be taken is known; this must be decided from the signs of the quantities $2\sin72^{0}-\sin144^{0}$, $2\cos72^{0}-3\cos144^{0}$. The same holds for the angle $b^{\prime\prime}$. In our case $b^{\prime}$ is to be taken between $0$ and $90^{0}$, and $b^{\prime\prime}$ between $90^{0}$ and $180^{0}$. If the numerator and denominator of equation $3$ are multiplied by $-3\cos72^{0}+2\cos144^{0}$, it becomes
\SourceLeaf{271}
\[
\operatorname{tang}b^{\prime}=\frac2{31}\{-\sin72^{0}+13\sin144^{0}\}
\]
Similarly, from equation $6$, on multiplying the numerator and denominator by $2\cos72^{0}-3\cos144^{0}$, we obtain
\[
\operatorname{tang}b^{\prime\prime}=\frac2{31}\{-13\sin72^{0}-\sin144^{0}\}
\]
Numerically, this gives
\[
\begin{aligned}
\operatorname{tang}b^{\prime}&=+0{,}4316226944,\quad\log\operatorname{tang}b^{\prime}=9{,}6351042715\\
&\hspace{1em}b^{\prime}=23^{0}20^{\prime}46^{\prime\prime}04603\\
\operatorname{tang}b^{\prime\prime}&=-0{,}8355819332,\quad\log\operatorname{tang}b^{\prime\prime}=9{,}9219890411\mathrm n\\
&\hspace{1em}b^{\prime\prime}=140^{0}7^{\prime}6^{\prime\prime}52441
\end{aligned}
\]
from which we derive
\[
5f^{\prime}=186^{0}48^{\prime}38^{\prime\prime}61647,\qquad f^{\prime}=37^{0}21^{\prime}43^{\prime\prime}723294
\]

.We therefore have
\[
\begin{aligned}
(2,1)&=-\frac15+\frac{\surd11}5\{2\cos37^{0}21^{\prime}43^{\prime\prime}723294+2\cos51^{0}22^{\prime}41^{\prime\prime}400558\}\\
(2,2)&=-\frac15+\frac{\surd11}5\{2\cos325^{0}21^{\prime}43^{\prime\prime}723294+2\cos267^{0}22^{\prime}41^{\prime\prime}400558\}\\
(2,4)&=-\frac15+\frac{\surd11}5\{2\cos253^{0}21^{\prime}43^{\prime\prime}723294+2\cos123^{0}22^{\prime}41^{\prime\prime}400558\}\\
(2,8)&=-\frac15+\frac{\surd11}5\{2\cos181^{0}21^{\prime}43^{\prime\prime}723294+2\cos339^{0}22^{\prime}41^{\prime\prime}400558\}\\
(2,5)&=-\frac15+\frac{\surd11}5\{2\cos109^{0}21^{\prime}43^{\prime\prime}723294+2\cos195^{0}22^{\prime}41^{\prime\prime}400558\}
\end{aligned}
\]
from which we find
\[
\begin{array}{rclcl}
(2,1)&=&+1{,}6825070652&=&2\cos\frac{360^{0}}{11}\\[3pt]
(2,2)&=&+0{,}8308299&=&2\cos\frac{720^{0}}{11}\\[3pt]
(2,4)&=&&=&2\cos\frac{1440^{0}}{11}\\[3pt]
(2,8)&=&&=&2\cos\frac{2880^{0}}{11}\\[3pt]
(2,5)&=&&=&2\cos\frac{1800^{0}}{11}
\end{array}
\]

\Article{18}
The equation $x^{17}-1=0$, which we already treated by a different method in the \emph{Disquis. Arithm.}, will provide another example. We shall therefore set $n=17$, $\beta=8$, $g=3$; the following indices then correspond to the numbers:
\SourceLeaf{272}
\[
\begin{array}{r*{16}{@{\;}r}}
\text{numbers}&1\pdot&2\pdot&3\pdot&4\pdot&5\pdot&6\pdot&7\pdot&8\pdot&9\pdot&10\pdot&11\pdot&12\pdot&13\pdot&14\pdot&15\pdot&16\\
\text{indices}&0\pdot&14\pdot&1\pdot&12\pdot&5\pdot&15\pdot&11\pdot&10\pdot&2\pdot&3\pdot&7\pdot&13\pdot&4\pdot&9\pdot&6\pdot&8
\end{array}
\]
From this we find
\[
\begin{aligned}
A^{\prime}=A^{\prime\prime\prime\prime\prime\prime}&=2R+2R^2+3R^4+4R^5+2R^6+2R^7\\
A^{\prime\prime}=A^{\prime\prime\prime\prime\prime}&=2+3R+R^3+R^4+3R^5+4R^6+R^7\\
A^{\prime\prime\prime}=A^{\prime\prime\prime\prime}&=3+3R+2R^2+3R^3+R^5+2R^6+R^7
\end{aligned}
\]
or, since in this case $R^4+1=0$,
\[
\begin{aligned}
A^{\prime}=A^{\prime\prime\prime\prime\prime\prime}&=-3-2R-2R^3\\
A^{\prime\prime}=A^{\prime\prime\prime\prime\prime}&=1-4R^2\\
A^{\prime\prime\prime}=A^{\prime\prime\prime\prime}&=3+2R+2R^3
\end{aligned}
\]
Putting $R=\cos45^{0}+i\sin45^{0}$, we therefore have
\[
\begin{aligned}
A^{\prime}=A^{\prime\prime\prime\prime\prime\prime}&=-3-2i\surd2,\\
A^{\prime\prime}=A^{\prime\prime\prime\prime\prime}&=1-4i,\\
A^{\prime\prime\prime}=A^{\prime\prime\prime\prime}&=3+2i\surd2
\end{aligned}
\]

Thus $b^{\prime},b^{\prime\prime},b^{\prime\prime\prime}$ will be found from the equations
\[
\begin{aligned}
\sin b^{\prime}&=-\surd\tfrac8{17}&\sin b^{\prime\prime}&=-\surd\tfrac{16}{17}&\sin b^{\prime\prime\prime}&=+\surd\tfrac8{17}\\
\cos b^{\prime}&=-\surd\tfrac9{17}&\cos b^{\prime\prime}&=+\surd\tfrac1{17}&\cos b^{\prime\prime\prime}&=+\surd\tfrac9{17}\\
\operatorname{tang}b^{\prime}&=+\surd\tfrac89&\operatorname{tang}b^{\prime\prime}&=-4&\operatorname{tang}b^{\prime\prime\prime}&=+\surd\tfrac89
\end{aligned}
\]
from which we deduce
\[
b^{\prime}=223^{0}18^{\prime}49^{\prime\prime},\quad b^{\prime\prime}=284^{0}2^{\prime}10,\quad b^{\prime\prime\prime}=43^{0}18^{\prime}49^{\prime\prime}=b^{\prime}-180^{0}
\]
\[
4f^{\prime}=550^{0}39^{\prime}48^{\prime\prime},\qquad f^{\prime}=137^{0}39^{\prime}57^{\prime\prime}
\]
\[
\!\begin{aligned}
(2,1)&=\mkern-2mu-\frac18+\frac{\surd17}8\{2\cos137^{0}39^{\prime}57^{\prime\prime}+2\cos52^{0}1^{\prime}5^{\prime\prime}+2\cos265^{0}38^{\prime}52^{\prime\prime}+1\}\\
(2,4)&=\mkern-2mu-\frac18+\frac{\surd17}8\{2\cos92^{0}39^{\prime}57^{\prime\prime}+2\cos322^{0}1^{\prime}5^{\prime\prime}+2\cos130^{0}38^{\prime}52^{\prime\prime}-1\}\\
(2,9)&=\mkern-2mu-\frac18+\frac{\surd17}8\{2\cos47^{0}39^{\prime}57^{\prime\prime}+2\cos232^{0}1^{\prime}5^{\prime\prime}+2\cos355^{0}38^{\prime}52^{\prime\prime}+1\}\\
(2,10)&=\mkern-2mu-\frac18+\frac{\surd17}8\{2\cos2^{0}39^{\prime}57^{\prime\prime}+2\cos142^{0}1^{\prime}5^{\prime\prime}+2\cos220^{0}38^{\prime}52^{\prime\prime}-1\}\\
(2,13)&=\mkern-2mu-\frac18+\frac{\surd17}8\{2\cos317^{0}39^{\prime}57^{\prime\prime}+2\cos52^{0}1^{\prime}5^{\prime\prime}+2\cos85^{0}38^{\prime}52^{\prime\prime}+1\}\\
(2,5)&=\mkern-2mu-\frac18+\frac{\surd17}8\{2\cos272^{0}39^{\prime}57^{\prime\prime}+2\cos322^{0}1^{\prime}5^{\prime\prime}+2\cos310^{0}38^{\prime}52^{\prime\prime}-1\}\\
(2,15)&=\mkern-2mu-\frac18+\frac{\surd17}8\{2\cos227^{0}39^{\prime}57^{\prime\prime}+2\cos232^{0}1^{\prime}5^{\prime\prime}+2\cos175^{0}38^{\prime}52^{\prime\prime}+1\}\\
(2,11)&=\mkern-2mu-\frac18+\frac{\surd17}8\{2\cos182^{0}39^{\prime}57^{\prime\prime}+2\cos142^{0}1^{\prime}5^{\prime\prime}+2\cos40^{0}38^{\prime}52^{\prime\prime}-1\}
\end{aligned}
\]

\SourceLeaf{273}
\[
\begin{array}{rclcl}
\frac12(2,1)&=&+0{,}092268&=&\cos\frac4{17}360^{0}\\[3pt]
\frac12(2,3)&=&&=&\cos\frac5{17}360^{0}\\[3pt]
\frac12(2,9)&=&&=&\cos\frac2{17}360^{0}\\[3pt]
\frac12(2,10)&=&&=&\cos\frac6{17}360^{0}\\[3pt]
\frac12(2,13)&=&+0{,}93247&=&\cos\frac1{17}360^{0}\\[3pt]
\frac12(2,5)&=&&=&\cos\frac3{17}360^{0}\\[3pt]
\frac12(2,15)&=&&=&\cos\frac8{17}360^{0}\\[3pt]
\frac12(2,11)&=&&=&\cos\frac7{17}360^{0}
\end{array}
\]
\begin{center}*\qquad\qquad*\\*\end{center}

From these more general investigations of the functions $[r,R]$, which further clarify and extend the second theory of pure equations begun in Article~360 of the \emph{Disquiss. Ar.}, we proceed to consider certain special cases more closely, namely those in which definite values are taken for $\beta$. Several investigations, as fruitful as they are elegant, will emerge from this; some had already been treated in the \emph{Disq. Ar.} (Articles\ .\ .\ .), though by a different method, while others are to be regarded as entirely new. We reserve for another paper, to be published soon, the development of the remarkable connection between these investigations and higher arithmetic, which thereby makes very great and hitherto unexpected advances. — Moreover, throughout the following investigation we shall assume that $r$ is taken to be a \emph{proper} root of the equation $x^n-1=0$, and $R$ a proper root of the equation $R^\beta-1=0$.

\Article{19}
We begin with the value $\beta=2$, so that $R$ must take the value $-1$. Our function $[r,R]$ therefore becomes
\[
=r-r^g+r^{g^2}-r^{g^3}\dotsfour-r^{g^{n-2}}
\]
and we have
\[
[r,R]=-[r^g,R]=+[r^{g^2},R]=-[r^{g^3},R]\quad\text{etc.}
\]
and, in general, if $\lambda$ denotes any integer not divisible by $n$,
\SourceLeaf{274}
\[
\begin{aligned}
\relax[r^\lambda,R]&=+[r,R]\quad\text{if }\lambda\text{ is a quadratic residue of }n,\\
\relax[r^\lambda,R]&=-[r,R]\quad\text{if }\lambda\text{ is a quadratic nonresidue of }n.
\end{aligned}
\]
\Needspace{11\baselineskip}
Further, if the quadratic residues of $n$ among $1,2,3\dots n-1$ are denoted generically by $a$, and the nonresidues of $n$ within the same limits by $b$, it is evident that the numbers
\[
1,g^2,g^4\dotsfour g^{n-3}
\]
with their order disregarded, are congruent modulo $n$ to the numbers $a$, and similarly the numbers
\[
g,g^3,g^5\dotsfour g^{n-2}
\]
are congruent to $b$, so that $[r,R]=\Sigma r^a-\Sigma r^b$.

If, therefore, we put $\frac{360^{0}}n=\omega$ and $r=\cos k\omega+i\sin k\omega$, then $[r,R]=\Sigma\cos ak\omega-\Sigma\cos bk\omega+i\Sigma\sin ak\omega-i\Sigma\sin bk\omega$. Now, by Article~14, the square of the function $[r,R]$ will be $=+n$ or $=-n$ according as $n$ has the form $4z+1$ or $4z-1$, and hence in the former case $[r,R]=\pm\surd n$, in the latter $[r.R]=\pm i\surd n$; the sign placed before the radical quantity, however, remains ambiguous. From this we obtain the following sums:

\noindent I.\quad If $n$ has the form $4z+1$,
\[
\begin{aligned}
\Sigma\cos ak\omega-\Sigma\cos bk\omega&=\pm\surd n\\
\Sigma\sin ak\omega-\Sigma\sin bk\omega&=0
\end{aligned}
\]
\noindent II.\quad If $n$ has the form $4z-1$,
\[
\begin{aligned}
\Sigma\cos ak\omega-\Sigma\cos bk\omega&=0\\
\Sigma\sin ak\omega-\Sigma\sin bk\omega&=\pm\surd n
\end{aligned}
\]

Moreover, since the whole collection of numbers $a,b$ evidently coincides with $1,2,3\dots n-1$, we have $\Sigma r^a+\Sigma r^b=r+r^2+r^3+\text{etc.}+r^{n-1}=-1$, and therefore $\Sigma\cos ak\omega+\Sigma\cos bk\omega=-1$, $\Sigma\sin ak\omega+\Sigma\sin bk\omega=0$. These identities and the preceding sums give:

\noindent I.\quad For the former case,
\[
\begin{aligned}
\Sigma\cos ak\omega&=-\tfrac12\pm\tfrac12\surd n\\
\Sigma\cos bk\omega&=-\tfrac12\mp\tfrac12\surd n\\
\Sigma\sin ak\omega&=\Sigma\sin bk\omega=0
\end{aligned}
\]

\SourceLeaf{275}
\noindent II.\quad For the latter case,
\[
\begin{aligned}
\Sigma\cos ak\omega&=\Sigma\cos bk\omega=-\tfrac12\\
\Sigma\sin ak\omega&=\pm\tfrac12\surd n\\
\Sigma\sin bk\omega&=\mp\tfrac12\surd n
\end{aligned}
\]
\Needspace{9\baselineskip}
These sums were already obtained by a method not very different in Article~356 of the \emph{Disquiss. Arr.}; neither method can remove the ambiguity in the sign to be placed before the radical quantity. We have, however, recently overcome this shortcoming in a separate paper, where it was proved that, for the value $k=1$, the upper signs must be taken in all the formulas given.
\BookRule{.3\textwidth}

\par\bigskip
\pdfbookmark[1]{Remarks}{en-purae-bemerkungen}
\begin{center}\textsc{Remarks.}\end{center}
\begingroup\small
Only a few articles remain of the original continuation of this paper from Article~19 onward, which was devoted to special cases. They deal with the quadratic equation whose roots are the two periods of $\frac{n-1}2$ terms; the manuscript stops at the beginning of the investigation that was to determine the sign of the square root occurring in its solution. The agreement of this surviving beginning with the paper Summatio quarumdam serierum singularium shows that the author changed his plan to make the determination of the sign just mentioned the subject of a separate paper. Comparison with the citation in Article~8, where the manuscript mistakenly gave the third edition of \textsc{Lagrange}'s work instead of the second, shows that this manuscript dates from 1808. That publication of the preceding material had not been abandoned is shown by a leaf evidently inserted later at Article~19, on which a different continuation begins and which already refers to the paper Summatio, etc., for the determination of the sign. This second continuation, which also soon stops, is presented here. In preparing the edition, the text of the manuscript, which was entirely ready for printing, was faithfully retained; only in Article~16 did the formulas for the second case have to be added.
\begin{flushright}R. \textsc{Dedekind}.\end{flushright}
\endgroup
\BookRule{.34\textwidth}

\clearpage
\SourceLeaf{276}
\GaussNewcommand{\BookRunningTitle}{The Periods of Classes}
\pdfbookmark[0]{Proof of Some Theorems Concerning the Periods of Classes}{en-periodes-classes}\hypertarget{en-periodes-classes}{}\zlabel{en-periodes-classes}
\begin{center}
\Large\bfseries PROOF OF SOME THEOREMS CONCERNING\par\medskip
\large THE PERIODS OF CLASSES OF BINARY QUADRATIC FORMS.
\end{center}
\BookRule{.18\textwidth}

\pdfbookmark[1]{Theorem I}{en-periodes-theoreme-I}
\textsc{Theorem. I.}\quad\emph{The number of (properly primitive) classes of the same determinant which, when raised to the $P^{\mathrm{th}}$ power, where $P$ is either a prime number or a prime power $=p^\pi$, produce the principal class $K$, is equal either to $1$ or to a power of this same prime number $p$.}

\emph{Proof.}\quad Let $(\mathfrak Q)$ be the whole group of all the classes in question, and $n$ their number. Since the principal class $K$ is necessarily contained in $(\mathfrak Q)$, the theorem is evident if it is the only one there. But if there are others, the number of classes contained in the period of each will be a power of $p$; let one of them be $A$, and suppose that its period $(\mathfrak A)$ contains $p^\alpha$ classes, all of which will be included in $(\mathfrak Q)$. Now, if the classes of this period $(\mathfrak A)$ exhaust $(\mathfrak Q)$, we shall have $p^\alpha=n$, and the theorem will be proved; otherwise, let $B$ be any class of $(\mathfrak Q)$ not contained in $(\mathfrak A)$, and suppose its period is developed until we reach a class $bB$ which is also among the classes of $(\mathfrak A)$. This must necessarily happen, because at least the principal class is common to this period and to $(\mathfrak A)$. Now, supposing that $bB$ is the \emph{first} class in the period of $B$ common to $(\mathfrak A)$, or that $b$ is as small as possible, I claim

$1^{\circ}$.\quad That $b$ will be a power of $p$. For it is evident that, on putting $b=p^\beta h$, $bB=iA$ and $hk\equiv1\pmod{p^\pi}$ (which will be possible), we shall have $kbB=p^\beta hkB=p^\beta B=ikA$,
\SourceLeaf{277}
that is, $p^\beta B$ will also be among the classes of $(\mathfrak A)$, from which it follows that $h=1$ and $b=p^{\varbeta}$.

$2^{\circ}$.\quad That, if the classes $K,B,2B\dotsfour(b-1)B$ are denoted by $(\mathfrak B)$, all the compositions of a class of $(\mathfrak A)$ with a class of $(\mathfrak B)$ will give $p^{\alpha+\varbeta}$ different classes. For, supposing $mA+nB=m^{\prime}A+n^{\prime}B$ and $n=n^{\prime}$, we shall necessarily have $m=m^{\prime}$; if $n>n^{\prime}$, we shall have $(n-n^{\prime})B=(m^{\prime}-m)A$, which is impossible unless $n=n^{\prime}$.

$3^{\circ}$.\quad That these $p^{\alpha+\varbeta}$ different classes will be included in $(\mathfrak Q)$, which is evident.

Now, if these $p^{\alpha+\varbeta}$ classes exhaust $(\mathfrak Q)$, the theorem is proved; otherwise, we shall choose another class of $(\mathfrak Q)$ not contained among them, namely $C$; we shall continue its period until we reach a class already included among the classes composed from $(\mathfrak A)$ and $(\mathfrak B)$. By reasoning similar to the preceding\textsuperscript{'}, we shall prove that the exponent of this class must be a power of $p$, $=p^\gamma$, and that the composition of the first $p^\gamma$ classes of the period of $C$ with the $p^{\alpha+\beta}$ classes already found will give $p^{\alpha+\beta+\gamma}$ different classes, all included in $(\mathfrak Q)$. If these classes still do not exhaust $(\mathfrak Q)$, we shall treat a fourth class $D$, etc., in the same way; and it is evident that, since $(\mathfrak Q)$ consists of a finite number of classes, these operations will also come to an end, and $n$ will be equal to a power of $p$.\quad Q. E. D.

\par\bigskip
\pdfbookmark[1]{Theorem II}{en-periodes-theoreme-II}
\textsc{Theorem. II.}\quad\emph{If the number of all the classes of the principal genus is expressed by $a^\alpha b^\beta c^\gamma$, etc., where $a,b,c$ denote different prime numbers, there will be in this genus $a^\alpha,b^{\varbeta},c^\gamma$, etc., classes which, when raised respectively to the powers $a^\alpha,b^{\varbeta},c^\gamma$, etc., produce the principal class.}

\emph{Proof}\quad Let $A,A^{\prime},A^{\prime\prime}$, etc., be all the classes which, when raised to the power $a^\alpha$, produce $K$, and let $(\mathfrak A)$ be their totality; likewise $B,B^{\prime},B^{\prime\prime}$, etc., $(\mathfrak B)$, $C,C^{\prime},C^{\prime\prime}$, $(\mathfrak C)$, etc., etc. I claim that the composition of all the classes of $(\mathfrak A)$ with all the classes of $(\mathfrak B)$ with all the classes of $(\mathfrak C)$, etc., will produce classes different from one another. For if $A+B+C\dots=A^{\prime}+B^{\prime}+C^{\prime}\dots$, etc., then, on putting $A-A^{\prime}=A^{\prime\prime}$, $B-B^{\prime}=B^{\prime\prime}$, etc., we shall have
\[
A^{\prime\prime}+B^{\prime\prime}+C^{\prime\prime}\text{ etc.}=K
\]
and hence, on raising to the power $b^\beta c^\gamma$, etc., $(b^\beta c^\gamma\dots)A^{\prime\prime}=K$, from which it follows readily that
\SourceLeaf{278}
$A^{\prime\prime}=K$ and $A=A^{\prime}$, and in the same way we shall have $B=B^{\prime}$, $C=C^{\prime}$, etc. Let the totality of these classes be $=(S)$. Further, it is clear that all these classes will belong to the principal genus. Finally, there can be no class in the principal genus which is not included in $(S)$. Let\ .\ .\ .
\BookRule{.34\textwidth}

\par\bigskip
\pdfbookmark[1]{Remark}{en-periodes-bemerkung}
\begin{center}\textsc{Remark.}\end{center}
\begingroup\small
This fragment, written in 1801, relates to Disq. Arithm., Article~306, \textsc{ix}. The word \emph{dignité} is used here in a sense that is not otherwise customary.
\begin{flushright}\textsc{Stern}.\end{flushright}
\endgroup
\BookRule{.34\textwidth}

\clearpage
\SourceLeaf{279}
\GaussNewcommand{\BookRunningTitle}{The Number of Classes and Their Determinant}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{en-nexus-prior-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\pdfbookmark[0]{The Number of Classes and Their Determinant. I}{en-nexus-prior}\hypertarget{en-nexus-prior}{}\zlabel{en-nexus-prior}
\begin{center}
[I.]\par\medskip
\Large\bfseries ON THE CONNECTION BETWEEN THE NUMBER OF CLASSES INTO WHICH BINARY QUADRATIC FORMS ARE DISTRIBUTED AND THEIR DETERMINANT.\par\medskip
\normalsize FIRST PAPER\par\medskip
PRESENTED TO THE ROYAL SOCIETY 1834\ .\ .\ .\ .
\end{center}
\BookRule{.18\textwidth}

\Article{1}
Thirty-three years have now passed since we discovered the principles of the remarkable connection to which this paper is devoted, as was already announced at the end of the \emph{Arithmetical Investigations}. Other occupations, however, had long drawn us away from this inquiry, until more recently we were able to return to it and extend it through renewed efforts. Yet, since this new part of higher arithmetic exceeds the bounds of a single paper, this first paper will be devoted to forms with negative determinants; forms with positive determinants, which require an entirely distinct treatment, must remain reserved for another paper.

\Article{2}
The basis of the whole subject is a particular investigation of the number of all combinations of integer values taken by two indeterminate integers $x,y$ within a prescribed region. Evidently this problem can also be presented geometrically, by finding the number of \emph{complex numbers} whose representations fall within a prescribed figure. The nature of the figure will depend on that of the line surrounding it, and thus either on a single equation between the coordinates $x,y$ (when the boundary is a curve returning to itself) or on several such
\SourceLeaf{280}
equations (when it .consists of several curved or straight parts); it will be at our discretion whether to include in the count, or exclude from it, points corresponding to complex integers that may lie on the boundary itself.

In the analytic presentation of the problem, these conditions of restriction can always be expressed by requiring one or more given functions of the variables $x,y$, namely $P,Q,R$, etc., to take positive or nonnegative values (according as the value $0$ is excluded or admitted).

Thus, for example, if the prescribed figure is a circle with radius $=\surd A$, while its centre lies at a point corresponding to a complex integer, the analytic condition will be that $A-xx-yy$ is not negative, provided that, as we shall always suppose, we choose to retain points lying on the boundary itself. \mbox{If the figure is a triangle}, the three linear functions $ax+by+c$, $a^{\prime}x+b^{\prime}y+c^{\prime}$, $a^{\prime\prime}x+b^{\prime\prime}y+c^{\prime\prime}$ must have nonnegative values, and similarly in other cases.

\Article{3}
Generally speaking, an \emph{exact} solution of the problem must proceed by first using the nature of the conditions to confine one variable, for example $x$, within limits between which the individual integer values are then taken successively. We must find how many integer values of the other variable $y$ correspond to each of them, and then add these numbers together. In special cases there will usually be particular devices for shortening the work.

For example, if the figure is, as above, a circle with radius $=\surd A$, let $r$ be the integer immediately below $\surd A$, or $\surd A$ itself if $A$ is a square. Likewise let $r^{\prime},r^{\prime\prime},r^{\prime\prime\prime}$, etc., $r^{(r)}$ be the integers immediately below $\surd(A-1)$, $\surd(A-4)$, $\surd(A-9)$, etc., as far as $\surd(A-rr)$. The required number will then be
\[
\begin{aligned}
&=2r+1+2(2r^{\prime}+1)+2(2r^{\prime\prime}+1)+2(2r^{\prime\prime\prime}+1)+\text{etc.}\\
&=1+4r+4r^{\prime}+4r^{\prime\prime}+4r^{\prime\prime\prime}+\text{etc.}+4r^{(r)}
\end{aligned}
\]

The following method is shorter in this example. Let $q$ be the integer immediately below $\surd\tfrac12 A$ (or equal to it when it is an integer), and let $r^{(q+1)}$, $r^{(q+2)}$, $r^{(q+3)}$, etc., be the integers immediately below $\surd(A-(q+1)^2)$, $\surd(A-(q+2)^2)$, $\surd(A-(q+3)^2)$, etc., as far as $\surd(A-rr)$. The required number will then be
\[
=4qq+1+4r+8(r^{(q+1)}+r^{(q+2)}+r^{(q+3)}+\text{etc.}+r^{(r)})
\]

\SourceLeaf{281}
This formula gave the following numbers:
\[
\begin{array}{r|r||r|r||r|r}
A&&A&&A&\\\hline
100&317&1000&3149&10000&31417\\
200&633&2000&6293&20000&62845\\
300&949&3000&9425&30000&94237\\
400&1257&4000&12581&40000&125629\\
500&1581&5000&15705&50000&157093\\
600&1885&6000&18853&60000&188453\\
700&2209&7000&21993&70000&219901\\
800&2521&8000&25137&80000&251305\\
900&2821&9000&28269&90000&282697\\
1000&3149&10000&31417&100000&314197
\end{array}
\]

\Article{4}
Our purpose does not require an exact determination, but rather the search for an expression that can approach the exact number as closely as desired as the limits are extended to infinity. But first of all, since this involves something vague, the matter must be stated more exactly.

We shall therefore suppose that the functions $P,Q,R$, etc., besides the variables $x,y$, involve a constant element $k$, so that each of $P,Q,R$, etc., is a homogeneous function of the three quantities $x,y,k$. In this way the figure determined by the equations $P=0,Q=0,R=0$, etc., will depend on $k$, so that different values of $k$ correspond to similar figures similarly situated with respect to the origin of coordinates; corresponding linear dimensions will be proportional to the values of $k$, and areas to the values of $kk$. Let the number of points within the figure now be denoted by $M$, and the area by $V$. It is evident that $M$ and $V$ must increase as $k$ increases; as $k$ increases to infinity, $M$ and $V$ will approach a ratio of equality as closely as desired. Or, if you require elementary clarity, given a quantity $\lambda$, however small, a threshold can always be assigned such that, for every value of $k$ exceeding it, $\frac MV$ must certainly lie between $1-\lambda$ and $1+\lambda$. In the customary manner this may be expressed by saying that $M=V$ for an infinite value of $k$.

In our example the required condition holds on putting $k=\surd A$, and the curve becomes a circle whose area $=\pi A$, where $\pi$ denotes the half-circumference of a circle of radius $=1$. The numbers given above clearly indicate the convergence.

\SourceLeaf{282}
Moreover, if it were worth the effort, we could easily complete the proof of this theorem with the rigour of the ancients; here, however, we have preferred to omit it, hastening on to more difficult matters.

\Article{5}
In this paper the boundary will be expressed by a \emph{single} equation of the form $axx+2bxy+cyy=A$, where $a,b,c$ are integers and $bb-ac$ is a negative number, which we shall put $=-D$. Evidently the curve defining the figure will be an ellipse, and it is readily seen that the squares of the semiaxes are the roots of the equation
\[
(ac-bb)qq-(a+c)Aq+AA=0\quad\text{or}\quad
=A\left(\frac{a+c\pm\surd(4bb+(a-c)^2)}{2(ac-bb)}\right)
\]

The product of these roots is $\frac{AA}{ac-bb}=\frac{AA}D$, and hence the area of the ellipse $=\frac{\pi A}{\surd D}$. We therefore infer that the number of all combinations of integer values of $x,y$ for which $axx+2bxy+cyy$ does not exceed the value $A$, as $A$ increases, comes ever closer to $\frac{\pi A}{\surd D}$, and for infinite $A$ must be set equal to that value. Moreover, it is evident that in this respect it makes no difference whether the combination $x=0,y=0$ is counted with the others or excluded. In this way the required number (in the latter sense) is simply the sum of the numbers of representations of the individual numbers $1,2,3\ldots A$ by the binary quadratic form $axx+2bxy+cyy$; and since some of those numbers cannot be represented by this form at all, while others admit more or fewer representations, the quantity $\frac\pi{\surd D}$ is to be regarded as the mean value of the number of representations of an indeterminate positive number by any form whose determinant $=-D$.

\hypertarget{native-282-nexus6}{}\label{native-282-nexus6}
\Article{6}
Before investigating the consequences in general, we have thought it useful to work out some special cases, so that the manner of argument may be understood more easily. Let us therefore first return to the form $xx+yy$, for which the number of representations of an indeterminate number has the mean value $=\pi$. The number of actual representations of a given number is readily determined from the general principles established in the Arithmetical Investigations. Let $fA$ denote the number of representations of the number $A$; this will be $=4$ if $A=1$ or $2$ or a power of two; $=8$ if $A$ is a prime number of the form $4n+1$, or the product
\SourceLeaf{283}
of such a prime and a power of two; $=0$ if $A$ is a prime number of the form $4n+3$, or is divisible by such a prime but not by its square; finally, \emph{in general},
\[
\begin{aligned}
\text{either}\quad&=4(\alpha+1)(\beta+1)(\gamma+1)\ldots\\
\text{or}\quad&=0
\end{aligned}
\]
Here the number $A$ is put in the form $2^\mu Sa^\alpha b^\beta c^\gamma\ldots$, where $a,b,c$, etc., denote different prime numbers of the form $4n+1$, and $S$ the product of the primes of the form $4n+3$ that occur once or more among the factors of the number $A$, if there are any. The first or second value applies according as the number $S$ is a square or is not a square. It is therefore evident that $fA$ depends solely on the way in which the prime numbers $3,5,7,11,13$, etc., occur among the factors of the number $A$, so that in general we must put
\[
fA=4(3)\pdot(5)\pdot(7)\pdot(11)\pdot(13)\dotsfour
\]
\begin{samepage}
if we suppose the values of the symbols $(3),(5),(7)$, etc., to be chosen so that, with $p$ denoting a prime number, we have

\begin{description}
\item[first] $(p)=1$ if $p$ does not divide $A$
\item[second] $(p)=\alpha+1$ if $p$ has the form $4n+1$, and $p^\alpha$ is the highest power dividing $A$
\item[third] $(p)=0$ if $p$ has the form $4n+3$, and the exponent of the highest power of $p$ dividing $A$ is odd; finally,
\item[fourth] $(p)=1$ if $p$ has the form $4n+3$, and the exponent of the highest power of $p$ dividing $A$ is even.
\end{description}
\end{samepage}
Evidently the first case is included in the second and fourth.

The terms of the sequence $f1,f2,f3,f4$, etc., thus proceed very irregularly, although the more terms are taken, the more accurately the mean value $=\pi$ must emerge from them. We shall denote the sum $f1+f2+f3+\ldots+fA$ by $FA$.

\Article{7}
Let us now put, in general, $fm+f3m=f^{\prime}m$; it is easily seen that
\[
f^{\prime}A=4(5)\pdot(7)\pdot(11)\pdot(13)\ldots
\]
\SourceLeaf{284}
that is, $f^{\prime}A$ will be independent of the relation of $A$ to the divisor $3$, so that the irregularity of the sequence $f^{\prime}1,f^{\prime}2,f^{\prime}3,f^{\prime}4,f^{\prime}5,f^{\prime}6$, etc., will both begin later and be much smaller. Further, if we put
\[
f^{\prime}1+f^{\prime}2+f^{\prime}3+f^{\prime}4+\text{etc.}+f^{\prime}m=F^{\prime}m
\]
we shall have
\[
\begin{aligned}
F^{\prime}3A&=F3A+f3+f6+f9+\ldots+f9A\\
&=F3A+FA
\end{aligned}
\]
From this it follows readily that, as $A$ increases to infinity, we must put
\[
F^{\prime}3A=4\pi A
\]
or that the mean value of the terms of the sequence $f^{\prime}1,f^{\prime}2,f^{\prime}3,f^{\prime}4$, etc., is
\[
=\tfrac43\pi
\]

In the same way, on putting in general $-f^{\prime}m+f^{\prime}5m=f^{\prime\prime}m$, we obtain
\[
f^{\prime\prime}A=4(7)(11)(13)\ldots
\]
that is, the new sequence $f^{\prime\prime}1,f^{\prime\prime}2$, etc., loses the fluctuations that depend on the relation to the number $5$. On setting the sum
\[
f^{\prime\prime}1+f^{\prime\prime}2+f^{\prime\prime}3+\ldots+f^{\prime\prime}m=F^{\prime\prime}m
\]
we obtain
\[
F^{\prime\prime}5m=-F^{\prime}m+F^{\prime}5m
\]
from which it follows that, as $m$ increases to infinity, we must put
\[
F^{\prime\prime}5m=\tfrac43\pi\pdot4m
\]
or that the mean value of the terms of the sequence is $=\tfrac43\pdot\tfrac45\pi$.

If we proceed further in the same way, forming new sequences as we successively remove the factors $(7),(11),(13),(17)$, etc., these will approach constancy ever more closely, and their mean values will successively acquire the new factors $\tfrac87,\tfrac{12}{11},\tfrac{12}{13},\tfrac{16}{17},\tfrac{20}{19}$, etc. The denominators will be the prime numbers in their natural order, and the numerators will be greater or smaller by one according as those primes have the form $4n-1$ or ${}^{.}4n+1$. Hence, since, on continuing this process to infinity, the constant value
\SourceLeaf{285}
$4$ must approach the mean value ever more closely, we have
\[
4=\pi\pdot\tfrac43\pdot\tfrac45\pdot\tfrac87\pdot\tfrac{12}{11}\pdot\tfrac{12}{13}\ldots\text{ to infinity}
\]
or
\[
\pi=4\pdot\frac3{3+1}\pdot\frac5{5-1}\pdot\frac7{7+1}\pdot\frac{11}{11+1}\pdot\frac{13}{13-1}\ldots
\]
If the individual fractions are expanded into infinite series,
\[
\begin{aligned}
\frac3{3+1}&=1-\frac13+\frac19-\frac1{27}+\ldots\\
\frac5{5-1}&=1+\frac15+\frac1{25}+\frac1{125}+\ldots\\
\frac7{7+1}&=1-\frac17+\frac1{49}-\frac1{343}+\ldots\\
&\text{etc.}
\end{aligned}
\]
the product readily expands into
\[
1-\tfrac13+\tfrac15-\tfrac17+\tfrac19-\tfrac1{11}+\tfrac1{13}\dotsfour
\]
and the sum of this series is generally known to be $=\tfrac14\pi$. In fact, the illustrious \textsc{Euler} had long ago derived from this, in the reverse direction, the equality between $\tfrac14\pi$ and the infinite product $\tfrac43\pdot\tfrac45\pdot\tfrac87\ldotp\ldotp$ (\emph{Introd. in analys. inf.}, Vol. I, Chap. xv, Article~285).

\clearpage
\Article{8}
Let us consider, secondly, the form $xx+2yy$, for which the number of representations of an indeterminate number will have the mean value $=\frac\pi{\surd2}$. If $fA$ denotes the number of representations of a given number $A$ by this form, this will be $=2$ for $A=1$ or $A=2$, or whenever $A$ is a power of two; further, $fA=4$ whenever $A$ is one of the primes of which $-2$ is a quadratic residue, that is, those of the forms $8k+1,8k+3$, for example $A=3,11,17,19,41,43$, etc.; finally, $fA=0$ whenever $A$ is a prime of which $-2$ is a quadratic nonresidue, for example one of the sequence $5,7,13,23,29,31$, etc., that is, of either the form $8k+5$ or the form $8k+7$. In general, however, we must put
\[
\begin{aligned}
\text{either}\quad fA&=2(\alpha+1)(\beta+1)(\gamma+1)\ldots\\
\text{or}\quad fA&=0
\end{aligned}
\]
Here the number $A$ is put in the form $2^\mu Sa^\alpha b^\beta c^\gamma\ldots$, where $a,b,c$, etc., denote different prime numbers of the forms $8k+1,8k+3$, while $S$ is the product of the
\SourceLeaf{286}
remaining numbers (of the forms $8k+5,8k+7$), if any occur among the factors of the number $A$. The first or second value applies according as $S$ is a square or is not a square. From this, by reasoning entirely similar to that in the preceding article, we shall pass from the sequence $f1,f2,f3,f4,f5$, etc., namely $2,2,4,2,0,2$, etc., successively to others that remain \emph{constant} for increasingly long stretches. Their \emph{mean} values will be, successively, $\frac\pi{\surd2}$, $\frac\pi{\surd2}\pdot\frac23$, $\frac\pi{\surd2}\pdot\frac23\pdot\frac65$, $\frac\pi{\surd2}\pdot\frac23\pdot\frac65\pdot\frac87$, etc.; we shall proceed in such a way as to arrive at the equation
\[
2=\frac\pi{\surd2}\pdot\frac23\pdot\frac65\pdot\frac87\pdot\frac{10}{11}\pdot\frac{14}{13}\pdot\frac{16}{17}\pdot\frac{18}{19}\ldots
\]
where the denominators form the natural sequence of prime numbers, while the numerators are smaller by one whenever the denominators have the form $8k+1$ or $8k+3$, and larger by one whenever the denominators have the form $8k+5$ or $8k+7$.
\BookRule{.30\textwidth}

\clearpage
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{en-nexus-second-prior-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\pdfbookmark[0]{The Number of Classes and Their Determinant. II}{en-nexus-second-prior}\hypertarget{en-nexus-second-prior}{}\zlabel{en-nexus-second-prior}
\begin{center}
[II.]\par\medskip
\Large\bfseries ON THE CONNECTION BETWEEN THE NUMBER OF CLASSES INTO WHICH BINARY QUADRATIC FORMS ARE DISTRIBUTED AND THEIR DETERMINANT.\par\medskip
\normalsize FIRST PAPER\par\medskip
PRESENTED TO THE ROYAL SOCIETY 1837\ .\ .\ .
\end{center}
\BookRule{.18\textwidth}

\Article{1}
Thirty-six years have passed since the principles of the remarkable connection to be treated in this paper were discovered, as was already announced at the end of the \emph{Arithmetical Investigations}. Other occupations, however, had long drawn attention away from this inquiry, until more recently it became possible to return to it and extend it through renewed efforts. Yet, since this new part of higher arithmetic exceeds the bounds of a single paper, this first paper will be devoted to forms with negative determinants; forms with positive determinants, which require an entirely distinct treatment, will remain reserved for another paper.

\SourceLeaf{287}
\Article{2}
For our purpose we shall need a theorem which is itself arithmetical, but whose nature can be presented more conveniently and clearly through considerations expressed in geometrical form.

Given a figure in an unbounded plane, enclosed by any line, its area can be determined approximately by dividing the plane into squares and counting both those lying wholly inside the figure and those cut by its boundary. Evidently, the resulting area will be smaller or larger than the true area according as the latter squares are omitted or added to the former. If, however, we choose, by any rule, to exclude some and include others of the latter squares lying on the boundary, the error may be positive or negative, but must be smaller than the total area of all the boundary squares. The smaller the squares are taken, the more accurately the area will be determined in this way. We may carry such an approximation indefinitely further, or take the squares so small that the error becomes smaller than any given quantity. Although this may already seem evident in itself, we shall nevertheless not refuse to support it with a rigorous proof.

\Needspace{6\baselineskip}
Two squares can have one common vertex, two, or none; in the first and second cases they will be called adjacent, and in the third disjoint. Evidently, at most four squares can all be adjacent to one another, and thus among any five distinct squares at least two must be disjoint. Now the distance between two points lying in disjoint squares cannot be smaller than the side of the squares, which we shall denote by $a$. Hence, if a point starts anywhere in one square, then passes through a second, third and fourth, and finally reaches a fifth, the length of its path certainly cannot be smaller than $a$. By the same reasoning, if the line continues through further squares, the part between the fifth and ninth, and likewise between the ninth and thirteenth, etc., cannot be smaller than $a$. We therefore readily conclude that any line returning to itself which has touched $n$ distinct squares in all certainly cannot be shorter than $\frac{(n-4)a}4$. Conversely, a closed line whose length is $=l$ certainly cannot have touched more than $4+\frac{4l}a$ distinct squares. Since their area $=4aa+4al$ can become smaller than any given quantity as $a$ decreases indefinitely, the same holds all the more for the error in the determination of area discussed above.

\SourceLeaf{288}
\Article{3}
The rule for including or excluding squares lying on the boundary of the figure could be chosen in many different ways. The simplest, however, seems to be to consider only the position of the centre of each square, so that squares whose centres lie inside the figure are included, those whose centres lie outside it are excluded, and it is left to our choice whether centres that happen to lie on the boundary itself are counted with the interior or the exterior. Instead of the centres, we could also take any other points situated in the same relative position in each square.

Thus the matter comes down to imagining equally spaced points distributed along equally spaced straight lines in the plane so as to form squares. By the theorem of the preceding article, we can then assert that the number of points contained in the figure, multiplied by the square of the distance between two nearest points, becomes as nearly equal to the area of the figure as desired, provided that distance is taken sufficiently small; or, in the customary manner of speaking, that this product gives the area if the distance is infinitely small.

\Article{4}
The curve expressed by the following equation between the rectangular coordinates $p,q$,
\[
app+2bpq+cqq=1
\]
is a conic section, and specifically an ellipse if $a,c$ and $ac-bb$ are positive quantities. The area enclosed by this ellipse is found to be $\pdot=\frac\pi{\surd(ac-bb)}$. \mbox{The value of $app+2bpq+cqq$} is everywhere greater than $1$ outside the ellipse, less than $1$ inside it, and nowhere negative.

Suppose a .system of points distributed in the plane containing the ellipse so as to form squares whose sides $=\lambda$ are parallel to the coordinate axes. It makes no difference whether the origin of the coordinates, or centre of the ellipse, coincides with one of these points. Let the number of points inside the ellipse, including any on its boundary, be $=m$. By the theorem of the preceding article, $\frac\pi{\surd(ac-bb)}$ will then be the limit of $m\lambda\lambda$, which approaches it as closely as desired as $\lambda$ decreases indefinitely.

If we suppose that the origin of the coordinates coincides with a point of the system, then, on putting $p=\lambda x,q=\lambda y$, evidently $x$ and $y$ will be integers for each point of the system; conversely, every combination of integer values of
\SourceLeaf{289}
$x,y$ will correspond to a point of the system. Thus the number $m$ is simply the number of all combinations of integer values of $x,y$ for which $F$ is no greater than $M$, if, for brevity, we denote the function, or quadratic form, $axx+2bxy+cyy$ by $F$, and the quantity $\frac1{\lambda\lambda}$ by $M$. The determinant of this form is $bb-ac$, for which we shall write $-D$. Our theorem can now be stated as follows.

\textsc{Theorem I.}\quad\emph{The number $m$ of all combinations of integer values of the indeterminates $x,y$ for which the value of a form with negative determinant $-D$ does not exceed the bound $M$ becomes $=\frac{\pi M}{\surd D}$, approximately, indeed, but with the approximation improving indefinitely as $M$ increases indefinitely. It scarcely needs to be mentioned that indefinite approximation here, and likewise in what follows, is not to be understood as saying that the difference between $\frac{\pi M}{\surd D}$ and $m$ itself decreases indefinitely. Rather, the ratio between these quantities will approach equality indefinitely; that is, $\frac{\pi M}{m\surd D}-1$ will decrease indefinitely.}

\Article{5}
To carry out the count, we may proceed by computing, for each integer value of $x$ between the bounds $-\surd\frac{cM}D$ and $+\surd\frac{cM}D$, the two values of $y$ satisfying $F=M$; the number of integers lying between them is then obtained directly. Since this number is the same for opposite values of $x$, almost half the work is saved. The count can also be carried out by counting the values of $x$ corresponding to each value of $y$ between the bounds $-\surd\frac{aM}D$ and $+\surd\frac{aM}D$. A suitable combination of the two methods can reduce the work further, but we do not pursue this here at greater length; it will suffice to add a few observations on the simplest case.

\Needspace{12\baselineskip}
Let the form be $F=xx+yy$, so that the curve is a circle, and let $r,r^{\prime},r^{\prime\prime},r^{\prime\prime\prime}\ldots r^{(r)}$ denote the integers immediately below
\[
\surd M,\quad\surd(M-1),\quad\surd(M-4),\quad\surd(M-9)\ldots\surd(M-rr)
\]
or these quantities themselves, if any of them are integers. The required number will then be
\[
\begin{aligned}
m&=2r+1+2(2r^{\prime}+1)+2(2r^{\prime\prime}+1)+2(2r^{\prime\prime\prime}+1)+\text{etc.}+2(2r^{(r)}+1)\\
&=1+4r+4r^{\prime}+4r^{\prime\prime}+4r^{\prime\prime\prime}+\text{etc.}+4r^{(r)}
\end{aligned}
\]

We obtain the same result more quickly, however, by denoting by $q$ the integer immediately
\SourceLeaf{290}
below $\surd\tfrac12 M$ (or this quantity itself, if it is an integer), with the aid of the formula
\[
m=4qq+1+4r+8(r^{(q+1)}+r^{(q+2)}+r^{(q+3)}+\text{etc.}+r^{(r)})
\]
The following numbers were obtained in this way.
\[
\begin{array}{r|r||r|r||r|r}
M&m&M&m&M&m\\\hline
100&317&1000&3149&10000&31417\\
200&633&2000&6293&20000&62845\\
300&949&3000&9425&30000&94237\\
400&1257&4000&12581&40000&125629\\
500&1581&5000&15705&50000&157093\\
600&1885&6000&18853&60000&188453\\
700&2209&7000&21993&70000&219901\\
800&2521&8000&25137&80000&251305\\
900&2821&9000&28269&90000&282697\\
1000&3149&10000&31417&100000&314197
\end{array}
\]

\Article{6}
We give the theorem of Article 4 greater generality in the following way.

\textsc{Theorem II.}\quad\emph{If we are to collect, not all combinations of integer values of $x,y$ for which $F$ does not exceed the value $M$, but only those taken at intervals, namely those for which $x$ is congruent to a given number $G$ to a given modulus $g$, and $y$ is congruent to a given number $H$ to a given modulus $h$, then the number $m^{\prime}$ of these combinations will be expressed approximately by $\frac{\pi M}{gh\surd D}$, with the approximation improving indefinitely as $M$ increases indefinitely.}

\Needspace{7\baselineskip}
Indeed, on putting $x=gx^{\prime}+G,y=hy^{\prime}+H$, it is evident that $m^{\prime}$ is the number of all combinations of integer values of $x^{\prime},y^{\prime}$ for which
\begingroup\postdisplaypenalty=10000
\[
agg(x^{\prime}+\tfrac Gg)^2+2bgh(x^{\prime}+\tfrac Gg)(y^{\prime}+\tfrac Hh)+chh(y^{\prime}+\tfrac Hh)^2
\]
does not exceed the value $M$.
\endgroup
Thus, if we suppose a system of points distributed in the plane as in Article 4, but so that the point with coordinates $p=\frac{G\lambda}g,q=\frac{H\lambda}h$, rather than the origin of the coordinates, coincides with a point of the system, then $m^{\prime}$ will express the number of points lying inside the
\SourceLeaf{291}
ellipse whose equation is
\begingroup\postdisplaypenalty=10000
\[
aggpp+2bghpq+chhqq=1
\]
with any points on the boundary itself always included.
\endgroup The area of this ellipse $=\frac\pi{gh\surd(ac-bb)}=\frac\pi{gh\surd D}$ will be the limit which the product $m^{\prime}\lambda\lambda=\frac{m^{\prime}}M$ approaches indefinitely as $\lambda$ decreases or $M$ increases indefinitely.

It is also evident that our theorem includes the case where only one of the indeterminates $x,y$ must proceed by intervals, while the value of the other is subject to no condition. Clearly, this is the same as putting either $h$ or $g$ $=1$.

\Article{7}
What has been set out so far is independent of the nature of the coefficients of the form $axx+2bxy+cyy$; from now on, however, we shall suppose these coefficients to be integers. Thus every combination of integer values of $x,y$ gives the form itself an integer value, or corresponds to a representation of some integer by this form. Hence the collection of all combinations of integer values of $x,y$ for which the form $F=axx+2bxy+cyy$ takes a value no greater than the bound $M$ is the same as the collection of all representations of integers not exceeding the bound $M$, or up to and including this bound if it is itself an integer. If, for brevity, we denote the number of distinct representations of a specified integer $n$ by the form $F$ by $F(n)$, or simply by $Fn$ when there is no risk of ambiguity, then the number previously expressed by $m$ will be $=F0+F1+F2+F3+\text{etc.}+FM$, and the first theorem takes the following form.

\textsc{Theorem III.}\quad\emph{The sum $F0+F1+F2+\text{etc.}+FM$ is expressed approximately by $\frac{\pi M}{\surd D}$, with the approximation improving indefinitely as $M$ increases indefinitely.}

\Article{8}
To the third theorem, which concerns representations of \emph{all} numbers, it is useful to add another concerning odd numbers alone. Evidently, odd numbers cannot be represented by the form $F$ if $a$ and $c$ are both even numbers; the investigation will therefore be restricted to the three remaining cases.

I. Whenever $a$ is odd and $c$ is even, an odd number is represented by giving $x$ an odd value, while the value of $y$ remains arbitrary. Theorem II,
\SourceLeaf{292}
on putting $g=2,G=1,h=1$, therefore shows that the number of all combinations of such values of $x,y$ as give the form an odd value no greater than the bound $M$ is expressed, with indefinite approximation, by $\frac{\pi M}{2\surd D}$, as $M$ increases indefinitely.

II. Whenever $a$ is even and $c$ is odd, the representation of an odd number requires $y$ to be odd. Thus, on putting $g=1,h=2,H=1$, we reach the same conclusion.

\Needspace{8\baselineskip}
III. Whenever both $a$ and $c$ are odd, either an odd value of $x$ must be combined with an even value of $y$, or an even value of $x$ with an odd value of $y$, for the formula to produce an odd value. The number of all combinations of each kind for which the value of the form does not exceed the bound $M$ is expressed, with indefinite approximation, by $\frac{\pi M}{4\surd D}$. Therefore the number of all combinations which give the form odd values not exceeding the bound $M$ is again expressed, with indefinite approximation, by $\frac{\pi M}{2\surd D}$.

Now the collection of all such combinations is simply the collection of all representations of all the numbers $1,3,5,7\ldots M$ when $M$ is an odd integer, or $1,3,5,7\dotsfour M-1$ when $M$ is even. We therefore have

\textsc{Theorem IV.}\quad\emph{The sum}
\[
F1+F3+F5+F7\ldotp\ldotp+FM\quad\text{or}\quad F1+F3+F5+F7\ldotp\ldotp+F(M-1)
\]
\emph{(according as $M$ is odd or even) is expressed, with indefinite approximation, by $\frac{\pi M}{2\surd D}$, provided that $F$ is a form in which one or both of the coefficients $a,c$ are odd.}
\BookRule{.30\textwidth}

\clearpage
\par\bigskip\pdfbookmark[0]{On the Connection. Fragment III}{en-nexus-fragment-III}\hypertarget{en-nexus-fragment-III}{}\zlabel{en-nexus-fragment-III}\centerline{[III.]}\medskip
Let $C$ be the collection of representatives of all classes of properly primitive forms for the determinant $-D$. We denote by $(n)$ the number of all representations of the number $n$ by forms in the collection $C$. Let $p$ be an odd prime. Then

\SourceLeaf{293}
\[
\begin{aligned}
&1.\quad(pn)=(n)\quad\text{if }p\text{ divides }D\\
&\left.\begin{aligned}2.\quad(pn)&=(n)+(h)\\3.\quad(pn)&=-(n)+(h)\end{aligned}\right\}
\ \text{if }p\text{ does not divide }D\\
&\hspace{7em}\left\{\begin{aligned}&\text{divides }xx+D\\&\text{does not divide }xx+D\end{aligned}\right.
\end{aligned}
\]
where $n=hp^\mu$, $\mu$ is arbitrary, and $h$ is not divisible by $p$.
\[
\begin{aligned}
\text{In case }1.\ \text{we have}\quad&(h)=(ph)=(pph)=(p^3h)\text{ etc.}\\
2.\quad&(ph)=2(h),\ (pph)=3(h),\ (p^3h)=4(h)\text{ etc.}\\
3.\quad&(ph)=0,\ (pph)=(h),\ (p^3h)=0,\ (p^4h)=(h)\text{ etc.}
\end{aligned}
\]
\begin{center}$\ast\qquad\ast$\par$\ast$\end{center}

From each properly primitive class for the determinant $=-D$, the number of these classes being $=\lambda$, choose one form, and let $L$ be the collection of these forms.

Let $fA$ denote the number of all representations of the number $A$ by forms in $L$.

Further, let $f(A;p)=f\frac A{p^\alpha}$ when $p^\alpha$ is the highest power of the prime $p$ that divides $A$; also $f(A;p,q)=f\frac A{p^\alpha q^\beta}$ when $q$ is another prime whose highest power dividing $A$ is $=q^\beta$; and similarly $f(A;p,q,r)=f\frac A{p^\alpha q^\beta r^\gamma}$ when $r$ is a third prime whose highest power dividing $A$ is $r^\gamma$, and so on.
\BookRule{.30\textwidth}

\par\bigskip\pdfbookmark[0]{On the Connection. Fragment IV}{en-nexus-fragment-IV}\hypertarget{en-nexus-fragment-IV}{}\zlabel{en-nexus-fragment-IV}\centerline{[IV.]}\medskip
Let $(n)$ denote the number of values $x$ in the collection
\[
0,1,2,3,4\dotsfour p^n-1
\]
for which $xx-D=xx-ap^\mu$ is divisible by $p^n$.
\[
\begin{array}{c@{\qquad}cc}
1)\ \mu\text{ odd, e.g. }=7.&\multicolumn2c{2)\ \mu\text{ even, e.g. }=6}\\
(1)=1&aNp&aRp\\
(2)=p&(1)=1&(1)=1\\
(3)=p&(2)=p&(2)=p\\
(4)=pp&(3)=p&(3)=p\\
(5)=pp&(4)=pp&(4)=pp
\end{array}
\]

\SourceLeaf{294}
\[
\begin{array}{c@{\qquad}c@{\qquad}c}
(6)=p^3&(5)=pp&(5)=pp\\
(7)=p^3&(6)=p^3&(6)=p^3\\
(8)=0&(7)=0&(7)=2p^3\\
(9)=0&(8)=0&(8)=2p^3\\
\text{etc.}&\text{etc.}&\text{etc.}
\end{array}
\]

\[
\begin{array}{c@{\qquad}c}
\text{Now put}&\text{Then}\\[.4em]
(1)-\dfrac{(2)}p=(1)^{\prime}&fp=(1)^{\prime}\\[.4em]
(2)-\dfrac{(3)}p=(2)^{\prime}&fpp=1+(2)^{\prime}\\[.4em]
(3)-\dfrac{(4)}p=(3)^{\prime}&fp^3=(1)^{\prime}+(3)^{\prime}\\[.4em]
(4)-\dfrac{(5)}p=(4)^{\prime}&fp^4=1+(2)^{\prime}+(4)^{\prime}\\
\text{etc.}&\text{etc.}
\end{array}
\]
Consequently, putting $\frac{p-1}p(1+\frac{fp}p+\frac{fpp}{pp}+\frac{fp^3}{p^3}+\text{etc.})=T$, we have
\[
\begin{aligned}
\frac{p+1}p T&=1+\frac{(1)^{\prime}}p+\frac{(2)^{\prime}}{pp}+\frac{(3)^{\prime}}{p^3}+\frac{(4)^{\prime}}{p^4}+\text{etc.}\\
&=1+\frac{(1)}p=1+\frac1p
\end{aligned}
\]
Thus $T=1$
\BookRule{.30\textwidth}

\par\bigskip\pdfbookmark[0]{On the Connection. Fragment V}{en-nexus-fragment-V}\hypertarget{en-nexus-fragment-V}{}\zlabel{en-nexus-fragment-V}\centerline{[V.]}\medskip
The average number of classes\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{[Compare \emph{Disquiss. Arithm.}, Article 302; the formula there differs by a constant $\delta$ from the one occurring here in the text.]}\endgroup\ near the negative determinant $-D$ is approximately
\[
=\frac{\pi\surd D}{4(1+\tfrac1{27}+\tfrac1{125}+\text{etc.})}
\]
The actual number is expressed by the following formulas, where, for brevity, $m$ stands for the average number and $M$ for the actual number; $p,q$ denote all odd primes that do not divide $D$, the former being divisors and the latter nondivisors of $\square+D$; $r$ denotes the primes\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{[odd.]}\endgroup\ that divide $D$:

\SourceLeaf{295}
\[
\begin{aligned}
\text{I.}\quad M&=m\ \text{Product of }\frac{p^3+p^2}{p^3-1}\pdot\frac{q^3-q^2}{q^3-1}\pdot\frac{r^3-r}{r^3-1}\\
\text{II.}\quad M&=\frac{\pi\surd D}4\ \text{Product of }\frac{p+1}p\pdot\frac{q-1}q\pdot\frac{rr-1}{rr}\\
\text{III. NB.}\quad M&=\frac{2\surd D}\pi\ \text{Product of }\frac p{p-1}\pdot\frac q{q+1}\\
\text{IV.}\quad M&=\surd\left\{\frac D2\pdot\text{Product of }\frac{p+1}{p-1}\pdot\frac{q-1}{q+1}\pdot\frac{rr-1}{rr}\right\}\\
\text{V.}\quad M&=\frac{2\surd D}\pi\{1\pm\tfrac13\pm\tfrac15\pm\tfrac17\pm\tfrac19\text{ etc.}\}
\end{aligned}
\]
NB. Formula III follows directly by comparing the two ways of counting the representable numbers up to a given bound.
\BookRule{.30\textwidth}

\par\bigskip\pdfbookmark[0]{On the Connection. Fragment VI}{en-nexus-fragment-VI}\hypertarget{en-nexus-fragment-VI}{}\zlabel{en-nexus-fragment-VI}\centerline{[VI.]}\medskip
\textsc{Theorem.} The number of classes, into which all properly primitive binary forms with negative determinant $-D$\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{[are divided.]}\endgroup, is equal to
\[
\frac\pi4\times\surd D\times\text{Product of }\frac{p-1}p\frac{q+1}q\times\frac{rr-1}{rr}
\]
where
\begin{description}
\item[$p$] denotes all primes\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{[odd.]}\endgroup\ for which $-D$ is a nonresidue,
\item[$q$] all primes\textsuperscript{**)} for which $-D$ is a residue,
\item[$r$] all primes\textsuperscript{**)} that divide $D$;
\end{description}
\[
=\frac{\frac\pi4\surd D\ \text{Product of }\frac{rr-1}{rr}}{1\pm\tfrac13\pm\tfrac15\text{ etc.}}
\]

in the denominator, the positive sign is put before fractions whose denominators have the form of nondivisors, and the negative sign before those whose denominators have the form of divisors of $xx+D$; fractions whose denominators are not coprime to $D$ are omitted altogether\begingroup\GaussNewcommand{\thefootnote}{***)}\footnote{[If $m$ denotes all positive integers coprime to $2D$, and we use \textsc{Legendre}'s symbol as generalized by \textsc{Jacobi}, the above rule for determining the signs must be corrected as follows: in the preceding formula the denominator is
\[
1\pm\tfrac13\pm\tfrac15\text{ etc.}=\Sigma\pm\left(\frac{-D}m\right)\frac1m
\]
where the upper or lower sign is to be taken according as the number $m$ is a product of an even or odd number of primes (equal or unequal); in contrast, in the numerator of the following formula we have
\[
1\pm\tfrac13\pm\tfrac15\ldots=\Sigma\left(\frac{-D}m\right)\frac1m
\]
]}\endgroup.

\SourceLeaf{296}
\[
\begin{aligned}
&=\frac{2\surd D(1\pm\tfrac13\pm\tfrac15\ldots)}\pi\\
&=\frac{\operatorname{cotg}\theta\pm\operatorname{cotg}3\theta\pm\operatorname{cotg}5\theta\ldots\pm\operatorname{cotg}n\theta}{N:\surd D}
\end{aligned}
\]
putting $\theta=\frac\pi N$, $N=\left\{\begin{smallmatrix}1\\4\end{smallmatrix}\right\}D$, and taking for $n$ all numbers coprime to $D$, with the sign determined as above\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{[See the note on this fragment further below.]}\endgroup.

For a positive determinant the number of classes will be\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{[In the following formula $D$ denotes the positive determinant, and
\[
1\pm\tfrac13\pm\tfrac15\ldots=\Sigma\left(\frac Dm\right)\frac1m
\]
]}\endgroup
\[
=\frac{2\surd D(1\pm\tfrac13\pm\tfrac15\ldots)}{\log .T+U\surd D}
\]
Here $T,U$ denote the smallest values of the quantities $t,u$ that satisfy the equation $tt-Duu=1$
\[
=\frac{\log\sin\tfrac12\theta\pm\log\sin\tfrac32\theta\pm\log\sin\tfrac52\theta\text{ etc.}}{\log T+U\surd D}
\]
\BookRule{.30\textwidth}

\par\bigskip\pdfbookmark[0]{On the Connection. Fragment VII}{en-nexus-fragment-VII}\hypertarget{en-nexus-fragment-VII}{}\zlabel{en-nexus-fragment-VII}\centerline{[VII.]}\medskip
For a negative determinant $-p$, which\begingroup\GaussNewcommand{\thefootnote}{***)}\footnote{[that is, when $p$ is a positive prime of the form $4n+1$.]}\endgroup\ is a prime of the form $4n+1$, the number of classes is\begingroup\GaussNewcommand{\thefootnote}{$\dagger$)}\footnote{[the number of classes is $=2(\alpha-\beta)$.]}\endgroup\ $=(\alpha-\beta)$, where $\alpha$ is the number of quadratic residues in the first quarter
\[
1\pdot2\pdot3\dotsfour\tfrac14(p-1)
\]
and $\beta$ the number of nonresidues.
\BookRule{.30\textwidth}

\clearpage
\SourceLeaf{297}
\par\bigskip\pdfbookmark[0]{On the Connection. Fragment VIII}{en-nexus-fragment-VIII}\hypertarget{en-nexus-fragment-VIII}{}\zlabel{en-nexus-fragment-VIII}\centerline{[VIII.]}\medskip
\[
b\equiv2m+a-1\pmod8
\]
where $m$ is [half] the number of classes for the determinant $-p$

\begingroup\small
\[
\begin{array}{r|r|r|r|r|r|r|r}
p&m&a&b&f&\frac{2m+a-1-b}8&\alpha&\beta\\\hline
17&2&+1&-4&-4&+1&3&2\\
41&4&+5&+4&+9&+1&3&4\\
73&2&-3&-8&+27&+1&1&6\\
89&6&+5&-8&+34&+3&9&2\\
97&2&+9&+4&+22&+1&5&6\\
113&4&-7&+8&+15&-1&9&4\\
137&4&-11&+4&+37&-1&3&8\\
193&2&-7&+12&+81&-2&11&6\\
233&6&+13&+8&+144&+2&15&2\\
241&6&+15&+4&+64&-1&13&6\\
257&8&+1&+16&+16&0&15&4\\
281&10&+5&-16&+53&+5&9&10\\
313&4&+13&-12&-25&+1&5&12\\
337&4&+9&+16&-148&0&7&12\\
353&8&+17&+8&+42&+3&15&8\\
5&.1&+1&+2&+2&0&&\\
13&1&-3&-2&+5&0&&\\
29&3&+5&+2&+12&+1&&\\
37&1&+1&-6&-6&+1&&\\
53&3&-7&-2&+23&0&&\\
61&3&+5&-6&+11&+2&&\\
101&7&+1&-10&-10&+3&&\\
109&3&-3&+10&+33&-1&&\\
149&7&-7&-10&+44&+2&&\\
157&3&-11&-6&-28&0&&\\
173&7&+13&+2&+80&+3&&\\
181&5&+9&+10&-19&+1&&\\
197&5&+1&-14&-14&+3&&\\
229&5&-15&+2&-107&-1&&\\
269&11&+13&+10&-82&+3&&\\
277&3&+9&+14&-60&0&&\\
293&9&+17&+2&+138&+4&&\\
317&5&-11&+14&+114&-2&&\\
349&7&+5&+18&-136&0&&\\
373&5&-7&+18&+104&-2&&\\
389&11&+17&-10&-115&+6&&\\
397&3&-19&-6&+63&-1&&
\end{array}
\]
\endgroup
\BookRule{.30\textwidth}

\clearpage
\SourceLeaf{298}
\par\bigskip\pdfbookmark[0]{On the Connection. Fragment IX}{en-nexus-fragment-IX}\hypertarget{en-nexus-fragment-IX}{}\zlabel{en-nexus-fragment-IX}\centerline{[IX.]}\medskip
\begin{center}\emph{Distribution of Quadratic Residues in Eighths.}\end{center}
$p$ a prime; $(r)$ the number of quadratic residues of $p$ that lie between $(r-1)\frac p8$ and $r\frac p8$.

First case; $p=8n+1$.
\[
\begin{aligned}
2t&\quad\text{number of classes for the determinant }-p;\\
2u&\quad\text{number of classes for the determinant }-2p.
\end{aligned}
\]
\[
\begin{aligned}
(1)=(8)&=\tfrac14(2n+t+u)\\
(2)=(4)=(5)=(7)&=\tfrac14(2n+t-u)\\
(3)=(6)&=\tfrac14(2n-3t+u)
\end{aligned}
\]
\[
\begin{array}{r|r|r|r|r|r|r}
p&2n&t&u&(1)&(2)&(3)\\\hline
17&4&2&2&2&1&0\\
41&10&4&2&4&3&0\\
73&18&2&8&7&3&5\\
89&22&6&4&8&6&2\\
97&24&2&10&9&4&7\\
113&28&4&4&9&7&5\\
137&34&4&6&11&8&7\\
193&48&2&10&15&10&13\\
233&58&6&4&17&15&11\\
241&60&6&10&19&14&13\\
257&64&8&8&20&16&12\\
281&70&10&4&21&19&11\\
313&78&4&18&25&16&21\\
337&84&4&12&25&19&21\\
353&88&8&12&27&21&19\\
401&100&10&6&29&26&19
\end{array}
\]

\clearpage
Second case; $p=8n+5$.
\[
\begin{aligned}
2t&\quad\text{number of classes for the determinant }-p;\\
2u&\quad\text{number of classes for the determinant }-2p.
\end{aligned}
\]
\[
\begin{aligned}
(1)=(3)=(6)=(8)&=\tfrac14(2n-t+u)\\
(2)=(7)&=\tfrac14(2n+3t-u+2)\\
(4)=(5)&=\tfrac14(2n-t-u+2)
\end{aligned}
\]
\[
\begin{array}{r|r|r|r|r|r|r}
p&2n&t&u&(1)&(2)&(4)\\\hline
5&0&1&1&0&1&0\\
13&2&1&3&1&1&0\\
29&6&3&1&1&4&1\\
37&8&1&5&3&2&1\\
53&12&3&3&3&5&2\\
61&14&3&5&4&5&2\\
101&24&7&3&5&11&4\\
109&26&3&5&7&8&5\\
149&36&7&3&8&14&7\\
157&38&3&13&12&9&6\\
173&42&7&5&10&15&8\\
181&44&5&9&12&13&8\\
197&58&5&5&12&15&10\\
229&56&5&13&16&15&10\\
269&66&11&5&15&24&13\\
277&68&3&11&19&17&14\\
293&72&9&9&18&23&14\\
317&78&5&7&20&22&17\\
349&86&7&13&23&24&17\\
373&92&5&13&25&24&19\\
389&96&11&7&23&31&20\\
397&98&3&21&29&22&19
\end{array}
\]

\SourceLeaf{299}
\clearpage
Third case; $p=8n+3$.
\[
\begin{aligned}
t&\quad\text{number of classes for the determinant }-p\\
2u&\quad\text{number of classes for the determinant }-2p.
\end{aligned}
\]
\[
\begin{aligned}
(1)=(4)=(7)&=\tfrac14(2n+t-u)\\
(2)=(5)=(8)&=\tfrac14(2n-t+u)\\
(3)&=\tfrac14(2n+t+u+2)\\
(6)&=\tfrac14(2n-t-u+2)
\end{aligned}
\]
\[
\begin{array}{r|r|r|r|r|r|r|r}
p&2n&t&u&(1)&(2)&(3)&(6)\\\hline
3&0&1&1&0&0&1&0\\
11&2&3&1&1&0&2&0\\
19&4&3&3&1&1&3&0\\
43&10&3&5&2&3&5&1\\
59&14&9&3&5&2&7&1\\
67&16&3&7&3&5&7&2\\
83&20&9&5&6&4&9&2\\
107&26&9&3&8&5&10&4\\
131&32&15&3&11&5&13&4\\
139&34&9&7&9&8&13&5\\
163&40&3&11&8&12&14&7\\
179&44&15&3&14&8&16&7\\
211&52&9&5&14&12&17&10\\
227&56&15&7&16&12&20&9\\
251&62&21&7&19&12&23&9\\
283&70&9&15&16&19&24&12\\
307&76&9&17&17&21&26&13\\
331&82&9&11&20&21&26&16\\
347&86&15&5&24&19&27&17\\
379&94&9&11&23&24&29&19
\end{array}
\]

\clearpage
Fourth case; $p=8n+7$.
\[
\begin{aligned}
t&\quad\text{number of classes for the determinant }-p;\\
2u&\quad\text{number of classes for the determinant }-2p.
\end{aligned}
\]
\[
\begin{aligned}
(1)&=\tfrac14(2n+2t-u)\\
(2)=(3)=(5)&=\tfrac14(2n+u+2)\\
(4)=(6)=(7)&=\tfrac14(2n-u+2)\\
(8)&=\tfrac14(2n-2t+u)
\end{aligned}
\]
\[
\begin{array}{r|r|r|r|r|r|r|r}
p&2n&t&u&(1)&(2)&(4)&(8)\\\hline
7&0&1&2&0&1&0&0\\
23&4&3&2&2&2&1&0\\
31&6&3&4&2&3&1&1\\
47&10&5&4&4&4&2&1\\
71&16&7&2&7&5&4&1\\
79&18&5&4&6&6&4&3\\
103&24&5&10&6&9&4&6\\
127&30&5&8&8&10&6&7\\
151&36&7&6&11&11&8&7\\
167&40&11&6&14&12&9&6\\
191&46&13&4&17&13&11&6\\
199&48&9&10&14&15&10&10\\
223&54&7&16&13&18&10&14\\
239&58&15&4&21&16&14&8\\
263&64&13&6&21&18&15&11\\
271&66&11&12&19&20&14&14\\
311&76&19&6&27&21&18&11\\
359&88&19&6&30&24&21&14\\
367&90&9&20&22&28&18&23\\
383&94&17&12&29&27&21&18
\end{array}
\]
\BookRule{.30\textwidth}

\clearpage
\SourceLeaf{300}
\par\bigskip\pdfbookmark[0]{On the Connection. Fragment X}{en-nexus-fragment-X}\hypertarget{en-nexus-fragment-X}{}\zlabel{en-nexus-fragment-X}\centerline{[X.]}\medskip
\begin{center}\emph{Distribution of Quadratic Residues in Twelfths.}\end{center}
$p$ a prime; $(r)$ the number of quadratic residues of $p$ that lie between $\frac{r-1}{12}p$ and $\frac r{12}p$.

First case; $p=24n+1$.
\[
\begin{aligned}
2t&\quad\text{number of classes for the determinant }-p\\
4u&\quad\text{number of classes for the determinant }-3p
\end{aligned}
\]
\[
\begin{aligned}
(1)=(12)&=\tfrac16(6n+3t+2u)\\
(2)=(4)=(6)=(7)=(9)=(11)&=\tfrac16(6n-3t+2u)\\
(3)=(5)=(8)=(10)&=\tfrac16(6n+3t-4u)
\end{aligned}
\]
\[
\begin{array}{r|r|r|r|r|r|r}
p&n&t&u&(1)&(2)&(3)\\\hline
73&3&2&3&5&3&2\\
97&4&2&3&6&4&3\\
193&8&2&6&11&9&5\\
241&10&6&3&14&8&11
\end{array}
\]

\Needspace{20\baselineskip}
Second case; $p=24n+13$.
\[
\begin{aligned}
2t&\quad\text{number of classes for the determinant }-p;\\
4u&\quad\text{number of classes for the determinant }-3p.
\end{aligned}
\]
\[
\begin{aligned}
(1)=(3)=(10)=(12)&=\tfrac12(2n+1+t)\\
(2)=(6)=(7)=(1.1)&=\tfrac12(2n+1-t)\\
(4)=(9)&=\tfrac12(2n+1-t+2u)\\
(5)=(8)&=\tfrac12(2n+1+t-2u)
\end{aligned}
\]
\[
\begin{array}{r|r|r|r|r|r|r|r}
p&n&t&u&(1)&(2)&(4)&(5)\\\hline
13&0&1&1&1&0&1&0\\
37&1&1&2&2&1&3&0\\
61&2&3&2&4&1&3&2\\
109&4&3&3&6&3&6&3\\
157&6&3&4&8&5&9&4\\
181&7&5&3&10&5&8&7\\
229&9&5&3&12&7&10&9
\end{array}
\]

\Needspace{20\baselineskip}
Third case; $p=24n+5$.
\[
\begin{aligned}
2t&\quad\text{number of classes for the determinant }-p;\\
2u&\quad\text{number of classes for the determinant }-3p.
\end{aligned}
\]

\SourceLeaf{301}
\[
\begin{aligned}
(1)=(2)=(6)=(7)=(11)=(12)&=n\\
(3)=(10)&=\tfrac12(2n+1+t)\\
(4)=(9)&=\tfrac12(2n-t+u)\\
(5)=(8)&=\tfrac12(2n+1-u)
\end{aligned}
\]
\[
\begin{array}{r|r|r|r|r|r|r|r}
p&n&t&u&(1)&(3)&(4)&(5)\\\hline
5&0&1&1&0&1&0&0\\
29&1&3&3&1&3&1&0\\
53&2&3&5&2&4&3&0\\
101&4&7&5&4&8&3&2\\
149&6&7&7&6&10&6&3\\
173&7&7&9&7&11&8&3\\
197&8&5&11&8&11&11&3\\
269&11&11&7&11&17&9&8
\end{array}
\]

\Needspace{20\baselineskip}
Fourth case; $p=24n+17$.
\[
\begin{aligned}
2t&\quad\text{number of classes for the determinant }-p;\\
2u&\quad\text{number of classes for the determinant }-3p.
\end{aligned}
\]
\[
\begin{aligned}
(1)=(2)=(6)=(7)=(11)=(12)&=\tfrac16(6n+3+u)\\
(3)=(10)&=\tfrac16(6n+6+3t-2u)\\
(4)=(9)&=\tfrac16(6n+3-3t+u)\\
(5)=(8)&=\tfrac16(6n+6-2u)
\end{aligned}
\]
\[
\begin{array}{r|r|r|r|r|r|r|r}
p&n&t&u&(1)&(3)&(4)&(5)\\\hline
17&0&2&3&1&1&0&0\\
41&1&4&3&2&3&0&1\\
89&3&6&3&4&6&1&3\\
113&4&4&9&6&4&4&2\\
137&5&4&9&7&5&5&3\\
233&9&6&15&12&8&9&5\\
257&10&8&9&12&12&8&8
\end{array}
\]
\BookRule{.30\textwidth}

\clearpage
\SourceLeaf{302}
\par\bigskip\pdfbookmark[0]{Remarks on On the Connection}{en-nexus-bemerkungen}\hypertarget{en-nexus-bemerkungen}{}\zlabel{en-nexus-bemerkungen}
\begin{center}
\textsc{Remarks on the Paper}\\[1em]
\textsc{On the Connection between the Number of Classes into Which Binary Quadratic Forms Are Distributed and Their Determinant.}
\end{center}
\BookRule{.16\textwidth}
\par\medskip\pdfbookmark[1]{On I and II.}{en-nexus-note-I-II}\centerline{On I and II.}\smallskip

The second formula for the number of points inside the circle (I, Article 3, and II, Article 5) follows by considering the square inscribed in the circle, whose sides are parallel to the coordinate axes; comparing the two formulas leads to the theorem
\[
r^{\prime}+r^{\prime\prime}+\ldots+r^{(q)}=qq+r^{(q+1)}+r^{(q+2)}+\ldots+r^{(r)}
\]
which is also easy to prove arithmetically. This in turn gives the correctness of the first of the following two rules, which were found on a separate sheet:

“Solutions of the equation $xx+yy\leqq A$; formula
\[
1+4\surd A+4\surd\tfrac12 A+8\Sigma(\surd(A-nn)-n)
\]
where the fractional part of each square root is dropped, and the sum is taken from $n=1$ to $n=\surd A$ ‘(should read $\surd\tfrac12 A$)’.

Another formula
\[
1+4\{A-\tfrac A3+\tfrac A5-\tfrac A7+\tfrac A9-\tfrac A{11}\ldots\}
\]
where the fractional part of each term is dropped.”

The latter formula follows from the theorem applied later (I, Article 6) concerning the number of all distinct representations of a given number by the form $xx+yy$ (compare Disqq. Arithm., Article 182, note). This theorem can easily be put in the following form: the number of distinct representations of a positive integer $m$ by the form $xx+yy$ is $=4(a-b)$, where $a,b$ denote the numbers of divisors of $m$ of the respective forms $4n+1,\ 4n+3$. By comparing
\SourceLeaf{303}
this arithmetical formula with the average number of representations obtained by geometrical considerations (in I, Article 5, or II, Article 4), one easily obtains, with full rigor, the familiar result
\[
\frac\pi4=1-\tfrac13+\tfrac15-\tfrac17+\ldots
\]
which is derived in the paper (I, Article 7) by a similar comparison, but with the help of infinite products.
\BookRule{.25\textwidth}

\clearpage
\par\medskip\pdfbookmark[1]{On III and IV.}{en-nexus-note-III-IV}\centerline{On III and IV.}\smallskip
Let $C$ be the collection of all positive, properly primitive forms of negative determinant $-D$ that are not properly equivalent. Assign to the variables of each form two values relatively prime to one another. The total number of representations of a positive integer $m$ is then $\epsilon\psi(m)$, where $\epsilon$ denotes the number of solutions of the equation $tt+Duu=1$, and $\psi(m)$ the number of roots $n$ of the congruence $nn+D\equiv0\pmod m$ for which the three numbers $m,\ 2n$ and $\frac{nn+D}m$ have no common divisor (Disqq. Arithm., art. 180). For the factor, $\epsilon$$=4$ when $D=1$, and $=2$ in every other case. Further, if $m=p^\pi p^{\prime\pi^{\prime}}p^{\prime\prime\pi^{\prime\prime}}\ldots$, where $p,p^{\prime},p^{\prime\prime}\ldots$ are distinct primes, then $\psi(m)=\psi(p^\pi)\psi(p^{\prime\pi^{\prime}})\psi(p^{\prime\prime\pi^{\prime\prime}})\ldots$; if $\mathfrak A(m)$ denotes the number of roots $n$ of the congruence $nn+D\equiv0\pmod m$, and one uses the symbol introduced by \textsc{Legendre} and generalized by \textsc{Jacobi}, then $\psi(p^\pi)=\mathfrak A(p^\pi)=1+\left(\frac{-D}p\right)$ when $p$ does not divide $2D$, but otherwise $=\mathfrak A(p^\pi-\frac1p\mathfrak A(p^{\pi+1})$; the number $\mathfrak A(p^\pi)$ is always easy to determine (Disqq. Arithm., art. 104). For what follows, however, it suffices to observe that $\mathfrak A(p^\pi)$ always becomes independent of $\pi$ once $\pi$ exceeds a certain size.

If the variables of the forms in the collection $C$ are assigned all integer values without exception (Disqq. Arithm., art. 181), the total number $(m)$ of representations of the number $m$ becomes $\epsilon f(m)$, where $f(m)=\Sigma\psi\left(\frac m{\mu\mu}\right)$ and the sum extends over all square divisors $\mu\mu$ of the number $m$. This immediately gives
\[
f(m)=f(p^\pi p^{\prime\pi^{\prime}}p^{\prime\prime\pi^{\prime\prime}}\ldots)=f(p^\pi)f(p^{\prime\pi^{\prime}})f(p^{\prime\prime\pi^{\prime\prime}})\ldots
\]
and
\[
f(p^\pi)=\psi(p^\pi)+\psi(p^{\pi-2})+\psi(p^{\pi-4})+\ldots
\]
the series being continued as long as the exponents $\pi,\ \pi-2,\ \pi-4\ldots$ do not become negative. When $p$ does not divide $2D$, this gives
\[
f(p^\pi)=1+\left(\frac{-D}p\right)+\left(\frac{-D}{pp}\right)+\ldots+\left(\frac{-D}{p^\pi}\right)
\]
and, in general, when $m$ is relatively prime to $2D$,
\[
f(m)=\Sigma\left(\frac{-D}n\right)
\]
where the sum extends over all divisors $n$ of the number $m$.

\Needspace{18\baselineskip}
\SourceLeaf{304}
These observations immediately establish the statements in the text (III, 1, 2, 3) about the number $(m)$, provided that the first is supplemented by the condition that $D$ must not be divisible by $pp$ (the determination of the number of classes was already reduced in Disqq. Arithm., art. 256, to the case in which $D$ is divisible by no square). At the same time, even without this restriction, the infinite series
\[
1+\frac{f(p)}p+\frac{f(pp)}{pp}+\frac{f(p^3)}{p^3}+\ldots
\]
is found to have the value
\[
\frac1{1-\frac1p}\quad\text{or}\quad\frac1{1-.\frac1p}\pdot\frac1{1-\left(\frac{-D}p\right)\frac1p}
\]
according as $2D$ is or is not divisible by the prime $p$.
\BookRule{.25\textwidth}

\par\medskip\pdfbookmark[1]{On V.}{en-nexus-note-V}\centerline{On V.}\smallskip
The remark appended to formula III indicates how the author arrived at the number $k$ of forms in the collection $C$. Geometrical considerations (compare I, art. 5, and II, art. 4) give the following limit for the quotient
\[
\frac{(1)+(2)+(3)+\ldots+(m)}m
\]
as $m$ grows without bound, that is, the average number of representations of an unspecified positive integer,
\[
=k\frac\pi{\surd D}
\]
A second expression for this same limit can be derived in several ways from the nature of the number $(m)=\epsilon f(m)$ of representations of the number $m$, determined above. The surviving fragments (I, arts. 7, 8; III and IV) suggest that the author's first approach was as follows.

Let $\theta(m)$ be any function of the positive integer $m$, and $p$ any prime. From $\theta(m)$ one can always derive a new function $\theta^{\prime}(m)$ whose value is independent of whether, and how often, $p$ occurs as a factor in $m$, and which, whenever $p$ does not divide $m$, agrees with $\theta(m)$. Such a function is obtained by putting $\theta^{\prime}(m)=\theta\left(\frac m{p^\pi}\right)$, where $p^\pi$ denotes the highest power dividing $m$ with base $p$; one may say that the function $\theta^{\prime}(m)$ arises from $\theta(m)$ by elimination of the prime $p$. If in this way from $f(m)$ one forms a new function $f^{\prime}(m)$ by eliminating the prime $2$, then forms $f^{\prime\prime}(m)$ from it by eliminating $3$, and so on, each successive function will have a more regular course than its predecessors. If the primes are eliminated one after another in increasing order, such a function
\SourceLeaf{305}
$\theta(m)$ will, for infinitely many values of $m$, have the value $f(1)=1$, in particular for all values of $m$ smaller than the last prime eliminated. Continuing this process indefinitely brings one ever closer to the function $f^\infty(m)$, which for all values of $m$ has the value $1$, and whose average value therefore also $=1$. If it is possible to express the average value of any function $\theta(m)$ in terms of that of its successor $\theta^{\prime}(m)$, it will also be possible to find the average value of $f(m)$ through an infinite chain of operations.

If $p$ is the prime whose elimination produces $\theta^{\prime}(m)$ from $\theta(m)$, then $\theta(m)=\theta^{\prime}(m)f(p^\pi)$, where $p^\pi$ again denotes the highest power dividing $m$ with base $p$. When $p$ does not divide $2D$, this readily gives
\[
\theta^{\prime}(m)=\theta(mp)-\left(\frac{-D}p\right)\theta(m)
\]
Writing for brevity
\[
\begin{aligned}
\Theta(m)&=\theta(1)+\theta(2)+\ldots+\theta(m)\\
\Theta^{\prime}(m)&=\theta^{\prime}(1)+\theta^{\prime}(2)+\ldots+\theta(m)
\end{aligned}
\]
one obtains
\[
\Theta^{\prime}(mp)=\Theta(mp)-\left(\frac{-D}p\right)\Theta(m)
\]
and hence, using $\omega,\omega^{\prime}$ for the respective average values of the functions $\theta(m),\theta^{\prime}(m)$,
\[
\omega=\frac{\omega^{\prime}}{1-\left(\frac{-D}p\right)\frac1p}
\]

If, however, the prime $p$ divides $2D$, the functions $\theta(m)$ and $\theta^{\prime}(m)$ no longer have so simple a relation in general; nevertheless, a similar argument readily gives $\omega=\omega^{\prime}$ in this case. The relation between $\omega$ and $\omega^{\prime}$ can also be derived in both cases as follows. Put
\[
\vartheta(m)=\Sigma\theta(\mu)
\]
where the sum extends over all numbers $\mu$ that are not divisible by $p$ and are no greater than $m$. Denote by $m^{\prime},m^{\prime\prime},m^{\prime\prime\prime}\ldots$, respectively, the greatest integers contained in $\frac mp,\frac{m^{\prime}}p,\frac{m^{\prime\prime}}p\ldots$. Then
\[
\begin{aligned}
\Theta(m)&=\vartheta(m)+\vartheta(m^{\prime})f(p)+\vartheta(m^{\prime\prime})f(pp)+\vartheta(m^{\prime\prime\prime})f(p^3)+\ldots\\
\Theta^{\prime}(m)&=\vartheta(m)+\vartheta(m^{\prime})+\vartheta(m^{\prime\prime})+\vartheta(m^{\prime\prime\prime})+\ldots
\end{aligned}
\]
and this gives
\[
\frac\omega{\omega^{\prime}}=(1-\tfrac1p)\{1+\frac{f(p)}p+\frac{f(pp)}{pp}+\frac{f(p^3)}{p^8}+\ldots\}
\]
in agreement with the result found above (compare the note on III and IV).

The average value of the function $f(m)$ is therefore equal to the infinite product
\[
\Pi\frac1{1-\left(\frac{-D}p\right)\frac1p}
\]
\SourceLeaf{306}
in which $p$ must run through all primes not dividing $2D$, and hence
\[
k=\frac{\epsilon\surd D}\pi\Pi\frac1{1-\left(\frac{-D}p\right)\frac1p}
\]

There remains, however, a concern about the rigor of this deduction, concerning the method of determining the average value of $f(m)$ by successively eliminating all primes. For it is evident that after elimination of the first $n$ primes, the resulting function $f^{(n)}(m)$ agrees in value with the function $f^\infty(m)=1$ as long as $m$ remains smaller than the last prime eliminated. Thus, by choosing $n$ large enough, this agreement can be extended up to any prescribed size of the number $m$. But this alone by no means proves that, as $n$ grows without bound, the average value of $f^{(n)}(m)$ approaches without limit the average value of $f^\infty(m)$, that is, the value $1$. How the author intended to fill this gap cannot be determined with certainty from the surviving papers. Yet the formula already given above (in the note on I),
\[
1+4\{A-\frac A3+\frac A5-\frac A7+\frac A9-\frac A{11}\ldots\}
\]
for the number of pairs of numbers whose sum of squares does not exceed $A$, suggests that the author bypassed the infinite product and directly found, for the average value of $f(m)$, the infinite series
\[
\Sigma\left(\frac{-D}n\right)\frac1n
\]
in which $n$ must run in increasing order through all positive integers relatively prime to $2D$. The simplest way of indicating this transition seems to be the following.

\clearpage
Let $\mu$ be the greatest divisor of a number $m$ among those relatively prime to $2D$, and put $\theta(m)=f(\mu)$. Then $\theta(m)$ is the function obtained by eliminating all primes dividing $2D$ from $f(m)$; according to the preceding discussion, its average value agrees with that of $f(m)$. Since $\theta(m)=\Sigma\left(\frac{-D}n\right)$, where $n$ runs through all divisors of $\mu$, that is, all divisors of $m$ relatively prime to $2D$, one obtains the formula analogous to the one above,
\[
\Theta(m)=\theta(1)+\theta(2)+\ldots+\theta(m)=\Sigma\left(\frac{-D}n\right)\frac mn
\]
where, in the sum on the right, the letter $n$ runs through all numbers relatively prime to $2D$, and only the greatest integer contained in the quotient $\frac mn$ is to be retained. Arrange the terms of this series so that the numbers $n$ follow in increasing order. The factor $\frac mn$ then continually decreases, or at least never increases, and the series terminates as soon as $n>m$. Furthermore, the fundamental theorem in the theory of quadratic residues and its generalization imply that the sum of every $\varphi(4D)$ consecutive values of the factor $\left(\frac{-D}n\right)$ vanishes. It follows that the sum of any number of consecutive values
\SourceLeaf{307}
of this factor never exceeds, in absolute value, the finite bound depending only on the determinant $D$, namely $\Delta=\varphi(2D)$. Combining these two observations, one readily finds that the sum of all terms following the term $\left(\frac{-D}n\right)\frac mn$ is smaller in absolute value than $\Delta\frac mn$, and consequently that the quotient $\Theta(m):m$, as $m$ grows without bound, has as its limit the convergent infinite series
\[
\Sigma\left(\frac{-D}n\right)\frac1n
\]
ordered in the way specified. Having thus found the common average value of the functions $\theta(m)$ and $f(m)$, one immediately obtains
\[
k=\frac{\epsilon\surd D}\pi\Sigma\left(\frac{-D}n\right)\frac1n
\]

It should also be observed that Articles 6 and 8 of paper II point to an approach to the problem that is simpler in some respects and also easy to carry out, in which only representations of odd numbers, or even only of numbers relatively prime to $2D$, are considered.
\BookRule{35mm}

\clearpage
\pdfbookmark[2]{On VI and VII.}{en-nexus-remarks-vi-vii}
\begin{center}\large On VI and VII.\end{center}

The way in which the author summed the series $\Sigma\left(\frac{-D}n\right)\frac1n$ can be seen from several particular examples found on separate sheets.

If $D\equiv3\pmod4$, the fundamental theorem in the theory of quadratic residues, together with the series
\[
\operatorname{cotang}u=\frac1u+\frac1{u-\pi}+\frac1{u+\pi}+\frac1{u-2\pi}+\frac1{u+2\pi}+\ldots
\]
gives
\[
\Sigma\left(\frac{-D}n\right)\frac1n=\Sigma\left(\frac nD\right)\frac1n=\frac\pi{2D}\Sigma\left(\frac\nu D\right)\operatorname{cotang}\frac{\nu\pi}{2D}
\]
where $\nu$ runs through all numbers relatively prime to $2D$ that are smaller than $D$. Put
\[
\surd-1=i,\quad\cos\frac{2\pi}D+i\sin\frac{2\pi}D=r
\]
and let $\mu$ denote all numbers relatively prime to $D$ that are no greater than $D$. The preceding sum can then readily be transformed into
\[
\Sigma\left(\frac{-D}n\right)\frac1n=\frac{\pi i}{4D}\left(\frac2D\right)\Sigma\left(\frac\mu D\right)\frac{r^\mu-1}{r^\mu+1}
\]
Now apply the formula valid for every root $\omega$ of the equation $\omega^D=1$,
\SourceLeaf{308}
\[
\frac{\omega-1}{\omega+1}=\Sigma(-1)^{\alpha-1}\omega^\alpha
\]
in which $\alpha$ must run through the numbers $1,2,3\ldots(D-1)$. Reversing the order of summation gives
\[
\Sigma\left(\frac{-D}n\right)\frac1n=\frac{\pi i}{4D}\left(\frac2D\right)\Sigma(-1)^{\alpha-1}\Sigma\left(\frac\mu D\right)r^{\alpha\mu}
\]
\Needspace{9\baselineskip}
The sum over $\mu$ can, as is known, be evaluated by means of the theorems proved in the paper \emph{Summatio quarundam serierum singularium}. Restricting attention to the case in which $D$ is divisible by no square, one finds in general
\begingroup\postdisplaypenalty=10000
\[
\Sigma\left(\frac\mu D\right)r^{\alpha\mu}=\left(\frac\alpha D\right)i^{\left(\frac{D-1}2\right)^2}\surd D
\]
\endgroup
where one must put $\left(\frac\alpha D\right)=0$ if $\alpha$ is not relatively prime to $D$. In the case $D\equiv3\pmod4$ one therefore obtains
\begingroup\postdisplaypenalty=10000\interlinepenalty=10000
\[
\Sigma\left(\frac{-D}n\right)\frac1n=\frac\pi{4\surd D}\left(\frac2D\right)\Sigma(-1)^\alpha\left(\frac\alpha D\right)=\frac\pi{2\surd D}\Sigma\left(\frac{\alpha^{\prime}}D\right)
\]
where $\alpha^{\prime}$ runs through all numbers relatively prime to $D$ that are smaller than $\frac12D$. Finally, since $\epsilon=2$, the number of classes becomes
\[
k=\Sigma\left(\frac{\alpha^{\prime}}D\right)
\]
\endgroup

If, on the other hand, $D\equiv1\pmod4$, the series
\[
\operatorname{cosec}u=\frac1u-\frac1{u-\pi}-\frac1{u+\pi}+\frac1{u-2\pi}+\frac1{u+2\pi}-\ldots
\]
gives in a similar way
\[
\begin{aligned}
\Sigma\left(\frac{-D}n\right)\frac1n&=\Sigma(-1)^{\frac{n-1}2}\left(\frac nD\right)\frac1n
=\frac\pi{2D}\Sigma(-1)^{\frac{\nu-1}2}\left(\frac\nu D\right)\operatorname{cosec}\frac{\nu\pi}{2D}\\
&=\frac\pi{2D}\Sigma\left(\frac\mu D\right)\frac{r^\mu}{r^{2\mu}+1}
\end{aligned}
\]
where the letters $\nu$ and $\mu$ have their earlier meanings. Excluding the evident case $D=1$, apply the formula valid for every root $\omega$ of the equation $\omega^D=1$ (except $\omega=1$),
\[
\frac\omega{\omega\omega+1}=1+\Sigma\omega^{4\alpha^{\prime\prime}}+\Sigma\omega^{D-4\alpha^{\prime\prime}}
\]
in which $\alpha^{\prime\prime}$ must run through the numbers $1,2,3\ldots\frac14(D-1)$. Again restricting $D$ to be divisible by no square, one obtains
\[
\Sigma\left(\frac{-D}n\right)\frac1n=\frac\pi{\surd D}\Sigma\left(\frac{\alpha^{\prime\prime}}D\right)
\]
and hence, since $\epsilon=2$,
\[
k=2\Sigma\left(\frac{\alpha^{\prime\prime}}D\right)
\]

\SourceLeaf{309}
The cases in which $D$ is even could be treated in a very similar way. —

\Needspace{19\baselineskip}
As for determining the number of classes for \emph{positive} determinants $D$, apart from the final formula given in the text, only a few geometrical figures survive. They depict hyperbolic sectors of finite dimensions, with inequalities beside them that confine the points whose coordinates are the variables of the quadratic forms to the interior of such a sector. These hyperbolic sectors take the place of the ellipses corresponding to quadratic forms of negative determinant. Determining their area again gives the average number of representations, provided that only representations whose variables satisfy those inequalities are admitted. On the other hand, the inequalities serve to isolate just one representation, excluding all others, from the infinitely many representations of a number $m$ that belong to one and the same root $n$ of the congruence $nn-D\equiv0\pmod{\frac m{\mu\mu}}$ and correspond to all the solutions of the equation $tt-Duu=1$ (compare Disqq. Arithm., art. 205). The total number of admitted representations of the number $m$ by the collection of all properly primitive forms that are not properly equivalent is then equal to the value of the function $f(m)$, in which only $-D$ is to be replaced by $D$. As before for negative determinants, considering its properties gives a second expression for the average number of representations; comparing this with the value previously derived by geometrical considerations then immediately determines the number of classes.
\BookRule{35mm}

\clearpage
\pdfbookmark[2]{On VIII.}{en-nexus-remarks-viii}
\begin{center}\large On VIII.\end{center}

Here $p$ denotes a positive prime of the form $4n+1$; the notation agrees with that used in the paper \emph{Theoria residuorum biquadraticorum} I, art. 23. Thus
\[
\begin{gathered}
f\equiv1\pdot2\pdot3\dotsfour\tfrac12(p-3)\pdot\tfrac12(p-1)\pmod p\\
p=aa+bb;\quad a\equiv1\pmod4;\quad b\equiv af\pmod p
\end{gathered}
\]
The numbers denoted by $\alpha,\beta$ are determined by the decomposition $p=\alpha\alpha+2\beta\beta$. The column $f$ has been added to the two tables found; some gaps in them have also been filled.

The theorem stated in the text is connected with the biquadratic character of the number $2$. For, since (compare \emph{Theoria resid. biqu.} I, art. 21)
\[
2^{\frac{p-1}4}\equiv f^{\frac12 b}\pmod p
\]
the congruence
\[
b\equiv2m+a-1\pmod8
\]
implies
\SourceLeaf{310}
\[
2^{\frac{p-1}4}\equiv f^{m+\frac{a-1}2}\pmod p
\]
and conversely the former follows from the latter. The latter congruence is easily proved as follows. Let $\mu$ be the number of quadratic residues $\alpha_1$ lying between $0$ and $\frac14p$. Then, by VII,
\[
m=2\mu-\tfrac14(p-1)
\]
and the number of quadratic residues $\alpha_2$ lying between $\frac14p$ and $\frac12p$ is $=\frac14(p-1)-\mu$. If now $p\equiv1\pmod8$, so that the number $2$ is a quadratic residue, the numbers $2\alpha_1$ and $p-2\alpha_2$, taken together, form the same collection as the numbers $\alpha_1$ and $\alpha_2$. Denoting the product of these numbers by $A$, one obtains
\[
2^{\frac{p-1}4}A\equiv(-1)^{\frac14(p-1)-\mu}A\pmod p
\]
and consequently
\[
2^{\frac{p-1}4}\equiv(-1)^\mu\equiv f^{2\mu}\equiv f^{m+\frac14(p-1)}\pmod p
\]
Further, in this case $b\equiv0\pmod4$, and consequently
\[
\frac{p-1}4=(a+1)\frac{a-1}4+\frac{bb}4\equiv2\frac{a-1}4\equiv\frac{a-1}2\pmod4
\]
which gives the congruence to be proved,
\[
2^{\frac{p-1}4}\equiv f^{m+\frac{a-1}2}\pmod p
\]

If, on the other hand, $p\equiv5\pmod8$, so that the number $2$ is a quadratic nonresidue, the numbers $2\alpha_1$ and $p-2\alpha_2$ comprise all the quadratic nonresidues between $0$ and $\frac12p$. Denote their product by $B$, and again denote the product of the numbers $\alpha_1$ and $\alpha_2$ by $A$. Then
\[
f\equiv AB,\quad(-1)^{\frac{p-1}4-\mu}2^{\frac{p-1}4}A\equiv B\pmod p
\]
Squaring these two congruences, taking into account that
\[
ff\equiv-1,\quad2^{\frac{p-1}2}\equiv-1\pmod p
\]
gives
\[
-1\equiv AABB,\quad-AA\equiv BB
\]
and hence $A^4\equiv+1$. Now $A$ is a product of quadratic residues, so $AA$ is a product of biquadratic residues and is therefore itself a biquadratic residue. Thus $AA\equiv+1$ must hold, because $-1$ is a biquadratic nonresidue. It follows that
\SourceLeaf{311}
\[
(-1)^{\frac{p-1}4-\mu}2^{\frac{p-1}4}\equiv AB\equiv f\pmod p
\]
and
\[
2^{\frac{p-1}4}\equiv(-1)^{\mu-1}f\equiv f^{2\mu-1}\equiv f^{m+\frac{p-5}4}\pmod p
\]
Finally, in this case $b\equiv2\pmod4$, and consequently
\[
\frac{p-5}4=(a+1)\frac{a-1}4+\frac{bb-4}4\equiv2\frac{a-1}4\equiv\frac{a-1}2\pmod4
\]
which again gives the congruence to be proved,
\[
2^{\frac{p-1}4}\equiv f^{m+\frac{a-1}2}\pmod p
\]
\BookRule{35mm}

\clearpage
\begingroup
\setlength{\abovedisplayskip}{3pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{3pt plus 1pt minus 1pt}
\setlength{\abovedisplayshortskip}{0pt plus 1pt}
\setlength{\belowdisplayshortskip}{3pt plus 1pt minus 1pt}
\pdfbookmark[2]{On IX.}{en-nexus-remarks-ix}
\begin{center}\large On IX.\end{center}

Let $p$ be a positive odd number divisible by no square, and put
\[
S_r=\Sigma\left(\frac{s_r}p\right)
\]
where $s_r$ must run through all numbers relatively prime to $p$ that lie between $(r-1)\frac p8$ and $r\frac p8$. Denote the numbers of properly primitive forms that are not properly equivalent, for the determinants $-p$ and $-2p$, by $C_1$ and $C_2$, respectively. Then (compare \textsc{Dirichlet}, Recherches sur diverses applications etc., § 11, in \textsc{Crelle}'s Journal XXI)
\[
C_1=2(S_1+S_2),\quad C_2=2(S_1-S_4)
\]
or
\[
C_1=S_1+S_2+S_3+S_4,\quad C_2=2(S_2+S_3)
\]
according as $p\equiv1$ or $\equiv3\pmod4$. Further, the numbers $s_1$ and $s_2$, taken together, form the same collection as the numbers $2s_1$ and $p-2s_4$; likewise the numbers $s_3$ and $s_4$ form the same collection as the numbers $2s_2$ and $p-2s_3$. In the case $p\equiv1\pmod4$, the sum $S_1+S_2+S_3+S_4=0$. These observations give two further relations between the four sums $S_1,S_2,S_3,S_4$ in both cases, so that each can be expressed in terms of $C_1$ and $C_2$. In this way, when $p\equiv1\pmod4$, one obtains
\[
\begin{aligned}
S_1=S_8&=\tfrac14\left(\frac2p\right)C_1+\tfrac14C_2\\
S_2=S_7&=\tfrac14\left(2-\left(\frac2p\right)\right)C_1-\tfrac14C_2\\
S_3=S_6&=-\tfrac14\left(2+\left(\frac2p\right)\right)C_1+\tfrac14C_2\\
S_4=S_5&=\tfrac14\left(\frac2p\right)C_1-\tfrac14C_2
\end{aligned}
\]
\SourceLeaf{312}
and, when $p\equiv3\pmod4$,
\[
\begin{aligned}
S_1=-S_8&=\tfrac14\left(3+\left(\frac2p\right)\right)C_1-\tfrac14C_2\\
S_2=-S_7&=-\tfrac14\left(1-\left(\frac2p\right)\right)C_1+\tfrac14C_2\\
S_3=-S_6&=\tfrac14\left(1-\left(\frac2p\right)\right)C_1+\tfrac14C_2\\
S_4=-S_5&=\tfrac14\left(1-\left(\frac2p\right)\right)C_1-\tfrac14C_2
\end{aligned}
\]

If $p$ is a prime, the formulas given in the text for the numbers of quadratic residues in the individual eighths follow immediately.
\BookRule{35mm}
\par\endgroup

\clearpage
\pdfbookmark[2]{On X.}{en-nexus-remarks-x}
\begin{center}\large On X.\end{center}

Let $p$ be a positive number divisible by no square, of the form $6n\pm1$, and put
\[
S_r=\Sigma\left(\frac{s_r}p\right)
\]
where $s_r$ must run through all numbers relatively prime to $p$ that lie between $(r-1)\frac p{12}$ and $r\frac p{12}$. Denote the numbers of properly primitive forms that are not properly equivalent, for the determinants $-p$ and $-3p$, by $C_1$, $C_3$. One readily finds (compare \textsc{Dirichlet}, Recherches etc., § 11, or the note on VI and VII)
\[
C_1=2(S_1+S_2+S_3),\quad C_3=2(S_1+S_2-S_5-S_6)
\]
or
\[
C_1=S_1+S_2+S_3+S_4+S_5+S_6,\quad C_3=2(S_2+S_3+S_4+S_5)
\]
according as $p\equiv1$ or $\equiv3\pmod4$. Taking into account also that
\begin{center}\small
\begin{tabular}{@{}ccccccl@{}}
the&numbers&$s_1$ and $s_2$&coincide with&the&numbers&$2s_1$ and $p-2s_6$\\
„&„&$s_3$ and $s_4$&„&„&„&$2s_2$ and $p-2s_5$\\
„&„&$s_5$ and $s_6$&„&„&„&$2s_3$ and $p-2s_4$
\end{tabular}
\end{center}
and likewise
\begin{center}\small
\begin{tabular}{@{}ccccccl@{}}
the&numbers&$s_1,s_2,s_3$&coincide with&the&numbers&$3s_1,\ 3s_5-p,\ p-3s_4$\\
„&„&$s_4,s_5,s_6$&„&„&„&$3s_2,\ 3s_6-p,\ p-3s_3$
\end{tabular}
\end{center}
and that, in the case $p\equiv1\pmod4$, the sum $S_1+S_2+S_3+S_4+S_5+S_6=0$, one obtains four further relations, besides the two above, between the six sums $S_1,S_2\ldots S_6$, so that all of them can be determined from $C_1$ and $C_3$. In this way, when $p\equiv1\pmod4$, one obtains
\SourceLeaf{313}
\[
\begin{aligned}
S_1=S_{12}&=\tfrac14\left(1+\left(\frac3p\right)\right)C_1+\tfrac1{12}\left(1+\left(\frac2p\right)\right)C_3\\
S_2=S_{11}&=-\tfrac14\left(1+\left(\frac3p\right)\right)C_1+\tfrac1{12}\left(1+\left(\frac2p\right)\right)C_3\\
S_3=S_{10}&=\tfrac12C_1-\tfrac16\left(1+\left(\frac2p\right)\right)C_3\\
S_4=S_9&=-\tfrac12C_1-\tfrac16\left(2-\left(\frac2p\right)\right)C_3\\
S_5=S_8&=\tfrac14\left(1+\left(\frac3p\right)\right)C_1-\tfrac1{12}\left(5-\left(\frac2p\right)\right)C_3\\
S_6=S_7&=-\tfrac14\left(1+\left(\frac3p\right)\right)C_1+\tfrac1{12}\left(1+\left(\frac2p\right)\right)C_3
\end{aligned}
\]
and, when $p\equiv3\pmod4$,
\[
\begin{aligned}
S_1=-S_{12}&=\tfrac1{12}\left(9+3\left(\frac2p\right)-\left(\frac3p\right)+\left(\frac6p\right)\right)C_1-\tfrac14C_3\\
S_2=-S_{11}&=\tfrac14\left(-1+\left(\frac2p\right)+\left(\frac3p\right)-\left(\frac6p\right)\right)C_1+\tfrac14C_3\\
S_3=-S_{10}&=\tfrac16\left(-\left(\frac3p\right)+\left(\frac6p\right)\right)C_1\\
S_4=-S_9&=\tfrac16\left(3-2\left(\frac3p\right)-\left(\frac6p\right)\right)C_1\\
S_5=-S_8&=\tfrac14\left(-1-\left(\frac2p\right)+\left(\frac3p\right)+\left(\frac6p\right)\right)C_1+\tfrac14C_3\\
S_6=-S_7&=\tfrac1{12}\left(3-3\left(\frac2p\right)+\left(\frac3p\right)-\left(\frac6p\right)\right)C_1-\tfrac14C_3
\end{aligned}
\]

If $p$ is a prime, the formulas given in the text follow from the first system; for the other cases, similar formulas are obtained from the second system.
\begin{flushright}\textsc{R. Dedekind.}\end{flushright}
\BookRule{55mm}

\clearpage
\GaussNewcommand{\BookRunningTitle}{Geometrical Aspect of Ternary Forms}
\SourceLeaf{315}
\pdfbookmark[0]{Geometrical Aspect of Ternary Forms}{en-ternary-geometry}\hypertarget{en-ternary-geometry}{}\zlabel{en-ternary-geometry}
\begin{center}\Large\bfseries GEOMETRICAL ASPECT OF TERNARY FORMS.\end{center}
\BookRule{30mm}

Let a point in space $(0)$ be chosen as the origin. Let the displacements from it to three other points $P,P^{\prime},P^{\prime\prime}$, which do not lie in one plane with it, be $t,t^{\prime},t^{\prime\prime}$, respectively; whenever confusion is impossible, the points $P,P^{\prime},P^{\prime\prime}$ themselves may be denoted by $(t)$. $(t^{\prime})$, $(t^{\prime\prime})$.

Further, let $(t,t^{\prime})$ generally denote the product of the lengths of the two lines $t,t^{\prime}$ and the cosine of their inclination, etc.

In general, $(\alpha t+\alpha^{\prime}t^{\prime}+\alpha^{\prime\prime}t^{\prime\prime}+\ldots\quad\varbeta u+\varbeta^{\prime}u^{\prime}+\varbeta^{\prime\prime}u^{\prime\prime}+\mathinner{.\,.})$ is obtained by carrying out the multiplication
\[
(\alpha t+\alpha^{\prime}t^{\prime}+\alpha^{\prime\prime}t^{\prime\prime}+\mathinner{.\,.})\times(\varbeta u+\varbeta^{\prime}u^{\prime}+\varbeta^{\prime\prime}u^{\prime\prime}+\mathinner{.\,.})
\]
and replacing $tu,\allowbreak tu^{\prime},\allowbreak tu^{\prime\prime},\allowbreak t^{\prime}u^{\prime},\allowbreak t^{\prime}u^{\prime\prime}\mathinner{.\,.}$ and so on by $(t,u),\allowbreak(t,u^{\prime}),\allowbreak(t,u^{\prime\prime}),\allowbreak(t^{\prime},u^{\prime}),\allowbreak(t^{\prime},u^{\prime\prime})$ and so on.

Every point in space can be represented by a trinomial
\[
(xt+x^{\prime}t^{\prime}+x^{\prime\prime}t^{\prime\prime})
\]

For all points in a given plane, an equation
\[
\lambda x+\lambda^{\prime}x^{\prime}+\lambda^{\prime\prime}x^{\prime\prime}=L
\]
\SourceLeaf{316}
will then hold, where $\lambda,\lambda^{\prime},\lambda^{\prime\prime},L$ are fixed numbers. For a plane through the three points $\mu t,\mu^{\prime}t^{\prime},\mu^{\prime\prime}t^{\prime\prime}$,
\[
\lambda\mu=\lambda^{\prime}\mu^{\prime}=\lambda^{\prime\prime}\mu^{\prime\prime}=L
\]

Writing
\[
\begin{gathered}
(t,t)=a,\quad(t^{\prime},t^{\prime})=a^{\prime},\quad(t^{\prime\prime},t^{\prime\prime})=a^{\prime\prime},\\
(t^{\prime},t^{\prime\prime})=b,\quad(t,t^{\prime\prime})=b^{\prime},\quad(t,t^{\prime})=b^{\prime\prime}
\end{gathered}
\]
and
\[
\begin{gathered}
a^{\prime}a^{\prime\prime}-bb=A,\quad aa^{\prime\prime}-b^{\prime}b^{\prime}=A^{\prime},\quad aa^{\prime}-b^{\prime\prime}b^{\prime\prime}=A^{\prime\prime}\\
b^{\prime}b^{\prime\prime}-ab=B,\quad bb^{\prime\prime}-a^{\prime}b^{\prime}=B^{\prime},\quad bb^{\prime}-a^{\prime\prime}b^{\prime\prime}=B^{\prime\prime}\\
D=aa^{\prime}a^{\prime\prime}+2bb^{\prime}b^{\prime\prime}-abb-a^{\prime}b^{\prime}b^{\prime}-a^{\prime\prime}b^{\prime\prime}b^{\prime\prime}
\end{gathered}
\]
gives
\[
\begin{array}{rclll}
T&=&At+B^{\prime\prime}t^{\prime}+B^{\prime}t^{\prime\prime}&\text{perpendicular to}&t^{\prime}\text{ and }t^{\prime\prime}\\
T^{\prime}&=&B^{\prime\prime}t+A^{\prime}t^{\prime}+Bt^{\prime\prime}&&t\text{ and }t^{\prime\prime}\\
T^{\prime\prime}&=&B^{\prime}t+Bt^{\prime}+A^{\prime\prime}t^{\prime\prime}&&t\text{ and }t^{\prime}
\end{array}
\]
and, in general, if
\begingroup\postdisplaypenalty=10000
\[
\lambda x+\lambda^{\prime}x^{\prime}+\lambda^{\prime\prime}x^{\prime\prime}=L
\]\endgroup
is the equation of a plane, the line
\[
\lambda T+\lambda^{\prime}T^{\prime}+\lambda^{\prime\prime}T^{\prime\prime}
\]
will be perpendicular to that plane.

Further,
\[
\begin{aligned}
aT+b^{\prime\prime}T^{\prime}+b^{\prime}T^{\prime\prime}&=Dt\\
b^{\prime\prime}T+a^{\prime}T^{\prime}+bT^{\prime\prime}&=Dt^{\prime}\\
b^{\prime}T+bT^{\prime}+a^{\prime\prime}T^{\prime\prime}&=Dt^{\prime\prime}
\end{aligned}
\]
and the lines $t,t^{\prime},t^{\prime\prime}$ are perpendicular to the planes whose equations
\[
\begin{aligned}
ax+b^{\prime\prime}x^{\prime}+b^{\prime}x^{\prime\prime}&=\mathrm{Const}\\
b^{\prime\prime}x+a^{\prime}x^{\prime}+bx^{\prime\prime}&=\mathrm{Const}\\
b^{\prime}x+bx^{\prime}+a^{\prime\prime}x^{\prime\prime}&=\mathrm{Const}
\end{aligned}
\]

\SourceLeaf{317}
Twice the area of the triangle through the points $mt,m^{\prime}t^{\prime},m^{\prime\prime}t^{\prime\prime}$ equals the square root of the value of the form
\[
F\ldots\left(\begin{smallmatrix}A,&A^{\prime},&A^{\prime\prime}\\B,&B^{\prime},&B^{\prime\prime}\end{smallmatrix}\right)
\]
on substituting $X=m^{\prime}m^{\prime\prime},X^{\prime}=mm^{\prime\prime},X^{\prime\prime}=mm^{\prime}$, while six times the volume of the pyramid formed with the point $0$ becomes $=mm^{\prime}m^{\prime\prime}\surd D$; hence the altitude is
\[
=\surd\frac{D}{F(\frac1m,\frac1{m^{\prime}},\frac1{m^{\prime\prime}})}
\]
$T,T^{\prime},T^{\prime\prime}$ relate to the form $\left(\begin{smallmatrix}AD,&A^{\prime}D,&A^{\prime\prime}D\\BD,&B^{\prime}D,&B^{\prime\prime}D\end{smallmatrix}\right)$ as $t,t^{\prime},t^{\prime\prime}$ do to $\left(\begin{smallmatrix}a,&a^{\prime},&a^{\prime\prime}\\b,&b^{\prime},&b^{\prime\prime}\end{smallmatrix}\right)$

The three roots of the equation
\[
0=p^3-pp(a+a^{\prime}+a^{\prime\prime})+p(A+A^{\prime}+A^{\prime\prime})-D
\]
give the squares of the three principal axes of an ellipsoid inscribed in the parallelepiped to which the positive ternary form
\[
\left(\begin{smallmatrix}a,&a^{\prime},&a^{\prime\prime}\\b,&b^{\prime},&b^{\prime\prime}\end{smallmatrix}\right)
\quad\text{with adjoint }\left(\begin{smallmatrix}A,&A^{\prime},&A^{\prime\prime}\\B,&B^{\prime},&B^{\prime\prime}\end{smallmatrix}\right)
\quad\text{and det. }=-D
\]
relates.
\BookRule{.30\textwidth}

\subsection*{Expressing spatial relations relative to a given tetrahedron.}
\pdfbookmark[1]{Spatial relations relative to a given tetrahedron}{en-ternary-tetraeder}
Let $(0),(1),(2),(3)$ denote the four vertices, opposite faces and altitudes. Each point in space $P$, relative to an arbitrary origin $M$, then has four coordinates $x,x^{\prime},x^{\prime\prime},x^{\prime\prime\prime}$, subject, however, to the relation
\[
x+x^{\prime}+x^{\prime\prime}+x^{\prime\prime\prime}=0
\]
Here $x$ denotes the quotient obtained by dividing the distance of the
\SourceLeaf{318}
point $P$ from a plane drawn through $M$ parallel to the plane $(0)$ by the altitude $(0)$, and so on.

In general,
\[
\begin{aligned}
-(PM)^2={}&xx^{\prime}(01)^2+xx^{\prime\prime}(02)^2+xx^{\prime\prime\prime}(03)^2\\
&+x^{\prime}x^{\prime\prime}(12)^2+x^{\prime}x^{\prime\prime\prime}(13)^2+x^{\prime\prime}x^{\prime\prime\prime}(23)^2
\end{aligned}
\]
\BookRule{.30\textwidth}

\emph{The fundamental law of crystallization} can be stated most briefly as follows: any five planes occurring in it satisfy the following relation:

If their normals on the sphere are $(0),(1),(2),(3),(4)$, the products $\sin102\pdot\sin304$, $\sin103\pdot\sin204$, $\sin203\pdot\sin104$ are always in a rational ratio; if this is $\alpha:\beta:\gamma$, then $\beta=\alpha+\gamma$.

If the coordinates of the $5$ points on the sphere are
\[
\left.\begin{array}{ccc}
a&b&c\\a^{\prime}&b^{\prime}&c^{\prime}\\a^{\prime\prime}&b^{\prime\prime}&c^{\prime\prime}\\a^{\prime\prime\prime}&b^{\prime\prime\prime}&c^{\prime\prime\prime}\\0&0&1
\end{array}\right\}
\quad\text{then the products must}\quad
\begin{gathered}
(ab^{\prime}-ba^{\prime})\pdot(a^{\prime\prime}b^{\prime\prime\prime}-b^{\prime\prime}a^{\prime\prime\prime})\\
(ab^{\prime\prime}-ba^{\prime\prime})\pdot(a^{\prime\prime\prime}b^{\prime}-b^{\prime\prime\prime}a^{\prime})\\
(ab^{\prime\prime\prime}-ba^{\prime\prime\prime})\pdot(a^{\prime}b^{\prime\prime}-b^{\prime}a^{\prime\prime})
\end{gathered}
\]
be in a rational ratio.

In general, let $1,2,3,4,5$ be the $5$ points on the sphere and $0$ its centre; then, if $12$ denotes the volume of the tetrahedron $0345$,
\[
\left.\begin{array}{c}23\pdot45\\24\pdot53\\25\pdot34\end{array}\right\}
\quad\text{are in a rational ratio}
\]
and likewise
\[
\left.\begin{array}{c}12\pdot34\\13\pdot42\\14\pdot23\end{array}\right\}\quad\text{and so on}
\]

\SourceLeaf{319}
\subsection*{Transformations of the form $\left(\begin{smallmatrix}5,&5,&5\\-1,&-1,&-1\end{smallmatrix}\right)$ Det. $=108$}
\pdfbookmark[1]{Transformations of the form}{en-ternary-transformationen}
\begin{center}\scriptsize
\setlength{\tabcolsep}{2pt}
\begin{tabular}{ccccc l}
&&&&&Chaux carbonatée\\
$\left\{\begin{smallmatrix}+1&+1&-1\\-1&+1&+1\\+1&-1&+1\end{smallmatrix}\right\}$&
$\begin{gathered}\left(\begin{smallmatrix}17&17&17\\-7&-7&-7\end{smallmatrix}\right)\\36\pdot108\end{gathered}$&&
$\begin{gathered}\left(\begin{smallmatrix}240&240&240\\+168&+168&+168\end{smallmatrix}\right)\\256\pdot11664\end{gathered}$&
$\begin{gathered}\left(\begin{smallmatrix}10&10&10\\+7&+7&+7\end{smallmatrix}\right)\\216\end{gathered}$&equiaxe\\[1.4ex]
$\left\{\begin{smallmatrix}+1&+1&0\\0&+1&+1\\+1&0&+1\end{smallmatrix}\right\}$&
$\begin{gathered}\left(\begin{smallmatrix}8&8&8\\+2&+2&+2\end{smallmatrix}\right)\\4\pdot108\end{gathered}$&
$\begin{gathered}\left(\begin{smallmatrix}4&4&4\\+1&+1&+1\end{smallmatrix}\right)\\54\end{gathered}$&
$\begin{gathered}\left(\begin{smallmatrix}15&15&15\\-3&-3&-3\end{smallmatrix}\right)\\27\pdot108\end{gathered}$&
$\begin{gathered}\left(\begin{smallmatrix}5&5&5\\-1&-1&-1\end{smallmatrix}\right)\\54\end{gathered}$&inverse\\[1.4ex]
$\left\{\begin{smallmatrix}+2&+1&+1\\+1&+2&+1\\+1&+1&+2\end{smallmatrix}\right\}$&
$\begin{gathered}\left(\begin{smallmatrix}20&20&20\\+14&+14&+14\end{smallmatrix}\right)\\16\pdot108\end{gathered}$&
$\begin{gathered}\left(\begin{smallmatrix}10&10&10\\+7&+7&+7\end{smallmatrix}\right)\\216\end{gathered}$&
$\begin{gathered}\left(\begin{smallmatrix}51&51&51\\-21&-21&-21\end{smallmatrix}\right)\\432\pdot108\end{gathered}$&
$\begin{gathered}\left(\begin{smallmatrix}17&17&17\\-7&-7&-7\end{smallmatrix}\right)\\16\pdot108\end{gathered}$&contrastante\\[1.4ex]
$\left\{\begin{smallmatrix}+1&+2&+2\\+2&+1&+2\\+2&+2&+1\end{smallmatrix}\right\}$&
$\begin{gathered}\left(\begin{smallmatrix}29&29&29\\+23&+23&+23\end{smallmatrix}\right)\\25\pdot108\end{gathered}$&&
$\begin{gathered}\left(\begin{smallmatrix}312&312&312\\-138&-138&-138\end{smallmatrix}\right)\\67500\pdot108\end{gathered}$&
$\begin{gathered}\left(\begin{smallmatrix}52&52&52\\-23&-23&-23\end{smallmatrix}\right)\\33750\end{gathered}$&mixte
\end{tabular}\end{center}

Writing the original form generally as $\left(\begin{smallmatrix}t,&t,&t\\u,&u,&u\end{smallmatrix}\right)$ and a derived form as $\left(\begin{smallmatrix}T,&T,&T\\U,&U,&U\end{smallmatrix}\right)$ gives
\[
\begin{array}{rll}
1,&T=3t-2u&U=-t+2u\\
2,&T=2t+2u&U=t+3u\\
3,&T=6t+10u&U=5t+11u\\
4,&T=9t+16u&U=8t+17u
\end{array}
\]

The form $\left(\begin{smallmatrix}1,&3,&k\\0,&0,&0\end{smallmatrix}\right)$ is transformed by the substitution
\[
\begin{array}{lll}
x=u+u^{\prime}-2u^{\prime\prime}&\text{inversely}&6u=x+3y+2z\\
y=u-u^{\prime}&&6u^{\prime}=x-3y+2z\\
z=u+u^{\prime}+u^{\prime\prime}&&6u^{\prime\prime}=-2x+2z
\end{array}
\]
\[
x\equiv z^{\prime}\pmod3,\quad x\equiv y\pmod2
\]
into $\left(\begin{smallmatrix}4+k,&4+k,&4+k\\k-2,&k-2,&k-2\end{smallmatrix}\right)$

To obtain calcite, set $k=0{,}973103$.

Hind the complex values of the orthographic projection of three straight lines of equal length and perpendicular to one another be $a,b,c$, then $aa+bb+cc=0$; in general, with $p$ and $q$ denoting arbitrary complex numbers, one may set
\[
\begin{gathered}
a=(p-q)(q-pii),\quad b=(q-qi)(pii-pi),\\c=(qi-p)(pi-q)
\end{gathered}
\]

\clearpage
\SourceLeaf{320}
\subsection*{Hexakisoctahedron.}
\pdfbookmark[1]{Hexakisoctahedron}{en-ternary-hexakisoctaeder}
\begin{center}
\resizebox{!}{14mm}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (210,250);
\begin{pgfinterruptboundingbox}
\draw[line width=2.2bp] (35,22) -- (172,104) -- (33,204) -- cycle;
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (75,125) {\scalebox{3.7}{\ensuremath{pqr}}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}\qquad Equation: $px+qy+rz=1$
\end{center}

\begin{center}\emph{Coordinates.}\end{center}
\begin{center}
\begin{minipage}{.28\textwidth}\centering
\resizebox{\linewidth}{!}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (490,475);
\begin{pgfinterruptboundingbox}
\draw[line width=2.2bp] (255,54) -- (407,169) -- (438,358) -- (256,433) -- (78,363) -- (104,174) -- cycle;
\draw[line width=2.2bp] (255,54) -- (255,259) -- (256,433);
\draw[line width=2.2bp] (104,174) -- (255,259) -- (438,358);
\draw[line width=2.2bp] (78,363) -- (255,259) -- (407,169);
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (196,166) {\scalebox{3.2}{\ensuremath{\varbeta\alpha\gamma}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (313,164) {\scalebox{3.2}{\ensuremath{\alpha\varbeta\gamma}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (158,266) {\scalebox{3.2}{\ensuremath{\gamma\alpha\varbeta}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (361,266) {\scalebox{3.2}{\ensuremath{\alpha\gamma\varbeta}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (196,350) {\scalebox{3.2}{\ensuremath{\gamma\varbeta\alpha}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (311,353) {\scalebox{3.2}{\ensuremath{\varbeta\gamma\alpha}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (257,30) {\scalebox{3.5}{\ensuremath{z}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (43,372) {\scalebox{3.5}{\ensuremath{x1}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (455,370) {\scalebox{3.5}{\ensuremath{y}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (254,452) {\scalebox{3.5}{\ensuremath{2}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (273,260) {\scalebox{3.5}{\ensuremath{3}}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}
\[\alpha<\varbeta<\gamma\]
\end{minipage}\hfill
\begin{minipage}{.68\textwidth}
\[
\begin{array}{rccc}
1.&\dfrac1\gamma&0&0\\[1ex]
2.&\dfrac1{\beta+\gamma}&\dfrac1{\beta+\gamma}&0\\[1ex]
3.&\dfrac1{\alpha+\beta+\gamma}&\dfrac1{\alpha+\beta+\gamma}&\dfrac1{\alpha+\beta+\gamma}
\end{array}
\]
\end{minipage}
\end{center}

Six times the volume of an elementary pyramid
\[
=\frac1{\gamma\pdot(\beta+\gamma)(\alpha+\beta+\gamma)}
\]
All [faces] are circumscribed about a sphere whose radius
\[
=\frac1{\surd(\alpha\alpha+\beta\beta+\gamma\gamma)}
\]
Twice the area of a triangle
\[
=\frac{\surd(\alpha\alpha+\beta\beta+\gamma\gamma)}{\gamma(\beta+\gamma)(\alpha+\beta+\gamma)}
\]
Edge
\[
\begin{aligned}
1\pdot2&=\frac{\surd(\beta\beta+\gamma\gamma)}{\gamma(\beta+\gamma)},\\
1\pdot3&=\frac{\surd((\alpha+\beta)^2+2\gamma\gamma)}{\gamma(\alpha+\beta+\gamma)},\\
2\pdot3&=\frac{\surd(2\alpha\alpha+(\beta+\gamma)^2)}{(\beta+\gamma)(\alpha+\beta+\gamma)}
\end{aligned}
\]
Cosine of the angle between the edges $3\pdot1\pdot2$
\[
=\frac{\alpha\beta+\beta\beta+\gamma\gamma}{\surd(\beta\beta+\gamma\gamma)((\alpha+\beta)^3+2\gamma\gamma)}
\]
Sine
\[
=\frac{\gamma\pdot\surd(\alpha\alpha+\beta\beta+\gamma\gamma)}{\surd(\beta\beta+\gamma\gamma)((\alpha+\beta)^2+2\gamma\gamma)}
\]

\Needspace{23\baselineskip}
\begin{center}\emph{Values occurring.}\end{center}
\begin{center}
\begin{tabular}{rccc l}
&$\alpha$&$\beta$&$\gamma$&\\
7.&0.&0.&1&Hexahedron\\
3.&0.&1.&1&Rhombic dodecahedron\\
6.&0.&1.&2&Tetrakishexahedron\\
&0.&1.&3&\\
&0.&2.&3&\\
1.&1.&1.&1&Octahedron\\
5.&1.&1.&2&Deltoidal icositetrahedron\\
&1.&1.&3&\\[1.2ex]
&$\alpha$&$\beta$&$\gamma$&\\
2.&1.&2.&2.&Triakisoctahedron\\
4.&1.&2.&3.&Hexakisoctahedron\\
&1.&2.&4.&\\
2.&1.&3.&3.&Triakisoctahedron\\
4.&1.&3.&5.&Hexakisoctahedron\\
2.&2.&3.&3&Triakisoctahedron\\
&2.&3.&4?&\\
&3.&5.&11&
\end{tabular}
\end{center}
\BookRule{.36\textwidth}

\clearpage
\SourceLeaf{321}
\section*{REMARKS.}
\pdfbookmark[1]{Remarks on the geometrical aspect of ternary forms}{en-ternary-bemerkungen}
\BookRule{.15\textwidth}
Besides the preceding notes, which in part develop the ideas given in the review of \textsc{Seeber}'s investigations of ternary forms, the manuscript records several crystal measurements made by Gauss himself with an eight-inch \textsc{Reichenbach} theodolite. Each record gives the date of the observation, showing that this investigation belongs to July $1831$.

Of the theory of indefinite ternary quadratic forms, the manuscripts left behind contain only the following theorem, probably written down while the Disqu. Arr. were being prepared:
\begin{quote}
‘All transformations of the ternary form
\[
\left(\begin{smallmatrix}1,&1,&-1\\0,&0,&0\end{smallmatrix}\right)
\]
into itself are given by the formula
\[
\begin{array}{ccc}
\alpha\delta+\beta\gamma&\alpha\beta-\gamma\delta&\alpha\beta+\gamma\delta\\[.5ex]
\alpha\gamma-\beta\delta&\frac12(\alpha\alpha+\delta\delta-\beta\beta-\gamma\gamma)&\frac12(\alpha\alpha+\gamma\gamma-\beta\beta-\delta\delta)\\[.5ex]
\alpha\gamma+\beta\delta&\frac12(\alpha\alpha+\beta\beta-\gamma\gamma-\delta\delta)&\frac12(\alpha\alpha+\beta\beta+\gamma\gamma+\delta\delta)
\end{array}
\]
with $\alpha,\beta,\gamma,\delta$ chosen so that $\alpha\delta-\beta\gamma=1$.’
\end{quote}

All transformations in which the nine coefficients are integers are obtained by taking for $\alpha,\beta,\gamma,\delta$ both all integers satisfying the condition equation, specifically two even and two odd, and all odd multiples of $\surd\frac12$ satisfying the same condition equation $\alpha\delta-\beta\gamma=1$.

\SourceLeaf{322}
On page $309$. Chaux carbonatée équiaxe, inverse, contrastante and mixte are the names used by \textsc{Hauy} (Traité de Minéralogie $1801$, volume II, pp. $132$, $137$).

The table of transformations of the form $\left(\begin{smallmatrix}5,&5,&5\\1,&1,&1\end{smallmatrix}\right)$ gives, in the first vertical column, the coefficients of the substitution; in the second, the resulting new form; in the third, the primitive form corresponding to the latter, if it is not already primitive; and in the fourth, its adjoint.
\begin{flushright}\textsc{Schering.}\end{flushright}
\BookRule{.30\textwidth}

\clearpage
\SourceLeaf{323}
\chapter*{ON THE THEORY OF BIQUADRATIC RESIDUES.}
\pdfbookmark[0]{On the Theory of Biquadratic Residues}{en-nachlass-biquadratic}\hypertarget{en-nachlass-biquadratic}{}\zlabel{en-nachlass-biquadratic}
\GaussNewcommand{\BookRunningTitle}{On the Theory of Biquadratic Residues}
\BookRule{.18\textwidth}
\begin{center}\textbf{[I.]}\end{center}
\pdfbookmark[1]{I}{en-nachlass-biquadratic-I}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[2]{Art. #1}{en-nachlass-biquadratic-I-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\Article{1}
We extend the domain of higher arithmetic by including complex quantities as well. In this investigation, we call every quantity $x+iy$ a complex integer when $x,y$ are real integers.

\Article{2}
The infinitely many complex integers are most conveniently represented visually by points in an unbounded plane; we call the point whose horizontal coordinate is $x$ and vertical coordinate $y$ the point $x+iy$; all points representing integers will be called integer points.

\Article{3}
To fix a definite convention, the horizontal coordinates shall always be positive to the left, and the vertical coordinates positive upwards.

\Article{4}
The straight line drawn from the point $x+iy$ to the point $x^{\prime}+iy^{\prime}$ will be called the straight line $(x+iy,x^{\prime}+iy^{\prime})$; wherever it matters, we also take its direction into account, and therefore distinguish the straight line $x+iy,x^{\prime}+iy^{\prime}$ from $x^{\prime}+iy^{\prime},x+iy$.

\SourceLeaf{324}
\Article{5}
For brevity, we shall also denote complex quantities such as $x+iy$ by a single letter, such as $z$.

\Article{6}
We call the figure bounded by the straight lines $zz^{\prime},\allowbreak z^{\prime}z^{\prime\prime},\allowbreak z^{\prime\prime}z^{\prime\prime\prime}\ldots z^{n-1}z^n,\allowbreak z^nz$ the figure $zz^{\prime}z^{\prime\prime}z^{\prime\prime\prime}\dotstwo z^n$. We do not exclude the case where some of these lines intersect.

\Article{7}
By $S(z,z^{\prime},z^{\prime\prime}\ldots z^n)$ we generally denote a sum of as many real integers as there are integer points inside the figure, assigning the number $\pm1$, $\pm2$, $\pm3$, etc., to each point around which the boundary of the figure passes once, twice, three times, and so on; the upper signs apply when the boundary surrounds the point so that it lies on the right side of the figure, and the lower signs in the opposite case. Thus, if no sides of the figure intersect, $S(z,z^{\prime},z^{\prime\prime}\dotstwo)$ is simply the number of points inside the figure, taken positively or negatively.

\Article{8}
It is evident that always
\[
\begin{aligned}
S(z,z^{\prime},z^{\prime\prime}\ldots z^n)&=S(z^{\prime},z^{\prime\prime},z^{\prime\prime\prime}\dotstwo z^n,z)\\
&=S(z^{\prime\prime},z^{\prime\prime\prime}\dotstwo z^{\prime})\text{ etc.}\\
&=-S(z^n,z^{n-1}\dotstwo z^{\prime\prime},z^{\prime},z)\\
&=-S(z^{n-1}\pdot z^{n-2}\dotstwo z^{\prime},z,z^n)\text{ etc.}
\end{aligned}
\]

\Article{9}
How points on the boundary itself are to be treated must still be specified more closely. In many cases no integer points can lie on the boundary at all; no convention is then needed. But if such points lie on the boundary $zz^{\prime}$, inserting between $z$ and $z^{\prime}$ a $+$ indicates that they are to be treated as if they lay to the right of the boundary, and a $-$ as if they lay to the left. We shall also sometimes insert a $0$ or $\frac12$ to indicate that they are to be counted either not at all or only at half their value on
\SourceLeaf{325}
each side. If any of the points $z,z^{\prime},z^{\prime\prime}$, etc., is itself an integer point, it is not counted at all unless the contrary is expressly stated, except insofar as it may also occur as a point that is not a vertex.

\Article{10}
Theorems. If all $z,z^{\prime},z^{\prime\prime}$, etc., are increased by the same integer, $S$ remains unchanged.

\Needspace{11\baselineskip}
If $i$ is replaced by $-i$ and every connecting sign by its opposite, $S$ changes only its sign.
\[
\begin{aligned}
S(z,z^{\prime},z^{\prime\prime}\ldots z^n)={}&S(z,u,u^{\prime}\dotstwo u^n,z^{\prime},z^{\prime\prime},z^n)\\
&-S(z,u,u^{\prime}\dotstwo u^n,z^{\prime})\\
={}&S(z,u,u^{\prime},u^{\prime\prime}\dotstwo u^n,z^m,z^{m+1}\dotstwo z^n)\\
&-S(z,u,u^{\prime},u^{\prime\prime}\dotstwo u^n,z^m,z^{m-1}\dotstwo z^{\prime},z)
\end{aligned}
\]
Here the connecting signs must correspond, but must be reversed between the terms that run backwards.

If $\zeta$ is an integer $=a+bi$, then, when opposite connecting signs are opposite,
\[
S(z,z^{\prime},z^{\prime}+\zeta,z+\zeta)=[bx^{\prime}-ay^{\prime}]-[bx-ay]
\]
Here, if $bx^{\prime}-ay^{\prime}$ is itself an integer, that integer must be taken for $[bx^{\prime}-ay^{\prime}]$ when the connecting sign between $z^{\prime}$ and $z^{\prime}+\zeta$ is $+$, but $1$ or $\frac12$ less when this sign is $-$ or $\frac12$; the reverse applies to $bx-ay$.

The formula holds only when $a$ and $b$ have no common divisor; if their greatest common divisor is $=h$, the expression to use instead is
\[
h\left[\frac{bx^{\prime}-ay^{\prime}}h\right]-h\left[\frac{bx-ay}h\right]
\]

\Article{11}
Let us now turn more closely to our subject itself. If, for the modulus $m=a+bi$, the numbers $f,f^{\prime},f^{\prime\prime}$, etc., are such that, first, they are all incongruent to one another modulo $m$, and, second, every integer must necessarily be congruent to one of them, we call the
\SourceLeaf{326}
collection of numbers $f,f^{\prime},f^{\prime\prime}$, etc., the system of primitive residues of $m$. Their number is always $=aa+bb$.

\Article{12}
The system of primitive residues can be formed in many ways. The simplest is to choose the points inside the square $0,m,(1+i)m,im$, but the following must also be included:
\begin{enumerate}
\item[I.] the point or quantity $0$;
\item[II.] all points on two boundary lines that are not opposite one another.
\end{enumerate}
Instead of taking all points on one of the $4$ boundary lines, one can also take them on several at once.

This choice of points on the boundary lines, if any lie on them, can be made in several ways that satisfy the above conditions. The following method is the simplest.

On the boundary line $0,m$, take all points between $0$ and $\frac12m$, inclusive, and on the boundary line $0,im$ all points from $\frac12im$ to $im$, exclusive; proceed similarly on the other two.

\Needspace{10\baselineskip}
These two methods can be represented visually as follows:
\begin{center}\resizebox{.85\textwidth}{!}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (1230,440);
\begin{pgfinterruptboundingbox}
\draw[line width=2.2bp] (228,69) -- (72,214) -- (218,366) -- (373,219) -- (326,168);
\draw[line width=2.2bp] (322,163) -- (257,96);
\draw[line width=2.2bp] (250,90) -- (228,69);
\draw[line width=2bp] (148,136) circle[radius=5bp];
\draw[line width=2bp] (304,140) circle[radius=5bp];
\draw[line width=2bp] (297,284) circle[radius=5bp];
\draw[line width=2bp] (152,290) circle[radius=5bp];
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (53,214) {\scalebox{3.5}{\ensuremath{m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (228,48) {\scalebox{3.5}{\ensuremath{(1+i)m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (399,220) {\scalebox{3.5}{\ensuremath{im}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (213,387) {\scalebox{3.5}{\ensuremath{0}}};
\draw[line width=2.2bp] (839,229) -- (993,77) -- (1143,234) -- (987,378) -- cycle;
\draw[line width=2bp] (878,197) circle[radius=5bp];
\draw[line width=2bp] (906,155) circle[radius=5bp];
\draw[line width=2bp] (951,112) circle[radius=5bp];
\draw[line width=2bp] (1023,116) circle[radius=5bp];
\draw[line width=2bp] (1069,151) circle[radius=5bp];
\draw[line width=2bp] (1112,193) circle[radius=5bp];
\draw[line width=2bp] (869,270) circle[radius=5bp];
\draw[line width=2bp] (915,303) circle[radius=5bp];
\draw[line width=2bp] (956,344) circle[radius=5bp];
\draw[line width=2bp] (984,373) circle[radius=5bp];
\draw[line width=2bp] (1024,352) circle[radius=5bp];
\draw[line width=2bp] (1055,309) circle[radius=5bp];
\draw[line width=2bp] (1098,269) circle[radius=5bp];
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (819,229) {\scalebox{3.5}{\ensuremath{m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (991,54) {\scalebox{3.5}{\ensuremath{(1+i)m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1166,236) {\scalebox{3.5}{\ensuremath{im}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (978,397) {\scalebox{3.5}{\ensuremath{0}}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}\end{center}

\Article{13}
If the following are excluded from the primitive points:
\begin{enumerate}
\item[I.] only the point $0$, when $a$ is even and $b$ odd, or the reverse;
\item[II.] the points $0$ and $\frac12(1+i)m$, when $a$ and $b$ are both odd;
\item[III.] the four points $0,\frac12m,\frac12(1+i)m,\frac12im$, when $a$ and $b$ are both even,
\end{enumerate}
we call the remaining points proper primitive points and the excluded ones improper. The number of the former is therefore
\[
\begin{array}{rrcl}
\text{in case}&\mathrm{I}&=&aa+bb-1\\
&\mathrm{II}&=&aa+bb-2\\
&\mathrm{III}&=&aa+bb-4
\end{array}
\]
and is thus always divisible by $4$.

\SourceLeaf{327}
\Article{14}
These proper primitive points can be divided into $4$ classes $F,F^{\prime},F^{\prime\prime},F^{\prime\prime\prime}$ so that
\[
\begin{array}{llll}
iF\equiv F^{\prime}&iF^{\prime}\equiv F^{\prime\prime}&iF^{\prime\prime}\equiv F^{\prime\prime\prime}&iF^{\prime\prime\prime}\equiv F\\
-F\equiv F^{\prime\prime}&-F^{\prime}\equiv F^{\prime\prime\prime}&-F^{\prime\prime}\equiv F&-F^{\prime\prime\prime}\equiv F^{\prime}\\
-iF\equiv F^{\prime\prime\prime}&-iF^{\prime}\equiv F&-iF^{\prime\prime}\equiv F^{\prime}&-iF^{\prime\prime\prime}\equiv F^{\prime\prime}
\end{array}
\]
The following extremely important theorem now holds.

Let $M$ be a number with no factor in common with $m$. Of the numbers $MF$, the number belonging to the class $F$ is $n$,
\[
\begin{array}{cc}F^{\prime}&n^{\prime}\\F^{\prime\prime}&n^{\prime\prime}\\F^{\prime\prime\prime}&n^{\prime\prime\prime}\end{array}
\]
and let the least residue of $n^{\prime}+2n^{\prime\prime}+3n^{\prime\prime}$ modulo $4$ be $=N$, so that $N$ equals one of the $4$ numbers $0,1,2,3$. Under this assumption, $N$ is \emph{independent} of the way the primitive residues are distributed into classes. We call it the decident of the biquadratic relation of the number $M$ to $m$.

\Article{15}
The simplest distribution is certainly the following:
\begin{center}\resizebox{.35\textwidth}{!}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (520,520);
\begin{pgfinterruptboundingbox}
\draw[line width=2.8bp] (72,266) -- (269,75) -- (368,176);
\draw[line width=2.8bp] (375,183) -- (462,269) -- (263,465) -- (248,450);
\draw[line width=2.8bp] (240,439) -- (72,266);
\draw[line width=2.8bp] (169,170) -- (262,266) -- (360,365);
\draw[line width=2.8bp] (365,170) -- (329,205);
\draw[line width=2.8bp] (323,211) -- (262,266) -- (162,362);
\draw[line width=2.3bp] (218,113) circle[radius=5bp];
\draw[line width=2.3bp] (313,124) circle[radius=5bp];
\draw[line width=2.3bp] (122,224) circle[radius=5bp];
\draw[line width=2.3bp] (417,218) circle[radius=5bp];
\draw[line width=2.3bp] (110,315) circle[radius=5bp];
\draw[line width=2.3bp] (411,311) circle[radius=5bp];
\draw[line width=2.3bp] (215,409) circle[radius=5bp];
\draw[line width=2.3bp] (320,418) circle[radius=5bp];
\draw[line width=2.8bp] (209,222) -- (221,210);
\draw[line width=2.8bp] (215,228) -- (227,216);
\draw[line width=2.8bp] (301,218) -- (313,230);
\draw[line width=2.8bp] (307,212) -- (319,224);
\draw[line width=2.8bp] (205,308) -- (217,320);
\draw[line width=2.8bp] (211,302) -- (223,314);
\draw[line width=2.8bp] (300,318) -- (312,306);
\draw[line width=2.8bp] (306,324) -- (318,312);
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (267,173) {\scalebox{4.1}{\ensuremath{F^{\prime\prime}}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (172,249) {\scalebox{4.1}{\ensuremath{F^{\prime}}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (368,272) {\scalebox{4.1}{\ensuremath{F^{\prime\prime\prime}}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (267,364) {\scalebox{4.1}{\ensuremath{F}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (49,266) {\scalebox{3.9}{\ensuremath{m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (270,49) {\scalebox{3.9}{\ensuremath{(1+i)m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (485,270) {\scalebox{3.9}{\ensuremath{im}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (257,485) {\scalebox{3.9}{\ensuremath{0}}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}\end{center}
In particular cases, however, another distribution may be more advantageous.

\Article{16}
If $f,f^{\prime},f^{\prime\prime}$, etc., are all the primitive residues of the modulus $m$, then
\SourceLeaf{328}
\[
\begin{aligned}
&S(z+\tfrac fm,\ z^{\prime}+\tfrac fm,\ z^{\prime\prime}+\tfrac fm,\ \text{etc.})\\
&+S(z+\tfrac{f^{\prime}}m,\ z^{\prime}+\tfrac{f^{\prime}}m,\ z^{\prime\prime}+\tfrac{f^{\prime}}m,\ \text{etc.})\\
&+S(z+\tfrac{f^{\prime\prime}}m,\ z^{\prime}+\tfrac{f^{\prime\prime}}m,\ z^{\prime\prime}+\tfrac{f^{\prime\prime}}m,\ \text{etc.})\\
&+\text{etc.}\\
&=S(mz,mz^{\prime},mz^{\prime\prime},\ \text{etc.}
\end{aligned}
\]

\Article{17}
\begin{center}\emph{Theory of the biquadratic residue} $1+i$.\end{center}
The modulus must have no divisor in common with the residue. We therefore assume that one of the numbers $a$ and $b$ is even and the other odd. The following diagram shows the distribution of the proper primitive residues into the four classes:
\begin{center}\resizebox{.90\textwidth}{!}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (1290,520);
\begin{pgfinterruptboundingbox}
\draw[line width=2.4bp] (55,259) -- (253,62) -- (452,260) -- (254,455) -- cycle;
\draw[line width=2.4bp] (253,62) -- (254,455);
\draw[line width=2.4bp] (55,259) -- (452,260);
\draw[line width=2bp] (108,211) circle[radius=4.5bp];
\draw[line width=2bp] (200,107) circle[radius=4.5bp];
\draw[line width=2bp] (300,113) circle[radius=4.5bp];
\draw[line width=2bp] (407,206) circle[radius=4.5bp];
\draw[line width=2bp] (105,312) circle[radius=4.5bp];
\draw[line width=2bp] (212,409) circle[radius=4.5bp];
\draw[line width=2bp] (397,311) circle[radius=4.5bp];
\draw[line width=2bp] (306,409) circle[radius=4.5bp];
\draw[line width=2bp] (158,255) circle[radius=4.5bp];
\draw[line width=2bp] (356,263) circle[radius=4.5bp];
\draw[line width=2bp] (257,177) circle[radius=4.5bp];
\draw[line width=2bp] (246,353) circle[radius=4.5bp];
\draw[line width=2.8bp] (145,154) -- (157,166);
\draw[line width=2.8bp] (344,168) -- (356,156);
\draw[line width=2.8bp] (153,365) -- (165,353);
\draw[line width=2.8bp] (348,352) -- (360,364);
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (191,204) {\scalebox{4}{\ensuremath{F^{\prime}}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (318,202) {\scalebox{4}{\ensuremath{F^{\prime\prime}}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (182,323) {\scalebox{4}{\ensuremath{F}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (312,338) {\scalebox{4}{\ensuremath{F^{\prime\prime\prime}}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (33,259) {\scalebox{3.8}{\ensuremath{m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (273,43) {\scalebox{3.8}{\ensuremath{(1+i)m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (483,262) {\scalebox{3.8}{\ensuremath{im}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (253,479) {\scalebox{3.8}{\ensuremath{0}}};
\draw[line width=2.4bp] (918,254) -- (1111,252) -- (1112,456) -- cycle;
\draw[line width=2.4bp] (1011,351) -- (1111,252);
\fill (1013,254) circle[radius=2.4bp];
\fill (1112,351) circle[radius=2.4bp];
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (895,256) {\scalebox{3.8}{\ensuremath{m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (994,225) {\scalebox{3.4}{\ensuremath{(\frac14+\frac34 i)m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=west] at (1119,253) {\scalebox{3.4}{\ensuremath{(\frac12+\frac12 i)m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (985,367) {\scalebox{3.8}{\ensuremath{\frac12 m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=west] at (1120,345) {\scalebox{3.4}{\ensuremath{(\frac14+\frac14 i)m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1106,475) {\scalebox{3.8}{\ensuremath{0}}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}\end{center}

Count towards $n$ all numbers on
\[
\text{the line }0\ldots\tfrac12m\qquad\text{number }=g
\]
Towards $n^{\prime}$, all numbers on
\[
\text{the line }0\ldots(\tfrac14+\tfrac14i)m\qquad\text{number }=g^{\prime}
\]
Towards $n^{\prime\prime}$, all numbers inside
\[
\text{the triangle }\tfrac12m,m,(\tfrac12+\tfrac12i)m\qquad\text{number }=h
\]
Towards $n^{\prime\prime\prime}$, all numbers inside
\[
\text{the triangle }0,\tfrac12m,(\tfrac12+\tfrac12i)m\qquad\text{number }=h^{\prime}
\]
and also all numbers on
\[
\text{the line }(\tfrac14+\tfrac14i)m\dotstwo(\tfrac12+\tfrac12i)m\qquad\text{number }=g^{\prime\prime}
\]

We always have $g^{\prime}+g^{\prime\prime}=g$, $aa+bb=p$, $\frac14(p-1)=g+g^{\prime}+g^{\prime\prime}+h+h^{\prime}$. The decident is therefore
\SourceLeaf{329}

\[
D=S(0_{(+)},\tfrac12m,(\tfrac12+\tfrac12i)m_{(-)})+\tfrac12(p-1)+2g^{\prime\prime}
\]

Now suppose that, for the modulus $m+1+i$,
\[
\begin{array}{clc}
g&\text{changes to}&G\\
g^{\prime}&&G^{\prime}\\
g^{\prime\prime}&&G^{\prime\prime}\\
h&&H\\
h^{\prime}&&H^{\prime}
\end{array}
\]
then we have
\[
\begin{aligned}
&\Delta S(0_{(+)},\tfrac12m,(\tfrac12+\tfrac12i)m_{(-)})\\
&\quad=+S(0_{(+)},(\tfrac12+\tfrac12i)m,(\tfrac12+\tfrac12i)m+i_{(-)})\\
&\qquad-S(0_{(+)},\tfrac12m,\tfrac12m+\tfrac12+\tfrac12i_{(-)})\\
&\qquad-S(\tfrac12m,(\tfrac12+\tfrac12i)m,(\tfrac12+\tfrac12i)m+i,\ \tfrac12m+\tfrac12+\tfrac12i)
\end{aligned}
\]

The last of these $S$ is
\[
=\left[\tfrac12(a-b)\right]-\left[\tfrac12a\right]-S((\tfrac12+\tfrac12i)m,\tfrac12m,\tfrac12m+\tfrac12-\tfrac12i)
\]
whether $a$ is odd or even
\[
\begin{aligned}
={}&\left[\tfrac12(a-b)\right]-\left[\tfrac12a\right]-S(-\tfrac12+\tfrac12i,\tfrac12m-\tfrac12+\tfrac12i,\tfrac12m+i)\\
={}&\left[\tfrac12(a-b)\right]-\left[\tfrac12a\right]+S(0_{(+)},\tfrac12m,\tfrac12m+\tfrac12+\tfrac12i_{(-)})\\
&-S(0_{(+)},(\tfrac12+\tfrac12i)m,(\tfrac12+\tfrac12i)m+i_{(-)})
\end{aligned}
\]

Thus
\[
\begin{aligned}
\Delta D={}&-\left[\tfrac12(a-b)\right]+\left[\tfrac12a\right]\\
&+2S(0_{(+)},(\tfrac12+\tfrac12i)m,(\tfrac12+\tfrac12i)m+i_{(-)})+a+b+1\\
&-2S(0_{(+)},\tfrac12m,\tfrac12m+\tfrac12+\tfrac12i_{(-)})-2g^{\prime\prime}+2G^{\prime\prime}
\end{aligned}
\]

All the connecting signs apply to the case where $a-b$ is positive; otherwise take the opposite signs.

We further split $S(0_{(+)},(\frac12+\frac12i)m,(\frac12+\frac12i)m+i_{(-)})$ into
\[
\begin{aligned}
&S(0_{(+)},(\tfrac14+\tfrac14i)m,(\tfrac14+\tfrac14m)+\tfrac12i_{(-)})\\
&+\left[\tfrac12(a-b)\right]-\left[\tfrac14(a-b)\right]\\
&-S((\tfrac12+\tfrac12i)m_{(-)},(\tfrac14+\tfrac14i)m,(\tfrac14+\tfrac14i)m-\tfrac12i_{(-)})
\end{aligned}
\]

\SourceLeaf{330}

The last part
\[
\begin{aligned}
={}&-S(\tfrac12+\tfrac12i_{(-)},(-\tfrac14-\tfrac14i)m+\tfrac12+\tfrac12i,\ (-\tfrac14-\tfrac14i)m+\tfrac12_{(+)})\\
={}&-S(-\tfrac12-\tfrac12i_{(-)},(\tfrac14+\tfrac14i)m-\tfrac12-\tfrac12i,\ (\tfrac14+\tfrac14i)m-\tfrac12_{(+)})\\
={}&-S(-\tfrac12-\tfrac12i_{(+)},(\tfrac14+\tfrac14i)m-\tfrac12-\tfrac12i,\ (\tfrac14+\tfrac14i)m-\tfrac12_{(-)})+g^{\prime\prime}-G^{\prime\prime}\\
={}&S(0_{(+)},(\tfrac14+\tfrac14i)m,(\tfrac14+\tfrac14i)m+\tfrac12i_{(-)})\\
&-S(0_{(+)},\tfrac12m,\tfrac12m+\tfrac12+\tfrac12i_{(-)})+g^{\prime\prime}-G^{\prime\prime}
\end{aligned}
\]

This therefore gives
\[
\begin{aligned}
\Delta D={}&+\left[\tfrac12(a-b)\right]+\left[\tfrac12a\right]\\
&-4S(-\tfrac12-\tfrac12i_{(+)},\tfrac14+\tfrac14im-\tfrac12-\tfrac12i,\ (\tfrac14+\tfrac14i)m-\tfrac12_{(-)})\\
&-2\left[\tfrac14(a-b)\right]+a+b+1
\end{aligned}
\]

Increasing the modulus by $1-i,-1+i,-1-i$ requires no separate investigation, because the moduli $m,im,-m,-im$ evidently have equal decidents. We therefore have the following theorems:

If the modulus and its decident are $a+bi,=D$, then the following moduli have the indicated decidents:
{\small
\[
\begin{array}{l|l}
a+1+(b+1)i&D+a+b+1+[\tfrac12a]+[\tfrac12(a-b)]-2[\tfrac14(a-b)]\\
a+1+(b-1)i&D+a-b+1+[-\tfrac12b]+[-\tfrac12(a+b)]-2[-\tfrac14(a+b)]\\
a-1+(b+1)i&D-a+b+1+[\tfrac12b]+[\tfrac12(a+b)]-2[\tfrac14(a+b)]\\
a-1+(b-1)i&D-a-b+1+[-\tfrac12a]+[\tfrac12(b-a)]-2[\tfrac14(b-a)]
\end{array}
\]
}

This also gives
{\footnotesize
\[
\begin{array}{l|l|l}
&&\begin{gathered}\text{or when }a\text{ is}\\\text{odd}\end{gathered}\\
a+2+bi&\begin{aligned}D-\tfrac{a-b-3}2+2[\tfrac12a]&-2[\tfrac{a-b}4]\\&-2[\tfrac{-a-b-2}4]\end{aligned}&D+\tfrac{b-a-1}2\\[1ex]
a-2+bi&\begin{aligned}D+\tfrac{a-b+3}2+2[-\tfrac12a]&-2[\tfrac{b-a}4]\\&-2[\tfrac{a+b-2}4]\end{aligned}&D\\[1ex]
a+(b+2)i&\begin{aligned}D-\tfrac{a+b-3}2+2[\tfrac12b]&-2[\tfrac{a+b}4]\\&-2[\tfrac{a-b-2}4]\end{aligned}&D+\tfrac{a+b-3}2\\[1ex]
a+(b-2)i&\begin{aligned}D+\tfrac{a+b+3}2+2[-\tfrac12b]&-2[\tfrac{-a-b}4]\\&-2[\tfrac{b-a-2}4]\end{aligned}&
\end{array}
\]
}

\[
\begin{array}{l|rl}
a+2+(b+2)i&2a-b+1+D&\text{or }D+b-1\\
a+2+(b-2)i&-a-2b+1+D&D+a-1\\
a-2+(b+2)i&a+2b+1+D&D-a-1\\
a-2+(b-2)i&-2a+b+1+D&D-b-1
\end{array}
\]

\SourceLeaf{331}

\[
\begin{array}{l|l@{\qquad}l|l}
a+4+bi&D+a+b&a+8+bi&D+2\\
a+(b+4)i&D-a+b&&\\
a-4+bi&D-a-b&&\\
a+(b-4)i&D+a-b&&
\end{array}
\]
\[
\begin{array}{l|l}
a+4+(b+4)i&D+2b\\
a+4+(b-4)i&D+2a\\
a-4+(b+4)i&D+2a\\
a-4+(b-4)i&D+2b
\end{array}
\]

The result of the preceding investigations is therefore as follows:
For the modulus $m=a+bi$, where $a$ is odd and $b$ even, we have
\[
\begin{aligned}
D\frac{1+i}{m}&=\tfrac18(-aa+2ab+bb-8b+1)\\
&\quad\text{(and if }a+bi=1+(2+2i)(\alpha+\beta i))\\
&\text{or }\tfrac18(-aa+2ab-3bb+1)\equiv-(\alpha-\beta)^2-\beta
\end{aligned}
\]
\[
\begin{aligned}
D\frac{1-i}{m}&=\tfrac18(+aa+2ab-bb-8b-1)\\
&\text{or }\tfrac18(+aa+2ab+3bb-1)
\end{aligned}
\]
\[
\begin{aligned}
D\frac{-1-i}{m}&=\tfrac18(-aa+2ab+bb+1)\\
&=\beta+\alpha\alpha+2\alpha\beta-\beta\beta\equiv-\beta+(\alpha+\beta)^2
\end{aligned}
\]
\[
\begin{aligned}
D\frac{-1+i}{m}&=\tfrac18(+aa+2ab-bb-1)\\
&=\alpha+\alpha\alpha-2\alpha\beta-\beta\beta\equiv-\alpha-(\alpha+\beta)^2
\end{aligned}
\]
\[
\begin{aligned}
D\frac2m&=\tfrac12ab\\
D\frac im&=\tfrac14(aa+bb-1)\\
D\frac{-1}m&=\tfrac12(aa+bb-1)
\end{aligned}
\]

\begin{center}\emph{General theorem on decidents.}\end{center}
Let $A,B,C$, etc., be distinct (odd complex) prime numbers, none of which divides the number $M$; then
\[
D\frac{M}{A^\alpha B^\beta C^\gamma D^\delta}=\alpha D\frac MA+\beta D\frac MB+\gamma D\frac MC+\text{etc.}
\]
\[
M^{\frac14(aa+bb-1)}\equiv i^{D\frac{M}{a+bi}}\ (\mathrm{mod.}\ (a+bi)\quad\text{if }a+bi\text{ is a prime number}
\]

\[
\begin{aligned}
D\frac{1+i}m&=\tfrac18(-aa+2ab-3bb+1)\\
&=-\tfrac18(3(a-b)\mp1)(a-b\mp1)\quad\text{if }a\equiv\substack{1\\3}\\
D\frac{1-i}m&=\tfrac18(+aa+2ab+3bb-1)\\
D\frac{-1-i}m&=\tfrac18(-aa+2ab+bb+1)\\
&=\tfrac18(a-b\mp1)(a-b\mp3)\quad\text{if }a\equiv\pm1\\
D\frac{-1+i}m&=\tfrac18(+aa+2ab-bb-1)
\end{aligned}
\]

\SourceLeaf{332}

In general, $m\equiv1\ \mathrm{mod.}(1+i)$
\[
\begin{aligned}
D\frac{1+i}m&=-\text{Real part }\frac{(1+i)(m^4-1)}{16}=\text{Imag. coeff. }\frac{m^4-1}{8+8i}\\
D\frac{1-i}m&=+\text{Real part }\frac{(1-i)(m^4-1)}{16}=\text{Imag. coeff. }\frac{m^4-1}{8-8i}
\end{aligned}
\]

\[
\begin{array}{c|rrrrrrrr}
\multicolumn{9}{c}{1+i\ (\mathrm{mod.}\ 16)}\\\hline
a&\multicolumn{8}{l}{\quad b}\\
&0&2&4&6&8&10&12&14\\\hline
1&0&3&3&0&2&1&1&2\\
3&3&3&0&2&1&1&2&0\\
5&1&2&0&3&3&0&2&1\\
7&2&0&3&3&0&2&1&1\\
9&2&1&1&2&0&3&3&0\\
11&1&1&2&0&3&3&0&2\\
13&3&0&2&1&1&2&0&3\\
15&0&2&1&1&2&0&3&3
\end{array}
\]

\Article{18}
\begin{center}\emph{Theory of the biquadratic residue $-1-2i$.}\end{center}
Let the modulus $=m=a+bi$ be such that $a$ is odd and $b$ even; we also assume that it is a prime number.

The following diagrams represent the decident; their identity is easily seen:
\begin{center}\resizebox{\textwidth}{!}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (1860,500);
\begin{pgfinterruptboundingbox}
\draw[line width=2.8bp] (78,178) -- (102,167);
\draw[line width=2.8bp] (109,164) -- (207,117);
\draw[line width=2.8bp] (214,113) -- (350,50) -- (476,307) -- (213,441) -- (78,178);
\draw[line width=2.8bp] (215,122) -- (215,441);
\draw[line width=2.8bp] (350,50) -- (350,255);
\draw[line width=2.8bp] (350,288) -- (350,317);
\draw[line width=2.8bp] (350,337) -- (350,374);
\draw[line width=2.8bp] (78,178) -- (415,177);
\draw[line width=2.8bp] (142,307) -- (476,307);
\fill (83,53) circle[radius=3.8bp];
\fill (216,50) circle[radius=3.8bp];
\fill (350,50) circle[radius=3.8bp];
\fill (482,50) circle[radius=3.8bp];
\fill (78,178) circle[radius=3.8bp];
\fill (214,177) circle[radius=3.8bp];
\fill (350,177) circle[radius=3.8bp];
\fill (482,177) circle[radius=3.8bp];
\fill (79,310) circle[radius=3.8bp];
\fill (213,307) circle[radius=3.8bp];
\fill (351,307) circle[radius=3.8bp];
\fill (476,307) circle[radius=3.8bp];
\fill (78,439) circle[radius=3.8bp];
\fill (213,441) circle[radius=3.8bp];
\fill (351,443) circle[radius=3.8bp];
\fill (481,442) circle[radius=3.8bp];
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (180,159) {\scalebox{3.8}{\ensuremath{2}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (279,135) {\scalebox{3.8}{\ensuremath{3}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (382,161) {\scalebox{3.8}{\ensuremath{2}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (171,237) {\scalebox{3.8}{\ensuremath{1}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (277,244) {\scalebox{3.8}{\ensuremath{0}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (388,239) {\scalebox{3.8}{\ensuremath{1}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (192,334) {\scalebox{3.8}{\ensuremath{2}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (276,352) {\scalebox{3.8}{\ensuremath{3}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (382,338) {\scalebox{3.8}{\ensuremath{2}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (42,177) {\scalebox{3.6}{\ensuremath{\frac12 m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (210,468) {\scalebox{3.8}{\ensuremath{0}}};
\draw[line width=2.8bp] (738,179) -- (1007,49) -- (1137,313) -- (870,445) -- cycle;
\draw[line width=2.8bp] (738,169) -- (738,49) -- (1007,49);
\draw[line width=2.8bp] (870,445) -- (1139,447) -- (1137,313);
\draw[line width=2.8bp] (870,49) -- (870,112);
\draw[line width=2.8bp] (870,122) -- (870,445);
\draw[line width=2.8bp] (1007,49) -- (1007,447);
\draw[line width=2.8bp] (738,179) -- (1072,179);
\draw[line width=2.8bp] (805,313) -- (1137,313);
\fill (738,50) circle[radius=3.8bp];
\fill (870,49) circle[radius=3.8bp];
\fill (1007,49) circle[radius=3.8bp];
\fill (1138,49) circle[radius=3.8bp];
\fill (738,179) circle[radius=3.8bp];
\fill (870,177) circle[radius=3.8bp];
\fill (1007,177) circle[radius=3.8bp];
\fill (1140,181) circle[radius=3.8bp];
\fill (739,314) circle[radius=3.8bp];
\fill (872,310) circle[radius=3.8bp];
\fill (1007,310) circle[radius=3.8bp];
\fill (1137,313) circle[radius=3.8bp];
\fill (741,445) circle[radius=3.8bp];
\fill (870,445) circle[radius=3.8bp];
\fill (1007,447) circle[radius=3.8bp];
\fill (1139,447) circle[radius=3.8bp];
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (801,88) {\scalebox{3.8}{\ensuremath{1}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (843,158) {\scalebox{3.8}{\ensuremath{2}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (916,71) {\scalebox{3.8}{\ensuremath{2}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (944,134) {\scalebox{3.8}{\ensuremath{3}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (922,360) {\scalebox{3.8}{\ensuremath{-1}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (961,426) {\scalebox{3.8}{\ensuremath{-2}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1038,335) {\scalebox{3.8}{\ensuremath{-2}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1052,401) {\scalebox{3.8}{\ensuremath{-3}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (704,177) {\scalebox{3.6}{\ensuremath{\frac12 m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (867,469) {\scalebox{3.8}{\ensuremath{0}}};
\draw[line width=2.8bp] (1459,43) .. controls (1439,86) and (1448,138) .. (1452,181) .. controls (1458,222) and (1442,237) .. (1427,246) .. controls (1454,265) and (1456,287) .. (1453,333) .. controls (1448,380) and (1450,411) .. (1459,430);
\draw[line width=2.8bp] (1830,151) -- (1830,41) -- (1560,41) -- (1560,175) -- (1830,175) -- (1830,166);
\draw[line width=2.8bp] (1696,41) -- (1696,175);
\draw[line width=2.8bp] (1560,175) -- (1830,41);
\fill (1560,41) circle[radius=4.3bp];
\fill (1696,41) circle[radius=4.3bp];
\fill (1830,41) circle[radius=4.3bp];
\fill (1560,175) circle[radius=4.3bp];
\fill (1696,175) circle[radius=4.3bp];
\fill (1830,175) circle[radius=4.3bp];
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1619,89) {\scalebox{3.8}{\ensuremath{1}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1663,151) {\scalebox{3.8}{\ensuremath{2}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1737,66) {\scalebox{3.8}{\ensuremath{2}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1763,136) {\scalebox{3.8}{\ensuremath{3}}};
\draw[line width=2.8bp] (1563,305) -- (1830,305) -- (1830,438) -- (1563,438) -- cycle;
\draw[line width=2.8bp] (1696,305) -- (1696,438);
\draw[line width=2.8bp] (1563,438) -- (1830,305);
\fill (1563,305) circle[radius=4.3bp];
\fill (1696,305) circle[radius=4.3bp];
\fill (1830,305) circle[radius=4.3bp];
\fill (1563,438) circle[radius=4.3bp];
\fill (1696,438) circle[radius=4.3bp];
\fill (1830,438) circle[radius=4.3bp];
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1619,353) {\scalebox{3.8}{\ensuremath{1}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1663,415) {\scalebox{3.8}{\ensuremath{2}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1737,330) {\scalebox{3.8}{\ensuremath{2}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1763,400) {\scalebox{3.8}{\ensuremath{3}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1512,112) {\scalebox{4.5}{\ensuremath{-}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1512,367) {\scalebox{4.5}{\ensuremath{+}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1549,195) {\scalebox{3.8}{\ensuremath{0}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1545,456) {\scalebox{3.7}{\ensuremath{\frac12}}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}\end{center}

For brevity, we denote $S(x,x+\alpha,x+\alpha+\beta,x+\beta)$ by $[x,\alpha,\beta]$, so that
\[
\begin{aligned}
\relax
[x,\alpha,\beta]&=-[x,\beta,\alpha]=[x+\alpha,\beta,-\alpha]\\
&=-[x+\alpha,-\alpha,\beta]\\
&=[x+\alpha+\beta,-\alpha,-\beta]\\
&=-[x+\alpha+\beta,-\beta,-\alpha]
\end{aligned}
\]

If we also put
\[
\frac{m}{-2-4i}=\frac{-a-2b}{10}+\frac{-b+2a}{10}i=Q
\]
\SourceLeaf{333}

then the decident consists of the following eight parts:
\[
\begin{aligned}
\mathrm{I}&=[0,\tfrac12,-iQ]\\
-2\mathrm{II}&=-2[0,\tfrac12,Q]\\
\mathrm{III}&=+[Q,\tfrac12,-iQ]\\
\mathrm{IV}&=+[-iQ,\tfrac12,Q]\\
-3\mathrm{V}&=-3[Q,\tfrac12,Q]\\
-3\mathrm{VI}&=-3[2Q,\tfrac12,-iQ]\\
+2\mathrm{VII}&=+2[(1-i)Q,\tfrac12,Q]\\
+\mathrm{VIII}&=+[0,\tfrac12,\tfrac12im]
\end{aligned}
\]

If $F$ denotes an arbitrary elementary residue of the modulus $-1-2i$, then
\[
\Sigma[2FQ,\tfrac12,iQ]=[0,-\tfrac12-i,\tfrac12im]
\]

Thus, for $F$ substitute $0,1,i,-1,-i$; we have
\[
\begin{array}{rll}
0={}&[0,\tfrac12,iQ]&=\mathrm{IX}\\
&+[2Q,\tfrac12,iQ]&=\mathrm{X}\pdot\\
&+[2iQ,\tfrac12,iQ]&=\mathrm{XI}\\
&+[-2Q,\tfrac12,iQ]&=\mathrm{XII}\\
&+[-2iQ,\tfrac12,iQ]&=\mathrm{XIII}\\
&-[0,-\tfrac12-i,\tfrac12im]&=-\mathrm{XIV}
\end{array}
\]

Add this to the preceding value of the decident. Combining them gives the following results:

(1) Since $(1+2i)Q+\frac12$ is an integer, we obtain
\[
\begin{aligned}
\mathrm{XI}&=[-Q-\tfrac12,\tfrac12,iQ]= -[-Q,-\tfrac12,iQ]\\
&=-[Q,\tfrac12,-iQ]
\end{aligned}
\]
and hence
\[
\mathrm{III}+\mathrm{XI}=0
\]

(2) We combine $\mathrm{IV},-3\mathrm{V},\mathrm{X},\mathrm{XIII}$ as follows:
\[
\begin{aligned}
\mathrm{IV}&=+[-2Q+\tfrac12i,\tfrac12,Q]=[-2iQ-\tfrac12,\tfrac12i,iQ]\\
\mathrm{V}^{\prime}&=-[2Q,+\tfrac12,-Q]=-[-2iQ,-\tfrac12i,iQ]\\
\mathrm{X}&=[+iQ-\tfrac12i,\tfrac12,iQ]\\
&=[-iQ+\tfrac12i,-\tfrac12,-iQ]=[-2iQ-\tfrac12+\tfrac12i,\tfrac12,iQ]\\
\mathrm{XIII}&=[-2iQ,\tfrac12,iQ]
\end{aligned}
\]

\SourceLeaf{334}

Thus the entire result from these parts is
\[
\begin{aligned}
&-4\mathrm{V}\\
&+R(-2iQ)-R(-iQ)-I(-2iQ)+I(-iQ)\\
&-\text{Sq. }[-2iQ-\tfrac14+\tfrac14i]\\
&+\text{Sq. }[-2iQ+\tfrac14-\tfrac14i]
\end{aligned}
\]

(3) Combining $\mathrm{I},-2\mathrm{II},-3\mathrm{VI},+2\mathrm{VII},+\mathrm{IX},+\mathrm{XII}$ gives
\[
\begin{aligned}
\mathrm{I}&=[0,\tfrac12,-iQ]\\
\mathrm{II}&=[0,-\tfrac12i,-iQ]\\
\mathrm{VI}&=[iQ-\tfrac12i,\tfrac12,-iQ]=[\tfrac12-\tfrac12i,-\tfrac12,iQ]\\
&=[-\tfrac12+\tfrac12i,\tfrac12,-iQ]\\
\mathrm{VII}&=[-Q-\tfrac12i,\tfrac12,Q]=[-\tfrac12+\tfrac12i,-\tfrac12,-Q]\\
&=[+\tfrac12+\tfrac12i,-\tfrac12i,-iQ]\\
\mathrm{IX}&=[0,-\tfrac12,-iQ]\\
\mathrm{XII}&=[-iQ+\tfrac12i,\tfrac12,iQ]=[\tfrac12+\tfrac12i,-\tfrac12,-iQ]
\end{aligned}
\]
\[
\begin{aligned}
={}&+4\mathrm{I}-4\mathrm{II}-4\mathrm{VI}+4\mathrm{XII}\\
&-I(\tfrac12i)+I(-iQ+\tfrac12i)+I0-I(-iQ)-2R0+2R(-iQ)\\
&+2\text{Sq. }(-iQ+\tfrac14+\tfrac14i)\\
={}&4\mathrm{I}-4\mathrm{II}-4\mathrm{VI}+4\mathrm{XII}\\
&+R(-1-2i)Q-R(-2iQ)-I(-iQ)+2R(-iQ)\\
&+2\text{Sq. }(-2iQ+\tfrac14+\tfrac14i)
\end{aligned}
\]

All this together therefore gives
\[
\begin{aligned}
&+4\mathrm{I}-4\mathrm{II}-4\mathrm{V}-4\mathrm{VI}+4\mathrm{XII}+\tfrac12(a-1)-\tfrac12b\\
&+\text{Sq. }(-2iQ+\tfrac14-\tfrac14i)\\
&+2\text{Sq. }(-2iQ+\tfrac14+\tfrac14i)\\
&-\text{Sq. }(-2iQ-\tfrac14+\tfrac14i)
\end{aligned}
\]

Finally, $\mathrm{VIII}-\mathrm{XIV}=\frac12(a-1)+\frac12b$.
Thus, since the three square parts equal the decident of $\frac{m}{-1-2i}$, we obtain
\[
\text{Dec. }\frac{-1-2i}{m}\equiv a-1+\text{Dec. }\frac{m}{-1-2i}\quad\text{Q. E. D.}
\]

The proof can probably be simplified considerably further by the fact that
\[
\text{Dec. }\frac{1+2i}{m}=\vcenter{\hbox{\resizebox{.35\textwidth}{!}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (620,220);
\begin{pgfinterruptboundingbox}
\draw[line width=2.1bp] (147,35) -- (485,32) -- (213,173) -- cycle;
\node[inner sep=0pt,outer sep=0pt,anchor=east] at (138,34) {\scalebox{2.6}{\ensuremath{\frac12(1+i)m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=west] at (494,32) {\scalebox{2.6}{\ensuremath{(-1+i)m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (205,194) {\scalebox{3.6}{\ensuremath{0}}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}}}
\]

\SourceLeaf{335}

\Article{19}
The following has been found by induction:
\[
\begin{aligned}
\text{Dec. }\frac{a-bi}{a+bi}&\equiv\frac{aa+2ab-1}{4},& a&\equiv1\ (\mathrm{mod.}\ 4)\\
&\equiv\frac{aa+2ab+2bb-1}{4},&a+bi&\equiv1\ (\mathrm{mod.}\ 2+2i)
\end{aligned}
\]

The following is connected with this:
Let $aa+bb=p$ (a prime number), $a\equiv1\ (\mathrm{mod.}\ 4)$
\[
\begin{aligned}
1\pdot2\pdot3\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\tfrac14(p-1)&\equiv\alpha\ \mathrm{mod.}p\\
\tfrac14(p+3)\pdot\tfrac14(p+7)\ldots\tfrac12(p-1)&\equiv\beta\\
\tfrac12(p+1)\pdot\tfrac12(p+3)\ldots\tfrac34(p-1)&\equiv\gamma\\
\tfrac14(3p+1)\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.}\ p-1&\equiv\delta
\end{aligned}
\]
then
\[
\begin{aligned}
\alpha&\equiv\delta,&\beta&\equiv\gamma&\text{if }\tfrac12b\text{ is even}\\
\alpha&\equiv-\delta,&\beta&\equiv-\gamma&\text{if }\tfrac12b\text{ is odd}
\end{aligned}
\]
\[
\begin{gathered}
\pm\alpha\beta\equiv i,\quad\pm\beta\beta\equiv2b,\quad\frac\beta\alpha\equiv2a,\\
\frac\beta{1+\alpha\beta}\equiv\surd a,\quad\tfrac12\beta(1-\alpha\beta)\equiv\surd a
\end{gathered}
\]

It therefore remains only to determine the decidents for real residues.
\[
\begin{gathered}
a^{\frac14bb}\pdot b^{\frac14(aa-1)}\equiv1\ (\mathrm{mod.}\ (aa+bb))\\
\text{if }a\equiv1)(\mathrm{mod.}\ 4)\quad b\text{ even}\quad aa+bb\text{ prime}
\end{gathered}
\]

If only real numbers are to be used, the matter comes down to the following main theorem. Let $a-1$ be divisible by $4$, and $b$ by $2$; let $a$ and $b$ have no common divisor, and let $k$ denote the numbers $1,2,3\ldots aa+bb-1$.
Let
\begin{list}{}{\setlength{\labelwidth}{1.5em}\setlength{\leftmargin}{2em}}
\item[$\alpha$] the number of all values of $k$ for which the least residues of $ak,\allowbreak bk,\quad\allowbreak aak,\quad\allowbreak abk$ all lie between $0$ and $\frac12(aa+bb)$
\item[$\beta$] $ak,bk,\quad aak,-abk$
\item[$\gamma$] $ak,bk,-aak,-abk$
\item[$\delta$] $ak,bk,-aak,\quad abk$
\end{list}
Then $\beta+2\gamma+3\delta-\frac14(aa-1)$ is divisible by $4$.
\BookRule{.35\textwidth}

\clearpage
\SourceLeaf{336}

\section*{[II.]}
\begin{center}PREPARATIONS FOR THE GENERAL THEORY\\OF BIQUADRATIC RESIDUES.\end{center}
\pdfbookmark[1]{II. Preparations for the General Theory of Biquadratic Residues}{en-nachlass-biquadratic-II}
\BookRule{.15\textwidth}
\par\medskip\pdfbookmark[2]{(1.)}{en-nachlass-biquadratic-II-prefatory-1}\centerline{(1.)}\smallskip
Let $P=x+iy$, where neither $x$ nor $y$ is an integer. We denote the number $+1$ by $LP,L^{\prime}P,L^{\prime\prime}P,L^{\prime\prime\prime}P$, according as $P$ lies in the first, second, third or fourth quadrant (in the first and second quadrants $[y]$ is even, in the third and fourth odd; in the first and fourth $[x]$ is even, in the second and third odd). In all cases where these symbols are not $=1$, they are assumed to be $=0$. We then have the following $24$ relations:

\[
\begin{array}{lll}
L(P\pm1)=L^{\prime}P&L(P\pm i)=L^{\prime\prime\prime}P&L(P\pm1\pm i)=L^{\prime\prime}P\\
L^{\prime}(P\pm1)=LP&L^{\prime}(P\pm i)=L^{\prime\prime}P&L^{\prime}(P\pm1\pm i)=L^{\prime\prime\prime}P\\
L^{\prime\prime}(P\pm1)=L^{\prime\prime\prime}P&L^{\prime\prime}(P\pm i)=L^{\prime}P&L^{\prime\prime}(P\pm1\pm i)=LP\\
L^{\prime\prime\prime}(P\pm1)=L^{\prime\prime}P&L^{\prime\prime\prime}(P\pm i)=LP&L^{\prime\prime\prime}(P\pm1\pm i)=L^{\prime}P
\end{array}
\]
\[
\begin{array}{lll}
LiP=L^{\prime\prime\prime}P&L(-P)=L^{\prime\prime}P&L(-iP)=L^{\prime}P\\
L^{\prime}iP=LP&L^{\prime}(-P)=L^{\prime\prime\prime}P&L^{\prime}(-iP)=L^{\prime\prime}P\\
L^{\prime\prime}iP=L^{\prime}P&L^{\prime\prime}(-P)=LP&L^{\prime\prime}(-iP)=L^{\prime\prime\prime}P\\
L^{\prime\prime\prime}iP=L^{\prime\prime}P&L^{\prime\prime\prime}(-P)=L^{\prime}P&L^{\prime\prime\prime}(-iP)=LP
\end{array}
\]

\par\medskip\pdfbookmark[2]{(2.)}{en-nachlass-biquadratic-II-prefatory-2}\centerline{(2.)}\smallskip
By $PP^{\prime}$ or $z$ we denote a line beginning at $P$ and ending at $P^{\prime}$. It need not be straight. We assign a positive and a negative side to every straight line drawn from $2x+2iy$ to $2x+(2y+1)i$ (where $x,y$ range over all integers); we choose the right side as positive and the left as negative. By $Tz$ we denote the number of all intersections
\SourceLeaf{337}

of the line $z$ with the lines just described, counting positively those where $z$ passes from the negative side to the positive, and negatively the others. We also put
\[
Tz-T(z-1)=Sz
\]

\Needspace{18\baselineskip}
($z-1$ is a line parallel to $z$, going from the point $P-1$ to $P^{\prime}-1$). Evidently we need only add to the above system the lines drawn from $2x+1+2yi$ to $2x+1+(2y+1)i$, regarding their left sides as positive and their right sides as negative, to recognize in $Sz$ the number of all intersections of $z$ with this double system of straight lines. We further have
\[
\begin{aligned}
T(-z)&=-T(z+i)\\
T(z)+T(z+i)&=[\tfrac12x]-[\tfrac12x^{\prime}]\\
S(z+1)&=-Sz\\
S(z+i)&=-Sz+LP+L^{\prime\prime\prime}P-LP^{\prime}-L^{\prime\prime\prime}P^{\prime}\\
S(z+1+i)&=Sz-LP+L^{\prime\prime\prime}P+LP^{\prime}+L^{\prime\prime\prime}P^{\prime}\\
Siz&=Sz-LP+LP^{\prime}\\
S(-z)&=Sz-LP-L^{\prime\prime\prime}P+LP^{\prime}+L^{\prime\prime\prime}P^{\prime}\\
S(-iz)&=Sz+L^{\prime}P-L^{\prime}P^{\prime}
\end{aligned}
\]

\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[2]{Art. #1}{en-nachlass-biquadratic-II-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\Article{1}
We consider two kinds of points in the plane: first, those corresponding to integers; second, those determined by multiplying integers by the quantity $Q=\frac{m}{2M}$. We can distinguish them by calling them points of the first order and points of the second order.

\Article{2}
Joining each point of the second order to its four neighbours by straight lines, which we shall call \emph{ligatures}, divides the whole plane into infinitely many squares. The points of the first order lie partly inside these squares, partly on the ligatures between their
\SourceLeaf{338}

endpoints, and partly at the endpoints of the ligatures, the last case occurring when they are also points of the second order. If $kQ$ is such a point, then, provided $m,M$ have no common divisor and are both odd, $k$ must be divisible by $M$.

\Article{3}
For ligatures we can also distinguish the starting point from the endpoint, and thus $PQ$ from $QP$, or in some cases set this distinction aside. We call two such ligatures opposite. In general, the most convenient way to denote ligatures is by their starting points and endpoints, which may if desired be enclosed in brackets. The ligature opposite to a given one shall be indicated by a double overline: $QP=\overline{\overline{PQ}}$.

\Needspace{13\baselineskip}
\Article{4}
Each of the squares in question is enclosed by four such ligatures
\[
\begin{gathered}
\{kQ,(k+1)Q\},\ \{(k+1)Q,(k+1+i)Q\},\\
\{(k+1+i)Q,(k+i)Q\},\ \{(k+i)Q,kQ\}\dotsfour\Omega
\end{gathered}
\]
to whose right it lies. Here it is important to consider the form of the number $k$. We distinguish four kinds of squares according as $k\equiv0,1,1+i,i\ (\mathrm{mod.}\ 2)$, and use the numbers $0,1,2,3$, which we call the respective intensors of the squares.

\Article{5}
We assign to the ligatures the same intensors as those of the squares lying to their right.

\Article{6}
We must now consider another, larger square $\Omega^{\prime}$, namely the one obtained when the square indicated in $4$ for $k=0$ is multiplied by $M$: it is therefore bounded by the straight lines $\mu,\mu^{\prime},\mu^{\prime\prime},\mu^{\prime\prime\prime}$
\[
\{0,\tfrac12m\},\ \{\tfrac12m,\tfrac12(1+i)m\},\ \{\tfrac12(1+i)m,\tfrac12im\},\ \{\tfrac12im,0\}
\]
It consists of complete squares $\Omega$ and pieces of such squares. Add up
\SourceLeaf{339}

all points of the first order inside it, taking for each point the intensor of the square $\Omega$ in which it lies. This sum, or its least residue modulo $4$, is called the decident of $M$ for the modulus $m$, and determines the biquadratic modality of $M$ with respect to this modulus.

\Article{7}
We divide the square $\Omega^{\prime}$ into $5$ pieces as follows. Join the point $0$ to $\frac14(1+i)(m-1)$ by the line $\lambda$, which is to run entirely along ligatures inside $\Omega^{\prime}$. Let
\[
\tfrac12m+i\lambda=\lambda^{\prime},\quad\tfrac12(1+i)m-\lambda=\lambda^{\prime\prime},\quad\tfrac12im-i\lambda=\lambda^{\prime\prime\prime}
\]
These $4$ lines therefore run from the corners of the square $\Omega^{\prime}$ into its interior and end at the four corners of the innermost square. Its intensor will be $0$ if $m\equiv1\ (\mathrm{mod.}\ 2+2i)$; let the ligatures of this square be $\nu,\nu^{\prime},\nu^{\prime\prime},\nu^{\prime\prime\prime}$.

The $5$ pieces will therefore be bounded by
\[
\begin{array}{rll}
\mathrm{I}.&\ldots&\mu,\ \lambda^{\prime},\ \overline{\overline\nu},\ \overline{\overline\lambda}\\
\mathrm{II}.&\ldots&\mu^{\prime},\ \lambda^{\prime\prime},\ \overline{\overline{\nu^{\prime}}},\ \overline{\overline{\lambda^{\prime}}}\\
\mathrm{III}.&\ldots&\mu^{\prime\prime},\ \lambda^{\prime\prime\prime},\ \overline{\overline{\nu^{\prime\prime}}},\ \overline{\overline{\lambda^{\prime\prime}}}\\
\mathrm{IV}.&\ldots&\mu^{\prime\prime\prime},\ \lambda,\ \overline{\overline{\nu^{\prime\prime\prime}}},\ \overline{\overline{\lambda^{\prime\prime\prime}}}\\
\mathrm{V}.&\multicolumn{2}{l}{\text{the inner square }\nu,\ \nu^{\prime},\ \nu^{\prime\prime},\ \nu^{\prime\prime\prime}}
\end{array}
\]
The decident is therefore the enumeration of all points of the first order in I. II. III. IV.

\Article{8}
For brevity, the intensor of any point shall mean the intensor of the square in which it lies, and shall be expressed by a prefixed $\Upsilon$.

\Article{9}
The decident is therefore
\[
\Sigma\Upsilon P+\Sigma\Upsilon P^{\prime}+\Sigma\Upsilon P^{\prime\prime}+\Sigma\Upsilon P^{\prime\prime\prime}
\]
where $P$ denotes all points in I., and so on.

\SourceLeaf{340}

\Article{10}
We now also consider the region $\mathrm{VI}=-i\mathrm{IV}$, which lies outside $\Omega^{\prime}$, but adjoins I along $\mu$ and together with it forms the region $\omega$, consisting of $AA+BB$ complete squares. If $\Pi$ denotes all integer points, and $\Pi^{\prime}$ all integer points increased by $\frac12i$, in this region, it is easy to prove that the decident
\[
\begin{aligned}
={}&\Sigma\Upsilon\Pi-\Sigma\Upsilon\Pi^{\prime}+\text{number of all integer points inside VI}\\
&-\text{number of all half-points inside VI.}
\end{aligned}
\]

\Article{11}
Imagine straight lines drawn from each integer point $k$ to $k+\frac12i$, their right sides regarded as positive and their left sides as negative. Let $l$ be a line, and let $Sl$ denote the sum of all intersections of $l$ with this system of lines, counting positively those where $l$ passes from the negative side to the positive, and negatively the opposite intersections. The decident then has the following expression:
\[
\Sigma(\Upsilon l\pdot Sl)+\Sigma Sl^{\prime}-S\mu
\]

Here $l$ denotes all ligatures of the squares in $\omega$ (always taken so that the squares lie to their right), and $l^{\prime}$ denotes the ligatures on the boundary of the figure $\omega$ between $0$ and $\frac12m$, hence outside $\Omega^{\prime}$.

All ligatures $l$ consist of
\begin{enumerate}
\item[1)] $l^{\prime}$;
\item[2)] $l^{\prime\prime}$, the boundary ligatures inside $\Omega^{\prime}$, hence $\lambda^{\prime},\overline{\overline\nu},\overline{\overline\lambda}$;
\item[3)] $l^{\prime\prime\prime}$, which lie in the interior of $\omega$.
\end{enumerate}
\Needspace{27\baselineskip}
If $l$ were allowed to range over all ligatures inside $\omega$ or on the boundary of this figure, insofar as they start at points $\frac{km}{2M}$ such that $k$ is divisible by $1+i$, the decident would be
\[
=\Sigma\alpha\pdot Sl-S\mu
\]

\begin{list}{}{\setlength{\labelwidth}{5em}\setlength{\leftmargin}{5.5em}}
\item[where $\alpha=1$] for all ligatures in the interior of $\omega$;
\item[$\alpha=\Upsilon l+1$] for all boundary ligatures outside $\Omega^{\prime}$ whose direction follows the boundary running from $0$ to $\frac12m$;
\end{list}

\SourceLeaf{341}

\begin{list}{}{\setlength{\labelwidth}{9em}\setlength{\leftmargin}{9.5em}}
\item[$\alpha=-(\Upsilon\overline{\overline\lambda}+1)=-\Upsilon l$] for all those on this boundary running in the opposite direction;
\item[$\alpha=\Upsilon l$] for all boundary ligatures inside $\Omega^{\prime}$ directed towards $0$;
\item[$\alpha=-\Upsilon l+1$] for all boundary ligatures inside $\Omega^{\prime}$ directed away from $0$.
\end{list}

\Article{12}
We can now combine all the $l$ that occur (in the last manner) in pairs, namely $l$ with $\overline{\overline{\frac12m-l}}$, which we shall call associated ligatures. A single one is excepted, standing isolated or identical with its associated ligature, namely the one running from
\[
\tfrac12(M-1)\pdot\frac{m}{2M}\quad\text{to}\quad\tfrac12(M+1)\frac{m}{2M}
\]
For associated ligatures, $\alpha$ is always the same.
\BookRule{.3\textwidth}

\clearpage
\par\bigskip\Needspace{7\baselineskip}
\pdfbookmark[1]{Theory of Biquadratic Residues. III}{en-nachlass-biquadratic-III}
\begin{center}[III.]\par\medskip\textsc{Theory of Biquadratic Residues.}\end{center}
\BookRule{.08\textwidth}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[2]{Art. #1}{en-nachlass-biquadratic-III-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\Article{1}
The least residues for the modulus $m=a+bi$ are the complex integers $\mu=\alpha+\beta i$ for which $\frac{\mu}{m}=x+yi$ has $x$ and $y$ positive and less than $1$. The residue $0$ is included as well\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{and, if $a$ and $b$ happen to have a common divisor $e$, the numbers $\frac{m}{e},\frac{2m}{e},\frac{3m}{e}\dotstwo\frac{(e-1)m}{e}$. For now, however, we shall leave this case out of the investigation.}\endgroup. Their number is $=aa+bb$.

\Article{2}
If $aa+bb$ is odd, $aa+bb$ is of the form $4n+1$. On excluding the least residue $0$, the others fall into four classes. In the first class $f$ we place those for which $x$ and $y$ are less than $\frac12$,
\SourceLeaf{342}
\[
\begin{array}{lcll}
\text{the second}&f^{\prime}&\text{where }x>\tfrac12,&y<\tfrac12\\
\text{third}&f^{\prime\prime}&x>\tfrac12,&y>\tfrac12\\
\text{fourth}&f^{\prime\prime\prime}&x<\tfrac12,&y>\tfrac12
\end{array}
\]
All the residues are obtained
\[
\begin{array}{rcl}
f^{\prime}&\text{from}&if+m\\
f^{\prime\prime}&\text{from}&-f+(1+i)m\\
f^{\prime\prime\prime}&\text{from}&-if+im
\end{array}
\]

\Article{3}
Let $M$ be another number with no factor in common with $m$. Then
\[
M^{aa+bb-1}\equiv1\ (\mathrm{mod.}\ m)
\]
holds; consequently $M^{\frac14(aa+bb-1)}$ is either $\equiv1$, or $\equiv i$, or $\equiv-1$, or $\equiv-i$, that is, $\equiv i^{\varepsilon}$, where $\varepsilon$ represents one of the four numbers $0,1,2,3$. In the first case $M$ is a biquadratic residue of $m$, and hence also a quadratic residue. In the third case $M$ is a quadratic residue but not a biquadratic residue; in the second and fourth cases it is both a quadratic and a biquadratic nonresidue. We call this $\varepsilon$, on which the biquadratic character of the number $M$ with respect to the modulus $m$ depends, the decident of $M$ for the modulus $m$. Induction gives the following beautiful theorem. “If $M$ and $m$ are odd primes of the form $1+(2+2i)\mu$, where $\mu$ is an integer, the difference between the two decidents, that of $M$ for the modulus $m$ and that of $m$ for the modulus $M$, is either $=0$ or $=2$; the former when at least one of the numbers $m,M$ is of the form $1+4N$, the latter when both are of the form $1+2i+4N$.” This reciprocity theorem is analogous to the one for quadratic residues among real numbers alone.

\Article{4}
Multiply all the numbers $f$ by $M$ and find their least residues for the modulus $m$. If among them there are
\[
\begin{array}{cll}
\alpha&\text{belonging to }f&\text{}\\
\beta&f^{\prime}&\\
\gamma&f^{\prime\prime}&\\
\delta&f^{\prime\prime\prime}&
\end{array}
\]
then $\varepsilon\equiv\beta+2\gamma+3\delta\ (\mathrm{mod.}\ 4)$.

\SourceLeaf{343}
Proof. Let the collection of those numbers in $f$ whose products with $M$ give residues belonging to $f$ be $g$; let the collection of those whose products give residues from $f^{\prime}$ be $g^{\prime}$, and similarly $g^{\prime\prime}\pdot g^{\prime\prime\prime}$. Then the least residues of
\[
-ig^{\prime}M,\quad -g^{\prime\prime}M,\quad ig^{\prime\prime\prime}M
\]
are all contained in $f$ and are distinct both from one another and from the least residues of the products $gM$. Consequently the product of all
\[
gM,\quad -ig^{\prime}M,\quad -g^{\prime\prime}M,\quad +ig^{\prime\prime\prime}M
\]
is congruent to the product of all $f$, and hence also to the product of all $g,g^{\prime},g^{\prime\prime},g^{\prime\prime\prime}$. But that product equals the product of all $g,g^{\prime},g^{\prime\prime},g^{\prime\prime\prime}$ multiplied by
\[
M^{\alpha}\pdot(-iM)^{\beta}\pdot(-M)^{\gamma}\pdot(iM)^{\delta}
\]
so this last product is $\equiv1$
\[
\begin{aligned}
\text{therefore}\qquad&M^{\alpha+\beta+\gamma+\delta}(-i)^{\beta}(-1)^{\gamma}i^{\delta}\equiv1\\
\text{or}\qquad&M^{\alpha+\beta+\gamma+\delta}\equiv i^{\beta}(-1)^{\gamma}(-i)^{\delta}\equiv i^{\beta+2\gamma+3\delta}
\end{aligned}
\]
from which the theorem follows directly.

\Article{5}
It is easy to decide whether the least residue of a number $N$ for the modulus $m$ belongs to the class $f,f^{\prime},f^{\prime\prime}$ or $f^{\prime\prime\prime}$. If $\omega$ is the integer contained in $\frac{N}{m}$, that residue is $=N-\omega m$ and therefore belongs to $f,f^{\prime},f^{\prime\prime}$, according as, on putting
\[
\frac{N}{m}-\omega=x+iy
\]
we have
\[
\begin{array}{ll}
x<\tfrac12,&y<\tfrac12\\
x>\tfrac12,&y<\tfrac12\\
x>\tfrac12,&y>\tfrac12\\
x<\tfrac12,&y>\tfrac12
\end{array}
\]
In these $4$ cases the integer contained in $\frac{2N}{m}$ is, in the same order, as follows:
\SourceLeaf{344}
\[
\begin{array}{l}
2\omega\\
2\omega+1\\
2\omega+1+i\\
2\omega+i
\end{array}
\]
It follows that the least residue of $N$ for the modulus $m$ belongs to $f,f^{\prime},f^{\prime\prime},f^{\prime\prime\prime}$ according as, on writing the integer contained in $\frac{2N}{m}$ as $=\xi+\eta i$, we have
\[
\begin{array}{ll}
\xi\ \text{even}&\eta\ \text{even}\\
\xi\ \text{odd}&\eta\ \text{even}\\
\xi\ \text{odd}&\eta\ \text{odd}\\
\xi\ \text{even}&\eta\ \text{odd}
\end{array}
\]

\Article{6}
The decident of $M$ for the modulus $m$ is therefore found as follows. Find the integers contained in each of the individual $\frac{2fM}{m}$. Writing these generally as $x+yi$, disregard entirely those for which $x$ and $y$ are both even; count one for each for which $x$ is odd and $y$ even, take two for each for which $x$ and $y$ are both odd, and three for each for which $x$ is even and $y$ odd. Take the least residue modulo $4$ of the sum of all these numbers; it is the required decident. We express this as
\[
\mathrm{Dec.}\frac{M}{m}=\Sigma n
\]
where $[\frac{2fM}{m}]=x+yi$, and we put $n=0$ when $x$ is even and $y$ even
\[
\begin{array}{cll}
1&x\ \text{odd}&y\ \text{even}\\
2&x\ \text{odd}&y\ \text{odd}\\
3&x\ \text{even}&y\ \text{odd}
\end{array}
\]
For brevity we shall denote $n$ by the characteristic $\Theta$, $n=\Theta\frac{2fM}{m}$\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{To decide which class $M$ belongs to with respect to $m$, choose those values of $k$ (among the numbers $1,2,3\ldots p-1$) for which $[\frac{2km^{\prime}M}{p}]$ is even, and add $-\Sigma[\frac{2km^{\prime}}{p}]^2$. If $k$ is taken only up to $\frac12p$, the sum to be taken is
\[
-\Sigma\{[\frac{2km^{\prime}M}{p}]^2+[\frac{2km^{\prime}}{p}]^2\}
\]
for those values of $[\frac{2km^{\prime}M}{p}]$ that are divisible by $1+i$.}\endgroup.

\clearpage
\SourceLeaf{345}
\par\medskip\Needspace{4\baselineskip}\pdfbookmark[2]{Art. 7. 8.}{en-nachlass-biquadratic-III-art-7-8}\centerline{\textbf{7. 8.}}\nobreak\smallskip
This rule is general, whatever number $M$ denotes. For the case that will be the immediate subject of our investigation, where $M$ is assumed to be odd and of the form $1+(2+2i)N$, a slightly modified rule is more convenient.

Suppose the numbers $f$ are again divided into $4$ classes. In the first we place the $(h)$, whose doubles are also found in $f$; in the second, $h^{\prime}$, we count those whose doubles $2h^{\prime}$ belong to $f^{\prime}$; similarly, $h^{\prime\prime}$ and $h^{\prime\prime\prime}$ denote those whose doubles belong to $f^{\prime\prime}$ and $f^{\prime\prime\prime}$. Thus the decident $\varepsilon$ is
\[
\varepsilon=\Sigma\Theta\frac{2hM}{m}+\Sigma\Theta\frac{2h^{\prime}M}{m}+\Sigma\Theta\frac{2h^{\prime\prime}M}{m}+\Sigma\Theta\frac{2h^{\prime\prime\prime}M}{m}
\]
We call the collection of all $2h$ and $-2h^{\prime\prime}+(1+i)m$ $H$

and the collection of all $-i(2h^{\prime}-m)$ and $i(2h^{\prime\prime\prime}-im)$ $H^{\prime}$

Thus $H$ and $H^{\prime}$ comprise all $f$; the former are the even ones, the latter the odd ones.

The following relations must also be applied
\[
\begin{aligned}
\Theta iN&=1+\Theta N\\
\Theta(-N)&=2+\Theta N\\
\Theta(-iN)&=3+\Theta N\\
\Theta(N+1)&=1-\Theta N\\
\Theta(N+1+i)&=2+\Theta N\\
\Theta(N+i)&=3-\Theta N
\end{aligned}
\]
consequently
\[
\begin{aligned}
\Theta\frac{(-2h^{\prime}i+mi)M}{m}&=3-\Theta\frac{-2h^{\prime}iM}{m}=-\Theta\frac{2h^{\prime}M}{m}\\
\Theta\frac{(-2h^{\prime\prime}+m(1+i))M}{m}&=2+\Theta\frac{-2h^{\prime\prime}M}{m}=\Theta\frac{2h^{\prime\prime}M}{m}\\
\Theta\frac{(2h^{\prime\prime\prime}i+m)M}{m}&=1-\Theta\frac{2h^{\prime\prime\prime}iM}{m}=-\Theta\frac{2h^{\prime\prime\prime}M}{m}
\end{aligned}
\]
and
\[
\begin{aligned}
\varepsilon={}&\Sigma\Theta\frac{2hM}{m}-\Theta\frac{(-2h^{\prime}i+mi)M}{m}\\
&+\Theta\frac{(-2h^{\prime\prime}+m(1+i))M}{m}-\Theta\frac{(2h^{\prime\prime\prime}i+m)M}{m}\\
={}&\Sigma\Theta\frac{HM}{m}-\Sigma\Theta\frac{H^{\prime}M}{m}
\end{aligned}
\]

\SourceLeaf{346}
or
\[
\varepsilon=\Sigma\pm\Theta\frac{fM}{m}
\]
where the upper sign is to be taken for even $f$, the lower for odd.

\Article{9}
Let, in general, $f=\xi+\eta i$. The numbers $\xi,\eta$ are restricted within certain bounds by the condition that $f$ be a least residue of $m$, or that, on putting $\frac{f}{m}=x+yi$, $x$ and $y$ must lie between the bounds $0$ and $\frac12$. Definite rules for these bounds could easily be given by distinguishing the different cases. If we give $\eta$ a particular value, $\xi$ will in turn have its particular bounds. For example, if we assume that $a$ is negative and $b$ positive, then, since
\[
\begin{aligned}
x&=\frac{a\xi+b\eta}{aa+bb}\\
y&=\frac{a\eta-b\xi}{aa+bb}
\end{aligned}
\]
the following conditions must hold:
\[
\begin{array}{rll}
\mathrm{I.}&\text{for }x\text{ to be positive}&\xi<-\frac{b}{a}\eta\\[3pt]
\mathrm{II.}&\text{for }y\text{ to be positive}&\xi<\frac{a}{b}\eta\\[3pt]
\mathrm{III.}&\text{for }x<\frac12\text{ to hold}&\xi>\frac{aa+bb-2b\eta}{2a}\\[3pt]
\mathrm{IV.}&\text{for }y<\frac12\text{ to hold}&\xi>\frac{2a\eta-aa-bb}{2b}
\end{array}
\]

For positive $\eta$, the second condition already includes the first; for negative $\eta$, the reverse holds. Likewise, the third condition is already contained in the fourth,
\[
\begin{array}{ll}
\text{if}&\eta<\tfrac12(a+b)\\
\text{and conversely if}&\eta>\tfrac12(a+b)
\end{array}
\]

We do not, however, need to consider separately all eight cases that can occur here. For a particular value of $\eta$, we merely denote the smaller bound of $\xi$ by $\xi^{0}$, the larger by $\xi^{00}$, and remark only that at these boundary values one always has either $x=0,y=0,x=\frac12,y=\frac12$, and specifically that the following must hold:
\SourceLeaf{347}
\[
\begin{array}{l|l|l}
\text{if}&\text{at the \emph{upper} bound}&\text{at the \emph{lower} bound}\\
a\text{ pos. }b\text{ positive}&x=\frac12\text{ or }y=0&x=0\text{ or }y=\frac12\\
a\text{ neg. }b\text{ positive}&x=0\text{ or }y=0&x=\frac12\text{ or }y=\frac12\\
a\text{ neg. }b\text{ negative}&x=0\text{ or }y=\frac12&x=\frac12\text{ or }y=0\\
a\text{ pos. }b\text{ negative}&x=\frac12\text{ or }y=\frac12&x=0\text{ or }y=0
\end{array}
\]
For brevity we shall distinguish these four cases by saying that, in the first, $m$ belongs to the first quadrant, in the second to the second, and so on.

\Article{10}
We now wish to examine more closely the sum of all $\pm\Theta\frac{fM}{m}$ for which $\eta$ has a particular value. As $\xi$ gradually increases continuously from its smallest value $\xi^{0}$ to its largest $\xi^{00}$,
\[
\frac{(\xi+\eta i)M}{m}=X+Yi
\]
will also change according to the law of continuity. If $\frac{M}{m}$ lies in the first quadrant, both $X$ and $Y$ will keep increasing; if $\frac{M}{m}$ lies in the second quadrant, $X$ will keep decreasing and $Y$ increasing. In the third quadrant the reverse of the first case occurs, and in the fourth the reverse of the second. But the integer contained in $X+iY$ will change in jumps, as either $[X]$ or $[Y]$ changes by one unit. Let the values of $\xi$ at which such a transition occurs, that is, at which either $X$ or $Y$ becomes an integer, be, in order,
\[
\xi^{\prime},\ \xi^{\prime\prime},\ \xi^{\prime\prime\prime}\dotsfour\xi^n
\]

Here it must be remarked that neither these values nor $\xi^{0}$ and $\xi^{00}$ can be integers, except for $\eta=0$, when either $\xi^{0}$ or $\xi^{00}=0$. Now let
\[
\begin{aligned}
\Theta\frac{(\xi^{\prime}+\eta i)M}{m}-\Theta\frac{(\xi^{0}+\eta i)M}{m}&=\delta^{\prime}\quad\text{(to be expressed differently)}\\
\Theta\frac{(\xi^{\prime\prime}+\eta i)M}{m}-\Theta\frac{(\xi^{\prime}+\eta i)M}{m}&=\delta^{\prime\prime}\\
&\text{etc.}\\
\Theta\frac{(\xi^{00}+\eta i)M}{m}-\Theta\frac{(\xi^{n-1}+\eta i)M}{m}&=\delta^n
\end{aligned}
\]
\SourceLeaf{348}
Then it is easy to see, since between $\xi^{0}$ and $\xi^{\prime}$ there lie $[\frac12\xi^{\prime}]-[\frac12\xi^{0}]$ even integers and $[\frac12\xi^{\prime}+\frac12]-[\frac12\xi^{0}+\frac12]$ odd integers, and so on, that, considering only the particular value of $\eta$,
\[
\begin{aligned}
(\pm1)\Sigma\Theta\frac{fM}{m}
={}&\{[\tfrac12\xi^{\prime}]-[\tfrac12\xi^{0}]-[\tfrac12\xi^{\prime}+\tfrac12]+[\tfrac12\xi^{0}+\tfrac12]\}\\
&\qquad\pdot\Theta\frac{(\xi^{0}+\eta i)M}{m}\\
&+\{[\tfrac12\xi^{\prime\prime}]-[\tfrac12\xi^{\prime}]-[\tfrac12\xi^{\prime\prime}+\tfrac12]+[\tfrac12\xi^{\prime}+\tfrac12]\}\\
&\qquad\pdot\{\Theta\frac{(\xi^{0}+\eta i)M}{m}+\delta^{\prime}\}\\
&+\{[\tfrac12\xi^{\prime\prime\prime}]-[\tfrac12\xi^{\prime\prime}]-[\tfrac12\xi^{\prime\prime\prime}+\tfrac12]+[\tfrac12\xi^{\prime\prime}+\tfrac12]\}\\
&\qquad\pdot\{\Theta\frac{(\xi^{0}+\eta i)M}{m}+\delta^{\prime}+\delta^{\prime\prime}\}\\
&+\text{etc.}\\
&+\{[\tfrac12\xi^{00}]-[\tfrac12\xi^n]-[\tfrac12\xi^{00}+\tfrac12]+[\tfrac12\xi^n+\tfrac12]\}\\
&\qquad\pdot\{\Theta\frac{(\xi^{0}+\eta i)M}{m}+\delta^{\prime}+\delta^{\prime\prime}+\dotstwo+\delta^n\}
\end{aligned}
\]
\[
\begin{aligned}
={}&-([\tfrac12\xi^{0}]-[\tfrac12\xi^{0}+\tfrac12])\pdot\Theta\frac{(\xi^{0}+\eta i)M}{m}\\
&-([\tfrac12\xi^{\prime}]-[\tfrac12\xi^{\prime}+\tfrac12])\pdot\delta^{\prime}\\
&-([\tfrac12\xi^{\prime\prime}]-[\tfrac12\xi^{\prime\prime}+\tfrac12])\pdot\delta^{\prime\prime}\\
&-\text{etc.}\\
&-([\tfrac12\xi^n]-[\tfrac12\xi^n+\tfrac12])\pdot\delta^n\\
&+([\tfrac12\xi^{00}]-[\tfrac12\xi^{00}+\tfrac12])\pdot\Theta\frac{(\xi^{00}+\eta i)M}{m}
\end{aligned}
\]
(where the upper sign applies for even $\eta$, the lower for odd.)

\Needspace{17\baselineskip}The numbers $\delta^{\prime},\delta^{\prime\prime},\delta^{\prime\prime\prime}$, and so on, can have no values other than $+1$ and $-1$. The value $+1$ is obtained by $\delta^{\prime}$ when, denoting the values of $X,Y$ belonging to $\xi^{\prime}$ by $X^{\prime},Y^{\prime}$,
\[
\begin{array}{l|l}
\frac{M}{m}\text{ in quadrant 1.}&\frac{M}{m}\text{ in quadrant 2.}\\
X^{\prime}\text{ even integer}&X^{\prime}\text{ even integer}\\
\text{and }[Y]\text{ odd}&[Y]\text{ even}\\\hline
Y^{\prime}\text{ even integer}&Y^{\prime}\text{ even integer}\\
\text{and }[X]\text{ even}&[X]\text{ even}
\end{array}
\]
\[
\begin{array}{l|l}
\frac{M}{m}\text{ in quadrant 3.}&\frac{M}{m}\text{ in quadrant 4.}\\
X^{\prime}\text{ even integer}&X^{\prime}\text{ even integer}\\
\text{and }[Y]\text{ even}&[Y]\text{ odd}\\\hline
Y^{\prime}\text{ even integer}&Y^{\prime}\text{ even integer}\\
\text{and }[X]\text{ odd}&[X]\text{ odd}
\end{array}
\]

\SourceLeaf{349}
Whenever one of these conditions changes to its opposite, $\delta=-1$; whenever both change, $\delta=+1$ remains.

\Article{11}
The following formulas provide a more convenient overview of these calculations:
\[
\begin{aligned}
\text{here }m&=a+bi,\qquad aa+bb=d\\
M&=A+Bi,\qquad AA+BB=D\\
\frac{dM}{m}&=\alpha+\beta i,\qquad\alpha=aA+bB,\quad\beta=aB-bA\\
\frac{\xi+i\eta}{m}&=x+iy,\qquad M(x+iy)=X+iY
\end{aligned}
\]

If $\eta$ and $X$ are given, then
\[
\begin{array}{rl}
1.&\xi=\frac{\beta\eta}{\alpha}+\frac{dX}{\alpha}\\[3pt]
2.&Y=\frac{D\eta}{\alpha}+\frac{\beta X}{\alpha}
\end{array}
\]
If $\eta$ and $Y$ are given, then
\[
\begin{array}{rl}
3.&\xi=-\frac{\alpha\eta}{\beta}+\frac{dY}{\beta}\\[3pt]
4.&X=-\frac{D\eta}{\beta}+\frac{\alpha Y}{\beta}
\end{array}
\]
If $\eta$ and $x$ are given, then
\[
\begin{array}{rl}
5.&\xi=-\frac{b\eta}{a}+\frac{dx}{a}\\[3pt]
6.&X=-\frac{B\eta}{a}+\frac{\alpha x}{a}\\[3pt]
7.&Y=\frac{A\eta}{a}+\frac{\beta x}{a}
\end{array}
\]
If $\eta$ and $y$ are given, then
\[
\begin{array}{rl}
8.&\xi=\frac{a\eta}{b}-\frac{dy}{b}\\[3pt]
9.&X=\frac{A\eta}{b}-\frac{\alpha y}{b}\\[3pt]
10.&Y=\frac{B\eta}{b}-\frac{\beta y}{b}
\end{array}
\]

\Article{12}
The rule of Article $10$ can now be expressed as follows. Giving $\eta$ a particular value, we have
\[
\Sigma\pm\Theta\frac{fM}{m}=k^{0}\Theta(X^{0}+Y^{0}i)-k^{00}\Theta(X^{00}+Y^{00}i)+\Sigma k
\]

\SourceLeaf{350}
Here $k^{0}=0$ when $[\xi^{0}]$ is even; $k^{0}=+1$ when $[\xi^{0}]$ is odd and $\eta$ even; $k^{0}=-1$ when $[\xi^{0}]$ is odd and $\eta$ odd. $k^{00}$ is determined in the same way by $[\xi^{00}]$ and $\eta$. Finally, $\Sigma k$ is a sum of as many numbers as there are, between $\xi=\xi^{0}$ and $\xi=\xi^{00}$, integer values of $X$ or $Y$; in each case $k=0$ when the corresponding $[\xi]$ is even, and $=\pm1$ when $[\xi]$ is odd. The sign is determined as follows. If $X$ is an integer, then $k=1$ when all the following hold:
\[
\begin{array}{ll}
\eta&\text{even}\\
X&\text{even}\\
\relax[Y]&\text{even}\\
\frac{M}{m}&\text{in the second or third quadrant, i.e. }\alpha\text{ negative}
\end{array}
\]

If one or three of these conditions are absent, then $k=-1$; if two or all four are absent, $k=1$ remains. If, on the other hand, $Y$ is an integer, then $k=1$ when all, two, or none of the $4$ conditions
\[
\begin{array}{ll}
\eta&\text{even}\\
Y&\text{even}\\
\relax[X]&\text{even}\\
\frac{M}{m}&\text{in the first or second quadrant, i.e. }\beta\text{ positive}
\end{array}
\]
are satisfied.

\Article{13}
We must now consider separately the cases in which $\xi^{0}$ or $\xi^{00}$ (or $X^{0},Y^{0},X^{00},Y^{00}$) is an integer. There are four cases to distinguish here, taking $a$ and $A$ to be odd.

I. If $m$ lies in the first quadrant, then for $x=\frac12,y=0$, $\eta=\frac12b$ is an integer. Then $Y^{00}=\frac12B$ is an integer, and $\Theta(X^{00}+Y^{00}i)$ will be $=\Theta(\frac12A+\frac12Bi)$ only when $\beta$ is negative. When $\beta$ is positive, $\Theta(\frac12A+(\frac12B-1)i)$ is to be taken instead.

II. If $m$ lies in the second quadrant, then for $x=0,y=0$ one has $\eta=0$. For this value of $\eta$, $X^{00}=0,Y^{00}=0$. This gives

\SourceLeaf{351}
\[
\begin{array}{rll}
\Theta(X^{00}+Y^{00}i)=&2,&\text{according as }\dfrac{M}{m}\text{ lies in quadrant }1.\\
&3,&\hfill2.\\
&0&\hfill3.\\
&1&\hfill4.\text{, and }k^{00}=1
\end{array}
\]

III. If $m$ lies in the third quadrant, then for $x=\frac12,y=0$, $\eta=\frac12b$ is an integer, for which $X^{0}+Y^{0}i=\frac12A+\frac12Bi$. Then put
\[
\Theta(X^{0}+Y^{0}i)=\Theta(\tfrac12A+(\tfrac12B-1)i)
\]
whenever $\beta$ is negative.

IV. If $m$ lies in the fourth quadrant, then for $\eta=0$ put
$\Theta(X^{0}+Y^{0}i=0,1,2,3$, according as $\frac{M}{m}$ lies in quadrant $1.\ 2.\ 3.\ 4.$;
$k^{0}=0$.

\Article{14}
The preceding investigations now yield the following determination of the decident.

Collect all values of $x$ and $y$ that lie \emph{within} the bounds $0$ and $\frac12$ and for which either $\eta$ and $X$ or $\eta$ and $Y$ are integers. For each $x+iy$, use the rules of Article $12$ to determine the value of $k$.

Further, collect all values on the boundaries, that is, where either $x=0$ or $\frac12$ while $y$ lies \emph{between} $0$ and $\frac12$, or $y=0$ or $=\frac12$ while $x$ lies \emph{between} $0$ and $\frac12$, such that $\eta$ is an integer and $[\xi]$ odd. Determine the corresponding $l$ as follows. Let $\Theta M(x+yi)=\pm\theta$, with the upper sign for even, the lower for odd $\eta$
\[
\begin{array}{c|c|c|c|c}
&\multicolumn{4}{c}{\text{then for }m\text{ in}}\\
\text{for}&\text{quadrant }1.&\text{quadrant }2.&\text{quadrant }3.&\text{quadrant }4.\\
y=0&l=-\theta&l=-\theta&l=+\theta&l=+\theta\\
x=\frac12&l=-\theta&l=+\theta&l=+\theta&l=-\theta\\
y=\frac12&l=+\theta&l=+\theta&l=-\theta&l=-\theta\\
x=0&l=+\theta&l=-\theta&l=-\theta&l=+\theta
\end{array}
\]

\SourceLeaf{352}
More briefly,
\[
l=\pm\theta,
\]
\[
\begin{array}{ll}
\text{the sign is the same as that of }a&\text{if }x=0\\
\text{the opposite}&\text{if }x=\frac12\\
\text{the same as that of }b&\text{if }y=\frac12\\
\text{the opposite}&\text{if }y=0
\end{array}
\]

\Needspace{22\baselineskip}To $\Sigma k+\Sigma l$ one must then add
\begingroup\setlength{\arraycolsep}{1pt}
\[
\left.\begin{array}{ll}
\text{if }m\text{ lies in the second quadrant:}&2,1,0,3\\
\text{if }m\text{ lies in the fourth quadrant:}&0,
\end{array}\right\}
\begin{array}{l}\text{according as }\frac{M}{m}\text{ lies in quadrant}\\1.\ 2.\ 3.\ 4.\text{}\end{array}
\]\endgroup
if $m$ lies in the first quadrant and $\frac12(a-1)$ is odd,
\[
\begin{array}{ll}
\Theta(\frac12A+(\frac12B-1)i)&\text{if }\beta\text{ positive}\\
\Theta(\frac12A+\frac12Bi)&\text{if }\beta\text{ negative}
\end{array}
\]
if $m$ lies in the third quadrant and $\frac12(a-1)$ is odd,
\[
\begin{array}{ll}
-\Theta(\frac12A+\frac12Bi)&\text{if }\beta\text{ positive}\\
-\Theta(\frac12A+(\frac12B-1)i)&\text{if }\beta\text{ negative.}
\end{array}
\]
\BookRule{.3\textwidth}

\clearpage
\par\bigskip\pdfbookmark[0]{On the Theory of Biquadratic Residues. IV.}{en-nachlass-biquadratic-IV}\hypertarget{en-nachlass-biquadratic-IV}{}\zlabel{en-nachlass-biquadratic-IV}\centerline{\textbf{[IV.]}}\medskip
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{en-nachlass-biquadratic-IV-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\Article{1}
\[
\begin{array}{lll}
\text{Biquadratic residue?}&m=a+bi;&aa+bb=d\\[3pt]
\text{Modulus}&M=A+Bi,&AA+BB=D
\end{array}
\]
\[
\frac{mD}{M}=\mu\qquad
\mu=\alpha+\beta i,\quad\alpha=aA+bB,\quad\beta=Ab-Ba
\]
\[
\xi+\eta i=\pi;\quad\pi m=x+yi=p;\quad\pi M=X+Yi=P
\]
Relations
\[
\begin{array}{lll}
x=a\xi-b\eta&d\xi=ax+by&D\xi=AX+BY\\
y=b\xi+a\eta&d\eta=-bx+ay&D\eta=-BX+AY\\
X=A\xi-B\eta&dX=\alpha x+\beta y&Dx=\alpha X-\beta Y\\
Y=B\xi+A\eta&dY=-\beta x+\alpha y&Dy=\beta X+\alpha Y
\end{array}
\]

\SourceLeaf{353}
\[
\begin{aligned}
\varbeta\xi&=-Bx+bX=Ay-aY\\
\varbeta\eta&=-Ax+aX=-By+bY\\
\alpha\xi&=Ax+aY=By+aX\\
\alpha\eta&=-Bx+aY=Ay-bX
\end{aligned}
\]

Those $\pi$ for which $\xi$ and $\eta$ lie between $0$ and $\frac12$ shall be denoted by $\pi^{0}$, and the corresponding $p$ and $P$ by $p^{0}$ and $P^{0}$; those $\pi$ for which $\eta=0$ and $\xi$ lies between $0$ and $\frac12$, by $\pi^{\prime}$; those for which $\xi=\frac12$ and $\eta$ lies between $0$ and $\frac12$, by $\pi^{\prime\prime}$; those $\pi$ for which $\eta=\frac12$ and $\xi$ lies between $0$ and $\frac12$, by $\pi^{\prime\prime\prime}$; finally, those for which $\xi=0$ and $\eta$ lies between $0$ and $\frac12$, by $\pi^{\prime\prime\prime\prime}$.

The decident of $\frac{m}{M}$ is found as follows:

Collect all \emph{integer} $P^{0}$; the corresponding $x^{0}$ and $y^{0}$ will therefore be fractional. Let the respective intensors of $p^{0}$ be $t^{0}$, that is, the numbers $0,1.\ 2,3$, according as
\[
\begin{array}{lllll}
[x^{0}]&\text{even,}&\text{odd,}&\text{odd,}&\text{even}\\
\relax[y^{0}]&\text{even,}&\text{even,}&\text{odd,}&\text{odd}
\end{array}
\]
The required decident is then $=\Sigma\pm t^{0}$, where the upper sign is to be taken for even $P^{0}$, the lower for odd.

This is the \emph{first} method.

\Needspace{20\baselineskip}\Article{2}
We now wish to arrange the individual $P^{0}$ according to the values of $Y^{0}$. Restricting ourselves to the case in which $a,b,A,B$ are positive, the smallest value is given by $Y^{0}\dotstwo+1$, the largest by $\frac12(A+B-1)$. For each particular value of $Y^{0}$, the values of $X^{0}$ must lie between certain bounds, namely

I. when $A-B$ is positive
\[
\begin{array}{c|c|c}
\text{if}&\text{between}&\text{and}\\
Y<\frac12B&-\frac{BY^{0}}{A}&\frac{AY^{0}}{B}\\[5pt]
Y=\frac12B&-\frac{BB}{2A}&\frac12A\\[5pt]
Y>\frac12B\text{ and }<\frac12A&-\frac{BY^{0}}{A}&-\frac{BY^{0}}{A}+\frac{D}{2A}\\[5pt]
Y>\frac12A&\frac{AY^{0}}{B}-\frac{D}{2B^{0}}&-\frac{BY^{0}}{A}+\frac{D}{2A}
\end{array}
\]

\SourceLeaf{354}
II. When $A-B$ is negative,
\[
\begin{array}{c|c|c}
\text{if}&\text{between}&\text{and}\\
Y<\frac12A&-\frac{BY^{0}}{A}&\frac{AY^{0}}{B}\\[5pt]
Y>\frac12A\text{ and }<\frac12B&\frac{AY^{0}}{B}-\frac{D}{2B}&\frac{AY^{0}}{B}\\[5pt]
Y=\frac12B&\frac{AB-D}{2B}&\frac12A\\[5pt]
Y>\frac12B&\frac{AY^{0}}{B}-\frac{D}{2B}&-\frac{BY^{0}}{A}+\frac{D}{2A}
\end{array}
\]

At the lower bounds either $\xi=0$ or $\eta=\frac12$; at the upper bounds, on the other hand, either $\eta=0$ or $\xi=\frac12$. It is easy to prove that the bounds of $x$ are never integers.

\Needspace{20\baselineskip}\Article{3}
We now wish to express the partial sums for each particular $Y^{0}$ in another way. At the bounds $p$ will have particular values, which may be denoted by $p^*,p^{**}$, and while $X$ changes continuously from one bound to the other, $p$ will pass continuously from $p^*$ to $p^{**}$. But the integer contained in $[p]$ changes here in jumps, with either the real or the imaginary part always changing by one unit. The changes occur at the values of $X$
\[
X^{\prime},\ X^{\prime\prime},\ X^{\prime\prime\prime}\ldots X^\mu
\]
which are already ordered by size and to which the values of $p$
\[
p^{\prime},\ p^{\prime\prime}.\ p^{\prime\prime\prime}\ldots
\]
correspond.

The last $X^\mu$ can also be identical with $X^{**}$ when $\beta$ is positive, or $X^{\prime}$ identical with $X^*$, and so on.

The $x$ are increasing here; thus, when $x^{**}$ is an integer, it is counted as $x^\mu$.

The $y$ are increasing for positive $\beta$; then $y^{**}$ is fully included in the count;
\begin{center}decreasing for negative $\beta$; then $y^*$ is included in the count.\end{center}

\SourceLeaf{355}
Let the intensors of $p^*,p^{**}$ be $\lambda^*$ and $\lambda^{**}$
\[
\begin{array}{rll}
\text{the intensor from }p^{\prime}&\text{up to }p^{\prime\prime}\dotstwo&\lambda^*+\delta^{\prime}\\
p^{\prime\prime}&\text{up to }p^{\prime\prime\prime}\dotstwo&\lambda^*+\delta^{\prime}+\delta^{\prime\prime}\\
p^\mu&\text{up to }p^{**}\dotstwo&\lambda^*+\delta^{\prime}+\delta^{\prime\prime}\dotstwo+\delta^\mu=\lambda^{**}
\end{array}
\]
Then the partial sum, insofar as $Y^{0}$ is even, becomes
\[
\begin{aligned}
={}&\lambda^*(g-h)+(\lambda^*+\delta^{\prime})(g^{\prime}-h^{\prime})\\
&+(\lambda^*+\delta^{\prime}+\delta^{\prime\prime})(g^{\prime\prime}-h^{\prime\prime})+\text{etc.}+\lambda^{**}(g^\mu-h^\mu)
\end{aligned}
\]
where $g$ denotes the number of even $X^{0}$ from $X^*$ to $X^{\prime}$, and $h$ that of the odd ones.

\clearpage\Article{4}
This formula can also be expressed as follows:
\[
\begin{aligned}
&\lambda^*\{[\tfrac12X^*-\tfrac12]-[\tfrac12X^*]\}\\
&+\delta^{\prime}\{[\tfrac12X^{\prime}-\tfrac12]-[\tfrac12X^{\prime}]\}\\
&+\delta^{\prime\prime}\{[\tfrac12X^{\prime\prime}-\tfrac12]-[\tfrac12X^{\prime\prime}]\}\\
&+\text{etc.}\\
&+\delta^\mu\{[\tfrac12X^\mu-\tfrac12]-[\tfrac12X^\mu]\}\\
&-\lambda^{**}\{[\tfrac12X^{**}-\tfrac12]-[\tfrac12X^{**}]\}
\end{aligned}
\]
or by
\[
\lambda^*\varepsilon^*+\delta^{\prime}\varepsilon^{\prime}+\delta^{\prime\prime}\varepsilon^{\prime\prime}+\text{etc.}+\delta^\mu\varepsilon^\mu-\lambda^{**}\varepsilon^{**}
\]
\[
\begin{array}{rll}
\text{where in general }\varepsilon=0&\text{if }[X]\text{ odd}\\
\text{and }=-1&\text{if }[X]\text{ is even and }Y\text{ even}\\
+1&\text{if }[X]\text{ even and }Y\text{ odd.}
\end{array}
\]

For $\delta$, on the other hand, the values are
\[
\begin{array}{ll|rr}
&&\multicolumn{2}{c}{\beta}\\
&&\text{positive}&\text{negative}\\
\text{if }x\text{ an even integer,}&[y]\text{ even}&-1&-1\\
&[y]\text{ odd}&+1&+1\\
x\text{ an odd integer,}&[y]\text{ even}&+1&+1\\
&[y]\text{ odd}&-1&-1\\
y\text{ an even integer,}&[x]\text{ even}&-3&+3\\
&[x]\text{ odd}&-1&+1\\
y\text{ an odd integer,}&[x]\text{ even}&+3&-3\\
&[x]\text{ odd}&+1&-1
\end{array}
\]

\SourceLeaf{356}
\clearpage\Article{5}
From this we derive the following second method of determining the decident.

I. Collect all combinations of integer values of $Y$ and $x$ having the following properties:
\begin{enumerate}
\item that $\xi=\frac{Ax+bY}{\alpha}$ lies between $0$ and $\frac12$, with the second bound included;
\item that $\eta=\frac{-Bx+aY}{\alpha}$ lies between $0$ and $\frac12$, with the first bound included.
\end{enumerate}

II. For these calculate
\[
\begin{aligned}
X&=\frac{Dx+\beta Y}{\alpha}\\[3pt]
y&=\frac{\beta x+dY}{\alpha}
\end{aligned}
\]

III. Omit all those for which $[X]$ is odd, and divide the remaining ones, for which $[X]$ is even, into two classes;

in the first class put those for which, simultaneously,
\[
\begin{array}{l}
Y\text{ even, }x\text{ even, }[y]\text{ even}\\
\text{or where one of these conditions holds;}
\end{array}
\]
in the second class, those for which two of these conditions, or none at all, hold,
\[
\begin{array}{rl}
\text{or in I.}&\text{where }[Y+x+y]\text{ even}\\
\text{II.}&\text{where }[Y+x+y]\text{ odd}
\end{array}
\]
and call the excess of the number in the first class over that in the second $c$.

IV. Collect all combinations of integer values of $Y$ and $y$ having the following properties:
\begin{enumerate}
\item that $\xi=\frac{Ay-aY}{\beta}$ lies between $0$ and $\frac12$, with the first bound included when $\beta$ is negative, the second included when $\beta$ is positive;
\item that $\eta=\frac{-By+bY}{\beta}$ lies between $0$ and $\frac12$, with the first bound included for positive $\beta$, the second for negative.
\end{enumerate}
\BookRule{.3\textwidth}

\clearpage
\SourceLeaf{357}
\par\bigskip\Needspace{7\baselineskip}
\pdfbookmark[1]{On the Theory of Biquadratic Residues. V.}{en-nachlass-biquadratic-V}
\centerline{[V.]}\medskip
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[2]{Art. #1}{en-nachlass-biquadratic-V-art-#1}\centerline{\textbf{[#1.]}}\nobreak\smallskip}
\Article{1}
\[
\begin{array}{lll}
\text{Modulus}&M=A+Bi&AA+BB=D\\
\text{Residue}&m=a+bi,&aa+bb=d
\end{array}
\]
\[
\frac{mD}{M}=\mu=\alpha+\beta i=aA+bB+(Ab-Ba)i
\]
\[
\xi+\eta i=\pi,\quad\pi m=p=x+yi;\quad\pi M=P=X+Yi
\]
$\omega$ is an undetermined infinitely small real positive quantity.

\Article{2}
\begin{center}\emph{Preparation.}\end{center}
I. Collect all $\pi$ for which
\[
\begin{array}{l}
\xi\text{ nonnegative and no greater than }\frac12\\
\eta\text{ positive and less than }\frac12\\
\text{Either }x\text{ or }y\text{ is an integer}\\
\text{Either }X\text{ or }Y\text{ is an integer}
\end{array}
\]
and, for each $\pi$, determine the quantity $\varepsilon$ by the following rule:
\[
\begin{array}{ll}
\text{Let }p^{0}&\text{be the nearest integer divisible by }1+i\text{ to }p\\
P^{0}&\text{be the nearest integer divisible by }1+i\text{ to }P
\end{array}
\]
and put $\varepsilon=\pm1$, where the sign is always the same as the sign of the imaginary part of the quantity
\[
\frac{p-p^{0}}{P-P^{0}}(\alpha-\beta i)
\]

The following are the special rules. First class, $x$ and $X$ integers
\[
\begin{aligned}
\beta\xi&=-Bx+bX\\
\beta\eta&=-Ax+aX\\
\beta y&=-\alpha x+dX\\
\beta Y&=-Dx+\alpha X
\end{aligned}
\]

\SourceLeaf{358}
$\varepsilon=-1$ when $\beta$ is positive, $x$ even, $[y]$ even, $X$ even, $[Y]$ even, or when only an odd number of these conditions holds.

$\varepsilon=+1$ when none or an even number of these conditions holds.

Second class, $y$ and $Y$ integers
\[
\begin{aligned}
\beta\xi&=+Ay-aY\\
\beta\eta&=-By+bY\\
\beta x&=+\alpha y-dY\\
\beta X&=+Dy-\alpha Y
\end{aligned}
\]
$\varepsilon=-1$ when $\beta$ is positive, $[x]$ even, $y$ even, $[X]$ even, $Y$ even, or when an odd number of these conditions holds.

$\varepsilon=+1$ when none or an even number holds.

Third class, $y$ and $X$ integers
\[
\begin{aligned}
\alpha\xi&=+By+aX\\
\alpha\eta&=+Ay-bX\\
\alpha x&=-\beta y+dX\\
\alpha Y&=+Dy-\beta X
\end{aligned}
\]
$\varepsilon=-1$ when $\alpha$ is positive, $[x],y,X,[Y]$ are all even, or when an odd number of these conditions holds.

$\varepsilon=+1$ when none or an even number holds.

Fourth class, $x$ and $Y$ integers
\[
\begin{aligned}
\alpha\xi&=+Ax+bY\\
\alpha\eta&=-Bx+aY\\
\alpha y&=+\beta x+dY\\
\alpha X&=+Dx+\beta Y
\end{aligned}
\]
$\varepsilon=+1$ when $\alpha$ is positive, $x,[y],[X],Y$ are all even, or when an odd number of these conditions holds.

$\varepsilon=-1$ when none or an even number of them holds.

\SourceLeaf{359}
\Needspace{22\baselineskip}
\Article{3}
II. Collect all $\pi$ for which
\[
\begin{array}{l}
\xi\text{ positive and less than }\frac12\\
\eta=\omega\\
\text{and either }X\text{ or }Y\text{ is an integer,}
\end{array}
\]
and put $\varepsilon=\pm1$, taking the sign of the imaginary part of
\[
\frac{M}{P-P^{0}}
\]

Special rule: first class, $X$ an integer
\[
\begin{aligned}
A\xi&=+X+B\omega\\
Ax&=+aX-\beta\omega\\
Ay&=+bX-\alpha\omega\\
AY&=+BX+D\omega
\end{aligned}
\]
$\varepsilon=-1$ when $A$ is positive, $X$ and $[Y]$ are even, or when only one condition holds.

$\varepsilon=+1$ when none or two hold.

Second class, $Y$ an integer
\[
\begin{aligned}
B\xi&=+Y-A\omega\\
Bx&=+aY-\alpha\omega\\
By&=+bY-\beta\omega\\
BX&=+AY-D\omega
\end{aligned}
\]
$\varepsilon=+1$ when $B$ is positive, $[X]$ and $Y$ are even, or when only one condition holds.

$\varepsilon=-1$ when none or two hold.

\clearpage
\Article{4}
III. Collect all $\pi$ for which
\begin{quote}
$\xi$ and $\eta$ satisfy the same conditions as in II;\par
either $x$ or $y$ is an integer,
\end{quote}
and put $\varepsilon=\pm1$ with the sign of the imaginary part of
\[
\frac{m}{p-p^{0}}
\]

\SourceLeaf{360}
Special rules: first class, $x$ an integer
\[
\begin{aligned}
a\xi&=+x+b\omega\\
ay&=+bx+d\omega\\
aX&=+Ax+\beta\omega\\
aY&=+Bx+\alpha\omega
\end{aligned}
\]
$\varepsilon=-1$ when $a$ is positive, $x,[y]$ are both even, or when only one condition holds.

$\varepsilon=+1$ when none or two hold.

Second class, $y$ an integer
\[
\begin{aligned}
b\xi&=+y-a\omega\\
bx&=+ay-d\omega\\
bX&=+Ay-\alpha\omega\\
bY&=+By+\beta\omega
\end{aligned}
\]
$\varepsilon=+1$ when $b$ is positive, $[x]$ and $y$ are even, or when only one condition holds.

$\varepsilon=-1$ when none holds.

\clearpage
\Article{5}
IV. Collect all $\pi$ for which
\[
\begin{array}{l}
\xi=\frac12+\frac12\omega\\
\eta\text{ positive and less than }\frac12\\
X\text{ or }Y\text{ is an integer,}
\end{array}
\]
and put $\varepsilon=\pm1$ with the sign of the imaginary part of
\[
\frac{iM}{P-P^{0}}
\]
Special rules: first class, $X$ an integer,
\[
\begin{aligned}
2B\eta&=+A-2X+A\omega\\
2Bx&=-\beta+2bX-\beta\omega\\
2By&=+\alpha-2aX+\alpha\omega\\
2BY&=+D-2AX+D\omega
\end{aligned}
\]
$\varepsilon=+1$ when $B$ is positive, $X,[Y]$ are even, or when one condition holds,

$\varepsilon=-1$ when none or two conditions hold.

\SourceLeaf{361}
Second class, $Y$ an integer
\[
\begin{aligned}
2A\eta&=-B+2Y-B\omega\\
2Ax&=+\alpha-2bY+\alpha\omega\\
2Ay&=+\beta+2aY+\beta\omega\\
2AX&=+D-2BY+D\omega
\end{aligned}
\]
\noindent $\varepsilon=+1$ when $A$ is positive, $[X],Y$ are even, or when one holds;\par
\noindent $\varepsilon=-1$ when none or two conditions hold.

\clearpage
\Article{6}
V. Collect all $\pi$ for which
\[
\begin{gathered}
\xi,\eta\text{ satisfy the same conditions as in IV,}\\
\text{and where }x\text{ or }y\text{ is an integer,}
\end{gathered}
\]
and put $\varepsilon=\pm1$ with the sign of the imaginary part of
\[
\frac{im}{p-p^{0}}
\]

Special rules: first class, $x$ an integer
\[
\begin{aligned}
2b\eta&=+a-2x+a\omega\\
2by&=+d-2ax+d\omega\\
2bX&=+\beta+2Bx+\beta\omega\\
2bY&=+\alpha-2Ax+\alpha\omega
\end{aligned}
\]
\noindent $\varepsilon=+1$ when $b$ is positive, $x,[y]$ are even, or when one condition holds;\par
\noindent $\varepsilon=-1$ when none or two conditions hold.

Second class, $y$ an integer
\[
\begin{aligned}
2a\eta&=-b+2y-b\omega\\
2ax&=+d-2by+d\omega\\
2aX&=+\alpha-2By+\alpha\omega\\
2aY&=-\beta+2Ay-\beta\omega
\end{aligned}
\]
\noindent $\varepsilon=+1$ when $a$ is positive, $[x],y$ are even, or when one condition holds;\par
\noindent $\varepsilon=-1$ when none or two conditions hold.

\SourceLeaf{362}
\Needspace{24\baselineskip}
\Article{7}
The first method now gives the following result:
\[
\begin{aligned}
4\text{ decident}={}&\mathrm{I}\quad\Sigma\varepsilon\text{ from all}\\
&\phantom{\mathrm{I}\quad}{-}4\Sigma\varepsilon\text{ from those where }y\text{ integer }[x]\text{ even}\\[3pt]
&\mathrm{II.}\ {-}\Sigma\varepsilon\text{ from all}\\
&\phantom{\mathrm{II.}\ }{+}4\Sigma\varepsilon\text{ from those where }[x]\text{ even }[y]\text{ odd}\\[3pt]
&\mathrm{IV.}\ {+}4\Sigma\varepsilon\text{ from those where not both}\\
&\phantom{\mathrm{IV.}\ {+}4\Sigma\varepsilon\text{ from those where }}[x]\text{ and }[y]\text{ even}\\
&\phantom{\mathrm{IV.}\ }{+}Q
\end{aligned}
\]

Here
\[
\begin{array}{cc|l}
\text{for }A&B&Q=\\
+&+&-\text{Intens.}\ {+}\mu\omega i+\text{Int.}\ \frac12m-\mu\omega\\
+&-&-\text{Intens.}\ {+}\mu\omega+\text{Int.}\ \frac12mi-\mu\omega i\\
-&-&-\text{Intens.}\ {-}\mu\omega i-\text{Int.}\ \frac12m+\mu\omega\\
-&+&-\text{Intens.}\ {-}\mu\omega-\text{Int.}\ \frac12mi+\mu\omega i
\end{array}
\]
The following table represents this:

\[
\setlength{\arraycolsep}{4pt}
\begin{array}{cc|rr|rr|rr|rr}
\alpha&\beta& A&B&A&B&A&B&A&B\\
&&+&+&+&-&-&-&-&+\\ \cline{3-10}
+&+&+2&0&0&+2&-3&-5&-3&-5\\
+&-&0&+2&-2&0&-5&-3&-1&-3\\
-&-&-3&-1&-1&+1&-4&-2&0&-2\\
-&+&+1&-1&-1&+1&0&-2&-4&-6\\[3pt]
\multicolumn{2}{r}{\dfrac{m-1}{2}}&\text{even,}&\text{odd}&\multicolumn{6}{c}{}
\end{array}
\]

The first part of
\[
2Q\dotstwo -3-(\alpha\beta AB)+(A\alpha)+(A\beta)+(B\alpha)-(B\beta)
\]
The whole $2Q$ for
\[
\begin{aligned}
\frac{m-1}{2}\text{ odd}\quad&-3+4(A)-(B)-(\beta)+(\alpha A)+(\alpha B)\\
&\quad +(\beta A)-(\beta B)-(\alpha\beta AB)\\[3pt]
\frac{m-1}{2}\text{ even}\quad&-3+2(A)+(B)+(\beta)+(\alpha A)+(\alpha B)\\
&\quad +(\beta A)-(\beta B)+2(\beta AB)-(\alpha\beta AB)
\end{aligned}
\]

\SourceLeaf{363}
\Needspace{30\baselineskip}
Example
\[
\begin{array}{r|r}
m=+3-2i&13\\
M=-1-6i&37
\end{array}
\qquad
\begin{gathered}
(1+i)M+(-2+i)m=1\\
mM=-15-16i
\end{gathered}
\]
\[
\mu=+9+20i
\]

\[
\begin{array}{r|r|r|r}
+4+13i&+38+31i&+1&-1\\
+5+7i&+29+11i&0&+0\\
+6+i&+20-9i&0-i&-3\\
+10+14i&+58+22i&+1&+1\\
+11+8i&+49+2i&+1&-1\\
+12+2i&+40-18i&+1-i&+2\\
+16+15i&+78+13i&+2&-0\\
+17+9i&+69-7i&+1-i&+2\\
+18+3i&+60-27i&+1-i&-2\\ \cline{3-4}
\multicolumn{2}{c}{}&\multicolumn{2}{c}{\text{decident}=-2}
\end{array}
\]
\[
\begin{array}{lrr}
\mathrm{I}\dotstwo&+1&0\\
\mathrm{II}\dotstwo&0&-4\\
\mathrm{IV}\dotstwo&&0\\
Q=&-5&\\ \hline
\multicolumn{3}{c}{-8}\\
\multicolumn{3}{c}{\text{Good.}}
\end{array}
\]

\noindent I
\[
\begin{array}{r|r|r|r|r|r|r}
x&X&20\xi&20\eta&20y&20Y&\varepsilon\\
+1&0&6&1&-9&-37&-1\\
&+1&4&4&+4&-28&-1\\
&+2&2&7&+17&-19&-1\\
+2&+1&10&5&-5&-65&-1\\
&+2&8&8&+8&-56&+1\\
\multicolumn{6}{c}{}&-3
\end{array}
\]
\[
\begin{array}{r|r|r|r|r|r|r}
y&Y&20\xi&20\eta&20x&20X&\varepsilon\\
0&-1&3&2&+13&+9&+1^{*}\\
&-2&6&4&+26&+18&+1\\
&-3&9&6&+39&+27&+1\\
+1&-1&2&8&+22&+46&+1\\
\multicolumn{6}{c}{}&+4\\
\multicolumn{6}{c}{}&(+1)
\end{array}
\]

\[
\begin{array}{r|r|r|r|r|r|r}
y&X&9\xi&9\eta&9x&9Y&\varepsilon\\
0&+1&3&2&+13&-20&+1\\
-2&+2&0&3&+6&-3&-1^{*}\\
\multicolumn{6}{c}{}&0(-1)
\end{array}
\]
\[
\begin{array}{r|r|r|r|r|r|r}
x&Y&9\xi&9\eta&9y&9X&\varepsilon\\
+1&-1&1&3&+7&+17&-1\\
+2&-3&4&3&+1&+14&+1\\
\multicolumn{6}{c}{}&0
\end{array}
\]
\[
\mathrm{I}\pdot\pdot\pdot\;+1(0)
\]

\noindent II
\[
\begin{array}{r|r|l|r|r|r}
Y&6\xi&6x&6y&6X&\varepsilon\\
-1&+1&+3+9\omega&-2&-1&-1^{*}\\
-2&+2&+6+9\omega&-4&-2&+1\\
\multicolumn{5}{c}{}&0(-1)
\end{array}
\]
\noindent III
\[
\begin{array}{r|r|r|r|l|r}
x&3\xi&3y&3X&3Y&\varepsilon\\
+1&1&-2&-1&-6+9\omega&-1
\end{array}
\]

\noindent IV
\[
\begin{array}{r|r|l|r|r|r}
X&12\eta&12x&12y&12Y&\varepsilon\\
0&+1&+20+20\omega&-9&-37&-1^{*}\\
+1&+3&+24+20\omega&-3&-39&+1^{*}\\
+2&+5&+28+20\omega&+3&-41&-1\\
\multicolumn{5}{c}{}&-1(0)
\end{array}
\]
\noindent V
\[
\begin{array}{r|r|r|l|r|r}
x&4\eta&4y&4X&4Y&\varepsilon\\
+2&+1&-1&+4-20\omega&-13&+1
\end{array}
\]
\[
\begin{array}{r|r|r|r|r|r}
y&6\eta&6x&6X&6Y&\varepsilon\\
0&+2&+13&+9&-20&+1
\end{array}
\]

\SourceLeaf{364}
\Article{8}
We now wish to examine the result of I more closely. There are four combinations:\par
\noindent $1^{0}$, when $x$ and $X$ are integers. Here
\[
\begin{aligned}
\varbeta\xi&=-Bx+bX\\
\varbeta\eta&=-Ax+aX\\
\varbeta y&=-\alpha x+dX\\
\varbeta Y&=-Dx+\alpha X
\end{aligned}
\]

\Needspace{20\baselineskip}
Let $y^{0}$ and $Y^{0}$ be the absolutely least residues of $-\alpha x+dX$, $-Dx+\alpha X$ modulo $\varbeta$, and $\varbeta y=\varbeta y^{\prime}+y^{0}$, $\varbeta Y=\varbeta Y^{\prime}+Y^{0}$, and put
\[
\begin{alignedat}{2}
\varbeta u&=-By^{0}+bY^{0}\qquad&y^{0}&=+au-bt\\
\varbeta t&=-Ay^{0}+aY^{0}&Y^{0}&=+Au-Bt
\end{alignedat}
\]
Then $t,u$ will be integers, namely
\[
\begin{aligned}
-u+ti&=M(x+y^{\prime}i)-m(X+Y^{\prime}i)\;{}^*\\
i(t+ui)&=Mi(y^{\prime}-y)-mi(Y^{\prime}-Y)
\end{aligned}
\]

and then $\varepsilon=-1$ when\par
\noindent $t+u$ is even, $\varbeta,y^{0},Y^{0}$ positive, or when two or none of the conditions holds; otherwise $\varepsilon=+1$.\par
\Needspace{22\baselineskip}
We put
\[
\begin{array}{rl}
t+ui=+\theta&\text{when }y^{0}\text{ and }Y^{0}\text{ both positive}\\
-\theta&y^{0}\text{ and }Y^{0}\text{ both negative}\\
+\theta^{\prime}&y^{0}\text{ positive }Y^{0}\text{ negative}\\
-\theta^{\prime}&y^{0}\text{ negative }Y^{0}\text{ positive}
\end{array}
\]
\[
\begin{array}{llr}
\text{to each divisible by }1+i\text{}&\theta&\text{there then corresponds }\varepsilon=-1\\
\text{to each divisible by }1+i\text{}&\theta^{\prime}&\varepsilon=+1\\
\text{to each not divisible by }1+i\text{}&\theta&\varepsilon=+1\\
\text{to each not divisible by }1+i\text{}&\theta^{\prime}&\varepsilon=-1
\end{array}
\]
provided that $\varbeta$ is positive.\par
For negative $\varbeta$ the rule is reversed.

\SourceLeaf{365}
\[
\setlength{\arraycolsep}{4pt}
\begin{array}{r|r|r|r|r|r|r|r}
x&X&y^{0}&Y^{0}&t+ui&\theta&\theta^{\prime}&\varepsilon\\
+1&0&-9&+3&0-3i&&0+3i&-1\\
&+1&+4&-8&-1+2i&&-1+2i&-1\\
&+2&-3&+1&0-i&&0+i&-1\\
+2&+1&-5&-5&-1-i&+1+i&&-1\\
&+2&+8&+4&+1+2i&+1+2i&&+1
\end{array}
\]

\Article{9}
$2^{0}$, when $y$ and $Y$ are integers. Here let $x^{\prime},X^{\prime}$ be the nearest integers to $x$ and $X$, and
\[
x-x^{\prime}=\frac{x^{0}}{\varbeta},\quad X-X^{\prime}=\frac{X^{0}}{\varbeta}
\]
and put
\[
\begin{gathered}
\varbeta(t+ui)=-Mx^{0}+mX^{0}=-Mp^{0}+mP^{0},\\
t+ui=Mp^{\prime}-mP^{\prime}
\end{gathered}
\]
that is,
\[
\begin{alignedat}{2}
\varbeta t&=-Ax^{0}+aX^{0}\qquad&x^{0}&=-bt+au\\
\varbeta u&=-Bx^{0}+bX^{0}&X^{0}&=-Bt+Au
\end{alignedat}
\]

Then
\[
\begin{aligned}
\varepsilon=-1,&\text{ when }\varbeta\text{ positive, }x^{0}\text{ positive, }X^{0}\text{ positive, }t+u\text{ even}\\
&\text{etc.}
\end{aligned}
\]
We put
\[
\begin{array}{rll}
&&\textit{better}\\
t+ui=+\theta&\text{when }x^{0}\text{ and }X^{0}\text{ positive}&+\theta^{\prime\prime}\\
=-\theta&\text{when both negative}&-\theta^{\prime\prime}\\
=+\theta^{\prime}&\text{when }x^{0}\text{ positive, }X^{0}\text{ negative}&-\theta\\
=-\theta^{\prime}&\text{when }x^{0}\text{ negative, }X^{0}\text{ positive}&+\theta
\end{array}
\]
where the same rule for $\varepsilon$ will hold as above.

\[
\setlength{\arraycolsep}{4pt}
\begin{array}{r|r|r|r|r|r|r|r}
y&Y&x^{0}&X^{0}&t+ui&\theta&\theta^{\prime}&\varepsilon\\
0&-1&-7&+9&+1-3i&&-1+3i&+1\\
&-2&+6&-2&0+2i&&0+2i&+1\\
&-3&-1&+7&+1-i&&-1+i&+1\\
+1&-1&+2&+6&+1&+1&&+1
\end{array}
\]

\SourceLeaf{366}
It can now be proved
\begin{enumerate}\GaussNewcommand{\labelenumi}{\arabic{enumi})}
\item That all $\theta$ obtained from (1) and from (2) are distinct from one another. Call their collection $\Theta$.
\item That all $\theta=T+Ui$ have the property that
\[
\begin{gathered}
-bT+aU\\
-BT+AU
\end{gathered}
\]
are positive numbers less than $\frac12\beta$.
\item That if $T,U$ are two integers satisfying the conditions just mentioned, $T+Ui$ is certainly in $\Theta$.\par
(How, then? It is based on the above equation $^*$.)
\item The same holds in a similar way for $\theta^{\prime}$, whose collection $\Theta^{\prime}$ will consist of those numbers $T^{\prime}+U^{\prime}i$ for which
\[
\begin{gathered}
-bT^{\prime}+aU^{\prime}\\
-(-BT^{\prime}+AU^{\prime})
\end{gathered}
\]
are positive numbers less than $\frac12\beta$.
\end{enumerate}

In our case
\[
\setlength{\arraycolsep}{4pt}
\begin{array}{r|r||r|r||r|r||r|r}
\theta&\varepsilon&\theta^{\prime}&\varepsilon&\theta^{\prime\prime}&\varepsilon&\theta^{\prime\prime\prime}&\varepsilon\\
+1&+1&0+i&-1&+2-i&+1&+1&-1\\
+1+i&-1&0+2i&+1&+3-i&-1&+2&+1\\
+1+2i&+1&0+3i&-1&\multicolumn{4}{c}{}\\
\multicolumn{2}{c||}{}&-1+i&+1&\multicolumn{4}{c}{}\\
\multicolumn{2}{c||}{}&-1+2i&-1&\multicolumn{4}{c}{}\\
\multicolumn{2}{c||}{}&-1+3i&+1&\multicolumn{4}{c}{}
\end{array}
\]

Here
\[
\begin{aligned}
\theta&=-{}_*M+{}_*m\\
\theta^{\prime}&=-{}_*M-{}_*m\\
\theta^{\prime\prime}&=+{}_*Mi+{}_*m\\
\theta^{\prime\prime\prime}&=+{}_*Mi-{}_*m
\end{aligned}
\]

\SourceLeaf{367}
\Article{10}
$3^{0}$. $y$ and $X$ integers. Let $x^{\prime},Y^{\prime}$ be the nearest integers to $x$ and $Y$, and
\[
x^{\prime}+yi=p^{\prime},\quad X+Y^{\prime}i=P^{\prime};\quad p-p^{\prime}=\frac{p^{0}}{\alpha},\quad P-P^{\prime}=\frac{P^{0}}{\alpha}
\]
and put
\[
\begin{aligned}
i(t+ui)&=Mp^{\prime}-mP^{\prime}=-\frac{Mp^{0}}{\alpha}+\frac{mP^{0}}{\alpha}\\
&=-\frac{Mx^{0}}{\alpha}+\frac{miY^{0}}{\alpha}\quad\text{that is}
\end{aligned}
\]
\[
\begin{alignedat}{3}
\alpha t&=-Bx^{0}+aY^{0}\quad&\text{then}\quad&x^{0}&=-bt+au\\
\alpha u&=+Ax^{0}+bY^{0}&&Y^{0}&=+At+Bu
\end{alignedat}
\]

Then
\[
\varepsilon=-1,\text{ when }\alpha\text{ positive, }x^{0}\text{ positive, }Y^{0}\text{ positive, }t+u\text{ even etc.}
\]
\Needspace{22\baselineskip}
We put
\[
\begin{array}{rll}
&&\textit{better}\\
t+ui=+\theta^{\prime\prime}&\text{when }x^{0}\text{ positive, }Y^{0}\text{ positive}&+\theta^{\prime}\\
=+\theta^{\prime\prime\prime}&\text{when }x^{0}\text{ positive, }Y^{0}\text{ negative}&-\theta^{\prime\prime\prime}\\
-\theta^{\prime\prime}&\text{when }x^{0}\text{ negative, }Y^{0}\text{ negative}&-\theta^{\prime}\\
-\theta^{\prime\prime\prime}&\text{when }x^{0}\text{ negative, }Y^{0}\text{ positive}&+\theta^{\prime\prime\prime}
\end{array}
\]
\[
\begin{array}{lr}
\text{Thus, for each}&\theta^{\prime\prime}\pdot\pdot\pdot\;\varepsilon=-1\\
&\theta^{\prime\prime\prime}\pdot\pdot\pdot\;\varepsilon=+1
\end{array}
\]
provided that $\theta^{\prime\prime}$ or $\theta^{\prime\prime\prime}$ is divisible by $1+i$ and $\alpha$ is positive.

\[
\setlength{\arraycolsep}{4pt}
\begin{array}{r|r|r|r|r|r|r|r}
y&X&x^{0}&X^{0}&t+ui&\theta^{\prime\prime}&\theta^{\prime\prime\prime}&\varepsilon\\
0&+1&+4&-2&+2&&+2&+1\\
+1&+2&-3&-3&-3+i&+3-i&&-1
\end{array}
\]

\Needspace{28\baselineskip}
\Article{11}
Class $4$, $x$ and $Y$ integers. With assumptions similar to those in 3, put
\[
\begin{aligned}
-(t+ui)&=Mp^{\prime}-mP^{\prime}=-\frac{Mp^{0}}{\alpha}+\frac{mP^{0}}{\alpha}\\
&=-\frac{Miy^{0}}{\alpha}+\frac{mX^{0}}{\alpha}
\end{aligned}
\]
\[
\begin{alignedat}{2}
\alpha t&=-By^{0}-aX^{0}\qquad&y^{0}&=-bt+au\\
\alpha u&=+Ay^{0}-bX^{0}&X^{0}&=-At-Bu
\end{alignedat}
\]
Then
\[
\varepsilon=+1\text{ when }\alpha\text{ positive, }y^{0}\text{ positive, }X^{0}\text{ positive, }t+u\text{ even etc.}
\]

\SourceLeaf{368}
We put
\[
\begin{array}{rl}
t+ui=+\theta^{\prime\prime}&\text{when }y^{0}\text{ positive }X^{0}\text{ negative}\\
+\theta^{\prime\prime\prime}&\text{when }y^{0}\text{ positive }X^{0}\text{ positive}\\
-\theta^{\prime\prime}&\text{when }y^{0}\text{ negative }X^{0}\text{ positive}\\
-\theta^{\prime\prime\prime}&\text{when }y^{0}\text{ negative }X^{0}\text{ negative}
\end{array}
\]
For $\varepsilon$ the rule then holds (as above in 3), provided that $\alpha$ is positive:
\[
\begin{aligned}
\varepsilon=-1\text{ for each (divisibility by }1+i\text{): }&\left\{\begin{array}{ll}\text{divisible}&\theta^{\prime\prime}\\\text{not divisible}&\theta^{\prime\prime\prime}\end{array}\right.\\[3pt]
\varepsilon=+1\text{ for each (divisibility by }1-i\text{): }&\left\{\begin{array}{ll}\text{divisible}&\theta^{\prime\prime\prime}\\\text{not divisible}&\theta^{\prime\prime}\end{array}\right.
\end{aligned}
\]

\[
\setlength{\arraycolsep}{4pt}
\begin{array}{r|r|r|r|r|r|r|r}
x&Y&y^{0}&X^{0}&t+ui&\theta^{\prime\prime}&\theta^{\prime\prime\prime}&\varepsilon\\
+1&-1&-2&-1&-1&&+1&-1\\
+2&-3&+1&-4&+2-i&+2-i&&+1
\end{array}
\]

The collection of all $\theta^{\prime\prime}$ from 3 and 4, which we denote by $\Theta^{\prime\prime}$, therefore consists of all numbers $T+Ui$ for which
\[
\left.\begin{array}{r}
-bT+aU\\
\text{and }+AT+BU
\end{array}\right\}\text{ positive and less than }\frac12\alpha
\]
the collection of all $\theta^{\prime\prime\prime}\pdot\pdot\pdot\;(\Theta^{\prime\prime\prime})$ of those for which
\[
\left.\begin{array}{r}
-bT+aU\\
-AT-BU
\end{array}\right\}\text{ positive and less than }\frac12\alpha
\]

\Needspace{36\baselineskip}
\Article{12}
After the above improvement, the rule therefore reads as follows:\par
Let
\[
\begin{aligned}
\Theta\quad&\text{contain all numbers }T+Ui,\text{ where }+bT-aU\text{ positive}\\
&\quad -BT+AU\text{ positive and }<\tfrac12\beta\\
\Theta^{\prime}\quad&\text{contain all numbers }T+Ui,\text{ where }-bT+aU\text{ positive}\\
&\quad +AT+BU\text{ positive and }<\tfrac12\alpha\\
\Theta^{\prime\prime}\quad&\text{contain all numbers }T+Ui,\text{ where }-bT+aU\text{ positive}\\
&\quad -BT+AU\text{ positive and }<\tfrac12\beta\\
\Theta^{\prime\prime\prime}\quad&\text{contain all numbers }T+Ui,\text{ where }+bT-aU\text{ positive}\\
&\quad +AT+BU\text{ positive and }<\tfrac12\alpha
\end{aligned}
\]
provided that $\beta$ or $\alpha$, respectively, is positive.

\SourceLeaf{369}
\[
\begin{array}{c|c|l}
\text{For all divisible by}&\text{then}&\text{when}\\
1+i\text{}&\varepsilon=&\\
\theta&+1&\beta\text{ positive}\\
\theta^{\prime}&-1&\alpha\text{ positive}\\
\theta^{\prime\prime}&-1&\beta\text{ positive}\\
\theta^{\prime\prime\prime}&+1&\alpha\text{ positive}
\end{array}
\]

\[
\setlength{\arraycolsep}{4pt}
\begin{array}{r|r||r|r||r|r||r|r}
\multicolumn{2}{c||}{\Theta}&\multicolumn{2}{c||}{\Theta^{\prime}}&\multicolumn{2}{c||}{\Theta^{\prime\prime}}&\multicolumn{2}{c}{\Theta^{\prime\prime\prime}}\\
0-i&-1&+2-i&+1&+1&+1&-1&-1\\
0-2i&+1&+3-i&-1&+1+i&-1&-2&+1\\
0-3i&-1&\multicolumn{2}{c||}{}&+1+2i&+1&\multicolumn{2}{c}{}\\
+1-i&+1&\multicolumn{6}{c}{}\\
+1-2i&-1&\multicolumn{6}{c}{}\\
+1-3i&+1&\multicolumn{6}{c}{}
\end{array}
\]

\begin{center}
\resizebox{.86\textwidth}{!}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (1200,1640);
\begin{pgfinterruptboundingbox}
\draw[line width=3.1bp] (114,322) -- (425,119) -- (527,735) -- (220,941) -- (129,412);
\draw[line width=3.1bp] (128,405) -- (114,322);
\draw[line width=3.1bp] (636,322) -- (943,118) -- (1045,736) -- (733,943) -- (686,646);
\draw[line width=3.1bp] (685,635) -- (636,322);
\draw[line width=3.1bp] (109,1253) -- (418,1048) -- (1043,946) -- (730,1152) -- cycle;
\draw[line width=3.1bp] (111,1557) -- (420,1357) -- (1038,1255) -- (735,1459) -- cycle;
\fill (126.74,119.53) circle[radius=4.11bp];
\fill (223.57,117.53) circle[radius=4.03bp];
\fill (322.28,117.53) circle[radius=3.87bp];
\fill (425,119) circle[radius=4.5bp];
\draw[line width=3.2bp] (425,119) -- (425,106);
\draw[line width=3.2bp] (425,119) -- (435,109);
\draw[line width=3.2bp] (425,119) -- (438,119);
\draw[line width=3.2bp] (425,119) -- (435,127);
\draw[line width=3.2bp] (425,119) -- (425,132);
\draw[line width=3.2bp] (425,119) -- (415,129);
\draw[line width=3.2bp] (425,119) -- (412,119);
\draw[line width=3.2bp] (425,119) -- (416,110);
\fill (529.85,117.52) circle[radius=4.62bp];
\fill (632.28,117.53) circle[radius=3.87bp];
\fill (734.18,117.0) circle[radius=4.18bp];
\fill (839.18,117.0) circle[radius=4.18bp];
\fill (943,118) circle[radius=4.1bp];
\fill (1043.65,121.02) circle[radius=4.44bp];
\fill (1149.04,119.35) circle[radius=5.47bp];
\fill (125.57,214.53) circle[radius=4.03bp];
\fill (222.57,215.53) circle[radius=4.03bp];
\fill (325.57,213.53) circle[radius=4.03bp];
\fill (423.57,213.53) circle[radius=4.03bp];
\fill (530.28,216.53) circle[radius=3.87bp];
\fill (634.5,219.0) circle[radius=4.37bp];
\fill (734.88,217.95) circle[radius=3.66bp];
\fill (842.23,214.77) circle[radius=3.74bp];
\fill (944.98,217.41) circle[radius=3.95bp];
\fill (1045.66,219.5) circle[radius=4.51bp];
\fill (1149.91,221.44) circle[radius=4.65bp];
\fill (114,322) circle[radius=4.1bp];
\fill (223,321) circle[radius=3.2bp];
\draw[line width=2.5bp] (223,321) circle[radius=7.5bp];
\fill (323.57,320.53) circle[radius=4.03bp];
\fill (425.14,320.75) circle[radius=5.86bp];
\fill (530.88,319.73) circle[radius=3.95bp];
\fill (636,322) circle[radius=4.1bp];
\fill (733.74,320.53) circle[radius=4.11bp];
\fill (842.9,322.25) circle[radius=6.15bp];
\fill (942.28,325.53) circle[radius=3.87bp];
\fill (1045.57,327.53) circle[radius=4.03bp];
\fill (1149.8,329.21) circle[radius=4.92bp];
\fill (115.28,423.53) circle[radius=3.87bp];
\fill (219.57,423.53) circle[radius=4.03bp];
\fill (322.68,420.98) circle[radius=3.57bp];
\fill (423.88,423.79) circle[radius=3.7bp];
\fill (529.28,424.53) circle[radius=3.87bp];
\fill (638.28,428.53) circle[radius=3.87bp];
\fill (731.5,428.0) circle[radius=3.48bp];
\fill (843.94,427.35) circle[radius=4.03bp];
\fill (942.68,428.98) circle[radius=3.57bp];
\fill (1046.31,435.5) circle[radius=4.3bp];
\fill (1149.84,434.13) circle[radius=4.89bp];
\fill (118.5,526.0) circle[radius=3.48bp];
\fill (220.06,527.64) circle[radius=5.81bp];
\fill (324.18,525.0) circle[radius=4.18bp];
\fill (423,526) circle[radius=3.2bp];
\draw[line width=2.5bp] (423,526) circle[radius=7.5bp];
\fill (528.98,526.88) circle[radius=3.61bp];
\fill (634.67,528.98) circle[radius=3.57bp];
\fill (733.28,534.53) circle[radius=3.87bp];
\fill (841,536) circle[radius=3.2bp];
\draw[line width=2.5bp] (841,536) circle[radius=7.5bp];
\fill (940.5,536.0) circle[radius=3.48bp];
\fill (1044.31,539.1) circle[radius=4.44bp];
\fill (1150.09,537.81) circle[radius=4.51bp];
\fill (117.2,628.17) circle[radius=3.83bp];
\fill (219.5,630.0) circle[radius=4.37bp];
\fill (324.74,629.53) circle[radius=4.11bp];
\fill (423.74,629.53) circle[radius=4.11bp];
\fill (527.39,628.84) circle[radius=4.03bp];
\fill (634.5,630.0) circle[radius=4.37bp];
\fill (734.5,631.0) circle[radius=4.37bp];
\fill (840.57,631.54) circle[radius=3.34bp];
\fill (941.28,632.53) circle[radius=3.87bp];
\fill (1045.61,637.17) circle[radius=4.75bp];
\fill (1148.65,635.02) circle[radius=4.44bp];
\fill (115.82,732.21) circle[radius=4.62bp];
\fill (219,734) circle[radius=3.2bp];
\draw[line width=2.5bp] (219,734) circle[radius=7.5bp];
\fill (323.91,733.44) circle[radius=4.65bp];
\fill (426.06,732.64) circle[radius=5.81bp];
\fill (527,735) circle[radius=4.1bp];
\fill (633.46,736.2) circle[radius=3.83bp];
\fill (733.88,735.95) circle[radius=3.66bp];
\fill (841.81,736.62) circle[radius=5.67bp];
\fill (940.57,738.54) circle[radius=3.34bp];
\fill (1045,736) circle[radius=4.5bp];
\draw[line width=3.2bp] (1045,736) -- (1045,723);
\draw[line width=3.2bp] (1045,736) -- (1055,726);
\draw[line width=3.2bp] (1045,736) -- (1058,736);
\draw[line width=3.2bp] (1045,736) -- (1055,744);
\draw[line width=3.2bp] (1045,736) -- (1045,749);
\draw[line width=3.2bp] (1045,736) -- (1035,746);
\draw[line width=3.2bp] (1045,736) -- (1032,736);
\draw[line width=3.2bp] (1045,736) -- (1036,727);
\fill (1146.29,739.03) circle[radius=4.55bp];
\fill (117.91,832.44) circle[radius=4.65bp];
\fill (216.57,834.53) circle[radius=4.03bp];
\fill (324.5,831.0) circle[radius=4.37bp];
\fill (424.5,832.0) circle[radius=4.37bp];
\fill (525.67,838.98) circle[radius=3.57bp];
\fill (634.57,836.53) circle[radius=4.03bp];
\fill (733.76,837.59) circle[radius=3.43bp];
\fill (843.28,840.53) circle[radius=3.87bp];
\fill (943.57,838.53) circle[radius=4.03bp];
\fill (1044.61,842.17) circle[radius=4.75bp];
\fill (1146.5,843.0) circle[radius=4.37bp];
\fill (111.88,940.95) circle[radius=3.66bp];
\fill (220,941) circle[radius=4.1bp];
\fill (320.76,939.59) circle[radius=3.43bp];
\fill (418.05,940.12) circle[radius=3.61bp];
\fill (525.67,939.98) circle[radius=3.57bp];
\fill (632.98,936.2) circle[radius=3.61bp];
\fill (733,943) circle[radius=4.1bp];
\fill (841.5,945.0) circle[radius=4.37bp];
\fill (941.74,950.53) circle[radius=4.11bp];
\fill (1043,946) circle[radius=4.5bp];
\draw[line width=3.2bp] (1043,946) -- (1043,933);
\draw[line width=3.2bp] (1043,946) -- (1053,936);
\draw[line width=3.2bp] (1043,946) -- (1056,946);
\draw[line width=3.2bp] (1043,946) -- (1053,954);
\draw[line width=3.2bp] (1043,946) -- (1043,959);
\draw[line width=3.2bp] (1043,946) -- (1033,956);
\draw[line width=3.2bp] (1043,946) -- (1030,946);
\draw[line width=3.2bp] (1043,946) -- (1034,937);
\fill (1145.06,946.64) circle[radius=5.81bp];
\fill (113.57,1044.53) circle[radius=4.03bp];
\fill (216.57,1044.54) circle[radius=3.34bp];
\fill (322.22,1048.38) circle[radius=3.78bp];
\fill (418,1048) circle[radius=4.1bp];
\fill (523.57,1046.53) circle[radius=4.03bp];
\fill (629.74,1048.53) circle[radius=4.11bp];
\fill (733.57,1051.53) circle[radius=4.03bp];
\fill (839.88,1051.95) circle[radius=3.66bp];
\fill (939.02,1053.45) circle[radius=4.11bp];
\fill (1044.03,1051.71) circle[radius=4.69bp];
\fill (1144.61,1053.17) circle[radius=4.75bp];
\fill (109.65,1147.02) circle[radius=4.44bp];
\fill (215.28,1147.53) circle[radius=3.87bp];
\fill (319.68,1145.97) circle[radius=3.57bp];
\fill (419,1148) circle[radius=3.2bp];
\draw[line width=2.5bp] (419,1148) circle[radius=7.5bp];
\fill (526.88,1150.95) circle[radius=3.66bp];
\fill (631.84,1151.13) circle[radius=4.89bp];
\fill (730,1152) circle[radius=4.1bp];
\fill (836.11,1146.76) circle[radius=4.72bp];
\fill (939.65,1148.02) circle[radius=4.44bp];
\fill (1040.11,1147.76) circle[radius=4.72bp];
\fill (1144.3,1149.26) circle[radius=6.05bp];
\fill (109,1253) circle[radius=4.1bp];
\fill (214.68,1250.97) circle[radius=3.57bp];
\fill (320.5,1250.0) circle[radius=4.37bp];
\fill (421.28,1249.53) circle[radius=3.87bp];
\fill (525.57,1250.53) circle[radius=4.03bp];
\fill (633.28,1250.53) circle[radius=3.87bp];
\fill (730.02,1251.85) circle[radius=3.91bp];
\fill (838.65,1255.02) circle[radius=4.44bp];
\fill (938.5,1255.0) circle[radius=4.37bp];
\fill (1038,1255) circle[radius=4.1bp];
\fill (1141.22,1253.14) circle[radius=6.18bp];
\fill (109.65,1354.02) circle[radius=4.44bp];
\fill (215.57,1355.53) circle[radius=4.03bp];
\fill (320.65,1360.02) circle[radius=4.44bp];
\fill (420,1357) circle[radius=4.5bp];
\draw[line width=3.2bp] (420,1357) -- (420,1344);
\draw[line width=3.2bp] (420,1357) -- (430,1347);
\draw[line width=3.2bp] (420,1357) -- (433,1357);
\draw[line width=3.2bp] (420,1357) -- (430,1365);
\draw[line width=3.2bp] (420,1357) -- (420,1370);
\draw[line width=3.2bp] (420,1357) -- (410,1367);
\draw[line width=3.2bp] (420,1357) -- (407,1357);
\draw[line width=3.2bp] (420,1357) -- (411,1348);
\fill (522.57,1355.53) circle[radius=4.03bp];
\fill (629.65,1359.02) circle[radius=4.44bp];
\fill (731.28,1362.53) circle[radius=3.87bp];
\fill (838,1359) circle[radius=3.2bp];
\draw[line width=2.5bp] (838,1359) circle[radius=7.5bp];
\fill (938.65,1362.02) circle[radius=4.44bp];
\fill (1040.5,1360.0) circle[radius=4.37bp];
\fill (1142.22,1359.78) circle[radius=5.7bp];
\fill (107.57,1451.53) circle[radius=4.03bp];
\fill (218.74,1454.53) circle[radius=4.11bp];
\fill (321.57,1454.53) circle[radius=4.03bp];
\fill (414.88,1456.95) circle[radius=3.66bp];
\fill (526.28,1456.53) circle[radius=3.87bp];
\fill (628.41,1456.72) circle[radius=3.83bp];
\fill (735,1459) circle[radius=4.1bp];
\fill (839.05,1458.12) circle[radius=3.61bp];
\fill (939.65,1457.02) circle[radius=4.44bp];
\fill (1041.06,1458.08) circle[radius=4.44bp];
\fill (1141.65,1458.02) circle[radius=4.44bp];
\fill (111,1557) circle[radius=4.1bp];
\fill (214.65,1556.02) circle[radius=4.44bp];
\fill (318.44,1559.62) circle[radius=4.95bp];
\fill (415.65,1561.02) circle[radius=4.44bp];
\fill (526.58,1564.62) circle[radius=5.01bp];
\fill (624.87,1564.98) circle[radius=5.17bp];
\fill (726.65,1566.02) circle[radius=4.44bp];
\fill (832.91,1567.44) circle[radius=4.65bp];
\fill (935.87,1563.98) circle[radius=5.17bp];
\fill (1039.58,1563.62) circle[radius=5.01bp];
\fill (1141.86,1562.33) circle[radius=6.26bp];
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (47,524) {\scalebox{4.2}{\ensuremath{\theta}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (56,1130) {\scalebox{4.2}{\ensuremath{\theta^{\prime}}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (810,70) {\scalebox{4.2}{\ensuremath{\theta^{\prime\prime}}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (75,1425) {\scalebox{4.2}{\ensuremath{\theta^{\prime\prime\prime}}}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}
\end{center}

\SourceLeaf{370}
\Article{13}
This yields the following rule. Let the results of the instructions be
\[
\mathrm{II}\pdot\pdot\pdot\;G,\quad
\mathrm{III}\pdot\pdot\pdot\;g,\quad
\mathrm{IV}\pdot\pdot\pdot\;H,\quad
\mathrm{V}\pdot\pdot\pdot\;h
\]
Then
\[
\begin{aligned}
4\Theta&=R=0\\
4\Theta^{\prime}&=-g+G-h-H+R^{\prime}\\
4\Theta^{\prime\prime}&=-2g+2G+R^{\prime\prime}\\
4\Theta^{\prime\prime\prime}&=-g+G+h+H+R^{\prime\prime\prime}
\end{aligned}
\]

In our example
\[
\begin{gathered}
G=0,\quad g=-1,\quad H=-1,\quad h=+2,\\
R^{\prime}=0,\quad R^{\prime\prime}=+2,\quad R^{\prime\prime\prime}=-2\\
4\Theta=0,\quad4\Theta^{\prime}=+1-1+0=0,\\
4\Theta^{\prime\prime}=+2+2=+4,\quad4\Theta^{\prime\prime\prime}=+1+1-2=0
\end{gathered}
\]
and the corrections $R,R^{\prime}$ etc. are determined as follows:

\[
R=\left\{\begin{array}{l}
-(\beta)+\frac12(\alpha\beta)+\frac12(\alpha\beta abAB)\\
-\frac12(b)-\frac12(B)\\
+(\beta)-\frac12(\alpha\beta)-\frac12(\alpha\beta abAB)\\
+\frac12(b)+\frac12(B)
\end{array}\right.
\]

\[
R^{\prime}=\left\{\begin{array}{l}
+(\alpha)-\frac12(\alpha\beta)+\frac12(\alpha\beta abAB)\\
-\frac12(b)-\frac12(A)\\
0\\
-\frac12(a)+\frac12(B)
\end{array}\right.
\]

\[
R^{\prime\prime}=\left\{\begin{array}{l}
+(\beta)+\frac12(\alpha\beta)+\frac12(\alpha\beta abAB)\\
-\frac12(b)+\frac12(B)\\
+(\beta)+\frac12(\alpha\beta)+\frac12(\alpha\beta abAB)\\
-\frac12(b)+\frac12(B)
\end{array}\right.
\]

\[
R^{\prime\prime\prime}=\left\{\begin{array}{l}
-(\alpha)-\frac12(\alpha\beta)+\frac12(\alpha\beta abAB)\\
-\frac12(b)+\frac12(A)\\
0\\
+\frac12(a)+\frac12(B)
\end{array}\right.
\]
where the quantities in parentheses supply only the signs.

\SourceLeaf{371}
Thus
\[
R+R^{\prime}+R^{\prime\prime}+R^{\prime\prime\prime}=2(\alpha\beta abAB)-2(b)+2(B)+2(\beta)
\]
consequently
\[
\begin{aligned}
\Theta+\Theta^{\prime}+\Theta^{\prime\prime}+\Theta^{\prime\prime\prime}={}&-g+G+\tfrac12(\alpha\beta abAB)\\
&+\tfrac12(\beta)-\tfrac12(b)+\tfrac12(B)\\
={}&-g+G+S
\end{aligned}
\]

\begingroup\small\setlength{\arraycolsep}{2.6pt}
\[
\begin{array}{ccccc||ccc||ccc||ccc}
\multicolumn{2}{c}{ab}&\multicolumn{3}{c||}{+\quad+}&\multicolumn{3}{c||}{-\quad+}&\multicolumn{3}{c||}{-\quad-}&\multicolumn{3}{c}{+\quad-}\\\hline
A&B&\alpha&\beta&S&\alpha&\beta&S&\alpha&\beta&S&\alpha&\beta&S\\
+&+&+&+&+1&-&+&+1&-&-&+1&+&-&+1\\
&&+&-&-1&+&+&0&-&+&+1&-&-&0\\
-&+&+&-&0&+&+&+1&-&+&+2&-&-&+1\\
&&-&-&-1&+&-&-1&+&+&+1&-&+&+1\\
-&-&-&-&-1&+&-&-1&+&+&+1&-&+&+1\\
&&-&+&-1&-&-&-2&+&-&-1&+&+&0\\
+&-&-&+&0&-&-&-1&+&-&0&+&+&+1\\
&&+&+&-1&-&+&-1&-&-&-1&+&-&-1\\
\end{array}
\]
\endgroup

\Article{14}
The first rule now accordingly takes the following form:
\[
\begin{aligned}
4\,\text{Dec.}={}&\text{I.}\;-4\Sigma\varepsilon\ \text{from those where }y\text{ integer, }[x]\text{ even}\\
&\text{II.}\;+4\Sigma\varepsilon\ \text{from those where }[x]\text{ even, }[y]\text{ odd}\\
&\text{III.}\;-\Sigma\varepsilon\ \text{from all}\\
&\text{IV.}\;+4\Sigma\varepsilon\ \text{from those where not both}\\
&\qquad [x]\text{ and }[y]\text{ even}\\
&+Q+S
\end{aligned}
\]

In our example
\[
\begin{array}{rc}
\mathrm{I}\dotsfour&0\\
\mathrm{II}\dotsfour&-4\\
\mathrm{III}&+1\\
\mathrm{IV}&0\\
Q&-5\\
S&0\\\cline{2-2}
&-8
\end{array}
\]
Now suppose that in III those for which $y$ is an integer, $[x]$ even, are specially marked. Then

\SourceLeaf{372}
\[
\begin{gathered}
\left.\begin{array}{rl}
\mathrm{III.}&\Sigma\varepsilon\ \text{from all}\\
&-4\Sigma\varepsilon\ \text{from the specially marked}
\end{array}\right\}\\
={}\text{Intensor }(\tfrac12-\omega)m-\text{Intens. }\omega m=-W
\end{gathered}
\]
Here
\[
W=\begin{array}{cc|rr}
a&b&&\\
+&+&-3&-1\\
-&+&-2&0\\
-&-&+2&0\\
-&+&+3&+1\\[3pt]
&&\frac{m-1}{2}&\frac{m-1}{2}\\
&&\text{even}&\text{odd}
\end{array}
\]

Thus
\[
\begin{aligned}
4\,\text{decident}={}&\text{I.}\;-4\Sigma\varepsilon\quad y\text{ integer, }[x]\text{ even}\\
&\text{II.}\;+4\Sigma\varepsilon\quad[x]\text{ even, }[y]\text{ odd}\\
&\text{III.}\;-4\Sigma\varepsilon\quad y\text{ integer, }[x]\text{ even}\\
&\text{IV.}\;+4\Sigma\varepsilon\quad\text{all where not both }[x],[y]\text{ even}\\
&+Q+S+W
\end{aligned}
\]

\begin{center}Table for $\frac14(Q+S+W)$\end{center}
\begingroup\small\setlength{\arraycolsep}{2pt}
\[
\begin{array}{cccccc|rr||cccccc|rr}
a&b&A&B&\alpha&\beta&&&a&b&A&B&\alpha&\beta&&\\
+&+&+&+&+&+&0&0&-&-&+&+&-&-&0&0\\
&&&&+&-&-1&0&&&&&-&+&+1&0\\
&&-&+&+&-&-1&-1&&&-&+&-&+&0&-1\\
&&&&-&-&-1&-1&&&&&+&+&0&-1\\
&&-&-&-&-&-2&-1&&&-&-&+&+&0&-1\\
&&&&-&+&-1&-1&&&&&+&-&-1&-1\\
&&+&-&-&+&-1&0&&&+&-&+&-&0&0\\
&&&&+&+&-1&0&&&&&-&-&0&0\\[3pt]
-&+&+&+&-&+&0&0&+&-&+&+&+&-&+1&+1\\
&&&&+&+&0&0&&&&&-&-&0&0\\
&&-&+&+&+&-1&-1&&&-&+&-&-&+1&0\\
&&&&+&-&-1&-1&&&&&-&+&0&-1\\
&&-&-&+&-&-2&-1&&&-&-&-&+&+1&0\\
&&&&-&-&-2&-1&&&&&+&+&0&-1\\
&&+&-&-&-&-1&0&&&+&-&+&+&+1&+1\\
&&&&-&+&-1&0&&&&&+&-&0&0\\
\end{array}
\]
\endgroup

\SourceLeaf{373}
\Article{15}
The second method is as follows:
\[
\begin{aligned}
\text{decident}={}&\text{I.}\;+\Sigma\varepsilon,\ \text{where }Y\text{ integer, }[X]\text{ even}\\
&-4\Sigma\varepsilon,\ \text{among these, where also }y\text{ integer, }[x]\text{ even}\\
&\text{II.}\;+\Sigma\lambda\varepsilon,\ \text{where }Y\text{ integer, }[X]\text{ even;}\\
&\qquad\lambda\text{ is the intensor of }p\\
&\text{II.}\;-\Sigma\lambda^{\prime}\varepsilon,\ \text{where }X\text{ integer, }[Y]\text{ odd}\\
&\qquad\lambda^{\prime}\text{ the intensor of }ip=1,\,2,\,3,\,0\\
&\qquad\qquad\text{when }\lambda=0,\,1,\,2,\,3\\
&\text{IV.}\;+\Sigma\lambda\varepsilon,\ \text{where }Y\text{ integer, }[X]\text{ even,}\\
&\qquad\lambda\text{ the intensor of }p\\
&\text{IV.}\;+\Sigma\lambda^{\prime}\varepsilon,\ \text{where }X\text{ integer, }[Y]\text{ even}\\
&\qquad\lambda^{\prime}\text{ the intensor of }im-ip=0\quad3\quad2\quad1\\
&\qquad\qquad\text{when Int. }p=0\quad1\quad2\quad3\\
&+q
\end{aligned}
\]

Here $q=0$ when $\frac{M-1}{2}$ is odd, i.e. divisible only by $1+i$, not by $2$, and not at the same time $AB\,+\,-$; otherwise,
\begingroup\small\setlength{\arraycolsep}{2pt}
\[
\begin{array}{cc|l||rr|rr|rr|rr}
&&&\alpha&\beta&\alpha&\beta&\alpha&\beta&\alpha&\beta\\
A&B&&+&+&-&+&-&-&+&-\\
+&+&\text{Int. }\frac12(m-\omega\mu)&+3&+1&+3&+1&+0&+2&+0&+2\\
-&+&0&\multicolumn{2}{c|}{0}&\multicolumn{2}{c|}{0}&\multicolumn{2}{c|}{0}&\multicolumn{2}{c}{0}\\
-&-&-\text{Int. }\frac12(m+\omega\mu)&-0&-2&-0&-2&-3&-1&-3&-1\\
+&-&-\text{Int. }\omega\mu&\multicolumn{2}{c|}{-0}&\multicolumn{2}{c|}{-1}&\multicolumn{2}{c|}{-2}&\multicolumn{2}{c}{-3}
\end{array}
\]
\endgroup
Where two numbers are given, the first applies to even $\frac{m-1}{2}$, the other to odd.

In our example:
\[
\begin{array}{rc|r|r|r|r}
\mathrm{I.}&y&Y&20x&20Y&\varepsilon\\
&0&-1&+13&+9&+1^{*}\\
&0&-2&+26&+18&+1\\
&+1&-1&+22&+46&+1\\
&&&&&+3(+1)
\end{array}
\qquad
\begin{array}{r}
+3\\-4\\-1\\\hline
\text{Dec.}=-2
\end{array}
\]

II. Absent.
\begingroup\small\setlength{\arraycolsep}{2pt}
\[
\begin{array}{rc|r|r|r|r|r|r|r}
\mathrm{IV.}&X&12x&12y&12Y&\varepsilon&\lambda&\lambda^{\prime}&\lambda^{\prime}\varepsilon\\
&0&+20+20\omega&-9&-37&-1&2&2&-2\\
&+1&+24+20\omega&-3&-39&+1&3&1&+1\\
&+2&+28+20\omega&+3&-41&-1&0&0&0\\
&&&&&&&&-1
\end{array}
\]
\endgroup

\SourceLeaf{374}
The contributions from II combine into the following result:
\[
\begin{aligned}
\mathrm{II.}\;&-\Sigma\varepsilon,\ \text{where }Y\text{ integer, }[X]\text{ even}\\
&+4\Sigma\varepsilon,\ \text{from these same ones, when also }[x]\text{ even,}\\
&\qquad[y]\text{ odd}\\
\mathrm{II.}\;&+\Sigma\lambda^{\prime}\varepsilon,\ \text{where }Y\text{ integer, }[X]\text{ even}\\
&-\Sigma\lambda^{\prime}\varepsilon,\ \text{where }X\text{ integer, }[Y]\text{ odd,}\\
&\qquad\lambda^{\prime}\text{ the intensor of }ip
\end{aligned}
\]

The last two parts in turn combine into
\[
\begin{aligned}
\mathrm{III.}\;&+\Sigma\varepsilon,\ \text{where }[X]\text{ even, }[Y]\text{ odd}\\
&-4\Sigma\varepsilon,\ \text{when also }x\text{ an integer, }[y]\text{ odd}\\
&+r+s
\end{aligned}
\]
where $r=0$ when $AB\dotsfive\left\{\begin{array}{cc}+&+\\-&+\\-&-\end{array}\right.$

and $r=\text{Int. }\omega mi$ when $AB\dotstwo+\,-$
\[
\begin{gathered}
s=-\text{Int. }(\tfrac12-\omega)mi,\quad\text{when }\frac{M-1}{2}\text{ even and }B\text{ positive,}\\
\text{in all other cases }=0
\end{gathered}
\]

In our example
\[
\text{III. Drops out.}\quad r=0,\ s=0
\]
The contributions from IV combine into the following result:
\[
\begin{aligned}
\mathrm{IV.}\;&+4\Sigma\varepsilon,\ \text{where }Y\text{ integer, }[X]\text{ even and not both}\\
&\qquad[x]\text{ even, }[y]\text{ even}\\
&-\Sigma\lambda^{\prime}\varepsilon,\ \text{where }Y\text{ integer, }[X]\text{ even}\\
&+\Sigma\lambda^{\prime}\varepsilon,\ \text{where }X\text{ integer, }[Y]\text{ even}\\
&\qquad\text{where }\lambda^{\prime}\text{ Int. of }im-ip
\end{aligned}
\]

The last two parts in turn combine into
\[
\begin{aligned}
\mathrm{V.}\;&+\Sigma\varepsilon,\ \text{where not both }[X]\text{ and }[Y]\text{ even}\\
&-4\Sigma\varepsilon,\ \text{where also }x\text{ an integer, }[y]\text{ even}\\
&+w
\end{aligned}
\]
Here $w=0$ when $\frac{M-1}{2}$ is even and $A$ positive; in all other cases
\[
=-\text{Intensor }(\tfrac12i+\omega)m
\]

\SourceLeaf{375}
In our example
\[
\begin{gathered}
\mathrm{V.}\\
\begin{array}{c|r|r|r|r}
y&6x&6X&6Y&\varepsilon\\
0&+13&+9&-20&+1
\end{array}\\
w=-2
\end{gathered}
\]

\begin{center}Table for $q,r,s,w$ and their sum.\end{center}
\begingroup\scriptsize\setlength{\arraycolsep}{1.1pt}\GaussNewcommand{\arraystretch}{1.12}
\[
\begin{array}{cccccc|rrrrr|rrrrr|rrrrr|rrrrr}
a&b&A&B&\alpha&\beta&\multicolumn{5}{c|}{\begin{array}{c}\frac{M-1}{2}\ \text{even}\\\frac{m-1}{2}\ \text{even}\end{array}}&\multicolumn{5}{c|}{\begin{array}{c}\frac{M-1}{2}\ \text{odd}\\\frac{m-1}{2}\ \text{even}\end{array}}&\multicolumn{5}{c|}{\begin{array}{c}\frac{M-1}{2}\ \text{even}\\\frac{m-1}{2}\ \text{odd}\end{array}}&\multicolumn{5}{c|}{\begin{array}{c}\frac{M-1}{2}\ \text{odd}\\\frac{m-1}{2}\ \text{odd}\end{array}}\\[4pt]
+&+&+&+&+&+&+3&0&0&0&+3&0&0&0&0&0&+1&0&-2&0&-1&0&0&0&-2&-2\\
&&&&+&-&0&0&0&0&0&0&0&0&0&0&+2&0&-2&0&0&0&0&0&-2&-2\\
&&-&+&+&-&0&0&0&0&0&0&0&0&0&0&0&0&-2&-2&-4&0&0&0&-2&-2\\
&&&&-&-&0&0&0&0&0&0&0&0&0&0&0&0&-2&-2&-4&0&0&0&-2&-2\\
&&-&-&-&-&-3&0&0&0&-3&0&0&0&0&0&-1&0&0&-2&-3&0&0&0&-2&-2\\
&&&&-&+&0&0&0&0&0&0&0&0&0&0&-2&0&0&-2&-4&0&0&0&-2&-2\\
&&+&-&-&+&-1&+1&0&0&0&-1&+1&0&0&0&-1&+1&0&0&0&-1&+1&0&-2&-2\\
&&&&+&+&0&+1&0&0&+1&0&+1&0&0&+1&0&+1&0&0&+1&0&+1&0&-2&-1\\[4pt]
-&+&+&+&-&+&+3&0&0&0&+3&0&0&0&-1&-1&+1&0&-2&0&-1&0&0&0&-3&-3\\
&&&&+&+&+3&0&0&0&+3&0&0&0&-1&-1&+1&0&-2&0&-1&0&0&0&-3&-3\\
&&-&+&+&+&0&0&0&-1&-1&0&0&0&-1&-1&0&0&-2&-3&-5&0&0&0&-3&-3\\
&&&&+&-&0&0&0&-1&-1&0&0&0&-1&-1&0&0&-2&-3&-5&0&0&0&-3&-3\\
&&-&-&+&-&-3&0&0&-1&-4&0&0&0&-1&-1&-1&0&0&-3&-4&0&0&0&-3&-3\\
&&&&-&-&-3&0&0&-1&-4&0&0&0&-1&-1&-1&0&0&-3&-4&0&0&0&-3&-3\\
&&+&-&-&-&-2&+2&0&0&0&-2&+2&0&-1&-1&-2&+2&0&0&0&-2&+2&0&-3&-3\\
&&&&-&+&-1&+2&0&0&+1&-1&+2&0&-1&0&-1&+2&0&0&+1&-1&+2&0&-3&-2\\[4pt]
-&-&+&+&-&-&0&0&-1&0&-1&0&0&0&-1&-1&+2&0&-3&0&-1&0&0&0&-3&-3\\
&&&&-&+&+3&0&-1&0&+2&0&0&0&-1&-1&+1&0&-3&0&-2&0&0&0&-3&-3\\
&&-&+&-&+&0&0&-1&-1&-2&0&0&0&-1&-1&0&0&-3&-3&-6&0&0&0&-3&-3\\
&&&&+&+&0&0&-1&-1&-2&0&0&0&-1&-1&0&0&-3&-3&-6&0&0&0&-3&-3\\
&&-&-&+&+&0&0&0&-1&-1&0&0&0&-1&-1&-2&0&0&-3&-5&0&0&0&-3&-3\\
&&&&+&-&-3&0&0&-1&-4&0&0&0&-1&-1&-1&0&0&-3&-4&0&0&0&-3&-3\\
&&+&-&+&-&-3&+3&0&0&0&-3&+3&0&-1&-1&-3&+3&0&0&0&-3&+3&0&-3&-3\\
&&&&-&-&-2&+3&0&0&+1&-2&+3&0&-1&0&-2&+3&0&0&+1&-2&+3&0&-3&-2\\[4pt]
+&-&+&+&+&-&0&0&-1&0&-1&0&0&0&0&0&+2&0&-3&0&-1&0&0&0&-2&-2\\
&&&&-&-&0&0&-1&0&-1&0&0&0&0&0&+2&0&-3&0&-1&0&0&0&-2&-2\\
&&-&+&-&-&0&0&-1&0&-1&0&0&0&0&0&0&0&-3&-2&-5&0&0&0&-2&-2\\
&&&&-&+&0&0&-1&0&-1&0&0&0&0&0&0&0&-3&-2&-5&0&0&0&-2&-2\\
&&-&-&-&+&0&0&0&0&0&0&0&0&0&0&-2&0&0&-2&-4&0&0&0&-2&-2\\
&&&&+&+&0&0&0&0&0&0&0&0&0&0&-2&0&0&-2&-4&0&0&0&-2&-2\\
&&+&-&+&+&0&0&0&0&0&0&0&0&0&0&0&0&0&0&0&0&0&0&-2&-2\\
&&&&+&-&-3&0&0&0&-3&-3&0&0&0&-3&-3&0&0&0&-3&-3&0&0&-2&-5\\
\end{array}
\]
\endgroup

\SourceLeaf{376}
\clearpage
\Article{16}
Consequently,
\[
\text{Dec. }\frac mM-\text{Dec. }\frac Mm=
\]
\[
\begin{aligned}
\mathrm{I.}\;&-4\Sigma\varepsilon,\ \text{where }y,Y\text{ integer, }[x],[X]\text{ even}\\
\mathrm{II.}\;&+4\Sigma\varepsilon,\ Y\text{ integer, }[X]\text{ even, }[x]\text{ even, }[y]\text{ odd}\\
\mathrm{III.}\;&-4\Sigma\varepsilon,\ x\text{ integer, }[X]\text{ even, }[Y]\text{ odd,}\\
&\qquad [y]\text{ odd}\\
\mathrm{IV.}\;&+4\Sigma\varepsilon,\ Y\text{ integer, }[X]\text{ even, and not both }[x],[y]\text{ even}\\
\mathrm{V.}\;&-4\Sigma\varepsilon,\ x\text{ integer, }[y]\text{ even and not both }[X],[Y]\text{ even}\\
&+\psi
\end{aligned}
\]

Here $\psi$ is represented in the following table:
\begingroup\small\setlength{\arraycolsep}{1.8pt}
\[
\begin{array}{cccccc|rrrr||cccccc|rrrr}
a&b&A&B&\alpha&\beta&\multicolumn{4}{c||}{\psi}&a&b&A&B&\alpha&\beta&\multicolumn{4}{c}{\psi}\\
+&+&+&+&+&+&+4&0&0&-2&-&-&+&+&-&-&0&0&0&-2\\
&&+&+&+&-&0&0&0&-2&&&+&+&-&+&+4&0&0&-2\\
&&-&+&+&-&0&-4&0&-2&&&-&+&-&+&0&-4&0&-2\\
&&-&+&-&-&0&-4&0&-2&&&-&+&+&+&0&-4&0&-2\\
&&-&-&-&-&-4&-4&0&-2&&&-&-&+&+&0&-4&0&-2\\
&&-&-&-&+&0&-4&0&-2&&&-&-&+&-&-4&-4&0&-2\\
&&+&-&-&+&0&0&0&-2&&&+&-&+&-&0&0&0&-2\\
&&+&-&+&+&0&0&0&-2&&&+&-&-&-&0&0&0&-2\\[4pt]
-&+&+&+&-&+&+4&0&0&-2&+&-&+&+&+&-&0&0&0&-2\\
&&+&+&+&+&+4&0&0&-2&&&+&+&-&-&0&0&0&-2\\
&&-&+&+&+&0&-4&0&-2&&&-&+&-&-&0&-4&0&-2\\
&&-&+&+&-&0&-4&0&-2&&&-&+&-&+&0&-4&0&-2\\
&&-&-&+&-&-4&-4&0&-2&&&-&-&-&+&0&-4&0&-2\\
&&-&-&-&-&-4&-4&0&-2&&&-&-&+&+&0&-4&0&-2\\
&&+&-&-&-&0&0&0&-2&&&+&-&+&+&0&0&0&-2\\
&&+&-&-&+&0&0&0&-2&&&+&-&+&-&-4&-4&-4&-6\\
\end{array}
\]
\endgroup

\[
\begin{array}{lll}
\text{Here the first two columns apply}&\text{to }\frac12(M-1)\text{ even}\\
\text{the last two}&\text{to }\frac12(M-1)\text{ odd}\\
\text{the first and third}&\text{to }\frac12(m-1)\text{ even}\\
\text{the second and fourth}&\text{to }\frac12(m-1)\text{ odd}
\end{array}
\]

\SourceLeaf{377}
\clearpage
\Article{17}
The $128$ cases distinguished in the above table in determining $\psi$ can be expressed much more briefly as follows:
\[
\psi=k+l
\]
$k=-4$ when $a,A,\alpha,b,B,\beta$ have, respectively, the signs $+\ +\ +\ -\ -\ -$; otherwise always
\[
k=0
\]

\begingroup\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{ll|ll}
\frac12(M-1)\text{ even}&\frac12(m-1)\text{ even}&l=+4,&\text{when }AB\beta\text{ positive}\\
&&-4,&\text{when }AB\beta\text{ negative}\\
&&0,&\text{in all other cases}\\[3pt]
\frac12(M-1)\text{ even}&\frac12(m-1)\text{ odd}&l=-4,&\text{when }A\text{ negative}\\
&&0,&\text{when }A\text{ positive}\\[3pt]
\frac12(M-1)\text{ odd}&\frac12(m-1)\text{ even}&l=0&\\[3pt]
\frac12(M-1)\text{ odd}&\frac12(m-1)\text{ odd}&l=-2&
\end{array}
\]
\endgroup

It remains to be tried whether it is more advantageous to take $A$ and $a$ positive, but $m\equiv1$, $M\equiv1$ only modulo $2$ (not modulo $2+2i$). The final result must be
\[
\text{Dec. }\frac mM-\text{Dec. }\frac Mm\equiv
\]
\[
\begin{array}{r|rrrr}
&\multicolumn{4}{c}{M\equiv}\\
m\equiv&1&1+2i&3&3+2i\\\hline
1&0&0&0&0\\
1+2i&0&2&2&0\\
3&0&2&0&2\\
3+2i&0&0&2&2
\end{array}
\]
Everything modulo $4$.
\BookRule{.3\textwidth}

\clearpage
\SourceLeaf{378}
\par\bigskip\Needspace{9\baselineskip}
\pdfbookmark[1]{Theory of Biquadratic Residues. VI.}{en-nachlass-biquadratic-VI}
\centerline{[VI.]}\medskip
\begin{center}\large\scshape Theory of Biquadratic Residues.\end{center}
\BookRule{.18\textwidth}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[2]{Art. #1}{en-nachlass-biquadratic-VI-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\Article{1}
Let a sequence of complex integers $\varphi,\varphi^{\prime},\varphi^{\prime\prime}$, and so on, satisfy two conditions: first, they are all pairwise incongruent modulo $\mu=\alpha+\beta i$, where $\alpha$ and $\beta$ denote real integers; second, every complex integer is congruent to one of them modulo $\mu$. Under this assumption, the collection of numbers $\varphi,\varphi^{\prime},\varphi^{\prime\prime}$, and so on, is called a complete residue system for the modulus $\mu$. It has been proved that the number of its members equals the norm of $\mu$, that is, the number $\alpha\alpha+\beta\beta$, which will be denoted by $\nu$.

\Article{2}
Among the numbers $\varphi,\varphi^{\prime},\varphi^{\prime\prime}$, and so on, one is divisible by $\mu$. If it is excluded and the collection of the others is denoted by $\chi$, then $\chi$ forms a complete system of residues not divisible by the modulus, their number being $=\nu-1$. If we restrict the investigation to odd moduli, $\nu-1$ is divisible by $4$. Furthermore, $f,if,-f,-if$ will then be pairwise incongruent; hence the numbers in $\chi$ congruent, respectively, to $if,-f,-if$ are distinct from one another and from $f$. (Associated and composite numbers.)

This partitions $\chi$ into four groups or partial systems $\kappa,\kappa^{\prime},\kappa^{\prime\prime},\kappa^{\prime\prime\prime}$. Place any number from $\chi$, for example $\varphi$, in the group $\kappa$, and the three members of $\chi$ congruent to $i\varphi,-\varphi,-i\varphi$ in the groups $\kappa^{\prime},\kappa^{\prime\prime},\kappa^{\prime\prime\prime}$, in that order. After removing these four numbers from $\chi$, again place any one of the remaining numbers in $\kappa$, and the three that depend on it in the same way in $\kappa^{\prime},\kappa^{\prime\prime},\kappa^{\prime\prime\prime}$. Continue until the entire system $\chi$ has been distributed. The groups $\kappa,\kappa^{\prime},\kappa^{\prime\prime},\kappa^{\prime\prime\prime}$ will be called associated quarter systems. They clearly have the following properties:

\SourceLeaf{379}
\begin{enumerate}
\GaussNewcommand{\labelenumi}{\arabic{enumi})}
\item Each quarter system consists of $\frac14(\nu-1)=\frac14(\alpha\alpha+\beta\beta-1)$ numbers.
\item The characteristic property of a quarter system is that none of its numbers, either itself or multiplied by $i,-1$ or $-i$, is congruent to another number in the same quarter system, whereas every number not divisible by $\mu$, either itself or multiplied by $i,-1$ or $-i$, occurs in it or is congruent to one of its members.
\item Just as multiplying the numbers in $\kappa$ by $i,-1$ and $-i$ gives, respectively, the numbers in $\kappa^{\prime},\kappa^{\prime\prime},\kappa^{\prime\prime\prime}$, or numbers congruent to them, multiplying the numbers in $\kappa^{\prime}$ by those factors reproduces, respectively, the numbers in $\kappa^{\prime\prime},\kappa^{\prime\prime\prime},\kappa$; multiplying the numbers in $\kappa^{\prime\prime}$ similarly reproduces the numbers in $\kappa^{\prime\prime\prime},\kappa,\kappa^{\prime}$; finally, multiplying the numbers in $\kappa^{\prime\prime\prime}$ reproduces $\kappa,\kappa^{\prime},\kappa^{\prime\prime}$.
\end{enumerate}

For brevity, this mutual dependence of the four quarter systems can be expressed as
\[
\begin{aligned}
\kappa^{\prime}&\equiv i\kappa,\\
\kappa^{\prime\prime}&\equiv-\kappa\equiv i\kappa^{\prime},\\
\kappa^{\prime\prime\prime}&\equiv i\kappa^{\prime\prime}\equiv-\kappa^{\prime}\equiv-i\kappa.
\end{aligned}
\]

\Article{3}
If $m$ denotes a complex integer having no common divisor with $\mu$, and every number of a quarter system $\kappa$ is multiplied by $m$, the products, or any numbers congruent to them, themselves form a quarter system. Likewise, multiplying the numbers of the systems $\kappa^{\prime},\kappa^{\prime\prime},\kappa^{\prime\prime\prime}$ gives three further quarter systems associated with the first. The proof is easy to give. Denote these four new systems by $m\kappa,m\kappa^{\prime},m\kappa^{\prime\prime},m\kappa^{\prime\prime\prime}$, whether the products themselves or only numbers congruent to them are chosen. In the latter case, the choice can always be made from one of the systems $\kappa,\kappa^{\prime},\kappa^{\prime\prime},\kappa^{\prime\prime\prime}$. Thus the system $\chi$ has been partitioned into quarter systems in two different ways, at least generally speaking. Suppose that $m\kappa$ has in common

\[
\begin{array}{rl}
\text{with }\kappa\dotsfive&\lambda\text{ numbers}\\
\kappa^{\prime}\dotsfive&\lambda^{\prime}\text{ numbers}\\
\kappa^{\prime\prime}\dotsfive&\lambda^{\prime\prime}\text{ numbers}\\
\kappa^{\prime\prime\prime}\dotsfive&\lambda^{\prime\prime\prime}\text{ numbers}
\end{array}
\]
Then $\kappa^{\prime}$ with $m\kappa^{\prime}$, $\kappa^{\prime\prime}$ with $m\kappa^{\prime\prime}$, and $\kappa^{\prime\prime\prime}$ with $m\kappa^{\prime\prime\prime}$ will also have $\lambda$ members in common;
\SourceLeaf{380}
$\kappa^{\prime\prime}$ with $m\kappa^{\prime}$, $\kappa^{\prime\prime\prime}$ with $m\kappa^{\prime\prime}$, $\kappa$ with $m\kappa^{\prime\prime\prime}$, $\lambda^{\prime}$ members, and so on. Let $\varepsilon$ be the least residue of $\lambda^{\prime}+2\lambda^{\prime\prime}+3\lambda^{\prime\prime\prime}$ modulo $4$, or let $\varepsilon$ be one of the four numbers $0,1,2,3$ according as $\lambda^{\prime}+2\lambda^{\prime\prime}+3\lambda^{\prime\prime\prime}$ has the form $4n,4n+1,4n+2,4n+3$. I now claim that $\varepsilon$ is independent of the arrangement of the quarter system $\kappa$.

To make the proof easier, I use the following notation. Let $\Pi\psi$ denote the number $0,1,2,3$ according as the number $\psi$, not divisible by $\mu$, occurs (itself or through representation by congruence) in the group $\kappa,\kappa^{\prime},\kappa^{\prime\prime},\kappa^{\prime\prime\prime}$. The following consequences are therefore immediate:

I.\quad $\Pi(i\psi)\equiv1+\Pi\psi\ (\text{mod. }4)$.

II.\quad The number $i^{-\Pi\psi}\pdot\psi$ occurs, itself or through representation by congruence, in the group $\kappa$.

III.\quad $\Sigma\Pi m\varphi\equiv\varepsilon,\ (\text{mod. }4)$, when the sum extends over all members $\varphi$ occurring in $\kappa$.

Now let $k$ be another quarter system, consisting of $f,f^{\prime},f^{\prime\prime}$, and so on, while $\kappa$ consists of $\varphi,\varphi^{\prime},\varphi^{\prime\prime}$, and so on. I assume, as is allowed because the \emph{order} of the members of $\kappa$ is arbitrary, that $f$ is identical with or associated with $\varphi$, $f^{\prime}$ with $\varphi^{\prime}$, $f^{\prime\prime}$ with $\varphi^{\prime\prime}$, and so on. Let the quarter groups associated with $k$ be $k^{\prime}(\equiv ik)$, $k^{\prime\prime}(\equiv-k)$, $k^{\prime\prime\prime}(\equiv-ik)$. Furthermore, let the characteristic $\mathrm{P}$ have the same meaning for the groups $k,k^{\prime},k^{\prime\prime},k^{\prime\prime\prime}$ as $\Pi$ has for $\kappa,\kappa^{\prime},\kappa^{\prime\prime},\kappa^{\prime\prime\prime}$, so that $\mathrm{P}\psi=0,1,2,3$ according as $\psi$ belongs to $k,k^{\prime},k^{\prime\prime},k^{\prime\prime\prime}$.

Thus, if the partition of $\chi$ into the quarter systems $k,k^{\prime},k^{\prime\prime},k^{\prime\prime\prime}$ is used instead of $\kappa,\kappa^{\prime},\kappa^{\prime\prime},\kappa^{\prime\prime\prime}$, the least residue of $\mathrm{P}mf+\mathrm{P}mf^{\prime}+\mathrm{P}mf^{\prime\prime}+\mathrm{P}mf^{\prime\prime\prime}$, and so on, and so on, or of $\Sigma\mathrm{P}mf$, modulo $4$, takes the place of $\varepsilon$; and it remains to prove that $\Sigma\mathrm{P}mf-\Sigma\Pi m\varphi$ is divisible by $4$.

We write this quantity as
\[
\begin{array}{l}
\phantom{+}\mathrm{P}mf+\mathrm{P}mf^{\prime}+\mathrm{P}mf^{\prime\prime}+\mathrm{P}mf^{\prime\prime\prime}+\text{and so on}\\
-\mathrm{P}m\varphi-\mathrm{P}m\varphi^{\prime}-\mathrm{P}m\varphi^{\prime\prime}-\mathrm{P}m\varphi^{\prime\prime\prime}-\\
+\mathrm{P}m\varphi+\mathrm{P}m\varphi^{\prime}+\mathrm{P}m\varphi^{\prime\prime}+\mathrm{P}m\varphi^{\prime\prime\prime}+\\
-\Pi m\varphi-\Pi m\varphi^{\prime}-\Pi m\varphi^{\prime\prime}-\Pi m\varphi^{\prime\prime\prime}-
\end{array}
\]

Since, by assumption, $f$ and $\varphi$ are congruent or associated, the same holds for $mf$ and $m\psi$, and

\SourceLeaf{381}
\[
\left.\begin{aligned}
f&\equiv i^{-\mathrm{P}\varphi}\varphi\\
i^{-\mathrm{P}mf}mf&\equiv i^{-\mathrm{P}m\varphi}m\varphi
\end{aligned}\right\}\ \text{mod. }\mu
\]
From this it follows easily that $\mathrm{P}mf-\mathrm{P}m\varphi\equiv-\mathrm{P}\varphi\ (\text{mod. }4)$ and that the sum of the top two rows $\equiv-\Sigma\mathrm{P}\varphi$. Furthermore, since $\mathrm{P}m\varphi-\Pi m\varphi\equiv\mathrm{P}(i^{-\Pi m\varphi}m\varphi)$, $m\varphi\pdot i^{-\Pi m\varphi}$ belongs to $\kappa$, and the collection of \emph{all} $m\varphi\pdot i^{-\Pi m\varphi}$, regardless of order, agrees with all $\varphi$, the sum of \emph{all} $\mathrm{P}(m\varphi\pdot i^{-\Pi m\varphi})$ will equal the sum of all $\mathrm{P}\varphi$. Thus the sum of the third and fourth rows $\equiv\Sigma\mathrm{P}\varphi\ (\text{mod. }4)$, and hence the sum of all four rows $\equiv0\ (\text{mod. }4)$. Which was to be proved.

Since $\varepsilon$ thus depends only on $m$ and $\mu$, independently of the choice of quarter systems, we shall call $\varepsilon$ the character of the number $m$ in relation to the modulus $\mu$ and denote it by $\text{Ch. }m\ (\text{mod. }\mu)$. It is easy to see that this only generalizes, or includes, the definition given (Art. $\ldots$) for the case in which $\mu$ is prime.

\Needspace{22\baselineskip}
\Article{4}
I now turn to \emph{specific} arrangements of the quarter systems, and set the modulus, to be denoted by $m$, $=ea+ebi$, so that the positive integer $e$ denotes the greatest real divisor, or the greatest divisor common to the two components of $m$; thus $a,b$ are relatively prime. The quarter system with the simplest arrangement will be the one whose members $x+iy$ are such that $ax+by$ is positive and less than $\frac12e(aa+bb)$, while $ay-bx$ is nonnegative and likewise less than $\frac12e(aa+bb)$; the latter condition is deliberately expressed so as to include the cases in which $ay-bx=0$. It is easy to see that there will be $\frac12(e-1)$ such cases in all, namely

\[
\begin{array}{rlrl}
x&=a,&y&=b\\
x&=2a,&y&=2b\\
x&=3a,&y&=3b\\
\multicolumn{4}{c}{\text{and so on, up to}}\\
x&=\frac12(e-1)a,&y&=\frac12(e-1)b
\end{array}
\]
and hence none at all if the components of $m$ have no common divisor.
\SourceLeaf{382}
Let us call this quarter system $k$, and let $k^{\prime},k^{\prime\prime},k^{\prime\prime\prime}$ be those obtained by multiplying the numbers belonging to $k$ by $i,-1,-i$; or one may also put
\[
k^{\prime}=m+ik,\quad k^{\prime\prime}=(1+i)m-k,\quad k^{\prime\prime\prime}=im-ik
\]

This gives the following rule for deciding whether any given integer $x+iy$ not divisible by $m$ is congruent to a member of $k,k^{\prime},k^{\prime\prime}$ or $k^{\prime\prime\prime}$. Namely, $2(ax+by)$ can be put in the form $Pe(aa+bb)+Q$, and $2(ay-bx)$ in the form $Re(aa+bb)+S$, with $P,Q,R,S$ real integers satisfying the following conditions:

\begin{center}if $x+iy$ is congruent to a number from\end{center}
\begingroup\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{l||l|l|l|l}
\text{so that}&k&k^{\prime}&k^{\prime\prime}&k^{\prime\prime\prime}\\
P&\text{even}&\text{odd}&\text{odd}&\text{even}\\
R&\text{even}&\text{even}&\text{odd}&\text{odd}\\
Q&\text{positive}&\text{positive}&\text{positive}&\text{nonnegative}\\
e(aa+bb)-Q&\text{positive}&\text{nonnegative}&\text{positive}&\text{positive}\\
S&\text{nonnegative}&\text{positive}&\text{positive}&\text{positive}\\
e(aa+bb)-S&\text{positive}&\text{positive}&\text{nonnegative}&\text{positive}
\end{array}
\]
\endgroup

The matter is easier to survey if the cases in which neither of the numbers $ax+by$, $ay-bx$ is divisible by $e(aa+bb)$ are distinguished from the rest.

I. In the first case, simply take for $P$ the (algebraically) smaller of the two integers between which $\frac{2(ax+by)}{e(aa+bb)}$ lies strictly, and likewise for $R$ the smaller of the two between which $\frac{2(ay-bx)}{e(aa+bb)}$ lies.

II. If $ax+by$ is divisible by $e(aa+bb)$, then $ay-bx$ will be divisible by $aa+bb$, but not by $e(aa+bb)$ (since otherwise $x+iy$ would be divisible by $ea+ebi$). If now $R$, that is, the integer immediately below $\frac{2(ay-bx)}{e(aa+bb)}$, is even, then $x+iy$ will be congruent modulo $ea+ebi$ to a number from $k^{\prime}$, but to one from $k^{\prime\prime\prime}$ if $R$ is odd.

III. If $ay+bx$ is divisible by $e(aa+bb)$, but $ax+by$ is not, then $x+iy$ will be congruent to a number from $k$ or from $k^{\prime\prime}$, according as the integer algebraically immediately below $\frac{2(ax+by)}{e(aa+bb)}$ is even or odd.

\SourceLeaf{383}

\Article{5}
The following method for determining the character of a given integer $M=A+Bi$ relative to the odd modulus $m=ea+ebi$ that does not divide it is readily derived from the above.

For brevity we use the following notation. If $p$ denotes any nonintegral real number, let $[p]$ denote the integer that makes both $p-[p]$ and $1+[p]-p$ positive. This definition therefore excludes applying the notation to integers. If the definition required neither $p-[p]$ nor $1+[p]-p$ to be negative, the symbol $[p]$ would be ambiguous when $p$ is an integer. One could also, as was done in an earlier paper, require $1+[p]-p$ to be positive and $p-[p]$ merely to be nonnegative. For our purpose it is somewhat more convenient to keep to the first definition.

Accordingly, the quarter system $k$ consists of all integers $f$ for which, on putting $\frac{2f}{m}=\xi+\eta i$, $\xi$ lies strictly between $0$ and $1$, while $\eta$ lies between $0$ and $1$, with $0$ included; or
\[
\begin{array}{lll}
&[\xi]=0,&[\eta]=0\\
\text{or}&[\xi]=0,&\eta=0
\end{array}
\]

If now, for every $f$, we put $\frac{2fM}{m}=\xi+i\eta$ and take
\begingroup\small\setlength{\arraycolsep}{2pt}
\[
\begin{array}{rl}
\Psi f=0&\text{if both }[\xi]\text{ even and either }[\eta]\text{ even or }\eta\text{ integer}\\
1&[\eta]\text{ even and either }[\xi]\text{ odd or }\xi\text{ integer}\\
2&[\xi]\text{ odd and either }[\eta]\text{ odd or }\eta\text{ integer}\\
3&[\eta]\text{ odd and either }[\xi]\text{ even or }\xi\text{ integer}
\end{array}
\]
\endgroup

or, in tabular form,
\[
\begin{array}{l|c|c|c}
&[\eta]\text{ even}&[\eta]\text{ odd}&\eta\text{ integer}\\\hline
[\xi]\text{ even}&0&3&0\\
\relax[\xi]\text{ odd}&1&2&2\\
\xi\text{ integer}&1&3&-\ \pdot
\end{array}
\]
which may be denoted by $\nabla(\xi+i\eta)$, then the required character of the number $M$ relative to the modulus $m$ equals the least residue of $\Sigma\Psi f$ modulo $4$.

\SourceLeaf{384}

\Needspace{18\baselineskip}
\Article{6}
The rule given in the preceding article is general; for the case in which $M$ is odd, however, we shall give it another form. At the same time we shall assume that the real parts of $m$ and $M$ are odd, and hence their imaginary parts even.

To each number $f$ belonging to the quarter system $k$ we assign another number $g$, derived from $f$ as follows. On putting $\frac{2f}{m}=\xi+i\eta$, four cases are distinguished:
\[
\begin{array}{ll}
\mathrm{I.}&\text{If }[2\xi]=0\text{ and either }[2\eta]=0\text{ or }\eta=0\\
\mathrm{II.}&\text{If }[2\xi]=1\text{ and either }[2\eta]=0\text{ or }\eta=0\\
\mathrm{III.}&\text{If }[2\xi]=0\text{ and }[2\eta]=1\\
\mathrm{IV.}&\text{If }[2\xi]=1\text{ and }[2\eta]=1
\end{array}
\]
In the first case put $g=2f$, in the second $g=im-2if$, in the third $g=m+2if$, and in the fourth $g=(1+i)m-2f$. It is easy to see that the collection of all $g$ forms a complete quarter system $l$; its defining property is that, on putting $\frac gm=\xi+i\eta$, the following conditions hold together:

\[
\begin{array}{llll}
\text{either}&[\xi]=0,&[\eta]=0&\\
\text{or}&\eta=0,&[\xi]=0&\text{and }g\text{ divisible by }1+i\\
\text{or}&\xi=0,&[\eta]=0&\text{and }g\text{ not divisible by }1+i
\end{array}
\]
It follows that $l$ differs from $k$ only in that the numbers in $k$ for which $\eta=0$ and which are not divisible by $1+i$, namely
\[
\begin{aligned}
&a+bi,\quad3(a+bi),\quad5(a+bi)\ldots\frac{e-3}{2}(a+bi)\\
&\text{or up to }\frac{e-1}{2}(a+bi)
\end{aligned}
\]
according as $e$ has the form $4n+1$ or $4n+3$, are absent from $l$, while their products by $i$ occur in the latter collection instead. At the same time one sees that, for $e=1$, that is, when $m$ is divisible by no real integer, $k$ and $l$ are entirely the same.

It now remains to derive $\Psi f$ directly from the $g$ corresponding to $f$. The result is that, for the above $4$ cases,
\[
\begin{aligned}
\mathrm{I.}\quad&\Psi f=\nabla\frac{gM}{m}\\
\mathrm{II.}\quad&\Psi f=\left\{\begin{array}{ll}
-\nabla\frac{gM}{m}&\begin{gathered}\text{if neither the real nor imaginary part}\\\text{ of }\frac{gM}{m}\text{ is an integer}\end{gathered}\\
1-\nabla\frac{gM}{m}&\text{if either is an integer}
\end{array}\right.
\end{aligned}
\]
III. as II.\quad IV. as I.
\BookRule{.3\textwidth}

\clearpage
\SourceLeaf{385}

\par\bigskip\Needspace{8\baselineskip}
\pdfbookmark[1]{Remarks on the Theory of Biquadratic Residues}{en-nachlass-biquadratic-bemerkungen}
\begin{center}\large\scshape Remarks.\end{center}
\BookRule{.2\textwidth}
Judging by the position of the manuscripts in a notebook, the fragments designated I and II in this printed edition date from $1811$ or the time immediately following. Of the preceding attempts to prove the fundamental theorem for biquadratic residues by the methods applied here to the residue $1+i$, a record survives that settles the special case of the residue $1+2i$ and starts from the determination of the biquadratic character appended as a note to Article $6$ of Fragment III. The manuscripts also supplement the historical information published by \textsc{Gauss} in the notices of his arithmetical papers: the theorems included in Articles $15$ to $20$ of the \emph{Theoria residuorum biquadrat.} were written down before the \emph{Theoria motus corporum coel.} was worked out. The investigations of cubic residues mentioned in those notices were probably never worked up in full; what is recorded consists of proofs of the reciprocity theorems for two primes, one of them real, carried out with the methods provided by the paper \emph{Disquisitionum circa aequationes puras ulterior evolutio}.

Fragments III to VI form separate booklets in the manuscripts. For the first three, the handwriting points to a date not far from that of Fragments I and II, while a considerably later date must be assumed for the last, No. VI.

\par\medskip
[I.] Art. $10$. The number of lattice points in $(z,z^{\prime},z^{\prime}+\zeta,z+\zeta)$ is determined by the theorem: if $a$ and $b$ are relatively prime, the straight line drawn from $\xi+\eta i$ to $\xi+\eta i+a+bi$ passes through one lattice point when the imaginary part of $(\xi+\eta i)\pdot(-a+bi)$ is an integer.

\SourceLeaf{386}

[I.] Art. $17$. The first transformation of the last $S$ in the expression for $\Delta S$ is obtained by dividing the region in question into three parts such that this $S$ becomes
\[
\begin{aligned}
&S\bigl(\tfrac12m+\tfrac12-\tfrac12i,\ (\tfrac12+\tfrac12i)m,\\
&\qquad(\tfrac12+\tfrac12i)m+i,\ \tfrac12m+\tfrac12+\tfrac12i_{(+)}\bigr)\\
&-S\bigl(\tfrac12m,\ \tfrac12m+\tfrac12+\tfrac12i_{(+)},\ \tfrac12m+\tfrac12-\tfrac12i\bigr)\\
&-S\bigl((\tfrac12+\tfrac12i)m,\ \tfrac12m,\ \tfrac12m+\tfrac12-\tfrac12i\bigr)
\end{aligned}
\]
then counting the lattice points in the first part by means of the theorem in Article $10$, and further noting that the second part contains no lattice point.

The second transformation is obtained by multiplying the quantities corresponding to the vertices of the third part by $i$ and increasing them by the integer $(1-i)\frac{m-1}{2}$; finally, the third is obtained by comparing the resulting figure, according to the rule of Article $16$, with the figure displaced from it by $\frac{-1}{1+i}$.

[I.] Art. $[18.]$ An explanation of the first scheme is found in Articles $1$ to $6$ of the fragment written later and designated here by [II.].

[I.] Art. $[18.]\ (2.)$ The geometric interpretation, with the aid of the two systems of lattice points
\[
[-2iQ-\tfrac12,\tfrac12,iQ]=[-2iQ+\tfrac12,\tfrac12,iQ]=\mathrm{IV}^{*}
\]
and
\[
-[-2iQ+\tfrac12i,-\tfrac12i,iQ]=-[-2iQ-\tfrac12i,-\tfrac12i,iQ]=\mathrm{X}^{*}
\]
gives the equations
\[
\begin{aligned}
\mathrm{IV}-\mathrm{IV}^{*}+[-2iQ,\tfrac12i,-\tfrac12]
&=-\mathrm{X}+\mathrm{X}^{*}+[-iQ,\tfrac12i,-\tfrac12]\\
\mathrm{XIII}+\mathrm{IV}^{*}&=[-2iQ,1,iQ]=-I(-2iQ)+I(-iQ)\\
\mathrm{V}+\mathrm{X}^{*}&=-[-2iQ,-i,iQ]=R(-2iQ)-R(-iQ)
\end{aligned}
\]
where, in general, $Rx$ and $Ix$ denote the greatest integers contained in the real part and in the coefficient of the imaginary part of $x$, respectively.

But $[-2iQ,\tfrac12i,-\tfrac12]$ is the number of lattice points in the square whose centre is at $-2iQ-\tfrac14+\tfrac14i$ and whose endpoints have the displacements $\tfrac12$ and $\tfrac12i$ between them.

$[-iQ,\tfrac12i,-\tfrac12]$ or $[-2iQ,-\tfrac12i,\tfrac12]$ is the number of lattice points in an equal square with centre $-2iQ+\tfrac14-\tfrac14i$.

[I.] Art. $[18.]\ (3.)$ With the aid of the lattice points $[0,\tfrac12i,-iQ]=-[-\tfrac12i,-\tfrac12i,-iQ]=\mathrm{I}^{*}$ one obtains

\SourceLeaf{387}

\[
\begin{aligned}
\mathrm{VII}-\mathrm{XII}&=\mathrm{I}-\mathrm{I}^{*}+[-iQ,\tfrac12,\tfrac12i]-[0,\tfrac12,\tfrac12i]\\
&=\mathrm{I}-\mathrm{I}^{*}+[-2iQ,\tfrac12,\tfrac12i]\\
\mathrm{II}-\mathrm{I}^{*}&=[0,-i,-iQ]=-R0+R(-iQ)\\
\mathrm{IX}-\mathrm{I}&=[0,-1,-iQ]=I0-I(-iQ)\\
\mathrm{VI}-\mathrm{XII}&=-[\tfrac12i,-1,-iQ]=-I(\tfrac12i)+I(-iQ+\tfrac12i)\\
\mathrm{VIII}-\mathrm{XIV}&=-[\tfrac12,-1-i,\tfrac12im_{(-)}]=\frac{a-1}{2}+\frac b2
\end{aligned}
\]

[II.] Art. $10$. We have
\[
\begin{aligned}
\Upsilon P^{\prime}&\equiv-\Upsilon(-iP^{\prime}+\tfrac12im),\\
\Upsilon P^{\prime\prime}&\equiv-1-\Upsilon(P^{\prime\prime}-\tfrac12im),\\
\Upsilon P^{\prime\prime\prime}&\equiv1+\Upsilon(-iP^{\prime\prime\prime})\ (\text{mod. }4)
\end{aligned}
\]
and $-iP^{\prime}+\tfrac12im$, $P^{\prime\prime}-\tfrac12im$ are the lattice points in I and VI, respectively, increased by $\tfrac12i$.

[III.] Art. $6$. I have added to the present paper the rules given in the note for determining $\mathrm{Dec.}\frac Mm$, taking them from another place in the manuscripts. The first of these two rules, which, as is easy to see, agrees with the second, follows from that of Article $6$, because
\[
\begin{gathered}
k\equiv f\pdot i^{-n}\ (\text{mod. }m),\quad n=\Theta\frac{2fM}{m},\quad p=mm^{\prime},\\
\left[\frac{2km^{\prime}}p\right]^2\equiv\Theta\frac{2km^{\prime}}p\ (\text{mod. }2+2i)
\end{gathered}
\]
holds.

[III.] Art. $8$ contains in the manuscript an example for Article $7$, namely the determination of the decident of $-1+2i$ for the modulus $-11+4i$.

[III.] Art. $10$. For the remark ‘to be expressed differently’, compare Article $3$ of the following fragment [IV].

[IV.] Articles $1$. $2$. $4$ contain in the manuscript, besides what is printed here, the application to the two examples for $m=5+8i$, $M=9+4i$ and for $m=9+4i$, $M=5+8i$.

[V.] Art. $[7.]$ Here, as in Article $1$ of the preceding fragment [IV], $\mathrm{Dec.}\frac mM$ denotes the value of
\[
\Sigma(-1)^X\Sigma(-1)^Y\mathrm{Int.}\,p
\]
where the summation extends over all integers $X$ and $Y$ for which the corresponding $\xi$ and $\eta$ lie within the bounds $0$ and $\tfrac12$.

The text states that the formulas for the decident in Articles $7$ and $15$ were found in two distinct
\SourceLeaf{388}
ways. To keep these explanations from becoming too long, however, they are derived here from a common source.

For any fixed integer value of $X$, let $Y^{*}$ be the smaller and $Y^{**}$ the larger of the two values of $Y$ corresponding to the boundary values of $\xi$, $\eta$. Let the values of $p$ corresponding to $Y^{*}$ and $Y^{**}$ be $p^{*}$ and $p^{**}$. Like $Y^{*}$ and $Y^{**}$, they cannot be equal to one another, since the sum $\Sigma$ does not extend over the boundary values of $\xi$ and $\eta$.

Sum over all values of $Y$ occurring for the same $X$, in the same way as in the preceding two papers [III] and [IV]. Put $[\tfrac12Y^{\prime\prime}-\tfrac12]-[\tfrac12Y^{\prime}-\tfrac12]$ for the number of odd integers between $Y^{\prime}$ and $Y^{\prime\prime}$, and add the intensors referring to the bounds $\xi=0$ and $=\tfrac12$ twice, with opposite signs. This gives for $\Sigma(-1)^Y\mathrm{Int.}\,p$ the expression consisting of seven parts
\[
\begin{gathered}
-\Sigma[-\mathrm{Int.}(p-\mu\omega i)+\mathrm{Int.}(p+\mu\omega i)]\\
\text{taking all }p\text{ for which }[Y]\text{ even,}\\
x\text{ or }y\text{ integer, incl. }\xi=0\text{ and }\tfrac12,\quad
\text{excl. }\eta=0\text{ and }\tfrac12
\end{gathered}
\]
\[
\left.\begin{aligned}
&-\mathrm{Int.}(p^{*}-\mu\omega i)\text{ if }[Y^{*}]\text{ even}\\
&+\mathrm{Int.}(p^{**}+\mu\omega i)\text{ if }[Y^{**}]\text{ even}
\end{aligned}\right\}\ \xi=0\text{ or }\tfrac12,\quad0<\eta<\tfrac12
\]
\[
\left.\begin{aligned}
&-\mathrm{Int.}(p^{*}+\mu\omega i)\text{ if }[Y^{*}]\text{ even}\\
&+\mathrm{Int.}(p^{**}-\mu\omega i)\text{ if }[Y^{**}]\text{ even}
\end{aligned}\right\}\ 0<\xi<\tfrac12,\quad\eta=0\text{ or }\tfrac12
\]
\[
\left.\begin{aligned}
&-\mathrm{Int.}(p^{*}+\mu\omega i)\text{ if }[Y^{*}]\text{ even}\\
&+\mathrm{Int.}(p^{**}-\mu\omega i)\text{ if }[Y^{**}-\omega]\text{ even}
\end{aligned}\right\}\ \xi=0\text{ or }\tfrac12,\quad\eta=0\text{ or }\tfrac12
\]
which, multiplied by $(-1)^X$ and summed over all integer values of $X$, gives the decident $\frac mM$.

In this way, the first part of the expression gives, from the $\varepsilon$ formed according to Article $2$, Rule I,
\[
\begin{aligned}
&\Sigma\varepsilon\text{ where }X\text{ integer, }[Y]\text{ even}\\
&-\Sigma\varepsilon\text{ where also }y\text{ integer, }[x]\text{ even}
\end{aligned}
\]
For the following parts one may put
\[
\left.\begin{aligned}
&-(B)\mathrm{Int.}(p-B\mu\omega i)\text{ if }\xi=0\\
&+(B)\mathrm{Int.}(p+B\mu\omega i)\text{ if }\xi=\tfrac12
\end{aligned}\right\}\ X\text{ integer, }[Y]\text{ even, }0<\eta<\tfrac12
\]
\[
\left.\begin{aligned}
&-(A)\mathrm{Int.}(p+A\mu\omega i)\text{ if }\eta=0\\
&+(A)\mathrm{Int.}(p-A\mu\omega i)\text{ if }\eta=\tfrac12
\end{aligned}\right\}\ X\text{ integer, }[Y]\text{ even, }0<\xi<\tfrac12
\]
\[
\begin{gathered}
-\tfrac12[(A^{\prime})+(B^{\prime})]\mathrm{Int.}(p+A^{\prime}\mu\omega i)\\
\text{if }X\text{ integer, }[Y+A^{\prime}\omega]\text{ even, }\xi\text{ and }\eta=0\text{ or }\tfrac12
\end{gathered}
\]
where $A^{\prime}=+A$ or $-A$ when $\eta=0$ or $\tfrac12$, and $B^{\prime}=+B$ or $-B$ when $\xi=0$ or $\tfrac12$; here, for example, the notation $(A):+1$ or $-1$ is used according as $A$ is positive or negative.

Multiply by $(-1)^X$ and sum over $X$, making the following substitutions in these expressions, namely in the
\[
\begin{aligned}
\text{first}\quad&p-B\mu\omega i,\ P-BD\omega i,\ \pi-AB\omega i-BB\omega,\ X,\ [Y]\\
&\text{respectively into }ip,\ iP,\ i\pi,\ -Y,\ [X]\\[3pt]
\text{second}\quad&p+B\mu\omega i,\ P+BD\omega i,\ \pi+AB\omega i+BB\omega,\ X,\ [Y]\\
&\dotstwo\quad p,\ P,\ \pi\quad X,\ [Y]\\[3pt]
\text{third}\quad&p+A\mu\omega i,\ P+AD\omega i,\ \pi+AA\omega i+AB\omega,\ X,\ [Y]\\
&\dotstwo\quad p,\ P,\ \pi\quad X,\ [Y]\\[3pt]
\text{fourth}\quad&p-A\mu\omega i,\ P-AD\omega i,\ \pi-AA\omega i-AB\omega,\ X,\ [Y]\\
&\dotstwo\text{ into }im-ip,\ iM-iP,\ i-i\pi,\ Y-B,\ A-1-[X]
\end{aligned}
\]

\SourceLeaf{389}
and denote the result from the fifth expression by $Q_1$. One then obtains
\[
\begin{aligned}
&-\Sigma(-1)^Y(B)\mathrm{Int.}\,ip,\\
&\qquad\text{where }Y\text{ integer, }[X]\text{ even, }\eta=\omega,\ 0<\xi<\tfrac12\\
&+\Sigma(-1)^X(B)\mathrm{Int.}\,p,\\
&\qquad\text{where }X\text{ integer, }[Y]\text{ even, }\xi=\tfrac12+\omega,\ 0<\eta<\tfrac12\\
&-\Sigma(-1)^X(A)\mathrm{Int.}\,p,\\
&\qquad\text{where }X\text{ integer, }[Y]\text{ even, }\eta=\omega,\ 0<\xi<\tfrac12\\
&+\Sigma(-1)^Y(A)\mathrm{Int.}(im-ip),\\
&\qquad\text{where }Y\text{ integer, }[X]\text{ even, }\xi=\tfrac12+\omega,\ 0<\eta<\tfrac12\\
&+Q_1
\end{aligned}
\]

Examining the individual cases shows that, under the assumption $M\equiv1\ (\text{mod. }2+2i)$,
\[
\begin{aligned}
Q_1={}&-\mathrm{Int.}\,\mu\omega i\text{ if }M\text{ in quadrant }1\text{}\\
&-\mathrm{Int.}(\tfrac12mi+\mu\omega i),\quad\text{if }M\text{ in quadrant }2\text{ and }\frac{M-1}{2}\text{ even}\\
&+\mathrm{Int.}(\tfrac12mi-\mu\omega i),\quad\text{if }M\text{ in quadrant }4\text{ and }\frac{M-1}{2}\text{ even}
\end{aligned}
\]
where a complex number is called even or odd according as it is divisible by $2$ or not.

Thus, using the $\varepsilon$ specified in Rules II and IV, one obtains
\[
\begin{aligned}
\mathrm{Dec.}\frac mM={}&\mathrm{I},& &\Sigma\varepsilon,\ \text{where }X\text{ integer, }[Y]\text{ even}\\
&&&-4\Sigma\varepsilon,\ \text{where also }y\text{ integer, }[x]\text{ even}\\
&\mathrm{II},&&-\Sigma\varepsilon\mathrm{Int.}\,ip,\ \text{where }Y\text{ integer, }[X]\text{ even}\\
&\mathrm{IV},&&+\Sigma\varepsilon\mathrm{Int.}\,p,\ \text{where }X\text{ integer, }[Y]\text{ even}\\
&\mathrm{II},&&+\Sigma\varepsilon\mathrm{Int.}\,p,\ \text{where }X\text{ integer, }[Y]\text{ even}\\
&\mathrm{IV},&&+\Sigma\varepsilon\mathrm{Int.}(im-ip),\ \text{where }Y\text{ integer, }[X]\text{ even}\\
&&&+Q_1
\end{aligned}
\]

The expression for the decident takes another form if one first sums over $X$, expressing the number of odd integers between $X^{\prime}$ and $X^{\prime\prime}$ by $[\tfrac12X^{\prime\prime}+\tfrac12]-[\tfrac12X^{\prime}+\tfrac12]$, namely
\[
\begin{aligned}
\mathrm{Dec.}\frac mM={}&\mathrm{I},& &\Sigma\varepsilon,\ \text{where }Y\text{ integer, }[X]\text{ odd}\\
&&&-4\Sigma\varepsilon,\ \text{where also }y\text{ integer, }[x]\text{ even}\\
&\mathrm{II},&&-\Sigma\varepsilon\mathrm{Int.}\,ip,\ \text{where }X\text{ integer, }[Y]\text{ even}\\
&\mathrm{IV},&&+\Sigma\varepsilon\mathrm{Int.}\,p,\ \text{where }Y\text{ integer, }[X]\text{ odd}\\
&\mathrm{II},&&+\Sigma\varepsilon\mathrm{Int.}\,p,\ \text{where }Y\text{ integer, }[X]\text{ odd}\\
&\mathrm{IV},&&+\Sigma\varepsilon\mathrm{Int.}(im-ip),\ \text{where }X\text{ integer, }[Y]\text{ odd}\\
&&&+Q_2
\end{aligned}
\]
\[
\begin{aligned}
Q_2={}&-\mathrm{Int.}(-\mu\omega),\quad\text{if }M\text{ in quadrant }2\text{}\\
&+\mathrm{Int.}(\tfrac12m-\mu\omega),\quad\text{if }M\text{ in quadrant }1\text{ and }\frac{M-1}{2}\text{ odd}\\
&-\mathrm{Int.}(\tfrac12m+\mu\omega),\quad\text{if }M\text{ in quadrant }3\text{ and }\frac{M-1}{2}\text{ odd}
\end{aligned}
\]

\SourceLeaf{390}
If one sums over $Y$ first, but uses the second method just applied for determining the number of odd integers between two values, one obtains
\[
\begin{aligned}
\mathrm{Dec.}\frac mM={}&\mathrm{I},& &\Sigma\varepsilon,\ \text{where }X\text{ integer, }[Y]\text{ odd}\\
&&&-4\Sigma\varepsilon,\ \text{where also }y\text{ integer, }[x]\text{ even}\\
&\mathrm{II},&&-\Sigma\varepsilon\mathrm{Int.}\,ip,\ \text{where }Y\text{ integer, }[X]\text{ odd}\\
&\mathrm{IV},&&+\Sigma\varepsilon\mathrm{Int.}\,p,\ \text{where }X\text{ integer, }[Y]\text{ odd}\\
&\mathrm{II},&&+\Sigma\varepsilon\mathrm{Int.}\,p,\ \text{where }X\text{ integer, }[Y]\text{ odd}\\
&\mathrm{IV},&&+\Sigma\varepsilon\mathrm{Int.}(im-ip),\ \text{where }Y\text{ integer, }[X]\text{ odd}\\
&&&+Q_3
\end{aligned}
\]
\[
\begin{aligned}
Q_3={}&-\mathrm{Int.}(-\mu\omega i),\quad\text{if }M\text{ in quadrant }3\text{}\\
&-\mathrm{Int.}(\tfrac12mi+\mu\omega i),\quad\text{if }M\text{ in quadrant }2\text{ and }\frac{M-1}{2}\text{ odd}\\
&+\mathrm{Int.}(\tfrac12mi-\mu\omega i),\quad\text{if }M\text{ in quadrant }4\text{ and }\frac{M-1}{2}\text{ odd}
\end{aligned}
\]

If one also sums over $X$ first and uses the first method for expressing the number of odd integers between two values, one obtains the form for the decident given in [V], Article $15$, where the quantity $q$ can also be defined by the following equation:
\[
\begin{aligned}
q={}&-\mathrm{Int.}\,\mu\omega,\quad\text{if }M\text{ in quadrant }4\text{}\\
&+\mathrm{Int.}(\tfrac12m-\mu\omega),\quad\text{if }M\text{ in quadrant }1\text{ and }\frac{M-1}{2}\text{ even}\\
&-\mathrm{Int.}(\tfrac12m+\mu\omega),\quad\text{if }M\text{ in quadrant }3\text{ and }\frac{M-1}{2}\text{ even}
\end{aligned}
\]

Combining these four expressions for the decident gives the result stated in [V], Article $7$, since $\mathrm{Int.}\,ip-\mathrm{Int.}\,p$ equals $3$ when $[x]$ is even and $[y]$ odd, and otherwise equals $1$; furthermore, $\mathrm{Int.}(im-ip)+\mathrm{Int.}\,p$ equals $0$ when $[x]$ and $[y]$ are even, and equals $4$ in all other cases.

[V.] Art. $[7.]$ In the first column, the first table for the example gives the values of $\frac{37\pdot P}{M}$ or $37(\xi+\eta i)$ corresponding to each integer $P$, when $0<\xi<\tfrac12$, $0<\eta<\tfrac12$; in the second, $\frac{37\pdot Pm}{M}$ or $37\pdot p$; in the third, the greatest integer contained in $p$; and in the fourth, $\pm\mathrm{Int.}\,p$, where the upper sign applies when $P$ is divisible by $1+i$, and the lower when $P$ is not divisible by $1+i$.

[V.] Art. $[9.]$. $[12.]$ The improved notation for the $\theta$ is indicated only for the second and third classes, Articles $9$. $10$, but is also to be extended to the first and fourth, Articles $8$. $11$. Accordingly, a $\theta^\lambda=T+Ui$ has the index $\lambda,=0,1,2$ or $3$ for which the quantities $\varphi^{0}$ and $\Phi^{0}$, determined by the equations

\SourceLeaf{391}
\[
\begin{aligned}
i^\lambda M&=\mathfrak A+\mathfrak B i,\quad i^{-\lambda}\mu=\rho+\sigma i\\
\sigma\varphi^{0}&=-\text{Coeff. Imag. }\theta^\lambda(a-bi)=+bT-aU\\
\sigma\Phi^{0}&=+\text{Coeff. Imag. }\theta^\lambda(\mathfrak A-\mathfrak B i)=-\mathfrak B T+\mathfrak A U
\end{aligned}
\]
lie between $0$ and $\tfrac12$.

To prove, following the indications in Article $9$ $(3)$, that if $T$, $U$ are two real integers satisfying the conditions just stated, then $T+Ui$ also belongs to the collection $\theta^\lambda$ determined in one of the four combinations, Articles $8$. $11$, let $\varphi^{\prime}$, $\Phi^{\prime}$ denote the complex integers for which the equation
\[
T+Ui=\varphi^{\prime}i^\lambda M+\Phi^{\prime}m
\]
holds, and for which one of the four quantities $\pm\frac{\varphi^{\prime}-\varphi^{0}}{m}$, $\pm i\frac{\varphi^{\prime}-\varphi^{0}}{m}$ has its real part and the coefficient of its imaginary part between $0$ and $\tfrac12$ (\textit{Theoria residuorum biquadr. artt.} $45,46$). As is readily seen by examining the sixteen individual cases in the four combinations, the quantity in question is then $\frac pm$, and the corresponding quantity among $\pm\frac{\Phi^{\prime}-\Phi^{0}}{m}$, $\pm i\frac{\Phi^{\prime}-\Phi^{0}}{M}$ is $\frac PM$, since $\frac{\Phi^{\prime}-\Phi^{0}}{M}=-\frac{\varphi^{\prime}-\varphi^{0}}{m}i^\lambda$.

This way of representing the quantities $\frac pm$ or $\frac PM$ also shows that the sum $\mathrm I,\ \Sigma\varepsilon$, over all, equals $\Theta+\Theta^{\prime}+\Theta^{\prime\prime}+\Theta^{\prime\prime\prime}$, where $\Theta^\lambda$ denotes the sum of the $\varepsilon$ which, for each lattice point $\theta$ inside the parallelogram $0,\ \tfrac12m,\ \tfrac12m+\tfrac12i^\lambda M,\ \tfrac12i^\lambda M,$ are to be put
\begin{itemize}
\item[] $=+1$ if $\theta$ is divisible by $1+i$ and $\text{Coeff. Imag. }\mu i^{-\lambda}$ is positive, or if neither condition holds; but
\item[] $=-1$ if only one holds.
\end{itemize}

[V.] Art. $13$. The quantity $\Theta^\lambda$ can be determined either by the four different ways of summing used above for $\mathrm{Dec.}\frac mM$, or, what is essentially the same, by the methods indicated in [II], Article $11$. These are to be based on the four constructions obtained by joining the points whose $\theta$ is a multiple of $1+i$ to the points $\theta+1$, $\theta+i$, $\theta-1$ and $\theta-i$, respectively.

On the boundary of the parallelogram just mentioned, let a $\theta$ correspond to every point for which the real or imaginary part of $\theta$ is an integer. Denote by $\theta^{0}$ the nearest integer divisible by $1+i$ to $\theta$, and by $l$ the displacement from a point on the straight boundary segment containing $\theta$ to any following point on the same straight line; thus, for example, for this parallelogram, the quantities $m,\ Mi^\lambda,\ -m,\ -Mi^\lambda$, in order. If one puts
\[
\varepsilon=\pm1\text{ with the sign of the imaginary part of }\frac l{\theta-\theta^{0}}
\]
then combining the four results obtained in either way gives $4\Theta^\lambda=-\Sigma\varepsilon$.

One avoids determining the $\theta$ and $\varepsilon$ at the vertices separately by replacing this parallelogram with another whose boundaries are infinitely near those of the former
\SourceLeaf{392}
and which does not include the two points $0$ and $\tfrac12m+\tfrac12i^\lambda M$. The boundary of such a parallelogram is obtained by placing it on the positive sides of the lines
\[
\begin{gathered}
0\dotsfour\tfrac12m,\quad\tfrac12m+\tfrac12i^\lambda M\dotsfour\tfrac12m,\\
\tfrac12m+\tfrac12i^\lambda M\dotsfour\tfrac12i^\lambda M,\quad 0\dotsfour\tfrac12i^\lambda M
\end{gathered}
\]
Assign the infinitely small positive quantities $\omega_1,\omega_2,\omega_3,\omega_4$ to the four resulting straight lines, in order. For the points $\theta$ on them one may then put
\[
\begin{aligned}
\theta&=p=m(\xi+\omega_1i),\\
-\theta i^\lambda+\tfrac12mi^\lambda+\tfrac12M&=P=M(\xi+\omega_2i),\\
-\theta+\tfrac12m+\tfrac12Mi^\lambda&=p=m(\xi+\omega_3i),\\
\theta i^{-\lambda}&=P=M(\xi+\omega_4i)\quad\text{if }\lambda\text{ even}
\end{aligned}
\]
\[
\begin{aligned}
\theta&=p=m(\xi+\omega_1i),\\
\theta i^{1-\lambda}-\tfrac12mi^{1-\lambda}+\tfrac12M&=P=M(\tfrac12+\omega_2+\eta i),\\
\theta i+\tfrac12m-\tfrac12Mi^{1+\lambda}&=p=m(\tfrac12+\omega_3+\eta i),\\
\theta i^{-\lambda}&=P=M(\xi+\omega_4i)\quad\text{if }\lambda\text{ odd}
\end{aligned}
\]
where, in part, $\xi$ and $\eta$ also extend beyond the range of real values from $0$ to $\tfrac12$ by infinitely small quantities, to close the figure.

Let $G$, $g$, $H$, $h$ denote the sums of the $\varepsilon$ formed according to Rules II, III, IV, V, respectively (in Articles $3$ to $6$). Let $G^{\prime}$ or $G_{\prime}$, and $g^{\prime}$ or $g_{\prime}$, include the $\varepsilon$ arising for the infinitely small values of $\xi$ that may occur in the second parallelogram, but otherwise formed according to Rules II and III, respectively. Further, let $G^{\prime\prime}$ or $G_{\prime\prime}$, and $g^{\prime\prime}$ or $g_{\prime\prime}$, similarly refer to the same rules, but to the infinitely small values of $\tfrac12-\xi$; and finally let $H^{\prime},h_{\prime},H^{\prime\prime},h_{\prime\prime}$ refer to Rules IV, V, IV, V and the infinitely small values $\tfrac12-\eta,\tfrac12-\eta,\eta,\eta$, respectively. Then
\[
\begin{aligned}
4\Theta^\lambda={}&-(g+g^{\prime}+g^{\prime\prime})-i^\lambda(G+G^{\prime}+G^{\prime\prime})\\
&+i^\lambda(g+g_{\prime}+g_{\prime\prime})+(G+G_{\prime}+G_{\prime\prime})\quad\text{if }\lambda\text{ even}\\
4\Theta^\lambda={}&-(g+g^{\prime}+g^{\prime\prime})-i^{1-\lambda}(H+H^{\prime}+H^{\prime\prime})\\
&-i^{\lambda-1}(h+h_{\prime}+h_{\prime\prime})+(G+G_{\prime}+G_{\prime\prime})\quad\text{if }\lambda\text{ odd}
\end{aligned}
\]

For the vertex $\theta$ of the parallelogram nearest to $0$, let $\xi_1$ denote the corresponding value of the $\xi$ of the first side, and $\xi_4$ the corresponding value of the $\xi$ of the fourth side, so that
\[
\theta=m(\xi_1+\omega_1i)=i^\lambda M(\xi_4+\omega_4i)
\]
Then the $\xi$ corresponding to a point $p$ on the first side or its extension with real part equal to $0$ is given by
\[
(\mathrm{Real.}\,p=0),\quad\xi-\xi_1=\sigma a\mathfrak A\omega_1-\sigma\omega_4
\]
where the positive factors of the infinitely small positive quantities have been replaced by unity, and $\sigma$, $\mathfrak A$ denote the real quantities determined by
\[
\rho+\sigma i=i^{-\lambda}(\alpha+\beta i),\quad\mathfrak A+\mathfrak B i=i^\lambda(A+Bi)
\]
This point $p$ lies on the first side itself if $\xi-\xi_1$ is positive; hence, taking $\omega_1$ infinitely small compared with $\omega_4$, if $\sigma$ is negative. The point $p^{0}$ nearest to $p$ whose representing number is divisible by $1+i$ is $0$; thus
\SourceLeaf{393}
$\mathrm{Imag.}\frac m{p-p^{0}}$ or $\mathrm{Imag.}\frac1{\xi+\omega_1i}$ has the minus sign. Therefore, for $\mathrm{Real.}\,p=0$, one obtains
\[
\varepsilon=-1\text{ if }(\sigma)=-1,\quad\varepsilon=0\text{ if }(\sigma)=+1,\quad\text{i.e. }\varepsilon=-\tfrac12+\tfrac12(\sigma)
\]
and in the same way, for $\mathrm{Imag.}\,p=0$,
\[
\begin{gathered}
\xi-\xi_1=\sigma b\mathfrak B\omega_1-\sigma\omega_4,\quad\mathrm{Imag.}\frac m{p-p^{0}}=\mathrm{Imag.}\frac1{\xi+\omega_1i},\\
\varepsilon=-\tfrac12+\tfrac12(\sigma)\quad\text{thus }g^{\prime}=-1+(\sigma)
\end{gathered}
\]

For the fourth side, $P^{0}=0$, $\mathrm{Imag.}\frac M{P-P^{0}}=\mathrm{Imag.}\frac1{\xi+\omega_4i}$,
\[
\begin{aligned}
&\text{thus for }\mathrm{Real.}(i^\lambda P)=0;&&\xi-\xi_4=-\sigma a\mathfrak A\omega_4+\sigma\omega_1,\\
&&&\varepsilon=-\tfrac12+\tfrac12(\sigma a\mathfrak A)\\
&\text{and for }\mathrm{Imag.}(i^\lambda P)=0;&&\xi-\xi_4=-\sigma b\mathfrak B\omega_4+\sigma\omega_1,\\
&&&\varepsilon=-\tfrac12+\tfrac12(\sigma b\mathfrak B)
\end{aligned}
\]
and consequently $G_{\prime}=-1+\tfrac12(\sigma a\mathfrak A)+\tfrac12(\sigma b\mathfrak B)$, or, since $\rho=a\mathfrak A+b\mathfrak B$, $G_{\prime}=-1+\tfrac12(\rho\sigma)+\tfrac12(\rho\sigma ab\mathfrak A\mathfrak B)$.

The part $R_1^\lambda$ of $4\Theta^\lambda$ arising from the portion of the boundary infinitely near $0$ is therefore
\[
R_1^\lambda=+G_{\prime}-g^{\prime}=-(\sigma)+\tfrac12(\rho\sigma)+\tfrac12(\rho\sigma ab\mathfrak A\mathfrak B)
\]

Similar considerations give, for the parts $R_2^\lambda$, $R_3^\lambda$, $R_4^\lambda$, which have the same relations to the points $\tfrac12m,\tfrac12m+\tfrac12Mi^\lambda,\tfrac12Mi^\lambda$, respectively, as $R_1^\lambda$ has to $0$, when $\lambda$ is even,
\[
\begin{aligned}
R_2^\lambda&=-g^{\prime\prime}-i^\lambda G^{\prime\prime}=-\tfrac12(b)-\tfrac12(\mathfrak B),\\
R_3^\lambda&=-i^\lambda G^{\prime}+i^\lambda g_{\prime}=i^\lambda(\sigma)-\tfrac12i^\lambda(\rho\sigma)-\tfrac12i^\lambda(\rho\sigma ab\mathfrak A\mathfrak B)\\
R_4^\lambda&=+i^\lambda g_{\prime\prime}+G_{\prime\prime}=\tfrac12i^\lambda(b)+\tfrac12i^\lambda(\mathfrak B)
\end{aligned}
\]
and when $\lambda$ is odd,
\[
\begin{aligned}
R_2^\lambda&=-g^{\prime\prime}-i^{1-\lambda}H^{\prime\prime}=-\tfrac12(b)-\tfrac12(\mathfrak B),\\
R_3^\lambda&=-i^{1-\lambda}H^{\prime}-i^{\lambda-1}h_{\prime}=0,\\
R_4^\lambda&=-i^{\lambda-1}h_{\prime\prime}+G_{\prime\prime}=\tfrac12i^{\lambda+1}(a)+\tfrac12i^{\lambda+1}(\mathfrak A)
\end{aligned}
\]

[V.] Art. $[14.]$ The sums of the $\varepsilon$ formed according to Rule III are evaluated by means of the equation
\[
\begin{aligned}
&\mathrm{III},\quad\Sigma\varepsilon\text{ from all }-4\Sigma\varepsilon\text{ from those where }y\text{ integer, }[x]\text{ even}\\
&=\mathrm{III},\quad\Sigma[-\mathrm{Int.}(p-m\omega)+\mathrm{Int.}(p+m\omega)]
\end{aligned}
\]
which is readily verified from the definition of the $\varepsilon$. Here $p$ takes all values satisfying the conditions stated under Rule III. Except for the two intensors corresponding to the smallest $(\xi^{*})$ and the greatest admissible value $(\xi^{**})$ of $\xi$, respectively, which equal
\[
\begin{gathered}
-\mathrm{Int.}(p^{*}-m\omega)\text{ and }+\mathrm{Int.}(p^{**}+m\omega)\text{ or}\\
-\mathrm{Int.}(\omega m)\text{ and }+\mathrm{Int.}(\tfrac12-\omega)m
\end{gathered}
\]
these intensors can always be paired as $+\mathrm{Int.}(p^{\prime}+m\omega)$ and $-\mathrm{Int.}(p^{\prime\prime}-m\omega)$, so that between $\xi^{\prime}$ and $\xi^{\prime\prime}$, corresponding to $p^{\prime}$ and $p^{\prime\prime}$, there is no value of $\xi$ making the real or imaginary part of $p$ an integer. Thus the two intensors always cancel one another.

\SourceLeaf{394}
[V.] Art. $[15.]$ We have
\[
\begin{aligned}
\mathrm{II},\quad&+\Sigma\varepsilon\mathrm{Int.}\,ip\text{ where }Y\text{ integer }[X]\text{ even},\\
&-\Sigma\varepsilon\mathrm{Int.}\,ip\text{ where }X\text{ integer }[Y]\text{ odd}\\
={}&\Sigma[-\mathrm{Int.}\,i(p-m\omega)+\mathrm{Int.}\,i(p+m\omega)]\\
&\text{for those }p,\text{ for which }x\text{ or }y\text{ integer, }[X]\text{ even}\\
&Y\text{ odd, }0<\xi<\tfrac12,\quad\eta=\omega\\
&+\mathrm{Int.}\,i(p^{*}-m\omega)\text{ if }[X^{*}]\text{ even }[Y^{*}]\text{ odd}\\
&-\mathrm{Int.}\,i(p^{**}+m\omega)\text{ if }[X^{**}]\text{ even }[Y^{**}]\text{ odd}
\end{aligned}
\]
as one readily verifies by performing the summation on the second side of the equation, by the method used in the preceding note, over each interval from $\xi_{\prime}$ to $\xi_{\prime\prime}$ so small that between $\xi_{\prime}$ and $\xi_{\prime\prime}$ there is no $\xi$ making the real or imaginary part of the corresponding $P$ an integer. Using the $\varepsilon$ formed according to Rule III gives the second side of this equation the form stated in Article $15$.

[V.] Art. $[15.]$ The sums of the $\lambda^{\prime}\varepsilon$ formed according to Rule IV are transformed into the sums of the $\varepsilon$ from V by considerations of the same kind as in the last note, also using the equation
\[
\begin{aligned}
&\mathrm V,\quad\Sigma\varepsilon\text{ from all, }-4\Sigma\varepsilon\text{ where }x\text{ integer }[y]\text{ even},\\
&=+\mathrm{Int.}(\tfrac12im+m\omega)-\mathrm{Int.}(\tfrac12im+\tfrac12-\omega m)
\end{aligned}
\]
which corresponds to the preceding evaluation of the sum of the $\varepsilon$ in Rule III.

[V.] Art. $[17.]$ Define the auxiliary quantities $U$, $T$, $L$, $V$ by the equations
\[
\begin{aligned}
U={}&1-2(B)-(AB)+(\alpha a)+(\beta b)+(\alpha b)-(\beta a)\\
&+(\alpha\beta ab)-(\alpha\beta abAB)\quad\text{or}\\
U={}&(1+(A))(1-(B))(1-(a\beta)+(b\beta)+(\alpha\beta))
\end{aligned}
\]
\[
\begin{gathered}
\text{since }(\alpha a)+(\beta b)=(A)+(A\alpha\beta ab),\\
(\alpha b)-(\beta a)=(B)-(B\alpha\beta ab)\text{},
\end{gathered}
\]
\[
\begin{aligned}
T&=-2+(a)+(b)-(\beta)-2(B)-(\alpha ab)\quad\text{or}\\
T&=-2+(a)+(b)-(\beta)-2(B)-(aA)+(bB)-(\beta AB)\\
L&=(1+(A))(1+(B))(1+(\beta))-(1-(A))(1-(B))(1-(\beta))\\
V&=(1+(A))(1-(B))(-2(a)+2(\beta)+(ab)+(\alpha\beta))\quad\text{or}\\
V&=(1+(A))(1-(B))(-(a)+(b)+(\beta)+(ab)-(\beta ab)+(\alpha\beta))
\end{aligned}
\]
\[
\text{since }(a)+(b)=(\beta)+(\beta ab)\text{ if }A\text{ positive }B\text{ negative}
\]
and denote by $W^{\prime}$, $S^{\prime}$, $Q^{\prime}$ the quantities into which $W$, $S$, $Q$ in the expression for $\mathrm{Dec.}\frac mM$ in Article $14$ pass when $m$ and $M$, and hence $\alpha+\beta i$ and $\alpha-\beta i$, are interchanged. Then

\SourceLeaf{395}
\[
\begin{aligned}
2W^{\prime}&=-5(B)-(AB)\quad\text{if }\frac{M-1}{2}\text{ even}\\
2W^{\prime}&=-(B)-(AB)\quad\text{if }\frac{M-1}{2}\text{ odd}\\
2S^{\prime}&=-(\alpha\beta abAB)-(\beta)-(B)+(b)\\
2Q^{\prime}+2S^{\prime}+2W^{\prime}&=2T+U\quad\text{if }\frac{M-1}{2}\text{ even}\\
2Q^{\prime}+2S^{\prime}+2W^{\prime}&=-4+4(a)+U\quad\text{if }\frac{M-1}{2}\text{ odd}\\
8\psi&=8(q+r+s+w)-(2Q^{\prime}+2S^{\prime}+2W^{\prime})
\end{aligned}
\]

If one replaces $8(q+r+s+w)$ here by its value stated in Article $15$, but writes it in the form
\[
\begin{array}{lll}
2T+4L+V&\text{if }\dfrac{M-1}{2}\text{ even}&\dfrac{m-1}{2}\text{ even}\\[4pt]
2T-16+16(A)+V&\text{if }\dfrac{M-1}{2}\text{ even}&\dfrac{m-1}{2}\text{ odd}\\[4pt]
-4+4(a)+V&\text{if }\dfrac{M-1}{2}\text{ odd}&\dfrac{m-1}{2}\text{ even}\\[4pt]
-20+4(a)+V&\text{if }\dfrac{M-1}{2}\text{ odd}&\dfrac{m-1}{2}\text{ odd}
\end{array}
\]
and notes that
\[
V-U=-\tfrac12(1+(a))(1+(A))(1+(\alpha))(1-(b))(1-(B))(1-(\beta))
\]
holds, one obtains for $\psi$ the method of determination given in Article $17$.

[VI.] Art. $3$. The incomplete reference may be taken to refer to Article $4$ of Fragment III.
\begin{flushright}\textsc{Schering.}\end{flushright}
\BookRule{.3\textwidth}

\clearpage
\SourceLeaf{396}%
\SourceLeaf{397}%
\clearpage
\GaussNewcommand{\BookRunningTitle}{On the Theory of Complex Numbers}
\pdfbookmark[0]{On the Theory of Complex Numbers}{en-nachlass-complexe-zahlen}\hypertarget{en-nachlass-complexe-zahlen}{}\zlabel{en-nachlass-complexe-zahlen}
\begin{center}\Large ON THE THEORY OF COMPLEX NUMBERS.\end{center}
\BookRule{.15\textwidth}
\pdfbookmark[1]{I. New Theory of the Decomposition of Cubes}{en-nachlass-complexe-I}
\begin{center}[I.]\par\medskip\large NEW THEORY OF THE DECOMPOSITION OF CUBES.\end{center}

I. We assume that the equation $x^3+y^3+z^3=0$ has a solution, namely $x=a,\ y=b,\ z=c$, where $a,b,c$ have no common divisor and are therefore also pairwise coprime. We set
\[
\begin{aligned}
b+c&=\alpha\\
c+a&=\beta\\
a+b&=\gamma
\end{aligned}
\]
where $\alpha,\beta,\gamma$ must also be pairwise coprime. For if $\alpha$ and $\beta$ had a common divisor, it would also divide $a^3$ and $b^3$, so $a$ and $b$ would have to have a common divisor too.

We now have
\[
(\beta+\gamma-\alpha)^3+(\gamma+\alpha-\beta)^3+(\alpha+\beta-\gamma)^3=0
\]
but the identity
\[
\begin{aligned}
&(\beta+\gamma-\alpha)^3+(\gamma+\alpha-\beta)^3+(\alpha+\beta-\gamma)^3\\
&=(\alpha+\beta+\gamma)^3-24\alpha\beta\gamma
\end{aligned}
\]
holds. Consequently,
\[
(\alpha+\beta+\gamma)^3=24\alpha\beta\gamma
\]

\SourceLeaf{398}%
If $\alpha,\beta,\gamma$ are real numbers, then $\alpha+\beta+\gamma$ will be divisible by $3$, hence $\alpha+\beta+\gamma)^3$ by $27$, and therefore $\alpha\beta\gamma$ by $9$. Thus one of the numbers $\alpha,\beta,\gamma$, for example $\gamma$, must be divisible by $9$, and so must $c^3$; consequently $c$ is divisible by $3$.

If, however, $\alpha,\beta,\gamma$ are imaginary numbers, we conclude that $\alpha+\beta+\gamma$ must be divisible by $1-\varepsilon$, hence $24\alpha\beta\gamma$ by $(1-\varepsilon)^3$, and therefore $\alpha\beta\gamma$ by $1-\varepsilon$. Thus one of the numbers $\alpha,\beta,\gamma$ is divisible by $1-\varepsilon$, and consequently so is one of the numbers $a,b,c$.

II. In general, we have the identity
\[
\begin{aligned}
&(p+q+r)^3+(p+q\varepsilon+r\varepsilon\varepsilon)^8+(p+q\varepsilon\varepsilon+r\varepsilon)^3\\
&=27pqr+3(p+q+r)(p+q\varepsilon+r\varepsilon\varepsilon)(p+q\varepsilon\varepsilon+r\varepsilon)
\end{aligned}
\]
Consequently, if $p+q+r=0$, then
\[
(p+q\varepsilon+r\varepsilon\varepsilon)^3+(p+q\varepsilon\varepsilon+r\varepsilon)^3-27pqr=0
\]

If $p,q,r,$ are themselves cubes, namely $=a^3,b^3,c^3$ respectively, that is, if the equation $x^3+y^3+z^3=0$ has a solution, then, on setting
\[
\begin{aligned}
a^3+b^3\varepsilon+c^3\varepsilon\varepsilon&=a^{\prime}\\
a^3+b^3\varepsilon\varepsilon+c^3\varepsilon&=b^{\prime}\\
-3abc&=c^{\prime}
\end{aligned}
\]
we also have $a^{\prime3}+b^{\prime3}+c^{\prime3}=0$. From this new solution a third can be derived in the same way, and so on. It is easy to see that if the first solution consists of real numbers, the third will too.

It should also be noted that if $a,b,c$ have no common factor, the same will hold for $a^{\prime},b^{\prime},c^{\prime}$, apart from the factor $1-\varepsilon$. For
\[
\begin{aligned}
\frac{a^{\prime}}{1-\varepsilon}&=-\varepsilon\varepsilon a^3+\varepsilon b^3=a^2-\varepsilon c^3=-b^3+\varepsilon\varepsilon c^3\\
\frac{b^{\prime}}{1-\varepsilon}&=a^3-\varepsilon b^3=-\varepsilon\varepsilon a^3+\varepsilon c^3=\varepsilon\varepsilon b^3-c^3\\
\frac{c^{\prime}}{1-\varepsilon}&=(\varepsilon\varepsilon-1)abc
\end{aligned}
\]
The first two numbers therefore have no factor in common with $a$, $b$, or $c$, and cannot be divisible by $1-\varepsilon$ either, unless $a,b,c$
\SourceLeaf{399}%
are all divisible by $1-\varepsilon$; thus they also have no factor in common with the third.

III. But the reverse path is also open. We have seen that one of the quantities is divisible by $1-\varepsilon$; let it be $c$. Since we can substitute $a\varepsilon$ or $a\varepsilon\varepsilon$ for $a$, and likewise $b\varepsilon$ or $b\varepsilon\varepsilon$ for $b$, we may assume that $a$ is either $\equiv1$ or $\equiv-1$. We shall assume the former, since in the other case $b\equiv1$ would hold, and it would only need to be interchanged with $a$. Accordingly, we set
\[
\begin{aligned}
a&=1+3\alpha\\
b&=-1+3\beta
\end{aligned}
\]
and
\[
\begin{aligned}
\frac{a\varepsilon+b\varepsilon\varepsilon}{\varepsilon-\varepsilon\varepsilon}&=1+(\varepsilon\varepsilon-\varepsilon)(\alpha\varepsilon+\beta\varepsilon\varepsilon)=A\\
\frac{a\varepsilon\varepsilon+b\varepsilon}{\varepsilon-\varepsilon\varepsilon}&=-1+(\varepsilon\varepsilon-\varepsilon)(\alpha\varepsilon\varepsilon+\beta\varepsilon)=B\\
\frac{a+b}{\varepsilon-\varepsilon\varepsilon}&=(\varepsilon\varepsilon-\varepsilon)(\alpha+\beta)=C
\end{aligned}
\]
where $A+B+C=0$, and $ABC=\frac{a^3+b^3}{(\varepsilon-\varepsilon\varepsilon)^3}=\left(\frac c{\varepsilon\varepsilon-\varepsilon}\right)^3$

Since here
\[
\begin{aligned}
a&=-\varepsilon A+\varepsilon\varepsilon B\\
b&=\varepsilon\varepsilon A-\varepsilon B
\end{aligned}
\]
$A$ and $B$ cannot have a common factor, because it would otherwise also be a common factor of $a$ and $b$. Since $A+B+C=0$, $C$ consequently cannot have a factor in common with either $A$ or $B$. It follows easily that $A$ and $B$, and hence also $C$, are cubes. For $\left(\frac c{\varepsilon\varepsilon-\varepsilon}\right)^3$ will be divisible by $\varepsilon-\varepsilon\varepsilon$, hence also by $(\varepsilon-\varepsilon\varepsilon)^3$, or $\alpha+\beta$ by $3$; therefore $A\equiv1$, $B\equiv-1\ (\text{mod. }3)$.

If we now set
\[
\begin{aligned}
A&=a^{\prime3}\\
B&=b^{\prime3}\\
C&=c^{\prime3}
\end{aligned}
\]
we have derived from the solution of the equation $x^3+y^3+z^3=0$

\SourceLeaf{400}%
\[
\begin{aligned}
x&=a\\
y&=b\\
z&=c
\end{aligned}
\]
another solution,
\[
\begin{aligned}
x&=a^{\prime}\\
y&=b^{\prime}\\
z&=c^{\prime}
\end{aligned}
\]
\[
\text{where }a^{\prime3}b^{\prime3}c^{\prime3}=\frac{c^3}{(\varepsilon\varepsilon-\varepsilon)^3}
\]
so $c^{\prime}$ will contain the factor $1-\varepsilon$ one fewer time than $c$. But this is absurd if $c$ is divisible only by a fixed power of $1-\varepsilon$, that is, if $c$ differs from $0$. For by continuing these operations we would otherwise eventually reach a solution in which $z$ was not divisible by $1-\varepsilon$ at all, contrary to (I).
\BookRule{.3\textwidth}

We can take a similar path for powers with exponent $5$. Namely, if $a^5+b^5+c^5=0$, we set $b+c=\alpha,\ c+a=\beta,\ a+b=\gamma$, and then
\[
\begin{aligned}
0&=(2a)^5+(2b)^5+(2c)^5\\
&=(\beta+\gamma-\alpha)^5+(\gamma+\alpha-\beta)^5+(\alpha+\beta-\gamma)^5\\
&=(\alpha+\beta+\gamma)^5-80\alpha\beta\gamma(\alpha\alpha+\beta\beta+\gamma\gamma)
\end{aligned}
\]

\Needspace{7\baselineskip}
But $(\alpha+\beta+\gamma)^5=80\alpha\beta\gamma(\alpha\alpha+\beta\beta+\gamma\gamma)$ cannot hold unless one of the numbers $\alpha,\beta,\gamma$ is divisible by $1-\varepsilon$. For if none of them were divisible, both $\alpha+\beta+\gamma$ and $\alpha\alpha+\beta\beta+\gamma\gamma$ would have to be divisible by $1-\varepsilon$, and consequently so would $2(\alpha\alpha+\beta\beta+\gamma\gamma)+2(\alpha+\beta+\gamma)(\alpha+\beta-\gamma)=(2\alpha+\beta)^2+3\beta\beta$, which is impossible.

We can also present this as follows. If $a^5+b^5+c^5=0$, then
\[
\begin{aligned}
4(a+b+c)^5&=5(b+c)(c+a)(a+b)\\
&\qquad[(a+2b+3c)^2+3(a+c)^2-8(a+b+c)c]\\
&=5(b+c)(c+a)(a+b)\\
&\qquad[(b-c)^2+3(b+c)^2+4(a+b+c)a]
\end{aligned}
\]
\[
4(a+b+c)^5+5abc[(b-c)^2+3(b+c)^2]=5(a+b+c)\{\dotsfour\}
\]
The rest of the proof would be very similar to the preceding one.

But if we try the same procedure with seventh powers, we cannot prove that for a given solution
\SourceLeaf{401}%
\[
a^7+b^7+c^7=0
\]
one of the quantities $a,b,c$ must be divisible by $7$. For we obtain only
\[
\begin{aligned}
(\alpha+\beta+\gamma)^7={}&5\alpha\beta\gamma\{3(\alpha^4+\beta^4+\gamma^4)\\
&\qquad+10(\alpha\alpha\beta\beta+\alpha\alpha\gamma\gamma+\beta\beta\gamma\gamma)\}
\end{aligned}
\]
which can hold without $\alpha,\beta,\gamma$ being divisible by $1-\varepsilon$.

Hopefully, however, this can in future be derived from the nature of the determinants and the units.
\BookRule{.3\textwidth}

\pdfbookmark[1]{II. Determination of the Nearest Integer}{en-complexe-II}
\begin{center}[II.]\par\medskip
DETERMINATION OF THE NEAREST INTEGER.
\end{center}
Let
\[
\begin{aligned}
\varepsilon^3&=1,\quad m=a+b\varepsilon+c\varepsilon\varepsilon\\
2a-b-c&=A+\alpha\\
2b-c-a&=B+\beta\\
2c-a-b&=C+\gamma
\end{aligned}
\]
where $A,B,C$ are integers and $\alpha,\beta,\gamma$ are positive proper fractions. We then have
\[
A+B+C+\alpha+\beta+\gamma=0
\]
\Needspace{5\baselineskip}
so there are three cases to distinguish:

I. $\alpha+\beta+\gamma=0$, hence $\alpha=0$, $\beta=0$, $\gamma=0$

1, $A\equiv B\equiv C\ (\text{mod. }3)$. Here $m$ itself is an integer.

2, $A-B\equiv B-C\equiv C-A\equiv\pm1\ (\text{mod. }3)$. Here $m\pm\frac{\varepsilon-\varepsilon\varepsilon}{3}\pdot\varepsilon^n$ is an integer.

II. $\alpha+\beta+\gamma=1$.

Here each of
\[
\begin{aligned}
&A+B\varepsilon+C\varepsilon\varepsilon+1\\
&A+B\varepsilon+C\varepsilon\varepsilon+\varepsilon\\
&A+B\varepsilon+C\varepsilon\varepsilon+\varepsilon\varepsilon
\end{aligned}
\]
\SourceLeaf{402}%
is divisible by $1-\varepsilon$, and one of these numbers by $3$. The quotient, or
\[
m+\frac{\varepsilon^n-\alpha-\beta\varepsilon-\gamma\varepsilon\varepsilon}{3}
\]
is the required integer.

III. $\alpha+\beta+\gamma=2$

Here
\[
\begin{aligned}
&A+B\varepsilon+C\varepsilon\varepsilon+\varepsilon+\varepsilon\varepsilon\\
&A+B\varepsilon+C\varepsilon\varepsilon+\varepsilon\varepsilon+1\\
&A+B\varepsilon+C\varepsilon\varepsilon+1+\varepsilon
\end{aligned}
\]
are divisible by $1-\varepsilon$, and one of these numbers by $3$. The quotient, or
\[
m+\frac{\varepsilon^n(\varepsilon+\varepsilon\varepsilon)-\alpha-\beta\varepsilon-\gamma\varepsilon\varepsilon}{3}
\]
is the required integer.

In all three cases the remainder has the form
\[
x+y\varepsilon+z\varepsilon\varepsilon
\]
so that $x,y,z$ are smaller than $\frac13$ in absolute value, and $x+y+z=0$. This necessarily gives
\[
xx+yy+zz=2xx-2yz=2yy-2xz=2zz-2xy<\tfrac29
\]
because two of the three quantities $x,y,z$ must have the same sign. Consequently, the determinant of the remainder is
\[
=\tfrac32(xx+yy+zz)<\tfrac13\qquad\text{Q. E. D.}
\]

The nearest integer is found \emph{more conveniently} as follows. Given $a+b\varepsilon+c\varepsilon\varepsilon=m$, set
\[
\begin{aligned}
b-a&=C+\gamma\\
c-b&=A+\alpha\\
a-c&=B+\beta
\end{aligned}
\]
where $A,B,C$ are the next smaller integers and $\alpha,\beta,\gamma$ are positive fractions.
There are three cases to distinguish:

\SourceLeaf{403}%
I. $\alpha+\beta+\gamma=0$; then $m$ itself is an integer

II. $\alpha+\beta+\gamma=1$; then the nearest integer is
\[
\begin{array}{ll}
B+(B+C)\varepsilon&\text{if }\alpha\text{ is the largest fraction.}\\
\qquad C\varepsilon+(A+C)\varepsilon\varepsilon&\qquad\beta\\
A+B\quad\pdot\quad+A\varepsilon\varepsilon&\qquad\gamma
\end{array}
\]

II. $\alpha+\beta+\gamma=2$; then the nearest integer is
\[
\begin{array}{ll}
B+1+(B+C+2)\varepsilon&\text{if }\alpha\text{ is the smallest fraction.}\\
\qquad(C+1)\varepsilon+(A+C+2)\varepsilon\varepsilon&\qquad\beta\\
A+B+2\quad\pdot\quad+(A+1)\varepsilon\varepsilon&\qquad\gamma
\end{array}
\]
In II, $1$, the remainder is $\beta+(\beta+\gamma)\varepsilon$, whose determinant is
\[
\begin{aligned}
&=\beta\beta+\beta\gamma+\gamma\gamma\\
&=\tfrac13-\tfrac16[(\alpha-\beta)(1+3\beta)+(\alpha-\gamma)(1+3\gamma)]
\end{aligned}
\]

\emph{More simply still:}

Arrange the fractions $a-[a],b-[b],c-[c]$ by size, and call them $p,q,r$ in that order. If all three are equal, $m$ is an integer. If they are unequal, let $t$ be any fraction between
\[
\begin{array}{llll}
p\text{ and }q,&\text{according as}&q-p&\text{is largest}\\
q\text{ and }r&&r-q&\\
r\text{ and }1+p&&1+p-r&
\end{array}
\]
Then
\[
[a-t]+[b-t]\varepsilon+[c-t]\varepsilon\varepsilon
\]
is the nearest integer.
\BookRule{.3\textwidth}

\SourceLeaf{404}%
\pdfbookmark[1]{III.}{en-complexe-III}
\begin{center}[III.]\end{center}
Let $\varepsilon^5=1$
\[
\begin{aligned}
a+b\varepsilon+c\varepsilon\varepsilon+d\varepsilon^2+e\varepsilon^4&=q^{\prime}\\
a+b\varepsilon^{-1}+c\varepsilon^{-2}+d\varepsilon^{-3}+e\varepsilon^{-4}&=q^{\prime\prime\prime\prime}
\end{aligned}
\]
\[
\begin{aligned}
(a-b)^2+(b-c)^2+(c-d)^2+(d-e)^2+(e-a)^2&=2p^{\prime}\\
(a-c)^2+(b-d)^2+(c-e)^2+(d-a)^2+(e-b)^2&=2p^{\prime\prime}
\end{aligned}
\]
\[
\begin{aligned}
q^{\prime}q^{\prime\prime\prime\prime}&=-p^{\prime}\varepsilon-p^{\prime\prime}\varepsilon\varepsilon-p^{\prime\prime}\varepsilon^3-p^{\prime}\varepsilon^4=P^{\prime}\\
q^{\prime\prime}q^{\prime\prime\prime}&=-p^{\prime}\varepsilon\varepsilon-p^{\prime\prime}\varepsilon^4-p^{\prime\prime}\varepsilon-p^{\prime}\varepsilon^3=P^{\prime\prime}
\end{aligned}
\]

\[
\text{Determinant}=P^{\prime}P^{\prime\prime}=-p^{\prime}p^{\prime}+3p^{\prime}p^{\prime\prime}-p^{\prime\prime}p^{\prime\prime}
\]
\[
\begin{aligned}
\text{Measure}&=2p^{\prime}+2p^{\prime\prime}=2P^{\prime}+2P^{\prime\prime}\\
&=5(aa+bb+cc+dd+ee)-(a+b+c+d+e)^2
\end{aligned}
\]
Multiplication by $1-\varepsilon$ gives the new measure $=8p^{\prime}$
\[
\text{Maximum measure}=2\left(\frac{\sin72^{0}}{\sin36^{0}}+\frac{\sin36^{0}}{\sin72^{0}}\right)\surd D=4{,}472\surd D
\]

\emph{Modulus} $=1-\varepsilon$
\[
\begin{aligned}
1-\varepsilon&=x\\
\varepsilon&=1-x\\
\varepsilon\varepsilon&=1-2x+xx\\
\varepsilon^3&=1-3x+3xx-x^3\\
\varepsilon^4&=1-4x+6xx-4x^3+x^4\\
&=-4+6x-4xx+x^3
\end{aligned}
\]
Thus
\[
\begin{aligned}
\frac{1-\varepsilon^n}{1-\varepsilon}&\equiv n\text{ mod. }(1-\varepsilon)\\
\varepsilon^n&\equiv1-nx\text{ mod. }(1-\varepsilon)^2\\
\left(\frac{\varepsilon+\varepsilon^4}{\varepsilon\varepsilon+\varepsilon^3}\right)^n&\equiv1+nxx\text{ mod. }(1-\varepsilon)^3
\end{aligned}
\]
Thus a number that is $\equiv1\text{ mod. }(1-\varepsilon)^3$ can be a unit \emph{only} if it is also $\equiv1\ (\text{mod. }5)$.
\BookRule{.3\textwidth}

\SourceLeaf{405}%
\pdfbookmark[1]{IV. Some Remarks on the Measure of Numbers}{en-complexe-IV}
\begin{center}[IV.]\par\medskip
SOME REMARKS ON THE MEASURE OF NUMBERS.
\end{center}
Let $\varepsilon^n=1$, with $n$ prime,
\[
\begin{aligned}
m&=a+a^{\prime}\varepsilon+a^{\prime\prime}\varepsilon\varepsilon+a^{\prime\prime\prime}\varepsilon^3+\ldots+a^{(n-1)}\varepsilon^{n-1}=f\varepsilon\\
D&=f\varepsilon\pdot f\varepsilon\varepsilon\pdot f\varepsilon^3\ldots f\varepsilon^{n-1}\\
f\varepsilon\pdot f\varepsilon^{n-1}&=-b^{\prime}(\varepsilon+\varepsilon^{n-1})-b^{\prime\prime}(\varepsilon^2+\varepsilon^{-2})\\
&\qquad-b^{\prime\prime\prime}(\varepsilon^3+\varepsilon^{-3})\ldots
\end{aligned}
\]
then
\[
\begin{aligned}
2b^{\prime}&=(a-a^{\prime})^2+(a^{\prime}-a^{\prime\prime})^2+(a^{\prime\prime}-a^{\prime\prime\prime})^2+\text{etc.}\\
2b^{\prime\prime}&=(a-a^{\prime\prime})^2+(a^{\prime}-a^{\prime\prime\prime})^2+(a^{\prime\prime}-a^{\prime\prime\prime\prime})^2+\text{etc.}\\
&\text{etc.}
\end{aligned}
\]

Here $b^{\prime},b^{\prime\prime},b^{\prime\prime\prime}\dotstwo$ are therefore all positive quantities; they are called the \emph{partial measures} of $m$, and their sum
\[
\begin{aligned}
b^{\prime}+b^{\prime\prime}+b^{\prime\prime\prime}+\text{etc.}={}&n(aa+a^{\prime}a^{\prime}+a^{\prime\prime}a^{\prime\prime}+\dotstwo)\\
&\qquad-(a+a^{\prime}+a^{\prime\prime}+\text{etc.})^2
\end{aligned}
\]
the \emph{general measure}. If we set
\[
f\varepsilon\pdot f\varepsilon^{n-1}=c^{\prime},\quad f\varepsilon\varepsilon\pdot f\varepsilon^{n-2}=c^{\prime\prime}\quad\text{etc.}
\]
then
\[
\begin{aligned}
&c^{\prime}+c^{\prime\prime}+c^{\prime\prime\prime}+\text{etc.}+c^{\frac12(n-1)}\\
&\qquad=b^{\prime}+b^{\prime\prime}+b^{\prime\prime\prime}+\text{etc.}+b^{\frac12(n-1)}
\end{aligned}
\]
\[
\begin{aligned}
&c^{\prime}(\varepsilon+\varepsilon^{n-1})+c^{\prime\prime}(\varepsilon\varepsilon+\varepsilon^{n-2})+c^{\prime\prime\prime}(\varepsilon^3+\varepsilon^{n-3})+\text{etc.}\\
&\qquad=2(b^{\prime}+b^{\prime\prime}+b^{\prime\prime\prime}+\text{etc.}+b^{\frac12(n-1)})-nb^{\prime}
\end{aligned}
\]
\[
\begin{aligned}
&c^{\prime}(2-\varepsilon-\varepsilon^{n-1})+c^{\prime\prime}(2-\varepsilon\varepsilon-\varepsilon^{n-2})\\
&\qquad+c^{\prime\prime\prime}(2-\varepsilon^3-\varepsilon^{n-3})+\text{etc.}=nb^{\prime}
\end{aligned}
\]
\[
b^{\prime}>\frac{n-1}{2n}(nD)^{\frac2{n-1}},\quad b^{\prime}+b^{\prime\prime}+b^{\prime\prime\prime}+\text{etc.}>\frac{n-1}{2}\pdot D^{\frac2{n-1}}
\]

If, in general,
\[
f\varepsilon\pdot f\varepsilon^{n-1}=A+A^{\prime}\varepsilon+A^{\prime\prime}\varepsilon\varepsilon+A^{\prime\prime\prime}\varepsilon^3+\dotstwo
\]
then the general measure is $\triangle=-A-A^{\prime}-A^{\prime\prime}-\text{etc.}+nA$

Measure of $(1+\varepsilon)f\varepsilon\ldots$
\[
\triangle^{\prime}=4\triangle-2n(A-A^{\prime})=4\triangle-2nb^{\prime}
\]
If $a+a^{\prime}+a^{\prime\prime}+\dotstwo=0$, then $\triangle=n(aa+a^{\prime}a^{\prime}+a^{\prime\prime}a^{\prime\prime}+\text{etc.})$

and if $A+A^{\prime}+A^{\prime\prime}+\ldots=0$, then $\triangle=nA$, $\triangle^{\prime}=n(2A+2A^{\prime})$

Thus, if one of the coefficients $A^{\prime},A^{\prime\prime}$, etc., is negative and greater in absolute value than $\frac12A$, the measure can be reduced without changing the determinant.
\BookRule{.3\textwidth}

\SourceLeaf{406}%
\Needspace{13\baselineskip}
\pdfbookmark[1]{V.}{en-complexe-V}
\begin{center}[V.]\end{center}
If it should be confirmed that every unit is composed solely of factors of the form
\[
\frac{\varepsilon^\alpha-\varepsilon^\beta}{\varepsilon^\gamma-\varepsilon^\delta}
\]
the following theorem would be proved:

\emph{If $f(\varepsilon)$ is a unit, then}
\[
\frac{f(\varepsilon)}{f(\varepsilon^{-1})}=\varepsilon^n
\]

Even without \emph{assuming} \emph{that} theorem, the conclusion is easy to prove.
Let
\[
\frac{f\varepsilon}{f\varepsilon^{-1}}=F\varepsilon
\]
then
\[
F\varepsilon\pdot F\varepsilon^{-1}=1
\]
from which the theory of measure readily gives
\[
F\varepsilon=\pm\varepsilon^n
\]
The lower sign is impossible, however, since otherwise $f\varepsilon$ would have to be divisible by $1-\varepsilon$.

It is easy to prove that the determinant of a number different from $0$ cannot be $=0$. If the determinant is divisible by $m$, the number itself is divisible by $1-\varepsilon$. Consequently, if the determinant is divisible by $m^{m-1}$, the number itself must be divisible by $m$. This is absurd: with determinant $0$, the number could first be divided by $m$, without changing its determinant, until it was no longer divisible. The first assertion follows as follows. Let the given number be
\[
a+b\varepsilon+c\varepsilon\varepsilon+\text{etc.}\equiv a+b+c\dotstwo\text{ mod. }1-\varepsilon
\]
so its determinant is $\equiv(a+b+c\dotstwo)^{m-1}\text{ mod. }1-\varepsilon$.
\BookRule{.3\textwidth}

\SourceLeaf{407}%
\pdfbookmark[1]{VI.}{en-complexe-VI}
\begin{center}[VI.]\end{center}
Let $\varepsilon^n=1$
\[
\begin{aligned}
f\varepsilon&=a+b\varepsilon+c\varepsilon\varepsilon+d\varepsilon^3+\text{etc.}\\
m&=\text{determinant of this number}\\
\frac{m}{f\varepsilon}&=f\varepsilon\varepsilon\pdot f\varepsilon^3\ldots f\varepsilon^{n-1}\\
&=A+B\varepsilon+C\varepsilon\varepsilon+\text{etc.}=F\varepsilon
\end{aligned}
\]
The number $f\varepsilon$ corresponds to a root of the congruence $x^n\equiv1\ (\text{mod. }m.)$ Let it be $r$. We have
\[
\begin{aligned}
nA&=F1+F\varepsilon+F\varepsilon\varepsilon+\dotstwo\\
nB&=F1+\varepsilon^{-1}F\varepsilon+\varepsilon^{-2}F\varepsilon\varepsilon+\dotstwo\\
nC&=F1+\varepsilon^{-2}F\varepsilon+\varepsilon^{-4}F\varepsilon\varepsilon+\dotstwo\\
&\text{etc.}
\end{aligned}
\]

Thus, since $F\varepsilon\varepsilon,F\varepsilon^3,F\varepsilon^4$, etc., are divisible by $f\varepsilon$,
\[
\begin{gathered}
nA-F1-\varepsilon(nB-F1)\\
nA-F1-\varepsilon\varepsilon(nC-F1)\\
nA-F1-\varepsilon^3(nD-F1)\\
\text{etc.}
\end{gathered}
\]
are all divisible by $f\varepsilon$, or also
\[
\begin{gathered}
n(A-B)-\varepsilon n(B-C)\\
n(B-C)-\varepsilon n(C-D)\\
\text{etc.}
\end{gathered}
\]
are divisible by $f\varepsilon$; consequently [if $f\varepsilon$ is not divisible by $1-\varepsilon$, and $F\varepsilon$ is not divisible by a real integer]
\[
\varepsilon\equiv\frac{A-B}{B-C}\equiv\frac{B-C}{C-D}\equiv\frac{C-D}{D-E}\text{ etc. }(\text{mod. }f\varepsilon)
\]
\BookRule{.3\textwidth}

\clearpage
\SourceLeaf{408}%
\pdfbookmark[1]{Remarks on the Complex Numbers}{en-complexe-Bemerkungen}
\begin{center}REMARKS.\end{center}
\BookRule{.15\textwidth}
The investigations collected here under the common heading On the Theory of Complex Numbers are scattered notes in the manuscript. They contain the essential steps of the proof of \textsc{Fermat}'s theorem for the third and fifth powers. In incomplete notes that are not printed here, numbers composed of cube roots of unity are studied by means of both the theory of binary quadratic forms and the division of the circle. When applying the latter, during the preparation of the paper \emph{Disquisitionum circa aequationes puras ulterior evolutio}, the ternary cubic form into which $27\frac{x^n-1}{x-1}$ can be transformed for a prime $n\equiv1\text{ mod. }3$ was also set out, and the theory of composition of the related form $X^3+mY^3+mmZ^3-3mXYZ$ was developed at the same time.

The property of integers formed from cube roots of unity that is assumed in the investigations of Fragment [I], namely that each can be decomposed into prime factors in only one way, follows from \textsc{Euclid}'s procedure for finding the common divisors of two numbers, if one applies the theorem derived in [II] on the nearest integer to any given fraction.

\Needspace{11\baselineskip}
That the same fundamental property holds for numbers composed of fifth roots of unity follows from this: the fractional remainder formed by a rule entirely analogous to that in [II], either for $m$ or else for $m$ multiplied by a suitable unit $E$, is such that subtracting it from the given number $mE$ produces an integer, and its determinant does not exceed unity. As indicated in [III], the units can be derived from the theory of binary quadratic forms of determinant $5$, in conjunction with the decomposition of a real prime into four factors (for example, $11=\text{Det. }(2+\varepsilon)$), namely as products of powers of $\varepsilon$ and $1+\varepsilon$.
\begin{flushright}\textsc{Schering.}\end{flushright}
\BookRule{.3\textwidth}

\clearpage
\SourceLeaf{409}%
\GaussNewcommand{\BookRunningTitle}{Table of the Quadratic Character}
\pdfbookmark[0]{Table of the Quadratic Character}{en-quadratic-character-table}\hypertarget{en-quadratic-character-table}{}\zlabel{en-quadratic-character-table}
\begin{center}
{\Large TABLE}\par\bigskip
OF THE QUADRATIC CHARACTER\par\bigskip
OF THE PRIMES FROM 2 TO 997 AS RESIDUES\par\bigskip
WITH RESPECT\par\bigskip
TO THE PRIMES FROM 3 TO 503 AS DIVISORS.
\end{center}
\clearpage

\SourceLeaf{410}%
\begin{center}\begingroup\fontsize{8}{10.5}\selectfont\setlength{\tabcolsep}{2pt}
\endgroup\end{center}

\clearpage
\SourceLeaf{411}%
\GaussNewcommand{\BookRunningTitle}{Table II. Disquiss. Arithm. (Art. 99)}
\begin{center}\begingroup\fontsize{8}{10.5}\selectfont\setlength{\tabcolsep}{2pt}
%
\endgroup\end{center}

\clearpage\SourceLeaf{421}\thispagestyle{empty}
\pdfbookmark[0]{Table for Converting Common Fractions into Decimals}{en-decimal-table}\hypertarget{en-decimal-table}{}\zlabel{en-decimal-table}
\GaussNewcommand{\BookRunningTitle}{Conversion of Common Fractions into Decimals}
\begin{center}
\vspace*{1.0in}
{\LARGE T A B L E}\par\bigskip
{\large FOR CONVERTING}\par\bigskip
{\Large COMMON FRACTIONS WITH DENOMINATORS FROM THE FIRST THOUSAND}\par\bigskip
{\large INTO DECIMAL FRACTIONS.}
\end{center}

\clearpage\SourceLeaf{422}%
\begingroup\raggedright\interlinepenalty=10000 
\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{3}\enspace $(1)\dotstwo6$; $(0)\dotstwo3$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{7}\enspace $(0)\dotstwo428571$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{9}\enspace $(1)\dotstwo2$; $(2)\dotstwo4$; $(3)\dotstwo8$; $(4)\dotstwo7$; $(5)\dotstwo5$; $(0)\dotstwo1$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{11}\enspace $(1)\dotstwo81$; $(2)\dotstwo63$; $(3)\dotstwo27$; $(4)\dotstwo54$; $(0)\dotstwo90$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{13}\enspace $(1)\dotstwo615384$; $(0)\dotstwo769230$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{17}\enspace $(0)\dotstwo5882352941\;\allowbreak 176470$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{19}\enspace $(0)\dotstwo5263157894\;\allowbreak 73684210$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{23}\enspace $(0)\dotstwo4347826086\;\allowbreak 9565217391\;\allowbreak 30$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{27}\enspace $(1)\dotstwo740$; $(2)\dotstwo481$; $(3)\dotstwo962$; $(4)\dotstwo925$; $(5)\dotstwo851$; $(0)\dotstwo370$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{29}\enspace $(0)\dotstwo3448275862\;\allowbreak 0689655172\;\allowbreak 41379310$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{31}\enspace $(1)\dotstwo4838709677\;\allowbreak 41935$; $(0)\dotstwo3225806451\;\allowbreak 61290$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{37}\enspace $(1)\dotstwo351$; $(2)\dotstwo756$; $(3)\dotstwo783$; $(4)\dotstwo918$; $(5)\dotstwo594$; $(6)\dotstwo972$; $(7)\dotstwo864$; $(8)\dotstwo324$; $(9)\dotstwo621$; $(10)\dotstwo108$; $(11)\dotstwo540$; $(0)\dotstwo270$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{41}\enspace $(1)\dotstwo46341$; $(2)\dotstwo78048$; $(3)\dotstwo68292$; $(4)\dotstwo09756$; $(5)\dotstwo58536$; $(6)\dotstwo51219$; $(7)\dotstwo07317$; $(0)\dotstwo24390$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{43}\enspace $(1)\dotstwo5116279069\;\allowbreak 7674418604\;\allowbreak 6$; $(0)\dotstwo2325581395\;\allowbreak 3488372093\;\allowbreak 0$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{47}\enspace $(1)\dotstwo2127659574\;\allowbreak 4680851063\;\allowbreak 8297872340\;\allowbreak 4255319148\;\allowbreak 936170$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{49}\enspace $(0)\dotstwo2040816326\;\allowbreak 5306122448\;\allowbreak 9795918367\;\allowbreak 3469387755\;\allowbreak 10$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{53}\enspace $(1)\dotstwo9056603773\;\allowbreak 584$; $(2)\dotstwo5471698113\;\allowbreak 207$; $(3)\dotstwo2264150943\;\allowbreak 396$; $(0)\dotstwo1886792452\;\allowbreak 830$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{59}\enspace $(0)\dotstwo1694915254\;\allowbreak 2472881355\;\allowbreak 9322033898\;\allowbreak 3050847457\;\allowbreak 6271186440\;\allowbreak 67796610$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{61}\enspace $(0)\dotstwo1639344262\;\allowbreak 2950819672\;\allowbreak 1311475409\;\allowbreak 8360655737\;\allowbreak 7049180327\;\allowbreak 8688524590$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{67}\enspace $(1)\dotstwo7910447761\;\allowbreak 1940298507\;\allowbreak 4626865671\;\allowbreak 641$; $(0)\dotstwo1492537313\;\allowbreak 4328358208\;\allowbreak 9552238805\;\allowbreak 970$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{71}\enspace $(1)\dotstwo7323943661\;\allowbreak 9718309859\;\allowbreak 1549295774\;\allowbreak 64788$; $(0)\dotstwo1408450704\;\allowbreak 2253521126\;\allowbreak 7605633802\;\allowbreak 81690$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{73}\enspace $(1)\dotstwo68493150$; $(2)\dotstwo42465753$; $(3)\dotstwo12328767$; $(4)\dotstwo61643835$; $(5)\dotstwo08219178$; $(6)\dotstwo41095890$ $(7)\dotstwo05479452$; $(8)\dotstwo27397260$; $(0)\dotstwo13698630$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{79}\enspace $(1)\dotstwo6708860759\;\allowbreak 493$; $(2)\dotstwo4556962025\;\allowbreak 316$; $(3)\dotstwo2151898734\;\allowbreak 177$; $(4)\dotstwo2405063291\;\allowbreak 139$; $(5)\dotstwo9746835443\;\allowbreak 037$; $(0)\dotstwo1265822784\;\allowbreak 810$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{81}\enspace $(1)\dotstwo358024691$; $(2)\dotstwo938271604$; $(3)\dotstwo320987654$; $(4)\dotstwo530864197$; $(5)\dotstwo839506172$; $(0)\dotstwo123456790$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{83}\enspace $(1)\dotstwo0240963855\;\allowbreak 4216867469\;\allowbreak 8795180722\;\allowbreak 8915662650\;\allowbreak 6$; $(0)\dotstwo1204819277\;\allowbreak 1084337349\;\allowbreak 3975903614\;\allowbreak 4578313253\;\allowbreak 0$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{89}\enspace $(1)\dotstwo3707865168\;\allowbreak 5393258426\;\allowbreak 9662921348\;\allowbreak 3146067415\;\allowbreak 7303$; $(0)\dotstwo1123595505\;\allowbreak 6179775280\;\allowbreak 8988764044\;\allowbreak 9438202247\;\allowbreak 1910$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{97}\enspace $(0)\dotstwo1030927835\;\allowbreak 0515463917\;\allowbreak 5257731958\;\allowbreak 7628865979\;\allowbreak 3814432989\;\allowbreak 6907216494\;\allowbreak 8453608247\;\allowbreak 4226804123\;\allowbreak 7113402061\;\allowbreak 855670$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{101}\enspace $(1)\dotstwo1980$; $(2)\dotstwo3960$; $(3)\dotstwo7920$; $(4)\dotstwo5841$; $(5)\dotstwo1683$; $(6)\dotstwo3366$; $(7)\dotstwo6732$; $(8)\dotstwo3465$; $(9)\dotstwo6930$; $(10)\dotstwo3861$; $(11)\dotstwo7722$; $(12)\dotstwo5445$; $(13)\dotstwo0891$; $(14)\dotstwo1782$; $(15)\dotstwo3564$; $(16)\dotstwo7128$; $(17)\dotstwo4257$; $(18)\dotstwo8514$; $(19)\dotstwo7029$; $(20)\dotstwo4059$; $(21)\dotstwo8118$; $(22)\dotstwo6237$; $(23)\dotstwo2475$; $(24)\dotstwo4950$; $(0)\dotstwo0990$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{103}\enspace $(1)\dotstwo5825242718\;\allowbreak 4466019417\;\allowbreak 4757281553\;\allowbreak 3980$; $(2)\dotstwo4951456310\;\allowbreak 6796116504\;\allowbreak 8543689320\;\allowbreak 3883$ $(0)\dotstwo0970873786\;\allowbreak 4077669902\;\allowbreak 9126213592\;\allowbreak 2330$\par\smallskip

\par\endgroup

\SourceLeaf{423}%
\begingroup\raggedright\interlinepenalty=10000 
\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{107}\enspace $(1)\dotstwo8878504672\;\allowbreak 8971962616\;\allowbreak 8224299065\;\allowbreak 4205607476\;\allowbreak 6355140186\;\allowbreak 915$ $(0)\dotstwo0934579439\;\allowbreak 2523364485\;\allowbreak 9813084112\;\allowbreak 1495327102\;\allowbreak 8037383177\;\allowbreak 570$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{109}\enspace $(0)\dotstwo0917431192\;\allowbreak 6605504587\;\allowbreak 1559633027\;\allowbreak 5229357798\;\allowbreak 1651376146\;\allowbreak 7889908256\;\allowbreak 8807339449\;\allowbreak 5412844036\;\allowbreak 6972477064\;\allowbreak 2201834862\;\allowbreak 38532110$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{113}\enspace $(0)\dotstwo0884955752\;\allowbreak 2123893805\;\allowbreak 3097345132\;\allowbreak 7433628318\;\allowbreak 5840707964\;\allowbreak 6017699115\;\allowbreak 0442477876\;\allowbreak 1061946902\;\allowbreak 6548672566\;\allowbreak 3716814159\;\allowbreak 2920353982\;\allowbreak 30$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{121}\enspace $(1)\dotstwo8925619834\;\allowbreak 7107438016\;\allowbreak 52$; $(2)\dotstwo2396694214\;\allowbreak 8760330578\;\allowbreak 51$; $(3)\dotstwo3884297520\;\allowbreak 6611570247\;\allowbreak 93$; $(4)\dotstwo5950413223\;\allowbreak 1404958677\;\allowbreak 68$; $(0)\dotstwo0826446280\;\allowbreak 9917355371\;\allowbreak 90$;\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{127}\enspace $(1)\dotstwo3464566929\;\allowbreak 1338582677\;\allowbreak 1653543307\;\allowbreak 0866141732\;\allowbreak 28$; $(2)\dotstwo7244094488\;\allowbreak 1889763779\;\allowbreak 5275590551\;\allowbreak 1811023622\;\allowbreak 04$; $(0)\dotstwo0787401574\;\allowbreak 8031496062\;\allowbreak 9921259842\;\allowbreak 5196850393\;\allowbreak 70$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{131}\enspace $(0)\dotstwo0763358778\;\allowbreak 6259541984\;\allowbreak 7328244274\;\allowbreak 8091603053\;\allowbreak 4351145038\;\allowbreak 1679389312\;\allowbreak 9770992366\;\allowbreak 4122137404\;\allowbreak 5801526717\;\allowbreak 5572519083\;\allowbreak 9694656488\;\allowbreak 5496183206\;\allowbreak 1068702290$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{137}\enspace $(1)\dotstwo87591240$; $(2)\dotstwo51094890$; $(3)\dotstwo13138686$; $(4)\dotstwo57664233$; $(5)\dotstwo91970802$; $(6)\dotstwo03649635$; $(7)\dotstwo43795620$; $(8)\dotstwo25547445$; $(9)\dotstwo06569343$; $(10)\dotstwo78832116$; $(11)\dotstwo45985401$; $(12)\dotstwo51824817$; $(13)\dotstwo21897810$; $(14)\dotstwo62773722$; $(15)\dotstwo53284671$; $(16)\dotstwo39416058$; $(0)\dotstwo07299270$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{139}\enspace $(1)\dotstwo6187050359\;\allowbreak 7122302158\;\allowbreak 2733812949\;\allowbreak 6402877697\;\allowbreak 841726$; $(2)\dotstwo9208633093\;\allowbreak 5251798561\;\allowbreak 1510791366\;\allowbreak 9064748201\;\allowbreak 438848$; $(0)\dotstwo0719424460\;\allowbreak 4316546762\;\allowbreak 5899280575\;\allowbreak 5395683453\;\allowbreak 237410$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{149}\enspace $(0)\dotstwo0671140939\;\allowbreak 5973154362\;\allowbreak 4161073825\;\allowbreak 5033557046\;\allowbreak 9798657718\;\allowbreak 1208053691\;\allowbreak 2751677852\;\allowbreak 3489932885\;\allowbreak 9060402684\;\allowbreak 5637583892\;\allowbreak 6174496644\;\allowbreak 2953020134\;\allowbreak 2281879194\;\allowbreak 6308724832\;\allowbreak 21476510$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{151}\enspace $(1)\dotstwo5496688741\;\allowbreak 7218543046\;\allowbreak 3576158940\;\allowbreak 3973509933\;\allowbreak 7748344370\;\allowbreak 8609271523\;\allowbreak 1788079470\;\allowbreak 19867$ $(0)\dotstwo0662251655\;\allowbreak 6291390728\;\allowbreak 4768211920\;\allowbreak 5298013245\;\allowbreak 0331125827\;\allowbreak 8145695364\;\allowbreak 2384105960\;\allowbreak 26490$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{157}\enspace $(1)\dotstwo1464968152\;\allowbreak 8662420382\;\allowbreak 1656050955\;\allowbreak 4140127388\;\allowbreak 5350318471\;\allowbreak 3375796178\;\allowbreak 3439490445\;\allowbreak 85987261$ $(0)\dotstwo0636942675\;\allowbreak 1592356687\;\allowbreak 8980891719\;\allowbreak 7452229299\;\allowbreak 3630573248\;\allowbreak 4076433121\;\allowbreak 0191082802\;\allowbreak 54777070$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{163}\enspace $(1)\dotstwo2944785276\;\allowbreak 0736196319\;\allowbreak 0184049079\;\allowbreak 7546012269\;\allowbreak 9386503067\;\allowbreak 4846625766\;\allowbreak 8711656441\;\allowbreak 7177914110\;\allowbreak 4$ $(0)\dotstwo0613496932\;\allowbreak 5153374233\;\allowbreak 1288343558\;\allowbreak 2822085889\;\allowbreak 5705521472\;\allowbreak 3926380368\;\allowbreak 0981595092\;\allowbreak 0245398773\;\allowbreak 0$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{167}\enspace $(0)\dotstwo0598802395\;\allowbreak 2095808383\;\allowbreak 2335329341\;\allowbreak 3173652694\;\allowbreak 6107784431\;\allowbreak 1377245508\;\allowbreak 9820359281\;\allowbreak 4371257485\;\allowbreak 0299401197\;\allowbreak 6047904191\;\allowbreak 6167664670\;\allowbreak 6586826347\;\allowbreak 3053892215\;\allowbreak 5688622754\;\allowbreak 4910179640\;\allowbreak 7185628742\;\allowbreak 514970$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{169}\enspace $(1)\dotstwo1065088757\;\allowbreak 3964497041\;\allowbreak 4201183431\;\allowbreak 9526627218\;\allowbreak 9349112426\;\allowbreak 0355029585\;\allowbreak 7988165680\;\allowbreak 47337278$ $(0)\dotstwo0591715976\;\allowbreak 3313609467\;\allowbreak 4556213017\;\allowbreak 7514792899\;\allowbreak 4082840236\;\allowbreak 6863905325\;\allowbreak 4437869822\;\allowbreak 48520710$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{173}\enspace $(1)\dotstwo7398843930\;\allowbreak 6358381502\;\allowbreak 8901734104\;\allowbreak 0462427745\;\allowbreak 664$; $(2)\dotstwo6705202312\;\allowbreak 1387283236\;\allowbreak 9942196531\;\allowbreak 7919075144\;\allowbreak 508$; $(3)\dotstwo9826589595\;\allowbreak 3757225433\;\allowbreak 5260115606\;\allowbreak 9364161849\;\allowbreak 710$; $(0)\dotstwo0578034682\;\allowbreak 0809248554\;\allowbreak 9132947976\;\allowbreak 8786127167\;\allowbreak 630$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{179}\enspace $(0)\dotstwo0558659217\;\allowbreak 8770949720\;\allowbreak 6703910614\;\allowbreak 5251396648\;\allowbreak 0446927374\;\allowbreak 3016759776\;\allowbreak 5363128491\;\allowbreak 6201117318\;\allowbreak 4357541899\;\allowbreak 4413407821\;\allowbreak 2290502793\;\allowbreak 2960893854\;\allowbreak 7486033519\;\allowbreak 5530726256\;\allowbreak 9832402234\;\allowbreak 6368715083\;\allowbreak 7988826815\;\allowbreak 64245810$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{181}\enspace $(0)\dotstwo0552486187\;\allowbreak 8453038674\;\allowbreak 0331491712\;\allowbreak 7071823204\;\allowbreak 4198895027\;\allowbreak 6243093922\;\allowbreak 6519337016\;\allowbreak 5745856353\;\allowbreak 5911602209\;\allowbreak 9447513812\;\allowbreak 1546961325\;\allowbreak 9668508287\;\allowbreak 2928176795\;\allowbreak 5801104972\;\allowbreak 3756906077\;\allowbreak 3480662983\;\allowbreak 4254143646\;\allowbreak 4088397790$\par\smallskip

\par\endgroup

\SourceLeaf{424}%
\begingroup\raggedright\interlinepenalty=10000 
\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{191}\enspace $(1)\dotstwo2198952879\;\allowbreak 5811518324\;\allowbreak 6073298429\;\allowbreak 3193717277\;\allowbreak 4869109947\;\allowbreak 6439790575\;\allowbreak 9162303664\;\allowbreak 9214659685\;\allowbreak 8638743455\;\allowbreak 49738$; $(0)\dotstwo0523560209\;\allowbreak 4240837696\;\allowbreak 3350785340\;\allowbreak 3141361256\;\allowbreak 5445026178\;\allowbreak 0104712041\;\allowbreak 8848167539\;\allowbreak 2670157068\;\allowbreak 0628272251\;\allowbreak 30890$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{193}\enspace $(0)\dotstwo0518134715\;\allowbreak 0259067357\;\allowbreak 5129533678\;\allowbreak 7564766839\;\allowbreak 3782383419\;\allowbreak 6891191709\;\allowbreak 8445595854\;\allowbreak 9222797927\;\allowbreak 4611398963\;\allowbreak 7305699481\;\allowbreak 8652849740\;\allowbreak 9326424870\;\allowbreak 4663212435\;\allowbreak 2331606217\;\allowbreak 6165803108\;\allowbreak 8082901554\;\allowbreak 4041450777\;\allowbreak 2020725388\;\allowbreak 6010362694\;\allowbreak 30$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{197}\enspace $(1)\dotstwo7055837563\;\allowbreak 4517766497\;\allowbreak 4619289340\;\allowbreak 1015228426\;\allowbreak 3959390862\;\allowbreak 9441624365\;\allowbreak 4822335025\;\allowbreak 3807106598\;\allowbreak 9847715736\;\allowbreak 04060913$; $(0)\dotstwo0507614213\;\allowbreak 1979695431\;\allowbreak 4720812182\;\allowbreak 7411167512\;\allowbreak 6903553299\;\allowbreak 4923857868\;\allowbreak 0203045685\;\allowbreak 2791878172\;\allowbreak 5888324873\;\allowbreak 09644670$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{199}\enspace $(1)\dotstwo3819095477\;\allowbreak 3869346733\;\allowbreak 6683417085\;\allowbreak 4271356783\;\allowbreak 9195979899\;\allowbreak 4974874371\;\allowbreak 8592964824\;\allowbreak 1206030150\;\allowbreak 7537688442\;\allowbreak 211055276$; $(0)\dotstwo0502512562\;\allowbreak 8140703517\;\allowbreak 5879396984\;\allowbreak 9246231155\;\allowbreak 7788944723\;\allowbreak 6180904522\;\allowbreak 6130653266\;\allowbreak 3316582914\;\allowbreak 5728643216\;\allowbreak 080402010$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{211}\enspace $(1)\dotstwo3317535545\;\allowbreak 0236966824\;\allowbreak 6445497630$; $(2)\dotstwo3222748815\;\allowbreak 1658767772\;\allowbreak 5118483412$; $(3)\dotstwo2559241706\;\allowbreak 1611374407\;\allowbreak 5829383886$; $(4)\dotstwo7914691943\;\allowbreak 1279620853\;\allowbreak 0805687203$; $(5)\dotstwo5402843601\;\allowbreak 8957345971\;\allowbreak 5639810426$; $(6)\dotstwo7819905213\;\allowbreak 2701421800\;\allowbreak 9478672985$; $(0)\dotstwo0473933649\;\allowbreak 2890995260\;\allowbreak 6635071090$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{223}\enspace $(0)\dotstwo0448430493\;\allowbreak 2735426008\;\allowbreak 9686098654\;\allowbreak 7085201793\;\allowbreak 7219730941\;\allowbreak 7040358744\;\allowbreak 3946188340\;\allowbreak 8071748878\;\allowbreak 9237668161\;\allowbreak 4349775784\;\allowbreak 7533632286\;\allowbreak 9955156950\;\allowbreak 6726457399\;\allowbreak 1031390134\;\allowbreak 5291479820\;\allowbreak 6278026905\;\allowbreak 8295964125\;\allowbreak 5605381165\;\allowbreak 9192825112\;\allowbreak 1076233183\;\allowbreak 8565022421\;\allowbreak 5246636771\;\allowbreak 30$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{227}\enspace $(1)\dotstwo1806167400\;\allowbreak 8810572687\;\allowbreak 2246696035\;\allowbreak 2422907488\;\allowbreak 9867841409\;\allowbreak 6916299559\;\allowbreak 4713656387\;\allowbreak 6651982378\;\allowbreak 8546255506\;\allowbreak 6079295154\;\allowbreak 1850220264\;\allowbreak 317$; $(0)\dotstwo0440528634\;\allowbreak 3612334801\;\allowbreak 7621145374\;\allowbreak 4493392070\;\allowbreak 4845814977\;\allowbreak 9735682819\;\allowbreak 3832599118\;\allowbreak 9427312775\;\allowbreak 3303964757\;\allowbreak 7092511013\;\allowbreak 2158590308\;\allowbreak 370$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{229}\enspace $(0)\dotstwo0436681222\;\allowbreak 7074235807\;\allowbreak 8602620087\;\allowbreak 3362445414\;\allowbreak 8471615720\;\allowbreak 5240174672\;\allowbreak 4890829694\;\allowbreak 3231441048\;\allowbreak 0349344978\;\allowbreak 1659388646\;\allowbreak 2882096069\;\allowbreak 8689956331\;\allowbreak 8777292576\;\allowbreak 4192139737\;\allowbreak 9912663755\;\allowbreak 4585152838\;\allowbreak 4279475982\;\allowbreak 5327510917\;\allowbreak 0305676855\;\allowbreak 8951965065\;\allowbreak 5021834061\;\allowbreak 1353711790\;\allowbreak 39301310$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{233}\enspace $(0)\dotstwo0429184549\;\allowbreak 3562231759\;\allowbreak 6566523605\;\allowbreak 1502145922\;\allowbreak 7467811158\;\allowbreak 7982832618\;\allowbreak 0257510729\;\allowbreak 6137339055\;\allowbreak 7959914163\;\allowbreak 0901287553\;\allowbreak 6480686695\;\allowbreak 2789799570\;\allowbreak 8154506437\;\allowbreak 7682403433\;\allowbreak 4763948497\;\allowbreak 8540772532\;\allowbreak 1888412017\;\allowbreak 1673819742\;\allowbreak 4892703862\;\allowbreak 6609442060\;\allowbreak 0858369098\;\allowbreak 7124463519\;\allowbreak 3133047210\;\allowbreak 30$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{239}\enspace $(1)\dotstwo4644351$; $(2)\dotstwo2552301$; $(3)\dotstwo9330543$; $(4)\dotstwo6569037$; $(5)\dotstwo9916317$; $(6)\dotstwo7071129$; $(7)\dotstwo7489539$; $(8)\dotstwo2133891$; $(9)\dotstwo4686192$; $(10)\dotstwo4016736$; $(11)\dotstwo0585774$; $(12)\dotstwo0502092$; $(13)\dotstwo7573221$; $(14)\dotstwo5062761$; $(15)\dotstwo7196652$; $(16)\dotstwo1882845$; $(17)\dotstwo5899581$; $(18)\dotstwo6485355$; $(19)\dotstwo6987447$; $(20)\dotstwo4560669$; $(21)\dotstwo9623430$; $(22)\dotstwo6820083$; $(23)\dotstwo8702928$; $(24)\dotstwo4602510$; $(25)\dotstwo1087866$; $(26)\dotstwo8075313$; $(27)\dotstwo2635983$; $(28)\dotstwo2259414$; $(29)\dotstwo9079497$; $(30)\dotstwo7782426$; $(31)\dotstwo2384937$; $(32)\dotstwo3472803$; $(33)\dotstwo1548117$; $(0)\dotstwo0418410$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{241}\enspace $(1)\dotstwo5809128630\;\allowbreak 7053941908\;\allowbreak 7136929460$; $(2)\dotstwo1327800829\;\allowbreak 8755186721\;\allowbreak 9917012448$; $(3)\dotstwo8589211618\;\allowbreak 2572614107\;\allowbreak 8838174273$; $(4)\dotstwo0248962655\;\allowbreak 6016597510\;\allowbreak 3734439834$; $(5)\dotstwo3485477178\;\allowbreak 4232365145\;\allowbreak 2282157676$; $(6)\dotstwo8796680497\;\allowbreak 9253112033\;\allowbreak 1950207468$; $(7)\dotstwo3153526970\;\allowbreak 9543568464\;\allowbreak 7302904564$; $(0)\dotstwo0414937759\;\allowbreak 3360995850\;\allowbreak 6224066390$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{243}\enspace $(1)\dotstwo6748971193\;\allowbreak 4156378600\;\allowbreak 8230452$; $(3)\dotstwo8683127572\;\allowbreak 0164609053\;\allowbreak 4979423$; $(3)\dotstwo4403292181\;\allowbreak 0699588477\;\allowbreak 3662551$; $(4)\dotstwo6213991769\;\allowbreak 5473251028\;\allowbreak 8065843$; $(5)\dotstwo3909465020\;\allowbreak 5761316872\;\allowbreak 4279835$; $(0)\dotstwo0411522633\;\allowbreak 7448559670\;\allowbreak 7818930$\par\smallskip

\par\endgroup

\SourceLeaf{425}%
\begingroup\raggedright\interlinepenalty=10000 
\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{251}\enspace $(1)\dotstwo4223107569\;\allowbreak 7211155378\;\allowbreak 4860557768\;\allowbreak 9243027888\;\allowbreak 4462151394$; $(2)\dotstwo8764940239\;\allowbreak 0438247011\;\allowbreak 9521912350\;\allowbreak 5976095617\;\allowbreak 5298804780$; $(3)\dotstwo2908366533\;\allowbreak 8645418326\;\allowbreak 6932270916\;\allowbreak 3346613545\;\allowbreak 8167330677$; $(4)\dotstwo2828685258\;\allowbreak 9641434262\;\allowbreak 9482071713\;\allowbreak 1474103585\;\allowbreak 6573705179$; $(0)\dotstwo0398406374\;\allowbreak 5019920318\;\allowbreak 7250996015\;\allowbreak 9362549800\;\allowbreak 7968127490$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{257}\enspace $(0)\dotstwo0389105058\;\allowbreak 3657587548\;\allowbreak 6381322957\;\allowbreak 1984435797\;\allowbreak 6653696498\;\allowbreak 0544747081\;\allowbreak 7120622568\;\allowbreak 0933852140\;\allowbreak 0778210116\;\allowbreak 7315175097\;\allowbreak 2762645914\;\allowbreak 3968871595\;\allowbreak 3307392996\;\allowbreak 1089494163\;\allowbreak 4241245136\;\allowbreak 1867704280\;\allowbreak 1556420233\;\allowbreak 4630350194\;\allowbreak 5525291828\;\allowbreak 7937743190\;\allowbreak 6614785992\;\allowbreak 2178988326\;\allowbreak 8482490272\;\allowbreak 3735408560\;\allowbreak 3112840466\;\allowbreak 926070$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{263}\enspace $(0)\dotstwo0380228136\;\allowbreak 8821292775\;\allowbreak 6653992395\;\allowbreak 4372623574\;\allowbreak 1444866920\;\allowbreak 1520912547\;\allowbreak 5285171102\;\allowbreak 6615969581\;\allowbreak 7490494296\;\allowbreak 5779467680\;\allowbreak 6083650190\;\allowbreak 1140684410\;\allowbreak 6463878326\;\allowbreak 9961977186\;\allowbreak 3117870722\;\allowbreak 4334600760\;\allowbreak 4562737642\;\allowbreak 5855513307\;\allowbreak 9847908745\;\allowbreak 2471482889\;\allowbreak 7338403041\;\allowbreak 8250950570\;\allowbreak 3422053231\;\allowbreak 9391634980\;\allowbreak 9885931558\;\allowbreak 9353612167\;\allowbreak 30$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{269}\enspace $(0)\dotstwo0371747211\;\allowbreak 8959107806\;\allowbreak 6914498141\;\allowbreak 2639405204\;\allowbreak 4609665427\;\allowbreak 5092936802\;\allowbreak 9739776951\;\allowbreak 6728624535\;\allowbreak 3159851301\;\allowbreak 1152416356\;\allowbreak 8773234200\;\allowbreak 7434944237\;\allowbreak 9182156133\;\allowbreak 8289962825\;\allowbreak 2788104089\;\allowbreak 2193308550\;\allowbreak 1858736059\;\allowbreak 4795539033\;\allowbreak 4572490706\;\allowbreak 3197026022\;\allowbreak 3048327137\;\allowbreak 5464684014\;\allowbreak 8698884758\;\allowbreak 3643122676\;\allowbreak 5799256505\;\allowbreak 5762081784\;\allowbreak 38661710$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{271}\enspace $(1)\dotstwo22140$; $(2)\dotstwo32841$; $(3)\dotstwo97047$; $(4)\dotstwo82287$; $(5)\dotstwo93726$; $(6)\dotstwo62361$; $(7)\dotstwo74169$; $(8)\dotstwo45018$; $(9)\dotstwo70110$; $(10)\dotstwo20664$; $(11)\dotstwo23985$; $(12)\dotstwo43911$; $(13)\dotstwo63468$; $(14)\dotstwo80811$; $(15)\dotstwo84870$; $(16)\dotstwo09225$; $(17)\dotstwo55350$; $(18)\dotstwo32103$; $(19)\dotstwo92619$; $(20)\dotstwo55719$; $(21)\dotstwo34317$; $(22)\dotstwo05904$; $(23)\dotstwo35424$; $(24)\dotstwo12546$; $(25)\dotstwo75276$; $(26)\dotstwo51660$; $(27)\dotstwo09963$; $(28)\dotstwo59778$; $(29)\dotstwo58671$; $(30)\dotstwo52029$; $(31)\dotstwo12177$; $(32)\dotstwo73062$; $(33)\dotstwo38376$; $(34)\dotstwo30258$; $(35)\dotstwo81549$; $(36)\dotstwo89298$; $(37)\dotstwo35793$; $(38)\dotstwo14760$; $(39)\dotstwo88560$; $(40)\dotstwo31365$; $(41)\dotstwo88191$; $(42)\dotstwo29151$; $(43)\dotstwo74907$; $(44)\dotstwo49446$; $(45)\dotstwo96678$; $(46)\dotstwo80073$; $(47)\dotstwo80442$; $(48)\dotstwo82656$; $(49)\dotstwo95940$; $(50)\dotstwo75645$; $(51)\dotstwo53874$; $(52)\dotstwo23447$; $(53)\dotstwo39483$; $(0)\dotstwo03690$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{277}\enspace $(1)\dotstwo8880866425\;\allowbreak 9927797833\;\allowbreak 9350180505\;\allowbreak 4151624548\;\allowbreak 7364620938\;\allowbreak 6281588447\;\allowbreak 653429602$ $(2)\dotstwo0469314079\;\allowbreak 4223826714\;\allowbreak 8014440433\;\allowbreak 2129963898\;\allowbreak 9169675090\;\allowbreak 2527075812\;\allowbreak 274368231$ $(3)\dotstwo7545126353\;\allowbreak 7906137184\;\allowbreak 1155234657\;\allowbreak 0397111913\;\allowbreak 3574007220\;\allowbreak 2166064981\;\allowbreak 949458483$ $(0)\dotstwo0361010830\;\allowbreak 3249097472\;\allowbreak 9241877256\;\allowbreak 3176895306\;\allowbreak 8592057761\;\allowbreak 7328519855\;\allowbreak 595667870$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{281}\enspace $(1)\dotstwo9217081850\;\allowbreak 5338078291\;\allowbreak 81494661$; $(2)\dotstwo7722419928\;\allowbreak 8256227758\;\allowbreak 00711743$; $(3)\dotstwo7010676156\;\allowbreak 5836298932\;\allowbreak 38434163$; $(4)\dotstwo8576512455\;\allowbreak 5160142348\;\allowbreak 75444839$; $(5)\dotstwo3131672597\;\allowbreak 8647686832\;\allowbreak 74021352$; $(6)\dotstwo9110320284\;\allowbreak 6975088967\;\allowbreak 97153024$; $(7)\dotstwo1957295373\;\allowbreak 6654804270\;\allowbreak 46263345$; $(8)\dotstwo5693950177\;\allowbreak 9359430604\;\allowbreak 98220640$; $(9)\dotstwo7473309608\;\allowbreak 5409252669\;\allowbreak 03914590$; $(0)\dotstwo0355871886\;\allowbreak 1209964412\;\allowbreak 81138790$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{283}\enspace $(1)\dotstwo1519434628\;\allowbreak 9752650176\;\allowbreak 6784452296\;\allowbreak 8197879858\;\allowbreak 6572438162\;\allowbreak 5441696113\;\allowbreak 0742049469\;\allowbreak 9646643109\;\allowbreak 5406360424\;\allowbreak 0282685512\;\allowbreak 3674911660\;\allowbreak 7773851590\;\allowbreak 1060070671\;\allowbreak 3780918727\;\allowbreak 9$ $(0)\dotstwo0353356890\;\allowbreak 4593639575\;\allowbreak 9717314487\;\allowbreak 6325088339\;\allowbreak 2226148409\;\allowbreak 8939929328\;\allowbreak 6219081272\;\allowbreak 0848056537\;\allowbreak 1024734982\;\allowbreak 3321554770\;\allowbreak 3180212014\;\allowbreak 1342756183\;\allowbreak 7455830388\;\allowbreak 6925795053\;\allowbreak 0$\par\smallskip

\par\endgroup

\SourceLeaf{426}%
\begingroup\raggedright\interlinepenalty=10000 
\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{289}\enspace $(0)\dotstwo0346020761\;\allowbreak 2456747404\;\allowbreak 8442906574\;\allowbreak 3944636678\;\allowbreak 2006920415\;\allowbreak 2249134948\;\allowbreak 0968858131\;\allowbreak 4878892733\;\allowbreak 5640138408\;\allowbreak 3044982698\;\allowbreak 9619377162\;\allowbreak 6297577854\;\allowbreak 6712802768\;\allowbreak 1660899653\;\allowbreak 9792387543\;\allowbreak 2525951557\;\allowbreak 0934256055\;\allowbreak 3633217993\;\allowbreak 0795847750\;\allowbreak 8650519031\;\allowbreak 1418685121\;\allowbreak 1072664359\;\allowbreak 8615916955\;\allowbreak 0173010380\;\allowbreak 6228373702\;\allowbreak 4221453287\;\allowbreak 1972318339\;\allowbreak 10$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{293}\enspace $(1)\dotstwo0375426621\;\allowbreak 1604095563\;\allowbreak 1399317406\;\allowbreak 1433447098\;\allowbreak 9761092150\;\allowbreak 1706484641\;\allowbreak 6382252559\;\allowbreak 7269624573\;\allowbreak 3788395904\;\allowbreak 4368600682\;\allowbreak 5938566552\;\allowbreak 9010238907\;\allowbreak 8498293515\;\allowbreak 3583617747\;\allowbreak 440273$ $(0)\dotstwo0341296928\;\allowbreak 3276450511\;\allowbreak 9453924914\;\allowbreak 6757679180\;\allowbreak 8873720136\;\allowbreak 5187713310\;\allowbreak 5802047781\;\allowbreak 5699658703\;\allowbreak 0716723549\;\allowbreak 4880546075\;\allowbreak 0853242320\;\allowbreak 8191126279\;\allowbreak 8634812286\;\allowbreak 6894197952\;\allowbreak 218430$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{307}\enspace $(1)\dotstwo4951140065\;\allowbreak 1465798045\;\allowbreak 6026058631\;\allowbreak 9218241042\;\allowbreak 3452768729\;\allowbreak 6416938110\;\allowbreak 7491856677\;\allowbreak 5244299674\;\allowbreak 2671009771\;\allowbreak 9869706840\;\allowbreak 3908794788\;\allowbreak 2736156351\;\allowbreak 7915309446\;\allowbreak 2540716612\;\allowbreak 3778501628\;\allowbreak 664$ $(0)\dotstwo0325732899\;\allowbreak 0228013029\;\allowbreak 3159609120\;\allowbreak 5211726384\;\allowbreak 3648208469\;\allowbreak 0553745928\;\allowbreak 3387622149\;\allowbreak 8371335504\;\allowbreak 8859934853\;\allowbreak 4201954397\;\allowbreak 3941368078\;\allowbreak 1758957654\;\allowbreak 7231270358\;\allowbreak 3061889250\;\allowbreak 8143322475\;\allowbreak 570$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{311}\enspace $(1)\dotstwo2958199356\;\allowbreak 9131832797\;\allowbreak 4276527331\;\allowbreak 1897106109\;\allowbreak 3247588424\;\allowbreak 4372990353\;\allowbreak 6977491961\;\allowbreak 4147909967\;\allowbreak 8456591639\;\allowbreak 8713826366\;\allowbreak 5594855305\;\allowbreak 4662379421\;\allowbreak 2218649517\;\allowbreak 6848874598\;\allowbreak 0707395498\;\allowbreak 39228$ $(0)\dotstwo0321543408\;\allowbreak 3601286173\;\allowbreak 6334405144\;\allowbreak 6945337620\;\allowbreak 5787781350\;\allowbreak 4823151125\;\allowbreak 4019292604\;\allowbreak 5016077170\;\allowbreak 4180064308\;\allowbreak 6816720257\;\allowbreak 2347266881\;\allowbreak 0289389067\;\allowbreak 5241157556\;\allowbreak 2700964630\;\allowbreak 2250803858\;\allowbreak 52090$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{313}\enspace $(0)\dotstwo0319488817\;\allowbreak 8913738019\;\allowbreak 1693290734\;\allowbreak 8242811501\;\allowbreak 5974440894\;\allowbreak 5686900958\;\allowbreak 4664536741\;\allowbreak 2140575079\;\allowbreak 8722044728\;\allowbreak 4345047923\;\allowbreak 3226837060\;\allowbreak 7028753993\;\allowbreak 6102236421\;\allowbreak 7252396166\;\allowbreak 1341853035\;\allowbreak 1437699680\;\allowbreak 5111821086\;\allowbreak 2619808306\;\allowbreak 7092651757\;\allowbreak 1884984025\;\allowbreak 5591054313\;\allowbreak 0990415335\;\allowbreak 4632587859\;\allowbreak 4249201277\;\allowbreak 9552715654\;\allowbreak 9520766773\;\allowbreak 1629392971\;\allowbreak 2460063897\;\allowbreak 7635782747\;\allowbreak 6038338658\;\allowbreak 1469648562\;\allowbreak 30$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{317}\enspace $(1)\dotstwo2397476340\;\allowbreak 6940063091\;\allowbreak 4826498422\;\allowbreak 7129337539\;\allowbreak 4321766561\;\allowbreak 5141955835\;\allowbreak 9621451104\;\allowbreak 100946372$ $(2)\dotstwo0220820189\;\allowbreak 2744479495\;\allowbreak 2681388012\;\allowbreak 6182965299\;\allowbreak 6845425867\;\allowbreak 5078864353\;\allowbreak 3123028391\;\allowbreak 167192429$ $(3)\dotstwo5678233438\;\allowbreak 4858044164\;\allowbreak 0378548895\;\allowbreak 8990536277\;\allowbreak 6025236593\;\allowbreak 0599369085\;\allowbreak 1735015772\;\allowbreak 870662460$ $(0)\dotstwo0315457413\;\allowbreak 2492113564\;\allowbreak 6687697160\;\allowbreak 8832807570\;\allowbreak 9779179810\;\allowbreak 7255520504\;\allowbreak 7318611987\;\allowbreak 381703470$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{331}\enspace $(1)\dotstwo1178247734\;\allowbreak 1389728096\;\allowbreak 6767371601\;\allowbreak 2084592145\;\allowbreak 0151057401\;\allowbreak 8126888217\;\allowbreak 5226586102\;\allowbreak 7190332326\;\allowbreak 2839879154\;\allowbreak 0785498489\;\allowbreak 4259818731$ $(2)\dotstwo3595166163\;\allowbreak 1419939577\;\allowbreak 0392749244\;\allowbreak 7129909365\;\allowbreak 5589123867\;\allowbreak 0694864048\;\allowbreak 3383685800\;\allowbreak 6042296072\;\allowbreak 5075528700\;\allowbreak 9063444108\;\allowbreak 7613293051$ $(0)\dotstwo0302114803\;\allowbreak 6253776435\;\allowbreak 0453172205\;\allowbreak 4380664652\;\allowbreak 5679758308\;\allowbreak 1570996978\;\allowbreak 8519637462\;\allowbreak 2356495468\;\allowbreak 2779466193\;\allowbreak 3534743202\;\allowbreak 4169184290$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{337}\enspace $(0)\dotstwo0296735905\;\allowbreak 0445103857\;\allowbreak 5667655786\;\allowbreak 3501483679\;\allowbreak 5252225519\;\allowbreak 2878338278\;\allowbreak 9317507418\;\allowbreak 3976261127\;\allowbreak 5964391691\;\allowbreak 3946587537\;\allowbreak 0919881305\;\allowbreak 6379821958\;\allowbreak 4569732937\;\allowbreak 6854599406\;\allowbreak 5281899109\;\allowbreak 7922848664\;\allowbreak 6884272997\;\allowbreak 0326409495\;\allowbreak 5489614243\;\allowbreak 3234421364\;\allowbreak 9851632047\;\allowbreak 4777448071\;\allowbreak 2166172106\;\allowbreak 8249258160\;\allowbreak 2373887240\;\allowbreak 3560830860\;\allowbreak 5341246290\;\allowbreak 8011869436\;\allowbreak 2017804154\;\allowbreak 3026706231\;\allowbreak 4540059347\;\allowbreak 1810089020\;\allowbreak 7715133531\;\allowbreak 157270$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{343.}\enspace $(0)\dotstwo0291545189\;\allowbreak 5043731778\;\allowbreak 4256559766\;\allowbreak 7638483965\;\allowbreak 0145772594\;\allowbreak 7521865889\;\allowbreak 2128279883\;\allowbreak 3819241982\;\allowbreak 5072886297\;\allowbreak 3760932944\;\allowbreak 6064139941\;\allowbreak 6909620991\;\allowbreak 2536443148\;\allowbreak 6880466472\;\allowbreak 3032069970\;\allowbreak 8454810495\;\allowbreak 6268221574\;\allowbreak 3440233236\;\allowbreak 1516034985\;\allowbreak 4227405247\;\allowbreak 8134110787\;\allowbreak 1720116618\;\allowbreak 0758017492\;\allowbreak 7113702623\;\allowbreak 9067055393\;\allowbreak 5860058309\;\allowbreak 0379008746\;\allowbreak 3556851311\;\allowbreak 9533527696\;\allowbreak 7930$\par\smallskip

\par\endgroup

\SourceLeaf{427}%
\begingroup\raggedright\interlinepenalty=10000 
\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{347}\enspace $(1)\dotstwo6023054755\;\allowbreak 0432276657\;\allowbreak 0605187319\;\allowbreak 8847262247\;\allowbreak 8386167146\;\allowbreak 9740634005\;\allowbreak 7636887608\;\allowbreak 0691642651\;\allowbreak 2968299711\;\allowbreak 8155619596\;\allowbreak 5417867435\;\allowbreak 1585014409\;\allowbreak 2219020172\;\allowbreak 9106628242\;\allowbreak 0749279538\;\allowbreak 9048991354\;\allowbreak 4668587896\;\allowbreak 253$ $(0)\dotstwo0288184438\;\allowbreak 0403458213\;\allowbreak 2564841498\;\allowbreak 5590778097\;\allowbreak 9827089337\;\allowbreak 1757925072\;\allowbreak 0461095100\;\allowbreak 8645533141\;\allowbreak 2103746397\;\allowbreak 6945244956\;\allowbreak 7723342939\;\allowbreak 4812680115\;\allowbreak 2737752161\;\allowbreak 3832853025\;\allowbreak 9365994236\;\allowbreak 3112391930\;\allowbreak 8357348703\;\allowbreak 170$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{.349}\enspace $(1)\dotstwo3037249283\;\allowbreak 6676217765\;\allowbreak 0429799426\;\allowbreak 9340974212\;\allowbreak 0343839541\;\allowbreak 5472779369\;\allowbreak 6275071633\;\allowbreak 2378223495\;\allowbreak 7020057306\;\allowbreak 5902578796\;\allowbreak 5616045845\;\allowbreak 272206$ $(2)\dotstwo8194842406\;\allowbreak 8767908309\;\allowbreak 4555873925\;\allowbreak 5014326647\;\allowbreak 5644699140\;\allowbreak 4011461318\;\allowbreak 0515759312\;\allowbreak 3209169054\;\allowbreak 4412607449\;\allowbreak 8567335243\;\allowbreak 5530085959\;\allowbreak 885386$ $(0)\dotstwo0286532951\;\allowbreak 2893982808\;\allowbreak 0229226361\;\allowbreak 0315186246\;\allowbreak 4183381088\;\allowbreak 8252148997\;\allowbreak 1346704871\;\allowbreak 0601719197\;\allowbreak 7077363896\;\allowbreak 8481375358\;\allowbreak 1661891117\;\allowbreak 478510$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{353}\enspace $(1)\dotstwo7932011331\;\allowbreak 4447592067\;\allowbreak 9886685552\;\allowbreak 40$; $(2)\dotstwo2096317280\;\allowbreak 4532577903\;\allowbreak 6827195467\;\allowbreak 42$; $(3)\dotstwo8696883852\;\allowbreak 6912181303\;\allowbreak 1161473087\;\allowbreak 81$; $(4)\dotstwo3512747875\;\allowbreak 3541076487\;\allowbreak 2521246458\;\allowbreak 92$; $(5)\dotstwo8356940509\;\allowbreak 9150141643\;\allowbreak 0594900849\;\allowbreak 85$; $(6)\dotstwo3994334277\;\allowbreak 6203966005\;\allowbreak 6657223796\;\allowbreak 03$; $(7)\dotstwo1841359773\;\allowbreak 3711048158\;\allowbreak 6402266288\;\allowbreak 95$; $(8)\dotstwo1558073654\;\allowbreak 3909348441\;\allowbreak 9263456090\;\allowbreak 65$; $(9)\dotstwo3626062322\;\allowbreak 9461756373\;\allowbreak 9376770538\;\allowbreak 24$; $(10)\dotstwo1529745042\;\allowbreak 4929178470\;\allowbreak 2549575070\;\allowbreak 82$; $(0)\dotstwo0283286118\;\allowbreak 9801699716\;\allowbreak 7138810198\;\allowbreak 30$;\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{359}\enspace $(1)\dotstwo3286908077\;\allowbreak 9944289693\;\allowbreak 5933147632\;\allowbreak 3119777158\;\allowbreak 7743732590\;\allowbreak 5292479108\;\allowbreak 6350974930\;\allowbreak 3621169916\;\allowbreak 4345403899\;\allowbreak 7214484679\;\allowbreak 6657381615\;\allowbreak 5988857938\;\allowbreak 7186629526\;\allowbreak 4623955431\;\allowbreak 7548746518\;\allowbreak 1058485821\;\allowbreak 7270194986\;\allowbreak 072423398$ $(0)\dotstwo0278551532\;\allowbreak 0334261838\;\allowbreak 4401114206\;\allowbreak 1281337047\;\allowbreak 3537604456\;\allowbreak 8245125348\;\allowbreak 1894150417\;\allowbreak 8272980501\;\allowbreak 3927576601\;\allowbreak 6713091922\;\allowbreak 0055710306\;\allowbreak 4066852367\;\allowbreak 6880222841\;\allowbreak 2256267409\;\allowbreak 4707520891\;\allowbreak 3649025069\;\allowbreak 6378830083\;\allowbreak 565459610$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{361}\enspace $(0)\dotstwo0277008310\;\allowbreak 2493074792\;\allowbreak 2437673130\;\allowbreak 1939058171\;\allowbreak 7451523545\;\allowbreak 7063711911\;\allowbreak 3573407202\;\allowbreak 2160664819\;\allowbreak 9445983379\;\allowbreak 5013850415\;\allowbreak 5124653739\;\allowbreak 6121883656\;\allowbreak 5096952908\;\allowbreak 5872576177\;\allowbreak 2853185595\;\allowbreak 5678670360\;\allowbreak 1108033240\;\allowbreak 9972299168\;\allowbreak 9750692520\;\allowbreak 7756232686\;\allowbreak 9806094182\;\allowbreak 8254847645\;\allowbreak 4293628808\;\allowbreak 8642659279\;\allowbreak 7783933518\;\allowbreak 0055401662\;\allowbreak 0498614958\;\allowbreak 4487534626\;\allowbreak 0387811634\;\allowbreak 3490304709\;\allowbreak 1412742382\;\allowbreak 2714681440\;\allowbreak 4432132963\;\allowbreak 9889196675\;\allowbreak 90$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{367}\enspace $(0)\dotstwo0272479564\;\allowbreak 0326975476\;\allowbreak 8392370572\;\allowbreak 2070844686\;\allowbreak 6485013623\;\allowbreak 9782016348\;\allowbreak 7738419618\;\allowbreak 5286103542\;\allowbreak 2343324250\;\allowbreak 6811989100\;\allowbreak 8174386920\;\allowbreak 9809264305\;\allowbreak 1771117166\;\allowbreak 2125340599\;\allowbreak 4550408719\;\allowbreak 3460490463\;\allowbreak 2152588555\;\allowbreak 8583106267\;\allowbreak 0299727520\;\allowbreak 4359673024\;\allowbreak 5231607629\;\allowbreak 4277929155\;\allowbreak 3133514986\;\allowbreak 3760217983\;\allowbreak 6512261580\;\allowbreak 3814713896\;\allowbreak 4577656675\;\allowbreak 7493188010\;\allowbreak 8991825613\;\allowbreak 0790190735\;\allowbreak 6948228882\;\allowbreak 8337874659\;\allowbreak 4005449591\;\allowbreak 2806539509\;\allowbreak 5367847411\;\allowbreak 4441416893\;\allowbreak 732970$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{373}\enspace $(1)\dotstwo1983914209\;\allowbreak 1152815013\;\allowbreak 4048257372\;\allowbreak 6541554959\;\allowbreak 7855227882\;\allowbreak 0375335120\;\allowbreak 6434316353\;\allowbreak 8873994638\;\allowbreak 0697050938\;\allowbreak 3378016085\;\allowbreak 7908847184\;\allowbreak 9865951742\;\allowbreak 6273458445\;\allowbreak 0402144772\;\allowbreak 1179624664\;\allowbreak 8793565683\;\allowbreak 6461126005\;\allowbreak 3619302949\;\allowbreak 061662$ $(0)\dotstwo0268096514\;\allowbreak 7453083109\;\allowbreak 9195710455\;\allowbreak 7640750670\;\allowbreak 2412868632\;\allowbreak 7077747989\;\allowbreak 2761394101\;\allowbreak 8766756032\;\allowbreak 1715817694\;\allowbreak 3699731903\;\allowbreak 4852546916\;\allowbreak 8900804289\;\allowbreak 5442359249\;\allowbreak 3297587131\;\allowbreak 3672922252\;\allowbreak 0107238605\;\allowbreak 8981233243\;\allowbreak 9678284182\;\allowbreak 305630$\par\smallskip

\par\endgroup

\SourceLeaf{428}%
\begingroup\raggedright\interlinepenalty=10000 
\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{379}\enspace $(0)\dotstwo0263852242\;\allowbreak 7440633245\;\allowbreak 3825857519\;\allowbreak 7889182058\;\allowbreak 0474934036\;\allowbreak 9393139841\;\allowbreak 6886543535\;\allowbreak 6200527704\;\allowbreak 4854881266\;\allowbreak 4907651715\;\allowbreak 0395778364\;\allowbreak 1160949868\;\allowbreak 0738786279\;\allowbreak 6833773087\;\allowbreak 0712401055\;\allowbreak 4089709762\;\allowbreak 5329815303\;\allowbreak 4300791556\;\allowbreak 7282321899\;\allowbreak 7361477572\;\allowbreak 5593667546\;\allowbreak 1741424802\;\allowbreak 1108179419\;\allowbreak 5250659630\;\allowbreak 6068601583\;\allowbreak 1134564643\;\allowbreak 7794722955\;\allowbreak 1451187335\;\allowbreak 0923482849\;\allowbreak 6042216358\;\allowbreak 8390501319\;\allowbreak 2612137203\;\allowbreak 1662269129\;\allowbreak 2875989445\;\allowbreak 9102902374\;\allowbreak 6701846965\;\allowbreak 6992084432\;\allowbreak 71767810$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{383}\enspace $(0)\dotstwo0261096605\;\allowbreak 7441253263\;\allowbreak 7075718015\;\allowbreak 6657963446\;\allowbreak 4751958224\;\allowbreak 5430809399\;\allowbreak 4778067885\;\allowbreak 1174934725\;\allowbreak 8485639686\;\allowbreak 6840731070\;\allowbreak 4960835509\;\allowbreak 1383812010\;\allowbreak 4438642297\;\allowbreak 6501305483\;\allowbreak 0287206266\;\allowbreak 3185378590\;\allowbreak 0783289817\;\allowbreak 2323759791\;\allowbreak 1227154046\;\allowbreak 9973890339\;\allowbreak 4255874673\;\allowbreak 6292428198\;\allowbreak 4334203655\;\allowbreak 3524804177\;\allowbreak 5456919060\;\allowbreak 0522193211\;\allowbreak 4882506527\;\allowbreak 4151436031\;\allowbreak 3315926892\;\allowbreak 9503916449\;\allowbreak 0861618798\;\allowbreak 9556135770\;\allowbreak 2349869451\;\allowbreak 6971279373\;\allowbreak 3681462140\;\allowbreak 9921671018\;\allowbreak 2767624020\;\allowbreak 8877284595\;\allowbreak 30$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{389}\enspace $(0)\dotstwo0257069408\;\allowbreak 7403598971\;\allowbreak 7223650385\;\allowbreak 6041131105\;\allowbreak 3984575835\;\allowbreak 4755784061\;\allowbreak 6966580976\;\allowbreak 8637532133\;\allowbreak 6760925449\;\allowbreak 8714652956\;\allowbreak 2982005141\;\allowbreak 3881748071\;\allowbreak 9794344473\;\allowbreak 0077120822\;\allowbreak 6221079691\;\allowbreak 5167095115\;\allowbreak 6812339331\;\allowbreak 6195372750\;\allowbreak 6426735218\;\allowbreak 5089974293\;\allowbreak 0591259640\;\allowbreak 1028277634\;\allowbreak 9614395886\;\allowbreak 8894601542\;\allowbreak 4164524421\;\allowbreak 5938303341\;\allowbreak 9023136246\;\allowbreak 7866323907\;\allowbreak 4550128534\;\allowbreak 7043701799\;\allowbreak 4858611825\;\allowbreak 1928020565\;\allowbreak 5526992287\;\allowbreak 9177377892\;\allowbreak 0308483290\;\allowbreak 4884318766\;\allowbreak 0668380462\;\allowbreak 7249357326\;\allowbreak 47814910$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{397}\enspace $(1)\dotstwo3501259445\;\allowbreak 8438287153\;\allowbreak 6523929471\;\allowbreak 0327455919\;\allowbreak 3954659949\;\allowbreak 6221662468\;\allowbreak 5138539042\;\allowbreak 8211586901\;\allowbreak 7632241813\;\allowbreak 602015113$; $(2)\dotstwo5667506297\;\allowbreak 2292191435\;\allowbreak 7682619647\;\allowbreak 3551637279\;\allowbreak 5969773299\;\allowbreak 7481108312\;\allowbreak 3425692695\;\allowbreak 2141057934\;\allowbreak 5088161209\;\allowbreak 068010075$; $(3)\dotstwo3778337531\;\allowbreak 4861460957\;\allowbreak 1788413098\;\allowbreak 2367758186\;\allowbreak 3979848866\;\allowbreak 4987405541\;\allowbreak 5617128463\;\allowbreak 4760705289\;\allowbreak 6725440806\;\allowbreak 045340050$; $(0)\dotstwo0251889168\;\allowbreak 7657430730\;\allowbreak 4785894206\;\allowbreak 5491183879\;\allowbreak 0931989924\;\allowbreak 4332493702\;\allowbreak 7707808564\;\allowbreak 2317380352\;\allowbreak 6448362720\;\allowbreak 303022670$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{401}\enspace $(1)\dotstwo7381546134\;\allowbreak 6633416458\;\allowbreak 8528678304\;\allowbreak 2394014962\;\allowbreak 5935162094\;\allowbreak 7630922693\;\allowbreak 2668329177\;\allowbreak 0573566084\;\allowbreak 7880299251\;\allowbreak 8703241895\;\allowbreak 2618453865\;\allowbreak 3366583541\;\allowbreak 1471321695\;\allowbreak 7605985037\;\allowbreak 4064837905\;\allowbreak 2369077306\;\allowbreak 7331670822\;\allowbreak 9426433915\;\allowbreak 2119700748\;\allowbreak 1296758104$ $(0)\dotstwo0249376558\;\allowbreak 6034912718\;\allowbreak 2044887780\;\allowbreak 5486284289\;\allowbreak 2768079800\;\allowbreak 4987531172\;\allowbreak 0698254364\;\allowbreak 0897755610\;\allowbreak 9725685785\;\allowbreak 5361596009\;\allowbreak 9750623441\;\allowbreak 3965087281\;\allowbreak 7955112219\;\allowbreak 4513715710\;\allowbreak 7231920199\;\allowbreak 5012468827\;\allowbreak 9301745635\;\allowbreak 9102244389\;\allowbreak 0274314214\;\allowbreak 4638403990$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{409}\enspace $(1)\dotstwo2542787286\;\allowbreak 0635696821\;\allowbreak 5158924205\;\allowbreak 3789731051\;\allowbreak 3447432762\;\allowbreak 8361858190\;\allowbreak 7090464547\;\allowbreak 6772616136\;\allowbreak 9193154034\;\allowbreak 2298288508\;\allowbreak 5574572127\;\allowbreak 1393643031\;\allowbreak 7848410757\;\allowbreak 9462102689\;\allowbreak 4865525672\;\allowbreak 3716381418\;\allowbreak 0929095354\;\allowbreak 5232273838\;\allowbreak 6308068459\;\allowbreak 6577017114\;\allowbreak 9144$ $(0)\dotstwo0244498777\;\allowbreak 5061124694\;\allowbreak 3765281173\;\allowbreak 5941320293\;\allowbreak 3985330073\;\allowbreak 3496332518\;\allowbreak 3374083129\;\allowbreak 5843520782\;\allowbreak 3960880195\;\allowbreak 5990220048\;\allowbreak 8997555012\;\allowbreak 2249388753\;\allowbreak 0562347188\;\allowbreak 2640586797\;\allowbreak 0660146699\;\allowbreak 2665036674\;\allowbreak 8166259168\;\allowbreak 7041564792\;\allowbreak 1760391198\;\allowbreak 0440097799\;\allowbreak 5110$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{419}\enspace $(0)\dotstwo0238663484\;\allowbreak 4868735083\;\allowbreak 5322195704\;\allowbreak 0572792362\;\allowbreak 7684964200\;\allowbreak 4773269689\;\allowbreak 7374701670\;\allowbreak 6443914081\;\allowbreak 1455847255\;\allowbreak 3699284009\;\allowbreak 5465393794\;\allowbreak 7494033412\;\allowbreak 8878281622\;\allowbreak 9116945107\;\allowbreak 3985680190\;\allowbreak 9307875894\;\allowbreak 9880668257\;\allowbreak 7565632458\;\allowbreak 2338902147\;\allowbreak 9713603818\;\allowbreak 6157517899\;\allowbreak 7613365155\;\allowbreak 1312649164\;\allowbreak 6778042959\;\allowbreak 4272076372\;\allowbreak 3150357995\;\allowbreak 2267303102\;\allowbreak 6252983293\;\allowbreak 5560859188\;\allowbreak 5441527446\;\allowbreak 3007159904\;\allowbreak 5346062052\;\allowbreak 5059665871\;\allowbreak 1217183770\;\allowbreak 8830548926\;\allowbreak 0143198090\;\allowbreak 6921241050\;\allowbreak 1183317422\;\allowbreak 4343675417\;\allowbreak 6610978520\;\allowbreak 2863961813\;\allowbreak 84248210$\par\smallskip

\par\endgroup

\SourceLeaf{429}%
\begingroup\raggedright\interlinepenalty=10000 
\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{421}\enspace $(1)\dotstwo2826603325\;\allowbreak 4156769596\;\allowbreak 1995249406\;\allowbreak 1757719714\;\allowbreak \mathord{.}9643705463\;\allowbreak 1828978622\;\allowbreak 3277909738\;\allowbreak 7173396674\;\allowbreak 5843230403\;\allowbreak 8004750593\;\allowbreak 8242280285\;\allowbreak 0356294536\;\allowbreak 8171021377\;\allowbreak 6722090261$ $(2)\dotstwo2636579572\;\allowbreak 4465558194\;\allowbreak 7743467933\;\allowbreak 4916864608\;\allowbreak 0760095011\;\allowbreak 8764845605\;\allowbreak 7007125890\;\allowbreak 7363420427\;\allowbreak 5534441805\;\allowbreak 2256532066\;\allowbreak 5083135391\;\allowbreak 9239904988\;\allowbreak 1235154394\;\allowbreak 2992874109$ $(0)\dotstwo0237529691\;\allowbreak 2114014251\;\allowbreak 7814726840\;\allowbreak 8551068883\;\allowbreak 6104513064\;\allowbreak 1330166270\;\allowbreak 7838479809\;\allowbreak 9762470308\;\allowbreak 7885985748\;\allowbreak 2185273159\;\allowbreak 1448931116\;\allowbreak 3895486935\;\allowbreak 8669833729\;\allowbreak 2161520190$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{431}\enspace $(1)\dotstwo4872389791\;\allowbreak 1832946635\;\allowbreak 7308584686\;\allowbreak 7749419953\;\allowbreak 5962877030\;\allowbreak 1624129930\;\allowbreak 3944315545\;\allowbreak 2436194895\;\allowbreak 5916473317\;\allowbreak 8654292343\;\allowbreak 3874709976\;\allowbreak 7981438515\;\allowbreak 0812064965\;\allowbreak 1972197772\;\allowbreak 6218097447\;\allowbreak 7958236658\;\allowbreak 9327146171\;\allowbreak 6937354988\;\allowbreak 3990719257\;\allowbreak 5406032482\;\allowbreak 5986078886\;\allowbreak 31090$ $(0)\dotstwo0232018561\;\allowbreak 4849187935\;\allowbreak 0348027842\;\allowbreak 2273781902\;\allowbreak 5522041763\;\allowbreak 3410672853\;\allowbreak 8283062645\;\allowbreak 0116009280\;\allowbreak 7424593967\;\allowbreak 5174013921\;\allowbreak 1136890951\;\allowbreak 2761020881\;\allowbreak 6705336426\;\allowbreak 9141531322\;\allowbreak 5058004640\;\allowbreak 3712296983\;\allowbreak 7587006960\;\allowbreak 5568445475\;\allowbreak 6380510440\;\allowbreak 8352668213\;\allowbreak 4570765661\;\allowbreak 25290$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{433}\enspace $(0)\dotstwo0230946882\;\allowbreak 2170900692\;\allowbreak 8406466512\;\allowbreak 7020785219\;\allowbreak 3995381062\;\allowbreak 3556581986\;\allowbreak 1431870669\;\allowbreak 7459584295\;\allowbreak 6120092378\;\allowbreak 7528868360\;\allowbreak 2771362586\;\allowbreak 6050808314\;\allowbreak 0877598152\;\allowbreak 4249422632\;\allowbreak 7944572748\;\allowbreak 2678983833\;\allowbreak 7182448036\;\allowbreak 9515011547\;\allowbreak 3441108545\;\allowbreak 0346420323\;\allowbreak 3256351039\;\allowbreak 2609699769\;\allowbreak 0531177829\;\allowbreak 0993071593\;\allowbreak 5334872979\;\allowbreak 2147806004\;\allowbreak 6189376443\;\allowbreak 4180138568\;\allowbreak 1293302540\;\allowbreak 4157043879\;\allowbreak 9076212471\;\allowbreak 1316397228\;\allowbreak 6374133949\;\allowbreak 1916859122\;\allowbreak 4018475750\;\allowbreak 5773672055\;\allowbreak 4272517321\;\allowbreak 0161662817\;\allowbreak 5519630484\;\allowbreak 9884526558\;\allowbreak 8914549653\;\allowbreak 5796766743\;\allowbreak 6489607390\;\allowbreak 30$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{439}\enspace $(1)\dotstwo4920273348\;\allowbreak 5193621867\;\allowbreak 8815489749\;\allowbreak 4305239179\;\allowbreak 9544419134\;\allowbreak 3963553530\;\allowbreak 7517084282\;\allowbreak 4601366742\;\allowbreak 5968109339\;\allowbreak 4077448747\;\allowbreak 1526195899\;\allowbreak 7722095671\;\allowbreak 9817767653\;\allowbreak 7585421412\;\allowbreak 3006833712\;\allowbreak 9840546697\;\allowbreak 0387243735\;\allowbreak 7630979498\;\allowbreak 8610478359\;\allowbreak 9088838268\;\allowbreak 7927107061\;\allowbreak 503416856$ $(0)\dotstwo0227790432\;\allowbreak 8018223234\;\allowbreak 6241457858\;\allowbreak 7699316628\;\allowbreak 7015945330\;\allowbreak 2961275626\;\allowbreak 4236902050\;\allowbreak 1138952164\;\allowbreak 0091116173\;\allowbreak 1207289293\;\allowbreak 8496583143\;\allowbreak 5079726651\;\allowbreak 4806378132\;\allowbreak 1184510250\;\allowbreak 5694760820\;\allowbreak 0455580865\;\allowbreak 6036446469\;\allowbreak 2482915717\;\allowbreak 5398633257\;\allowbreak 4031890660\;\allowbreak 5922551252\;\allowbreak 847380410$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{443}\enspace $(1)\dotstwo4176072234\;\allowbreak 7629796839\;\allowbreak 7291196388\;\allowbreak 2618510158\;\allowbreak 0135440180\;\allowbreak 5869574492\;\allowbreak 0993227990\;\allowbreak 9706546275\;\allowbreak 3950338600\;\allowbreak 4514672686\;\allowbreak 2302483069\;\allowbreak 9774266365\;\allowbreak 6884875846\;\allowbreak 5011286681\;\allowbreak 7155756207\;\allowbreak 6749435665\;\allowbreak 9142212189\;\allowbreak 6162528216\;\allowbreak 7042889390\;\allowbreak 5191873589\;\allowbreak 1647855530\;\allowbreak 4740406320\;\allowbreak 5$ $(0)\dotstwo0225733634\;\allowbreak 3115124153\;\allowbreak 4988713318\;\allowbreak 2844243792\;\allowbreak 3250564334\;\allowbreak 0857787810\;\allowbreak 3837471783\;\allowbreak 2957110609\;\allowbreak 4808126410\;\allowbreak 8352144469\;\allowbreak 5259593679\;\allowbreak 4582392776\;\allowbreak 5237020316\;\allowbreak 0270880361\;\allowbreak 1738148984\;\allowbreak 1986455981\;\allowbreak 9413092550\;\allowbreak 7900677200\;\allowbreak 9029345372\;\allowbreak 4604966139\;\allowbreak 9548532731\;\allowbreak 3769751693\;\allowbreak 0$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{449}\enspace $(1)\dotstwo7572383073\;\allowbreak 4966592427\;\allowbreak 6169265033\;\allowbreak 40$; $(2)\dotstwo7461024498\;\allowbreak 8864142538\;\allowbreak 9755011135\;\allowbreak 85$; $(3)\dotstwo3674832962\;\allowbreak 1380846325\;\allowbreak 1670378619\;\allowbreak 15$; $(4)\dotstwo4944320712\;\allowbreak 6948775055\;\allowbreak 6792873051\;\allowbreak 22$; $(5)\dotstwo8106904231\;\allowbreak 6258351893\;\allowbreak 0957683741\;\allowbreak 64$; $(6)\dotstwo5634743875\;\allowbreak 2783964365\;\allowbreak 2561247216\;\allowbreak 03$; $(7)\dotstwo1581291759\;\allowbreak 4654788418\;\allowbreak 7082405345\;\allowbreak 21$; $(8)\dotstwo3763919821\;\allowbreak 8262806236\;\allowbreak 0801781737\;\allowbreak 19$; $(9)\dotstwo7973273942\;\allowbreak 0935412026\;\allowbreak 7260579064\;\allowbreak 58$; $(10)\dotstwo1091314031\;\allowbreak 1804008908\;\allowbreak 6859688195\;\allowbreak 99$; $(11)\dotstwo7104677060\;\allowbreak 1336302895\;\allowbreak 3229398663\;\allowbreak 69$; $(12)\dotstwo1559020044\;\allowbreak 5434298440\;\allowbreak 9799554565\;\allowbreak 70$; $(13)\dotstwo3006681514\;\allowbreak 4766146993\;\allowbreak 3184855233\;\allowbreak 85$; $(0)\dotstwo0222717149\;\allowbreak 2204899777\;\allowbreak 2828507795\;\allowbreak 10$\par\smallskip

\par\endgroup

\SourceLeaf{430}%
\begingroup\raggedright\interlinepenalty=10000 
\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{457}\enspace $(1)\dotstwo7768052516\;\allowbreak 4113785557\;\allowbreak 9868708971\;\allowbreak 5536105032\;\allowbreak 8227571115\;\allowbreak 9737417943\;\allowbreak 1072210065\;\allowbreak 6455142231\;\allowbreak 9474835886\;\allowbreak 2144420131\;\allowbreak 2910284463\;\allowbreak 8949671772\;\allowbreak 4288840262\;\allowbreak 5820568927\;\allowbreak 7899343544\;\allowbreak 85$ $(2)\dotstwo0765864332\;\allowbreak 6039387308\;\allowbreak 5339168490\;\allowbreak 1531728665\;\allowbreak 2078774617\;\allowbreak 0678336980\;\allowbreak 3063457330\;\allowbreak 4157549234\;\allowbreak 1356673960\;\allowbreak 6126914660\;\allowbreak 8315098468\;\allowbreak 2713347921\;\allowbreak 2253829321\;\allowbreak 6630196936\;\allowbreak 5426695842\;\allowbreak 45$ $(0)\dotstwo0218818380\;\allowbreak 7439824945\;\allowbreak 2954048140\;\allowbreak 0437636761\;\allowbreak 4879649890\;\allowbreak 5908096280\;\allowbreak 0875273522\;\allowbreak 9759299781\;\allowbreak 1816192560\;\allowbreak 1750547045\;\allowbreak 9518599562\;\allowbreak 3632385120\;\allowbreak 3501094091\;\allowbreak 9037199124\;\allowbreak 7264770240\;\allowbreak 70$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{461}\enspace $(0)\dotstwo0216919739\;\allowbreak 6963123644\;\allowbreak 2516268980\;\allowbreak \mathord{.}4772234273\;\allowbreak 3188720173\;\allowbreak 5357917570\;\allowbreak 4989154013\;\allowbreak 0151843817\;\allowbreak 7874186550\;\allowbreak 9761388286\;\allowbreak 3340563991\;\allowbreak 3232104121\;\allowbreak 4750542299\;\allowbreak 3492407809\;\allowbreak 1106290672\;\allowbreak 4511930585\;\allowbreak 6832971800\;\allowbreak 4338394793\;\allowbreak 9262472885\;\allowbreak 0325379609\;\allowbreak 5444685466\;\allowbreak 3774403470\;\allowbreak 7158351409\;\allowbreak 9783080260\;\allowbreak 3036876355\;\allowbreak 7483731019\;\allowbreak 5227765726\;\allowbreak 6811279826\;\allowbreak 4642082429\;\allowbreak 5010845986\;\allowbreak 9848156182\;\allowbreak 2125813449\;\allowbreak 0238611713\;\allowbreak 6659436008\;\allowbreak 6767895878\;\allowbreak 5249457700\;\allowbreak 6507592190\;\allowbreak 8893709327\;\allowbreak 5488069414\;\allowbreak 3167028199\;\allowbreak 5661605206\;\allowbreak 0737527114\;\allowbreak 9674620390\;\allowbreak 4555314533\;\allowbreak 6225596529\;\allowbreak 2841648590$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{463}\enspace $(1)\dotstwo7580993520\;\allowbreak 5183585313\;\allowbreak 1749460043\;\allowbreak 1965442764\;\allowbreak 5788336933\;\allowbreak 0453563714\;\allowbreak 9028077753\;\allowbreak 7796976241\;\allowbreak 9006479481\;\allowbreak 6414686825\;\allowbreak 0539956803\;\allowbreak 4557235421\;\allowbreak 1663066954\;\allowbreak 6436285097\;\allowbreak 1922246220\;\allowbreak 3023$ $(2)\dotstwo9092872570\;\allowbreak 1943844492\;\allowbreak 4406047516\;\allowbreak 1987041036\;\allowbreak 7170626349\;\allowbreak 8920086393\;\allowbreak 0885529157\;\allowbreak 6673866090\;\allowbreak 7127429805\;\allowbreak 6155507559\;\allowbreak 3952483801\;\allowbreak 2958963282\;\allowbreak 9373650107\;\allowbreak 9913606911\;\allowbreak 4470842332\;\allowbreak 6133$ $(0)\dotstwo0215982721\;\allowbreak 3822894168\;\allowbreak 4665226781\;\allowbreak 8574514038\;\allowbreak 8768898488\;\allowbreak 1209503239\;\allowbreak 7408207343\;\allowbreak 4125269978\;\allowbreak 4017278617\;\allowbreak 7105831533\;\allowbreak 4773218142\;\allowbreak 5485961123\;\allowbreak 1101511879\;\allowbreak 0496760259\;\allowbreak 1792656587\;\allowbreak 4730$\par\smallskip

\par\begingroup\small\setlength{\arraycolsep}{1.4pt}
\[\left[\begin{array}{l*{18}{r}}
\text{Divisor . . . . . . } & 3 & 9 & 11 & 13 & 27 & 31 & 37 & 41 & 43 & 53 & 67 & 71 & 73 & 79 & 81 & 83 & 89 & 101\\
\text{Primitive root . .} & 2 & 2 & 2 & 6 & 2 & 17 & 5 & 6 & 28 & 26 & 12 & 62 & 5 & 29 & 11 & 50 & 30 & 2
\end{array}\right.\]
\endgroup

\par\begingroup\small\setlength{\arraycolsep}{1.4pt}
\[\begin{array}{l*{15}{r}}
\text{Divisor . . . . . } & 103 & 107 & 121 & 127 & 137 & 139 & 151 & 157 & 163 & 169 & 173 & 191 & 197 & 199 & 211\\
\text{Primitive root . .} & 6 & 63 & 35 & 106 & 12 & 92 & 114 & 18 & 70 & 137 & 82 & 157 & 73 & 127 & 7
\end{array}\]
\endgroup

\par\begingroup\small\setlength{\arraycolsep}{1.4pt}
\[\begin{array}{l*{15}{r}}
\text{Divisor . . . . . } & 227 & 239 & 241 & 243 & 251 & 271 & 277 & 281 & 283 & 293 & 307 & 311 & 317 & 331 & 347\\
\text{Primitive root . .} & 163 & 35 & 14 & 65 & 111 & 6 & 80 & 54 & 259 & 89 & 138 & 258 & 71 & 37 & 125
\end{array}\]
\endgroup

\par\begingroup\small\setlength{\arraycolsep}{1.4pt}
\[\left.\begin{array}{l*{14}{r}}
\text{Divisor . . . . . } & 349 & 353 & 359 & 373 & 397 & 401 & 409 & 421 & 431 & 439 & 443 & 449 & 457 & 463\\
\text{Primitive root . .} & 220 & 28 & 299 & 82 & 133 & 190 & 174 & 54 & 21 & 285 & 240 & 34 & 264 & 174
\end{array}\right]\]
\endgroup

\par\endgroup

\SourceLeaf{431}%
\begingroup\raggedright\interlinepenalty=10000 
\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{467}\enspace $2141327623\;\allowbreak 1263383297\;\allowbreak 6445396145\;\allowbreak 6102783725\;\allowbreak 9100642398\;\allowbreak 2869379014\;\allowbreak 9892933618\;\allowbreak 8436830835\;\allowbreak 1177730192\;\allowbreak 7194860813\;\allowbreak 7044967880\;\allowbreak 0856531049\;\allowbreak 2505353319\;\allowbreak 0578158458\;\allowbreak 2441113490\;\allowbreak 3640256959\;\allowbreak 3147751605\;\allowbreak 9957173447\;\allowbreak 5374732334\;\allowbreak 0471092077\;\allowbreak 0877944325\;\allowbreak 4817987152\;\allowbreak 0342612419\;\allowbreak 700\underline{2141327}\quad\mathinner{.\,.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{479}\enspace $2087682672\;\allowbreak 2338204592\;\allowbreak 9018789144\;\allowbreak 0501043841\;\allowbreak 3361169102\;\allowbreak 2964509394\;\allowbreak 5720250521\;\allowbreak 9206680584\;\allowbreak 5511482254\;\allowbreak 6972860125\;\allowbreak 2609603340\;\allowbreak 2922755741\;\allowbreak 1273486430\;\allowbreak 0626304801\;\allowbreak 6701461377\;\allowbreak 8705636743\;\allowbreak 2150313152\;\allowbreak 4008350730\;\allowbreak 6889352818\;\allowbreak 3716075156\;\allowbreak 5762004175\;\allowbreak 3653444676\;\allowbreak 4091858037\;\allowbreak 578288100\underline{2}\quad\mathinner{.\,.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{487}\enspace $2053388090\;\allowbreak 3490759753\;\allowbreak 5934291581\;\allowbreak 1088295687\;\allowbreak 8850102669\;\allowbreak 4045174537\;\allowbreak 9876796714\;\allowbreak 5790554414\;\allowbreak 7843942505\;\allowbreak 1334702258\;\allowbreak 7268993839\;\allowbreak 8357289527\;\allowbreak 7207392197\;\allowbreak 1252566735\;\allowbreak 1129363449\;\allowbreak 6919917864\;\allowbreak 4763860369\;\allowbreak 6098562628\;\allowbreak 3367556468\;\allowbreak 1724845995\;\allowbreak 8932238193\;\allowbreak 0184804928\;\allowbreak 1314163377\;\allowbreak 8234086242\;\allowbreak 2997946611\;\allowbreak 9096509240\;\allowbreak 2464065708\;\allowbreak 4188911704\;\allowbreak 3121149897\;\allowbreak 3305954825\;\allowbreak 4620123203\;\allowbreak 2854209445\;\allowbreak 5852156057\;\allowbreak 4948665297\;\allowbreak 7412731006\;\allowbreak 1601642710\;\allowbreak 4722792607\;\allowbreak 8028747433\;\allowbreak 2648870636\;\allowbreak 5503080082\;\allowbreak 1355236139\;\allowbreak 6303901437\;\allowbreak 3716632443\;\allowbreak 5318275154\;\allowbreak 0041067761\;\allowbreak 8069815195\;\allowbreak 0718685831\;\allowbreak 6221765913\;\allowbreak 757700\underline{2053}\quad\mathinner{.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{491}\enspace $2036659877\;\allowbreak 8004073319\;\allowbreak 7556008146\;\allowbreak 6395112016\;\allowbreak 2932790224\;\allowbreak 0325865580\;\allowbreak 4480651731\;\allowbreak 1608961303\;\allowbreak 4623217922\;\allowbreak 6069246435\;\allowbreak 8452138492\;\allowbreak 8716904276\;\allowbreak 9857433808\;\allowbreak 5539714867\;\allowbreak 6171079429\;\allowbreak 7352342158\;\allowbreak 8594704684\;\allowbreak 3177189409\;\allowbreak 3686354378\;\allowbreak 8187372708\;\allowbreak 7576374745\;\allowbreak 4175152749\;\allowbreak 4908350305\;\allowbreak 4989816700\;\allowbreak 6109979633\;\allowbreak 4012219959\;\allowbreak 2668024439\;\allowbreak 9185336048\;\allowbreak 8798370672\;\allowbreak 0977596741\;\allowbreak 3441955193\;\allowbreak 4826883910\;\allowbreak 3869653767\;\allowbreak 8207739307\;\allowbreak 5356415478\;\allowbreak 6150712830\;\allowbreak 9572301425\;\allowbreak 6619144602\;\allowbreak 8513238289\;\allowbreak 2057026476\;\allowbreak 5784114052\;\allowbreak 9531568228\;\allowbreak 1059063136\;\allowbreak 4562118126\;\allowbreak 2729124236\;\allowbreak 2525458248\;\allowbreak 4725050916\;\allowbreak 4969450101\;\allowbreak 8329938900\quad\mathinner{.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{499}\enspace $2004008016\;\allowbreak 0320641282\;\allowbreak 5651302605\;\allowbreak 2104208416\;\allowbreak 8336673346\;\allowbreak 6933867735\;\allowbreak 4709418837\;\allowbreak 6753507014\;\allowbreak 0280561122\;\allowbreak 2444889779\;\allowbreak 5591182364\;\allowbreak 7294589178\;\allowbreak 3567134268\;\allowbreak 5370741482\;\allowbreak 9659318637\;\allowbreak 2745490981\;\allowbreak 9639278557\;\allowbreak 1142284569\;\allowbreak 1382765531\;\allowbreak 0621242484\;\allowbreak 9699398797\;\allowbreak 5951903807\;\allowbreak 6152304609\;\allowbreak 2184368737\;\allowbreak 4749498997\;\allowbreak 9959919839\;\allowbreak 6793587174\;\allowbreak 3486973947\;\allowbreak 8957915831\;\allowbreak 6633266533\;\allowbreak 0661322645\;\allowbreak 2905811623\;\allowbreak 2464929859\;\allowbreak 7194388777\;\allowbreak 5551102204\;\allowbreak 4088176352\;\allowbreak 7054108216\;\allowbreak 4328657314\;\allowbreak 6292585170\;\allowbreak 3406813627\;\allowbreak 2545090180\;\allowbreak 3607214428\;\allowbreak 8577154308\;\allowbreak 6172344689\;\allowbreak 3787575150\;\allowbreak 3006012024\;\allowbreak 0480961923\;\allowbreak 8476953907\;\allowbreak 8156312625\;\allowbreak 2505010020\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{503}\enspace $1988071570\;\allowbreak 5765407554\;\allowbreak 6719681908\;\allowbreak 5487077534\;\allowbreak 7912524850\;\allowbreak 8946322067\;\allowbreak 5944333996\;\allowbreak 0238568588\;\allowbreak 4691848906\;\allowbreak 5606361829\;\allowbreak 0258449304\;\allowbreak 1749502982\;\allowbreak 1073558648\;\allowbreak 1113320079\;\allowbreak 5228628230\;\allowbreak 6163021868\;\allowbreak 7872763419\;\allowbreak 4831013916\;\allowbreak 5009940357\;\allowbreak 8528827037\;\allowbreak 7733598409\;\allowbreak 5427435387\;\allowbreak 6739562624\;\allowbreak 2544731610\;\allowbreak 3379721669\;\allowbreak 9801192842\;\allowbreak 9423459244\;\allowbreak 5328031809\;\allowbreak 1451292246\;\allowbreak 5208747514\;\allowbreak 9105367793\;\allowbreak 2405566600\;\allowbreak 3976143141\;\allowbreak 1530815109\;\allowbreak 3439363817\;\allowbreak 0974155069\;\allowbreak 5825049701\;\allowbreak 7892644135\;\allowbreak 1888667992\;\allowbreak 0477137176\;\allowbreak 9383697813\;\allowbreak 1212723658\;\allowbreak 0516898608\;\allowbreak 3499005964\;\allowbreak 2147117296\;\allowbreak 2226640159\;\allowbreak 0457256461\;\allowbreak 2326043737\;\allowbreak 5745526838\;\allowbreak 9662027833\;\allowbreak 00\underline{19880715}\quad\mathinner{.\,.\,.\,.\,.}$\par\smallskip

\par\endgroup

\SourceLeaf{432}%
\begingroup\raggedright\interlinepenalty=10000 
\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{509}\enspace $1964636542\;\allowbreak 2396856581\;\allowbreak 5324165029\;\allowbreak 4695481335\;\allowbreak 9528487229\;\allowbreak 8624754420\;\allowbreak 4322200392\;\allowbreak 9273084479\;\allowbreak 3713163064\;\allowbreak 8330058939\;\allowbreak 0962671905\;\allowbreak 6974459724\;\allowbreak 9508840864\;\allowbreak 4400785854\;\allowbreak 6168958742\;\allowbreak 6326129666\;\allowbreak 0117878192\;\allowbreak 5343811394\;\allowbreak 8919449901\;\allowbreak 7681728880\;\allowbreak 1571709233\;\allowbreak 7917485265\;\allowbreak 2259332023\;\allowbreak 5756385068\;\allowbreak 7622789783\;\allowbreak 8899803536\;\allowbreak 3457760314\;\allowbreak 3418467583\;\allowbreak 4970530451\;\allowbreak 8664047151\;\allowbreak 2770137524\;\allowbreak 5579567779\;\allowbreak 9607072691\;\allowbreak 5520628683\;\allowbreak 6935166994\;\allowbreak 1060903732\;\allowbreak 8094302554\;\allowbreak 0275049115\;\allowbreak 9135559921\;\allowbreak 4145383104\;\allowbreak 1257367387\;\allowbreak 0333988212\;\allowbreak 1807465618\;\allowbreak 8605108055\;\allowbreak 0098231827\;\allowbreak 1119842829\;\allowbreak 0766208251\;\allowbreak 4734774066\;\allowbreak 7976424361\;\allowbreak 4931237721\;\allowbreak 02161100\underline{19}\quad\mathinner{.\,.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{521}\enspace $1919385796\;\allowbreak 5451055662\;\allowbreak 1880998080\;\allowbreak 6142034548\;\allowbreak 9443378119\;\allowbreak 00\underline{19}19\underline{3857}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{523}\enspace $1912045889\;\allowbreak 1013384321\;\allowbreak 2237093690\;\allowbreak 2485659655\;\allowbreak 8317399617\;\allowbreak 5908221797\;\allowbreak 3231357552\;\allowbreak 5812619502\;\allowbreak 8680688336\;\allowbreak 5200764818\;\allowbreak 3556405353\;\allowbreak 7284894837\;\allowbreak 4760994263\;\allowbreak 8623326959\;\allowbreak 8470363288\;\allowbreak 7189292543\;\allowbreak 0210325047\;\allowbreak 8011472275\;\allowbreak 3346080305\;\allowbreak 9273422562\;\allowbreak 1414913957\;\allowbreak 9349904397\;\allowbreak 7055449330\;\allowbreak 7839388145\;\allowbreak 3154875717\;\allowbreak 0172084130\;\allowbreak 0\underline{191204588}\quad\mathinner{.\,.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{529}\enspace $1890359168\;\allowbreak 2419659735\;\allowbreak 3497164461\;\allowbreak 2476370510\;\allowbreak 3969754253\;\allowbreak 3081285444\;\allowbreak 2344045368\;\allowbreak 6200378071\;\allowbreak 8336483931\;\allowbreak 9470699432\;\allowbreak 8922495274\;\allowbreak 1020793950\;\allowbreak 8506616257\;\allowbreak 0888468809\;\allowbreak 0737240075\;\allowbreak 6143667296\;\allowbreak 7863894139\;\allowbreak 8865784499\;\allowbreak 0548204158\;\allowbreak 7901701323\;\allowbreak 2514177693\;\allowbreak 7618147448\;\allowbreak 0151228733\;\allowbreak 4593572778\;\allowbreak 8279773156\;\allowbreak 8998109640\;\allowbreak 8317580340\;\allowbreak 2646502835\;\allowbreak 5387523629\;\allowbreak 4896030245\;\allowbreak 7466918714\;\allowbreak 5557655954\;\allowbreak 6313799621\;\allowbreak 9281663516\;\allowbreak 0680529300\;\allowbreak 5671077504\;\allowbreak 7258979206\;\allowbreak 0491493383\;\allowbreak 7429111531\;\allowbreak 1909262759\;\allowbreak 9243856332\;\allowbreak 7032136105\;\allowbreak 8601134215\;\allowbreak 5009451795\;\allowbreak 8412098298\;\allowbreak 6767485822\;\allowbreak 3062381852\;\allowbreak 5519848771\;\allowbreak 2665406427\;\allowbreak 2211720226\;\allowbreak 843100\underline{1890}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{541}\enspace $1848428835\;\allowbreak 4898336414\;\allowbreak 0480591497\;\allowbreak 2273567467\;\allowbreak 6524953789\;\allowbreak 2791127541\;\allowbreak 5896487985\;\allowbreak 2125693160\;\allowbreak 8133086876\;\allowbreak 1552680221\;\allowbreak 8114602587\;\allowbreak 8003696857\;\allowbreak 6709796672\;\allowbreak 8280961182\;\allowbreak 9944547134\;\allowbreak 9353049907\;\allowbreak 5785582255\;\allowbreak 0831792975\;\allowbreak 9704251386\;\allowbreak 3216266173\;\allowbreak 7523105360\;\allowbreak 4436229205\;\allowbreak 1756007393\;\allowbreak 7153419593\;\allowbreak 3456561922\;\allowbreak 3659889094\;\allowbreak 2698706099\;\allowbreak 8151571164\;\allowbreak 5101663385\;\allowbreak 9519408502\;\allowbreak 7726432532\;\allowbreak 3475046210\;\allowbreak 7208872458\;\allowbreak 4103512014\;\allowbreak 7874306839\;\allowbreak 1866913123\;\allowbreak 8447319778\;\allowbreak 1885397412\;\allowbreak 1996303142\;\allowbreak 3290203327\;\allowbreak 1719038817\;\allowbreak 0055452865\;\allowbreak 0646950092\;\allowbreak 4214417744\;\allowbreak 9168207024\;\allowbreak 0295748613\;\allowbreak 6783733826\;\allowbreak 2476894639\;\allowbreak 5563770794\;\allowbreak 8243992606\;\allowbreak 2846580406\;\allowbreak 6543438077\;\allowbreak 6340110905\;\allowbreak 7301293900\;\allowbreak \underline{1}848428835\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{547}\enspace $1828153564\;\allowbreak 8994515539\;\allowbreak 3053016453\;\allowbreak 3820840950\;\allowbreak 6398537477\;\allowbreak 1480804387\;\allowbreak 5685557586\;\allowbreak 8372943327\;\allowbreak 2394881170\;\allowbreak 0\underline{1}828153\underline{56}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{557}\enspace $1795332136\;\allowbreak 4452423698\;\allowbreak 3842010771\;\allowbreak 9928186714\;\allowbreak 5421903052\;\allowbreak 0646319569\;\allowbreak 1202872531\;\allowbreak 4183123877\;\allowbreak 9174147217\;\allowbreak 2351885098\;\allowbreak 7432675044\;\allowbreak 8833034111\;\allowbreak 3105924596\;\allowbreak 0502692998\;\allowbreak 2046678635\;\allowbreak 5475763016\;\allowbreak 1579892280\;\allowbreak 0718132854\;\allowbreak 5780969479\;\allowbreak 3536804308\;\allowbreak 7971274685\;\allowbreak 8168761220\;\allowbreak 8258527827\;\allowbreak 6481149012\;\allowbreak 5673249551\;\allowbreak 1669658886\;\allowbreak 8940754039\;\allowbreak 49730700\underline{17}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{563}\enspace $1776198934\;\allowbreak 2806394316\;\allowbreak 1634103019\;\allowbreak 5381882770\;\allowbreak 8703374777\;\allowbreak 9751332149\;\allowbreak 2007104795\;\allowbreak 7371225577\;\allowbreak 2646536412\;\allowbreak 0781527531\;\allowbreak 0834813499\;\allowbreak 1119005328\;\allowbreak 5968028419\;\allowbreak 1829484902\;\allowbreak 3090586145\;\allowbreak 6483126110\;\allowbreak 1243339253\;\allowbreak 9964476021\;\allowbreak 3143872113\;\allowbreak 6767317939\;\allowbreak 6092362344\;\allowbreak 5825932504\;\allowbreak 4404973357\;\allowbreak 0159857904\;\allowbreak 0852575488\;\allowbreak 4547069271\;\allowbreak 7584369449\;\allowbreak 3783303730\;\allowbreak 0\underline{1}7761989\underline{3}\quad\mathinner{.\,.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{569}\enspace $1757469244\;\allowbreak 2882249560\;\allowbreak 6326889279\;\allowbreak 4376098418\;\allowbreak 2776801405\;\allowbreak 9753954305\;\allowbreak 7996485061\;\allowbreak 5114235500\;\allowbreak 8787346221\;\allowbreak 4411247803\;\allowbreak 1634446397\;\allowbreak 1880492091\;\allowbreak 3884007029\;\allowbreak 8769771528\;\allowbreak 9982425307\;\allowbreak 5571177504\;\allowbreak 3936731107\;\allowbreak 2056239015\;\allowbreak 8172231985\;\allowbreak 9402460456\;\allowbreak 9420035149\;\allowbreak 3848857644\;\allowbreak 9912126537\;\allowbreak 7855887521\;\allowbreak 9683655536\;\allowbreak 0281195079\;\allowbreak 0861159929\;\allowbreak 7012302284\;\allowbreak 7100\underline{175746}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\endgroup

\SourceLeaf{433}%
\begingroup\raggedright\interlinepenalty=10000 
\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{571}\enspace $1751313485\;\allowbreak 1138353765\;\allowbreak 3239929947\;\allowbreak 4605954465\;\allowbreak 8493870402\;\allowbreak 8021015761\;\allowbreak 8213660245\;\allowbreak 1838879159\;\allowbreak 3695271453\;\allowbreak 5901926444\;\allowbreak 8336252189\;\allowbreak 1418563922\;\allowbreak 9422066549\;\allowbreak 9124343257\;\allowbreak 4430823117\;\allowbreak 3380035026\;\allowbreak 2697022767\;\allowbreak 0753064798\;\allowbreak 5989492119\;\allowbreak 0893169877\;\allowbreak 4080560420\;\allowbreak 3152364273\;\allowbreak 2049036777\;\allowbreak 5831873905\;\allowbreak 4290718038\;\allowbreak 5288966725\;\allowbreak 0437828371\;\allowbreak 2784588441\;\allowbreak 3309982486\;\allowbreak 8651488616\;\allowbreak 4623467600\;\allowbreak 7005253940\;\allowbreak 4553415061\;\allowbreak 2959719789\;\allowbreak 8423817863\;\allowbreak 3975481611\;\allowbreak 2084063047\;\allowbreak 2854640980\;\allowbreak 7355516637\;\allowbreak 4781085814\;\allowbreak 3607705779\;\allowbreak 3345008756\;\allowbreak 5674255691\;\allowbreak 7688266199\;\allowbreak 6497373029\;\allowbreak 7723292469\;\allowbreak 3520140105\;\allowbreak 0788091068\;\allowbreak 3012259194\;\allowbreak 3957968476\;\allowbreak 3572679509\;\allowbreak 6322241681\;\allowbreak 2609457092\;\allowbreak 8196147110\;\allowbreak 3327495621\;\allowbreak 7162872154\;\allowbreak 1155866900\;\allowbreak \underline{1}751313485\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{577}\enspace $1733102253\;\allowbreak 0329289428\;\allowbreak 0762564991\;\allowbreak 3344887348\;\allowbreak 3535528596\;\allowbreak 1871750433\;\allowbreak 2755632582\;\allowbreak 3223570190\;\allowbreak 6412478336\;\allowbreak 2218370883\;\allowbreak 8821490467\;\allowbreak 9376083188\;\allowbreak 9081455805\;\allowbreak 8925476603\;\allowbreak 1195840554\;\allowbreak 5927209705\;\allowbreak 3726169844\;\allowbreak 0207972270\;\allowbreak 3639514731\;\allowbreak 3691507798\;\allowbreak 9601386481\;\allowbreak 8024263431\;\allowbreak 5424610051\;\allowbreak 9930675909\;\allowbreak 8786828422\;\allowbreak 8769497400\;\allowbreak 3466204506\;\allowbreak 0658578856\;\allowbreak 1525129982\;\allowbreak 6689774696\;\allowbreak 7071057192\;\allowbreak 3743500866\;\allowbreak 5511265164\;\allowbreak 6447140381\;\allowbreak 2824956672\;\allowbreak 4436741767\;\allowbreak 7642980935\;\allowbreak 8752166377\;\allowbreak 8162911611\;\allowbreak 7850953206\;\allowbreak 2391681109\;\allowbreak 1854419410\;\allowbreak 7452339688\;\allowbreak 0415944540\;\allowbreak 7279029462\;\allowbreak 7383015597\;\allowbreak 9202772963\;\allowbreak 6048526863\;\allowbreak 0849220103\;\allowbreak 9861351819\;\allowbreak 7573656845\;\allowbreak 7538994800\;\allowbreak 6932409012\;\allowbreak 1317157712\;\allowbreak 3050259965\;\allowbreak 3379549393\;\allowbreak 4142114384\;\allowbreak 748700\underline{1}733\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{587}\enspace $1703577512\;\allowbreak 7768313458\;\allowbreak 2623509369\;\allowbreak 1763202725\;\allowbreak 7240204429\;\allowbreak 3015332197\;\allowbreak 6149914821\;\allowbreak 1243611584\;\allowbreak 3270868824\;\allowbreak 5315161839\;\allowbreak 8637137989\;\allowbreak 7785349233\;\allowbreak 3901192504\;\allowbreak 2589437819\;\allowbreak 4207836456\;\allowbreak 5587734241\;\allowbreak 9080068143\;\allowbreak 1005110732\;\allowbreak 5383304940\;\allowbreak 3747870528\;\allowbreak 1090289608\;\allowbreak 1771720613\;\allowbreak 2879045996\;\allowbreak 5928449744\;\allowbreak 4633730834\;\allowbreak 7529812606\;\allowbreak 4735945485\;\allowbreak 5195911413\;\allowbreak 9693356047\;\allowbreak 7001703577\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{593}\enspace $1686340640\;\allowbreak 8094435075\;\allowbreak 8853288364\;\allowbreak 2495784148\;\allowbreak 3979763912\;\allowbreak 3102866779\;\allowbreak 0893760539\;\allowbreak 6290050590\;\allowbreak 2192242833\;\allowbreak 0522765598\;\allowbreak 6509274873\;\allowbreak 5244519392\;\allowbreak 9173693086\;\allowbreak 0033726812\;\allowbreak 8161888701\;\allowbreak 5177065767\;\allowbreak 2849915682\;\allowbreak 9679595278\;\allowbreak 2462057335\;\allowbreak 5817875210\;\allowbreak 7925801011\;\allowbreak 8043844856\;\allowbreak 6610455311\;\allowbreak 9730185497\;\allowbreak 4704890387\;\allowbreak 8583473861\;\allowbreak 7200674536\;\allowbreak 2563237774\;\allowbreak 0303541315\;\allowbreak 3456998313\;\allowbreak 6593591905\;\allowbreak 5649241146\;\allowbreak 7116357504\;\allowbreak 2158516020\;\allowbreak 2360876897\;\allowbreak 1332209106\;\allowbreak 2394603709\;\allowbreak 9494097807\;\allowbreak 7571669477\;\allowbreak 2344013490\;\allowbreak 7251264755\;\allowbreak 4806070826\;\allowbreak 3069139966\;\allowbreak 2731871838\;\allowbreak 1112984822\;\allowbreak 9342327150\;\allowbreak 0843170320\;\allowbreak 4047217537\;\allowbreak 9426644182\;\allowbreak 1247892074\;\allowbreak 1989881956\;\allowbreak 1551433389\;\allowbreak 5446880269\;\allowbreak 8145025295\;\allowbreak 1096121416\;\allowbreak 5261382799\;\allowbreak 3254637436\;\allowbreak 7622259696\;\allowbreak 4586846543\;\allowbreak 001686340\underline{6}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{599}\enspace $1669449081\;\allowbreak 8030050083\;\allowbreak 4724540901\;\allowbreak 5025041736\;\allowbreak 2270450751\;\allowbreak 2520868113\;\allowbreak 5225375626\;\allowbreak 0434056761\;\allowbreak 2687813021\;\allowbreak 7028380634\;\allowbreak 3906510851\;\allowbreak 4190317195\;\allowbreak 3255425709\;\allowbreak 5158597662\;\allowbreak 7712854757\;\allowbreak 9298831385\;\allowbreak 6427378964\;\allowbreak 9415692821\;\allowbreak 3689482470\;\allowbreak 7846410684\;\allowbreak 4741235392\;\allowbreak 3205342237\;\allowbreak 0617696160\;\allowbreak 2671118530\;\allowbreak 8848080133\;\allowbreak 5559265442\;\allowbreak 4040066777\;\allowbreak 9632721202\;\allowbreak 0033388981\;\allowbreak 636060100\underline{1}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{601}\enspace $1663893510\;\allowbreak 8153078202\;\allowbreak 9950083194\;\allowbreak 6755407653\;\allowbreak 9101497504\;\allowbreak 1597337770\;\allowbreak 3826955074\;\allowbreak 8752079866\;\allowbreak 8885191347\;\allowbreak 7537437603\;\allowbreak 9933444259\;\allowbreak 5673876871\;\allowbreak 8801996672\;\allowbreak 2129783693\;\allowbreak 8435940099\;\allowbreak 8336106489\;\allowbreak 1846921797\;\allowbreak 0049916805\;\allowbreak 3244592346\;\allowbreak 0898502495\;\allowbreak 8402662229\;\allowbreak 6173044925\;\allowbreak 1247920133\;\allowbreak 1114808652\;\allowbreak 2462562396\;\allowbreak 0066555740\;\allowbreak 4326123128\;\allowbreak 1198003327\;\allowbreak 7870216306\;\allowbreak 1564059900\;\allowbreak \underline{1}\underline{6}63893510\quad\mathinner{.\,.\,.}$\par\smallskip

\par\endgroup

\begingroup\raggedright\interlinepenalty=10000 
\par\noindent\SourceLeaf{434}\hangindent=3em\hangafter=1\makebox[2.4em][r]{607}\enspace $1647446457\;\allowbreak 9901153212\;\allowbreak 5205930807\;\allowbreak 2487644151\;\allowbreak 5650741350\;\allowbreak 9060955518\;\allowbreak 9456342668\;\allowbreak 8632619439\;\allowbreak 8682042833\;\allowbreak 6079077429\;\allowbreak 9835255354\;\allowbreak 2009884678\;\allowbreak 7479406919\;\allowbreak 2751235584\;\allowbreak 8434925864\;\allowbreak 9093904448\;\allowbreak 1054365733\;\allowbreak 1136738056\;\allowbreak 0131795716\;\allowbreak 6392092257\;\allowbreak 00\underline{1}6474464\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{613}\enspace $1631321370\;\allowbreak 3099510603\;\allowbreak 5889070146\;\allowbreak 8189233278\;\allowbreak 9559543230\;\allowbreak 0\underline{16313}21\underline{37}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{617}\enspace $1620745542\;\allowbreak 9497568881\;\allowbreak 6855753646\;\allowbreak 6774716369\;\allowbreak 5299837925\;\allowbreak 4457050243\;\allowbreak 1118314424\;\allowbreak 6353322528\;\allowbreak 36304700\underline{16}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{619}\enspace $1615508885\;\allowbreak 2988691437\;\allowbreak 8029079159\;\allowbreak 9353796445\;\allowbreak 8804523424\;\allowbreak 8788368336\;\allowbreak 0258481421\;\allowbreak 6478190630\;\allowbreak 0484652665\;\allowbreak 5896607431\;\allowbreak 3408723747\;\allowbreak 9806138933\;\allowbreak 7641357027\;\allowbreak 4636510500\;\allowbreak 8077544426\;\allowbreak 4943457189\;\allowbreak 0145395799\;\allowbreak 6768982229\;\allowbreak 4022617124\;\allowbreak 3941841680\;\allowbreak 1292407108\;\allowbreak 2390953150\;\allowbreak 2423263327\;\allowbreak 9483037156\;\allowbreak 7043618739\;\allowbreak 9030694668\;\allowbreak 8206785137\;\allowbreak 3182552504\;\allowbreak 0387722132\;\allowbreak 4717235945\;\allowbreak 0726978998\;\allowbreak 3844911147\;\allowbreak 0113085621\;\allowbreak 9709208400\;\allowbreak 6462035541\;\allowbreak 1954765751\;\allowbreak 2116316639\;\allowbreak 7415185783\;\allowbreak 5218093699\;\allowbreak 5153473344\;\allowbreak 1033925686\;\allowbreak 5912762520\;\allowbreak 1938610662\;\allowbreak 3586429725\;\allowbreak 3634894991\;\allowbreak 9224555735\;\allowbreak 0565428109\;\allowbreak 8546042003\;\allowbreak 2310177705\;\allowbreak 9773828756\;\allowbreak 0581583198\;\allowbreak 7075928917\;\allowbreak 6090468497\;\allowbreak 5767366720\;\allowbreak 5169628432\;\allowbreak 9563812600\;\allowbreak 9693053311\;\allowbreak 7932148626\;\allowbreak 8174474959\;\allowbreak 6122778675\;\allowbreak 2827140549\;\allowbreak 27302100\underline{16}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{631}\enspace $1584786053\;\allowbreak 8827258320\;\allowbreak 1267828843\;\allowbreak 1061806656\;\allowbreak 1014263074\;\allowbreak 4849445324\;\allowbreak 8811410459\;\allowbreak 5879556259\;\allowbreak 9049128367\;\allowbreak 6703645007\;\allowbreak 9239302694\;\allowbreak 1362916006\;\allowbreak 3391442155\;\allowbreak 3090332805\;\allowbreak 0713153724\;\allowbreak 2472266244\;\allowbreak 0570522979\;\allowbreak 3977812995\;\allowbreak 2456418383\;\allowbreak 5182250396\;\allowbreak 1965134706\;\allowbreak 8145800316\;\allowbreak 9572107765\;\allowbreak 4516640253\;\allowbreak 5657686212\;\allowbreak 3613312202\;\allowbreak 8526148969\;\allowbreak 8890649762\;\allowbreak 2820919175\;\allowbreak 9112519809\;\allowbreak 8256735340\;\allowbreak 72900\underline{15847}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{641}\enspace $1560062402\;\allowbreak 4960998439\;\allowbreak 9375975039\;\allowbreak 001560\underline{0624}\quad\mathinner{.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{643}\enspace $1555209953\;\allowbreak 3437013996\;\allowbreak 8895800933\;\allowbreak 1259720062\;\allowbreak 2083981337\;\allowbreak 4805598755\;\allowbreak 8320373250\;\allowbreak 3888024883\;\allowbreak 3592534992\;\allowbreak 2239502332\;\allowbreak 814930015\underline{5}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{647}\enspace $1545595054\;\allowbreak 0958268933\;\allowbreak 5394126738\;\allowbreak 7944358578\;\allowbreak 0525502318\;\allowbreak 3925811437\;\allowbreak 4034003091\;\allowbreak 1901081916\;\allowbreak 5378670788\;\allowbreak 2534775888\;\allowbreak 7171561051\;\allowbreak 0046367851\;\allowbreak 6228748068\;\allowbreak 0061823802\;\allowbreak 1638330757\;\allowbreak 3415765069\;\allowbreak 5517774343\;\allowbreak 1221020092\;\allowbreak 7357032457\;\allowbreak 4961360123\;\allowbreak 6476043276\;\allowbreak 6615146831\;\allowbreak 5301391035\;\allowbreak 5486862442\;\allowbreak 0401854714\;\allowbreak 0649149922\;\allowbreak 7202472952\;\allowbreak 0865533230\;\allowbreak 2936630602\;\allowbreak 7820710973\;\allowbreak 7248840803\;\allowbreak 7094281298\;\allowbreak 2998454404\;\allowbreak 9459041731\;\allowbreak 0664605873\;\allowbreak 2612055641\;\allowbreak 4219474497\;\allowbreak 6816074188\;\allowbreak 5625965996\;\allowbreak 9088098918\;\allowbreak 0834621329\;\allowbreak 2117465224\;\allowbreak 1112828438\;\allowbreak 9489953632\;\allowbreak 1483771251\;\allowbreak 9319938176\;\allowbreak 1978361669\;\allowbreak 2426584234\;\allowbreak 9304482225\;\allowbreak 6568778979\;\allowbreak 9072642967\;\allowbreak 5425038639\;\allowbreak 8763523956\;\allowbreak 7233384853\;\allowbreak 1684698608\;\allowbreak 9644513137\;\allowbreak 5579598145\;\allowbreak 2859350850\;\allowbreak 0772797527\;\allowbreak 0479134466\;\allowbreak 7697063369\;\allowbreak 3972179289\;\allowbreak 0262751159\;\allowbreak 1962905718\;\allowbreak 701700154\underline{5}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{653}\enspace $1531393568\;\allowbreak 1470137825\;\allowbreak 4211322312\;\allowbreak 4042879019\;\allowbreak 9081163859\;\allowbreak 1117917304\;\allowbreak 7473200612\;\allowbreak 5574272588\;\allowbreak 0551301684\;\allowbreak 5329249617\;\allowbreak 1516079632\;\allowbreak 4655436447\;\allowbreak 1669218989\;\allowbreak 2802450229\;\allowbreak 7090352220\;\allowbreak 5206738131\;\allowbreak 6998468606\;\allowbreak 4318529862\;\allowbreak 1745788667\;\allowbreak 6875957120\;\allowbreak 9800918836\;\allowbreak 1408882082\;\allowbreak 6952526799\;\allowbreak 3874425727\;\allowbreak 4119448698\;\allowbreak 3154670750\;\allowbreak 3828483920\;\allowbreak 3675344563\;\allowbreak 5528330781\;\allowbreak 0107197549\;\allowbreak 7702909647\;\allowbreak 7794793261\;\allowbreak 8683001\underline{531}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\endgroup

\begingroup\raggedright\interlinepenalty=10000 
\par\noindent\SourceLeaf{435}\hangindent=3em\hangafter=1\makebox[2.4em][r]{659}\enspace $1517450682\;\allowbreak \mathord{\cdot}\,8528072837\;\allowbreak 6327769347\;\allowbreak 4962063732\;\allowbreak 9286798179\;\allowbreak 0591805766\;\allowbreak 3125948406\;\allowbreak 6767830045\;\allowbreak 5235204855\;\allowbreak 8421851289\;\allowbreak 8330804248\;\allowbreak 8619119878\;\allowbreak 6039453717\;\allowbreak 7541729893\;\allowbreak 7784522003\;\allowbreak 0349013657\;\allowbreak 0561456752\;\allowbreak 6555386949\;\allowbreak 9241274658\;\allowbreak 5735963581\;\allowbreak 1836115326\;\allowbreak 2518968133\;\allowbreak 5356600910\;\allowbreak 4704097116\;\allowbreak 8437025796\;\allowbreak 6616084977\;\allowbreak 2382397572\;\allowbreak 0789074355\;\allowbreak 0834597875\;\allowbreak 5690440060\;\allowbreak 6980273141\;\allowbreak 1229135053\;\allowbreak 1107738998\;\allowbreak 4825493171\;\allowbreak 4719271623\;\allowbreak 6722306525\;\allowbreak 0379362670\;\allowbreak 7132018209\;\allowbreak 4081942336\;\allowbreak 8740515933\;\allowbreak 2321699544\;\allowbreak 7647951441\;\allowbreak 5781487101\;\allowbreak 6691957511\;\allowbreak 3808801213\;\allowbreak 9605462822\;\allowbreak 4582701062\;\allowbreak 2154779969\;\allowbreak 6509863429\;\allowbreak 4385432473\;\allowbreak 4446130500\;\allowbreak 7587253414\;\allowbreak 2640364188\;\allowbreak 1638846737\;\allowbreak 4810318664\;\allowbreak 6433990895\;\allowbreak 2959028831\;\allowbreak 5629742033\;\allowbreak 3839150227\;\allowbreak 6176024279\;\allowbreak 2109256449\;\allowbreak 1654021244\;\allowbreak 3095599393\;\allowbreak 0197268588\;\allowbreak 7708649468\;\allowbreak 89226100\underline{15}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{661}\enspace $1512859304\;\allowbreak 0847201210\;\allowbreak 2874432677\;\allowbreak 7609682299\;\allowbreak 5461422087\;\allowbreak 7458396369\;\allowbreak 1376701966\;\allowbreak 7170953101\;\allowbreak 3615733736\;\allowbreak 7624810892\;\allowbreak 5869894099\;\allowbreak 8487140695\;\allowbreak 9152798789\;\allowbreak 7125567322\;\allowbreak 2390317700\;\allowbreak 4538577912\;\allowbreak 2541603630\;\allowbreak 8623298033\;\allowbreak 2829046898\;\allowbreak 6384266263\;\allowbreak 2375189107\;\allowbreak 4130105900\;\allowbreak \underline{15}12859304\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{673}\enspace $1485884101\;\allowbreak 0401188707\;\allowbreak 2808320950\;\allowbreak 9658246656\;\allowbreak 7607726597\;\allowbreak 3254086181\;\allowbreak 2778603268\;\allowbreak 9450222882\;\allowbreak 6151560178\;\allowbreak 3060921248\;\allowbreak 1426448736\;\allowbreak 9985141158\;\allowbreak 9895988112\;\allowbreak 9271916790\;\allowbreak 4903417533\;\allowbreak 4323922734\;\allowbreak 0267459138\;\allowbreak 1872213967\;\allowbreak 3105497771\;\allowbreak 1738484398\;\allowbreak 2169390787\;\allowbreak 5185735512\;\allowbreak 6300148588\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{677}\enspace $1477104874\;\allowbreak 4460856720\;\allowbreak 8271787296\;\allowbreak 8980797636\;\allowbreak 6322008862\;\allowbreak 6292466765\;\allowbreak 1403249630\;\allowbreak 7237813884\;\allowbreak 7858197932\;\allowbreak 0531757754\;\allowbreak 8005908419\;\allowbreak 4977843426\;\allowbreak 8833087149\;\allowbreak 1875923190\;\allowbreak 5465288035\;\allowbreak 4505169867\;\allowbreak 0605612998\;\allowbreak 5228951255\;\allowbreak 5391432791\;\allowbreak 7282127031\;\allowbreak 0192023633\;\allowbreak 6779911373\;\allowbreak 7075332348\;\allowbreak 5967503692\;\allowbreak 7621861152\;\allowbreak 1418020679\;\allowbreak 4682422451\;\allowbreak 9940915805\;\allowbreak 0221565731\;\allowbreak 1669128508\;\allowbreak 1240768094\;\allowbreak 5347119645\;\allowbreak 4948301329\;\allowbreak 39438700\underline{14}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{683}\enspace $1464128843\;\allowbreak 3382137628\;\allowbreak 1112737920\;\allowbreak 9370424597\;\allowbreak 3645680819\;\allowbreak 9121522693\;\allowbreak 9970717423\;\allowbreak 1332357247\;\allowbreak 4377745241\;\allowbreak 5812591508\;\allowbreak 0527086383\;\allowbreak 6017569546\;\allowbreak 1200585651\;\allowbreak 5373352855\;\allowbreak 0512445095\;\allowbreak 1683748169\;\allowbreak 8389458272\;\allowbreak 3279648609\;\allowbreak 0775988286\;\allowbreak 9692532942\;\allowbreak 8989751098\;\allowbreak 0966325036\;\allowbreak 6032210834\;\allowbreak 5534407027\;\allowbreak 8184480234\;\allowbreak 2606149341\;\allowbreak 1420204978\;\allowbreak 0380673499\;\allowbreak 2679355783\;\allowbreak 3089311859\;\allowbreak 4436310395\;\allowbreak 3147877013\;\allowbreak 1771595900\;\allowbreak 4392386530\;\allowbreak \underline{0146412884}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{691}\enspace $1447178002\;\allowbreak 8943560057\;\allowbreak 8871201157\;\allowbreak 7424023154\;\allowbreak 8480463096\;\allowbreak 9609261939\;\allowbreak 2185238784\;\allowbreak 3704775687\;\allowbreak 4095513748\;\allowbreak 1910274963\;\allowbreak 8205499276\;\allowbreak 4109985528\;\allowbreak 2199710564\;\allowbreak 3994211287\;\allowbreak 9884225759\;\allowbreak 7684515195\;\allowbreak 3690303907\;\allowbreak 3806078147\;\allowbreak 6121562952\;\allowbreak 2431259044\;\allowbreak 8625180897\;\allowbreak 2503617945\;\allowbreak 0072358900\;\allowbreak 1447178022\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{701}\enspace $1426533523\;\allowbreak 5378031383\;\allowbreak 7375178316\;\allowbreak 6904422253\;\allowbreak 9229671897\;\allowbreak 2895863052\;\allowbreak 7817403708\;\allowbreak 9871611982\;\allowbreak 8815977175\;\allowbreak 4636233951\;\allowbreak 4978601997\;\allowbreak 1469329529\;\allowbreak 2439372325\;\allowbreak 2496433666\;\allowbreak 1911554921\;\allowbreak 5406562054\;\allowbreak 2082738944\;\allowbreak 3651925820\;\allowbreak 2567760342\;\allowbreak 3680456490\;\allowbreak 7275320970\;\allowbreak 0427960057\;\allowbreak 0613409415\;\allowbreak 1212553495\;\allowbreak 0071326676\;\allowbreak 1768901569\;\allowbreak 1868758915\;\allowbreak 8345221112\;\allowbreak 6961483594\;\allowbreak 8644793152\;\allowbreak 6390870185\;\allowbreak 4493580599\;\allowbreak 1440798858\;\allowbreak 7731811697\;\allowbreak 5748930099\;\allowbreak 8573466476\;\allowbreak 4621968616\;\allowbreak 2624821683\;\allowbreak 3095577746\;\allowbreak 0770328102\;\allowbreak 7104136947\;\allowbreak 2182596291\;\allowbreak 0128388017\;\allowbreak 1184022824\;\allowbreak 5363766048\;\allowbreak 5021398002\;\allowbreak 8530670470\;\allowbreak 7560627674\;\allowbreak 7503566333\;\allowbreak 8088445078\;\allowbreak 4593437945\;\allowbreak 7917261055\;\allowbreak 6348074179\;\allowbreak 7432239657\;\allowbreak 6319543509\;\allowbreak 2724679029\;\allowbreak 9572039942\;\allowbreak 9386590584\;\allowbreak 8787446504\;\allowbreak 9928673323\;\allowbreak 8231098430\;\allowbreak 8131241084\;\allowbreak 1654778887\;\allowbreak 3038516405\;\allowbreak 1355206847\;\allowbreak 3609129814\;\allowbreak 5506419400\;\allowbreak 8559201141\;\allowbreak 2268188302\;\allowbreak 4251069900\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\endgroup

\begingroup\raggedright\interlinepenalty=10000 
\par\noindent\SourceLeaf{436}\hangindent=3em\hangafter=1\makebox[2.4em][r]{709}\enspace $1410437235\;\allowbreak 5430183356\;\allowbreak 8406205923\;\allowbreak 8363892806\;\allowbreak 7700987306\;\allowbreak 0648801128\;\allowbreak 3497884344\;\allowbreak 1466854724\;\allowbreak 9647390691\;\allowbreak 1142454160\;\allowbreak 7898448519\;\allowbreak 0409026798\;\allowbreak 3074753173\;\allowbreak 4837799717\;\allowbreak 9125528913\;\allowbreak 9633286318\;\allowbreak 7588152327\;\allowbreak 2214386459\;\allowbreak 8025387870\;\allowbreak 2397743300\;\allowbreak 4231311706\;\allowbreak 6290550070\;\allowbreak 5218617771\;\allowbreak 5091678420\;\allowbreak 3102961918\;\allowbreak 1946403385\;\allowbreak 0493653032\;\allowbreak 4400564174\;\allowbreak 8942172073\;\allowbreak 3427362482\;\allowbreak 3695345557\;\allowbreak 1227080394\;\allowbreak 9224259520\;\allowbreak 4513399153\;\allowbreak 7376586741\;\allowbreak 8899858956\;\allowbreak 2764456981\;\allowbreak 6643159379\;\allowbreak 4076163610\;\allowbreak 7193229901\;\allowbreak 2693935119\;\allowbreak 8871650211\;\allowbreak 5655853314\;\allowbreak 5275035260\;\allowbreak 9308885754\;\allowbreak 5839210155\;\allowbreak 1480959097\;\allowbreak 3201692524\;\allowbreak 6826516220\;\allowbreak 0282087447\;\allowbreak 1086036671\;\allowbreak 3681241184\;\allowbreak 7672778561\;\allowbreak 3540197461\;\allowbreak 2129760225\;\allowbreak 6699576868\;\allowbreak 8293370944\;\allowbreak 9929478138\;\allowbreak 2228490832\;\allowbreak 1579689703\;\allowbreak 8081805359\;\allowbreak 6614950634\;\allowbreak 6967559943\;\allowbreak 5825105782\;\allowbreak 7926657263\;\allowbreak 7517630465\;\allowbreak 4442877291\;\allowbreak 9605077574\;\allowbreak 0479548660\;\allowbreak 0846262341\;\allowbreak 32581100\underline{14}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{719}\enspace $1390320584\;\allowbreak 1446453407\;\allowbreak 5104311543\;\allowbreak 8108484005\;\allowbreak 5632823365\;\allowbreak 7858136300\;\allowbreak 4172461752\;\allowbreak 4339360222\;\allowbreak 5312934631\;\allowbreak 4325452016\;\allowbreak 6898470097\;\allowbreak 3574408901\;\allowbreak 2517385257\;\allowbreak 3018080667\;\allowbreak 5938803894\;\allowbreak 2976356050\;\allowbreak 0695410292\;\allowbreak 0723226703\;\allowbreak 7552155771\;\allowbreak 9054242002\;\allowbreak 7816411682\;\allowbreak 8929068150\;\allowbreak 2086230876\;\allowbreak 2169680111\;\allowbreak 2656467315\;\allowbreak 7162726008\;\allowbreak 3449235048\;\allowbreak 6787204450\;\allowbreak 6258692628\;\allowbreak 6509040333\;\allowbreak 7969401947\;\allowbreak 1488178025\;\allowbreak 0347705146\;\allowbreak 0361613351\;\allowbreak 8776077885\;\allowbreak 952712100\underline{1}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{727}\enspace $1375515818\;\allowbreak 4319119669\;\allowbreak 8762035763\;\allowbreak 4112792297\;\allowbreak 1114167812\;\allowbreak 9298486932\;\allowbreak 5997248968\;\allowbreak 3631361760\;\allowbreak 6602475928\;\allowbreak 4731774415\;\allowbreak 4057771664\;\allowbreak 3741403026\;\allowbreak 1348005502\;\allowbreak 0632737276\;\allowbreak 4786795048\;\allowbreak 1430536451\;\allowbreak 1691884456\;\allowbreak 6712517193\;\allowbreak 9477303988\;\allowbreak 9958734525\;\allowbreak 4470426409\;\allowbreak 9037138927\;\allowbreak 0976616231\;\allowbreak 0866574965\;\allowbreak 6121045392\;\allowbreak 0220082530\;\allowbreak 9491059147\;\allowbreak 1801925722\;\allowbreak 1458046767\;\allowbreak 5378266850\;\allowbreak 0687757909\;\allowbreak 2159559834\;\allowbreak 9381017881\;\allowbreak 7056396148\;\allowbreak 5557083906\;\allowbreak 4649243466\;\allowbreak 2998624484\;\allowbreak 1815680880\;\allowbreak 3301237964\;\allowbreak 2365887207\;\allowbreak 7028885832\;\allowbreak 1870701513\;\allowbreak 0674002751\;\allowbreak 0316368638\;\allowbreak 2393397524\;\allowbreak 0715268225\;\allowbreak 5845942228\;\allowbreak 3356258596\;\allowbreak 9738651994\;\allowbreak 4979367262\;\allowbreak 7235213204\;\allowbreak 9518569463\;\allowbreak 5488308115\;\allowbreak 5433287482\;\allowbreak 8060522696\;\allowbreak 0110041265\;\allowbreak 4745529573\;\allowbreak 5900962861\;\allowbreak 0729023383\;\allowbreak 7689133425\;\allowbreak 0343878954\;\allowbreak 6079779917\;\allowbreak 4690508940\;\allowbreak 8528198074\;\allowbreak 2778541953\;\allowbreak 2324621733\;\allowbreak 1499312242\;\allowbreak 0907840440\;\allowbreak 1650618982\;\allowbreak 1182943603\;\allowbreak 8514442916\;\allowbreak 0935350756\;\allowbreak 533700\underline{1375}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{729}\enspace $1371742112\;\allowbreak 4828532235\;\allowbreak 9396433470\;\allowbreak 5075445816\;\allowbreak 1865569272\;\allowbreak 9766803840\;\allowbreak 8779149519\;\allowbreak 8902606310\;\allowbreak 0\underline{137174211}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{733}\enspace $1364256480\;\allowbreak 2182810368\;\allowbreak 3492496589\;\allowbreak 3587994542\;\allowbreak 9740791268\;\allowbreak 7585266030\;\allowbreak 0\underline{136425648}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{739}\enspace $1353179972\;\allowbreak 9364005412\;\allowbreak 7198917456\;\allowbreak 0216508795\;\allowbreak 6698240866\;\allowbreak 0351826792\;\allowbreak 9634641407\;\allowbreak 3071718538\;\allowbreak 5656292286\;\allowbreak 8741542625\;\allowbreak 1691474966\;\allowbreak 1705006765\;\allowbreak 8998646820\;\allowbreak 0270635994\;\allowbreak 5872801082\;\allowbreak 5439783491\;\allowbreak 2043301759\;\allowbreak 1339648173\;\allowbreak 2070365358\;\allowbreak 5926928281\;\allowbreak 4614343707\;\allowbreak 7131258457\;\allowbreak 3748308525\;\allowbreak 0338294993\;\allowbreak 234100\underline{1353}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{743}\enspace $1345895020\;\allowbreak 1884253028\;\allowbreak 2637954239\;\allowbreak 5693135935\;\allowbreak 3970390309\;\allowbreak 5558546433\;\allowbreak 3781965006\;\allowbreak 7294751009\;\allowbreak 4212651413\;\allowbreak 1897711978\;\allowbreak 4656796769\;\allowbreak 8519515477\;\allowbreak 7927321668\;\allowbreak 9098250336\;\allowbreak 4737550471\;\allowbreak 0632570659\;\allowbreak 4885598923\;\allowbreak 2839838492\;\allowbreak 5975773889\;\allowbreak 6366083445\;\allowbreak 4912516823\;\allowbreak 6877523553\;\allowbreak 1628532974\;\allowbreak 4279946164\;\allowbreak 1991924629\;\allowbreak 8788694481\;\allowbreak 8304172274\;\allowbreak 5625841184\;\allowbreak 3876177658\;\allowbreak 1426648721\;\allowbreak 3997308209\;\allowbreak 9596231493\;\allowbreak 9434724091\;\allowbreak 5208613728\;\allowbreak 1292059219\;\allowbreak 3808882907\;\allowbreak 1332436069\;\allowbreak 9865410497\;\allowbreak 9811574697\;\allowbreak 1736204576\;\allowbreak 0430686406\;\allowbreak 4602960969\;\allowbreak 0444145356\;\allowbreak 6621803499\;\allowbreak 3270524899\;\allowbreak 0578734858\;\allowbreak 6810228802\;\allowbreak 1534320323\;\allowbreak 0148048452\;\allowbreak 2207267833\;\allowbreak 1090174966\;\allowbreak 3526244952\;\allowbreak 8936742934\;\allowbreak 0511440107\;\allowbreak 6716016150\;\allowbreak 7402422611\;\allowbreak 0363391655\;\allowbreak 4508748317\;\allowbreak 6312247644\;\allowbreak 6837146702\;\allowbreak 5572005383\;\allowbreak 5800807537\;\allowbreak 0121130551\;\allowbreak 8169582772\;\allowbreak 5437415881\;\allowbreak 5612382234\;\allowbreak 1857335127\;\allowbreak 8600269179\;\allowbreak 0040376850\;\allowbreak 6056527590\;\allowbreak 8479138627\;\allowbreak 1870794078\;\allowbreak 0619111709\;\allowbreak 2866756393\;\allowbreak 00\underline{13458}950\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\endgroup

\begingroup\raggedright\interlinepenalty=10000 
\par\noindent\SourceLeaf{437}\hangindent=3em\hangafter=1\makebox[2.4em][r]{751}\enspace $1331557922\;\allowbreak 7696404793\;\allowbreak 6085219707\;\allowbreak 0572569906\;\allowbreak 7909454061\;\allowbreak 2516644474\;\allowbreak 0346205059\;\allowbreak 9201065246\;\allowbreak 3382157123\;\allowbreak 8348868175\;\allowbreak 7656458055\;\allowbreak 9254327563\;\allowbreak 24900\underline{13315}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{757}\enspace $1321003963\;\allowbreak 0118890356\;\allowbreak 6710700\underline{132}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{761}\enspace $1314060446\;\allowbreak 7805519053\;\allowbreak 8764783180\;\allowbreak 0262812089\;\allowbreak 3561103810\;\allowbreak 7752956636\;\allowbreak 0052562417\;\allowbreak 8712220762\;\allowbreak 1550591327\;\allowbreak 2010512483\;\allowbreak 5742444152\;\allowbreak 4310118265\;\allowbreak 4402102496\;\allowbreak 7148488830\;\allowbreak 4862023653\;\allowbreak 0880420499\;\allowbreak 3429697766\;\allowbreak 0972404730\;\allowbreak 6176084099\;\allowbreak 8685939553\;\allowbreak 2194480946\;\allowbreak 1235216819\;\allowbreak 9737187910\;\allowbreak 6438896189\;\allowbreak 2247043363\;\allowbreak 9947437582\;\allowbreak 1287779237\;\allowbreak 8449408672\;\allowbreak 7989487516\;\allowbreak 4257555847\;\allowbreak 5689881734\;\allowbreak 5597897503\;\allowbreak 2851511169\;\allowbreak 5137976346\;\allowbreak 9119579500\;\allowbreak 6570302233\;\allowbreak 9027595269\;\allowbreak 3823915900\;\allowbreak \underline{1}3\underline{1}4\underline{060446}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{769}\enspace $1300390117\;\allowbreak 0351105331\;\allowbreak 5994798439\;\allowbreak 5318595578\;\allowbreak 6736020806\;\allowbreak 2418725617\;\allowbreak 6853055916\;\allowbreak 7750325097\;\allowbreak 5292587776\;\allowbreak 3328998699\;\allowbreak 6098829648\;\allowbreak 8946684005\;\allowbreak 2015604681\;\allowbreak 4044213263\;\allowbreak 9791937581\;\allowbreak 2743823146\;\allowbreak 9440832249\;\allowbreak 6749024707\;\allowbreak 4122236671\;\allowbreak 00\underline{1300}390\underline{1}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{773}\enspace $1293661060\;\allowbreak 8020698576\;\allowbreak 9728331177\;\allowbreak 2315653298\;\allowbreak 8357050452\;\allowbreak 7813712807\;\allowbreak 2445019404\;\allowbreak 9159120310\;\allowbreak 4786545924\;\allowbreak 9676584734\;\allowbreak 7994825355\;\allowbreak 7567917205\;\allowbreak 6921096675\;\allowbreak 2910737386\;\allowbreak 8046571798\;\allowbreak 1888745148\;\allowbreak 7710219922\;\allowbreak 3803363518\;\allowbreak 7580853816\;\allowbreak 300\underline{1293661}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{787}\enspace $1270648030\;\allowbreak 4955527318\;\allowbreak 9326556543\;\allowbreak 8373570520\;\allowbreak 9656925031\;\allowbreak 7662007623\;\allowbreak 8881829733\;\allowbreak 1639135959\;\allowbreak 3392630241\;\allowbreak 4231257941\;\allowbreak 5501905972\;\allowbreak 0457433290\;\allowbreak 9783989834\;\allowbreak 8157560355\;\allowbreak 7814485387\;\allowbreak 5476493011\;\allowbreak 4358322744\;\allowbreak 5997458703\;\allowbreak 9390088945\;\allowbreak 3621346886\;\allowbreak 9123252858\;\allowbreak 9580686149\;\allowbreak 9364675984\;\allowbreak 7522236340\;\allowbreak 5336721728\;\allowbreak 0813214739\;\allowbreak 5171537484\;\allowbreak 1168996188\;\allowbreak 0559085133\;\allowbreak 4180432020\;\allowbreak 3303684879\;\allowbreak 2884371029\;\allowbreak 2249047013\;\allowbreak 9771283354\;\allowbreak 5108005082\;\allowbreak 5921219822\;\allowbreak 1092757306\;\allowbreak 2261753494\;\allowbreak 2820838627\;\allowbreak 700\underline{12}70648\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{797}\enspace $1254705144\;\allowbreak 2910915934\;\allowbreak 7553324968\;\allowbreak 6323713927\;\allowbreak 2271016311\;\allowbreak 1668757841\;\allowbreak 9071518193\;\allowbreak 2245922208\;\allowbreak 2810539523\;\allowbreak 2120451693\;\allowbreak 8519447929\;\allowbreak 7365119196\;\allowbreak 9887076537\;\allowbreak 0138017565\;\allowbreak 8720200752\;\allowbreak 8230865746\;\allowbreak 5495608531\;\allowbreak 9949811794\;\allowbreak 2283563362\;\allowbreak 609786700\underline{1}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{809}\enspace $1236093943\;\allowbreak 1396786155\;\allowbreak 7478368355\;\allowbreak 9950556242\;\allowbreak 2744128553\;\allowbreak 7700865265\;\allowbreak 7601977750\;\allowbreak 3090234857\;\allowbreak 8491965389\;\allowbreak 3695920889\;\allowbreak 9876390605\;\allowbreak 6860321384\;\allowbreak 4252163164\;\allowbreak 4004944375\;\allowbreak 7725587144\;\allowbreak 6229913473\;\allowbreak 4239802224\;\allowbreak 9690976514\;\allowbreak 2150803461\;\allowbreak 0630407911\;\allowbreak 00\underline{12360939}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{811}\enspace $1233045622\;\allowbreak 6880394574\;\allowbreak 5992601726\;\allowbreak 2638717632\;\allowbreak 5524044389\;\allowbreak 6424167694\;\allowbreak 2046855733\;\allowbreak 6621454993\;\allowbreak 8347718865\;\allowbreak 5980271270\;\allowbreak 0369913686\;\allowbreak 8064118372\;\allowbreak 3797780517\;\allowbreak 8791615289\;\allowbreak 7657213316\;\allowbreak 8927250308\;\allowbreak 2614056720\;\allowbreak 0986436498\;\allowbreak 1504315659\;\allowbreak 6794081381\;\allowbreak 0110974106\;\allowbreak 0419235511\;\allowbreak 7139334155\;\allowbreak 3637484586\;\allowbreak 9297163995\;\allowbreak 0678175092\;\allowbreak 4784217016\;\allowbreak 0295930949\;\allowbreak 4451294697\;\allowbreak 9038224414\;\allowbreak 3033292231\;\allowbreak 8125770653\;\allowbreak 5141800246\;\allowbreak 6091245376\;\allowbreak 0789149198\;\allowbreak 5203452527\;\allowbreak 7435265104\;\allowbreak 8088779284\;\allowbreak 8335388409\;\allowbreak 3711467324\;\allowbreak 2909987669\;\allowbreak 5437731196\;\allowbreak 0542540073\;\allowbreak 9827373612\;\allowbreak 8236744759\;\allowbreak 5561035758\;\allowbreak 3230579531\;\allowbreak 4426633785\;\allowbreak 4500616522\;\allowbreak 8113440197\;\allowbreak 2872996300\;\allowbreak 8631319358\;\allowbreak 8162762022\;\allowbreak 1948212083\;\allowbreak 8471023427\;\allowbreak 8668310727\;\allowbreak 4969173859\;\allowbreak 4327990135\;\allowbreak 6350184956\;\allowbreak 8434032059\;\allowbreak 1861898890\;\allowbreak 2589395807\;\allowbreak 6448828606\;\allowbreak 6584463625\;\allowbreak 1541307028\;\allowbreak 3600493218\;\allowbreak 2490752157\;\allowbreak 8298397040\;\allowbreak 6905055487\;\allowbreak 0530209617\;\allowbreak 7558569667\;\allowbreak 0776818742\;\allowbreak 2934648581\;\allowbreak 9975339087\;\allowbreak 5462392108\;\allowbreak 5080147965\;\allowbreak 4747225647\;\allowbreak 3489519112\;\allowbreak 2071516646\;\allowbreak 1159062885\;\allowbreak 3267570900\;\allowbreak 123\underline{304}5\underline{662}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\endgroup

\begingroup\raggedright\interlinepenalty=10000 
\par\noindent\SourceLeaf{438}\hangindent=3em\hangafter=1\makebox[2.4em][r]{821}\enspace $1218026796\;\allowbreak 5895249695\;\allowbreak 4933008526\;\allowbreak 1875761266\;\allowbreak 7478684531\;\allowbreak 0596833130\;\allowbreak 3288672350\;\allowbreak 7917174177\;\allowbreak 8319123020\;\allowbreak 7064555420\;\allowbreak 2192448233\;\allowbreak 8611449451\;\allowbreak 8879415347\;\allowbreak 1376370280\;\allowbreak 1461632155\;\allowbreak 9074299634\;\allowbreak 5919610231\;\allowbreak 4250913520\;\allowbreak 0974421437\;\allowbreak 2716199756\;\allowbreak 3946406820\;\allowbreak 9500609013\;\allowbreak 3982947624\;\allowbreak 8477466504\;\allowbreak 2630937880\;\allowbreak 6333739342\;\allowbreak 2655298416\;\allowbreak 5651644336\;\allowbreak 1753958587\;\allowbreak 0889159561\;\allowbreak 5103532277\;\allowbreak 7101096224\;\allowbreak 1169305724\;\allowbreak 7259439707\;\allowbreak 6735688185\;\allowbreak 1400730816\;\allowbreak 0779537149\;\allowbreak 8172959805\;\allowbreak 1157125456\;\allowbreak 7600487210\;\allowbreak 7186358099\;\allowbreak 8781973203\;\allowbreak 4104750304\;\allowbreak 5066991473\;\allowbreak 8124238733\;\allowbreak 2521315468\;\allowbreak 9403166869\;\allowbreak 6711327649\;\allowbreak 2082825822\;\allowbreak 1680876979\;\allowbreak 2935444579\;\allowbreak 7807551766\;\allowbreak 1388550548\;\allowbreak 1120584652\;\allowbreak 8623629719\;\allowbreak 8538367844\;\allowbreak 0925700365\;\allowbreak 4080389768\;\allowbreak 5749086479\;\allowbreak 9025578562\;\allowbreak 7283800243\;\allowbreak 6053593179\;\allowbreak 0499390986{}^{\mathord{\cdot}}\;\allowbreak 6017052375\;\allowbreak 1522533495\;\allowbreak 7369062119\;\allowbreak 3666260657\;\allowbreak 7344701583\;\allowbreak 4348355663\;\allowbreak 8246041412\;\allowbreak 9110840438\;\allowbreak 4896467722\;\allowbreak 2898903775\;\allowbreak 8830694275\;\allowbreak 2740560292\;\allowbreak 3264311814\;\allowbreak 8599269183\;\allowbreak 9220462850\;\allowbreak 1827040194\;\allowbreak 8842874543\;\allowbreak 2399512789\;\allowbreak 2813641900\;\allowbreak \underline{1218026796}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{823}\enspace $1215066828\;\allowbreak 6755771567\;\allowbreak 4362089914\;\allowbreak 9453219927\;\allowbreak 0959902794\;\allowbreak 6537059538\;\allowbreak 2746051032\;\allowbreak 8068043742\;\allowbreak 4058323207\;\allowbreak 7764277035\;\allowbreak 2369380315\;\allowbreak 9173754556\;\allowbreak 5006075334\;\allowbreak 1433778857\;\allowbreak 8371810449\;\allowbreak 5747266099\;\allowbreak 6354799513\;\allowbreak 9732685297\;\allowbreak 6913730255\;\allowbreak 1640340218\;\allowbreak 7120291616\;\allowbreak 0388821385\;\allowbreak 1761846901\;\allowbreak 5795868772\;\allowbreak 7825030376\;\allowbreak 6707168894\;\allowbreak 2891859052\;\allowbreak 2478736330\;\allowbreak 4981773997\;\allowbreak 5698663426\;\allowbreak 4884568651\;\allowbreak 2758201701\;\allowbreak 0935601458\;\allowbreak 0801944106\;\allowbreak 9258809234\;\allowbreak 5078979343\;\allowbreak 8639125151\;\allowbreak 8833535844\;\allowbreak 4714459295\;\allowbreak 2612393681\;\allowbreak 6524908869\;\allowbreak 9878493317\;\allowbreak 1324422843\;\allowbreak 2563791008\;\allowbreak 5054678007\;\allowbreak 2904009720\;\allowbreak 5346294046\;\allowbreak 1725394896\;\allowbreak 7193195625\;\allowbreak 7594167679\;\allowbreak 2223572296\;\allowbreak 4763061968\;\allowbreak 4082624544\;\allowbreak 3499392466\;\allowbreak 5856622114\;\allowbreak 2162818955\;\allowbreak 0425273390\;\allowbreak 0364520048\;\allowbreak 6026731470\;\allowbreak 2308626974\;\allowbreak 4835965978\;\allowbreak 1287970838\;\allowbreak 3961117861\;\allowbreak 4823815309\;\allowbreak 8420413122\;\allowbreak 7217496962\;\allowbreak 3329283110\;\allowbreak 5710814094\;\allowbreak 7752126366\;\allowbreak 9501822600\;\allowbreak 2430133657\;\allowbreak 3511543134\;\allowbreak 8724179829\;\allowbreak 8906439854\;\allowbreak 1919805589\;\allowbreak 3074119076\;\allowbreak 5492102065\;\allowbreak 6136087484\;\allowbreak 8116646415\;\allowbreak 5528554070\;\allowbreak 4738760631\;\allowbreak 8347509113\;\allowbreak 00\underline{12150668}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{827}\enspace $1209189842\;\allowbreak 8053204353\;\allowbreak 0834340991\;\allowbreak 5356711003\;\allowbreak 6275695284\;\allowbreak 1596130592\;\allowbreak 5030229746\;\allowbreak 0701330108\;\allowbreak 8270858524\;\allowbreak 7883917775\;\allowbreak 0906892382\;\allowbreak 1039903264\;\allowbreak 8125755743\;\allowbreak 6517533252\;\allowbreak 7206771463\;\allowbreak 1197097944\;\allowbreak 3772672309\;\allowbreak 5525997581\;\allowbreak 6203143893\;\allowbreak 5912938331\;\allowbreak 3180169286\;\allowbreak 5779927448\;\allowbreak 6094316807\;\allowbreak 7388149939\;\allowbreak 5405078597\;\allowbreak 3397823458\;\allowbreak 2829504232\;\allowbreak 1644498186\;\allowbreak 2152357920\;\allowbreak 1934703748\;\allowbreak 4885126964\;\allowbreak 9334945586\;\allowbreak 4570737605\;\allowbreak 8041112454\;\allowbreak 6553808948\;\allowbreak 0048367593\;\allowbreak 7122128174\;\allowbreak 1233373639\;\allowbreak 6614268440\;\allowbreak 1451027811\;\allowbreak 3663845223\;\allowbreak 700\underline{1209189}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{829}\enspace $1206272617\;\allowbreak 6115802171\;\allowbreak 2907117008\;\allowbreak 4439083232\;\allowbreak 8106151990\;\allowbreak 3498190591\;\allowbreak 0735826296\;\allowbreak 7430639324\;\allowbreak 4873341375\;\allowbreak 1507840772\;\allowbreak 0144752714\;\allowbreak 1133896260\;\allowbreak 5548854041\;\allowbreak 0132689987\;\allowbreak 9372738238\;\allowbreak 8419782870\;\allowbreak 9288299155\;\allowbreak 6091676718\;\allowbreak 9384800965\;\allowbreak 0180940892\;\allowbreak 6417370325\;\allowbreak 6936067551\;\allowbreak 2665862484\;\allowbreak 9215922798\;\allowbreak 5524728588\;\allowbreak 6610373944\;\allowbreak 5114595898\;\allowbreak 673100\underline{1206}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{839}\enspace $1191895113\;\allowbreak 2300357568\;\allowbreak 5339690107\;\allowbreak 2705601907\;\allowbreak 0321811680\;\allowbreak 5721096543\;\allowbreak 5041716328\;\allowbreak 9630512514\;\allowbreak 8986889153\;\allowbreak 7544696066\;\allowbreak 7461263408\;\allowbreak 8200238379\;\allowbreak 0226460071\;\allowbreak 5137067938\;\allowbreak 0214541120\;\allowbreak 3814064362\;\allowbreak 3361144219\;\allowbreak 3087008343\;\allowbreak 2657926102\;\allowbreak 5029797377\;\allowbreak 8307508939\;\allowbreak 2133492252\;\allowbreak 6817640047\;\allowbreak 6758045292\;\allowbreak 0143027413\;\allowbreak 5876042908\;\allowbreak 2240762812\;\allowbreak 8724672228\;\allowbreak 8438617401\;\allowbreak 6686531585\;\allowbreak 2205005959\;\allowbreak 4755661501\;\allowbreak 7878426698\;\allowbreak 4505363528\;\allowbreak 0095351609\;\allowbreak 0584028605\;\allowbreak 4827175208\;\allowbreak 5816448152\;\allowbreak 5625744934\;\allowbreak 4457687723\;\allowbreak 4803337306\;\allowbreak 317044100\underline{1}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\endgroup

\begingroup\raggedright\interlinepenalty=10000 
\par\noindent\SourceLeaf{439}\hangindent=3em\hangafter=1\makebox[2.4em][r]{841}\enspace $1189060642\;\allowbreak 0927467300\;\allowbreak 8323424494\;\allowbreak 6492271105\;\allowbreak 8263971462\;\allowbreak 5445897740\;\allowbreak 7847800237\;\allowbreak 8121284185\;\allowbreak 4934601664\;\allowbreak 6848989298\;\allowbreak 4542211652\;\allowbreak 7942925089\;\allowbreak 1795481569\;\allowbreak 5600475624\;\allowbreak 2568370986\;\allowbreak 9203329369\;\allowbreak 7978596908\;\allowbreak 4423305588\;\allowbreak 5850178359\;\allowbreak 0963139120\;\allowbreak 0951248513\;\allowbreak 6741973840\;\allowbreak 6658739595\;\allowbreak 7193816884\;\allowbreak 6611177170\;\allowbreak 0356718192\;\allowbreak 6278240190\;\allowbreak 2497027348\;\allowbreak 3947681331\;\allowbreak 7479191438\;\allowbreak 7633769322\;\allowbreak 2354340071\;\allowbreak 3436385255\;\allowbreak 6480380499\;\allowbreak 4054696789\;\allowbreak 5362663495\;\allowbreak 8382877526\;\allowbreak 7538644470\;\allowbreak 8680142687\;\allowbreak 2770511296\;\allowbreak 0760998810\;\allowbreak 9393579072\;\allowbreak 5326991676\;\allowbreak 5755053507\;\allowbreak 7288941736\;\allowbreak 0285374554\;\allowbreak 1022592152\;\allowbreak 1997621878\;\allowbreak 7158145065\;\allowbreak 3983353151\;\allowbreak 0107015457\;\allowbreak 7883472057\;\allowbreak 0749108204\;\allowbreak 5184304399\;\allowbreak 5243757431\;\allowbreak 6290130796\;\allowbreak 6706302021\;\allowbreak 4030915576\;\allowbreak 6944114149\;\allowbreak 8216409036\;\allowbreak 8608799048\;\allowbreak 7514863258\;\allowbreak 0261593341\;\allowbreak 2604042806\;\allowbreak 1831153388\;\allowbreak 8228299643\;\allowbreak 2818073721\;\allowbreak 7598097502\;\allowbreak 9726516052\;\allowbreak 3186682520\;\allowbreak 8085612366\;\allowbreak 2306777645\;\allowbreak 6599286563\;\allowbreak 6147443519\;\allowbreak 6195005945\;\allowbreak 3032104637\;\allowbreak 3365041617\;\allowbreak 1224732461\;\allowbreak 3555291319\;\allowbreak 8573127229\;\allowbreak 4887039239\;\allowbreak 00\underline{1189}0\underline{606}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{853}\enspace $1172332942\;\allowbreak 5556858147\;\allowbreak 7139507620\;\allowbreak 1641266119\;\allowbreak 5779601406\;\allowbreak 7995310668\;\allowbreak 2297772567\;\allowbreak 4091441969\;\allowbreak 5193434935\;\allowbreak 5216881594\;\allowbreak 3728018757\;\allowbreak 3270808909\;\allowbreak 7303634232\;\allowbreak 1219226260\;\allowbreak 2579132473\;\allowbreak 6225087924\;\allowbreak 9706916764\;\allowbreak 3610785463\;\allowbreak 0715123094\;\allowbreak 9589683470\;\allowbreak 1055099648\;\allowbreak 300\underline{1172}33\underline{2}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{857}\enspace $1166861143\;\allowbreak 5239206534\;\allowbreak 4224037339\;\allowbreak 5565927654\;\allowbreak 6091015169\;\allowbreak 1948658109\;\allowbreak 6849474912\;\allowbreak 4854142357\;\allowbreak 0595099183\;\allowbreak 1971995332\;\allowbreak 5554259043\;\allowbreak 1738623103\;\allowbreak 8506417736\;\allowbreak 2893815635\;\allowbreak 9393232205\;\allowbreak 3675612602\;\allowbreak 1003500583\;\allowbreak 4305717619\;\allowbreak 6032672112\;\allowbreak 0186697782\;\allowbreak 9638273045\;\allowbreak 5075845974\;\allowbreak 3290548424\;\allowbreak 7374562427\;\allowbreak 0711785297\;\allowbreak 5495915985\;\allowbreak 9976662777\;\allowbreak 1295215869\;\allowbreak 3115519253\;\allowbreak 2088681446\;\allowbreak 9078179696\;\allowbreak 6161026837\;\allowbreak 8063010501\;\allowbreak 7502917152\;\allowbreak 8588098016\;\allowbreak 3360560093\;\allowbreak 3488914819\;\allowbreak 1365227537\;\allowbreak 9229871645\;\allowbreak 2742123687\;\allowbreak 2812135355\;\allowbreak 8926487747\;\allowbreak 9579929988\;\allowbreak 3313885647\;\allowbreak 6079346557\;\allowbreak 7596266044\;\allowbreak 3407234539\;\allowbreak 0898483080\;\allowbreak 5134189031\;\allowbreak 5052508751\;\allowbreak 4585764294\;\allowbreak 0490081680\;\allowbreak 2800466744\;\allowbreak 4574095682\;\allowbreak 6137689614\;\allowbreak 9358226371\;\allowbreak 0618436406\;\allowbreak 0676779463\;\allowbreak 2438739789\;\allowbreak 9649941656\;\allowbreak 9428238039\;\allowbreak 6732788798\;\allowbreak 1330221703\;\allowbreak 6172695449\;\allowbreak 2415402567\;\allowbreak 0945157526\;\allowbreak 2543757292\;\allowbreak 8821470245\;\allowbreak 0408401400\;\allowbreak 2333722287\;\allowbreak 0478413068\;\allowbreak 8448074679\;\allowbreak 1131855309\;\allowbreak 2182030338\;\allowbreak 3897316219\;\allowbreak 3698949824\;\allowbreak 9708284714\;\allowbreak 1190198366\;\allowbreak 3943990665\;\allowbreak 1108518086\;\allowbreak 3477246207\;\allowbreak 7012835472\;\allowbreak 5787631271\;\allowbreak 8786464410\;\allowbreak 7351225204\;\allowbreak 200700\underline{1166}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{859}\enspace $1164144353\;\allowbreak 8998835855\;\allowbreak 646100\underline{1164}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{863}\enspace $1158748551\;\allowbreak 5643105446\;\allowbreak 1181923522\;\allowbreak 5955967555\;\allowbreak 0405561993\;\allowbreak 0475086906\;\allowbreak 1413673232\;\allowbreak 9084588644\;\allowbreak 2641946697\;\allowbreak 5666280417\;\allowbreak 1494785631\;\allowbreak 5179606025\;\allowbreak 4924681344\;\allowbreak 1483198146\;\allowbreak 0023174971\;\allowbreak 0312862108\;\allowbreak 9223638470\;\allowbreak 4519119351\;\allowbreak 1008111239\;\allowbreak 8609501738\;\allowbreak 1228273464\;\allowbreak 6581691772\;\allowbreak 8852838933\;\allowbreak 9513325608\;\allowbreak 3429895712\;\allowbreak 6303592120\;\allowbreak 5098493626\;\allowbreak 8829663962\;\allowbreak 9200463499\;\allowbreak 4206257242\;\allowbreak 1784472769\;\allowbreak 4090382387\;\allowbreak 0220162224\;\allowbreak 7972190034\;\allowbreak 7624565469\;\allowbreak 2931633835\;\allowbreak 4577056778\;\allowbreak 6790266512\;\allowbreak 1668597914\;\allowbreak 2526071842\;\allowbreak 4101969872\;\allowbreak 5376593279\;\allowbreak 2584009269\;\allowbreak 9884125144\;\allowbreak 8435689455\;\allowbreak 3881807647\;\allowbreak 7404403244\;\allowbreak 4959443800\;\allowbreak 6952491309\;\allowbreak 3858632676\;\allowbreak 7091541135\;\allowbreak 5735805330\;\allowbreak 2433371958\;\allowbreak 2850521436\;\allowbreak 8482039397\;\allowbreak 4507531865\;\allowbreak 5851680185\;\allowbreak 3997682502\;\allowbreak 8968713789\;\allowbreak 1077636152\;\allowbreak 9548088064\;\allowbreak 8899188876\;\allowbreak 0139049826\;\allowbreak 1877172653\;\allowbreak 5341830822\;\allowbreak 7114716106\;\allowbreak 6048667439\;\allowbreak 1657010438\;\allowbreak 7369640787\;\allowbreak 9490150637\;\allowbreak 3117033603\;\allowbreak 7079953650\;\allowbreak 0579374275\;\allowbreak 7821552723\;\allowbreak 0590961761\;\allowbreak 2977983777\;\allowbreak 5202780996\;\allowbreak 5237543453\;\allowbreak 0706836616\;\allowbreak 4542294322\;\allowbreak 1320973348\;\allowbreak 7833140208\;\allowbreak 5747392815\;\allowbreak 7589803012\;\allowbreak 7462340672\;\allowbreak 0741599073\;\allowbreak 00\underline{11587485}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\endgroup

\begingroup\raggedright\interlinepenalty=10000 
\par\noindent\SourceLeaf{440}\hangindent=3em\hangafter=1\makebox[2.4em][r]{877}\enspace $1140250855\;\allowbreak 1881413911\;\allowbreak 0604332953\;\allowbreak 2497149372\;\allowbreak 8620296465\;\allowbreak 2223489167\;\allowbreak 6168757126\;\allowbreak 5678449258\;\allowbreak 8369441277\;\allowbreak 0809578107\;\allowbreak 1835803876\;\allowbreak 8529076396\;\allowbreak 8072976054\;\allowbreak 7320410490\;\allowbreak 3078677309\;\allowbreak 0079817559\;\allowbreak 8631698973\;\allowbreak 7742303306\;\allowbreak 7274800456\;\allowbreak 1003420752\;\allowbreak 5655644241\;\allowbreak 7331812998\;\allowbreak 8597491448\;\allowbreak 1185860889\;\allowbreak 3956670467\;\allowbreak 5028506271\;\allowbreak 3797035347\;\allowbreak 7765108323\;\allowbreak 8312428734\;\allowbreak 3215507411\;\allowbreak 6305587229\;\allowbreak 1904218928\;\allowbreak 1641961231\;\allowbreak 4709236031\;\allowbreak 9270239452\;\allowbreak 6795895096\;\allowbreak 9213226909\;\allowbreak 9201824401\;\allowbreak 3683010262\;\allowbreak 2576966932\;\allowbreak 7251995438\;\allowbreak 9965792474\;\allowbreak 3443557582\;\allowbreak 66818700\underline{11}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{881}\enspace $1135073779\;\allowbreak 7956867196\;\allowbreak 3677639046\;\allowbreak 5380249716\;\allowbreak 2315550510\;\allowbreak 7832009080\;\allowbreak 5902383654\;\allowbreak 9375709421\;\allowbreak 1123723041\;\allowbreak 9977298524\;\allowbreak 4040862656\;\allowbreak 0726447219\;\allowbreak 0692395005\;\allowbreak 6753688989\;\allowbreak 7843359818\;\allowbreak 3881952326\;\allowbreak 9012485811\;\allowbreak 5777525539\;\allowbreak 1600454029\;\allowbreak 5119182746\;\allowbreak 8785471055\;\allowbreak 6186152099\;\allowbreak 8864926220\;\allowbreak 2043132803\;\allowbreak 6322360953\;\allowbreak 4619750283\;\allowbreak 7684449489\;\allowbreak 2167990919\;\allowbreak 4097616345\;\allowbreak 0624290578\;\allowbreak 8876276958\;\allowbreak 0022701475\;\allowbreak 5959137343\;\allowbreak 9273552780\;\allowbreak 9307604994\;\allowbreak 3246311010\;\allowbreak 2156640181\;\allowbreak 6118047673\;\allowbreak 0987514188\;\allowbreak 4222474460\;\allowbreak 8399545970\;\allowbreak 4880817253\;\allowbreak 1214528944\;\allowbreak 3813847900\;\allowbreak \underline{1}135\underline{0}73779\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{883}\enspace $1132502831\;\allowbreak 2570781426\;\allowbreak 9535673839\;\allowbreak 1845979614\;\allowbreak 9490373725\;\allowbreak 9343148357\;\allowbreak 8708946772\;\allowbreak 3669309173\;\allowbreak 2729331823\;\allowbreak 3295583238\;\allowbreak 9580973952\;\allowbreak 4348810872\;\allowbreak 0271800679\;\allowbreak 5016987542\;\allowbreak 4688561721\;\allowbreak 4043035107\;\allowbreak 5877689694\;\allowbreak 2242355605\;\allowbreak 8890147225\;\allowbreak 3680634201\;\allowbreak 5855039637\;\allowbreak 5990939977\;\allowbreak 3499433748\;\allowbreak 5843714609\;\allowbreak 2865232163\;\allowbreak 0804077010\;\allowbreak 1925754813\;\allowbreak 1370328425\;\allowbreak 8210645526\;\allowbreak 6138165345\;\allowbreak 4133635334\;\allowbreak 0883352208\;\allowbreak 3805209513\;\allowbreak 0237825594\;\allowbreak 5639864099\;\allowbreak 6602441506\;\allowbreak 2287655719\;\allowbreak 1392978482\;\allowbreak 4462061155\;\allowbreak 1528878822\;\allowbreak 1970554926\;\allowbreak 3873159682\;\allowbreak 8992072480\;\allowbreak 1812004530\;\allowbreak 0\underline{11325028}3\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{887}\enspace $1127395715\;\allowbreak 8962795941\;\allowbreak 3754227733\;\allowbreak 9346110484\;\allowbreak 7801578354\;\allowbreak 0022547914\;\allowbreak 3179255918\;\allowbreak 8275084554\;\allowbreak 6786922209\;\allowbreak 6956031567\;\allowbreak 0800450958\;\allowbreak 2863585118\;\allowbreak 3765501691\;\allowbreak 0935738444\;\allowbreak 1939120631\;\allowbreak 3416009019\;\allowbreak 1657271702\;\allowbreak 3675310033\;\allowbreak 8218714768\;\allowbreak 8838782412\;\allowbreak 6268320180\;\allowbreak 3833145434\;\allowbreak 0473506200\;\allowbreak 6764374295\;\allowbreak 3776775648\;\allowbreak 2525366403\;\allowbreak 6076662908\;\allowbreak 6809470124\;\allowbreak 0135287485\;\allowbreak 9075535512\;\allowbreak 9650507328\;\allowbreak 0721533258\;\allowbreak 1736189402\;\allowbreak 4802705749\;\allowbreak 7181510710\;\allowbreak 2593010146\;\allowbreak 5614430665\;\allowbreak 1634723788\;\allowbreak 0496054114\;\allowbreak 9943630214\;\allowbreak 2051860202\;\allowbreak 9312288613\;\allowbreak 3032694475\;\allowbreak 7609921082\;\allowbreak 2998872604\;\allowbreak 2841037204\;\allowbreak 0586245772\;\allowbreak 2660653889\;\allowbreak 5152198421\;\allowbreak 6459977452\;\allowbreak 0856820744\;\allowbreak 0811724915\;\allowbreak 4453213077\;\allowbreak 7903043968\;\allowbreak 4329199549\;\allowbreak 0417136414\;\allowbreak 8816234498\;\allowbreak 3089064261\;\allowbreak 5558060879\;\allowbreak 3686583990\;\allowbreak 9808342728\;\allowbreak 2976324689\;\allowbreak 9661781285\;\allowbreak 2311161217\;\allowbreak 5873731679\;\allowbreak 8196166854\;\allowbreak 5659526493\;\allowbreak 7993235625\;\allowbreak 7046223224\;\allowbreak 3517474633\;\allowbreak 5963923337\;\allowbreak 0913190529\;\allowbreak 8759864712\;\allowbreak 5140924464\;\allowbreak 4870349492\;\allowbreak 6719278466\;\allowbreak 7418263810\;\allowbreak 5975197294\;\allowbreak 2502818489\;\allowbreak 2897406989\;\allowbreak 8534385569\;\allowbreak 3348365276\;\allowbreak 2119503945\;\allowbreak 8850056369\;\allowbreak 7857948139\;\allowbreak 7970687711\;\allowbreak 3866967305\;\allowbreak 5242390078\;\allowbreak 917700\underline{1127}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{907}\enspace $1102535832\;\allowbreak 4145534729\;\allowbreak 8787210584\;\allowbreak 3439911797\;\allowbreak 1334068357\;\allowbreak 2216097023\;\allowbreak 1532524807\;\allowbreak 0562293274\;\allowbreak 5314222712\;\allowbreak 2381477398\;\allowbreak 0154355016\;\allowbreak 5380374862\;\allowbreak 1830209481\;\allowbreak 8081587651\;\allowbreak 5986769570\;\allowbreak 0\underline{110253583}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{911}\enspace $1097694840\;\allowbreak 8342480790\;\allowbreak 3402854006\;\allowbreak 5861690450\;\allowbreak 0548847420\;\allowbreak 4171240395\;\allowbreak 1701427003\;\allowbreak 2930845225\;\allowbreak 0274423710\;\allowbreak 2085620197\;\allowbreak 5850713501\;\allowbreak 6465422612\;\allowbreak 5137211855\;\allowbreak 1042810098\;\allowbreak 7925356750\;\allowbreak 8232711306\;\allowbreak 2568605927\;\allowbreak 5521405049\;\allowbreak 3962678375\;\allowbreak 4116355653\;\allowbreak 1284302963\;\allowbreak 7760702524\;\allowbreak 6981339187\;\allowbreak 7058177826\;\allowbreak 5642151481\;\allowbreak 8880351262\;\allowbreak 3490669593\;\allowbreak 8529088913\;\allowbreak 2821075740\;\allowbreak 9440175631\;\allowbreak 1745334796\;\allowbreak 9264544456\;\allowbreak 6410537870\;\allowbreak 4720087815\;\allowbreak 5872667398\;\allowbreak 4632272228\;\allowbreak 3205268935\;\allowbreak 2360043907\;\allowbreak 7936333699\;\allowbreak 2316136114\;\allowbreak 1602634467\;\allowbreak 6180021953\;\allowbreak 8968166849\;\allowbreak 6158068057\;\allowbreak 0801317233\;\allowbreak 80900\underline{10}9\underline{76}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\endgroup

\begingroup\raggedright\interlinepenalty=10000 
\par\noindent\SourceLeaf{441}\hangindent=3em\hangafter=1\makebox[2.4em][r]{919}\enspace $1088139281\;\allowbreak 8280739934\;\allowbreak 7116430903\;\allowbreak 1556039173\;\allowbreak 0141458106\;\allowbreak 6376496191\;\allowbreak 5125136017\;\allowbreak 4102285092\;\allowbreak 4918389553\;\allowbreak 8628944504\;\allowbreak 8966267682\;\allowbreak 2633297062\;\allowbreak 0239390642\;\allowbreak 0021762785\;\allowbreak 6365614798\;\allowbreak 6942328618\;\allowbreak 0631120783\;\allowbreak 4602829162\;\allowbreak 1327529923\;\allowbreak 8302502720\;\allowbreak 3482045701\;\allowbreak 8498367791\;\allowbreak 0772578890\;\allowbreak 0979325353\;\allowbreak 6452665941\;\allowbreak 2404787812\;\allowbreak 8400435255\;\allowbreak 7127312295\;\allowbreak 9738846572\;\allowbreak 3612622415\;\allowbreak 6692056583\;\allowbreak 2426550598\;\allowbreak 4766050054\;\allowbreak 4069640914\;\allowbreak 0369967355\;\allowbreak 8215451577\;\allowbreak 8019586507\;\allowbreak 0729053318\;\allowbreak 8248095756\;\allowbreak 2568008705\;\allowbreak 1142546245\;\allowbreak 9194776931\;\allowbreak 4472252448\;\allowbreak 3133841131\;\allowbreak 6648531011\;\allowbreak 9695321001\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{929}\enspace $1076426264\;\allowbreak 8008611410\;\allowbreak 1184068891\;\allowbreak 2809472551\;\allowbreak 1302475780\;\allowbreak 4090419806\;\allowbreak 2432723358\;\allowbreak 4499461786\;\allowbreak 8675995694\;\allowbreak 2949407965\;\allowbreak 5543595263\;\allowbreak 7244348762\;\allowbreak 1097954790\;\allowbreak 0968783638\;\allowbreak 3207750269\;\allowbreak 1065662002\;\allowbreak 1528525296\;\allowbreak 0172228202\;\allowbreak 3681377825\;\allowbreak 6189451022\;\allowbreak 6049515608\;\allowbreak {}^{\mathord{\cdot}}\!1808396124\;\allowbreak 8654467168\;\allowbreak 9989235737\;\allowbreak 3519913885\;\allowbreak 8988159311\;\allowbreak 0871905274\;\allowbreak 4886975242\;\allowbreak 1959095801\;\allowbreak 9375672766\;\allowbreak 4155005382\;\allowbreak 1313240043\;\allowbreak 0570505920\;\allowbreak 3444564047\;\allowbreak 3627556512\;\allowbreak 3789020452\;\allowbreak 0990312163\;\allowbreak 6167922497\;\allowbreak 3089343379\;\allowbreak 9784714747\;\allowbreak 0398277717\;\allowbreak 9763186221\;\allowbreak 7438105489\;\allowbreak 7739504843\;\allowbreak 9181916038\;\allowbreak 7513455328\;\allowbreak 3100107642\quad\mathinner{.\,.\,.\,.}{}^{\mathord{\cdot}}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{937}\enspace $1067235859\;\allowbreak 1248665955\;\allowbreak 1760939167\;\allowbreak 5560298826\;\allowbreak 0405549626\;\allowbreak 4674493062\;\allowbreak 9669156883\;\allowbreak 6712913553\;\allowbreak 8954108858\;\allowbreak 0576307363\;\allowbreak 9274279615\;\allowbreak 7950907150\;\allowbreak 4802561366\;\allowbreak 0618996798\;\allowbreak 2924226254\;\allowbreak 0021344717\;\allowbreak 1824973319\;\allowbreak 1035218783\;\allowbreak 3511205976\;\allowbreak 5208110992\;\allowbreak 5293489861\;\allowbreak 2593383137\;\allowbreak 6734258271\;\allowbreak 0779082177\;\allowbreak 1611526147\;\allowbreak 2785485592\;\allowbreak 3159018143\;\allowbreak 0096051227\;\allowbreak 3212379935\;\allowbreak 9658484525\;\allowbreak 0800426894\;\allowbreak 3436499466\;\allowbreak 3820704375\;\allowbreak 6670224119\;\allowbreak 5304162219\;\allowbreak 8505869797\;\allowbreak 2251867662\;\allowbreak 7534685165\;\allowbreak 4215581643\;\allowbreak 5432230522\;\allowbreak 9455709711\;\allowbreak 8463180362\;\allowbreak 8601921024\;\allowbreak 5464247598\;\allowbreak 7193169690\;\allowbreak 5016008537\;\allowbreak 8868729989\;\allowbreak 3276414087\;\allowbreak 5133404482\;\allowbreak 3906083244\;\allowbreak 3970117395\;\allowbreak 9445037353\;\allowbreak 2550693703\;\allowbreak 3084311632\;\allowbreak 8708644610\;\allowbreak 4589114194\;\allowbreak 2369263607\;\allowbreak 2572038420\;\allowbreak 4909284951\;\allowbreak 9743863393\;\allowbreak 8100320170\;\allowbreak 7577374599\;\allowbreak 7865528281\;\allowbreak 7502668089\;\allowbreak 6478121664\;\allowbreak 8879402347\;\allowbreak 9188900747\;\allowbreak 0651013874\;\allowbreak 0661686232\;\allowbreak 6574172892\;\allowbreak 2091782283\;\allowbreak 8847385272\;\allowbreak 1451440768\;\allowbreak 4098185699\;\allowbreak 0394877267\;\allowbreak 8762006403\;\allowbreak 4151547491\;\allowbreak 9957310565\;\allowbreak 6350053361\;\allowbreak 7929562433\;\allowbreak 2977588046\;\allowbreak 9583778014\;\allowbreak 9413020277\;\allowbreak 4813233724\;\allowbreak 6531483457\;\allowbreak 8441835645\;\allowbreak 6776947705\;\allowbreak 4429028815\;\allowbreak 3681963713\;\allowbreak 9807897545\;\allowbreak 3575240128\;\allowbreak 0683030949\;\allowbreak 8399146211\;\allowbreak 312700\underline{1067}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{941}\enspace $1062699256\;\allowbreak 1105207226\;\allowbreak 3549415515\;\allowbreak 4091392136\;\allowbreak 0255047821\;\allowbreak 4665249734\;\allowbreak 3251859723\;\allowbreak 6981934112\;\allowbreak 6461211477\;\allowbreak 1519659936\;\allowbreak 2380446333\;\allowbreak 6875664187\;\allowbreak 0350690754\;\allowbreak 5164718384\;\allowbreak 6971307120\;\allowbreak 0850159404\;\allowbreak 8884165781\;\allowbreak 0839532412\;\allowbreak 3273113708\;\allowbreak 8204038257\;\allowbreak 1732199787\;\allowbreak 4601487778\;\allowbreak 9585547290\;\allowbreak 1168969181\;\allowbreak 7215727948\;\allowbreak 9904357066\;\allowbreak 9500531349\;\allowbreak 6280552603\;\allowbreak 6131774707\;\allowbreak 7577045696\;\allowbreak 0680127523\;\allowbreak 9107332624\;\allowbreak 8671625929\;\allowbreak 8618490967\;\allowbreak 0563230605\;\allowbreak 7385759829\;\allowbreak 9681190223\;\allowbreak 1668437832\;\allowbreak 0935175345\;\allowbreak 3772582359\;\allowbreak 1923485653\;\allowbreak 5600425079\;\allowbreak 7024442082\;\allowbreak 8905419766\;\allowbreak 2061636556\;\allowbreak 8544102019\;\allowbreak 1285866099\;\allowbreak 8937300743\;\allowbreak 8894792773\;\allowbreak 6450584484\;\allowbreak 5908607863\;\allowbreak 9744952178\;\allowbreak 5334750265\;\allowbreak 6748140276\;\allowbreak 3018065887\;\allowbreak 3538788522\;\allowbreak 8480340063\;\allowbreak 7619553666\;\allowbreak 3124335812\;\allowbreak 9649309245\;\allowbreak 4835281615\;\allowbreak 3028692879\;\allowbreak 9149840595\;\allowbreak 1115834218\;\allowbreak 9160467587\;\allowbreak 6726886291\;\allowbreak 1795961742\;\allowbreak 8267800212\;\allowbreak 5398512221\;\allowbreak 0414452709\;\allowbreak 8831030818\;\allowbreak 2784272051\;\allowbreak 0095642933\;\allowbreak 0499468650\;\allowbreak 3719447396\;\allowbreak 3868225292\;\allowbreak 2422954303\;\allowbreak 9319872476\;\allowbreak 0892667375\;\allowbreak 1328374070\;\allowbreak 1381509032\;\allowbreak 9436769394\;\allowbreak 2614240170\;\allowbreak 0318809776\;\allowbreak 8331562167\;\allowbreak 9064824654\;\allowbreak 6227417640\;\allowbreak 8076514346\;\allowbreak 4399574920\;\allowbreak 2975557917\;\allowbreak 1094580233\;\allowbreak 7938363443\;\allowbreak 1455897980\;\allowbreak 8714133900\;\allowbreak 1062699256\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\endgroup

\begingroup\raggedright\interlinepenalty=10000 
\par\noindent\SourceLeaf{442}\hangindent=3em\hangafter=1\makebox[2.4em][r]{947}\enspace $1055966209\;\allowbreak 0813093980\;\allowbreak 9926082365\;\allowbreak 3643083421\;\allowbreak 3305174234\;\allowbreak 4244984160\;\allowbreak 5068637803\;\allowbreak 5902851108\;\allowbreak 7645195353\;\allowbreak 7486800422\;\allowbreak 3864836325\;\allowbreak 2375923970\;\allowbreak 4329461457\;\allowbreak 2333685322\;\allowbreak 0696937697\;\allowbreak 9936642027\;\allowbreak 4551214361\;\allowbreak 1404435058\;\allowbreak 0781414994\;\allowbreak 7201689545\;\allowbreak 9345300950\;\allowbreak 3695881731\;\allowbreak 7845828933\;\allowbreak 4741288278\;\allowbreak 7750791974\;\allowbreak 6568109820\;\allowbreak 4857444561\;\allowbreak 7740232312\;\allowbreak 5659978880\;\allowbreak 6758183738\;\allowbreak 1203801478\;\allowbreak 3526927138\;\allowbreak 3315733896\;\allowbreak 5153115100\;\allowbreak 3167898627\;\allowbreak 2439281942\;\allowbreak 9778247096\;\allowbreak 0929250263\;\allowbreak 9915522703\;\allowbreak 2734952481\;\allowbreak 5205913410\;\allowbreak 7708553326\;\allowbreak 2935586061\;\allowbreak 2460401267\;\allowbreak 1594508975\;\allowbreak 7127771911\;\allowbreak 2988384371\;\allowbreak 700\underline{1055966}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{953}\enspace $1049317943\;\allowbreak 3368310598\;\allowbreak 1112277019\;\allowbreak 9370409233\;\allowbreak 9979013641\;\allowbreak 1332633788\;\allowbreak 0377754459\;\allowbreak 6012591815\;\allowbreak 3200419727\;\allowbreak 1773347324\;\allowbreak 2392444910\;\allowbreak 8079748163\;\allowbreak 6935991605\;\allowbreak 4564533053\;\allowbreak 5152151101\;\allowbreak 7838405036\;\allowbreak 7261280167\;\allowbreak 8908709338\;\allowbreak 9296956977\;\allowbreak 9643231899\;\allowbreak 2654774396\;\allowbreak 6421825813\;\allowbreak 2214060860\;\allowbreak 4407135362\;\allowbreak 0146904512\;\allowbreak 0671563483\;\allowbreak 7355718782\;\allowbreak 7911857292\;\allowbreak 7597061909\;\allowbreak 7586568730\;\allowbreak 3252885624\;\allowbreak 3441762854\;\allowbreak 1448058761\;\allowbreak 8048268625\;\allowbreak 3934942287\;\allowbreak 5131164742\;\allowbreak 9171038824\;\allowbreak \mathord{.}\!7639034627\;\allowbreak 4921301154\;\allowbreak 2497376705\;\allowbreak 1416579223\;\allowbreak 5047219307\;\allowbreak 4501573976\;\allowbreak 9150052465\;\allowbreak 8971668415\;\allowbreak 5299055613\;\allowbreak 8509968520\;\allowbreak 4616998950\;\allowbreak 6820566631\;\allowbreak 6894018887\;\allowbreak 7229800629\;\allowbreak 5907660020\;\allowbreak 9863588667\;\allowbreak 3662119622\;\allowbreak 2455403987\;\allowbreak 4081846799\;\allowbreak 5802728226\;\allowbreak 6526757607\;\allowbreak 5550891920\;\allowbreak 2518363064\;\allowbreak 0083945435\;\allowbreak 4669464847\;\allowbreak 8488982161\;\allowbreak 5949632738\;\allowbreak 7198321091\;\allowbreak 2906610703\;\allowbreak 0430220356\;\allowbreak 7681007345\;\allowbreak 2256033578\;\allowbreak 1741867785\;\allowbreak 9391395592\;\allowbreak 8646379853\;\allowbreak 0954879328\;\allowbreak 4365162644\;\allowbreak 2812172088\;\allowbreak 1427072402\;\allowbreak 9380902413\;\allowbreak 4312696747\;\allowbreak 1143756558\;\allowbreak 2371458551\;\allowbreak 9412381951\;\allowbreak 7313746065\;\allowbreak 0577124868\;\allowbreak 8352570828\;\allowbreak 9611752360\;\allowbreak 9653725078\;\allowbreak 6988457502\;\allowbreak 6232948583\;\allowbreak 4207764952\;\allowbreak 7806925498\;\allowbreak 4260230849\;\allowbreak 9475341028\;\allowbreak 3315844700\;\allowbreak 9443861490\;\allowbreak 0314795383\;\allowbreak 00\underline{10493179}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{961}\enspace $1040582726\;\allowbreak 3267429760\;\allowbreak 6659729448\;\allowbreak 4911550468\;\allowbreak 2622268470\;\allowbreak 3433922996\;\allowbreak 8782518210\;\allowbreak 1977107180\;\allowbreak 0208116545\;\allowbreak 2653485952\;\allowbreak 1331945889\;\allowbreak 6982310093\;\allowbreak 6524453694\;\allowbreak 0686784599\;\allowbreak 3756503642\;\allowbreak 0395421436\;\allowbreak 0041623309\;\allowbreak 0530697190\;\allowbreak 4266389177\;\allowbreak 9396462018\;\allowbreak 7304890738\;\allowbreak 8137356919\;\allowbreak 8751300728\;\allowbreak 4079084287\;\allowbreak 2008324661\;\allowbreak 8106139438\;\allowbreak 0853277835\;\allowbreak 5879292403\;\allowbreak 7460978147\;\allowbreak 7627471383\;\allowbreak 9750260145\;\allowbreak 6815816857\;\allowbreak 4401664932\;\allowbreak 3621227887\;\allowbreak 6170655567\;\allowbreak 1175858480\;\allowbreak 7492195629\;\allowbreak 5525494276\;\allowbreak 7950052029\;\allowbreak 1363163371\;\allowbreak 4880332986\;\allowbreak 4724245577\;\allowbreak 5234131113\;\allowbreak 4235171696\;\allowbreak 1498439125\;\allowbreak 9105098855\;\allowbreak 35900\underline{1040}5\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{967}\enspace $1034126163\;\allowbreak 3919338159\;\allowbreak 2554291623\;\allowbreak 5780765253\;\allowbreak 3609100310\;\allowbreak 2378490175\;\allowbreak 8014477766\;\allowbreak 2874870734\;\allowbreak 2295760082\;\allowbreak 7300930713\;\allowbreak 5470527404\;\allowbreak 3433298862\;\allowbreak 4612202688\;\allowbreak 7280248190\;\allowbreak 2792140641\;\allowbreak 1582213029\;\allowbreak 9896587383\;\allowbreak 6608066184\;\allowbreak 0744570837\;\allowbreak 6421923474\;\allowbreak 6639089968\;\allowbreak 9762150982\;\allowbreak 4198552223\;\allowbreak 3712512926\;\allowbreak 5770423991\;\allowbreak 7269966928\;\allowbreak 6452947259\;\allowbreak 5656670113\;\allowbreak 7538779731\;\allowbreak 1271975180\;\allowbreak 9720785935\;\allowbreak 8841778697\;\allowbreak 00\underline{10341261}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\endgroup

\begingroup\raggedright\interlinepenalty=10000 
\par\noindent\SourceLeaf{443}\hangindent=3em\hangafter=1\makebox[2.4em][r]{971}\enspace $1029866117\;\allowbreak 4047373841\;\allowbreak 4006179196\;\allowbreak 7044284243\;\allowbreak 0484037075\;\allowbreak 1802265705\;\allowbreak 4582904222\;\allowbreak 4510813594\;\allowbreak 2327497425\;\allowbreak 3347064881\;\allowbreak 5653964984\;\allowbreak 5520082389\;\allowbreak 2893923789\;\allowbreak 9073120494\;\allowbreak 3357363542\;\allowbreak 7394438722\;\allowbreak 9660144181\;\allowbreak 2564366632\;\allowbreak 3377960865\;\allowbreak 0875386199\;\allowbreak 7940267765\;\allowbreak 1905252317\;\allowbreak 1987641606\;\allowbreak 5911431513\;\allowbreak 9031925849\;\allowbreak 6395468589\;\allowbreak 0834191555\;\allowbreak 0978372811\;\allowbreak 5345005149\;\allowbreak 3305870236\;\allowbreak 8692070030\;\allowbreak 8959835221\;\allowbreak 4212152420\;\allowbreak 1853759011\;\allowbreak 3285272914\;\allowbreak 5211122554\;\allowbreak 0679711637\;\allowbreak 4871266735\;\allowbreak 3244078269\;\allowbreak 8249227600\;\allowbreak 4119464469\;\allowbreak 6189495365\;\allowbreak 6024716786\;\allowbreak 8177136972\;\allowbreak 1936148300\;\allowbreak 7209062821\;\allowbreak 8331616889\;\allowbreak 8043254376\;\allowbreak 9309989701\;\allowbreak 3388259526\;\allowbreak 2615859938\;\allowbreak 2080329557\;\allowbreak 1575695159\;\allowbreak 6292481977\;\allowbreak 3429454170\;\allowbreak 9577754891\;\allowbreak 8640576725\;\allowbreak 0257466529\;\allowbreak 3511843460\;\allowbreak 3501544799\;\allowbreak 1761071060\;\allowbreak 7621009268\;\allowbreak 7950566426\;\allowbreak 3645726055\;\allowbreak 6127703398\;\allowbreak 5581874356\;\allowbreak 3336766220\;\allowbreak 3913491246\;\allowbreak 1380020597\;\allowbreak 3223480947\;\allowbreak 4768280123\;\allowbreak 5839340885\;\allowbreak 6848609680\;\allowbreak 7415036045\;\allowbreak 3141091658\;\allowbreak 0844490216\;\allowbreak 2718846549\;\allowbreak 9485066941\;\allowbreak 2976313079\;\allowbreak 2996910401\;\allowbreak 6477857878\;\allowbreak 4757981462\;\allowbreak 4098867147\;\allowbreak 2708547888\;\allowbreak 7744593202\;\allowbreak 8836251287\;\allowbreak 3326467559\;\allowbreak 2173017507\;\allowbreak 7239958805\;\allowbreak 3553038105\;\allowbreak 0463439752\;\allowbreak 8321318228\;\allowbreak 6302780638\;\allowbreak 5169927909\;\allowbreak 3717816683\;\allowbreak 8311019567\;\allowbreak 4562306900\;\allowbreak \underline{1029866117}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{977}\enspace $1023541453\;\allowbreak 4288638689\;\allowbreak 8669396110\;\allowbreak 5424769703\;\allowbreak 1729785056\;\allowbreak 2947799385\;\allowbreak 8751279426\;\allowbreak 8167860798\;\allowbreak 3623336745\;\allowbreak 1381780962\;\allowbreak 1289662231\;\allowbreak 3203684749\;\allowbreak 2323439099\;\allowbreak 2835209825\;\allowbreak 9979529178\;\allowbreak 9314227226\;\allowbreak 2026612077\;\allowbreak 7891504605\;\allowbreak 9365404298\;\allowbreak 8741044012\;\allowbreak 2824974411\;\allowbreak 4636642784\;\allowbreak 0327533265\;\allowbreak 0972364380\;\allowbreak 7574206755\;\allowbreak 3735926305\;\allowbreak 0153531218\;\allowbreak 0143295803\;\allowbreak 4800409416\;\allowbreak 5813715455\;\allowbreak 4759467758\;\allowbreak 4442169907\;\allowbreak 8812691914\;\allowbreak 0225179119\;\allowbreak 7543500511\;\allowbreak 7707267144\;\allowbreak 3193449334\;\allowbreak 6980552712\;\allowbreak 3848515864\;\allowbreak 8925281473\;\allowbreak 8996929375\;\allowbreak 6397134083\;\allowbreak 9303991811\;\allowbreak 6683725690\;\allowbreak 8904810644\;\allowbreak 8311156601\;\allowbreak 8423746161\;\allowbreak 7195496417\;\allowbreak 6049129989\;\allowbreak 7645854657\;\allowbreak 1136131013\;\allowbreak 3060388945\;\allowbreak 7523029682\;\allowbreak 7021494370\;\allowbreak 5220061412\;\allowbreak 4872057318\;\allowbreak 3213920163\;\allowbreak 7666325486\;\allowbreak 1821903787\;\allowbreak 1033776867\;\allowbreak 9631525076\;\allowbreak 7656090071\;\allowbreak 6479017400\;\allowbreak 2047082906\;\allowbreak 8577277379\;\allowbreak 7338792221\;\allowbreak 0849539406\;\allowbreak 3459570112\;\allowbreak 5895598771\;\allowbreak 7502558853\;\allowbreak 6335721596\;\allowbreak 7246673490\;\allowbreak 2763561924\;\allowbreak 2579324462\;\allowbreak 6407369498\;\allowbreak 4646878198\;\allowbreak 5670419651\;\allowbreak 9959058341\;\allowbreak 8628454452\;\allowbreak 4053224155\;\allowbreak 5783009211\;\allowbreak 8730808597\;\allowbreak 7482088024\;\allowbreak 5649948822\;\allowbreak 9273285568\;\allowbreak 0655066530\;\allowbreak 1944728761\;\allowbreak 5148413510\;\allowbreak 7471852610\;\allowbreak 0307062436\;\allowbreak 0286591606\;\allowbreak 9600818833\;\allowbreak 1627430910\;\allowbreak 9518935516\;\allowbreak 8884339815\;\allowbreak 7625383828\;\allowbreak 0450358239\;\allowbreak 508700\underline{1023}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{983}\enspace $1017293997\;\allowbreak 9654120040\;\allowbreak 6917599186\;\allowbreak 1648016276\;\allowbreak 7039674465\;\allowbreak 9206510681\;\allowbreak 5869786368\;\allowbreak 2604272634\;\allowbreak 7914547304\;\allowbreak 1709053916\;\allowbreak 5818921668\;\allowbreak 3621566632\;\allowbreak 7568667344\;\allowbreak 8626653102\;\allowbreak 7466937945\;\allowbreak 0661241098\;\allowbreak 6775178026\;\allowbreak 4496439471\;\allowbreak 0071210579\;\allowbreak 8575788402\;\allowbreak 8484231943\;\allowbreak 0315361159\;\allowbreak 3692777212\;\allowbreak 6144455747\;\allowbreak 7110885045\;\allowbreak 7782299084\;\allowbreak 4354018311\;\allowbreak 2919633774\;\allowbreak 1607324516\;\allowbreak 7853509664\;\allowbreak 2929806714\;\allowbreak 1403865717\;\allowbreak 1922685656\;\allowbreak 1546286876\;\allowbreak 9074262461\;\allowbreak 8514750762\;\allowbreak 9704984740\;\allowbreak 5900305188\;\allowbreak 1993896236\;\allowbreak 0122075279\;\allowbreak 7558494404\;\allowbreak 8830111902\;\allowbreak 3397761953\;\allowbreak 2044760935\;\allowbreak 9104781281\;\allowbreak 7904374364\;\allowbreak 1912512716\;\allowbreak 1749745676\;\allowbreak 5005086469\;\allowbreak 9898270600\;\allowbreak 2034587995\;\allowbreak 9308240081\;\allowbreak 3835198372\;\allowbreak 3296032553\;\allowbreak 4079348931\;\allowbreak 8413021363\;\allowbreak 1739572736\;\allowbreak 5208545269\;\allowbreak 5829094608\;\allowbreak 3418107833\;\allowbreak 1637843336\;\allowbreak 7243133265\;\allowbreak 5137334689\;\allowbreak 7253306205\;\allowbreak 4933875890\;\allowbreak 1322482197\;\allowbreak 3550556052\;\allowbreak 8992878942\;\allowbreak 0142421159\;\allowbreak 7151576805\;\allowbreak 6968463886\;\allowbreak 0630722278\;\allowbreak 7385554425\;\allowbreak 2288911495\;\allowbreak 4221770091\;\allowbreak 5564598168\;\allowbreak 8708036622\;\allowbreak 5839267548\;\allowbreak 3214649033\;\allowbreak 5707019328\;\allowbreak 5859613428\;\allowbreak 2807731434\;\allowbreak 3845371312\;\allowbreak 3092573753\;\allowbreak 8148524923\;\allowbreak 7029501525\;\allowbreak 9409969481\;\allowbreak 1800610376\;\allowbreak 3987792472\;\allowbreak 0244150559\;\allowbreak 5116988809\;\allowbreak 7660223804\;\allowbreak 6795523906\;\allowbreak 4089521871\;\allowbreak 8209562563\;\allowbreak 5808748728\;\allowbreak 3825025432\;\allowbreak 3499491353\;\allowbreak 00\underline{10172939}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\endgroup

\begingroup\small\raggedright\interlinepenalty=10000 
\par\noindent\SourceLeaf{444}\hangindent=3em\hangafter=1\makebox[2.4em][r]{991}\enspace $1009081735\;\allowbreak 6205852674\;\allowbreak 0665993945\;\allowbreak 5095862764\;\allowbreak 8839556004\;\allowbreak 0363269424\;\allowbreak 8234106962\;\allowbreak 6639757820\;\allowbreak 3834510595\;\allowbreak 3582240161\;\allowbreak 4530776992\;\allowbreak 9364278506\;\allowbreak 5590312815\;\allowbreak 3380423814\;\allowbreak 3289606458\;\allowbreak 1231079717\;\allowbreak 4571140262\;\allowbreak 3612512613\;\allowbreak 5216952573\;\allowbreak 1584258324\;\allowbreak 9243188698\;\allowbreak 9845610494\;\allowbreak 4500504540\;\allowbreak 8678102926\;\allowbreak 3370332996\;\allowbreak 9727547931\;\allowbreak 3824419778\;\allowbreak 0020181634\;\allowbreak 7124117053\;\allowbreak 4813319878\;\allowbreak 9101917255\;\allowbreak 2976791120\;\allowbreak 0807265388\;\allowbreak 4964682139\;\allowbreak 2532795156\;\allowbreak 4076690211\;\allowbreak 9071644803\;\allowbreak 2290615539\;\allowbreak 8587285570\;\allowbreak 1311806256\;\allowbreak 3067608476\;\allowbreak 2865792129\;\allowbreak 1624621594\;\allowbreak 3491422805\;\allowbreak 2472250252\;\allowbreak 2704339051\;\allowbreak 4631685166\;\allowbreak \mathord{.}\!4984863773\;\allowbreak 9656912209\;\allowbreak 88900\underline{10090}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{997}\enspace $1003009027\;\allowbreak 0812437311\;\allowbreak 9358074222\;\allowbreak 6680040120\;\allowbreak 3610832497\;\allowbreak 4924774322\;\allowbreak 9689067201\;\allowbreak 6048144433\;\allowbreak 2998996990\;\allowbreak 9729187562\;\allowbreak 6880641925\;\allowbreak 7773319959\;\allowbreak 8796389167\;\allowbreak 5025075225\;\allowbreak 6770310932\;\allowbreak 7983951855\;\allowbreak 566700\underline{1003}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\endgroup

\clearpage
\SourceLeaf{445}%
\pdfbookmark[0]{Table of the Frequency of Prime Numbers}{en-prime-frequency-table}\hypertarget{en-prime-frequency-table}{}\zlabel{en-prime-frequency-table}
\GaussNewcommand{\BookRunningTitle}{Table of the Frequency of Prime Numbers}
\begin{center}
{\large TABLE OF THE}\\[3pt]
{\large FREQUENCY OF PRIME NUMBERS.}
\end{center}

\begingroup\fontsize{10}{10.5}\selectfont\setlength{\tabcolsep}{1.45pt}
\GaussNewcommand{\arraystretch}{1.0}\centering
\noindent\begin{tabular}{@{}rr|rr|rr|rr|rr|rr|rr|rr|rr|rr@{}}\hline
\SourceLeaf{446}1 & 168 & 51 & 89 & 101 & 81 & 151 & 85 & 201 & 77 & 251 & 71 & 301 & 85 & 351 & 74 & 401 & 70 & 451 & 92 \\
2 & 135 & 52 & 97 & 102 & 93 & 152 & 90 & 202 & 87 & 252 & 88 & 302 & 83 & 352 & 80 & 402 & 71 & 452 & 76 \\
3 & 127 & 53 & 89 & 103 & 87 & 153 & 88 & 203 & 78 & 253 & 78 & 303 & 72 & 353 & 82 & 403 & 76 & 453 & 63 \\
4 & 120 & 54 & 92 & 104 & 80 & 154 & 77 & 204 & 78 & 254 & 81 & 304 & 84 & 354 & 79 & 404 & 75 & 454 & 72 \\
5 & 119 & 55 & 90 & 105 & 91 & 155 & 84 & 205 & 77 & 255 & 76 & 305 & 88 & 355 & 87 & 405 & 70 & 455 & 74 \\
6 & 114 & 56 & 93 & 106 & 82 & 156 & 85 & 206 & 85 & 256 & 87 & 306 & 80 & 356 & 79 & 406 & 83 & 456 & 82 \\
7 & 117 & 57 & 99 & 107 & 92 & 157 & 76 & 207 & 83 & 257 & 72 & 307 & 82 & 357 & 67 & 407 & 67 & 457 & 73 \\
8 & 107 & 58 & 91 & 108 & 76 & 158 & 88 & 208 & 87 & 258 & 78 & 308 & 73 & 358 & 80 & 408 & 81 & 458 & 77 \\
9 & 110 & 59 & 90 & 109 & 91 & 159 & 87 & 209 & 85 & 259 & 86 & 309 & 76 & 359 & 83 & 409 & 79 & 459 & 75 \\
10 & 112 & 60 & 94 & 110 & 88 & 160 & 85 & 210 & 88 & 260 & 76 & 310 & 80 & 360 & 71 & 410 & 82 & 460 & 68 \\[1pt]
11 & 106 & 61 & 88 & 111 & 83 & 161 & 85 & 211 & 84 & 261 & 77 & 311 & 79 & 361 & 68 & 411 & 73 & 461 & 77 \\
12 & 103 & 62 & 87 & 112 & 84 & 162 & 84 & 212 & 86 & 262 & 73 & 312 & 69 & 362 & 79 & 412 & 81 & 462 & 69 \\
13 & 109 & 63 & 88 & 113 & 81 & 163 & 81 & 213 & 69 & 263 & 79 & 313 & 86 & 363 & 76 & 413 & 74 & 463 & 74 \\
14 & 105 & 64 & 93 & 114 & 88 & 164 & 83 & 214 & 81 & 264 & 84 & 314 & 86 & 364 & 84 & 414 & 69 & 464 & 77 \\
15 & 102 & 65 & 80 & 115 & 82 & 165 & 77 & 215 & 86 & 265 & 80 & 315 & 76 & 265 & 77 & 415 & 90 & 465 & 85 \\
16 & 108 & 66 & 98 & 116 & 93 & 166 & 80 & 216 & 74 & 266 & 78 & 316 & 77 & 366 & 77 & 416 & 80 & 466 & 74 \\
17 & 98 & 67 & 84 & 117 & 81 & 167 & 81 & 217 & 76 & 267 & 87 & 317 & 84 & 367 & 85 & 417 & 67 & 467 & 69 \\
18 & 104 & 68 & 99 & 118 & 90 & 168 & 83 & 218 & 80 & 268 & 94 & 318 & 84 & 368 & 79 & 418 & 82 & 468 & 83 \\
19 & 94 & 69 & 80 & 119 & 79 & 169 & 73 & 219 & 84 & 269 & 75 & 319 & 81 & 369 & 72 & 419 & 85 & 469 & 85 \\
20 & 102 & 70 & 81 & 120 & 87 & 170 & 87 & 220 & 91 & 270 & 78 & 320 & 86 & 370 & 68 & 420 & 75 & 470 & 72 \\[1pt]
21 & 98 & 71 & 98 & 121 & 88 & 171 & 87 & 221 & 78 & 271 & 84 & 321 & 79 & 371 & 70 & 421 & 75 & 471 & 87 \\
22 & 104 & 72 & 95 & 122 & 86 & 172 & 81 & 222 & 80 & 272 & 78 & 322 & 80 & 372 & 76 & 422 & 73 & 472 & 78 \\
23 & 100 & 73 & 90 & 123 & 88 & 173 & 89 & 223 & 81 & 273 & 83 & 323 & 81 & 373 & 81 & 423 & 77 & 473 & 73 \\
24 & 104 & 74 & 83 & 124 & 88 & 174 & 79 & 224 & 80 & 274 & 71 & 324 & 71 & 374 & 73 & 424 & 83 & 474 & 78 \\
25 & 94 & 75 & 92 & 125 & 83 & 175 & 83 & 225 & 83 & 275 & 80 & 325 & 87 & 375 & 82 & 425 & 81 & 475 & 80 \\
26 & 98 & 76 & 91 & 126 & 84 & 176 & 75 & 226 & 84 & 276 & 83 & 326 & 85 & 376 & 85 & 426 & 74 & 476 & 86 \\
27 & 101 & 77 & 83 & 127 & 83 & 177 & 95 & 227 & 76 & 277 & 83 & 327 & 73 & 377 & 80 & 427 & 71 & 477 & 75 \\
28 & 94 & 78 & 95 & 128 & 86 & 178 & 73 & 228 & 80 & 278 & 74 & 328 & 86 & 378 & 71 & 428 & 78 & 478 & 69 \\
29 & 98 & 79 & 84 & 129 & 89 & 179 & 89 & 229 & 89 & 279 & 81 & 329 & 73 & 379 & 77 & 429 & 71 & 479 & 85 \\
30 & 92 & 80 & 91 & 130 & 83 & 180 & 94 & 230 & 88 & 280 & 73 & 330 & 81 & 380 & 83 & 430 & 89 & 480 & 71 \\[1pt]
31 & 95 & 81 & 88 & 131 & 85 & 181 & 71 & 231 & 84 & 281 & 87 & 331 & 80 & 381 & 72 & 431 & 76 & 481 & 77 \\
32 & 92 & 82 & 92 & 132 & 83 & 182 & 79 & 232 & 78 & 282 & 85 & 332 & 82 & 382 & 76 & 432 & 79 & 482 & 78 \\
33 & 106 & 83 & 89 & 133 & 87 & 183 & 91 & 233 & 76 & 283 & 77 & 333 & 72 & 383 & 74 & 433 & 84 & 483 & 82 \\
34 & 100 & 84 & 84 & 134 & 82 & 184 & 79 & 234 & 71 & 284 & 72 & 334 & 80 & 384 & 81 & 434 & 80 & 484 & 75 \\
35 & 94 & 85 & 87 & 135 & 80 & 185 & 83 & 235 & 87 & 285 & 90 & 335 & 77 & 385 & 78 & 435 & 85 & 485 & 65 \\
36 & 92 & 86 & 85 & 136 & 89 & 186 & 91 & 236 & 73 & 286 & 77 & 336 & 77 & 386 & 80 & 436 & 82 & 486 & 63 \\
37 & 99 & 87 & 88 & 137 & 96 & 187 & 79 & 237 & 76 & 287 & 71 & 337 & 84 & 387 & 78 & 437 & 73 & 487 & 82 \\
38 & 94 & 88 & 93 & 138 & 80 & 188 & 87 & 238 & 73 & 288 & 71 & 338 & 80 & 388 & 69 & 438 & 70 & 488 & 78 \\
39 & 90 & 89 & 76 & 139 & 85 & 189 & 80 & 239 & 87 & 289 & 85 & 339 & 77 & 389 & 75 & 439 & 75 & 489 & 83 \\
40 & 96 & 90 & 94 & 140 & 84 & 190 & 88 & 240 & 79 & 290 & 84 & 340 & 68 & 390 & 84 & 440 & 75 & 490 & 78 \\[1pt]
41 & 88 & 91 & 89 & 141 & 87 & 191 & 75 & 241 & 80 & 291 & 84 & 341 & 84 & 391 & 81 & 441 & 79 & 491 & 78 \\
42 & 101 & 92 & 85 & 142 & 87 & 192 & 81 & 242 & 91 & 292 & 77 & 342 & 77 & 392 & 79 & 442 & 72 & 492 & 76 \\
43 & 102 & 93 & 97 & 143 & 82 & 193 & 89 & 243 & 76 & 293 & 78 & 343 & 77 & 393 & 86 & 443 & 85 & 493 & 67 \\
44 & 85 & 94 & 86 & 144 & 77 & 194 & 84 & 244 & 77 & 294 & 68 & 344 & 80 & 394 & 87 & 444 & 88 & 494 & 82 \\
45 & 96 & 95 & 87 & 145 & 79 & 195 & 74 & 245 & 78 & 295 & 85 & 345 & 80 & 395 & 75 & 445 & 82 & 495 & 80 \\
46 & 86 & 96 & 95 & 146 & 85 & 196 & 85 & 246 & 80 & 296 & 75 & 346 & 76 & 396 & 72 & 446 & 68 & 496 & 87 \\
47 & 90 & 97 & 84 & 147 & 84 & 197 & 76 & 247 & 84 & 297 & 82 & 347 & 80 & 397 & 75 & 447 & 68 & 497 & 68 \\
48 & 95 & 98 & 82 & 148 & 83 & 198 & 87 & 248 & 79 & 298 & 73 & 348 & 82 & 398 & 75 & 448 & 73 & 498 & 81 \\
49 & 89 & 99 & 87 & 149 & 83 & 199 & 96 & 249 & 88 & 299 & 73 & 349 & 77 & 399 & 82 & 449 & 70 & 499 & 72 \\
50 & 98 & 100 & 87 & 150 & 91 & 200 & 77 & 250 & 80 & 300 & 78 & 350 & 82 & 400 & 81 & 450 & 80 & 500 & 81 \\
\hline\end{tabular}\par\endgroup

\clearpage
\begingroup\fontsize{10}{10.5}\selectfont\setlength{\tabcolsep}{1.45pt}
\GaussNewcommand{\arraystretch}{1.0}\centering
\noindent\begin{tabular}{@{}rr|rr|rr|rr|rr|rr|rr|rr|rr|rr@{}}\hline
\SourceLeaf{447}501 & 78 & 551 & 79 & 601 & 75 & 651 & 61 & 701 & 75 & 751 & 68 & 801 & 85 & 851 & 70 & 901 & 74 & 951 & 76 \\
502 & 74 & 552 & 75 & 602 & 73 & 652 & 74 & 702 & 71 & 752 & 85 & 802 & 66 & 852 & 77 & 902 & 73 & 952 & 70 \\
503 & 67 & 553 & 71 & 603 & 83 & 653 & 85 & 703 & 81 & 753 & 73 & 803 & 70 & 853 & 74 & 903 & 70 & 953 & 78 \\
504 & 76 & 554 & 80 & 604 & 76 & 654 & 69 & 704 & 71 & 754 & 71 & 804 & 69 & 854 & 66 & 904 & 63 & 954 & 65 \\
505 & 76 & 555 & 77 & 605 & 73 & 655 & 78 & 705 & 87 & 755 & 83 & 805 & 78 & 855 & 71 & 905 & 81 & 955 & 73 \\
506 & 83 & 556 & 61 & 606 & 74 & 656 & 73 & 706 & 68 & 756 & 70 & 806 & 79 & 856 & 73 & 906 & 70 & 956 & 76 \\
507 & 76 & 557 & 88 & 607 & 72 & 657 & 71 & 707 & 82 & 757 & 66 & 807 & 68 & 857 & 78 & 907 & 80 & 957 & 58 \\
508 & 71 & 558 & 68 & 608 & 78 & 658 & 70 & 708 & 74 & 758 & 68 & 808 & 70 & 858 & 76 & 908 & 80 & 958 & 69 \\
509 & 76 & 559 & 74 & 609 & 78 & 659 & 79 & 709 & 77 & 759 & 79 & 809 & 69 & 859 & 69 & 909 & 79 & 959 & 77 \\
510 & 75 & 560 & 77 & 610 & 80 & 660 & 73 & 710 & 77 & 760 & 77 & 810 & 78 & 860 & 71 & 910 & 82 & 960 & 69 \\[1pt]
511 & 72 & 561 & 86 & 611 & 73 & 661 & 83 & 711 & 78 & 761 & 77 & 811 & 78 & 861 & 77 & 911 & 62 & 961 & 68 \\
512 & 82 & 562 & 61 & 612 & 71 & 662 & 70 & 712 & 76 & 762 & 80 & 812 & 72 & 862 & 74 & 912 & 81 & 962 & 88 \\
513 & 70 & 563 & 83 & 613 & 76 & 663 & 74 & 713 & 72 & 763 & 68 & 813 & 69 & 863 & 83 & 913 & 71 & 963 & 71 \\
514 & 77 & 564 & 67 & 614 & 79 & 664 & 77 & 714 & 73 & 764 & 79 & 814 & 72 & 864 & 60 & 914 & 54 & 964 & 74 \\
515 & 81 & 565 & 77 & 615 & 71 & 665 & 77 & 715 & 66 & 765 & 72 & 815 & 78 & 865 & 80 & 915 & 73 & 965 & 74 \\
516 & 66 & 566 & 78 & 616 & 75 & 666 & 77 & 716 & 83 & 766 & 82 & 816 & 69 & 866 & 80 & 916 & 70 & 966 & 70 \\
517 & 85 & 567 & 72 & 617 & 85 & 667 & 73 & 717 & 69 & 767 & 78 & 817 & 75 & 867 & 68 & 917 & 72 & 967 & 73 \\
518 & 83 & 568 & 72 & 618 & 81 & 668 & 73 & 718 & 65 & 768 & 68 & 818 & 75 & 868 & 78 & 918 & 79 & 968 & 66 \\
519 & 76 & 569 & 71 & 619 & 67 & 669 & 66 & 719 & 67 & 769 & 77 & 819 & 62 & 869 & 80 & 919 & 75 & 969 & 75 \\
520 & 78 & 570 & 80 & 620 & 73 & 670 & 74 & 720 & 74 & 770 & 74 & 820 & 83 & 870 & 73 & 920 & 71 & 970 & 73 \\[1pt]
521 & 73 & 571 & 85 & 621 & 77 & 671 & 75 & 721 & 78 & 771 & 77 & 821 & 75 & 871 & 79 & 921 & 72 & 971 & 76 \\
522 & 83 & 572 & 72 & 622 & 70 & 672 & 76 & 722 & 77 & 772 & 75 & 822 & 72 & 872 & 58 & 922 & 72 & 972 & 78 \\
523 & 79 & 573 & 85 & 623 & 74 & 673 & 76 & 723 & 73 & 773 & 70 & 823 & 84 & 873 & 76 & 923 & 72 & 973 & 74 \\
524 & 69 & 574 & 72 & 624 & 75 & 674 & 77 & 724 & 86 & 774 & 76 & 824 & 78 & 874 & 65 & 924 & 81 & 974 & 63 \\
525 & 77 & 575 & 70 & 625 & 68 & 675 & 69 & 725 & 75 & 775 & 72 & 825 & 71 & 875 & 75 & 925 & 76 & 975 & 85 \\
526 & 79 & 576 & 77 & 626 & 69 & 676 & 75 & 726 & 69 & 776 & 67 & 826 & 81 & 876 & 80 & 926 & 80 & 976 & 70 \\
527 & 84 & 577 & 78 & 627 & 70 & 677 & 74 & 727 & 76 & 777 & 70 & 827 & 78 & 877 & 75 & 927 & 74 & 977 & 66 \\
528 & 72 & 578 & 77 & 628 & 70 & 678 & 63 & 728 & 75 & 778 & 76 & 828 & 69 & 878 & 67 & 928 & 63 & 978 & 60 \\
529 & 70 & 579 & 76 & 629 & 71 & 679 & 82 & 729 & 76 & 779 & 81 & 829 & 69 & 879 & 68 & 929 & 70 & 979 & 80 \\
530 & 78 & 580 & 77 & 630 & 75 & 680 & 83 & 730 & 75 & 780 & 71 & \({}^{\mathord{\cdot}}\!830\) & 68 & 880 & 75 & 930 & 80 & 980 & 65 \\[1pt]
531 & 80 & 581 & 73 & 631 & 67 & 681 & 75 & 731 & 69 & 781 & 70 & 831 & 76 & 881 & 80 & 931 & 69 & 981 & 67 \\
532 & 68 & 582 & 79 & 632 & 81 & 682 & 78 & 732 & 76 & 782 & 82 & 832 & 79 & 882 & 69 & 932 & 69 & 982 & 75 \\
533 & 79 & 583 & 73 & 633 & 77 & 683 & 66 & 733 & 71 & 783 & 68 & 833 & 82 & 883 & 72 & 933 & 76 & 983 & 70 \\
534 & 74 & 584 & 78 & 634 & 70 & 684 & 78 & 734 & 75 & 784 & 74 & 834 & 68 & 884 & 73 & 934 & 68 & 984 & 70 \\
535 & 72 & 585 & 72 & 635 & 82 & 685 & 72 & 735 & 74 & 785 & 75 & 835 & 67 & 885 & 69 & 935 & 81 & 985 & 74 \\
536 & 71 & 586 & 81 & 636 & 78 & 686 & 74 & 736 & 79 & 786 & 77 & 836 & 73 & 886 & 77 & 936 & 68 & 986 & 76 \\
537 & 87 & 587 & 79 & 637 & 73 & 687 & 74 & 737 & 69 & 787 & 70 & 837 & 71 & 887 & 76 & 937 & 71 & 987 & 76 \\
538 & 67 & 588 & 87 & 638 & 74 & 688 & 82 & 738 & 78 & 788 & 73 & 838 & 64 & 888 & 71 & 938 & 71 & 988 & 63 \\
539 & 78 & 589 & 73 & 639 & 59 & 689 & 74 & 739 & 70 & 789 & 80 & 839 & 80 & 889 & 77 & 939 & 72 & 989 & 71 \\
540 & 71 & 590 & 68 & 640 & 72 & 690 & 79 & 740 & 81 & 790 & 68 & 840 & 69 & 890 & 68 & 940 & 68 & 990 & 72 \\[1pt]
541 & 73 & 591 & 71 & 641 & 77 & 691 & 60 & 741 & 67 & 791 & 78 & 841 & 70 & 891 & 68 & 941 & 74 & 991 & 71 \\
542 & 77 & 592 & 67 & 642 & 71 & 692 & 79 & 742 & 74 & 792 & 71 & 842 & 69 & 892 & 80 & 942 & 79 & 992 & 79 \\
543 & 78 & 593 & 80 & 643 & 68 & 693 & 77 & 743 & 73 & 793 & 82 & 843 & 83 & 893 & 69 & 943 & 72 & 993 & 65 \\
544 & 81 & 594 & 77 & 644 & 70 & 694 & 73 & 744 & 67 & 794 & 71 & 844 & 68 & 894 & 72 & 944 & 76 & 994 & 68 \\
545 & 68 & 595 & 78 & 645 & 86 & 695 & 76 & 745 & 64 & 795 & 73 & 845 & 78 & 895 & 74 & 945 & 73 & 995 & 78 \\
546 & 68 & 596 & 77 & 646 & 75 & 696 & 77 & 746 & 67 & 796 & 79 & 846 & 70 & 896 & 80 & 946 & 66 & 996 & 69 \\
547 & 73 & 597 & 79 & 647 & 74 & 697 & 73 & 747 & 76 & 797 & 77 & 847 & 69 & 897 & 64 & 947 & 72 & 997 & 69 \\
548 & 76 & 598 & 73 & 648 & 79 & 698 & 79 & 748 & 71 & 798 & 72 & 848 & 77 & 898 & 75 & 948 & 66 & 998 & 83 \\
549 & 77 & 599 & 72 & 649 & 73 & 699 & 62 & 749 & 76 & 799 & 71 & 849 & 75 & 899 & 76 & 949 & 67 & 999 & 74 \\
550 & 78 & 600 & 73 & 650 & 84 & 700 & 72 & 750 & 72 & 800 & 81 & 850 & 68 & 900 & 61 & 950 & 75 & 1000 & 65 \\
\hline\end{tabular}\par\endgroup

\clearpage
\noindent\begin{minipage}{\linewidth}\centering
\SourceLeaf{448}
\pdfbookmark[1]{1000000...1100000}{en-primefreq-1000000}
\(1000000\mathinner{.\,.\,.}1100000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $0$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ &  \\ \hline
$1$ & $1$ &  &  &  &  &  &  &  &  &  & $1$ \\
$2$ &  & $1$ &  &  &  & $1$ &  & $1$ & $1$ &  & $4$ \\
$3$ &  & $4$ & $2$ & $2$ & $3$ & $1$ & $2$ & $3$ & $3$ & $1$ & $21$ \\
$4$ & $\mathord{.}\!2$ & $8$ & $5$ & $4$ & $3$ & $6$ & $9$ & $4$ & $5$ & $8$ & $54$ \\
$5$ & $11$ & $10$ & $8$ & $18$ & $12$ & $10$ & $10$ & $12$ & $15$ & $8$ & $114$ \\
$6$ & $14$ & $14$ & $18$ & $21$ & $\mathord{\cdot}\!16$ & $22$ & $19$ & $15$ & $17$ & $15$ & $171$ \\
$7$ & $26$ & $17$ & $23$ & $23$ & $24$ & $24$ & $17$ & $22$ & $20$ & $21$ & $217$ \\
$8$ & $19$ & $19$ & $21$ & $7$ & $14$ & $15$ & $20$ & $17$ & $15$ & $17$ & $164$ \\
$9$ & $11$ & $13$ & $9$ & $13$ & $14$ & $14$ & $12$ & $13$ & $11$ & $16$ & $126$ \\
$10$ & $8$ & $6$ & $8$ & $5$ & $9$ & $5$ & $5$ & $9$ & $7$ & $9$ & $71$ \\
$11$ & $6$ & $6$ & $4$ & $6$ & $3$ & $1$ & $3$ & $1$ & $4$ & $5$ & $39$ \\
$12$ & $1$ & $1$ & $2$ & $1$ & $1$ & $1$ & $2$ & $2$ & $1$ &  & $12$ \\
$13$ & $1$ & $1$ &  &  & $1$ &  & $1$ & $1$ & $1$ &  & $6$ \\
$14$ &  &  &  &  &  &  &  &  &  &  &  \\
$15$ &  &  &  &  &  &  &  &  &  &  &  \\
$16$ &  &  &  &  &  &  &  &  &  &  &  \\
\hline
 & $752$ & $719$ & $732$ & $700$ & $731$ & $698$ & $713$ & $722$ & $706$ & $737$ & $7210$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=7212{,}99\]
\end{minipage}\par

\par\medskip
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{1100000...1200000}{en-primefreq-1100000}
\(1100000\mathinner{.\,.\,.}1200000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $0$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ &  \\ \hline
$0$ &  &  &  &  &  &  &  &  &  &  & $0$ \\
$1$ &  &  &  &  & $1$ &  &  &  &  &  & $1$ \\
$2$ &  &  & $1$ &  &  &  & $1$ & $1$ &  & $2$ & $5$ \\
$3$ & $4$ & $3$ & $3$ & $3$ & $3$ & $3$ & $3$ & $2$ &  & $1$ & $25$ \\
$4$ & $5$ & $6$ & $7$ & $5$ & $9$ & $4$ & $4$ & $5$ & $6$ & $6$ & $57$ \\
$5$ & $8$ & $13$ & $10$ & $12$ & $11$ & $11$ & $9$ & $12$ & $12$ & $9$ & $107$ \\
$6$ & $14$ & $20$ & $17$ & $20$ & $17$ & $17$ & $18$ & $16$ & $17$ & $14$ & $170$ \\
$7$ & $21$ & $19$ & $22$ & $19$ & $21$ & $21$ & $20$ & $18$ & $29$ & $27$ & $217$ \\
$8$ & $22$ & $13$ & $10$ & $12$ & $18$ & $20$ & $17$ & $19$ & $9$ & $20$ & $160$ \\
$9$ & $13$ & $14$ & $16$ & $17$ & $7$ & $11$ & $16$ & $14$ & $12$ & $11$ & $131$ \\
$10$ & $9$ & $6$ & $10$ & $10$ & $8$ & $9$ & $6$ & $8$ & $3$ & $8$ & $77$ \\
$11$ & $1$ & $4$ & $2$ & $2$ & $2$ & $1$ & $4$ & $5$ & $9$ & $2$ & $32$ \\
$12$ & $1$ & $1$ & $1$ &  & $2$ & $3$ & $1$ &  & $2$ &  & $11$ \\
$13$ & $1$ & $1$ & $1$ &  &  &  & $1$ &  & $1$ &  & $5$ \\
$14$ & $1$ &  &  &  & $1$ &  &  &  &  &  & $2$ \\
\hline
 & $736$ & $710$ & $716$ & $713$ & $697$ & $725$ & $729$ & $723$ & $735$ & $710$ & $7194$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=7165{,}911\]
\end{minipage}\par

\clearpage
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{1200000...1300000}{en-primefreq-1200000}
\(1200000\mathinner{.\,.\,.}1300000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $0$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ &  \\ \hline
$0$ &  &  &  &  &  &  &  &  &  &  &  \\
$1$ &  &  &  &  &  &  &  & $1$ & $1$ &  & $2$ \\
$2$ & $2$ &  & $2$ & $1$ &  &  &  &  &  & $1$ & $6$ \\
$3$ & $3$ & $2$ & $4$ & $5$ & $4$ & $3$ & $1$ & $4$ & $3$ & $3$ & $32$ \\
$4$ & $7$ & $7$ & $7$ & $3$ & $5$ & $7$ & $12$ & $2$ & $3$ & $10$ & $63$ \\
$5$ & $15$ & $12$ & $12$ & $15$ & $10$ & $14$ & $9$ & $15$ & $6$ & $12$ & $120$ \\
$6$ & $16$ & $14$ & $13$ & $19$ & $17$ & $16$ & $16$ & $15$ & $20$ & $14$ & $160$ \\
$7$ & $24$ & $15$ & $25$ & $24$ & $21$ & $20$ & $15$ & $22$ & $24$ & $24$ & $214$ \\
$8$ & $17$ & $19$ & $16$ & $11$ & $17$ & $15$ & $22$ & $18$ & $19$ & $14$ & $168$ \\
$9$ & $8$ & $12$ & $7$ & $10$ & $12$ & $13$ & $14$ & $13$ & $13$ & $9$ & $111$ \\
$10$ & $3$ & $11$ & $10$ & $8$ & $10$ & $4$ & $5$ & $3$ & $9$ & $10$ & $73$ \\
$11$ & $3$ & $6$ & $3$ & $2$ & $3$ & $5$ & $3$ & $6$ & $1$ & $3$ & $35$ \\
$12$ & $\mathord{\cdot}\!1$ & $1$ & $1$ &  &  & $1$ & $3$ & $1$ & $1$ &  & $9$ \\
$13$ & $1$ & $1$ &  & $1$ &  & $2$ &  &  &  &  & $5$ \\
$14$ &  &  &  & $1$ &  &  &  &  &  &  & $1$ \\
$16$ &  &  &  &  & $1$ &  &  &  &  &  & $1$ \\
\hline
 & $676$ & $744$ & $693$ & $693$ & $724$ & $713$ & $718$ & $709$ & $722$ & $689$ & $7081$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=7123{,}35\]
\end{minipage}\par

\par\medskip
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{1300000...1400000}{en-primefreq-1300000}
\(1300000\mathinner{.\,.\,.}1400000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $0$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ &  \\ \hline
$1$ &  &  &  &  &  & $1$ &  &  &  &  & $1$ \\
$2$ &  & $1$ & $1$ &  & $1$ & $1$ & $1$ & $2$ & $1$ & $1$ & $9$ \\
$3$ & $3$ & $1$ & $1$ & $3$ & $2$ & $2$ & $2$ &  & $5$ &  & $19$ \\
$4$ & $3$ & $10$ & $7$ & $11$ & $6$ & $8$ & $7$ & $6$ & $6$ & $5$ & $69$ \\
$5$ & $17$ & $13$ & $11$ & $11$ & $15$ & $12$ & $8$ & $8$ & $14$ & $10$ & $119$ \\
$6$ & $15$ & $14$ & $17$ & $14$ & $20$ & $18$ & $23$ & $17$ & $16$ & $19$ & $173$ \\
$7$ & $22$ & $18$ & $26$ & $18$ & $21$ & $16$ & $16$ & $28$ & $19$ & $23$ & $207$ \\
$8$ & $14$ & $22$ & $14$ & $16$ & $14$ & $13$ & $21$ & $17$ & $15$ & $15$ & $161$ \\
$9$ & $17$ & $11$ & $12$ & $14$ & $12$ & $9$ & $12$ & $7$ & $13$ & $13$ & $120$ \\
$10$ & $5$ & $6$ & $2$ & $11$ & $5$ & $15$ & $5$ & $8$ & $6$ & $7$ & $70$ \\
$11$ & $4$ & $2$ & $7$ & $1$ & $1$ & $3$ & $3$ & $6$ & $3$ & $3$ & $33$ \\
$12$ &  & $1$ & $2$ & $1$ & $2$ & $2$ & $2$ & $1$ & $1$ & $3$ & $15$ \\
$13$ &  & $1$ &  &  & $1$ &  &  &  & $1$ &  & $3$ \\
$14$ &  &  &  &  &  &  &  &  &  & $1$ & $1$ \\
\hline
 & $709$ & $702$ & $713$ & $705$ & $692$ & $713$ & $709$ & $723$ & $695$ & $737$ & $7098$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=7084{,}48\]
\end{minipage}\par

\clearpage
\noindent\begin{minipage}{\linewidth}\centering
\SourceLeaf{449}
\pdfbookmark[1]{1400000...1500000}{en-primefreq-1400000}
\(1400000\mathinner{.\,.\,.}1500000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $141$ & $142$ & $143$ & $144$ & $145$ & $146$ & $147$ & $148$ & $149$ & $150$ &  \\ \hline
$0$ &  &  &  &  &  &  &  &  &  &  & $0$ \\
$1$ &  &  & $1$ &  & $1$ & $1$ & $1$ &  &  & $1$ & $5$ \\
$2$ &  & $1$ & $1$ &  & $2$ &  &  &  & $2$ & $1$ & $7$ \\
$3$ & $3$ & $3$ & $0$ & $2$ & $1$ & $2$ & $2$ & $4$ & $2$ & $0$ & $19$ \\
$4$ & $8$ & $8$ & $8$ & $4$ & $6$ & $7$ & $9$ & $9$ & $5$ & $8$ & $72$ \\
$5$ & $17$ & $9$ & $7$ & $14$ & $13$ & $11$ & $14$ & $15$ & $16$ & $13$ & $129$ \\
$6$ & $21$ & $23$ & $20$ & $18$ & $20$ & $19$ & $11$ & $16$ & $16$ & $19$ & $183$ \\
$7$ & $17$ & $23$ & $18$ & $18$ & $13$ & $24$ & $18$ & $11$ & $15$ & $22$ & $179$ \\
$8$ & $12$ & $16$ & $28$ & $17$ & $24$ & $14$ & $17$ & $18$ & $23$ & $14$ & $183$ \\
$9$ & $12$ & $11$ & $4$ & $15$ & $6$ & $10$ & $13$ & $12$ & $7$ & $8$ & $98$ \\
$10$ & $7$ & $2$ & $7$ & $7$ & $9$ & $7$ & $8$ & $9$ & $8$ & $9$ & $73$ \\
$11$ & $2$ & $2$ & $2$ & $4$ & $2$ & $3$ & $6$ & $5$ & $4$ & $4$ & $34$ \\
$12$ & $1$ & $2$ & $3$ & $1$ & $2$ & $2$ & $1$ & $1$ & $2$ & $1$ & $16$ \\
$13$ &  &  & $1$ &  & $1$ &  &  &  &  &  & $2$ \\
\hline
 & $679$ & $680$ & $717$ & $723$ & $703$ & $701$ & $716$ & $705$ & $706$ & $698$ & $7028$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=7048{,}78186\]
\end{minipage}\par

\par\medskip
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{1500000...1600000}{en-primefreq-1500000}
\(1500000\mathinner{.\,.\,.}1600000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $151$ & $152$ & $153$ & $154$ & $155$ & $156$ & $157$ & $158$ & $159$ & $160$ &  \\ \hline
$0$ &  &  &  &  &  &  &  &  &  &  & $0$ \\
$1$ &  &  &  &  &  & $1$ & $1$ &  &  &  & $2$ \\
$2$ &  &  & $1$ & $1$ & $2$ &  & $2$ &  & $1$ & $3$ & $10$ \\
$3$ & $2$ &  & $4$ & $2$ & $2$ & $3$ & $5$ & $3$ & $6$ & $1\mathord{.}$ & $28$ \\
$4$ & $8$ & $5$ & $5$ & $7$ & $9$ & $13$ & $6$ & $10$ & $7$ & $7$ & $77$ \\
$5$ & $8$ & $19$ & $9$ & $13$ & $11$ & $9$ & $12$ & $15$ & $11$ & $17$ & $124$ \\
$6$ & $16$ & $20$ & $25$ & $21$ & $20$ & $12$ & $26$ & $14$ & $23$ & $22$ & $199$ \\
$7$ & $19$ & $21$ & $18$ & $19$ & $18$ & $15$ & $12$ & $19$ & $11$ & $20$ & $172$ \\
$8$ & $19$ & $12$ & $15$ & $18$ & $15$ & $17$ & $10$ & $17$ & $15$ & $11$ & $149$ \\
$9$ & $16$ & $14$ & $16$ & $12$ & $8$ & $17$ & $15$ & $6$ & $11$ & $9$ & $124$ \\
$10$ & $8$ & $3$ & $5$ & $4$ & $9$ & $7$ & $5$ & $10$ & $10$ & $2$ & $63$ \\
$11$ &  & $5$ & $2$ & $2$ & $3$ & $3$ & $3$ & $2$ & $4$ & $5$ & $29$ \\
$12$ & $4$ &  &  & $1$ & $3$ & $1$ & $1$ & $4$ & $1$ & $2$ & $17$ \\
$13$ &  & $1$ &  &  &  & $2$ & $2$ &  &  & $1$ & $6$ \\
\hline
 & $731$ & $702$ & $691$ & $686$ & $698$ & $714$ & $680$ & $701$ & $693$ & $675$ & $6971$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=7015{,}78776\]
\end{minipage}\par

\clearpage
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{1600000...1700000}{en-primefreq-1600000}
\(1600000\mathinner{.\,.\,.}1700000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $161$ & $162$ & $163$ & $164$ & $165$ & $166$ & $167$ & $168$ & $169$ & $170$ &  \\ \hline
$0$ &  &  &  &  &  &  &  & $1$ &  &  & $1$ \\
$1$ &  &  &  &  &  & $2$ &  &  &  &  & $2$ \\
$2$ & $1$ & $3$ & $1$ &  & $1$ & $1$ & $2$ &  &  & $2$ & $11$ \\
$3$ & $3$ & $3$ & $3$ & $4$ & $4$ & $2$ & $2$ & $4$ & $4$ &  & $29$ \\
$4$ & $\mathord{\cdot}\!7$ & $4$ & $9$ & $7$ & $7$ & $10$ & $4$ & $4$ & $10$ & $6$ & $68$ \\
$5$ & $10$ & $11$ & $8$ & $12$ & $11$ & $11$ & $13$ & $12$ & $18$ & $14$ & $120$ \\
$6$ & $18$ & $22$ & $15$ & $19$ & $15$ & $11$ & $14$ & $19$ & $10$ & $16$ & $159$ \\
$7$ & $22$ & $15$ & $14$ & $21$ & $25$ & $18$ & $22$ & $24$ & $24$ & $18$ & $203$ \\
$8$ & $14$ & $23$ & $25$ & $15$ & $17$ & $16$ & $17$ & $15$ & $13$ & $19$ & $174$ \\
$9$ & $8$ & $12$ & $18$ & $12$ & $12$ & $21$ & $12$ & $8$ & $14$ & $13$ & $130$ \\
$10$ & $7$ & $2$ & $5$ & $8$ & $4$ & $6$ & $11$ & $7$ & $4$ & $9$ & $63$ \\
$11$ & $7$ & $3$ & $1$ & $1$ & $3$ & $1$ & $3$ & $2$ & $2$ & $3$ & $26$ \\
$12$ & $2$ & $1$ & $1$ & $1$ &  &  &  & $4$ &  &  & $9$ \\
$13$ & $1$ &  &  &  & $1$ &  &  &  & $1$ &  & $3$ \\
$14$ &  & $1$ &  &  &  &  &  &  &  &  & $1$ \\
$15$ &  &  &  &  &  & $1$ &  &  &  &  & $1$ \\
\hline
 & $719$ & $694$ & $710$ & $692$ & $692$ & $700$ & $716$ & $702$ & $675$ & $712$ & $7012$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=6985{,}13714\]
\end{minipage}\par

\par\medskip
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{1700000...1800000}{en-primefreq-1700000}
\(1700000\mathinner{.\,.\,.}1800000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $171$ & $172$ & $173$ & $174$ & $175$ & $176$ & $177$ & $178$ & $179$ & $180$ &  \\ \hline
$0$ &  &  &  &  &  &  &  &  &  &  & $0$ \\
$1$ &  &  &  & $1$ &  &  &  &  &  &  & $1$ \\
$2$ & $1$ &  &  &  &  & $2$ & $1$ &  &  & $1$ & $5$ \\
$3$ & $3$ & $4$ &  & $3$ & $3$ & $4$ & $3$ & $5$ & $3$ & $2$ & $30$ \\
$4$ & $7$ & $9$ & $6$ & $6$ & $5$ & $8$ & $6$ & $6$ & $10$ & $7$ & $70$ \\
$5$ & $13$ & $15$ & $19$ & $16$ & $12$ & $15$ & $21$ & $13$ & $13$ & $15$ & $152$ \\
$6$ & $17$ & $16$ & $22$ & $22$ & $20$ & $14$ & $15$ & $13$ & $18$ & $17$ & $174$ \\
$7$ & $23$ & $21$ & $22$ & $15$ & $22$ & $19$ & $19$ & $21$ & $17$ & $15$ & $194$ \\
$8$ & $11$ & $16$ & $11$ & $15$ & $16$ & $15$ & $13$ & $18$ & $19$ & $13$ & $147$ \\
$9$ & $18$ & $11$ & $8$ & $11$ & $15$ & $10$ & $12$ & $14$ & $10$ & $15$ & $124$ \\
$10$ & $3$ & $1$ & $8$ & $7$ & $2$ & $9$ & $6$ & $9$ & $5$ & $11$ & $61$ \\
$11$ & $1$ & $3$ & $3$ & $1$ & $3$ & $4$ & $4$ & $1$ & $4$ & $2$ & $26$ \\
$12$ & $2$ & $3$ &  & $1$ & $1$ &  &  &  & $1$ & $2$ & $10$ \\
$13$ & $1$ & $1$ & $1$ & $2$ &  &  &  &  &  &  & $5$ \\
$14$ &  &  &  &  &  &  &  &  &  &  &  \\
$15$ &  &  &  &  &  &  &  &  &  &  & $1$ \\
\hline
 & $695$ & $685$ & $691$ & $689$ & $706$ & $684$ & $679$ & $700$ & $689$ & $713$ & $6931$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=6956{,}53562\]
\end{minipage}\par

\clearpage
\noindent\begin{minipage}{\linewidth}\centering
\SourceLeaf{450}
\pdfbookmark[1]{1800000...1900000}{en-primefreq-1800000}
\(1800000\mathinner{.\,.\,.}1900000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $181$ & $182$ & $183$ & $184$ & $185$ & $186$ & $187$ & $188$ & $189$ & $190$ &  \\ \hline
$0$ &  &  &  &  &  &  &  &  &  &  &  \\
$1$ &  &  &  &  &  &  &  &  &  &  &  \\
$2$ & $1$ & $1$ & $2$ & $1$ &  & $2$ &  &  &  & $3$ & $10$ \\
$3$ & $3$ & $2$ & $1$ & $5$ & $1$ & $1$ & $1$ & $2$ & $3$ & $3$ & $22$ \\
$4$ & $6$ & $5$ & $10$ & $12$ & $7$ & $6$ & $5$ & $5$ & $8$ & $7$ & $71$ \\
$5$ & $14$ & $15$ & $10$ & $11$ & $11$ & $12$ & $19$ & $17$ & $12$ & $14$ & $135$ \\
$6$ & $13$ & $20$ & $14$ & $15$ & $21$ & $19$ & $16$ & $19$ & $23$ & $15$ & $175$ \\
$7$ & $25$ & $26$ & $18$ & $17$ & $21$ & $21$ & $20$ & $22$ & $19$ & $17$ & $206$ \\
$8$ & $15$ & $19$ & $13$ & $18$ & $22$ & $15$ & $19$ & $15$ & $11$ & $14$ & $161$ \\
$9$ & $10$ & $7$ & $19$ & $13$ & $9$ & $8$ & $10$ & $12$ & $10$ & $15$ & $113$ \\
$10$ & $9$ & $4$ & $8$ & $6$ & $6$ & $13$ & $4$ & $6$ & $8$ & $10$ & $74$ \\
$11$ & $2$ &  & $4$ &  &  & $3$ & $5$ & $2$ & $5$ & $2$ & $23$ \\
$12$ & $2$ & $1$ & $1$ & $2$ & $2$ &  & $1$ &  & $1$ &  & $10$ \\
$13$ &  &  &  &  &  &  &  &  &  &  &  \\
$14$ &  &  &  &  &  &  &  &  &  &  &  \\
\hline
 & $704$ & $672$ & $718$ & $674$ & $700$ & $707$ & $703$ & $689$ & $697$ & $691$ & $6955$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=6929{,}73917\]
\end{minipage}\par

\par\medskip
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{1900000...2000000}{en-primefreq-1900000}
\(1900000\mathinner{.\,.\,.}2000000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $191$ & $192$ & $193$ & $194$ & $195$ & $196$ & $197$ & $198$ & $199$ & $200$ &  \\ \hline
$0$ &  &  &  &  &  &  &  &  &  &  &  \\
$1$ & $1$ &  &  &  &  &  &  &  &  &  & $1$ \\
$2$ &  &  & $1$ &  &  & $1$ & $2$ &  & $1$ &  & $5$ \\
$3$ & $4$ & $3$ & $1$ & $2$ & $10$ & $1$ & $3$ & $4$ & $4$ & $2$ & $34$ \\
$4$ & $5$ & $4$ & $4$ & $6$ & $4$ & $9$ & $7$ & $10$ & $11$ & $7$ & $67$ \\
$5$ & $12$ & $18$ & $15$ & $18$ & $11$ & $12$ & $11$ & $16$ & $11$ & $12$ & $136$ \\
$6$ & $19$ & $20$ & $18$ & $16$ & $17$ & $24$ & $20$ & $20$ & $18$ & $10$ & $182$ \\
$7$ & $21$ & $20$ & $23$ & $27$ & $20$ & $16$ & $25$ & $17$ & $21$ & $31$ & $221$ \\
$8$ & $16$ & $10$ & $16$ & $14$ & $14$ & $18$ & $17$ & $15$ & $8$ & $20$ & $148$ \\
$9$ & $15$ & $14$ & $8$ & $8$ & $9$ & $12$ & $8$ & $8$ & $15$ & $6$ & $103$ \\
$10$ & $5$ & $6$ & $8$ & $6$ & $11$ & $4$ & $5$ & $5$ & $6$ & $6$ & $62$ \\
$11$ & $2$ & $4$ & $6$ & $2$ & $3$ & $2$ & $1$ & $3$ & $2$ & $5$ & $30$ \\
$12$ &  & $1$ &  & $1$ &  &  &  & $2$ & $1$ &  & $5$ \\
$13$ &  &  &  &  & $1$ &  & $1$ &  & $1$ &  & $3$ \\
$14$ &  &  &  &  &  & $1$ &  &  & $1$ & $1$ & $3$ \\
\hline
 & $689$ & $697$ & $711$ & $683$ & $692$ & $685$ & $673$ & $670$ & $688$ & $714$ & $6902$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=6904{,}54424\]
\end{minipage}\par

\clearpage
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{2000000...2100000}{en-primefreq-2000000}
\(2000000\mathinner{.\,.\,.}2100000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $201$ & $202$ & $203$ & $204$ & $205$ & $206$ & $207$ & $208$ & $209$ & $210$ &  \\ \hline
$0$ &  &  &  &  &  &  &  &  &  &  &  \\
$1$ &  &  &  &  & $2$ & $1$ &  &  &  &  & $3$ \\
$2$ &  &  & $2$ & $2$ & $1$ &  &  & $2$ & $2$ & $1$ & $10$ \\
$3$ & $3$ & $3$ & $5$ & $2$ & $2$ & $3$ & $4$ & $5$ & $2$ & $3$ & $32$ \\
$4$ & $7$ & $8$ & $9$ & $4$ & $8$ & $5$ & $6$ & $7$ & $9$ & $6$ & $69$ \\
$5$ & $13$ & $10$ & $9$ & $15$ & $13$ & $10$ & $12$ & $13$ & $9$ & $15$ & $119$ \\
$6$ & $25$ & $20$ & $13$ & $16$ & $26$ & $23$ & $25$ & $14$ & $17$ & $18$ & $197$ \\
$7$ & $10$ & $22$ & $23$ & $25$ & $13$ & $23$ & $18$ & $23$ & $25$ & $22$ & $204$ \\
$8$ & $13$ & $17$ & $15$ & $22$ & $12$ & $13$ & $12$ & $16$ & $18$ & $19$ & $157$ \\
$9$ & $16$ & $15$ & $11$ & $4$ & $11$ & $12$ & $11$ & $14$ & $11$ & $10$ & $115$ \\
$10$ & $10$ & $2$ & $8$ & $6$ & $11$ & $7$ & $7$ & $3$ & $3$ & $6$ & $63$ \\
$11$ & $2$ & $1$ & $5$ & $3$ &  & $1$ & $3$ & $3$ & $3$ &  & $21$ \\
$12$ &  & $2$ &  &  & $1$ & $2$ & $2$ &  & $1$ &  & $8$ \\
$13$ & $1$ &  &  & $1$ &  &  &  &  &  &  & $2$ \\
\hline
 & $705$ & $691$ & $693$ & $690$ & $671$ & $696$ & $694$ & $674$ & $686$ & $674$ & $6874$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=6880{,}780\]
\end{minipage}\par

\par\medskip
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{2100000...2200000}{en-primefreq-2100000}
\(2100000\mathinner{.\,.\,.}2200000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $211$ & $212$ & $213$ & $214$ & $215$ & $216$ & $217$ & $218$ & $219$ & $220$ &  \\ \hline
$0$ &  &  &  &  &  &  &  &  &  &  &  \\
$1$ &  & $1$ &  &  &  &  & $1$ &  &  &  & $2$ \\
$2$ & $1$ & $1$ & $1$ &  &  & $1$ & $1$ & $1$ & $1$ & $2$ & $9$ \\
$3$ & $5$ & $3$ & $3$ & $1$ & $4$ &  & $2$ & $3$ & $2$ & $4$ & $27$ \\
$4$ & $7$ & $7$ & $2$ & $13$ & $5$ & $3$ & $9$ & $6$ & $9$ & $8$ & $69$ \\
$5$ & $12$ & $14$ & $20$ & $16$ & $16$ & $12$ & $17$ & $13$ & $12$ & $14$ & $146$ \\
$6$ & $12$ & $20$ & $17$ & $14$ & $16$ & $25$ & $16$ & $23$ & $21$ & $19$ & $183$ \\
$7$ & $19$ & $14$ & $18$ & $23$ & $26$ & $22$ & $18$ & $22$ & $22$ & $17$ & $201$ \\
$8$ & $22$ & $21$ & $20$ & $20$ & $12$ & $16$ & $20$ & $10$ & $12$ & $15$ & $168$ \\
$9$ & $12$ & $10$ & $8$ & $7$ & $9$ & $10$ & $7$ & $13$ & $16$ & $17$ & $109$ \\
$10$ & $6$ & $5$ & $6$ & $2$ & $7$ & $7$ & $8\mathord{\cdot}$ & $5$ & $2$ & $4$ & $52$ \\
$11$ & $3$ & $2$ & $3$ & $1$ & $4$ & $2$ & $1$ &  & $2$ &  & $18$ \\
$12$ & $1$ & $1$ & $1$ & $1$ & $1$ & $2$ &  & $2$ &  &  & $9$ \\
$13$ &  & $1$ & $1$ & $1$ &  &  &  &  & $1$ &  & $4$ \\
$14$ &  &  &  & $1$ &  &  &  & $2$ &  &  & $3$ \\
\hline
 & $699$ & $683$ & $697$ & $673$ & $693$ & $712$ & $666$ & $691$ & $679$ & $664$ & $6857$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=6858{,}292\]
\end{minipage}\par

\clearpage
\noindent\begin{minipage}{\linewidth}\centering
\SourceLeaf{451}
\pdfbookmark[1]{2200000...2300000}{en-primefreq-2200000}
\(2200000\mathinner{.\,.\,.}2300000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $221$ & $222$ & $223$ & $224$ & $225$ & $226$ & $227$ & $228$ & $229$ & $230$ &  \\ \hline
$1$ &  &  &  &  & $1$ &  &  &  & $1$ &  & $2$ \\
$2$ &  &  & $1$ & $1$ &  & $2$ &  &  & $3$ & $2$ & $9$ \\
$3$ & $5$ & $2$ & $4$ & $7$ & $2$ & $1$ & $2$ & $2$ & $2$ & $2$ & $29$ \\
$4$ & $8$ & $9$ & $5$ & $5$ & $10$ & $7$ & $7$ & $7$ & $6$ & $9$ & $73$ \\
$5$ & $12$ & $24$ & $16$ & $13$ & $11$ & $10$ & $14$ & $14$ & $15$ & $9$ & $138$ \\
$6$ & $17$ & $18$ & $12$ & $18$ & $18$ & $20$ & $16$ & $17$ & $21$ & $22$ & $179$ \\
$7$ & $19$ & $17$ & $25$ & $21$ & $18$ & $20$ & $23$ & $25$ & $19$ & $18$ & $205$ \\
$8$ & $12$ & $12$ & $19$ & $15$ & $18$ & $24$ & $13$ & $17$ & $16$ & $22$ & $168$ \\
$9$ & $14$ & $9$ & $6$ & $9$ & $19$ & $11$ & $16$ & $9$ & $13$ & $7$ & $113$ \\
$10$ & $7$ & $6$ & $6$ & $6$ & $1$ & $3$ & $7$ & $5$ &  & $3$ & $44$ \\
$11$ & $5$ & $2$ & $4$ & $4$ & $2$ & $2$ & $2$ & $2$ & $2$ & $5$ & $30$ \\
$12$ & $1$ & $1$ & $2$ & $1$ &  &  &  & $2$ & $2$ & $1$ & $10$ \\
\hline
 & $701$ & $660$ & $695$ & $680$ & $683$ & $688$ & $701$ & $694$ & $662$ & $685$ & $6849$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=6836{,}977\]
\end{minipage}\par

\par\medskip
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{2300000...2400000}{en-primefreq-2300000}
\(2300000\mathinner{.\,.\,.}2400000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $231$ & $232$ & $233$ & $234$ & $235$ & $236$ & $237$ & $238$ & $239$ & $240$ &  \\ \hline
$1$ & $1$ & $1$ & $1$ &  & $1$ &  &  &  &  &  & $4$ \\
$2$ &  &  & $1$ &  & $2$ & $2$ & $1$ & $2$ & $1$ & $2$ & $11$ \\
$3$ & $4$ & $1$ & $2$ & $3$ & $4$ & $3$ & $2$ & $6$ & $4$ & $3$ & $32$ \\
$4$ & $8$ & $12$ & $10$ & $9$ & $8$ & $7$ & $3$ & $13$ & $7$ & $9$ & $86$ \\
$5$ & $13$ & $18$ & $13$ & $14$ & $17$ & $12$ & $10$ & $13$ & $10$ & $16$ & $136$ \\
$6$ & $15$ & $16$ & $21$ & $20$ & $16$ & $21$ & $26$ & $11$ & $14$ & $16$ & $176$ \\
$7$ & $22$ & $25$ & $20$ & $20$ & $13$ & $16$ & $26$ & $18$ & $19$ & $15$ & $194$ \\
$8$ & $13$ & $9$ & $16$ & $21$ & $17$ & $15$ & $15$ & $15$ & $21$ & $16$ & $158$ \\
$9$ & $13$ & $9$ & $6$ & $7$ & $14$ & $14$ & $8$ & $13$ & $14$ & $14$ & $112$ \\
$10$ & $7$ & $5$ & $3$ & $2$ & $5$ & $5$ & $8$ & $7$ & $8$ & $5$ & $55$ \\
$11$ & $3$ & $3$ & $4$ & $3$ & $3$ & $5$ & $1$ & $2$ & $2$ & $2$ & $28$ \\
$12$ & $1$ &  & $3$ & $1\mathord{\cdot}$ &  &  &  &  &  & $2$ & $7$ \\
$13$ &  & $1$ &  &  &  &  &  &  &  &  & $1$ \\
\hline
 & $690$ & $662$ & $672$ & $671$ & $666$ & $690$ & $691$ & $660$ & $705$ & $680$ & $6787$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=6816{,}706\]
\end{minipage}\par

\clearpage
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{2400000...2500000}{en-primefreq-2400000}
\(2400000\mathinner{.\,.\,.}2500000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $241$ & $242$ & $243$ & $244$ & $245$ & $246$ & $247$ & $248$ & $249$ & $250$ &  \\ \hline
$1$ &  &  &  &  &  &  &  &  & $1$ &  & $1$ \\
$2$ & $2$ &  &  &  &  &  & $1$ & $1$ & $2$ & $3$ & $9$ \\
$3$ & $4$ & $6$ & $4$ & $4$ & $1$ & $5$ & $3$ & $5$ & $3$ & $2$ & $37$ \\
$4$ & $12$ & $8$ & $7$ & $7$ & $9$ & $7$ & $10$ & $8$ & $6$ & $4$ & $78$ \\
$5$ & $13$ & $14$ & $17$ & $19$ & $15$ & $12$ & $18$ & $11$ & $11$ & $17$ & $147$ \\
$6$ & $18$ & $16$ & $21$ & $20$ & $18$ & $22$ & $18$ & $18$ & $20$ & $22$ & $193$ \\
$7$ & $21$ & $16$ & $19$ & $20$ & $17$ & $17$ & $21$ & $22$ & $19$ & $17$ & $189$ \\
$8$ & $10$ & $16$ & $14$ & $14$ & $21$ & $17$ & $10$ & $17$ & $16$ & $16$ & $151$ \\
$9$ & $8$ & $13$ & $9$ & $11$ & $7$ & $12$ & $6$ & $11$ & $12$ & $13$ & $102$ \\
$10$ & $9$ & $6$ & $5$ & $4$ & $6$ & $4$ & $8$ & $6$ & $7$ & $3$ & $58$ \\
$11$ & $2$ & $4$ & $3$ & $1$ & $4$ & $1$ & $4$ & $1$ & $2$ & $1$ & $23$ \\
$12$ & $1$ &  & $1$ &  & $1$ & $1$ & $1$ &  &  & $2$ & $7$ \\
$13$ &  & $1$ &  &  & $1$ & $2$ &  &  & $1$ &  & $5$ \\
\hline
 & $660$ & $690$ & $672$ & $657$ & $701$ & $687$ & $666$ & $672$ & $687$ & $674$ & $6766$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=6797{,}394\]
\end{minipage}\par

\par\medskip
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{2500000...2600000}{en-primefreq-2500000}
\(2500000\mathinner{.\,.\,.}2600000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $251$ & $252$ & $253$ & $254$ & $255$ & $256$ & $257$ & $258$ & $259$ & $260$ &  \\ \hline
$1$ &  & $1$ & $1$ &  &  &  &  &  &  & $1$ & $3$ \\
$2$ & $1$ & $2$ &  & $1$ & $1$ &  &  &  &  &  & $5$ \\
$3$ & $4$ &  & $6$ & $6$ & $2$ & $2$ & $1$ & $2$ & $8$ & $4$ & $35$ \\
$4$ & $7$ & $18$ & $9$ & $7$ & $8$ & $6$ & $10$ & $7$ & $8$ & $8$ & $88$ \\
$5$ & $10$ & $11$ & $7$ & $15$ & $15$ & $23$ & $16$ & $16$ & $10$ & $13$ & $136$ \\
$6$ & $22$ & $14$ & $20$ & $21$ & $20$ & $15$ & $18$ & $19$ & $20$ & $25$ & $194$ \\
$7$ & $24$ & $17$ & $12$ & $20$ & $22$ & $22$ & $23$ & $15$ & $13$ & $12$ & $180$ \\
$8$ & $18$ & $15$ & $20$ & $9$ & $16$ & $18$ & $16$ & $20$ & $19$ & $19$ & $170$ \\
$9$ & $8$ & $10$ & $13$ & $7$ & $9$ & $7$ & $6$ & $12$ & $6$ & $10$ & $88$ \\
$10$ & $2$ & $5$ & $8$ & $10$ & $5$ & $4$ & $7$ & $4$ & $9$ & $4$ & $58$ \\
$11$ & $1$ & $5$ & $3$ & $2$ & $2$ & $1$ & $2$ & $3$ & $5$ &  & $24$ \\
$12$ & $1$ & $1$ & $1$ & $2$ &  & $2$ & $1$ & $2$ & $1$ & $2$ & $13$ \\
$13$ & $2$ & $1$ &  &  &  &  &  &  & $1$ & $2$ & $6$ \\
\hline
 & $677$ & $675$ & $696$ & $670$ & $670$ & $671$ & $678$ & $698$ & $693$ & $676$ & $6804$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=6778{,}960\]
\end{minipage}\par

\clearpage
\noindent\begin{minipage}{\linewidth}\centering
\SourceLeaf{452}
\pdfbookmark[1]{2600000...2700000}{en-primefreq-2600000}
\(2600000\mathinner{.\,.\,.}2700000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $261$ & $262$ & $263$ & $264$ & $265$ & $266$ & $267$ & $268$ & $269$ & $270$ &  \\ \hline
$0$ &  &  &  & $1$ &  &  &  &  &  &  & $1$ \\
$1$ &  &  & $2$ &  &  &  &  & $2$ &  &  & $4$ \\
$2$ & $1$ & $2$ & $1$ &  & $2$ &  & $1$ & $2$ & $1$ &  & $10$ \\
$3$ & $3$ & $6$ & $2$ & $2$ & $4$ &  & $3$ & $3$ & $3$ & $2$ & $28$ \\
$4$ & $9$ & $6$ & $6$ & $12$ & $3$ & $7$ & $7$ & $8$ & $6$ & $7$ & $71$ \\
$5$ & $11$ & $15$ & $14$ & $11$ & $13$ & $17$ & $22$ & $16$ & $18$ & $21$ & $158$ \\
$6$ & $26$ & $17$ & $14$ & $18$ & $23$ & $19$ & $20$ & $24$ & $19$ & $15$ & $195$ \\
$7$ & $23$ & $11$ & $27$ & $20$ & $21$ & $21$ & $21$ & $14$ & $22$ & $21$ & $201$ \\
$8$ & $14$ & $23$ & $16$ & $13$ & $15$ & $16$ & $12$ & $8$ & $12$ & $13$ & $142$ \\
$9$ & $9$ & $10$ & $13$ & $16$ & $10$ & $10$ & $5$ & $10$ & $5$ & $8$ & $96$ \\
$10$ & $3$ & $6$ & $5$ & $4$ & $2$ & $8$ & $2$ & $5$ & $8$ & $10$ & $53$ \\
$11$ & $1$ & $1$ &  & $1$ & $3$ & $1$ & $4$ & $4$ & $5$ & $2$ & $22$ \\
$12$ &  & $3$ &  & $2$ & $4$ & $1$ & $1$ & $4$ & $1$ & $1$ & $17$ \\
$13$ &  &  &  &  &  &  & $1$ &  &  &  & $1$ \\
$14$ &  &  &  &  &  &  & $1$ &  &  &  & $1$ \\
\hline
 & $653$ & $681$ & $672$ & $680$ & $689$ & $695$ & $660$ & $665$ & $681$ & $686$ & $6762$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=6761{,}332\]
\end{minipage}\par

\par\medskip
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{2700000...2800000}{en-primefreq-2700000}
\(2700000\mathinner{.\,.\,.}2800000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $271$ & $272$ & $273$ & $274$ & $275$ & $276$ & $277$ & $278$ & $279$ & $280$ &  \\ \hline
$1$ &  &  &  &  &  & $1$ &  &  & $1$ &  & $2$ \\
$2$ & $2$ &  & $2$ &  &  & $2$ &  &  & $1$ &  & $7$ \\
$3$ & $4$ & $5$ & $6$ & $5$ & $4$ & $4$ & $4$ & $3$ & $3$ & $5$ & $43$ \\
$4$ & $9$ & $7$ & $16$ & $7$ & $8$ & $9$ & $8$ & $8$ & $12$ & $11$ & $95$ \\
$5$ & $10$ & $14$ & $13$ & $14$ & $13$ & $12$ & $13$ & $17$ & $11$ & $18$ & $135$ \\
$6$ & $24$ & $18$ & $15$ & $28$ & $19$ & $20$ & $15$ & $21$ & $18$ & $17$ & $195$ \\
$7$ & $18$ & $22$ & $15$ & $20$ & $24$ & $16$ & $23$ & $19$ & $22$ & $9$ & $188$ \\
$8$ & $13$ & $10$ & $13$ & $12$ & $15$ & $13$ & $20$ & $19$ & $15$ & $15$ & $145$ \\
$9$ & $9$ & $9$ & $10$ & $4$ & $11$ & $12$ & $9$ & $7$ & $8$ & $8$ & $87$ \\
$10$ & $6$ & $9$ & $6$ & $7$ & $5$ & $8$ & $7$ & $2$ & $7$ & $10$ & $67$ \\
$11$ & $3$ & $3$ & $4$ & $2$ &  & $2$ &  & $3$ & $1$ & $6$ & $24$ \\
$12$ & $1$ & $3$ &  & $1$ & $1$ & $1$ &  &  & $1$ & $1$ & $9$ \\
$13$ &  &  &  &  &  &  & $1$ & $1$ &  &  & $2$ \\
$14$ &  &  &  &  &  &  &  &  &  &  &  \\
$15$ &  &  &  &  &  &  &  &  &  &  &  \\
$16$ &  &  &  &  &  &  &  &  &  &  &  \\
$17$ & $1$ &  &  &  &  &  &  &  &  &  & $1$ \\
\hline
 & $679$ & $695$ & $644$ & $657$ & $672$ & $671$ & $684$ & $666$ & $662$ & $684$ & $6714$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=6744{,}430\]
\end{minipage}\par

\clearpage
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{2800000...2900000}{en-primefreq-2800000}
\(2800000\mathinner{.\,.\,.}2900000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $281$ & $282$ & $283$ & $284$ & $285$ & $286$ & $287$ & $288$ & $289$ & $290$ &  \\ \hline
$1$ &  &  &  &  & $1$ &  & $1$ &  &  &  & $2$ \\
$2$ &  & $2$ & $4$ &  & $5$ & $2$ &  & $1$ & $1$ &  & $15$ \\
$3$ & $2$ & $4$ & $4$ & $3$ & $4$ & $3$ & $1$ & $3$ & $2$ & $4$ & $30$ \\
$4$ & $9$ & $7$ & $6$ & $9$ & $7$ & $8$ & $10$ & $11$ & $10$ & $8$ & $85$ \\
$5$ & $14$ & $7$ & $14$ & $14$ & $7$ & $16$ & $19$ & $16$ & $18$ & $15$ & $140$ \\
$6$ & $18$ & $17$ & $20$ & $13$ & $23$ & $18$ & $16$ & $18$ & $15$ & $21$ & $179$ \\
$7$ & $24$ & $22$ & $21$ & $20$ & $20$ & $27$ & $22$ & $23$ & $21$ & $22$ & $222$ \\
$8$ & $13$ & $18$ & $9$ & $20$ & $13$ & $12$ & $9$ & $12$ & $12$ & $14$ & $132$ \\
$9$ & $10$ & $17$ & $12$ & $12$ & $8$ & $6$ & $14$ & $9$ & $10$ & $11$ & $109$ \\
$10$ & $7$ & $4$ & $6$ & $3$ & $5$ & $7$ & $5$ & $5$ & $8$ & $3$ & $53$ \\
$11$ &  & $1$ & $3$ & $3$ & $5$ &  & $1$ & $2$ & $1$ & $2$ & $18$ \\
$12$ & $2$ & $1$ &  &  &  & $1$ & $2$ &  & $2$ &  & $8$ \\
$13$ &  &  & $1$ & $2$ & $2$ &  &  &  &  &  & $5$ \\
$14$ & $1$ &  &  & $1$ &  &  &  &  &  &  & $2$ \\
\hline
 & $690$ & $695$ & $667$ & $704$ & $671$ & $654$ & $672$ & $653$ & $676$ & $662$ & $6744$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=6728{,}220\]
\end{minipage}\par

\par\medskip
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{2900000...3000000}{en-primefreq-2900000}
\(2900000\mathinner{.\,.\,.}3000000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $291$ & $292$ & $293$ & $294$ & $295$ & $296$ & $297$ & $298$ & $299$ & $300$ &  \\ \hline
$1$ &  & $1$ &  &  &  &  &  &  & $1$ &  & $2$ \\
$2$ &  & $1$ & $2$ & $1$ & $2$ & $2$ &  & $1$ & $1$ & $3$ & $13$ \\
$3$ & $3$ & $3$ & $5$ & $2$ & $8$ & $6$ & $4$ & $4$ & $5$ & $4$ & $44$ \\
$4$ & $7$ & $7$ & $6$ & $6$ & $7$ & $9$ & $6$ & $6$ & $6$ & $4$ & $64$ \\
$5$ & $20$ & $11$ & $14$ & $18$ & $12$ & $15$ & $17$ & $19$ & $16$ & $11$ & $153$ \\
$6$ & $17$ & $21$ & $22$ & $18$ & $18$ & $16$ & $11$ & $26$ & $21$ & $17$ & $187$ \\
$7$ & $19$ & $30$ & $18$ & $22$ & $22$ & $25$ & $27$ & $13$ & $15$ & $23$ & $214$ \\
$8$ & $14$ & $11$ & $12$ & $12$ & $17$ & $11$ & $13$ & $11$ & $14$ & $19$ & $134$ \\
$9$ & $10$ & $9$ & $12$ & $13$ & $9$ & $6$ & $12$ & $12$ & $9$ & $11$ & $103$ \\
$10$ & $6$ & $4$ & $5$ & $6$ & $3$ & $6$ & $8$ & $7$ & $9$ & $4$ & $58$ \\
$11$ & $2$ & $1$ & $3$ & $1$ &  & $2$ & $1$ &  & $1$ & $4$ & $15$ \\
$12$ & $2$ & $1$ &  & $1$ & $2$ & $2$ &  & $1$ & $2$ &  & $11$ \\
$13$ &  &  & $1$ &  &  &  &  &  &  &  & $1$ \\
$14$ &  &  &  &  &  &  &  &  &  &  &  \\
$15$ &  &  &  &  &  &  & $1$ &  &  &  & $1$ \\
\hline
 & $680$ & $663$ & $671$ & $680$ & $649$ & $652$ & $694$ & $658$ & $671$ & $687$ & $6705$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=6712{,}64\]
\end{minipage}\par

\clearpage
\noindent\begin{minipage}{\linewidth}\centering
\SourceLeaf{453}
\pdfbookmark[1]{1000000...2000000}{en-primefreq-summary-1000000}
\(1000000\mathinner{.\,.\,.}2000000\)\par\smallskip
\begingroup\fontsize{10}{10.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $110$ & $120$ & $130$ & $140$ & $150$ & $160$ & $170$ & $180$ & $190$ & $200$ &  \\ \hline
$0$ &  &  &  &  &  &  & $1$ &  &  &  & $1$ \\
$1$ & $1$ & $1$ & $2$ & $1$ & $5$ & $2$ & $2$ & $1$ &  & $1$ & $16$ \\
$2$ & $4$ & $5$ & $6$ & $9$ & $7$ & $10$ & $11$ & $5$ & $10$ & $5$ & $72$ \\
$3$ & $21$ & $25$ & $32$ & $19$ & $19$ & $28$ & $29$ & $30$ & $22$ & $34$ & $259$ \\
$4$ & $54$ & $57$ & $63$ & $69$ & $72$ & $77$ & $68$ & $70$ & $71$ & $67$ & $668$ \\
$5$ & $114$ & $107$ & $120$ & $119$ & $129$ & $124$ & $120$ & $152$ & $135$ & $136$ & $1256$ \\
$6$ & $171$ & $170$ & $160$ & $173$ & $183$ & $199$ & $159$ & $174$ & $175$ & $182$ & $1746$ \\
$7$ & $217$ & $217$ & $214$ & $207$ & $179$ & $172$ & $203$ & $194$ & $206$ & $221$ & $2030$ \\
$8$ & $164$ & $160$ & $168$ & $161$ & $183$ & $149$ & $174$ & $147$ & $161$ & $148$ & $1615$ \\
$9$ & $126$ & $131$ & $111$ & $120$ & $98$ & $124$ & $130$ & $124$ & $113$ & $103$ & $1180$ \\
$10$ & $71$ & $77$ & $73$ & $70$ & $73$ & $63$ & $63$ & $61$ & $74$ & $62$ & $687$ \\
$11$ & $39$ & $32$ & $35$ & $33$ & $34$ & $29$ & $26$ & $26$ & $23$ & $30$ & $307$ \\
$12$ & $12$ & $11$ & $9$ & $15$ & $16$ & $17$ & $9$ & $10$ & $10$ & $5$ & $114$ \\
$13$ & $6$ & $5$ & $5$ & $3$ & $2$ & $6$ & $3$ & $5$ &  & $3$ & $38$ \\
$14$ &  & $2$ & $1$ & $1$ &  &  & $1$ &  &  & $3$ & $8$ \\
$15$ &  &  &  &  &  &  & $1$ & $1$ &  &  & $2$ \\
$16$ &  &  & $1$ &  &  &  &  &  &  &  & $1$ \\
\hline
 & $7210$ & $7194$ & $7081$ & $7098$ & $7028$ & $6971$ & $7012$ & $6931$ & $6955$ & $6902$ & $70382$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=70427{,}78\]
\end{minipage}\par

\par\medskip
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{2000000...3000000}{en-primefreq-summary-2000000}
\(2000000\mathinner{.\,.\,.}3000000\)\par\smallskip
\begingroup\fontsize{10}{10.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $210$ & $220$ & $230$ & $240$ & $250$ & $260$ & $270$ & $280$ & $290$ & $300$ &  \\ \hline
$0$ &  &  &  &  &  &  & $1$ &  &  &  & $1$ \\
$1$ & $3$ & $2$ & $2$ & $4$ & $1$ & $3$ & $4$ & $2$ & $2$ & $2$ & $25$ \\
$2$ & $10$ & $9$ & $9$ & $11$ & $9$ & $5$ & $10$ & $7$ & $15$ & $13$ & $98$ \\
$3$ & $32$ & $27$ & $29$ & $32$ & $37$ & $35$ & $28$ & $43$ & $30$ & $44$ & $337$ \\
$4$ & $69$ & $69$ & $73$ & $86$ & $78$ & $88$ & $71$ & $95$ & $85$ & $64$ & $778$ \\
$5$ & $119$ & $146$ & $138$ & $136$ & $147$ & $136$ & $158$ & $135$ & $140$ & $153$ & $1408$ \\
$6$ & $197$ & $183$ & $179$ & $176$ & $193$ & $194$ & $195$ & $195$ & $179$ & $187$ & $1878$ \\
$7$ & $204$ & $201$ & $205$ & $194$ & $189$ & $180$ & $201$ & $188$ & $222$ & $214$ & $1998$ \\
$8$ & $157$ & $168$ & $168$ & $158$ & $151$ & $170$ & $142$ & $145$ & $132$ & $134$ & $1525$ \\
$9$ & $115$ & $109$ & $113$ & $112$ & $102$ & $88$ & $96$ & $87$ & $109$ & $103$ & $1034$ \\
$10$ & $63$ & $52$ & $44$ & $55$ & $58$ & $58$ & $53$ & $67$ & $53$ & $58$ & $561$ \\
$11$ & $21$ & $18$ & $30$ & $28$ & $23$ & $24$ & $22$ & $24$ & $18$ & $15$ & $223$ \\
$12$ & $8$ & $9$ & $10$ & $7$ & $7$ & $13$ & $17$ & $9$ & $8$ & $11$ & $99$ \\
$13$ & $2$ & $4$ &  & $1$ & $5$ & $6$ & $1$ & $2$ & $5$ & $1$ & $27$ \\
$14$ &  & $3$ &  &  &  &  & $1$ &  & $2$ &  & $6$ \\
$15$ &  &  &  &  &  &  &  &  &  & $1$ & $1$ \\
$16$ &  &  &  &  &  &  &  &  &  &  &  \\
$17$ &  &  &  &  &  &  &  & $1$ &  &  & $1$ \\
\hline
 & $6874$ & $6857$ & $6849$ & $6787$ & $6766$ & $6804$ & $6762$ & $6714$ & $6744$ & $6705$ & $67862$ \\ \hline
\end{tabular}\par\endgroup
\noindent The group of one hundred numbers at position \(26379\) contains no prime number\par
\noindent The group of one hundred numbers at position \(27050\) contains \(17\) prime numbers.\par
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=67915{,}733\]
\end{minipage}\par

\clearpage
\SourceLeaf{454}%
\pdfbookmark[0]{Gauss to Enke}{en-gauss-an-enke-1849}\hypertarget{en-gauss-an-enke-1849}{}\zlabel{en-gauss-an-enke-1849}
\GaussNewcommand{\BookRunningTitle}{Gauss to Enke}
\begingroup
\begin{center}{\large GAUSS TO ENKE.}\end{center}
\BookRule{.20\textwidth}
\begin{center}Highly esteemed friend!\end{center}

— — The remarks on the frequency of prime numbers that you kindly sent me interested me in more than one way. They reminded me of my own work on this subject, whose beginnings lie far in the past, in 1792 or 1793, when I acquired \textsc{Lambert}’s supplements to the logarithm tables. Even before I had begun the finer investigations of higher arithmetic, one of my first tasks was to turn my attention to the decreasing frequency of prime numbers. For this purpose I counted them in each group of a thousand and wrote the results on one of the attached blank leaves. I soon saw that, despite all its fluctuations, this frequency was on average approximately inversely proportional to the logarithm, so that the number of all primes below a given bound $n$ would be approximately expressed by the integral
\[
\int\frac{\mathrm{d}n}{\log n}
\]
with the natural logarithm understood. Later, when I learned of the list printed in \textsc{Vega}’s tables (of 1796), extending up to 400031, I extended my count, which confirmed that relationship. In 1811 the appearance of \textsc{Chernac}’s
\SourceLeaf{455}%
cribrum gave me great pleasure, and (since I had no patience for a sustained count in sequence) I very often spent an otherwise free quarter of an hour counting a group of a thousand, here or there; eventually, however, I gave it up altogether without quite finishing the million. Only later did I make use of \textsc{Goldschmidt}’s diligence, partly to fill the remaining gaps in the first million and partly to continue the count using \textsc{Burck\-hardt}’s tables Thus the first three millions have been counted (for many years now) and compared with the value of the integral. Here I give only a short extract:

\begin{center}
\begingroup\fontsize{10}{11.5}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{r|r|rr|rr}
Below & \shortstack{there are\\prime numbers} & \shortstack{Integral\\$\displaystyle\int\frac{\mathrm{d}n}{\log n}$} & Deviation & \shortstack{Your\\formula} & Deviation \\
500000 & 41556 & $41606{,}4$ & $+50{,}4$ & $41596{,}9$ & $+40{,}9$ \\
1000000 & 78501 & $79627{,}5$ & $+126{,}5$ & $78672{,}7$ & $+171{,}7$ \\
1500000 & 114112 & $114263{,}1$ & $+151{,}1$ & $114374{,}0$ & $+264{,}0$ \\
2000000 & 148883 & $149054{,}8$ & $+171{,}8$ & $149233{,}0$ & $+350{,}0$ \\
2500000 & 183016 & $183245{,}0$ & $+229{,}0$ & $183495{,}1$ & $+479{,}1$ \\
3000000 & 216745 & $216970{,}6$ & $+225{,}6$ & $217308{,}5$ & $+563{,}5$
\end{tabular}\endgroup
\end{center}

\Needspace{9\baselineskip}
I did not know that \textsc{Legendre} had also concerned himself with this subject. Your letter prompted me to look in his \textit{Théorie des Nombres}, and in the second edition I found some pages on it that I must have overlooked earlier (or forgotten since). \textsc{Legendre} uses the formula
\[
\frac{n}{\log n-A}
\]
where $A$ is supposed to be a constant, for which he takes $1{,}08366$. A quick calculation then gives me the deviations in the above cases as
\[
\begin{array}{r}
-23{,}3\\
+42{,}2\\
+68{,}1\\
+92{,}8\\
+159{,}1\\
+167{,}6
\end{array}
\]

These differences are even smaller than those with the integral, but they seem to grow faster as $n$ increases, so it is quite possible
\SourceLeaf{456}%
that, if continued much further, they would exceed the latter. To bring the count and the formula into agreement, one would have to set, respectively, in place of \mbox{$A=1{,}08366$}
\[
\begin{array}{r}
1{,}09040\\
1{,}07682\\
1{,}07582\\
1{,}07529\\
1{,}07179\\
1{,}07297
\end{array}
\]

It seems that, as $n$ grows, the (average) value of $A$ decreases, but I venture no conjecture as to whether the limit as $n$ grows to infinity will be $1$ or a quantity different from $1$. I cannot say that there are grounds for expecting a very simple limiting value; on the other hand, the excess of $A$ over $1$ could quite well be a quantity of order $\frac{1}{\log n}$. I would be inclined to believe that the differential of the function in question must be simpler than the function itself. Whereas I have assumed $\frac{\mathrm{d}n}{\log n}$ for it, \textsc{Legendre}’s formula would assume a differential function that would be approximately $\frac{\mathrm{d}n}{\log n-(A-1)}$. Your formula, moreover, could for a very large $n$ be regarded as agreeing with
\[
\frac{n}{\log n-\frac{1}{2k}}
\]
where $k$ is the modulus of \textsc{Briggs}’s logarithms, and hence with \textsc{Legendre}’s formula if
\[
A=\tfrac{1}{2k}=1{,}1513\ \text{is set.}
\]

\Needspace{5\baselineskip}
Finally, I should mention that I have noticed a couple of differences between your counts and mine.
\begin{center}
\begin{tabular}{lrlrlrlr}
Between & 59000 & and & 60000 & you have & 95 & I & 94\\
 & 101000 & & 102000 & & 94 & & 93
\end{tabular}
\end{center}
The first difference may be due to the prime number 59023 appearing twice in \textsc{Lambert}’s supplements. The group of a thousand from 101000—102000 teems with errors in \textsc{Lambert}’s supplements: in my copy I have marked 7 numbers that are not prime and inserted 2 that were missing.
\SourceLeaf{457}%
Could you not persuade the young \textsc{Dase} to count the primes in the following millions from the tables at the Academy, which, I fear, the public is not meant to possess? In that case I should mention that, in the 2nd and 3rd millions, the count was made at my direction according to a special scheme that I had already used myself for part of the first million. The counts for each 100000 occupy one (small) octavo page in 10 columns, each referring to one group of ten thousand; there is also a column before them (on the left) and another after them on the right. As an example, here is one vertical column and the two additional columns from the interval $1000000\mathinner{.\,.\,.}1100000$ \mbox{— — —}

For an explanation, take the 1st vertical column, for example. The group of ten thousand from 1000000 to 1010000 contains 100 groups of a hundred; among these there is 1 containing only one prime; none at all with 2 or 3; 2 with 4 primes each; 11 with 5 each, and so on. Together they give $752=1\pdot1+4\pdot2+5\pdot11+6\pdot14+\dotstwo$ The last column contains the aggregates from the 10 individual columns. The numbers 14. 15. 16 in the first vertical column are superfluous here, since no groups of a hundred contain so many primes; but they come into use on the following sheets. Finally, the 10 pages are again combined into 1, and thus cover the entire 2nd million.

But it is time to break off. \mbox{— — —} With heartfelt wishes for your well-being
\begin{center}Always yours\end{center}
\noindent Göttingen, 24 December 1849.\hfill C. F. \textsc{Gauss}.
\BookRule{.25\textwidth}
\par\endgroup

\clearpage
\SourceLeaf{459}%
\pdfbookmark[0]{Table of the Number of Classes of Binary Quadratic Forms}{en-class-count-table}\hypertarget{en-class-count-table}{}\zlabel{en-class-count-table}
\GaussNewcommand{\BookRunningTitle}{Number of Classes of Binary Quadratic Forms}
\begin{center}
{\large TABLE}\\[3pt]
{OF THE NUMBER OF CLASSES}\\[3pt]
{OF BINARY QUADRATIC FORMS.}
\end{center}
\noindent
\begin{minipage}[t]{.49\textwidth}
\SourceLeaf{460}%
\pdfbookmark[1]{Hundred 1.}{en-class-count-centas-1}
\begingroup\fontsize{10}{10.5}\selectfont\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.0}
\begin{tabular}{@{}rl@{}}
\multicolumn{2}{@{}l}{Hundred 1.}\\
\multicolumn{2}{@{}l}{G. I\(\mathinner{.\,.\,.\,.}\)(17)\(\mathinner{.\,.}\)(61)}\\
1. & 1. 2. 3.\\
 & 4. 7\\
3 & 11. 19. 23.\\
 & 27. 31. 43.\\
 & 67\\
5 & 47. 79\\
7 & 71\\
9 & 59. 83\\
\multicolumn{2}{@{}l}{G. II\(\mathinner{.\,.}\)(58)\(\mathinner{.\,.}\)(280)}\\
1 & 5. 6. 8.\\
 & 9. 10. 12.\\
 & 13. 15. 16.\\
 & 18. 22. 25.\\
 & 28. 37. 58.\\
2 & 14. 17. 20.\\
 & 32. 34. 36.\\
 & 39. 46. 49.\\
 & 52. 55. 63.\\
 & 64. 73. 82.\\
 & 97. 100\\
3 & 26. 29. 35.\\
 & 38. 44. 50.\\
 & 51. 53. 54.\\
 & 61. 75. 76.\\
 & 81. 87. 91.\\
 & 92. 99\\
4 & 41. 62. 68.\\
 & 94. 95. 98\\
5 & 74. 86\\
6 & 89\\
\multicolumn{2}{@{}l}{G. IV\(\mathinner{.\,.}\)(25)\(\mathinner{.\,.}\)(136)}\\
1 & 21. 24. 30.\\
 & 33. 40. 42.\\
 & 45. 48. 57.\\
 & 60. 70. 72.\\
 & 78. 85. 88.\\
 & 93\\
2 & 56. 65. 66.\\
 & 69. 77. 80.\\
 & 84. 90. 96\\
\cline{2-2}\noalign{\vskip2pt}
\multicolumn{2}{@{}l}{Total 233\(\mathinner{.\,.\,.}\)477}\\
\multicolumn{2}{@{}l}{Irreg. 0\qquad Impr. 74}
\end{tabular}\endgroup
\end{minipage}\hfill%
\begin{minipage}[t]{.49\textwidth}
\pdfbookmark[1]{Hundred 2.}{en-class-count-centas-2}
\begingroup\fontsize{10}{10.5}\selectfont\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.0}
\begin{tabular}{@{}rl@{}}
\multicolumn{2}{@{}l}{Hundred 2.}\\
\multicolumn{2}{@{}l}{G. I\(\mathinner{.\,.\,.\,.\,.}\)(11)\(\mathinner{.\,.}\)(101)}\\
3 & 163\\
5 & 103. 127\\
7 & 151\\
9 & 107. 139. 199\\
11 & 167\\
13 & 191\\
15 & 131. 179\\
\multicolumn{2}{@{}l}{G. II\(\mathinner{.\,.\,.\,.\,.}\)(46)\(\mathinner{.\,.}\)(406)}\\
2 & 142. 148. 193\\
3 & 106. 108. 109.\\
 & 115. 118. 121.\\
 & 123. 124. 135.\\
 & 147. 157. 162.\\
 & 169. 172. 175.\\
 & 187\\
4 & 111. 113. 128.\\
 & 137. 158. 178.\\
 & 183. 196\\
5 & 119. 122. 125.\\
 & 143. 159. 166.\\
 & 181. 188. 197\\
6 & 116. 155. 171\\
7 & 101. 134. 149.\\
 & 173\\
8 & 146. 164\\
10 & 194\\
\multicolumn{2}{@{}l}{G. IV\(\mathinner{.\,.\,.\,.}\)(39)\(\mathinner{.\,.}\)(356)}\\
1 & 102. 112. 130.\\
 & 133. 177. 190\\
2 & 114. 117. 126.\\
 & 132. 136. 138.\\
 & 141. 144. 145.\\
 & 150. 153. 154.\\
 & 156. 160. 180.\\
 & 184. 192. 198\\
3 & 104. 110. 129.\\
 & 140. 152. 170.\\
 & 174. 176. 182.\\
 & 186. 189. 195.\\
 & 200\\
4 & 161. 185\\
\multicolumn{2}{@{}l}{G. VIII\(\mathinner{.\,.\,.}\)(4)\(\mathinner{.\,.\,.}\)(32)}\\
1 & 105. 120. 165.\\
 & 168\\
\cline{2-2}\noalign{\vskip2pt}
\multicolumn{2}{@{}l}{Total 291\(\mathinner{.\,.\,.}\)895}\\
\multicolumn{2}{@{}l}{Irreg. 0}
\end{tabular}\endgroup
\end{minipage}\par
\clearpage
\noindent
\begin{minipage}[t]{.49\textwidth}
\pdfbookmark[1]{Hundred 3.}{en-class-count-centas-3}
\begingroup\fontsize{10}{10.5}\selectfont\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.0}
\begin{tabular}{@{}rl@{}}
\multicolumn{2}{@{}l}{Hundred 3.}\\
\multicolumn{2}{@{}l}{G. I\(\mathinner{.\,.\,.\,.\,.\,.\,.}\)(9)\(\mathinner{.\,.\,.\,.\,.}\)(109)}\\
7 & 223\\
9 & 211. 243(${}^{*}3^{*}$). 283\\
11 & 271\\
13 & 263\\
15 & 227. 239\\
21 & 251\\
\multicolumn{2}{@{}l}{G. II\(\mathinner{.\,.\,.\,.\,.\,.}\)(42)\(\mathinner{.\,.\,.\,.\,.}\)(482)}\\
3 & 202. 207. 214. 235.\\
 & 247. 262. 267. 268.\\
 & 277. 298\\
4 & 226. 256. 289. 292.\\
 & 295\\
5 & 218. 229. 242. 250\\
6 & 203. 212. 219. 233.\\
 & 241. 244. 259. 274.\\
 & 275. 279. 291\\
7 & 215. 278. 284. 287\\
8 & 254. 257\\
9 & 236. 293\\
10 & 206. 281\\
11 & 269\\
12 & 299\\
\multicolumn{2}{@{}l}{G. IV\(\mathinner{.\,.\,.\,.\,.}\)(43)\(\mathinner{.\,.\,.\,.\,.}\)(512)}\\
1 & 232. 253\\
2 & 205. 208. 213. 217.\\
 & 220. 225. 228. 238.\\
 & 252. 258. 265. 282.\\
 & 288\\
3 & 201. 204. 216. 222.\\
 & 231. 234. 237. 245.\\
 & 246. 249. 255. 261.\\
 & 270. 286. 294. 297.\\
 & 300\\
4 & 221. 224. 248. 260.\\
 & 272. 276\\
5 & 209. 230. 266. 290.\\
 & 296\\
\multicolumn{2}{@{}l}{G. VIII\(\mathinner{.\,.\,.\,.}\)(6)\(\mathinner{.\,.\,.\,.\,.\,.}\)(64)}\\
1 & 210. 240. 273. 280.\\
2 & 264. 285\\
\cline{2-2}\noalign{\vskip2pt}
\multicolumn{2}{@{}l}{Total 313\(\mathinner{.\,.\,.\,.\,.}\)1167}\\
\multicolumn{2}{@{}l}{Irreg. 1\qquad Impr. 183.}
\end{tabular}\endgroup
\end{minipage}\hfill%
\begin{minipage}[t]{.49\textwidth}
\pdfbookmark[1]{Hundred 4.}{en-class-count-centas-4}
\begingroup\fontsize{10}{10.5}\selectfont\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.0}
\begin{tabular}{@{}rl@{}}
\multicolumn{2}{@{}l}{Hundred 4.}\\
\multicolumn{2}{@{}l}{G. I\(\mathinner{.\,.\,.\,.\,.\,.\,.}\)(9)\(\mathinner{.\,.\,.\,.\,.}\)(113)}\\
7 & 343\\
9 & 307(${}^{*}3^{*}$). 331. 367.\\
 & 379\\
15 & 347\\
17 & 383\\
19 & 311. 359\\
\multicolumn{2}{@{}l}{G. II\(\mathinner{.\,.\,.\,.\,.\,.}\)(40)\(\mathinner{.\,.\,.\,.\,.}\)(554)}\\
3 & 358. 397\\
4 & 313. 337. 382. 388\\
5 & 303. 316. 317. 319.\\
 & 346. 361. 373. 375.\\
 & 394\\
6 & 302. 323. 324. 327.\\
 & 334. 351. 355. 363.\\
 & 387\\
7 & 338. 349. 391\\
8 & 353\\
9 & 332. 335. 339(${}^{*}3^{*}$).\\
 & 362\\
10 & 386. 398\\
11 & 326. 389\\
12 & 356. 371. 395\\
13 & 314\\
\multicolumn{2}{@{}l}{G. IV\(\mathinner{.\,.\,.\,.\,.}\)(43)\(\mathinner{.\,.\,.\,.\,.}\)(608)}\\
2 & 301. 310. 322. 328.\\
 & 333. 340. 352. 372.\\
 & 400\\
3 & 304. 309. 315. 318.\\
 & 325. 342. 348. 364.\\
 & 366. 368. 370. 378.\\
 & 393. 396\\
4 & 305. 306. 308. 320.\\
 & 350. 354. 369. 376.\\
 & 377. 380. 384. 392.\\
 & 399\\
5 & 321. 344. 365. 381.\\
6 & 329\\
7 & 341. 374\\
\multicolumn{2}{@{}l}{G. VIII\(\mathinner{.\,.\,.\,.}\)(8)\(\mathinner{.\,.\,.\,.\,.\,.}\)(88)}\\
1 & 312. 330. 345. 357.\\
 & 385\\
2 & 336. 360. 390\\
\cline{2-2}\noalign{\vskip2pt}
\multicolumn{2}{@{}l}{Total 325\(\mathinner{.\,.\,.\,.\,.}\)1363}\\
\multicolumn{2}{@{}l}{Irreg. 2\qquad Impr. 229}
\end{tabular}\endgroup
\end{minipage}\par

\clearpage
\SourceLeaf{461}%
\GaussNewcommand{\BookRunningTitle}{Negative determinants}
\pdfbookmark[1]{Negative determinants}{en-class-count-negative}
\begin{center}NEGATIVE DETERMINANTS.\end{center}
\noindent
\begin{minipage}[t]{.49\textwidth}
\pdfbookmark[2]{Hundred 5.}{en-class-count-centas-5}
\begingroup\fontsize{10}{10.5}\selectfont\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.0}
\endgroup
Total number of all
\[
\begin{aligned}
\text{genera}&=3277\\
\text{classes }p.p.p&=15467\\
\surd 1+\surd 2+\mathinner{.\,.}+\surd 1000&=21097{,}661\\
\text{Quotient}&=0{,}733
\end{aligned}
\]
Irreg. 11, 5(${}^{*}2^{*}$), 6(${}^{*}3^{*}$)

\SourceLeaf{477}
\pdfbookmark[2]{Thousand III.}{en-class-count-millias-iii}
\par\medskip
\begingroup\small
\setlength{\tabcolsep}{4pt}
%
\endgroup
\par\medskip\noindent Total of all
\begin{center}%
\endgroup
\par\medskip\noindent Sum of all
\begin{center}\begin{tabular}{@{}lr@{}}
classes $p.p.p.$ & $72549$\\
\quad expected & $72572$\\
\quad $\Sigma\gamma\surd D$ & $72775$\\
genera $p.p.p.$ & $4595$\\
\quad expected & $4594{,}9$
\end{tabular}\end{center}
\noindent Irreg. 31(${}^{*}2^{*}$). 32(${}^{*}3^{*}$)\(\mathinner{.\,.\,.}\)63
\par\noindent Greatest quotient
\par\noindent\quad $1{,}729662$ from $9434$. IV, $42$
\par\noindent least
\par\noindent\quad $0{,}2421048$ from $9823$. IV, $6$
\Needspace{7\baselineskip}\par\noindent Number of classes
\begin{center}\begin{tabular}{@{}lr@{}}
less than half the root & $244$\\
\shortstack[l]{less than the root\\\quad greater than half} & $566$\\
greater than the root & $199$
\end{tabular}\end{center}
\par\medskip
\pdfbookmark[2]{Eight hundred negative determinants.}{en-class-count-octingenti-15n7}
\noindent Eight hundred negative determinants.\par\noindent of the form $-(15n+7)$.
\par\medskip
\begingroup\small
\setlength{\tabcolsep}{4pt}
%
\end{center}
\noindent Impr. classes $4049$
\par\noindent Proper together with improper
\par\noindent\quad $28396$ expected $28418{,}62$

\SourceLeaf{483}
\par\medskip
\pdfbookmark[2]{Eight hundred negative determinants.}{en-class-count-octingenti-15n13}
\noindent Eight hundred negative determinants.\par\noindent of the form $-(15n+13)$
\par\medskip
\begingroup\small
\setlength{\tabcolsep}{4pt}
%
\end{center}
\noindent Quot. min. $0{,}2349782$ from $163{,}2608$
\par\noindent\quad max. $0{,}7354322$ from $11833$
\par\noindent Det. of the form
\begin{center}%
\end{center}
\par\medskip
\pdfbookmark[2]{Det. in hundred 10000}{en-class-count-cent10000-15n}
\noindent [Det. in hundred $10000$ of the form $15n$]
\begin{center}
%
\par\medskip
\pdfbookmark[1]{Positive determinants.}{en-class-count-positive}
\Needspace{6\baselineskip}\GaussNewcommand{\BookRunningTitle}{Positive determinants}
\begin{center}Positive determinants.\end{center}
\pdfbookmark[2]{Hundred 1.}{en-positive-centas-1}
\noindent Hundred 1.
\par\noindent Square determinants excluded: 10.
\begingroup\small
\setlength{\tabcolsep}{4pt}
%
\endgroup

\clearpage
\SourceLeaf{487}%
\pdfbookmark[0]{Table for Circle Division}{en-cyklotechnie}\hypertarget{en-cyklotechnie}{}\zlabel{en-cyklotechnie}
\GaussNewcommand{\BookRunningTitle}{Table for Circle Division}
\begin{center}
{\large TABLE}\\[3pt]
{FOR}\\[3pt]
{CIRCLE DIVISION.}
\end{center}
\SourceLeaf{488}%
\pdfbookmark[1]{Factorable aa+1}{en-cyklotechnie-aa-plus-one}
\GaussNewcommand{\BookRunningTitle}{Table for Circle Division}
\begingroup\small\setlength{\tabcolsep}{4pt}
\endgroup
\par\medskip\begin{center}\rule{0.25\linewidth}{0.3pt}\end{center}

\clearpage
\GaussNewcommand{\BookRunningTitle}{A New Quadrature of the Circle}
\SourceLeaf{507}%
\pdfbookmark[0]{A New Quadrature of the Circle}{en-circuli-quadratura-nova}\hypertarget{en-circuli-quadratura-nova}{}\zlabel{en-circuli-quadratura-nova}
\begin{center}\textbf{A NEW QUADRATURE OF THE CIRCLE.}\end{center}
\begin{center}I.\quad $\operatorname{Acotg}.5=(2)-(13).$\end{center}
\begingroup\fontsize{8.5}{11}\selectfont\setlength{\tabcolsep}{2pt}
\begin{longtable}{@{}rrrrrrr@{}}
\hline
$26684971$ & $0210071265$ & $7279572372$ & $8848455203$ & $4183360499$ & $1499728341$ & $833$\\
 & $364$ & $7220869565$ & $2173913043$ & $4782608695$ & $6521739130$ & $434$\\
 &  & $4977954329$ & $5694145758$ & $6618876941$ & $4575866188$ & $769$\\
 &  & \multicolumn{2}{r}{$(43)\mathinner{.\,.\,.\,.\,.\,.\,.}204560302$} & $8420465116$ & $2790697674$ & $418$\\
 &  & \multicolumn{2}{r}{$(47)\mathinner{.\,.\,.\,.\,.\,.\,.}299441$} & $4645858042$ & $5531914893$ & $617$\\
 &  & \multicolumn{2}{r}{$(51)\mathinner{.\,.\,.\,.\,.\,.\,.}441$} & $5293752324$ & $0156862745$ & $098$\\
 &  &  & \multicolumn{2}{r}{$(55)\mathinner{.\,.\,.\,.\,.\,.\,.\,.}6550690367$} & $0843578181$ & $818$\\
 &  &  & \multicolumn{2}{r}{$(59)\mathinner{.\,.\,.\,.\,.\,.\,.\,.}9770521$} & $2254817540$ & $338$\\
 &  &  & \multicolumn{2}{r}{$(63)\mathinner{.\,.\,.\,.\,.\,.\,.}14640$} & $2730743726$ & $600$\\
 &  &  & \multicolumn{2}{r}{$(67)\mathinner{.\,.\,.\,.\,.\,.\,.}22$} & $0259630730$ & $860$\\
 &  &  &  & \multicolumn{2}{r}{$(71)\mathinner{.\,.\,.\,.\,.\,.\,.\,.}332561019$} & $920$\\
 &  &  &  & \multicolumn{2}{r}{$(75)\mathinner{.\,.\,.\,.\,.\,.\,.}503719$} & $091$\\
 &  &  &  & \multicolumn{2}{r}{$(79)\mathinner{.\,.\,.\,.\,.\,.\,.}765$} & $142$\\
 &  &  &  & \multicolumn{2}{r}{$(83)\mathinner{.\,.\,.\,.\,.\,.}1$} & $165$\\
 &  &  &  &  & \multicolumn{2}{r}{$(87)\mathinner{.\,.\,.\,.\,.\,.\,.}1$}\\
\hline
$26684971$ & $0210071630$ & $9478396268$ & $6921374192$ & $0505397169$ & $7498644659$ & $104$\\
\hline
$0{,}2000640569$ & $5190437336$ & $8654456654$ & $4566544566$ & $5445665445$ & $6654456654$ & $456$\\
 & $7710131$ & $0688316235$ & $2941176470$ & $5882352941$ & $1764705882$ & $352$\\
 &  & $185127900$ & $6896551724$ & $1379310344$ & $8275862068$ & $965$\\
 &  & $266673$ & $0412205651$ & $4831745270$ & $7696610135$ & $634$\\
 &  &  & $7830238$ & $1276333963$ & $9002267573$ & $696$\\
 &  & \multicolumn{2}{r}{$(53)\mathinner{.\,.\,.\,.\,.\,.\,.}16$} & $9947155749$ & $8300377358$ & $490$\\
 &  &  & \multicolumn{2}{r}{$(57)\mathinner{.\,.\,.\,.\,.\,.\,.\,.}252833663$} & $2909752140$ & $350$\\
 &  &  & \multicolumn{2}{r}{$(61)\mathinner{.\,.\,.\,.\,.\,.\,.\,.}378007$} & $0506907695$ & $003$\\
 &  &  & \multicolumn{2}{r}{$(65)\mathinner{.\,.\,.\,.\,.\,.\,.}567$} & $5921253449$ & $092$\\
 &  &  &  & \multicolumn{2}{r}{$(69)\mathinner{.\,.\,.\,.\,.\,.\,.\,.}8555011744$} & $329$\\
 &  &  &  & \multicolumn{2}{r}{$(73)\mathinner{.\,.\,.\,.\,.\,.\,.}12937990$} & $364$\\
 &  &  &  & \multicolumn{2}{r}{$(77)\mathinner{.\,.\,.\,.\,.\,.}19625$} & $419$\\
 &  &  &  & \multicolumn{2}{r}{$(81)\mathinner{.\,.\,.\,.\,.\,.}29$} & $850$\\
 &  &  &  &  & \multicolumn{2}{r}{$(85)\mathinner{.\,.\,.\,.\,.\,.\,.}45$}\\
\hline
$0{,}2000640569$ & $5198147467$ & $9528161463$ & $4824308667$ & $9015775954$ & $9600162348$ & $045$\\
$26684971$ & $0210071630$ & $9478396268$ & $6921374192$ & $0505397169$ & $7498644659$ & $104$\\
\hline
$0{,}1973955598$ & $4988075837$ & $0049765194$ & $7902934475$ & $8510378785$ & $2101517688$ & $941$\\
\end{longtable}\endgroup

\par\Needspace{40\baselineskip}
\SourceLeaf{508}%
\pdfbookmark[1]{II. Acotg.70}{en-circuli-quadratura-ii}
\begin{center}II.\quad $\operatorname{Acotg}.70=2(2)-2(13)-(29)$\end{center}
\begingroup\fontsize{8.5}{11}\selectfont\setlength{\tabcolsep}{2pt}
\begin{longtable}{@{}rrrrrrr@{}}
\hline
$0{,}0142857142$ & $8571428571$ & $4285714285$ & $7142857142$ & $8571428571$ & $4285714285$ & $714$\\
$3)\quad 29154$ & $5189504373$ & $1778425655$ & $9766763848$ & $3965014577$ & $2594752186$ & $588$\\
$5)\quad 5$ & $9499018266$ & $1986077229$ & $7257095257$ & $9282441839$ & $7096447908$ & $609$\\
\multicolumn{2}{r}{$7)\quad 12142656$} & $7890201240$ & $2509644305$ & $1546792335$ & $0693284989$ & $369$\\
\multicolumn{2}{r}{$9)\quad 2478$} & $0932222490$ & $0490308090$ & $6745213631$ & $0887896588$ & $773$\\
 & \multicolumn{2}{r}{$11)\quad 5057333106$} & $6306222511$ & $8552396982$ & $3736915897$ & $263$\\
 & \multicolumn{2}{r}{$13)\quad 1032108$} & $7972715555$ & $6146643346$ & $3229334064$ & $468$\\
 & \multicolumn{2}{r}{$15)\quad 210$} & $6344484227$ & $6644111559$ & $8665965170$ & $217$\\
 &  & \multicolumn{2}{r}{$17)\quad 429866221$} & $2709519206$ & $4407891013$ & $300$\\
 &  & \multicolumn{2}{r}{$19)\quad 87727$} & $8002593779$ & $4298858753$ & $268$\\
 &  & \multicolumn{2}{r}{$21)\quad 17$} & $9036327059$ & $9549856909$ & $949$\\
 &  &  & \multicolumn{2}{r}{$23)\quad 36538025$} & $9306030583$ & $042$\\
 &  &  & \multicolumn{2}{r}{$25)\quad 7456$} & $7399858373$ & $588$\\
 &  &  & \multicolumn{2}{r}{$27)\quad 1$} & $5217836705$ & $790$\\
 &  &  &  & \multicolumn{2}{r}{$29)\quad 3105680$} & $960$\\
 &  &  &  & \multicolumn{2}{r}{$31)\quad 633$} & $812$\\
 &  &  &  &  & \multicolumn{2}{r}{$33)\quad 128$}\\
\hline
$9718$ & $1729834791$ & $0592808551$ & $9922254616$ & $1321671525$ & $7531584062$ & $196$\\
 & $1734665$ & $2555743034$ & $3215663472$ & $1649541762$ & $1527612141$ & $338$\\
 &  & $459757555$ & $1482383864$ & $7141126998$ & $3976083263$ & $387$\\
 &  & $14$ & $0422965615$ & $1776274103$ & $9911064344$ & $681$\\
 &  &  & $4617$ & $2526452304$ & $1805203092$ & $277$\\
 &  &  &  & $1588609$ & $8230696981$ & $871$\\
 &  &  &  &  & $563623581$ & $695$\\
 &  &  &  &  & $20$ & $447$\\
\hline
$9718$ & $1731569456$ & $3608309155$ & $5043272185$ & $4416655304$ & $3545867487$ & $890$\\
\hline
$0{,}0142857142$ & $8571428571$ & $4285714285$ & $7142857142$ & $8571428571$ & $4285714285$ & $714$\\
$1$ & $1899803653$ & $2397215445$ & $9451419051$ & $5856488367$ & $9419289581$ & $721$\\
 & $275$ & $3436913610$ & $0054478676$ & $7416134847$ & $8987544065$ & $419$\\
 &  & $79392$ & $9844055042$ & $7395895642$ & $0248410312$ & $651$\\
 &  &  & $25286248$ & $3100559953$ & $3200464177$ & $252$\\
 &  &  &  & $8525539383$ & $8073802709$ & $997$\\
 &  &  &  & $298$ & $2695994334$ & $943$\\
 &  &  &  &  & $107092$ & $446$\\
 &  &  &  &  &  & $3$\\
\hline
$0{,}0142857144$ & $0471232500$ & $0119922734$ & $6518096163$ & $0866047064$ & $6911326560$ & $146$\\
$9718$ & $1731569456$ & $3608309155$ & $5043272185$ & $4416655304$ & $3545867487$ & $890$\\
\hline
$0{,}0142847425$ & $8739663043$ & $6511613579$ & $1474823977$ & $6449391760$ & $3365459072$ & $256$\\
\end{longtable}\endgroup

\par\Needspace{40\baselineskip}
\SourceLeaf{509}%
\pdfbookmark[1]{III. Acotg.99}{en-circuli-quadratura-iii}
\begin{center}III.\quad $\operatorname{Acotg}.99=-(2)+2(13)-(29).$\end{center}
\begingroup\fontsize{8.5}{11}\selectfont\setlength{\tabcolsep}{2pt}
\begin{longtable}{@{}rrrrrrr@{}}
\hline
$0{,}0101010101$ & $0101010101$ & $0101010101$ & $0101010101$ & $0101010101$ & $0101010101$ & $010$\\
$3)\quad 10306$ & $1015212836$ & $4555667892$ & $0621375472$ & $9212335579$ & $0228548210$ & $397$\\
$5)\quad 1$ & $0515357128$ & $1335022514$ & $8344109925$ & $0559046254$ & $0127571528$ & $232$\\
\multicolumn{2}{r}{$7)\quad 1072886$} & $1471414653$ & $8633643925$ & $1020361090$ & $3228255032$ & $295$\\
\multicolumn{2}{r}{$9)\quad 109$} & $4670081768$ & $6617552662$ & $3737477845$ & $2290911973$ & $781$\\
 & \multicolumn{2}{r}{$11)\quad 111689631$} & $8506950061$ & $4898861083$ & $3430495960$ & $817$\\
 & \multicolumn{2}{r}{$13)\quad 11395$} & $7383788077$ & $7534424942$ & $4633550708$ & $689$\\
 & \multicolumn{2}{r}{$15)\quad 1$} & $1627118027$ & $5561425816$ & $2373699984$ & $767$\\
 &  & \multicolumn{2}{r}{$17)\quad 1186319$} & $5620402145$ & $2725474308$ & $742$\\
 &  & \multicolumn{2}{r}{$19)\quad 121$} & $0406654464$ & $0491044329$ & $589$\\
 &  &  & \multicolumn{2}{r}{$21)\quad 123498281$} & $2431434654$ & $048$\\
 &  &  & \multicolumn{2}{r}{$23)\quad 12600$} & $5796595391$ & $761$\\
 &  &  & \multicolumn{2}{r}{$25)\quad 1$} & $2856422466$ & $625$\\
 &  &  &  & \multicolumn{2}{r}{$27)\quad 1311745$} & $991$\\
 &  &  &  & \multicolumn{2}{r}{$29)\quad 133$} & $837$\\
 &  &  &  &  & \multicolumn{2}{r}{$31)\quad 13$}\\
\hline
$3435$ & $3671737612$ & $1518555964$ & $0207125157$ & $6404111859$ & $6776182736$ & $799$\\
 & $153269$ & $4495916379$ & $1233377703$ & $5860051584$ & $3318322147$ & $470$\\
 &  & $10153602$ & $8955177278$ & $3172623734$ & $8493681450$ & $983$\\
 &  &  & $775141201$ & $8370761721$ & $0824913332$ & $317$\\
 &  &  & $6$ & $3705613392$ & $8446897069$ & $978$\\
 &  &  &  & $547$ & $8512895451$ & $815$\\
 &  &  &  &  & $48583$ & $184$\\
\hline
$3435$ & $3671890881$ & $6024625946$ & $1170821347$ & $7513162840$ & $6372940772$ & $546$\\
\hline
$0{,}0101010101$ & $0101010101$ & $0101010101$ & $0101010101$ & $0101010101$ & $0101010101$ & $010$\\
 & $2103071425$ & $6267004502$ & $9668821985$ & $0111809250$ & $8025514305$ & $646$\\
 & $12$ & $1630099085$ & $4068616962$ & $4859719760$ & $5810101330$ & $420$\\
 &  & $876$ & $5952599082$ & $9041109610$ & $9587196208$ & $360$\\
 &  &  & $69783$ & $5036494243$ & $8395616135$ & $808$\\
 &  &  &  & $5880870$ & $5353877840$ & $668$\\
 &  &  &  &  & $514256898$ & $665$\\
 &  &  &  &  & $4$ & $615$\\
\hline
$0{,}0101010101$ & $2204081538$ & $7998024565$ & $9791117914$ & $9156023837$ & $7787572825$ & $192$\\
$3435$ & $3671890881$ & $6024625946$ & $1170821347$ & $7513162840$ & $6372940772$ & $546$\\
\hline
$0{,}0101006665$ & $8532190657$ & $1973398619$ & $8620296567$ & $1642860997$ & $1414632052$ & $646$\\
\end{longtable}\endgroup

\par\Needspace{35\baselineskip}
\SourceLeaf{510}%
\pdfbookmark[1]{IV. Acotg.307}{en-circuli-quadratura-iv}
\begin{center}IV.\quad $\operatorname{Acotg}.307=-3(2)+3(5)+(13)+(29).$\end{center}
\begingroup\fontsize{8.5}{11}\selectfont\setlength{\tabcolsep}{2pt}
\begin{longtable}{@{}rrrrrrrr@{}}
\hline
 & $0{,}0032573289$ & $9022801302$ & $9315960912$ & $0521172638$ & $4364820846$ & $9055374592$ & $833$\\
 & $3)\quad 345$ & $6088648397$ & $3443000295$ & $0769987174$ & $1094169326$ & $1556823471$ & $597$\\
 & \multicolumn{2}{r}{$5)\quad 36669764$} & $6489336152$ & $1087234559$ & $3817877050$ & $8899421286$ & $416$\\
 & \multicolumn{2}{r}{$7)\quad 389$} & $0732490417$ & $2580304164$ & $8671007839$ & $6274855960$ & $501$\\
 &  & \multicolumn{2}{r}{$9)\quad 41281419$} & $3298311709$ & $4522474201$ & $4009658191$ & $131$\\
 &  & \multicolumn{2}{r}{$11)\quad 438$} & $0037913381$ & $6985798496$ & $2620441698$ & $672$\\
 &  &  & \multicolumn{2}{r}{$13)\quad 46473043$} & $8878046300$ & $7405517516$ & $808$\\
 &  &  & \multicolumn{2}{r}{$15)\quad 493$} & $0879254719$ & $3742187243$ & $551$\\
 &  &  &  & \multicolumn{2}{r}{$17)\quad 52317576$} & $3638805103$ & $367$\\
 &  &  &  & \multicolumn{2}{r}{$19)\quad 555$} & $9995380734$ & $067$\\
 &  &  &  &  & \multicolumn{2}{r}{$21)\quad 58897127$} & $616$\\
 &  &  &  &  & \multicolumn{2}{r}{$23)\quad 624$} & $909$\\
\hline
$0{,}0032$ & $115$ & $2029549465$ & $7814333365$ & $0256662391$ & $3698056442$ & $0518941157$ & $199$\\
 &  & $55$ & $5818927202$ & $4654329166$ & $4095858262$ & $8039265137$ & $214$\\
 &  &  & $39$ & $8185264852$ & $8816890772$ & $3874585608$ & $970$\\
 &  &  &  & $32$ & $8725283647$ & $9582812482$ & $903$\\
 &  &  &  &  & $29$ & $2157651617$ & $582$\\
 &  &  &  &  &  & $27$ & $169$\\
\hline
 & $115$ & $2029549521$ & $3633260607$ & $3096256443$ & $5336089154$ & $4173256031$ & $037$\\
\hline
 & $0{,}0032573289$ & $9022801302$ & $9315960912$ & $0521172638$ & $4364820846$ & $9055374592$ & $833$\\
 &  & $7333952$ & $9297867230$ & $4217446911$ & $8763575410$ & $1779884257$ & $283$\\
 &  &  & $4586824$ & $3699812412$ & $1613608244$ & $6001073132$ & $347$\\
 &  &  &  & $3574849$ & $5298311253$ & $9031193655$ & $139$\\
 &  &  &  &  & $3077504$ & $4919929711$ & $962$\\
 &  &  &  &  &  & $2804625$ & $124$\\
\hline
 & $0{,}0032573289$ & $9030135255$ & $8618414966$ & $8442006812$ & $0043393260$ & $0790259974$ & $688$\\
 & $115$ & $2029549521$ & $3633260607$ & $3096256443$ & $5336089154$ & $4173256031$ & $037$\\
\hline
 & $0{,}0032573174$ & $7000585734$ & $4985154359$ & $5345750368$ & $4707304105$ & $6617003943$ & $651$\\
\end{longtable}\endgroup
\par\Needspace{14\baselineskip}
\pdfbookmark[1]{Table of Arcs Corresponding to Given Prime Tangents}{en-circuli-tabula-arcuum}
\begin{center}\small TABLE OF ARCS CORRESPONDING TO GIVEN PRIME TANGENTS\\
IN UNITS OF THE RADIUS, TO $110$ DIGITS.\end{center}
\begingroup\fontsize{8.5}{11}\selectfont\setlength{\tabcolsep}{1.5pt}
\begin{longtable}{@{}r|rrrrrrrr@{}}
\hline
$2$ & $0{,}7853981633$ & $9744830961$ & $5660845819$ & $8757210492$ & $9234984377$ & $6455243736$ & $1480769541$ & \\
$5$ & $0{,}4636476090$ & $0080611621$ & $4256231461$ & $2144020285$ & $3705428612$ & $0263810933$ & $0887201978$ & $6$\\
$13$ & $0{,}5880026035$ & $4756755124$ & $5611080625$ & $0854276017$ & $0724605592$ & $4353726047$ & $2072$ & \\
$17$ & $0{,}2449786631$ & $2686415417$ & $2082481211$ &  &  &  &  & \\
$29$ & $0{,}3805063771$ & $1236486630$ & $3587916810$ & $4331044974$ & $0571365810$ & $0837576305$ & $623$ & \\
$37$ & $0{,}1651486774$ & $1462683827$ & $9128289643$ & $9435540983$ & $8$ &  &  & \\
\end{longtable}\endgroup

\clearpage
\SourceLeaf{511}%
\GaussNewcommand{\BookRunningTitle}{On Calculating Common Logarithms}
\pdfbookmark[0]{On Calculating Common Logarithms}{en-gemeine-logarithmen}\hypertarget{en-gemeine-logarithmen}{}\zlabel{en-gemeine-logarithmen}
\begin{center}\Large ON CALCULATING COMMON LOGARITHMS.\end{center}
Calculate the logarithms of
\[
\begin{aligned}
\log\frac{1025}{*}&=a\\
\log\frac{1024^2}{*}&=b\\
\log\frac{81^2}{*}&=c\\
\log\frac{125^2}{*}&=d\\
\log\frac{99^2}{*}&=e
\end{aligned}
\]
($*$ denotes a denominator that is $1$ less than the numerator) then, as is easily checked:
\[
\log 2=\frac{14\frac34+\frac54a+2b-\frac34c-2d+e}{49}=f
\]
It is also easy to derive
\[
\begin{aligned}
\log 41&=a+12f-2=g\\
\log 3&=\frac{1+c+4f+g}{8}
\end{aligned}
\]
$\log 11\pdot31$ and $\log\frac{11}{7}$ and thus also $\log 7\pdot31$\par\medskip\noindent\rule{.32\textwidth}{.3pt}

\par\SourceLeaf{512}%
\[
\begin{array}{c|}
\begin{array}{cc}\dfrac7{23\pdot73}&\dfrac{1680^2}{*}\end{array}\\[4pt]
\begin{array}{cc|}\dfrac{17}{23\pdot73}&\dfrac{136000}{*}\\[4pt]\dfrac{7\pdot73}{17}&\dfrac{511^2}{*}\end{array}\quad\text{from these }\frac7{23}
\end{array}\quad\begin{gathered}\text{from this }73\\[3pt]\left[\text{and }\frac7{23},\ \frac7{17}\right]\end{gathered}
\]
\[
\begin{gathered}
\begin{array}{cc|}7\pdot7\pdot43&\dfrac{512001}{*}\\[4pt]17\pdot43&\dfrac{730^2}{*}\end{array}\quad
\frac{7\pdot7}{17}\ \text{from this and }\frac7{17}\left[\text{and }\frac7{23}\right]\\[3pt]
\text{gives }7,\ 17,\ 23,\ 43
\end{gathered}
\]\par\medskip\noindent\rule{.32\textwidth}{.3pt}
\newpage
\begingroup\GaussNewcommand{\arraystretch}{2.15}
\begin{longtable}{@{}llrr@{}}
$a,$ & $\frac{81}{8}$ & $\frac{81}{80}$ & \\
$b,$ & $\frac{41}{4}$ & $\frac{6561}{6560}$ & \\
$c,$ & $2$ & $\frac{1025}{1024}$ & \\
$d,$ & $7$ & $\frac{2401}{2400}$ & \\
$e,$ & $29$ & $\frac{1681^2}{1680\pdot 1682}$ & \\
$f,$ & $43$ & $\frac{512001}{512000}$ & \\
$g,$ & $23\pdot 73$ & $\frac{1680^2}{1679\pdot 1681}$ & \\
$h,$ & $17$ & $\frac{136000}{135999}$ & \\
$i,$ & $73$ & $\frac{511^2}{510\pdot 512}$ &  $\frac{730^2}{729\pdot 731}$\\
$k,$ & $13$ & $\frac{729^2}{728\pdot 730}$ & \\
$l,$ & $19$ & $\frac{512^2}{511\pdot 513}$ & \\
$m,$ & $47$ & $\frac{2116^2}{2115\pdot 2117}$ & \\
$n,$ & $61$ & $\frac{2500^2}{2499\pdot 2501}$ & \\
$o,$ & $31$ & $\frac{17081^2}{17080\pdot 17082}$ & \\
$p,$ & $11$ & $\frac{1024^2}{1023\pdot 1025}$ &  $\frac{2001^2}{2000\pdot 2002}$\\
$q,$ & $71$ & $\frac{10935^2}{10934\pdot 10936}$ & \\
$r,$ & $53$ & $\frac{788800}{788799}$ & \\
$s,$ & $67$ & $\frac{274700}{274699}$ &  $\frac{3751^2}{*}$\\
$t,$ & $37$ & $\frac{1000000}{999999}$ &  $\frac{1331^2}{1330\pdot 1332}$\\
$u,$ & $59$ & $\frac{3481^2}{3480\pdot 3481}$ & \\
$v,$ & $89$ & $\frac{4095^2}{4094\pdot 4096}$ & \\
$w,$ & $83$ & $\frac{6889^2}{6888\pdot 6890}$ & \\
$x,$ & $79$ & $\frac{3879^2}{3880\pdot 3882}$ & \\
$y,$ & $97$ & $\frac{13871^2}{13870\pdot 13872}$ &  $\frac{46656^2}{46655\pdot 46657}$\\
\end{longtable}\endgroup
[How these fractions can be used to calculate the logarithms of the small primes listed beside them, using the very rapidly convergent series in still increasing powers of $\frac1x$ for $\log\frac{x}{x-1}$, follows directly from the example at the beginning.\par
For calculating the logarithms of the smallest primes $2$, $3$, $7$ one can, moreover, obtain still more advantageous series by suitably combining these numbers of \textsc{Gauss} with those given by \textsc{Huyghens} (\textsc{Hugenii}, Opera varia, Lugduni $1724$ p. $457$) as follows:
\begingroup\GaussNewcommand{\arraystretch}{1.15}
\begin{longtable}{@{}rl@{}}
$2$ & $1000$\\*
 & $1024=2^{10}$\\
$3$ & $32805=3^8\pdot 5$\\*
 & $32768=2^{15}$\\
$7$ & $2400=100\pdot 2^3\pdot 3$\\*
 & $2401=7^4$\\
$11$ & $9800=100\pdot 2\pdot 7^2$\\*
 & $9801=3^4\pdot 11^2$\\
$13$ & $123200=100\pdot 2^4\pdot 7\pdot 11$\\*
 & $123201=3^6\pdot 13$\\
$17$ & $2600=100\pdot 2\pdot 13$\\*
 & $2601=3^2\pdot 17^2$\\
$19$ & $28899=3^2\pdot 13^2\pdot 19$\\*
 & $28900=100\pdot 17^2$\\
$23$ & $25920=10\pdot 2^5\pdot 3^4$\\*
 & $25921=7^2\pdot 23^2$\\
$29$ & $613088=2^5\pdot 7^2\pdot 17\pdot 23$\\*
 & $613089=3^6\pdot 29^2$\\
\end{longtable}\endgroup

\par\SourceLeaf{513}%
\begingroup\GaussNewcommand{\arraystretch}{1.08}
\begin{longtable}{@{}rl@{}}
$31$ & $116280=10\pdot 2^{2}\pdot 3^{2}\pdot 17\pdot 19\pdot$\\*
 & $116281=11^{2}\pdot 31$\\
$37$ & $165648=2^{4}\pdot 3\pdot 7\pdot 17\pdot 29$\\*
 & $165649=11^{2}\pdot 37$\\
$41$ & $1413720=10\pdot 2^{2}\pdot 3^{3}\pdot 7\pdot 11\pdot 17$\\*
 & $1413721=29^{2}\pdot 41^{2}$\\
$43$ & $978120=10\pdot 2^{2}\pdot 3^{2}\pdot 11\pdot 13\pdot 19$\\*
 & $978121=23^{2}\pdot 43^{2}$\\
$47$ & $664848=2^{5}\pdot 3^{6}\pdot 7\pdot 13$\\*
 & $664849=31^{2}\pdot 47^{2}$\\
$53$ & $3059000=100\pdot 7\pdot 19\pdot 23$\\*
 & $3059001=3^{2}\pdot 11^{2}\pdot 53^{2}$\\
$59$ & $5851560=10\pdot 2^{2}\pdot 3\pdot 11^{2}\pdot 13\pdot 31$\\*
 & $5851561=41^{2}\pdot 59^{2}$\\
$61$ & $3575880=10\pdot 2^{2}\pdot 3^{3}\pdot 7\pdot 11\pdot 43$\\*
 & $3575881=31^{2}\pdot 61^{2}$\\
$67$ & $1620528=2^{4}\pdot 3\pdot 7^{2}\pdot 13$\\*
 & $1620529=19^{2}\pdot 67^{2}$\\
$71$ & $2016399=3\pdot 7^{2}\pdot 11\pdot 29\pdot 43$\\*
 & $2016400=100\pdot 2^{2}\pdot 71^{2}$\\
$73$ & $5116644=2^{2}\pdot 3^{2}\pdot 13^{2}\pdot 29^{2}$\\*
 & $5116645=7\pdot 17\pdot 19\pdot 31\pdot 73$\\
$79$ & $5997600=100\pdot 2^{3}\pdot 3^{2}\pdot 7^{2}\pdot 17$\\*
 & $5997601=31^{2}\pdot 79^{2}$\\
$83$ & $1164240=10\pdot 2^{3}\pdot 3^{3}\pdot 7^{2}\pdot 11$\\*
 & $1164241=13^{2}\pdot 83^{2}$\\
$89$ & $2859480=10\pdot 2^{2}\pdot 3^{2}\pdot 13^{2}\pdot 47$\\*
 & $2859481=19^{2}\pdot 89^{2}\pdot$\\
$97$ & $1138488=2^{3}\pdot 3\pdot 13\pdot 41\pdot 89$\\*
 & $1138489=11^{2}\pdot 97^{2}$\\
\end{longtable}\endgroup
To calculate the logarithms of all primes less than $200$ one can use to advantage the decompositions of $aa+1$, $a+2$, $..\,aa+81$ found in the tables for circle division, provided one restricts attention to the numbers $a$ that themselves have only primes less than $200$ as divisors. The other $a$ can then be used to calculate the logarithms of the larger prime divisors occurring in them.]
\par\nobreak\smallskip\noindent\hfill\rule{.32\textwidth}{.3pt}\hfill\mbox{}\par

\clearpage\SourceLeaf{514}%
\GaussNewcommand{\BookRunningTitle}{First Ten Thousand Squares}
\pdfbookmark[0]{First Ten Thousand Squares}{en-quadratorum-myrias-prima}\hypertarget{en-quadratorum-myrias-prima}{}\zlabel{en-quadratorum-myrias-prima}
\begin{center}\textbf{POSTHUMOUS PAPERS.\quad FIRST TEN THOUSAND SQUARES.}\end{center}
\begingroup\fontsize{8.5}{10}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1}
\begin{longtable}{@{}r|r|r|r|r|r|r|r|r|r|r@{}}
\hline
 & $10$ & $20$ & $30$ & $40$ & $50$ & $60$ & $70$ & $80$ & $90$ & \\
\hline\endhead
$00$ & $1000$ & $4000$ & $9000$ & $16000$ & $25000$ & $36000$ & $49000$ & $64000$ & $81000$ & $000$\\
$1$ & $02$ & $04$ & $06$ & $08$ & $10$ & $12$ & $14$ & $16$ & $18$ & $001$\\
$2$ & $04$ & $08$ & $12$ & $16$ & $20$ & $24$ & $28$ & $32$ & $36$ & $004$\\
$3$ & $06$ & $12$ & $18$ & $24$ & $30$ & $36$ & $42$ & $48$ & $54$ & $009$\\
$4$ & $08$ & $16$ & $24$ & $32$ & $40$ & $48$ & $56$ & $64$ & $72$ & $016$\\
$5$ & $10$ & $20$ & $30$ & $40$ & $50$ & $60$ & $70$ & $80$ & $81090$ & $025$\\
$6$ & $12$ & $24$ & $36$ & $48$ & $60$ & $72$ & $84$ & $64096$ & $81108$ & $036$\\
$7$ & $14$ & $28$ & $42$ & $56$ & $70$ & $84$ & $49098$ & $64112$ & $26$ & $049$\\
$8$ & $16$ & $32$ & $48$ & $64$ & $80$ & $36096$ & $49112$ & $28$ & $44$ & $064$\\
$09$ & $18$ & $36$ & $54$ & $72$ & $25090$ & $36108$ & $26$ & $44$ & $62$ & $081$\\
$10$ & $20$ & $40$ & $60$ & $80$ & $25100$ & $20$ & $40$ & $60$ & $80$ & $100$\\
$1$ & $22$ & $44$ & $66$ & $88$ & $10$ & $32$ & $54$ & $76$ & $81198$ & $121$\\
$2$ & $24$ & $48$ & $72$ & $16096$ & $20$ & $44$ & $68$ & $64192$ & $81216$ & $144$\\
$3$ & $26$ & $52$ & $78$ & $16104$ & $30$ & $56$ & $82$ & $64208$ & $34$ & $169$\\
$4$ & $28$ & $56$ & $84$ & $12$ & $40$ & $68$ & $49196$ & $24$ & $52$ & $196$\\
$5$ & $30$ & $60$ & $90$ & $20$ & $50$ & $80$ & $49210$ & $40$ & $70$ & $225$\\
$6$ & $32$ & $64$ & $9096$ & $28$ & $60$ & $36192$ & $24$ & $56$ & $81288$ & $256$\\
$7$ & $34$ & $68$ & $9102$ & $36$ & $70$ & $36204$ & $38$ & $72$ & $81306$ & $289$\\
$8$ & $36$ & $72$ & $08$ & $44$ & $80$ & $16$ & $52$ & $64288$ & $24$ & $324$\\
$19$ & $38$ & $76$ & $14$ & $52$ & $25190$ & $28$ & $66$ & $64304$ & $42$ & $361$\\
$20$ & $40$ & $80$ & $20$ & $60$ & $25200$ & $40$ & $80$ & $20$ & $60$ & $400$\\
$1$ & $42$ & $84$ & $26$ & $68$ & $10$ & $52$ & $49294$ & $36$ & $78$ & $441$\\
$2$ & $44$ & $88$ & $32$ & $76$ & $20$ & $64$ & $49308$ & $52$ & $81396$ & $484$\\
$3$ & $46$ & $92$ & $38$ & $84$ & $30$ & $76$ & $22$ & $68$ & $81414$ & $529$\\
$4$ & $1048$ & $4096$ & $44$ & $16192$ & $40$ & $36288$ & $36$ & $64384$ & $32$ & $576$\\
$5$ & $50$ & $4100$ & $50$ & $16200$ & $50$ & $36300$ & $50$ & $64400$ & $50$ & $625$\\
$6$ & $52$ & $04$ & $56$ & $08$ & $60$ & $12$ & $64$ & $16$ & $68$ & $676$\\
$7$ & $54$ & $08$ & $62$ & $16$ & $70$ & $24$ & $78$ & $32$ & $81486$ & $729$\\
$8$ & $56$ & $12$ & $68$ & $24$ & $80$ & $36$ & $49392$ & $48$ & $81504$ & $784$\\
$29$ & $58$ & $16$ & $74$ & $32$ & $25290$ & $48$ & $49406$ & $64$ & $22$ & $841$\\
$30$ & $60$ & $20$ & $80$ & $40$ & $25300$ & $60$ & $20$ & $80$ & $40$ & $900$\\
$1$ & $62$ & $24$ & $86$ & $48$ & $10$ & $72$ & $34$ & $64496$ & $58$ & $961$\\
$2$ & $65$ & $29$ & $93$ & $57$ & $21$ & $85$ & $49$ & $64513$ & $77$ & $024$\\
$3$ & $67$ & $33$ & $9199$ & $65$ & $31$ & $36397$ & $63$ & $29$ & $81595$ & $089$\\
$4$ & $69$ & $37$ & $9205$ & $73$ & $41$ & $36409$ & $77$ & $45$ & $81613$ & $156$\\
$5$ & $71$ & $41$ & $11$ & $81$ & $51$ & $21$ & $49491$ & $61$ & $31$ & $225$\\
$6$ & $73$ & $45$ & $17$ & $89$ & $61$ & $33$ & $49505$ & $77$ & $49$ & $296$\\
$7$ & $75$ & $49$ & $23$ & $16297$ & $71$ & $45$ & $19$ & $64593$ & $67$ & $369$\\
$8$ & $77$ & $53$ & $29$ & $16305$ & $81$ & $57$ & $33$ & $64609$ & $81685$ & $444$\\
$39$ & $79$ & $57$ & $35$ & $13$ & $25391$ & $69$ & $47$ & $25$ & $81703$ & $521$\\
$40$ & $81$ & $61$ & $41$ & $21$ & $25401$ & $81$ & $61$ & $41$ & $21$ & $600$\\
$1$ & $83$ & $65$ & $47$ & $29$ & $11$ & $36493$ & $75$ & $57$ & $39$ & $681$\\
$2$ & $85$ & $69$ & $53$ & $37$ & $21$ & $36505$ & $49589$ & $73$ & $57$ & $764$\\
$3$ & $87$ & $73$ & $59$ & $45$ & $31$ & $17$ & $49603$ & $64689$ & $75$ & $849$\\
$4$ & $89$ & $77$ & $65$ & $53$ & $41$ & $29$ & $17$ & $64705$ & $81793$ & $936$\\
$5$ & $92$ & $82$ & $72$ & $62$ & $52$ & $42$ & $32$ & $22$ & $81812$ & $025$\\
$6$ & $94$ & $86$ & $78$ & $70$ & $62$ & $54$ & $46$ & $38$ & $30$ & $116$\\
$7$ & $96$ & $90$ & $84$ & $78$ & $72$ & $66$ & $60$ & $54$ & $48$ & $209$\\
$8$ & $1098$ & $94$ & $90$ & $86$ & $82$ & $78$ & $74$ & $70$ & $66$ & $304$\\
$94$ & $1100$ & $4198$ & $9296$ & $16394$ & $25492$ & $36590$ & $49688$ & $64786$ & $81884$ & $401$\\
\hline\end{longtable}\endgroup
\clearpage
\begingroup\fontsize{8.5}{10}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1}
\begin{longtable}{@{}r|r|r|r|r|r|r|r|r|r@{}}
\hline
$11$ & $21$ & $31$ & $41$ & $51$ & $61$ & $71$ & $81$ & $91$ & \\
\hline\endhead
$1210$ & $4410$ & $9610$ & $16810$ & $26010$ & $37210$ & $50410$ & $65610$ & $82810$ & $000$\\
$12$ & $14$ & $16$ & $18$ & $20$ & $22$ & $24$ & $26$ & $28$ & $201$\\
$14$ & $18$ & $22$ & $26$ & $30$ & $34$ & $38$ & $42$ & $46$ & $404$\\
$16$ & $22$ & $28$ & $34$ & $40$ & $46$ & $52$ & $58$ & $64$ & $609$\\
$18$ & $26$ & $34$ & $42$ & $50$ & $58$ & $66$ & $74$ & $82882$ & $816$\\
$21$ & $31$ & $41$ & $51$ & $61$ & $71$ & $81$ & $65691$ & $82901$ & $025$\\
$23$ & $35$ & $47$ & $59$ & $71$ & $83$ & $50495$ & $65707$ & $19$ & $236$\\
$25$ & $39$ & $53$ & $67$ & $81$ & $37295$ & $50509$ & $23$ & $37$ & $449$\\
$27$ & $43$ & $59$ & $75$ & $26091$ & $37307$ & $23$ & $39$ & $55$ & $664$\\
$29$ & $47$ & $65$ & $83$ & $26101$ & $19$ & $37$ & $55$ & $73$ & $881$\\
$32$ & $52$ & $72$ & $16892$ & $12$ & $32$ & $52$ & $72$ & $82992$ & $100$\\
$34$ & $56$ & $78$ & $16900$ & $22$ & $44$ & $66$ & $65788$ & $83010$ & $321$\\
$36$ & $60$ & $84$ & $08$ & $32$ & $56$ & $80$ & $65804$ & $28$ & $544$\\
$38$ & $64$ & $90$ & $16$ & $42$ & $68$ & $50594$ & $20$ & $46$ & $769$\\
$40$ & $68$ & $9696$ & $24$ & $52$ & $80$ & $50608$ & $36$ & $64$ & $996$\\
$43$ & $73$ & $9703$ & $33$ & $63$ & $37393$ & $23$ & $53$ & $83083$ & $225$\\
$45$ & $77$ & $09$ & $41$ & $73$ & $37405$ & $37$ & $69$ & $83101$ & $456$\\
$47$ & $81$ & $15$ & $49$ & $83$ & $17$ & $51$ & $65885$ & $19$ & $689$\\
$49$ & $85$ & $21$ & $57$ & $26193$ & $29$ & $65$ & $65901$ & $37$ & $924$\\
$52$ & $90$ & $28$ & $66$ & $26204$ & $42$ & $80$ & $18$ & $56$ & $161$\\
$1254$ & $94$ & $34$ & $74$ & $14$ & $54$ & $50694$ & $34$ & $74$ & $400$\\
$56$ & $4498$ & $40$ & $82$ & $24$ & $66$ & $50708$ & $50$ & $83192$ & $641$\\
$58$ & $4502$ & $46$ & $90$ & $34$ & $78$ & $22$ & $66$ & $83210$ & $884$\\
$61$ & $07$ & $53$ & $16999$ & $45$ & $37491$ & $37$ & $83$ & $29$ & $129$\\
$63$ & $11$ & $59$ & $17007$ & $55$ & $37503$ & $51$ & $65999$ & $47$ & $376$\\
$65$ & $15$ & $65$ & $15$ & $65$ & $15$ & $65$ & $66015$ & $65$ & $625$\\
$67$ & $19$ & $71$ & $23$ & $75$ & $27$ & $79$ & $31$ & $83283$ & $876$\\
$70$ & $24$ & $78$ & $32$ & $86$ & $40$ & $50794$ & $48$ & $83302$ & $129$\\
$72$ & $28$ & $84$ & $40$ & $26296$ & $52$ & $50808$ & $64$ & $20$ & $384$\\
$74$ & $32$ & $90$ & $48$ & $26306$ & $64$ & $22$ & $80$ & $38$ & $641$\\
$76$ & $36$ & $9796$ & $56$ & $16$ & $76$ & $36$ & $66096$ & $56$ & $900$\\
$79$ & $41$ & $9803$ & $65$ & $27$ & $37589$ & $51$ & $66113$ & $75$ & $161$\\
$81$ & $45$ & $09$ & $73$ & $37$ & $37601$ & $65$ & $29$ & $83393$ & $424$\\
$83$ & $49$ & $15$ & $81$ & $47$ & $13$ & $79$ & $45$ & $83411$ & $689$\\
$85$ & $53$ & $21$ & $89$ & $57$ & $25$ & $50893$ & $61$ & $29$ & $956$\\
$88$ & $58$ & $28$ & $17098$ & $68$ & $38$ & $50908$ & $78$ & $48$ & $225$\\
$90$ & $62$ & $34$ & $17106$ & $78$ & $50$ & $22$ & $66194$ & $66$ & $496$\\
$93$ & $66$ & $40$ & $14$ & $88$ & $62$ & $36$ & $66210$ & $83484$ & $769$\\
$95$ & $71$ & $47$ & $23$ & $26399$ & $75$ & $51$ & $27$ & $83503$ & $044$\\
$1297$ & $75$ & $53$ & $31$ & $26409$ & $87$ & $65$ & $43$ & $21$ & $321$\\
$1299$ & $79$ & $59$ & $39$ & $19$ & $37699$ & $79$ & $59$ & $39$ & $600$\\
$1301$ & $83$ & $65$ & $47$ & $29$ & $37711$ & $50993$ & $75$ & $57$ & $881$\\
$04$ & $88$ & $72$ & $56$ & $40$ & $24$ & $51008$ & $66292$ & $76$ & $164$\\
$06$ & $92$ & $78$ & $64$ & $50$ & $36$ & $22$ & $66308$ & $83594$ & $449$\\
$08$ & $4596$ & $84$ & $72$ & $60$ & $48$ & $36$ & $24$ & $83612$ & $736$\\
$11$ & $4601$ & $91$ & $81$ & $71$ & $61$ & $51$ & $41$ & $31$ & $025$\\
$13$ & $05$ & $9897$ & $89$ & $81$ & $73$ & $65$ & $57$ & $49$ & $316$\\
$15$ & $09$ & $9903$ & $17197$ & $26491$ & $85$ & $79$ & $73$ & $67$ & $609$\\
$17$ & $13$ & $09$ & $17205$ & $26501$ & $37797$ & $51093$ & $66389$ & $83685$ & $904$\\
$1320$ & $4618$ & $9916$ & $17214$ & $26512$ & $37810$ & $51108$ & $66406$ & $83704$ & $201$\\
\hline\end{longtable}\endgroup

\clearpage\SourceLeaf{515}
\begingroup\fontsize{8.5}{10}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1}
\begin{longtable}{@{}r|r|r|r|r|r|r|r|r|r|r@{}}
\hline
 & $10$ & $20$ & $30$ & $40$ & $50$ & $60$ & $70$ & $80$ & $90$ & \\
\hline\endhead
$50$ & $1102$ & $4202$ & $9302$ & $16402$ & $25502$ & $36602$ & $49702$ & $64802$ & $81902$ & $500$\\
$1$ & $04$ & $06$ & $08$ & $10$ & $12$ & $14$ & $16$ & $18$ & $20$ & $601$\\
$2$ & $06$ & $10$ & $14$ & $18$ & $22$ & $26$ & $30$ & $34$ & $38$ & $704$\\
$3$ & $08$ & $14$ & $20$ & $26$ & $32$ & $38$ & $44$ & $50$ & $56$ & $809$\\
$4$ & $10$ & $18$ & $26$ & $34$ & $42$ & $50$ & $58$ & $66$ & $74$ & $916$\\
$5$ & $13$ & $23$ & $33$ & $43$ & $53$ & $63$ & $73$ & $83$ & $81993$ & $025$\\
$6$ & $15$ & $27$ & $39$ & $51$ & $63$ & $75$ & $49787$ & $64899$ & $82011$ & $136$\\
$7$ & $17$ & $31$ & $45$ & $59$ & $73$ & $87$ & $49801$ & $64915$ & $29$ & $249$\\
$8$ & $19$ & $35$ & $51$ & $67$ & $83$ & $36699$ & $15$ & $31$ & $47$ & $364$\\
$59$ & $21$ & $39$ & $57$ & $75$ & $25593$ & $36711$ & $29$ & $47$ & $65$ & $481$\\
$60$ & $23$ & $43$ & $63$ & $83$ & $25603$ & $23$ & $43$ & $63$ & $82083$ & $600$\\
$1$ & $25$ & $47$ & $69$ & $91$ & $13$ & $35$ & $57$ & $79$ & $82101$ & $721$\\
$2$ & $27$ & $51$ & $75$ & $16499$ & $23$ & $47$ & $71$ & $64995$ & $19$ & $844$\\
$3$ & $29$ & $55$ & $81$ & $16507$ & $33$ & $59$ & $49885$ & $65011$ & $37$ & $969$\\
$4$ & $32$ & $60$ & $88$ & $16$ & $44$ & $72$ & $49900$ & $28$ & $56$ & $096$\\
$5$ & $34$ & $64$ & $9394$ & $24$ & $54$ & $84$ & $14$ & $44$ & $74$ & $225$\\
$6$ & $36$ & $68$ & $9400$ & $32$ & $64$ & $36796$ & $28$ & $60$ & $82192$ & $356$\\
$7$ & $38$ & $72$ & $06$ & $40$ & $74$ & $36808$ & $42$ & $76$ & $82210$ & $489$\\
$8$ & $40$ & $76$ & $12$ & $48$ & $84$ & $20$ & $56$ & $65092$ & $28$ & $624$\\
$69$ & $42$ & $80$ & $18$ & $56$ & $25694$ & $32$ & $70$ & $65108$ & $46$ & $761$\\
$70$ & $1144$ & $84$ & $24$ & $64$ & $25704$ & $44$ & $84$ & $24$ & $64$ & $900$\\
$1$ & $47$ & $89$ & $31$ & $73$ & $15$ & $57$ & $49999$ & $41$ & $82283$ & $041$\\
$2$ & $49$ & $93$ & $37$ & $81$ & $25$ & $69$ & $50013$ & $57$ & $82301$ & $184$\\
$3$ & $51$ & $4297$ & $43$ & $89$ & $35$ & $81$ & $27$ & $73$ & $19$ & $329$\\
$4$ & $53$ & $4301$ & $49$ & $16597$ & $45$ & $36893$ & $41$ & $65189$ & $37$ & $476$\\
$5$ & $55$ & $05$ & $55$ & $16605$ & $55$ & $36905$ & $55$ & $65205$ & $55$ & $625$\\
$6$ & $57$ & $09$ & $61$ & $13$ & $65$ & $17$ & $69$ & $21$ & $73$ & $776$\\
$7$ & $59$ & $13$ & $67$ & $21$ & $75$ & $29$ & $83$ & $37$ & $82391$ & $929$\\
$8$ & $62$ & $18$ & $74$ & $30$ & $86$ & $42$ & $50098$ & $53$ & $82409$ & $084$\\
$79$ & $64$ & $22$ & $80$ & $38$ & $25796$ & $54$ & $50112$ & $70$ & $28$ & $241$\\
$80$ & $66$ & $26$ & $86$ & $46$ & $25806$ & $66$ & $26$ & $65286$ & $46$ & $400$\\
$1$ & $68$ & $30$ & $92$ & $54$ & $16$ & $78$ & $40$ & $65302$ & $64$ & $561$\\
$2$ & $70$ & $34$ & $9498$ & $62$ & $26$ & $36990$ & $54$ & $18$ & $82482$ & $724$\\
$3$ & $72$ & $38$ & $9504$ & $70$ & $36$ & $37002$ & $68$ & $34$ & $82500$ & $889$\\
$4$ & $75$ & $43$ & $11$ & $79$ & $47$ & $15$ & $83$ & $51$ & $19$ & $056$\\
$5$ & $77$ & $47$ & $17$ & $87$ & $57$ & $27$ & $50197$ & $67$ & $37$ & $225$\\
$6$ & $79$ & $51$ & $23$ & $16695$ & $67$ & $39$ & $50211$ & $83$ & $55$ & $396$\\
$7$ & $81$ & $55$ & $29$ & $16703$ & $77$ & $51$ & $25$ & $65399$ & $73$ & $569$\\
$8$ & $83$ & $59$ & $35$ & $11$ & $87$ & $63$ & $39$ & $65415$ & $82591$ & $744$\\
$89$ & $85$ & $63$ & $41$ & $19$ & $25897$ & $75$ & $53$ & $31$ & $82609$ & $921$\\
$90$ & $88$ & $68$ & $48$ & $28$ & $25908$ & $37088$ & $68$ & $48$ & $28$ & $100$\\
$1$ & $90$ & $72$ & $54$ & $36$ & $18$ & $37100$ & $82$ & $64$ & $46$ & $281$\\
$2$ & $92$ & $76$ & $60$ & $44$ & $28$ & $12$ & $50296$ & $80$ & $64$ & $464$\\
$3$ & $94$ & $80$ & $66$ & $52$ & $38$ & $24$ & $50310$ & $65496$ & $82682$ & $649$\\
$4$ & $96$ & $84$ & $72$ & $60$ & $48$ & $36$ & $24$ & $65512$ & $82700$ & $836$\\
$5$ & $1199$ & $89$ & $79$ & $69$ & $59$ & $49$ & $39$ & $29$ & $19$ & $025$\\
$6$ & $1201$ & $93$ & $85$ & $77$ & $69$ & $61$ & $53$ & $45$ & $37$ & $216$\\
$7$ & $03$ & $4397$ & $91$ & $85$ & $79$ & $73$ & $67$ & $61$ & $55$ & $409$\\
$8$ & $05$ & $4401$ & $9597$ & $16793$ & $89$ & $85$ & $81$ & $77$ & $73$ & $604$\\
$9$ & $1207$ & $4405$ & $9603$ & $16801$ & $25999$ & $37197$ & $50395$ & $65693$ & $82791$ & $801$\\
\hline\end{longtable}\endgroup
\clearpage
\begingroup\fontsize{8.5}{10}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1}
\begin{longtable}{@{}r|r|r|r|r|r|r|r|r|r@{}}
\hline
$11$ & $21$ & $31$ & $41$ & $51$ & $61$ & $71$ & $81$ & $91$ & \\
\hline\endhead
$1322$ & $4622$ & $9922$ & $17222$ & $26522$ & $37822$ & $51122$ & $66422$ & $83722$ & $500$\\
$24$ & $26$ & $28$ & $30$ & $32$ & $34$ & $36$ & $38$ & $40$ & $801$\\
$27$ & $31$ & $35$ & $39$ & $43$ & $47$ & $51$ & $55$ & $59$ & $104$\\
$29$ & $35$ & $41$ & $47$ & $53$ & $59$ & $65$ & $71$ & $77$ & $409$\\
$31$ & $39$ & $47$ & $55$ & $63$ & $71$ & $79$ & $66487$ & $83795$ & $716$\\
$34$ & $44$ & $54$ & $64$ & $74$ & $84$ & $51194$ & $66504$ & $83814$ & $025$\\
$36$ & $48$ & $60$ & $72$ & $84$ & $37896$ & $51208$ & $20$ & $32$ & $336$\\
$38$ & $52$ & $66$ & $80$ & $26594$ & $37908$ & $22$ & $36$ & $50$ & $649$\\
$40$ & $56$ & $72$ & $88$ & $26604$ & $20$ & $36$ & $52$ & $68$ & $964$\\
$43$ & $61$ & $79$ & $17297$ & $15$ & $33$ & $51$ & $69$ & $83887$ & $281$\\
$45$ & $65$ & $85$ & $17305$ & $25$ & $45$ & $65$ & $66585$ & $83905$ & $600$\\
$47$ & $69$ & $91$ & $13$ & $35$ & $57$ & $79$ & $66601$ & $23$ & $921$\\
$50$ & $74$ & $9998$ & $22$ & $46$ & $70$ & $51294$ & $18$ & $42$ & $244$\\
$52$ & $78$ & $10004$ & $30$ & $56$ & $82$ & $51308$ & $34$ & $60$ & $569$\\
$54$ & $82$ & $10$ & $38$ & $66$ & $37994$ & $22$ & $50$ & $78$ & $896$\\
$57$ & $87$ & $17$ & $47$ & $77$ & $38007$ & $37$ & $67$ & $83997$ & $225$\\
$1359$ & $91$ & $23$ & $55$ & $87$ & $19$ & $51$ & $83$ & $84015$ & $556$\\
$1361$ & $4695$ & $29$ & $63$ & $26697$ & $31$ & $65$ & $66699$ &  & $889$\\
$64$ & $4700$ & $36$ & $72$ & $26708$ & $44$ & $80$ & $66716$ &  & $224$\\
$66$ & $04$ & $42$ & $80$ & $18$ & $56$ & $51394$ & $32$ &  & $561$\\
$68$ & $08$ & $48$ & $88$ & $28$ & $68$ & $51408$ &  &  & $900$\\
$71$ & $13$ & $55$ & $17397$ & $39$ & $81$ & $23$ &  &  & $241$\\
$73$ & $17$ & $61$ & $17405$ & $49$ & $38093$ & $37$ &  &  & $584$\\
$75$ & $21$ & $67$ & $13$ & $59$ & $38105$ & $51$ &  &  & $929$\\
$78$ & $26$ & $74$ & $22$ & $70$ & $18$ & $66$ &  &  & $276$\\
$80$ & $30$ & $80$ & $30$ & $80$ & $30$ & $80$ &  &  & $625$\\
$82$ & $34$ & $86$ & $38$ & $26790$ & $42$ & $51494$ &  &  & $976$\\
$85$ & $39$ & $93$ & $47$ & $26801$ & $55$ & $51509$ &  &  & $329$\\
$87$ & $43$ & $10099$ & $55$ & $11$ & $67$ & $23$ &  &  & $684$\\
$90$ & $48$ & $10106$ & $64$ & $22$ & $80$ & $38$ &  &  & $041$\\
$92$ & $52$ & $12$ & $72$ & $32$ & $38192$ & $52$ &  &  & $400$\\
$94$ & $56$ & $18$ & $80$ & $42$ & $38204$ & $66$ &  &  & $761$\\
$97$ & $61$ & $25$ & $89$ & $53$ & $17$ & $81$ &  &  & $124$\\
$1399$ & $65$ & $31$ & $17497$ & $63$ & $29$ & $51595$ &  &  & $489$\\
$1401$ & $69$ & $37$ & $17505$ & $73$ & $41$ & $51609$ &  &  & $856$\\
$04$ & $74$ & $44$ & $14$ & $84$ & $54$ & $24$ &  &  & $225$\\
$06$ & $78$ & $50$ & $22$ & $26894$ & $66$ & $38$ &  &  & $596$\\
$08$ & $82$ & $56$ & $30$ & $26904$ & $78$ & $52$ &  &  & $969$\\
$11$ & $87$ & $63$ & $39$ & $15$ & $38291$ & $67$ &  &  & $344$\\
$13$ & $91$ & $69$ & $47$ & $25$ & $38303$ & $81$ &  &  & $721$\\
$16$ & $4796$ & $76$ & $56$ & $36$ & $16$ & $51696$ &  &  & $100$\\
$18$ & $4800$ & $82$ & $64$ & $46$ & $28$ & $51710$ &  &  & $481$\\
$20$ & $04$ & $88$ & $72$ & $56$ & $40$ & $24$ &  &  & $864$\\
$23$ & $09$ & $10195$ & $81$ & $67$ & $53$ & $39$ &  &  & $249$\\
$25$ & $13$ & $10201$ & $89$ & $77$ & $65$ & $53$ &  &  & $636$\\
$28$ & $18$ & $08$ & $17598$ & $88$ & $78$ & $68$ &  &  & $025$\\
$30$ & $22$ & $14$ & $17606$ & $26998$ & $38390$ & $82$ &  &  & $416$\\
$32$ & $26$ & $20$ & $14$ & $27008$ & $38402$ & $51796$ &  &  & $809$\\
$35$ & $31$ & $27$ & $23$ & $19$ & $15$ & $51811$ &  &  & $204$\\
$1437$ & $4835$ & $10233$ & $17631$ & $27029$ & $38427$ & $51825$ &  &  & $601$\\
\hline\end{longtable}\endgroup

\clearpage\SourceLeaf{516}
\GaussNewcommand{\BookRunningTitle}{Indices of Primes in the Higher Number Domain}
\pdfbookmark[0]{Indices of Primes in the Higher Number Domain}{en-indices-primes-higher}\hypertarget{en-indices-primes-higher}{}\zlabel{en-indices-primes-higher}
\begin{center}\textbf{POSTHUMOUS PAPERS\quad INDICES OF PRIMES IN THE HIGHER NUMBER DOMAIN.}\end{center}
\begingroup\fontsize{8.5}{10}\selectfont\setlength{\tabcolsep}{1.1pt}\GaussNewcommand{\arraystretch}{1}
\begin{longtable}{@{}r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r@{}}
\hline
 & \rotatebox{90}{$-1+2i$} & \rotatebox{90}{$-1-2i$} & \rotatebox{90}{$-3$} & \rotatebox{90}{$3+2i$} & \rotatebox{90}{$3-2i$} & \rotatebox{90}{$1+4i$} & \rotatebox{90}{$1-4i$} & \rotatebox{90}{$-5+2i$} & \rotatebox{90}{$-5-2i$} & \rotatebox{90}{$-1+6i$} & \rotatebox{90}{$-1-6i$} & \rotatebox{90}{$5+4i$} & \rotatebox{90}{$5-4i$} & \rotatebox{90}{$-7$} & \rotatebox{90}{$7+2i$} & \rotatebox{90}{$7-2i$} & \rotatebox{90}{$-5+6i$} & \rotatebox{90}{$-5-6i$} & \rotatebox{90}{$-3+8i$} & \rotatebox{90}{$-3-8i$} & \rotatebox{90}{$5+8i$} & \rotatebox{90}{$5-8i$} & \rotatebox{90}{$9+4i$} & \rotatebox{90}{$9-4i$}\\
\hline
 & \rotatebox{90}{$i$} & \rotatebox{90}{$i$} & \rotatebox{90}{$1-i$} & \rotatebox{90}{$-1-i$} & \rotatebox{90}{$+1-i$} & \rotatebox{90}{$+1-2i$} & \rotatebox{90}{$+1-2i$} & \rotatebox{90}{$+1+i$} & \rotatebox{90}{$-1+i$} & \rotatebox{90}{$+1+i$} & \rotatebox{90}{$-1+i$} & \rotatebox{90}{$+2-i$} & \rotatebox{90}{$+1-2i$} & \rotatebox{90}{$+1-2i$} & \rotatebox{90}{$-1+i$} & \rotatebox{90}{$1+i$} & \rotatebox{90}{$1-i$} & \rotatebox{90}{$-1-i$} & \rotatebox{90}{$1+i$} & \rotatebox{90}{$-1-i$} & \rotatebox{90}{$1-i$} & \rotatebox{90}{$1-i$} & \rotatebox{90}{$1+i$} & \rotatebox{90}{$1+4i$}\\
\hline\endhead
$i$ & $1$ & $1$ & $2$ & $3$ & $3$ & $4$ & $4$ & $7$ & $7$ & $9$ & $9$ & $10$ & $10$ & $12$ & $13$ & $13$ & $15$ & $15$ & $18$ & $18$ & $22$ & $22$ & $24$ & $24$\\
$1+i$ & $2$ & $3$ & $3$ & $7$ & $4$ & $7$ & $5$ & $1$ & $22$ & $1$ & $28$ & $32$ & $2$ & $46$ & $40$ & $1$ & $16$ & $31$ & $1$ & $37$ & $23$ & $23$ & $1$ & $7$\\
$1-i$ & $1$ & $2$ & $1$ & $4$ & $1$ & $3$ & $1$ & $22$ & $15$ & $28$ & $19$ & $22$ & $32$ & $34$ & $27$ & $40$ & $1$ & $16$ & $55$ & $19$ & $1$ & $1$ & $73$ & $79$\\
$-1+2i$ & $\ast$ & $3$ & $7$ & $4$ & $5$ & $9$ & $2$ & $18$ & $12$ & $13$ & $6$ & $27$ & $21$ & $25$ & $19$ & $10$ & $35$ & $9$ & $68$ & $65$ & $10$ & $40$ & $20$ & $63$\\
$-1-2i$ & $1$ & $\ast$ & $5$ & $11$ & $4$ & $14$ & $15$ & $12$ & $18$ & $6$ & $31$ & $31$ & $17$ & $31$ & $10$ & $45$ & $39$ & $5$ & $11$ & $68$ & $40$ & $54$ & $81$ & $44$\\
$-3$ & $3$ & $1$ & $\ast$ & $2$ & $2$ & $3$ & $5$ & $17$ & $3$ & $16$ & $16$ & $25$ & $35$ & $16$ & $21$ & $47$ & $12$ & $12$ & $6$ & $42$ & $51$ & $29$ & $14$ & $50$\\
$3+2i$ & $2$ & $1$ & $6$ & $\ast$ & $1$ & $13$ & $9$ & $13$ & $23$ & $14$ & $35$ & $26$ & $33$ & $3$ & $4$ & $44$ & $28$ & $52$ & $9$ & $44$ & $79$ & $38$ & $36$ & $23$\\
$3-2i$ & $3$ & $2$ & $2$ & $7$ & $\ast$ & $15$ & $11$ & $9$ & $27$ & $17$ & $14$ & $3$ & $6$ & $21$ & $44$ & $4$ & $52$ & $28$ & $44$ & $27$ & $82$ & $57$ & $89$ & $60$\\
$1+4i$ & $1$ & $2$ & $3$ & $9$ & $7$ & $\ast$ & $6$ & $15$ & $20$ & $21$ & $2$ & $8$ & $9$ & $29$ & $22$ & $24$ & $38$ & $11$ & $23$ & $52$ & $27$ & $81$ & $78$ & $1$\\
$1-4i$ & $2$ & $3$ & $1$ & $1$ & $3$ & $10$ & $\ast$ & $20$ & $1$ & $2$ & $3$ & $19$ & $8$ & $11$ & $24$ & $22$ & $41$ & $38$ & $52$ & $5$ & $15$ & $5$ & $79$ & $18$\\
$-5+2i$ & $0$ & $2$ & $1$ & $3$ & $11$ & $11$ & $12$ & $\ast$ & $25$ & $5$ & $28$ & $29$ & $24$ & $30$ & $51$ & $41$ & $19$ & $36$ & $71$ & $66$ & $8$ & $75$ & $91$ & $58$\\
$-5-2i$ & $2$ & $0$ & $3$ & $5$ & $9$ & $4$ & $13$ & $11$ & $\ast$ & $28$ & $23$ & $24$ & $39$ & $18$ & $15$ & $25$ & $36$ & $49$ & $30$ & $53$ & $53$ & $8$ & $70$ & $85$\\
$-1+6i$ & $3$ & $0$ & $4$ & $8$ & $3$ & $5$ & $10$ & $19$ & $22$ & $\ast$ & $29$ & $33$ & $5$ & $22$ & $27$ & $33$ & $34$ & $59$ & $39$ & $67$ & $65$ & $12$ & $39$ & $32$\\
$-1-6i$ & $0$ & $1$ & $4$ & $9$ & $8$ & $6$ & $3$ & $22$ & $5$ & $11$ & $\ast$ & $15$ & $3$ & $10$ & $7$ & $1$ & $29$ & $34$ & $49$ & $21$ & $12$ & $87$ & $32$ & $9$\\
$5+4i$ & $3$ & $3$ & $5$ & $6$ & $11$ & $4$ & $3$ & $5$ & $16$ & $25$ & $15$ & $\ast$ & $32$ & $9$ & $16$ & $9$ & $46$ & $32$ & $69$ & $13$ & $26$ & $55$ & $4$ & $43$\\
$5-4i$ & $1$ & $1$ & $7$ & $5$ & $6$ & $5$ & $12$ & $16$ & $19$ & $33$ & $7$ & $32$ & $\ast$ & $15$ & $35$ & $16$ & $32$ & $46$ & $31$ & $15$ & $33$ & $70$ & $37$ & $28$\\
$-7$ & $1$ & $3$ & $4$ & $7$ & $1$ & $1$ & $7$ & $10$ & $10$ & $10$ & $10$ & $1$ & $11$ & $\ast$ & $28$ & $28$ & $23$ & $53$ & $51$ & $33$ & $83$ & $61$ & $11$ & $5$\\
$7+2i$ & $1$ & $0$ & $1$ & $10$ & $12$ & $2$ & $8$ & $21$ & $9$ & $1$ & $25$ & $36$ & $7$ & $44$ & $\ast$ & $43$ & $55$ & $26$ & $37$ & $10$ & $87$ & $85$ & $27$ & $89$\\
$7-2i$ & $0$ & $3$ & $3$ & $2$ & $10$ & $8$ & $14$ & $23$ & $7$ & $7$ & $19$ & $37$ & $36$ & $20$ & $17$ & $\ast$ & $26$ & $25$ & $46$ & $55$ & $19$ & $65$ & $23$ & $21$\\
$-5+6i$ & $1$ & $1$ & $0$ & $6$ & $10$ & $10$ & $1$ & $25$ & $6$ & $4$ & $27$ & $2$ & $4$ & $43$ & $37$ & $8$ & $\ast$ & $31$ & $21$ & $43$ & $85$ & $2$ & $45$ & $29$\\
$-5-6i$ & $3$ & $3$ & $0$ & $10$ & $6$ & $7$ & $6$ & $6$ & $11$ & $9$ & $4$ & $4$ & $22$ & $13$ & $8$ & $11$ & $1$ & $\ast$ & $25$ & $39$ & $46$ & $19$ & $83$ & $3$\\
$-3+8i$ & $0$ & $3$ & $6$ & $5$ & $4$ & $15$ & $18$ & $7$ & $26$ & $3$ & $33$ & $9$ & $31$ & $23$ & $1$ & $6$ & $33$ & $13$ & $\ast$ & $26$ & $28$ & $24$ & $73$ & $13$\\
$-3-8i$ & $1$ & $0$ & $2$ & $4$ & $11$ & $8$ & $19$ & $26$ & $21$ & $15$ & $21$ & $21$ & $19$ & $17$ & $6$ & $27$ & $43$ & $3$ & $62$ & $\ast$ & $24$ & $28$ & $67$ & $7$\\
$5+8i$ & $2$ & $0$ & $7$ & $7$ & $10$ & $11$ & $15$ & $4$ & $5$ & $9$ & $8$ & $38$ & $13$ & $19$ & $39$ & $7$ & $25$ & $2$ & $24$ & $56$ & $\ast$ & $30$ & $77$ & $79$\\
$5-8i$ & $0$ & $2$ & $5$ & $10$ & $1$ & $9$ & $13$ & $19$ & $4$ & $8$ & $27$ & $23$ & $18$ & $37$ & $33$ & $13$ & $2$ & $55$ & $56$ & $24$ & $74$ & $\ast$ & $1$ & $35$\\
$9+4i$ & $0$ & $1$ & $2$ & $8$ & $5$ & $14$ & $7$ & $11$ & $14$ & $35$ & $4$ & $28$ & $25$ & $39$ & $3$ & $39$ & $21$ & $7$ & $1$ & $11$ & $49$ & $1$ & $\ast$ & $90$\\
$9\quad4i$ & $3$ & $0$ & $6$ & $11$ & $8$ & $1$ & $2$ & $14$ & $25$ & $4$ & $17$ & $35$ & $28$ & $33$ & $13$ & $29$ & $37$ & $51$ & $65$ & $19$ & $23$ & $71$ & $6$ & $\ast$\\
$-1+10i$ & $2$ & $2$ & $5$ & $2$ & $0$ & $7$ & $7$ & $16$ & $17$ & $31$ & $17$ & $21$ & $10$ & $5$ & $46$ & $35$ & $50$ & $45$ & $39$ & $34$ & $57$ & $42$ & $10$ & $54$\\
$-1-10i$ & $2$ & $2$ & $7$ & $0$ & $2$ & $1$ & $1$ & $3$ & $16$ & $35$ & $13$ & $30$ & $31$ & $35$ & $9$ & $46$ & $15$ & $50$ & $70$ & $21$ & $86$ & $79$ & $42$ & $22$\\
$3+10i$ & $1$ & $3$ & $2$ & $0$ & $9$ & $6$ & $5$ & $14$ & $24$ & $23$ & $24$ & $17$ & $18$ & $38$ & $49$ & $50$ & $54$ & $56$ & $14$ & $2$ & $69$ & $51$ & $65$ & $31$\\
$3-10i$ & $1$ & $3$ & $6$ & $3$ & $0$ & $3$ & $10$ & $24$ & $14$ & $24$ & $5$ & $38$ & $27$ & $26$ & $50$ & $23$ & $56$ & $54$ & $38$ & $50$ & $29$ & $3$ & $49$ & $47$\\
$-7+8i$ & $3$ & $2$ & $7$ & $1$ & $9$ & $14$ & $9$ & $22$ & $9$ & $7$ & $22$ & $7$ & $15$ & $12$ & $5$ & $23$ & $48$ & $6$ & $4$ & $47$ & $11$ & $68$ & $58$ & $82$\\
$-7-8i$ & $2$ & $1$ & $5$ & $3$ & $7$ & $15$ & $2$ & $23$ & $22$ & $22$ & $25$ & $5$ & $37$ & $36$ & $49$ & $31$ & $6$ & $48$ & $29$ & $4$ & $68$ & $77$ & $46$ & $70$\\
$-11$ & $2$ & $2$ & $0$ & $11$ & $5$ & $5$ & $3$ & $1$ & $15$ & $24$ & $24$ & $37$ & $7$ & $40$ & $12$ & $12$ & $15$ & $45$ & $61$ & $7$ & $16$ & $16$ & $94$ & $34$\\
$-11+4i$ & $0$ & $1$ & $3$ & $4$ & $3$ & $7$ & $15$ & $14$ & $27$ & $29$ & $13$ & $36$ & $29$ & $26$ & $32$ & $21$ & $57$ & $29$ & $54$ & $30$ & $41$ & $18$ & $9$ & $38$\\
$-11-4i$ & $3$ & $0$ & $1$ & $9$ & $4$ & $9$ & $1$ & $13$ & $14$ & $31$ & $11$ & $39$ & $36$ & $38$ & $47$ & $32$ & $59$ & $27$ & $66$ & $18$ & $62$ & $63$ & $26$ & $39$\\
$7+10i$ & $3$ & $1$ & $3$ & $3$ & $4$ & $12$ & $0$ & $3$ & $1$ & $26$ & $10$ & $23$ & $20$ & $4$ & $6$ & $12$ & $44$ & $22$ & $29$ & $31$ & $47$ & $14$ & $12$ & $75$\\
$7-10i$ & $3$ & $1$ & $1$ & $4$ & $9$ & $0$ & $4$ & $15$ & $17$ & $10$ & $26$ & $20$ & $13$ & $28$ & $12$ & $6$ & $22$ & $44$ & $13$ & $47$ & $58$ & $25$ & $69$ & $84$\\
$11+6i$ & $2$ & $3$ & $4$ & $11$ & $7$ & $0$ & $12$ & $17$ & $4$ & $20$ & $12$ & $7$ & $14$ & $17$ & $18$ & $49$ & $8$ & $29$ & $43$ & $18$ & $13$ & $11$ & $75$ & $20$\\
$11-6i$ & $1$ & $2$ & $4$ & $1$ & $5$ & $4$ & $0$ & $4$ & $3$ & $12$ & $20$ & $34$ & $37$ & $23$ & $23$ & $18$ & $59$ & $8$ & $54$ & $25$ & $77$ & $35$ & $44$ & $69$\\
$-23+2i$ & $1$ & $0$ & $7$ & $2$ & $8$ & $15$ & $4$ & $27$ & $1$ & $20$ & $18$ & $18$ & $32$ & $7$ & $33$ & $36$ & $24$ & $7$ & $26$ & $28$ & $72$ & $66$ & $38$ & $77$\\
$-23-2i$ & $0$ & $3$ & $5$ & $8$ & $2$ & $12$ & $9$ & $15$ & $13$ & $18$ & $20$ & $32$ & $38$ & $1$ & $36$ & $7$ & $37$ & $24$ & $28$ & $62$ & $22$ & $72$ & $35$ & $26$\\
$-9+20i$ & $0$ & $0$ & $2$ & $11$ & $1$ & $3$ & $6$ & $8$ & $16$ & $19$ & $3$ & $20$ & $37$ & $15$ & $42$ & $37$ & $5$ & $42$ & $53$ & $59$ & $39$ & $56$ & $61$ & $16$\\
$-9-10i$ & $0$ & $0$ & $6$ & $7$ & $5$ & $10$ & $5$ & $16$ & $8$ & $21$ & $1$ & $7$ & $20$ & $9$ & $11$ & $42$ & $42$ & $35$ & $41$ & $71$ & $56$ & $17$ & $16$ & $19$\\
$-7+12i$ & $2$ & $1$ & $4$ & $0$ & $11$ & $9$ & $4$ & $12$ & $13$ & $1$ & $14$ & $11$ & $22$ & $20$ & $30$ & $5$ & $42$ & $19$ & $59$ & $50$ & $81$ & $64$ & $87$ & $87$\\
\hline\end{longtable}\endgroup

\clearpage\SourceLeaf{517}
\GaussNewcommand{\BookRunningTitle}{Auxiliary Table for Solving the Indeterminate Equation}
\pdfbookmark[0]{Auxiliary Table for Solving the Indeterminate Equation}{en-hulfstafel-ausschliessung}\hypertarget{en-hulfstafel-ausschliessung}{}\zlabel{en-hulfstafel-ausschliessung}
\begin{center}
\textbf{AUXILIARY TABLE}\\[.7em]
FOR SOLVING THE INDETERMINATE EQUATION
\[
A=fxx+gyy
\]
BY THE METHOD OF EXCLUSION.
\end{center}
\BookRule{.18\textwidth}
It is assumed that a prime $p$ has been chosen as the exclusion number, and that none of the numbers $A$, $f$, $g$ is divisible by it. The table is also restricted to the two cases in which the value of the expression $\frac{A}{f}(\mathrm{mod}.p)$ is either a fixed quadratic residue (always $1$), or a fixed quadratic nonresidue modulo $p$. Finally, the table has been provided only for the case in which $fg$ is a quadratic residue of $p$, and the opposite case has been omitted entirely. Section Six of the \textit{Disquisitiones Arithmeticae} gives sufficient instruction on how to derive easily from the table what it does not contain directly.
\par\medskip\textit{Examples.} Let the equation to be solved be $21680143=xx+78yy$
\par\medskip\noindent 1) Exclusion number $=5$\hfill $fg=\mathrm{N},\quad \frac{A}{f}\equiv3\equiv2\pdot2^2$
\par\noindent From the table $1,4$ for $fg=R$ and hence $0,2,3$ for $fg=\mathrm{N}$,
and for the above case $0,1,4$ or excluded $5n\pm2$
\par\medskip\noindent 2) Exclusion number $=7$\hfill $fg=R,\quad \frac{A}{f}\equiv2\equiv1,3^2$
\par\noindent From the table $0,1,2,5,6$ For the present case $0,3,6,1,4$ and excluded $7n\pm2$
\par\medskip\noindent 3) Exclusion number $=11$\hfill $fg=R,\quad \frac{A}{f}\equiv1$
\par\noindent Thus we obtain $0,1,3,5,6,8,10$; excluded $11n\pm2,4$
\par\medskip\noindent 4) Exclusion number $=17$\hfill $fg=\mathrm{N},\quad \frac{A}{f}\equiv9\equiv1\pdot3^1$
\[
\begin{gathered}
0\pdot1\pdot3\pdot4\pdot6\\
0\pdot3\pdot8\pdot5\pdot1\\
0,2,3,4,6,7\\
\text{Exclusion number}\quad\pm1,5,8
\end{gathered}
\]

\clearpage\SourceLeaf{518}
\begingroup\fontsize{9.5}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.10}
\begin{longtable}{r|c|p{262pt}}
\hline
$p$ & \shortstack{Value of\\$\dfrac{A}{f}(\mathrm{mod}.p)$} & Numbers, taken positively or negatively, to which $x$ must be congruent modulo $p$.\\\hline
\endfirsthead
$p$ & \shortstack{Value of\\$\dfrac{A}{f}(\mathrm{mod}.p)$} & Numbers, taken positively or negatively, to which $x$ must be congruent modulo $p$.\\\hline
\endhead
$3$ & $1$ & $0,1$\\
 & $2$ & $1$\\
$5$ & $1$ & $0,1$\\
 & $2$ & $1$\\
$7$ & $1$ & $0,1,2$\\
 & $6$ & $2,3$\\
$11$ & $1$ & $0,1,3,5$\\
 & $10$ & $1,3,4$\\
$13$ & $1$ & $0,1,2,6$\\
 & $2$ & $1,4,5$\\
$17$ & $1$ & $0,1,3,4,6$\\
 & $3$ & $1,2,4,6$\\
$19$ & $1$ & $0,1,2,3,4,7$\\
 & $18$ & $1,3,6,7,8$\\
$23$ & $1$ & $0,1,4,8,9,10,11$\\
 & $22$ & $1,2,3,4,6,8$\\
$29$ & $1$ & $0,1,5,6,8,9,11,13$\\
 & $2$ & $1,3,5,6,8,13,14$\\
$31$ & $1$ & $0,1,2,4,5,7,10,11,13$\\
 & $30$ & $4,5,6,8,11,12,13,14$\\
$37$ & $1$ & $0,1,2,7,8,10,11,14,16,18$\\
 & $2$ & $1,3,6,7,8,14,15,17,18$\\
$41$ & $1$ & $0,1\pdot 3,9,12,13,14,16,17,18,19$\\
 & $3$ & $1,2,6,7,8,9,11,12,13,17$\\
$43$ & $1$ & $0,1,2,3,7,8,9,11,13,17,18,20$\\
 & $42$ & $1,2,5,6,7,8,9,16,17,19,21$\\
$47$ & $1$ & $0,1,4,6,9,10,11,16,18,19,20,22,23$\\
 & $46$ & $2,3,5,9,13,15,16,18,19,21,22,23$\\
$53$ & $1$ & $0,1,4,5,8,10,12,13,14,16,19,20,21,22$\\
 & $2$ & $1,3,7,8,11,12,15,16,18,21,24,25,26$\\
$59$ & $1$ & $0,1,3,5,10,11,13,14,15,17,19,22,23,24,25,29$\\
 & $58$ & $1,3,6$\\
\end{longtable}\endgroup
\clearpage
\begingroup\fontsize{8.3}{9.2}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.00}
\begin{longtable}{r|r|r|p{113pt}|p{29pt}|p{120pt}}
\hline
\shortstack{Exclusion\\number\\$p$} & $\dfrac{A}{f}$ & $\dfrac{f}{A}$ & \multicolumn{3}{c}{$fg\,R\,p$}\\\cline{4-6}
& & & \multicolumn{2}{c|}{Allowed} & Excluded\\\hline
\endfirsthead
\shortstack{Exclusion\\number\\$p$} & $\dfrac{A}{f}$ & $\dfrac{f}{A}$ & \multicolumn{3}{c}{$fg\,R\,p$}\\\cline{4-6}
& & & \multicolumn{2}{c|}{Allowed} & Excluded\\\hline
\endhead
$3$ & $1$ & $1$ & $0$ & $1\pdot 2$ & \\
 & $2$ & $2$ & $1\pdot 2$ &  & $0$\\
$5$ & $1$ & $1$ & $0$ & $1\pdot 4$ & $2\pdot 3$\\
 & $2$ & $3$ & $1\pdot 4$ &  & $0\pdot 2\pdot 3$\\
 & $3$ & $2$ & $2\pdot 3$ &  & $0\pdot 1\pdot 4$\\
 & $4$ & $4$ & $0$ & $2\pdot 3$ & $1\pdot 4$\\
$7$ & $1$ & $1$ & $0\pdot 2\pdot 5$ & $1\pdot 6$ & $3\pdot 4$\\
 & $2$ & $4$ & $0\pdot 1\pdot 6$ & $3\pdot 4$ & $2\pdot 5$\\
 & $3$ & $5$ & $1\pdot 3\pdot 4\pdot 6$ &  & $0\pdot 2\pdot 5$\\
 & $4$ & $2$ & $0\pdot 3\pdot 4$ & $2\pdot 5$ & $1\pdot 6$\\
 & $5$ & $3$ & $1\pdot 2\pdot 5\pdot 6$ &  & $0\pdot 3\pdot 4$\\
 & $6$ & $6$ & $2\pdot 3\pdot 4\pdot 5$ &  & $0\pdot 1\pdot 6$\\
$11$ & $1$ & $1$ & $0\pdot 3\pdot 5\pdot 6\pdot 8$ & $1\pdot 10$ & $2\pdot 4\pdot 7\pdot 9$\\
 & $2$ & $6$ & $1\pdot 2\pdot 3\pdot 8\pdot 9\pdot 10$ &  & $0\pdot 4\pdot 5\pdot 6\pdot 7$\\
 & $3$ & $4$ & $0\pdot 3\pdot 4\pdot 7\pdot 8$ & $5\pdot 6$ & $1\pdot 2\pdot 9\pdot 10$\\
 & $4$ & $3$ & $0\pdot 1\pdot 5\pdot 6\pdot 10$ & $2\pdot 9$ & $3\pdot 4\pdot 7\pdot 8$\\
 & $5$ & $9$ & $0\pdot 1\pdot 2\pdot 9\pdot 10$ & $4\pdot 7$ & $3\pdot 5\pdot 6\pdot 8$\\
 & $6$ & $2$ & $1\pdot 4\pdot 5\pdot 6\pdot 7\pdot 10$ &  & $0\pdot 2\pdot 3\pdot 8\pdot 9$\\
 & $7$ & $8$ & $2\pdot 3\pdot 5\pdot 6\pdot 8\pdot 9$ &  & $0\pdot 1\pdot 4\pdot 7\pdot 10$\\
 & $8$ & $7$ & $2\pdot 4\pdot 5\pdot 6\pdot 7\pdot 9$ &  & $0\pdot 1\pdot 3\pdot 8\pdot 10$\\
 & $9$ & $5$ & $0\pdot 2\pdot 4\pdot 7\pdot 9$ & $3\pdot 8$ & $1\pdot 5\pdot 6\pdot 10$\\
 & $10$ & $10$ & $1\pdot 3\pdot 4\pdot 7\pdot 8\pdot 10$ &  & $0\pdot 2\pdot 5\pdot 6\pdot 9$\\
$13$ & $1$ & $1$ & $0\pdot 2\pdot 6\pdot 7\pdot 11$ & $1\pdot 12$ & $3\pdot 4\pdot 5\pdot 8\pdot 9\pdot 10$\\
 & $2$ & $7$ & $1\pdot 4\pdot 5\pdot 8\pdot 9\pdot 12$ &  & $0\pdot 2\pdot 3\pdot 6\pdot 7\pdot 10\pdot 11$\\
 & $3$ & $9$ & $0\pdot 2\pdot 5\pdot 8\pdot 11$ & $4\pdot 9$ & $1\pdot 3\pdot 6\pdot 7\pdot 10\pdot 12$\\
 & $4$ & $10$ & $0\pdot 1\pdot 4\pdot 9\pdot 12$ & $2\pdot 11$ & $3\pdot 5\pdot 6\pdot 7\pdot 8\pdot 10$\\
 & $5$ & $8$ & $1\pdot 2\pdot 3\pdot 10\pdot 11\pdot 12$ &  & $0\pdot 4\pdot 5\pdot 6\pdot 7\pdot 8\pdot 9$\\
 & $6$ & $11$ & $3\pdot 4\pdot 6\pdot 7\pdot 9\pdot 10$ &  & $0\pdot 1\pdot 2\pdot 5\pdot 8\pdot 11\pdot 12$\\
 & $7$ & $2$ & $2\pdot 4\pdot 6\pdot 7\pdot 9\pdot 11$ &  & $0\pdot 1\pdot 3\pdot 5\pdot 8\pdot 10\pdot 12$\\
 & $8$ & $5$ & $2\pdot 3\pdot 5\pdot 8\pdot 10\pdot 11$ &  & $0\pdot 1\pdot 4\pdot 6\pdot 7\pdot 9\pdot 12$\\
 & $9$ & $3$ & $0\pdot 5\pdot 6\pdot 7\pdot 8$ & $3\pdot 10$ & $1\pdot 2\pdot 4\pdot 9\pdot 11\pdot 12$\\
 & $10$ & $4$ & $0\pdot 1\pdot 3\pdot 10\pdot 12$ & $6\pdot 7$ & $2\pdot 4\pdot 5\pdot 8\pdot 9\pdot 11$\\
 & $11$ & $6$ & $1\pdot 5\pdot 6\pdot 7\pdot 8\pdot 12$ &  & $0\pdot 2\pdot 3\pdot 4\pdot 9\pdot 10\pdot 11$\\
 & $12$ & $12$ & $0\pdot 3\pdot 4\pdot 9\pdot 10$ & $5\pdot 8$ & $1\pdot 2\pdot 6\pdot 7\pdot 11\pdot 12$\\
$17$ & $1$ & $1$ & $0\pdot 3\pdot 4\pdot 6\pdot 11\pdot 13\pdot 14$ & $1\pdot 16$ & $2\pdot 5\pdot 7\pdot 8\pdot 9\pdot 10\pdot 12\pdot 15$\\
 & $2$ & $9$ & $0\pdot 1\pdot 2\pdot 7\pdot 10\pdot 15\pdot 16$ & $6\pdot 11$ & $3\pdot 4\pdot 5\pdot 8\pdot 9\pdot 12\pdot 13\pdot 14$\\
 & $3$ & $6$ & $1\pdot 2\pdot 4\pdot 6\pdot 11\pdot 13\pdot 15\pdot 16$ &  & $0\pdot 3\pdot 5\pdot 7\pdot 8\pdot 9\pdot 10\pdot 12\pdot 14$\\
 & $4$ & $13$ & $0\pdot 5\pdot 6\pdot 8\pdot 9\pdot 11\pdot 12$ & $2\pdot 15$ & $1\pdot 3\pdot 4\pdot 7\pdot 10\pdot 13\pdot 14\pdot 16$\\
 & $5$ & $7$ & $1\pdot 2\pdot 3\pdot 8\pdot 9\pdot 14\,15\pdot 16$ &  & $0\pdot 4\pdot 5\pdot 6\pdot 7\pdot 10\pdot 11\pdot 12\pdot 13$\\
 & $6\pdot $ & $3$ & $2\pdot 5\pdot 6\pdot 7\pdot 10\pdot 11\pdot 12\pdot 15$ &  & $0\pdot 1\pdot 3\pdot 4\pdot 8\pdot 9\pdot 13\pdot 14\pdot 16$\\
 & $7$ & $5$ & $3\pdot 4\pdot 5\pdot 7\pdot 10\pdot 12\pdot 13\pdot 14$ &  & $0\pdot 1\pdot 2\pdot 6\pdot 8\pdot 9\pdot 11\pdot 15\pdot 16$\\
 & $8$ & $15$ & $0\pdot 2\pdot 3\pdot 4\pdot 13\pdot 14\pdot 15$ & $5\pdot 12$ & $1\pdot 6\pdot 7\pdot 8\pdot 9\pdot 10\pdot 11\pdot 16$\\
 & $9$ & $2$ & $0\pdot 1\pdot 5\pdot 8\,9\pdot 12\pdot 16$ & $3\pdot 14$ & $2\pdot 4\pdot 6\pdot 7\pdot 10\pdot 11\pdot 13\pdot 15$\\
 & $10$ & $12$ & $1\pdot 3\pdot 5\pdot 6\pdot 11\pdot 12\pdot 14\pdot 16$ &  & $0\pdot 2\pdot 4\pdot 7\pdot 8\pdot 9\pdot 10\pdot 13\pdot 15$\\
 & $11$ & $14$ & $3\pdot 6\pdot 7\pdot 8\pdot 9\pdot 10\pdot 11\pdot 14$ &  & $0\pdot 1\pdot 2\pdot 4\pdot 5\pdot 12\pdot 13\pdot 15\pdot 16$\\
 & $12$ & $10$ & $2\pdot 4\pdot 5\pdot 8\pdot 9\pdot 12\pdot 13\pdot 15$ &  & $0\pdot 1\pdot 3\pdot 6\pdot 7\pdot 10\pdot 11\pdot 14\pdot 16$\\
 & $13$ & $4$ & $0\pdot 2\pdot 3\pdot 7\pdot 10\pdot 14\pdot 15$ & $8\pdot 9$ & $1\pdot 4\pdot 5\pdot 6\pdot 11\pdot 12\pdot 13\pdot 16$\\
 & $14$ & $11$ & $1\pdot 4\pdot 7\pdot 8\pdot 9\pdot 10\pdot 13\pdot 16$ &  & $0\pdot 2\pdot 3\pdot 5\pdot 6\pdot 11\pdot 12\pdot 14\pdot 15$\\
 & $15$ & $8$ & $0\pdot 4\pdot 6\pdot 8\pdot 9\pdot 11\pdot 13$ & $\pdot 7\pdot 10$ & $1\pdot 2\pdot 3\pdot 5\pdot 12\pdot 14\pdot 15\pdot 16$\\
 & $16$ & $16$ & $0\pdot 1\pdot 5\pdot 7\pdot 10\pdot 12\pdot 16$ & $4\pdot 13$ & $2\pdot 3\pdot 6\pdot 8\pdot 9\pdot 11\pdot 14\pdot 15$\\
\hline
$p$ & $\dfrac{A}{f}$ & $\dfrac{f}{A}$ & Excluded & & Allowed\\\cline{4-4}\cline{6-6}
& & & \multicolumn{3}{c}{$fg\,N\,p$}\\
\end{longtable}\endgroup

\clearpage\SourceLeaf{519}
\GaussNewcommand{\BookRunningTitle}{Auxiliary Table for Solving the Equation}
\begin{center}\small
\textbf{POSTHUMOUS PAPERS. AUXILIARY TABLE FOR SOLVING THE EQUATION}\\[.4em]
$A=fxx+gyy.$
\end{center}
\begingroup\fontsize{8.7}{10.4}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.00}
\begin{longtable}{r|r|r|p{125pt}|p{28pt}|p{125pt}}
\hline
\shortstack{Exclusion\\number\\$p$} & $\dfrac{A}{f}$ & $\dfrac{f}{A}$ & \multicolumn{3}{c}{$fg\,R\,p$}\\\cline{4-6}
& & & \multicolumn{2}{c|}{Allowed} & Excluded\\\hline
\endfirsthead
\shortstack{Exclusion\\number\\$p$} & $\dfrac{A}{f}$ & $\dfrac{f}{A}$ & \multicolumn{3}{c}{$fg\,R\,p$}\\\cline{4-6}
& & & \multicolumn{2}{c|}{Allowed} & Excluded\\\hline
\endhead
$19$ & $1$ & $1$ & $0\mspace{8mu}2\pdot 3\pdot 4\pdot 7\pdot 12\pdot 15\pdot 16\pdot 17$ & $1\pdot 18$ & $5\pdot 6\pdot 8\mspace{8mu}9\pdot 10\pdot 11\pdot 13\pdot 14$\\
 & $2$ & $10$ & $1\pdot 2\pdot 4\pdot 6\pdot 9\pdot 10\pdot 13\pdot 15\pdot 17\pdot 18$ &  & $0\pdot 3\pdot 5\pdot 7\pdot 8\pdot 11\pdot 12\pdot 14\pdot 16$\\
 & $3$ & $13$ & $4\pdot 5\pdot 6\pdot 7\pdot 9\pdot 10\pdot 12\pdot 13\pdot 14\pdot 15$ &  & $0\pdot 1\pdot 2\pdot 3\pdot 8\pdot 11\pdot 16\pdot 17\pdot 18$\\
 & $4$ & $5$ & $0\pdot 4\pdot 5\pdot 6\pdot 8\pdot 11\pdot 13\pdot 14\pdot 15$ & $2\pdot 17$ & $1\pdot 3\pdot 7\pdot 9\pdot 10\pdot 12\pdot 16\pdot 18$\\
 & $5$ & $4$ & $0\pdot 1\pdot 2\pdot 6\pdot 8\pdot 11\pdot 13\pdot 17\pdot 18$ & $9\pdot 10$ & $3\mspace{8mu}4\pdot 5\pdot 7\pdot 12\pdot 14\pdot 15\pdot 16$\\
 & $6$ & $16$ & $0\pdot 1\pdot 3\pdot 4\pdot 9\pdot 10\pdot 15\pdot 16\pdot 18$ & $5\pdot 14$ & $2\mspace{8mu}6\pdot 7\pdot 8\pdot 11\pdot 12\pdot 13\pdot 17$\\
 & $7$ & $11$ & $0\pdot 1\pdot 3\pdot 5\pdot 6\pdot 13\pdot 14\pdot 16\pdot 18$ & $8\pdot 11$ & $2\pdot 4\pdot 7\pdot 9\pdot 10\pdot 12\pdot 13\pdot 15$\\
 & $8$ & $12$ & $1\pdot 2\pdot 4\pdot 7\pdot 8\pdot 11\pdot 12\pdot 15\pdot 17\pdot 18$ &  & $0\pdot 3\pdot 5\pdot 6\mspace{8mu}9\pdot 10\pdot 13\mspace{8mu}14\pdot 16$\\
 & $9$ & $17$ & $0\pdot 2\pdot 6\pdot 7\pdot 9\pdot 10\pdot 12\pdot 13\pdot 17$ & $3\pdot 16$ & $1\pdot 4\pdot 5\pdot 8\pdot 11\pdot 14\pdot 15\pdot 18$\\
 & $10$ & $2$ & $1\pdot 2\pdot 3\pdot 5\pdot 9\pdot 10\pdot 14\pdot 16\pdot 17\pdot 18$ &  & $0\pdot 4\pdot 6\pdot 7\pdot 8\pdot 11\pdot 12\pdot 13\pdot 15$\\
 & $11$ & $7$ & $0\pdot 2\mspace{8mu}5\pdot 8\pdot 9\pdot 10\pdot 11\pdot 14\pdot 17$ & $7\pdot 12$ & $1\pdot 3\pdot 4\mspace{8mu}6\pdot 13\pdot 15\pdot 16\pdot 18$\\
 & $12$ & $8$ & $1\mathbin{\raisebox{.4ex}{.}} 5\pdot 7\pdot 8\pdot 9\pdot 10\pdot 11\pdot 12\pdot 14\pdot 18$ &  & $0\pdot 2\pdot 3\pdot 4\pdot 6\pdot 13\pdot 15\pdot 16\pdot 17$\\
 & $13$ & $3$ & $2\pdot 3\pdot 4\pdot 5\pdot 8\pdot 11\pdot 14\pdot 15\pdot 16\pdot 17$ &  & $0\pdot 1\pdot 6\pdot 7\pdot 9\pdot 10\pdot 12\pdot 13\pdot 18$\\
 & $14$ & $15$ & $3\pdot 4\pdot 6\pdot 8\pdot 9\pdot 10\pdot 11\pdot 13\pdot 15\pdot 16$ &  & $0\pdot 1\pdot 2\mspace{8mu}5\pdot 7\pdot 12\pdot 14\pdot 17\pdot 18$\\
 & $15$ & $14$ & $2\pdot 3\pdot 5\pdot 6\pdot 7\pdot 12\pdot 13\pdot 14\pdot 16\pdot 17$ &  & $0\pdot 1\pdot 4\pdot 8\pdot 9\pdot 10\pdot 11\pdot 15\pdot 18$\\
 & $16$ & $6$ & $0\pdot 3\pdot 7\pdot 8\pdot 9\pdot 10\pdot 11\pdot 12\pdot 16$ & $4\pdot 15$ & $1\pdot 2\pdot 5\pdot 6\pdot 13\pdot 14\pdot 17\pdot 18$\\
 & $17$ & $9$ & $0\pdot 1\pdot 4\pdot 5\pdot 6\pdot 13\pdot 14\pdot 15\pdot 18$ & $6\pdot 13$ & $2\pdot 3\pdot 8\pdot 9\pdot 10\pdot 11\pdot 16\pdot 17$\\
 & $18$ & $18$ & $1\pdot 3\pdot 6\pdot 7\pdot 8\pdot 11\pdot 12\pdot 13\pdot 16\pdot 18$ &  & $0\pdot 2\pdot 4\pdot 5\pdot 9\pdot 10\pdot 14\pdot 15\pdot 17$\\
$23$ & $1$ & $1$ & $0\pdot 4\pdot 8\pdot 9\pdot 10\pdot 11\pdot 12\pdot 13\pdot 14\pdot 15\pdot 19$ & $1\pdot 22$ & $2\pdot 3\pdot 5\pdot 6\pdot 7\pdot 16\pdot 17\pdot 18\pdot 20\pdot 21$\\
 & $2$ & $12$ & $0\pdot 1\pdot 3\pdot 4\pdot 6\mspace{8mu}9\pdot 14\pdot 17\pdot 19\pdot 20\pdot 22$ & $5\pdot 18$ & $2\pdot 7\pdot 8\pdot 10\pdot 11\pdot 12\pdot 13\pdot 15\pdot 16\pdot 21$\\
 & $3$ & $8$ & $0\pdot 1\pdot 5\pdot 6\pdot 8\pdot 10\pdot 13\pdot 15\pdot 17\pdot 18\pdot 22$ & $7\pdot 16$ & $2\pdot 3\pdot 4\pdot 9\pdot 11\pdot 12\pdot 14\pdot 19\pdot 20\pdot 21$\\
 & $4$ & $6$ & $0\pdot 1\pdot 3\pdot 5\pdot 7\pdot 8\pdot 15\pdot 16\pdot 18\pdot 20\pdot 22$ & $2\pdot 21$ & $4\pdot 6\pdot 9\pdot 10\pdot 11\pdot 12\pdot 13\pdot 14\pdot 17\pdot 19$\\
 & $5$ & $14$ & $1\pdot 2\pdot 4\pdot 5\pdot 7\pdot 9\pdot 14\pdot 16\pdot 18\pdot 19\pdot 21\pdot 22$ &  & $0\pdot 3\pdot 6\pdot 8\pdot 10\pdot 11\pdot 12\pdot 13\pdot 15\pdot 17\pdot 20$\\
 & $6$ & $4$ & $0\pdot 2\pdot 4\pdot 5\pdot 6\pdot 7\pdot 16\pdot 17\pdot 18\pdot 19\pdot 21$ & $11\pdot 12$ & $1\pdot 3\pdot 8\pdot 9\pdot 10\pdot 13\pdot 14\pdot 15\pdot 20\pdot 22$\\
 & $7$ & $10$ & $1\pdot 2\pdot 7\pdot 8\pdot 9\pdot 11\mspace{8mu}12\pdot 14\pdot 15\pdot 16\pdot 21\pdot 22$ &  & $0\pdot 3\mspace{8mu}4\pdot 5\pdot 6\pdot 10\pdot 13\pdot 17\pdot 18\pdot 19\pdot 20$\\
 & $8$ & $3$ & $0\pdot 2\pdot 5\pdot 6\pdot 8\pdot 11\pdot 12\pdot 15\mspace{8mu}17\pdot 18\pdot 21$ & $10\pdot 13$ & $1\pdot 3\pdot 4\pdot 7\pdot 9\pdot 14\pdot 16\pdot 19\pdot 20\pdot 22$\\
 & $9$ & $18$ & $0\pdot 1\pdot 4\mspace{8mu}7\pdot 10\pdot 11\pdot 12\pdot 13\pdot 16\pdot 19\pdot 22$ & $3\pdot 20$ & $2\pdot 5\pdot 6\pdot 8\pdot 9\pdot 14\pdot 15\pdot 17\pdot 18\pdot 21$\\
 & $10$ & $7$ & $1\pdot 2\pdot 3\pdot 5\pdot 10\pdot 11\pdot 12\pdot 13\pdot 18\pdot 20\pdot 21\pdot 22$ &  & $0\pdot 4\pdot 6\pdot 7\pdot 8\pdot 9\pdot 14\pdot 15\pdot 16\pdot 17\pdot 19$\\
 & $11$ & $21$ & $3\pdot 4\pdot 5\pdot 7\pdot 8\pdot 10\mspace{8mu}13\pdot 15\pdot 16\pdot 18\pdot 19\pdot 20$ &  & $0\pdot 1\pdot 2\pdot 6\pdot 9\pdot 11\pdot 12\pdot 14\pdot 17\pdot 21\pdot 22$\\
 & $12$ & $2$ & $0\pdot 2\pdot 3\pdot 7\pdot 10\pdot 11\pdot 12\pdot 13\pdot 16\pdot 20\pdot 21$ & $9\pdot 14$ & $1\pdot 4\pdot 5\pdot 6\pdot 8\pdot 15\pdot 17\pdot 18\pdot 19\pdot 22$\\
 & $13$ & $16$ & $0\pdot 1\pdot 2\pdot 3\pdot 8\pdot 9\pdot 14\pdot 15\pdot 20\pdot 21\pdot 22$ & $6\pdot 17$ & $4\pdot 5\pdot 7\pdot 10\pdot 11\pdot 12\pdot 13\pdot 16\pdot 18\pdot 19$\\
 & $14$ & $5$ & $1\pdot 5\pdot 6\pdot 9\pdot 10\mspace{8mu}11\pdot 12\pdot 13\mspace{8mu}14\pdot 17\pdot 18\pdot 22$ &  & $0\pdot 2\pdot 3\pdot 4\pdot 7\pdot 8\pdot 15\pdot 16\pdot 19\pdot 20\pdot 21$\\
 & $15$ & $20$ & $3\pdot 5\pdot 6\pdot 7\pdot 9\pdot 11\pdot 12\pdot 14\pdot 16\pdot 17\pdot 18\pdot 20$ &  & $0\pdot 1\pdot 2\pdot 4\pdot 8\pdot 10\pdot 13\mspace{8mu}15\pdot 19\pdot 21\pdot 22$\\
 & $16$ & $13$ & $0\pdot 2\pdot 6\pdot 7\pdot 9\pdot 10\pdot 13\pdot 14\pdot 16\pdot 17\mspace{8mu}21$ & $4\pdot 19$ & $1\pdot 3\pdot 5\pdot 8\pdot 11\pdot 12\pdot 15\pdot 18\pdot 20\pdot 22$\\
 & $17$ & $19$ & $1\pdot 2\pdot 3\pdot 4\pdot 6\pdot 10\pdot 13\pdot 17\pdot 19\pdot 20\pdot 21\pdot 22$ &  & $0\pdot 5\pdot 7\pdot 8\pdot 9\pdot 11\pdot 12\pdot 14\pdot 15\pdot 16\pdot 18$\\
 & $18$ & $9$ & $0\pdot 3\pdot 4\pdot 5\pdot 9\pdot 11\pdot 12\pdot 14\pdot 18\pdot 19\pdot 20$ & $8\pdot 15$ & $1\pdot 2\pdot 6\pdot 7\pdot 10\pdot 13\pdot 16\pdot 17\pdot 21\pdot 22$\\
 & $19$ & $17$ & $1\pdot 4\pdot 6\pdot 7\pdot 8\pdot 11\pdot 12\pdot 15\pdot 16\pdot 17\pdot 19\pdot 22$ &  & $0\pdot 2\pdot 3\pdot 5\pdot 9\pdot 10\pdot 13\pdot 14\pdot 18\pdot 20\pdot 21$\\
 & $20$ & $15$ & $2\pdot 4\pdot 5\pdot 8\pdot 9\pdot 10\pdot 13\pdot 14\pdot 15\pdot 18\mspace{8mu}19\pdot 21$ &  & $0\pdot 1\pdot 3\pdot 6\pdot 7\pdot 11\pdot 12\pdot 16\pdot 17\pdot 20\pdot 22$\\
 & $21$ & $11$ & $3\pdot 6\pdot 7\pdot 8\pdot 9\pdot 10\pdot 13\pdot 14\pdot 15\pdot 16\pdot 17\pdot 20$ &  & $0\pdot 1\pdot 2\pdot 4\pdot 5\pdot 11\pdot 12\pdot 18\pdot 19\pdot 21\pdot 22$\\
 & $22$ & $22$ & $2\pdot 3\pdot 4\pdot 6\mspace{8mu}8\pdot 11\pdot 12\pdot 15\pdot 17\pdot 19\pdot 20\pdot 21$ &  & $0\pdot 1\pdot 5\pdot 7\pdot 9\pdot 10\pdot 13\pdot 14\pdot 16\pdot 18\pdot 22$\\*
\hline
$p$ & $\dfrac{A}{f}$ & $\dfrac{f}{A}$ & Excluded & & Allowed\\*\cline{4-4}\cline{6-6}
& & & \multicolumn{3}{c}{$fg\,N\,p$}\\
\end{longtable}\endgroup

\clearpage\SourceLeaf{520}
\GaussNewcommand{\BookRunningTitle}{Section Eight.}
\pdfbookmark[0]{Section Eight. A Fuller Consideration of Certain Investigations Concerning Circle Division.}{en-sectio-octava}\hypertarget{en-sectio-octava}{}\zlabel{en-sectio-octava}
\begin{center}
\textbf{SECTION EIGHT.}\\[1em]
A FULLER CONSIDERATION OF CERTAIN INVESTIGATIONS CONCERNING CIRCLE DIVISION.
\end{center}
\BookRule{.18\textwidth}
\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{367.}{en-sectio-octava-art-367}\centerline{\textbf{367.}}\nobreak\smallskip
What we set out in the latter part of Section Seven, from Article $355$ onward, certainly gives substantial examples of the great fertility of the theory of circle division, and of the remarkable connection linking this subject with various \textit{arithmetic} investigations. There, however, the severe limits of space and time allowed us only to touch lightly on this field, which rewards our efforts with a richer harvest the further we advance into it. We therefore intend to take up here again one or another of the questions begun there and discuss them more fully: readers will certainly see with great wonder that the solution of several arithmetic problems, which anyone would have expected to be worlds apart from this subject, rests on this foundation.
\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{368.}{en-sectio-octava-art-368}\centerline{\textbf{368.}}\nobreak\smallskip
The investigation begun in Article $356$ offers an especially fruitful subject. There we divided the collection of roots of the equation $x^n-1=0$ (excluding unity) into two classes and showed how to determine the sum in each class. These sums were $=-\frac12+\frac12\surd n$ and $-\frac12-\frac12\surd n$ when $n$ has the form $4n+1$, or $=-\frac12+\frac12\surd -n$ and $-\frac12-\frac12\surd -n$ when $n$ has the form $4n+3$. Yet there we had not only \SourceLeaf{521}restricted ourselves to the case where $n$ is a \textit{prime number}; we had also, what was of much greater importance still, left the \textit{sign} of the radical quantity undetermined, or rather neglected to support this determination, indicated in a few words, with a solid proof. We must therefore make good these deficiencies before anything else.
\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{369.}{en-sectio-octava-art-369}\centerline{\textbf{.369.}}\nobreak\smallskip
Now let $n$ be any positive integer, and $R$ a root of the equation $x^n-1\pdot=0$ none of whose powers preceding the power with exponent $n$ equals unity (see Article $359$, II.). As in Section VII, let us denote by $[\lambda]$ the power $R^\lambda$, so that $[0]=1$, $[1]$, $[2]$, $[3]\dotsfour[n-1]$ represent all the roots of the equation $x^n-1=0$. Further, let us denote the sum
\[
{}[0]+[1]+[4]+[9]+\dotsfour+[(n-1)^2]\quad\text{by }\Sigma[\mathfrak{Q}]
\]
and more generally
\[
{}[0]+[\lambda]+[4\lambda]+[9\lambda]\dotsfour+[\lambda(n-1)^2]\quad\text{by }\Sigma[\mathfrak{Q}\lambda]
\]
so that $\mathfrak{Q}$ denotes, without further specification, the squares of the numbers $0,1,2,3\dotsfour n-1$. Thus, just as in general $[\lambda]=[\mu]$ when $\lambda$, $\mu$ are any integers (positive or negative) congruent modulo $n$, we also have $\Sigma[\mathfrak{Q}\lambda]=\Sigma[\mathfrak{Q}\mu]$ when $\lambda\equiv\mu$. With these preparations we have the following.
\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{370.}{en-sectio-octava-art-370}\centerline{\textbf{370.}}\nobreak\smallskip
\textsc{Problem.} \textit{Determine the product of the two sums $\Sigma[\mathfrak{Q}]$ and $\Sigma[-\mathfrak{Q}]$.}
\par\noindent\textit{Solution.} Since $nn\equiv0$, $(n+1)^2\equiv1$, $(n+2)^2\equiv4$, etc. $(\mathrm{mod}.n)$, it is easy to see that $\Sigma[\mathfrak{Q}]$ becomes
\[
\begin{aligned}
&=[1]+[4]+[9]+[16]\dotsfive+[nn]\\
&=[4]+[9]+[16]+[25]\dotsfive+[(n+1)]^2\\
&=[9]+[16]+[25]+[36]\dotsfive+[(n+2)^2]
\end{aligned}
\]
\centerline{etc.\quad or in general}
\[
{}=[kk]+[(k+1)^2]+[(k+2)^2]+[(k+3)^2]\dotsfour+[(n+k-1)^2]
\]
Hence $[-kk]\times\Sigma[\mathfrak{Q}]$
\[
{}=[0]+[2k+1]+[4k+4]+[6k+9]\dotsfive+[(n-1)^2+2(n-1)k]
\]

\SourceLeaf{522}Hence $\Sigma[-\mathfrak{Q}]\times\Sigma[\mathfrak{Q}]$ expands into
\[
\begin{aligned}
&-[0]+[1]+[4]+[9]\dotsfive+[(n-1)^2]\\
&+[0]+[3]+[8]+[15]\dotsfive+[nn-1]\\
&+[0]+[5]+[12]+[21]\dotsfive+[nn+2n-3]\\
&+[0]+[7]+[16]+[27]\dotsfive+[nn+4n-5]\\
&+\text{etc.}\\
&+[0]+[2n-1]+[4n]+[6n+3]\dotsfive+[3nn-6n+3]
\end{aligned}
\]
Summing these parts \textit{vertically} gives
\[
\begin{aligned}
&n[0]+[1]\times\frac{1-[2n]}{1-[2]}+[4]\frac{1-[4n]}{1-[4]}+[9]\frac{1-[6n]}{1-[6]}\\
&\qquad+\text{etc.}+[(n-1)^2]\times\frac{1-[2nn-2n]}{1-[2n-2]}
\end{aligned}
\]
In this expression all parts except the first vanish whenever $n$ is odd; for then all of $1-[2n]$, $1-[4n]$, $1-[6n]$, etc. become $=0$, whereas none of the denominators $1-[2]$, $1-[4]$, $1-[6]$, $1-[8]$, etc. up to $1-[2n-2]$ does. When $n$ is even, however, one of the denominators is also $=0$, namely $1-[n]$, to which the term $[\frac14nn]\times\frac{1-[nn]}{1-[n]}$ corresponds; the sum of the parts from which this term arose becomes $=n[\frac14nn]$. Here again we must distinguish two cases. When $n$ is divisible by four, $\frac14nn\equiv0\, (\mathrm{mod}.n)$ and therefore $[\frac14nn]=1$; but when $n$ is twice an odd number, $\frac14nn\equiv\frac12n\, (\mathrm{mod}.n)$ and therefore necessarily $[\frac14nn]=-1$. We finally conclude that
\par\noindent 1) for an odd value of $n$, the required product is $=n$
\par\noindent 2) for a value divisible by four, the product is $=2n$
\par\noindent 3) for a value that is twice an odd number, it is $=0$.\quad Q. E. I.
\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{371.}{en-sectio-octava-art-371}\centerline{\textbf{371.}}\nobreak\smallskip
It is now worth considering the nature of the sum $\Sigma[\mathfrak{Q}]$ more closely.
\par I. Since we may replace the squares $0$, $1$, $4$, $9$, $16$, etc. by their least residues modulo $n$, it is evident that if $M$ denotes, without further specification, the quadratic residues of the number $n$ from $0$ to $n-1$, and $m$ the number of roots of the congruence $xx\equiv M(\mathrm{mod}.m)$, then $\Sigma[\mathfrak{Q}]=\Sigma m[M]$. We showed how to determine the number $m$ in Articles $104$, $105$.
\par II. If $n$ is an (odd) prime, then for $M=0$ we have $m=1$, whereas for every other value of $M$ we have $m=2$. If $n$ is a power of an odd prime $=p^\nu$, then $m=2$ for every value of $M$ not divisible by $p$\quad\textemdash
\par\nobreak\noindent\hbox to\linewidth{\textemdash\hfil\textemdash\hfil\textemdash\hfil\textemdash\hfil\textemdash\hfil\textemdash\hfil\textemdash\hfil\textemdash\hfil\textemdash\hfil\textemdash\hfil\textemdash\hfil\textemdash\hfil\textemdash\hfil\textemdash\hfil\textemdash\hfil\textemdash\hfil\textemdash}\par

\SourceLeaf{523}\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{372.}{en-sectio-octava-art-372}\centerline{\textbf{372.}}\nobreak\smallskip
If $n$ is an (odd) prime, the residues $m$ consist of zero, for which $M=1$, and $\frac12(n-1)$ other numbers, for which $M=2$. Denoting these residues (excluding the residue $0$), without further specification, by $\mu$, our progression is $=1+2\Sigma r^\mu$. Further, if $\nu$ denotes, without further specification, all remaining numbers below $n$, whose number is likewise $\frac12(n-1)$ and which comprise all quadratic nonresidues of $n$ below $n$, then evidently
\[
1+\Sigma r^\mu+\Sigma r^\nu=1+r+rr+r^3\dotsfour+r^{n-1}=\frac{1-r^n}{1-r}=0
\]
Thus, setting the sum of our progression, that is $1+2\Sigma r^\mu=A$, we have $1+2\Sigma r^\nu=-A$, and also $\Sigma r^\mu-\Sigma r^\nu=A$.
\par By Article $356$ we therefore have $A=\pm\surd n$ or $\pm\surd{-n}$, according as $n$ is $\equiv1$ or $\equiv3\, (\mathrm{mod}.4)$. But this does not yet determine the sign of the root.
\par If, in our progression, which we shall denote by $\Pi$, we replace $r$ by another similar root of the equation $x^n-1=0$, say $r^{\prime}=r^\lambda$, let $\Pi^{\prime}$ be the result.
\par\medskip\Needspace{26\baselineskip}\pdfbookmark[1]{373.}{en-sectio-octava-art-373}\centerline{\textbf{373.}}\nobreak\smallskip
If $n$ is the square or a higher power of a prime, say $=p^\pi$, some residues $m$ consist of numbers not divisible by $p$; others are divisible by $pp$ but not by a higher power of $p$; others can be divided by $p^4$ but not. by $p^5$; and so on to those divisible by $p^{\pi-2}$ but not by $p^{\pi-1}$, or by $p^{\pi-1}$ but not by $p^\pi$, according as $\pi$ is even or odd. Finally there is the residue $0$, the only one divisible by $p^\pi$ (compare Article $102$). Now denote, without further specification, by $\mu$ the quadratic residues of the number $p$ below $p$, excluding zero (whose number is $=\frac12(p-1)$). Those different classes of residues are then represented as follows. The first, which are not divisible by $p$, are represented by $\mu+kp$, where for $k$ we must substitute all integers from $0$ to $p^{\pi-1}-1$, so that the number of all residues contained in this form is $=\frac12(p-1)p^{\pi-1}$; for each of these, $M=2$. The sum of all terms in $\Pi$ corresponding to these residues is
\[
\begin{aligned}
&=2\Sigma r^{\mu+kp}=2\Sigma r^\mu\pdot\Sigma r^{kp}\\
&=2\Sigma r^\mu\pdot\frac{r^{p^\pi}-1}{r^p-1}=0
\end{aligned}
\]
The second class of residues is represented by $\mu pp+kp^3$, where for $k$ we must substitute all integers from $0$ to $p^{\pi-3}-1$, so that the number of all residues contained in this

\SourceLeaf{524}form is $=\frac12(p-1)p^{\pi-3}$; for each of them, however, $M=2p$. The sum of the terms in $\Pi$ arising from these becomes
\[
\begin{aligned}
&=2p\Sigma r^{\mu pp+kp^3}=2p\Sigma r^{\mu pp}\pdot\Sigma r^{kp^3}\\
&=2p\Sigma r^{\mu pp}\pdot\frac{r^{p^\pi}-1}{r^{p^3}-1}=0
\end{aligned}
\]
provided that $\pi>3$. Similarly, the third, fourth, etc. class is represented by $\mu p^4+kp^5$, $\mu p^6+kp^7$, etc., where for $k$ we must take all integers from $0$ to $p^{\pi-5}-1$, $p^{\pi-7}-1$, etc.; for these, $M=2pp$, $M=2p^3$, etc. The sum of the terms in $\Pi$ arising from the third, fourth, etc. class vanishes provided that $\pi>5$, $\pi>7$, etc.. respectively.
\par We conclude that when $\pi$ is even, in $\Pi$ only the terms corresponding to the residue $0$ remain, and these are $=1$; for these, however, $M=p^{\frac12\pi}$, so that the sum of all terms in $\Pi$ is $=p^{\frac12\pi}$.
\BookRule{.27\textwidth}

\clearpage\GaussNewcommand{\BookRunningTitle}{Gauss to Dirichlet.}
\begingroup\fontsize{10.5}{12}\selectfont
\pdfbookmark[0]{Gauss to Dirichlet.}{en-gauss-an-dirichlet}\hypertarget{en-gauss-an-dirichlet}{}\zlabel{en-gauss-an-dirichlet}
\begin{center}\textbf{GAUSS TO DIRICHLET.}\end{center}
\begin{center}
\begin{tabular}{ll}
\hline
To Monsieur&\\
\quad Monsieur \textsc{Lejeune Dirichlet}&\quad in Paris.\\
\hline
\end{tabular}
\end{center}
I would have thanked you earlier for the memoir you so kindly sent me and for the great pleasure it gave me, had I not wished first to hear something of the outcome of my efforts in Berlin concerning your wishes and, I may add, my own. I am extremely pleased now to see, from a letter received from the Secretary of the Academy in Berlin, that we may hope that they will soon be willing to secure a suitable permanent position for you in your homeland.

\par\SourceLeaf{525}The rarer this inclination is, the more pleased I am to find you so strongly drawn to the part of mathematics that has always been my favourite study. I sincerely wish you circumstances in which you remain as far as possible master of your time and of the choice of your work. Immediately after the appearance of my Disquisitiones, other kinds of work, and later my circumstances, greatly hindered me from following my inclination as much as I would have wished. Instead of a second part of that work, which I formerly intended, I shall in all probability have to confine myself to presenting a memoir on an individual subject from time to time.
The three memoirs of this kind that have so far appeared in the 16th volume of the local Commentationes and in the first and fourth volumes of the Commentationes recentiores, however, contain (apart from a portion of the second) none of the subjects I already had in mind in 1801 for the continuation, but new ones. My later work of this kind likewise concerns a new subject, namely the theory of biquadratic residues, which I intend to present in about three memoirs; the first of these will shortly be printed for the sixth volume of the Comment. rec., and the main material for the remainder, as well as for the similar theory of cubic residues, may be regarded as essentially settled, although little of it has yet been properly put on paper.
\par Please give my regards to Herr von \textsc{Humboldt}, if he is still in Paris, and excuse my not writing to him directly now by my concern that the letter might not reach him, since, as I hear, he intended to leave Paris.
\par\Needspace{5\baselineskip}With sincere esteem
\par\nobreak\noindent\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}r@{}}
&Yours most devotedly\\
Göttingen, 13 September 1826.&C. F. \textsc{Gauss}.\\
\end{tabular*}
\BookRule{.25\textwidth}
\par\endgroup

\clearpage\SourceLeaf{526}\pdfbookmark[1]{For Your Kind Letter}{en-gauss-dirichlet-fur-ihr-gutiges-schreiben}
I offer you, my highly esteemed friend, my most sincere thanks for your kind letter and for kindly sending your two memoirs. I am pleased to see the growing interest now beginning to be taken in investigations of higher arithmetic. I very much liked the successful way in which you derive the second, concerning the biquadratic residuacity of the number 2, from the first.
\par Presumably the 6th volume of our Commentationes has now reached Breslau, so you will probably be familiar by now with my Commentatio prima on biquadratic residues: if an opportunity arises, I would also gladly send you a separate copy. I could have chosen among several methods of proving the theorem in it; but you will see why I preferred the method used there, chiefly because the classification of 2 for those moduli for which it is a quadratic nonresidue (under $B$ or $D$) must be regarded as an essential part of the theorem, to which most other methods of proof seem inapplicable.
\par I have had all the material for the entire investigation for 23 years, and the proofs of its main theorems (among which the theorem in the first memoir is \textit{not} yet to be counted) for about 14 years \textemdash{} (although I wish and hope to be able to simplify something further in the latter, the proofs) \textemdash{}. I have planned the investigation for about 3 memoirs. I have already begun writing the second, and hope to finish it before long, unless the surveying duties recently assigned to me again cause some delay.
\par I had already also announced the concluding theorem $b\equiv\frac12rr\, (\mathrm{mod}.p)$ in the local gel. Anzeigen three years ago and drawn attention to the remarkable knot still to be untied in connection with it; but I have not yet heard of anyone attempting it. A few days ago I did succeed with \textit{one half}, and this discovery gave me all the more pleasure because it does not rest on induction at all \textemdash{} for I confess that I would not have expected precisely \textit{this} connection \textemdash{} but a priori on combining other \textit{very intricate} and interesting investigations, already 28 years old but still entirely unpublished,

\SourceLeaf{527}of which a faint indication is given in the closing note of the Disquis. Arithm. p. 668 [\textsc{Gauss} Werke vol. I. p. 466].
\par This is a sufficient criterion for the case where $p$ has the form $8n+5$.
\par Let the number of classes formed by the binary forms in each of the two kinds for the determinant $-p$ be $=k$. The beginning of a table I constructed up to the determinant $-3000$ is in Disquis. Arithm. p. 520. [Art. 303.] It should also be noted that for a $p$ of the assumed form we always have $k=2m+1$ when $m$ denotes the number of decompositions of $p$ into three positive squares (I say positive to exclude $0$), as \textsc{Legendre} found by induction and as was first proved in the Disquis. Arithm. from the theory of \textit{ternary} forms. For example,
\begingroup\fontsize{8.7}{11}\selectfont\setlength{\arraycolsep}{2pt}
\[
\begin{array}{r*{10}{c}l}
\text{for }p=&5,&13,&29,&37,&53,&61,&101,&109,&149,&157&\text{etc.}\\
k=&1,&1,&3,&1,&3,&3,&7,&3,&7,&3&\\
m=&0,&0,&1,&0,&1,&1,&3,&1,&3,&1&\\[5pt]
&&&\overline{\begin{array}{c}4\\9\\16\end{array}}&\overline{\vphantom{\begin{array}{c}0\\0\\0\end{array}}\hspace{1em}}&\overline{\begin{array}{c}1\\16\\36\end{array}}&\overline{\begin{array}{c}9\\16\\36\end{array}}&\SourceVectorBrace{\begin{array}{ccc}1&4&16\\36&16&36\\64&81&49\end{array}}&\overline{\begin{array}{c}9\\36\\64\end{array}}&\SourceVectorBrace{\begin{array}{ccc}1&4&36\\4&64&64\\144&81&49\end{array}}&\overline{\begin{array}{c}4\\9\\144\end{array}}&
\end{array}
\]
\endgroup
With this assumption, the value of $b$ that is $\equiv\frac12rr\, (\mathrm{mod}.p)$ is always
\[
{}\equiv2k+a-1\equiv4m+a+1\ (\mathrm{mod}.8)
\]
which completely determines the sign of $b$. Here are 22 examples, doubling the extent of the table given at the end of the memoir.
\begin{center}
\begin{tabular}{r|r|r|r||r|r|r|r}
$p$&$k$&$a$&$b$&$p$&$k$&$a$&$b$\\\hline
$5$&$1$&$+1$&$+2$&$181$&$5$&$+9$&$+10$\\
$13$&$1$&$-3$&$-2$&$197$&$5$&$+1$&$-14$\\
$29$&$3$&$+5$&$+2$&$229$&$5$&$-15$&$+2$\\
$37$&$1$&$+1$&$-6$&$269$&$11$&$+13$&$+10$\\
$53$&$3$&$-7$&$-2$&$277$&$3$&$+9$&$+14$\\
$61$&$3$&$+5$&$-6$&$293$&$9$&$+17$&$+2$\\
$101$&$7$&$+1$&$-10$&$317$&$5$&$-11$&$+14$\\
$109$&$3$&$-3$&$+10$&$349$&$7$&$+5$&$+18$\\
$149$&$7$&$-7$&$-10$&$373$&$5$&$-7$&$+18$\\
$157$&$3$&$-11$&$-6$&$389$&$11$&$+17$&$-10$\\
$173$&$7$&$+13$&$+2$&$397$&$3$&$-19$&$-6$\\
\end{tabular}
\end{center}

\par\SourceLeaf{528}The rule can therefore also be expressed as follows; (always assuming $p\equiv5\ (\mathrm{mod}.8)$)
\[
\begin{aligned}
\text{We have }b&\equiv a+1\ (\mathrm{mod}.8),&\quad&\text{if }m\text{ is even}\\
b&\equiv a+5&&\text{if }m\text{ is odd.}
\end{aligned}
\]
I do not yet venture a conjecture as to whether a still simpler criterion is possible for distinguishing the case of even $m$ from the odd case \textit{in advance}, that is, without knowing the value of $m$ itself, since, as I remarked above, this connection is still entirely new.
\newpage
\par For the case $p\equiv1\ (\mathrm{mod}.8)$ the above congruence $b\equiv2k+a-1\ (\mathrm{mod}.8)$ remains correct, but it no longer determines the sign of $b$, since both the positive and the negative values of $b$ satisfy it. Here $k$ is always even, $=2m$ (with $m$ understood just as above), or $=2m+2$ if $m$ denotes the number of decompositions of $p$ into 3 positive \textit{unequal} squares, and $b\equiv0\ (\mathrm{mod}.4)$, or $b\equiv-b\ (\mathrm{mod}.8)$. I conjecture that the case $p\equiv1\ (\mathrm{mod}.8)$ or $b\equiv0\ (\mathrm{mod}.4)$ calls for deeper investigation, and perhaps again
\[
\begin{aligned}
b&\equiv4\ (\mathrm{mod}.8)&&\text{easier than }b\equiv0\ (\mathrm{mod}.8)\\
b&\equiv8\ (\mathrm{mod}.16)&&\text{easier than }b\equiv0\ (\mathrm{mod}.16)
\end{aligned}
\]
etc.
\par\Needspace{5\baselineskip}With the highest esteem I remain
\par\nobreak\noindent\hfill Yours most devotedly in friendship
\par\nobreak\noindent Göttingen, 30 May 1828.\hfill C. F. \textsc{Gauss}.
\BookRule{.25\textwidth}

\clearpage\SourceLeaf{529}\GaussNewcommand{\BookRunningTitle}{Remarks.}
\pdfbookmark[0]{Remarks.}{en-bemerkungen-second-impression}\hypertarget{en-bemerkungen-second-impression}{}\zlabel{en-bemerkungen-second-impression}
\begin{center}\textbf{REMARKS.}\end{center}
\BookRule{.16\textwidth}
In this second volume of \textsc{Gauss}’s works I have included all his memoirs, essays and tables on higher arithmetic, insofar as they are not already covered by the seven sections of the \textit{Disqu. Arithm.}: the five memoirs published in the ‘\textit{Commentationes societatis regiae scientiarum Gottingensis}’ (in quarto), the reviews of these works of his own and of some works by others published in the ‘\textit{Göttingischen Gelehrten Anzeigen}’ (in octavo) (unsigned by \textsc{Gauss}, but confirmed as his through the records of the Göttingen University Library), and a selection from his manuscript remains.
\par In the second printing I have also added the tables ‘Circuli quadratura nova’, ‘On Calculating Logarithms’, ‘Quadratorum myrias prima’, ‘Indices of Primes in the Higher Number Domain’, ‘Auxiliary Table for Solving the Indeterminate Equation $A=fxx+gyy$ by the Method of Exclusion’, as well as ‘Sectio octava’, as far as it was written down, and finally two letters from \textsc{Gauss} to \textsc{Dirichlet}, as essential parts of the history of higher arithmetic.
\par To make the subjects in so extensive a volume easier to survey, the theorems are distinguished typographically in the same way. To make both the earlier editions and the present one easier to use, references to the Disq. Arithm. give article numbers in place of page numbers, and references to memoirs give their own titles in place of their places of publication. The note originally attached to Article 2 of the memoir ‘\textit{Theorematis arithmetici demonstratio nova}’,

\SourceLeaf{530}which contained a correction to Article 139 of the Disqu. Arithm., has been inserted there at the relevant passage. The note on page 91 is taken from a handwritten note. Apart from this, the present edition differs from the earlier ones only in the correction of some printing errors. My additions are identified by square brackets [\,].
\par The \textit{Table of the Quadratic Character of Primes} is printed in the manner of Tabula II of the Disqu. Arithm., described in Article 99 and especially used (in Article 331) for factoring numbers. The handwriting of the manuscript entitled ‘\textit{Quadratorum numeris primis divisorum residua lateralia}’ most closely resembles that of the second part of the table for converting common fractions into decimal fractions. In place of the horizontal strokes indicating a quadratic residue, it contains small circles; those in adjacent horizontal or vertical rows are always connected by lines. While proofreading I noticed several errors. I then found 190 discrepancies in the characters in a single comparison with \textsc{Jacobi}’s \textit{Canon Arithmeticus}, and by determining them directly found agreement with those printed tables. The edition here has been corrected accordingly.
\par The first part of the \textit{Table for Converting Common Fractions into Decimal Fractions} is arranged here similarly to Tabula III of the Disqu. Arithm. For the primes and their powers $p^\pi$ between 3 and 463 it contains the mantissas $(1)$, $(2)\dotstwo(0)$ of the decimal fractions of $\frac{10\pdot r}{p^\pi}$, $\frac{10\pdot rr}{p^\pi}\dotstwo\frac{10}{p^\pi}$. Here $r$ denotes unity, so that $(1)=(2)=\dotstwo(0)$, when 10 is a primitive root of $p^\pi$; otherwise $r$ denotes the smallest of those primitive roots of $p^\pi$ for which, as base, the index of 10 takes its smallest value. To make the table easier to use, I have added the values other than 1 of $r$ on page 420. The manuscript, which also does not yet give the distinguishing digits of the different periods, most closely resembles the Analysis residuorum in appearance and seems to precede in date the piece placed here as the second part of the whole table.
This second part contains, for the primes and their power $p^\pi$ between 467 and 997, the mantissas of the decimal fractions of $\frac{100}{p^\pi}$. The manuscript gives the divisors in decreasing order and ends with the words: \textit{Explicitus October} 11. 1795. In print I have added, for the divisor 191 in period $(1)$, the 71st digit, and omitted, for the divisor 829, a number between the 151st and 152nd digits.
\par The first part of the \textit{Table of the Frequency of Primes}, discussed by \textsc{Gauss} himself in a letter (page 444), giving the number of primes in each of the first 1000 thousand groups, exists in a manuscript by \textsc{Gauss}. His manuscript remains, however, do not contain the counts mentioned in the letter of the hundred groups within the first million that contain a specified number of primes. The other part of the table, for the second and third million, comes from a manuscript by \textsc{Goldschmidt} alone. Herr \textsc{Meissel}, by counting and by his formula, has found the following corrections to pages 436 and 437:

\SourceLeaf{531}
\begin{center}
\begin{tabular}{rrr@{\hspace{2em}}rrr}
Thousand & \textsc{Gauss} & True Value & Thousand & \textsc{Gauss} & True Value \\
$20$ & $102$ & $104$ & $546$ & $68$ & $69$ \\
$159$ & $87$ & $77$ & $601$ & $75$ & $76$ \\
$199$ & $96$ & $86$ & $625$ & $68$ & $78$ \\
$206$ & $85$ & $83$ & $668$ & $73$ & $74$ \\
$245$ & $78$ & $88$ & $675$ & $69$ & $73$ \\
$289$ & $85$ & $77$ & $784$ & $74$ & $75$ \\
$290$ & $84$ & $85$ & $800$ & $81$ & $71$ \\
$334$ & $80$ & $81$ & $879$ & $68$ & $78$ \\
$352$ & $80$ & $81$ & $985$ & $74$ & $70$ \\
$501$ & $78$ & $79$ &  &  &  \\
\end{tabular}
\end{center}
\par The formula of \textsc{Encke} mentioned in the letter from \textsc{Gauss} to \textsc{Encke} seems to be the following
\[
\frac{n}{\log n}\overset{2\log n}{\surd}10
\]
which \textsc{Encke} gives in a letter to \textsc{Gauss} of 4 December 1849.
\par The \textit{Table of the Number of Classes of Binary Quadratic Forms} gives the number of genera and classes and the index of irregularity for negative determinants in hundred groups 1 to 30, 43, 51, 61, 62, 63, 91 to 100, 117 to 120; also, in a separate compilation, for those of the 1st, 3rd and 10th thousand groups, for the first 800 of the forms $-(15n+7)$ and $-(15n+13)$, and for some very large determinants; and for positive determinants in the 1st, 2nd, 3rd, 9th and 10th hundred groups and some others. The manuscript consists of separate slips with tables arranged in various ways. For instance, the older ones use the word Ordo in place of Genus, as in the individual hundred groups except the 9th and 10th for positive determinants, and also in some preliminary compilations in thousand groups.
To make the arrangement easier to survey, the notation of the Disqu. Arithm. has been used throughout here. For lack of space, the greatest and least quotients obtained by dividing the number of classes by the determinant, and the numbers of determinants for which the quotient falls within certain bounds, are not placed below the individual hundred groups, but collected at the end of the table for negative determinants. Some surviving notes seem to indicate that \textsc{Gauss} first calculated the classes for determinants belonging to the same hundred group and the same remainder on division by 15. The determinants in these divisions were then arranged by the number of genera and classes, and finally all those in the same hundred group were ordered in the way reproduced here.
Several later corrections have been inserted into the tables of individual hundred groups, but not into the compilations in thousand groups. Only the two tables with determinants of the forms $-(15n+7)$ and $-(15n+13)$ contain dates, respectively ‘\textit{Expl. In. Febr. 1801}’ and ‘\textit{Expl. 27 Febr. 1807.}’
\par Among the errors I have noticed in these tables are the following. To make them easier to check, I give the period numbers of the fundamental classes, for example $4\pdot\ 4\pdot\ 2$ for the determinant

\SourceLeaf{532}$-11713$, and the numbers represented by forms of the respective fundamental classes, for example $31\pdot\ 37\pdot\ 2$. As in my memoir in volume 14 of the Memoirs of the Royal Society of Sciences at Göttingen, fundamental classes here mean classes which, together with the classes in their periods, produce by composition every properly primitive class of the determinant once and only once.
\par\Needspace{5\baselineskip}The following entries have already been omitted:
\begin{longtable}{rcrl}
Hundred 9 & G. IV $\mathinner{.\,.\,.}$ & $3\pdot,$ & $-827[21::3]$ \\
26 & IV & $14$ & $-2587[24::11]$ \\
26 & VIII & $6$ & $-2564[56::3]$ \\
91 & I & $111$ & $-9059[117::5]$ \\
120 & IV & $32$ & $-11956{}^{*}2^{*}[36\pdot2::11\pdot49]$ \\
1 & I & $2$ & $+37[3::3]$ \\
2 & I & $2$ & $+101[3::4]$ \\
\end{longtable}
\par\Needspace{5\baselineskip}and added:
\begin{longtable}{rcrl}
Hundred 9 & G. IV $\mathinner{.\,.\,.}$ & $3\dotstwo$ & $-828[6\pdot2::31\pdot23]$ \\
26 & IV & $14$ & $-2586[28\pdot2::7\pdot2]$ \\
26 & VIII & $6$ & $-2565[12\pdot2\pdot2::7\pdot2\pdot5]$ \\
91 & I & $117$ & $-9059[117::5]$ \\
120 & IV & $32$ & $-11966{}^{*}2^{*}[32\pdot4::5\pdot83]$ \\
1 & I & $3$ & $+37[3::3]$ \\
2 & I & $3$ & $+101[3::4]$ \\
\end{longtable}
\par In the table for Hundred 3 and the last one on page 476, which in the manuscript occur together with a record of Hundreds 1 and 2 differing in appearance from the one printed here, the twelve divisions are designated, instead of I. Ordo unicus. 1; I. O. 2; I. O. 3; I. O. 4; II. Ordines duo. 1. 1; II. O. 1. 2; II. O. 2. 2; II. O. 3. 3; III. Ordines quatuor. 1. 1. 1. 1; III. O. 1. 1. 2. 2; III. O. 2. 2. 2. 2; IV. Ordines octo 1. 1. 1. 1. 1. 1. 1. 1, in the manner otherwise used here, as G. I. 1; G. I. 3; G. I. 5; G. I. 7; G. II. 1; G. II. 2; G. II. 3; G. II. 5; G. IV. 1; G. IV. 2; G. IV. 3; G. VIII. 1. Calculation gives, for example, 269. I. $3\ [3::4]$; 235. IV. $3\ [6\pdot2::3\pdot5]$; 401. I. $5\ [5::9]$; 577. I. $7\ [7::3]$; 727. II. $5\ [10::3]$. (Genera I in place of Genus I on page 469 is a printing error).
\par\Needspace{5\baselineskip}Because of printing errors, omit:
\begin{longtable}{rcrl}
Hundred 27. & G. IV $\dotsfour$ & $16\mathinner{.\,.\,.}$ & $-2624{}^{*}3^{*}$ \\
93 & IV & $16$ & $-9216$ \\
118 & VIII & $4$ & $-11713{}^{*}3^{*}$ \\
\end{longtable}
\par\Needspace{5\baselineskip}and add:
\begin{longtable}{rcrl}
Hundred 27. & G. IV $\dotsfour$ & $16\mathinner{.\,.\,.}$ & $-2624{}^{*}2^{*}[16\pdot4::3\pdot16]$ \\
93 & IV & $16$ & $-9216{}^{*}2^{*}[16\pdot4::5\pdot9]$ \\
118 & VIII & $4$ & $-11713{}^{*}2^{*}[4\pdot4\pdot2::31\pdot37\pdot2]$ \\
\end{longtable}
\par\Needspace{5\baselineskip}According to my calculation, also omit:
\begin{longtable}{rcrl}
Hundred 10. & G. II $\dotsfour$ & $9\mathinner{.\,.\,.}$ & $-972[6\pdot3::7\pdot13]$ \\
17 & IV & $4$ & $-1660[10\pdot2::11\pdot5]$ \\
20 & IV & $12$ & $-1982[24::3]$ \\
21 & IV & $6$ & $-2096[30\pdot2::3\pdot4]$ \\
23 & IV & $9$ & $-2221[18::10]$ \\
24 & IV & $12$ & $-2376[12\pdot2\pdot2::5\pdot8\pdot8]$ \\
29 & IV & $9$ & $-2887[25::8]$ \\
61 & IV & $7$ & $-6028[12\pdot2::13\pdot4]$ \\
96 & VIII & $13$ & $-9594[20\pdot2\pdot2::31\pdot2\pdot13]$ \\
118 & IV & $25$ & $-11780[16\pdot4\pdot2::3\pdot8\pdot19]$ \\
118 & VIII & $16$ & $-11780[16\pdot4\pdot2::3\pdot8\pdot19]$ \\
119 & VIII & $16$ & $-11840[24\pdot2\pdot2::5\pdot9\pdot7]$ \\
\noalign{\SourceLeaf{533}}
Thousand I & G. II $\mathinner{.\,.\,.}$ & $3\mathinner{.\,.\,.}$ & $-541[10::11]$ \\
I & II & $4$ & $-415[10::13]$ \\
I & II & $8$ & $-527[18::3]$ \\
I & II & $8$ & $-722[18::3]$ \\
I & II & $9$ & $-194[20::5]$ \\
I & II & $9$ & $-459[6\pdot3::5\pdot9]$ \\
I & II & $9$ & $-972[6\pdot3::7\pdot13]$ \\
I & II & $11$ & $-842[26::13]$ \\
I & IV & $3$ & $-784[8\pdot2::5\pdot4]$ \\
I & IV & $4$ & $-532[4\pdot2::13\pdot7]$ \\
I & IV & $5$ & $-425[12\pdot2::3\pdot17]$ \\
I & IV & $5$ & $-608[12\pdot2::13\pdot27]$ \\
I & IV & $5$ & $-629[18\pdot2::5\pdot2]$ \\
III & II & $15$ & $-2578[16::13]$ \\
X & I & $111$ & $-9059[117::5]$ \\
\multicolumn{2}{l}{forms $-(15n+13)$ IV} & $4$ & $-2788{}^{*}2^{*}[8\pdot2::19\pdot17]$ \\
\end{longtable}
\par\Needspace{5\baselineskip}and add:
\begin{longtable}{rcrl}
Hundred 10. & G. II $\dotsfour$ & $9$ & $-972{}^{*}3^{*}[6\pdot3::7\pdot13]$ \\
17 & IV & $12$ & $-1700[24\pdot2::3\pdot17]$ \\
20 & IV & $12$ & $-1937[24\pdot2::7\pdot2]$ \\
21 & IV & $6$ & $-2097[12\pdot2::47\pdot2]$ \\
23 & IV & $9$ & $-2224[18\pdot2::5\pdot16]$ \\
24 & IV & $12$ & $-2366[24\pdot2::3\pdot2]$ \\
29 & IV & $9$ & $-2885[18\pdot2::3\pdot5]$ \\
61 & IV & $6$ & $-6028[12\pdot2::13\pdot4]$ \\
96 & VIII & $13$ & $-9546[26\pdot2\pdot2::5\pdot3\pdot37]$ \\
118 & IV & $25$ & $-11750[50\pdot2::3\pdot47]$ \\
118 & VIII & $16$ & $-11780{}^{*}2^{*}[16\pdot4\pdot2::3\pdot8\pdot19]$ \\
119 & VIII & $16$ & $-11840{}^{*}2^{*}[16\pdot4\pdot2::3\pdot16\pdot5]$ \\
Thousand I. & G. II $\dotsfour$ & $5\mathinner{.\,.\,.}$ & $-415[10::13]$ \\
I & II & $5$ & $-541[10::11]$ \\
I & II & $9$ & $-459{}^{*}3^{*}[6\pdot3::5\pdot9]$ \\
I & II & $9$ & $-527[18::3]$ \\
I & II & $9$ & $-722[18::3]$ \\
I & II & $9$ & $-972{}^{*}3^{*}[6\pdot3::7\pdot13]$ \\
I & II & $10$ & $-194[20::5]$ \\
I & II & $13$ & $-842[26::13]$ \\
I & IV & $2$ & $-532[4\pdot2::13\pdot7]$ \\
I & IV & $4$ & $-784[8\pdot2::5\pdot4]$ \\
I & IV & $6$ & $-425[12\pdot2::3\pdot17]$ \\
I & IV & $6$ & $-608[12\pdot2::13\pdot27]$ \\
I & IV & $9$ & $-629[18\pdot2::5\pdot2]$ \\
III & II & $15$ & $-2518[30::19]$ \\
X & I & $117$ & $-9059[117::5]$ \\
\multicolumn{2}{l}{forms $-(15n+13)$ IV} & $4$ & $-2788[8\pdot2::19\pdot17]$ \\
\end{longtable}
\par The tables \textit{for Circle Division} give, for 2452 numbers of the forms $aa+1$, $aa+4$, $aa+9$, $\dotsfour aa+81$, all the odd prime divisors $p$ beside the corresponding $a$, in those cases where all the prime divisors are less than 200; only then are $aa+1$ and so on called factorable.
\par To make the tables easier to use, \textsc{Gauss} has constructed, for each table from which the complete factorizations of numbers of one of the particular forms can be determined, an auxiliary table giving beside each prime $p$ those numbers $a$ whose square, increased by 1 or $4\mathinner{.\,.\,.}$, has $p$ as its greatest prime divisor.
\par The chief purpose of the tables is to facilitate the accurate calculation of arcs whose cotangents are given rational numbers. With their help, arcs for small cotangents can first be combined from arcs for large cotangents, reducing to a very small amount the calculations still needed for the series expressing arcs in terms of their cotangents. The developments towards this end in the manuscript remains are not extensive; the following is the one carried furthest. In it
\[
\begin{array}{l}
[2]\ [5]\ [13]\ [17]\ [29]\ [37]\ [41]\ [53]\ [61]\mathinner{.\,.\,.}[197]\\
(18)\ (57)\ (239)\ \left(\frac{79}{3}\right)\mathinner{.\,.\,.}
\end{array}
\]
denote the arcs with cotangents
\[
1\quad2\quad\frac{3}{2}\quad4\quad\frac{5}{2}\quad6\quad\frac{5}{4}\quad\frac{7}{2}\quad\frac{6}{5}\mathinner{.\,.\,.}14\quad18\quad57\quad239\quad\frac{79}{3}\mathinner{.\,.\,.}
\]
Using the tables to factor $18+i$, $57+i$, $239+i$ into their complex prime factors gives
\[
\begin{aligned}
(18)&=2[2]-2[5]-[13]\\
(57)&=-[2]+3[5]-[13]\\
(239)&=3[2]\phantom{-2[5]}-4[13]
\end{aligned}
\]

\SourceLeaf{534}and from these
\[
\begin{aligned}
{}[2]&=12(18)+8(57)-5(239)\\
{}[5]&=7(18)+5(57)-3(239)\\
{}[13]&=9(18)+6(57)-4(239)
\end{aligned}
\]
further, using the tables,
\[
\begin{aligned}
(268)&=-2[5]+2[13]-[17]\quad\raisebox{.4ex}{$\pdot$}\\
(38)&=-[5]\phantom{+2[13]}+2[17]
\end{aligned}
\]
and from these, by eliminating $[17]$ and substituting the values of $[5]$, $[13]$ obtained above,
\[
(38)+2(268)=(18)-(57)-(239)
\]
Eliminating $(18)$ then gives the new determination
\[
\begin{aligned}
{}[2]&=12(38)+20(57)+7(239)+24(268)\\
{}[5]&=7(38)+12(57)+4(239)+14(268)\\
{}[13]&=9(38)+15(57)+5(239)+18(268)\\
{}[17]&=4(38)+6(57)+2(239)+7(268)
\end{aligned}
\]
\par After successively using the cotangents 117, 327, 882, 18543, 307, 278, 378, 829, 993, 2943, 447, 606, 931, 1143, 1772, 6118, 34208, 44179, 85353, 485298, 17772, 9466, 330182, 5257, 114669, 12943, $[2][5]\mathinner{.\,.\,.}[61]$ are finally expressed in terms of $(5257)$, $(9466)\mathinner{.\,.\,.}(485298)$, and their coefficients are collected in the following columns:
\begingroup\fontsize{9.5}{12}\selectfont\setlength{\tabcolsep}{2.3pt}
\begin{center}
\begin{tabular}{r|r|r|r|r|r|r|r|r|r}
 & $5257$ & $9466$ & $12943$ & $34208$ & $44179$ & $85353$ & $114669$ & $330182$ & $485298$ \\\hline
$2$ & $+2805$ & $-398$ & $+1950$ & $+1850$ & $+2021$ & $+2097$ & $+1484$ & $+1389$ & $+808$ \\
$5$ & $+1656$ & $-235$ & $+1151$ & $+1092$ & $+1193$ & $+1238$ & $+876$ & $+820$ & $+477$ \\
$13$ & $+2100$ & $-298$ & $+1460$ & $+1385$ & $+1513$ & $+1570$ & $+1111$ & $+1040$ & $+605$ \\
$17$ & $+875$ & $-124$ & $+608$ & $+577$ & $+630$ & $+654$ & $+463$ & $+433$ & $+252$ \\
$29$ & $+1359$ & $-193$ & $+945$ & $+896$ & $+979$ & $+1016$ & $+719$ & $+673$ & $+391$ \\
$37$ & $+590$ & $-84$ & $+410$ & $+389$ & $+425$ & $+441$ & $+312$ & $+292$ & $+170$ \\
$41$ & $+2410$ & $-342$ & $+1675$ & $+1589$ & $+1736$ & $+1802$ & $+1275$ & $+1193$ & $+694$ \\
$53$ & $+994$ & $-141$ & $+691$ & $+655$ & $+716$ & $+743$ & $+526$ & $+492$ & $+286$ \\
$61$ & $+2481$ & $-352$ & $+1725$ & $+1637$ & $+1788$ & $+1855$ & $+1313$ & $+1229$ & $+715$ \\
\end{tabular}
\end{center}\endgroup
\par The correctness of these equations, which can be used to determine $[2][5]\dotsfour[61]$, is seen directly from the factorizations supplied by the tables above:
\begingroup\fontsize{10}{13}\selectfont\setlength{\arraycolsep}{1.3pt}
\[
\begin{array}{r@{\;}rrrrrrrrr}
(5257)={} & [2] & +2[5] & -[13] & +[17] & \pdot & \pdot & -[41] & \pdot & -[61] \\
(9466)={} & 2[2] & \pdot & \pdot & \pdot & -[29] & -3[37] & \pdot & \pdot & -[61] \\
(12943)={} & [2] & -4[5] & +3[13] & \pdot & \pdot & \pdot & \pdot & \pdot & -[61] \\
(34208)={} & 2[2] & -[5] & -2[13] & +[17] & +[29] & \pdot & \pdot & -2[53] & \pdot \\
(44179)={} & 3[2] & \pdot & -3[13] & -2[17] & -[29] & \pdot & \pdot & +[53] & \pdot \\
(85353)={} & -[2] & -[5] & +[13] & -[17] & \pdot & -[37] & +2[41] & -[53] & \pdot \\
(114669)={} & -3[2] & \pdot & \pdot & +[17] & \pdot & +[37] & \pdot & +2[53] & +2[61] \\
(330182)={} & -4[2] & +5[5] & +[13] & \pdot & +[29] & -[37] & -[41] & \pdot & +[61] \\
(485298)={} & -2[2] & -[5] & +4[13] & \pdot & -2[29] & +[37] & \pdot & +[53] & \pdot \\
\end{array}
\]
\endgroup

\SourceLeaf{535}\par \textsc{Gauss} collects in the following overview the methods used so far by calculators to determine $\frac{\pi}{4}=(1)$
\begingroup\fontsize{10}{13}\selectfont\setlength{\tabcolsep}{3pt}
\begin{longtable}{@{}l p{.74\linewidth}@{}}
\textsc{Machin} & $(1)=4(5)-(239)$\par also \textsc{Clausen} \\[3pt]
\textsc{Euler} & ${}=(2)+(3)$\par (\textsc{Euler} to \textsc{Goldbach} 1746 May 28) \\[3pt]
\textsc{Vega} & ${}=5(7)+2(\frac{79}{3})$\par (\textsc{Vega} Thesaurus logar. p. 633) \\[3pt]
\textsc{Vega} & ${}=2(3)+(7)$\par also \textsc{Clausen} (Astr. Nachr. vol. 25. p. 209) \\[3pt]
\textsc{Rutherford} & ${}=4(5)-(70)+(99)$\par (Philos. Trans. 1841. p. 283) \\[3pt]
\textsc{Dase} & ${}=(2)+(5)+(8)$\par (\textsc{Crelle} Journal. vol. 27. p. 198) \\[3pt]
\textsc{Gauss}. 1. & ${}=12(18)+8(57)-5(239)$ \\[3pt]
\textsc{Gauss}. 2. & ${}=12(38)+20(57)+7(239)+24(268)$ \\[3pt]
\end{longtable}\endgroup
\par The first calculations for the tables date from the preparation of the \textit{Disquiss. Arr.}; they were advanced especially in 1846 and 47. By 21 July 1847, 2283 factorizations had been entered in tables in the order reproduced here. The remaining 169 were calculated later, and I have included them in this printing, whose arrangement differs from the original only in using repeated factors instead of powers to make typesetting easier.
\par The manuscripts containing these last calculations seem to give the results in the form in which they were first found. The order in which the numbers $a$ appear suggests that the divisors of $aa+1$ and so on were sought only for the smaller numbers, and that the larger ones were obtained from these by particular devices. Only the following rule is recorded, however: \textit{From three numbers $a$, $2a-n$, $2a+n$ a fourth is found}
\[
\frac{4a^3-(nn-3)a}{nn+1}
\]
\textit{This is always an integer for $n=0$ and $n=1$, otherwise only}
\[
\begin{aligned}
&\textit{for}\quad a\equiv0\quad\textit{and}\quad\equiv\pm\surd-1\quad mod(nn+1)\quad\textit{when }n\textit{ is even}\\
&\textit{and for}\quad a\equiv0\quad\textit{and}\quad\equiv\pm\surd-1\quad mod\frac{nn+1}{2}\quad\textit{when }n\textit{ is odd}
\end{aligned}
\]
\begin{center}
\begin{tabular}{lrrr}
\textit{Examples} & $a=253,$ & $n=6,$ & $1750507$\\
 & $a=294,$ & $n=11,$ & $832902$\\
 & $a=119,$ & $n=1,$ & $3370437$\\
 & $a=57,$ & $n=3,$ & $74043$\\
 & $a=123,$ & $n=9,$ & $90657$
\end{tabular}
\end{center}
\par The fourth number has no prime divisors other than those of the first three, and of these only the odd prime divisors belonging to the number $n$ are excluded.
\par The table ‘\textit{Quadratorum myrias prima}’ gives the thousands and hundreds in its heading row, the tens and units of the underlying number in its first vertical column, and, in the last

\SourceLeaf{536}vertical column of each individual table the three lowest digits of the square, and in the interior the four or five higher digits of the square.
\par The table ‘\textit{Indices of Primes in the Higher Number Domain}’ gives the modulus in each case in the top horizontal row, the base used in the second row, the residues in the first vertical column, and the indices in the interior. The stars $*$ denote zero residues.
\par The manuscript of the fragment ‘\textit{Eighth Section. A Fuller Consideration of Certain Investigations Concerning Circle Division}’ seems to date from the reworking of the ‘Analysis residuorum’ into the ‘Disquisitiones arithmeticae’. The letters from \textsc{Gauss} to \textsc{Dirichlet} confirm the view that in higher arithmetic, too, \textsc{Gauss} discovered considerably more than is found in his manuscript remains.
\begin{flushright}\textsc{Schering}.\end{flushright}
\BookRule{.25\textwidth}

\clearpage
\GaussNewcommand{\BookRunningTitle}{Contents.}
\SourceLeaf{537}\pdfbookmark[0]{Contents.}{en-historical-contents}\hypertarget{en-historical-contents}{}\zlabel{en-historical-contents}
\begin{center}\Large CONTENTS.\par\medskip
\large GAUSS’S WORKS, VOLUME II. HIGHER ARITHMETIC.
\end{center}
\BookRule{.25\textwidth}
\par\medskip\Needspace{5\baselineskip}\textit{Papers.}
\begingroup\fontsize{10}{13}\selectfont
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.60\linewidth}@{\quad}>{\raggedright\arraybackslash}p{.24\linewidth}@{\quad}r@{}}
A New Proof of an Arithmetical Theorem .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 1808 Jan. .\,. & Page 1 \\[3pt]
Summation of Certain Special Series .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 1808 Aug. .\,. & — 9 \\[3pt]
New Proofs and Extensions of the Fundamental Theorem in the Theory of Quadratic Residues .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 1817 Feb. . & — 47 \\[3pt]
Theory of Biquadratic Residues. First Paper .\kern.1em.\kern.4em.\,.\,.\,.\,.\,. & 1825 Apr. . & — 65 \\[3pt]
Theory of Biquadratic Residues. Second Paper .\,.\,.\,.\,.\,. & 1831 Apr. . & — 93 \\[3pt]
\end{longtable}\endgroup
\par\medskip\Needspace{5\baselineskip}\textit{Reviews of His Own Writings.}
\begingroup\fontsize{10}{13}\selectfont
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.60\linewidth}@{\quad}>{\raggedright\arraybackslash}p{.24\linewidth}@{\quad}r@{}}
A New Proof of an Arithmetical Theorem .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 1808 May .\,. & — 151 \\[3pt]
Summation of Certain Special Series .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 1808 Sept. . & — 155 \\[3pt]
Of the Fundamental Theorem in the Theory of Residues, etc. .\,.\,.\,.\,.\,.\,.\,. & 1817 March . & — 159 \\[3pt]
Theory of Biquadratic Residues. Paper I. .\,.\,.\,.\,.\,.\,.\,.\,.\,. & 1825 April . & — 165 \\[3pt]
Theory of Biquadratic Residues. Paper II. .\,.\,.\,.\,.\,.\,.\,.\,.\,. & 1831 April . & — 169 \\[3pt]
\end{longtable}\endgroup
\par\medskip\Needspace{5\baselineskip}\textit{Reviews of Other Writings.}
\begingroup\fontsize{10}{13}\selectfont
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.60\linewidth}@{\quad}>{\raggedright\arraybackslash}p{.24\linewidth}@{\quad}r@{}}
[\textsc{Dalberg}] Investigations of the Arithmetical and Geometrical Irreducibility of Numbers and Their Powers .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 1809 March . & — 181 \\[3pt]
\textsc{Chernac}. Arithmetical Sieve .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 1812 March . & — 181 \\[3pt]
\textsc{Burckhardt}. Tables of Divisors .\,.\,.\,.\,.\,.\,. & 1814 Nov. 1816 Nov. 1817 Aug. . & — 183 \\[3pt]
\textsc{Erchinger}. Construction of the Seventeen-Sided Polygon .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 1825 Dec. . & — 186 \\[3pt]
\textsc{Seeber}. Investigations of the Properties of Positive Ternary Quadratic Forms .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 1831 July .\,. & — 188 \\[3pt]
\end{longtable}\endgroup

\SourceLeaf{538}\par\medskip\Needspace{5\baselineskip}\textit{Manuscript Remains.}
\begingroup\fontsize{10}{13}\selectfont
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.86\linewidth}@{\quad}r@{}}
\multicolumn{2}{@{}l}{Analysis of Residues:}\\[3pt]
Chapter Six. First Part. Solution of the Congruence $x^m-1\equiv0$ .\,.\,.\,.\,.\,.\,.\,.\,. & Page 199 \\[3pt]
Chapter Eight. General Investigations of Congruences .\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 212 \\[3pt]
Further Development of the Investigations of Pure Equations .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 243 \\[3pt]
Proof of Some Theorems Concerning the Periods of Classes of Binary Quadratic Forms .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 266 \\[3pt]
On the Connection between the Number of Classes into Which Binary Quadratic Forms Are Distributed and Their Determinant. I. II\,.\,. X .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 269 \\[3pt]
Geometrical Aspect of Ternary Forms .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 305 \\[3pt]
On the Theory of Biquadratic Residues. I.\,.\,. VI .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 313 \\[3pt]
On the Theory of Complex Numbers. I.\,.\,. VI .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 387 \\[3pt]
Table of the Quadratic Character of Primes .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 399 \\[3pt]
Table for Converting Common Fractions into Decimal Fractions .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 411 \\[3pt]
Table of the Frequency of Primes .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 435 \\[3pt]
Table of the Number of Classes of Binary Quadratic Forms .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 449 \\[3pt]
Table for Circle Division .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 477 \\[3pt]
A New Quadrature of the Circle .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,-\,.\,.\,.\,.\,.\,.\,. & — . 497 \\[3pt]
On Calculating Logarithms .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 501 \\[3pt]
First Ten Thousand Squares .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 504 \\[3pt]
Indices of Primes in the Higher Number Domain .\,.\,.\,.\,.\,.\,.\,.\,.\,,\,.\,.\,.\,.\,. & — 506 \\[3pt]
Auxiliary Table for Solving the Equation $A=fxx+gyy$ .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 509 \\[3pt]
Eighth Section. A Fuller Consideration of Certain Investigations Concerning Circle Division.  & — 510 \\[3pt]
Letters from \textsc{Gauss} to \textsc{Dirichlet} .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\kern.6em.\,.\,.\,. & — 514 \\[3pt]
\end{longtable}\endgroup
\begingroup\fontsize{10}{13}\selectfont
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.86\linewidth}@{\quad}r@{}}
\textit{Remarks} .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 519 \\[3pt]
\end{longtable}\endgroup
\BookRule{.25\textwidth}
\begin{center}
GÖTTINGEN,\par\smallskip
PRINTED BY THE DIETRICH UNIVERSITY PRINTING HOUSE.\par\smallskip
W. FR. KAESTNER.
\end{center}

\clearpage
\endgroup
\clearpage
\markboth{}{}
\renewcommand{\EdPrefix}{de-}
\pdfbookmark[-1]{Part III. Modern German translation}{de-edition}
\hypertarget{part-de}{}\zlabel{part-de}
\begingroup
\def\BookRunningTitle{Ein neuer Beweis eines arithmetischen Satzes}
\setlength{\parindent}{1.2em}
\setlength{\parskip}{0pt plus .3pt}
\setlength{\emergencystretch}{1.4em}
\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small\nouppercase{\BookRunningTitle}}
\fancyfoot[C]{\thepage}
\GaussNewcommand{\headrulewidth}{.25pt}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{native-#1}{}\label{native-#1}}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{paper-one-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\GaussNewcommand{\BookRule}[1]{\par\smallskip\centerline{\rule{#1}{.35pt}}\smallskip}
\GaussNewcommand{\dotsfour}{\mathinner{.\,.\,.\,.}}
\GaussNewcommand{\dotstwo}{\mathinner{.\,.}}
\GaussNewcommand{\dotsfive}{\mathinner{.\,.\,.\,.\,.}}
\GaussNewcommand{\pdot}{\mathbin{.}}
\GaussNewcommand{\gbr}[1]{\left[#1\right]}
\providecommand{\GaussBetaFont}{}
\GaussNewcommand{\varbeta}{\mathord{\text{\GaussGlyph{03D0}{GaussBetaSymbol.pdf}}}}
\widowpenalty=10000\clubpenalty=10000\displaywidowpenalty=10000
\raggedbottom
\ifdefined\SourceBraceBox\else\newsavebox{\SourceBraceBox}\fi
\GaussNewcommand{\SourceVectorBrace}[1]{\begingroup
\sbox{\SourceBraceBox}{$\displaystyle #1$}%
\vcenter{\offinterlineskip\hbox{\resizebox{\wd\SourceBraceBox}{4pt}{%
\setlength{\unitlength}{1pt}\begin{picture}(100,8)
\linethickness{.45pt}
\qbezier(0,0)(0,4)(5,4)\put(5,4){\line(1,0){40}}
\qbezier(45,4)(50,4)(50,8)\qbezier(50,8)(50,4)(55,4)
\put(55,4){\line(1,0){40}}\qbezier(95,4)(100,4)(100,0)
\end{picture}}}\kern1pt\hbox{\usebox{\SourceBraceBox}}}\endgroup}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}

\frontmatter
\begin{titlepage}\centering
\vspace*{0cm}{\Large Carl Friedrich Gauss\par}\bigskip
{\huge Arithmetische Abhandlungen\par}\bigskip
{\Large Deutsche Übersetzung\par}\medskip
{\large Band II: arithmetische Abhandlungen, Besprechungen und Nachlassstudien\par}\bigskip\vfill
{\small Mit OpenAI GPT-6.1 Sol (Reasoning-Aufwand: max) KI-übersetzt ins Deutsche.\par}
\clearpage\thispagestyle{empty}
\begin{minipage}{0.98\linewidth}\small\setlength{\baselineskip}{11.8pt}
Diese Auswahl enthält die historischen Titelblätter und die ersten fünf vollständigen Abhandlungen des zweiten Bandes: Einen neuen Beweis eines arithmetischen Satzes (Artikel 1–7); die Summation einiger besonderer Reihen (Artikel 1–36); Neue Beweise und Erweiterungen des Fundamentaltheorems in der Theorie der quadratischen Reste, mit der Einleitung, dem fünften Beweis (Artikel 1–3), dem sechsten Beweis (Artikel 1–6) und dem neuen Algorithmus (Artikel 1–6); sowie beide Abhandlungen zur Theorie der biquadratischen Reste (Artikel 1–23 und 24–76). Es folgen fünf Selbstbesprechungen von 1808–1831 und sieben Besprechungen fremder Schriften von 1809–1831. Letztere behandeln irrationale Wurzelgrößen, die Faktorentafeln von Chernac und Burckhardt, Erchingers Siebzehneckkonstruktion und Seebers positive ternäre quadratische Formen.

Die Nachlassstudien enthalten die Lösung einer reinen Kongruenz, Lehre von den Resten, sechstes Kapitel, erster Teil (Artikel 237–252); die Allgemeinen Untersuchungen über Kongruenzen, achtes Kapitel (Artikel 330–375 wie gedruckt, einschließlich des unvollendeten Schlusses von Artikel 375), mit R. Dedekinds historischen Bemerkungen; und die Weitere Entwicklung der Untersuchungen über reine Gleichungen, vollständig wie gedruckt (Artikel 1–19), mit Dedekinds Bemerkungen. Es folgt das Fragment Beweis einiger Sätze über die Perioden der Klassen binärer quadratischer Formen, mit beiden Sätzen, dem unvollendeten Schluss des zweiten Beweises und Sterns historischer Bemerkung.

Es folgen die mit [I.] und [II.] bezeichneten Fassungen der ersten Abhandlung Über den Zusammenhang zwischen der Anzahl der Klassen, in die binäre quadratische Formen zerfallen, und ihrer Determinante, vollständig wie gedruckt, jeweils mit Titel und Artikeln 1–8. Die Fassung [II.] wurde 1837 vorgelegt. Es folgen die Fragmente III–X mit ihren historischen Herausgeberanmerkungen. Dazu kommen historische Bemerkungen zu [I.]–[X.]. Die Geometrische Seite der ternären Formen schließt sich mit ihren beiden Diagrammen, kristallographischen Tabellen und Scherings historischen Bemerkungen an.

\end{minipage}\clearpage\thispagestyle{empty}
\begin{minipage}{0.98\linewidth}\small
Die ursprünglich deutschen Titelangaben, Besprechungen, der Abteilungstitel des Nachlasses, die Fragmente III–IV und VIII–X, die geometrischen Notizen und die historischen Bemerkungen sind in modernem Deutsch wiedergegeben. Ihre historischen Originale werden gesondert mitgeliefert. Der Nachlasstext Zur Theorie der biquadratischen Reste, Fassung [I.], ist vollständig wie gedruckt mit Artikeln 1–19 und allen fünf Diagrammen enthalten. Es folgt die Fassung [II.], Vorbereitungen zur allgemeinen Theorie der biquadratischen Reste, vollständig wie gedruckt mit beiden vorbereitenden Abschnitten und Artikeln 1–12. Die Fassung [III.], Theorie der biquadratischen Reste, folgt vollständig wie gedruckt mit Titel und Artikeln 1–14, einschließlich der gemeinsamen Überschrift 7–8. Es folgt die Fassung [IV.] vollständig wie gedruckt, Artikel 1–5; ihre zweite Methode endet nach dem vierten Schritt. Es folgt die Fassung [V.] vollständig wie gedruckt, Artikel 1–17, mit ihrer bearbeitbaren Gitterzeichnung. Es folgt die Fassung [VI.] vollständig wie gedruckt, Artikel 1–6. Scherings vollständige historische Bemerkungen zu [I.]–[VI.] folgen. Die ursprünglich deutschen Texte dieser Fassungen sind in modernem Deutsch wiedergegeben; ihre historischen Originale werden gesondert mitgeliefert. Zur Theorie der komplexen Zahlen folgt vollständig wie gedruckt: sechs Bruchstücke [I.]–[VI.] über die Zerlegung der Kuben, die nächste ganze Zahl, Mensuren von Zahlen, Einheiten und Kongruenzen, gefolgt von Scherings historischen Bemerkungen. Die ursprünglich deutschen Passagen sind in modernem Deutsch wiedergegeben; ihre historischen Originale werden gesondert mitgeliefert. Die vollständige historische Tafel des quadratischen Charakters der Primzahlen von 2 bis 997 als Reste in Bezug auf die Primzahlen von 3 bis 503 als Teiler folgt. Die vollständige historische Tafel zur Umwandlung gewöhnlicher Brüche mit Nennern aus dem ersten Tausend in Dezimalbrüche folgt. Die vollständige historische Tafel der Häufigkeit der Primzahlen mit ihren Matrizen und abschließenden Bemerkungen folgt. Der vollständige Brief von Gauss an Enke vom 24. Dezember 1849 mit seinen Tabellen und der Erörterung der Häufigkeit der Primzahlen folgt. Der ursprünglich deutsche Brief ist in modernem Deutsch wiedergegeben; sein historisches Original wird gesondert mitgeliefert. Die vollständige historische Tafel der Anzahl der Klassen binärer quadratischer Formen mit ihren negativen und positiven Determinanten und allen gedruckten Zusammenstellungen folgt. Historische Werte und Abkürzungen bleiben erhalten. Der deutsche Titel ist in modernem Deutsch wiedergegeben; die historische Quelle wird gesondert mitgeliefert. \end{minipage}\clearpage\thispagestyle{empty}
\begin{minipage}{0.98\linewidth}\small
Die vollständige historische Tafel zur Kreisteilung mit allen neun Faktorentafeln und ihren gedruckten Verzeichnissen folgt. Der ursprünglich deutsche Titel und die Überschriften sind in modernem Deutsch wiedergegeben; die historische Quelle wird gesondert mitgeliefert. Die Neue Quadratur des Kreises folgt mit ihren vier vollständigen gedruckten Rechnungen und der Bogentafel einschließlich ihrer historischen Leerstellen. Zur Berechnung der gewöhnlichen Logarithmen folgt vollständig wie gedruckt mit ihren Tafeln und dem eingeklammerten historischen Herausgeberbericht. Das deutsche Original wird gesondert mitgeliefert; der deutsche Leseband enthält eine moderne deutsche Fassung. Die ersten zehntausend Quadrate, die Indizes der Primzahlen im höheren Zahlenbereich und die Hilfstafel zur Lösung der unbestimmten Gleichung mit dem Ausschlussverfahren folgen vollständig wie gedruckt. Die deutschen Originaltexte werden gesondert mitgeliefert; der deutsche Leseband enthält moderne deutsche Fassungen. Der achte Abschnitt, Ausführlichere Betrachtung einiger Untersuchungen zur Kreisteilung, folgt bis zum vollständigen gedruckten Ende in Artikel 373 einschließlich der Unterbrechung in Artikel 371. Beide Briefe von Gauss an Dirichlet vom 13. September 1826 und 30. Mai 1828 folgen vollständig mit ihren Zahlentafeln. Die deutschen Originale werden gesondert mitgeliefert; der deutsche Leseband enthält moderne deutsche Fassungen. Andere Bände von Gauss’ Werken liegen außerhalb dieses Lesebands. Der vollständige erste Band ist im gesammelten Leseband enthalten.

Historische Vorlage: Carl Friedrich Gauss, Werke, zweiter Band, zweiter Abdruck, Göttingen, 1876.

Mit OpenAI GPT-6.1 Sol (Reasoning-Aufwand: max) KI-übersetzt ins Deutsche.

\par  Es folgen Scherings vollständige historische Schlussbemerkungen, das historische Inhaltsverzeichnis und der Göttinger Druckvermerk. Die ursprünglich deutschen Passagen sind in modernem Deutsch wiedergegeben; die historischen Originale werden gesondert mitgeliefert.
\end{minipage}\end{titlepage}

\clearpage
\newcount\SavedTranslationPage
\SavedTranslationPage=\value{page}
\hypersetup{pageanchor=false}
\begingroup
\pagestyle{empty}\thispagestyle{empty}
\pdfbookmark[0]{Quellen und Terminologie der Übersetzungen}{de-translation-sources-II}\hypertarget{de-translation-sources-II}{}\zlabel{de-translation-sources-II}
\noindent{\Large\bfseries Quellen und Terminologie der Übersetzungen\par}\medskip
\small\raggedright
Historischer Text: Carl Friedrich Gauss, \emph{Werke}, zweiter Band, zweiter Abdruck, Göttingen, 1876. Historische Herausgeberbeiträge behalten ihre eigene Urheberschaft und ihre Unterschriften. Ursprünglich deutsche Passagen sind im deutschen Leseband in modernem Deutsch wiedergegeben; ihre historischen Originale werden gesondert mitgeliefert.

Diese englischen und deutschen Ausgaben sind mit OpenAI GPT-6.1 Sol (Reasoning-Aufwand: max) KI-übersetzt; auch der Satz wurde durch KI erstellt. Die folgenden menschlichen Übersetzer und Autoren sind mit ihren Schriften Quellen für die jeweils bezeichnete Terminologie und den Sprachgebrauch. Mathematische Vorlage bleibt Gauss' originalsprachlicher Text.

\par\medskip\noindent\textbf{H. Maser.}\par\nobreak\smallskip\noindent Deutscher Übersetzer und Herausgeber, \emph{Carl Friedrich Gauss' Untersuchungen über höhere Arithmetik}, Berlin: Julius Springer, 1889. Entsprechende arithmetische Passagen und deutsche mathematische Terminologie.\par
\url{https://archive.org/details/carlfriedrichga00gausgoog}
\par\medskip\noindent\textbf{James Caddall Morehead und Adam Miller Hiltebeitel.}\par\nobreak\smallskip\noindent Übersetzer von Gauss' \emph{General Investigations of Curved Surfaces of 1827 and 1825}, Princeton University Library, 1902; Project Gutenberg 36856, TeX-Ausgabe. Verwandte englische geometrische Terminologie und Ausdrucksweise.\par
\url{https://www.gutenberg.org/ebooks/36856}
\par\medskip\noindent\textbf{Paul Taylor; Bernard Leak.}\par\nobreak\smallskip\noindent Taylors englische Übersetzung von Gauss' zweitem Beweis des Fundamentalsatzes der Algebra, mit Korrekturen von Leak, 1983. Verwandte englische algebraische Terminologie. Die herangezogene Online-Ausgabe nennt Dezember 1983 als Übersetzungsdatum, August 2003 für die LaTeX-Fassung und den 8. Juni 2007 als letztes Änderungsdatum der zugrunde liegenden Quelle. Ihre Danksagung nennt Mark Wainwright für die Rückgabe von Taylors Notizen und Nikita Danilov für die Korrektur von Tippfehlern.\par
\url{https://www.paultaylor.eu/misc/gauss.html}
\par\medskip\noindent\textbf{Ulrich Görtz.}\par\nobreak\smallskip\noindent \emph{Algebra}, WS 2021/22, 3.1.1–3.1.3 und Anfang von 3.1.4; \emph{Lineare Algebra II}, SS 2021, 18.4. Zeitgenössischer deutscher arithmetischer und algebraischer Sprachgebrauch.\par
\url{https://math.ug/a-ws2122/sect0006.html}\par
\url{https://math.ug/la2-ss21/sec-quotient-ring.html}
\par\medskip\noindent\textbf{Nikolay Moshchevitin.}\par\nobreak\smallskip\noindent \emph{Eine Bemerkung über positiv definite quadratische Formen und rationale Punkte}, arXiv:1510.06214v3. Verwandte zeitgenössische deutsche Terminologie quadratischer Formen.\par
\url{https://arxiv.org/abs/1510.06214v3}
\par\medskip\noindent\textbf{Ian O. Angell und Moreton Moore.}\par\nobreak\smallskip\noindent \emph{Projections of cubic crystals}, IUCr, Tabelle 2. Englische kristallographische Nomenklatur.\par
\href{https://www.iucr.org/what-we-do/education/pamphlets/projections-of-cubic-crystals}{IUCr: Projections of cubic crystals, Tabelle 2}
\Needspace{7\baselineskip}
\par\medskip\noindent\textbf{Th. Hahn, H. Klapper, U. Müller und M. I. Aroyo.}\par\nobreak\smallskip\noindent \emph{Point groups and crystal classes}, \emph{International Tables for Crystallography A}, 2016, Kapitel 3.2. Namen der Kristallformen.\par
\url{https://doi.org/10.1107/97809553602060000930}

\Needspace{18\baselineskip}

\clearpage\endgroup\clearpage
\setcounter{page}{\the\SavedTranslationPage}
\hypersetup{pageanchor=true}

\thispagestyle{empty}\SourceLeaf{7}
\pdfbookmark[0]{Werke. Band II}{de-half-title}\hypertarget{de-half-title}{}\zlabel{de-half-title}
\begin{center}
\vspace*{1.8in}
{\Large CARL FRIEDRICH GAUSS WERKE\par}
\vspace{.5in}
{\large BAND II.\par}
\end{center}
\clearpage
\thispagestyle{empty}\SourceLeaf{9}
\pdfbookmark[0]{Zweiter Abdruck. 1876}{de-volume-title}\hypertarget{de-volume-title}{}\zlabel{de-volume-title}
\begin{center}
{\Large CARL FRIEDRICH GAUSS\par}
\vspace{.35in}{\Huge WERKE\par}
\vspace{.35in}{\large ZWEITER BAND.\par}
\vspace{.2in}\includegraphics[width=1.6in]{de_title_profile_contrast.png}\par
\vspace{.3in}{\large ZWEITER ABDRUCK\par}
\vspace{.2in}HERAUSGEGEBEN\par
\smallskip{\small VON DER\par}
\medskip{\small KÖNIGLICHEN GESELLSCHAFT DER WISSENSCHAFTEN\par}
\smallskip{\small ZU\par}
\medskip{\large GÖTTINGEN\par}
\smallskip1876.
\end{center}
\clearpage
\thispagestyle{empty}\SourceLeaf{11}
\pdfbookmark[0]{Ein neuer Beweis eines arithmetischen Satzes}{de-paper-one-title}\hypertarget{de-paper-one-title}{}\zlabel{de-paper-one-title}
\begin{center}
\vspace*{.8in}
{\Large EIN NEUER BEWEIS\par}
\bigskip{\large EINES ARITHMETISCHEN SATZES\par}
\vspace{.6in}VON\par
\bigskip{\large CARL FRIEDRICH GAUSS\par}
\vspace{.3in}{\small DER KÖNIGLICHEN GESELLSCHAFT DER WISSENSCHAFTEN VORGELEGT AM 15. JANUAR 1808.\par}
\vspace{.65in}\rule{.85\linewidth}{.3pt}\par
\smallskip{\small Commentationes societatis regiae scientiarum Gottingensis. Vol. \textsc{xvi}.\par}
{\small Gottingae \textsc{mdcccviii}.\par}
\smallskip\rule{.85\linewidth}{.3pt}
\end{center}
\clearpage

\mainmatter
\SourceLeaf{13}
\begin{center}\Large EIN NEUER BEWEIS\end{center}

\begin{center}\large EINES ARITHMETISCHEN SATZES.\end{center}

\BookRule{35mm}

\Article{1}

Fragen der höheren Arithmetik zeigen sehr häufig eine eigentümliche Erscheinung, die in der Analysis viel seltener vorkommt und ihren Reiz erheblich steigert. Bei analytischen Untersuchungen können wir meist erst dann zu neuen Wahrheiten gelangen, wenn wir die Prinzipien, auf denen sie beruhen und die uns gleichsam den Weg zu ihnen öffnen müssen, zuvor gründlich beherrschen. In der Arithmetik dagegen treten sehr häufig durch Induktion und eine Art unerwarteten Glücks neue Wahrheiten von größter Eleganz hervor, deren Beweise so tief verborgen und in so große Dunkelheit gehüllt sind, dass sie sich allen Versuchen entziehen und selbst den scharfsinnigsten Untersuchungen den Zugang verwehren. Außerdem besteht zwischen arithmetischen Wahrheiten, die auf den ersten Blick völlig verschiedenartig erscheinen, ein so großer und wunderbarer Zusammenhang, dass wir nicht selten, während wir ganz anderes suchen, schließlich auf das Glücklichste zu dem so sehr ersehnten und zuvor in langen Überlegungen vergeblich gesuchten Beweis gelangen, und zwar auf einem ganz anderen Weg als dem erwarteten. Meist sind solche Wahrheiten aber von der Art, dass man auf mehreren sehr verschiedenen Wegen zu ihnen gelangen kann, und nicht immer sind die Wege, die sich zuerst anbieten, die kürzesten. Es muss daher gewiss hoch geschätzt werden, wenn es nach langer vergeblicher Untersuchung einer solchen Wahrheit, die dann zwar bewiesen wurde, aber auf ziemlich verborgenen Umwegen, schließlich gelingt, den einfachsten und eigentlichen Weg zu entdecken.

\Article{2}

Unter den im vorigen Artikel besprochenen Fragen nimmt der Satz einen hervorragenden Platz ein, der fast die gesamte Theorie der quadratischen Reste enthält und in den \emph{Untersuchungen über höhere Arithmetik} (Abschnitt IV) mit dem Namen \emph{Fundamentalsatz} ausgezeichnet \SourceLeaf{14}ist. Als \emph{erster} Entdecker dieses höchst eleganten Satzes ist ohne Zweifel der berühmte \textsc{Legendre} anzusehen, nachdem die großen Geometer \textsc{Euler} und \textsc{Lagrange} schon lange zuvor mehrere seiner besonderen Fälle durch Induktion entdeckt hatten. Ich halte mich hier nicht damit auf, die Beweisversuche dieser Männer aufzuzählen; wer möchte, möge das eben erwähnte Werk nachlesen. Zur Bestätigung des im vorigen Artikel Gesagten sei mir nur gestattet hinzuzufügen, was meine eigenen Versuche betrifft. Ich war im Jahr 1795 selbstständig auf den Satz gestoßen, als ich von allem, was in der höheren Arithmetik schon ausgearbeitet worden war, noch gar nichts wusste und von allen Hilfsmitteln der Literatur völlig abgeschnitten war. Doch ein ganzes Jahr lang quälte er mich und entzog sich meinen angestrengtesten Bemühungen, bis ich schließlich den im vierten Abschnitt jenes Werkes gegebenen Beweis fand. Später boten sich mir drei weitere an, die auf ganz verschiedenen Prinzipien beruhen; einen davon habe ich im fünften Abschnitt gegeben, die übrigen, die ihm an Eleganz nicht nachstehen, werde ich bei anderer Gelegenheit veröffentlichen. Doch alle diese Beweise scheinen zwar hinsichtlich ihrer Strenge nichts zu wünschen übrigzulassen, sind aber aus zu verschiedenartigen Prinzipien hergeleitet, vielleicht mit Ausnahme des ersten, der jedoch mit recht mühsamen Überlegungen vorgeht und durch ziemlich weitläufige Rechnungen belastet ist. Ich zögere daher nicht auszusprechen, dass bisher ein \emph{eigentlicher} Beweis gefehlt hat. Nun mögen die Sachkundigen beurteilen, ob der Beweis, den ich vor Kurzem entdeckt habe und den die folgenden Seiten enthalten, diesen Namen verdient.

\Article{3}

\textsc{Satz.} \emph{Es sei $p$ eine positive Primzahl; $k$ eine beliebige, durch $p$ nicht} \emph{teilbare ganze Zahl; es seien}

\[
\begin{aligned}
A &\quad \text{\emph{Gesamtheit der Zahlen}}\quad 1,\ 2,\ 3\ \dotsfour\ \tfrac12(p-1)\\
B &\quad \text{\emph{Gesamtheit dieser Zahlen}}\quad \tfrac12(p+1),\ \tfrac12(p+3),\ \tfrac12(p+5)\ \dotsfour\ p-1
\end{aligned}
\]

\emph{Man bilde die Produkte aus $k$ und den einzelnen Zahlen in $A$ und nehme ihre kleinsten positiven Reste modulo $p$, die offenbar alle verschieden sind und teils zu $A$, teils zu} \emph{$B$ gehören. Gehören nun zu $B$ insgesamt $\mu$ Reste, so ist $k$ ein quadratischer Rest oder Nichtrest von $p$, je nachdem $\mu$ gerade oder ungerade ist.}

\emph{Beweis.} Die zu $A$ gehörenden Reste seien $a,\ a^{\prime}\ a^{\prime\prime}\ \dotsfour$, die übrigen, zu $B$ gehörenden $b,b^{\prime},b^{\prime\prime}\dotsfour$. Offenbar sind die Ergänzungen der letzteren, $p-b,p-b^{\prime},p-b^{\prime\prime}\dotsfour$, sämtlich von den Zahlen $a,\ a^{\prime},\ a^{\prime\prime}\ \dotsfour$ verschieden, füllen aber mit diesen zusammen die Gesamtheit\SourceLeaf{15} $A$ aus. Wir haben also

\[
\begin{aligned}
1\pdot2\pdot3\ \dotsfour\ \tfrac12(p-1)=aa^{\prime} a^{\prime\prime}\ \dotsfour\ (p-b)(p-b^{\prime})(p-b^{\prime\prime})\ \dotsfour
\end{aligned}
\]

Das letztere Produkt wird aber offenbar

\[
\begin{aligned}
&\equiv(-1)^\mu aa^{\prime} a^{\prime\prime}\ \dotsfour\ bb^{\prime} b^{\prime\prime}\ \dotsfour\ \equiv(-1)^\mu k\pdot2k\pdot3k\ \dotsfour\ \tfrac12(p-1)k\\
&\equiv(-1)^\mu k^{\frac12(p-1)}\,1\pdot2\pdot3\ \dotsfour\ \tfrac12(p-1) (\mathrm{mod.}p)
\end{aligned}
\]

\Needspace{7\baselineskip}Daher ist

\[
\begin{aligned}
1\equiv(-1)^\mu k^{\frac12(p-1)}
\end{aligned}
\]

oder $k^{\frac12(p-1)}\equiv\pm1$, je nachdem $\mu$ gerade oder ungerade ist; daraus folgt unser Satz unmittelbar.

\Article{4}

Durch die Einführung einiger geeigneter Bezeichnungen können wir die folgenden Überlegungen erheblich verkürzen. Das Zeichen $(k,p)$ soll uns daher die Anzahl derjenigen Produkte unter

\[
\begin{aligned}
k,\ 2k,\ 3k\ \dotsfour\ \tfrac12(p-1)k,
\end{aligned}
\]

bezeichnen, deren kleinste positive Reste modulo $p$ dessen Hälfte übersteigen. Ist ferner $x$ eine beliebige nicht ganze Größe, so bezeichnen wir mit dem Zeichen $[x]$ die unmittelbar unter $x$ liegende ganze Zahl, sodass $x-[x]$ stets eine positive Größe zwischen den Grenzen $0$ und $1$ ist. Die folgenden Beziehungen ergeben sich nun mit geringer Mühe:

I. $[x]+[-x]=-1.$

II. $[x]+h=[x+h]$, wenn $h$ eine ganze Zahl ist.

III. $[x]+[h-x]=h-1.$

IV. Ist $x-[x]$ ein Bruch kleiner als $\tfrac12$, so ist $[2x]-2[x]=0$; ist aber $x-[x]$ größer als $\tfrac12$, so ist $[2x]-2[x]=1.$

V. Liegt also der kleinste positive Rest der ganzen Zahl $h$ modulo $p$ unter $\tfrac12p$, so ist $\gbr{\frac{2h}{p}}-2\gbr{\frac{h}{p}}=0$; liegt jener Rest aber über $\tfrac12p$, so ist \mbox{$\gbr{\frac{2h}{p}}-2\gbr{\frac{h}{p}}=1.$}

\SourceLeaf{16}
VI. Daraus folgt sogleich $(k,p)=$

\[
\begin{aligned}
&\gbr{\frac{2k}{p}}+\gbr{\frac{4k}{p}}+\gbr{\frac{6k}{p}}\dotsfour+\gbr{\frac{(p-1)k}{p}}\\
&-2\gbr{\frac{k}{p}}-2\gbr{\frac{2k}{p}}-2\gbr{\frac{3k}{p}}\dotsfour-2\gbr{\frac{\frac12(p-1)k}{p}}.
\end{aligned}
\]

VII. Aus VI und I ergibt sich ohne Mühe

\[
\begin{aligned}
(k,p)+(-k,p)=\tfrac12(p-1)
\end{aligned}
\]

Daraus folgt, dass $-k$ dieselbe oder die entgegengesetzte Beziehung zu $p$ hat (insofern es dessen quadratischer Rest oder Nichtrest ist) wie $+k$, je nachdem $p$ die Form $4n+1$ oder die Form $4n+3$ hat. Im ersten Fall ist $-1$ offenbar ein Rest, im zweiten ein Nichtrest von $p$.

\Needspace{10\baselineskip}VIII. Die in VI gegebene Formel werden wir folgendermaßen umformen. Nach III ist

\[
\begin{aligned}
\gbr{\frac{(p-1)k}{p}}&=k-1-\gbr{\frac{k}{p}},\\
\gbr{\frac{(p-3)k}{p}}&=k-1-\gbr{\frac{3k}{p}},\\
\gbr{\frac{(p-5)k}{p}}&=k-1-\gbr{\frac{5k}{p}}\dotsfour
\end{aligned}
\]

Wenden wir diese Ersetzungen auf die letzten $\frac{p\mp1}{4}$ Glieder der oberen Reihe in jenem Ausdruck an, so erhalten wir

\Needspace{8\baselineskip}\emph{erstens}, wenn $p$ die Form $4n+1$ hat,

\[
\begin{aligned}
(k,p)&=\tfrac14(k-1)(p-1)\\
& -2\left\{\gbr{\frac{k}{p}}+\gbr{\frac{3k}{p}}+\gbr{\frac{5k}{p}}\dotsfour+\gbr{\frac{\frac12(p-3)k}{p}}\right\}\\
&\qquad-\left\{\gbr{\frac{k}{p}}+\gbr{\frac{2k}{p}}+\gbr{\frac{3k}{p}}\dotsfour+\gbr{\frac{\frac12(p-1)k}{p}}\right\}
\end{aligned}
\]

\Needspace{8\baselineskip}\emph{zweitens}, wenn $p$ die Form $4n+3$ hat,

\[
\begin{aligned}
(k,p)&=\tfrac14(k-1)(p+1)\\
& -2\left\{\gbr{\frac{k}{p}}+\gbr{\frac{3k}{p}}+\gbr{\frac{5k}{p}}\dotsfour+\gbr{\frac{\frac12(p-1)k}{p}}\right\}\\
&\qquad-\left\{\gbr{\frac{k}{p}}+\gbr{\frac{2k}{p}}+\gbr{\frac{3k}{p}}\dotsfour+\gbr{\frac{\frac12(p-1)k}{p}}\right\}
\end{aligned}
\]

IX. Für den besonderen Fall $k=+2$ folgt aus den eben gegebenen Formeln $(2,p)=\tfrac14(p\mp1)$, wobei das obere oder untere Zeichen zu nehmen ist, je nachdem $p$ die Form $4n+1$ oder $4n+3$ hat. Somit ist $(2,p)$ gerade, also $2Rp$, wenn $p$ die Form $8n+1$ oder $8n+7$ hat; dagegen ist $(2,p)$ ungerade und $2Np$, wenn $p$ die Form $8n+3$ oder $8n+5$ hat.

\SourceLeaf{17}
\Needspace{14\baselineskip}\Article{5}

\textsc{Satz.} \emph{Es sei $x$ eine positive nicht ganze Größe, unter deren Vielfachen $x$, $2x$,} \emph{$3x\dotsfour$ bis $nx$ keines eine ganze Zahl ist; man setze $[nx]=h$, woraus leicht folgt,} \emph{dass auch unter den Vielfachen der reziproken Größe $\frac1x$, $\frac2x$, $\frac3x\dotsfive$ bis $\frac hx$ keine ganze Zahl} \emph{vorkommt. Dann behaupte ich, es sei}

\[
\begin{aligned}
\left.\begin{aligned}
&[x]+[2x]+[3x]\dotstwo+[nx]\\
&+\gbr{\frac1x}+\gbr{\frac2x}+\gbr{\frac3x}\dotsfour+\gbr{\frac hx}
\end{aligned}\right\}=nh.
\end{aligned}
\]

\emph{Beweis.} In der Reihe $[x]+[2x]+[3x]\dotsfour+[nx]$, die wir $=\Omega$ setzen, sind die ersten Glieder bis einschließlich des Gliedes an der Stelle $\gbr{\frac1x}$ offenbar alle $=0$; die folgenden bis zum Glied an der Stelle $\gbr{\frac2x}$ sämtlich $=1$; die folgenden bis zum Glied an der Stelle $\gbr{\frac3x}$ sämtlich $=2$, und so weiter. Daher ist

\[
\begin{aligned}
\left.\begin{aligned}
\Omega={}&0\times\gbr{\frac1x}\\
&+1\times\left\{\gbr{\frac2x}-\gbr{\frac1x}\right\}\\
&+2\times\left\{\gbr{\frac3x}-\gbr{\frac2x}\right\}\\
&+3\times\left\{\gbr{\frac4x}-\gbr{\frac3x}\right\}\\
&\hspace{12mm}\text{usw.}\\
&+(h-1)\left\{\gbr{\frac hx}-\gbr{\frac{h-1}{x}}\right\}\\
&+h\left\{n-\gbr{\frac hx}\right\}
\end{aligned}\right\}=hn-\gbr{\frac1x}-\gbr{\frac2x}-\gbr{\frac3x}\dotsfour-\gbr{\frac hx}
\end{aligned}
\]

Q. E. D.

\Needspace{12\baselineskip}\Article{6}

\textsc{Satz.} \emph{Bezeichnen $k,p$ beliebige positive ungerade, zueinander teilerfremde Zahlen, so ist}

\[
\begin{aligned}
\left.\begin{aligned}
&\gbr{\frac kp}+\gbr{\frac{2k}{p}}+\gbr{\frac{3k}{p}}\dotsfour+\gbr{\frac{\frac12(p-1)k}{p}}\\
&+\gbr{\frac pk}+\gbr{\frac{2p}{k}}+\gbr{\frac{3p}{k}}\dotsfour+\gbr{\frac{\frac12(k-1)p}{k}}
\end{aligned}\right\}=\tfrac14(k-1)(p-1).
\end{aligned}
\]

\emph{Beweis.} Nehmen wir, was erlaubt ist, $k<p$ an, so ist $\frac{\frac12(p-1)k}{p}$ kleiner als $\frac12 k$, aber größer als $\frac12(k-1)$, also $\gbr{\frac{\frac12(p-1)k}{p}}=\frac12(k-1)$. Daraus ergibt sich offenbar der vorliegende Satz unmittelbar aus dem vorhergehenden, wenn man dort $\frac kp=x$, $\frac12(p-1)=n$, also $\frac12(k-1)=h$ setzt.

\SourceLeaf{18}
\Needspace{8\baselineskip}Übrigens lässt sich auf ähnliche Weise beweisen, dass, wenn $k$ eine zu $p$ teilerfremde \emph{gerade} Zahl ist, gilt:

\[
\begin{aligned}
\left.\begin{aligned}
&\gbr{\frac kp}+\gbr{\frac{2k}{p}}+\gbr{\frac{3k}{p}}\dotsfour+\gbr{\frac{\frac12(p-1)k}{p}}\\
&+\gbr{\frac pk}+\gbr{\frac{2p}{k}}+\gbr{\frac{3p}{k}}\dotsfour+\gbr{\frac{\frac12 kp}{k}}
\end{aligned}\right\}=\tfrac14 k(p-1)
\end{aligned}
\]

Doch halten wir uns bei diesem für unser Vorhaben nicht notwendigen Satz nicht auf.

\clearpage\Article{7}

Aus der Verbindung des vorhergehenden Satzes mit der Aussage VIII des Artikels 4 folgt nun unmittelbar der Fundamentalsatz. Bezeichnen nämlich $k,p$ beliebige verschiedene positive Primzahlen, und setzen wir

\[
\begin{aligned}
(k,p)+\gbr{\frac kp}+\gbr{\frac{2k}{p}}+\gbr{\frac{3k}{p}}\dotsfour+\gbr{\frac{\frac12(p-1)k}{p}}&=L\\
(p,k)+\gbr{\frac pk}+\gbr{\frac{2p}{k}}+\gbr{\frac{3p}{k}}\dotsfour+\gbr{\frac{\frac12(k-1)p}{k}}&=M
\end{aligned}
\]

so ist nach VIII des Artikels 4 klar, dass $L$ und $M$ stets gerade Zahlen sind. Nach dem Satz des Artikels 6 ist aber

\[
\begin{aligned}
L+M=(k,p)+(p,k)+\tfrac14(k-1)(p-1)
\end{aligned}
\]

Wann immer also $\frac14(k-1)(p-1)$ gerade ist, was geschieht, wenn für beide $k,p$ oder wenigstens für eine von ihnen die Form $4n+1$ vorliegt, müssen $(k,p)$ und $(p,k)$ notwendig entweder beide gerade oder beide ungerade sein. Ist hingegen $\frac14(k-1)(p-1)$ ungerade, was geschieht, wenn beide $k,p$ die Form $4n+3$ haben, so muss notwendig eine der Zahlen $(k,p)$, $(p,k)$ gerade, die andere ungerade sein. Im ersten Fall sind daher die Beziehung von $k$ zu $p$ und die Beziehung von $p$ zu $k$ (insofern eine der beiden ein Rest oder Nichtrest der anderen ist) gleich, im zweiten entgegengesetzt.

Q. E. D.

\BookRule{35mm}

\clearpage
\def\BookRunningTitle{Summation einiger besonderer Reihen}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{de-paper-two-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\clearpage\thispagestyle{empty}\SourceLeaf{19}
\pdfbookmark[0]{Summation einiger besonderer Reihen}{de-paper-two-title}\hypertarget{de-paper-two-title}{}\zlabel{de-paper-two-title}
\begin{center}
\vspace*{.6in}{\large SUMMATION\par}
\bigskip{\Large EINIGER BESONDERER\par}
\bigskip{\large REIHEN\par}
\vspace{.65in}VON\par
\bigskip{\large CARL FRIEDRICH GAUSS\par}
\vspace{.3in}{\small DER GESELLSCHAFT VORGELEGT AM XXIV. AUGUST MDCCCVIII.\par}
\vspace{.6in}\rule{.85\linewidth}{.3pt}\par
\smallskip{\small Commentationes societatis regiae scientiarum Gottingensis recentiores. Vol. \textsc{i}.\par}
{\small Gottingae \textsc{mdcccxi}.\par}
\smallskip\rule{.85\linewidth}{.3pt}
\end{center}

\clearpage
\SourceLeaf{21}
\begin{center}\Large SUMMATION\end{center}

\begin{center}\large EINIGER BESONDERER REIHEN.\end{center}

\BookRule{22mm}

\Article{1}

Unter den bedeutenderen Wahrheiten, zu denen die Theorie der Kreisteilung den Zugang eröffnet hat, nimmt die in den Disquiss. Arithmet., Art. 356, angegebene Summation einen hervorragenden Platz ein. Das liegt sowohl an ihrer besonderen Eleganz und erstaunlichen Fruchtbarkeit, die eine andere Untersuchung später ausführlicher darzustellen Gelegenheit geben wird, als auch an den ungewöhnlichen Schwierigkeiten ihres strengen und vollständigen Beweises.\quad Diese Schwierigkeiten hätte man umso weniger erwarten sollen, als sie weniger den Satz selbst als vielmehr eine gewisse Einschränkung des Satzes betreffen: Lässt man diese außer Betracht, so steht sofort ein Beweis zur Verfügung, der sich sehr leicht aus der in jenem Werk entwickelten Theorie ergibt.\quad Der Satz wurde dort in folgender Form angegeben.\quad Es sei $n$ eine Primzahl; alle quadratischen Reste von $n$ zwischen den Grenzen $1$ und $n-1$ einschließlich seien unbestimmt durch $a$ bezeichnet und alle Nichtreste zwischen denselben Grenzen durch $b$, schließlich bezeichne $\omega$ den Bogen $\frac{360^{0}}{n}$ und $k$ eine beliebige feste ganze Zahl, die nicht durch $n$ teilbar ist. Dann gilt

I.\quad für einen Wert von $n$ von der Form $4m+1$:

\[
\begin{aligned}
\Sigma\cos ak\omega&=-\tfrac12\pm\tfrac12\surd n\\
\Sigma\cos bk\omega&=-\tfrac12\mp\tfrac12\surd n,\ \text{und somit}\\
\Sigma\cos ak\omega-\Sigma\cos bk\omega&=\pm\surd n\\
\Sigma\sin ak\omega&=0\\
\Sigma\sin bk\omega&=0
\end{aligned}
\]

\SourceLeaf{22}
II.\quad für einen Wert von $n$ von der Form $4m+3$:

\[
\begin{aligned}
\Sigma\cos ak\omega&=-\tfrac12\\
\Sigma\cos bk\omega&=-\tfrac12\\
\Sigma\sin ak\omega&=\pm\tfrac12\surd n\\
\Sigma\sin bk\omega&=\mp\tfrac12\surd n\\
\Sigma\sin ak\omega-\Sigma\sin bk\omega&=\pm\surd n
\end{aligned}
\]

Diese Summationen sind an der angeführten Stelle mit voller Strenge bewiesen worden. Hier bleibt nur die Schwierigkeit, das \emph{Vorzeichen} zu bestimmen, das vor den Wurzelausdruck zu setzen ist.\quad Ohne Mühe lässt sich zwar zeigen, dass dieses Vorzeichen insofern von der Zahl $k$ abhängt, als für alle Werte von $k$, die quadratische Reste von $n$ sind, stets \emph{dasselbe} Vorzeichen gelten muss und für alle Werte von $k$, die quadratische Nichtreste von $n$ sind, das entgegengesetzte.\quad Damit kommt es nur auf den Wert $k=1$ an: Sobald das für diesen Wert geltende Vorzeichen bekannt ist, stehen auch die Vorzeichen für alle übrigen Werte von $k$ sofort zur Verfügung.\quad Doch gerade bei dieser Frage, die auf den ersten Blick zu den leichteren zu gehören scheint, stoßen wir auf unerwartete Schwierigkeiten, und die Methode, unter deren Führung wir bisher ohne Hindernisse vorangekommen waren, verweigert jede weitere Hilfe.

\Article{2}

Bevor wir weitergehen, wird es nützlich sein, einige Beispiele unserer Summation zahlenmäßig durchzurechnen; zuvor sollen jedoch einige allgemeine Beobachtungen stehen.

I.\quad Im Fall, dass $n$ eine Primzahl von der Form $4m+1$ ist, seien alle quadratischen Reste von $n$ zwischen $1$ und $\frac12(n-1)$ einschließlich unbestimmt durch $a^{\prime}$ und alle Nichtreste zwischen denselben Grenzen durch $b^{\prime}$ dargestellt. Bekanntlich sind dann alle $n-a^{\prime}$ unter den $a$ und alle $n-b^{\prime}$ unter den $b$ enthalten. Da alle $a^{\prime}$, $b^{\prime}$, $n-a^{\prime}$, $n-b^{\prime}$ zusammen offenbar die gesamte Menge der Zahlen $1$, $2$, $3\dotsfour$ $n-1$ ausfüllen, umfassen alle $a^{\prime}$ zusammen mit allen $n-a^{\prime}$ sämtliche $a$; ebenso umfassen alle $b^{\prime}$ zusammen mit allen $n-b^{\prime}$ sämtliche $b$.\quad Daher ist

\SourceLeaf{23}
\[
\begin{aligned}
\Sigma\cos ak\omega&=\Sigma\cos a^{\prime}k\omega+\Sigma\cos(n-a^{\prime})k\omega\\
\Sigma\cos bk\omega&=\Sigma\cos b^{\prime}k\omega+\Sigma\cos(n-b^{\prime})k\omega\\
\Sigma\sin ak\omega&=\Sigma\sin a^{\prime}k\omega+\Sigma\sin(n-a^{\prime})k\omega\\
\Sigma\sin bk\omega&=\Sigma\sin b^{\prime}k\omega+\Sigma\sin(n-b^{\prime})k\omega
\end{aligned}
\]

Da nun $\cos(n-a^{\prime})k\omega=\cos a^{\prime}k\omega$, $\cos(n-b^{\prime})k\omega=\cos b^{\prime}k\omega$, $\sin(n-a^{\prime})k\omega=-\sin a^{\prime}k\omega$, $\sin(n-b^{\prime})k\omega=-\sin b^{\prime}k\omega$ gilt, ergibt sich unmittelbar

\[
\begin{aligned}
\Sigma\sin ak\omega&=\Sigma\sin a^{\prime}k\omega-\Sigma\sin a^{\prime}k\omega=0\\
\Sigma\sin bk\omega&=\Sigma\sin b^{\prime}k\omega-\Sigma\sin b^{\prime}k\omega=0
\end{aligned}
\]

Die Summation der Kosinus nimmt dagegen die Form

\[
\begin{aligned}
\Sigma\cos ak\omega&=2\Sigma\cos a^{\prime}k\omega\\
\Sigma\cos bk\omega&=2\Sigma\cos b^{\prime}k\omega
\end{aligned}
\]

an, sodass gelten muss:

\[
\begin{aligned}
1+4\Sigma\cos a^{\prime}k\omega&=\pm\surd n\\
1+4\Sigma\cos b^{\prime}k\omega&=\mp\surd n\\
2\Sigma\cos a^{\prime}k\omega-2\Sigma\cos b^{\prime}k\omega&=\pm\surd n
\end{aligned}
\]

II.\quad Im Fall, dass $n$ von der Form $4m+3$ ist, ist die Ergänzung jedes Restes $a$ zu $n$ ein Nichtrest und die Ergänzung jedes $b$ ein Rest. Somit stimmen sämtliche $n-a$ mit sämtlichen $b$ und sämtliche $n-b$ mit sämtlichen $a$ überein. Daraus folgt

\[
\begin{aligned}
\Sigma\cos ak\omega=\Sigma\cos(n-b)k\omega=\Sigma\cos bk\omega
\end{aligned}
\]

Da also sämtliche $a$ und $b$ zusammen alle Zahlen $1$, $2$, $3\dotsfour n-1$ ausfüllen und somit $\Sigma\cos ak\omega+\Sigma\cos bk\omega=\cos k\omega+\cos2k\omega+\cos3k\omega+\text{usw.}$ $+\cos(n-1)k\omega=-1$ gilt, ergeben sich die Summationen

\[
\begin{aligned}
\Sigma\cos ak\omega&=-\tfrac12\\
\Sigma\cos bk\omega&=-\tfrac12
\end{aligned}
\]

unmittelbar.\quad Ebenso ist

\[
\begin{aligned}
\Sigma\sin ak\omega=\Sigma\sin(n-b)k\omega=-\Sigma\sin bk\omega
\end{aligned}
\]

\SourceLeaf{24}
woraus ersichtlich ist, wie von den beiden Summationen

\[
\begin{aligned}
2\Sigma\sin ak\omega&=\pm\surd n\\
2\Sigma\sin bk\omega&=\mp\surd n
\end{aligned}
\]

die eine von der anderen abhängt.

\Article{3}

Hier folgen nun die Zahlenrechnungen für einige Beispiele:

I.\quad Für $n=5$ gibt es einen Wert von $a^{\prime}$, nämlich $a^{\prime}=1$, und einen Wert von $b^{\prime}$, nämlich $b^{\prime}=2$. Es ist

\[
\begin{aligned}
\cos\omega=+0{,}3090169944\qquad\cos2\omega=-0{,}8090169944
\end{aligned}
\]

und somit $1+4\cos\omega=+\surd5$,\quad $1+4\cos2\omega=-\surd5$.

II.\quad Für $n=13$ gibt es drei Werte von $a^{\prime}$, nämlich $1$, $3$, $4$, und ebenso viele Werte von $b^{\prime}$, nämlich $2$, $5$, $6$. Daraus berechnen wir

{\small\setlength{\arraycolsep}{2.5pt}\GaussNewcommand{\arraystretch}{1.15}
\[
\begin{array}{rclcrcl}
\cos\omega&=&+0{,}8854560257&\qquad&\cos2\omega&=&+0{,}5680647467\\
\cos3\omega&=&+0{,}1205366803&\qquad&\cos5\omega&=&-0{,}7485107482\\
\cos4\omega&=&-0{,}3546048870&\qquad&\cos6\omega&=&-0{,}9709418174\\\cline{1-3}\cline{5-7}
\text{Summe}&=&+0{,}6513878190&\qquad&\text{Summe}&=&-1{,}1513878189
\end{array}
\]
}

Daher $1+4\Sigma\cos a^{\prime}\omega=+\surd13$,\quad $1+4\Sigma\cos b^{\prime}\omega=-\surd13$.

\Needspace{13\baselineskip}III.\quad Für $n=17$ haben wir vier Werte von $a^{\prime}$, nämlich $1$, $2$, $4$, $8$, und ebenso viele Werte von $b^{\prime}$, nämlich $3$, $5$, $6$, $7$.\quad Daraus berechnen sich die Kosinus:

{\small\setlength{\arraycolsep}{2.5pt}\GaussNewcommand{\arraystretch}{1.15}
\[
\begin{array}{rclcrcl}
\cos\omega&=&+0{,}9324722294&\qquad&\cos3\omega&=&+0{,}4457383558\\
\cos2\omega&=&+0{,}7390089172&\qquad&\cos5\omega&=&-0{,}2736629901\\
\cos4\omega&=&+0{,}0922683595&\qquad&\cos6\omega&=&-0{,}6026346364\\
\cos8\omega&=&-0{,}9829730997&\qquad&\cos7\omega&=&-0{,}8502171357\\\cline{1-3}\cline{5-7}
\text{Summe}&=&+0{,}7807764064&\qquad&\text{Summe}&=&-1{,}2807764065
\end{array}
\]
}

Daher $1+4\Sigma\cos a^{\prime}\omega=+\surd17$,\quad $1+4\Sigma\cos b^{\prime}\omega=-\surd17$.

\SourceLeaf{25}
IV.\quad Für $n=3$ gibt es nur einen Wert von $a$, nämlich $a=1$, dem

\[
\begin{aligned}
\sin\omega=+0{,}8660254038
\end{aligned}
\]

entspricht. Daher $2\sin\omega=+\surd3$.

V.\quad Für $n=7$ gibt es drei Werte von $a$, nämlich $1$, $2$, $4$. Daraus ergeben sich die Sinus:

{\small\setlength{\arraycolsep}{2.5pt}\GaussNewcommand{\arraystretch}{1.15}
\[
\begin{array}{rcll}
\sin\omega&=&+0{,}7818314825&\\
\sin2\omega&=&+0{,}9749279122&\\
\sin4\omega&=&-0{,}4338837391&\\\cline{1-3}
\text{Summe}&=&+1{,}3228756556,&\text{und somit }2\Sigma\sin a\omega=+\surd7.
\end{array}
\]
}

VI.\quad Für $n=11$ sind die Werte von $a$ gleich $1$, $3$, $4$, $5$, $9$. Ihnen entsprechen die Sinus:

{\small\setlength{\arraycolsep}{2.5pt}\GaussNewcommand{\arraystretch}{1.15}
\[
\begin{array}{rcll}
\sin\omega&=&+0{,}5406408175&\\
\sin3\omega&=&+0{,}9898214419&\\
\sin4\omega&=&+0{,}7557495744&\\
\sin5\omega&=&+0{,}2817325568&\\
\sin9\omega&=&-0{,}9096319954&\\\cline{1-3}
\text{Summe}&=&+1{,}6583123952,&\text{und daher }2\Sigma\sin a\omega=+\surd11.
\end{array}
\]
}

\Needspace{19\baselineskip}VII.\quad Für $n=19$ sind die Werte von $a$ gleich $1$, $4$, $5$, $6$, $7$, $9$, $11$, $16$, $17$. Ihnen entsprechen die Sinus:

{\small\setlength{\arraycolsep}{2.5pt}\GaussNewcommand{\arraystretch}{1.15}
\[
\begin{array}{rcll}
\sin\omega&=&+0{,}3246994692&\\
\sin4\omega&=&+0{,}9694002659&\\
\sin5\omega&=&+0{,}9965844930&\\
\sin6\omega&=&+0{,}9157733267&\\
\sin7\omega&=&+0{,}7357239107&\\
\sin9\omega&=&+0{,}1645945903&\\
\sin11\omega&=&-0{,}4759473930&\\
\sin16\omega&=&-0{,}8371664783&\\
\sin17\omega&=&-0{,}6142127127&\\\cline{1-3}
\text{Summe}&=&+2{,}1794494718,&\text{und somit }2\Sigma\sin a\omega=+\surd19.
\end{array}
\]
}

\SourceLeaf{26}
\Article{4}

In allen diesen Beispielen erhält der Wurzelausdruck das positive Vorzeichen. Dasselbe bestätigt sich leicht auch für die größeren Werte $n=23$, $n=29$ usw.; daraus ergibt sich bereits eine hohe Wahrscheinlichkeit, dass dies ebenso allgemein gilt.\quad Ein Beweis dieser Erscheinung lässt sich jedoch nicht aus den an der angeführten Stelle dargelegten Grundsätzen gewinnen; mit vollem Recht ist sie als Gegenstand einer tieferen Untersuchung anzusehen.\quad Diese Abhandlung soll daher einen strengen Beweis dieses höchst eleganten Satzes vorlegen, der zuvor mehrere Jahre lang auf verschiedene Weise vergeblich versucht worden war und schließlich durch ungewöhnliche und recht subtile Überlegungen gelang. Zugleich werden wir den Satz unter Wahrung, oder vielmehr Steigerung, seiner Eleganz zu weit größerer Allgemeinheit führen.\quad Als krönenden Abschluss werden wir schließlich den erstaunlichen und sehr engen Zusammenhang zwischen dieser Summation und einem anderen arithmetischen Satz von höchster Bedeutung zeigen.\quad Wir hoffen, dass diese Untersuchungen den Geometern an sich willkommen sein werden und dass auch die Methoden, durch die wir all dies erreichen konnten und die bei anderen Gelegenheiten ebenfalls nützlich sein können, ihrer Aufmerksamkeit würdig erscheinen werden.

\Article{5}

Unser Beweis geht aus der Betrachtung einer besonderen Art von Reihen hervor, deren Glieder von Ausdrücken wie

\[
\begin{aligned}
\frac{(1-x^m)\,(1-x^{m-1})\,(1-x^{m-2})\dotsfour(1-x^{m-\mu+1})}{(1-x)\,(1-xx)\,(1-x^3)\dotsfive(1-x^\mu)}
\end{aligned}
\]

abhängen. Der Kürze halber bezeichnen wir einen solchen Bruch mit $(m,\mu)$ und schicken zunächst einige allgemeine Beobachtungen über solche Funktionen voraus.

\Needspace{19\baselineskip}I.\quad Ist $m$ eine positive ganze Zahl kleiner als $\mu$, so verschwindet die Funktion $(m,\mu)$ offenbar, da der Zähler den Faktor $1-x^{0}$ enthält.\quad Für $m=\mu$ stimmen die Faktoren im Zähler in umgekehrter Reihenfolge mit denen im Nenner überein, woraus $(\mu,\mu)=1$ folgt. Für den Fall schließlich, dass $m$ eine positive ganze Zahl größer als $\mu$ ist, gelten die Formeln

\[
\begin{aligned}
(\mu+1,\mu)&=\frac{1-x^{\mu+1}}{1-x}=(\mu+1,1)\\
(\mu+2,\mu)&=\frac{(1-x^{\mu+2})\,(1-x^{\mu+1})}{(1-x)\qquad(1-xx)}=(\mu+2,2)\\
(\mu+3,\mu)&=\frac{(1-x^{\mu+3})(1-x^{\mu+2})(1-x^{\mu+1})}{(1-x)\qquad(1-xx)\qquad(1-x^3)}=(\mu+3,3)\ \text{usw.}
\end{aligned}
\]

\SourceLeaf{27}
oder allgemein

\[
\begin{aligned}
(m,\mu)=(m,m-\mu)
\end{aligned}
\]

II.\quad Ferner bestätigt sich leicht, dass allgemein

\[
\begin{aligned}
(m,\mu+1)=(m-1,\mu+1)+x^{m-\mu-1}(m-1,\mu)
\end{aligned}
\]

gilt. Da ebenso

\[
\begin{aligned}
(m-1,\mu+1)&=(m-2,\mu+1)+x^{m-\mu-2}(m-2,\mu)\\
(m-2,\mu+1)&=(m-3,\mu+1)+x^{m-\mu-3}(m-3,\mu)\\
(m-3,\mu+1)&=(m-4,\mu+1)+x^{m-\mu-4}(m-4,\mu),\ \text{usw.}
\end{aligned}
\]

ist und diese Reihe bis zu

\[
\begin{aligned}
(\mu+2,\mu+1)&=(\mu+1,\mu+1)+x(\mu+1,\mu)\\
&=(\mu,\mu)+x(\mu+1,\mu)
\end{aligned}
\]

fortgesetzt werden kann, sofern $m$ eine positive ganze Zahl größer als $\mu+1$ ist, ergibt sich

\[
\begin{aligned}
(m,\mu+1)&=(\mu,\mu)+x(\mu+1,\mu)+xx(\mu+2,\mu)\\
&\qquad+x^3(\mu+3,\mu)+\text{usw.}\\
&\qquad+x^{m-\mu-1}(m-1,\mu)
\end{aligned}
\]

\Needspace{16\baselineskip}Daraus ist ersichtlich: Ist für einen bestimmten Wert von $\mu$ jede Funktion $(m,\mu)$ bei positivem ganzzahligem $m$ ein Polynom, so muss auch jede Funktion $(m,\mu+1)$ ein Polynom sein.\quad Da diese Voraussetzung für $\mu=1$ zutrifft, gilt sie also auch für $\mu=2$ und damit auch für $\mu=3$ usw. Das heißt, allgemein ist für jeden positiven ganzzahligen Wert von $m$ die Funktion $(m,\mu)$ ein Polynom; gleichbedeutend damit ist das Produkt

\[
\begin{aligned}
(1-x^m)(1-x^{m-1})(1-x^{m-2})\dotsfour(1-x^{m-\mu+1})
\end{aligned}
\]

teilbar durch

\[
\begin{aligned}
(1-x)(1-x^2)(1-x^3)\dotsfour(1-x^\mu)
\end{aligned}
\]

\clearpage\Needspace{14\baselineskip}\Article{6}

Wir betrachten nun zwei Reihen, die beide zu unserem Ziel führen können.\quad Die erste Reihe ist

\SourceLeaf{28}
\[
\begin{aligned}
&1-\frac{1-x^m}{1-x}+\frac{(1-x^m)\,(1-x^{m-1})}{(1-x)\,(1-xx)}\\
&\qquad-\frac{(1-x^m)(1-x^{m-1})(1-x^{m-2})}{(1-x)\quad(1-xx)\quad(1-x^3)}+\text{usw.}
\end{aligned}
\]

oder

\[
\begin{aligned}
1-(m,1)+(m,2)-(m,3)+(m,4)-\text{usw.}
\end{aligned}
\]

die wir der Kürze halber mit $f(x,m)$ bezeichnen.\quad Zunächst ist unmittelbar ersichtlich, dass diese Reihe, sobald $m$ eine positive ganze Zahl ist, nach ihrem Glied an der Stelle $m+1$ (wobei $=\pm1$ gilt) \emph{abbricht} und dass ihre Summe in diesem Fall daher ein endliches Polynom in $x$ sein muss.\quad Ferner ergibt sich aus Art. 5, II, dass allgemein für jeden Wert von $m$

\[
\begin{aligned}
1&=1\\
-(m,1)&=-(m-1,1)-x^{m-1}\\
+(m,2)&=+(m-1,2)+x^{m-2}(m-1,1)\\
-(m,3)&=-(m-1,3)-x^{m-3}(m-1,2),\ \text{usw.}
\end{aligned}
\]

und somit

\[
\begin{aligned}
f(x,m)&=1-x^{m-1}-(1-x^{m-2})(m-1,1)\\
&\qquad+(1-x^{m-3})(m-1,2)\\
&\qquad-(1-x^{m-4})(m-1,3)+\text{usw.}
\end{aligned}
\]

gilt. Offenbar ist aber

\[
\begin{aligned}
(1-x^{m-2})(m-1,1)&=(1-x^{m-1})(m-2,1)\\
(1-x^{m-3})(m-1,2)&=(1-x^{m-1})(m-2,2)\\
(1-x^{m-4})(m-1,3)&=(1-x^{m-1})(m-2,3),\ \text{usw.}
\end{aligned}
\]

woraus wir die folgende Gleichung ableiten:

\[
\begin{aligned}
f(x,m)=(1-x^{m-1})f(x,m-2)\ .\ .\ .\ .\ .\ .\ .\ .\ [1]
\end{aligned}
\]

\clearpage\Needspace{11\baselineskip}\Article{7}

Da für $m=0$ die Gleichung $f(x,m)=1$ gilt, ergibt die soeben gefundene Formel

\[
\begin{aligned}
f(x,2)&=1-x\\
f(x,4)&=(1-x)(1-x^3)\\
f(x,6)&=(1-x)(1-x^3)(1-x^5)\\
f(x,8)&=(1-x)(1-x^3)(1-x^5)(1-x^7),\ \text{usw.}
\end{aligned}
\]

oder allgemein für jeden geraden Wert von $m$:

\[
\begin{aligned}
f(x,m)=(1-x)(1-x^3)(1-x^5)\dotsfour(1-x^{m-1})\ .\ .\ .\ [2].
\end{aligned}
\]

\SourceLeaf{29}
Da hingegen für $m=1$ die Gleichung $f(x,m)=0$ gilt, ist auch

\[
\begin{aligned}
f(x,3)&=0\\
f(x,5)&=0\\
f(x,7)&=0\ \text{usw.}
\end{aligned}
\]

oder allgemein für jeden ungeraden Wert von $m$:

\[
\begin{aligned}
f(x,m)=0
\end{aligned}
\]

Die letztere Summation hätte man im Übrigen schon daraus ableiten können, dass in der Reihe

\[
\begin{aligned}
1-(m,1)+(m,2)-(m,3)+\text{usw.}+(m,m-1)-(m,m)
\end{aligned}
\]

das letzte Glied das erste aufhebt, das vorletzte das zweite usw.

\Article{8}

Für unser Ziel genügt zwar der Fall, dass $m$ eine positive ungerade ganze Zahl ist. Wegen der Eigenart des Gegenstands lohnt es sich aber, auch über die Fälle, in denen $m$ gebrochen oder negativ ist, einiges hinzuzufügen.\quad Unsere Reihe bricht dann offenbar nicht mehr ab, sondern läuft ins Unendliche; außerdem sieht man leicht, dass sie divergent wird, sobald $x$ ein Wert kleiner als $1$ gegeben wird. Ihre Summation muss daher auf Werte von $x$ beschränkt werden, die größer als $1$ sind.

\Needspace{13\baselineskip}Nach Formel [1] in Art. 6 haben wir

\[
\begin{aligned}
f(x,-2)&=\frac{1}{1-\frac1x}\\[8pt]
f(x,-4)&=\frac{1}{1-\frac1x}\pdot\frac{1}{1-\frac1{x^3}}\\[8pt]
f(x,-6)&=\frac{1}{1-\frac1x}\pdot\frac{1}{1-\frac1{x^3}}\pdot\frac{1}{1-\frac1{x^5}},\ \text{usw.}
\end{aligned}
\]

sodass sich der Wert der Funktion $f(x,m)$ auch für einen negativen geraden ganzzahligen Wert von $m$ in endlichen Gliedern angeben lässt.\quad Für die übrigen Werte von $m$ werden wir die Funktion $f(x,m)$ dagegen auf folgende Weise in ein \emph{unendliches Produkt} umwandeln.

Wenn $m$ einem negativen \emph{unendlichen} Wert zustrebt, geht die Funktion $f(x,m)$ über in

\SourceLeaf{30}
\[
\begin{aligned}
&1+\frac1{x-1}+\frac1{x-1}\pdot\frac1{xx-1}\\
&\qquad+\frac1{x-1}\pdot\frac1{xx-1}\pdot\frac1{x^3-1}+\text{usw.}
\end{aligned}
\]

Diese Reihe ist also gleich dem unendlichen Produkt

\[
\begin{aligned}
\frac1{1-\frac1x}\pdot\frac1{1-\frac1{x^3}}\pdot\frac1{1-\frac1{x^5}}\pdot\frac1{1-\frac1{x^7}}\;\text{usw. bis ins Unendliche.}
\end{aligned}
\]

Da ferner allgemein

\[
\begin{aligned}
f(x,m)&=f(x,m-2\lambda)\pdot(1-x^{m-1})(1-x^{m-3})\\
&\qquad(1-x^{m-5})\dotstwo(1-x^{m-2\lambda+1})
\end{aligned}
\]

ist, gilt

\[
\begin{aligned}
f(x,m)&=f(x,-\infty)\pdot(1-x^{m-1})(1-x^{m-3})(1-x^{m-5})\\
&\qquad\text{usw. bis ins Unendliche.}\\
&=\frac{1-x^{m-1}}{1-x^{-1}}\pdot\frac{1-x^{m-3}}{1-x^{-3}}\pdot\frac{1-x^{m-5}}{1-x^{-5}}\pdot\frac{1-x^{m-7}}{1-x^{-7}}\\
&\qquad\text{usw. bis ins Unendliche.}
\end{aligned}
\]

Dessen Faktoren nähern sich im weiteren Verlauf offenbar immer mehr der Einheit.

Besondere Aufmerksamkeit verdient der Fall $m=-1$. Hier ist

\[
\begin{aligned}
f(x,-1)=1+x^{-1}+x^{-3}+x^{-6}+x^{-10}+\text{usw.}
\end{aligned}
\]

\Needspace{9\baselineskip}Diese Reihe ist also gleich dem unendlichen Produkt

\[
\begin{aligned}
\frac{1-x^{-2}}{1-x^{-1}}\pdot\frac{1-x^{-4}}{1-x^{-3}}\pdot\frac{1-x^{-6}}{1-x^{-5}}\;\text{usw.}
\end{aligned}
\]

\Needspace{11\baselineskip}oder, wenn wir $x$ für $x^{-1}$ schreiben,

\[
\begin{aligned}
1+x+x^3+x^6+\text{usw.}&=\frac{1-xx}{1-x}\pdot\frac{1-x^4}{1-x^3}\pdot\frac{1-x^6}{1-x^5}\\
&\qquad\pdot\frac{1-x^8}{1-x^7}\;\text{usw.}
\end{aligned}
\]

Diese Gleichheit zwischen zwei recht verwickelten Ausdrücken, auf die wir bei anderer Gelegenheit zurückkommen werden, ist in der Tat sehr bemerkenswert.

\Needspace{15\baselineskip}\Article{9}

Als Zweites betrachten wir die folgende Reihe:

\[
\begin{aligned}
&1+x^{\frac12}\frac{1-x^m}{1-x}+x\frac{(1-x^m)(1-x^{m-1})}{(1-x)(1-xx)}\\
&\qquad+x^{\frac32}\frac{(1-x^m)(1-x^{m-1})(1-x^{m-2})}{(1-x)(1-xx)(1-x^3)}+\text{usw.}
\end{aligned}
\]

oder

\[
\begin{aligned}
1+x^{\frac12}(m,1)+x(m,2)+x^{\frac32}(m,3)+xx(m,4)+\text{usw.}
\end{aligned}
\]

die wir mit $F(x,m)$ bezeichnen.\quad Wir beschränken diese Untersuchung auf den Fall, dass $m$ eine positive ganze Zahl ist, sodass auch diese Reihe stets
\SourceLeaf{31}
mit ihrem Glied an der Stelle $m+1$ abbricht, wobei $=x^{\frac12m}(m,m)$ gilt.\quad Da

\[
\begin{aligned}
(m,m)=1,\quad(m,m-1)=(m,1),\quad(m,m-2)=(m,2),\;\text{usw.}
\end{aligned}
\]

ist, lässt sich die Reihe auch so darstellen:

\[
\begin{aligned}
F(x,m)&=x^{\frac12m}+x^{\frac12(m-1)}(m,1)\\&\qquad+x^{\frac12(m-2)}(m,2)+x^{\frac12(m-3)}(m,3)+\text{usw.}
\end{aligned}
\]

Daraus ergibt sich

\[
\begin{aligned}
(1+x^{\frac12m+\frac12})F(x,m)&=1+x^{\frac12}(m,1)+x(m,2)\\&\qquad+x^{\frac32}(m,3)+\text{usw.}\\
&+x^{\frac12}\pdot x^m+x\pdot x^{m-1}(m,1)\\&\qquad+x^{\frac32}\pdot x^{m-2}(m,2)+\text{usw.}
\end{aligned}
\]

Da nun (Art. 5, II)

\[
\begin{aligned}
(m,1)+x^m&=(m+1,1)\\
(m,2)+x^{m-1}(m,1)&=(m+1,2)\\
(m,3)+x^{m-2}(m,2)&=(m+1,3),\;\text{usw.}
\end{aligned}
\]

gilt, erhalten wir

\[
\begin{aligned}
(1+x^{\frac12m+\frac12})F(x,m)=F(x,m+1)\ .\; .\; .\; .\; .\; .\; .\ [3]
\end{aligned}
\]

Es ist aber $F(x,0)=1$; daher gilt

\[
\begin{aligned}
F(x,1)&=1+x^{\frac12}\\
F(x,2)&=(1+x^{\frac12})(1+x)\\
F(x,3)&=(1+x^{\frac12})(1+x)(1+x^{\frac32}),\;\text{usw.}
\end{aligned}
\]

oder allgemein

\[
\begin{aligned}
F(x,m)&=(1+x^{\frac12})(1+x)(1+x^{\frac32})\\&\qquad\dotsfour(1+x^{\frac12m})\ .\; .\; .\; .\quad[4]
\end{aligned}
\]

\Needspace{12\baselineskip}\Article{10}

Nach diesen vorbereitenden Untersuchungen wollen wir unserem Ziel nun näherkommen.\quad Für einen Primzahlwert von $n$ sind die Quadrate $1$, $4$, $9\dotsfour(\frac12(n-1))^2$ untereinander sämtlich inkongruent modulo $n$. Ihre kleinsten Reste nach diesem Modul müssen daher mit den Zahlen $a$ übereinstimmen, und somit ist

\[
\begin{aligned}
\Sigma\cos ak\omega&=\cos k\omega+\cos4k\omega+\cos9k\omega\\&\qquad+\text{usw.}+\cos(\tfrac12(n-1))^2k\omega\\
\Sigma\sin ak\omega&=\sin k\omega+\sin4k\omega+\sin9k\omega\\&\qquad+\text{usw.}+\sin(\tfrac12(n-1))^2k\omega
\end{aligned}
\]

Da ferner dieselben Quadrate $1$, $4$, $9\dotsfour(\frac12(n-1))^2$ in umgekehrter Reihenfolge zu $(\frac12(n+1))^2$, $(\frac12(n+3))^2$, $(\frac12(n+5))^2\dotsfive(n-1)^2$ kongruent sind, gilt auch

\SourceLeaf{32}

\[
\begin{aligned}
\Sigma\cos ak\omega&=\cos(\tfrac12(n+1))^2k\omega\\&\qquad+\cos(\tfrac12(n+3))^2k\omega+\text{usw.}+\cos(n-1)^2k\omega\\
\Sigma\sin ak\omega&=\sin(\tfrac12(n+1))^2k\omega\\&\qquad+\sin(\tfrac12(n+3))^2k\omega+\text{usw.}+\sin(n-1)^2k\omega
\end{aligned}
\]

Wir setzen also

\[
\begin{aligned}
T&=1+\cos k\omega+\cos4k\omega+\cos9k\omega\\&\qquad+\text{usw.}+\cos(n-1)^2k\omega\\
U&=\phantom{1+}\sin k\omega+\sin4k\omega+\sin9k\omega\\&\qquad+\text{usw.}+\sin(n-1)^2k\omega
\end{aligned}
\]

Dann ist

\[
\begin{aligned}
1+2\Sigma\cos ak\omega&=T\\
2\Sigma\sin ak\omega&=U
\end{aligned}
\]

Daraus ist ersichtlich, dass die in Art. 1 angegebenen Summationen von der Summation der Reihen $T$ und $U$ abhängen. Wir lassen daher die ersteren beiseite, richten unsere Untersuchung auf diese Reihen und führen sie so allgemein durch, dass sie sowohl Primzahlwerte von $n$ als auch beliebige zusammengesetzte Werte umfasst.\quad Wir setzen dabei voraus, dass die Zahl $k$ zu $n$ teilerfremd ist: Der Fall, dass $k$ und $n$ einen gemeinsamen Teiler haben, lässt sich ohne Mühe auf diesen zurückführen.

\Needspace{12\baselineskip}\Article{11}

Wir bezeichnen die imaginäre Größe $\surd{-1}$ mit $i$ und setzen

\[
\begin{aligned}
\cos k\omega+i\sin k\omega=r
\end{aligned}
\]

Dann ist $r^n=1$, oder $r$ ist eine Wurzel der Gleichung $r^n-1=0$.\quad Man sieht leicht, dass sämtliche Zahlen $k$, $2k$, $3k\dotsfour(n-1)k$ nicht durch $n$ teilbar und untereinander inkongruent modulo $n$ sind. Daher sind die Potenzen von $r$

\[
\begin{aligned}
1,\;r,\;rr,\;r^3\dotsfour r^{n-1}
\end{aligned}
\]

sämtlich verschieden, während jede von ihnen auch der Gleichung $x^n-1=0$ genügt. Aus diesem Grund stellen diese Potenzen \emph{alle} Wurzeln der Gleichung $x^n-1=0$ dar.

Diese Schlüsse würden nicht gelten, wenn $k$ mit $n$ einen gemeinsamen Teiler hätte. Wäre nämlich $\nu$ ein solcher gemeinsamer Teiler, so wäre $k\pdot\dfrac n\nu$ durch $n$ teilbar und damit eine niedrigere Potenz als $r^n$, nämlich $r^{\frac n\nu}$, gleich der Einheit.\quad In diesem Fall stellen die Potenzen von $r$ also höchstens $\dfrac n\nu$ Wurzeln der Gleichung $x^n-1=0$ dar, und tatsächlich ergeben sie ebenso viele verschiedene Wurzeln, wenn $\nu$ der \emph{größte} gemeinsame Teiler der Zahlen\SourceLeaf{33}
$k$, $n$ ist.\quad In unserem Fall, in dem $k$ und $n$ als teilerfremd vorausgesetzt sind, lässt sich $r$ zweckmäßig eine \emph{eigentliche Wurzel} der Gleichung $x^n-1=0$ nennen. \mbox{Im anderen Fall} dagegen, in dem $k$ und $n$ einen (größten) gemeinsamen Teiler $\nu$ hätten, würde $r$ eine \emph{uneigentliche Wurzel} jener Gleichung heißen. Dann wäre aber dieselbe $r$ offenbar eine eigentliche Wurzel der Gleichung $x^{\frac n\nu}-1=0$.\quad Die einfachste uneigentliche Wurzel ist die Einheit, und im Fall, dass $n$ eine Primzahl ist, gibt es überhaupt keine anderen uneigentlichen Wurzeln.

\Needspace{13\baselineskip}\Article{12}

Setzen wir nun

\[
\begin{aligned}
W=1+r+r^4+r^9+\text{usw.}+\text{usw.}+r^{(n-1)^2}
\end{aligned}
\]

so ist offenbar $W=T+iU$; somit ist $T$ der reelle Teil von $W$, und $U$ geht aus dem imaginären Teil von $W$ hervor, wenn der Faktor $i$ weggelassen wird.\quad Damit führt sich die ganze Frage auf die Bestimmung der Summe $W$ zurück. Hierzu lässt sich entweder die in Art. 6 betrachtete Reihe verwenden oder diejenige, deren Summation wir in Art. 9 gezeigt haben; die erstere ist jedoch weniger geeignet, wenn $n$ gerade ist.\quad Dennoch hoffen wir, dass es den Lesern willkommen sein wird, wenn wir den Fall, dass $n$ ungerade ist, nach zwei Methoden behandeln.

Zunächst sei also $n$ eine ungerade Zahl, $r$ bezeichne eine beliebige eigentliche Wurzel der Gleichung $x^n-1=0$, und in der Funktion $f(x,m)$ werde $x=r$ und $m=n-1$ gesetzt.\quad Daraus ergibt sich offenbar

\[
\begin{aligned}
\frac{1-x^m}{1-x}&=\frac{1-r^{-1}}{1-r}=-r^{-1}\\
\frac{1-x^{m-1}}{1-xx}&=\frac{1-r^{-2}}{1-rr}=-r^{-2}\\
\frac{1-x^{m-2}}{1-x^3}&=\frac{1-r^{-3}}{1-r^3}=-r^{-3},\;\text{usw.}
\end{aligned}
\]

bis hin zu

\[
\begin{aligned}
\frac{1-x}{1-x^m}=\frac{1-r^{-m}}{1-r^m}=-r^{-m}
\end{aligned}
\]

(Es ist nicht überflüssig, darauf hinzuweisen, dass diese Gleichungen nur insoweit gelten, als $r$ als eigentliche Wurzel vorausgesetzt ist: Wäre $r$ eine uneigentliche Wurzel, so würden bei einigen dieser Brüche Zähler und Nenner zugleich verschwinden, und die Brüche würden somit unbestimmt).

Daraus leiten wir die folgende Gleichung ab:

\SourceLeaf{34}

\[
\begin{aligned}
f(r,n-1)&=1+r^{-1}+r^{-3}+r^{-6}+\text{usw.}+r^{-\frac12(n-1)n}\\
&=(1-r)(1-r^3)(1-r^5)\dotsfive(1-r^{n-2})
\end{aligned}
\]

\Needspace{14\baselineskip}Dieselbe Gleichung gilt weiterhin, wenn wir $r$ durch $r^\lambda$ ersetzen, wobei $\lambda$ eine beliebige zu $n$ teilerfremde ganze Zahl bezeichnet: Dann ist auch $r^\lambda$ eine eigentliche Wurzel der Gleichung $x^n-1=0$.\quad Ersetzen wir also $r$ durch $r^{n-2}$ oder, was dasselbe ist, durch $r^{-2}$, so erhalten wir

\[
\begin{aligned}
&1+r^2+r^6+r^{12}+\text{usw.}+r^{(n-1)n}\\&\qquad=(1-r^{-2})(1-r^{-6})(1-r^{-10})\ldots(1-r^{-2(n-2)})
\end{aligned}
\]

Multiplizieren wir beide Seiten dieser Gleichung mit

\[
\begin{aligned}
r\pdot r^3\pdot r^5\dotsfour r^{(n-2)}=r^{\frac14(n-1)^2}
\end{aligned}
\]

\Needspace{13\baselineskip}so ergibt sich wegen

\[
\begin{aligned}
r^{2+\frac14(n-1)^2}&=r^{\frac14(n-3)^2},\\r^{(n-1)n+\frac14\,n-1)^2}=r^{\frac14(n+1)^2}\\
r^{6+\frac14(n-1)^2}&=r^{\frac14(n-5)^2},\\r^{(n-2)(n-1)+\frac14(n-1)^2}=r^{\frac14(n+3)^2}\\
r^{12+\frac14(n-1)^2}&=r^{\frac14(n-7)^2},\\r^{(n-3)(n-2)+\frac14(n-1)^2}=r^{\frac14(n+5)^2},\;\text{usw.}
\end{aligned}
\]

die folgende Gleichung:

\[
\begin{aligned}
&r^{\frac14(n-1)^2}+r^{\frac14(n-3)^2}+r^{\frac14(n-5)^2}+\text{usw.}+r+1\\
&+r^{\frac14(n+1)^2}+r^{\frac14(n+3)^2}+r^{\frac14(n+5)^2}\\&\qquad+\text{usw.}+r^{\frac14(2n-2)^2}\\
&\qquad=(r-r^{-1})(r^3-r^{-3})(r^5-r^{-5})\dotsfour(r^{n-2}-r^{-n+2})
\end{aligned}
\]

\Needspace{7\baselineskip}oder, wenn wir die Glieder der linken Seite anders anordnen,

\[
\begin{aligned}
&1+r+r^4+\text{usw.}+r^{(n-1)^2}\\&\qquad=(r-r^{-1})(r^3-r^{-3})\ldots(r^{n-2}-r^{-n+2})\quad\dotstwo\quad[5]
\end{aligned}
\]

\Needspace{16\baselineskip}
\Article{13}

Die Faktoren auf der rechten Seite der Gleichung $[5]$ lassen sich auch folgendermaßen schreiben:

\[
\begin{aligned}
r-r^{-1}&=-(r^{n-1}-r^{-n+1})\\
r^3-r^{-3}&=-(r^{n-3}-r^{-n+3})\\
r^5-r^{-5}&=-(r^{n-5}-r^{-n+5}),\;\text{usw.}
\end{aligned}
\]

bis hin zu

\[
\begin{aligned}
r^{n-2}-r^{-n+2}=-(r^2-r^{-2})
\end{aligned}
\]

Damit nimmt die Gleichung diese Form an:

\SourceLeaf{35}

\[
\begin{aligned}
W&=(-1)^{\frac12(n-1)}(r^2-r^{-2})(r^4-r^{-4})(r^6-r^{-6})\\&\qquad\dotsfour(r^{n-1}-r^{-n+1})
\end{aligned}
\]

Multiplizieren wir diese Gleichung mit $[5]$ in ihrer ursprünglichen Form, so ergibt sich

\[
\begin{aligned}
W^2&=(-1)^{\frac12(n-1)}(r-r^{-1})(r^2-r^{-2})(r^3-r^{-3})\\&\qquad\dotsfour(r^{n-1}-r^{-n+1})
\end{aligned}
\]

wobei $(-1)^{\frac12(n-1)}$ entweder $=+1$ oder $=-1$ ist, je nachdem, ob $n$ die Form $4\mu+1$ oder die Form $4\mu+3$ hat.\quad Daraus folgt

\[
\begin{aligned}
W^2&=\pm r^{\frac12n(n-1)}(1-r^{-2})(1-r^{-4})(1-r^{-6})\\&\qquad\dotsfour(1-r^{-2(n-1)})
\end{aligned}
\]

Nun sieht man ohne Mühe, dass $r^{-2}$, $r^{-4}$, $r^{-6}\dotsfour r^{-2n+2}$ sämtliche Wurzeln der Gleichung $x^n-1=0$ mit Ausnahme der Wurzel $x=1$ darstellen. Daher muss die folgende Gleichung identisch für eine Unbestimmte gelten:

\[
\begin{aligned}
&(x-r^{-2})(x-r^{-4})(x-r^{-6})\dotsfour(x-r^{-2n+2})\\&\qquad=x^{n-1}+x^{n-2}+x^{n-3}+\text{usw.}+x+1
\end{aligned}
\]

Setzen wir also $x=1$, so erhalten wir

\[
\begin{aligned}
(1-r^{-2})(1-r^{-4})(1-r^{-6})\dotsfour(1-r^{-2n+2})=n
\end{aligned}
\]

und da offenbar $r^{\frac12n(n-1)}=1$ ist, geht unsere Gleichung in die folgende über:

\[
\begin{aligned}
W^2=\pm n\  .\  .\  .\  .\  .\  .\  .\  .\  .\  .\ [6]
\end{aligned}
\]

In dem Fall, dass $n$ die Form $4\mu+1$ hat, ist somit

\[
\begin{aligned}
W=\pm\surd n,\quad\text{und somit}\quad T=\pm\surd n,\quad U=0
\end{aligned}
\]

Im anderen Fall dagegen, in dem $n$ die Form $4\mu+3$ hat, ist

\[
\begin{aligned}
W=\pm i\surd n,\quad\text{und somit}\quad T=0,\quad U=\pm\surd n
\end{aligned}
\]

\Needspace{13\baselineskip}
\Article{14}

Die Methode des vorigen Artikels liefert nur den absoluten Wert der Summen $T$, $U$ und lässt offen, ob für $T$ im ersten Fall und für $U$ im zweiten Fall $=+\surd n$ oder $=-\surd n$ zu setzen ist.\quad Dies lässt sich aber, wenigstens für den Fall $k=1$, anhand der Gleichung $[5]$ folgendermaßen entscheiden.\quad Da für $k=1$

\SourceLeaf{36}

\[
\begin{aligned}
r-r^{-1}&=2i\sin\omega\\
r^3-r^{-3}&=2i\sin3\omega\\
r^5-r^{-5}&=2i\sin5\omega\;\text{usw.}
\end{aligned}
\]

ist, geht jene Gleichung über in

\[
\begin{aligned}
W=(2i)^{\frac12(n-1)}\sin\omega\sin3\omega\sin5\omega\ldots\sin(n-2)\omega
\end{aligned}
\]

In dem Fall, dass $n$ die Form $4\mu+1$ hat, finden sich nun in der Folge der ungeraden Zahlen

\[
\begin{aligned}
1,\;3,\;5,\;7\dotsfour\tfrac12(n-3),\quad\tfrac12(n+1)\dotsfour(n-2)
\end{aligned}
\]

$\frac14(n-1)$ Zahlen, die kleiner als $\frac12n$ sind und denen offenbar positive Sinuswerte entsprechen. Die übrigen $\frac14(n-1)$ dagegen sind größer als $\frac12n$, und ihnen entsprechen negative Sinuswerte. Das Produkt sämtlicher Sinuswerte ist daher gleich einer positiven Größe, multipliziert mit $(-1)^{\frac14(n-1)}$. Somit ist $W$ gleich einer positiven reellen Größe, multipliziert mit $i^{n-1}$ oder mit $1$, da $i^4=1$ ist und $n-1$ durch $4$ teilbar ist: Die Größe $W$ ist also reell und positiv. Daher gilt notwendig

\[
\begin{aligned}
W=+\surd n,\quad T=+\surd n
\end{aligned}
\]

Im anderen Fall, in dem $n$ die Form $4\mu+3$ hat, sind in der Folge der ungeraden Zahlen

\[
\begin{aligned}
1,\;3,\;5,\;7\dotsfour\tfrac12(n-1),\quad\tfrac12(n+3)\dotsfour(n-2)
\end{aligned}
\]

\Needspace{12\baselineskip}
die ersten $\frac14(n+1)$ kleiner als $\frac12n$, die übrigen $\frac14(n-3)$ dagegen größer.\quad Unter den Sinuswerten der Bögen $\omega$, $3\omega$, $5\omega\dotsfour(n-2)\omega$ sind somit $\frac14(n-3)$ negativ, und daher ist $W$ das Produkt aus $i^{\frac12(n-1)}$, einer positiven reellen Größe und $(-1)^{\frac14(n-3)}$. Der dritte Faktor ist $=i^{\frac12(n-3)}$ und ergibt mit dem ersten multipliziert $i^{n-2}=i$, da $i^{n-3}=1$ ist.\quad Somit gilt notwendig

\[
\begin{aligned}
W=+i\surd n,\quad\text{und}\quad U=+\surd n
\end{aligned}
\]

\Needspace{15\baselineskip}
\Article{15}

Wir werden nun zeigen, wie sich dieselben Ergebnisse aus der in Art. $9$ betrachteten Reihe ableiten lassen.\quad Ersetzen wir in der Gleichung $[4]$ den Ausdruck $x^{\frac12}$ durch $-y^{-1}$, so erhalten wir

\SourceLeaf{37}

\[
\begin{aligned}
&1-y^{-1}\frac{1-y^{-2m}}{1-y^{-2}}+y^{-2}\frac{(1-y^{-2m})(1-y^{-2m+2})}{(1-y^{-2})(1-y^{-4})}\\&\qquad-y^{-3}\frac{(1-y^{-2m})(1-y^{-2m+2})(1-y^{-2m+4})}{(1-y^{-2})(1-y^{-4})(1-y^{-6})}+\text{usw.}
\end{aligned}
\]

bis zum Glied an der Stelle $m+1$

\[
\begin{aligned}
&=(1-y^{-1})(1+y^{-2})(1-y^{-3})(1+y^{-4})\\&\qquad\ldots(1\pm y^{-m})\  .\  .\  .\  .\ [7]
\end{aligned}
\]

Wählen wir hier für $y$ eine eigentliche Wurzel der Gleichung $y^n-1=0$, etwa $r$, und setzen zugleich $m=n-1$, so ist

\[
\begin{aligned}
\frac{1-y^{-2m}}{1-y^{-2}}&=\frac{1-r^2}{1-r^{-2}}=-r^2\\
\frac{1-y^{-2m+2}}{1-y^{-4}}&=\frac{1-r^4}{1-r^{-4}}=-r^4\\
\frac{1-y^{-2m+4}}{1-y^{-6}}&=\frac{1-r^6}{1-r^{-6}}=-r^6
\end{aligned}
\]

bis hin zu

\[
\begin{aligned}
\frac{1-y^{-2}}{1-y^{-2m}}=\frac{1-r^{2n-2}}{1-r^{-2n+2}}=-r^{2n-2}
\end{aligned}
\]

Dabei ist zu beachten, dass keiner der Nenner $1-r^{-2}$, $1-r^{-4}$ usw. $=0$ wird.\quad Daher nimmt die Gleichung $[7]$ diese Form an:

\[
\begin{aligned}
&1+r+r^4+r^9+\text{usw.}+r^{(n-1)^2}\\&\qquad=(1-r^{-1})(1+r^{-2})(1-r^{-3})\dotsfour(1+r^{-n+1})
\end{aligned}
\]

\Needspace{10\baselineskip}
Multiplizieren wir auf der rechten Seite dieser Gleichung das erste Glied mit dem letzten, das zweite mit dem vorletzten usw., so erhalten wir

\[
\begin{aligned}
(1-r^{-1})(1+r^{-n+1})&=r-r^{-1}\\
(1+r^{-2})(1-r^{-n+2})&=r^{n-2}-r^{-n+2}\\
(1-r^{-3})(1+r^{-n+3})&=r^3-r^{-3}\\
(1+r^{-4})(1-r^{-n+4})&=r^{n-4}-r^{-n+4}\;\text{usw.}
\end{aligned}
\]

Man sieht leicht, dass diese Teilprodukte das folgende Produkt ergeben:

\[
\begin{aligned}
&(r-r^{-1})(r^3-r^{-3})(r^5-r^{-5})\\&\qquad\dotsfour(r^{n-4}-r^{-n+4})(r^{n-2}-r^{-n+2})
\end{aligned}
\]

Dieses ist somit

\[
\begin{aligned}
=1+r+r^4+r^9+\text{usw.}+r^{(n-1)^2}=W
\end{aligned}
\]

Diese Gleichung ist identisch mit der Gleichung $[5]$, die in Art. $12$ aus der ersten Reihe abgeleitet wurde; die übrigen Schlussfolgerungen ergeben sich dann auf dieselbe Weise wie in den Art. $13$ und $14$.

\SourceLeaf{38}

\Needspace{16\baselineskip}
\Article{16}

Wir gehen zum anderen Fall über, in dem $n$ eine gerade Zahl ist.\quad Zunächst habe $n$ die Form $4\mu+2$, sei also das Doppelte einer ungeraden Zahl. Offenbar liefern die Zahlen $\frac14nn$, $(\frac12n+1)^2-1$, $(\frac12n+2)^2-4$ usw., oder allgemein $(\frac12n+\lambda)^2-\lambda\lambda$, bei Division durch $\frac12n$ ungerade Quotienten und sind daher modulo $n$ zu $\frac12n$ kongruent.\quad Daraus folgt, dass für eine eigentliche Wurzel $r$ der Gleichung $x^n-1=0$, für die also $r^{\frac12n}=-1$ ist, gilt:

\[
\begin{aligned}
r^{(\frac12n)^2}&=-1\\
r^{(\frac12n+1)^2}&=-r\\
r^{(\frac12n+2)^2}&=-r^4\\
r^{(\frac12n+2)^2}&=-r^9\;\text{usw.}
\end{aligned}
\]

Somit hebt in der Reihe

\[
\begin{aligned}
1+r+r^4+r^9+\text{usw.}+r^{(n-1)^2}
\end{aligned}
\]

das Glied $r^{(\frac12n)^2}$ das erste auf, das nächste das zweite usw., sodass sich ergibt:

\[
\begin{aligned}
W=0,\quad T=0,\quad U=0
\end{aligned}
\]

\Needspace{9\baselineskip}
\Article{17}

Es bleibt der Fall, in dem $n$ die Form $4\mu$ hat, also durch vier teilbar ist.\quad Hier ist allgemein $(\frac12n+\lambda)^2-\lambda\lambda$ durch $n$ teilbar, und somit gilt

\[
\begin{aligned}
r^{(\frac12n+\lambda)^2}=r^{\lambda\lambda}
\end{aligned}
\]

In der Reihe

\[
\begin{aligned}
1+r+r^4+r^9+\text{usw.}+r^{(n-1)^2}
\end{aligned}
\]

ist daher das Glied $r^{(\frac12n)^2}$ dem ersten gleich, das nächste dem zweiten usw., sodass sich ergibt:

\[
\begin{aligned}
W=2(1+r+r^4+r^9+\text{usw.}+r^{(\frac12n-1)^2})
\end{aligned}
\]

Nehmen wir nun an, dass in der Gleichung $[7]$ aus Art. 15 $m=\frac12n-1$ gesetzt und für $y$ eine eigentliche Wurzel der Gleichung $y^n-1=0$, etwa $r$, gewählt wird.\quad Dann erhält die Gleichung, ebenso wie in Art. 15, die folgende Form:

\[
\begin{aligned}
&1+r+r^4+\text{usw.}+r^{(\frac12n-1)^2}\\&\qquad=(1-r^{-1})(1+r^{-2})(1-r^{-3})\dotsfour(1-r^{-\frac12n+1})
\end{aligned}
\]

\SourceLeaf{39}

oder

\[
\begin{aligned}
W&=2(1-r^{-1})(1+r^{-2})(1-r^{-3})(1+r^{-4})\\&\qquad\ldots(1-r^{-\frac12n+1})\quad\dotstwo\quad[8]
\end{aligned}
\]

\Needspace{10\baselineskip}
Da ferner $r^{\frac12n}=-1$ und folglich

\[
\begin{aligned}
1+r^{-2}&=-r^{\frac12n-2}(1-r^{-\frac12n+2})\\
1+r^{-4}&=-r^{\frac12n-4}(1-r^{-\frac12n+4})\\
1+r^{-6}&=-r^{\frac12n-6}(1-r^{-\frac12n+6})\;\text{usw.}
\end{aligned}
\]

ist und das Produkt der Faktoren $-r^{\frac12n-2}$, $-r^{\frac12n-4}$, $-r^{\frac12n-6}$ usw. bis zu $-r^2$ gleich $=(-1)^{\frac14n-1}\,r^{\frac1{16}nn-\frac14n}$ ist, lässt sich die vorige Gleichung auch folgendermaßen schreiben:

\[
\begin{aligned}
W&=2(-1)^{\frac14n-1}\,r^{\frac1{16}nn-\frac14n}(1-r^{-1})(1-r^{-2})\\&\qquad(1-r^{-3})(1-r^{-4})\dotsfour(1-r^{-\frac12n+1})
\end{aligned}
\]

\Needspace{10\baselineskip}
Da

\[
\begin{aligned}
1-r^{-1}&=-r^{-1}(1-r^{-n+1})\\
1-r^{-2}&=-r^{-2}(1-r^{-n+2})\\
1-r^{-3}&=-r^{-3}(1-r^{-n+3})\;\text{usw.}
\end{aligned}
\]

ist, erhalten wir

\[
\begin{aligned}
&(1-r^{-1})(1-r^{-2})(1-r^{-3})\ldots(1-r^{-\frac12n+1})\\
&\quad=(-1)^{\frac12n-1}\,r^{-\frac18nn+\frac14n}(1-r^{-\frac12n-1})\\&\qquad(1-r^{-\frac12n-2})(1-r^{-\frac12n-3})\ldots(1-r^{-n+1})
\end{aligned}
\]

und damit

\[
\begin{aligned}
W&=2(-1)^{\frac34n-2}\,r^{-\frac1{16}nn}(1-r^{-\frac12n-1})\\&\qquad(1-r^{-\frac12n-2})(1-r^{-\frac12n-3})\dotsfour(1-r^{-n+1})
\end{aligned}
\]

Multiplizieren wir diesen Wert von $W$ mit dem zuvor gefundenen und fügen auf beiden Seiten den Faktor $1-r^{-\frac12n}$ hinzu, so ergibt sich

\[
\begin{aligned}
(1-r^{-\frac12n})W^2&=4(-1)^{n-3}r^{-\frac14n}(1-r^{-1}\mathord{.})\\&\qquad(1-r^{-2})(1-r^{-3})\dotsfour(1-r^{-n+1})
\end{aligned}
\]

Es ist aber

\[
\begin{aligned}
1-r^{-\frac12n}&=2\\
(-1)^{n-3}&=-1\\
r^{-\frac14n}&=-r^{\frac14n}
\end{aligned}
\]

\[
\begin{aligned}
(1-r^{-1})(1-r^{-2})(1-r^{-3})\dotsfour(1-r^{-n+1})=n
\end{aligned}
\]

\Needspace{10\baselineskip}
Daraus folgt schließlich

\SourceLeaf{40}

\[
\begin{aligned}
W^2=2r^{\frac14n}n\  .\  .\  .\  .\  .\  .\  .\  .\  .\ [9]
\end{aligned}
\]

\Needspace{14\baselineskip}
Nun sieht man leicht, dass $r^{\frac14n}$ entweder $=+i$ oder $=-i$ ist, je nachdem, ob $k$ die Form $4\mu+1$ oder die Form $4\mu+3$ hat.\quad Da ferner

\[
\begin{aligned}
2i=(1+i)^2,\quad -2i=(1-i)^2
\end{aligned}
\]

ist, ergibt sich in dem Fall, dass $k$ die Form $4\mu+1$ hat,

\[
\begin{aligned}
W=\pm(1+i)\surd n,\quad\text{und somit}\quad T=U=\pm\surd n
\end{aligned}
\]

im anderen Fall dagegen, in dem $k$ die Form $4\mu+3$ hat,

\[
\begin{aligned}
W=\pm(1-i)\surd n,\quad\text{und somit}\quad T=-U=\pm\surd n
\end{aligned}
\]

\Needspace{13\baselineskip}
\Article{18}

Die Methode des vorigen Artikels lieferte die absoluten Werte der Funktionen $T$, $U$ und gab die Bedingungen an, unter denen ihnen gleiche oder entgegengesetzte Vorzeichen zu geben sind; die Vorzeichen selbst sind damit aber noch nicht bestimmt.\quad Für den Fall $k=1$ werden wir dies folgendermaßen ergänzen.

Setzen wir $\rho=\cos\frac12\omega+i\sin\frac12\omega$, sodass $r=\rho\rho$ ist. Wegen $\rho^n=-1$ lässt sich die Gleichung $[8]$ offenbar folgendermaßen schreiben:

\[
\begin{aligned}
W&=2(1+\rho^{n-2})(1+\rho^{-4})(1+\rho^{n-6})(1+\rho^{-8})\\&\qquad\ldots(1+\rho^{-n+4})(1+\rho^2)
\end{aligned}
\]

oder, wenn wir die Faktoren anders anordnen,

\[
\begin{aligned}
W&=2(1+\rho^2)(1+\rho^{-4})(1+\rho^6)(1+\rho^{-8})\\&\qquad\ldots(1+\rho^{-n+4})(1+\rho^{n-2})
\end{aligned}
\]

Nun ist

\[
\begin{aligned}
1+\rho^2&=2\rho\cos\frac12\omega\\
1+\rho^{-4}&=2\rho^{-2}\cos\omega\\
1+\rho^{-6}&=2\rho^3\cos\frac32\omega\\
1+\rho^{-8}&=2\rho^{-4}\cos2\omega,\;\text{usw.}
\end{aligned}
\]

bis hin zu

\[
\begin{aligned}
1+\rho^{-n+4}&=2\rho^{-\frac12n+2}\mathord{,}\cos(\frac14n-1)\omega\\
1+\rho^{n-2}&=2\rho^{\frac12n-1}\cos(\frac14n-\frac12)\omega
\end{aligned}
\]

Somit ergibt sich

\SourceLeaf{41}

\[
\begin{aligned}
W&=2^{\frac12n}\rho^{\frac14n}\cos\frac12\omega\cos\omega\,\frac32\omega\\&\qquad\dotsfour\cos(\frac14n-\frac12)\omega
\end{aligned}
\]

\Needspace{8\baselineskip}
Die in dieses Produkt eingehenden Kosinuswerte sind offenbar sämtlich positiv, der Faktor $\rho^{\frac14n}$ dagegen ist $=\cos45^{0}+i\sin45^{0}=(1+i)\surd\frac12$.\quad Daraus schließen wir, dass $W$ das Produkt aus $1+i$ und einer positiven reellen Größe ist. Daher gilt notwendig

\[
\begin{aligned}
W=(1+i)\surd n,\quad T=+\surd n,\quad U=+\surd n
\end{aligned}
\]

\Needspace{20\baselineskip}
\Article{19}

Es wird sich lohnen, sämtliche bisher entwickelten Summationen hier in einer Übersicht zusammenzustellen.\quad Allgemein gilt nämlich

\[
\begin{array}{c|c|c}
T=&U=&\text{für }n\text{ der Form}\\\hline
\pm\surd n&\pm\surd n&4\mu\\
\pm\surd n&0&4\mu+1\\
0&0&4\mu+2\\
0&\pm\surd n&4\mu+3
\end{array}
\]

und wenn wir $k$ $=1$ setzen, muss der Wurzelausdruck das positive Vorzeichen erhalten.\quad Damit ist nun mit voller Strenge bewiesen, was wir in Art. 3 für Primzahlwerte von $n$ durch Induktion bemerkt hatten. Es bleibt nur noch zu zeigen, wie sich die Vorzeichen in allen Fällen für beliebige Werte von $k$ bestimmen lassen.\quad Bevor wir diese Aufgabe jedoch in ihrer ganzen Allgemeinheit angehen können, müssen wir zunächst die Fälle näher betrachten, in denen $n$ eine Primzahl oder eine Primzahlpotenz ist.

\Needspace{14\baselineskip}
\Article{20}

Zunächst sei $n$ eine ungerade Primzahl. Nach den Ausführungen in Art. 10 ist offenbar $W=1+2\Sigma r^a=1+2\Sigma R^{ak}$, wenn $R=\cos\omega+i\sin\omega$ gesetzt wird und $a$, ebenso wie dort, unbestimmt sämtliche quadratischen Reste von $n$ zwischen $1$ und $n-1$ bezeichnet.\quad Bezeichnen wir ebenso durch $b$ unbestimmt sämtliche quadratischen Nichtreste zwischen denselben Grenzen, so sieht man ohne Mühe, dass sämtliche Zahlen $ak$ modulo $n$ entweder zu sämtlichen $a$ oder zu sämtlichen $b$ kongruent sind (ohne Rücksicht auf ihre Reihenfolge), je nachdem, ob $k$ ein Rest oder ein Nichtrest ist.\quad Im ersten Fall ist daher

\SourceLeaf{42}

\[
\begin{aligned}
W=1+2\Sigma R^a=1+R+R^4+R^9+\text{usw.}+R^{(n-1)^2}
\end{aligned}
\]

und somit $W=+\surd n$, wenn $n$ die Form $4\mu+1$ hat, sowie $W=+i\surd n$, wenn $n$ die Form $4\mu+3$ hat.

Im anderen Fall dagegen, in dem $k$ ein Nichtrest von $n$ ist, gilt

\[
\begin{aligned}
W=1+2\Sigma R^b
\end{aligned}
\]

\Needspace{12\baselineskip}
Da nun sämtliche $a$, $b$ offenbar die gesamte Menge der Zahlen $1$, $2$, $3$ $\ldots$ ausfüllen und folglich

\[
\begin{aligned}
\Sigma R^a+\Sigma R^b=R+R^2+R^3+\text{usw.}+R^{n-1}=-1
\end{aligned}
\]

ist, ergibt sich

\[
\begin{aligned}
W=-1-2\Sigma R^a=-(1+R+R^4+R^9+\text{usw.}+R^{(n-1)^2})
\end{aligned}
\]

und somit $W=-\surd n$, wenn $n$ die Form $4\mu+1$ hat, sowie $W=-i\surd n$, wenn $n$ die Form $4\mu+3$ hat.

\Needspace{20\baselineskip}
Daraus folgt also:

\emph{Erstens}, wenn $n$ die Form $4\mu+1$ hat und $k$ ein quadratischer Rest von $n$ ist,

\[
\begin{aligned}
T=+\surd n,\quad U=0
\end{aligned}
\]

\emph{zweitens}, wenn $n$ die Form $4\mu+1$ hat und $k$ ein Nichtrest von $n$ ist,

\[
\begin{aligned}
T=-\surd n,\quad U=0
\end{aligned}
\]

\emph{drittens}, wenn $n$ die Form $4\mu+3$ hat und $k$ ein Rest von $n$ ist,

\[
\begin{aligned}
T=0,\quad U=+\surd n
\end{aligned}
\]

\emph{viertens}, wenn $n$ die Form $4\mu+3$ hat und $k$ ein Nichtrest von $n$ ist,

\[
\begin{aligned}
T=0,\quad U=-\surd n
\end{aligned}
\]

\Needspace{17\baselineskip}
\Article{21}

Zweitens sei $n$ das Quadrat oder eine höhere Potenz einer ungeraden Primzahl $p$, und es werde $n=p^{2\varkappa}q$ gesetzt, wobei $q$ entweder $=1$ oder $=p$ ist.\quad Zunächst ist hier zu beachten, dass für eine beliebige ganze Zahl $\lambda$, die nicht durch $p^\varkappa$ teilbar ist, gilt:

\SourceLeaf{43}

\[
\begin{aligned}
&r^{\lambda\lambda}+r^{(\lambda+p^\varkappa q)^2}+r^{(\lambda+2p^\varkappa q)^2}+r^{(\lambda+3p^\varkappa q)^2}\\&\qquad+\text{usw.}+r^{(\lambda+n-p^\varkappa q)^{3}}\\
&\quad=r^{\lambda\lambda}\{1+r^{2\lambda p^\varkappa q}+r^{4\lambda p^\varkappa q}\\&\qquad+r^{6\lambda p^\varkappa q}+\text{usw.}+r^{2\lambda(n-p^\varkappa q)}\}\\&\quad=\frac{r^{\lambda\lambda}(1-r^{2\lambda n})}{1-r^{2\lambda p^\varkappa q}}=0
\end{aligned}
\]

Man erkennt dann leicht die Gleichung

\[
\begin{aligned}
W=1+r^{p^{2\varkappa}}+r^{4p^{2\varkappa}}+r^{9p^{2\varkappa}}+\text{usw.}+r^{(n-p^\varkappa)^2}
\end{aligned}
\]

Denn die übrigen Glieder der Reihe

\[
\begin{aligned}
1+r+r^4+r^9+\text{usw.}+r^{(n-1)^2}
\end{aligned}
\]

lassen sich in $(p^\varkappa-1)q$ Teilreihen mit jeweils $p^\varkappa$ Gliedern aufteilen, deren Summen durch die soeben angegebene Umformung verschwinden.

Daraus folgt im Fall $q=1$, also wenn $n$ eine Primzahlpotenz mit geradem Exponenten ist:

\[
\begin{aligned}
W=p^\varkappa=+\surd n,\;\text{und somit}\;T=+\surd n,\quad U=0
\end{aligned}
\]

Im anderen Fall dagegen, in dem $q=p$, also $n$ eine Primzahlpotenz mit ungeradem Exponenten ist, setzen wir $r^{p^{2\varkappa}}=\rho$. Dann ist $\rho$ eine eigentliche Wurzel der Gleichung $x^p-1=0$, und zwar $\rho=\cos\frac{k}{p}360^{0}+i\sin\frac{k}{p}360^{0}$, und es ergibt sich

\[
\begin{aligned}
W&=1+\rho+\rho^4+\rho^9+\text{usw.}+\rho^{(p^{\varkappa+1}-1)^2}\\&=p^\varkappa(1+\rho+\rho^4+\rho^9+\text{usw.}+\rho^{(p-1)^2})
\end{aligned}
\]

Die Summe der Reihe $1+\rho+\rho^4+\rho^9+\text{usw.}+\rho^{(p-1)^2}$ ist aber durch den vorigen Artikel bestimmt. Daraus folgt unmittelbar

\[
\begin{aligned}
W&=\pm\surd n=T,\quad\text{falls }p\text{ die Form }4\mu+1\text{ hat}\\
W&=\pm i\surd n=iU,\quad\text{falls }p\text{ die Form }4\mu+3\text{ hat}
\end{aligned}
\]

mit dem positiven oder negativen Vorzeichen, je nachdem, ob $k$ ein Rest oder ein Nichtrest von $p$ ist.

\Needspace{12\baselineskip}
\Article{22}

Aus den Ausführungen in den Art. 20 und 21 lässt sich auch leicht der folgende Satz ableiten, der uns weiter unten von erheblichem Nutzen sein wird.\quad Setzen wir

\[
\begin{aligned}
W^{\prime}=1+r^h+r^{4h}+r^{9h}+\text{usw.}+r^{h(n-1)^2}
\end{aligned}
\]

\SourceLeaf{44}

wobei $h$ eine beliebige, nicht durch $p$ teilbare ganze Zahl bezeichnet, so gilt in dem Fall $n=p$ oder wenn $n$ eine Potenz von $p$ mit ungeradem Exponenten ist:

\[
\begin{aligned}
W^{\prime}&=W,\;\text{falls }h\text{ ein quadratischer Rest von }p\text{ ist}\\
W^{\prime}&=-W,\;\text{falls }h\text{ ein quadratischer Nichtrest von }p\text{ ist}
\end{aligned}
\]

Denn offenbar geht $W^{\prime}$ aus $W$ hervor, wenn für $k$ der Ausdruck $kh$ eingesetzt wird. Im ersten Fall sind aber $k$ und $kh$ hinsichtlich ihrer Eigenschaft als Reste oder Nichtreste von $p$ gleichartig, im zweiten Fall verschiedenartig.

In dem Fall dagegen, dass $n$ eine Potenz von $p$ mit geradem Exponenten ist, gilt offenbar $W^{\prime}=+\surd n$ und somit stets $W^{\prime}=W$.

\Needspace{13\baselineskip}
\Article{23}

In den Art. 20, 21 und 22 haben wir ungerade Primzahlen und deren Potenzen betrachtet. Es bleibt daher der Fall, in dem $n$ eine Zweierpotenz ist.

Für $n=2$ ist offenbar $W=1+r=0$.

Für $n=4$ ergibt sich $W=1+r+r^4+r^9=2+2r$. Somit ist $W=2+2i$, wenn $k$ die Form $4\mu+1$ hat, und $W=2-2i$, wenn $k$ die Form $4\mu+3$ hat.

Für $n=8$ haben wir $W=1+r+r^4+r^9+r^{16}+r^{25}+r^{36}+r^{49}=2+4r+2r^4$ $=4r$.\quad Daher ist

\[
\begin{aligned}
W&=(1+i)\surd8,\quad\text{wenn }k\text{ die Form }8\mu+1\text{ hat}\\
W&=(-1+i)\surd8,\quad\text{wenn }k\text{ die Form }8\mu+3\text{ hat}\\
W&=(-1-i)\surd8,\quad\text{wenn }k\text{ die Form }8\mu+5\text{ hat}\\
W&=(1-i)\surd8,\quad\text{wenn }k\text{ die Form }8\mu+7\text{ hat}
\end{aligned}
\]

Ist $n$ eine höhere Zweierpotenz, so setzen wir $n=2^{2\varkappa}q$, wobei $q$ entweder $=1$ oder $=2$ und $\varkappa$ größer als $1$ ist.\quad Zunächst ist hier zu beachten, dass für eine beliebige ganze Zahl $\lambda$, die nicht durch $2^{\varkappa-1}$ teilbar ist, gilt:

\[
\begin{aligned}
&r^{\lambda\lambda}+r^{(\lambda+2^\varkappa q)^2}+r^{(\lambda+2\pdot2^\varkappa q)^2}+r^{(\lambda+3\pdot2^\varkappa q)^2}\\&\qquad+\text{usw.}+r^{(\lambda+n-2^\varkappa q)^2}\\
&\quad=r^{\lambda\lambda}\{1+r^{2^{\varkappa+1}\lambda q}+r^{2\pdot2^{\varkappa+1}\lambda q}\\&\qquad+r^{3\pdot2^{\varkappa+1}\lambda q}+\text{usw.}+r^{(2n-2^{\varkappa+1}q)\lambda}\}\\&\quad=\frac{r^{\lambda\lambda}(1-r^{2\lambda n})}{1-r^{2^{\varkappa+1}\lambda q}}=0
\end{aligned}
\]

Man erkennt dann leicht die Gleichung

\[
\begin{aligned}
W=1+r^{2^{2\varkappa-2}}+r^{4\pdot2^{2\varkappa-2}}+r^{9\pdot2^{2\varkappa-2}}+\text{usw.}+r^{(n-2^{\varkappa-1})^2}
\end{aligned}
\]

\SourceLeaf{45}

Setzen wir $r^{2^{2\varkappa-2}}=\rho$, so ist $\rho$ eine Wurzel der Gleichung $x^{4q}-1=0$, und zwar $\rho=\cos\frac{k}{4q}360^{0}+i\sin\frac{k}{4q}360^{0}$; dann ergibt sich

\[
\begin{aligned}
W&=1+\rho+\rho^4+\rho^9+\text{usw.}+\rho^{(2^{\varkappa+1}q-1)^2}\\
&=2^{\varkappa-1}(1+\rho+\rho^4+\rho^9+\text{usw.}+\rho^{(4q-1)^2})
\end{aligned}
\]

\Needspace{14\baselineskip}
Die Summe der Reihe $1+\rho+\rho^4+\rho^9+\text{usw.}+\rho^{(4q-1)^2}$ ist aber durch unsere Ausführungen zu den Fällen $n=4$, $n=8$ bestimmt. Daraus schließen wir,

dass im Fall $q=1$, also wenn $n$ eine Potenz der Zahl $4$ ist,

\[
\begin{aligned}
W&=(1+i)2^\varkappa=(1+i)\surd n,\quad\text{falls }k\text{ die Form }4\mu+1\text{ hat}\\
W&=(1-i)2^\varkappa=(1-i)\surd n,\quad\text{falls }k\text{ die Form }4\mu+3\text{ hat}
\end{aligned}
\]

gilt. Dies sind genau die für $n=4$ angegebenen Formeln;

im anderen Fall dagegen, in dem $q=2$, also $n$ eine Zweierpotenz mit einem ungeraden Exponenten größer als $3$ ist, gilt

\[
\begin{aligned}
W&=(1+i)2^\varkappa\surd2=(1+i)\surd n,\quad\text{falls }k\text{ die Form }8\mu+1\text{ hat}\\
W&=(-1+i)2^\varkappa\surd2=(-1+i)\surd n,\quad\text{falls }k\text{ die Form }8\mu+3\text{ hat}\\
W&=(-1-i)2^\varkappa\surd2=(-1-i)\surd n,\quad\text{falls }k\text{ die Form }8\mu+5\text{ hat}\\
W&=(1-i)2^\varkappa\surd2=(1-i)\surd n,\quad\text{falls }k\text{ die Form }8\mu+7\text{ hat}
\end{aligned}
\]

was ebenfalls vollständig mit den für $n=8$ angegebenen Formeln übereinstimmt.

\Needspace{12\baselineskip}
\Article{24}

Auch hier wird es sich lohnen, das Verhältnis der Summe der Reihe

\[
\begin{aligned}
W^{\prime}=1+r^h+r^{4h}+r^{9h}+\text{usw.}+r^{h(n-1)^2}
\end{aligned}
\]

zu $W$ zu bestimmen, wobei $h$ eine beliebige ungerade ganze Zahl bezeichnet.\quad Da $W^{\prime}$ aus $W$ durch Ersetzen von $k$ durch $kh$ hervorgeht, hängt der Wert von $W^{\prime}$ ebenso von der Form der Zahl $kh$ ab, wie $W$ von der Form von $k$ abhängt.\quad Setzen wir $\frac{W^{\prime}}{W}=l$, so gilt offenbar

I.\quad im Fall $n=4$ oder einer höheren Zweierpotenz mit geradem Exponenten

\[
\begin{aligned}
l&=1,\quad\text{falls }h\text{ die Form }4\mu+1\text{ hat}\\
l&=-i,\quad\text{falls }h\text{ die Form }4\mu+3\text{ hat},\;\text{und }k\text{ die Form }4\mu+1\text{ hat}\\
l&=+i,\quad\text{falls }h\text{ die Form }4\mu+3\text{ hat},\;\text{und }k\text{ dieselbe Form hat.}
\end{aligned}
\]

\SourceLeaf{46}

\Needspace{15\baselineskip}
II.\quad im Fall $n=8$ oder einer höheren Zweierpotenz mit ungeradem Exponenten

\[
\begin{aligned}
l&=1,\ \text{falls}\  h\text{ die Form }8\mu+1\text{ hat},\\
l&=-1,\ \text{falls}\  h\text{ die Form }8\mu+5\text{ hat},\\
l&=+i,\ \text{falls entweder }h\text{ die Form }8\mu+3\text{ hat},\;\text{und }k\text{ die Form }4\mu+1\text{ hat},\\
&\phantom{=+i,}\text{oder }h\text{ die Form }8\mu+7\text{ hat},\;\text{und }k\text{ die Form }4\mu+3\text{ hat},\\
l&=-i,\ \text{falls entweder }h\text{ die Form }8\mu+3\text{ hat},\;\text{und }k\text{ die Form }4\mu+3\text{ hat},\\
&\phantom{=+i,}\text{oder }h\text{ die Form }8\mu+7\text{ hat},\;\text{und }k\text{ die Form }4\mu+1\text{ hat}.
\end{aligned}
\]

Durch die vorigen Artikel ist die Bestimmung der Summe $W$ für die Fälle, in denen $n$ eine Primzahl oder eine Primzahlpotenz ist, vollständig abgeschlossen. Es bleibt daher, auch die Fälle zu erledigen, in denen $n$ aus mehreren Primzahlen zusammengesetzt ist; hierzu wird uns der folgende Satz den Weg bahnen:

\Needspace{15\baselineskip}
\Article{25}

\textsc{Satz.}\quad \textit{Es sei $n$ das Produkt zweier teilerfremder positiver ganzer Zahlen $a$, $b$,} \textit{und es werde gesetzt}

\[
\begin{aligned}
P&=1+ r^{aa}+r^{4aa}+r^{9aa}+\text{usw.}+r^{(b-1)^2aa}\\
Q&=1+r^{bb}+r^{4bb}+r^{9bb}+\text{usw.}+r^{(a-1)^2bb}
\end{aligned}
\]

\textit{Dann behaupte ich, dass $W=PQ$ ist.}

\textit{Beweis.}\quad Es bezeichne $\alpha$ unbestimmt die Zahlen $0,1,2,3\dotsfour a-1$, $\beta$ die Zahlen $0,1,2,3\dotsfour b-1$ und $\nu$ die Zahlen $0,1,2,3\dotsfour n-1$.\quad Dann gilt offenbar

\[
\begin{aligned}
P=\Sigma r^{aa\beta\beta},\quad Q=\Sigma r^{bb\alpha\alpha},\quad W=\Sigma r^{\nu\nu}
\end{aligned}
\]

Somit ist $PQ=\Sigma r^{aa\beta\beta+bb\alpha\alpha}$, wenn für $\alpha$ und $\beta$ sämtliche Werte in allen möglichen Kombinationen eingesetzt werden. Da ferner $2ab\alpha\beta=2\alpha\beta n$ ist, ergibt sich $PQ=\Sigma r^{(a\beta+b\alpha)^2}$. Man sieht aber ohne Mühe, dass die einzelnen Werte von $a\beta+b\alpha$ voneinander verschieden und jeweils einem Wert von $\nu$ gleich sind.\quad Daher ist $PQ=\Sigma r^{\nu\nu}=W$.

Außerdem ist zu beachten, dass $r^{aa}$ eine eigentliche Wurzel der Gleichung $x^b-1=0$ und $r^{bb}$ eine eigentliche Wurzel der Gleichung $x^a-1=0$ ist.

\SourceLeaf{47}

\Needspace{10\baselineskip}
\Article{26}

Es sei nun $n$ das Produkt dreier paarweise teilerfremder Zahlen $a,b,c$. Wird $bc=b^{\prime}$ gesetzt, so sind offenbar auch $a$ und $b^{\prime}$ teilerfremd; daher ist $W$ das Produkt der beiden Faktoren

\[
\begin{aligned}
&1+r^{aa}+r^{4aa}+r^{9aa}+\text{usw.}+r^{(b^{\prime}-1)^2aa}\\
&1+r^{b^{\prime}b^{\prime}}+r^{4b^{\prime}b^{\prime}}+r^{9b^{\prime}b^{\prime}}+\text{usw.}+r^{(a-1)^2b^{\prime}b^{\prime}}
\end{aligned}
\]

Da aber $r^{aa}$ eine eigentliche Wurzel der Gleichung $x^{bc}-1=0$ ist, ist der erste Faktor selbst das Produkt aus

\[
\begin{aligned}
&1+\rho^{bb}+\rho^{4bb}+\rho^{9bb}+\text{usw.}+\rho^{(c-1)^2bb}\\
&1+\rho^{cc}+\rho^{4cc}+\rho^{9cc}+\text{usw.}+\rho^{(b-1)^2cc}
\end{aligned}
\]

wenn $r^{aa}=\rho$ gesetzt wird.\quad Daraus ist ersichtlich, dass $W$ das Produkt der drei Faktoren

\[
\begin{aligned}
&1+r^{bbcc}+r^{4bbcc}+r^{9bbcc}+\text{usw.}+r^{(a-1)^2bbcc}\\
&1+r^{aacc}+r^{4aacc}+r^{9aacc}+\text{usw.}+r^{(b-1)^2aacc}\\
&1+r^{aabb}+r^{4aabb}+r^{9aabb}+\text{usw.}+r^{(c-1)^2aabb}
\end{aligned}
\]

ist, wobei $r^{bbcc}$, $r^{aacc}$, $r^{aabb}$ jeweils eigentliche Wurzeln der Gleichungen $x^a-1=0$, $x^b-1=0$, $x^c-1=0$ sind.

\Needspace{12\baselineskip}
\Article{27}

Daraus folgt leicht allgemein: Ist $n$ das Produkt beliebig vieler paarweise teilerfremder Faktoren $a,b,c$ usw., so ist $W$ das Produkt ebenso vieler Faktoren, nämlich

\[
\begin{aligned}
&1+r^{\frac{nn}{aa}}+r^{\frac{4nn}{aa}}+r^{\frac{9nn}{aa}}+\text{usw.}+r^{\frac{(a-1)^2nn}{aa}}\\
&1+r^{\frac{nn}{bb}}+r^{\frac{4nn}{bb}}+r^{\frac{9nn}{bb}}+\text{usw.}+r^{\frac{(b-1)^2nn}{bb}}\\
&1+r^{\frac{nn}{cc}}+r^{\frac{4nn}{cc}}+r^{\frac{9nn}{cc}}+\text{usw.}+r^{\frac{(c-1)^2nn}{cc}},\;\text{usw.}
\end{aligned}
\]

wobei $r^{\frac{nn}{aa}}$, $r^{\frac{nn}{bb}}$, $r^{\frac{nn}{cc}}$ usw. eigentliche Wurzeln der Gleichungen $x^a-1=0$, $x^b-1=0$. $x^c-1=0$ usw. sind.

\Needspace{14\baselineskip}
\Article{28}

Aus diesen Grundsätzen ergibt sich nun unmittelbar der Weg zur vollständigen Bestimmung von $W$ für einen beliebigen Wert von $n$.\quad Zerlegen wir nämlich $n$ in Faktoren
\SourceLeaf{48}
$a,b,c$ usw., die entweder verschiedene Primzahlen oder Potenzen verschiedener Primzahlen sind, und setzen $r^{\frac{nn}{aa}}=A$, $r^{\frac{nn}{bb}}=B$, $r^{\frac{nn}{cc}}=C$ usw., so sind $A,B,C$ usw. eigentliche Wurzeln der Gleichungen $x^a-1=0$, $x^b-1=0$, $x^c-1=0$ usw. und $W$ das Produkt der Faktoren

\[
\begin{aligned}
&1+A+A^4+A^9+\text{usw.}+A^{(a-1)^2}\\
&1+B+B^4+B^9+\text{usw.}+B^{(b-1)^2}\\
&1+C+C^4+C^9+\text{usw.}+C^{(c-1)^2}
\end{aligned}
\]

Diese einzelnen Faktoren lassen sich aber anhand unserer Ausführungen in den Art. $20,21,23$ bestimmen, wodurch auch der Wert des Produkts bekannt wird.\quad Es wird nützlich sein, die Regeln zur Bestimmung dieser Faktoren hier in einer Übersicht zusammenzustellen.\quad Da die Wurzel $A$ $=\frac{kn}{a}\pdot\frac{360^{0}}{a}$ ist, wird die Summe $1+A+A^4+A^9+\text{usw.}+A^{(a-1)^2}$, die wir mit $L$ bezeichnen, ebenso durch die Zahl $\frac{kn}{a}$ bestimmt, wie in unserer allgemeinen Untersuchung $W$ durch $k$ bestimmt wird.\quad Nun sind zwölf Fälle zu unterscheiden.

I.\quad Ist $a$ eine Primzahl der Form $4\mu+1$, etwa $=p$, oder eine Potenz einer solchen Primzahl mit ungeradem Exponenten und zugleich $\frac{kn}{a}$ ein quadratischer Rest von $p$, so ist $L=+\surd a$.

II.\quad Bleiben die übrigen Bedingungen unverändert und ist $\frac{kn}{a}$ ein quadratischer Nichtrest von $p$, so ist $L=-\surd a$.

III.\quad Ist $a$ eine Primzahl der Form $4\mu+3$, etwa $=p$, oder eine Potenz einer solchen Primzahl mit ungeradem Exponenten und zugleich $\frac{kn}{a}$ ein quadratischer Rest von $p$, so ist $L=+i\surd a$.

IV.\quad Sind die übrigen Bedingungen wie in III und ist $\frac{kn}{a}$ ein quadratischer Nichtrest von $p$, so ist $L=-i\surd a$.

V.\quad Ist $a$ das Quadrat oder eine höhere Potenz einer (ungeraden) Primzahl mit geradem Exponenten, so ist $L=+\surd a$.

VI.\quad Ist $a=2$, so ist $L=0$.

VII.\quad Ist $a=4$ oder eine höhere Zweierpotenz mit geradem Exponenten und hat zugleich $\frac{kn}{a}$ die Form $4\mu+1$, so ist $L=(1+i)\surd a$.

VIII.\quad Sind die übrigen Bedingungen wie in VII und hat $\frac{kn}{a}$ die Form $4\mu+3$, so ist $L=(1-i)\surd a$.

IX.\quad Ist $a=8$ oder eine höhere Zweierpotenz mit ungeradem Exponenten und hat zugleich $\frac{kn}{a}$ die Form $8\mu+1$, so ist $L=(1+i)\surd a$.

\SourceLeaf{49}

X.\quad Sind die übrigen Bedingungen wie in IX und hat $\frac{kn}{a}$ die Form $8\mu+3$, so ist $L=(-1+i)\surd a$.

XI.\quad Bleiben die übrigen Bedingungen unverändert und hat $\frac{kn}{a}$ die Form $8\mu+5$, so ist $L=(-1-i)\surd a$.

XII.\quad Bleiben die übrigen Bedingungen unverändert und hat $\frac{kn}{a}$ die Form $8\mu+7$, so ist $L=(1-i)\surd a$.

\Needspace{17\baselineskip}
\Article{29}

Es sei beispielsweise $n=2520=8\pdot9\pdot5\pdot7$ und $k=13$.\quad Dann erhalten wir

{\small
\[
\begin{aligned}
&\text{für }a=8,\;\text{nach Fall XII,}\quad L=(1-i)\surd8\\
&\text{für den Faktor }9,\;\text{nach Fall V, zugehörige Summe }=\surd9\\
&\text{für den Faktor }5,\;\text{nach Fall II, zugehörige Summe }=-\surd5\\
&\text{für den Faktor }7,\;\text{nach Fall III, zugehörige Summe }=+i\surd7\mathord{.}
\end{aligned}
\]
}

Somit ist $W=(1-i)\pdot(-i)\pdot\surd2520=(-1-i)\surd2520$.

Für denselben Wert von $n$ sei $k=1$; dann entsprechen den Faktoren die folgenden Summen:

\[
\begin{aligned}
&\text{zum Faktor }8\;\text{die Summe }(-1+i)\surd8\\
&\text{zum Faktor }9\;\text{die Summe }\surd9\\
&\text{zum Faktor }5\;\text{die Summe }\surd5\\
&\text{zum Faktor }7\;\text{die Summe }-i\surd7
\end{aligned}
\]

Daraus ergibt sich das Produkt $W=(1+i)\surd2520$.

\Needspace{14\baselineskip}
\Article{30}

Eine weitere Methode, die Summe $W$ allgemein zu bestimmen, ergibt sich aus unseren Ausführungen in den Art. $22.\ 24$.\quad Setzen wir $\cos\omega+i\sin\omega=\rho$ und

\[
\begin{aligned}
\rho^{\frac{nn}{aa}}=\alpha,\quad\rho^{\frac{nn}{bb}}=\beta,\quad\rho^{\frac{nn}{cc}}=\gamma\;\text{usw.}
\end{aligned}
\]

so dass $r=\rho^k$, $A=\alpha^k$, $B=\beta^k$, $C=\gamma^k$ usw. gilt.\quad Dann ist

\[
\begin{aligned}
1+\rho+\rho^4+\rho^9+\text{usw.}+\rho^{(n-1)^2}
\end{aligned}
\]

das Produkt der Faktoren

\[
\begin{aligned}
&1+\alpha+\alpha^4+\alpha^9+\text{usw.}+\alpha^{(a-1)^2}\\
&1+\beta+\beta^4+\beta^9+\text{usw.}+\beta^{(b-1)^2}\\
&1+\gamma+\gamma^4+\gamma^9+\text{usw.}+\gamma^{(c-1)^2},\;\text{usw.}
\end{aligned}
\]

\SourceLeaf{50}

\Needspace{12\baselineskip}
und somit $W$ das Produkt der Faktoren

\[
\begin{aligned}
w&=1+\rho+\rho^4+\rho^9+\text{usw.}+\rho^{(n-1)^2}\\[2pt]
\mathfrak A&=\frac{1+A+A^4+A^9+\text{usw.}+A^{(a-1)^2}}{1+\alpha+\alpha^4+\alpha^9+\text{usw.}+\alpha^{(a-1)^2}}\\[2pt]
\mathfrak B&=\frac{1+B+B^4+B^9+\text{usw.}+B^{(b-1)^2}}{1+\beta+\beta^4+\beta^9+\text{usw.}+\beta^{(b-1)^2}}\\[2pt]
\mathfrak C&=\frac{1+C+C^4+C^9+\text{usw.}+C^{(c-1)^2}}{1+\gamma+\gamma^4+\gamma^9+\text{usw.}+\gamma^{(c-1)^2}}
\end{aligned}
\]

Der erste Faktor $w$ ist bereits durch die oben angegebenen Untersuchungen bestimmt (Art. $19$); die übrigen Faktoren $\mathfrak A,\mathfrak B,\mathfrak C$ usw. ergeben sich aus den Formeln der Art. $22.\ 24$, die wir hier nochmals zusammenstellen, um alles beisammen zu haben\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Was dort $k$ und $h$ war, ist hier offenbar $\frac{n}{a}$ und $k$ für den zweiten Faktor, $\frac{n}{b}$ und $k$ für den dritten Faktor usw.}\endgroup.\quad Hier sind zwölf Fälle zu unterscheiden, nämlich

I.\quad Ist $a$ eine (ungerade) Primzahl $=p$ oder eine Potenz einer solchen Zahl mit ungeradem Exponenten und $k$ ein quadratischer Rest von $p$, so ist der entsprechende Faktor $\mathfrak A=+1$.

II.\quad Bleiben die übrigen Bedingungen unverändert und ist $k$ ein quadratischer Nichtrest von $p$, so ist $\mathfrak A=-1$.

III.\quad Ist $a$ das Quadrat einer ungeraden Primzahl oder eine höhere Potenz derselben mit geradem Exponenten, so ist $\mathfrak A=+1$.

IV.\quad Ist $a$ $=4$ oder eine höhere Zweierpotenz mit geradem Exponenten und hat zugleich $k$ die Form $4\mu+1$, so ist $\mathfrak A=+1$.

V.\quad Sind die übrigen Bedingungen wie in IV, hat $k$ die Form $4\mu+3$ und $\frac{n}{a}$ die Form $4\mu+1$, so ist $\mathfrak A=-i$.

VI.\quad Sind die übrigen Bedingungen wie in IV, hat $k$ die Form $4\mu+3$ und $\frac{n}{a}$ die Form $4\mu+3$, so ist $\mathfrak A=+i$.

VII.\quad Ist $a$ $=8$ oder eine höhere Zweierpotenz mit ungeradem Exponenten und hat $k$ die Form $8\mu+1$, so ist $\mathfrak A=+1$.

VIII.\quad Sind die übrigen Bedingungen wie in VII und hat $k$ die Form $8\mu+5$, so ist $\mathfrak A=-1$.

IX.\quad Sind die übrigen Bedingungen wie in VII, hat $k$ die Form $8\mu+3$ und $\frac{n}{a}$ die Form $4\mu+1$, so ist $\mathfrak A=+i$.

\SourceLeaf{51}

X.\quad Sind die übrigen Bedingungen wie in VII, hat $k$ die Form $8\mu+3$ und $\frac{n}{a}$ die Form $4\mu+3$, so ist $\mathfrak A=-i$.

XI.\quad Sind die übrigen Bedingungen wie in VII, hat $k$ die Form $8\mu+7$ und $\frac{n}{a}$ die Form $4\mu+1$, so ist $\mathfrak A=-i$.

XII.\quad Sind die übrigen Bedingungen wie in VII, hat $k$ die Form $8\mu+7$ und $\frac{n}{a}$ die Form $4\mu+3$, so ist $\mathfrak A=+i$.

Den Fall $a=2$ übergehen wir; hier wäre $\mathfrak A$ zwar $=\frac00$, also unbestimmt, doch gilt dann stets $W=0$.

Die übrigen Faktoren $\mathfrak B,\mathfrak C$ usw. hängen von $b,c$ usw. ebenso ab wie $\mathfrak A$ von $a$, soweit diese Zahlen in ihre Bestimmung eingehen.

\Needspace{14\baselineskip}
\Article{31}

Nach dieser zweiten Methode gestaltet sich das erste Beispiel aus Art. $29$ folgendermaßen:

{\small
\[
\begin{aligned}
&\text{Der Faktor }w\text{ ist }=(1+i)\surd2520\\
&\text{Für }a=8\text{ ist der zugehörige Faktor }\mathfrak A\text{ nach Fall VIII }=-1\\
&\text{Zum zweiten Faktor von }n\text{, }9\text{, gehört der Faktor }+1\;\text{(nach Fall III.)}\\
&\text{Zum Faktor }5\text{ gehört der Faktor }-1\;\text{(nach Fall II.)}\\
&\text{Zum Faktor }7\text{ gehört der Faktor }-1\;\text{(nach Fall II.)}
\end{aligned}
\]
}

Daraus ergibt sich das Produkt $W=(-1-i)\surd2520$, wie in Art. $29$.

\Needspace{18\baselineskip}
\Article{32}

Da sich der Wert von $W$ nach \textit{zwei} Methoden bestimmen lässt, von denen die eine auf den Beziehungen der Zahlen $\frac{nk}{a}$, $\frac{nk}{b}$, $\frac{nk}{c}$ usw. zu den Zahlen $a,b,c$ usw. beruht, die andere dagegen von den Beziehungen von $k$ zu den Zahlen $a,b,c$ usw. abhängt, muss zwischen all diesen Beziehungen ein bedingter Zusammenhang bestehen, so dass jede von ihnen aus den übrigen bestimmbar sein muss.\quad Nehmen wir an, alle Zahlen $a,b,c$ usw. seien ungerade Primzahlen, und setzen wir $k$ $=1$. Wir teilen die Faktoren $a,b,c$ usw. in zwei Klassen: Die eine enthält diejenigen von der Form $4\mu+1$, die mit $p,p^{\prime},p^{\prime\prime}$ usw. bezeichnet werden; die andere besteht aus denen von der Form $4\mu+3$, die wir mit $q,q^{\prime},q^{\prime\prime}$ usw. bezeichnen. Die Anzahl der Letzteren bezeichnen wir mit $m$. Dabei bemerken wir zunächst, dass $n$ die Form $4\mu+1$ hat, wenn $m$ gerade ist (hierzu gehört auch der Fall, dass überhaupt keine Faktoren der zweiten Klasse vorhanden sind, also $m=0$), dagegen $n$ die Form $4\mu+3$ hat, wenn $m$ ungerade ist.\quad Die Bestimmung\SourceLeaf{52} von $W$ nach der ersten Methode wird nun folgendermaßen ausgeführt.\quad Die Zahlen $P,P^{\prime}\;P^{\prime\prime}$ usw., $Q,Q^{\prime},Q^{\prime\prime}$ usw. sollen von den Beziehungen der Zahlen $\frac{n}{p}$, $\frac{n}{p^{\prime}}$, $\frac{n}{p^{\prime\prime}}$ usw., $\frac{n}{q}$, $\frac{n}{q^{\prime}}$, $\frac{n}{q^{\prime\prime}}$ usw. zu den Zahlen $p,p^{\prime},p^{\prime\prime}$ usw., $q,q^{\prime},q^{\prime\prime}$ usw. jeweils so abhängen, dass wir setzen:

\[
\begin{aligned}
P&=+1,\;\text{wenn }\frac{n}{p}\text{ ein quadratischer Rest von }p\text{ ist}\\
P&=-1,\;\text{wenn }\frac{n}{p}\text{ ein quadratischer Nichtrest von }p\text{ ist}
\end{aligned}
\]

und ebenso für die übrigen.\quad Dann ist $W$ das Produkt der Faktoren $P\surd p$, $P^{\prime}\surd p^{\prime}$, $P^{\prime\prime}\surd p^{\prime\prime}$ usw. $iQ\surd q$, $iQ^{\prime}\surd q^{\prime}$, $iQ^{\prime\prime}\surd q^{\prime\prime}$ usw., also

\[
\begin{aligned}
W=PP^{\prime}P^{\prime\prime}\ldots QQ^{\prime}Q^{\prime\prime}\ldots i^m\surd n
\end{aligned}
\]

Nach der zweiten Methode oder vielmehr unmittelbar nach den Regeln des Art. $19$ gilt

\[
\begin{aligned}
W&=+\surd n,\;\text{wenn }n\text{ die Form }4\mu+1\text{ hat},\\&\qquad\text{oder gleichbedeutend, wenn }m\text{ gerade ist}\\
W&=+i\surd n,\;\text{wenn }n\text{ die Form }4\mu+3\text{ hat},\\&\qquad\text{oder wenn }m\text{ ungerade ist.}
\end{aligned}
\]

Beide Fälle lassen sich gemeinsam durch die folgende Formel ausdrücken:

\[
\begin{aligned}
W=i^{mm}\surd n
\end{aligned}
\]

Daraus folgt also

\[
\begin{aligned}
PP^{\prime}P^{\prime\prime}\ldots QQ^{\prime}Q^{\prime\prime}\ldots=i^{mm-m}
\end{aligned}
\]

Nun ist $i^{mm-m}$ $=1$, wenn $m$ die Form $4\mu$ oder $4\mu+1$ hat, und $=-1$, wenn $m$ die Form $4\mu+2$ oder $4\mu+3$ hat. Daraus leiten wir den folgenden höchst eleganten Satz ab:

\textsc{Satz.}\quad \textit{Es bezeichnen $a,b,c$ usw. verschiedene positive ungerade Primzahlen, deren Produkt $=n$ gesetzt wird; unter ihnen seien $m$ von der Form $4\mu+3$, die übrigen von der Form $4\mu+1$. Die Anzahl derjenigen unter diesen Zahlen $a,b,c$ usw., von denen jeweils $\frac{n}{a}$, $\frac{n}{b}$, $\frac{n}{c}$ usw. Nichtreste sind, ist gerade, wenn $m$ die Form $4\mu$ oder $4\mu+1$ hat, dagegen ungerade, wenn $m$ die Form $4\mu+2$ oder $4\mu+3$ hat.}

Setzen wir beispielsweise $a=3$, $b=5$, $c=7$, $d=11$, so haben wir drei Zahlen von der Form $4\mu+3$, nämlich $3$, $7$ und $11$; dabei gilt $5\pdot7\pdot11\,R3$; $3\pdot7\pdot11\,R5$; $3\pdot5\pdot11\,R7$; $3\pdot5\pdot7\,N11$, also ist allein $\frac{n}{d}$ ein Nichtrest von $d$.

\Needspace{12\baselineskip}
\Article{33}

Das berühmte \textit{Fundamentaltheorem} über quadratische Reste ist nichts anderes als ein besonderer Fall des soeben entwickelten Satzes.\quad Beschränken wir nämlich die Anzahl\SourceLeaf{53} der Zahlen $a,b,c$ usw. auf \textit{zwei}, so müssen, wenn nur eine von ihnen oder keine die Form $4\mu+3$ hat, offenbar entweder zugleich $aRb$, $bRa$ oder zugleich $aNb$, $bNa$ gelten; haben dagegen beide die Form $4\mu+3$, so muss die eine ein Nichtrest der anderen und diese ein Rest jener sein.\quad Hier liegt also ein \textit{vierter} Beweis dieses höchst wichtigen Satzes vor, dessen ersten und zweiten Beweis wir in den Disquisitiones Arithmeticae und dessen dritten wir kürzlich in einer besonderen Abhandlung gegeben haben (\textit{Commentt. T. XVI}); zwei weitere, die wiederum auf völlig anderen Grundsätzen beruhen, werden wir später darlegen.\quad Es ist wahrlich höchst erstaunlich, dass dieser so schöne Satz, der anfangs allen Versuchen so hartnäckig entgangen war, später auf so vielen, himmelweit voneinander entfernten Wegen erreicht werden konnte.

\Needspace{14\baselineskip}
\Article{34}

Auch die übrigen Sätze, die gewissermaßen eine Ergänzung zum Fundamentaltheorem bilden, nämlich diejenigen, durch die man die Primzahlen erkennt, von denen $-1,+2$ und $-2$ Reste oder Nichtreste sind, lassen sich aus denselben Grundsätzen ableiten. Wir beginnen mit dem Rest $+2$.

Setzen wir $n=8a$, wobei $a$ eine Primzahl ist, und $k=1$, so ist nach der Methode des Art. $28$ $W$ das Produkt zweier Faktoren. Der eine ist $+\surd a$ oder $+i\surd a$, wenn $8$ oder gleichbedeutend $2$ ein quadratischer Rest von $a$ ist; dagegen $-\surd a$ oder $-i\surd a$, wenn $2$ ein Nichtrest von $a$ ist.\quad Der zweite Faktor ist

\[
\begin{aligned}
&(1+i)\surd8,\quad\text{wenn }a\text{ die Form }8\mu+1\text{ hat}\\
&(-1+i)\surd8,\quad\text{wenn }a\text{ die Form }8\mu+3\text{ hat}\\
&(-1-i)\surd8,\quad\text{wenn }a\text{ die Form }8\mu+5\text{ hat}\\
&(1-i)\surd8,\quad\text{wenn }a\text{ die Form }8\mu+7\text{ hat}
\end{aligned}
\]

Nach Art. $18$ ist aber stets $W=(1+i)\surd n$; teilt man diesen Wert durch die vier Werte des zweiten Faktors, so erkennt man, dass der erste Faktor

\[
\begin{aligned}
&+\surd a,\quad\text{wenn }a\text{ die Form }8\mu+1\text{ hat}\\
&-i\surd a,\quad\text{wenn }a\text{ die Form }8\mu+3\text{ hat}\\
&-\surd a,\quad\text{wenn }a\text{ die Form }8\mu+5\text{ hat}\\
&+i\surd a,\quad\text{wenn }a\text{ die Form }8\mu+7\text{ hat}
\end{aligned}
\]

sein muss. Daraus folgt unmittelbar, dass $2$ im ersten und vierten Fall ein Rest von $a$, im zweiten und dritten Fall dagegen ein Nichtrest sein muss.

\SourceLeaf{54}

\Needspace{14\baselineskip}
\Article{35}

Die Primzahlen, von denen $-1$ ein Rest oder Nichtrest ist, lassen sich mithilfe des folgenden Satzes leicht erkennen, der auch für sich genommen recht bemerkenswert ist.

\textsc{Satz.}\quad \textit{Das Produkt der beiden Faktoren}

\[
\begin{aligned}
W^{\prime}&=1+r^{-1}+r^{-4}+\text{usw.}+r^{-(n-1)^2}\\
W&=1+r+r^4+\text{usw.}+r^{(n-1)^2}
\end{aligned}
\]

\textit{ist $=n$, wenn $n$ ungerade ist; oder $=0$, wenn $n$ das Doppelte einer ungeraden Zahl ist; oder $=2n$, wenn $n$ durch vier teilbar ist.}

\Needspace{12\baselineskip}
\textit{Beweis.}\quad Da offenbar

\[
\begin{aligned}
W&=r+r^4+r^9+\text{usw.}+r^{nn}\\
&=r^4+r^9+\text{usw.}+r^{(n+1)^2}\\
&=r^9+\text{usw.}+r^{(n+2)^2}\quad\text{usw.}
\end{aligned}
\]

gilt, lässt sich das Produkt $WW^{\prime}$ auch folgendermaßen darstellen:

\[
\begin{aligned}
&1+r+r^4+r^9+\text{usw.}+r^{(n-1)^2}\\
+{}&r^{-1}(r+r^4+r^9+r^{16}+\text{usw.}+r^{nn})\\
+{}&r^{-4}(r^4+r^9+r^{16}+r^{25}+\text{usw.}+r^{(n+1)^2})\\
+{}&r^{-9}(r^9+r^{16}+r^{25}+r^{36}+\text{usw.}+r^{(n+2)^2})\\
&\text{usw.}\\
+{}&r^{-(n-1)^2}(r^{(n-1)^2}+r^{nn}+r^{(n+1)^2}\\&\qquad+r^{(n+2)^2}+\text{usw.}+r^{(2n-2)^2})
\end{aligned}
\]

Summiert man diesen Ausdruck senkrecht, so erhält man

\[
\begin{aligned}
&n\\
+{}&r(1+rr+r^4+r^6+\text{usw.}+r^{2n-2})\\
+{}&r^4(1+r^4+r^8+r^{12}+\text{usw.}+r^{4n-4})\\
+{}&r^9(1+r^6+r^{12}+r^{18}+\text{usw.}+r^{6n-6})\\
+{}&\text{usw.}\\
+{}&r^{(n-1)^2}(1+r^{2n-2}+r^{4n-4}\\&\qquad+r^{6n-6}+\text{usw.}+r^{2(n-1)^2})
\end{aligned}
\]

Ist nun $n$ ungerade, so sind die einzelnen Teile dieses Ausdrucks außer dem ersten, $n$, sämtlich $=0$; denn der zweite ist offenbar $\frac{r(1-r^{2n})}{1-rr}$, der dritte $\frac{r^4(1-r^{4n})}{1-r^4}$ usw. Ist dagegen $n$ gerade, so muss außerdem der Teil

\SourceLeaf{55}

\[
\begin{aligned}
r^{\frac14nn}(1+r^n+r^{2n}+r^{3n}+\text{usw.}+r^{nn-n})
\end{aligned}
\]

ausgenommen werden, der $=nr^{\frac14nn}$ ist. Im ersten Fall ist daher $WW^{\prime}=n$, im zweiten dagegen $=n+nr^{\frac14nn}$; nun ist $r^{\frac14nn}$ $=+1$, wenn $n$ durch vier teilbar ist, und dann ergibt sich $WW^{\prime}=2n$; dagegen gilt $r^{\frac14nn}=-1$, wenn $n$ das Doppelte einer ungeraden Zahl ist, so dass dann $WW^{\prime}=0$ herauskommt. Q. E. D.

\Needspace{10\baselineskip}
\Article{36}

Nach Art. 22 steht fest, dass für eine ungerade Primzahl $n$ der Quotient $\frac{W^{\prime}}{W}$ $=+1$ oder $=-1$ ist, je nachdem, ob $-1$ ein Rest oder Nichtrest von $n$ ist. Daher muss im ersten Fall $W^2=+n$, im zweiten $W^2=-n$ gelten; nach Art. 13 schließen wir somit, dass der erste Fall nur eintreten kann, wenn $n$ die Form $4\mu+1$ hat, und der zweite, wenn $n$ die Form $4\mu+3$ hat.

Aus der Verbindung der für die Reste $+2$ und $-1$ gefundenen Bedingungen folgt schließlich unmittelbar, dass $-2$ ein Rest jeder Primzahl von der Form $8\mu+1$ oder $8\mu+3$ und ein Nichtrest jeder Primzahl von der Form $8\mu+5$ oder $8\mu+7$ ist.

\BookRule{42mm}

\clearpage
\def\BookRunningTitle{Neue Beweise und Erweiterungen}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{de-paper-three-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\clearpage\thispagestyle{empty}\SourceLeaf{57}
\pdfbookmark[0]{Neue Beweise und Erweiterungen des Fundamentaltheorems in der Theorie der quadratischen Reste}{de-paper-three-title}\hypertarget{de-paper-three-title}{}\zlabel{de-paper-three-title}
\begin{center}
\vspace*{.5in}{\large NEUE BEWEISE UND ERWEITERUNGEN\par}
\medskip DES\par
\bigskip{\Large FUNDAMENTALTHEOREMS\par}
\bigskip{\large IN DER THEORIE DER QUADRATISCHEN RESTE\par}
\vspace{.55in}VON\par
\bigskip{\large CARL FRIEDRICH GAUSS\par}
\vspace{.25in}{\small DER KÖNIGLICHEN GESELLSCHAFT DER WISSENSCHAFTEN AM 10. FEBRUAR 1817 VORGELEGT.\par}
\vspace{.5in}\rule{.9\linewidth}{.3pt}\par
\smallskip{\small Commentationes societatis regiae scientiarum Gottingensis recentiores. Vol. \textsc{iv}.\par}
{\small Gottingae \textsc{mdcccxviii}.\par}
\smallskip\rule{.9\linewidth}{.3pt}
\end{center}

\clearpage
\SourceLeaf{59}
\begin{center}
{\large NEUE BEWEISE UND ERWEITERUNGEN\par}
\smallskip DES\par
\smallskip{\large FUNDAMENTALTHEOREMS\par}
\medskip IN DER THEORIE DER QUADRATISCHEN RESTE.\par
\end{center}
\BookRule{20mm}
Das Fundamentaltheorem über quadratische Reste, das zu den schönsten Wahrheiten der höheren Arithmetik gehört, wurde zwar durch Induktion leicht entdeckt, aber mit weit größerer Mühe bewiesen. In diesem Gebiet kommt es häufig vor, dass die Beweise der einfachsten Wahrheiten, die sich dem Forschenden durch Induktion wie von selbst darbieten, tief verborgen liegen und erst nach vielen vergeblichen Versuchen endlich ans Licht gebracht werden können, vielleicht auf einem ganz anderen Weg als dem, auf dem man sie gesucht hatte. Dann geschieht es nicht selten, dass sich, sobald ein Weg gefunden ist, nach und nach \textit{mehrere} weitere eröffnen, die zum selben Ziel führen: einige kürzer und unmittelbarer, andere gleichsam auf Umwegen und ausgehend von ganz anderen Grundsätzen, zwischen denen und der gestellten Frage man kaum einen Zusammenhang vermutet hätte. Dieser erstaunliche Zusammenhang zwischen tiefer verborgenen Wahrheiten verleiht solchen Betrachtungen nicht nur einen besonderen Reiz; er verdient auch deshalb sorgfältige Untersuchung und Aufklärung, weil sich daraus nicht selten neue Hilfsmittel oder Fortschritte für die Wissenschaft selbst ergeben.

Obwohl daher der hier behandelte arithmetische Satz durch die früheren Bemühungen, die vier völlig verschiedene Beweise geliefert haben\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Zwei sind im vierten und fünften Abschnitt der \textit{Disquisitiones Arithmeticae} dargelegt, der dritte in einer besonderen Abhandlung (\textit{Commentt. Soc. Gotting. Vol. XVI}); der vierte ist in die Abhandlung \textit{Summatio quarundam serierum singularium} aufgenommen (\textit{Commentt. Recentiores, Vol. I}).}\endgroup, vollständig\SourceLeaf{60} erledigt erscheinen mag, kehre ich dennoch zu demselben Gegenstand zurück und füge zwei weitere Beweise hinzu, die gewiss neues Licht darauf werfen werden. Der erste ist dem dritten insofern verwandt, als er von demselben Lemma ausgeht; danach verfolgt er jedoch einen anderen Weg, so dass er mit Recht als neuer Beweis gelten kann, der an Eleganz jenem dritten wenn nicht überlegen, so doch keineswegs unterlegen erscheinen wird. Der sechste Beweis beruht dagegen auf einem völlig anderen, feineren Grundsatz und liefert ein neues Beispiel für den erstaunlichen Zusammenhang zwischen arithmetischen Wahrheiten, die auf den ersten Blick sehr weit voneinander entfernt liegen. Diesen beiden Beweisen ist ein neuer, sehr einfacher Algorithmus beigegeben, um zu entscheiden, ob eine gegebene ganze Zahl ein quadratischer Rest oder Nichtrest einer gegebenen Primzahl ist.

\newpage
Es gab noch einen anderen Grund, die schon vor neun Jahren versprochenen neuen Beweise gerade jetzt zu veröffentlichen. Als ich im Jahr 1805 begann, die Theorie der kubischen und biquadratischen Reste zu untersuchen, einen weit schwierigeren Gegenstand, erlebte ich nahezu denselben Verlauf wie einst in der Theorie der quadratischen Reste. Die Sätze, die diese Fragen vollständig erschöpfen und eine erstaunliche Analogie zu den Sätzen über quadratische Reste erkennen lassen, wurden sogleich durch Induktion entdeckt, sobald sie auf einem geeigneten Weg gesucht wurden; alle Versuche jedoch, in jeder Hinsicht vollständige Beweise dafür zu gewinnen, blieben lange Zeit vergeblich. Gerade dies spornte mich an, den schon bekannten Beweisen über quadratische Reste mit solchem Eifer immer weitere hinzuzufügen, getragen von der Hoffnung, unter vielen verschiedenen Methoden könne die eine oder andere etwas zur Erhellung des verwandten Gegenstands beitragen. Diese Hoffnung war keineswegs vergeblich, und auf unermüdliche Arbeit folgten schließlich gute Ergebnisse. Bald wird es möglich sein, die Früchte meiner Nachtarbeit ans Licht der Öffentlichkeit zu bringen; bevor ich jedoch dieses schwierige Werk in Angriff nehme, habe ich beschlossen, noch einmal zur Theorie der quadratischen Reste zurückzukehren, alles noch darin zu Erledigende abzuschließen und so von diesem Teil der höheren Arithmetik gleichsam Abschied zu nehmen.

\clearpage
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{de-paper-three-fifth-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\SourceLeaf{61}
\begin{center}
\textit{FÜNFTER BEWEIS DES FUNDAMENTALTHEOREMS}\par
\textit{IN DER THEORIE DER QUADRATISCHEN RESTE.}
\end{center}

\Article{1}

In der Einleitung haben wir bereits gesagt, dass der fünfte und der dritte Beweis von demselben Lemma ausgehen. Der Bequemlichkeit halber erschien es uns angebracht, es hier in einer für die vorliegende Untersuchung passenden Bezeichnung zu wiederholen.

\textsc{Lemma.}\quad \textit{Es sei $m$ eine Primzahl (positiv und ungerade) und $M$ eine ganze, durch $m$ nicht teilbare Zahl. Man nehme die kleinsten positiven Reste der Zahlen}

\[
\begin{aligned}
M,\ 2M,\ 3M,\ 4M\ \mathinner{.\,.\,.\,.\,.\,.}\ \tfrac12(m-1)M
\end{aligned}
\]

\textit{modulo $m$. Diese sind teils kleiner als $\tfrac12m$, teils größer; die Anzahl der Letzteren sei $=n$. Dann ist $M$ ein quadratischer Rest oder Nichtrest von $m$, je nachdem, ob $n$ gerade oder ungerade ist.}

{\rightskip=0pt plus1fil \textsc{Beweis.}\quad Diejenigen unter diesen Resten, die kleiner als $\tfrac12m$ sind, seien $a,b,c,d$ usw., die übrigen, die größer als $\tfrac12m$ sind, dagegen $a^{\prime},\ b^{\prime},\ c^{\prime},\ d^{\prime}$ usw. Die Ergänzungen der Letzteren zu $m$, nämlich \mbox{$m-a^{\prime},\ m-b^{\prime},\ m-c^{\prime},\ m-d^{\prime}$} usw., sind offenbar sämtlich kleiner als $\tfrac12m$ und sowohl untereinander als auch von den Resten $a,\ b,\ c,\ d$ usw. verschieden. Zusammen mit diesen bilden sie daher, wenn auch in anderer Reihenfolge, genau alle Zahlen $1,\ 2,\ 3,\ 4\dotsfour\tfrac12(m-1)$. Setzen wir also das Produkt\par}

\[
\begin{aligned}
1\pdot2\pdot3\pdot4\dotsfive\tfrac12(m-1)=P
\end{aligned}
\]

so gilt

\[
\begin{aligned}
P=abcd\dotsfour\times(m-a^{\prime})(m-b^{\prime})(m-c^{\prime})(m-d^{\prime})\dotsfour
\end{aligned}
\]

und damit

\[
\begin{aligned}
(-1)^nP=abcd\dotsfour\times(a^{\prime}-m)(b^{\prime}-m)(c^{\prime}-m)(d^{\prime}-m)\dotsfour
\end{aligned}
\]

Ferner gilt modulo $m$

\[
\begin{aligned}
PM^{\frac12(m-1)}&\equiv abcd\dotstwo\times a^{\prime}b^{\prime}c^{\prime}d^{\prime}\dotstwo\\&\equiv abcd\dotstwo\times(a^{\prime}-m)(b^{\prime}-m)(c^{\prime}-m)(d^{\prime}-m)\dotstwo
\end{aligned}
\]

und damit

\[
\begin{aligned}
PM^{\frac12(m-1)}\equiv P(-1)^n
\end{aligned}
\]

Hieraus folgt $M^{\frac12(m-1)}\equiv\pm1$, wobei das obere oder untere Vorzeichen zu nehmen ist, je nachdem, ob $n$ gerade oder ungerade ist. Mithilfe des in den \textit{Disquisitiones Arithmeticae}, Art. 106, bewiesenen Satzes ergibt sich daraus unmittelbar die Richtigkeit des Lemmas.

\SourceLeaf{62}
\Article{2}

\textsc{Satz.}\quad \textit{Es seien $m,M$ positive ungerade ganze Zahlen, die zueinander teilerfremd sind, und $n$ sei die Anzahl derjenigen unter den kleinsten positiven Resten der Zahlen}

\[
\begin{aligned}
M,\ 2M,\ 3M\dotsfive\tfrac12(m-1)M
\end{aligned}
\]

\textit{modulo $m$, die größer als $\frac12m$ sind. Ebenso sei $N$ die Anzahl derjenigen unter den kleinsten positiven Resten der Zahlen}

\[
\begin{aligned}
m,\ 2m,\ 3m\dotsfive\tfrac12(M-1)m
\end{aligned}
\]

\textit{modulo $M$, die größer als $\frac12M$ sind.\quad Dann sind die drei Zahlen $n,N$, $\frac14(m-1)(M-1)$ entweder sämtlich gerade, oder eine ist gerade und die beiden anderen sind ungerade.}

\textsc{Beweis.}\quad Wir bezeichnen

{\small
\begin{center}\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lll@{}}
mit $f$ & die Sammlung der Zahlen & $1,\ 2,\ 3\dotsfive\frac12(m-1)\mathord{.}$ \\
mit $f^{\prime}$ & die Sammlung der Zahlen & $m-1,\ m-2,\ m-3\dotsfive\frac12(m+1)$ \\
mit $F$ & die Sammlung der Zahlen & $1,\ 2,\ 3\dotsfive\frac12(M-1)$ \\
mit $F^{\prime}$ & die Sammlung der Zahlen & $M-1,\ M-2,\ M-3\dotsfive\frac12(M+1)$
\end{tabular}\end{center}
}

Damit gibt $n$ an, wie viele Zahlen $Mf$ ihre kleinsten positiven Reste modulo $m$ in der Sammlung $f^{\prime}$ haben. Ebenso gibt $N$ an, wie viele Zahlen $mF$ ihre kleinsten positiven Reste modulo $M$ in der Sammlung $F^{\prime}$ haben. Schließlich bezeichne

{\small
\begin{center}\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lll@{}}
$\varphi$ & die Sammlung der Zahlen & $1,\ 2,\ 3\dotsfive\frac12(mM-1)$ \\
$\varphi^{\prime}$ & die Sammlung der Zahlen & $mM-1,\ mM-2,\ mM-3\dotsfive\frac12(mM+1)$
\end{tabular}\end{center}
}

Jede ganze, durch $m$ nicht teilbare Zahl muss modulo $m$ entweder einem Rest aus $f$ oder einem Rest aus $f^{\prime}$ kongruent sein. Ebenso ist jede ganze, durch $M$ nicht teilbare Zahl modulo $M$ entweder einem Rest aus $F$ oder einem Rest aus $F^{\prime}$ kongruent. Daher lassen sich alle Zahlen in $\varphi$, unter denen offenbar keine zugleich durch $m$ und $M$ teilbar ist, folgendermaßen in acht Klassen einteilen.

I.\quad Die erste Klasse enthält die Zahlen, die modulo $m$ einer Zahl aus $f$, modulo $M$ aber einer Zahl aus $F$ kongruent sind.\quad Ihre Anzahl bezeichnen wir mit $\alpha$.

\SourceLeaf{63}
II.\quad Die Zahlen, die modulo $m,M$ jeweils Zahlen aus $f,F^{\prime}$ kongruent sind; ihre Anzahl setzen wir $=\beta$.

III.\quad Die Zahlen, die modulo $m,M$ jeweils Zahlen aus $f^{\prime},F$ kongruent sind; ihre Anzahl setzen wir $=\gamma$.

IV.\quad Die Zahlen, die modulo $m,M$ jeweils Zahlen aus $f^{\prime},F^{\prime}$ kongruent sind; ihre Anzahl sei $=\delta$.

V.\quad Die Zahlen, die durch $m$ teilbar, modulo $M$ aber Resten aus $F$ kongruent sind.

VI.\quad Die Zahlen, die durch $m$ teilbar, modulo $M$ aber Resten aus $F^{\prime}$ kongruent sind.

VII.\quad Die Zahlen, die durch $M$ teilbar, modulo $m$ aber Resten aus $f$ kongruent sind.

VIII.\quad Die Zahlen, die durch $M$ teilbar, modulo $m$ aber Resten aus $f^{\prime}$ kongruent sind.

Offenbar umfassen die Klassen V und VI zusammen alle Zahlen $mF$. Die Anzahl der in VI enthaltenen Zahlen ist $=N$, also ist die Anzahl der in V enthaltenen Zahlen $\frac12(M-1)-N$.\quad Ebenso enthalten die Klassen VII und VIII zusammen alle Zahlen $Mf$; in der Klasse VIII finden sich $n$ Zahlen, in der Klasse VII dagegen $\frac12(m-1)-n$.

Auf genau dieselbe Weise werden alle Zahlen in $\varphi^{\prime}$ in acht Klassen IX\,.\,.\,XVI eingeteilt. Behalten wir dabei dieselbe Reihenfolge bei, so sieht man leicht, dass die Zahlen in den Klassen

\begin{center}IX, X, XI, XII, XIII, XIV, XV, XVI\end{center}

jeweils die Ergänzungen zu $mM$ der Zahlen in den Klassen

\begin{center}IV, III, II, I, VI, V, VIII, VII\end{center}

sind, so dass sich in der Klasse IX $\delta$ Zahlen, in der Klasse X $\gamma$ Zahlen usw. finden.\quad Nehmen wir nun alle Zahlen der ersten Klasse mit allen Zahlen der neunten zusammen, so erhalten wir offenbar alle Zahlen unterhalb $mM$, die modulo $m$ einer Zahl aus $f$, modulo $M$ aber einer Zahl aus $F$ kongruent sind. Deren Anzahl ist, wie man leicht sieht, gleich der Anzahl aller Kombinationen jeder einzelnen Zahl aus $f$ mit jeder einzelnen aus $F$.\quad Wir haben daher

\[
\begin{aligned}
\alpha+\delta=\tfrac14(m-1)(M-1)
\end{aligned}
\]

\SourceLeaf{64}
und aus ähnlichem Grund gilt auch

\[
\begin{aligned}
\beta+\gamma=\tfrac14(m-1)(M-1)
\end{aligned}
\]

\Needspace{9\baselineskip}
Nehmen wir alle Zahlen der Klassen II, IV und VI zusammen, so erhalten wir offenbar alle Zahlen unterhalb $\frac12mM$, die einem Rest aus $F^{\prime}$ modulo $M$ kongruent sind.\quad Dieselben Zahlen lassen sich aber auch so darstellen:

\[
\begin{aligned}
F^{\prime},\ M+F^{\prime},\ 2M+F^{\prime},\ 3M+F^{\prime}\dotsfour\tfrac12(m-3)M+F^{\prime}
\end{aligned}
\]

Ihre Gesamtzahl ist daher $=\frac14(m-1)(M-1)$, oder es gilt

\[
\begin{aligned}
\beta+\delta+N=\tfrac14(m-1)(M-1)
\end{aligned}
\]

Ebenso lässt sich aus der Vereinigung aller Zahlen der Klassen III, IV und VIII folgern:

\[
\begin{aligned}
\gamma+\delta+n=\tfrac14(m-1)(M-1)
\end{aligned}
\]

Aus diesen vier Gleichungen ergeben sich die folgenden:

\[
\begin{aligned}
2\alpha&=\tfrac14(m-1)(M-1)+n+N\\
2\beta&=\tfrac14(m-1)(M-1)+n-N\\
2\gamma&=\tfrac14(m-1)(M-1)-n+N\\
2\delta&=\tfrac14(m-1)(M-1)-n-N
\end{aligned}
\]

von denen jede die Richtigkeit des Satzes zeigt.

\Article{3}

Nehmen wir nun an, $m$ und $M$ seien Primzahlen, so ergibt sich das Fundamentaltheorem unmittelbar aus der Verbindung des vorhergehenden Satzes mit dem Lemma aus Art. 1.\quad Denn offenbar gilt:

I.\quad Wenn die Zahlen $m,M$ beide die Form $4k+1$ haben oder nur eine von ihnen, ist die Zahl $\frac14(m-1)(M-1)$ gerade. Daher sind $n$ und $N$ entweder beide gerade oder beide ungerade, also ist entweder jede der Zahlen $m$ und $M$ ein quadratischer Rest der anderen oder jede ein quadratischer Nichtrest der anderen.

II.\quad Wenn dagegen beide Zahlen $m,M$ die Form $4k+3$ haben, ist \mbox{$\frac14(m-1)(M-1)$} ungerade. Daher ist eine der Zahlen $n,N$ gerade und die andere ungerade; folglich ist eine der Zahlen $m,M$ ein quadratischer Rest der anderen und diese ein quadratischer Nichtrest der ersteren. Q. E. D.

\clearpage
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{de-paper-three-sixth-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\SourceLeaf{65}
\begin{center}
\textit{SECHSTER BEWEIS DES FUNDAMENTALTHEOREMS}\par
\textit{IN DER THEORIE DER QUADRATISCHEN RESTE.}
\end{center}

\Article{1}

\textsc{Satz.}\quad \textit{Es bezeichne $p$ eine Primzahl (positiv und ungerade), $n$ eine positive ganze, durch $p$ nicht teilbare Zahl und $x$ eine unbestimmte Größe. Dann ist die Funktion}

\[
\begin{aligned}
1+x^n+x^{2n}+x^{3n}+\text{usw.}+x^{np-n}
\end{aligned}
\]

\textit{teilbar durch}

\[
\begin{aligned}
1+x+xx+x^3+\text{usw.}+x^{p-1}
\end{aligned}
\]

{\rightskip=0pt plus 1fil \textsc{Beweis.}\quad Man nehme eine positive ganze Zahl $g$ so, dass $gn\equiv1\quad(\text{mod. }p)$ gilt, und setze $gn=1+hp$.\quad Dann gilt\par}

{\small
\[
\begin{aligned}
\frac{1+x^n+x^{2n}+x^{3n}+\text{usw.}\,x^{np-n}}{1+x+xx+x^3+\text{usw.}\,x^{p-1}} &=\frac{(1-x^{np})(1-x)}{(1-x^n)(1-x^p)}\\&=\frac{(1-x^{np})(1-x^{gn}-x+x^{hp+1})}{(1-x^n)(1-x^p)}\\
&=\frac{1-x^{np}}{1-x^p}\cdot\frac{1-x^{gn}}{1-x^n}-\frac{x(1-x^{np})}{1-x^n}\cdot\frac{1-x^{hp}}{1-x^p}
\end{aligned}
\]
}

und dieser Ausdruck ist offenbar ein Polynom.\quad Q. E. D.

Jedes Polynom in $x$, das durch $\frac{1-x^{np}}{1-x^n}$ teilbar ist, ist daher auch durch $\frac{1-x^p}{1-x}$ teilbar.

\Article{2}

Es bezeichne $\alpha$ eine positive primitive Wurzel modulo $p$; das heißt, $\alpha$ sei eine positive ganze Zahl, deren Potenzen $1,\alpha,\alpha\alpha,\alpha^3\dotsfive\alpha^{p-2}$ modulo $p$ als kleinste positive Reste ohne Rücksicht auf die Reihenfolge genau die Zahlen $1,2,3,4\dotsfive p-1$ haben.\quad Bezeichnen wir ferner mit $fx$ die Funktion

\[
\begin{aligned}
x+x^\alpha+x^{\alpha\alpha}+x^{\alpha^3}+\text{usw.}+x^{\alpha^{p-2}}+1
\end{aligned}
\]

so ist offenbar $fx-1- x-xx-x^3-\text{usw.}-x^{p-1}$ durch $1-x^p$ teilbar und damit erst recht durch $\frac{1-x^p}{1-x}=1+x+xx+x^3+\text{usw.}+x^{p-1}$. Durch diese letzte Funktion ist daher auch $fx$ selbst teilbar.\quad Da $x$ eine unbestimmte Größe darstellt, folgt daraus, dass auch $f(x^n)$ durch $\frac{1-x^{np}}{1-x^n}$ und somit nach dem vorhergehenden Artikel auch durch $\frac{1-x^p}{1-x}$ teilbar ist, sofern $n$ eine ganze, durch $p$ nicht teilbare Zahl ist. Ist dagegen $n$ eine ganze, durch $p$ teilbare Zahl, so sind die einzelnen Glieder der Funktion $f(x^n)$, jeweils um\SourceLeaf{66} eins vermindert, durch $1-x^p$ teilbar. Daher ist in diesem Fall auch $f(x^n)-p$ durch $1-x^p$ und somit auch durch $\frac{1-x^p}{1-x}$ teilbar.

\Article{3}

\textsc{Satz.}\quad \textit{Setzt man}

\[
\begin{aligned}
x-x^\alpha+x^{\alpha\alpha}-x^{\alpha^3}+x^{\alpha^4}-\text{usw.}-x^{\alpha^{p-2}}=\xi
\end{aligned}
\]

\textit{so ist $\xi\xi\mp p$ durch $\frac{1-x^p}{1-x}$ teilbar. Dabei ist das obere Vorzeichen zu nehmen, wenn $p$ die Form $4k+1$ hat, das untere, wenn $p$ die Form $4k+3$ hat.}

\textsc{Beweis.}\quad Man sieht leicht, dass von den folgenden $p-1$ Funktionen

\[
\begin{aligned}
&+x\xi-xx+x^{\alpha+1}-x^{\alpha\alpha+1}\\&\qquad+\text{usw.}+x^{\alpha^{p-2}+1}\\
&-x^\alpha\xi-x^{2\alpha}+x^{\alpha\alpha+\alpha}-x^{\alpha^3+\alpha}\\&\qquad+\text{usw.}+x^{\alpha^{p-1}+\alpha}\\
&+x^{\alpha\alpha}\xi-x^{2\alpha\alpha}+x^{\alpha^3+\alpha\alpha}-x^{\alpha^4+\alpha\alpha}\\&\qquad+\text{usw.}+x^{\alpha^p+\alpha\alpha}\\
&-x^{\alpha^3}\xi-x^{2\alpha^3}+x^{\alpha^4+\alpha^3}-x^{\alpha^5+\alpha^3}\\&\qquad+\text{usw.}+x^{\alpha^{p+1}+\alpha^3}
\end{aligned}
\]

usw. bis zu

\[
\begin{aligned}
-x^{\alpha^{p-2}}\xi-x^{2\alpha^{p-2}}+x^{\alpha^{p-1}+\alpha^{p-2}}-x^{\alpha^p+\alpha^{p-2}}\\&\qquad+\text{usw.}+x^{\alpha^{2p-4}+\alpha^{p-2}}
\end{aligned}
\]

die erste $=0$ ist, jede der übrigen dagegen durch $1-x^p$ teilbar. Daher ist auch ihre Summe durch $1-x^p$ teilbar; sie ergibt sich zu

\[
\begin{aligned}
&=\xi\xi-(f(xx)-1)+(f(x^{\alpha+1})-1)-(f(x^{\alpha\alpha+1})-1)\\&\qquad+(f(x^{\alpha^3+1})-1)-\text{usw.}\\
&\qquad+(f(x^{\alpha^{p-2}+1})-1)\\
&=\xi\xi-f(xx)+f(x^{\alpha+1})-f(x^{\alpha\alpha+1})\\&\qquad+f(x^{\alpha^3+1})-\text{usw.}+f(x^{\alpha^{p-2}+1})=\Omega
\end{aligned}
\]

\Needspace{13\baselineskip}
Damit ist dieser Ausdruck $\Omega$ auch durch $\frac{1-x^p}{1-x}$ teilbar. Unter den Exponenten $2,\ \alpha+1,\ \alpha\alpha+1,\ \alpha^3+1\dotsfive\alpha^{p-2}+1$ ist nun nur einer durch $p$ teilbar, nämlich $\alpha^{\frac12(p-1)}+1$. Nach dem vorhergehenden Artikel sind daher die folgenden einzelnen Glieder des Ausdrucks $\Omega$

\[
\begin{aligned}
f(xx),\quad f(x^{\alpha+1}),\quad f(x^{\alpha\alpha+1}),\quad (fx^{\alpha^3+1})\quad\text{usw.}
\end{aligned}
\]

mit alleiniger Ausnahme des Gliedes $f(x^{\alpha^{\frac12(p-1)}+1})$ durch $\frac{1-x^p}{1-x}$ teilbar. Diese Glieder dürfen daher weggelassen werden, so dass die folgende Funktion weiterhin durch $\frac{1-x^p}{1-x}$ teilbar bleibt:

\[
\begin{aligned}
\xi\xi\mp f(x^{\alpha^{\frac12(p-1)}+1})
\end{aligned}
\]

\SourceLeaf{67} Dabei gilt das obere oder untere Vorzeichen, je nachdem, ob $p$ die Form $4k+1$ oder die Form $4k+3$ hat. Da außerdem $f(x^{\alpha^{\frac12(p-1)}+1})-p$ durch $\frac{1-x^p}{1-x}$ teilbar ist, ist auch $\xi\xi\mp p$ durch $\frac{1-x^p}{1-x}$ teilbar. Q. E. D.

Damit das doppelte Vorzeichen keine Zweideutigkeit hervorruft, bezeichnen wir mit $\varepsilon$ die Zahl $+1$ oder $-1$, je nachdem, ob $p$ die Form $4k+1$ oder $4k+3$ hat. Damit ist $\frac{(1-x)(\xi\xi-\varepsilon p)}{1-x^p}$ ein Polynom in $x$, das wir mit $Z$ bezeichnen.

\Article{4}

Es sei $q$ eine positive ungerade Zahl, also $\frac12(q-1)$ eine ganze Zahl. Dann ist $(\xi\xi)^{\frac12(q-1)}-(\varepsilon p)^{\frac12(q-1)}$ durch $\xi\xi-\varepsilon p$ und somit auch durch $\frac{1-x^p}{1-x}$ teilbar. Wir setzen $\varepsilon^{\frac12(q-1)}=\delta$ und

\[
\begin{aligned}
\xi^{q-1}-\delta p^{\frac12(q-1)}=\frac{1-x^p}{1-x}\cdot Y
\end{aligned}
\]

Dann ist $Y$ ein Polynom in $x$, und es gilt $\delta=\mathord{.}+1$, wenn für eine der Zahlen $p,q$ oder auch für beide die Form $4k+1$ vorliegt; dagegen gilt $\delta=-1$, wenn beide $p,q$ die Form $4k+3$ haben.

\newpage
\Article{5}

Nehmen wir nun an, auch $q$ sei eine Primzahl, die von $p$ verschieden ist. Nach dem in den \textit{Disquisitiones Arithmeticae}, Art. 51, bewiesenen Satz ist offenbar

\[
\begin{aligned}
\mathord{.}\quad\xi^q-(x^q-x^{q\alpha}+x^{q\alpha\alpha}-x^{q\alpha^3}+\text{usw.}-x^{q\alpha^{p-2}})
\end{aligned}
\]

durch $q$ teilbar oder von der Form $qX$, wobei $X$ ein Polynom in $x$ ist, dessen numerische Koeffizienten ebenfalls ganze Zahlen sind (was auch für die übrigen hier vorkommenden Polynome $Z,Y,W$ vorauszusetzen ist). Für den Modul $p$ und die primitive Wurzel $\alpha$ bezeichnen wir den Index der Zahl $q$ mit $\mu$; das heißt, es gelte $q\equiv\alpha^\mu\ (\mathrm{mod.}\ p)$. Die Zahlen $q,\ q\alpha,\ q\alpha\alpha,\ q\alpha^3\dotsfive q\alpha^{p-2}$ sind daher modulo $p$ jeweils den Zahlen $\alpha^\mu,\allowbreak\ \alpha^{\mu+1},\allowbreak\ \alpha^{\mu+2}\dotsfour\alpha^{p-2},\allowbreak\ 1,\allowbreak\ \alpha,\allowbreak\ \alpha\alpha\dotsfour\alpha^{\mu-1}$ kongruent, also sind

\[
\begin{aligned}
&x^q-x^{\alpha^\mu}\\
&x^{q\alpha}-x^{\alpha^{1+1}}\\
&x^{q\alpha\alpha}-x^{\alpha^{\mu+2}}\\
&x^{q\alpha^3}-x^{\alpha^{\mu+3}}\\
&\hspace{9mm}\begin{gathered}.\\.\\.\\.\end{gathered}
\end{aligned}
\]

\SourceLeaf{68}
\[
\begin{aligned}
&x^{q\alpha^{p-\mu-2}}-x^{\alpha^{p-2}}\\
&x^{q\alpha^{p-\mu-1}}-x\\
&x^{q\alpha^{p-\mu}}-x^\alpha\\
&x^{q\alpha^{p-\mu+1}}-x^{\alpha\alpha}\\
&\hspace{9mm}\begin{gathered}.\\.\\.\\.\end{gathered}\\
&x^{q\alpha^{p-2}}-x^{\alpha^{\mu-1}}
\end{aligned}
\]

\Needspace{14\baselineskip}
durch $1-x^p$ teilbar. Nehmen wir diese Größen abwechselnd mit positivem und negativem Vorzeichen und addieren sie, so sieht man, dass $1-x^p$ die Funktion

\[
\begin{aligned}
x^q-x^{q\alpha}+x^{q\alpha\alpha}-x^{q\alpha^3}+\text{usw.}-x^{q\alpha^{p-2}}\mp\xi
\end{aligned}
\]

teilt. Dabei gilt das obere oder untere Vorzeichen, je nachdem, ob $\mu$ gerade oder ungerade ist, das heißt, ob $q$ ein quadratischer Rest oder Nichtrest von $p$ ist. Wir setzen daher

\[
\begin{aligned}
x^q-x^{q\alpha}+x^{q\alpha\alpha}- x^{q\alpha^3}+\text{usw.}-x^{q\alpha^{p-2}}-\gamma\xi\\&=(1-x^p)W
\end{aligned}
\]

mit $\gamma=+1$ oder $\gamma=-1$, je nachdem, ob $q$ ein quadratischer Rest oder Nichtrest von $p$ ist; dabei ist $W$ offenbar ein Polynom.

\Needspace{13\baselineskip}
\Article{6}

Nach diesen Vorbereitungen leiten wir aus der Verbindung der vorhergehenden Gleichungen die folgende her:

\[
\begin{aligned}
q\xi X=\varepsilon p(\delta p^{\frac12(q-1)}-\gamma)\\&\qquad+\frac{1-x^p}{1-x}\cdot(Z(\delta p^{\frac12(q-1)}-\gamma)\\&\qquad+Y\xi\xi-W\xi(1-x))
\end{aligned}
\]

Nehmen wir an, dass die Division der Funktion $\xi X$ durch

\[
\begin{aligned}
x^{p-1}+x^{p-2}+x^{p-3}+\text{usw.}+x+1
\end{aligned}
\]

den Quotienten $U$ mit dem Rest $T$ ergibt, oder dass gilt:

\[
\begin{aligned}
\xi X=\frac{1-x^p}{1-x}\cdot U+T
\end{aligned}
\]

Dabei sind $U,T$ Polynome, deren numerische Koeffizienten ebenfalls ganze Zahlen sind, und $T$ hat einen sicher niedrigeren Grad als der Divisor. Dann gilt

\[
\begin{aligned}
qT-\varepsilon p(\delta p^{\frac12(q-1)}-\gamma)\\&=\frac{1-x^p}{1-x}\cdot(Z(\delta p^{\frac12(q-1)}-\gamma)\\&\qquad+Y\xi\xi-W\xi(1-x)-qU)
\end{aligned}
\]

\Needspace{8\baselineskip}
Diese Gleichung kann offenbar nur bestehen, wenn sowohl die linke als auch die rechte Seite für sich verschwindet. Daher ist $\varepsilon p(\delta p^{\frac12(q-1)}-\gamma)$ durch $q$ teilbar\SourceLeaf{69}, ebenso auch $\delta p^{\frac12(q-1)}-\gamma$; somit ist wegen $\delta\delta=1$ auch die Zahl $p^{\frac12(q-1)}-\gamma\delta$ durch $q$ teilbar.

Bezeichnet nun $\beta$ die positiv oder negativ genommene Einheit, je nachdem, ob $p$ ein quadratischer Rest oder Nichtrest der Zahl $q$ ist, so ist $p^{\frac12(q-1)}-\beta$ durch $q$ teilbar und damit auch $\beta-\gamma\delta$. Dies ist nur möglich, wenn $\beta=\gamma\delta$ gilt. Daraus folgt unmittelbar das Fundamentaltheorem. Nämlich:

I. Wenn die Zahlen $p,q$ beide die Form $4k+1$ haben oder nur eine von ihnen, so dass $\delta=+1$ gilt, ist $\beta=\gamma$. Daher ist entweder zugleich $q$ ein quadratischer Rest von $p$ und $p$ ein quadratischer Rest von $q$, oder zugleich $q$ ein Nichtrest von $p$ und $p$ ein Nichtrest von $q$.

II. Wenn beide $p,q$ die Form $4k+3$ haben, so dass $\delta=-1$ gilt, ist $\beta=-\gamma$. Daher ist entweder zugleich $q$ ein quadratischer Rest von $p$ und $p$ ein Nichtrest von $q$, oder zugleich $q$ ein Nichtrest von $p$ und $p$ ein Rest von $q$.

Q. E. D.

\clearpage
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{de-paper-three-algorithm-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\begin{center}\textit{Ein neuer Algorithmus zur Entscheidung, ob eine gegebene positive ganze Zahl quadratischer Rest oder Nichtrest einer gegebenen positiven Primzahl ist.}\end{center}

\Article{1}

Bevor wir die neue Lösung dieser Aufgabe darstellen, wollen wir die in den \textit{Disquisitiones Arithmeticae} angegebene Lösung kurz wiederholen. Sie lässt sich mit Hilfe des Fundamentaltheorems und der folgenden bekannten Sätze recht rasch durchführen:

I. Die Beziehung der Zahl $a$ zur Zahl $b$ (ob jene ein quadratischer Rest oder Nichtrest dieser ist) ist dieselbe wie die der Zahl $c$ zu $b$, wenn $a\equiv c\ (\mathrm{mod.}\ b)$ gilt.

II. Ist $a$ das Produkt der Faktoren $\alpha,\beta,\gamma,\delta$ usw. und $b$ eine Primzahl, so hängt die Beziehung von $a$ zu $b$ folgendermaßen von der Beziehung dieser Faktoren zu $b$ ab: $a$ ist ein quadratischer Rest von $b$ oder ein Nichtrest, je nachdem, ob eine gerade oder ungerade Anzahl dieser Faktoren Nichtreste von $b$ sind. Ein Faktor, der ein Quadrat ist, braucht daher bei dieser Untersuchung überhaupt nicht berücksichtigt zu werden; ist ein Faktor dagegen eine Potenz einer ganzen Zahl mit ungeradem Exponenten, so kann diese ganze Zahl selbst an seine Stelle treten.

III. Die Zahl 2 ist ein quadratischer Rest jeder Primzahl der Form $8m+1$ oder $8m+7$, dagegen ein Nichtrest jeder Primzahl der Form $8m+3$ oder $8m+5$.

\SourceLeaf{70}%
Es sei also eine Zahl $a$ gegeben, deren Beziehung zu einer Primzahl $b$ gesucht wird. Für $a$ ist, falls sie größer als $b$ ist, zunächst ihr kleinster positiver Rest modulo $b$ einzusetzen. Zerlegt man diesen Rest in seine Primfaktoren, so führt Satz II die Frage darauf zurück, die Beziehung jedes dieser Faktoren zu $b$ zu bestimmen. Die Beziehung des Faktors $2$ (wenn er einmal, dreimal, fünfmal usw. vorkommt) ist nach Satz III bekannt; die Beziehung jedes übrigen Faktors hängt nach dem Fundamentaltheorem von der Beziehung von $b$ selbst zu diesem Faktor ab. Anstelle der einen Beziehung der gegebenen Zahl zur Primzahl $b$ sind also nun mehrere Beziehungen der Zahl $b$ zu anderen ungeraden Primzahlen zu untersuchen, die kleiner als $b$ sind. Diese Aufgaben werden auf dieselbe Weise auf kleinere Moduln zurückgeführt, und diese aufeinanderfolgenden Reduktionen müssen offenbar schließlich enden.

\Article{2}

Zur Erläuterung dieser Lösung sei die Beziehung der Zahl $103$ zu $379$ gesucht. Da $103$ bereits kleiner als $379$ und selbst eine Primzahl ist, ist unmittelbar das Fundamentaltheorem anzuwenden. Es besagt, dass die gesuchte Beziehung derjenigen der Zahl $379$ zu $103$ entgegengesetzt ist. Diese ist wiederum gleich der Beziehung der Zahl $70$ zu $103$, die ihrerseits von den Beziehungen der Zahlen $2,\ 5,\ 7$ zu $103$ abhängt. Die erste dieser Beziehungen ist nach Satz III bekannt. Die zweite hängt nach dem Fundamentaltheorem von der Beziehung der Zahl $103$ zu $5$ ab, die nach Satz I gleich der Beziehung von $3$ zu $5$ ist; diese hängt wiederum nach dem Fundamentaltheorem von der Beziehung von $5$ zu $3$ ab, die nach Satz I gleich der nach Satz III bekannten Beziehung von $2$ zu $3$ ist. Ebenso hängt die Beziehung von $7$ zu $103$ nach dem Fundamentaltheorem von der Beziehung von $103$ zu $7$ ab, die nach Satz I gleich der Beziehung von $5$ zu $7$ ist; diese hängt wiederum nach dem Fundamentaltheorem von der Beziehung von $7$ zu $5$ ab, die nach Satz I gleich der nach Satz III bekannten Beziehung von $2$ zu $5$ ist. Wollen wir nun diese Analyse in eine Synthese umsetzen, so lässt sich die Entscheidung der Frage auf vierzehn Schritte zurückführen. Wir geben sie hier vollständig an, damit die größere Eleganz der neuen Lösung umso deutlicher hervortritt.

{\raggedright\hangindent=2.2em\hangafter=1\noindent 1.\quad Die Zahl $2$ ist ein quadratischer Rest der Zahl $103$ \mbox{(Satz III)}.\par}

{\raggedright\hangindent=2.2em\hangafter=1\noindent 2.\quad Die Zahl $2$ ist ein quadratischer Nichtrest der Zahl $3$ \mbox{(Satz III)}.\par}

{\raggedright\hangindent=2.2em\hangafter=1\noindent 3.\quad Die Zahl $5$ ist ein quadratischer Nichtrest der Zahl $3$ \mbox{(aus I und 2)}.\par}

{\raggedright\hangindent=2.2em\hangafter=1\noindent 4.\quad Die Zahl $3$ ist ein quadratischer Nichtrest der Zahl $5$ \mbox{(Fundamentaltheorem und 3)}.\par}

{\raggedright\hangindent=2.2em\hangafter=1\noindent 5.\quad Die Zahl $103$ ist ein quadratischer Nichtrest der Zahl $5$ \mbox{(I und 4)}.\par}

\SourceLeaf{71}%
{\raggedright\hangindent=2.2em\hangafter=1\noindent 6.\quad Die Zahl $5$ ist ein quadratischer Nichtrest der Zahl $103$ \mbox{(Fundamentaltheorem und 5)}.\par}

{\raggedright\hangindent=2.2em\hangafter=1\noindent 7.\quad Die Zahl $2$ ist ein quadratischer Nichtrest der Zahl $5$ \mbox{(Satz III)}.\par}

{\raggedright\hangindent=2.2em\hangafter=1\noindent 8.\quad Die Zahl $7$ ist ein quadratischer Nichtrest der Zahl $5$ \mbox{(I und 7)}.\par}

{\raggedright\hangindent=2.2em\hangafter=1\noindent 9.\quad Die Zahl $5$ ist ein quadratischer Nichtrest der Zahl $7$ \mbox{(Fundamentaltheorem und 8)}.\par}

{\raggedright\hangindent=2.2em\hangafter=1\noindent 10.\quad Die Zahl $103$ ist ein quadratischer Nichtrest der Zahl $7$ \mbox{(I und 9)}.\par}

{\raggedright\hangindent=2.2em\hangafter=1\noindent 11.\quad Die Zahl $7$ ist ein quadratischer Rest der Zahl $103$ \mbox{(Fundamentaltheorem und 10)}.\par}

{\raggedright\hangindent=2.2em\hangafter=1\noindent 12.\quad Die Zahl $70$ ist ein quadratischer Nichtrest der Zahl $103$ \mbox{(II, 1, 6, 11)}.\par}

{\raggedright\hangindent=2.2em\hangafter=1\noindent 13.\quad Die Zahl $379$ ist ein quadratischer Nichtrest der Zahl $103$ \mbox{(I und 12)}.\par}

{\raggedright\hangindent=2.2em\hangafter=1\noindent 14.\quad Die Zahl $103$ ist ein quadratischer Rest der Zahl $379$ \mbox{(Fundamentaltheorem und 13)}.\par}

Im Folgenden verwenden wir der Kürze wegen das in \textit{Comment. Gotting. Vol. XVI} eingeführte Zeichen. Mit $[x]$ bezeichnen wir die Größe $x$ selbst, wenn $x$ eine ganze Zahl ist, und die größte ganze Zahl unterhalb von $x$, wenn $x$ nicht ganzzahlig ist. Damit ist $x-[x]$ stets nichtnegativ und kleiner als eins.

\Article{3}

\textsc{Aufgabe.}\quad \textit{Es seien $a,\ b$ positive, zueinander teilerfremde ganze Zahlen, und es sei $[\frac12a]=a^{\prime}$ gesetzt. Gesucht ist die Summe}

\[
\gbr{\frac ba}+\gbr{\frac{2b}a}+\gbr{\frac{3b}a}+\gbr{\frac{4b}a}+\text{usw.}+\gbr{\frac{a^{\prime}b}a}
\]

\textsc{Lösung.}\quad Bezeichnen wir eine solche Summe der Kürze wegen mit $\varphi(a,b)$, so gilt auch

\[
\varphi(b,a)=\gbr{\frac ab}+\gbr{\frac{2a}b}+\gbr{\frac{3a}b}+\text{usw.}+\gbr{\frac{b^{\prime}a}b}
\]

wenn wir $[\frac12b]=b^{\prime}$ setzen. Im dritten Beweis des Fundamentaltheorems wurde gezeigt, dass für ungerade $a$ und $b$ gilt:

\[
\varphi(a,b)+\varphi(b,a)=a^{\prime}b^{\prime}
\]

Mit derselben Methode lässt sich die Gültigkeit dieses Satzes leicht auch auf den Fall ausdehnen, dass eine der Zahlen $a,\ b$ ungerade ist, wie wir dort bereits angedeutet haben. Man teile $a$ durch $b$, wie bei dem Verfahren zur Bestimmung des größten gemeinsamen Teilers zweier ganzer Zahlen; dabei sei $\beta$ der Quotient und $c$ der Rest. Dann teile man $b$ durch $c$ usw., so dass die folgenden Gleichungen entstehen:

\SourceLeaf{72}%
\[
\begin{aligned}
a&=\beta b+c\\
b&=\gamma c+d\\
c&=\delta d+e\\
d&=\varepsilon e+f\ \text{usw.}
\end{aligned}
\]

Auf diese Weise erreichen wir in der ständig abnehmenden Folge der Zahlen $b,c,d,e,f$ usw. schließlich die Eins, da $a$ und $b$ nach Voraussetzung teilerfremd sind. Die letzte Gleichung lautet daher

\[
k=\lambda l+1
\]

Da offenbar

\[
\begin{aligned}
\gbr{\frac ab}&=\gbr{\varbeta+\frac cb}=\varbeta+\gbr{\frac cb}\\
\gbr{\frac{2a}b}&=\gbr{2\varbeta+\frac{2c}b}=2\varbeta+\gbr{\frac{2c}b}\\
\gbr{\frac{3a}b}&=\gbr{3\varbeta+\frac{3c}b}=3\varbeta+\gbr{\frac{3c}b}
\end{aligned}
\]

usw.. gilt, erhalten wir

\[
\varphi(b,a)=\varphi(b,c)+\tfrac12\varbeta(b^{\prime}b^{\prime}+b^{\prime})
\]

und damit

\[
\varphi(a,b)=a^{\prime}b^{\prime}-\tfrac12\varbeta(b^{\prime}b^{\prime}+b^{\prime})-\varphi(b,c)
\]

\Needspace{10\baselineskip}
Setzen wir $[\frac12c]=c^{\prime},\ [\frac12d]=d^{\prime}\ [\frac12e]=e^{\prime}$ usw., so ergibt sich durch ähnliche Überlegungen

\[
\begin{aligned}
\varphi(b,c)&=b^{\prime}c^{\prime}-\tfrac12\gamma(c^{\prime}c^{\prime}+c^{\prime})-\varphi(c,d)\\
\varphi(c,d)&=c^{\prime}d^{\prime}-\tfrac12\delta(d^{\prime}d^{\prime}+d^{\prime})-\varphi(d,e)\mathord{.}\\
\varphi(d,e)&=d^{\prime}e^{\prime}-\tfrac12\varepsilon(e^{\prime}e^{\prime}+e^{\prime})-\varphi(e,f)
\end{aligned}
\]

usw., bis hin zu

\[
\varphi(k,l)=k^{\prime}l^{\prime}-\tfrac12\lambda(l^{\prime}l^{\prime}+l^{\prime})-\varphi(l,1)
\]

Da offenbar $\varphi(l,1)=0$ ist, erhalten wir hieraus die Formel

\[
\begin{aligned}
\varphi(a,b)&=a^{\prime}b^{\prime}-b^{\prime}c^{\prime}+c^{\prime}d^{\prime}-d^{\prime}e^{\prime}+\text{usw.}\pm k^{\prime}l^{\prime}\\
&\quad-\tfrac12\beta(b^{\prime}b^{\prime}+b^{\prime})+\tfrac12\gamma(c^{\prime}c^{\prime}+c^{\prime})-\tfrac12\delta(d^{\prime}d^{\prime}+d^{\prime})\\
&\quad+\tfrac12\varepsilon(e^{\prime}e^{\prime}+e^{\prime})-\text{usw.}\mp\tfrac12\lambda(l^{\prime}l^{\prime}+l^{\prime})
\end{aligned}
\]

\Article{4}

Aus dem dritten Beweis folgt nun leicht, dass die Beziehung der Zahl $b$ zu $a$, sofern $a$ eine Primzahl ist, unmittelbar am Wert der Summe\SourceLeaf{73} $\varphi(a,2b)$ erkannt wird. Je nachdem, ob diese Summe gerade oder ungerade ist, ist $b$ ein quadratischer Rest von $a$ oder ein Nichtrest. Zu demselben Zweck kann auch die Summe $\varphi(a,b)$ selbst verwendet werden, allerdings mit der Einschränkung, dass der Fall eines ungeraden $b$ von dem eines geraden zu unterscheiden ist. Es gilt nämlich:

I.\quad Ist $b$ ungerade, so ist $b$ ein quadratischer Rest oder Nichtrest von $a$, je nachdem, ob $\varphi(a,b)$ gerade oder ungerade ist.

II.\quad Ist $b$ gerade, so gilt dieselbe Regel, wenn außerdem $a$ die Form $8n+1$ oder $8n+7$ hat; hat dagegen bei einem geraden Wert von $b$ der Modul $a$ die Form $8n+3$ oder $8n+5$, so ist die entgegengesetzte Regel anzuwenden: $b$ ist ein quadratischer Rest von $a$, wenn $\varphi(a,b)$ ungerade ist, dagegen ein Nichtrest, wenn $\varphi(a,b)$ gerade ist.

All dies folgt sehr leicht aus Artikel 4 des dritten Beweises.

\newpage
\Article{5}

\textit{Beispiel.} Ist die Beziehung der Zahl $103$ zur Primzahl $379$ gesucht, so haben wir zur Berechnung der Summe $\varphi(379,103)$:

\[
\begin{array}{r|r|l}
a=379&a^{\prime}=189&\\
b=103&b^{\prime}=51&\beta=3\\
c=70&c^{\prime}=35&\gamma=1\\
d=33&d^{\prime}=16&\delta=2\\
e=4&e^{\prime}=2&\varepsilon=8
\end{array}
\]

und damit

\[
\begin{aligned}
\varphi(379,103)&=9639-1785+560-32-3978+630-272+24\\
&=4786
\end{aligned}
\]

Also ist $103$ ein quadratischer Rest der Zahl $379$. Wollen wir stattdessen die Summe $(379,206)$ für denselben Zweck verwenden, so erhalten wir das folgende Schema:

\[
\begin{array}{r|r|l}
379&189&\\
206&103&1\\
173&86&1\\
33&16&5\\
8&4&4
\end{array}
\]

Hieraus ergibt sich

\SourceLeaf{74}%
\[
\begin{aligned}
\varphi(379,206)&=19467-8858+1376-64-5356+3741-680+40\\
&=9666
\end{aligned}
\]

Somit ist $103$ ein quadratischer Rest der Zahl $379$.

\Needspace{28\baselineskip}
\Article{6}

Um die Beziehung der Zahl $b$ zu $a$ zu entscheiden, brauchen die einzelnen Glieder der Summe $\varphi(a,b)$ nicht berechnet zu werden; es genügt zu wissen, wie viele von ihnen ungerade sind. Unsere Regel lässt sich daher auch so angeben:

Es sei wie oben $a=\beta b+c,\ b=\gamma c+d,\ c=\delta d+e$ usw., bis in der Folge der Zahlen $a,\ b,\ c,\ d,\ e$ usw. die Eins erreicht ist. Man setze $[\frac12a]=a^{\prime},\ [\frac12b]=b^{\prime},\ [\frac12c]=c^{\prime}$ usw. Ferner sei $\mu$ die Anzahl der ungeraden Zahlen in der Folge $a^{\prime},b^{\prime},c^{\prime}$ usw., auf die unmittelbar eine ungerade Zahl folgt, und $\nu$ die Anzahl der ungeraden Zahlen in der Folge $\beta,\gamma,\delta$ usw., denen in der Folge $b^{\prime},c^{\prime},d^{\prime}$ usw. jeweils eine Zahl der Form $4n+1$ oder $4n+2$ entspricht. Dann ist $b$ ein quadratischer Rest oder Nichtrest von $a$, je nachdem, ob $\mu+\nu$ gerade oder ungerade ist. Ausgenommen ist allein der Fall, dass zugleich $b$ gerade ist und $a$ die Form $8n+3$ oder $8n+5$ hat; hier gilt die entgegengesetzte Regel.

In unserem Beispiel folgt in der Folge $a^{\prime},b^{\prime},c^{\prime},d^{\prime},e^{\prime}$ zweimal unmittelbar auf eine ungerade Zahl wieder eine ungerade; also ist $\mu=2$; in der Folge $\beta^{\prime},\gamma^{\prime},\delta^{\prime},\varepsilon^{\prime}$ kommen zwar zwei ungerade Zahlen vor, ihnen entsprechen jedoch in der Folge $b^{\prime},c^{\prime},d^{\prime},e^{\prime}$ Zahlen der Form $4n+3$, so dass $\nu=0$ ist. Damit ist $\mu+\nu$ gerade, und folglich ist $103$ ein quadratischer Rest der Zahl $379$.

\BookRule{42mm}

\clearpage
\def\BookRunningTitle{Theorie der biquadratischen Reste}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{de-paper-four-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\clearpage\thispagestyle{empty}\SourceLeaf{75}
\pdfbookmark[0]{Theorie der biquadratischen Reste: Erste Abhandlung}{de-paper-four-title}\hypertarget{de-paper-four-title}{}\zlabel{de-paper-four-title}
\begin{center}
\vspace*{.55in}{\large THEORIE\par}
\bigskip{\Large DER BIQUADRATISCHEN RESTE\par}
\vspace{.4in}{\large ERSTE ABHANDLUNG\par}
\vspace{.6in}VON\par
\bigskip{\large CARL FRIEDRICH GAUSS\par}
\vspace{.35in}{\small DER KÖNIGLICHEN GESELLSCHAFT AM 5. APRIL 1825 VORGELEGT.\par}
\vspace{.55in}\rule{.9\linewidth}{.3pt}\par
\smallskip{\small Commentationes societatis regiae scientiarum Gottingensis recentiores. Vol. \textsc{vi}.\par}
{\small Göttingen \textsc{mdcccxxviii}.\par}
\smallskip\rule{.9\linewidth}{.3pt}
\end{center}

\clearpage
\SourceLeaf{77}%
\begin{center}
{\large THEORIE DER BIQUADRATISCHEN RESTE.\par}
\bigskip ERSTE ABHANDLUNG.
\end{center}
\BookRule{28mm}

\Article{1}
Die Theorie der quadratischen Reste lässt sich auf wenige grundlegende Sätze zurückführen, die zu den schönsten Kleinodien der höheren Arithmetik gehören. Bekanntlich wurden sie zunächst durch induktive Beobachtung leicht entdeckt und dann auf vielfältige Weise so bewiesen, dass nichts mehr zu wünschen übrig bleibt.

Die Theorie der kubischen und biquadratischen Reste verlangt dagegen eine sehr viel tiefere Untersuchung. Als wir 1805 begannen, sie zu erforschen, fanden wir neben den Ergebnissen, die gleichsam an der Schwelle liegen, einige besondere Sätze, die sowohl durch ihre Einfachheit als auch durch die Schwierigkeit ihrer Beweise sehr bemerkenswert sind. Bald erkannten wir jedoch, dass die bis dahin verwendeten Prinzipien der Arithmetik keineswegs ausreichen, um die allgemeine Theorie zu begründen. Diese verlangt vielmehr notwendig, das Gebiet der höheren Arithmetik gleichsam unendlich viele Male zu erweitern. Was darunter zu verstehen ist, wird in der Fortsetzung dieser Untersuchungen völlig deutlich werden. Sobald wir dieses neue Gebiet betreten hatten, eröffnete uns die induktive Beobachtung sogleich einen Zugang zu den einfachsten Sätzen, die die gesamte Theorie umfassen. Ihre Beweise lagen aber so tief verborgen, dass sie erst nach vielen vergeblichen Versuchen schließlich ans Licht gebracht werden konnten.

Da wir nun daran gehen, diese Studien zu veröffentlichen, beginnen wir mit der Theorie der biquadratischen Reste. In dieser ersten Abhandlung\space\SourceLeaf{78}%
 werden wir diejenigen Untersuchungen darlegen, die sich schon diesseits des erweiterten Gebiets der Arithmetik abschließen ließen. Sie bahnen gleichsam den Weg dorthin und tragen zugleich einige neue Entwicklungen zur Theorie der Kreisteilung bei.

\Article{2}
Den Begriff des biquadratischen Restes haben wir in Artikel 115 der \emph{Disquisitiones Arithmeticae} eingeführt: Eine ganze Zahl $a$, positiv oder negativ, heißt biquadratischer Rest der ganzen Zahl $p$, wenn $a$ modulo $p$ einer vierten Potenz kongruent sein kann, und biquadratischer Nichtrest, wenn keine solche Kongruenz besteht. In allen folgenden Untersuchungen setzen wir, sofern wir nicht ausdrücklich etwas anderes sagen, voraus, dass der Modul $p$ eine ungerade positive Primzahl ist und dass $a$ nicht durch $p$ teilbar ist, da sich alle übrigen Fälle sehr leicht auf diesen zurückführen lassen.

\Article{3}
Offenbar ist jeder biquadratische Rest von $p$ auch quadratischer Rest derselben Zahl, und somit jeder quadratische Nichtrest auch biquadratischer Nichtrest. Dieser Satz lässt sich auch umkehren, wenn $p$ eine Primzahl der Form $4n+3$ ist. Ist nämlich in diesem Fall $a$ ein quadratischer Rest von $p$, so setzen wir $a\equiv bb\; (\mathrm{mod.}\,p)$. Dabei ist $b$ entweder quadratischer Rest von $p$ oder Nichtrest. Im ersten Fall setzen wir $b\equiv cc$, woraus $a\equiv c^4$ folgt; also ist $a$ ein biquadratischer Rest von $p$. Im zweiten Fall ist $-b$ ein quadratischer Rest von $p$ (denn $-1$ ist Nichtrest jeder Primzahl der Form $4n+3$). Setzt man $-b\equiv cc$, so folgt wie zuvor $a\equiv c^4$, und $a$ ist ein biquadratischer Rest von $p$. Zugleich sieht man leicht, dass die Kongruenz $x^4\equiv a\; (\mathrm{mod.}\,p)$ in diesem Fall außer $x\equiv c$ und $x\equiv-c$ keine weiteren Lösungen hat. Da diese unmittelbar einleuchtenden Sätze die gesamte Theorie der biquadratischen Reste für Primzahlmoduln der Form $4n+3$ erschöpfen, schließen wir solche Moduln ganz aus unserer Untersuchung aus und beschränken diese auf Primzahlmoduln der Form $4n+1$.

\Article{4}
Ist also $p$ eine Primzahl der Form $4n+1$, so lässt sich der Satz des vorigen Artikels nicht umkehren: Es kann quadratische Reste geben, die nicht zugleich biquadratische Reste sind. Dies geschieht, wenn ein quadratischer Rest dem Quadrat eines quadratischen Nichtrestes kongruent ist. Setzt man nämlich $a\equiv bb$, wobei $b$ ein quadratischer \SourceLeaf{79}%
Nichtrest von $p$ ist, und könnte die Kongruenz $x^4\equiv a$ durch einen Wert $x\equiv c$ erfüllt werden, so wäre $c^4\equiv bb$, also das Produkt $(cc-b)(cc+b)$ durch $p$ teilbar. Dann müsste $p$ entweder den Faktor $cc-b$ oder den anderen Faktor $cc+b$ teilen; das heißt, entweder $+b$ oder $-b$ wäre quadratischer Rest von $p$ und folglich wären es beide (da $-1$ ein quadratischer Rest ist), entgegen der Voraussetzung.

Man könnte also alle ganzen Zahlen, die nicht durch $p$ teilbar sind, auf drei Klassen verteilen: Die erste enthielte die biquadratischen Reste, die zweite diejenigen biquadratischen Nichtreste, die zugleich quadratische Reste sind, und die dritte die quadratischen Nichtreste. Offenbar genügt es, nur die Zahlen $1,2,3\dotsfive p-1$ so einzuteilen. Die Hälfte würde zur dritten Klasse gehören, während sich die andere Hälfte auf die erste und zweite Klasse verteilen würde.

\newpage\Article{5}
Es ist jedoch besser, vier Klassen folgendermaßen festzulegen.

Es sei $A$ die Sammlung aller biquadratischen Reste von $p$ zwischen $1$ und $p-1$, einschließlich der Grenzen, und $e$ ein beliebig gewählter quadratischer Nichtrest von $p$. Ferner sei $B$ die Sammlung der kleinsten positiven Reste der Produkte $eA$ modulo $p$, und $C,D$ seien entsprechend die Sammlungen der kleinsten positiven Reste der Produkte $eeA$, $e^3A$ modulo $p$. Dann sind offenbar die einzelnen Zahlen in $B$ voneinander verschieden, ebenso diejenigen in $C$ und diejenigen in $D$; die Null kann unter keiner dieser Zahlen vorkommen. Ferner sind alle Zahlen in $A$ und $C$ quadratische Reste von $p$, alle Zahlen in $B$ und $D$ hingegen quadratische Nichtreste. Daher kann keine der Sammlungen $A,C$ eine Zahl mit $B$ oder $D$ gemeinsam haben. Aber auch $A$ und $C$ können keine Zahl gemeinsam haben, ebenso wenig $B$ und $D$. Nehmen wir nämlich an,

I. eine Zahl aus $A$, etwa $a$, komme auch in $C$ vor und sei dort aus dem ihr kongruenten Produkt $eea^{\prime}$ entstanden, wobei $a^{\prime}$ eine Zahl aus $A$ ist. Man setze $a\equiv\alpha^4$, $a^{\prime}\equiv\alpha^{\prime4}$ und wähle eine ganze Zahl $\Theta$ so, dass $\Theta\alpha^{\prime}\equiv1$ gilt. Dann ist $ee\alpha^{\prime4}\equiv\alpha^4$, und durch Multiplikation mit $\Theta^4$ folgt

\[
ee\equiv\alpha^4\Theta^4
\]

Also wäre $ee$ ein biquadratischer Rest und somit $e$ ein quadratischer Rest, entgegen der Voraussetzung.

\SourceLeaf{80}%
II. Nimmt man ebenso an, eine Zahl gehöre zu beiden Sammlungen $B,D$ und sei aus den Produkten $ea$, $e^3a^{\prime}$ entstanden, wobei $a,a^{\prime}$ Zahlen aus $A$ sind, so würde aus der Kongruenz $ea\equiv e^3a^{\prime}$ die Kongruenz $a\equiv eea^{\prime}$ folgen. Man hätte also eine Zahl, die aus dem Produkt $eea^{\prime}$ entsteht und sowohl zu $C$ als auch zu $A$ gehört, was wir gerade als unmöglich erwiesen haben.

Ferner lässt sich leicht beweisen, dass \emph{alle} quadratischen Reste von $p$ zwischen $1$ und $p-1$, einschließlich der Grenzen, notwendig entweder in $A$ oder in $C$ vorkommen und alle quadratischen Nichtreste von $p$ zwischen diesen Grenzen notwendig entweder in $B$ oder in $D$. Denn

I. Jeder solche quadratische Rest, der zugleich biquadratischer Rest ist, liegt nach Voraussetzung in $A$.

II. Einen quadratischen Rest $h$ (kleiner als $p$), der zugleich biquadratischer Nichtrest ist, schreibe man als $\equiv gg$, wobei $g$ ein quadratischer Nichtrest ist. Man wähle eine ganze Zahl $\gamma$ so, dass $e\gamma\equiv g$ gilt. Dann ist $\gamma$ ein quadratischer Rest von $p$, den wir als $\equiv kk$ schreiben. Daraus folgt

\[
h\equiv gg\equiv ee\gamma\gamma\equiv eek^4
\]

Da der kleinste Rest von $k^4$ in $A$ liegt, muss die Zahl $h$, die durch Multiplikation dieses Restes mit $ee$ entsteht, in $C$ liegen.

III. Es bezeichne $h$ einen quadratischen Nichtrest von $p$ zwischen $1$ und $p-1$. Man ermittle zwischen denselben Grenzen eine ganze Zahl $g$ so, dass $eg\equiv h$ gilt. Dann ist $g$ ein quadratischer Rest und liegt daher entweder in $A$ oder in $C$. Im ersten Fall findet sich $h$ offenbar unter den Zahlen $B$, im zweiten unter den Zahlen $D$.

Aus alledem folgt, dass sich sämtliche Zahlen $1,2,3\dotsfive p-1$ so auf die vier Listen $A,B,C,D$ verteilen, dass jede in einer davon vorkommt; jede Liste muss daher $\tfrac14(p-1)$ Zahlen enthalten. Bei dieser Einteilung stehen die Zahlen, die zu $A$ und $C$ gehören, durch das Wesen dieser Klassen fest. Die Unterscheidung zwischen $B$ und $D$ ist dagegen insofern beliebig, als sie von der Wahl der Zahl $e$ abhängt, die selbst immer zu $B$ gehört. Wählt man an ihrer Stelle eine Zahl aus $D$, so werden die Klassen $B,D$ vertauscht.

\Article{6}
Da $-1$ ein quadratischer Rest von $p$ ist, setzen wir $-1\equiv ff\; (\mathrm{mod.}\,p)$. Die vier Wurzeln der Kongruenz $x^4\equiv1$ sind dann $1,f,-1,-f$. Ist also\space%
\SourceLeaf{81}%
a ein biquadratischer Rest von $p$, etwa $\equiv\alpha^4$, so sind die vier Wurzeln der Kongruenz $x^4\equiv a$ die Zahlen $\alpha,f\alpha,-\alpha,-f\alpha$, die offenbar paarweise inkongruent sind. Sammelt man also die kleinsten positiven Reste der vierten Potenzen $1,16,81,256\dotsfour(p-1)^4$, so sind immer je vier gleich. Man erhält somit $\tfrac14(p-1)$ verschiedene biquadratische Reste, die die Sammlung $A$ bilden. Sammelt man die kleinsten Reste der vierten Potenzen nur bis $(\tfrac12p-\tfrac12)^4$, so kommt jeder zweimal vor.

\Article{7}
Das Produkt zweier biquadratischer Reste ist offenbar ein biquadratischer Rest: Multipliziert man zwei Zahlen der Klasse $A$, so gehört der kleinste positive Rest ihres Produkts wieder zu dieser Klasse. Ebenso liegen die kleinsten Reste der Produkte einer Zahl aus $B$ mit einer Zahl aus $D$ oder einer Zahl aus $C$ mit einer Zahl aus $C$ in $A$.

In $B$ liegen die Reste der Produkte $A.B$ und $C.D$; in $C$ diejenigen der Produkte $A.C$, $B.B$ und $D.D$; und schließlich in $D$ diejenigen der Produkte $A.D$ und $B.C$.

Die Beweise sind so unmittelbar, dass es genügt, einen anzudeuten. Es seien etwa $c$ und $d$ Zahlen aus $C$ und $D$, und es sei $c\equiv eea$, $d\equiv e^3a^{\prime}$, wobei $a,a^{\prime}$ Zahlen aus $A$ bezeichnen. Dann ist $e^4aa^{\prime}$ ein biquadratischer Rest, sein kleinster Rest gehört also zu $A$. Für das Produkt gilt $cd$\relax$\equiv e.e^4aa^{\prime}$; sein kleinster Rest liegt daher in $B$.

Nun lässt sich auch leicht entscheiden, zu welcher Klasse ein Produkt mehrerer Faktoren gehört. Gibt man den Klassen $A,B,C,D$ entsprechend die Charaktere $0,1,2,3$, so ist der Charakter des Produkts entweder die Summe der Charaktere der einzelnen Faktoren oder deren kleinster Rest modulo $4$.

\Article{8}
Es schien lohnend, diese elementaren Sätze ohne die Theorie der Potenzreste zu entwickeln. Zieht man diese heran, so lässt sich alles noch sehr viel leichter beweisen.

\Needspace{16\baselineskip}Es sei $g$ eine primitive Wurzel für den Modul $p$, also eine Zahl, bei der in der Folge der Potenzen $g,gg,g^3\dotsfour$ keine vor $g^{p-1}$ modulo $p$ der Einheit kongruent ist. Dann stimmen die kleinsten positiven Reste der Zahlen $1,g,gg,g^3\dotsfour g^{p-2}$, von ihrer Reihenfolge abgesehen, mit $1,2,3\dotsfive p-1$ überein und verteilen sich folgendermaßen auf vier Klassen:

\SourceLeaf{82}%
\[
\begin{array}{c|l}
\text{zu}&\text{kleinste Reste der Zahlen}\\\hline
A&1,\ g^4,g^8,g^{12}\dotsfive g^{p-5}\\
B&g,\ g^5,g^9,g^{13}\dotsfive g^{p-4}\\
C&gg,g^6,g^{10},g^{14}\dotsfive g^{p-3}\\
D&g^3,g^7,g^{11},g^{15}\dotsfive g^{p-2}
\end{array}
\]

Daraus ergeben sich alle vorhergehenden Sätze unmittelbar.

So wie hier die Zahlen $1,2,3\dotsfour p-1$ auf vier Klassen verteilt wurden, deren Sammlungen wir mit $A,B,C,D$ bezeichnen, kann man \emph{jede} ganze Zahl, die nicht durch $p$ teilbar ist, nach ihrem kleinsten Rest modulo $p$ einer dieser Klassen zuordnen.

\Article{9}
Wir bezeichnen mit $f$ den kleinsten Rest der Potenz $g^{\frac14(p-1)}$ modulo $p$. Da $ff\equiv g^{\frac12(p-1)}\equiv-1$ gilt (\emph{Disquis. Arithm.}, Artikel 62), hat das Zeichen $f$ hier offenbar dieselbe Bedeutung wie in Artikel 6. Die Potenz $g^{\frac14\lambda(p-1)}$, wobei $\lambda$ eine positive ganze Zahl bezeichnet, ist also modulo $p$ der Zahl $1,f,-1,-f$ kongruent, je nachdem $\lambda$ entsprechend die Form $4m,4m+1,4m+2,4m+3$ hat oder der kleinste Rest von $g^\lambda$ entsprechend in $A,B,C,D$ liegt. Dies gibt ein sehr einfaches Kriterium dafür, welcher Klasse eine gegebene Zahl $h$, die nicht durch $p$ teilbar ist, zuzuordnen ist: $h$ gehört zu $A,B,C$ oder $D$, je nachdem die Potenz $h^{\frac14(p-1)}$ modulo $p$ der Zahl $1,f,-1$ oder $-f$ kongruent ist.

Als Folgerung ergibt sich, dass $-1$ stets zur Klasse $A$ gehört, wenn $p$ die Form $8n+1$ hat, und zur Klasse $C$, wenn $p$ die Form $8n+5$ hat. Ein von der Theorie der Potenzreste unabhängiger Beweis dieses Satzes lässt sich leicht aus dem gewinnen, was wir in Artikel 115, III der \emph{Disquisitiones Arithmeticae} gezeigt haben.

\Article{10}
Da \emph{alle} primitiven Wurzeln für den Modul $p$ aus den Resten der Potenzen $g^\lambda$ hervorgehen, wenn man für $\lambda$ alle zu $p-1$ teilerfremden Zahlen nimmt, sieht man leicht, dass diese Wurzeln gleichmäßig auf $B$ und $D$ verteilt sind, wobei die Basis $g$ stets in $B$ liegt. Wählt man anstelle von $g$ eine andere primitive Wurzel aus $B$ als Basis, so bleibt die Einteilung dieselbe; wählt man dagegen eine primitive Wurzel aus $D$ als Basis, so werden die Klassen $B$ und $D$ vertauscht.

\SourceLeaf{83}%
Beruht die Einteilung auf dem Kriterium des vorigen Artikels, so hängt die Unterscheidung zwischen $B$ und $D$ davon ab, welche Wurzel der Kongruenz $xx\equiv-1\; (\mathrm{mod.}\,p)$ wir als charakteristische Zahl $f$ wählen.

\Article{11}
Damit sich die feineren Untersuchungen, die wir nun beginnen, leichter durch Beispiele veranschaulichen lassen, geben wir hier die Konstruktion der Klassen für alle Moduln unter $100$ an. Für jeden haben wir die kleinste primitive Wurzel gewählt.

\[
\begin{gathered}
p=5\\
g=2,\ f=2\\[3pt]
\begin{array}{c|l}
A&1\\
B&2\\
C&4\\
D&3
\end{array}
\end{gathered}
\]

\[
\begin{gathered}
p=13\\
g=2,\ f=8\\[3pt]
\begin{array}{c|l}
A&1,3,9\\
B&2,5,6\\
C&4,10,12\\
D&7,8,11
\end{array}
\end{gathered}
\]

\[
\begin{gathered}
p=17\\
g=3,\ f=13\\[3pt]
\begin{array}{c|l}
A&1,4,13,16\\
B&3,5,12,14\\
C&2,8,9,15\\
D&6,7,10,11
\end{array}
\end{gathered}
\]

\[
\begin{gathered}
p=29\\
g=2,\ f=12\\[3pt]
\begin{array}{c|l}
A&1,7,16,20,23,24,25\\
B&2,3,11,14,17,19,21\\
C&4,5,6,9,13,22,28\\
D&8,10,12,15,18,26,27
\end{array}
\end{gathered}
\]

\SourceLeaf{84}%
\[
\begin{gathered}
p=37\\
g=2,\ f=31\\[3pt]
\begin{array}{c|l}
A&1,7,9,10,12,16,26,33,34\\
B&2,14,15,18,20,24,29,31,32\\
C&3,4,11,21,25,27,28,30,36\\
D&5,6,8,13,17,19,22,23,35
\end{array}
\end{gathered}
\]

\[
\begin{gathered}
p=41\\
g=6,\ f=32\\[3pt]
\begin{array}{c|l}
A&1,4,10,16,18,23,25,31,37,40\\
B&6,14,15,17,19,22,24,26,27,35\\
C&2,5,8,9,20,21,32,33,36,39\\
D&3,7,11,12,13,28,29,30,34,38
\end{array}
\end{gathered}
\]

\[
\begin{gathered}
p=53\\
g=2,\ f=30\\[3pt]
\begin{array}{c|l}
A&1,10,13,15,16,24,28,36,42,44,46,47,49\\
B&2,3,19,20,26,30,31,32,35,39,41,45,48\\
C&4,6,7,9,11,17,25,29,37,38,40,43,52\\
D&5,8,12,14,18,21,22,23,27,33,34,50,51
\end{array}
\end{gathered}
\]

\[
\begin{gathered}
p=61\\
g=2,\ f=11\\[3pt]
\begin{array}{c|l}
A&1,9,12,13,15,16,20,22,25,34,42,47,56,57,58\\
B&2,7,18,23,24,26,30,32,33,40,44,50,51,53,55\\
C&3,4,5,14,19,27,36,39,41,45,46,48,49,52,60\\
D&6,8,10,11,17,21,28,29,31,35,37,38,43,54,59
\end{array}
\end{gathered}
\]

\[
\begin{gathered}
p=73\\
g=5,\ f=27\\[3pt]
\begin{array}{c|l}
A&1,2,4,8,9,16,18,32,36,37,41,55,57,64,65,69,71,72\\
B&5,7,10,14,17,20,28,33,34,39,40,45,53,56,59,63,66,68\\
C&3,6,12,19,23,24,25,27,35,38,46,48,49,50,54,61,67,70\\
D&11,13,15,21,22,26,29,30,31,42,43,44,47,51,52,58,60,62
\end{array}
\end{gathered}
\]

\SourceLeaf{85}%
\[
\begin{gathered}
p=89\\
g=3,\ f=34\\[3pt]
\begin{array}{c|l}
A&1,2,4,8,11,16,22,25,32,39,44\mathpunct{.}\,45,\\
&50,57,64,67,73,78,81,85,87,88\\
B&3,6,7,12,14,23,24,28,33,41,43,46,\\
&48,56,61,65,66,75,77,82,83,86\\
C&5,9,10,17,18,20,21,34,36,40,42,47,\\
&49,53,55,68,69,71,72,79,80,84\\
D&13,15\mathpunct{.}\,19,26,27,29\mathpunct{.}\,30,31,35,37,38\mathpunct{.}\,51,\\
&52,54,58,59,60,62,63,70,74,76
\end{array}
\end{gathered}
\]

\[
\begin{gathered}
p=97\\
g=5,\ f=22\\[3pt]
\begin{array}{c|l}
A&1,4,6,9,16,22,24,33,35,36,43,47,\\
&50,54,61,62,64,73,75,81,88,91,93,96\\
B&5,13,14,17,19,20,21,23,29,30,41,45,\\
&52,56,67,68,74,76,77,78,80,83,84,92\\
C&2,3,8,11,12,18,25,27,31,32,44,48,\\
&49,53,65\mathpunct{.}\,66,70,72,79,85,86,89,94,95\\
D&7,10,15,26,28,34,37,38,39\mathpunct{.}\,40,42,46,\\
&51,55,57,58,59,60,63,69,71,82,87,90
\end{array}
\end{gathered}
\]

\Article{12}
Da $2$ quadratischer Rest aller Primzahlen der Form $8n+1$, hingegen Nichtrest aller Primzahlen der Form $8n+5$ ist, liegt für Primzahlmoduln der ersten Form $2$ in der Klasse $A$ oder $C$, für Moduln der zweiten Form dagegen in $B$ oder $D$. Der Unterschied zwischen $B$ und $D$ ist nicht wesentlich, da er allein von der Wahl der Zahl $f$ abhängt; daher lassen wir die Moduln der Form $8n+5$ vorerst beiseite. Durch eine \emph{induktive Untersuchung} der Moduln der Form $8n+1$ finden wir, dass $2$ zu $A$ gehört für $p=73,89,113,233,257,281,337,353$ usw.; dagegen gehört $2$ zu $C$ für $p=17,41,97,137,193,241,313,401,409,433,449,457$ usw.

Da ferner für einen Primzahlmodul der Form $8n+1$ die Zahl $-1$ ein biquadratischer Rest ist, gehört $-2$ offenbar stets zur selben Klasse wie $+2$.

\clearpage
\SourceLeaf{86}%
\Article{13}
Vergleicht man die Beispiele des vorigen Artikels miteinander, so scheint sich zumindest auf den ersten Blick kein einfaches Kriterium anzubieten, das die ersten Moduln von den zweiten unterscheidet. Dennoch gibt es \emph{zwei} solche Kriterien, die sich durch besondere Eleganz und Einfachheit auszeichnen. Die folgenden Überlegungen werden den Weg zu einem von ihnen bahnen.

Der Modul $p$ lässt sich als Primzahl der Form $8n+1$ auf genau eine Weise in der Form $aa+2bb$ darstellen (\emph{Disquiss. Arithm.}, Artikel 182, II). Dabei setzen wir voraus, dass die Wurzeln $a,b$ positiv genommen werden. Offenbar ist $a$ ungerade und $b$ gerade; wir setzen $b=2^\lambda c$, wobei $c$ ungerade ist. Nun bemerken wir:

I. Da $p\equiv aa\ (\mathrm{mod.}\ c)$ gilt, ist $p$ ein quadratischer Rest von $c$ und somit auch von jedem der Primfaktoren, in die $c$ zerlegt wird. Umgekehrt sind nach dem Fundamentaltheorem diese einzelnen Primfaktoren quadratische Reste von $p$, und damit ist auch ihr Produkt $c$ ein quadratischer Rest von $p$. Da dies auch für die Zahl $2$ gilt, ist $b$ offenbar ein quadratischer Rest von $p$, und somit sind $bb$ und auch $-bb$ biquadratische Reste.

II. Daher muss $-2bb$ zu derselben Klasse gehören wie die Zahl $2$. Da $aa\equiv-2bb$ gilt, liegt $2$ offenbar in der Klasse $A$ oder in der Klasse $C$, je nachdem $a$ ein quadratischer Rest von $p$ oder ein quadratischer Nichtrest ist.

III. Nehmen wir nun an, $a$ sei in seine Primfaktoren zerlegt. Diejenigen der Form $8m+1$ oder $8m+7$ seien mit $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$ usw. bezeichnet, diejenigen der Form $8m+3$ oder $8m+5$ mit $\varbeta,\varbeta^{\prime},\varbeta^{\prime\prime}$ usw.; die Anzahl der letzteren sei $=\mu$. Da $p\equiv2bb\ (\mathrm{mod.}\ a)$ gilt, ist $p$ ein quadratischer Rest derjenigen Primfaktoren von $a$, deren quadratischer Rest $2$ ist, also der Faktoren $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$ usw.; dagegen ist es ein quadratischer Nichtrest derjenigen Faktoren, deren quadratischer Nichtrest $2$ ist, also der Faktoren $\beta,\beta^{\prime},\beta^{\prime\prime}$ usw. Umgekehrt sind daher nach dem Fundamentaltheorem die einzelnen $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$ usw. quadratische Reste von $p$, die einzelnen $\beta,\beta^{\prime},\beta^{\prime\prime}$ usw. hingegen quadratische Nichtreste. Wir schließen also, dass das Produkt $a$ ein quadratischer Rest von $p$ oder ein Nichtrest ist, je nachdem $\mu$ gerade oder ungerade ist.

IV. Man bestätigt leicht, dass das Produkt aller $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$ usw. die Form $8m+1$ oder $8m+7$ hat und dass dies auch für das Produkt aller $\beta,\beta^{\prime},\beta^{\prime\prime}$ usw. gilt, wenn deren Anzahl gerade ist. In diesem Fall muss also auch das Produkt $a$ die Form $8m+1$ oder $8m+7$ haben. Ist dagegen beim Produkt aller $\beta,\beta^{\prime},\beta^{\prime\prime}$ usw.\space%
\SourceLeaf{87}%
die Anzahl der Faktoren ungerade, so hat es die Form $8m+3$ oder $8m+5$, und dasselbe gilt in diesem Fall auch für das Produkt $a$.

Aus alledem ergibt sich der elegante Satz:

\emph{Hat $a$ die Form $8m+1$ oder $8m+7$, so liegt die Zahl $2$ in $A$; hat dagegen $a$ die Form $8m+3$ oder $8m+5$, so liegt die Zahl $2$ in $C$.}

\Needspace{11\baselineskip}\begingroup\rightskip=0pt plus1fil\relax Dies bestätigen die Beispiele des vorigen Artikels. Die ersten Moduln werden nämlich folgendermaßen zerlegt: \mbox{$73=1+2\pdot36$}, \mbox{$89=81+2\pdot4$}, \mbox{$113=81+2\pdot16$}, \mbox{$233=225+2\pdot4$}, \mbox{$257=225+2\pdot16$}, \mbox{$281=81+2\pdot100$}, \mbox{$337=49+2\pdot144$}, \mbox{$353=225+2\pdot64$}; die zweiten dagegen folgendermaßen: \mbox{$17=9+2\pdot4$}, \mbox{$41=9+2\pdot16$}, \mbox{$97=25+2\pdot36$}, \mbox{$137=9+2\pdot64$}, \mbox{$193=121+2\pdot36$}, \mbox{$241=169+2\pdot36$}, \mbox{$313=25+2\pdot144$}, \mbox{$401=9+2\pdot196$}, \mbox{$409=121+2\pdot144$}, \mbox{$433=361+2\pdot36$}, \mbox{$449=441+2\pdot4$}, \mbox{$457=169+2\pdot144$}.\par\endgroup

\Article{14}
Die Zerlegung der Zahl $p$ in ein Quadrat und das Doppelte eines Quadrats hat einen so bemerkenswerten Zusammenhang mit der Einteilung der Zahl $2$ ergeben, dass es lohnend scheint zu untersuchen, ob die Zerlegung in zwei Quadrate, die bekanntlich auch für $p$ möglich ist, vielleicht zu einem ähnlichen Ergebnis führt. Hier stehen daher die Zerlegungen der Zahlen $p$, für die $2$ zur folgenden Klasse gehört:
\[
\begin{array}{c|c}
A&C\\\hline
9+64&1+16\\
25+64&25+16\\
49+64&81+16\\
169+64&121+16\\
1+256&49+144\\
25+256&225+16\\
81+256&169+144\\
289+64&1+400\\
&9+400\\
&289+144\\
&49+400\\
&441+16
\end{array}
\]

\SourceLeaf{88}%
Zunächst bemerken wir, dass von den beiden Quadraten, in die $p$ zerlegt wird, eines ungerade sein muss, das wir $=aa$ setzen, und das andere gerade, das wir $=bb$ setzen. Da $aa$ die Form $8n+1$ hat, entsprechen den Werten von $b$, die das Doppelte einer ungeraden Zahl sind, offenbar Werte von $p$ der Form $8n+5$. Diese bleiben hier bei unserer induktiven Untersuchung ausgeschlossen, da für sie die Zahl $2$ in der Klasse $B$ oder $D$ läge. Für Werte von $p$ der Form $8n+1$ muss hingegen $b$ durch vier teilbar sein. Wenn wir der induktiven Beobachtung vertrauen dürfen, die die angegebene Tabelle vor Augen führt, so gehört die Zahl $2$ zur Klasse $A$ für alle Moduln, bei denen $b$ die Form $8n$ hat, und zur Klasse $C$ für alle Moduln, bei denen $b$ die Form $8n+4$ hat. Dieser Satz verlangt jedoch eine sehr viel tiefere Untersuchung als derjenige, den wir im vorigen Artikel gewonnen haben. Seinem Beweis müssen mehrere vorbereitende Untersuchungen darüber vorausgehen, in welcher Reihenfolge die Zahlen der Sammlungen $A,B,C,D$ aufeinanderfolgen.

\Article{15}
Wir bezeichnen die Anzahl der Zahlen aus $A$, auf die unmittelbar eine Zahl aus $A,B,C,D$ folgt, entsprechend mit $(00),(01),(02),(03)$; ebenso die Anzahl der Zahlen aus $B$, auf die eine Zahl aus $A,B,C,D$ folgt, entsprechend mit $(10),(11),(12),(13)$. Entsprechend seien in $C$ jeweils $(20),(21),(22),(23)$ Zahlen und in $D$ jeweils $(30),(31),(32),(33)$ Zahlen enthalten, auf die eine Zahl aus $A,B,C,D$ folgt. Wir wollen diese sechzehn Anzahlen a priori bestimmen. Damit die Leser die allgemeinen Überlegungen leichter mit Beispielen vergleichen können, erschien es zweckmäßig, hier die Zahlenwerte der Einträge des Schemas $(S)$
\[
\begin{array}{llll}
(00),&(01),&(02),&(03)\\
(10),&(11),&(12),&(13)\\
(20).&(21),&(22),&(23)\\
(30),&(31),&(32),&(33)
\end{array}
\]
für jeden Modul anzugeben, dessen Klasseneinteilung wir in Artikel 11 angegeben haben.

\[
\begin{array}{c|c|c|c}
\begin{gathered}
p=5\\[3pt]
\begin{array}{l}
0,1,0\mathpunct{.}\,0\\
0,0,0,1\\
0,0,0,0\\
0,0,1,0
\end{array}
\end{gathered}&
\begin{gathered}
p=13\\[3pt]
\begin{array}{l}
0,1,2,0\\
1,1,0,1\\
0,1,0,1\\
1,0,1,1
\end{array}
\end{gathered}&
\begin{gathered}
p=17\\[3pt]
\begin{array}{l}
0,2,1,0\\
2,0,1,1\\
1,1,1,1\\
0,1,1,2
\end{array}
\end{gathered}&
\begin{gathered}
p=29\\[3pt]
\begin{array}{l}
2\mathpunct{.}\,3,0\mathpunct{.}\,2\\
1,1,2,3\\
2,1,2\mathpunct{.}\,1\\
1,2,3,1
\end{array}
\end{gathered}
\end{array}
\]

\SourceLeaf{89}%
\[
\begin{array}{c|c|c|c}
\begin{gathered}
p=37\\[3pt]
\begin{array}{l}
2,1,2,4\\
2,2,4,1\\
2,2,2,2\\
2,4,1,2
\end{array}
\end{gathered}&
\begin{gathered}
p=41\\[3pt]
\begin{array}{l}
0,4,3,2\\
4,2,2,2\\
3,2,3,2\\
2,2,2,4
\end{array}
\end{gathered}&
\begin{gathered}
p=53\\[3pt]
\begin{array}{l}
2,3,6,2\\
4,4,2,3\\
2,4,2,4\\
4,2,3,4
\end{array}
\end{gathered}&
\begin{gathered}
p=61\\[3pt]
\begin{array}{l}
4,3,2,6\\
3,3,6,3\\
4,3,4,3\\
3,6,3,3
\end{array}
\end{gathered}
\end{array}
\]

\[
\begin{array}{c|c|c}
\begin{gathered}
p=73\\[3pt]
\begin{array}{l}
5,6,4,2\\
6,2,5,5\\
4,5,4,5\\
2,5,5,6
\end{array}
\end{gathered}&
\begin{gathered}
p=89\\[3pt]
\begin{array}{l}
3,8,6,4\\
8,4,5,5\\
6,5,6,5\\
4,5,5,8
\end{array}
\end{gathered}&
\begin{gathered}
p=97\\[3pt]
\begin{array}{l}
2,6,7,8\\
6,8,5,5\\
7,5,7,5\\
8,5,5,6
\end{array}
\end{gathered}
\end{array}
\]

Da sich die Moduln der Formen $8n+1$ und $8n+5$ unterschiedlich verhalten, müssen wir sie getrennt behandeln. Wir beginnen mit den ersten.

\Needspace{14\baselineskip}\Article{16}
Das Zeichen $(00)$ gibt an, auf wie viele verschiedene Weisen die Gleichung $\alpha+1=\alpha^{\prime}$ erfüllt werden kann, wobei $\alpha,\alpha^{\prime}$ beliebige Zahlen aus $A$ bezeichnen. Für einen Modul der Form $8n+1$, wie wir ihn hier voraussetzen, gehören $\alpha^{\prime}$ und $p-\alpha^{\prime}$ zu derselben Sammlung. Daher können wir eleganter sagen, $(00)$ bezeichne die Anzahl der verschiedenen Möglichkeiten, die Gleichung $1+\alpha+\alpha^{\prime}=p$ zu erfüllen. Offenbar kann an die Stelle dieser Gleichung auch die Kongruenz $1+\alpha+\alpha^{\prime}\equiv0\ (\mathrm{mod.}\ p$ treten.

Ebenso
\begin{center}
\begin{minipage}{\linewidth}
bezeichnet $(01)$ die Anzahl der Lösungen der Kongruenz $1+\alpha+\beta\equiv0\ (\mathrm{mod.}\ p)$\par
$(02)$ die Anzahl der Lösungen der Kongruenz $1+\alpha+\gamma\equiv0$\par
$(03)$ die Anzahl der Lösungen der Kongruenz $1+\alpha+\delta\equiv0$\par
$(11)$ die Anzahl der Lösungen der Kongruenz $1+\beta+\beta^{\prime}\equiv0$ usw.
\end{minipage}
\end{center}
Dabei bezeichnen $\beta$ und $\beta^{\prime}$ beliebige Zahlen aus $B$, $\gamma$ Zahlen aus $C$ und $\delta$ Zahlen aus $D$. Daraus erhalten wir unmittelbar die folgenden sechs Gleichungen:
\[
\begin{gathered}
(01)=(10),\quad(02)=(20),\quad(03)=(30),\\
(12)=(21),\quad(13)=(31),\quad(23)=(32)
\end{gathered}
\]

Aus jeder gegebenen Lösung der Kongruenz $1+\alpha+\beta\equiv0$ erhält man eine Lösung von $1+\delta+\delta^{\prime}\equiv0$, indem man für $\delta$ die Zahl zwischen $1\dotsfour p-1$\space%
\SourceLeaf{90}%
wählt, die $\beta\delta\equiv1$ erfüllt (sie gehört offenbar zu $D$), und für $\delta^{\prime}$ den kleinsten positiven Rest des Produkts $\alpha\delta$ (der ebenfalls zu $D$ gehört). Ebenso ist der Rückweg von einer gegebenen Lösung von $1+\delta+\delta^{\prime}\equiv0$ zu einer Lösung von $1+\alpha+\beta\equiv0$ möglich: Man wählt $\beta$ so, dass $\beta\delta\equiv1$ gilt, und setzt zugleich $\alpha\equiv\beta\delta^{\prime}$. Beide Kongruenzen haben also gleich viele Lösungen, das heißt $(01)=(33)$.

Ebenso leiten wir aus der Kongruenz $1+\alpha+\gamma\equiv0$ die Kongruenz $\gamma^{\prime}+\gamma^{\prime\prime}+1\equiv0$ her, wenn wir $\gamma^{\prime}$ aus $C$ so wählen, dass $\gamma\gamma^{\prime}\equiv1$ gilt, und $\gamma^{\prime\prime}$ aus derselben Sammlung kongruent zum Produkt $\alpha\gamma^{\prime}$. Daraus folgt leicht, dass diese beiden Kongruenzen gleich viele Lösungen haben, also $(02)=(22)$.

Ebenso erhalten wir aus $1+\alpha+\delta\equiv0$ die Kongruenz $\beta+\beta^{\prime}+1\equiv0$, wenn wir $\beta,\beta^{\prime}$ so wählen, dass $\beta\delta\equiv1$, $\beta\alpha\equiv\beta^{\prime}$ gilt. Damit ist $(03)=(11)$.

Schließlich gewinnen wir aus $1+\beta+\gamma\equiv0$ auf dieselbe Weise sowohl $\delta+1+\beta^{\prime}\equiv0$ als auch $\gamma^{\prime}+\delta^{\prime}+1\equiv0$ und schließen daraus $(12)=(13)=(23)$.

Wir haben somit zwischen unseren sechzehn Unbekannten elf Gleichungen erhalten, sodass sich die Unbekannten auf fünf reduzieren und das Schema $S$ folgendermaßen geschrieben werden kann:
\[
\begin{array}{llll}
h,&i,&k,&l\\
i,&l,&m,&m\\
k,&m,&k,&m\\
l,&m,&m,&i
\end{array}
\]

Drei weitere Bedingungsgleichungen lassen sich leicht hinzufügen. Auf jede Zahl aus $A$, mit Ausnahme der letzten, $p-1$, muss eine Zahl aus einer der Sammlungen $A,B,C$ oder $D$ folgen. Also gilt
\[
(00)+(01)+(02)+(03)=2n-1
\]
und ebenso
\[
\begin{aligned}
(10)+(11)+(12)+(13)&=2n\\
(20)+(21)+(22)+(23)&=2n\\
(30)+(31)+(32)+(33)&=2n
\end{aligned}
\]
In den gerade eingeführten Zeichen ergeben die ersten drei Gleichungen:
\[
\begin{aligned}
h+i+k+l&=2n-1\\
i+l+2m&=2n\\
k+m&=n
\end{aligned}
\]

\SourceLeaf{91}%
Die vierte wird mit der zweiten identisch. Mithilfe dieser Gleichungen lassen sich drei Unbekannte eliminieren, womit alle sechzehn bereits auf zwei reduziert sind.

\Article{17}
Um sie vollständig zu bestimmen, untersuchen wir zweckmäßig die Anzahl der Lösungen der Kongruenz
\[
1+\alpha+\varbeta+\gamma\equiv0\ (\mathrm{mod.}\ p)
\]
wobei $\alpha,\varbeta,\gamma$ beliebige Zahlen aus $A,B,C$ bezeichnen. Offenbar ist der Wert $\alpha=p-1$ nicht zulässig, da $\varbeta+\gamma\equiv0$ nicht gelten kann. Setzt man für $\alpha$ nacheinander die übrigen Werte ein, so erhält man $h,i,k,l$ Werte von $1+\alpha$, die entsprechend zu $A,B,C,D$ gehören. Für jeden \emph{gegebenen} Wert von $1+\alpha$ in $A$, etwa $1+\alpha=\alpha^{0}$, hat die Kongruenz $\alpha^{0}+\varbeta+\gamma\equiv0$ so viele Lösungen wie $1+\varbeta^{\prime}+\gamma^{\prime}\equiv0$ (man setze $\varbeta\equiv\alpha^{0}\varbeta^{\prime}$, $\gamma\equiv\alpha^{0}\gamma^{\prime}$), also $(12)=m$ Lösungen. Ebenso hat für jeden gegebenen Wert von $1+\alpha$ in $B$, etwa $1+\alpha=\varbeta^{0}$, die Kongruenz $\varbeta^{0}+\varbeta+\gamma\equiv0$ so viele Lösungen wie $1+\alpha^{\prime}+\varbeta^{\prime}\equiv0$ (man setze $\varbeta\equiv\varbeta^{0}\alpha^{\prime}$, $\gamma\equiv\varbeta^{0}\varbeta^{\prime}$), also $(01)=i$ Lösungen. Entsprechend lässt sich für jeden gegebenen Wert von $1+\alpha$ in $C$, etwa $1+\alpha=\gamma^{0}$, die Kongruenz $\gamma^{0}+\varbeta+\gamma\equiv0$ auf so viele verschiedene Weisen lösen wie $1+\delta+\alpha^{\prime}\equiv0$ (man setze $\varbeta\equiv\gamma^{0}\delta$, $\gamma\equiv\gamma^{0}\alpha^{\prime}$); die Anzahl der Lösungen ist also $(03)=l$. Schließlich hat für jeden gegebenen Wert von $1+\alpha$ in $D$, etwa $1+\alpha=\delta^{0}$, die Kongruenz $\delta^{0}+\varbeta+\gamma\equiv0$ so viele Lösungen wie $1+\gamma^{\prime}+\delta^{\prime}\equiv0$ (man setze $\varbeta\equiv\delta^{0}\gamma^{\prime}$, $\gamma\equiv\delta^{0}\delta^{\prime}$), also $(23)=m$ Lösungen. Zählt man alles zusammen, so hat die Kongruenz $1+\alpha+\varbeta+\gamma\equiv0$ offenbar
\[
hm+ii+kl+lm
\]
verschiedene Lösungen.

\begingroup\rightskip=0pt plus1fil\relax Ganz ebenso erhalten wir, wenn für $\beta$ nacheinander die einzelnen Zahlen aus $B$ eingesetzt werden, dass die Summe $1+\beta$ entsprechend $(10),(11),(12),(13)$ oder $i,l,m,m$ Werte annimmt, die zu $A,B,C,D$ gehören. Für jeden \emph{gegebenen} Wert von $1+\beta$ aus diesen Sammlungen hat die Kongruenz $1+\beta+\alpha+\gamma\equiv0$ entsprechend $(02),(31),(20),(13)$ oder $k,m,k,m$ verschiedene Lösungen. Die Gesamtzahl aller Lösungen ist damit
\SourceLeaf{92}%
\[
=ik+lm+km+mm
\]
Zum selben Wert gelangen wir, wenn wir die Rechnung auf die Werte der Summe $1+\gamma$ gründen.\par\endgroup

\Article{18}
Aus diesen beiden Ausdrücken für dieselbe Anzahl ergibt sich die Gleichung
\[
0=hm+ii+kl-ik-km-mm
\]
und daraus durch Elimination von $h$ mithilfe von $h=2m-k-1$
\[
0=(k-m)^2+ii+kl-ik-kk-m
\]
Die letzten beiden Gleichungen aus Artikel 16 liefern $k=\frac12(l+i)$. Setzt man diesen Wert ein, so wird $ii+kl-ik-kk$ zu $\frac14(l-i)^2$, und die vorige Gleichung geht nach Multiplikation mit $4$ über in
\[
0=4(k-m)^2+(l-i)^2-4m
\]
Da $4m=2(k+m)-2(k-m)=2n-2(k-m)$ gilt, folgt
\[
2n=4(k-m)^2+2(k-m)+(l-i)^2
\]
oder
\[
8n+1=(4(k-m)+1)^2+4(l-i)^2
\]
Setzen wir also
\[
4(k-m)+1=a,\quad2l-2i=b
\]
so haben wir
\[
p=aa+bb
\]

Bekanntlich lässt sich $p$ auf genau eine Weise in zwei Quadrate zerlegen, wobei das ungerade als $aa$ und das gerade als $bb$ zu nehmen ist. Damit sind $aa,bb$ vollständig bestimmte Zahlen. Aber auch $a$ selbst ist vollständig bestimmt: Die Quadratwurzel ist positiv oder negativ zu nehmen, je nachdem die positive Wurzel die Form $4M+1$ oder $4M+3$ hat. Über die Bestimmung des Vorzeichens von $b$ werden wir gleich sprechen.

\Needspace{14\baselineskip}Verbindet man diese neuen Gleichungen mit den drei letzten Gleichungen aus Artikel 16, so sind die fünf Zahlen $h,i,k,l,m$ durch $a,b$ und $n$ folgendermaßen vollständig bestimmt:
\SourceLeaf{93}%
\[
\begin{aligned}
8h&=4n-3a-5\\
8i&=4n+a-2b-1\\
8k&=4n+a-1\\
8l&=4n+a+2b-1\\
8m&=4n-a+1
\end{aligned}
\]

Wollen wir anstelle von $n$ lieber den Modul $p$ einführen, so hat das Schema $S$, dessen einzelne Einträge zur Vermeidung von Brüchen mit $16$ multipliziert sind, folgende Gestalt:
\[
\begin{array}{l|l|l|l}
p-6a-11&p+2a-4b-3&p+2a-3&p+2a+4b-3\\
p+2a-4b-3&p+2a+4b-3&p-2a+1&p-2a+1\\
p+2a-3&p-2a+1&p+2a-3&p-2a+1\\
p+2a+4b-3&p-2a+1&p-2a+1&p+2a-4b-3
\end{array}
\]

\Article{19}\begingroup\postdisplaypenalty=10000\relax
Es bleibt zu zeigen, wie man das Vorzeichen für $b$ festlegt. In Artikel 10 haben wir bereits bemerkt, dass die Unterscheidung zwischen $B$ und $D$, die an sich nicht wesentlich ist, von der Wahl der Zahl $f$ abhängt. Für diese muss eine der beiden Wurzeln der Kongruenz $xx\equiv-1$ genommen werden, und die beiden Sammlungen werden vertauscht, wenn man statt der einen Wurzel die andere wählt. Das gerade angegebene Schema zeigt, dass eine entsprechende Vertauschung mit einem Wechsel des Vorzeichens von $b$ verbunden ist. Es lässt sich daher vorhersehen, dass zwischen dem Vorzeichen von $b$ und der Zahl $f$ ein Zusammenhang bestehen muss. Um ihn zu finden, bemerken wir zunächst: Bezeichnet $\mu$ eine nichtnegative ganze Zahl und nimmt man für $z$ alle Zahlen $1,2,3\dotsfour p-1$, so gilt modulo $p$ entweder $\Sigma z^\mu\equiv0$ oder $\Sigma z^\mu\equiv-1$, je nachdem $\mu$ nicht durch $p-1$ teilbar oder dadurch teilbar ist. Der letzte Teil des Satzes folgt daraus, dass für einen Wert von $\mu$, der durch $p-1$ teilbar ist, die Beziehung $z^\mu\equiv1$ gilt; den ersten Teil beweisen wir folgendermaßen. Bezeichnet $g$ eine primitive Wurzel, so stimmen alle $z$ mit den kleinsten Resten aller $g^y$ überein, wenn man für $y$ alle Zahlen $0,1,2,3\dotsfour p-2$ nimmt. Daher gilt $\Sigma z^\mu\equiv\Sigma g^{\mu\pdot y}$. Nun ist
\[
\begin{gathered}
\Sigma g^{\mu y}=\frac{g^{\mu(p-1)}-1}{g^\mu-1},\quad\text{also}\\
(g^\mu-1)\Sigma z^\mu\equiv g^{\mu(p-1)}-1\equiv0
\end{gathered}
\]
Für einen Wert von $\mu$, der nicht durch $p-1$ teilbar ist, kann $g^\mu$ nicht $1$ kongruent sein; das heißt, $g^\mu-1$ kann nicht durch $p$ teilbar sein. Daraus folgt $\Sigma z^\mu\equiv0$. Q. E. D.\par\endgroup

\SourceLeaf{94}%
Entwickelt man nun die Potenz $(z^4+1)^{\frac14(p-1)}$ nach dem Binomialtheorem, so ergibt der vorige Hilfssatz
\[
\Sigma(z^4+1)^{\frac14(p-1)}\equiv-2\ (\mathrm{mod.}\ p)
\]
Die kleinsten Reste aller $z^4$ liefern aber sämtliche Zahlen in $A$, wobei jede viermal vorkommt. Unter den kleinsten Resten von $z^4+1$ haben wir daher
\[
\begin{array}{rl}
4(00)&\text{zu }A\\
4(01)&\text{zu }B\\
4(02)&\text{zu }C\\
4(03)&\text{zu }D
\end{array}
\]
zu diesen Klassen gehörige, und vier sind $=0$ (nämlich für $z^4\equiv p-1$). Aus den Kriterien für die Sammlungen $A,B,C,D$ folgt
\[
\begin{aligned}
\Sigma(z^4+1)^{\frac14(p-1)}\equiv{}&4(00)+4f(01)\\
&-4(02)-4f(03)
\end{aligned}
\]
und damit
\[
-2\equiv4(00)+4f(01)-4(02)-4f(03)
\]
oder, wenn man für $(00),(01)$ usw. die im vorigen Artikel gefundenen Werte einsetzt,
\[
-2\equiv-2a-2-2bf
\]
Wir schließen also, dass stets $a+bf\equiv0$ gelten muss, oder nach Multiplikation mit $f$
\[
b\equiv af
\]
Diese Kongruenz bestimmt das Vorzeichen von $b$, wenn die Zahl $f$ bereits gewählt ist, oder die Zahl $f$, wenn das Vorzeichen von $b$ anderweitig vorgeschrieben wird.

\clearpage
\Article{20}
Nachdem wir unsere Aufgabe für Moduln der Form $8n+1$ vollständig gelöst haben, wenden wir uns dem anderen Fall zu, in dem $p$ die Form $8n+5$ hat. Diesen können wir kürzer behandeln, da sich alle Überlegungen nur wenig von den vorangegangenen unterscheiden.

Da für einen solchen Modul $-1$ zur Klasse $C$ gehört, liegen die Ergänzungen der Zahlen aus den Sammlungen $A,B,C,D$ zur Summe $p$ jeweils in den Klassen $C,D,A,B$. Daraus folgt leicht, dass

\SourceLeaf{95}%
\begin{center}
\begin{tabular}{c|l}
das Zeichen&\shortstack{die Anzahl der Lösungen\\der Kongruenz bezeichnet}\\\hline
$(00)$&$1+\alpha+\gamma\equiv0$\\
$(01)$&$1+\alpha+\delta\equiv0$\\
$(02)$&$1+\alpha+\alpha^{\prime}\equiv0$\\
$(03)$&$1+\alpha+\beta\equiv0$\\
$(10)$&$1+\beta+\gamma\equiv0$\\
$(11)$&$1+\beta+\delta\equiv0$\\
$(12)$&$1+\beta+\alpha\equiv0$\\
$(13)$&$1+\beta+\beta^{\prime}\equiv0$\\
$(20)$&$1+\gamma+\gamma^{\prime}\equiv0$\\
$(21)$&$1+\gamma+\delta\equiv0$\\
$(22)$&$1+\gamma+\alpha\equiv0$\\
$(23)$&$1+\gamma+\beta\equiv0$\\
$(30)$&$1+\delta+\gamma\equiv0$\\
$(31)$&$1+\delta+\delta^{\prime}\equiv0$\\
$(32)$&$1+\delta+\alpha\equiv0$\\
$(33)$&$1+\delta+\beta\equiv0$
\end{tabular}
\end{center}
Daraus erhalten wir sofort sechs Gleichungen:
\[
\begin{gathered}
(00)=(22),\quad(01)=(32),\quad(03)=(12),\\
(10)=(23),\quad(11)=(33),\quad(21)=(30)
\end{gathered}
\]

Multiplizieren wir die Kongruenz $1+\alpha+\gamma\equiv0$ mit einer Zahl $\gamma^{\prime}$ aus der Sammlung $C$, die so gewählt ist, dass $\gamma\gamma^{\prime}\equiv1$, und setzen wir für $\gamma^{\prime\prime}$ den kleinsten Rest des Produkts $\alpha\gamma^{\prime}$, der offenbar ebenfalls zur Sammlung $C$ gehört, so ergibt sich $\gamma^{\prime}+\gamma^{\prime\prime}+1\equiv0$, woraus wir $(00)=(20)$ folgern.

Ganz ebenso erhalten wir die Gleichungen $(01)=(13)$, $(03)=(31)$, $(10)=(11)=(21)$.

Mit diesen elf Gleichungen können wir unsere sechzehn Unbekannten auf fünf zurückführen und das Schema $S$ so darstellen:
\[
\begin{array}{llll}
h,&i,&k,&l\\
m,&m,&l,&i\\
h,&m,&h,&m\\
m,&l,&i,&m
\end{array}
\]

\SourceLeaf{96}%
Außerdem haben wir die Gleichungen
\[
\begin{aligned}
(00)+(01)+(02)+(03)&=2n+1\\
(10)+(11)+(12)+(13)&=2n+1\\
(20)+(21)+(22)+(23)&=2n\\
(30)+(31)+(32)+(33)&=2n+1
\end{aligned}
\]
oder, mit den eben eingeführten Bezeichnungen, diese drei (I):
\[
\begin{aligned}
h+i+k+l&=2n+1\\
2m+i+l&=2n+1\\
h+m&=n
\end{aligned}
\]
Mit ihrer Hilfe können wir unsere Unbekannten somit bereits auf zwei zurückführen.

Die übrigen Gleichungen leiten wir aus der Anzahl der Lösungen der Kongruenz $1+\alpha+\beta+\gamma\equiv0$ her (auch hier bezeichnen $\alpha,\beta,\gamma$ unbestimmte Zahlen aus den Sammlungen $A,B,C$, jeweils in dieser Reihenfolge). Wir beachten \emph{erstens}, dass $1+\alpha$ jeweils $h,i,k,l$ Zahlen aus $A,B,C,D$ liefert und dass es für jeden gegebenen Wert von $\alpha$ in diesen vier Fällen jeweils $m,l,i,m$ Lösungen gibt. Die Gesamtzahl der Lösungen ist daher
\[
=hm+il+ik+lm
\]
\emph{Zweitens} liefert $1+\beta$ jeweils $m,m,l,i$ Zahlen aus $A,B,C,D$, und für jeden \emph{gegebenen} Wert von $\beta$ gibt es in diesen vier Fällen jeweils $h,m,h,m$ Lösungen. Die Gesamtzahl der Lösungen ist daher
\[
=hm+mm+hl+im
\]
Daraus leiten wir die Gleichung
\[
0=mm+hl+im-il-ik-lm
\]
her. Mit der aus (I) gewonnenen Gleichung $k=2m-h$ wird daraus
\[
0=mm+hl+hi-il-im-lm
\]
Aus den Gleichungen I haben wir außerdem $l+i=1+2h$, also
\[
\begin{aligned}
2i&=1+2h+(i-l)\\
2l&=1+2h-(i-l)
\end{aligned}
\]

\SourceLeaf{97}%
Setzen wir diese Werte in die vorangegangene Gleichung ein, so ergibt sich
\[
0=4mm-4m-1-8hm+4hh+(i-l)^2
\]
Ersetzen wir hier schließlich $4m$ durch $2(h+m)-2(h-m)$ oder, nach der letzten Gleichung in I, durch $2n-2(h-m)$, so erhalten wir
\[
0=4(h-m)^2-2n+2(h-m)-1+(i-l)^2
\]
und somit
\[
8n+5=(4(h-m)+1)^2+4(i-l)^2
\]
Setzen wir also
\[
4(h-m)+1=a,\quad2i-2l=b
\]
so wird
\[
p=aa+bb
\]

Da auch in diesem Fall $p$ nur auf eine einzige Weise in zwei Quadrate zerlegt werden kann, von denen eines gerade und das andere ungerade ist, sind $aa$ und $bb$ vollständig bestimmte Zahlen: Offenbar muss $aa$ gleich dem ungeraden Quadrat und $bb$ gleich dem geraden gesetzt werden. Außerdem ist das \emph{Vorzeichen} von $a$ so zu wählen, dass $a\equiv1\ (\mathrm{mod.}\ 4)$, und das Vorzeichen von $b$ so, dass $b\equiv af\ (\mathrm{mod.}\ p)$, wie sich durch ganz ähnliche Überlegungen wie im vorangegangenen Artikel leicht beweisen lässt.

Damit werden die fünf Zahlen $h,i,k,l,m$ durch $a,b$ und $n$ wie folgt bestimmt:
\[
\begin{aligned}
8h&=4n+a-1\\
8i&=4n+a+2b+3\\
8k&=4n-3a+3\\
8l&=4n+a-2b+3\\
8m&=4n-a+1
\end{aligned}
\]
Bevorzugen wir Ausdrücke durch $p$, so lauten die Einträge des Schemas $S$, mit $16$ multipliziert:
\[
\begin{array}{l|l|l|l}
p+2a-7&p+2a+4b+1&p-2a+1&p+2a-4b+1\\
p-2a-3&p-2a-3&p+2a-4b+1&p+2a+4b+1\\
p+2a-7&p-2a-3&p+2a-7&p-2a-3\\
p-2a-3&p+2a-4b+1&p+2a+4b+1&p-2a-3
\end{array}
\]

\SourceLeaf{98}%
\Article{21}
Nachdem wir unsere Aufgabe gelöst haben, kehren wir zur Hauptuntersuchung zurück und bestimmen nun vollständig die Sammlung, zu der die Zahl $2$ gehört.

I. Hat $p$ die Form $8n+1$, so wissen wir bereits, dass die Zahl $2$ entweder in der Sammlung $A$ oder in der Sammlung $C$ liegt. Im ersten Fall sieht man leicht, dass auch die Zahlen $\frac12(p-1)$, $\frac12(p+1)$ zu $A$ gehören, im zweiten dagegen zu $C$. Nun beachten wir, dass, wenn $\alpha$ und $\alpha+1$ aufeinanderfolgende Zahlen der Sammlung $A$ sind, auch $p-\alpha-1$, $p-\alpha$ solche Zahlen sind. Gleichbedeutend damit sind Zahlen der Sammlung $A$, auf die eine Zahl derselben Sammlung folgt, stets einander paarweise zugeordnet ($\alpha$ und $p-1-\alpha$). Ihre Anzahl, $(00)$, ist daher immer gerade, sofern nicht eine Zahl sich selbst zugeordnet ist, das heißt, sofern nicht $\frac12(p-1)$ zu $A$ gehört; in diesem Fall ist ihre Anzahl ungerade. Daraus folgern wir, dass $(00)$ ungerade ist, wenn $2$ zur Sammlung $A$ gehört, und gerade, wenn $2$ zu $C$ gehört. Wir haben aber
\[
16(00)=aa+bb-6a-11
\]
oder, wenn wir $a=4q+1$, $b=4r$ setzen (siehe Artikel 14),
\[
(00)=qq-q+rr-1
\]
Da $qq-q$ offenbar stets gerade ist, ist $(00)$ ungerade oder gerade, je nachdem, ob $r$ gerade oder ungerade ist. Somit gehört $2$ zu $A$ oder zu $C$, je nachdem, ob $b$ die Form $8m$ oder die Form $8m+4$ hat. Dies ist genau der Satz, den wir in Artikel 14 durch induktive Untersuchung gefunden haben.

II. Den anderen Fall, in dem $p$ die Form $8n+5$ hat, können wir ebenso vollständig behandeln. Die Zahl $2$ gehört hier entweder zu $B$ oder zu $D$. Man sieht leicht, dass im ersten Fall $\frac12(p-1)$ zu $B$ und $\frac12(p+1)$ zu $D$ gehört, im zweiten dagegen $\frac12(p-1)$ zu $D$ und $\frac12(p+1)$ zu $B$. Nun beachten wir: Ist $\beta$ eine Zahl aus $B$, auf die eine Zahl aus $D$ folgt, so liegt auch $p-\beta-1$ in $B$ und $p-\beta$ in $D$. Zahlen mit dieser Eigenschaft sind also stets paarweise einander zugeordnet. Ihre Anzahl, $(13)$, ist daher gerade, außer wenn eine von ihnen sich selbst zugeordnet ist, das heißt, wenn $\frac12(p-1)$ zu $B$ und $\frac12(p+1)$ zu $D$ gehört; dann ist $(13)$ ungerade. Daraus folgern wir, dass $(13)$ gerade ist, wenn $2$ zu $D$ gehört, und ungerade, wenn $2$ zu $B$ gehört. Wir haben aber
\[
16(13)=aa+bb+2a+4b+1
\]

\SourceLeaf{99}%
oder, wenn wir $a=4q+1$, $b=4r+2$ setzen,
\[
(13)=qq+q+rr+2r+1
\]
Somit ist $(13)$ ungerade, wenn $r$ gerade ist; umgekehrt ist $(13)$ gerade, wenn $r$ ungerade ist. Daraus folgern wir, dass $2$ zu $B$ gehört, wenn $b$ die Form $8m+2$ hat, und zu $D$, wenn $b$ die Form $8m+6$ hat.

Das Ergebnis dieser Untersuchungen lässt sich so aussprechen:

\emph{Die Zahl $2$ gehört zur Sammlung $A,B,C$ oder $D$, je nachdem, ob die Zahl $\frac12b$ die Form $4m$, $4m+1$, $4m+2$ oder $4m+3$ hat.}

\Article{22}
In den \emph{Disquisitiones Arithmeticae} haben wir die allgemeine Theorie der Kreisteilung und der Lösung der Gleichung $x^p-1=0$ dargelegt. Unter anderem haben wir gezeigt, dass, wenn $\mu$ ein Teiler der Zahl $p-1$ ist, die Funktion $\frac{x^p-1}{x-1}$ in $\mu$ Faktoren vom Grad $\frac{p-1}{\mu}$ mithilfe einer Hilfsgleichung vom Grad $\mu$ zerlegt werden kann. Neben der allgemeinen Theorie dieser Zerlegung haben wir in jenem Werk die besonderen Fälle $\mu=2$ oder $\mu=3$ in den Artikeln 356--358 gesondert betrachtet und gezeigt, wie man die Hilfsgleichung a priori angeben kann, also ohne das Schema der kleinsten Reste der Potenzen einer primitiven Wurzel zum Modul $p$ aufzustellen. Auch ohne unseren Hinweis werden aufmerksame Leser den sehr engen Zusammenhang zwischen dem nächsten Fall dieser Theorie, nämlich $\mu=4$, und den hier in den Artikeln 15--20 entwickelten Untersuchungen leicht erkennen. Mit ihrer Hilfe lässt sich auch dieser Fall ohne Schwierigkeit vollständig behandeln. Doch behalten wir uns diese Behandlung für eine andere Gelegenheit vor. Deshalb haben wir es vorgezogen, die Untersuchung in der vorliegenden Abhandlung in rein arithmetischer Form durchzuführen, ohne die Theorie der Gleichung $x^p-1=0$ irgendwie einzubeziehen. Stattdessen fügen wir als abschließende Zugabe noch einige neue, rein arithmetische Sätze hinzu, die mit dem bisher behandelten Gegenstand sehr eng zusammenhängen.

\clearpage
\Article{23}
Entwickelt man die Potenz $(x^4+1)^{\frac12(p-1)}$ nach dem Binomialtheorem, so treten drei Glieder auf, in denen der Exponent von $x$ durch $p-1$ teilbar ist, nämlich
\[
x^{2(p-1)},\quad Px^{p-1}\quad\text{und }1
\]
\SourceLeaf{100}%
wobei $P$ den mittleren Koeffizienten
\[
\frac{\frac12(p-1)\pdot\frac12(p-3)\pdot\frac12(p-5)\dotsfive\frac14(p+3)}{1\pdot2\pdot3\dotsfive\frac14(p-1)}
\]
bezeichnet. Setzen wir also für $x$ der Reihe nach die Zahlen $1,2,3\dotsfour p-1$ ein, so erhalten wir nach dem Hilfssatz in Artikel 19
\[
\Sigma(x^4+1)^{\frac12(p-1)}\equiv-2-P
\]
Beachten wir aber das in Artikel 19 Dargelegte und außerdem, dass die Zahlen der Sammlungen $A,B,C,D$, zur Potenz mit dem Exponenten $\frac12(p-1)$ erhoben, modulo $p$ jeweils zu den Zahlen $+1,-1,+1,-1$ kongruent sind, so sehen wir leicht, dass
\[
\Sigma(x^4+1)^{\frac12(p-1)}\equiv4(00)-4(01)+4(02)-4(03)
\]
und somit nach den Schemata am Ende der Artikel 18, 20
\[
\Sigma(x^4+1)^{\frac12(p-1)}\equiv-2a-2
\]
gilt. Der Vergleich dieser beiden Werte liefert einen besonders eleganten Satz: Wir haben
\[
P\equiv2a\ (\mathrm{mod.}\ p)
\]

Bezeichnen wir die vier Produkte
\[
\begin{array}{l}
1\pdot2\pdot3\mathpunct{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\frac14(p-1)\\
\frac14(p+3)\pdot\frac14(p+7)\pdot\frac14(p+11)\dotsfive\frac12(p-1)\\
\frac12(p+1)\pdot\frac12(p+3)\pdot\frac12(p+5)\dotsfive\frac34(p-1)\\
\frac14(3p+1)\pdot\frac14(3p+5)\pdot\frac14(3p+9)\dotsfive(p-1)
\end{array}
\]
jeweils mit $q,r,s,t$, so lässt sich der vorangegangene Satz als
\[
2a\equiv\frac rq\ (\mathrm{mod.}\ p)
\]
schreiben.

\Needspace{18\baselineskip}
Da jeder Faktor von $q$ seine Ergänzung zu $p$ in $t$ hat, gilt $q\equiv t\ (\mathrm{mod.}\ p)$, wenn die Anzahl der Faktoren gerade ist, also wenn $p$ die Form $8m+1$ hat, dagegen $q\equiv-t$, wenn die Anzahl der Faktoren ungerade ist oder $p$ die Form $8m+5$ hat. Ebenso gilt im ersten Fall $r\equiv s$, im zweiten $r\equiv-s$. In beiden Fällen gilt $qr\equiv st$, und da bekanntlich $qrst\equiv-1$, gilt $qqrr\equiv-1$,
\SourceLeaf{101}%
und somit $qr\equiv\pm f\ (\mathrm{mod.}\ p)$. Verbinden wir diese Kongruenz mit dem eben gefundenen Satz, so erhalten wir $rr\equiv\pm2af$ und daher nach den Artikeln \mbox{19, 20}
\[
2b\equiv\pm rr\ (\mathrm{mod.}\ p)\text{*)}
\]
\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotetext{und $\{(a\mp b)q\}^2\equiv a\equiv\left(\frac{r-qrr}{2}\right)^2$}\endgroup

Es ist sehr bemerkenswert, dass sich die Zerlegung der Zahl $p$ in zwei Quadrate durch völlig direkte Rechenoperationen finden lässt: Die Wurzel des ungeraden Quadrats ist der absolut kleinste Rest von $\frac r{2q}$, die Wurzel des geraden Quadrats dagegen der absolut kleinste Rest von $\frac12rr$ zum Modul $p$. Den Ausdruck $\frac r{2q}$, der für $p=5$ den Wert $=1$ hat, kann man für größere Werte von $p$ auch so schreiben:
\[
\frac{6\pdot10\pdot14\pdot18\dotsfive(p-3)}{2\pdot3\pdot4\pdot5\dotsfive\frac14(p-1)}
\]

Da wir aber außerdem wissen, mit welchem Vorzeichen diese Formel die Wurzel des ungeraden Quadrats liefert, nämlich mit demjenigen, durch das sie stets die Form $4m+1$ hat, verdient es besondere Aufmerksamkeit, dass bisher kein ähnliches allgemeines Kriterium für das Vorzeichen der Wurzel des geraden Quadrats gefunden werden konnte. Wer ein solches findet und uns mitteilt, dem werden wir sehr dankbar sein. Einstweilen erschien es angebracht, hier die Werte der Zahlen $a,b,f$ anzufügen, die sich für Werte von $p$ unter $200$ aus den kleinsten Resten der Ausdrücke $\frac r{2q}$, $\frac12rr$, $qr$ ergeben.

\SourceLeaf{102}%
\[
\begin{array}{r|r|r|r}
p&a&b&f\\\hline
5&+1&+2&2\\
13&-3&-2&5\\
17&+1&-4&13\\
29&+5&+2&12\\
37&+1&-6&31\\
41&+5&+4&9\\
53&-7&-2&23\\
61&+5&-6&11\\
73&-3&-8&27\\
89&+5&-8&34\\
97&+9&+4&22\\
101&+1&-10&91\\
109&-3&+10&33\\
113&-7&+8&15\\
137&-11&+4&37\\
149&-7&-10&44\\
157&-11&-6&129\\
173&+13&+2&80\\
181&+9&+10&162\\
193&-7&+12&81\\
197&+1&-14&183
\end{array}
\]
\BookRule{.28\linewidth}

\clearpage
\SourceLeaf{103}%
\thispagestyle{empty}
\pdfbookmark[0]{Theorie der biquadratischen Reste: Zweite Abhandlung}{de-paper-five-title}\hypertarget{de-paper-five-title}{}\zlabel{de-paper-five-title}
\begin{center}
\vspace*{.55in}{\large THEORIE\par}
\bigskip{\Large DER BIQUADRATISCHEN RESTE\par}
\vspace{.4in}{\large ZWEITE ABHANDLUNG\par}
\vspace{.6in}VON\par
\bigskip{\large CARL FRIEDRICH GAUSS\par}
\vspace{.35in}{\small DER KÖNIGLICHEN GESELLSCHAFT AM 15. APRIL 1831 VORGELEGT.\par}
\vspace{.55in}\rule{.9\linewidth}{.3pt}\par
\smallskip{\small Commentationes societatis regiae scientiarum Gottingensis recentiores. Vol. \textsc{vii}.\par}
{\small Göttingen \textsc{mdcccxxxii}.\par}
\smallskip\rule{.9\linewidth}{.3pt}
\end{center}

\clearpage
\SourceLeaf{105}%

\GaussNewcommand{\BookRunningTitle}{Theorie der biquadratischen Reste}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Artikel #1}{de-paper-five-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\begin{center}
\textbf{THEORIE DER BIQUADRATISCHEN RESTE.}\par
\bigskip ZWEITE ABHANDLUNG.
\end{center}
\BookRule{.16\linewidth}
\Article{24}
In der ersten Abhandlung ist alles, was zur biquadratischen Klassifikation der Zahl $+2$ erforderlich ist, vollständig behandelt worden. Wir denken uns nämlich alle durch den Modul $p$ (der als Primzahl der Form $4n+1$ vorausgesetzt wird) nicht teilbaren Zahlen auf vier Sammlungen $A,B,C,D$ verteilt, je nachdem sie zur Potenz mit dem Exponenten $\frac14(p-1)$ erhoben modulo $p$ zu $+1$, $+f$, $-1$, $-f$ kongruent werden; dabei bezeichnet $f$ eine der beiden Wurzeln der Kongruenz $ff\equiv-1\ (\mathrm{mod.}\ p)$. Wir haben gefunden, dass die Entscheidung, welcher Sammlung die Zahl $+2$ zuzurechnen ist, von der Zerlegung der Zahl $p$ in zwei Quadrate abhängt: Setzt man $p=aa+bb$, wobei $aa$ das ungerade und $bb$ das gerade Quadrat bezeichnet, und nimmt man ferner an, dass die \emph{Vorzeichen} von $a,b$ so gewählt sind, dass $a\equiv1\ (\mathrm{mod.}\ 4)$, $b\equiv af\ (\mathrm{mod.}\ p)$, so muss die Zahl $+2$ zur Sammlung $A,B,C,D$ gehören, je nachdem $\frac12b$ die Form $4n$, $4n+1$, $4n+2$, $4n+3$ hat.

Daraus folgt auch unmittelbar eine Regel zur Klassifikation der Zahl $-2$. Da $-1$ zur Klasse $A$ gehört, wenn $\frac12b$ gerade ist, im ungeraden Fall aber zur Klasse $C$, gehört nach dem Satz in Artikel 7 die Zahl $-2$ zur Klasse $A,B,C,D$, je nachdem $\frac12b$ die Form $4n$, $4n+3$, $4n+2$, $4n+1$ hat.

Diese Sätze lassen sich auch folgendermaßen ausdrücken:

\SourceLeaf{106}%
\begin{center}
\begin{tabular}{c|c|c}
Es gehört&$+2$&$-2$\\\hline
zur Sammlung&\multicolumn{2}{c}{wenn $b$ modulo $8$ kongruent ist zu}\\\hline
$A$&$0$&$0$\\
$B$&$2a$&$6a$\\
$C$&$4a$&$4a$\\
$D$&$6a$&$2a$
\end{tabular}
\end{center}

Man sieht leicht, dass die so ausgesprochenen Sätze nicht mehr von der Bedingung $a\equiv1\ (\mathrm{mod.}\ 4)$ abhängen, sondern auch dann gelten, wenn $a\equiv3\ (\mathrm{mod.}\ 4)$, sofern die andere Bedingung $af\equiv b\ (\mathrm{mod.}\ p)$ erhalten bleibt.

Ebenso leicht sieht man, dass sich der Inhalt dieser Sätze elegant in einer einzigen Formel zusammenfassen lässt, nämlich:
\begin{quote}\itshape Werden $a$ und $b$ positiv genommen, so gilt stets\end{quote}
\[
b^{\frac12ab}\equiv a^{\frac12ab}\,2^{\frac14(p-1)}\ (\mathrm{mod.}\ p)
\]

\Article{25}
Sehen wir nun, wie weit die induktive Untersuchung auf die Klassifikation der Zahl $3$ hinweist. Setzt man die Tabelle in Artikel 11 weiter fort (wobei stets die kleinste primitive Wurzel genommen wird), so zeigt sie, dass $+3$ gehört
\begin{center}zur Sammlung\end{center}
\[
\begin{array}{r|r|r||r|r|r||r|r|r||r|r|r}
\multicolumn{3}{c||}{A\ \text{für}}&\multicolumn{3}{c||}{B\ \text{für}}&\multicolumn{3}{c||}{C\ \text{für}}&\multicolumn{3}{c}{D\ \text{für}}\\
p&a&b&p&a&b&p&a&b&p&a&b\\
13&-3&+2&17&+1&-4&37&+1&-6&5&+1&+2\\
109&-3&+10&29&+5&+2&61&+5&-6&41&+5&-4\\
181&+9&+10&53&-7&+2&73&-3&-8&149&-7&+10\\
193&-7&-12&89&+5&-8&97&+9&+4&173&+13&+2\\
229&-15&+2&101&+1&+10&157&-11&-6&&&\\
277&+9&+14&113&-7&-8&241&-15&-4&&&\\
&&&137&-11&-4&&&&&&\\
&&&197&+1&-14&&&&&&\\
&&&233&+13&+8&&&&&&\\
&&&257&+1&-16&&&&&&\\
&&&269&+13&+10&&&&&&\\
&&&281&+5&+16&&&&&&\\
&&&293&+17&+2&&&&&&
\end{array}
\]

\SourceLeaf{107}%
Zumindest auf den ersten Blick erkennen wir keinen einfachen Zusammenhang zwischen den Werten der Zahlen $a,b$, denen dieselbe Sammlung entspricht. Bedenken wir aber, dass sich eine entsprechende Entscheidung in der Theorie der quadratischen Reste für die Zahl $-3$ durch eine einfachere Regel treffen lässt als für die Zahl $+3$, so besteht die Hoffnung auf einen ebenso günstigen Erfolg in der Theorie der biquadratischen Reste. Wir finden, dass $-3$ zur Sammlung gehört
\[
\begin{array}{r|r|r||r|r|r||r|r|r||r|r|r}
\multicolumn{3}{c||}{A\ \text{für}}&\multicolumn{3}{c||}{B\ \text{für}}&\multicolumn{3}{c||}{C\ \text{für}}&\multicolumn{3}{c}{D\ \text{für}}\\
p&a&b&p&a&b&p&a&b&p&a&b\\
37&+1&-6&5&+1&+2&13&-3&+2&29&+5&+2\\
61&+5&-6&17&+1&-4&73&-3&-8&41&+5&-4\\
157&-11&-6&89&+5&-8&97&+9&+4&53&-7&+2\\
193&-7&-12&113&-7&-8&109&-3&+10&101&+1&+10\\
&&&137&-11&-4&181&+9&+10&197&+1&-14\\
&&&149&-7&+10&229&-15&+2&269&+13&+10\\
&&&173&+13&+2&241&-15&-4&293&+17&+2\\
&&&233&+13&+8&277&+9&+14&&&\\
&&&257&+1&-16&&&&&&\\
&&&281&+5&+16&&&&&&
\end{array}
\]
Hier zeigt sich die induktiv gefundene Regel unmittelbar. Die Zahl $-3$ gehört nämlich zur Sammlung
\[
\begin{array}{ll}
A,&\text{wenn }b\text{ durch }3\text{ teilbar ist, d.\,h.\ }b\equiv0\ (\mathrm{mod.}\ 3)\\
B,&\text{wenn }a+b\text{ durch }3\text{ teilbar ist, d.\,h.\ }b\equiv2a\ (\mathrm{mod.}\ 3)\\
C,&\text{wenn }a\text{ durch }3\text{ teilbar ist, d.\,h.\ }a\equiv0\ (\mathrm{mod.}\ 3)\\
D,&\text{wenn }a-b\text{ durch }3\text{ teilbar ist, d.\,h.\ }b\equiv a\ (\mathrm{mod.}\ 3)
\end{array}
\]

\Article{26}
Wir finden, dass die Zahl $+5$ der folgenden Sammlung zuzurechnen ist:
\[
\begin{array}{ll}
A\text{ für }p=&101,\ 109,\ 149,\ 181,\ 269\\
B\text{ für }p=&13,\ 17,\ 73,\ 97,\ 157,\ 193,\ 197,\ 233,\ 277,\ 293\\
C\text{ für }p=&29,\ 41,\ 61,\ 89,\ 229,\ 241,\ 281\\
D\text{ für }p=&37,\ 53,\ 113,\ 137,\ 173,\ 257
\end{array}
\]
Betrachten wir die Werte der Zahlen $a,b$, die den einzelnen $p$ entsprechen, so erkennen wir die Regel hier ebenso leicht wie bei der Klassifikation der Zahl $-3$. Wir gelangen nämlich zur Sammlung

\SourceLeaf{108}%
\[
\begin{array}{ll}
A,&\text{wenn }b\equiv0\ (\mathrm{mod.}\ 5)\\
B,&\text{wenn }b\equiv a\\
C,&\text{wenn }a\equiv0\\
D,&\text{wenn }b\equiv4a
\end{array}
\]

Offenbar erfassen diese Regeln alle Fälle, denn für $b\equiv2a$ oder $b\equiv3a\ (\mathrm{mod.}\ 5)$ wäre $aa+bb\equiv0$, Q. E. A., da nach Voraussetzung $p$ eine von $5$ verschiedene Primzahl ist.

\Article{27}
Ebenso weist die induktive Untersuchung, auf die Zahlen $-7$, $-11$, $+13$, $+17$, $-19$, $-23$ angewandt und hinreichend weit fortgesetzt, auf folgende Regeln hin:
\begin{center}Für die Zahl $-7$\end{center}
\[
\begin{array}{c|l}
A&a\equiv0,\quad\text{oder }b\equiv0\ (\mathrm{mod.}\ 7)\\
B&b\equiv4a,\ \text{oder }b\equiv5a\\
C&b\equiv a,\quad\text{oder }b\equiv6a\\
D&b\equiv2a,\ \text{oder }b\equiv3a
\end{array}
\]

\begin{center}Für die Zahl $-11$.\end{center}
\[
\begin{array}{c|l}
A&b\equiv0,\ 5a,\ \text{oder }6a\ (\mathrm{mod.}\ 11)\\
B&b\equiv a,\ 3a\text{ oder }4a\\
C&a\equiv0,\ \text{oder }b\equiv2a\text{ oder }9a\\
D&b\equiv7a,\ 8a\text{ oder }10a
\end{array}
\]

\begin{center}Für die Zahl $+13$.\end{center}
\[
\begin{array}{c|l}
A&b\equiv0,\ 4a,\ 9a\ (\mathrm{mod.}\ 13)\\
B&b\equiv6a,\ 11a,\ 12a\\
C&a\equiv0;\ b\equiv3a,\ 10a\\
D&b\equiv a,\ 2a,\ 7a
\end{array}
\]

\begin{center}Für die Zahl $+17$.\end{center}
\[
\begin{array}{c|l}
A&a\equiv0;\ b\equiv0,\ a,\ 16a\ (\mathrm{mod.}\ 17)\\
B&b\equiv2a,\ 6a,\ 8a,\ 14a\\
C&b\equiv5a,\ 7a,\ 10a,\ 12a\\
D&b\equiv3a,\ 9a,\ 11a,\ 15a
\end{array}
\]

\SourceLeaf{109}%
\begin{center}Für die Zahl $-19$.\end{center}
\[
\begin{array}{c|l}
A&b\equiv0,\ 2a,\ 5a,\ 14a,\ 17a\ (\mathrm{mod.}\ 19)\\
B&b\equiv3a,\ 7a,\ 11a,\ 13a,\ 18a\\
C&a\equiv0;\ b\equiv4a,\ 9a,\ 10a,\ 15a\\
D&b\equiv a,\ 6a,\ 8a,\ 12a,\ 16a
\end{array}
\]

\begin{center}Für die Zahl $-23$.\end{center}
\[
\begin{array}{c|l}
A&a\equiv0;\ b\equiv0,\ 7a,\ 10a,\ 13a,\ 16a\ (\mathrm{mod.}\ 23)\\
B&b\equiv2a,\ 3a,\ 4a,\ 11a,\ 15a,\ 17a\\
C&b\equiv a,\ 5a,\ 9a,\ 14a,\ 18a,\ 22a\\
D&b\equiv6a,\ 8a,\ 12a,\ 19a,\ 20a,\ 21a
\end{array}
\]

\Article{28}
Die so durch induktive Untersuchung gewonnenen besonderen Sätze bestätigen sich, soweit diese Untersuchung fortgesetzt wird, und zeigen eine besonders schöne Gestalt der Kriterien. Vergleicht man sie aber miteinander, um allgemeine Schlüsse daraus zu ziehen, so bieten sich sogleich die folgenden Beobachtungen dar.

Die Kriterien dafür, welcher Sammlung die Primzahl $\pm q$ zuzurechnen ist (mit dem oberen oder unteren Vorzeichen, je nachdem $q$ die Form $4n+1$ oder $4n+3$ hat), hängen von den Formen der Zahlen $a,b$ ab, wenn man diese bezüglich des Moduls $q$ miteinander vergleicht. Es gilt nämlich:

\Needspace{11\baselineskip}
I. Ist $a\equiv0\ (\mathrm{mod.}\ q)$, so gehört $\pm q$ zu einer bestimmten Sammlung, und zwar zu $A$ für $q=7,\ 17,\ 23$ und zu $C$ für $q=3,\ 11,\ 13,\ 19$. Daraus entsteht die Vermutung, dass der erste Fall allgemein gilt, wenn $q$ die Form $8n\pm1$ hat, der zweite dagegen, wenn $q$ die Form $8n\pm3$ hat. Übrigens sind die Sammlungen $B$ und $D$ bereits ohne induktive Untersuchung ausgeschlossen, wenn der Wert von $a$ durch $q$ teilbar ist. Dann gilt $p\equiv bb\ (\mathrm{mod.}\ q)$, das heißt, $p$ ist ein quadratischer Rest von $q$, und daher muss nach dem Fundamentalsatz $\pm q$ ein quadratischer Rest von $p$ sein.

II. Ist dagegen $a$ nicht durch $q$ teilbar, so hängt das Kriterium vom Wert des Ausdrucks $\frac ba\ (\mathrm{mod.}\ q)$ ab. Dieser Ausdruck lässt zwar $q$ verschiedene Werte zu, nämlich $0,\ 1,\ 2,\ 3\dotsfour q-1$; hat aber $q$ die Form $4n+1$, so müssen die beiden
\SourceLeaf{110}%
Werte des Ausdrucks $\surd-1\ (\mathrm{mod.}\ q)$ ausgeschlossen werden. Diese können offenbar keine Werte des Ausdrucks $\frac ba\ (\mathrm{mod.}\ q)$ sein, da $p=aa+bb$ stets als eine von $q$ verschiedene Primzahl vorausgesetzt wird. Somit ist die Anzahl der zulässigen Werte des Ausdrucks $\frac ba\ (\mathrm{mod.}\ q)$ $=q-2$ für $q\equiv1\ (\mathrm{mod.}\ 4)$, während sie $=q$ für $q\equiv3\ (\mathrm{mod.}\ 4)$ bleibt.

Diese Werte verteilen sich nun auf vier Klassen: Einige, die wir unbestimmt mit $\alpha$ bezeichnen, entsprechen der Sammlung $A$, andere, mit $\beta$ bezeichnet, der Sammlung $B$, andere, $\gamma$, der Sammlung $C$, und schließlich die übrigen, $\delta$, der Sammlung $D$. Die Zahl $\pm q$ ist also der Sammlung $A,B,C,D$ zuzurechnen, je nachdem $b\equiv\alpha a$, $b\equiv\beta a$, $b\equiv\gamma a$, $b\equiv\delta a\ (\mathrm{mod.}\ q)$ gilt.

Doch das \emph{Gesetz} dieser Verteilung scheint tiefer verborgen, obwohl einige allgemeine Eigenschaften leicht zu erkennen sind. Die Anzahl der Werte ist in drei Klassen gleich, nämlich $=\frac14(q-1)$ oder $\frac14(q+1)$, während sie in einer (und zwar in derselben, die der Sammlung mit dem Kriterium $a\equiv0$ entspricht) um eins kleiner ist. Dadurch wird die Gesamtzahl der verschiedenen Kriterien für jede einzelne Sammlung gleich, nämlich $=\frac14(q-1)$ oder $\frac14(q+1)$. Ferner bemerken wir, dass $0$ stets in der ersten Klasse (unter den $\alpha$) vorkommt und dass die Ergänzungen der Zahlen $\alpha,\beta,\gamma,\delta$ zu $q$, also $q-\alpha$, $q-\beta$, $q-\gamma$, $q-\delta$, jeweils in der ersten, vierten, dritten und zweiten Klasse liegen. Schließlich sehen wir, dass die Werte der Ausdrücke $\frac1\alpha$, $\frac1\beta$, $\frac1\gamma$, $\frac1\delta\ (\mathrm{mod.}\ q)$ zur ersten, vierten, dritten und zweiten Klasse gehören, wenn das Kriterium $a\equiv0$ der Sammlung $A$ entspricht, dagegen jeweils zur dritten, zweiten, ersten und vierten Klasse, wenn sich das Kriterium $a\equiv0$ auf die Sammlung $C$ bezieht. Doch darauf beschränkt sich ungefähr, was sich durch induktive Untersuchung erreichen lässt, sofern wir uns nicht allzu kühn anmaßen wollen, das vorwegzunehmen, was später aus den eigentlichen Quellen geschöpft werden wird.

\Article{29}
Bevor wir weitergehen, ist zu bemerken, dass die Kriterien für Primzahlen (positiv genommen, wenn sie die Form $4n+1$ haben, negativ, wenn sie die Form $4n+3$ haben) zur Entscheidung für alle übrigen Zahlen ausreichen, sofern man den Satz aus Artikel 7 und die Kriterien für $-1$ und $\pm2$ hinzunimmt. Sucht man zum Beispiel Kriterien für die Zahl $+3$, so gelten die in Artikel 25 angegebenen Kriterien, die sich auf $-3$ beziehen, auch für $+3$, wenn $\frac12b$ gerade ist. Dagegen sind die Sammlungen $A,B,C,D$ mit den Sammlungen $C,D,A,B$ zu vertauschen, wenn $\frac12b$ ungerade ist. Daraus ergeben sich folgende Regeln:

\SourceLeaf{111}%
\begin{center}$+3$ gehört\end{center}
{\small
\[
\begin{array}{c|l}
\substack{\text{zur}\\\text{Sammlung}}&\text{wenn}\\
A&\begin{aligned}b\equiv0\ (\mathrm{mod.}\ 12);\\\text{oder zugleich }a\equiv0\ (\mathrm{mod.}\ 3),\ b\equiv2\ (\mathrm{mod.}\ 4)\end{aligned}\\
B&b\equiv8a\text{ oder }10a\ (\mathrm{mod.}\ 12)\\
C&\begin{aligned}b\equiv6a\ (\mathrm{mod.}\ 12);\\\text{oder zugleich }a\equiv0\ (\mathrm{mod.}\ 3),\ b\equiv0\ (\mathrm{mod.}\ 4)\end{aligned}\\
D&b\equiv2a\text{ oder }4a\ (\mathrm{mod.}\ 12)
\end{array}
\]
}

Ebenso erhält man die Kriterien für $\pm6$ durch Verbindung der Kriterien für $\mp2$ und $-3$, nämlich:
\begin{center}$+6$ gehört\end{center}
{\small
\[
\begin{array}{c|l}
\substack{\text{zur}\\\text{Sammlung}}&\text{wenn}\\
A&\begin{aligned}b\equiv0,\quad2a,22a\ (\mathrm{mod.}\ 24);\\\text{oder zugleich }a\equiv0\ (\mathrm{mod.}\ 3),\ b\equiv4a\ (\mathrm{mod.}\ 8)\end{aligned}\\
B&\begin{aligned}b\equiv4a,\quad6a,\quad8a\ (\mathrm{mod.}\ 24);\\\text{oder zugleich }a\equiv0\ (\mathrm{mod.}\ 3),\ b\equiv2a\ (\mathrm{mod.}\ 8)\end{aligned}\\
C&\begin{aligned}b\equiv10a,12a,14a\ (\mathrm{mod.}\ 24);\\\text{oder zugleich }a\equiv0\ (\mathrm{mod.}\ 3),\ b\equiv0\ (\mathrm{mod.}\ 8)\end{aligned}\\
D&\begin{aligned}b\equiv16a,18a,20a\ (\mathrm{mod.}\ 24);\\\text{oder zugleich }a\equiv0\ (\mathrm{mod.}\ 3),\ b\equiv6a\ (\mathrm{mod.}\ 8)\end{aligned}
\end{array}
\]
}

\begin{center}$-6$ dagegen gehört\end{center}
{\small
\[
\begin{array}{c|l}
\substack{\text{zur}\\\text{Sammlung}}&\text{wenn}\\
A&\begin{aligned}b\equiv0,\quad10a,14a\ (\mathrm{mod.}\ 24);\\\text{oder zugleich }a\equiv0\ (\mathrm{mod.}\ 3),\ b\equiv4a\ (\mathrm{mod.}\ 8)\end{aligned}\\
B&\begin{aligned}b\equiv4a,\quad8a,18a\ (\mathrm{mod.}\ 24);\\\text{oder zugleich }a\equiv0\ (\mathrm{mod.}\ 3),\ b\equiv6a\ (\mathrm{mod.}\ 8)\end{aligned}\\
C&\begin{aligned}b\equiv2a,12a,22a\ (\mathrm{mod.}\ 24);\\\text{oder zugleich }a\equiv0\ (\mathrm{mod.}\ 3),\ b\equiv0\ (\mathrm{mod.}\ 8)\end{aligned}\\
D&\begin{aligned}b\equiv6a,16a,20a\ (\mathrm{mod.}\ 24);\\\text{oder zugleich }a\equiv0\ (\mathrm{mod.}\ 3),\ b\equiv2a\ (\mathrm{mod.}\ 8)\end{aligned}
\end{array}
\]
}

Auf dieselbe Weise werden die Kriterien für die Zahl $+21$ aus den Kriterien für $-3$ und $-7$ zusammengestellt; die Kriterien für $-105$ aus denen für $-1$, $-3$, $+5$, $-7$ usw.

\Article{30}
Die induktive Untersuchung eröffnet somit eine überaus reiche Ernte besonderer Sätze, die mit dem Satz für die Zahl $2$ verwandt sind. Doch ein gemeinsames Band fehlt, strenge Beweise fehlen, da die Methode, mit der wir in der ersten Abhandlung die Behandlung der Zahl $2$ abgeschlossen haben, keine weitere Anwendung zulässt. Es gibt zwar verschiedene Methoden, mit denen sich Beweise für einzelne Fälle gewinnen ließen, insbesondere für diejenigen, die die Verteilung der quadratischen Reste auf die Sammlungen $A,C$ betreffen. Wir halten uns jedoch nicht bei ihnen auf, da eine allgemeine%
\SourceLeaf{112}%
, \emph{alle} Fälle umfassende Theorie unser Ziel sein muss. Nachdem wir im Jahr $1805$ begonnen hatten, dieser Frage unsere Überlegungen zu widmen, gelangten wir bald zu der Überzeugung, dass die eigentliche Quelle der allgemeinen Theorie in einer Erweiterung des Bereichs der Arithmetik zu suchen sei, wie wir bereits in Artikel 1 angedeutet haben.

Während sich die höhere Arithmetik bei den bisher behandelten Fragen allein mit reellen ganzen Zahlen befasst, erstrahlen die Sätze über biquadratische Reste erst dann in ihrer ganzen Einfachheit und eigentlichen Schönheit, wenn der Bereich der Arithmetik auf \emph{imaginäre} Größen ausgedehnt wird. Ohne Einschränkung bilden dann Zahlen der Form $a+bi$ ihren Gegenstand, wobei $i$ wie üblich die imaginäre Größe $\surd-1$ bezeichnet und $a,b$ uneingeschränkt alle reellen ganzen Zahlen zwischen $-\infty$ und $+\infty$ durchlaufen. Solche Zahlen werden wir \emph{komplexe ganze Zahlen} nennen; dabei werden die reellen Zahlen als eine darin enthaltene Art aufgefasst und den komplexen Zahlen nicht gegenübergestellt. Die vorliegende Abhandlung wird sowohl die elementare Lehre von den komplexen Zahlen als auch die ersten Anfänge der Theorie der biquadratischen Reste darstellen, deren allseitige Vollendung wir in einer nachfolgenden Fortsetzung unternehmen werden\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Wenigstens beiläufig ist hier noch zu bemerken, dass sich der so bestimmte Bereich besonders für die Theorie der biquadratischen Reste eignet. Die Theorie der kubischen Reste muss entsprechend auf die Betrachtung von Zahlen der Form $a+bh$ gegründet werden, wobei $h$ eine imaginäre Wurzel der Gleichung $h^3-1=0$ ist, etwa $h=-\frac12+\surd\frac34\pdot i$; ebenso wird die Theorie der Reste höherer Potenzen die Einführung anderer imaginärer Größen erfordern.}\endgroup.

\clearpage
\Article{31}
Zunächst führen wir einige Benennungen ein, die eine kürzere und klarere Darstellung ermöglichen.

Der Bereich der komplexen Zahlen $a+bi$ enthält
\begin{list}{}{\setlength{\leftmargin}{1.6em}\setlength{\labelwidth}{1.4em}\setlength{\labelsep}{.2em}}
\item[I.] die reellen Zahlen, bei denen $b=0$ gilt, und darunter je nach der Beschaffenheit von $a$
\begin{list}{}{\setlength{\leftmargin}{1.7em}\setlength{\labelwidth}{1.5em}\setlength{\labelsep}{.2em}}
\item[1)] die Null,
\item[2)] die positiven Zahlen,
\item[3)] die negativen Zahlen;
\end{list}
\item[II.] die imaginären Zahlen, bei denen $b$ von null verschieden ist. Hier unterscheiden wir wiederum
\begin{list}{}{\setlength{\leftmargin}{1.7em}\setlength{\labelwidth}{1.5em}\setlength{\labelsep}{.2em}}
\item[1)] imaginäre Zahlen ohne reellen Teil, also solche, bei denen $a=0$ gilt;
\item[2)] imaginäre Zahlen mit reellem Teil, wobei $b$ nicht null ist und auch $a=0$ nicht gilt.
\end{list}
\end{list}
Die ersteren kann man, wenn man will, rein imaginäre Zahlen, die letzteren gemischt imaginäre Zahlen nennen.

\SourceLeaf{113}%
In dieser Theorie verwenden wir vier Einheiten, $+1$, $-1$, $+i$, $-i$, die einfach positiv, negativ, positiv imaginär und negativ imaginär heißen sollen.

Die drei Produkte einer beliebigen komplexen Zahl mit $-1$, $+i$, $-i$ nennen wir ihre \emph{Gefährten} oder \emph{die ihr assoziierten Zahlen}. Mit Ausnahme der Null (die sich selbst assoziiert ist) sind also stets vier \emph{verschiedene} Zahlen einander assoziiert.

Dagegen nennen wir die Zahl, die aus einer komplexen Zahl durch Vertauschung von $i$ mit $-i$ entsteht, die zu ihr \emph{konjugierte} Zahl. Unter den imaginären Zahlen sind demnach stets zwei \emph{verschiedene} Zahlen konjugiert, während die reellen Zahlen sich selbst konjugiert sind, sofern man diese Benennung auf sie ausdehnen will.

Das Produkt einer komplexen Zahl mit der zu ihr konjugierten Zahl nennen wir die \emph{Norm} jeder der beiden. Bei einer reellen Zahl ist daher ihr Quadrat als ihre Norm anzusehen.

\Needspace{12\baselineskip}
Im Allgemeinen haben wir acht zusammenhängende Zahlen, nämlich
\[
\begin{array}{r|r}
a+bi&a-bi\\
-b+ai&-b-ai\\
-a-bi&-a+bi\\
b-ai&b+ai
\end{array}
\]
wobei wir zwei Gruppen von vier assoziierten Zahlen und vier Paare konjugierter Zahlen sehen; die gemeinsame Norm aller ist $aa+bb$. Die acht Zahlen reduzieren sich jedoch auf vier verschiedene, wenn entweder $a=\pm b$ oder für eine der beiden Zahlen $a,b=0$ gilt.

Aus den angeführten Definitionen ergibt sich unmittelbar Folgendes:

Zum Produkt zweier komplexer Zahlen ist das Produkt der zu ihnen konjugierten Zahlen konjugiert.

Dasselbe gilt für ein Produkt aus mehr Faktoren sowie für Quotienten.

Die Norm des Produkts zweier komplexer Zahlen ist gleich dem Produkt ihrer Normen.

Auch dieser Satz erstreckt sich auf Produkte aus beliebig vielen Faktoren und auf Quotienten.

Die Norm jeder komplexen Zahl (mit Ausnahme der Null, die wir von nun an meist stillschweigend ausschließen) ist eine \emph{positive} Zahl.

Ferner steht nichts im Wege, unsere Definitionen auf gebrochene oder sogar irrationale Werte von $a,b$ auszudehnen; doch soll $a+bi$ nur dann eine komplexe ganze Zahl heißen, wenn \emph{jede} der Zahlen $a,b$ ganz ist, und nur dann rational, wenn \emph{jede} der Zahlen $a,b$ rational ist.

\SourceLeaf{114}%
\Article{32}
Die Rechenregeln für komplexe Zahlen sind allgemein bekannt: Durch Einführung der Norm wird die Division auf die Multiplikation zurückgeführt, denn es gilt
\[
\frac{a+bi}{c+di}=(a+bi)\pdot\frac{c-di}{cc+dd}=\frac{ac+bd}{cc+dd}+\frac{bc-ad}{cc+dd}\pdot i
\]

Die Quadratwurzel wird mithilfe der Formel
\[
\surd(a+bi)=\pm\left(\surd\frac{\surd(aa+bb)+a}{2}+i\surd\frac{\surd(aa+bb)-a}{2}\right)
\]
gezogen, wenn $b$ positiv ist, oder mithilfe der Formel
\[
\surd(a+bi)=\pm\left(\surd\frac{\surd(aa+bb)+a}{2}-i\surd\frac{\surd(aa+bb)-a}{2}\right)
\]
wenn $b$ negativ ist. Beim Nutzen der Umformung der komplexen Größe $a+bi$ in $r(\cos\varphi+i\sin\varphi)$ zur Erleichterung der Rechnungen brauchen wir uns hier nicht aufzuhalten.

\Article{33}
Eine komplexe ganze Zahl, die sich in zwei von den Einheiten verschiedene Faktoren\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Oder, was dasselbe ist, in solche, deren Normen größer als die Einheit sind.}\endgroup\ zerlegen lässt, nennen wir eine zusammengesetzte komplexe Zahl; eine Zahl, die keine solche Zerlegung in Faktoren zulässt, soll dagegen eine komplexe Primzahl heißen. Daraus folgt unmittelbar, dass jede zusammengesetzte reelle Zahl auch eine zusammengesetzte komplexe Zahl ist. Eine reelle Primzahl kann jedoch eine zusammengesetzte komplexe Zahl sein, und dies gilt für die Zahl $2$ sowie für alle positiven reellen Primzahlen der Form $4n+1$ (mit Ausnahme der Zahl $1$), da sich diese bekanntlich in zwei positive Quadrate zerlegen lassen. Zum Beispiel gilt $2=(1+i)(1-i)$, $5=(1+2i)(1-2i)$, $13=(3+2i)(3-2i)$, $17=(1+4i)(1-4i)$ usw.

Dagegen sind positive reelle Primzahlen der Form $4n+3$ stets komplexe Primzahlen. Wäre nämlich eine solche Zahl $q$ $=(a+bi)(\alpha+\beta i)$, so wäre auch $q=(a-bi)(\alpha-\beta i)$ und daher $qq=(aa+bb)(\alpha\alpha+\beta\beta)$. Nun lässt sich aber $qq$ nur auf eine einzige Weise in positive, die Einheit übersteigende Faktoren zerlegen, nämlich in $q\times q$. Daher müsste $q=aa+bb=\alpha\alpha+\beta\beta$ gelten, \mbox{Q. E. A.}; denn die Summe zweier Quadrate kann nicht die Form $4n+3$ haben.

\SourceLeaf{115}%
Die negativen reellen Zahlen behalten offenbar dieselben Benennungen wie die positiven; dasselbe gilt für die rein imaginären Zahlen.

Es bleibt somit zu zeigen, wie man unter den gemischt imaginären Zahlen die zusammengesetzten von den Primzahlen unterscheidet. Dies geschieht durch den folgenden

\textsc{Satz.}\quad\emph{Jede gemischt imaginäre ganze Zahl $a+bi$ ist eine komplexe Primzahl oder eine zusammengesetzte Zahl, je nachdem, ob ihre Norm eine reelle Primzahl oder eine zusammengesetzte Zahl ist.}

\emph{Beweis.} I. Da die Norm einer zusammengesetzten komplexen Zahl stets eine zusammengesetzte Zahl ist, muss eine komplexe Zahl, deren Norm eine reelle Primzahl ist, offenbar eine komplexe Primzahl sein. \mbox{Q. E. P.}

II. Ist aber die Norm $aa+bb$ zusammengesetzt, so sei $p$ eine positive reelle Primzahl, die sie teilt. Nun sind zwei Fälle zu unterscheiden.

1) Hat $p$ die Form $4n+3$, so kann bekanntlich $aa+bb$ nur dann durch $p$ teilbar sein, wenn $p$ beide Zahlen $a,b$ teilt. Daher ist $a+bi$ eine zusammengesetzte Zahl.

\begingroup\postdisplaypenalty=10000\relax
2) Hat $p$ nicht die Form $4n+3$, so lässt sich diese Zahl sicher in zwei Quadrate zerlegen. Wir setzen daher $p=\alpha\alpha+\beta\beta$. Da
\[
(a\alpha+b\beta)(a\alpha-b\beta)=aa(\alpha\alpha+\beta\beta)-\beta\beta(aa+bb)
\]
gilt und dieser Ausdruck somit durch $p$ teilbar ist, muss $p$ einen der Faktoren $a\alpha+b\beta$, $a\alpha-b\beta$ teilen. Da ferner
\[
(a\alpha+b\beta)^2+(b\alpha-a\beta)^2=(a\alpha-b\beta)^2+(b\alpha+a\beta)^2=(aa+bb)(\alpha\alpha+\beta\beta)
\]
gilt und dieser Ausdruck somit durch $pp$ teilbar ist, muss im ersten Fall auch $b\alpha-a\beta$, im zweiten $b\alpha+a\beta$ durch $p$ teilbar sein. Daher ist im ersten Fall
\[
\frac{a+bi}{\alpha+\beta i}=\frac{a\alpha+b\beta}{p}+\frac{b\alpha-a\beta}{p}\pdot i
\]
eine komplexe ganze Zahl, im zweiten dagegen
\[
\frac{a+bi}{\alpha-\beta i}=\frac{a\alpha-b\beta}{p}+\frac{b\alpha+a\beta}{p}\pdot i
\]
eine ganze Zahl. Da also die gegebene Zahl durch $\alpha+\beta i$ oder durch $\alpha-\beta i$ teilbar ist und die Norm des Quotienten $=\frac{aa+bb}{p}$ nach Voraussetzung von der Einheit verschieden ist, ist $a+bi$ offenbar in beiden Fällen eine zusammengesetzte komplexe Zahl. \mbox{Q. E. S.}\endgroup

\SourceLeaf{116}%
\Article{34}
Den gesamten Bereich der komplexen Primzahlen erschöpfen somit die folgenden vier Arten:

\begin{list}{}{\setlength{\leftmargin}{1.7em}\setlength{\labelwidth}{1.5em}\setlength{\labelsep}{.2em}}
\item[1)] die vier Einheiten $1,+i,-1,-i$, die wir jedoch bei der Behandlung von Primzahlen meist stillschweigend als ausgeschlossen betrachten werden;
\item[2)] die Zahl $1+i$ mit ihren drei assoziierten Zahlen $-1+i$, $-1-i$, $1-i$;
\item[3)] die positiven reellen Primzahlen der Form $4n+3$ mit jeweils drei assoziierten Zahlen;
\item[4)] die komplexen Zahlen, deren Normen reelle, die Einheit übersteigende Primzahlen der Form $4n+1$ sind. Jeder gegebenen Norm dieser Art entsprechen stets acht komplexe Primzahlen und nicht mehr, da sich eine solche Norm nur auf eine einzige Weise in zwei Quadrate zerlegen lässt.
\end{list}

\Article{35}
Wie sich die reellen ganzen Zahlen in gerade und ungerade und die ersteren wiederum in durch vier teilbare Zahlen und in das Doppelte einer ungeraden Zahl einteilen, so ergibt sich unter den komplexen Zahlen eine ebenso wesentliche Unterscheidung. Sie sind nämlich

entweder durch $1+i$ nicht teilbar, nämlich Zahlen $a+bi$, bei denen eine der beiden Zahlen $a,b$ ungerade und die andere gerade ist;

oder durch $1+i$, aber nicht durch $2$ teilbar, wenn beide Zahlen $a,b$ ungerade sind;

oder durch $2$ teilbar, wenn beide Zahlen $a,b$ gerade sind.

Die Zahlen der ersten Klasse kann man passend \emph{ungerade komplexe Zahlen}, die der zweiten \emph{halbgerade}, die der dritten \emph{gerade} nennen.

Ein Produkt aus mehreren komplexen Faktoren ist stets ungerade, wenn alle Faktoren ungerade sind; halbgerade, wenn ein Faktor halbgerade und die übrigen ungerade sind; dagegen gerade, wenn unter den Faktoren mindestens zwei halbgerade oder mindestens einer gerade ist.

Die Norm jeder ungeraden komplexen Zahl hat die Form $4n+1$; die Norm einer halbgeraden Zahl hat die Form $8n+2$; schließlich ist die Norm einer geraden Zahl das Produkt einer Zahl der Form $4n+1$ mit der Zahl $4$ oder einer höheren Potenz von zwei.

\Article{36}
Da die Beziehung zwischen vier assoziierten komplexen Zahlen der Beziehung zwischen zwei entgegengesetzten reellen Zahlen analog ist (also Zahlen, die dem absoluten Wert nach gleich und mit entgegengesetzten Vorzeichen versehen sind) und unter diesen gewöhnlich und mit Recht die positive als primär angesehen wird,\ \SourceLeaf{117}%
entsteht die Frage, ob sich unter vier assoziierten komplexen Zahlen eine ähnliche Unterscheidung festlegen lässt und ob sie als nützlich anzusehen ist. Zur Entscheidung muss man bedenken, dass das Unterscheidungsprinzip so beschaffen sein muss, dass das Produkt zweier Zahlen, die unter ihren jeweiligen assoziierten Zahlen als primär gelten, stets unter seinen eigenen assoziierten Zahlen primär ist. Doch wir gelangen bald zu der Überzeugung, dass es ein solches Prinzip überhaupt nicht gibt, wenn die Unterscheidung nicht auf ganze Zahlen beschränkt wird; eine \emph{nützliche} Unterscheidung wird sogar auf ungerade Zahlen zu beschränken sein. Für diese lässt sich das angestrebte Ziel aber auf zweierlei Weise erreichen. Nämlich:

I. Das Produkt zweier Zahlen $a+bi,a^{\prime}+b^{\prime}i$, bei denen $a,a^{\prime}$ die Form $4n+1$ haben und $b,b^{\prime}$ gerade sind, besitzt dieselbe Eigenschaft, sodass der reelle Teil $\equiv1\ (\mathrm{mod.}\ 4)$ und der imaginäre Teil gerade ist. Man sieht leicht, dass unter vier assoziierten ungeraden Zahlen nur eine diese Form hat.

\Needspace{7\baselineskip}
II. Ist eine Zahl $a+bi$ so beschaffen, dass $a-1$ und $b$ entweder beide durch vier teilbar oder beide das Doppelte einer ungeraden Zahl sind, so besitzt ihr Produkt mit einer komplexen Zahl derselben Form wieder dieselbe Form; und man sieht leicht, dass unter vier assoziierten ungeraden Zahlen nur eine diese Form hat.

Von diesen beiden annähernd gleich geeigneten Prinzipien werden wir das letztere wählen: Unter vier assoziierten ungeraden komplexen Zahlen betrachten wir diejenige als primär, die nach dem Modul $2+2i$ der positiven Einheit kongruent ist. So lassen sich mehrere bemerkenswerte Sätze kürzer aussprechen. Zum Beispiel sind die komplexen Primzahlen $-1+2i$, $-1-2i$, $+3+2i$, $+3-2i$, $+1+4i$, $+1-4i$ usw. primär, ebenso die reellen Zahlen $-3$, $-7$, $-11$, $-19$ usw., die offenbar stets mit negativem Vorzeichen zu nehmen sind. Die zu einer ungeraden primären komplexen Zahl konjugierte Zahl ist ebenfalls primär.

Für halbgerade und gerade Zahlen im Allgemeinen wäre eine ähnliche Unterscheidung zu willkürlich und zu wenig nützlich. Von den assoziierten Primzahlen $1+i$, $1-i$, $-1+i$, $-1-i$ können wir zwar eine vor den übrigen als primär auswählen; auf zusammengesetzte Zahlen werden wir eine solche Unterscheidung aber nicht ausdehnen.

\Article{37}
Sind unter den Faktoren einer zusammengesetzten komplexen Zahl solche, die selbst zusammengesetzt sind, und werden diese wiederum in ihre Faktoren zerlegt, so gelangt man offenbar schließlich zu Primfaktoren; das heißt, jede zusammengesetzte Zahl ist in Primfaktoren zerlegbar. Sind darunter solche, die nicht primär sind, so ersetzen wir jede durch\ \SourceLeaf{118}%
das Produkt der assoziierten primären Zahl mit $i,-1$ oder $-i$. So lässt sich offenbar jede zusammengesetzte komplexe Zahl $M$ auf die Form
\[
M=i^\mu A^\alpha B^\beta C^\gamma\dotsfour
\]
bringen, wobei $A,B,C$ usw. verschiedene primäre komplexe Primzahlen sind und $\mu=0,1,2$ oder $3$ ist. Für diese Zerlegung ergibt sich der Satz, dass sie nur auf eine einzige Weise möglich ist. Bei flüchtiger Betrachtung könnte dieser Satz zwar an sich selbstverständlich erscheinen, doch bedarf er jedenfalls eines Beweises. Den Weg dazu bereitet der folgende

\textsc{Satz.}\quad\emph{Das Produkt $M=A^\alpha B^\beta C^\gamma\dotsfour$, in dem $A,B,C$ usw. verschiedene primäre komplexe Primzahlen bezeichnen, kann durch keine primäre komplexe Primzahl teilbar sein, die nicht unter $A,B,C$ usw. vorkommt.}

\begingroup\postdisplaypenalty=10000\relax
\emph{Beweis.} Es sei $P$ eine primäre komplexe Primzahl, die nicht unter $A,B,C$ usw. enthalten ist, und es seien $p,a,b,c$ usw. die Normen der Zahlen $P,A,B,C$ usw. Daraus folgt leicht, dass die Norm von $M$ $=a^\alpha b^\beta c^\gamma$ usw. ist. Diese Zahl müsste daher, wenn $M$ durch $P$ teilbar wäre, durch $p$ teilbar sein. Da die einzelnen Normen entweder reelle Primzahlen (aus der Folge $2,5,13,17$ usw.) oder Quadrate reeller Primzahlen (aus der Folge $9,49,121$ usw.) sind, kann dies offenbar nur eintreten, wenn $p$ mit einer der Normen $a,b,c$ usw. identisch ist. Wir nehmen daher $p=a$ an. Da aber $P,A$ nach Voraussetzung verschiedene primäre komplexe Primzahlen sind, sieht man leicht, dass diese Bedingungen nur dann zugleich bestehen können, wenn $P,A$ konjugierte imaginäre komplexe Zahlen sind und somit $p=a$ eine ungerade reelle Primzahl ist (nicht das Quadrat einer Primzahl). Wir setzen daher $A=k+li$, $P=k-li$. Indem wir Begriff und Zeichen der Kongruenz auf komplexe ganze Zahlen ausdehnen, erhalten wir $A\equiv2k\ (\mathrm{mod.}\ P)$, woraus leicht folgt:
\[
M\equiv2^\alpha k^\alpha B^\beta C^\gamma\dotsfour\ (\mathrm{mod.}\ P)
\]
Wird also $M$ als durch $P$ teilbar angenommen, so ist auch
\[
2^\alpha k^\alpha B^\beta C^\gamma\dotsfour
\]
durch $P$ teilbar und daher die Norm dieser Zahl, die
\[
=2^{2\alpha}k^{2\alpha}b^\beta c^\gamma\dotsfour
\]
ist, durch $p$ teilbar. Da jedoch $2$ und $k$ sicher nicht durch $p$ teilbar sind, folgt daraus,\ \SourceLeaf{119}%
dass $p$ mit einer der Zahlen $b,c$ usw. identisch sein muss; sei zum Beispiel $p=b$. Daraus schließen wir aber, dass entweder $B=k+li$ oder $B=k-li$ gilt, das heißt entweder $B=A$ oder $B=P$, beides gegen die Voraussetzung.\endgroup

Aus diesem Satz folgt der andere, dass die Zerlegung in Primfaktoren nur auf eine einzige Weise möglich ist, sehr leicht durch Schlüsse, die denjenigen völlig analog sind, die wir in den \emph{Disquisitiones Arithmeticae} für reelle Zahlen verwendet haben (Artikel 16). Daher wäre es überflüssig, uns hier damit aufzuhalten.

\Article{38}
Wir gehen nun zur Kongruenz von Zahlen nach komplexen Moduln über. Zu Beginn dieser Untersuchung ist jedoch anzugeben, wie sich der Bereich der komplexen Größen anschaulich darstellen lässt.

Jede reelle Größe lässt sich durch eine Strecke auf einer nach beiden Seiten unendlichen Geraden ausdrücken, die von einem beliebigen Anfangspunkt aus genommen und nach einer beliebigen, als Einheit gewählten Strecke gemessen wird. Sie lässt sich daher durch den anderen Endpunkt darstellen, wobei die Punkte auf der einen Seite des Anfangspunktes positive, auf der anderen negative Größen darstellen. Ebenso lässt sich jede komplexe Größe durch einen Punkt in einer unendlichen Ebene darstellen, in der eine bestimmte Gerade den reellen Größen zugeordnet ist: die komplexe Größe $x+iy$ durch den Punkt mit der Abszisse $=x$ und der Ordinate $=y$, wobei diese auf der einen Seite der Abszissenlinie positiv, auf der anderen negativ genommen wird. So kann man sagen, dass jede komplexe Größe den Unterschied zwischen der Lage des ihr zugeordneten Punktes und der Lage des Anfangspunktes misst. Die positive Einheit bezeichnet dabei eine beliebige festgelegte Verschiebung in einer beliebigen festgelegten Richtung, die negative Einheit eine gleich große Verschiebung in der entgegengesetzten Richtung und die imaginären Einheiten gleich große Verschiebungen in den beiden senkrechten seitlichen Richtungen.

Auf diese Weise wird die Metaphysik der Größen, die wir imaginär nennen, erheblich erhellt. Wird der Anfangspunkt mit $(0)$ bezeichnet und werden zwei komplexe Größen $m,m^{\prime}$ den Punkten $M,M^{\prime}$ zugeordnet, deren Lage bezüglich $(0)$ sie ausdrücken, so ist die Differenz $m-m^{\prime}$ nichts anderes als die Lage des Punktes $M$ bezüglich des Punktes $M^{\prime}$. Stellt dagegen das Produkt $mm^{\prime}$ die Lage des Punktes $N$ bezüglich $(0)$ dar, so sieht man leicht, dass diese Lage durch die Lage des Punktes $M$ bezüglich $(0)$ ebenso bestimmt wird wie die Lage des Punktes $M^{\prime}$ durch die Lage des der positiven Einheit entsprechenden Punktes. Man kann daher passend sagen, dass die Lagen der den komplexen Größen $mm^{\prime}$
\SourceLeaf{120}%
$m,m^{\prime},1$ entsprechenden Punkte eine \emph{Proportion} bilden. Eine ausführlichere Behandlung behalten wir uns jedoch für eine andere Gelegenheit vor. Die Schwierigkeiten, in die man die Theorie der imaginären Größen verstrickt glaubt, sind großenteils aus ungeeigneten Benennungen entstanden (haben doch manche sogar den missklingenden Namen unmöglicher Größen gebraucht). Wären wir von den Begriffen ausgegangen, die zweidimensionale Mannigfaltigkeiten darbieten, wie sie in größter Reinheit in unseren Raumanschauungen erscheinen, und hätten wir die positiven Größen direkte, die negativen inverse und die imaginären seitliche Größen genannt, so wäre an die Stelle von Verwicklungen Einfachheit und an die Stelle von Dunkelheit Klarheit getreten.

\Article{39}
Das im vorigen Artikel Dargelegte bezieht sich auf stetige komplexe Größen. In der Arithmetik, die sich nur mit ganzen Zahlen befasst, wird das Bild der komplexen Zahlen ein System gleich weit voneinander entfernter Punkte sein, die auf gleich weit voneinander entfernten Geraden so angeordnet sind, dass sie die unendliche Ebene in unendlich viele gleiche Quadrate zerlegen. Alle durch eine gegebene komplexe Zahl $a+bi=m$ teilbaren Zahlen bilden ebenfalls unendlich viele Quadrate, mit den Seiten $=\surd(aa+bb)$ oder den Flächeninhalten $=aa+bb$. Die letzteren Quadrate sind gegen die ersteren geneigt, sofern keine der beiden Zahlen $a,b$ $=0$ ist. Jeder durch den Modul $m$ nicht teilbaren Zahl entspricht ein Punkt entweder innerhalb eines solchen Quadrates oder auf einer zwei Quadraten gemeinsamen Seite; der letztere Fall kann jedoch nur eintreten, wenn $a,b$ einen gemeinsamen Teiler haben. Ferner ist klar, dass nach dem Modul $m$ kongruente Zahlen in ihren Quadraten entsprechende Lagen einnehmen. Sammeln wir daher alle Zahlen innerhalb eines bestimmten Quadrates sowie alle, die etwa auf zwei einander nicht gegenüberliegenden Seiten liegen, und fügen schließlich eine durch $m$ teilbare Zahl hinzu, so erhalten wir leicht ein vollständiges System inkongruenter Reste nach dem Modul $m$: Jede ganze Zahl muss einem von ihnen und nur einem einzigen kongruent sein. Es wäre auch nicht schwierig zu zeigen, dass die Anzahl dieser Reste der Norm des Moduls gleich ist, nämlich $=aa+bb$. Doch erscheint es ratsam, diesen sehr wichtigen Satz auf eine andere, rein arithmetische Weise zu beweisen.

\Article{40}
\textsc{Satz.}\quad\emph{Nach einem gegebenen komplexen Modul $m=a+bi$, dessen Norm $aa+bb=p$ ist und für den $a,b$ teilerfremd sind, ist jede komplexe ganze Zahl einem Rest aus der Folge $0,1,2,3\dotsfour p-1$ und nicht mehreren kongruent.}

\SourceLeaf{121}%
\emph{Beweis.} I. Es seien $\alpha,\beta$ ganze Zahlen mit $\alpha a+\beta b=1$. Dann ist
\[
i=\alpha b-\beta a+m(\beta+\alpha i)
\]
Für eine gegebene komplexe ganze Zahl $A+Bi$ haben wir daher
\[
A+Bi=A+(\alpha b-\beta a)B+m(\beta B+\alpha Bi)
\]
Bezeichnen wir mit $h$ den kleinsten positiven Rest der Zahl $A+(\alpha b-\beta a)B$ nach dem Modul $p$ und setzen
\[
A+(\alpha b-\beta a)B=h+kp=h+m(ak-bki)
\]
so ist
\[
A+Bi=h+m(\beta B+ak+(\alpha B-bk)i)
\]
oder
\[
A+Bi\equiv h(\mathrm{mod.}\ m).\qquad\text{Q. E. P.}
\]

II. Sind zwei reelle Zahlen $h,h^{\prime}$ derselben komplexen Zahl nach dem Modul $m$ kongruent, so sind sie auch einander kongruent. Wir setzen daher $h-h^{\prime}=m(c+di)$, woraus folgt:
\[
(h-h^{\prime})(a-bi)=p(c+di)
\]
und somit
\[
(h-h^{\prime})a=pc,\quad(h-h^{\prime})b=-pd
\]
sowie wegen $a\alpha+b\beta=1$
\[
h-h^{\prime}=p(c\alpha-d\beta),\ \text{d.\,h.}\ h\equiv h^{\prime}(\mathrm{mod.}\ p)
\]
Sind also $h$ und $h^{\prime}$ verschieden, so können sie nicht beide zugleich in der Sammlung der Zahlen $0,1,2,3\dotsfour p-1$ enthalten sein. Q. E. S.

\Article{41}
\textsc{Satz.}\quad\emph{Nach einem komplexen Modul $m=.\,a+bi$, dessen Norm $aa+bb=p$ ist und für den $a,b$ nicht teilerfremd sind, sondern den größten gemeinsamen Teiler $\lambda$ haben (den wir positiv genommen voraussetzen), ist jede komplexe Zahl einem Rest $x+yi$ kongruent, bei dem $x$ eine der Zahlen $0,1,2,3\dotsfour\frac p\lambda-1$ und $y$ eine der Zahlen $0,1,2,3\dotsfour\lambda-1$ ist, und zwar genau einem unter allen $p$ Resten dieser Form.}

\SourceLeaf{122}%
\emph{Beweis.} I. Wählen wir ganze Zahlen $\alpha,\beta$ mit $\alpha a+\beta b=\lambda$, so ist $\lambda i=\alpha b-\beta a+m(\beta+\alpha i)$. Es sei nun $A+Bi$ eine gegebene komplexe Zahl, $y$ der kleinste positive Rest von $B$ nach dem Modul $\lambda$ und $x$ der kleinste positive Rest von $A+(\alpha b-\beta a)\pdot\frac{B-y}{\lambda}$ nach dem Modul $\frac p\lambda$; wir setzen
\[
A+(\alpha b-\beta a)\pdot\frac{B-y}{\lambda}=x+\frac p\lambda\pdot k
\]
Dann ist
\[
\begin{aligned}
A+Bi-(x+yi)&=\frac p\lambda\pdot k+(B-y)i-(\alpha b-\beta a)\frac{B-y}{\lambda}\\
&=\frac p\lambda\pdot k+\frac{B-y}{\lambda}\pdot m(\beta+\alpha i)\\
&=\left(\frac a\lambda-\frac b\lambda\pdot i\right)km+\frac{B-y}{\lambda}(\beta+\alpha i)m
\end{aligned}
\]
also durch $m$ teilbar, oder gleichbedeutend $A+Bi\equiv x+yi(\mathrm{mod.}\ m)$ \mbox{Q. E. P.}

II. Wir nehmen an, dass nach dem Modul $m$ derselben komplexen Zahl zwei Zahlen $x+yi,x^{\prime}+y^{\prime}i$ kongruent sind, die daher auch einander nach dem Modul $m$ kongruent sind. Umso mehr sind sie nach dem Modul $\lambda$ kongruent, also gilt $y\equiv y^{\prime}(\mathrm{mod.}\lambda)$. Werden daher beide $y,y^{\prime}$ als unter den Zahlen $0,1,2,3\dotsfour\lambda-1$ enthalten vorausgesetzt, so muss $y=y^{\prime}$ gelten. Damit gilt aber auch $x\equiv x^{\prime}(\mathrm{mod.}\ m)$, das heißt, $x-x^{\prime}$ ist durch $m$ teilbar und folglich die ganze Zahl $\frac{x-x^{\prime}}\lambda$ durch $\frac a\lambda+\frac b\lambda\pdot i$, oder
\[
\frac{x-x^{\prime}}\lambda\equiv0\left(\mathrm{mod.}\frac a\lambda+\frac b\lambda\pdot i\right)
\]
Da nun $\frac a\lambda,\frac b\lambda$ teilerfremd sind, folgt aus dem zweiten Teil des Satzes im vorigen Artikel, dass $\frac{x-x^{\prime}}\lambda$ auch durch die Norm der Zahl $\frac a\lambda+\frac b\lambda\pdot i$, also durch die Zahl $\frac p{\lambda\lambda}$, teilbar ist, und somit $x-x^{\prime}$ durch $\frac p\lambda$. Werden also auch beide $x,x^{\prime}$ als in der Sammlung der Zahlen $0,1,2,3\dotsfour\frac p\lambda-1$ enthalten vorausgesetzt, so muss $x=x^{\prime}$ gelten, oder die Reste $x+yi,x^{\prime}+y^{\prime}i$ sind identisch. Q. E. S.

Ferner ist offenbar auch der Fall hierher zu rechnen, in dem der Modul reell ist, also $b=0$ und folglich $\lambda=\pm a$, sowie der Fall, in dem der Modul rein imaginär ist, also $a=0$ und folglich $\lambda=\pm b$. In beiden Fällen gilt $\frac p\lambda=\lambda$.

\SourceLeaf{123}%
\Article{42}
Ordnet man somit alle nach einem gegebenen Modul einander kongruenten komplexen Zahlen derselben Klasse und inkongruente Zahlen verschiedenen Klassen zu, so gibt es insgesamt $p$ Klassen, die den ganzen Bereich der ganzen Zahlen erschöpfen, wobei $p$ die Norm des Moduls bezeichnet. Eine Sammlung ebenso vieler Zahlen, aus jeder Klasse eine genommen, stellt ein vollständiges System inkongruenter Reste dar, wie wir es in den Artikeln 40, 41 angegeben haben. In jenem System beruhte die Wahl der ihre Klassen gleichsam vertretenden Reste auf dem Prinzip, in jeder Klasse einen Rest $x+yi$ zu wählen, für den $y$ den kleinsten Wert hat, und unter allen mit demselben kleinsten Wert von $y$ denjenigen, für den $x$ den kleinsten Wert hat; dabei sind negative Werte sowohl für $x$ als auch für $y$ ausgeschlossen. Für andere Zwecke wird man jedoch andere Prinzipien verwenden. Besonders zu beachten ist die Wahl solcher Reste, die bei Division durch den Modul die einfachsten Quotienten ergeben. Sind $\alpha+\beta i,\alpha^{\prime}+\beta^{\prime}i,\alpha^{\prime\prime}+\beta^{\prime\prime}i$ usw. die bei Division kongruenter Zahlen durch den Modul entstehenden Quotienten, so sind offenbar sowohl die Differenzen der Größen $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$ usw. untereinander als auch die Differenzen zwischen den Größen $\beta,\beta^{\prime},\beta^{\prime\prime}$ usw. ganze Zahlen. Es ist klar, dass stets ein Rest vorhanden ist, für den $\alpha$ und $\beta$ zwischen den Grenzen $0$ und $1$ liegen, die erstere eingeschlossen, die letztere ausgeschlossen. Einen solchen Rest nennen wir einfach einen kleinsten Rest. Wenn man es vorzieht, kann man stattdessen auch die Grenzen $-\frac12$ und $+\frac12$ wählen, die eine eingeschlossen, die andere ausgeschlossen; einen dieser Beschränkung entsprechenden Rest nennen wir \emph{absolut kleinsten}.

Bezüglich\textperiodcentered dieser kleinsten Reste ergeben sich folgende Aufgaben.

\Article{43}
Den kleinsten Rest einer gegebenen komplexen Zahl $A+Bi$ nach dem Modul $a+bi$, mit der Norm $=p$, findet man wie folgt. Ist $x+yi$ der gesuchte kleinste Rest, so ist $(x+yi)(a-bi)$ der kleinste Rest des Produkts $(A+Bi)(a-bi)$ nach dem Modul $(a+bi)(a-bi)$, also nach dem Modul $p$. Wir setzen daher
\[
aA+bB=Fp+f,\quad aB-bA=Gp+g
\]
sodass $f,g$ die kleinsten Reste der Zahlen $aA+bB,aB-bA$ nach dem Modul $p$ sind. Dann ist
\SourceLeaf{124}%
\[
x+yi=\frac{f+gi}{a-bi}
\]
oder
\begingroup\postdisplaypenalty=10000\relax
\[
\begin{aligned}
x&=\frac{af-bg}{p}=A-aF+bG\\
y&=\frac{ag+bf}{p}=B-aG-bF
\end{aligned}
\]
Offenbar müssen die kleinsten Reste $f,g$ entweder zwischen den Grenzen $0$ und $p-1$ oder zwischen $-\frac12p$ und $+\frac12p$ genommen werden, je nachdem, ob der einfach kleinste oder der absolut kleinste Rest der komplexen Zahl verlangt wird.\endgroup

\Article{44}
Ein vollständiges System kleinster Reste für einen gegebenen Modul lässt sich auf mehrere Arten aufstellen. Das erste Verfahren bestimmt zunächst die Grenzen, innerhalb deren die reellen Glieder liegen müssen, und gibt dann für jeden Wert innerhalb dieser Grenzen die Grenzen der imaginären Teile an. Das allgemeine Kriterium für einen kleinsten Rest $x+yi$ nach dem Modul $a+bi$ besteht darin, dass sowohl $ax+by=\xi$ als auch $ay-bx=\eta$ zwischen den Grenzen $0$ und $aa+bb$ liegen, wenn es sich um einfach kleinste Reste handelt, oder zwischen $-\frac12(aa+bb)$ und $+\frac12(aa+bb)$, wenn absolut kleinste Reste verlangt werden; dabei ist eine Grenze ausgeschlossen. Besondere Regeln würden die Unterscheidung der Fälle erfordern, die aus den verschiedenen Vorzeichen der Zahlen $a,b$ entstehen. Da die Entwicklung dieser Unterscheidung keine Schwierigkeit bietet, halten wir uns hier nicht dabei auf; es genüge, die Art des Verfahrens an einem einzigen Beispiel darzulegen.

Für den Modul $5+2i$ müssen die einfach kleinsten Reste $x+yi$ so beschaffen sein, dass sowohl $5x+2y=\xi$ als auch $5y-2x=\eta$ einer der Zahlen $0,1,2,3\dotsfour28$ gleich ist. Die Gleichung $29x=5\xi-2\eta$ zeigt, dass die positiven Werte von $x$ nicht größer als $\frac{5\pdot28}{29}$ und die negativen, vom Vorzeichen abgesehen, nicht größer als $\frac{2\pdot28}{29}$ sein können. Alle zulässigen Werte von $x$ sind daher $-1,0,1,2,3,4$. Für $x=-1$ muss $2y$ einer der Zahlen $5,6,7\dotsfour33$ und $5y$ einer der Zahlen $-2,-1,0,1\dotsfour26$ gleich sein; somit ist der kleinste Wert von $y$ $+3$, der größte $+5$. Behandelt man die übrigen Werte von $x$ ebenso, so entsteht die folgende Tabelle aller kleinsten Reste:

\SourceLeaf{125}%
\[
\begin{array}{r|l}
x&y\\\hline
-1&3,4,5\\
0&0,1,2,3,4,5\\
+1&1,2,3\pdot4,5\pdot6\\
+2&1,2,3,4,5,6\\
+3&2,3,4\pdot5,6\\
+4&2,3,4
\end{array}
\]

\Needspace{20\baselineskip}
Ebenso müssen für die absolut kleinsten Reste $\xi$ und $\eta$ einer der Zahlen $-14,-13,-12\dotsfour+14$ gleich sein. Daher kann $29x$ nicht außerhalb der Grenzen $-7\pdot14$ und $+7\pdot14$ liegen, und somit muss $x$ einer der Zahlen $-3,-2,-1,0,1,2,3$ gleich sein. Für $x=-3$ ist $2y=\xi-5x=\xi+15$ einer der Zahlen $1,2,3\dotsfour29$ gleich, $5y=\eta+2x=\eta-6$ dagegen einer der Zahlen $-20,-19,-18\dotsfour+8$; daraus ergibt sich für $y$ der einzige Wert $+1$. Behandeln wir die übrigen Werte von $x$ auf dieselbe Weise, so erhalten wir die Tabelle aller absolut kleinsten Reste:

\[
\begin{array}{r|l}
x&y\\\hline
-3&+1\\
-2&-2,-1,0,+1,+2\\
-1&-3,-2,-1,0,+1,+2\\
0&-2,-1,0,+1,+2\\
+1&-2,-1,0,+1,+2,+3\\
+2&-2,-1,0,+1,+2\\
+3&-1
\end{array}
\]

\Article{45}
Bei der Anwendung des zweiten Verfahrens wird es zweckmäßig sein, zwei Fälle zu unterscheiden.

Im ersten Fall, in dem $a$ und $b$ keinen gemeinsamen Teiler haben, setzen wir $a\alpha+\beta b=1$, und es sei $k$ der kleinste positive Rest von $\beta a-\alpha b$ nach dem Modul $p$. Die Identitäten
\[
\begin{aligned}
a(\beta a-\alpha b)&=\beta p-b(\alpha a+\beta b),\\
b(\beta a-\alpha b)&=-\alpha p+a(\alpha a+\beta b)
\end{aligned}
\]
zeigen dann, dass $ak\equiv-b,bk\equiv a(\mathrm{mod.}\ p)$ gilt. Setzen wir also wie oben $ax+by=\xi$,

\SourceLeaf{126}%
$ay-bx=\eta$, so gilt $\eta\equiv k\xi$, $\xi\equiv-k\eta(\mathrm{mod.}\ p)$. Alle Zahlen $\xi+\eta i$, denen einfach kleinste Reste $x+yi$ entsprechen, erhält man daher, indem man entweder für $\xi$ der Reihe nach die Werte $0,1,2,3\dotsfour p-1$ und für $\eta$ die kleinsten positiven Reste der Produkte $k\xi$ nach dem Modul $p$ nimmt, oder in anderer Reihenfolge für $\eta$ jene Werte und für $\xi$ die kleinsten Reste der Produkte $-k\eta$. Aus jedem $\xi+\eta i$ findet man dann das entsprechende $x+yi$ nach der Formel
\[
x+yi=\frac{\xi+\eta i}{a-bi}=\frac{a\xi-b\eta}{p}+\frac{a\eta+b\xi}{p}\pdot i
\]

\begingroup\postdisplaypenalty=10000\relax
Ferner ist klar, dass $\eta$, wenn $\xi$ um eins wächst, entweder um $k$ zunimmt oder um $p-k$ abnimmt und somit $x+yi$
\[
\begin{aligned}
&\text{entweder die Änderung }\frac{a-kb}{p}+\frac{ak+b}{p}\pdot i\\
&\text{oder diese }\frac{a-kb}{p}+b+\left(\frac{ak+b}{p}-a\right)i
\end{aligned}
\]
erfährt. Diese Bemerkung dient dazu, die Aufstellung zu erleichtern.\endgroup

Werden schließlich absolut kleinste Reste $x+yi$ verlangt, so ändern sich diese Vorschriften offenbar nur insofern, als $\xi$ der Reihe nach die Werte zwischen den Grenzen $-\frac12p$ und $+\frac12p$ beizulegen sind, während für $\eta$ die absolut kleinsten Reste der Produkte $k\xi$ genommen werden müssen. Hier folgt eine Tabelle der auf diese Weise angeordneten kleinsten Reste für den Modul $5+2i$:

\begin{center}Einfach kleinste Reste.\end{center}
{\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{r|r||r|r||r|r}
\xi+\eta i&x+yi&\xi+\eta i&x+yi&\xi+\eta i&x+yi\\\hline
0&0&10+25i&+5i&20+21i&+2+5i\\
1+17i&-1+3i&11+13i&+1+3i&21+9i&+3+3i\\
2+5i&+i&12+i&+2+i&22+26i&+2+6i\\
3+22i&+1+4i&13+18i&+1+4i&23+14i&+3+4i\\
4+10i&+2i&14+6i&+2+2i&24+2i&+4+2i\\
5+27i&-1+5i&15+23i&+1+5i&25+19i&+3+5i\\
6+15i&+3i&16+11i&+2+3i&26+7i&+4+3i\\
7+3i&+1+i&17+28i&+1+6i&27+24i&+3+6i\\
8+20i&+4i&18+16i&+2+4i&28+12i&+4+4i\\
9+8i&+1+2i&19+4i&+3+2i&&
\end{array}
\]
}

\SourceLeaf{127}%
\begin{center}Absolut kleinste Reste.\end{center}
{\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{r|r||r|r||r|r}
\xi+\eta i&x+yi&\xi+\eta i&x+yi&\xi+\eta i&x+yi\\\hline
-14-6i&-2-2i&-4-10i&-2i&+5-2i&+1\\
-13+11i&-3+i&-3+7i&-1+i&+6-14i&+2-2i\\
-12-i&-2-i&-2-5i&-i&+7+3i&+1+i\\
-11-13i&-1-3i&-1+12i&-1+2i&+8-9i&+2-i\\
-10+4i&-2&0&0&+9+8i&+1+2i\\
-9-8i&-1-2i&+1-12i&+1-2i&+10-4i&+2\\
-8+9i&-2+i&+2+5i&+i&+11+13i&+1+3i\\
-7-3i&-1-i&+3-7i&+1-i&+12+i&+2+i\\
-6+14i&-2+2i&+4+10i&+2i&+13-11i&+3-i\\
-5+2i&-1&&&+14+6i&+2+2i
\end{array}
\]
}

Der zweite Fall, in dem $a,b$ nicht teilerfremd sind, lässt sich leicht auf den vorigen zurückführen. Es sei $\lambda$ der größte gemeinsame Teiler der Zahlen $a,b$, und es sei $a=\lambda a^{\prime}$, $b=\lambda b^{\prime}$. Ferner bezeichne $F$ einen beliebigen kleinsten Rest nach dem Modul $\lambda$, wobei der Modul als komplexe Zahl betrachtet wird: Es stelle also eine beliebige Zahl $x+yi$ dar, für die $x,y$ entweder zwischen den Grenzen $0$ und $\lambda$ oder zwischen $-\frac12\lambda$ und $+\frac12\lambda$ liegen, je nachdem, ob es sich um einfach kleinste oder absolut kleinste Reste handelt. Weiter bezeichne $F^{\prime}$ einen beliebigen kleinsten Rest nach dem Modul $a^{\prime}+b^{\prime}i$. Dann stellt $(a^{\prime}+b^{\prime}i)F+F^{\prime}$ einen beliebigen kleinsten Rest nach dem Modul $a+bi$ dar, und ein vollständiges System dieser Reste entsteht, wenn alle Werte von $F$ mit allen Werten von $F^{\prime}$ kombiniert werden.

\Article{46}
Zwei komplexe Zahlen heißen teilerfremd, wenn sie außer den Einheiten keine anderen gemeinsamen Teiler besitzen. Sind solche gemeinsamen Teiler vorhanden, so heißen diejenigen größte gemeinsame Teiler, deren Norm am größten ist.

Liegt die Zerlegung zweier gegebener Zahlen in Primfaktoren vor, so wird der größte gemeinsame Teiler genauso bestimmt wie bei reellen Zahlen (\emph{Disquiss. Ar.} Artikel 18). Zugleich ergibt sich daraus, dass alle gemeinsamen Teiler zweier gegebener Zahlen auch ihren auf diese Weise gefundenen größten gemeinsamen Teiler teilen müssen. Da schon von selbst klar ist, dass die drei ihm assoziierten Zahlen ebenfalls gemeinsame Teiler sind, wird es stets vier Zahlen und nicht
\SourceLeaf{128}%
mehr geben, die größte gemeinsame Teiler zu nennen sind; ihre Norm ist ein Vielfaches der Norm jedes anderen gemeinsamen Teilers.

Liegt die Zerlegung zweier gegebener Zahlen in einfache Faktoren nicht vor, so findet man den größten gemeinsamen Teiler mithilfe eines ähnlichen Algorithmus wie bei reellen Zahlen. Es seien $m,m^{\prime}$ die beiden gegebenen Zahlen, und durch wiederholte Division bilde man die Folge $m^{\prime\prime},m^{\prime\prime\prime}$ usw., sodass $m^{\prime\prime}$ der absolut kleinste Rest von $m$ nach dem Modul $m^{\prime}$, dann $m^{\prime\prime\prime}$ der absolut kleinste Rest von $m^{\prime}$ nach dem Modul $m^{\prime\prime}$ ist, und so fort. Bezeichnet man die Normen der Zahlen $m,m^{\prime},m^{\prime\prime},m^{\prime\prime\prime}$ usw. der Reihe nach mit $p,p^{\prime},p^{\prime\prime},p^{\prime\prime\prime}$ usw., so ist $\frac{p^{\prime\prime}}{p^{\prime}}$ die Norm des Quotienten $\frac{m^{\prime\prime}}{m^{\prime}}$ und daher nach der Definition eines absolut kleinsten Restes gewiss nicht größer als $\frac12$; dasselbe gilt für $\frac{p^{\prime\prime\prime}}{p^{\prime\prime}}$ usw. Die positiven reellen ganzen Zahlen $p^{\prime},p^{\prime\prime},p^{\prime\prime\prime}$ usw. bilden also eine stetig abnehmende Folge, sodass man schließlich notwendig zum Glied $0$ gelangt. Oder, was dasselbe ist: In der Folge $m,m^{\prime},m^{\prime\prime},m^{\prime\prime\prime}$ usw. gelangen wir schließlich zu einem Glied, das das vorhergehende ohne Rest teilt. Es sei dies $m^{(n+1)}$, und wir setzen
\[
\begin{aligned}
m&=km^{\prime}+m^{\prime\prime}\\
m^{\prime}&=k^{\prime}m^{\prime\prime}+m^{\prime\prime\prime}\\
m^{\prime\prime}&=k^{\prime\prime}m^{\prime\prime\prime}+m^{\prime\prime\prime\prime}
\end{aligned}
\]
und so fort bis zu
\[
m^{(n)}=k^{(n)}m^{(n+1)}
\]

Durchläuft man diese Gleichungen in umgekehrter Reihenfolge, so ergibt sich, dass $m^{(n+1)}$ jedes der vorhergehenden Glieder $m^{(n)}\dotsfour m^{\prime\prime},m^{\prime},m$ teilt. Durchläuft man dieselben Gleichungen dagegen in direkter Reihenfolge, so ist ersichtlich, dass jeder gemeinsame Teiler der Zahlen $m,m^{\prime}$ auch jedes folgende Glied teilt. Der erste Schluss zeigt, dass $m^{(n+1)}$ ein gemeinsamer Teiler der Zahlen $m,m^{\prime}$ ist; der zweite, dass dieser Teiler ein größter ist.

Wird der letzte Rest $m^{(n+1)}$ einer der vier Einheiten $1,-1,i,-i$ gleich, so zeigt dies, dass $m$ und $m^{\prime}$ teilerfremd sind.

\Article{47}
Kombiniert man die Gleichungen des vorigen Artikels unter Weglassung der letzten so, dass $m^{\prime\prime},\allowbreak m^{\prime\prime\prime},\allowbreak m^{\prime\prime\prime\prime}\dotsfour\allowbreak m^{(n)}$ eliminiert werden, so entsteht eine Gleichung der Form
\[
m^{(n+1)}=hm+h^{\prime}m^{\prime}
\]
\SourceLeaf{129}%
wobei $h,h^{\prime}$ ganze Zahlen sind; und zwar gilt, wenn man die in \emph{Disquiss. Ar.} Artikel 27 eingeführte Bezeichnung verwenden will,
\[
\begin{aligned}
h&=\pm[k^{\prime},k^{\prime\prime},k^{\prime\prime\prime}\dotsfour k^{(n-1)}]\\
&=\pm[k^{(n-1)},k^{(n-2)}\dotsfour k^{\prime\prime},k^{\prime}]\\
h^{\prime}&=\mp[k,k^{\prime},k^{\prime\prime},k^{\prime\prime\prime}\dotsfour k^{(n-1)}]\\
&=\mp[k^{(n-1)},k^{(n-2)}\dotsfour k^{\prime\prime},k^{\prime},k]
\end{aligned}
\]
mit den oberen oder unteren Vorzeichen, je nachdem, ob $n$ gerade oder ungerade ist. Diesen Satz sprechen wir folgendermaßen aus:

\emph{Ein größter gemeinsamer Teiler zweier komplexer Zahlen $m,m^{\prime}$ lässt sich auf die Form $hm+h^{\prime}m^{\prime}$ bringen, wobei $h,h^{\prime}$ ganze Zahlen sind.}

Dies gilt offenbar sowohl für den größten gemeinsamen Teiler, zu dem der Algorithmus des vorigen Artikels geführt hat, als auch für seine drei Assoziierten. Für diese sind anstelle der Koeffizienten $h,h^{\prime}$ entweder $hi,h^{\prime}i$ oder $-h,-h^{\prime}$ oder $-hi,-h^{\prime}i$ zu nehmen.

Sind daher die Zahlen $m,m^{\prime}$ teilerfremd, so lässt sich die folgende Gleichung erfüllen:
\[
1=hm+h^{\prime}m^{\prime}
\]

Es seien zum Beispiel die Zahlen $31+6i=m$, $11-20i=m^{\prime}$ gegeben. Hier finden wir
\[
\begin{aligned}
k&=i,&m^{\prime\prime}&=+11-5i\\
k^{\prime}&=+1-i,&m^{\prime\prime\prime}&=+5-4i\\
k^{\prime\prime}&=+2,&m^{\prime\prime\prime\prime}&=+1+3i\\
k^{\prime\prime\prime}&=-1-2i,&m^{\prime\prime\prime\prime\prime}&=+i\\
k^{\prime\prime\prime\prime}&=+3-i
\end{aligned}
\]
und daraus
\[
\begin{aligned}
\relax[k^{\prime},k^{\prime\prime},k^{\prime\prime\prime}]&=-6-5i\\
[k,k^{\prime},k^{\prime\prime},k^{\prime\prime\prime}]&=+4-10i
\end{aligned}
\]
und somit
\[
m^{\prime\prime\prime\prime\prime}=i=(6+5i)m+(4-10i)m^{\prime}
\]
sowie
\[
1=(5-6i)m+(-10-4i)m^{\prime}
\]
was sich durch Ausführen der Rechnung bestätigt.

\Article{48}
Durch das Vorhergehende ist alles vorbereitet, was zur Theorie der Kongruenzen ersten Grades in der Arithmetik komplexer Zahlen erforderlich ist. Da diese Theorie jedoch
\SourceLeaf{130}%
von der für die Arithmetik reeller Zahlen geltenden nicht wesentlich verschieden und in den \emph{Disquisitiones Arithmeticae} ausführlich dargelegt ist, wird es genügen, hier die Hauptpunkte anzuführen.

I. Die Kongruenz $mt\equiv1\ (\mathrm{mod.}\ m^{\prime})$ ist der unbestimmten Gleichung $mt+m^{\prime}u=1$ gleichwertig. Wird dieser durch die Werte $t=h,u=h^{\prime}$ genügt, so wird die allgemeine Lösung der Kongruenz durch $t\equiv h(\mathrm{mod.}\ m^{\prime})$ dargestellt. Die Bedingung der Lösbarkeit ist, dass der Modul $m^{\prime}$ mit dem Koeffizienten $m$ keinen gemeinsamen Teiler hat.

II. Die Lösung der Kongruenz $ax+b\equiv c(\mathrm{mod.}\ M)$ in dem Fall, in dem $a,M$ teilerfremd sind, hängt von der Lösung der folgenden ab:
\[
at\equiv1\ (\mathrm{mod.}\ M)
\]
Genügt ihr $t=h$, so ist die allgemeine Lösung der ersteren in der Formel enthalten:
\[
x\equiv(c-b)h\ (\mathrm{mod.}\ M)
\]

III, Die Kongruenz $ax+b\equiv c(\mathrm{mod.}\ M)$ in dem Fall, in dem $a,M$ einen gemeinsamen Teiler $\lambda$ haben, ist der folgenden gleichwertig:
\[
\frac a\lambda\pdot x\equiv\frac{c-b}\lambda\ \left(\mathrm{mod.}\frac M\lambda\right)
\]
Wird also für $\lambda$ der größte gemeinsame Teiler der Zahlen $a,M$ genommen, so wird die Lösung der gegebenen Kongruenz auf den vorigen Fall zurückgeführt. Es ist klar, dass zur Lösbarkeit notwendig und hinreichend ist, dass $\lambda$ auch die Differenz $c-b$ teilt.

\Article{49}
Bisher haben wir nur elementare Dinge berührt, die wir jedoch des Zusammenhangs wegen nicht weglassen durften. In tieferen Untersuchungen ähnelt die Arithmetik komplexer Zahlen der Arithmetik reeller Zahlen darin, dass elegantere und einfachere Sätze entstehen, wenn wir nur solche Moduln zulassen, die Primzahlen sind. Ihre Ausdehnung auf zusammengesetzte Moduln ist nämlich meist eher weitläufig als schwierig und erfordert eher Arbeit als Kunst. Daher werden wir uns im Folgenden vor allem mit Primzahlmoduln befassen.

\Article{50}
Es bezeichne $X$ eine Funktion der Unbestimmten $x$ von der folgenden Form:
\[
Ax^n+Bx^{n-1}+Cx^{n-2}+\text{usw.}+Mx+N;
\]

\SourceLeaf{131}%
wobei $n$ eine positive reelle ganze Zahl, $A,B,C$ usw. reelle oder imaginäre ganze Zahlen und $m$ eine komplexe ganze Zahl ist. Auch hier nennen wir eine ganze Zahl eine \emph{Wurzel} der Kongruenz $X\equiv0\pmod m$, wenn sie, für $x$ eingesetzt, für $X$ einen durch den Modul $m$ teilbaren Wert ergibt. Lösungen durch nach dem Modul kongruente Wurzeln betrachten wir nicht als verschieden.

Ist der Modul eine Primzahl, so kann auch hier eine solche Kongruenz vom Grad $n$ nicht mehr als $n$ verschiedene Lösungen besitzen. Bezeichne $\alpha$ eine beliebige feste ganze Zahl (komplex), so lässt sich $X$ durch Division durch $x-\alpha$ bei unbestimmt gelassener Veränderlicher auf die Form $X=(x-\alpha)X^{\prime}+h$ bringen, wobei $h$ eine feste ganze Zahl und $X^{\prime}$ eine Funktion vom Grad $n-1$ mit ganzzahligen Koeffizienten ist. Ist nun $\alpha$ eine Wurzel der Kongruenz $X\equiv0\pmod m$, so ist offenbar $h$ durch $m$ teilbar; oder es gilt bei unbestimmt gelassener Veränderlicher $X\equiv(x-\alpha)X^{\prime}\pmod m$.

Bezeichnet ebenso $\beta$ eine feste ganze Zahl und wird $X^{\prime}$ auf die Form $(x-\beta)X^{\prime\prime}+h^{\prime}$ gebracht, so ist $X^{\prime\prime}$ eine Funktion vom Grad $n-2$ mit ganzzahligen Koeffizienten. Wird aber $\beta$ als Wurzel der Kongruenz $X\equiv0$ vorausgesetzt, so muss sie auch $(\beta-\alpha)X^{\prime}\equiv0$ und auch $X^{\prime}\equiv0$ erfüllen, sofern die Wurzeln $\alpha,\beta$ inkongruent sind. Daraus schließen wir, dass auch $h^{\prime}$ durch $m$ teilbar sein muss, oder dass bei unbestimmt gelassener Veränderlicher $X\equiv(x-\alpha)(x-\beta)X^{\prime\prime}\pmod m$ gilt.

Kommt auf ähnliche Weise eine dritte, zu den vorigen inkongruente Wurzel $\gamma$ hinzu, so gilt bei unbestimmt gelassener Veränderlicher $X\equiv(x-\alpha)(x-\beta)(x-\gamma)X^{\prime\prime\prime}$, wobei $X^{\prime\prime\prime}$ eine Funktion vom Grad $n-3$ mit ganzzahligen Koeffizienten ist. So lässt sich weiter fortfahren, und zugleich ist klar, dass der Koeffizient des höchsten Gliedes in jeder Funktion $=A$ ist, den wir als durch $m$ nicht teilbar voraussetzen dürfen; andernfalls müsste die Kongruenz $X\equiv0$ wesentlich einem niedrigeren Grad zugerechnet werden. Sind also $n$ inkongruente Wurzeln vorhanden, etwa $\alpha,\beta,\gamma\dotsfour\nu$, so gilt bei unbestimmt gelassener Veränderlicher
\[
X\equiv A(x-\alpha)(x-\beta)(x-\gamma)\dotsfour(x-\nu)\pmod m
\]
Das Einsetzen eines neuen, zu jeder der Zahlen $\alpha,\beta,\gamma\dotsfour\nu$ inkongruenten Wertes würde folglich für $X$ sicher einen durch $m$ nicht teilbaren Wert ergeben, woraus die Richtigkeit des Satzes von selbst folgt.

Dieser Beweis stimmt im Wesentlichen mit demjenigen überein, den wir in \emph{Disq. Ar.} Artikel~43 gegeben haben und dessen einzelne Schritte für komplexe Zahlen ebenso gelten wie für reelle.

\SourceLeaf{132}%
\Article{51}
Was im dritten Abschnitt der \emph{Disquisitiones Arithmeticae} über Potenzreste gegeben wurde, gilt größtenteils mit geringfügigen Änderungen auch in der Arithmetik komplexer Zahlen; ja, meist könnten sogar die Beweise der Sätze beibehalten werden. Damit jedoch nichts fehlt, werden wir die Hauptsätze mit kurzen Beweisen anführen. Dabei ist stets vorauszusetzen, dass der Modul eine Primzahl ist.

\textsc{Satz.} \emph{Bezeichnet $k$ eine durch den Modul $m$, mit der Norm $=p$, nicht teilbare ganze Zahl, so gilt $k^{p-1}\equiv1\pmod m$.}

\emph{Beweis.} Es mögen $a,b,c$ usw. ein vollständiges System inkongruenter Reste nach dem Modul $m$ bilden, wobei jedoch der durch $m$ teilbare Rest weggelassen ist, sodass die Anzahl dieser Zahlen, deren Sammlung wir mit $C$ bezeichnen, $=p-1$ ist. Ferner sei $C^{\prime}$ die Sammlung der Produkte $ka,kb,kc$ usw. Nach Voraussetzung ist keines dieser Produkte durch $m$ teilbar; daher hat jedes einen kongruenten Rest in der Sammlung $C$. Es lässt sich also $ak\equiv a^{\prime},bk\equiv b^{\prime},ck\equiv c^{\prime}$ usw. $(\operatorname{mod.}m)$ setzen, sodass die Zahlen $a^{\prime},b^{\prime},c^{\prime}$ usw. selbst in der Sammlung $C$ vorkommen. Die Sammlung der Zahlen $a^{\prime},b^{\prime},c^{\prime}$ usw. bezeichnen wir mit $C^{\prime\prime}$. Es seien $P,P^{\prime},P^{\prime\prime}$ die Produkte aus den einzelnen Zahlen der Sammlungen $C,C^{\prime},C^{\prime\prime}$ in derselben Reihenfolge, also
\[
\begin{aligned}
P&=abc\dotsfour\\
P^{\prime}&=k^{p-1}abc\dotsfour=k^{p-1}P\\
P^{\prime\prime}&=a^{\prime}b^{\prime}c^{\prime}\dotsfour
\end{aligned}
\]
Da die Zahlen der Sammlung $C^{\prime\prime}$ der Reihe nach den Zahlen der Sammlung $C^{\prime}$ kongruent sind, gilt $P^{\prime\prime}\equiv P^{\prime}$ oder $P^{\prime\prime}\equiv k^{p-1}P$. Da aber leicht zu sehen ist, dass je zwei Zahlen der Sammlung $C^{\prime\prime}$ inkongruent und daher alle voneinander verschieden sind, stimmen die Zahlen der Sammlung $C^{\prime\prime}$ notwendig mit denen der Sammlung $C$ vollständig überein, nur in anderer Reihenfolge; somit gilt $P^{\prime\prime}=P$. Also ist $(k^{p-1}-1)P$ durch $m$ teilbar. Da $m$ eine Primzahl ist, die keinen der einzelnen Faktoren von $P$ teilt, muss notwendig $k^{p-1}-1$ durch $m$ teilbar sein. Q.~E.~D.

\Article{52}
\textsc{Satz.} \emph{Bezeichnet $k$ wie im vorigen Artikel eine durch den Modul $m$ nicht teilbare ganze Zahl und $t$ den kleinsten Exponenten (außer $0$), für den $k^t\equiv1\pmod m$ gilt, so ist $t$ ein Teiler jedes anderen Exponenten $u$, für den $k^u\equiv1\pmod m$ gilt.}

\SourceLeaf{133}%
\emph{Beweis.} Wäre $t$ kein Teiler von $u$, so sei $gt$ das nächstgrößere Vielfache von $u$ über $u$, sodass $gt-u$ eine positive ganze Zahl kleiner als $t$ ist. Aus $k^t\equiv1,k^u\equiv1$ folgt $0\equiv k^{gt}-k^u\equiv k^u(k^{gt-u}-1)$ und daher $k^{gt-u}\equiv1$; es gibt also eine Potenz von $k$ mit einem Exponenten kleiner als $t$, die der Einheit kongruent ist, gegen die Voraussetzung.

Als Folgerung ergibt sich daraus, dass $t$ gewiss die Zahl $p-1$ teilt.

Solche Zahlen $k$, für die $t=p-1$ gilt, nennen wir auch hier \emph{primitive Wurzeln} für. den Modul $m$. Dass es solche wirklich gibt, werden wir nun zeigen.

\Article{53}
Man zerlege die Zahl $p-1$ in ihre Primfaktoren, sodass
\[
p-1=a^\alpha b^\beta c^\gamma\dotsfour
\]
gilt, wobei $a,b,c$ usw. verschiedene positive reelle Primzahlen bezeichnen. Es seien $A,B,C$ usw. durch $m$ nicht teilbare ganze Zahlen (komplex), die jeweils den Kongruenzen
\[
x^{\frac{p-1}a}\equiv1,\quad x^{\frac{p-1}b}\equiv1,\quad x^{\frac{p-1}c}\equiv1\quad\text{usw.}
\]
nach dem Modul $m$ \emph{nicht} genügen. Dass es solche gibt, ist aus dem Satz des Artikels~50 ersichtlich. Schließlich sei $h$ nach dem Modul $m$ dem Produkt
\[
A^{\frac{p-1}{a^\alpha}}B^{\frac{p-1}{b^\beta}}C^{\frac{p-1}{c^\gamma}}\dotsfour
\]
kongruent. Dann behaupte ich, dass $h$ eine primitive Wurzel ist.

\emph{Beweis.} Bezeichnet $t$ den Exponenten der niedrigsten der Einheit kongruenten Potenz $h^t$, so wäre, wenn $h$ keine primitive Wurzel wäre, $t$ ein echter Teiler von $p-1$, oder $\frac{p-1}t$ eine die Einheit übersteigende ganze Zahl. Offenbar liegen die reellen Primfaktoren dieser ganzen Zahl unter $a,b,c$ usw. Wir nehmen daher, was erlaubt ist, an, dass $\frac{p-1}t$ durch $a$ teilbar ist, und setzen $p-1=atu$. Wegen $h^t\equiv1$ gilt dann auch $h^{tu}\equiv1$, oder
\[
A^{\frac{p-1}{a^\alpha}\pdot\frac{p-1}a}B^{\frac{p-1}{b^\beta}\pdot\frac{p-1}a}C^{\frac{p-1}{c^\gamma}\pdot\frac{p-1}a}\dotsfour\equiv1
\]
Offenbar ist aber $\frac{p-1}{ab^\beta}$ eine ganze Zahl, also
\[
B^{\frac{p-1}{b^\beta}\pdot\frac{p-1}a}=(B^{p-1})^{\frac{p-1}{ab^\beta}}\equiv1
\]
und ebenso
\SourceLeaf{134}%
$C^{\frac{p-1}{c^\gamma}\pdot\frac{p-1}a}\equiv1$ und so fort; daher muss $A^{\frac{p-1}{a^\alpha}\pdot\frac{p-1}a}\equiv1$ gelten.
Nun bestimme man eine positive ganze Zahl $\lambda$ derart, dass
\[
\lambda b^\beta c^\gamma\dotsfour\equiv1\pmod a
\]
gilt. Dies ist möglich, da die Primzahl $a$ die Zahl $b^\beta c^\gamma\dotsfour$ nicht teilt; wir setzen $\lambda b^\beta c^\gamma\dotsfour=1+a\mu$. Offenbar gilt $A^{\lambda\pdot\frac{p-1}{a^\alpha}\pdot\frac{p-1}a}\equiv1$; oder, da $\lambda\pdot\frac{p-1}{a^\alpha}\pdot\frac{p-1}a=(1+a\mu)\frac{p-1}a=(p-1)\mu+\frac{p-1}a$, haben wir $A^{(p-1)\mu}\pdot A^{\frac{p-1}a}\equiv1$. Weil von selbst $A^{(p-1)\mu}\equiv1$ gilt, folgt daraus auch $A^{\frac{p-1}a}\equiv1$, gegen die Voraussetzung. Die Annahme, dass $t$ ein echter Teiler von $p-1$ ist, kann also nicht bestehen, und somit ist $h$ notwendig eine primitive Wurzel.

\Article{54}
Es sei $h$ eine primitive Wurzel für den Modul $m$, mit der Norm $=p$. Die Glieder der Folge
\[
1,h,hh,h^3\dotsfour h^{p-2}
\]
sind dann einander inkongruent. Daraus folgt leicht, dass jede durch den Modul nicht teilbare ganze Zahl einem dieser Glieder kongruent sein muss; diese Folge stellt also ein vollständiges System inkongruenter Reste unter Ausschluss der Null dar. Der Exponent der Potenz, der eine gegebene Zahl kongruent ist, kann ihr \emph{Index} heißen, wobei $h$ als \emph{Basis} betrachtet wird. Hier folgen einige Beispiele, in denen wir neben jeden Index den absolut kleinsten Rest gesetzt haben.

\begin{center}\emph{Erstes Beispiel.}\end{center}
\[
m=5+4i,\quad p=41,\quad h=1+2i
\]
\begingroup\small
\[
\setlength{\arraycolsep}{2pt}
\begin{array}{r|r||r|r||r|r||r|r||r|r}
\text{Ind.}&\text{Rest}&\text{Ind.}&\text{Rest}&\text{Ind.}&\text{Rest}&\text{Ind.}&\text{Rest}&\text{Ind.}&\text{Rest}\\\hline
0&+1&8&-4&16&-2+2i&24&+2i&32&+1+i\\
1&+1+2i&9&-3+i&17&-1+2i&25&-3i&33&+1+3i\\
2&+1-i&10&-i&18&+4i&26&+2+2i&34&+2\\
3&+3+i&11&+2-i&19&+1+3i&27&+2+i&35&-3\\
4&-2i&12&-1-i&20&-1&28&+4&36&+2-2i\\
5&+3i&13&+1-3i&21&-1-2i&29&+3-i&37&+1-2i\\
6&-2-2i&14&-2&22&-1+i&30&+i&38&-4i\\
7&-2-i&15&+3&23&-3-i&31&-2+i&39&-1-3i
\end{array}
\]
\endgroup

\SourceLeaf{135}%
\begin{center}\emph{Zweites Beispiel.}\end{center}
\[
m=7,\quad p=49,\quad h=1+2i
\]
\begingroup\small
\[
\setlength{\arraycolsep}{2pt}
\begin{array}{r|r||r|r||r|r||r|r||r|r}
\text{Ind.}&\text{Rest}&\text{Ind.}&\text{Rest}&\text{Ind.}&\text{Rest}&\text{Ind.}&\text{Rest}&\text{Ind.}&\text{Rest}\\\hline
0&+1&10&-1-i&20&+2i&30&+2-2i&40&+3\\
1&+1+2i&11&+1-3i&21&+3+2i&31&-1+2i&41&+3-i\\
2&-3-3i&12&-i&22&-1+i&32&+2&42&-2-2i\\
3&+3-2i&13&+2-i&23&-3-i&33&+2-3i&43&+2+i\\
4&-3i&14&-3+3i&24&-1&34&+1+i&44&-2i\\
5&-1-3i&15&-2-3i&25&-1-2i&35&-1+3i&45&-3-2i\\
6&-2+2i&16&-3&26&+3+3i&36&+i&46&+1-i\\
7&+1-2i&17&-3+i&27&-3+2i&37&-2+i&47&+3+i\\
8&-2&18&+2+2i&28&+3i&38&+3-3i&&\\
9&-2+3i&19&-2-i&29&+1+3i&39&+2+3i&&
\end{array}
\]
\endgroup

\Article{55}
Wir fügen einige Bemerkungen über primitive Wurzeln und die Berechnung von Indizes hinzu und lassen die Beweise ihrer Einfachheit wegen weg.

I. In einem gegebenen System entsprechen nach dem Modul $p-1$ kongruente Indizes nach dem Modul $m$ kongruenten Resten, und umgekehrt.

II. Reste, die zu $p-1$ teilerfremden Indizes entsprechen, sind selbst primitive Wurzeln, und umgekehrt.

III. Wird eine primitive Wurzel $h$ als Basis genommen und ist der Index einer anderen primitiven Wurzel $h^{\prime}$ gleich $t$ und umgekehrt $t^{\prime}$ der Index von $h$, wenn $h^{\prime}$ als Basis genommen wird, so gilt $tt^{\prime}\equiv1\pmod{p-1}$. Sind unter denselben Voraussetzungen die Indizes einer anderen Zahl in diesen beiden Systemen der Reihe nach $u,u^{\prime}$, so gilt $tu^{\prime}\equiv u,t^{\prime}u\equiv u^{\prime}\pmod{p-1}$.

IV. Werden die Zahlen $1,1+i$ und jeweils ihre drei Assoziierten als zu trivial von den betrachteten Moduln ausgeschlossen, so bleiben die Primzahlen übrig, die wir in Artikel~34 an dritter und vierter Stelle aufgeführt haben. Die Normen der letzteren sind reelle Primzahlen der Form $4n+1$, die der ersteren dagegen Quadrate ungerader reeller Primzahlen; in beiden Fällen ist also $p-1$ durch $4$ teilbar.

V. Bezeichnen wir den Index der Zahl $-1$ mit $u$, so gilt $2u\equiv0\pmod{p-1}$, also entweder $u\equiv0$ oder $u\equiv\frac12(p-1)$. Da aber der Index $0$ dem Rest $+1$ entspricht, muss der Index der Zahl $-1$ notwendig $\frac12(p-1)$ sein.

VI. Bezeichnen wir ebenso mit $u$ den Index der Zahl $i$, so gilt $2u\equiv\frac12(p-1)\pmod{p-1}$, also entweder $u\equiv\frac14(p-1)$ oder $u\equiv\frac34(p-1)$. Hier hängt die Mehrdeutigkeit jedoch von der Wahl der primitiven Wurzel ab. Ist nämlich bei der als Basis genommenen primitiven Wurzel $h$
\SourceLeaf{136}%
der Index der Zahl $i$ gleich $\frac14(p-1)$, so wird er $\frac34(p-1)$, wenn $h^\mu$ als Basis genommen wird, wobei $\mu$ eine positive ganze Zahl der Form $4n+3$ bezeichnet, die zu $p-1$ teilerfremd ist, zum Beispiel die Zahl $p-2$ selbst; und umgekehrt. Daher gibt die eine Hälfte der primitiven Wurzeln der Zahl $i$ den Index $\frac14(p-1)$, die andere den Index $\frac34(p-1)$. Für jene Basen hat offenbar $-i$ den Index $\frac34(p-1)$, für diese den Index $\frac14(p-1)$.

VII. Ist der Modul eine positive reelle Primzahl der Form $4n+3$, etwa $=q$, und somit $p=qq$, so sind die Indizes aller reellen Zahlen durch $q+1$ teilbar. Bezeichnet nämlich $t$ den Index der reellen Zahl $k$, so gilt wegen $k^{q-1}\equiv\pmod q$ auch $(q-1)t\equiv0\pmod{qq-1}$, und somit ist $\frac{t}{q+1}$ eine ganze Zahl. Ebenso sind die Indizes rein imaginärer Zahlen wie $ki$ durch $\frac12(q+1)$ teilbar. Daher ist klar, dass primitive Wurzeln für solche Moduln nur unter gemischten Zahlen zu suchen sind.

\Needspace{8\baselineskip}VIII. Dagegen lassen sich für einen Modul $m$, der eine gemischte komplexe Primzahl ist und dessen Norm $p$ folglich eine reelle Primzahl der Form \mbox{$4n+1$} ist, beliebige primitive Wurzeln auch unter reellen Zahlen wählen, unter denen sich sogar ein vollständiges System inkongruenter Reste angeben lässt (Artikel~40). Offenbar ist jede reelle Zahl, die für den komplexen Modul $m$ eine primitive Wurzel ist, zugleich in der Arithmetik reeller Zahlen eine primitive Wurzel für den Modul $p$, und umgekehrt.

\Article{56}
Obwohl die Theorie quadratischer Reste und Nichtreste in der Arithmetik komplexer Zahlen in der Theorie biquadratischer Reste selbst enthalten ist, werden wir ihre Hauptsätze hier gesondert vortragen, bevor wir zu der letzteren übergehen. Der Kürze wegen behandeln wir jedoch nur den Hauptfall, in dem der Modul eine ungerade komplexe Primzahl ist.

Es sei $m$ ein solcher Modul und $p$ seine Norm. Offenbar kann eine ganze Zahl, die nicht durch $m$ teilbar ist, was hier stets vorauszusetzen ist, einem Quadrat nach dem Modul $m$ kongruent sein oder nicht, je nachdem, ob ihr Index bei einer als Basis genommenen primitiven Wurzel gerade oder ungerade ist. Im ersten Fall heißt diese ganze Zahl quadratischer Rest von $m$, im zweiten Nichtrest. Daraus folgt, dass unter $p-1$ Zahlen, die ein vollständiges System inkongruenter, durch $m$ nicht teilbarer Reste darstellen, die eine Hälfte zu den quadratischen Resten und die andere zu den quadratischen Nichtresten gehört. Jeder anderen Zahl außerhalb dieses Systems ist in dieser Hinsicht derselbe
\SourceLeaf{137}%
Charakter zuzuweisen wie der ihr kongruenten Zahl des Systems.

Ferner folgt daraus, dass das Produkt zweier quadratischer Reste ebenso wie das Produkt zweier Nichtreste ein quadratischer Rest ist, dagegen das Produkt eines quadratischen Restes und eines Nichtrestes ein Nichtrest. Allgemein ist ein Produkt aus beliebig vielen Faktoren ein quadratischer Rest oder Nichtrest, je nachdem, ob die Anzahl der Nichtreste unter den Faktoren gerade oder ungerade ist.

Zur Unterscheidung quadratischer Reste von Nichtresten bietet sich sogleich das folgende allgemeine Kriterium an:

Eine durch den Modul nicht teilbare Zahl $k$ ist ein quadratischer Rest oder Nichtrest desselben, je nachdem, ob $k^{\frac12(p-1)}\equiv1$ oder $k^{\frac12(p-1)}\equiv-1\pmod m$ gilt.

Die Richtigkeit dieses Satzes folgt unmittelbar daraus, dass bei einer beliebigen als Basis genommenen primitiven Wurzel der Index der Potenz $k^{\frac12(p-1)}$ entweder $\equiv0$ oder $\equiv\frac12(p-1)$ wird, je nachdem, ob der Index der Zahl $k$ gerade oder ungerade ist.

\Article{57}
Für einen gegebenen Modul lässt sich ein vollständiges System inkongruenter Reste leicht in zwei Klassen, quadratische Reste und Nichtreste, teilen; damit sind zugleich allen übrigen Zahlen ihre Klassen zugewiesen. Eine weit tiefere Untersuchung erfordert dagegen die Frage nach Kriterien, die jene Moduln, für die eine gegebene Zahl quadratischer Rest ist, von denen unterscheiden, für die sie Nichtrest ist.

Die reellen Einheiten $+1$ und $-1$ sind in der Arithmetik komplexer Zahlen tatsächlich Quadrate und daher auch quadratische Reste für \emph{jeden} Modul. Ebenso leicht folgt aus dem Kriterium des vorigen Artikels, dass $i$, und ebenso $-i$, quadratischer Rest jedes Moduls ist, dessen Norm $p$ die Form $8n+1$ hat, dagegen Nichtrest jedes Moduls, dessen Norm die Form $8n+5$ hat. Da es offenbar keinen Unterschied macht, ob $m$ oder eine der dazu assoziierten Zahlen $im,-m,-im$ als Modul genommen wird, dürfen wir voraussetzen, dass der Modul die primäre Zahl unter seinen Assoziierten ist (Artikel~36, II). Setzen wir also den Modul $=a+bi$, so dürfen wir $a$ als ungerade und $b$ als gerade annehmen. Dann gilt stets $aa\equiv1\pmod8$, während $bb$ entweder $\equiv0$ oder $\equiv4\pmod8$ ist, je nachdem, ob $b$ durch vier teilbar oder das Doppelte einer ungeraden Zahl ist. Somit sind $+i$ und $-i$ im ersten Fall offenbar quadratische Reste des Moduls, im zweiten Nichtreste.

\SourceLeaf{138}%
\Article{58}
Da die Entscheidung über den Charakter einer zusammengesetzten Zahl, ob sie quadratischer Rest oder Nichtrest ist, von den Charakteren ihrer Faktoren abhängt, genügt es offenbar, die Entwicklung von Kriterien zur Unterscheidung der Moduln, für die eine gegebene Zahl $k$ quadratischer Rest ist, von denen, für die sie Nichtrest ist, auf solche Werte von $k$ zu beschränken, die Primzahlen und überdies primär unter ihren Assoziierten sind. Bei dieser Untersuchung liefert das \emph{Untersuchen von Zahlenbeispielen} sogleich sehr elegante Sätze.

Beginnen wir mit der Zahl $1+i$, die sich als quadratischer Rest der Moduln
\[
\begin{gathered}
-1+2i,\ +3-2i,\ -5-2i,\ -1-6i,\ +5+4i,\ +5-4i,\\
-7,\ +7+2i,\ -5+6i,\quad\text{usw.}
\end{gathered}
\]
und als quadratischer Nichtrest der folgenden erweist:
\[
\begin{gathered}
-1-2i,\ -3,\ +3+2i,\ +1+4i,\ +1-4i,\ -5+2i,\\
-1+6i,\ +7-2i,\ -5-6i,\ -3+8i,\ -3-8i,\\
+5+8i,\ +5-8i,\ +9+4i,\ +9-4i\quad\text{usw.}
\end{gathered}
\]

Betrachten wir diese Übersicht aufmerksam, in die wir von je vier assoziierten Moduln stets den primären aufgenommen haben, so sehen wir leicht, dass alle Moduln $a+bi$ in der ersten Klasse $a+b$ $\equiv+1\pmod8$ erfüllen, die in der zweiten dagegen $a+b\equiv-3\pmod8$. Nehmen wir anstelle des primären Moduls $m$ den Assoziierten $-m$, so muss dieses Kriterium offenbar dahin geändert werden, dass für Moduln der ersten Klasse $a+b\equiv-1$ und für die der zweiten $\equiv+3\pmod8$ gilt. So ist allgemein, sofern uns die Untersuchung der Zahlenbeispiele nicht getäuscht hat und $a+bi$ eine Primzahl bezeichnet, in der $a$ ungerade. $b$ gerade ist, $1+i$ ein quadratischer Rest oder Nichtrest derselben, je nachdem, ob $a+b\equiv\pm1$ oder $\equiv\pm3\pmod8$ gilt.

Für die Zahl $-1-i$ gilt dieselbe Regel wie für $1+i$. Betrachten wir dagegen $1-i$ als Produkt aus $-i$ und $1+i$, so kommt $1-i$ offenbar derselbe Charakter zu, der $1+i$ beizulegen ist, wenn $b$ durch vier teilbar ist, dagegen der entgegengesetzte, wenn $b$ das Doppelte einer ungeraden Zahl ist. Daraus folgt leicht, dass $1-i$ ein quadratischer Rest der Primzahl $a+bi$ ist, wenn $a-b\equiv\pm1$ gilt, dagegen ein Nichtrest, wenn $a-b\equiv\pm3\pmod8$ gilt; dabei ist stets $a$ als ungerade und $b$ als gerade vorauszusetzen.

Dieser zweite Satz lässt sich auch aus dem ersten mithilfe eines allgemeineren Satzes ableiten, den wir folgendermaßen aussprechen:

\SourceLeaf{139}%
In der Theorie quadratischer Reste ist der Charakter der Zahl $\alpha+\beta i$ bezüglich des Moduls $a+bi$ derselbe wie der der Zahl $\alpha-\beta i$ bezüglich des Moduls $a-bi$.

Der Beweis dieses Satzes ergibt sich daraus, dass beide Moduln dieselbe Norm $p$ haben und dass, wenn $(\alpha+\beta i)^{\frac12(p-1)}-1$ durch $a+bi$ teilbar ist, auch $(\alpha-\beta i)^{\frac12(p-1)}-1$ durch $a-bi$ teilbar ist, während, wenn $(\alpha+\beta i)^{\frac12(p-1)}+1$ durch $a+bi$ teilbar ist, auch $(\alpha-\beta i)^{\frac12(p-1)}+1$ durch $a-bi$ teilbar sein muss.

\Article{59}
Gehen wir nun zu ungeraden Primzahlen über.

Wir finden, dass $-1+2i$ ein quadratischer Rest der Moduln $+3+2i$, $+1-4i$, $-5+2i$, $-5-2i$, $-1-6i$, $+7-2i$, $-3+8i$, $+5+8i$, $+5-8i$, $+9+4i$ usw. ist,

ein Nichtrest dagegen der Moduln $-1-2i$, $-3$, $+3-2i$, $+1+4i$, $-1+6i$, $+5+4i$, $+5-4i$, $-7$, $+7+2i$, $-5+6i$, $-5-6i$, $-3-8i$, $+9-4i$ usw.

Führen wir die Moduln der ersten Klasse auf ihre absolut kleinsten Reste nach dem Modul $-1+2i$ zurück, so finden wir nur $+1$ und $-1$, nämlich $+3+2i\equiv-1$, $+1-4i\equiv-1$, $-5+2i\equiv+1$, $-5-2i\equiv-1$ usw.

Dagegen erweisen sich alle Moduln der zweiten Klasse nach dem Modul $-1+2i$ entweder $+i$ oder $-i$ kongruent.

\Needspace{9\baselineskip}
Die Zahlen $+1,-1$ sind aber selbst quadratische Reste des Moduls $-1+2i$, während $+i$ und $-i$ dessen Nichtreste sind. Soweit man daher der Untersuchung von Zahlenbeispielen vertrauen darf, ergibt sich der folgende Satz: Die Zahl $-1+2i$ ist ein quadratischer Rest oder Nichtrest der Primzahl $a+bi$, je nachdem, ob diese ein quadratischer Rest oder Nichtrest von $-1+2i$ ist, sofern $a+bi$ unter den vier Assoziierten primär ist, oder vielmehr, wenn $a$ ungerade und $b$ gerade ist.

Aus diesem Satz folgen ohne Weiteres entsprechende Sätze über die Zahlen $+1-2i$, $-1-2i$, $+1+2i$.

\Article{60}
Untersuchen wir auf ähnliche Weise Zahlenbeispiele für $-3$ oder $+3$, so finden wir, dass beide quadratische Reste der Moduln $+3+2i$, $+3-2i$,
\SourceLeaf{140}%
$-1+6i$, $-1-6i$, $-7$, $-5+6i$, $-5-6i$, $-3+8i$, $-3-8i$, $+9+4i$, $+9-4i$ usw. sind,

Nichtreste dagegen von $-1+2i$, $-1-2i$, $+1+4i$, $+1-4i$, $-5+2i$, $-5-2i$, $+5+4i$, $+5-4i$, $+7+2i$, $+7-2i$, $+5+8i$, $+5-8i$ usw.

Die ersteren sind nach dem Modul $3$ einer der vier Zahlen $+1,-1,+i,-i$ kongruent, die letzteren dagegen einer von $+1+i,+1-i,-1+i,-1-i$. Jene sind gerade die quadratischen Reste der Zahl $3$, diese deren Nichtreste.

Diese Untersuchung von Zahlenbeispielen zeigt somit, dass die Primzahl \mbox{$a+bi$}, vorausgesetzt, dass $a$ ungerade und $b$ gerade ist, zur Zahl $-3$, und auch zu $+3$, dieselbe Beziehung hat wie diese zu jener, insofern eine ein quadratischer Rest oder Nichtrest der anderen ist.

Dehnen wir eine ähnliche Untersuchung auf andere Primzahlen aus, so finden wir dieses höchst elegante Reziprozitätsgesetz überall bestätigt und gelangen zu dem folgenden Fundamentalsatz über quadratische Reste in der Arithmetik komplexer Zahlen:

\emph{Bezeichnen $a+bi,A+Bi$ Primzahlen derart, dass $a,A$ ungerade und $b,B$ gerade sind, so ist entweder jede ein quadratischer Rest der anderen oder jede ein Nichtrest der anderen.}

Trotz der großen Einfachheit des Satzes ist sein Beweis jedoch mit großen Schwierigkeiten verbunden. Bei diesen halten wir uns hier nicht auf, da der Satz selbst nur ein besonderer Fall eines allgemeineren Satzes ist, der den Inhalt der Theorie biquadratischer Reste gleichsam ausschöpft. Zu dieser gehen wir daher nun über.

\newpage
\Article{61}
Was in Artikel~2 der vorigen Abhandlung über den Begriff des biquadratischen Restes und Nichtrestes gesagt wurde, dehnen wir auch auf die Arithmetik komplexer Zahlen aus. Wie dort beschränken wir auch hier die Untersuchung auf Moduln, die Primzahlen sind. Zugleich ist meist stillschweigend vorauszusetzen, dass der Modul so gewählt ist, dass er unter seinen Assoziierten primär, also $\equiv1$ nach dem Modul $2+2i$ ist, und dass die Zahlen, deren Charakter als biquadratische Reste oder Nichtreste betrachtet wird, durch den Modul nicht teilbar sind.

Für einen gegebenen Modul könnten somit die durch ihn nicht teilbaren Zahlen in drei Klassen eingeteilt werden: Die erste enthielte die biquadratischen Reste, die zweite diejenigen biquadratischen Nichtreste, die quadratische Reste sind, die dritte die quadratischen Nichtreste.

\SourceLeaf{141}%
Doch auch hier ist es besser, anstelle der dritten Klasse zwei aufzustellen, sodass es insgesamt vier gibt.

Wird eine beliebige primitive Wurzel als Basis genommen, so haben die biquadratischen Reste durch $4$ teilbare Indizes, also solche der Form $4n$; diejenigen Nichtreste, die quadratische Reste sind, haben Indizes der Form $4n+2$; schließlich haben die quadratischen Nichtreste teils Indizes der Form $4n+1$, teils solche der Form $4n+3$. Auf diese Weise ergeben sich zwar vier Klassen, doch wäre der Unterschied zwischen den beiden letzten kein absoluter: Er hinge von der Wahl der als Basis genommenen primitiven Wurzel ab. Denn man sieht leicht, dass die eine Hälfte der primitiven Wurzeln einem gegebenen quadratischen Nichtrest einen Index der Form $4n+1$, die andere Hälfte einen Index der Form $4n+3$ gibt. Um diese Mehrdeutigkeit zu beseitigen, setzen wir stets eine primitive Wurzel voraus, bei der der Index $\frac14(p-1)$ zur Zahl $+i$ gehört (vgl. Artikel~55, VI). So entsteht eine Klasseneinteilung, die sich kürzer und unabhängig von primitiven Wurzeln folgendermaßen aussprechen lässt.

\Needspace{10\baselineskip}
Die \emph{erste} Klasse enthalte diejenigen Zahlen $k$, für die $k^{\frac14(p-1)}\equiv1$ gilt; diese Zahlen sind die biquadratischen Reste des Moduls.

Die \emph{zweite} Klasse enthalte diejenigen, für die $k^{\frac14(p-1)}\equiv i$ gilt.

Die \emph{dritte} diejenigen, für die $k^{\frac14(p-1)}\equiv-1$ gilt.

Schließlich die \emph{vierte} diejenigen, für die $k^{\frac14(p-1)}\equiv-i$ gilt.

Die dritte Klasse enthält diejenigen biquadratischen Nichtreste, die quadratische Reste sind; die quadratischen Nichtreste verteilen sich auf die zweite und vierte Klasse.

Den Zahlen dieser Klassen legen wir der Reihe nach die \emph{biquadratischen Charaktere} $0,1,2,3$ bei. Definieren wir den Charakter $\lambda$ einer Zahl $k$ nach dem Modul $m$ als den Exponenten jener Potenz von $i$, der die Zahl $k^{\frac14(p-1)}$ kongruent ist, so sind offenbar nach dem Modul $4$ kongruente Charaktere als gleichwertig anzusehen. Vorerst ist dieser Begriff auf Moduln beschränkt, die Primzahlen sind: In der Fortsetzung dieser Untersuchungen werden wir zeigen, wie er auch auf zusammengesetzte Moduln angewandt werden kann.

\Needspace{10\baselineskip}
\Article{62}
Um eine ausgedehnte Untersuchung von Zahlenbeispielen zu den Charakteren der Zahlen zu erleichtern, fügen wir hier eine übersichtliche Tabelle hinzu. Mit ihrer Hilfe lässt sich der Charakter jeder gegebenen Zahl bezüglich eines Moduls, dessen Norm den Wert $157$ nicht übersteigt, mit wenig Arbeit erhalten, sofern die folgenden Bemerkungen beachtet werden.

\SourceLeaf{142}%
Da der Charakter einer zusammengesetzten Zahl gleich der Summe der Charaktere ihrer einzelnen Faktoren oder ihr nach dem Modul $4$ kongruent ist, genügt es, wenn wir für einen gegebenen Modul die Charaktere der Primzahlen angeben können. Da ferner die Charaktere der Einheiten $-1,i,-i$ offenbar den Zahlen $\frac12(p-1),\frac14(p-1),\frac34(p-1)$ nach dem Modul $4$ kongruent sind, genügt es auch, die Charaktere der unter ihren Assoziierten primären Zahlen anzugeben. Da schließlich nach dem Modul $m$ kongruente Moduln denselben Charakter haben, genügt es, die Charaktere solcher Zahlen in die Tabelle aufzunehmen, die in einem System absolut kleinster Reste enthalten sind. Außerdem zeigt eine ähnliche Schlussfolgerung wie in Artikel~58, dass, wenn für den Modul $a+bi$ der Charakter der Zahl $A+Bi$ gleich $\lambda$ ist und für den Modul $a-bi$ $\lambda^{\prime}$ der Charakter der Zahl $A-Bi$ ist, stets $\lambda\equiv-\lambda^{\prime}\pmod4$ gilt, oder gleichbedeutend $\lambda+\lambda^{\prime}$ durch $4$ teilbar ist. Daher genügt es, Moduln in die Tabelle aufzunehmen, in denen $b$ entweder $0$ oder positiv ist.

\Needspace{16\baselineskip}
Wird zum Beispiel der Charakter der Zahl $11-6i$ bezüglich des Moduls $-5-6i$ gesucht, so ersetzen wir diese Zahlen durch $11+6i,-5+6i$. Sodann bestimmen wir (Artikel~43) den absolut kleinsten Rest der Zahl $11+6i$ nach dem Modul $-5+6i$; er ist $-1-4i=-1\times(1+4i)$. Da für den Modul $-5+6i$ der Charakter von $-1$ gleich $30$, der Charakter der Zahl $1+4i$ nach der Tabelle dagegen $2$ ist, ergibt sich $32$ oder $0$ als Charakter der Zahl $11+6i$ für den Modul $-5+6i$ und nach der letzten Bemerkung somit auch als Charakter der Zahl $11-6i$ für den Modul $-5-6i$. Wird ebenso der Charakter der Zahl $-5+6i$ bezüglich des Moduls $11+6i$ gesucht, so zerlegt sich ihr absolut kleinster Rest $1-5i$ in die Faktoren $-i\;1+i,\;3-2i$, denen die Charaktere $117,0,1$ entsprechen. Der gesuchte Charakter ist daher $118$ oder $2$; derselbe Charakter ist auch der Zahl $-5-6i$ bezüglich des Moduls $11-6i$ beizulegen.

\[
\begin{array}{r|c|l}
\text{Modul.}&\text{Charakter.}&\text{Zahlen.}\\\hline
-3&3&1+i\\
+3+2i&3&1+i\\
+1+4i&1&-1+2i\\
&3&1+i\\
-5+2i&0&-1-2i\\
&1&1+i\\
&2&-1+2i\\
-1+6i&0&-3\\
&1&1+i,\ -1+2i
\end{array}
\]

\SourceLeaf{143}%
\[
\begin{array}{r|c|l}
\text{Modul.}&\text{Charakter.}&\text{Zahlen.}\\\hline
-1+6i&2&-1-2i\\
+5+4i&0&1+i\\
&1&-3\\
&3&-1+2i,\ -1-2i\\
-7&0&-3\\
&1&-1+2i,\ 3-2i\\
&2&1+i\\
&3&-1-2i,\ 3+2i\\
+7+2i&0&1+i,\ 3+2i,\ 3-2i,\ 1-4i\\
&1&-3\\
&2&-1-2i,\ 1+4i\\
&3&-1+2i\\
-5+6i&0&1+i,\ -3,\ 3+2i,\ 3-2i\\
&1&1-4i\\
&2&1+4i\\
&3&-1+2i,\ -1-2i\\
-3+8i&0&-1+2i,\ 3-2i,\ 1-4i\\
&1&1+i,\ 3+2i\\
&2&-3\\
&3&-1-2i,\ 1+4i,\ -5+2i\\
+5+8i&0&-1-2i\\
&1&-5-2i,\ -1+6i\\
&2&-1+2i,\ 3-2i\\
&3&1+i,\ -3,\ 3+2i,\ 1+4i,\ 1-4i\\
+9+4i&0&-1+2i,\ 3+2i\\
&1&1+i,\ -1-2i,\ 3-2i\\
&2&-3,\ 1+4i\\
&3&1-4i,\ -5+2i\\
-1+10i&0&1+i,\ -1+2i,\ -1-2i,\ 3+2i\\
&1&-3\\
&2&3-2i,\ -5+2i,\ 5-4i\\
&3&1+4i,\ 1-4i
\end{array}
\]

\SourceLeaf{144}%
\[
\begin{array}{r|c|l}
\text{Modul.}&\text{Charakter.}&\text{Zahlen.}\\\hline
+3+10i&1&1+i,\ -1-2i,\ 1-4i\\
&2&-3,\ 3+2i,\ 1+4i,\ -5-2i\\
&3&-1+2i,\ 3-2i\\
-7+8i&0&1+i,\ -7\\
&1&3+2i,\ 3-2i,\ 1-4i,\ -5-2i\\
&2&-1-2i,\ 1+4i,\ -5+2i,\ -1-6i\\
&3&-1+2i,\ -3,\ -1+6i\\
-11&0&-3\\
&1&1+i,\ 3-2i,\ 1+4i,\ -5+2i,\ 5+4i\\
&2&-1+2i,\ -1-2i\\
&3&3+2i,\ 1-4i,\ -5-2i,\ 5-4i\\
-11+4i&0&1+i,\ -1+2i,\ 3+2i,\ 5+4i\\
&1&-1-2i,\ -1+6i\\
&2&-5+2i\\
&3&-3,\ 3-2i,\ 1+4i,\ 1-4i,\ -5-2i\\
+7+10i&0&1+4i,\ 1-4i,\ -1+6i,\ -1-6i\\
&1&-1+2i,\ 3+2i,\ -5+2i\\
&2&1+i,\ 3-2i\\
&3&-1-2i,\ -3,\ -5-2i\\
+11+6i&0&1+i,\ -1+2i,\ -3,\ 1+4i,\ 1-4i,\ -7\\
&1&-1-2i,\ 3+2i,\ 3-2i\\
&2&-5-2i,\ -1+6i,\ 5-4i\\
&3&-5+2i,\ 5+4i,\ 7-2i.
\end{array}
\]

\Article{63}
Wir werden nun versuchen, durch die Untersuchung von Zahlenbeispielen gemeinsame Kriterien für die Moduln zu finden, für die eine gegebene Primzahl denselben Charakter hat. Die Moduln setzen wir stets als primär unter ihren Assoziierten voraus, also als solche Zahlen $a+bi$, für die entweder $a\equiv1,b\equiv0$ oder $a\equiv3,b\equiv2\pmod4$ gilt.

\Needspace{15\baselineskip}
Für die Zahl $1+i$, mit der wir beginnen, lässt sich die in den Beispielen erkennbare Regel leichter erfassen, wenn wir die Moduln der ersten Art, für die $a\equiv1,b\equiv0$ gilt, von den Moduln der zweiten Art, für die $a\equiv3,b\equiv2$ gilt, trennen. Mithilfe der Tabelle des vorigen Artikels finden wir die folgenden Zuordnungen:
\SourceLeaf{145}%
\[
\begin{array}{c|l}
\text{Charakter}&\text{Moduln der ersten Art.}\\\hline
0&5+4i,\ -7+8i,\ -7-8i,\ -11+4i\\
1&1-4i,\ -3+8i,\ -3-8i,\ 9+4i,\ -11\\
2&5-4i,\ -7,\ -11-4i\\
3&-3,\ 1+4i,\ 5+8i,\ 5-8i,\ 9-4i
\end{array}
\]
Betrachten wir diese siebzehn Beispiele aufmerksam, so finden wir in allen den Charakter $\equiv\frac14(a-b-1)\pmod4$.

Ebenso gelten die Zuordnungen
\[
\begin{array}{c|l}
\text{Charakter}&\text{Moduln der zweiten Art.}\\\hline
0&3-2i,\ -1-6i,\ 7+2i,\ -5+6i,\ -1+10i,\ 11+6i\\
1&-5+2i,\ -1+6i,\ 7-2i,\ -1-10i,\ 3+10i\\
2&-1+2i,\ -5-2i,\ 3-10i,\ 7+10i\\
3&-1-2i,\ 3+2i,\ -5-6i,\ 7-10i,\ 11-6i
\end{array}
\]
In allen diesen zwanzig Beispielen findet man bei einiger Aufmerksamkeit den Charakter $\equiv\frac14(a-b-5)\pmod4$.

Diese beiden Regeln lassen sich leicht zu einer für beide Arten von Moduln gültigen Regel zusammenfassen, wenn wir bedenken, dass $\frac14bb$ für Moduln der ersten Art $\equiv0$, für Moduln der zweiten Art dagegen $\equiv1\pmod4$ ist. Somit ist der Charakter der Zahl $1+i$ bezüglich jedes primen, unter seinen Assoziierten primären Moduls $\equiv\frac14(a-b-1-bb)\pmod4$.

Nebenbei ist zu bemerken, dass, da $(b+1)^2$ stets die Form $8n+1$ hat oder gleichbedeutend $\frac14(2b+bb)$ gerade ist, jener Charakter stets gerade oder ungerade ist, je nachdem, ob $\frac14(a+b-1)$ gerade oder ungerade ist. Das stimmt mit der in Artikel~58 angegebenen Regel für den quadratischen Charakter überein.

Da $\frac14(a-b-1),\frac14(a-b+3)$ ganze Zahlen sind, von denen eine gerade, die andere ungerade ist, ist ihr Produkt gerade, oder gleichbedeutend $\frac18(a-b-1)(a-b+3)\equiv0\pmod4$. Daher kann anstelle des angegebenen Ausdrucks für den biquadratischen Charakter auch der folgende genommen werden:
\[
\frac14(a-b-1-bb)-\frac18(a-b-1)(a-b+3)=\frac18(-aa+2ab-3bb+1)
\]
\Needspace{7\baselineskip}
Diese Form empfiehlt sich auch dadurch, dass sie nicht auf primäre Moduln beschränkt ist, sondern nur voraussetzt, dass $a$ ungerade und $b$ gerade ist. Denn unter dieser Voraussetzung ist offenbar entweder $a+bi$ oder $-a-bi$ unter seinen Assoziierten primär, und der Wert jener Formel ist für beide Moduln derselbe.

\Article{64}
\SourceLeaf{146}%
Gehen wir von der letzten im vorigen Artikel gefundenen Regel aus, so finden wir
\[
\begin{array}{c|l}
\text{Zahl}&\text{Charakter}\equiv\\\hline
-1+i&\frac18(aa+2ab-bb-1)\\
-1-i&\frac18(-aa+2ab+bb+1)\\
+1-i&\frac18(aa+2ab+3bb-1)
\end{array}
\]

Das folgt sogleich daraus, dass der Charakter von $i$ gleich $\frac14(aa+bb-1)$, der von $-1$ dagegen $\frac12(aa+bb-1)\equiv\frac12bb$ ist, da $aa-1$ stets die Form $8n$ hat. Diese vier Regeln sind offenbar, obwohl sie bisher aus der Untersuchung von Zahlenbeispielen gewonnen wurden, so miteinander verbunden, dass mit dem abgeschlossenen Beweis einer von ihnen zugleich die drei übrigen bewiesen sind. Es ist kaum nötig zu bemerken, dass auch in diesen Regeln nur $a$ als ungerade und $b$ als gerade vorausgesetzt wird.

Will man Formeln verwenden, die auf primäre Moduln beschränkt sind, so kann man die folgende Form benutzen:
\[
\begin{array}{c|l}
\text{Zahl}&\text{Charakter}\equiv\\\hline
-1+i&\frac14(-a-b+1-bb)\\
-1-i&\frac14(a-b-1+bb)\\
+1-i&\frac14(-a-b+1+bb)
\end{array}
\]

Die einfachsten Formeln ergeben sich, wenn wir wie zu Beginn unserer Untersuchung von Zahlenbeispielen Moduln der ersten und zweiten Art unterscheiden. Die Charaktere sind
\[
\begin{array}{c|c|c}
\text{Zahl}&\text{Für Moduln der ersten Art}&\text{Für Moduln der zweiten Art}\\\hline
-1+i&\frac14(-a-b+1)&\frac14(-a-b-3)\\
-1-i&\frac14(a-b-1)&\frac14(a-b+3)\\
+1-i&\frac14(-a-b+1)&\frac14(-a-b+5)
\end{array}
\]

\Needspace{14\baselineskip}
\Article{65}
Für die Zahl $-1+2i$, zu der wir nun übergehen, verwenden wir ebenfalls dieselbe Unterscheidung zwischen den Moduln $a+bi$, für die $a\equiv1,b\equiv0$ gilt, und denen, für die $a\equiv3,b\equiv2$ gilt. Die Tabelle in Artikel~62 zeigt für jene Zahl die folgenden Zuordnungen:
\SourceLeaf{147}%
\[
\begin{array}{c|l}
\text{Charakter}&\text{Moduln der ersten Art}\\\hline
0&-3+8i,\ +5-8i,\ +9+4i,\ -11+4i\\
1&+1+4i,\ +5-4i,\ -7,\ -3-8i\\
2&+1-4i,\ +5+8i,\ -7-8i,\ -11\\
3&-3,\ +5+4i,\ +9-4i,\ -7+8i,\ -11-4i
\end{array}
\]

Führen wir jeden dieser Moduln auf seinen absolut kleinsten Rest nach dem Modul $-1+2i$ zurück, so sehen wir, dass alle, denen der Charakter $0$ entspricht, $\equiv1$ sind; diejenigen, denen der Charakter $1$ entspricht, sind $\equiv i$; diejenigen, deren Charakter $2$ ist, werden $\equiv-1$; schließlich werden alle, deren Charakter $3$ ist, $\equiv-i$. Die Charaktere der Zahlen $1,i,-1,-i$ für den Modul $-1+2i$ sind aber selbst der Reihe nach $0,1,2,3$. Somit ist in allen diesen $17$ Beispielen der Charakter der Zahl $-1+2i$ bezüglich eines Moduls $a+bi$ der ersten Art mit dem Charakter dieser Zahl bezüglich des Moduls $-1+2i$ identisch.

Ebenso findet man mithilfe der Tabelle die Zuordnungen
\[
\begin{array}{c|l}
\text{Charakter}&\text{Moduln der zweiten Art}\\\hline
0&+3+2i,\ -5-2i,\ -1+10i,\ -1-10i,\ +11+6i\\
1&+3-2i,\ -1+6i,\ -5-6i,\ +7+10i,\ +7-10i\\
2&-5+2i,\ -1-6i,\ +7-2i\\
3&-1-2i,\ +7+2i,\ -5+6i,\ +3+10i,\ +3-10i,\ +11-6i
\end{array}
\]

Führt man diese Moduln auf ihre kleinsten Reste nach dem Modul $-1+2i$ zurück, so erweisen sich alle, denen der Reihe nach die Charaktere $0,1,2,3$ entsprechen, den Zahlen $-1,-i,+1,+i$ kongruent. Diese Zahlen selbst haben aber, wenn umgekehrt $-1+2i$ als Modul genommen wird, der Reihe nach die Charaktere $2,3,0,1$. Somit unterscheidet sich in allen diesen $19$ Beispielen der Charakter der Zahl $-1+2i$ bezüglich eines Moduls der zweiten Art um zwei Einheiten vom Charakter dieser Zahl bezüglich der als Modul genommenen Zahl $-1+2i$.

Ferner sieht man ohne Mühe, dass für die Zahl $-1-2i$ ganz Ähnliches gilt.

\Article{66}
Für die Zahl $-3$ lassen wir die Unterscheidung zwischen Moduln der ersten und zweiten Art weg, da das Ergebnis zeigt, dass sie hier überflüssig ist. Es gelten somit die Zuordnungen
\SourceLeaf{148}%
\[
\begin{array}{c|l}
\text{Charakter}&\text{Moduln}\\\hline
0&\begin{gathered}-1+6i,\ -1-6i,\ -7,\ -5+6i,\\-5-6i,\ -11,\ 11+6i,\ 11-6i\end{gathered}\\[3pt]
1&\begin{gathered}-1-2i,\ 1-4i,\ -5+2i,\ 5+4i,\ 7+2i,\\5-8i,\ -1+10i,\ -7-8i,\ -11-4i,\ 7-10i\end{gathered}\\[3pt]
2&\begin{gathered}3+2i,\ 3-2i,\ -3+8i,\ -3-8i,\\9+4i,\ 3+10i,\ 3-10i\end{gathered}\\[3pt]
3&\begin{gathered}-1+2i,\ 1+4i,\ -5-2i,\ 5-4i,\ 7-2i,\\5+8i,\ -1-10i,\ -7+8i,\ -11+4i,\ 7+10i\end{gathered}
\end{array}
\]

\Needspace{12\baselineskip}
Führen wir diese Moduln auf ihre kleinsten Reste nach dem Modul $3$ zurück, so sehen wir, dass diejenigen, denen der Charakter $0$ entspricht, teils $\equiv1$, teils $\equiv-1$ sind; diejenigen, deren Charakter $1$ ist, werden entweder $\equiv1-i$ oder $\equiv-1+i$; diejenigen, deren Charakter $2$ ist, werden entweder $\equiv i$ oder $\equiv-i$; schließlich sind diejenigen, denen der Charakter $3$ zukommt, entweder $\equiv1+i$ oder $\equiv-1-i$. Aus dieser Untersuchung von Zahlenbeispielen schließen wir daher, dass der Charakter der Zahl $-3$ für einen Modul, der eine unter ihren Assoziierten primäre Primzahl ist, mit dem Charakter dieser Zahl selbst identisch ist, wenn $3$ oder gleichbedeutend $-3$ als Modul betrachtet wird.

\newpage
\Article{67}
Eine ähnliche Untersuchung von Zahlenbeispielen für andere Primzahlen zeigt, dass die Zahlen $3\pm2i,-1\pm6i,7\pm2i,-5\pm6i$ usw. Sätze liefern, die dem in Artikel~65 für die Zahl $-1+2i$ gefundenen ähnlich sind, dass sich dagegen die Zahlen $1\pm4i,5\pm4i,-3\pm8i,5\pm8i,9\pm4i$ usw. ebenso verhalten wie die Zahl $-3$. Die Untersuchung von Zahlenbeispielen führt somit zu einem höchst eleganten Satz,. den man entsprechend der Theorie quadratischer Reste in der Arithmetik reeller Zahlen den \textsc{Fundamentalsatz} der Theorie biquadratischer Reste nennen darf, nämlich:

\emph{Bezeichnen $a+bi,a^{\prime}+b^{\prime}i$ verschiedene, unter ihren jeweiligen Assoziierten primäre Primzahlen, also solche, die der Einheit nach dem Modul $2+2i$ kongruent sind, so ist der biquadratische Charakter der Zahl $a+bi$ bezüglich des Moduls $a^{\prime}+b^{\prime}i$ mit dem Charakter der Zahl $a^{\prime}+b^{\prime}i$ bezüglich des Moduls $a+bi$ identisch, wenn entweder beide Zahlen $a+bi,a^{\prime}+b^{\prime}i$ oder wenigstens eine von ihnen zur ersten Art gehören, also nach dem Modul $4$ der Einheit kongruent sind. Dagegen unterscheiden sich jene Charaktere um zwei Einheiten, wenn keine der Zahlen $a+bi,a^{\prime}+b^{\prime}i$ zur ersten Art gehört, also wenn beide nach dem Modul $4$ der Zahl $3+2i$ kongruent sind.}

\SourceLeaf{149}%
Trotz der großen Einfachheit dieses Satzes zählt sein Beweis jedoch zu den tiefsten Geheimnissen der höheren Arithmetik. Zumindest beim gegenwärtigen Stand lässt er sich nur durch die subtilsten Untersuchungen erschließen, die weit über die Grenzen der vorliegenden Abhandlung hinausgingen. Daher behalten wir uns die Veröffentlichung dieses Beweises sowie die Entwicklung des Zusammenhangs zwischen diesem Satz und jenen, die wir am Anfang dieser Abhandlung durch die Untersuchung von Zahlenbeispielen festzustellen begonnen haben, für eine dritte Abhandlung vor. Zum Abschluss geben wir jedoch schon hier an, was zum Beweis der in Artikel~63.~64 vorgeschlagenen Sätze erforderlich ist.

\Needspace{15\baselineskip}
\Article{68}
Wir beginnen mit Primzahlen $a+bi$, für die $b=0$ gilt (der dritten Art in Artikel~34). Damit die Zahl unter ihren Assoziierten primär ist, muss hier also $a$ eine negative reelle Primzahl der Form $-(4n+3)$ sein, für die wir $-q$ schreiben; solche Zahlen sind $-3,-7,-11,-19$ usw. Bezeichnet $\lambda$ den Charakter der Zahl $1+i$, wenn jene Zahl als Modul genommen wird, so muss gelten
\[
i^\lambda\equiv(1+i)^{\frac14(qq-1)}\equiv2^{\frac18(qq-1)}\pdot i^{\frac18(qq-1)}\pmod q
\]
Bekanntlich ist aber $2$ ein quadratischer Rest oder Nichtrest von $q$, je nachdem, ob $q$ die Form $8n+7$ oder die Form $8n+3$ hat. Daraus schließen wir, dass allgemein
\[
2^{\frac12(q-1)}\equiv(-1)^{\frac14(q+1)}\equiv i^{\frac12(q+1)}\pmod q
\]
gilt, und somit folgt durch Erheben zur Potenz mit dem Exponenten $\frac14(q+1)$
\[
2^{\frac18(qq-1)}\equiv i^{\frac18(q+1)^2}\pmod q
\]
Die vorhergehende Gleichung nimmt daher die Form
\[
i^\lambda\equiv i^{\frac18(q+1)^2+\frac18(qq-1)}\equiv i^{\frac14(qq+q)}\pmod q
\]
an, woraus
\[
\lambda\equiv\frac14(qq+q)\equiv\frac14(q+1)^2-\frac14(q+1)\pmod4
\]
folgt; oder, da $\frac14(q+1)^2\equiv0\pmod4$ gilt, $\lambda\equiv-\frac14(q+1)\equiv\frac14(a-1)\pmod4$. Das ist gerade der Satz von Artikel~63 für den Fall $b=0$.

\SourceLeaf{150}%

\newpage
\Article{69}
Viel schwieriger sind jedoch solche Moduln $a+bi$ zu behandeln, für die $b=0$ nicht gilt (Zahlen der vierten Art aus Art.~34); mehrere Untersuchungen müssen daher vorausgehen. Die Norm $aa+bb$, die eine reelle Primzahl der Form $4n+1$ sein wird, bezeichnen wir mit $p$.

Es sei $S$ die Sammlung aller einfach kleinsten Reste für den Modul $a+bi=m$ unter Ausschluss der Null, sodass die Anzahl der in $S$ enthaltenen Zahlen $=p-1$ ist. Es bezeichne $x+yi$ eine beliebige Zahl dieses Systems, und wir setzen $ax+by=\xi,ay-bx=\eta$. Dann sind $\xi,\eta$ ganze Zahlen zwischen den Grenzen $0$ und $p$, \emph{ohne die Grenzen selbst}. Denn im vorliegenden Fall, in dem $a,b$ teilerfremd sind, zeigen die Formeln aus Art.~45, nämlich $\eta\equiv k\xi,\xi\equiv-k\eta\pmod p$, dass keine der Zahlen $\xi,\eta$ $=0$ sein kann, ohne dass die andere zugleich verschwindet, sodass $x=0,y=0$ wird; diese Kombination haben wir bereits ausgeschlossen. Das Kriterium dafür, dass die Zahl $x+yi$ in $S$ enthalten ist, besteht also darin, dass die vier Zahlen $\xi,\eta,p-\xi,p-\eta$ positiv sind.

Ferner bemerken wir, dass für keine solche Zahl $\xi=\eta$ gelten kann. Daraus würde nämlich $p(x+y)=a(\xi+\eta)+b(\xi-\eta)=2a\xi$ folgen, was widersinnig ist, da keiner der Faktoren $2,a,\xi$ durch $p$ teilbar ist. Ebenso zeigt die Gleichung $p(x-y+a+b)=2a\xi+(a+b)(p-\xi-\eta)$, dass $\xi+\eta=p$ nicht gelten kann. Da die Zahlen $\xi-\eta,p-\xi-\eta$ daher entweder positiv oder negativ sein müssen, gewinnen wir daraus eine Unterteilung des Systems $S$ in vier Sammlungen $C,C^{\prime},C^{\prime\prime},C^{\prime\prime\prime}$, denen wir die Zahlen folgendermaßen zuordnen:
\[
\begin{array}{c|ll}
\text{In die Sammlung}&\multicolumn{2}{c}{\text{Zahlen, für die}}\\\hline
C&\xi-\eta\text{ positiv},&p-\xi-\eta\text{ positiv}\\
C^{\prime}&\xi-\eta\text{ positiv},&p-\xi-\eta\text{ negativ}\\
C^{\prime\prime}&\xi-\eta\text{ negativ},&p-\xi-\eta\text{ negativ}\\
C^{\prime\prime\prime}&\xi-\eta\text{ negativ},&p-\xi-\eta\text{ positiv}
\end{array}
\]

Das Kriterium für eine Zahl der Sammlung $C$ ist also eigentlich sechsfach: Die sechs Zahlen $\xi,\eta,p-\xi,p-\eta,\xi-\eta,p-\xi-\eta$ müssen positiv sein. Doch die Bedingungen $2,5$ und $6$ schließen die übrigen offenbar bereits ein. Entsprechendes gilt für die Sammlungen $C^{\prime},C^{\prime\prime},C^{\prime\prime\prime}$, sodass die vollständigen Kriterien dreifach sind, nämlich:
\SourceLeaf{151}%
\[
\begin{array}{c|lll}
\text{Für die Sammlung}&\multicolumn{3}{c}{\text{Folgende Zahlen müssen positiv sein}}\\\hline
C&\eta,&\xi-\eta,&p-\xi-\eta\\
C^{\prime}&p-\xi,&\xi-\eta,&\xi+\eta-p\\
C^{\prime\prime}&p-\eta,&\eta-\xi,&\xi+\eta-p\\
C^{\prime\prime\prime}&\xi,&\eta-\xi,&p-\xi-\eta
\end{array}
\]

\Needspace{10\baselineskip}
Auch ohne unseren Hinweis wird jeder leicht erkennen, dass bei der geometrischen Darstellung komplexer Zahlen (siehe Art.~39) die Zahlen des Systems $S$ im Inneren des Quadrats liegen, dessen Seiten die Punkte verbinden, die die Zahlen $0,a+bi,(1+i)(a+bi),i(a+bi)$ darstellen, und dass die Unterteilung des Systems $S$ der Teilung des Quadrats durch seine Diagonalen entspricht. Hier haben wir jedoch rein arithmetische Überlegungen vorgezogen und überlassen der Kürze halber die Veranschaulichung durch eine geometrische Darstellung dem erfahrenen Leser.

\Needspace{22\baselineskip}
\Article{70}
Sind vier komplexe Zahlen $r=x+yi,r^{\prime}=x^{\prime}+y^{\prime}i,r^{\prime\prime}=x^{\prime\prime}+y^{\prime\prime}i,r^{\prime\prime\prime}=x^{\prime\prime\prime}+y^{\prime\prime\prime}i$ so miteinander verbunden, dass $r^{\prime}=m+ir,r^{\prime\prime}=m+ir^{\prime}=(1+i)m-r,r^{\prime\prime\prime}=m+ir^{\prime\prime}=im-ir$ gilt, und nimmt man an, dass die erste, $r$, zur Sammlung $C$ gehört, so gehören die übrigen $r^{\prime},r^{\prime\prime},r^{\prime\prime\prime}$ der Reihe nach zu den Sammlungen $C^{\prime},C^{\prime\prime},C^{\prime\prime\prime}$. Setzt man nämlich $\xi=ax+by,\eta=ay-bx,\xi^{\prime}=ax^{\prime}+by^{\prime},\eta^{\prime}=ay^{\prime}-bx^{\prime},\xi^{\prime\prime}=ax^{\prime\prime}+by^{\prime\prime},\eta^{\prime\prime}=ay^{\prime\prime}-bx^{\prime\prime},\xi^{\prime\prime\prime}=ax^{\prime\prime\prime}+by^{\prime\prime\prime},\eta^{\prime\prime\prime}=ay^{\prime\prime\prime}-bx^{\prime\prime\prime}$, so findet man
\[
\begin{aligned}
\eta&=p-\xi^{\prime}=p-\eta^{\prime\prime}=\xi^{\prime\prime\prime}\\
\xi-\eta&=\xi^{\prime}+\eta^{\prime}-p=\eta^{\prime\prime}-\xi^{\prime\prime}=p-\xi^{\prime\prime\prime}-\eta^{\prime\prime\prime}\\
p-\xi-\eta&=\xi^{\prime}-\eta^{\prime}=\xi^{\prime\prime}+\eta^{\prime\prime}-p=\eta^{\prime\prime\prime}-\xi^{\prime\prime\prime}
\end{aligned}
\]
woraus die Richtigkeit des Satzes mithilfe der Kriterien unmittelbar folgt. Da wiederum $r=m+ir^{\prime\prime\prime}$ gilt, sieht man leicht: Gehört $r$ nach Voraussetzung zu $C^{\prime}$, so gehören die Zahlen $r^{\prime},r^{\prime\prime},r^{\prime\prime\prime}$ der Reihe nach zu $C^{\prime\prime},C^{\prime\prime\prime},C$; gehört jene zu $C^{\prime\prime}$, so gehören diese zu $C^{\prime\prime\prime},C,C^{\prime}$; und gehört jene schließlich zu $C^{\prime\prime\prime}$, so gehören diese zu $C,C^{\prime},C^{\prime\prime}$.

Zugleich folgt daraus, dass die einzelnen Sammlungen $C,C^{\prime},C^{\prime\prime},C^{\prime\prime\prime}$ gleich viele Zahlen enthalten, nämlich $\frac14(p-1)$.

\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. 37}{de-paper-five-native151-art37}\centerline{\textbf{37.}}\nobreak\smallskip
\textsc{Satz.} \emph{Es bezeichne $k$ eine ganze Zahl, die durch $m$ nicht teilbar ist. Multipliziert man jede Zahl der Sammlung $C$ mit $k$ und verteilt die einfach kleinsten Reste der Produkte nach dem
\SourceLeaf{152}%
Modul $m$ auf die Sammlungen $C,C^{\prime},C^{\prime\prime},C^{\prime\prime\prime}$, wobei die Anzahlen der zu diesen einzelnen Sammlungen gehörigen Reste der Reihe nach mit $c,c^{\prime},c^{\prime\prime},c^{\prime\prime\prime}$ bezeichnet werden, so ist der Charakter der Zahl $k$ bezüglich des Moduls $m$ $\equiv c^{\prime}+2c^{\prime\prime}+3c^{\prime\prime\prime}\pmod4$.}

\Needspace{22\baselineskip}
\emph{Beweis.} Es seien jene $c$ kleinsten Reste, die zu $C$ gehören, $\alpha,\beta,\gamma,\delta$ usw.; ferner seien die $c^{\prime}$ Reste, die zu $C^{\prime}$ gehören, $m+i\alpha^{\prime},m+i\beta^{\prime},m+i\gamma^{\prime},m+i\delta^{\prime}$ usw.; weiter seien die $c^{\prime\prime}$ Reste, die zu $C^{\prime\prime}$ gehören, $(1+i)m-\alpha^{\prime\prime},(1+i)m-\beta^{\prime\prime},(1+i)m-\gamma^{\prime\prime},(1+i)m-\delta^{\prime\prime}$ usw.; und schließlich seien die $c^{\prime\prime\prime}$ Reste, die zu $C^{\prime\prime\prime}$ gehören, $im-i\alpha^{\prime\prime\prime},im-i\beta^{\prime\prime\prime},im-i\gamma^{\prime\prime\prime},im-i\delta^{\prime\prime\prime}$ usw. Wir betrachten nun vier Produkte, nämlich:
\begin{enumerate}
\GaussNewcommand{\labelenumi}{\arabic{enumi})}
\item das Produkt aus allen $\frac14(p-1)$ Zahlen, die die Sammlung $C$ bilden:
\item das Produkt der Produkte, die durch Multiplikation jeder dieser Zahlen mit $k$ entstanden sind;
\item das Produkt aus den kleinsten Resten dieser Produkte, also aus den Zahlen $\alpha,\beta,\gamma,\delta$ usw., $m+i\alpha^{\prime},m+i\beta^{\prime}$ usw. usw.
\item das Produkt aus allen $c+c^{\prime}+c^{\prime\prime}+c^{\prime\prime\prime}$ Zahlen $\alpha,\beta,\gamma,\delta$ usw., $\alpha^{\prime},\beta^{\prime},\gamma^{\prime},\delta^{\prime}$ usw., $\alpha^{\prime\prime},\beta^{\prime\prime},\gamma^{\prime\prime},\delta^{\prime\prime}$ usw.
\end{enumerate}
Bezeichnen wir diese vier Produkte der Reihe nach mit $P,P^{\prime},P^{\prime\prime},P^{\prime\prime\prime}$, so gilt offenbar
\[
\begin{gathered}
P^{\prime}=k^{\frac14(p-1)}P,\quad P^{\prime}\equiv P^{\prime\prime},\quad
P^{\prime\prime}\equiv P^{\prime\prime\prime}i^{c^{\prime}+2c^{\prime\prime}+3c^{\prime\prime\prime}}\pmod m
\end{gathered}
\]
und daher
\[
Pk^{\frac14(p-1)}\equiv P^{\prime\prime\prime}i^{c^{\prime}+2c^{\prime\prime}+3c^{\prime\prime\prime}}\pmod m
\]

Es ist aber leicht zu sehen, dass die Zahlen $\alpha^{\prime},\allowbreak\beta^{\prime},\allowbreak\gamma^{\prime},\allowbreak\delta^{\prime}$ usw., $\alpha^{\prime\prime},\allowbreak\beta^{\prime\prime},\allowbreak\gamma^{\prime\prime},\allowbreak\delta^{\prime\prime}$ usw., $\alpha^{\prime\prime\prime},\allowbreak\beta^{\prime\prime\prime},\allowbreak\gamma^{\prime\prime\prime},\allowbreak\delta^{\prime\prime\prime}$ usw. sämtlich zur Sammlung $C$ gehören und sowohl untereinander als auch von den Zahlen $\alpha,\allowbreak\beta,\allowbreak\gamma,\allowbreak\delta$ usw. verschieden sind, ebenso wie diese selbst untereinander verschieden sind. Alle diese Zahlen zusammen müssen daher, wenn man von ihrer Reihenfolge absieht, mit allen Zahlen, die die Sammlung $C$ bilden, vollständig übereinstimmen. Daraus folgt $P=P^{\prime\prime\prime}$, also
\[
Pk^{\frac14(p-1)}\equiv Pi^{c^{\prime}+2c^{\prime\prime}+3c^{\prime\prime\prime}}\pmod m
\]
Da schließlich keiner der einzelnen Faktoren des Produkts $P$ durch $m$ teilbar ist, folgt
\[
k^{\frac14(p-1)}\equiv i^{c^{\prime}+2c^{\prime\prime}+3c^{\prime\prime\prime}}\pmod m
\]
sodass $c^{\prime}+2c^{\prime\prime}+3c^{\prime\prime\prime}$ der Charakter der Zahl $k$ bezüglich des Moduls $m$ ist. Q.~E.~D.

\SourceLeaf{153}%
\Needspace{12\baselineskip}
\Article{72}
Um den allgemeinen Satz des vorigen Artikels auf die Zahl $1+i$ anzuwenden, müssen wir die Sammlung $C$ erneut in zwei kleinere Sammlungen $G$ und $G^{\prime}$ unterteilen. Zur Sammlung $G$ rechnen wir die Zahlen $x+yi$, für die $ax+by=\xi$ kleiner als $\frac12p$ ist, zur anderen Sammlung $G^{\prime}$ diejenigen, für die $\xi$ größer als $\frac12p$ ist. Die Anzahlen der in den Sammlungen $G,G^{\prime}$ enthaltenen Zahlen bezeichnen wir der Reihe nach mit $g,g^{\prime}$, sodass $g+g^{\prime}=\frac14(p-1)$ gilt.

Das vollständige Kriterium für die zu $G$ gehörigen Zahlen besteht also darin, dass die drei Zahlen $\eta,\xi-\eta,p-2\xi$ positiv sind. Denn die dritte Bedingung für die Sammlung $C$, nach der $p-\xi-\eta$ positiv sein muss, ist in diesen Bedingungen bereits enthalten, da $p-\xi-\eta=(\xi-\eta)+(p-2\xi)$ gilt. Ebenso besteht das vollständige Kriterium für die zu $G^{\prime}$ gehörigen Zahlen in positiven Werten der drei Zahlen $\eta,p-\xi-\eta,2\xi-p$.

Daraus folgt leicht, dass das Produkt einer beliebigen Zahl der Sammlung $G$ mit der Zahl $1+i$ zur Sammlung $C^{\prime\prime\prime}$ gehört. Setzt man nämlich
\[
\begin{gathered}
(x+yi)(1+i)=x^{\prime}+y^{\prime}i,\quad\text{und}\quad ax^{\prime}+by^{\prime}=\xi^{\prime},\ ay^{\prime}-bx^{\prime}=\eta^{\prime},\ \text{erhält man}\\
\xi^{\prime}=\xi-\eta,\quad\eta^{\prime}-\xi^{\prime}=2\eta,\quad p-\xi^{\prime}-\eta^{\prime}=p-2\xi
\end{gathered}
\]
so ist das Kriterium dafür, dass die Zahl $x+yi$ zur Sammlung $G$ gehört, identisch mit dem Kriterium dafür, dass die Zahl $x^{\prime}+y^{\prime}i$ zur Sammlung $C^{\prime\prime\prime}$ gehört.

Auf genau dieselbe Weise zeigt man, dass das Produkt einer beliebigen Zahl der Sammlung $G^{\prime}$ mit $1+i$ zur Sammlung $C^{\prime\prime}$ gehört.

\Needspace{12\baselineskip}
Geben wir also im vorigen Artikel $k$ den Wert $1+i$, so gilt $c=0,c^{\prime}=0,c^{\prime\prime}=g^{\prime},c^{\prime\prime\prime}=g$, und der Charakter der Zahl $1+i$ wird $3g+2g^{\prime}=\frac12(p-1)+g$. Da die Charaktere der Zahlen $i,-1$ $\frac14(p-1),\frac12(p-1)$ sind, sind die Charaktere der Zahlen $-1+i,-1-i,1-i$ der Reihe nach $\frac34(p-1)+g,g,\frac14(p-1)+g$. Somit kommt es nun ganz auf die Bestimmung der Zahl $g$ an.

\newpage
\Article{73}
Was wir in den Art.~69---72 dargelegt haben, ist eigentlich unabhängig von der Voraussetzung, dass $m$ eine primäre Zahl ist. Von nun an nehmen wir jedoch wenigstens an, dass $a$ ungerade und $b$ gerade ist und außerdem $a,b$ und $a-b$ positive Zahlen sind. Zunächst müssen wir die Grenzen der Werte von $x$ in der Sammlung $G$ bestimmen.

\SourceLeaf{154}%
Setzt man $ay-bx=\eta,(a+b)x-(a-b)y=\zeta,p-2ax-2by=\theta$, so besteht das Kriterium für die Zahlen $x+yi$, die zur Sammlung $G$ gehören, in den drei Bedingungen, dass $\eta,\zeta,\theta$ positive Zahlen sind. Da $px=(a-b)\eta+a\zeta,p(a-2x)=a\theta+2b\eta$ gilt, müssen offenbar $x$ und $2a-x$ positive Zahlen sein, oder $x$ muss einer der Zahlen $1,2,3\ldots\frac12(a-1)$ gleich sein. Da ferner $(a-b)\theta=2b\zeta+p(a-b-2x)$ gilt, ist klar: Solange $x$ kleiner als $\frac12(a-b)$ ist, schließt die zweite Bedingung (nach der $\zeta$ positiv sein muss) die dritte (dass $\theta$ positiv sein muss) bereits ein. Ist dagegen $x$ größer als $\frac12(a-b)$, so ist die zweite Bedingung bereits in der dritten enthalten. Für die Werte von $x$, nämlich $1,2,3\ldots\frac12(a-b-1)$, braucht man daher nur dafür zu sorgen, dass $\eta$ und $\zeta$ positiv werden, oder dass $y$ größer als $\frac{bx}{a}$ und kleiner als $\frac{(a+b)x}{a-b}$ ist. Für einen solchen gegebenen Wert von $x$ beträgt die Gesamtzahl der Zahlen $x+yi$ somit
\[
\left[\frac{(a+b)x}{a-b}\right]-\left[\frac{bx}{a}\right]
\]
wenn wir die Klammern in derselben Bedeutung verwenden, in der wir sie bereits an verschiedenen anderen Stellen gebraucht haben (vgl. \emph{Theorematis arithm. dem. nova}, Art.~4, und \emph{Theorematis fund. in doctr. de residuis quadr.} usw., \emph{Algorithm. nov.}, Art.~3). Für die Werte von $x$, nämlich $\frac12(a-b+1),\frac12(a-b+3)\dotsfour\frac12(a-1)$, genügt es dagegen, $\eta$ und $\theta$ positive Werte zu geben, oder $y$ größer als $\frac{bx}{a}$ und kleiner als $\frac{p-2ax}{2b}$ oder $\frac12b+\frac{aa-2ax}{2b}$ zu machen. Für einen solchen gegebenen Wert von $x$ beträgt die Gesamtzahl der Zahlen $x+yi$ daher
\[
\left[\frac12b+\frac{aa-2ax}{2b}\right]-\left[\frac{bx}{a}\right]
\]
Daraus folgt, dass die Anzahl der Zahlen der Sammlung $G$
\[
g=\Sigma\left[\frac{(a+b)x}{a-b}\right]+\Sigma\left[\frac12b+\frac{aa-2ax}{2b}\right]-\Sigma\left[\frac{bx}{a}\right]
\]
ist; dabei erstreckt sich die erste Summe über alle ganzzahligen Werte von $x$ von $1$ bis $\frac12(a-b-1)$, die zweite von $\frac12(a-b+1)$ bis $\frac12(a-1)$ und die dritte von $1$ bis $\frac12(a-1)$.

\Needspace{14\baselineskip}
Verwenden wir das Zeichen $\varphi$ in derselben Bedeutung wie an der angeführten Stelle (\emph{Theorematis fund.} usw., \emph{Algor. nov.}, Art.~3), sodass also
\[
\varphi(t,u)=\left[\frac{u}{t}\right]+\left[\frac{2u}{t}\right]+\left[\frac{3u}{t}\right]\dotsfour+\left[\frac{t^{\prime}u}{t}\right]
\]
gilt, wobei $t,u$ beliebige positive Zahlen und $t^{\prime}$ die Zahl $[\frac12t]$ bezeichnen, so wird jener erste Term $=\varphi(a-b,a+b)$, der dritte $=-\varphi(a,b)$; der zweite wird dagegen
\SourceLeaf{155}%
\[
=\frac14bb+\Sigma\left[\frac{aa-2ax}{2b}\right]
\]
Schreibt man jedoch die Terme in umgekehrter Reihenfolge, so gilt
\[
\begin{aligned}
\Sigma\left[\frac{aa-2ax}{2b}\right]&=\left[\frac{a}{2b}\right]+\left[\frac{3a}{2b}\right]+\left[\frac{5a}{5b}\right]+\dotsfour+\left[\frac{(b-1)a}{2b}\right]\\
&=\varphi(2b,a)-\varphi(b,a)
\end{aligned}
\]
Unsere Formel nimmt daher die folgende Gestalt an:
\[
g=\varphi(a-b,a+b)+\varphi(2b,a)-\varphi(a,b)-\varphi(b,a)+\frac14bb
\]

Betrachten wir zunächst den Term $\varphi(a-b,a+b)$, der unmittelbar in $\varphi(a-b,2b)+1+2+3+\text{ usw. }+\frac12(a-b-1)$ oder in
\[
\varphi(a-b,2b)+\frac18((a-b)^2-1)
\]
übergeht.

Da ferner nach dem allgemeinen Satz $\varphi(t,u)+\varphi(u,t)=[\frac12t]\pdot[\frac12u]$ gilt, wenn $t,u$ teilerfremde positive ganze Zahlen sind, haben wir
\[
\varphi(a-b,2b)=\frac12b(a-b-1)-\varphi(2b,a-b)
\]
und somit
\[
\varphi(a-b,a+b)=\frac18(aa+2ab-3bb-4b-1)-\varphi(2b,a-b)
\]

Ordnen wir die Teile von $\varphi(2b,a-b)$ folgendermaßen an:
\[
\begin{aligned}
&\left[\frac{a-b}{2b}\right]+\left[\frac{3(a-b)}{2b}\right]+\left[\frac{5(a-b)}{2b}\right]+\text{ usw. }+\left[\frac{(b-1)(a-b)}{2b}\right]\\
&+\left[\frac{a-b}{b}\right]+\left[\frac{2(a-b)}{b}\right]+\left[\frac{3(a-b)}{b}\right]+\text{ usw. }+\left[\frac{\frac12b(a-b)}{b}\right]
\end{aligned}
\]
Die zweite Reihe wird offenbar
\[
\begin{aligned}
&=\varphi(b,a-b)=\varphi(b,a)-1-2-3-\text{ usw. }-\frac12b\\
&=\varphi(b,a)-\frac18(bb+2b)
\end{aligned}
\]
Die erste Reihe stellen wir nach Umkehrung ihrer Gliederfolge so dar:
\[
\begin{aligned}
&\left[\frac12(a+1-b)-\frac{a}{2b}\right]+\left[\frac12(a+3-b)-\frac{3a}{2b}\right]\\
&+\left[\frac12(a+5-b)-\frac{5a}{2b}\right]+\text{usw.}+\left[\frac12(a-1)-\frac{(b-1)a}{2b}\right]
\end{aligned}
\]
Dieser Ausdruck. Da für eine ganze Zahl $t$ und eine gebrochene Zahl $u$ allgemein $[t-u]=t-1-[u]$ gilt, geht er in den folgenden über:
\[
\begin{aligned}
&\frac18b(2a-4-b)-\left[\frac{a}{2b}\right]-\left[\frac{3a}{2b}\right]-\left[\frac{5a}{2b}\right]-\text{ usw. }-\left[\frac{(b-1)a}{2b}\right]\\
&=\frac18b(2a-4-b)-\varphi(2b,a)+\varphi(b,a)
\end{aligned}
\]

\SourceLeaf{156}%
Daraus folgt
\[
\varphi(2b,a-b)=2\varphi(b,a)-\varphi(2b,a)+\frac14b(a-3-b)
\]
und daher
\[
\varphi(a-b,a+b)=\varphi(2b,a)-2\varphi(b,a)+\frac18(aa-bb+2b-1)
\]
Setzen wir diesen Wert in die oben angegebene Formel für $g$ ein und außerdem $\varphi(a,b)+\varphi(b,a)=\frac14b(a-1)$, so erhalten wir
\[
g=2\varphi(2b,a)-2\varphi(b,a)+\frac18(aa-2ab+bb+4b-1)
\]

\newpage
\Article{74}
Durch genau dieselben Überlegungen erledigt sich der Fall, in dem $a$, $b$ positiv bleiben, aber $a-b$ negativ oder $b-a$ positiv ist. Die Gleichungen $p(a-2x)=2b\eta+a\theta$, $p(b-a+2x)=2b\zeta+(b-a)\theta$ zeigen, dass $\frac12a-x$ und $x+\frac12(b-a)$ positiv sein müssen und somit $x$ einer der Zahlen $-\frac12(b-a-1),-\frac12(b-a-3),-\frac12(b-a-5)\dotsfour+\frac12(a-1)$ gleich sein muss. Ferner folgt aus der Gleichung $px+(b-a)\eta=a\zeta$, dass für negative Werte von $x$ die Bedingung, nach der $\eta$ positiv sein muss, bereits in der Bedingung enthalten ist, nach der $\zeta$ positiv sein muss; das Umgekehrte gilt, wenn $x$ ein positiver Wert gegeben wird. Die Werte von $y$ müssen daher für einen bestimmten negativen Wert von $x$ zwischen $\frac{(a+b)x}{a-b}$ und $\frac{p-2ax}{2b}$, für einen positiven Wert von $x$ dagegen zwischen $\frac{bx}{a}$ und $\frac{p-2ax}{2b}$ liegen. Für $x=0$ sind diese Grenzen offenbar $0$ und $\frac{p-2ax}{2b}$, wobei der Wert $y=0$ selbst ausgeschlossen ist. Daraus folgt
\[
g=-\Sigma\left[\frac{(a+b)x}{a-b}\right]+\Sigma\left[\frac12b+\frac{aa-2ax}{2b}\right]-\Sigma\left[\frac{bx}{a}\right]
\]
wobei sich die erste Summe über alle negativen Werte von. $x$ von $-1$ bis $-\frac12(b-a-1)$ erstreckt, die zweite über alle Werte von $x$ von $-\frac12(b-a-1)$ bis $\frac12(a-1)$ und die dritte über alle positiven Werte von $x$ von $+1$ bis $\frac12(a-1)$. So ergibt die erste Summe $-\varphi(b-a,b+a)$, die zweite wie im vorigen Artikel $\frac14bb+\varphi(2b,a)-\varphi(b,a)$ und schließlich die dritte $-\varphi(a,b)$, also gilt
\[
g=-\varphi(b-a,b+a)+\varphi(2b,a)-\varphi(b,a)-\varphi(a,b)+\frac14bb
\]
Nun erhält man auf dieselbe Weise wie im vorigen Artikel
\SourceLeaf{157}%
\[
\begin{aligned}
\varphi(b-a,b+a)&=\varphi(b-a,2b)-\frac18((b-a)^2-1)\\
&=\frac18(3bb-2ab-aa-4b+1)-\varphi(2b,b-a)
\end{aligned}
\]
sowie
\[
\varphi(2b,b-a)=\varphi(2b,a)-2\varphi(b,a)+\frac14b(b-1-a)
\]
und somit
\[
\varphi(b-a,b+a)=2\varphi(b,a)-\varphi(2b,a)+\frac18(bb-aa-2b+1)
\]
und schließlich
\[
g=2\varphi(2b,a)-2\varphi(b,a)+\frac18(aa-2ab+bb+4b-1)
\]
Damit ist bewiesen, dass dieselbe Formel für $g$ gilt, ob $a-b$ positiv oder negativ ist, sofern $a$, $b$ positiv sind.

\Article{75}
Um eine weitere Reduktion zu erreichen, setzen wir
\[
\begin{aligned}
L&=\left[\frac{a}{2b}\right]+\left[\frac{2a}{2b}\right]+\left[\frac{3a}{2b}\right]+\text{usw.}+\left[\frac{\frac12ba}{2b}\right]\\
M&=\left[\frac{(\frac12b+1)a}{2b}\right]+\left[\frac{(\frac12b+2)a}{2b}\right]+\left[\frac{(\frac12b+3)a}{2b}\right]+\text{usw.}+\left[\frac{ba}{2b}\right]\\
N&=\left[\frac{a+b}{2b}\right]+\left[\frac{2a+b}{2b}\right]+\left[\frac{3a+b}{2b}\right]+\text{usw.}+\left[\frac{\frac12ba+b}{2b}\right]
\end{aligned}
\]
Man sieht leicht, dass allgemein $[u]+[u+\frac12]=[2u]$ gilt, welche reelle Größe $u$ auch bezeichnen mag. Daher gilt $L+N=\varphi(b,a)$, und da offenbar $L+M=\varphi(2b,a)$ ist, folgt
\[
\varphi(2b,a)-\varphi(b,a)=M-N
\]

Ferner ist ersichtlich, dass die Summe aus dem ersten Glied der Reihe $N$ und dem vorletzten Glied der Reihe $M$, nämlich $\left[\frac{a+b}{2b}\right]+\left[\frac{(b-1)a}{2b}\right]$, $=\frac12(a-1)$ wird und dass dieselbe Summe aus dem zweiten Glied der Reihe $N$ und dem drittletzten Glied der Reihe $M$ entsteht, und so weiter. Da auch das letzte Glied der Reihe $M$ $=\frac12(a-1)$ ist, das letzte Glied der Reihe $N$ dagegen $=\left[\frac{a+2}{4}\right]=\frac14(a\mp1)$, wobei das obere oder untere Vorzeichen gilt, je nachdem $a$ die Form $4n+1$ oder $4n-1$ hat, erhalten wir
\[
M+N=\frac14(a-1)b+\frac14(a\mp1)
\]
und daher
\[
\varphi(2b,a)-\varphi(b,a)=\frac14(a-1)b+\frac14(a\mp1)-2N
\]

\SourceLeaf{158}%
Die in den Art.~73 und 74 gefundene Formel für $g$ geht somit in die folgende über:
\[
g=\frac18((a+b)^2-1)+2n-4N
\]
wobei $a\mp1=4n$ gesetzt wird und $n$ eine ganze Zahl ist. Da daraus $1=16nn-8an+aa$ folgt, lässt sich diese Formel auch so darstellen:
\[
g=\frac18(-aa+2ab+bb+1)+4(\frac12(a+1)n-nn-N)
\]
Da $g$ der Charakter der Zahl $-1-i$ für den Modul $a+bi$ ist, ist dieser Charakter daher $\equiv\frac18(-aa+2ab+bb+1)\pmod4$. Das ist genau der oben (Art.~64) durch Untersuchung von Beispielen gefundene Satz; daraus folgen unmittelbar die Sätze über die Charaktere der Zahlen $1+i$, $1-i$, $-1+i$. Somit sind diese vier Sätze für den Fall, dass $a$ und $b$ positiv sind, nun streng bewiesen.

\Needspace{16\baselineskip}
\Article{76}
Bleibt $a$ positiv und ist $b$ negativ, so setzen wir $b=-b^{\prime}$, sodass $b^{\prime}$ positiv wird. Es ist nun bewiesen, dass für den Modul $a+b^{\prime}i$ der Charakter der Zahl $-1-i$ $\equiv\frac18(-aa+2ab^{\prime}+b^{\prime}b^{\prime}+1)\pmod4$ ist. Daher ist der Charakter der Zahl $-1+i$ für den Modul $a-b^{\prime}i$ nach dem in Art.~62 angegebenen Satz $\equiv\frac18(aa-2ab^{\prime}-b^{\prime}b^{\prime}-1)$, das heißt, der Charakter der Zahl $-1+i$ für den Modul $a+bi$ wird $\equiv\frac18(aa+2ab-bb-1)$. Das ist genau der in Art.~64 angegebene Satz, aus dem die drei übrigen über die Charaktere der Zahlen $1+i$, $1-i$, $-1-i$ unmittelbar folgen. Somit sind diese Sätze auch für den Fall bewiesen, dass $b$ negativ ist, also für alle Fälle, in denen $a$ positiv ist.

Ist schließlich $a$ negativ, so setzen wir $a=-a^{\prime}$, $b=-b^{\prime}$. Nach dem bereits Bewiesenen ist der Charakter der Zahl $1+i$ bezüglich des Moduls $a^{\prime}+b^{\prime}i$ $\equiv\frac18(-a^{\prime}a^{\prime}+2a^{\prime}b^{\prime}-3b^{\prime}b^{\prime}+1)\pmod4$, und es ist gleichgültig, ob wir die Zahl $a^{\prime}+b^{\prime}i$ oder ihre entgegengesetzte Zahl $-a^{\prime}-b^{\prime}i$ als Modul nehmen. Also ist der Charakter der Zahl $1+i$ bezüglich des Moduls $a+bi$ offenbar $\equiv\frac18(-aa+2ab-3bb+1)$, und Entsprechendes gilt für die Charaktere der Zahlen $1-i$, $-1+i$, $-1-i$.

Daraus schließen wir, dass der Beweis der Sätze über die Charaktere der Zahlen $1+i$, $1-i$, $-1+i$, $-1-i$ (Art.~63. 64) keiner Einschränkung mehr unterliegt.
\BookRule{.28\linewidth}

\clearpage\SourceLeaf{159}%
\thispagestyle{empty}
\pdfbookmark[0]{Besprechungen eigener Schriften}{de-notices-title}\hypertarget{de-notices-title}{}\zlabel{de-notices-title}
\begin{center}
\vspace*{1in}{\Large BESPRECHUNGEN\par}
\vspace{.4in}{\large EIGENER\par}
\vspace{.4in}{\Large SCHRIFTEN.\par}
\end{center}

\clearpage\SourceLeaf{161}%
\GaussNewcommand{\BookRunningTitle}{Besprechungen eigener Schriften}
\pdfbookmark[1]{Theorematis arithmetici demonstratio nova. Besprechung 1808 Mai 12}{de-notice-1808-05-12}
\begin{center}
\rule{.86\linewidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 1808 Mai 12.\par
\rule{.86\linewidth}{.3pt}
\end{center}

Eine vom Herrn Professor \textsc{Gauss} am 15. Januar dieses Jahres der Königlichen Gesellschaft der Wissenschaften vorgelegte Abhandlung,
\begin{center}\emph{Theorematis arithmetici demonstratio nova},\end{center}
deren Inhalt wir hier noch vorstellen müssen, behandelt den berühmten Fundamentalsatz der Lehre von den quadratischen Resten, der sowohl in der gesamten \emph{höheren Arithmetik} als auch in den angrenzenden Teilen der Analysis eine so wichtige Rolle spielt. Bekanntlich heißt eine ganze Zahl $a$ \emph{quadratischer Rest} der ganzen Zahl $b$, wenn es Zahlen der Form $xx-a$ gibt, die durch $b$ teilbar sind; im entgegengesetzten Fall heißt $a$ \emph{quadratischer Nichtrest} von $b$. Die Zahl $a$ kann positiv oder negativ sein, $b$ wird dagegen stets als positiv angesehen. Die höhere Arithmetik lehrt, dass alle Primzahlen $b$, für die eine gegebene Zahl $a$ quadratischer Rest ist, in bestimmten linearen Formen enthalten sind, während andere lineare Formen alle Primzahlen enthalten, von denen $a$ Nichtrest ist. So ist zum Beispiel $-1$ quadratischer Rest aller Primzahlen der Form $4n+1$ und quadratischer Nichtrest aller Primzahlen der Form $4n+3$; ferner ist $+2$ quadratischer Rest aller Primzahlen der Formen $8n+1$, $8n+7$, dagegen quadratischer Nichtrest aller Primzahlen der Formen $8n+3$, $8n+5$. Es gibt unendlich viele ähnliche spezielle Sätze; sie alle lassen sich aber aus der Verbindung der beiden angeführten
\SourceLeaf{162}%
mit dem folgenden allgemeinen Satz ableiten: Zwei verschiedene positive (ungerade) Primzahlen, $p$, $q$, stehen stets in \emph{derselben} wechselseitigen Beziehung (das heißt, die eine ist quadratischer Rest oder Nichtrest der anderen, je nachdem die andere Rest oder Nichtrest der ersten ist), wenn entweder beide die Form $4n+1$ haben oder wenigstens eine diese Form hat. Ihre wechselseitige Beziehung ist dagegen entgegengesetzt (das heißt, die eine ist Nichtrest der anderen, wenn diese Rest von jener ist, und umgekehrt), wenn \emph{beide} zugleich die Form $4n+3$ haben. Das ist der erwähnte Fundamentalsatz, den man in mehr als einer Gestalt ausdrücken kann. Die hier gewählte ist diejenige, in der er in der Abhandlung des Herrn Professor \textsc{Gauss} neu bewiesen wird.

Die schönsten Sätze der höheren Arithmetik, insbesondere auch die hier behandelten, haben die Eigenart, dass sie anhand von Zahlenbeispielen leicht entdeckt werden können, ihre Beweise dagegen äußerst tief verborgen liegen und nur durch sehr tiefgehende Untersuchungen aufzuspüren sind. Gerade das verleiht der höheren Arithmetik jenen zauberischen Reiz, der sie zum Lieblingsgebiet der führenden Mathematiker gemacht hat, ganz abgesehen von ihrem unerschöpflichen Reichtum, in dem sie alle anderen Teile der reinen Mathematik so weit übertrifft. Die beiden oben erwähnten speziellen Sätze waren schon \textsc{Fermat} bekannt, der nach eigener Aussage auch ihre Beweise besaß. Ob er sich darin täuschte, können wir nicht entscheiden, da er nie etwas darüber veröffentlicht hat. Für möglich dürfen wir es aber gewiss halten, da es mehrere Beispiele von Selbsttäuschung bei anderen großen Mathematikern gibt, insbesondere bei \textsc{Euler}, \textsc{Legendre} und auch bei \textsc{Fermat} selbst. Den ersten Beweis des ersten dieser Sätze gab \textsc{Euler}. Den anderen zu beweisen gelang diesem großen Mathematiker jedoch trotz seiner eifrigen, über viele Jahre fortgesetzten Bemühungen nicht; erst \textsc{Lagrange} war es vorbehalten, diese Lücke zu schließen. Beide Mathematiker bewiesen auch verschiedene andere spezielle Sätze; eine größere Anzahl aber, die sie anhand von Zahlenbeispielen fanden, entzog sich stets ihren Beweisversuchen. Es ist indessen ein merkwürdiges Spiel des Zufalls, dass beide Mathematiker auf diesem Weg nicht den allgemeinen Fundamentalsatz entdeckten, der sich so einfach formulieren lässt. Zuerst hat ihn, wenn auch in etwas anderer Gestalt, \textsc{Legendre} in der \emph{Histoire de l'Académie des Sciences de Paris} 1785 vorgetragen. Sowohl dort als auch später in seinem Werk \emph{Essai d'une théorie des nombres} versuchte
\SourceLeaf{163}%
dieser ausgezeichnete Analyst, den Beweis auf sehr scharfsinnige Untersuchungen zu gründen. Diese führten dennoch nicht zum gewünschten Ziel, das, wenn wir uns nicht irren, auf diesem Weg auch nicht erreicht werden konnte.

Der Verfasser der Abhandlung, der diese Besprechung gewidmet ist, betrat das Gebiet der höheren Arithmetik zu einer Zeit, als ihm alle früheren Arbeiten anderer Mathematiker auf diesem Gebiet völlig unbekannt waren. Diesem Umstand ist hauptsächlich zuzuschreiben, dass er überall einen ganz eigenen Weg eingeschlagen hat. Jenen Fundamentalsatz fand er zwar schon sehr früh anhand von Zahlenbeispielen; doch erst ein ganzes Jahr später gelang es ihm nach vielen Schwierigkeiten und vergeblichen Versuchen, den ersten vollkommen strengen Beweis zu finden, der im vierten Abschnitt seiner \emph{Disquisitiones Arithmeticae} entwickelt wird. Dieser Beweis beruht jedoch auf sehr mühsamen und weitläufigen Ausführungen. Später fand er noch drei andere Beweise, die zwar von dieser Unbequemlichkeit frei sind, dafür aber andere sehr tiefgehende und ihrem Inhalt nach völlig andersartige Untersuchungen voraussetzen. Einer dieser Beweise ist ebenfalls im angeführten Werk in Art.~262 mitgeteilt; die beiden anderen werden zu gegebener Zeit bekannt gemacht werden. Es blieb also immer der Wunsch, einen kürzeren Beweis zu finden, der von andersartigen Untersuchungen unabhängig wäre. Der Verfasser hofft daher, dass die Freunde der höheren Arithmetik mit Vergnügen einen fünften Beweis aufnehmen werden, der in der vorliegenden Abhandlung auf weniger als fünf Seiten dargestellt wird und in jeder Hinsicht nichts zu wünschen übrig zu lassen scheint. Bei der gedrängten Kürze dieses Beweises können wir hier freilich nur eine unvollkommene Vorstellung von seinem Verlauf geben. Mehr wäre hier umso überflüssiger, als der Band XVI der \emph{Commentationes}, in dem er bereits abgedruckt ist, demnächst erscheinen wird.

\Needspace{30\baselineskip}
Die Grundlage des Beweises ist der folgende neue Satz: Es sei $p$ eine (positive ungerade) Primzahl und $k$ eine beliebige ganze Zahl, die durch $p$ nicht teilbar ist. Wenn ferner unter den Resten, die bei der Division der $\frac12(p-1)$ Produkte $k$, $2k$, $3k\dotsfour\frac12(p-1)k$ durch $p$ entstehen, insgesamt $\mu$ größer als $\frac12p$ sind (also $\frac12(p-1)-\mu$ kleiner als $\frac12p$), so ist $k$ quadratischer Rest von $p$, wenn $\mu$ gerade ist, dagegen quadratischer Nichtrest, wenn $\mu$ ungerade ist. Die Zahl $\mu$, die nur von $k$
\SourceLeaf{164}%
und $p$ abhängt, bezeichnen wir mit dem Zeichen $(k,p)$. Durch eine Folge von Schlüssen, die sich nicht auszugsweise wiedergeben lassen, wird nun gezeigt, dass für zwei teilerfremde ungerade Zahlen $k$ und $p$ die Zahl $(k,p)+(p,k)+\frac14(k-1)(p-1)$ stets \emph{gerade} ist. Daraus folgt, dass immer dann, wenn $k$ und $p$ beide die Form $4n+3$ haben, eine der Zahlen $(k,p)$, $(p,k)$ gerade und die andere ungerade sein muss. In allen anderen Fällen dagegen, also wenn beide Zahlen $k$ und $p$ oder wenigstens eine von ihnen die Form $4n+1$ haben, müssen entweder .$(k,p)$, $(p,k)$ beide zugleich gerade oder beide zugleich ungerade sein. Zusammen mit dem obigen Satz ergibt sich daraus der Fundamentalsatz unmittelbar.---Auf demselben Weg, auf dem diese Ergebnisse gefunden werden, wird in der Abhandlung zugleich ein neuer Beweis der beiden oben erwähnten speziellen Sätze gegeben: Man zeigt nämlich leicht, dass $(-1,p)=\frac12(p-1)$ gilt, also eine gerade oder ungerade Zahl ist, je nachdem $p$ die Form $4n+1$ oder $4n+3$ hat; ebenso gilt $(2,p)=\frac14(p-1)$, wenn $p$ die Form $4n+1$ hat, und $(2,p)=\frac14(p+1)$, wenn $p$ die Form $4n+3$ hat. Daher ist $(2,p)$ gerade, wenn $p$ die Form $8n+1$ oder $8n+7$ hat, dagegen ungerade, wenn $p$ die Form $8n+3$ oder $8n+5$ hat.
\BookRule{.28\linewidth}

\clearpage\SourceLeaf{165}%
\pdfbookmark[1]{Summatio quarumdam serierum singularium. Besprechung 1808 September 19}{de-notice-1808-09-19}
\begin{center}
\rule{.98\linewidth}{.3pt}\par
Göttingische Gelehrte Anzeigen.\quad 1808 September 19.\par
\rule{.98\linewidth}{.3pt}
\end{center}

Eine vom Herrn Professor \textsc{Gauss} der Königlichen Gesellschaft der Wissenschaften vorgelegte Vorlesung,
\begin{center}\emph{Summatio quarumdam serierum singularium},\end{center}
soll eine bemerkenswerte Untersuchung zur Kreisteilung, deren Grundlage bereits in den \emph{Disquisitionibus Arithmeticis} gelegt war, ausführlicher und in größerer Allgemeinheit entwickeln, sie mit vollständigen Beweisen versehen und ihren unerwarteten Zusammenhang mit anderen wichtigen Wahrheiten zeigen. Es bezeichne $n$ eine Primzahl, $k$ eine beliebige ganze Zahl, die durch $n$ nicht teilbar ist, und $\omega$ den Bogen $\frac1n360^{0}$. Die verschiedenen, unter den Zahlen $1,2,3,4,\dotsfour n-1$ vorkommenden quadratischen Reste von $n$ seien mit $a,a^{\prime},a^{\prime\prime}$ usw. bezeichnet; die nach deren Ausschluss verbleibenden Zahlen, also die quadratischen Nichtreste von $n$, dagegen mit $b,b^{\prime},b^{\prime\prime}$ usw. Dann ist im angeführten Werk in Art.~356 bewiesen, dass in dem Fall, in dem $n$ die Form $4n+1$ hat,
\[
\left.\begin{aligned}
&\cos ak\omega+\cos a^{\prime}k\omega+\cos a^{\prime\prime}k\omega+\text{usw.}\\
&-\cos bk\omega-\cos b^{\prime}k\omega-\cos b^{\prime\prime}k\omega-\text{usw.}
\end{aligned}\right\}=\pm\surd n.
\]
und
\[
\left.\begin{aligned}
&\sin ak\omega+\sin a^{\prime}k\omega+\sin a^{\prime\prime}k\omega+\text{usw.}\\
&-\sin bk\omega-\sin b^{\prime}k\omega-\sin b^{\prime\prime}k\omega-\text{usw.}
\end{aligned}\right\}=0
\]
\SourceLeaf{166}%
gilt, während in dem Fall, in dem $n$ die Form $4m+3$ hat, die Summe der ersten Reihe $=0$ und die der zweiten $=\pm\surd n$ wird. Das Vorzeichen der Wurzelgröße hängt vom Wert der Zahl $k$ oder vielmehr von ihrer Beziehung zu $n$ ab und lässt sich für \emph{alle} Werte von $k$ bei einem gegebenen Wert von $n$ leicht bestimmen, sobald es für \emph{einen} bestimmt ist. Man kann nämlich zeigen, dass für alle Werte von $k$, die quadratische Reste von $n$ sind, stets \emph{dasselbe} Vorzeichen gilt und dann das entgegengesetzte für alle quadratischen Nichtreste von $n$. Da die Untersuchung im angeführten Werk bereits so weit geführt war und nur noch die Bestimmung des Vorzeichens für irgendeinen Wert von $k$ fehlte, hätte man glauben sollen, dass sich nach Erledigung der Hauptsache diese genauere Bestimmung leicht ergänzen ließe. Das lag umso näher, als die Untersuchung von Zahlenbeispielen sofort ein äußerst einfaches Ergebnis liefert: Für $k=1$ oder für alle Werte, die quadratische Reste von $n$ sind, muss die Wurzelgröße in den obigen Formeln stets \emph{positiv} genommen werden. Doch bei der Suche nach einem Beweis dieser Beobachtung stoßen wir auf ganz unerwartete Schwierigkeiten. Das Verfahren, das so befriedigend zur Bestimmung des absoluten Werts jener Reihen führte, erweist sich als völlig unzureichend, wenn die Vorzeichen vollständig bestimmt werden sollen. Den \emph{metaphysischen} Grund dieses Phänomens (um den bei französischen Mathematikern üblichen Ausdruck zu gebrauchen) muss man darin suchen, dass die Analysis bei der Kreisteilung zwischen den Bögen $\omega,2\omega,3\omega\ldots(n-1)\omega$ keinen Unterschied macht, sondern sie alle auf dieselbe Weise erfasst. Da die Untersuchung dadurch ein neues Interesse erhält, fand Herr Professor \textsc{Gauss} darin gewissermaßen eine Aufforderung, nichts unversucht zu lassen, um die Schwierigkeit zu überwinden. Erst nach vielen und verschiedenartigen vergeblichen Versuchen gelang ihm dies auf einem auch für sich bemerkenswerten Weg. Er geht nämlich von der Summation einiger Reihen aus, deren Glieder die folgende Form haben:
\[
\frac{(1-x^m)(1-x^{m-1})(1-x^{m-2})\ldots(1-x^{m-\mu+1})}{(1-x)\ (1-xx)\ (1-x^3)\dotsfour(1-x^\mu)}
\]
Bezeichnen wir der Kürze halber eine solche Funktion mit $(m,\mu)$, die, wie in der Abhandlung gezeigt wird, stets ein \emph{Polynom} in $x$ ist, so brechen die Reihen
\SourceLeaf{167}%
\[
1-(m,1)+(m,2)-(m,3)+\text{usw.}
\]
\[
1+x^{\frac12}(m,1)+x(m,2)+x^{\frac32}(m,3)+\text{usw.}
\]
nach dem Glied an Stelle $m+1$ ab, sofern $m$ eine positive ganze Zahl bezeichnet. Für gerade Werte von $m$ wird die Summe der ersten Reihe
\[
=(1-x)(1-x^3)(1-x^5)\ldots(1-x^{m-1})
\]
und $=0$ für ungerade Werte von $m$; die Summe der zweiten Reihe wird dagegen stets
\[
=(1+x^{\frac12})(1+x)(1+x^{\frac32})\ldots(1+x^{\frac12m})
\]
Auch für gebrochene und negative Werte von $m$ führt die Summation dieser Reihen zu interessanten Ergebnissen, obwohl diese für den gegenwärtigen Zweck nicht nötig sind. Wir begnügen uns damit, hier nur eines davon anzugeben. Die unendliche Reihe
\[
1+x+x^3+x^6+x^{10}+\text{usw.}
\]
deren Exponenten die Dreieckszahlen sind, ist das Produkt aus den Faktoren
\[
\frac{1-xx}{1-x}\times\frac{1-x^4}{1-x^3}\times\frac{1-x^6}{1-x^5}\times\frac{1-x^8}{1-x^7}\ \text{usw.}
\]
\begin{samepage}
oder, wenn man es vorzieht, aus
\[
(1+x)^2(1+xx)^2(1+x^3)^2(1+x^4)^2\ \text{usw.}
\]
multipliziert mit
\[
(1-x)(1-xx)1-x^3)(1-x^4)\ \text{usw.}
\]
\end{samepage}

Darzulegen, wie diese Summationen auf den Hauptgegenstand angewandt werden, würde uns hier zu weit führen. Wir dürfen die Leser umso eher auf die Abhandlung selbst verweisen, als sie bald im Druck erscheinen wird. Die oben angeführten Summationen sind nur ein spezieller Fall der Summation der folgenden Reihen:
\[
1+\cos k\omega+\cos4k\omega+\cos9k\omega+\text{usw.}+\cos(n-1)^2k\omega=T
\]
\[
\sin k\omega+\sin4k\omega+\sin9k\omega+\text{usw.}+\sin(n-1)^2k\omega=U
\]
die in der Abhandlung für alle Werte von $k$ und ohne die Einschränkung
\SourceLeaf{168}%
behandelt wird, dass $n$ eine Primzahl sein muss. Es wird nämlich gezeigt, dass
\[
T=\pm\surd n,\quad T=\pm\surd n,\quad T=0,\quad T=0
\]
und
\[
U=\pm\surd n,\quad U=0,\quad U=0,\quad U=\pm\surd n
\]
gilt, je nachdem $n$ die Formen $4m,4m+1,4m+2,4m+3$ der Reihe nach hat. Das Vorzeichen der Wurzelgröße hängt hier wiederum von $k$ ab. Seine Bestimmung, die die Unterscheidung vieler einzelner Fälle erfordert, wird auf zwei verschiedenen Wegen so entwickelt und bewiesen, dass nichts zu wünschen übrig bleiben wird. Der Vergleich dieser beiden Wege führt außerdem zu dem folgenden sehr bemerkenswerten Satz: Ist $n$ das Produkt aus beliebig vielen verschiedenen ungeraden Primzahlen $a,b,c,d$ usw., von denen insgesamt $\mu$ die Form $4m+3$ haben, und kommen unter jenen Faktoren insgesamt $\nu$ vor, von denen jeder das Produkt der übrigen (also der Reihe nach $\frac na,\frac nb,\frac nc,\frac nd$ usw.) zum quadratischen Nichtrest hat, so ist $\nu$ gerade, wenn $\mu$ die Form $4m$ oder $4m+1$ hat, dagegen ungerade, wenn $\mu$ die Form $4m+2$ oder $4m+3$ hat. Der bekannte Fundamentalsatz über die quadratischen Reste ist nur ein spezieller Fall dieses Satzes; umgekehrt lässt sich der eben angegebene Satz leicht aus diesem Fundamentalsatz ableiten. Durch diese Untersuchungen besitzt man also zugleich einen vierten Beweis dieses wichtigen Satzes, den der Verfasser zuerst auf zwei ganz verschiedenen Wegen in den \emph{Disquisitionibus Arithmeticis} und vor Kurzem auf einem dritten, ebenso verschiedenen Weg in einer eigenen Abhandlung bewiesen hatte.
\BookRule{.28\linewidth}

\clearpage
\SourceLeaf{169}%
\pdfbookmark[0]{Göttingische gelehrte Anzeigen. 1817 März 10.}{de-notice1817march10}\hypertarget{de-notice1817march10}{}\zlabel{de-notice1817march10}
\begin{center}
\rule{.82\linewidth}{.35pt}\par
Göttingische gelehrte Anzeigen.\quad 1817 März 10.\par
\rule{.82\linewidth}{.35pt}
\end{center}
Am 10. Februar reichte Herr Hofrat \textsc{Gauss} der Königlichen Gesellschaft eine Vorlesung mit dem Titel ein:
\begin{center}\itshape
Theorematis fundamentalis in doctrina de residuis quadraticis demonstrationes et ampliationes novae.
\end{center}

Es ist eine Besonderheit der höheren Arithmetik, dass sich so viele ihrer schönsten Sätze mit größter Leichtigkeit durch die Untersuchung von Zahlenbeispielen entdecken lassen, während ihre Beweise keineswegs naheliegen. Oft findet man diese erst nach vielen vergeblichen Versuchen mithilfe tiefgehender Untersuchungen und glücklicher Kombinationen. Dieses bemerkenswerte Phänomen entspringt der oft wunderbaren Verknüpfung der verschiedenartigen Lehren in diesem Teil der Mathematik. Eben deshalb lassen sich Sätze, für die man anfangs jahrelang vergeblich einen Beweis gesucht hatte, später häufig auf mehreren ganz verschiedenen Wegen beweisen. Sobald ein neuer Satz anhand von Zahlenbeispielen entdeckt ist, muss man die Auffindung \emph{irgendeines} Beweises freilich als erstes Erfordernis ansehen. Ist dies aber gelungen, so darf man in der höheren Arithmetik die Untersuchung nicht immer für abgeschlossen und die Suche nach anderen Beweisen für überflüssigen Luxus halten. Denn zum einen findet man gewöhnlich die schönsten und einfachsten
\SourceLeaf{170}%
Beweise nicht zuerst; zum anderen macht gerade die Einsicht in die wunderbare Verknüpfung der Wahrheit der höheren Arithmetik einen Hauptreiz dieses Studiums aus und führt nicht selten wiederum zur Entdeckung neuer Wahrheiten. Aus diesen Gründen ist hier die Auffindung neuer Beweise für schon bekannte Wahrheiten oft als mindestens ebenso wichtig anzusehen wie die Entdeckung der Wahrheit selbst. Kennern der höheren Arithmetik sind diese Überlegungen nicht neu. Bekanntlich besteht ein großer Teil von \textsc{Eulers} Verdiensten um sie darin, Beweise für Sätze gefunden zu haben, die schon \textsc{Fermat}, wie es scheint anhand von Zahlenbeispielen, entdeckt hatte.

Die Lehre von den quadratischen Resten veranschaulicht das eben Gesagte. Sie beruht hauptsächlich auf dem sogenannten Fundamentaltheorem: Die wechselseitigen Beziehungen zweier (ungerader positiver) Primzahlen zueinander (insofern die eine quadratischer Rest oder Nichtrest der anderen ist) sind gleich, wenn eine oder beide Primzahlen die Form $4k+1$ haben, dagegen entgegengesetzt, wenn beide Primzahlen die Form $4k+3$ haben. Für Leser, die mit der höheren Arithmetik weniger vertraut sind, erinnern wir daran, dass eine ganze Zahl quadratischer Rest einer anderen heißt, wenn die erste durch Addition eines Vielfachen der zweiten ein Quadrat ergeben kann; Nichtrest dagegen, wenn dies unmöglich ist. Die Geschichte dieses schönen Satzes, der sich anhand von Zahlenbeispielen äußerst leicht finden lässt, wollen wir hier nicht vollständig wiederholen. Wir bemerken nur, dass der Verfasser der vorliegenden Abhandlung nach anfangs ziemlich lange vergeblich angestellten Untersuchungen nach und nach bereits vier ganz verschiedene Beweise gegeben hat. Zwei davon stehen in den \emph{Disquisitionibus Arithmeticis}; der dritte bildet den Gegenstand einer eigenen Abhandlung im sechzehnten Band der Commentationes, und der vierte ist in die Abhandlung \emph{summatio quarumdam serierum singularium} im ersten Band der \emph{Commentationes recentiores} eingearbeitet. Zu diesen beiden Abhandlungen kann man unsere Besprechungen von 1808, Mai 12 und September 19, heranziehen; dort finden sich auch ausführlichere historische Nachweise. Dass der Verfasser bei diesen vier Beweisen nicht stehen geblieben ist, obwohl jeder für sich an Strenge nichts zu wünschen übrig lässt, bedarf bei den Freunden der höheren Arithmetik keiner Rechtfertigung. Dennoch hätte er sich wahrscheinlich nicht so eifrig bemüht, noch weitere Beweise hinzuzufügen, wenn
\SourceLeaf{171}%
ihn nicht ein besonderer Umstand dazu veranlasst hätte, der hier erwähnt werden muss. Seit dem Jahr 1805 hatte er begonnen, sich mit den Theorien der kubischen und biquadratischen Reste zu beschäftigen, die noch weitaus reichhaltiger und interessanter sind als die Theorie der quadratischen Reste. Bei diesen Untersuchungen zeigten sich dieselben Erscheinungen wie bei jener, nur gleichsam in vergrößertem Maßstab. Sobald der richtige Weg eingeschlagen war, fand man anhand von Zahlenbeispielen sogleich eine Anzahl höchst einfacher Sätze, die diese Theorien ganz ausschöpfen, den Sätzen über quadratische Reste überraschend ähnlich sind und insbesondere auch ein Gegenstück zum Fundamentaltheorem bieten. Doch waren hier die Schwierigkeiten, völlig befriedigende Beweise für diese Sätze zu finden, noch viel größer. Erst nach vielen Versuchen, die über eine beträchtliche Reihe von Jahren fortgesetzt wurden, erreichte der Verfasser schließlich sein Ziel. Die große Analogie zwischen den Sätzen über quadratische und über höhere Reste ließ vermuten, dass es auch für beide analoge Beweise geben müsse. Die zuerst für quadratische Reste gefundenen Beweisarten ließen sich jedoch auf höhere Reste überhaupt nicht anwenden; gerade dies war der Beweggrund, für die ersteren immer weitere neue Beweise zu suchen. Der Verfasser wünscht daher, dass man die vorliegende Abhandlung, die noch einige neue Hilfsmittel für die Theorie der quadratischen Reste erschließt, als Vorläuferin der Theorie der kubischen und biquadratischen Reste betrachtet. Diese will er künftig veröffentlichen; ihre Gegenstände gehören zu den schwierigsten der höheren Arithmetik.

Die vorliegende Abhandlung besteht aus drei voneinander unabhängigen Teilen. Sie enthält den fünften und sechsten Beweis des Fundamentaltheorems und eine neue, mit dem dritten Beweis zusammenhängende Methode,\textperiodcentered\ um zu entscheiden, ob eine gegebene ganze Zahl quadratischer Rest oder Nichtrest einer gegebenen Primzahl ist. Unter den ersten vier Beweisen war der dritte unstreitig derjenige, der die größte Einfachheit mit der Unabhängigkeit von andersartigen Untersuchungen verband. Deshalb hat ihn auch \textsc{Legendre} in die neue Ausgabe seines \emph{Essai d'une théorie des nombres} aufgenommen. Der \emph{fünfte} Beweis scheint dem dritten in beiden Hinsichten mindestens gleichzukommen. Beide Beweise sind insofern verwandt, als sie von demselben Satz ausgehen; in ihrer weiteren Durchführung sind sie jedoch völlig von\SourceLeaf{172}%
einander verschieden. Dieser Satz lautet: Es sei $m$ eine (positive ungerade) Primzahl und $M$ eine ganze, durch $m$ nicht teilbare Zahl. Wenn ferner unter den Resten, die bei Division der Produkte
\[
M,\ 2M,\ 3M,\ 4M\mathinner{.\,.\,.\,.\,.\,.}\tfrac12(m-1)M
\]
durch $m$ entstehen, die Anzahl derjenigen, die größer als $\frac12m$ sind, mit $n$ bezeichnet wird, so ist $M$ quadratischer Rest oder Nichtrest von $m$, je nachdem $n$ gerade oder ungerade ist. Um nun zum Beweis des Fundamentaltheorems zu gelangen, nimmt man an, dass auch $M$ eine ungerade positive Primzahl ist und $N$ bezüglich $M$ und $m$ dasselbe bedeutet wie $n$ bezüglich $m$ und $M$. Ob $N$ gerade oder ungerade ist, entscheidet also, ob $m$ quadratischer Rest oder Nichtrest von $M$ ist. Durch eine sehr kurze Folge von Schlüssen zeigt der Verfasser, dass die Anzahl aller positiven ganzen Zahlen, die zugleich kleiner als $\frac12mM$ sind, bei Division durch $m$ einen Rest kleiner als $\frac12m$ und bei Division durch $M$ einen Rest kleiner als $\frac12M$ lassen,
\[
=\tfrac18(m-1)(M-1)+\tfrac12n+\tfrac12N
\]
und folglich stets
\[
\tfrac14(m-1)(M-1)+n+N
\]
eine gerade Zahl ist. Hat also mindestens eine der Zahlen $m,M$ die Form $4k+1$, sodass $\frac14(m-1)(M-1)$ gerade ist, so ist auch $n+N$ gerade; folglich sind $n$ und $N$ entweder beide gerade oder beide ungerade. Haben dagegen sowohl $m$ als auch $M$ die Form $4k+3$, so ist $n+N$ notwendig ungerade, also eine der Zahlen $n,N$ gerade und die andere ungerade. Zusammen mit dem obigen Satz folgt daraus unmittelbar das Fundamentaltheorem.

Der \emph{sechste} Beweis ist ebenso kurz und elegant wie der fünfte, beruht aber auf etwas kunstvolleren Kombinationen. Der beschränkte Raum dieser Blätter erlaubt nur, unter Weglassung der Einzelheiten, den Hauptgedanken zu berühren. Es bezeichnen:
\begin{description}
\item[$p,q$] zwei (verschiedene positive ungerade) Primzahlen,
\item[$\alpha$] eine sogenannte \emph{primitive Wurzel} zum Modul $p$, also eine durch $p$ nicht teilbare (hier positive) ganze Zahl, für die keine niedrigere Potenz als $\alpha^{p-1}$ modulo $p$ zu eins kongruent ist
\item[$x$] eine unbestimmte Größe
\SourceLeaf{173}%
\item[$\xi$] die Funktion
\[
x-x^\alpha+x^\zeta-x^\eta+x^\theta-\text{usw.}-x^\lambda
\]
wobei der bequemeren Drucklegung wegen $\zeta,\eta,\theta\ldots\lambda$ anstelle der Zahlen $\alpha\alpha,\allowbreak \alpha^3,\allowbreak \alpha^4\ldots\allowbreak \alpha^{p-2}$ stehen;
\item[$\varepsilon$] die Einheit, positiv genommen, wenn $p$ die Form $4k+1$, negativ, wenn $p$ die Form $4k+3$ hat;
\item[$\delta$] die Einheit, positiv genommen, wenn mindestens eine der Zahlen $p,q$ die Form $4k+1$ hat, negativ, wenn beide die Form $4k+3$ haben;
\item[$\gamma$] die Einheit, positiv genommen, wenn $q$ quadratischer Rest von $p$ ist, negativ, wenn $q$ quadratischer Nichtrest von $p$ ist;
\item[$\beta$] die Einheit, positiv genommen, wenn $p$ quadratischer Rest von $q$, negativ, wenn $p$ quadratischer Nichtrest von $q$ ist.
\end{description}

Nach diesen Vorbereitungen folgt leicht aus Art. 51 der \emph{Disquisitiones Arithmeticae}, dass die Funktion
\[
\xi^q-x^q+x^{q\alpha}-x^{q\zeta}+x^{q\eta}-x^{q\theta}+\text{usw.}+x^{q\lambda}
\]
nach dem Ausmultiplizieren nur durch $q$ teilbare Koeffizienten hat. Setzt man diese Funktion $=qX$, so ist $X$ ein \emph{Polynom}, dessen Koeffizienten ebenfalls ganze Zahlen sind. Durch Schlüsse, auf die hier näher einzugehen zu weit führen würde, wird in der Abhandlung bewiesen, dass die Funktion $qX\xi$ bei Division durch $x^{p-1}+x^{p-2}+x^{p-3}+x^{p-4}+\text{usw.}+x+1$ den Rest
\[
\varepsilon p(\delta p^{\frac12(q-1)}-\gamma)
\]
lässt, dass also bei Division der Funktion $X\xi$ durch denselben Divisor der Rest
\[
\frac{\varepsilon p(\delta p^{\frac12(q-1)}-\gamma)}{q}
\]
entsteht. Diese Größe muss daher eine ganze Zahl sein. Da $\delta\delta=1$ ist, folgt daraus leicht, dass
\[
p^{\frac12(q-1)}-\gamma\delta
\]
durch $q$ teilbar sein muss. Nach einem bekannten Satz ist auch $p^{\frac12(q-1)}-\beta$ durch $q$ teilbar. Somit muss $\beta=\gamma\delta$ gelten, woraus wiederum unmittelbar das Fundamentaltheorem folgt.

\clearpage\SourceLeaf{174}%
Das Fundamentaltheorem kann zusammen mit einigen bekannten Sätzen zu einer ziemlich kurzen Lösung der Aufgabe dienen, zu entscheiden, ob eine gegebene positive ganze Zahl quadratischer Rest oder Nichtrest einer gegebenen Primzahl ist, wie in der Abhandlung ausführlich gezeigt wird. Weiteres Nachdenken über den dritten Beweis des Fundamentaltheorems führte den Verfasser jedoch zu einer noch viel geschmeidigeren Lösung. Sie bildet den dritten Teil der Abhandlung. Hier geben wir nur ihre abschließende Regel an und lassen die Herleitung aus Gründen der Kürze weg. Soll entschieden werden, ob die positive ganze Zahl $b$, die durch die Primzahl $a$ nicht teilbar ist, quadratischer Rest oder Nichtrest von dieser ist, so bilde man genau wie bei der Suche nach dem größten gemeinsamen Teiler von $a$ und $b$ die Gleichungen
\[
\begin{aligned}
a&=\beta b+c\\
b&=\gamma c+d\\
c&=\delta d+e\\
d&=\varepsilon e+f\text{ usw.}
\end{aligned}
\]
bis man in der Folge der Zahlen $a,b,c,d,e,f$ usw. auf .die Einheit kommt. Man. bezeichne die Zahlen $\frac12a,\frac12b,\frac12c,\frac12d$ usw., unter Weglassung ihres Bruchteils $\frac12$, sofern einige der Zahlen $a,b,c,d$ usw. ungerade sind, mit $a^{\prime},b^{\prime},c^{\prime},d^{\prime}$ usw. Man nenne $\mu$ die Anzahl der in der Folge $a^{\prime},b^{\prime},c^{\prime},d^{\prime}$ usw. vorkommenden Paare unmittelbar aufeinanderfolgender ungerader Zahlen. Schließlich nenne man $\nu$ die Anzahl der ungeraden Zahlen in der Folge $\beta,\gamma,\delta,\varepsilon$ usw., denen in der Folge $b^{\prime},c^{\prime},d^{\prime},e^{\prime}$ usw. der Reihe nach eine Zahl der Form $4k+1$ oder $4k+2$ entspricht. Dann ist $b$ quadratischer Rest oder Nichtrest von $a$, je nachdem $\mu+\nu$ gerade oder ungerade ist, mit der einzigen Ausnahme, dass zugleich $b$ gerade ist und $a$ die Form $8k+3$ oder $8k+5$ hat. In diesem Fall gilt die entgegengesetzte Regel: Ein gerades $\mu+\nu$ zeigt an, dass $b$ quadratischer Nichtrest von $a$ ist, ein ungerades $\mu+\nu$ dagegen, dass $b$ quadratischer Rest von $a$ ist.
\BookRule{.28\linewidth}

\clearpage
\SourceLeaf{175}%
\pdfbookmark[0]{Göttingische gelehrta Anzeigen. 1825 April 11.}{de-notice1825april11}\hypertarget{de-notice1825april11}{}\zlabel{de-notice1825april11}
\begin{center}
\rule{.82\linewidth}{.35pt}\par
.Göttingische gelehrta Anzeigen.\quad 1825 April 11.\par
\rule{.82\linewidth}{.35pt}
\end{center}
Am 5. April legte Herr Hofrat \textsc{Gauss} der Königlichen Gesellschaft eine Vorlesung mit dem Titel vor:
\begin{center}\itshape
Theoria Residuorum Biquadraticorum, Commentatio prima.
\end{center}

Die Theorie der quadratischen Reste bildet bekanntlich einen der interessantesten Teile der höheren Arithmetik. Nach vielfach wiederholten Untersuchungen kann man sie jetzt als vollendet und abgeschlossen betrachten. Nachrichten zu ihrer Geschichte finden sich in diesen Blättern von 1808 Mai 12 und September 19 sowie von 1817 März 10. An der letzten Stelle wurden auch bereits einige vorläufige Angaben zu den Nachforschungen gemacht, die der Verfasser der vorliegenden Abhandlung seit dem Jahr 1805 über die verwandte, ebenso fruchtbare und interessante, aber viel schwierigere Theorie der kubischen und biquadratischen Reste angestellt hatte. Obwohl er schon damals die wesentlichen Grundzüge dieser Theorie kannte, haben ihn bisher andere Arbeiten daran gehindert, etwas davon zu veröffentlichen. Erst jetzt konnte er sich mit der Ausarbeitung eines Teils dieser Untersuchungen befassen. Den Anfang macht die Theorie der biquadratischen Reste, die mit der Theorie der quadratischen Reste näher verwandt ist als die der kubischen. Die vorliegende Abhandlung soll jedoch
\SourceLeaf{176}%
diesen überaus reichhaltigen Gegenstand noch keineswegs ausschöpfen. Die Entwicklung der \emph{allgemeinen} Theorie, die eine ganz eigene Erweiterung des Gebiets der höheren Arithmetik verlangt, bleibt einer künftigen Fortsetzung vorbehalten. In diese erste Abhandlung sind diejenigen Untersuchungen aufgenommen, die sich ohne eine solche Erweiterung vollständig darstellen ließen. Von den Ergebnissen kann diese Besprechung nur einen Teil hervorheben.

Eine ganze Zahl $a$ heißt biquadratischer Rest der ganzen Zahl $p$, wenn es Zahlen der Form $x^4-a$ gibt, die durch $p$ teilbar sind; biquadratischer Nichtrest dagegen, wenn keine Zahlen dieser Form durch $p$ teilbar sein können. Offenbar sind alle biquadratischen Reste von $p$ zugleich quadratische Reste derselben Zahl und damit alle quadratischen Nichtreste auch biquadratische Nichtreste. Nicht alle quadratischen Reste sind jedoch zugleich biquadratische Reste. Es genügt, die Untersuchungen auf den Fall zu beschränken, dass $p$ eine Primzahl der Form $4n+1$ und $a$ nicht durch $p$ teilbar ist, da sich alle anderen Fälle leicht darauf zurückführen lassen.

Die Untersuchungen dieses Gegenstands gliedern sich in zwei Teile, je nachdem, ob $p$ oder $a$ als gegeben betrachtet wird. Der erste ist viel weniger schwierig als der zweite und im Vergleich zu ihm als ganz elementar anzusehen. Alles Wesentliche, was darüber zu sagen ist, enthält die Abhandlung vollständig.

Aus dem zweiten Teil werden hier dagegen erst einige besondere Fälle behandelt, die sich ohne allzu große Vorbereitungen erledigen ließen und der künftig zu gebenden allgemeinen Theorie vorarbeiten können. Es sind die Fälle, in denen $a=-1$ und $a=\pm2$ gesetzt wird. Der erste bereitet keinerlei Schwierigkeit: Schon in den \emph{Disquisitiones Arithmeticae} wurde gezeigt, dass $-1$ biquadratischer Rest von $p$ ist, wenn $p$ die Form $8n+1$ hat, dagegen nur quadratischer Rest und biquadratischer Nichtrest von $p$, wenn $p$ die Form $8n+5$ hat. Ganz anders verhält es sich mit dem Fall $a=\pm2$. Zwar ist seit Langem bekannt, dass $+2$ und $-2$ quadratische und damit auch biquadratische Nichtreste von $p$ sind, wenn $p$ die Form $8n+5$ hat, und wenigstens quadratische Reste, wenn $p$ die Form $8n+1$ hat. Ebenso ist bekannt, dass bei dieser Form von $p$ entweder $+2$ und $-2$ zugleich biquadratische Reste oder zugleich biquadratische Nichtreste sind:
\SourceLeaf{177}%
Die Entscheidung, welcher dieser beiden Fälle eintritt, erfordert jedoch eine Untersuchung viel höherer Art. Dafür entwickelt die Abhandlung zwei verschiedene Kriterien.

Das erste Kriterium hängt mit der Zerlegung der Zahl $p$ in ein Quadrat und das Doppelte eines Quadrats zusammen. Bekanntlich ist diese Zerlegung (da, wie schon bemerkt, $p$ als Primzahl vorausgesetzt wird) stets und nur auf eine Weise möglich. Setzt man $p=gg+2hh$, so ist $\pm2$ biquadratischer Rest von $p$, wenn $g$ die Form $8n+1$ oder $8n+7$ hat, dagegen biquadratischer Nichtrest, wenn $g$ die Form $8n+3$ oder $8n+5$ hat.

Das zweite Kriterium hängt mit der Zerlegung der Zahl $p$ in zwei Quadrate zusammen, die bekanntlich ebenfalls stets und nur auf eine Weise möglich ist. Setzt man $p=ee+ff$ und nimmt an, dass $ee$ das ungerade und $ff$ das gerade Quadrat bezeichnet, so folgt schon aus der vorausgesetzten Form $p=8n+1$, dass auch $\frac12f$ eine gerade Zahl ist. Also hat $f$ entweder die Form $8m$ oder die Form $8m+4$: Im ersten Fall ist $\pm2$ biquadratischer Rest, im anderen biquadratischer Nichtrest von $p$.

Wir deuten hier nur die Bemerkung an, zu der die höhere Arithmetik so oft Anlass gibt: Nicht so sehr die Schönheit und Einfachheit der Sätze selbst, sondern vielmehr die Schwierigkeit ihrer Beweise macht sie besonders bemerkenswert. Sobald man einen Zusammenhang zwischen dem Verhalten der Zahl $\pm2$ und den beiden angeführten Zerlegungen der Zahl $p$ vermutet, lässt sich dieser Zusammenhang anhand von Zahlenbeispielen äußerst leicht entdecken. Doch schon beim ersten Kriterium ist der Beweis nicht ganz leicht; beim zweiten liegt er viel tiefer verborgen und ist eng mit anderen subtilen Hilfsuntersuchungen verbunden, die ihrerseits zu einer bemerkenswerten Erweiterung der Theorie der Kreisteilung führen. Gerade diese wunderbare Verknüpfung der Wahrheiten ist es. die, wie schon oft bemerkt wurde, der höheren Arithmetik einen so eigenen Reiz verleiht. Diese Beweise selbst lassen sich hier natürlich nicht auszugsweise wiedergeben; man muss sie in der Abhandlung selbst nachlesen. \Needspace{7\baselineskip}Ein paar andere neue arithmetische Sätze, die ebenfalls eng mit dem Beweis des zweiten Kriteriums verbunden sind, verdienen aber wegen ihrer Einfachheit hier noch besonders hervorgehoben zu werden.

Ist $p$ eine Primzahl der Form $4k+1$ und setzt man diese Zahl $=ee+ff$,
\SourceLeaf{178}%
sodass $ee$ das ungerade und $ff$ das gerade Quadrat bezeichnet, und setzt man ferner
\[
1\pdot2\pdot3\mathinner{.\,.\,.\,.\,.\,.}\ k=q
\]
\[
(k+1)(k+2)(k+3)\dotsfive2k=r
\]
so ist stets $\pm e$ der kleinste Rest, der bei Division von $\frac r{2q}$ durch $p$ entsteht, und $\pm f$ der kleinste Rest, den man bei Division von $\frac12rr$ durch $p$ erhält (der kleinste Rest ist dabei stets zwischen den Grenzen $-\frac12p$ und $+\frac12p$ zu nehmen). Die Zahl $\frac r{2q}$, die für $p=5$ den Wert $1$ hat, kann man für größere Werte von $p$ auch in die folgende Form bringen:
\[
\frac{6\pdot10\pdot14\pdot18\dotsfive(p-3)}{2\pdot3\pdot4\pdot5\dotsfive k}
\]
Es ist sehr bemerkenswert, dass sich die Zahl $p$ so auf ganz direktem Weg in zwei Quadrate zerlegen lässt. Fast noch bemerkenswerter ist aber ein dabei auftretender Nebenumstand: Dieses Verfahren liefert die Wurzel des ungeraden Quadrats, $e$, stets mit positivem Vorzeichen, wenn $e$, positiv genommen, die Form $4m+1$ hat, und mit negativem, wenn $e$, positiv genommen, die Form $4m+3$ hat. Für das Vorzeichen, mit dem die Wurzel des geraden Quadrats, $f$, aus dieser Rechnung hervorgeht, hat sich dagegen bisher überhaupt keine allgemeine Regel finden lassen, weder a priori noch anhand von Zahlenbeispielen. Am Schluss der Abhandlung empfiehlt der Verfasser daher diesen Gegenstand den Freunden der höheren Arithmetik zur weiteren Untersuchung, überzeugt, dass ihr Gelingen zugleich eine ergiebige Quelle neuer Erweiterungen dieses schönen Teils der Mathematik erschließen werde.
\BookRule{.28\linewidth}

\clearpage
\SourceLeaf{179}
\pdfbookmark[0]{Göttingische gelehrte Anzeigen. 1831, 23. April.}{de-notice1831april23}\hypertarget{de-notice1831april23}{}\zlabel{de-notice1831april23}
\begin{center}
\rule{.82\linewidth}{.35pt}\par
Göttingische gelehrte Anzeigen.\quad 1831, 23. April.\par
\rule{.82\linewidth}{.35pt}
\end{center}
Eine Vorlesung, die Hofrat \textsc{Gauss} der Königlichen Gesellschaft am 15. April überreicht hat:
\begin{center}\itshape
Theoria residuorum biquadraticorum, commentatio secunda,
\end{center}
setzt die bereits im sechsten Band der \emph{Commentationes novae} abgedruckte Abhandlung fort, die seinerzeit auch in unseren Blättern, im Jahr 1825, am 11. April, angezeigt wurde. Auch diese Fortsetzung, obwohl mehr als doppelt so umfangreich wie die erste Abhandlung, erschöpft den überaus reichen Gegenstand noch nicht. Die Vollendung des Ganzen wird erst einer künftigen dritten Abhandlung vorbehalten bleiben.

Obwohl wir die Grundbegriffe dieser Lehren und den Inhalt der ersten Abhandlung bei allen, die höhere Arithmetik studiert haben, als bekannt voraussetzen können, wollen wir jene Begriffe hier doch kurz in Erinnerung bringen. Dies soll den Freunden dieses Teils der Mathematik dienen, die die erste Abhandlung nicht gleich zur Hand haben. In Bezug auf eine beliebige ganze Zahl $p$ heißt eine andere ganze Zahl $k$ ein biquadratischer Rest, wenn es Zahlen der Form $x^4-k$ gibt, die durch $p$ teilbar sind; im entgegengesetzten Fall heißt sie biquadratischer Nichtrest von $p$. Es genügt hier, sich auf den Fall zu beschränken, dass $p$ eine Primzahl der Form $4n+1$ und $k$ durch
\SourceLeaf{180}
diese Primzahl nicht teilbar ist, da alle anderen Fälle entweder für sich klar sind oder sich auf diesen zurückführen lassen.

Für einen solchen \emph{gegebenen} Wert von $p$ zerfallen sämtliche durch $p$ nicht teilbaren Zahlen in \emph{vier} Klassen. Eine enthält die biquadratischen Reste, eine zweite diejenigen biquadratischen Nichtreste, die quadratische Reste von $p$ sind; auf die beiden übrigen verteilen sich die biquadratischen Nichtreste, die zugleich quadratische Nichtreste sind. Das Prinzip dieser Aufteilung besteht darin, dass stets entweder $k^n-1$ oder $k^n+1$ oder $k^n-f$ oder $k^n+f$ durch $p$ teilbar ist. Dabei bedeutet $f$ eine ganze Zahl, die $ff+1$ durch $p$ teilbar macht. Jeder, der die elementare Terminologie kennt, sieht von selbst, wie sich diese Worterklärungen darin ausdrücken lassen.

Die Theorie dieser Klassifikation ist in der ersten Abhandlung vollständig ausgeführt: sowohl für den unmittelbar einleuchtenden Fall $k=-1$ als auch für die Fälle $k=\pm2$, die subtile Hilfsuntersuchungen erfordern. Am Anfang der gegenwärtigen Abhandlung wird nun zu größeren Werten von $k$ übergegangen. Zunächst braucht man aber nur solche Werte zu betrachten, die selbst Primzahlen sind. Dabei zeigt sich, dass die Ergebnisse am einfachsten ausfallen, wenn man die Werte positiv oder negativ nimmt, je nachdem sie ihrem Betrag nach die Form $4m+1$ oder $4m+3$ haben. Die Untersuchung von Zahlenbeispielen liefert hier sofort und mit großer Leichtigkeit eine reiche Ernte neuer Lehrsätze, von denen wir nur einige anführen. Die Nummerierung der Klassen mit $1,2,3,4$ bezieht sich auf die Fälle, in denen $k^n$ jeweils zu $1,f,-1,-f$ kongruent ist. Zugleich wird für $f$ stets derjenige Wert angenommen, der $a+bf$ durch $p$ teilbar macht, wenn $aa+bb$ die Zerlegung von $p$ in ein ungerades und ein gerades Quadrat darstellt. So findet man durch die Untersuchung von Zahlenbeispielen, dass $-3$ jeweils zur Klasse $1,2,3,4$ gehört, je nachdem $b,a+b,a,a-b$ durch $3$ teilbar ist; dass $+5$ der Reihe nach zu diesen Klassen gehört, je nachdem $b,a-b,a,a+b$ durch $5$ teilbar ist; dass $-7$ in die Klasse $1$ fällt, wenn $a$ oder $b$; in die Klasse $2$, wenn $a-2b$ oder $a-3b$; in die Klasse $3$, wenn $a-b$ oder $a+b$; in die Klasse $4$, wenn $a+2b$ oder $a+3b$ durch $7$ teilbar ist, wobei die Teilbarkeit in jedem dieser Fälle die Bedingung ist. Ähnliche Sätze ergeben sich für die Zahlen $-11,+13,+17,-19,-23$ usw. So leicht sich aber all diese besonderen Sätze durch die Untersuchung von Zahlenbeispielen entdecken lassen, so schwer scheint
\SourceLeaf{181}
es, auf diesem Weg ein allgemeines Gesetz für diese Formen zu finden, auch wenn manches Gemeinsame bald auffällt. Noch viel schwerer ist es, Beweise für diese Lehrsätze zu finden. Die in der ersten Abhandlung für die Zahlen $+2$ und $-2$ verwendeten Methoden lassen sich hier nicht mehr anwenden. Andere Methoden könnten zwar ebenfalls das erledigen, was die erste und dritte Klasse betrifft, erweisen sich aber zur Begründung \emph{vollständiger} Beweise als ungeeignet.

Man erkennt daher bald, dass dieses reiche Gebiet der höheren Arithmetik nur auf ganz neuen Wegen zugänglich ist. Der Verfasser hatte schon in der ersten Abhandlung angedeutet, dass dazu eine eigentümliche Erweiterung des gesamten Feldes der höheren Arithmetik wesentlich erforderlich ist, ohne damals näher zu erklären, worin sie besteht. Die gegenwärtige Abhandlung soll diesen Gegenstand ins Licht setzen.

Es geht um nichts anderes, als dass für die wahre Begründung der Theorie der biquadratischen Reste das Feld der höheren Arithmetik, das man sonst nur auf die reellen ganzen Zahlen erstreckte, auch auf die imaginären ausgedehnt werden muss. Diesen muss das völlig gleiche Bürgerrecht wie jenen eingeräumt werden. Sobald man das eingesehen hat, erscheint jene Theorie in einem ganz neuen Licht, und ihre Ergebnisse gewinnen eine höchst überraschende Einfachheit.

Bevor jedoch in diesem erweiterten Zahlengebiet die Theorie der biquadratischen Reste selbst entwickelt werden kann, müssen auch die ihr vorangehenden Lehren der höheren Arithmetik an dieser Erweiterung teilnehmen, die bisher nur für reelle Zahlen behandelt worden sind. Von diesen vorbereitenden Untersuchungen können wir hier nur einiges anführen. Der Verfasser nennt eine Größe $a+bi$, in der $a$ und $b$ reelle Größen bedeuten und $i$ der Kürze wegen für $\surd-1$ steht, eine komplexe ganze Zahl, wenn zugleich $a$ und $b$ ganze Zahlen sind. Die komplexen Größen stehen also nicht den reellen gegenüber, sondern enthalten diese als den besonderen Fall, dass $b=0$. Für einen bequemeren Gebrauch mussten mehrere Begriffsbildungen zu komplexen Größen eigene Benennungen erhalten, die wir in dieser Anzeige jedoch zu umgehen versuchen werden.

So wie in der Arithmetik der reellen Zahlen nur von zwei Einheiten, der positiven und der negativen, die Rede ist, so haben wir in der Arithmetik der
\SourceLeaf{182}
komplexen Zahlen vier Einheiten: $+1$, $-1$, $+i$, $-i$. Eine komplexe ganze Zahl heißt \emph{zusammengesetzt}, wenn sie das Produkt zweier ganzzahliger Faktoren ist, die keine Einheiten sind. Eine komplexe Zahl, die eine \emph{solche} Zerlegung in Faktoren nicht zulässt, heißt dagegen eine komplexe Primzahl. So ist beispielsweise die reelle Zahl $3$ auch als komplexe Zahl eine Primzahl, während $5$ als komplexe Zahl zusammengesetzt ist $=(1+2i)(1-2i)$. Wie in der höheren Arithmetik der reellen Zahlen spielen die Primzahlen auch in diesem erweiterten Gebiet der Wissenschaft eine Hauptrolle.

Nimmt man eine komplexe ganze Zahl $a+bi$ als Modul an, so lassen sich $aa+bb$ paarweise nicht kongruente komplexe Zahlen angeben, und nicht mehr, zu deren einer jede vorgegebene ganze komplexe Zahl kongruent sein muss. Man kann sie ein vollständiges System inkongruenter Reste nennen. Die sogenannten kleinsten und absolut kleinsten Reste in der Arithmetik der reellen Zahlen haben auch hier ihr genaues Gegenstück. So besteht beispielsweise für den Modul $1+2i$ das vollständige System der absolut kleinsten Reste aus den Zahlen $0$, $1$, $i$, $-1$ und $-i$. Fast sämtliche Untersuchungen der ersten vier Abschnitte der \emph{Disquisitiones Arithmeticae} finden mit einigen Abwandlungen auch in der erweiterten Arithmetik ihren Platz. Das berühmte Theorem von \textsc{Fermat} nimmt hier beispielsweise folgende Gestalt an: Ist $a+bi$ eine komplexe Primzahl und $k$ eine durch sie nicht teilbare komplexe Zahl, so gilt stets $k^{aa+bb-1}\equiv1$ für den Modul $a+bi$. Besonders bemerkenswert ist aber, dass das Fundamentaltheorem für die quadratischen Reste in der Arithmetik der komplexen Zahlen sein genaues und hier sogar einfacheres Gegenstück hat. Sind nämlich $a+bi$, $A+Bi$ komplexe Primzahlen, wobei $a$ und $A$ ungerade, $b$ und $B$ gerade sind, so ist die erste quadratischer Rest der zweiten, wenn die zweite quadratischer Rest der ersten ist; dagegen ist die erste quadratischer Nichtrest der zweiten, wenn die zweite quadratischer Nichtrest der ersten ist.

Wenn die Abhandlung nach diesen Voruntersuchungen zur Lehre von den biquadratischen Resten selbst übergeht, legt sie zunächst anstelle der bloßen Unterscheidung zwischen biquadratischen Resten und Nichtresten eine Aufteilung der durch den Modul nicht teilbaren Zahlen in vier Klassen fest. Ist nämlich der Modul eine komplexe Primzahl $a+bi$, wobei stets $a$ ungerade und $b$ gerade vorausgesetzt wird und der Kürze wegen $p$ für $aa+bb$ steht, und ist $k$ eine komplexe, durch $a+bi$ nicht teilbare Zahl, so ist stets $k^{\frac14(p-1)}$
\SourceLeaf{183}
zu einer der Zahlen $+1,+i,-1,-i$ kongruent. Dadurch werden sämtliche durch $a+bi$ nicht teilbaren Zahlen in vier Klassen aufgeteilt, denen der Reihe nach der biquadratische Charakter $0,1,2,3$ zugeordnet wird. Offenbar bezieht sich der Charakter $0$ auf die biquadratischen Reste, die übrigen auf die biquadratischen Nichtreste, und zwar so, dass dem Charakter $2$ zugleich quadratische\textperiodcentered\ Reste entsprechen, den Charakteren $1$ und $3$ dagegen quadratische Nichtreste.

Man erkennt leicht, dass es vor allem darauf ankommt, diesen Charakter nur für solche Werte von $k$ bestimmen zu können, die selbst komplexe Primzahlen sind. Hier führt die Untersuchung von Zahlenbeispielen sofort zu höchst einfachen Ergebnissen.

Setzt man zunächst $k=1+i$, so zeigt sich, dass der Charakter dieser Zahl stets $\equiv\frac18(-aa+2ab-3bb+1)(\mathrm{mod.}\ 4)$ wird. Ähnliche Ausdrücke findet man für die Fälle $k=1-i$, $k=-1+i$, $k=-1-i$.

Ist dagegen $k=\alpha+\beta i$ eine Primzahl mit ungeradem $\alpha$ und geradem $\beta$, so ergibt sich durch die Untersuchung von Zahlenbeispielen sehr leicht ein zum Fundamentaltheorem für die quadratischen Reste ganz analoges Reziprozitätsgesetz. Es lässt sich am einfachsten folgendermaßen ausdrücken:

Sind sowohl $\alpha+\beta-1$ als auch $a+b-1$ durch $4$ teilbar (auf diesen Fall lassen sich alle übrigen leicht zurückführen), und bezeichnet man den Charakter von $\alpha+\beta i$ in Bezug auf den Modul $a+bi$ mit $\lambda$, dagegen den Charakter von $a+bi$ in Bezug auf den Modul $\alpha+\beta i$ mit $l$, so gilt $\lambda=l$, wenn eine der Zahlen $\beta,b$ (oder beide) durch $4$ teilbar ist. dagegen $\lambda=l\pm2$, wenn keine der Zahlen $\beta,b$ durch $4$ teilbar ist.

Diese Sätze enthalten im Grunde alles Wesentliche der Theorie der biquadratischen Reste. So leicht es aber war, sie durch die Untersuchung von Zahlenbeispielen zu entdecken, so schwer ist es, strenge Beweise für sie zu geben, besonders für den zweiten, das Fundamentaltheorem der biquadratischen Reste. Wegen des großen Umfangs, den die gegenwärtige Abhandlung bereits erreicht hat, sah sich der Verfasser gezwungen, die Darstellung des Beweises für den letzteren Satz, den er seit $20$ Jahren besitzt, einer künftigen dritten Abhandlung vorzubehalten. Die vorliegende Abhandlung enthält dagegen noch den vollständigen Beweis des ersteren Satzes über $1+i$ (von dem die
\SourceLeaf{184}
anderen Sätze für $1-i$, $-1+i$, $-1-i$ abhängen). Dieser kann bereits eine Vorstellung von der Verwicklung des Gegenstandes geben.

Wir haben noch einige allgemeine Anmerkungen hinzuzufügen. Die Verlegung der Lehre von den biquadratischen Resten in das Gebiet der komplexen Zahlen könnte manchem, der mit der Natur der imaginären Größen weniger vertraut und in falschen Vorstellungen über sie befangen ist, anstößig und unnatürlich erscheinen. Sie könnte die Meinung hervorrufen, die Untersuchung werde dadurch gleichsam in die Luft gestellt, erhalte einen schwankenden Halt und entferne sich ganz von der Anschaulichkeit. Nichts wäre unbegründeter als eine solche Meinung. Im Gegenteil lässt die Arithmetik der komplexen Zahlen die anschaulichste Veranschaulichung zu. Der Verfasser hat in seiner diesmaligen Darstellung zwar eine rein arithmetische Behandlung gewählt, aber auch die nötigen Hinweise zu dieser Veranschaulichung gegeben, die die Einsicht lebendiger macht und deshalb sehr zu empfehlen ist. sie werden selbstständig denkenden Lesern genügen. So wie die absoluten ganzen Zahlen durch eine Reihe gleich weit voneinander entfernter Punkte auf einer Geraden dargestellt werden, in der der Anfangspunkt die Zahl $0$, der nächste die Zahl $1$ usw. vertritt; und so wie man zur Darstellung der negativen Zahlen diese Reihe nur auf der entgegengesetzten Seite des Anfangspunkts unbegrenzt verlängern muss: so braucht man zur Darstellung der komplexen ganzen Zahlen lediglich hinzuzufügen, dass jene Reihe in einer bestimmten unbegrenzten Ebene liegt und parallel zu ihr auf beiden Seiten eine unbeschränkte Anzahl ähnlicher Reihen in gleichen Abständen voneinander angenommen wird. Statt einer Reihe von Punkten haben wir dann ein System von Punkten vor uns, die sich auf zwei Arten in Reihen von Reihen ordnen lassen und die ganze Ebene in gleiche Quadrate einteilen. Der nächste Punkt bei $0$ in der ersten Nebenreihe auf der einen Seite der Reihe, die die reellen Zahlen darstellt, bezieht sich dann auf die Zahl $i$, ebenso der nächste Punkt bei $0$ in der ersten Nebenreihe auf der anderen Seite auf $-i$ usw. Bei dieser Darstellung lassen sich die Ausführung der arithmetischen Operationen mit komplexen Größen, die Kongruenz, die Bildung eines vollständigen Systems inkongruenter Zahlen für einen gegebenen Modul usw. in einer Weise veranschaulichen, die nichts zu wünschen übrig lässt.

\SourceLeaf{185}
Andererseits wird dadurch die wahre Metaphysik der imaginären Größen in ein neues helles Licht gestellt.

Unsere allgemeine Arithmetik, deren Umfang die Geometrie der Alten so weit übertrifft, ist ganz eine Schöpfung der neueren Zeit. Ursprünglich vom Begriff der absoluten ganzen Zahlen ausgehend, hat sie ihr Gebiet schrittweise erweitert: Zu den ganzen Zahlen kamen die gebrochenen, zu den rationalen die irrationalen, zu den positiven die negativen, zu den reellen die imaginären hinzu. Jeder dieser Fortschritte geschah aber zunächst mit furchtsam zögernden Schritten. Die ersten Algebraiker nannten die negativen Wurzeln der Gleichungen noch falsche Wurzeln. Das sind sie auch, wenn die Aufgabe, auf die sie sich beziehen, in einer Form gestellt ist, in der die gesuchte Größe ihrer Beschaffenheit nach kein Entgegengesetztes zulässt. Aber so wenig man in der \emph{allgemeinen} Arithmetik Bedenken hat, gebrochene Zahlen aufzunehmen, obwohl es so viele zählbare Dinge gibt, bei denen eine Bruchzahl sinnlos ist, ebenso wenig durfte man dort den negativen Zahlen die gleichen Rechte wie den positiven deshalb versagen, weil unzählige Dinge kein Entgegengesetztes zulassen. Die Realität der negativen Zahlen ist hinreichend gerechtfertigt, da sie in unzähligen anderen Fällen ein angemessenes Substrat finden. Darüber besteht freilich schon seit langer Zeit Klarheit. Die den reellen Größen gegenübergestellten imaginären dagegen---früher. und hier und da noch heute, wenn auch unpassend, \emph{unmögliche} genannt---sind noch immer weniger eingebürgert als bloß geduldet. Sie erscheinen daher eher als ein an sich inhaltsleeres Zeichenspiel, dem man ein denkbares Substrat unbedingt abspricht, ohne jedoch den reichen Tribut verschmähen zu wollen, den dieses Zeichenspiel schließlich zum Schatz der Verhältnisse reeller Größen beiträgt.

Der Verfasser betrachtet diesen höchst wichtigen Teil der Mathematik seit vielen Jahren aus einem anderen Blickwinkel, unter dem man den imaginären Größen ebenso gut einen Gegenstand zugrunde legen kann wie den negativen. Bisher fehlte jedoch ein Anlass, diese Sicht öffentlich und ausdrücklich darzulegen. Aufmerksame Leser werden ihre Spuren allerdings leicht in der $1799$ erschienenen Schrift über Gleichungen und in der Preisschrift über die Umbildung der Flächen wiederfinden. In der gegenwärtigen Abhandlung werden ihre Grundzüge kurz angegeben; sie bestehen in Folgendem.

Positive und negative Zahlen lassen sich nur dort anwenden, wo
\SourceLeaf{186}
das Gezählte ein Entgegengesetztes hat, das, mit ihm vereinigt gedacht, der Vernichtung gleichzusetzen ist. Genau betrachtet gilt diese Voraussetzung nur dort, wo nicht Substanzen (für sich denkbare Gegenstände), sondern Beziehungen zwischen jeweils zwei Gegenständen gezählt werden. Dabei wird vorausgesetzt, dass diese Gegenstände auf bestimmte Art in eine Reihe geordnet sind, beispielsweise $A,B,C,D\dotsfour$, und dass die Beziehung von $A$ zu $B$ als gleich der Beziehung von $B$ zu $C$ usw. gelten kann. Zum Begriff der Entgegensetzung gehört hier nichts weiter als der \emph{Austausch} der Glieder der Beziehung. Gilt also die Beziehung (oder der Übergang) von $A$ zu $B$ als $+1$, so muss die Beziehung von $B$ zu $A$ durch $-1$ dargestellt werden. Soweit eine solche Reihe auf beiden Seiten unbegrenzt ist, stellt also jede reelle ganze Zahl die Beziehung eines beliebig als Anfang gewählten Gliedes zu einem bestimmten Glied der Reihe dar.

Sind die Gegenstände aber so beschaffen, dass sie sich nicht in eine einzige, wenn auch unbegrenzte Reihe ordnen lassen, sondern nur in Reihen von Reihen, oder, gleichbedeutend damit, bilden sie eine Mannigfaltigkeit von zwei Dimensionen; und verhalten sich die Beziehungen einer Reihe zu einer anderen oder die Übergänge zwischen ihnen ähnlich wie zuvor die Übergänge von einem Glied einer Reihe zu einem anderen Glied derselben Reihe, so braucht man offenbar zum Messen des Übergangs von einem Glied des Systems zu einem anderen außer den bisherigen Einheiten $+1$ und $-1$ noch zwei weitere, einander ebenfalls entgegengesetzte Einheiten $+i$ und $-i$. Dabei muss aber noch vorausgesetzt werden, dass die Einheit $i$ stets den Übergang von einem gegebenen Glied einer Reihe zu einem \emph{bestimmten} Glied der unmittelbar angrenzenden Reihe bezeichnet. Auf diese Weise lässt sich das System also auf zwei Arten in Reihen von Reihen ordnen.

Der Mathematiker sieht von der Beschaffenheit der Gegenstände und vom Inhalt ihrer Beziehungen vollständig ab. Er hat es nur damit zu tun, die Beziehungen zu zählen und miteinander zu vergleichen. Insofern darf er die Gleichartigkeit, die er den durch $+1$ und $-1$ bezeichneten Beziehungen an sich zuschreibt, auf alle vier Elemente $+1$, $-1$, $+i$ und $-i$ ausdehnen.

Anschaulich werden diese Verhältnisse nur durch eine Darstellung
\SourceLeaf{187}
im Raum. Der einfachste Fall liegt vor, wenn kein Grund besteht, die Symbole der Gegenstände anders als quadratisch anzuordnen: Man teilt eine unbegrenzte Ebene durch zwei Systeme paralleler Linien, die sich rechtwinklig kreuzen, in Quadrate und wählt die Schnittpunkte als Symbole. Jeder solche Punkt $A$ hat hier vier Nachbarn. Bezeichnet man die Beziehung von $A$ zu einem benachbarten Punkt mit $+1$, so ist die mit $-1$ zu bezeichnende Beziehung von selbst bestimmt. Dagegen kann man für $+i$ nach Belieben eine der beiden anderen wählen, also den zu $+i$ gehörenden Punkt \emph{rechts} oder \emph{links} nehmen. Sobald man vorwärts und rückwärts \emph{in} der Ebene sowie oben und unten in Bezug auf ihre beiden Seiten einmal nach Belieben festgelegt hat, ist dieser Unterschied zwischen rechts und links \emph{in sich} völlig bestimmt. Unsere Anschauung dieses Unterschieds können wir anderen allerdings \emph{nur} vermitteln, indem wir auf tatsächlich vorhandene materielle Dinge zeigen\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Beide Bemerkungen hat bereits \textsc{Kant} gemacht. Man begreift aber nicht, wie dieser scharfsinnige Philosoph in der ersten einen Beweis für seine Ansicht finden zu können glaubte, dass der Raum \emph{nur} Form unserer äußeren Anschauung sei, da die zweite so klar das Gegenteil beweist und zeigt, dass der Raum unabhängig von unserer Anschauungsart eine reelle Bedeutung haben muss.}\endgroup. Auch wenn man sich über Letzteres entschieden hat, sieht man jedoch, dass es von unserer Willkür abhing, welche der beiden sich in einem Punkt kreuzenden Reihen wir als Hauptreihe und welche Richtung darin wir als auf positive Zahlen bezogen ansehen wollten. Ferner sieht man: Will man die zuvor als $+i$ behandelte Beziehung für $+1$ nehmen, muss man notwendig die zuvor durch $-1$ bezeichnete Beziehung für $+i$ nehmen. In der Sprache der Mathematiker heißt das: $+i$ ist eine mittlere Proportionalgröße zwischen $+1$ und $-1$ oder entspricht dem Zeichen $\surd-1$. Wir sagen absichtlich nicht \emph{die} mittlere Proportionalgröße, denn $-i$ hat offenbar den gleichen Anspruch. Damit ist die Möglichkeit, für $\surd-1$ eine anschauliche Bedeutung anzugeben, vollkommen gerechtfertigt. Mehr braucht es nicht, um diese Größe in das Gebiet der Gegenstände der Arithmetik aufzunehmen.

\newpage
Wir glaubten, den Freunden der Mathematik mit dieser kurzen Darstellung der Hauptpunkte einer neuen Theorie der sogenannten imaginären Größen einen Dienst zu erweisen. Wenn man diesen Gegenstand bisher aus einem falschen Blickwinkel betrachtet und dabei eine geheimnisvolle Dunkelheit
\SourceLeaf{188}
gefunden hat, so liegt das größtenteils an den wenig passenden Benennungen. Hätte man $+1$, $-1$, $\surd-1$ beispielsweise direkte, inverse und laterale Einheit genannt statt positive, negative und imaginäre (oder gar unmögliche) Einheit, so hätte von solcher Dunkelheit kaum die Rede sein können. Der Verfasser hat sich vorbehalten, den Gegenstand, der in der vorliegenden Abhandlung eigentlich nur nebenbei berührt wird, künftig vollständiger zu behandeln. Dabei wird auch die Frage beantwortet werden, warum die Beziehungen zwischen Dingen, die eine Mannigfaltigkeit von mehr als zwei Dimensionen bilden, nicht noch weitere Arten von Größen liefern können, die in der allgemeinen Arithmetik zulässig sind.
\BookRule{.28\linewidth}

\clearpage
\SourceLeaf{189}
\thispagestyle{empty}
\pdfbookmark[0]{Besprechungen fremder Schriften}{de-other-notices-title}\hypertarget{de-other-notices-title}{}\zlabel{de-other-notices-title}
\begin{center}
\vspace*{1in}{\Large BESPRECHUNGEN\par}
\vspace{.4in}{\large FREMDER\par}
\vspace{.4in}{\Large SCHRIFTEN.\par}
\end{center}

\clearpage
\SourceLeaf{191}
\GaussNewcommand{\BookRunningTitle}{Besprechungen fremder Schriften}
\pdfbookmark[1]{Recherches sur l'irréductibilité. Anzeige 1809, 11. März}{de-notice-1809-03-11}
\begin{center}
\rule{.86\linewidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 1809, 11. März.\par
\rule{.86\linewidth}{.3pt}
\end{center}
\begin{center}
\emph{Recherches sur l'irréductibilité Arithmétique et Géométrique des nombres et de leurs puissances.}\quad 1808.\quad (Ohne Druckort.\quad 25 S. in großem Quartformat.)
\end{center}

Eine Schrift mit dem Ziel, irrationale Wurzelgrößen in der Form rationaler Größen darzustellen. Wir müssen uns damit begnügen, die Freunde der Mathematik auf dieses kleine Werk aufmerksam gemacht zu haben. Denn der Umfang dieser Blätter erlaubt uns nicht, hier ausführlicher den eigentümlichen Blickwinkel des Verfassers und seine von der üblichen ganz abweichende Behandlung der Wurzelgrößen darzustellen und zu prüfen.

\Needspace{8\baselineskip}
\pdfbookmark[1]{Chernac, Cribrum Arithmeticum. Anzeige 1812, 23. März}{de-notice-1812-03-23}
\begin{center}
\rule{.86\linewidth}{.3pt}\par
Göttingische Gelehrte Anzeigen.\quad 1812, 23. März.\par
\rule{.86\linewidth}{.3pt}
\end{center}
\emph{Cribrum Arithmeticum, sive tabula continens numeros primos a compositis segregatos, occurrentes in serie numerorum ab unitate progredientium usque ad decies centena milia et ultra haec ad viginti millia} $(1020000)$. \emph{Numeris compositis, per} $2$, $3$, $5$ \emph{non dividuis, adscripti sunt divisores simplices, non minimi tantum, sed omnino}
\SourceLeaf{192}
\emph{omnes. Confecit} \textsc{Ladislaus Chernac}, \emph{Pannonius, A. L. M. Philos. et Medic. Doctor, in almo lyceo Daventriensi philosophiae professor. Daventriae} 1811. (Auf Kosten des Verfassers, gedruckt bei J. H. Lange.\quad XXII und 1022 S. in großem Quartformat.)

Der vollständige Titel dieses wichtigen und sehr verdienstvollen Werks bezeichnet den Inhalt bereits hinreichend: Es ist eine durch ebenso sorgfältige wie mühsame mehrjährige Arbeit berechnete Tafel aller Primfaktoren sämtlicher durch $2$, $3$ und $5$ nicht teilbaren Zahlen von $1$ bis $1020000$, sauber und, soweit wir bei gelegentlichen Prüfungen feststellen konnten, sehr korrekt gedruckt. Wie wertvoll ein solches Geschenk an die Arithmetik ist, kann jeder leicht beurteilen, der häufig mit größeren Zahlen rechnet. Der Verfasser verdient doppelten Dank: sowohl für die höchst mühsame Arbeit selbst, durch die er seinen Namen den unvergesslichen Namen von \textsc{Rhaeticus}, \textsc{Pitiscus}, \textsc{Brigg}, \textsc{Vlacq}, \textsc{Wolfram}, \textsc{Taylor} und anderen zugesellt hat, als auch für den gewiss sehr erheblichen Druckaufwand, für den sich sonst wohl kaum ein Verleger gefunden hätte. Schon öfter wurden solche Tafeln berechnet, wenn auch meist in geringerem Umfang, blieben aber entweder ganz im Manuskript oder wurden nicht vollständig gedruckt. Bekanntlich ermunterte \textsc{Lambert} früher nach besten Kräften zur Fortsetzung der oft gedruckten \textsc{Pell}schen Tafel, die bis $100000$ reicht. Nach einer Mitteilung von \textsc{Bernoulli} in \textsc{Lambert}s Briefwechsel hatte \textsc{Oberreit} sie bis $500000$ fortgeführt; eine Abschrift davon war in \textsc{Schulze}s Hände gelangt. \textsc{Anton Felkel} hatte sie, wie in der Monatl. Correspondenz, Band 2, S. 223 berichtet wird, im Manuskript bis zu zwei Millionen vollendet und wollte sie später bis $2460000$ liefern. Was davon in Wien auf öffentliche Kosten bereits gedruckt worden war, wurde jedoch im Türkenkrieg zu Patronen verarbeitet, weil sich keine Käufer fanden! So ging eine verdienstvolle Arbeit vieler Jahre für die Öffentlichkeit verloren. Umso mehr hielten wir es für unsere Pflicht, hier das Erscheinen des gegenwärtigen Werks anzuzeigen. Die erste Million steht nun jedem zum Gebrauch zur Verfügung; wer Gelegenheit und Eifer für diesen Gegenstand hat, möge daher seine Mühe auf das Weitere richten.

\SourceLeaf{193}
\Needspace{8\baselineskip}
\pdfbookmark[1]{Burckhardt, deuxième million. Anzeige 1814, 3. November}{de-notice-1814-11-03}
\begin{center}
\rule{.86\linewidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 1814, 3. November.\par
\rule{.86\linewidth}{.3pt}
\end{center}
\emph{Tables des diviseurs pour tous les nombres du deuxième million, ou plus exactement depuis} $1020000$ \emph{à} $2028000$, \emph{avec les nombres premiers qui s'y trouvent. Par} \textsc{J. Ch. Burckhardt}, \emph{membre de l'institut impérial, du bureau des longitudes de France, et de plusieurs autres sociétés savantes. Paris}, 1814. \emph{M\textsuperscript{me} V\textsuperscript{e} Courcier}. (VIII. und 112 S. in Folio.)

Früher, als wir bei der Anzeige der \textsc{Chernac}schen Faktorentafel für die erste Million zu hoffen gewagt hätten, können wir bereits die Vollendung und das Erscheinen einer ähnlichen Tafel für die zweite Million melden. Der verdienstvolle Verfasser, dessen Name allein schon größte Sorgfalt und Genauigkeit verbürgt, hat durch diese mühsame Arbeit alle Freunde der Arithmetik sehr verpflichtet. \textsc{Chernac}s Tafel für die erste Million enthält alle Primfaktoren, \textsc{Burckhardt}s Tafel für die zweite dagegen jeweils nur den kleinsten Teiler. Die vollständige Zerlegung einer Zahl der zweiten Million erfordert daher die Division durch den kleinsten Teiler und das Nachschlagen des Quotienten in der \textsc{Chernac}schen Tafel. Diese kleine Mühe fällt jedoch gegenüber dem großen Vorteil, die Tafel auf so viel kleinerem Raum zu besitzen, gar nicht ins Gewicht. Dabei bleibt die Aussicht, die Tafel mit der Zeit noch bis zu zehn Millionen erweitert zu sehen. Die Unterbringung in dem kleinen Band ermöglichte der Verfasser teils durch die Beschränkung auf den kleinsten Teiler, teils durch einen möglichst sparsamen Druck. Bezeichnet $a$ unbestimmt eine der achtzig Zahlen unter $300$, die durch $2$, $3$ und $5$ nicht teilbar sind, so ist jede durch $2$, $3$ und $5$ nicht teilbare Zahl in der Form $300n+a$ enthalten. Alle achtzig Zahlen, für die $n$ denselben Wert hat, stehen in einer einzigen senkrechten Spalte; jede Seite enthält dreißig solcher Spalten. Jede Seite umfasst also von neuntausend in natürlicher Reihenfolge aufeinanderfolgenden Zahlen alle, die durch $2$, $3$ oder $5$ nicht teilbar sind.

\Needspace{6\baselineskip}
Die Methode, mit der Herr \textsc{Burckhardt} seine Tafel erstellt hat, verdient hier besondere Erwähnung. Er ließ ein Netz in Kupfer stechen, in dem $81$ waagerechte und $78$ senkrechte Linien ein in $80\times77$, also $6160$ kleine Quadrate geteiltes Rechteck bildeten, und davon die nötige Anzahl Abzüge herstellen. An der Seite konnten die achtzig Werte
\SourceLeaf{194}
von $a$ gleich mit eingestochen werden; die Werte von $300n$ schrieb man in fortlaufender Reihenfolge mit der Feder über die $77$ senkrechten Spalten. Jedes Blatt stellt so alle durch $2$, $3$ und $5$ nicht teilbaren Zahlen dar, die sich unter jeweils $23100$ in natürlicher Reihenfolge aufeinanderfolgenden Zahlen befinden; $44$ Blätter genügen, um eine ganze Million zu umfassen. Man sieht leicht, dass die Zahlen, deren kleinster Teiler $7$ oder $11$ ist, auf jedem folgenden Blatt in derselben Reihenfolge wiederkehren. Diese Teiler konnten daher gleich in die Kupferplatte gestochen werden und erschienen so auf jedem Blatt von selbst an den richtigen Stellen. Um nun die folgenden Teiler, beispielsweise $13$, einzutragen, nahm Herr B. von einem überzähligen Blatt der Breite nach nur $13$ Spalten. Er betrachtete dieses als den Anfang seiner Tafel und schnitt alle Quadrate aus, die den Teiler $13$ enthalten mussten. Dieses Gitter brauchte er dann nur auf die ersten dreizehn Spalten des ersten Blattes, danach auf die nächsten dreizehn usw. zu legen, um sofort alle Stellen zu sehen, die, soweit sie nicht schon $7$ oder $11$ enthielten, mit $13$ auszufüllen waren. Ebenso verfuhr er danach mit dem Teiler $17$ usw. Bis zum Teiler $73$ reichten die überzähligen Blätter auf diese Weise aus. Für die größeren Teiler $79$, $83$ usw. scheint Herr B. den Rahmen aus zwei oder mehreren Teilen zusammengesetzt zu haben. Bei den Teilern über $500$ zog Herr B. dagegen vor, die Vielfachen durch Addition zu ermitteln, wobei er für den anderen Faktor nur Primzahlen zu nehmen brauchte. Wir halten das ganze Verfahren für höchst zweckmäßig und würden es allen zur Nachahmung empfehlen, die die Tafel vielleicht noch weiter fortsetzen möchten. Für die dritte und vierte Million hat der Verfasser inzwischen selbst schon einen großen Teil der Rechnungen ausgeführt. Wir haben daher begründete Hoffnung, auch diese bald im Druck zu sehen.

\begingroup\setlength{\topsep}{0pt}\setlength{\partopsep}{0pt}
\Needspace{22\baselineskip}
\pdfbookmark[1]{Burckhardt, troisième million. Anzeige 1816, 7. November}{de-notice-1816-11-07}
\begin{center}
\rule{.86\linewidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 1816, 7. November.\par
\rule{.86\linewidth}{.3pt}
\end{center}
\emph{Tables des diviseurs pour tous les nombres du troisième million, ou plus exactement, depuis} $2028000$ \emph{à} $3036000$, \emph{avec les nombres premiers qui s'y trouvent; par} \textsc{J. Chr. Burckhardt}, \emph{membre de l'académie royale des sciences, du bureau des }
\SourceLeaf{195}
\emph{longitudes de France et de plusieurs autres sociétés savantes. Paris} 1816. \emph{M\textsuperscript{me} V\textsuperscript{e} Courcier}. (112 S. in Folio.)

Da wir bei der Anzeige der Faktorentafel für die zweite Million bereits die Berechnungsmethode des verdienstvollen Verfassers und die Einrichtung der Tafel selbst ausführlich beschrieben haben, können wir uns hier mit der bloßen Anzeige des Erscheinens der Tafel für die dritte Million begnügen. Bald dürfen wir vom Verfasser auch noch die auf dieselbe Art dargestellte Tafel für die \emph{erste} Million erwarten, sodass die ganze Tafel bis über drei Millionen nur einen mäßig großen Band ausmachen wird. Dafür gebührt dem Verfasser der Dank aller Freunde der Arithmetik. Sie sehen durch diese mühsame Arbeit ein Bedürfnis in einem Umfang erfüllt, der alles weit übersteigt, was man noch vor wenigen Jahren zu hoffen wagen konnte.

\Needspace{8\baselineskip}
\pdfbookmark[1]{Burckhardt, premier million. Anzeige 1817, 9. August}{de-notice-1817-08-09}
\begin{center}
\rule{.86\linewidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 1817, 9. August.\par
\rule{.86\linewidth}{.3pt}
\end{center}
\emph{Tables des diviseurs, pour tous les nombres du premier million, ou plus exactement depuis} $1$ \emph{à} $1020000$, \emph{avec les nombres premiers qui s'y trouvent; par} \textsc{J. Chr. Burckhardt}, \emph{membre de l'académie des sciences dans l'institut royal, du bureau des longitudes de France, et de plusieurs autres sociétés savantes. Paris} 1817. \emph{M\textsuperscript{me} V\textsuperscript{e} Courcier}. (114 S. in Folio.)

Mit Verweis auf unsere Anzeigen der Tafeln für die zweite und dritte Million kündigen wir jetzt nur das tatsächliche\textperiodcentered\ Erscheinen dieser Faktorentafeln für die erste Million an. Wir besitzen damit nun ein zusammenhängendes Ganzes für die ersten drei Millionen. Für die gegenwärtige erste Million benutzte der Verfasser teils das \emph{Cribrum Arithmeticum} von \textsc{Chernac}, teils eine handschriftliche Tafel von \textsc{Schenmark}, die die Bibliothek des Königlichen Instituts besitzt. Letztere war allerdings nicht ganz mit aller wünschenswerten Sorgfalt erstellt worden. Wenn beide voneinander abwichen, war die Entscheidung, welche von beiden recht hatte, oft ziemlich mühsam. In der \textsc{Chernac}schen Tafel fand sich nur eine sehr geringe Anzahl von Fehlern, die Herr \textsc{Burckhardt} hier mitgeteilt hat.

\SourceLeaf{196}
Auch für die vierte, fünfte und sechste Million hat der Verfasser die Materialien bereits größtenteils bereit. Er bietet an, diese Fortsetzung zu liefern, wenn der Verleger durch einen hinreichenden Absatz der ersten drei Millionen ermutigt wird. Es wäre in der Tat sehr zu bedauern, wenn die Früchte einer so mühsamen und nützlichen Arbeit der Welt vorenthalten würden.
\endgroup

\clearpage
\SourceLeaf{196-erchinger}
\Needspace{8\baselineskip}
\pdfbookmark[1]{Erchinger, Siebzehneck. Besprechung vom 19. Dezember 1825}{de-notice-1825-12-19}
\begin{center}
\rule{.86\linewidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 19. Dezember 1825.\par
\rule{.86\linewidth}{.3pt}
\end{center}
Der Königlichen Gesellschaft ist im Namen von Herrn \textsc{Erchinger} aus Thuningen im Königreich Würtemberg eine kleine Abhandlung vorgelegt worden, die die
\begin{center}\emph{Geometrische Konstruktion des regelmäßigen Siebzehnecks}\end{center}
zum Gegenstand hat. Die allgemeine Theorie der regelmäßigen Vielecke hat bekanntlich durch ihre enge Verbindung mit der höheren Arithmetik eine neue Gestalt und einen erweiterten Umfang erhalten. Ein, wenn auch verhältnismäßig kleiner, Teil davon ist die Theorie der Vielecke, die sich geometrisch konstruieren lassen. Seit der Zeit der Griechen wusste man, dass das Dreieck, das Fünfeck, das Fünfzehneck und alle Vielecke, die daraus durch Verdopplung oder wiederholte Verdopplung der Seitenzahl entstehen, diese Eigenschaft haben; man glaubte und behauptete wohl auch ausdrücklich, dass dies die einzigen seien. Die höhere Arithmetik hat gezeigt, dass dies ein Irrtum war: Indem sie die wahren Quellen der ganz allgemeinen Theorie offenlegte, ergab sich von selbst, dass es außer den genannten Vielecken noch unzählige andere gibt, die sich geometrisch konstruieren lassen und unter denen das Siebzehneck das einfachste ist. Dabei zeigt sich im hellsten Licht die Überlegenheit der Analysis, die das Allgemeinste wie das Besondere mit gleicher Leichtigkeit umfasst, über die Geometrie, die immer beim Besonderen stehen bleiben muss, beim Fortschreiten von einfacheren zu zusammengesetzteren Fällen durch stets wachsende Verwicklungen aufgehalten wird und jenen nächsten Fall nach den bekannten wohl kaum jemals ohne fremde Hilfe erreicht hätte. Dennoch bleibt es wichtig, interessant und wünschenswert, auch rein geometrische Behandlungen fortwährend zu pflegen und der
\SourceLeaf{197}
Geometrie wenigstens einen Teil der neuen Felder zu erschließen, die die Analysis erobert. Dem Rezensenten ist nicht bekannt, dass bisher jemand die Konstruktion des Siebzehnecks öffentlich behandelt hätte, außer Herrn \textsc{Pauker} in den Schriften der Kurländischen Gesellschaft und in seiner Geometrie. Davon verschieden und stärker im rein geometrischen Geist durchgeführt ist die Konstruktion von Herrn \textsc{Erchinger}, die im Folgenden besteht. (Die zugehörige Figur, eine gerade Linie, auf der nacheinander die Punkte $DBGAIFCE$ liegen, kann sich jeder selbst zeichnen.) Man wähle eine beliebige gerade Linie $AB$ und verlängere sie rückwärts und vorwärts nach $C$ und $D$, sodass $AC\times BC=AD\times BD=4AB\times AB$ gilt. Ferner bestimme man die Punkte $E$, $G$ an beiden Seiten der verlängerten Linie $CA$, sodass $AE\times EC=AG\times CG=AB\times AB$, und den Punkt $F$ auf der Seite $A$ der verlängerten Linie $BA$, sodass $AF\times DF=AB\times AB$ gilt. Schließlich teile man $AE$ in $I$, sodass $AI\times EI=AB\times AF$ gilt, wobei $AI$ der kleinere und $EI$ der größere Abschnitt von $AE$ ist. Dann bilde man ein Dreieck, in dem zwei Seiten jeweils $=AB$ und die dritte $=AI$ sind. Beschreibt man um dieses Dreieck einen Kreis, so ist $AI$ die Seite des in diesen Kreis eingeschriebenen regelmäßigen Siebzehnecks.

Prüft man die Richtigkeit dieser Konstruktion durch Vergleich mit der in Art. 354 der \emph{Disquisitiones Arithmeticae} als Beispiel entwickelten Theorie des Siebzehnecks, so erkennt man leicht, dass sie lediglich die geometrische Übersetzung der Gleichungen ist, zu denen die Anwendung der allgemeinen Theorie führt. Tatsächlich sind die Entfernungen der Punkte $C$, $D$, $E$, $F$, $G$, $I$ von $A$ genau die Größen, die dort mit $(8\pdot1)$, $(8\pdot3)$, $(4\pdot1)$, $(4\pdot3)$, $(4\pdot9)$, $(2\pdot1)$ bezeichnet sind, wenn man das positive und negative Zeichen durch die Lage ausdrückt und die Entfernung des Punktes $B$ von $A$ im selben Sinn $=-1$ setzt. Das eigentliche Verdienst der Abhandlung von Herrn \textsc{Erchinger} liegt jedoch weniger in der Aufstellung der Konstruktion selbst, da die Analysis bereits den einfachsten Weg vorgezeichnet hatte, als in der rein geometrischen Begründung ihrer Richtigkeit. Diese ist mit so vorbildlicher, mühevoller Sorgfalt durchgeführt, um alles nicht rein Elementare zu vermeiden, dass sie dem Verfasser zur Ehre gereicht und den Wunsch weckt, sein tatsächlich nicht gewöhnliches mathematisches Talent möge jede Ermutigung finden.

\clearpage
\SourceLeaf{198}
\Needspace{8\baselineskip}
\pdfbookmark[1]{Seeber, positive ternäre quadratische Formen. Besprechung vom 9. Juli 1831}{de-notice-1831-07-09}
\begin{center}
\rule{.86\linewidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 9. Juli 1831.\par
\rule{.86\linewidth}{.3pt}
\end{center}
\emph{Untersuchungen über die Eigenschaften der positiven ternären quadratischen Formen von} \textsc{Ludwig August Seeber}, \emph{Dr. der Philosophie, ordentlicher Professor der Physik an der Universität in Freiburg. Freiburg im Breisgau} 1831. (248 S. in 4.)

Die Funktionen zweier unbestimmter Größen $x$ und $y$ von der Gestalt $axx+2bxy+cyy$, wobei $a,b,c$ bestimmte ganze Zahlen bezeichnen, bilden bekanntlich unter dem Namen \emph{quadratische Formen} oder, wenn eine weitere Unterscheidung nötig ist, \emph{binäre quadratische Formen} einen der interessantesten und reichhaltigsten Gegenstände der höheren Arithmetik. Dabei stellen sich zunächst folgende Aufgaben: zu entscheiden, ob eine solche gegebene Form eine andere $a^{\prime}x^{\prime}x^{\prime}+2b^{\prime}x^{\prime}y^{\prime}+c^{\prime}y^{\prime}y^{\prime}$ enthält, also durch eine Substitution $x=\alpha x^{\prime}+\beta y^{\prime}$, $y=\gamma x^{\prime}+\delta y^{\prime}$, in der $\alpha,\beta,\gamma,\delta$ ganze Zahlen sind, in diese überführt werden kann; ob eine solche Beziehung zwischen zwei Formen gegenseitig ist, in welchem Fall die Formen äquivalent heißen; ferner in beiden Fällen alle möglichen Umformungen der einen in die andere anzugeben; schließlich alle möglichen Darstellungen einer gegebenen ganzen Zahl durch eine gegebene Form mit ganzzahligen Werten der unbestimmten Größen zu finden. Diese Aufgaben sind in den \emph{Disquisitiones Arithmeticae} vollständig gelöst, bilden aber nur den bei Weitem kleineren Teil des dortigen Abschnitts über quadratische Formen. Die folgenden feineren Untersuchungen erfordern\textsuperscript{.} zum Teil eine vorläufige Bearbeitung eines um eine Stufe höheren und viel größere Schwierigkeiten bietenden Gebiets: der Lehre von ähnlichen Funktionen dreier unbestimmter Größen $x,y,z$, die also die Gestalt $axx+byy+czz+2a^{\prime}yz+2b^{\prime}xz+2c^{\prime}xy$ haben und ternäre quadratische Formen heißen. Die Lösung der Hauptaufgaben zu diesen ternären Formen ist in dem genannten Werk entwickelt, jedoch nur so weit, wie es für den angegebenen Zweck nötig war. Nach einem Abstand von dreißig Jahren hat nun der Verfasser des vorliegenden Werks diese Untersuchungen als Erster wieder aufgenommen und für eine Hauptgattung der ternären Formen, nämlich die positiven, das in den \emph{Disquisitiones }
\SourceLeaf{199}
\emph{Arithmeticae} unvollendet Gelassene vervollständigt. Denjenigen, die sich eingehender mit der höheren Arithmetik beschäftigt haben, könnten wir mit wenigen Worten sagen, was in dem vorliegenden Werk neu geleistet wird. Um aber auch anderen verständlich zu sein, müssen wir uns etwas mehr Ausführlichkeit gestatten. Das tun wir umso lieber, als diese Untersuchungen auch außerhalb der höheren Arithmetik ein eigenes Interesse haben.

Die Eigenschaften einer binären Form $axx+2bxy+cyy$ hängen vor allem von der Zahl $bb-ac$ ab, die daher die Determinante dieser Form heißt. Zwei äquivalente Formen haben immer gleiche Determinanten. Aber nicht alle Formen mit einer gegebenen Determinante sind deshalb schon äquivalent. Vielmehr zerfallen solche Formen in eine kleinere oder größere, stets jedoch endliche Anzahl von Klassen, sodass Formen derselben Klasse untereinander äquivalent sind, Formen verschiedener Klassen dagegen nicht. Durch Formen mit positiver Determinante lassen sich positive und negative Zahlen gleichermaßen darstellen; durch Formen mit negativer Determinante dagegen nur Zahlen, die dasselbe Vorzeichen wie $a$ und $c$ haben. Daher unterscheidet man hier positive und negative Formen. Die einfachsten Formen in jeder Klasse haben bestimmte Kriterien, heißen reduzierte Formen und können als Vertreter der ganzen Klasse betrachtet werden.

Ähnliche Verhältnisse für die ternären Formen sind in den \emph{Disquisitiones Arithmeticae} nachgewiesen. Die Determinante der ternären Form
\[
axx+byy+czz+2a^{\prime}yz+2b^{\prime}xz+2c^{\prime}xy
\]
ist die Zahl
\[
aa^{\prime}a^{\prime}+bb^{\prime}b^{\prime}+cc^{\prime}c^{\prime}-abc-2a^{\prime}b^{\prime}c^{\prime}
\]
Auch hier ist die Gleichheit der Determinanten für die Äquivalenz zweier Formen notwendig, aber nicht hinreichend. Vielmehr zerfallen sämtliche Formen mit einer bestimmten Determinante in eine endliche Anzahl von Klassen, in denen jeweils die einfachsten Formen reduziert heißen und gleichsam alle übrigen vertreten können. Mit dem Unterschied zwischen positiven und negativen Formen verhält es sich hier aber anders als bei den binären Formen. Für jede gegebene Determinante, ob positiv oder negativ, gibt es einerseits Formen, durch die
\SourceLeaf{200}
positive und negative Zahlen gleichermaßen darstellbar sind (indifferente Formen), andererseits Formen, durch die sich entweder nur positive oder nur negative Zahlen darstellen lassen (positive oder negative Formen). Positive Formen gibt es aber nur für negative Determinanten und negative Formen nur für positive. Im Übrigen ist von selbst klar, dass die Eigenschaft einer Form, indifferent, positiv oder negativ zu sein, zugleich der ganzen Klasse zukommt, zu der sie gehört. Das vorliegende Werk beschränkt sich auf positive Formen, deren Determinanten also negativ sein müssen. Alles, was für diese gilt, überträgt sich offensichtlich von selbst auf die negativen Formen, während die im Werk ganz ausgeschlossenen indifferenten Formen eine völlig andere Behandlung erfordern.

In den \emph{Disquisitiones Arithmeticae} war, wie schon erwähnt, die Theorie der ternären Formen nur so weit entwickelt, wie es für den dortigen Zweck nötig war. Daher war die Aufgabe, die Äquivalenz zweier gegebener ternärer Formen zu entscheiden, noch nicht in voller Allgemeinheit gelöst. Zwar war dort gezeigt worden, wie man zu jeder vorgegebenen Form eine äquivalente Form der einfachsten Art findet und dass es für jede gegebene Determinante nur endlich viele solche reduzierten Formen geben kann. Da aber jede Klasse mehrere solche reduzierten Formen enthält, die sich nicht in allen Fällen \emph{sofort} als äquivalent erweisen, fehlte noch ein Kriterium, mit dem sich ihre Äquivalenz oder Nichtäquivalenz sicher erkennen lässt. Diesem Bedürfnis hat der Verfasser des vorliegenden Werks für die positiven Formen nun vollständig und mit vorbildlicher Gründlichkeit entsprochen. Sein Verfahren ist allerdings etwas anders eingekleidet, als wir die Sache gerade dargestellt haben und wie sie sich darstellen müsste, wenn man in den Begriff der reduzierten positiven Formen nur die wesentlichsten Bedingungen größter Einfachheit aufnimmt. Bei positiven Formen bestehen diese darin, dass die ihrer Natur nach positiven Zahlen $a,b,c$ nicht kleiner sein dürfen als jeweils $b^{\prime}$ oder $c^{\prime}$, $a^{\prime}$ oder $c^{\prime}$, $a^{\prime}$ oder $b^{\prime}$, ohne Rücksicht auf die Vorzeichen. Herr \textsc{Seeber} hat den Begriff der reduzierten Formen um solche Bedingungen ergänzt, dass es in jeder Klasse immer nur eine solche Form geben kann, aber eine geben muss. Wegen eines schönen, von Herrn \textsc{Seeber} aus beobachteten Fällen gewonnenen Satzes, der weiter unten noch erwähnt wird, geben wir hier die Hauptbedingungen an, die Herr S. in den Begriff der reduzierten Formen
\SourceLeaf{201}
aufgenommen hat: 1) Unter den Zahlen $a^{\prime},b^{\prime},c^{\prime}$ dürfen nicht zwei entgegengesetzte Vorzeichen haben; 2) ohne Rücksicht auf das Vorzeichen dürfen $2b^{\prime}$ und $2c^{\prime}$ nicht größer als $a$ sein, ferner $a$ und $2a^{\prime}$ nicht größer als $b$ und $b$ nicht größer als $c$; 3) wenn $a^{\prime},b^{\prime},c^{\prime}$ zugleich negativ sind, darf die doppelte Summe dieser Zahlen nicht größer als $a+b$ sein. Die übrigen für einige Sonderfälle hinzukommenden Bedingungen können wir hier übergehen.

Den Hauptinhalt des Werks bilden nun zunächst die Lösung der Aufgabe, zu jeder gegebenen positiven Form eine äquivalente zu finden, die nach der festgelegten Definition den Charakter einer reduzierten Form hat, und dann der strenge Beweis des Satzes, dass zwei nicht identische reduzierte Formen nicht äquivalent sein können, oder, was dasselbe ist, dass jede Klasse nur eine reduzierte Form enthält. Dem Geist der Gründlichkeit, mit dem diese Gegenstände durchgeführt sind, müssen wir volle Gerechtigkeit widerfahren lassen. Und wenn wir dabei die sehr große, vielleicht manchen abschreckende Weitläufigkeit bedauern müssen, da die Lösung des Problems 41 Seiten und der Beweis des Satzes 91 Seiten einnimmt, so soll dies doch keineswegs als Tadel verstanden werden. Wenn ein schwieriges Problem zu lösen oder ein schwieriger Satz zu beweisen ist, besteht der erste und mit gebührendem Dank anzuerkennende Schritt stets darin, dass überhaupt eine Lösung oder ein Beweis gefunden wird. Die Frage, ob dies nicht leichter und einfacher hätte geschehen können, bleibt so lange müßig, wie die Möglichkeit nicht zugleich durch die Ausführung entschieden wird. Wir halten es daher für verfrüht, hier bei dieser Frage zu verweilen. --- Der übrige Teil des Werks enthält hauptsächlich die mit gleicher Gründlichkeit ausgeführten Lösungen folgender Aufgaben: zu entscheiden, ob eine gegebene Form eine andere gegebene, ihr nicht äquivalente Form enthält; alle möglichen Transformationen einer gegebenen Form in eine gegebene äquivalente oder nur in ihr enthaltene Form zu finden; schließlich für eine gegebene Determinante alle möglichen Klassen positiver ternärer Formen anzugeben.

Wir müssen noch bemerken, dass Herr \textsc{Seeber} die Gestalt der ternären Formen etwas anders gefasst hat als die \emph{Disquisitiones Arithmeticae}, wo die Koeffizienten der Produkte $yz$, $xz$, $xy$ mit Bedacht als gerade Zahlen vorausgesetzt waren. Herr S. lässt dagegen auch ungerade zu und bezeichnet daher
\SourceLeaf{202}
mit $a^{\prime},b^{\prime},c^{\prime}$, was oben mit $2a^{\prime}$, $2b^{\prime}$, $2c^{\prime}$ bezeichnet war. Die dadurch erreichte größere Allgemeinheit ist offensichtlich nur scheinbar oder doch überflüssig, da sich alles, was über solche Formen mit ungeraden Koeffizienten gesagt werden kann, auch von selbst ergibt, wenn man stattdessen ihr Doppeltes betrachtet. Wir können diese Änderung daher nicht billigen, zumal sie auch einen gewissen Verlust an Einfachheit mit sich bringt. Eine Folge davon ist, dass das, was Herr \textsc{Seeber} Determinante nennt, immer das Vierfache der Zahl ist, die in den \emph{Disquisitiones Arithmeticae} diesen Namen trägt. In dieser Besprechung haben wir die Terminologie der \emph{Disquisitiones Arithmeticae} beibehalten.

Beim zuletzt genannten Problem, für jede gegebene Determinante alle möglichen reduzierten Formen anzugeben, hat Herr \textsc{Seeber} einen Satz benutzt, um Grenzen für die ersten drei Koeffizienten zu erhalten. Danach kann ihr Produkt $abc$ nicht größer als das Dreifache der Determinante sein. Diesen Satz hat Herr \textsc{Seeber} streng bewiesen. In der Vorrede bemerkt er jedoch, er habe unter mehr als 600 untersuchten Fällen keinen einzigen gefunden, in dem jenes Produkt das Doppelte der Determinante überschritten hätte. Daher hält er es für höchst wahrscheinlich, dass diese engere Grenze allgemein gilt; einen strengen Beweis habe er aber nicht finden können. Da dieser von Herrn \textsc{Seeber} aus beobachteten Fällen gewonnene Satz sowohl an sich bemerkenswert als auch für eine kürzere Lösung der genannten Aufgabe wichtig ist, wollen wir hier einen sehr einfachen Beweis hinzufügen und damit auch unsererseits in dieser Besprechung zur Vervollkommnung der Theorie beitragen. Dabei sind zwei Fälle zu unterscheiden.

\Needspace{22\baselineskip}\begingroup\postdisplaypenalty=10000 I. Wenn keine der Zahlen $a^{\prime},b^{\prime},c^{\prime}$ negativ ist, setze man
\[
\begin{aligned}
b-2a^{\prime}&=d,&c-2b^{\prime}&=e,&a-2c^{\prime}&=f\\
c-2a^{\prime}&=g,&a-2b^{\prime}&=h,&b-2c^{\prime}&=i
\end{aligned}
\]
Aus der Definition der reduzierten positiven Formen folgt sofort: Wenn
\[
axx+byy+czz+2a^{\prime}yz+2b^{\prime}xz+2c^{\prime}xy
\]
eine solche Form ist, ist keine dieser sechs Zahlen negativ. Ebenso versteht sich von selbst, dass $a,b,c$ positiv sind. Bezeichnet man nun die (negative)
\SourceLeaf{203}
Determinante der Form mit $-D$, so gilt die identische Gleichung, von der man sich leicht durch Ausmultiplizieren überzeugt,
\[
2D-abc=aa^{\prime}d+bb^{\prime}e+cc^{\prime}f+a^{\prime}hi+b^{\prime}gi+c^{\prime}gh+ghi
\]
in der keiner der sieben Terme rechts negativ sein kann. Folglich ist $abc$ nicht größer als $2D$. Dasselbe folgt auf die gleiche Weise aus der identischen Gleichung
\[
2D-abc=aa^{\prime}g+bb^{\prime}h+cc^{\prime}i+a^{\prime}ef+b^{\prime}df+c^{\prime}de+def
\]\endgroup

\Needspace{23\baselineskip}II. Wenn keine der Zahlen $a^{\prime},b^{\prime},c^{\prime}$ positiv ist, setze man
\[
\begin{aligned}
b+2a^{\prime}&=d,&c+2b^{\prime}&=e,&a+2c^{\prime}&=f\\
c+2a^{\prime}&=g,&a+2b^{\prime}&=h,&b+2c^{\prime}&=i
\end{aligned}
\]
\[
\begin{aligned}
b+c+2a^{\prime}+2b^{\prime}+2c^{\prime}&=k\\
a+c+2a^{\prime}+2b^{\prime}+2c^{\prime}&=l\\
a+b+2a^{\prime}+2b^{\prime}+2c^{\prime}&=m
\end{aligned}
\]
und die Determinante der Form wie zuvor $=-D$. Nach der Definition der reduzierten positiven Formen kann keine der neun Zahlen $d,\allowbreak e,\allowbreak f,\allowbreak g,\allowbreak h,\allowbreak i,\allowbreak k,\allowbreak l,\allowbreak m$ negativ sein. Aus der identischen Gleichung
\[
\begin{aligned}
6D-3abc={}&-aa^{\prime}(d+2k)-bb^{\prime}(e+2l)-cc^{\prime}(f+2m)\\
&-a^{\prime}hi-b^{\prime}gi-c^{\prime}gh+def+2ghi
\end{aligned}
\]
in der alle Terme rechts positiv oder null sind, weil $a^{\prime},b^{\prime},c^{\prime}$ nicht positiv, sondern negativ oder null sind, ergibt sich daher, dass $3abc$ nicht größer als $6D$ oder $abc$ nicht größer als $2D$ sein kann. Dasselbe folgt ebenso aus der identischen Gleichung
\[
\begin{aligned}
6D-3abc={}&-aa^{\prime}(g+2k)-bb^{\prime}(h+2l)-cc^{\prime}(i+2m)\\
&-a^{\prime}ef-b^{\prime}df-c^{\prime}de+2def+ghi
\end{aligned}
\]
Beide Gleichungen sind symmetrisch. Verzichtet man auf vollständige Symmetrie, so lässt sich der Beweis mit noch weniger Termen führen, zum Beispiel durch die identische Gleichung
\[
\begin{aligned}
8D-4abc={}&-2aa^{\prime}(g+k)-2bb^{\prime}(e+l)-4cc^{\prime}m\\
&+(c+e)df+(c+g)hi
\end{aligned}
\]

\SourceLeaf{204}
Wir wollen nun noch einiges über die Bedeutung der positiven binären und ternären quadratischen Formen außerhalb der höheren Arithmetik hinzufügen. Die negativen Formen gesondert zu behandeln ist unnötig, und die indifferenten entziehen sich dieser Behandlung ganz.

\Needspace{9\baselineskip}Die positive binäre Form $axx+2bxy+cyy$ stellt allgemein das Quadrat der Entfernung zweier unbestimmter Punkte in einer Ebene dar, deren Koordinaten sich in Bezug auf zwei gegeneinander geneigte Achsen, deren Winkel den Kosinus $=\frac{b}{\surd ac}$ hat, um $x\surd a$, $y\surd c$ unterscheiden. Wenn $x$ und $y$ also nur \emph{ganze} Zahlen bedeuten sollen, bezieht sich die Form auf ein System von in Parallelogrammen angeordneten Punkten, die in den Schnittpunkten zweier Systeme paralleler Geraden liegen. Die Geraden jedes Systems haben gleiche Abstände voneinander: Die Abstände des einen Systems, parallel zu den Geraden des zweiten gemessen, sind $=\surd a$, die Abstände des anderen, parallel zu den Geraden des ersten gemessen, $=\surd c$; die Neigung der beiden Systeme ist die oben angegebene. So erscheint die Ebene vollständig in gleiche Parallelogramme geteilt, deren Eckpunkte das Punktesystem bilden, ohne dass irgendeiner dieser Punkte ins Innere eines Parallelogramms fallen kann. Die mit positivem Vorzeichen genommene Determinante, also $ac-bb$, bedeutet das Quadrat des Flächeninhalts eines elementaren Parallelogramms. Ein und dasselbe System solcher Punkte kann auf unendlich viele verschiedene Arten in Parallelogramme eingeteilt und daher auf ebenso viele verschiedene Formen bezogen werden. Alle diese verschiedenen Formen sind aber, wie es in der Fachsprache heißt, äquivalent, und der Flächeninhalt eines elementaren Parallelogramms bleibt immer derselbe. Zwei nicht äquivalente Formen, von denen aber die eine die andere enthält, beziehen sich auf dasselbe Punktesystem: die erste Form auf das ganze System, die zweite auf einen Teil. Zwei Formen, die in der Fachsprache uneigentlich äquivalent (improprie aequivalentes) heißen, beziehen sich auf zwei gleiche, aber entgegengesetzt liegende Punktesysteme, wobei man sich die Ebene umgekehrt gelegt denkt, und so weiter.

Auf die gleiche Weise bedeutet die positive ternäre Form
\[
axx+byy+czz+2a^{\prime}yz+2b^{\prime}xz+2c^{\prime}xy
\]
allgemein das Quadrat der Entfernung zweier unbestimmter Punkte im Raum, deren Koordinaten in Bezug auf drei Achsen (1), (2), (3) die Unterschiede $x\surd a$, $y\surd b$, $z\surd c$
\SourceLeaf{205}
ergeben: Die Kosinus der Winkel zwischen den Achsen (2) und (3), (1) und (3), (1) und (2) sind jeweils $\frac{a^{\prime}}{\surd bc}$, $\frac{b^{\prime}}{\surd ac}$, $\frac{c^{\prime}}{\surd ab}$. Wenn $x,y,z$ hier nur ganze Zahlen bedeuten sollen, bezieht sich die Form auf ein System von in Parallelepipeden angeordneten Punkten, die also durch die Schnittpunkte dreier Systeme paralleler, gleichabständiger Ebenen entstehen. Der ganze Raum erscheint so vollständig in gleiche Parallelepipede geteilt, deren Eckpunkte jenes Punktesystem bilden. Das Quadrat des Rauminhalts eines elementaren Parallelepipeds ist gleich der mit positivem Vorzeichen genommenen\textsuperscript{.} Determinante der ternären Form. Äquivalente Formen vertreten ein und dasselbe Punktesystem, nur auf andere Achsen oder Grundebenen bezogen. Ebenso finden alle anderen Hauptbestandteile der Theorie der ternären Formen hier ihre geometrische Bedeutung: das Enthaltensein einer Form in einer anderen, die Darstellung einer bestimmten Zahl oder einer unbestimmten binären Form durch eine ternäre, die Lehre von den zugeordneten ternären Formen (formae adiunctae), der Wegfall des Unterschieds zwischen eigentlicher und uneigentlicher Äquivalenz, das Wesen der reduzierten Formen und so weiter. Wir müssen uns jedoch auf die obigen Andeutungen beschränken, zumal das vorliegende Werk, das die ternären Formen ausschließlich aus rein arithmetischer Sicht betrachtet, nur mittelbar dazu Anlass gegeben hat. Man wird daraus wenigstens erkennen, welch reiches Feld sich hier für Untersuchungen eröffnet, die nicht nur für sich ein hohes theoretisches Interesse haben, sondern auch zu einer ebenso bequemen wie allgemeinen Behandlung aller Beziehungen zwischen den Kristallformen dienen können. Auf die Einzelheiten dieser Anwendung einzugehen ist hier nicht der Ort. Wir dürfen jedoch nicht übergehen, dass, obwohl ursprünglich angenommen wurde, $a,b,c,a^{\prime},b^{\prime},c^{\prime}$ bezeichneten ganze Zahlen, der größte Teil der Lehre von den ternären Formen und insbesondere das für jene Anwendung Erforderliche auch unabhängig von dieser Voraussetzung gültig bleibt. Tatsächlich führen zwar die Angaben von \textsc{Haüy} bei den meisten Kristallarten auf sehr einfache ganzzahlige Werte der Koeffizienten der ternären Formen, die sich auf die entsprechende Anordnung des Punktesystems beziehen. Die genaueren späteren Messungen von \textsc{Wollaston}, \textsc{Malus}, \textsc{Biot}, \textsc{Kupffer} und anderen widersprechen dem jedoch und lassen es zweifelhaft erscheinen, ob rationale Verhältnisse dieser Koeffizienten überall der Natur entsprechen. Wenn man in der Theorie aber die
\SourceLeaf{206}
Beschränkung auf ganzzahlige Koeffizienten nicht weglassen will, lassen sich jedenfalls immer ganze Zahlen finden, die den Messergebnissen beliebig nahe kommen, da es dabei nur auf die Verhältnisse untereinander und nicht auf absolute Werte ankommt.

Schließlich wollen wir dem oben angeführten Satz von \textsc{Seeber} noch seine geometrische Bedeutung geben. Wenn ein Parallelepiped so beschaffen ist, dass keine seiner zwölf Kanten, von denen jeweils vier gleich sind, größer ist als irgendeine der zwölf Diagonalen der Seitenflächen, die paarweise gleich sind, oder irgendeine der vier Diagonalen des Parallelepipeds, dann ist sein mit $\surd2$ multiplizierter Rauminhalt nicht kleiner als der Rauminhalt eines aus denselben Kanten gebildeten rechtwinkligen Parallelepipeds.
\BookRule{.28\linewidth}

\clearpage
\SourceLeaf{207}
\GaussNewcommand{\BookRunningTitle}{Handschriftlicher Nachlass}
\thispagestyle{empty}
\pdfbookmark[0]{Handschriftlicher Nachlass}{de-handschriftlicher-nachlass}\hypertarget{de-handschriftlicher-nachlass}{}\zlabel{de-handschriftlicher-nachlass}
\vspace*{.25\textheight}
\begin{center}
{\Large HANDSCHRIFTLICHER}\par\vspace{2.8cm}
{\Huge NACHLASS.}
\end{center}
\vfill

\clearpage
\SourceLeaf{209}
\GaussNewcommand{\BookRunningTitle}{Nachlass. Lehre von den Resten}
\pdfbookmark[0]{Lösung einer reinen Kongruenz. Lehre von den Resten}{de-analysis-residuorum-pars-prior}\hypertarget{de-analysis-residuorum-pars-prior}{}\zlabel{de-analysis-residuorum-pars-prior}
\begin{center}
{\large LÖSUNG DER KONGRUENZ $X^m-1\equiv0$.}\par\medskip
LEHRE VON DEN RESTEN. SECHSTES KAPITEL. ERSTER TEIL.
\end{center}
\BookRule{.18\linewidth}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{de-analysis-residuorum-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\Article{237}
In Kapitel \textsc{iii} haben wir gezeigt, dass die Kongruenz $x^n\equiv1$, wenn eine Primzahl $p$ als Modul genommen wird, $\mu$ Wurzeln hat, wobei $\mu$ der größte gemeinsame Teiler der Zahlen $n$ und $p-1$ ist, und dass diese Wurzeln mit denen der Kongruenz $x^\mu\equiv1$ genau übereinstimmen. Es genügt daher, den Fall zu betrachten, dass $n$ ein Teiler von $p-1$ ist. Dass sich aber nicht nur die Lösung der Kongruenz $x^n-1\equiv0$, sondern auch die jeder anderen Kongruenz für beliebige Moduln aus ihrer Lösung für Primzahlmoduln ableiten lässt, wurde schon an verschiedenen Stellen gezeigt und wird weiter unten (Kapitel \textsc{viii}) ausführlicher entwickelt.

\Article{238}
Doch auch hier brauchen wir nicht stehen zu bleiben. In demselben Kapitel \textsc{iii} haben wir dargelegt, dass die Lösung der Kongruenz $x^n\equiv1$ von der Lösung ähnlicher Kongruenzen $x^a\equiv1$, $x^b\equiv1$ usw. abhängt, wobei $a,b$ usw. Primzahlen oder Primzahlpotenzen sind und $n$ das Produkt dieser Zahlen ist. Sind nämlich $A,B$ usw. jeweils beliebige Wurzeln der Kongruenzen $x^a\equiv1$, $x^b\equiv1$ usw., so ist ihr Produkt $AB\ldots$ eine der Wurzeln der Kongruenz $x^n\equiv1$. Unsere Untersuchungen beschränken sich daher auf die Lösung der Kongruenz $x^n\equiv1\;(\mathrm{mod.}\,p)$, wobei $p$ eine Primzahl und $n$ eine Primzahl oder Primzahlpotenz und zugleich ein Teiler von $p-1$ ist.

\SourceLeaf{210}
\Article{239}
Aus Kapitel \textsc{iii} ist ferner bekannt, dass es unter den Wurzeln der Kongruenz $x^n\equiv1$ immer solche gibt, durch deren Potenzen sich alle übrigen darstellen lassen. Bezeichnet also $r$ eine solche Wurzel (wir haben sie oben \emph{primitiv} genannt, wenn $n=p-1$, und behalten diesen Ausdruck hier bei, wenn auch in weiterem Sinn), so sind alle Wurzeln der gegebenen Kongruenz
\[
1,\ r,\ rr,\ r^3\quad\dotsfive\quad r^{n-1}
\]
Wir müssen daher alle Anstrengungen darauf richten, solche Wurzeln zu finden, da sich die übrigen von selbst ergeben, sobald diese gefunden sind. Der Kürze halber bezeichnen wir jede Potenz von $r$ durch ihren in Klammern eingeschlossenen Exponenten. Dabei bezeichnet $(0)$ die Eins, $(1)$ eine beliebige primitive Wurzel der Kongruenz $x^n\equiv1$, $(2)$ das Quadrat von $(1)$ usw., sodass die Folge $(0),\ (1),\ (2),\ (3),\dotsfour(n-1)$ alle Wurzeln umfasst. Ferner ist bekannt, dass $(k)$ immer eine solche primitive Wurzel ist, wenn $k$ zu $n$ teilerfremd ist, also in unserem Fall, in dem $n$ eine Potenz der Primzahl $t$, $=t^\nu$, ist, immer dann, wenn $t$ die Zahl $k$ nicht teilt. Die Zeichen $(1)$, $(2)$ usw. sind für sich genommen offensichtlich unbestimmt. Sobald aber $(1)$ ein bestimmter Wert gegeben wird, sind auch alle übrigen bestimmt.

\Article{240}
Da wir vor den übrigen vor allem die primitiven Wurzeln untersuchen wollen, müssen wir diese zunächst von den anderen trennen. Das geschieht, indem wir aus der Folge $(0),(1),(2)\ldots(n-1)$ alle Terme $(k)$ entfernen, bei denen $k$ durch $t$ teilbar ist. Ist aber $n$ eine Primzahl oder $\nu=1$, so ist nur $(0)$ zu entfernen. Bevor wir die verbleibenden Wurzeln untersuchen, empfehlen wir dem Leser nachdrücklich, sich einige Beispiele zu bilden, damit er alles, was ohne diese vielleicht zu allgemein gehalten erschiene, konkret vor sich sieht. Wir fügen ein Beispiel hinzu; dadurch wird es aber nicht überflüssig, andere selbstständig auszuarbeiten.

Es sei $p=29$; $n=7$. Die sieben Wurzeln der Kongruenz $x^7\equiv1\;(\mathrm{mod.}\,29)$ sind dann $1,7,16,20,23,24,25$. Da $n$ eine Primzahl ist, sind alle diese Wurzeln außer $1$ primitiv. Setzt man also $7=(1)$, so haben die Zeichen folgende Bedeutungen:
\[
\begin{array}{ccccccc}
(0)&(1)&(2)&(3)&(4)&(5)&(6)\\
1&7&20&24&23&16&25
\end{array}
\]

\SourceLeaf{211}
Man wird sich außerdem erinnern, dass die Zeichen $(n)$ und $(0)$, $(n+1)$ und $(1)$ usw. und allgemein $(a)$ und $(b)$ gleichbedeutend sind, wenn $a\equiv b\;(\mathrm{mod.}\,n)$.

\Article{241}
Für unser Vorhaben müssen wir aber noch auf eine andere Weise vorgehen. Wir behalten nämlich nur die Terme $(k)$, bei denen $k$ nicht durch $t$ teilbar ist; ihre Anzahl ist $\frac{t-1}{t}\pdot n=\lambda$. Alle diese Zahlen oder ihnen modulo $n$ kongruente Zahlen lassen sich durch aufeinanderfolgende Potenzen einer Zahl darstellen. Diese sei $=\rho$; dann werden alle primitiven Wurzeln der Kongruenz $x^n\equiv1$ so bezeichnet:
\[
(1)\quad(\rho)\quad(\rho^2)\quad(\rho^3)\ \dotsfour\ (\rho^{\lambda-1})
\]
Durch dieses Verfahren erreichen wir, dass sämtliche nicht primitiven Wurzeln vollständig ausgeschlossen werden. Die Gründe und Vorteile werden weiter unten deutlicher. In unserem Beispiel können wir also $\rho=3$ setzen; die primitiven Wurzeln der Kongruenz $x^7\equiv1$ sind dann folgendermaßen angeordnet:
\[
\begin{array}{rcccccc}
&(1)&(3)&(3^2)&(3^3)&(3^4)&(3^5)\\
\text{oder}&(1)&(3)&(2)&(6)&(4)&(5)\\
\text{das sind}&7&24&20&25&23&16
\end{array}
\]

\Article{242}
Damit der Leser das Ziel der folgenden Untersuchungen kennt, ist es zweckmäßig, den Satz anzugeben, den wir beweisen und erläutern wollen.

\emph{Hat die Zahl $\lambda$, die $=t^{\nu-1}\pdot t-1$ ist, die Primfaktoren $a,b,c,d$ usw., und ist $\lambda=a^\alpha b^\beta c^\gamma\ldots$, so hängt die Lösung der Kongruenz $x^n-1\equiv0$ von der Lösung von $\alpha+\beta+\dotstwo$ Kongruenzen niedrigeren Grades ab, von denen $\alpha$ den Grad $a$, $\beta$ den Grad $b$, $\gamma$ den Grad $c$ haben usw.}

In unserem Beispiel hängt also die Lösung der Kongruenz $x^7\equiv1$ von einer Kongruenz zweiten und einer weiteren dritten Grades ab. Allgemein erkennt man, dass der Grad dieser Kongruenzen niemals vom Modul $p$ abhängt. Um zum Beweis dieses Satzes zu gelangen, müssen wir aber einige Sätze über den Zusammenhang zwischen Kongruenzen und ihren Wurzeln vorausschicken, obwohl diese Untersuchungen eigentlich erst im achten Kapitel weiterzuverfolgen sind.

\SourceLeaf{212}
\Article{243}
\textsc{Satz.}\quad\emph{Die Kongruenz}
\[
x^m+Ax^{m-1}+Bx^{m-2}+\dotsfour+N\equiv0\;(\text{Primzahlmodul})
\]
\emph{sei so beschaffen, dass nach dem Ausmultiplizieren des Produkts aus den $m$ Faktoren $x-r$, $x-r^{\prime}$, $x-r^{\prime\prime}$, $x-r^{\prime\prime\prime}\ldots$, das $x^m+ax^{m-1}+bx^{m-2}\ldots+n$ ergebe, die Beziehungen $A\equiv a$, $B\equiv b$, $C\equiv c$ usw. modulo $p$ gelten. Dann sind die Größen $r,r^{\prime},r^{\prime\prime}\ldots$ Wurzeln der gegebenen Kongruenz, und sie hat keine anderen.}

\emph{Beweis.}\quad I. Es gilt immer
\[
\begin{aligned}
&x^m+Ax^{m-1}+Bx^{m-2}+\ldots\\
&\qquad\equiv x^m+ax^{m-1}+bx^{m-2}+\ldots\;(\mathrm{mod.}\,p)
\end{aligned}
\]
Die rechte Seite der Kongruenz wird aber $=0$, wenn man $x=r$, $x=r^{\prime}$, $x=r^{\prime\prime}$ usw. setzt. Für diese Werte von $x$ wird daher die linke Seite $\equiv0\;(\mathrm{mod.}\,p)$. Damit ist der erste Teil bewiesen.

II. Würde noch ein weiterer Wert $\rho$, der keiner der Zahlen $r,r^{\prime}$ usw. kongruent ist, die gegebene Kongruenz erfüllen, so wäre
\[
\begin{aligned}
0&\equiv\rho^m+A\rho^{m-1}+B\rho^{m-2}+\ldots\\
&\equiv\rho^m+a\rho^{m-1}+b\rho^{m-2}+\ldots\\
&\equiv(\rho-r)(\rho-r^{\prime})(\rho-r^{\prime\prime})(\rho-r^{\prime\prime\prime})\ldots
\end{aligned}
\]
Da aber keiner der Faktoren $\rho-r$, $\rho-r^{\prime}$, $\rho-r^{\prime\prime}$ usw. $\equiv0$ ist, ist es unmöglich, dass ihr Produkt $\equiv0$ ist, weil $p$ eine Primzahl ist. Außer den Wurzeln $r,r^{\prime}$ usw. gibt es also keine anderen. Damit ist der zweite Teil bewiesen.

\Article{244}
\textsc{Aufgabe.}\quad\emph{Es seien $r,r^{\prime},r^{\prime\prime}\ldots$ unbekannte Größen, deren Anzahl $=m$, deren Summe $=\alpha$, deren Summe der Quadrate $=\beta$, deren Summe der Kuben $=\gamma\ldots$ und deren Summe der Potenzen mit Exponenten $m$ gleich $=\mu$ sei. Gegeben seien aber nicht diese Zahlen selbst, deren Anzahl ebenfalls $=m$ ist, sondern andere Zahlen $\alpha^{\prime},\beta^{\prime},\gamma^{\prime}$ usw., die ihnen einzeln modulo $p$ kongruent sind, wobei dieser Modul eine Primzahl und $>m$ sei. Gesucht ist eine Kongruenz des Grades $m$, deren Wurzeln $r,r^{\prime},r^{\prime\prime}$ usw. sind.}

\emph{Lösung.}\quad Man betrachte $r,r^{\prime},r^{\prime\prime}$ usw. als Wurzeln einer Gleichung
\[
x^m+Ax^{m-1}+Bx^{m-2}+Cx^{m-3}+\ldots=0
\]
und bestimme ihre Koeffizienten $A,B,C$ usw. nach der bekannten Methode, wobei nur die Kongruenz an die Stelle der Gleichheit tritt. Man setze also
\SourceLeaf{213}
\[
\begin{aligned}
-A&\equiv\alpha^{\prime}\\
-2B&\equiv\beta^{\prime}+A\alpha^{\prime}\\
-3C&\equiv\gamma^{\prime}+A\beta^{\prime}+B\alpha^{\prime}\\
-4D&\equiv\delta^{\prime}+A\gamma^{\prime}+B\beta^{\prime}+C\alpha^{\prime}\\
&\text{usw.}\\
-mN&\equiv\mu^{\prime}+A\lambda^{\prime}+\text{usw.}
\end{aligned}
\]
\begingroup\rightskip=0pt plus2em\relax Diese Koeffizienten können nicht unbestimmt sein, weil alle Zahlen \mbox{$1,2,3\ldots m<p$}. Ich behaupte, dass die Kongruenz
\[
x^m+Ax^{m-1}+Bx^{m-2}+\ldots+N\equiv0
\]
die gesuchte ist.\par\endgroup

\emph{Beweis.}\quad Die Gleichung, deren Wurzeln $r,r^{\prime},r^{\prime\prime},r^{\prime\prime\prime}$ usw. sind, sei
\[
x^m+ax^{m-1}+bx^{m-2}+\ldots=0
\]
Dann gilt
\[
\begin{aligned}
-a&=\alpha\\
-2b&=\beta+a\alpha\\
-3c&=\gamma+a\beta+b\alpha\\
-4d&=\delta+a\gamma+b\beta+c\alpha\\
&\text{usw.}
\end{aligned}
\]
\Needspace{12\baselineskip}Daraus wird jedem klar, dass
\[
a\equiv A,\quad b\equiv B,\quad c\equiv C\ \text{usw.}\;(\mathrm{mod.}\,p)
\]
Also sind nach dem vorigen Abschnitt die Zahlen $r,r^{\prime},r^{\prime\prime}$ usw., die Wurzeln der \emph{Gleichung}
\[
x^m+ax^{m-1}+bx^{m-2}+\ldots=0
\]
sind, zugleich Wurzeln der \emph{Kongruenz}
\[
x^m+Ax^{m-1}+Bx^{m-2}+\ldots\equiv0\qquad\text{Q. E. D.}
\]
Wir überlassen es den Lesern, sich Beispiele zu bilden.

\Article{245}
Wir kehren zu unserem Vorhaben zurück. Mit den in den Abschnitten 242 und zuvor verwendeten Zeichen wollen wir zeigen: Ist $\lambda$ das Produkt beliebiger Faktoren
\SourceLeaf{214}
$efg$ usw., so können die primitiven Wurzeln der Kongruenz $x^n\equiv1$, deren Anzahl $\lambda$ ist, so in $e$ Klassen eingeteilt werden, dass die Summen der jeweils derselben Klasse zugeordneten Wurzeln durch eine Kongruenz des Grades $e$ gegeben werden. Setzt man diese als bekannt voraus, so lässt sich jede Klasse weiter so in $f$ Gruppen unterteilen, dass die Summe jeder Gruppe durch eine Kongruenz des Grades $f$ gegeben wird. Diese Gruppen lassen sich wiederum unterteilen usw., bis man zu den einzelnen Wurzeln gelangt.

\Article{246}
\emph{Definition.}\quad Die Gesamtheit \emph{aller} Terme, die in einer solchen Form $(\rho^{ke+\alpha})$ (Abschnitt 241) enthalten sind, nennen wir eine \emph{vollständige Periode} oder einfach eine \emph{Periode}. Dabei bezeichnet $e$ einen beliebigen Teiler von $\lambda$, $\alpha$ eine beliebige gegebene Zahl und $k$ alle ganzen Zahlen von $0$ bis $\frac{\lambda}{e}-1$. Der Kürze halber bezeichnen wir eine solche Periode mit $(e\ast\alpha)$. So bilden in unserem Beispiel die Terme
\[
\begin{array}{rclcl}
&(1),(2),(4)&\text{Perioden}&(2\ast0)&\text{,}\\
&(3),(6),(5)&&(2\ast1)&\\
\text{diese aber}&(1),(6)&\text{diese}&(3\ast0)&\\
&(3),(4)&&(3\ast1)&\\
&(2),(5)&&(3\ast2)&
\end{array}
\]

\emph{Wenn nun alle Terme auf beliebige Weise in Perioden verteilt werden, die einzelnen Perioden wiederum in kleinere Perioden usw., so behaupten wir, dass damit das im vorigen Abschnitt Versprochene erreicht wird.}

Bevor wir diese Darstellung selbst beginnen, zeigen wir jedoch, dass die Bildung einer solchen Periode nichts Unbestimmtes enthält, obwohl sie von den beiden in gewisser Weise willkürlichen Größen $r,\rho$ abhängt. Wie auch immer diese Größen gewählt werden, kommen stets dieselben Terme in dieselbe Periode, sofern vorgeschrieben ist, wie viele Terme die Periode enthalten soll.

Das Kriterium dafür, dass zwei Terme $A,B$ in derselben Periode liegen, ergibt sich daraus, dass beide in einer solchen Form $(\rho^{ke+\alpha})$ enthalten sind, also $A\equiv r^{\rho^{ke+\alpha}}$, $B\equiv r^{\rho^{k^{\prime}e+\alpha}}\;(\mathrm{mod.}\,p)$. Dabei ist $r$ eine primitive Wurzel der Kongruenz $x^n\equiv1\;(\mathrm{mod.}\,p)$ und $\rho$ eine primitive Wurzel der Kongruenz $x^\lambda\equiv1\;(\mathrm{mod.}\,n)$; siehe oben.

Zu beweisen ist: Werden anstelle der Zahlen $r,\rho$ andere, etwa $s,\sigma$, gewählt, so sind $A$ und $B$ in ähnlichen Formen $s^{\sigma^{le+\beta}}$, $s^{\sigma^{l^{\prime}e+\beta}}$ enthalten.

\SourceLeaf{215}
Es sei $s^m\equiv r\;(\mathrm{mod.}\,p)$; $\sigma^\mu\equiv\rho\;(\mathrm{mod.}\,n)$ und $m\equiv\sigma^\zeta\;(\mathrm{mod.}\,n)$, was möglich ist, weil $r,\rho$ primitive Wurzeln sind. Dabei ist $m$ zu $n$ und $\mu$ zu $\lambda$ teilerfremd (Kapitel \textsc{iii}). Durch die entsprechenden Substitutionen erhalten wir
\[
A\equiv s^{\sigma^{\mu ke+\mu\alpha+\zeta}},\qquad B=s^{\sigma^{\mu k^{\prime}e+\mu\alpha+\zeta}}\qquad\text{Q. E. D.}
\]

\Article{247}
\textsc{Satz.}\quad\emph{Das Produkt zweier gleichartiger Perioden lässt sich unabhängig von der Zahl $p$ durch Addition gleichartiger Perioden und gegebener Zahlen bilden.}

(Perioden heißen gleichartig, wenn sie gleich viele Terme enthalten oder die Zahl $e$ dieselbe ist.)

Beispiel. Es sei $n=7$. Das Produkt der Perioden $(1)+(6)$ und $(2)+(5)$ ist wegen $(a)\times(b)=(a+b)$ gleich $(3)+(6)+(8)+(11)$, besteht also aus den Perioden $(3)+(4)$ und $(1)+(6)$.

\emph{Beweis.}\quad Es sei $\frac{\lambda}{e}=f$, und die gegebenen Perioden seien $(e\ast\alpha)$ und $(e\ast\beta)$ oder die Summen
\[
\begin{aligned}
&(\rho^\alpha)+(\rho^{\alpha+e})+(\rho^{\alpha+2e})+\ldots+(\rho^{\alpha+(f-1)e})\ \dotsfive\ P\\
&(\rho^\beta)+(\rho^{\beta+e})+(\rho^{\beta+2e})+\ldots+(\rho^{\beta+(f-1)e})\ \dotsfive\ Q
\end{aligned}
\]

Das Produkt $PQ$ besteht aus $f^2$ Termen. Diese ordne man folgendermaßen an. Man bilde $f$ Zeilen, deren jede aus $f$ Termen besteht. Die erste enthalte das Produkt von $P$ mit $(\rho^\beta)$, die zweite das Produkt $P\pdot(\rho^{\beta+e})$ usw. usw. In der ersten Zeile nehme das aus dem Term $(\rho^\alpha)$ entstehende Produkt die erste Stelle ein, das aus $(\rho^{\alpha+e})$ entstehende die zweite, und so weiter der Reihe nach. In der zweiten Zeile weise man die erste Stelle dem aus $(\rho^{\alpha+e})$ entstehenden Produkt zu, die zweite dem aus $(\rho^{\alpha+2e})$ entstehenden usw. und schließlich die letzte dem aus $(\rho^\alpha)$ entstehenden. Die dritte beginne mit dem aus $(\rho^{\alpha+2e})$ entstehenden Produkt, und so fahre man fort; auf das Produkt aus dem letzten Term folgen die Produkte aus dem ersten und zweiten usw. usw. Bezeichnet man also die aufeinanderfolgenden Terme der Periode $P$ mit\vadjust{\penalty10000} $1,2,3\ldots z$ und die der Periode $Q$ mit $\mathrm{I},\mathrm{II},\mathrm{III},\dotsfour Z$, so ordne man die Teile von $PQ$ folgendermaßen an:
\[
\begin{aligned}
&1\pdot\mathrm{I}+2\pdot\mathrm{I}+3\pdot\mathrm{I}+4\pdot\mathrm{I}+\dotstwo+z\pdot\mathrm{I}\\
&2\pdot\mathrm{II}+3\pdot\mathrm{II}+4\pdot\mathrm{II}+\dotsfour+1\pdot\mathrm{II}\\
&3\pdot\mathrm{III}+4\pdot\mathrm{III}+\ldots+1\pdot\mathrm{III}+2\pdot\mathrm{III}\\
&\qquad\text{usw.}\quad\text{usw.}
\end{aligned}
\]

Dann fasse man alle Terme, die in den einzelnen Zeilen dieselbe Stelle einnehmen, zu $f$ Gruppen zusammen. Ich behaupte:
\SourceLeaf{216}
\par\noindent $1^{\circ}$ Ist irgendein Term $\equiv1$, so sind alle übrigen Terme derselben Gruppe ebenfalls $\equiv1$

\noindent $2^{\circ}$ Jede Gruppe, in der kein Term $\equiv1$ ist, bildet eine Periode. --- Sobald dies bewiesen ist, haben wir unser Ziel offensichtlich erreicht.

Die allgemeine Form einer solchen Gruppe ist
\[
\begin{gathered}
(\rho^{\alpha+ke}+\rho^\beta),\quad(\rho^{\alpha+(k+1)e}+\rho^{\beta+e}),\quad(\rho^{\alpha+(k+2)e}+\rho^{\beta+2e}),\\
\ldots\ (\rho^{\alpha+(k+f-1)e}+\rho^{\beta+(f-1)e})
\end{gathered}
\]
Denn für $\rho^{\alpha+(k-1)e}$ kann auch $\rho^{\alpha+(k+f-1)e}$ geschrieben werden, weil $ef=\lambda$ und $\rho^\lambda\equiv1\;(\mathrm{mod.}\,n)$ gelten, und ebenso für die vorhergehenden Terme. Man setze $\rho^{\alpha+ke}+\rho^\beta\equiv\rho^\chi\;(\mathrm{mod.}\,n)$, was erlaubt ist, sofern nicht $\rho^{\alpha+ke}+\rho^\beta$ durch $n$ teilbar ist\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Die Aussage muss etwas anders formuliert werden, wenn $n$ allgemein eine Primzahlpotenz bezeichnet; ist es dagegen eine Primzahl, so muss nichts geändert werden.}\endgroup. Dann lässt sich die Gruppe so darstellen: $(\rho^\chi)$, $(\rho^{\chi+e})$, $(\rho^{\chi+2e})\ldots(\rho^{\chi+(f-1)e})$. Sie ist offensichtlich die Periode $(e\ast\chi)$. Ist dagegen $\rho^{\alpha+ke}+\rho^\beta$ durch $n$ teilbar, so sind alle Terme der Gruppe $\equiv(0)$, also $\equiv1$. Q.\,E.\,D.

\emph{Anmerkung.} Dieser Beweis zeigt zugleich ein sehr einfaches Verfahren, um das Produkt zu entwickeln. Weiter unten geben wir ein anderes, das zwar diesen Vorzug nicht hat, aber wegen seiner Einfachheit nicht unbeachtlich erscheint.

\Needspace{15\baselineskip}\Article{248}
Alle kleineren Perioden, die eine größere Periode bilden, nennen wir ein Periodensystem. So erhalten die Perioden
\[
(ef\ast\alpha),\quad(ef\ast f+\alpha),\quad(ef\ast2f+\alpha)\ \dotsfour\ (ef\ast(e-1)f+\alpha)
\]
aus denen die Periode $(f\ast\alpha)$ besteht, diesen Namen. Das System ist \emph{ordnungsgemäß angeordnet}, wenn die Zahlen hinter dem Zeichen $\ast$, hier $\alpha$, $f+\alpha$, $2f+\alpha$, eine arithmetische Folge mit Differenz $f$ bilden. Schließlich heißen die Systeme \emph{gleichartig}, wenn sowohl die kleineren als auch die größeren Perioden gleichartig sind.

\textsc{Satz.} \emph{Werden die Perioden zweier gleichartiger, ordnungsgemäß angeordneter Systeme miteinander multipliziert, nämlich die erste mit der ersten, die zweite mit der zweiten, die dritte mit der dritten usw., so lässt sich die Summe aller Produkte aus gegebenen Zahlen und Perioden bilden, die der größeren Periode gleichartig sind.}

\emph{Beweis.} Die Systeme seien
\[
\begin{gathered}
(ef\ast\alpha),\quad(ef\ast\alpha+f),\quad(ef\ast\alpha+2f)\ldots\\
(ef\ast\beta),\quad(ef\ast\beta+f),\quad(ef\ast\beta+2f)\ldots
\end{gathered}
\]

\SourceLeaf{217}
Die Produkte der einzelnen Perioden des ersten Systems mit den entsprechenden Perioden des zweiten bestehen nach dem vorigen Abschnitt aus ganzen Zahlen und gleichartigen Perioden. Betrachtet man die Entstehung dieser Perioden mit etwas Aufmerksamkeit, so erkennt man: Besteht $(ef\ast\alpha)\times(ef\ast\beta)$ aus einer ganzen Zahl $N$ und den Perioden $(ef\ast A)$, $(ef\ast B)$, $(ef\ast C)$ usw., so ergeben sich die Produkte
\[
\begin{aligned}
&(ef\ast\alpha+f)\times(ef\ast\beta+f)\text{ aus }N\text{ und Perioden}\\
&\hspace{2em}(ef\ast A+f),\quad(ef\ast B+f),\quad(ef\ast C+f)\text{ usw.}\\
&(ef\ast\alpha+2f)\times(ef\ast\beta+2f)\text{ aus }N\text{ und Perioden}\\
&\hspace{2em}(ef\ast A+2f),\quad(ef\ast B+2f),\quad(ef\ast C+2f)\text{ usw.}
\end{aligned}
\]
und allgemein
\[
\begin{aligned}
&(ef\ast\alpha+\mu f)\times(ef\ast\beta+\mu f)\text{ aus }N\text{ und Perioden}\\
&\hspace{2em}(ef\ast A+\mu f),\quad(ef\ast B+\mu f),\quad(ef\ast C+\mu f)\text{ usw.}
\end{aligned}
\]
Daraus folgt unmittelbar, dass die Summe aller Perioden
\[
eN+(f\ast A)+(f\ast B)+(f\ast C)\text{ usw.}\qquad\text{Q.\,E.\,D.}
\]
ist. Auch dieser Beweis liefert ein Verfahren, um jene Summe zu finden.

\Article{249}
Dieser Satz lässt sich leicht noch verallgemeinern: Hat man beliebig viele gleichartige, ordnungsgemäß angeordnete Systeme und bildet die Produkte aller ersten Perioden, aller zweiten usw., so besteht die Summe all dieser Produkte aus Zahlen und größeren Perioden. Nimmt man alle diese Systeme als gleich an, so besteht die Summe der Potenzen aller Perioden bei beliebigem Exponenten aus Zahlen und Perioden, die der größeren gleichartig sind. Schon daraus wird das Ziel dieser Untersuchungen klar. Es sei $\lambda=efgh\ldots$. Man zerlege alle primitiven Wurzeln in $e$ Perioden $A,A^{\prime},A^{\prime\prime}$ usw., jede dieser Perioden wiederum in $f$: $B,B^{\prime},B^{\prime\prime}$ usw., und jede davon in $g$: $C,C^{\prime},C^{\prime\prime}$ usw. Die Summe aller Perioden ist gegeben, nämlich $\equiv-1$. Nach dem gerade Dargelegten sind aber auch
\[
\begin{gathered}
(A)^2+(A^{\prime})^2+(A^{\prime\prime})^2+(A^{\prime\prime\prime})^2+\text{usw.}\\
(A)^3+(A^{\prime})^3+(A^{\prime\prime})^3+(A^{\prime\prime\prime})^3+\text{usw.}\\
\text{usw. usw.}
\end{gathered}
\]
gegeben.

Daraus lässt sich nach Abschnitt 244 eine Kongruenz des Grades $e$ finden, deren Wurzeln $A,A^{\prime},A^{\prime\prime}$ usw. sind. Setzt man diese nun als bekannt voraus, so zerlege man jede Periode in kleinere:
\SourceLeaf{218}
\[
\begin{array}{rclll}
A&\text{in}&B,&B^{\prime},&B^{\prime\prime}\ldots\\
A^{\prime}&\text{in}&B^{(n)},&B^{(n+1)},&B^{(n+2)}\ldots\\
&\text{usw.}
\end{array}
\]
Also ist $B+B^{\prime}+B^{\prime\prime}+\ldots\equiv A$ gegeben. Nun bestehen aber
\[
\begin{gathered}
(B)^2+(B^{\prime})^2+(B^{\prime\prime})^2+\ldots\\
(B)^3+(B^{\prime})^3+(B^{\prime\prime})^3+\ldots\\
\text{usw.}
\end{gathered}
\]
aus Einheiten und den Perioden $A,A^{\prime},A^{\prime\prime}$ usw. Daher sind $B,B^{\prime},B^{\prime\prime}$ usw. durch eine Kongruenz des Grades $f$ gegeben, aus der sie gefunden werden können. Ebenso lassen sich die Perioden bestimmen, aus denen $A^{\prime},A^{\prime\prime}$ usw. bestehen. Daraus wird jeder erkennen, dass sich jede Periode auf genau dieselbe Weise in kleinere unterteilen lässt, bis man zu den Wurzeln selbst gelangt.

\Article{250}
Bei der Anwendung dieser Regeln tritt aber eine Schwierigkeit auf, die wir beseitigen müssen. Da jede Kongruenz mehrere Wurzeln hat, müssen wir sehen, welches Zeichen jeder zuzuweisen ist, damit sie sich richtig voneinander unterscheiden lassen. Die Bezeichnung der Perioden hängt von den Zahlen $r,\rho$ ab, die beliebig gewählt werden können. Daher muss auch der Bezeichnung etwas Willkürliches anhaften. Die Zahl $\rho$ muss allerdings schon zu Beginn festgelegt werden. Das Wesen unserer Methode besteht vor allem darin, aus größeren Perioden kleinere abzuleiten. Ohne die richtige Anordnung der Perioden, die wir durch die \emph{Zeichen} erreicht haben, ist das aber nicht möglich. Wir müssen daher dafür sorgen, dass alle Perioden, sobald sie gefunden sind, durch ihre Zeichen unterschieden werden.

Die Periode $A$ sei mit $(e\ast\alpha)$ bezeichnet und in $f$ Perioden $B,C,D$ usw. zerlegt, die bezeichnet werden sollen. Jede ist offenbar in einer solchen Form $(ef\ast ke+\alpha)$ enthalten. Ich behaupte aber, dass man für eine von ihnen, $B$, die Zahl $k$ beliebig wählen und daraus die Anordnung der übrigen ableiten kann.

Es sei $R$ eine beliebige primitive Wurzel der Kongruenz $x^n\equiv1$, und $B$ bestehe aus den Termen $R^\mu+R^\nu+\text{usw.}$. Es sei $\frac1\mu\rho^{ke+\alpha}\equiv\frac1\upsilon\;(\mathrm{mod.}\,n)$. Da der Wert von $r$ beliebig ist, sofern nur $A$ das Zeichen $(e\ast\alpha)$ erhält, was offensichtlich von selbst geschieht, setze man $r\equiv R^\upsilon\;(\mathrm{mod.}\,p)$. Dann ist der erste Term von $B$ gleich $r^{\rho^{ke+\alpha}}$, und $B$ darf mit
\SourceLeaf{219}
$(ef\ast ke+\alpha)$ bezeichnet werden. Hätten wir anstelle von $R^\mu$ den Term $R^\nu$ betrachtet, so hätten wir einen anderen Wert von $r$ erhalten. Man erkennt aber leicht, dass für jede beliebige Wurzel $\rho$ die Wurzel $r$ $\frac\lambda{ef}$ verschiedene Werte haben kann.

\Article{251}
Wir wollen nun sehen, wie man nach der Bezeichnung einer Periode die übrigen durch ihre Zeichen unterscheidet. Dazu müssen wir aber eine andere Methode suchen, um die übrigen Perioden zu finden. Denn soweit diese wie $A$ selbst Wurzeln einer Kongruenz sind, ist unter ihnen keine Reihenfolge erkennbar. Wir nehmen an, $A$ sei mit $(ef\ast0)$ bezeichnet. Aus dem Vorhergehenden folgt dann
\[
\begin{aligned}
A^2&\text{ hat die Form }M+N(ef\ast0)+O(ef\ast1)+P(ef\ast2)+\ldots\\
A^3&\text{ hat die Form }M^{\prime}+N^{\prime}(ef\ast0)+O^{\prime}(ef\ast1)+\ldots\\
&\text{usw.}\\
A^{ef-1}&\text{ hat die Form }M^\ast+N^\ast(ef\ast0)+O^\ast(ef\ast1)+\ldots
\end{aligned}
\]
Hinzu kommt die Kongruenz
\[
(ef\ast0)+(ef\ast1)+\ldots+(ef\ast ef-1)\equiv-1
\]
Wir haben also $cf-1$ lineare Kongruenzen und ebenso viele unbekannte Größen, die sich daher durch Elimination bestimmen lassen.

\emph{Anmerkung.} Es kann vorkommen, dass die unbekannten Größen durch Ausdrücke der Form $\frac{V}{Wp}$ gegeben sind. Wie dieser Schwierigkeit abzuhelfen ist, zeigen wir weiter unten. Hier wollen wir uns nicht damit aufhalten, weil dieser Fall nur sehr selten auftreten kann.

\Article{252}
Dies möge im Allgemeinen über die Lösung reiner Kongruenzen genügen. An verschiedenen Stellen weiter unten wird noch vieles über sie gesagt werden. Insbesondere lässt sich vieles aus der Lösung reiner Gleichungen hierher übertragen; darauf werden wir an der jeweiligen Stelle hinzuweisen nicht versäumen. Wir fügen noch ein Beispiel hinzu, dessen Vergleich mit den Regeln den weniger Geübten alles deutlicher machen wird.

Es sei $n=31$, $p=311$, gesucht sind also die Wurzeln der Kongruenz $x^{31}-1\equiv0\;(\mathrm{mod.}\,311)$. Zunächst ist eine primitive Wurzel der Kongruenz $y^{30}-1\equiv\;(\mathrm{mod.}\,31)$ zu suchen, etwa $y\equiv3$. Wir setzen daher $\rho\equiv3$ und teilen zunächst alle primitiven Wurzeln der gegebenen Kongruenz in $5$ Perioden ein, nämlich
\SourceLeaf{220}
\[
\begin{array}{rl}
(5\ast0)\ \dotsfive&(1)+(26)+(25)+(30)+(5)+(6)\\
(5\ast1)\ \dotsfive&(3)+(16)+(13)+(28)+(15)+(18)\\
(5\ast2)\ \dotsfive&(9)+(17)+(8)+(22)+(14)+(23)\\
(5\ast3)\ \dotsfive&(27)+(20)+(24)+(4)+(11)+(7)\\
(5\ast4)\ \dotsfive&(19)+(29)+(10)+(12)+(2)+(21)
\end{array}
\]

Die erforderlichen Rechnungen ergeben für die Summe der Perioden $\equiv-1$, für die ihrer Quadrate $\equiv25$, Kuben $\equiv26$, vierten Potenzen $\equiv249$ und fünften Potenzen $\equiv564$.

Die Perioden sind daher die Wurzeln der Kongruenz
\[
x^5+x^4-12x^3-21x^2+x+5\equiv0
\]

Weiter findet man
\[
\begin{aligned}
(5\ast0)^2&\equiv6+2(5\ast0)+2(5\ast3)+(5\ast4)\\
(5\ast0)^3&\equiv12+15(5\ast0)+4(5\ast1)+3(5\ast2)+6(5\ast3)+6(5\ast4)\\
(5\ast0)^4&\equiv90+60(5\ast0)+28(5\ast1)+26(5\ast2)+49(5\ast3)+38(5\ast4)
\end{aligned}
\]
und daraus durch Elimination
\[
\begin{aligned}
5(5\ast1)&\equiv3(5\ast0)^4-(5\ast0)^3-33(5\ast0)^2-24(5\ast0)+15\\
5(5\ast2)&\equiv-2(5\ast0)^4-(5\ast0)^3+22(5\ast0)^2+31(5\ast0)\\
5(5\ast3)&\equiv(5\ast0)^4-2(5\ast0)^3\\
5(5\ast4)&\equiv-2(5\ast0)^4+4(5\ast0)^3
\end{aligned}
\]

Eine Wurzel der gefundenen Kongruenz ist $\equiv17$. Setzt man also $(5\ast0)\equiv17$, so ist $(5\ast1)\equiv183$, $(5\ast2)\equiv263$, $(5\ast3)\equiv91$, $(5\ast4)\equiv67$.

Nun teile man jede der gefundenen Perioden wiederum in drei, nämlich
\[
\begin{array}{rl}
(5\ast0)&\text{in }(15\ast0),\ (15\ast5),\ (15\ast10)\\
&\text{oder in }(1)+(30),\ (26)+(5),\ (25)+(6)\\
(5\ast1)&\text{in }(15\ast1),\ (15\ast6),\ (15\ast11)\\
&\text{oder in }(3)+(28),\ (16)+(15),\ (13)+(18)\\
&\text{usw.}\qquad\text{usw.}
\end{array}
\]

Die Perioden, in die die folgenden zerlegt sind, seien Wurzeln der jeweils angegebenen Kongruenzen:
\[
\begin{array}{rll}
(5\ast0)&\text{Wurzeln der Kongruenzen sind}&x^3+Ax^2+Bx+C\equiv0\\
(5\ast1)&&x^3+A^{\prime}x^2+B^{\prime}x+C^{\prime}\equiv0\\
(5\ast2)&&x^3+A^{\prime\prime}x^2+B^{\prime\prime}x+C^{\prime\prime}\equiv0\\
&\text{usw.}
\end{array}
\]

\SourceLeaf{221}
Dann ist
\[
\begin{array}{lll}
A\equiv-(5\ast0),&B\equiv(5\ast0)+(5\ast3),&C\equiv-2-(5\ast4)\\
A^{\prime}\equiv-(5\ast1),&B^{\prime}\equiv(5\ast1)+(5\ast4),&C^{\prime}\equiv-2-(5\ast0)\\
\text{usw.}&\text{usw.}&\text{usw.}
\end{array}
\]

\begingroup\setlength{\arraycolsep}{4pt}Daher
\[
\begin{array}{lll}
(15\ast0),\ (15\ast5),\ (15\ast10)&\begin{gathered}\text{sind Wurzeln}\\\text{der Kongruenzen}\end{gathered}&x^3-17x^2+108x-60\equiv0\\
(15\ast1),\ (15\ast6),\ (15\ast11)&&\\
(15\ast2),\ (15\ast7),\ (15\ast12)&&\\
(15\ast3),\ (15\ast8),\ (15\ast13)&&\\
(15\ast4),\ (15\ast9),\ (15\ast14)&&
\end{array}
\]\endgroup

Hier gilt aber
\[
\begin{gathered}
(15\ast0)^3-3(15\ast0)\equiv(15\ast1)\\
(15\ast1)^3-3(15\ast1)\equiv(15\ast2)\\
\text{usw.}
\end{gathered}
\]

Setzt man daher eine der Wurzeln der ersten Kongruenz, $10$, als $(15\ast0)$, so erhält man
\[
\begin{array}{rlrlrl}
(15\ast0)\equiv&10&(15\ast5)\equiv&& (15\ast10)\equiv&\\
(15\ast1)\equiv&37&(15\ast6)\equiv&& (15\ast11)\equiv&\\
(15\ast2)\equiv&-151&(15\ast7)\equiv&& (15\ast12)\equiv&\\
(15\ast3)\equiv&-39&(15\ast8)\equiv&& (15\ast13)\equiv&\\
(15\ast4)\equiv&-112&(15\ast9)\equiv&& (15\ast14)\equiv&
\end{array}
\]

Schließlich nehme man die Terme, aus denen die einzelnen Perioden bestehen. Dann sind
\[
\begin{array}{lll}
(1),\ (30)&\text{Wurzeln der Kongruenzen}&x^2-(15\ast0)x+1\equiv0\\
(3),\ (28)&&x^2-(15\ast1)x+1\equiv0\\
&\text{usw.}
\end{array}
\]

Die Wurzeln der ersten Kongruenz sind $126$ und $195$, die somit primitive Wurzeln der Kongruenz $x^{31}\equiv1$ sind. Aus ihnen lassen sich die übrigen ohne Mühe ableiten.
\BookRule{.28\linewidth}

\clearpage
\par\bigskip\Needspace{9\baselineskip}
\SourceLeaf{222}
\GaussNewcommand{\BookRunningTitle}{Nachlass. Allgemeine Untersuchungen über Kongruenzen}
\pdfbookmark[0]{Allgemeine Untersuchungen über Kongruenzen}{de-disquisitiones-generales-de-congruentiis}\hypertarget{de-disquisitiones-generales-de-congruentiis}{}\zlabel{de-disquisitiones-generales-de-congruentiis}
\begin{center}
{\large ALLGEMEINE UNTERSUCHUNGEN ÜBER KONGRUENZEN.}\par\medskip
LEHRE VON DEN RESTEN, ACHTES KAPITEL.
\end{center}
\BookRule{.18\linewidth}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{de-disquisitiones-generales-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\Article{330}
Die in den vorigen Abschnitten dargestellten Ergebnisse über Kongruenzen betreffen nur die einfachsten Fälle und wurden meist mit besonderen Methoden gewonnen. In diesem Abschnitt wollen wir versuchen, die Theorie der Kongruenzen, soweit es gegenwärtig möglich ist, auf höhere Grundsätze zurückzuführen, etwa so, wie man die Theorie der \emph{Gleichungen} zu betrachten pflegt. Mit dieser besteht, wie wir schon mehrfach bemerkt haben, eine bemerkenswerte Analogie. Da sich alle algebraischen Kongruenzen mit einer einzigen Unbekannten auf die Form
\[
X\equiv0
\]
bringen lassen, wobei $X$ eine algebraische Funktion der Unbekannten $x$ ohne Brüche ist, müssen zunächst solche Funktionen betrachtet werden.

\Article{331}
Sind $P,Q$ Funktionen der Unbestimmten $x$ von der Form
\[
\begin{gathered}
A+Bx+Cxx+Dx^3+\ldots\\
H+Ix+Kxx+Lx^3+\ldots
\end{gathered}
\]
(solche wollen wir künftig stets einfach als \emph{Funktionen} bezeichnen), und sind in beiden die Koeffizienten gleicher Potenzen von $x$ nach irgendeinem Modul
\SourceLeaf{223}
kongruent, so heißen die \emph{Funktionen nach diesem Modul kongruent}. Offenbar nehmen kongruente Funktionen kongruente Werte an, wenn für die Unbestimmte gleiche oder kongruente Werte eingesetzt werden. Was wir in den Kapiteln \textsc{i} und \textsc{ii} über \emph{Zahlen} bewiesen haben, gilt meist auch für Funktionen. Sind also $P\equiv P^{\prime}$, $Q\equiv Q^{\prime}$, $R\equiv R^{\prime}$ usw., so gelten offenbar $P+Q+R\text{ usw.}\equiv P^{\prime}+Q^{\prime}+R^{\prime}+\text{usw.}$; $P-Q\equiv P^{\prime}-Q^{\prime}$; $PQ\equiv P^{\prime}Q^{\prime}$; $PQR\text{ usw.}\equiv P^{\prime}Q^{\prime}R^{\prime}\text{ usw.}$ Die Beweise sind sehr leicht und lassen sich ähnlich wie in Kapitel $\mathrm{I}$ führen.

Ist $PQ\equiv R$, so bezeichnen wir die Funktion $Q$ durch $\frac RP$ unter Angabe des Moduls und sagen, $Q$ sei der Quotient, wenn $R$ durch $P$ nach diesem Modul geteilt wird. Offenbar können an die Stelle von $Q$ alle ihr kongruenten Funktionen treten, die wir sämtlich als \emph{einen einzigen} Wert betrachten. Weiter unten werden wir jedoch zeigen, in welchen Fällen ein solcher Quotient mehrere, also inkongruente Werte haben kann.

\Article{332}
Ist der Modul eine Primzahl und enthält der Divisor $Q$ nur einen einzigen Term $Hx^h$, dessen Koeffizient $H$ nicht durch den Modul teilbar ist, ist also nur $H$ nicht $\equiv0$, so kann der Quotient nicht mehrere Werte haben. Denn wären $QA\equiv P$ und $QB\equiv P$, so wäre $Q(A-B)\equiv0$. Es sei nun
\[
Q\equiv\dotstwo+Hx^h+Ix^{h+1}+\text{usw.}
\]
wobei $H$ nicht durch $p$ teilbar sei, und
\[
A-B\equiv Lx^l+Mx^{l+1}+\text{usw.}
\]
wobei $L$ nicht durch $p$ teilbar sei (diese Form wird $A-B$ haben, weil wir voraussetzen, dass $A$ nicht $\equiv B$ ist). Dann wäre $Q(A-B)\equiv HLx^{h+l}+\text{usw.}\equiv0$. Das ist absurd, weil $HL$ nicht $\equiv0$ ist.

Es lassen sich nun leicht Regeln angeben, um die Funktion $P$ durch $Q$ zu teilen, sofern dies möglich ist. Es sei
\[
\begin{aligned}
P&\equiv ax^\alpha+bx^{\alpha+1}+cx^{\alpha+2}+\text{usw.}+kx^\kappa\\
Q&\equiv mx^\mu+nx^{\mu+1}+qx^{\mu+2}+\text{usw.}+tx^\tau
\end{aligned}
\]
wobei $a,k,m,t$ nicht durch den Modul teilbar seien. Dann muss $\alpha$ nicht $<\mu$ und $\kappa$ nicht $<\tau$ sein. Die Division lässt sich ähnlich wie beim gewöhnlichen algebraischen Rechnen ausführen, wenn man nur stets für den Quotienten eine ganze Zahl nimmt. Der Quotient wird nämlich immer
\SourceLeaf{224}
die Form $\frac rm$ haben, was nach dem Modul bestimmt werden muss. Bleibt nun, nachdem $\kappa+\mu-\alpha-\tau+1$ Terme gefunden sind, ein Rest, so hat dieser die Form
\[
Ax^{\kappa+\mu-\tau+1}+Bx^{\kappa+\mu-\tau+2}+\dotstwo+Cx^\kappa
\]
Sind dabei nicht alle Koeffizienten $A,B,C\dotstwo$ $\equiv0$, so lässt sich $P$ nicht durch $Q$ teilen.

Offenbar hätte man die Division auch mit den Termen höchsten Grades, $kx^\kappa$, $tx^\tau$, beginnen können. Die Rechnung wird leichter, wenn man $Q$ auf die Form
\[
mx^\mu(1+qx+rxx+\text{usw.})
\]
bringt. Setzt man $mv\equiv1$, so ergibt sich daraus
\[
\frac PQ\equiv\frac{vP:x^\mu}{1+qx+\text{usw.}}
\]
Danach lässt sich die Division mit den gewöhnlichen Methoden zu Ende führen.

\Article{333}
\textsc{Satz.} \emph{Ist $x\equiv a$ eine Wurzel der Kongruenz $\xi\equiv0$, so lässt sich $\xi$ durch $x-a$ nach dem Modul der Kongruenz teilen.}

\emph{Beweis.} Ließe sie sich nämlich nicht teilen, so wäre $\xi\equiv(x-a)\xi^{\prime}+b$, wobei $b$ nicht durch den Modul teilbar wäre. Setzt man nun $x$ $\equiv a$, so wird $\xi$ nach Voraussetzung $\equiv0$, also $(x-a)\xi^{\prime}+b\equiv0$. Dann gilt aber auch $(x-a)\xi^{\prime}\equiv0$, und daher muss $b$ notwendig $\equiv0$ sein.

\Article{334}
\textsc{Aufgabe.} \emph{Zu zwei gegebenen Funktionen ihren gemeinsamen Teiler (höchsten Grades) nach einem gegebenen Modul finden.}

\emph{Lösung.} Die Funktionen seien $A,B$, und der Grad von $A$ sei mindestens so groß wie der von $B$. Man teile $A$ durch $B$. Geht dies ohne Rest, so ist $B$ der gesuchte gemeinsame Teiler. Bleibt ein Rest $C$, so hat dieser einen niedrigeren Grad als $B$. Es sei also
\[
A\equiv aB+C,\quad B\equiv bC+D,\quad C\equiv cD+E,\quad\text{usw.}
\]
wobei $A,B,C,D,a,b,c$ usw. Funktionen seien und die Grade der Funktionen $A,B,C,D$ usw. eine abnehmende Folge bilden. Geht schließlich eine Division auf, etwa $D\equiv dE$, so ist der letzte Divisor der gesuchte gemeinsame Teiler. Geht keine auf, so gelangt man schließlich zu einem Rest, der keinen Grad hat,
\SourceLeaf{225}
also zu einer \emph{Zahl}. In diesem Fall haben die Funktionen $A,B$ aber keinen gemeinsamen Teiler.

\emph{Beweis.} Teilt der Divisor $E$ die vorhergehende Funktion ohne Rest, so teilt er, wie leicht ersichtlich, alle vorhergehenden. Daher ist $E$ ein gemeinsamer Teiler der Funktionen $A,B$. Damit ist die erste Behauptung bewiesen. Gäbe es aber einen Teiler höheren Grades, etwa $E^{\prime}$, so würde dieser wegen $C\equiv A-aB$ auch $C$ und ebenso $D$ usw., also auch $E$ teilen: Eine Funktion höheren Grades würde eine Funktion niedrigeren Grades teilen. Das ist absurd. Damit ist die zweite Behauptung bewiesen. Hieraus erkennt man auch, dass man, wenn ein gemeinsamer Teiler irgendeines Grades existiert, nicht zu einem Rest ohne Grad gelangen kann. Sonst würde nämlich eine Funktion ohne Grad durch eine Funktion irgendeines Grades geteilt, was absurd ist.

\Article{335}
\textsc{Satz.} \emph{Sind $A,B$ nach dem Modul $p$ teilerfremde Funktionen und hat $A$ den Grad $\alpha$, $B$ den Grad $\beta$, so lassen sich Funktionen $P,Q$ mit Graden finden, die jeweils $<\beta$, $<\alpha$ sind, sodass}
\[
PA+QB\equiv1\;(\mathit{mod.}\,p)
\]

\Needspace{12\baselineskip}
\emph{Beweis.} In diesem Fall gilt nämlich
\[
A\equiv aB+C,\quad B\equiv bC+D,\quad\text{usw.}\quad K\equiv kL+M
\]
wobei die Grade der Funktionen $A,B,C,D,\dotstwo K,L,M$ fortwährend abnehmen und $M$ keinen Grad hat. Man bilde nun die Folgen
\[
\begin{gathered}
a,\quad a^{\prime},\quad a^{\prime\prime},\quad a^{\prime\prime\prime},\ldots a^{(\kappa)}\\
1,\quad b,\quad b^{\prime},\quad b^{\prime\prime},\ldots b^{(\kappa-1)}
\end{gathered}
\]
so, dass
\[
\begin{array}{llll}
a^{\prime}\equiv ba+1&a^{\prime\prime}\equiv ca^{\prime}+a&a^{\prime\prime\prime}\equiv da^{\prime\prime}+a^{\prime}&\text{usw.}\\
b^{\prime}\equiv cb+1&b^{\prime\prime}\equiv db^{\prime}+b&b^{\prime\prime\prime}\equiv eb^{\prime\prime}+b^{\prime}&\text{usw.}
\end{array}
\]
Dann gilt
\[
A-aB\equiv+C,\quad bA-a^{\prime}B\equiv-D,\quad b^{\prime}A-a^{\prime\prime}B\equiv+E,\quad\text{usw.}
\]
wie leicht ersichtlich, und daher schließlich
\[
b^{(\kappa-1)}A-a^{(\kappa)}B\equiv\pm M
\]
Es sei nun $\frac1{\pm M}\equiv\mu$. Setzt man $P\equiv\mu b^{(\kappa-1)}$, $Q\equiv-\mu a^{(\kappa)}$, so erhält man
\SourceLeaf{226}
\[
PA+QB\equiv1
\]
Weiter ist offenbar
\[
\begin{aligned}
\text{Grad von }B+\text{Grad von }a&=\text{Grad von }A.\\
\text{Grad von }C+\text{Grad von }b&=\pdot\text{Grad von }B\\
&\text{usw.}\\
\text{Grad von }L+\text{Grad von }k&=\text{Grad von }K
\end{aligned}
\]
Also gilt
\[
\text{Grad von }L+\text{Summe der Grade von }a,b,\dotstwo k=\text{Grad von }A
\]
Der Grad von $a^{(\kappa)}$ ist offenbar und damit auch
\[
\text{Grad von }Q=\text{Summe der Grade von }a,b,c,\dotstwo\text{ d. h. }=\alpha-\text{Grad von }L
\]
Somit ist
\[
\text{Grad von }P=\beta-\text{Grad von }L\qquad\text{Q. E. D.}
\]

\Article{336}
Hieraus folgt, dass man, wenn $M$ der gemeinsame Teiler höchsten Grades der Funktionen $A,B$ ist, stets setzen kann
\[
AP+BQ\equiv M
\]

Beispiele zum vorigen Satz lasse ich der Kürze halber weg. Die Leser werden es aber nicht versäumen, sich durch Beispiele im Umgang mit solchen Aufgaben zu üben. Es lohnt sich auch, darauf hinzuweisen, dass der vorige Satz für Funktionen gilt, die ohne einen Modul betrachtet werden, sofern ihre Koeffizienten rationale Zahlen sind. Das ergibt sich von selbst aus der Art des Beweises. Wir können uns jedoch nicht damit aufhalten. Ähnliches wird der Leser im Folgenden auch ohne Hinweis bemerken.

Hat $A$ weder mit $B$ noch mit $C$ einen gemeinsamen Teiler irgendeines Grades, so hat sie auch mit dem Produkt $BC$ keinen gemeinsamen Teiler. Es sei nämlich
\[
PA+QB\equiv1,\quad\text{dann gilt}\quad PAC+QBC\equiv C
\]
Hätte nun $A$ mit $BC$ einen gemeinsamen Teiler $M$, so würde dieser auch $C$ teilen, entgegen der Voraussetzung. Allgemein ist also eine Funktion $A$, die zu $B,C,D$ usw. teilerfremd ist, auch zum Produkt aller teilerfremd.

Haben $A,B,C,D$ usw. keinen allen gemeinsamen Teiler, so lässt sich erreichen, dass
\SourceLeaf{227}
\[
PA+QB+RC+SD+\text{usw.}\equiv1
\]
Der gemeinsame Teiler höchsten Grades von $A$ und $B$ sei $M$, der von $M$ und $C$ sei $M^{\prime}$, der von $M^{\prime}$ und $D$ sei $M^{\prime\prime}$ usw. Offenbar hat das letzte Glied dieser Folge nach Voraussetzung keinen Grad. Daher lässt sich setzen
\[
aA+bB\equiv M,\quad mM+cC\equiv M^{\prime},\quad m^{\prime}M^{\prime}+dD\equiv M^{\prime\prime},\quad\text{usw.}
\]
Nach den entsprechenden Einsetzungen ergibt sich die Richtigkeit des Satzes.

\Article{337}
\textsc{Satz.} \emph{Sind $A,B,C$ usw. nach dem Modul $p$ zueinander teilerfremde Funktionen (haben also je zwei keinen gemeinsamen Teiler), und ist die Funktion $M$ nach demselben Modul durch jede einzelne teilbar, so ist sie auch durch das Produkt aller teilbar.}

\emph{Beweis.} Man kann nämlich $PA+QB\equiv1$ setzen, und daher gilt
\[
\frac MA Q+\frac MB P\equiv\frac M{AB}
\]
Da nun $C$ zu $AB$ teilerfremd ist, ist $M$ auch durch $ABC$ und ebenso durch $ABCD$ usw. teilbar.

\Needspace{14\baselineskip}
\Article{338}
Hat die Kongruenz $\xi\equiv0$ die Wurzeln $x\equiv a$, $x\equiv b$, $x\equiv c$ usw., so lässt sich $\xi$ durch das Produkt aus $(x-a)$, $(x-b)$, $(x-c)$ usw. teilen. Da nämlich $a,b,c\pdot$ usw. als inkongruent vorausgesetzt werden, sind die Funktionen $x-a,x-b,x-c$ usw. zueinander teilerfremd. Da $\xi$ durch jede einzelne teilbar ist, ist sie auch durch das Produkt aller teilbar. Die Anzahl der Wurzeln kann daher den Grad der Kongruenz nicht übersteigen. Das ist der versprochene Beweis dieses Satzes.

Zugleich zeigt sich aber, dass die Lösung der Kongruenzen nur einen Teil einer viel tiefer gehenden Untersuchung bildet, nämlich der Zerlegung von Funktionen in Faktoren. Offenbar hat die Kongruenz $\xi\equiv0$ keine reellen Wurzeln, wenn $\xi$ keine Faktoren ersten Grades besitzt. Das hindert aber nicht daran, dass sich $\xi$ in Faktoren zweiten, dritten oder höheren Grades zerlegen lässt, aus denen man ihr gewissermaßen \emph{imaginäre} Wurzeln zuschreiben könnte. Hätten wir uns tatsächlich eine ähnliche Freiheit nehmen und solche imaginären Größen einführen wollen, wie es die neueren Mathematiker getan haben,
\SourceLeaf{228}
so hätten wir alle folgenden Untersuchungen unvergleichlich verkürzen können. Dennoch haben wir es vorgezogen, alles aus Grundsätzen abzuleiten\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Vielleicht werden wir bei einer anderen Gelegenheit unsere Ansicht hierzu ausführlicher darlegen.}\endgroup.

\Article{339}
\emph{Funktionen} heißen nach einem bestimmten Modul \emph{prim}, wenn sie sich nach diesem Modul durch keine Funktionen niedrigeren Grades teilen lassen.

So sind alle Funktionen ersten Grades prim; Funktionen zweiten Grades sind entweder prim oder aus zwei Funktionen ersten Grades zusammengesetzt. Daher ist $\xi$ eine Primfunktion zweiten Grades, wenn die Kongruenz $\xi\equiv0$ keine reellen Wurzeln zulässt. Zum Beispiel ist $xx+x+1$ für den Modul $5$ prim, weil
\[
xx+x+1\equiv(x-2)^2-3\;(\mathrm{mod.}\,5)
\]
und $3$ ein quadratischer Nichtrest von $5$ ist.

Diese Primfunktionen verdienen vor allem unsere Aufmerksamkeit. Zwar können andere als solche ersten Grades nicht zum Auffinden reeller Wurzeln dienen; eine eingehendere Betrachtung empfiehlt sich jedoch sowohl wegen ihrer bemerkenswerten Eigenschaften als auch wegen anderer vorzüglicher Wahrheiten, die sich aus ihnen ableiten lassen.

\Needspace{20\baselineskip}
\Article{340}
\textsc{Satz.} \emph{Jede Funktion ist entweder prim oder aus Primfunktionen zusammengesetzt. Im zweiten Fall lässt sie sich nur auf eine einzige Weise aus Primfunktionen zusammensetzen.}

\emph{Beweis.} Ist nämlich die vorgelegte Funktion $A$ nicht prim, so ist sie durch eine andere Funktion $B$ niedrigeren Grades teilbar. Ist $B$ keine Primfunktion, so ist sie durch eine andere Funktion $C$ niedrigeren Grades teilbar. Fährt man so fort, so muss man schließlich zu einer Primfunktion gelangen. Sonst wäre diese Folge unendlich, was absurd ist, da die Grade fortwährend abnehmen. Ist nun die letzte Primfunktion $L$, so teilt sie alle vorhergehenden. Daher ist $A\equiv LA^{\prime}$, und $A^{\prime}$ hat einen niedrigeren Grad als $A$. Wiederholt man dies, so erhält man $A^{\prime}\equiv L^{\prime}A^{\prime\prime}$ usw. Offenbar muss man schließlich zu einer Primfunktion gelangen, und daher ist $A$ $\equiv$ einem Produkt aus Primfunktionen $L,L^{\prime},L^{\prime\prime}$ usw. $\pdot$ Damit ist die erste Behauptung bewiesen.

Wäre nun auch $A\equiv MM^{\prime}M^{\prime\prime}$ usw., und wären nicht alle $L,L^{\prime},L^{\prime\prime}$ usw. dieselben wie alle $M,M^{\prime},M^{\prime\prime}$ usw., so lasse man die Funktionen weg, die beiden Folgen gemeinsam sind.
\SourceLeaf{229}
Es mögen $\lambda,\lambda^{\prime},\lambda^{\prime\prime}\dotstwo$; $\mu,\mu^{\prime},\mu^{\prime\prime},\ldots$ übrig bleiben. Dann ist $\mu$ zu $\lambda,\lambda^{\prime},\lambda^{\prime\prime}$ usw., also auch zum Produkt $\lambda\lambda^{\prime}\lambda^{\prime\prime}$ usw. teilerfremd. Dennoch müsste gelten
\[
\lambda\lambda^{\prime}\lambda^{\prime\prime}\dotstwo\equiv\mu\mu^{\prime}\mu^{\prime\prime}\dotstwo\text{ d. h. }\frac{\lambda\lambda^{\prime}\lambda^{\prime\prime}\dotstwo}{\mu}\equiv\mu^{\prime}\mu^{\prime\prime}\dotstwo\quad\text{ein Widerspruch}
\]

\Article{341}
Die erste Hauptaufgabe dieser Untersuchungen besteht darin, die Anzahl der Primfunktionen jedes Grades zu bestimmen. Für einen bestimmten Modul ist nämlich die Anzahl aller verschiedenen (inkongruenten) Funktionen jeden Grades endlich. Von diesen sind einige aus Primfunktionen niedrigeren Grades zusammengesetzt, andere selbst prim; daher ist auch die Anzahl der letzteren endlich. Eine strenge Entwicklung dieses Gegenstandes ist recht heikel. Wir werden mit den einfacheren Fällen beginnen.

Setzt man den Modul $=p$, so ist die Anzahl aller verschiedenen Funktionen des Grades $n$ von der Form
\[
x^n+Ax^{n-1}+Bx^{n-2}+Cx^{n-3}+\text{usw.}
\]
gleich $p^n$. Die Anzahl der Koeffizienten $\pdot A,B\pdot C$ usw. ist nämlich $n$, und jeder kann unabhängig von den übrigen $\equiv0,1,2,3\dotstwo(p-1)(\mathrm{mod.}\,p)$ sein. Aus der Kombinatorik ergeben sich daher $p^n$ verschiedene Kombinationen, die somit die Gesamtheit aller verschiedenen Funktionen dieses Grades bestimmen.

So gibt es $p$ Funktionen ersten Grades, nämlich $x,x+1,x+2$ bis $x+p-1$, ferner $pp$ Funktionen zweiten Grades usw.

\Article{342}
Wir haben schon darauf hingewiesen, dass alle Funktionen ersten Grades als prim anzusehen sind. Beschränken wir uns also, was für unser Vorhaben genügt, auf die Funktionen, deren höchster Term den Koeffizienten $1$ hat, so gibt es $p$ Funktionen ersten Grades oder einer Dimension.

\Needspace{8\baselineskip}
Alle Funktionen zweiten Grades sind entweder aus zwei Funktionen ersten Grades zusammengesetzt oder prim. Aus der Kombinatorik ist bekannt, dass sich $p$ verschiedene Dinge bei zugelassenen Wiederholungen auf $\frac{p\pdot p+1}{1\pdot2}$ verschiedene Arten kombinieren lassen. Daher gibt es ebenso viele Funktionen, die aus zwei Primfunktionen ersten Grades zusammengesetzt sind, und somit $pp-\frac{p\pdot p+1}{1\pdot2}=\frac12(pp-p)$ Primfunktionen zweiten Grades.

\SourceLeaf{230}
Ebenso sind von allen Funktionen dritten Grades, deren Anzahl $p^3$ ist, diejenigen auszuschließen, die aus drei Primfunktionen ersten Grades zusammengesetzt sind und deren Anzahl $\frac{p\pdot p+1\pdot p+2}{1\pdot2\pdot3}$ ist. Dazu kommen diejenigen, die aus einer Primfunktion ersten und einer zweiten Grades zusammengesetzt sind und deren Anzahl $p\pdot\frac12(pp-p)$ ist. Lässt man diese weg, so bleiben $\frac13(p^3-p)$ übrig. So viele Primfunktionen dritten Grades gibt es also. Offenbar kann man auf diese Weise stets fortfahren.

\Article{343}
Um diese Rechnungen leichter auszuführen und zugleich den Weg zur Entwicklung des allgemeinen Gesetzes zu bahnen, wollen wir die Sache allgemein betrachten. Der Kürze halber bezeichnen wir mit $(1)$ die Anzahl der Primfunktionen ersten Grades, mit $(2)$ die Anzahl der Primfunktionen zweiten Grades, ferner mit $(1^2)$ die Anzahl der aus zwei Primfunktionen ersten Grades zusammengesetzten Funktionen usw. usw. Allgemein bezeichnen wir mit $(1^\alpha2^\beta3^\gamma\ldots)$ die Anzahl aller aus Primfunktionen zusammengesetzten Funktionen, und zwar aus $\alpha$ ersten, $\beta$ zweiten, $\gamma$ dritten Grades usw. Ihr Grad ist also $\alpha+2\beta+3\gamma+\text{usw.}$ Aus dem Vorhergehenden und der Kombinatorik ergibt sich dann
\[
(1^\alpha2^\beta3^\gamma4^\delta\ldots)=(1^\alpha)(2^\beta)(3^\gamma)(4^\delta)\dotstwo
\]
\[
(1^\alpha)=\frac{(1)\pdot(1)+1\pdot(1)+2\pdot(1)+3\ldots(1)+\alpha-1}{1\pdot2\pdot3\pdot4\ldots\alpha}
\]
oder allgemein
\[
(a^\alpha)=\frac{(a)\pdot(a)+1\pdot(a)+2\pdot(a)+3\ldots(a)+\alpha-1}{1\pdot2\pdot3\pdot4\ldots\alpha}
\]

\Needspace{11\baselineskip}
Sammelt man schließlich alle verschiedenen Arten, die Zahl $n$ durch Addition aus den Zahlen $1,2,3,\ldots$ zusammenzusetzen, und bezeichnet diese Arten mit $\alpha\pdot1+\beta\pdot2+\gamma\pdot3+\text{usw.}$, so ist offenbar die Summe aller dieser Ausdrücke $(1^\alpha2^\beta3^\gamma\dotstwo)$ gleich der Anzahl aller Funktionen des Grades $n$, also $=p^n$. So ist
\[
\begin{aligned}
p&=(1)\\
pp&=(1^2)+(2)\\
p^3&=(1^3)+(1\pdot2)+(3)\\
p^4&=(1^4)+(1^2\pdot2)+(1\pdot3)+(2^2)+(4)\\
&\text{usw.}
\end{aligned}
\]

Offenbar geht in den Ausdruck $p^n$ außer den Größen $(1),(2),(3)$ usw. auch
\SourceLeaf{231}
$(n)$ ein. Daraus erkennt man, wie sich alle Größen aus den vorhergehenden bestimmen lassen. So findet man
\[
\begin{array}{lll}
(1)=p&(4)=\frac14(p^4-pp)&(7)=\frac17(p^7-p)\\
(2)=\frac12(pp-p)&(5)=\frac15(p^5-p)&(8)=\frac18(p^8-p^4)\\
(3)=\frac13(p^3-p)&(6)=\frac16(p^6-p^3-pp+p)&\text{usw.}
\end{array}
\]

\Article{344--346}
Aus diesem Anfang der Folge erkennt man, dass der höchste Term des Ausdrucks $(n)$ gleich $\frac1n p^n$ ist. Ist $n$ eine Primzahl, so kommt $-\frac1n p$ hinzu; ist $n$ dagegen zusammengesetzt, so tritt das Gesetz weniger deutlich hervor. Betrachtet man die Sache aber genauer, so sieht man, dass
\[
\begin{array}{ll}
p=(1)&p^5=5(5)+(1)\\
pp=2(2)+(1)&p^6=6(6)+3(3)+2(2)+(1)\\
p^3=3(3)+(1)&p^7=7(7)+(1)\\
p^4=4(4)+2(2)+(1)&p^8=8(8)+4(4)+2(2)+(1)\text{ usw.}
\end{array}
\]
wobei das Bildungsgesetz offensichtlich ist. Hat nämlich die Zahl $n$ sämtliche Teiler $\alpha,\beta,\gamma,\delta$ usw., so gilt
\[
p^n=\alpha(\alpha)+\beta(\beta)+\gamma(\gamma)+\delta(\delta)+\text{usw.}
\]

Wir gehen nun daran, die Allgemeingültigkeit dieser Beobachtung zu beweisen.

\Needspace{16\baselineskip}
\begingroup\rightskip=0pt plus1fil\relax Wir haben gezeigt, dass die Summe aller solchen Ausdrücke $(1^\alpha)(2^\beta)(3^\gamma)\ldots$, wenn stets $\alpha+2\beta+3\gamma+\ldots=n$ gilt, alle Funktionen des Grades $n$ erschöpft und somit $=p^n$ ist. Hieraus folgt, \textemdash\ \textemdash\ \textemdash. Entwickelt man
\[
\left(\frac1{1-x}\right)^{(1)}\left(\frac1{1-xx}\right)^{(2)}\left(\frac1{1-x^3}\right)^{(3)}\ldots
\]
in die Reihe $1+Ax+Bx^2\ldots=P$, so ist
\[
A=p,\quad B=p^2,\quad C=p^3\text{ usw.}
\]
\[
\frac{x\,\mathrm{d}P}{P\,\mathrm{d}x}=\frac{(1)x}{1-x}+\frac{2(2)x^3}{1-x^2}+\frac{3(3)x^3}{1-x^3}\ldots
\]
\noindent\hspace*{.28\linewidth}\textemdash\ \textemdash\ \textemdash\ \textemdash\par\endgroup

[Hieraus ergibt sich, wenn man $\frac{px}{1-px}$ für $\frac{x\,\mathrm{d}P}{P\,\mathrm{d}x}$ einsetzt und die einzelnen Brüche in unendliche Reihen entwickelt, die Richtigkeit des Satzes von selbst.]

\SourceLeaf{232}
\Article{347}
Dieser Satz lässt sich auch anders ausdrücken. Sind sämtliche Teiler der Zahl $n$ gleich $n,1,\delta,\delta^{\prime},\delta^{\prime\prime},\delta^{\prime\prime\prime}$ usw., so besagt der Satz, dass
\[
p^n=n(n)+(1)+\delta(\delta)+\delta^{\prime}(\delta^{\prime})+\text{usw.}
\]
Offenbar hat nun das Produkt aus den $(n)$ Primfunktionen des Grades $n$ den Grad $n(n)$. Entsprechendes gilt für die übrigen. Daher gilt

\emph{Das Produkt aus allen Primfunktionen ersten Grades und der Grade $n,\delta,\delta^{\prime}$ usw. hat den Grad $p^n$.}

Aus diesem Satz lässt sich nun leicht der Wert des Ausdrucks $(n)$ selbst ableiten. Der Kürze halber unterdrücken wir jedoch die Rechnung, die nicht schwierig ist. Es sei also $n=a^\alpha b^\beta c^\gamma$ usw., wobei $a,b,c$ usw. verschiedene Primzahlen seien. Dann gilt
\[
n(n)=p^n-\Sigma p^{\frac na}+\Sigma p^{\frac n{ab}}-\Sigma p^{\frac n{abc}}\text{ usw.}
\]
Hier bezeichnet $\Sigma p^{\frac n{abc\dotstwo}}$ die Gesamtheit aller zu $p^{\frac n{abc\dotstwo}}$ ähnlichen Ausdrücke, wenn man die Größen $a,b,c\dotstwo$ auf jede Weise untereinander vertauscht. So ist für $n=36$ dann $36(36)=p^{36}-p^{18}-p^{12}+p^6$.

\Needspace{15\baselineskip}
Eine weitere Bemerkung sei noch erlaubt. Hat $n$ die Form $a^\alpha$ und ist $a$ prim, so ist $n(n)=p^n-p^{\frac na}$. Da $(n)$ notwendig eine ganze Zahl ist, gilt daher für jedes $p$
\[
p^n\equiv p^{\frac na}\;(\mathrm{mod.}\,n)
\]
Ist also $p$ zu $a$ teilerfremd, so gilt
\[
p^{n-\frac na}\equiv1\;(\mathrm{mod.}\,n)
\]
und für $\alpha=1$
\[
p^{a-1}\equiv1\;(\mathrm{mod.}\,a)
\]
Es ist bemerkenswert, dass sich diese Sätze auf so verschiedene Weise gewinnen lassen.

\clearpage
\Article{348}
\textsc{Aufgabe.} \emph{Gegeben sei die Gleichung}
\[
x^m+Ax^{m-1}+Bx^{m-2}+Cx^{m-3}+\text{usw.}+M=0
\]
\emph{mit den Wurzeln $x=a$, $x=b$, $x=c$ usw. Man finde eine Gleichung mit den Wurzeln $x=a^\tau$, $x=b^\tau$, $x=c^\tau$ usw.}

\SourceLeaf{233}
\emph{Erste Lösung.} Man bestimme mit dem bekannten Satz die Summen der Wurzeln der gegebenen Gleichung, ihrer Quadrate, Kuben usw. bis zur Potenz mit dem Exponenten $m\tau$. Damit erhält man auch die Summen der Wurzeln der gesuchten Gleichung und ihrer Quadrate usw., nämlich $\Sigma a^\tau$, $\Sigma a^{2\tau}$ usw. Hieraus lassen sich mit demselben Satz die Koeffizienten bestimmen.

Für die praktische Rechnung ist diese Lösung zwar einfacher; doch eignet sich die folgende besser für unseren Zweck und auch dazu, zu zeigen, dass die Koeffizienten der gesuchten Gleichung ganze Zahlen sind, wenn die Koeffizienten der gegebenen Gleichung ganze Zahlen sind.

\Needspace{23\baselineskip}
\emph{Zweite Lösung.} Es sei $\theta$ eine primitive Wurzel der Gleichung $x^\tau=1$. Man bilde das Produkt aus
\[
\begin{aligned}
&x^m+Ax^{m-1}+Bx^{m-2}+\text{usw.}\\
&x^m+A\theta x^{m-1}+B\theta\theta x^{m-2}+\text{usw.}\\
&x^m+A\theta\theta x^{m-1}+B\theta^4x^{m-2}+\text{usw.}\\
&\text{usw.}\\
&x^m+A\theta^{\tau-1}x^{m-1}+B\theta^{2\tau-2}x^{m-2}+\text{usw.}
\end{aligned}
\]
Die Wurzeln dieses Produkts sind daher
\[
\begin{array}{llll}
a,&\theta a,&\theta\theta a&\text{usw.}\\
b,&\theta b,&\theta\theta b&\text{usw.}\\
c,&\theta c,&\theta\theta c&\text{usw.}
\end{array}
\]
d. h. das Produkt ist gleich
\[
(x^\tau-a^\tau)(x^\tau-b^\tau)(x^\tau-c^\tau)\ldots
\]
und hat somit die Form
\[
x^{\tau m}+A^{\prime}x^{\tau(m-1)}+B^{\prime}x^{\tau(m-2)}+\text{usw.}
\]
\Needspace{14\baselineskip}
Schreibt man nun für $x^\tau$ die Größe $x$, so ist
\[
x^m+A^{\prime}x^{m-1}+B^{\prime}x^{m-2}+\text{usw.}=(x-a^\tau)(x-b^\tau)(x-c^\tau)\ldots
\]
und damit
\[
x^m+A^{\prime}x^{m-1}+B^{\prime}x^{m-2}+\text{usw.}=0
\]
die gesuchte Gleichung. Dass hier $A^{\prime},B^{\prime}$ usw. nicht nur rationale, sondern auch ganze Zahlen sind, folgt leicht aus der Theorie der Gleichung $x^\tau=1$.

Da wir diese Operation im Folgenden oft verwenden werden, bezeichnen wir mit $(P,\rho^\tau)$
\SourceLeaf{234}
die Funktion, die, gleich null gesetzt, eine Gleichung ergibt, deren Wurzeln die Potenzen mit dem Exponenten $\tau$ der Wurzeln der Gleichung $P=0$ sind.

Ist $P\equiv Q$ nach irgendeinem Modul, so ist auch $(P,\rho^\tau)\equiv(Q,\rho^\tau)$ nach demselben Modul.

\Needspace{10\baselineskip}
\Article{349}
\textsc{Satz.} \emph{Der Koeffizient des Terms $x^n$ in $(P,\rho^\tau)$ ist nach dem Modul $\tau$ dem Koeffizienten des Terms $x^{\tau n}$ in $P^\tau$ kongruent, sofern $\tau$ eine Primzahl ist} (was für diesen Fall eine dritte Lösung der vorigen Aufgabe ergibt).

\emph{Beweis.} Aus dem sechsten Kapitel folgt, dass jeder Koeffizient des Produkts
\[
(x^m+Ax^{m-1}+\text{usw.})(x^m+A\theta x^{m-1}+\text{usw.})\ldots
\]
nach dem Ersetzen von $\theta^\tau$ durch die Einheit die folgende Form hat:
\[
E+(1+\theta+\theta\theta+\text{usw.}+\theta^{\tau-1})F
\]
Betrachtet man nun $\theta$ als primitive Wurzel der Gleichung $x^\tau=1$, so geht das ganze Produkt in $E$ über. Setzt man hingegen $\theta=1$, so geht das ganze Produkt in $P^\tau=E+\tau F$ über. Daher ist der Koeffizient des Terms $x^{n\tau}$ in $P^\tau$ nach dem Modul $\tau$ dem Koeffizienten des Terms $x^{n\tau}$ in $E$ kongruent, d. h. dem Koeffizienten des Terms $x^n$ in $(P,\rho^\tau)$.

\Needspace{10\baselineskip}
\Article{350}
\textsc{Satz.} \emph{Ist $\tau$ eine Primzahl, so ist}
\[
(P,\rho^\tau)\equiv P\;(\mathit{mod.}\,\tau)
\]

\begingroup\postdisplaypenalty=10000\relax \emph{Beweis.} Es sei der Koeffizient des Terms $x^n$ in $(P,\rho^\tau)$ $=N^{\prime}$, der Koeffizient desselben Terms in $P$ dagegen $=N$. Setzt man dann
\[
P=x^m+Ax^{m-1}+\text{usw.}+Nx^n+\text{usw.}
\]
so gilt
\[
P^\tau\equiv x^{m\tau}+A^\tau x^{(m-1)\tau}+\text{usw.}+N^\tau x^{n\tau}+\text{usw.}\;(\mathrm{mod.}\,\tau)
\]
und daher nach dem vorigen Artikel $N^{\prime}\equiv N^\tau\;(\mathrm{mod.}\,\tau)$. Wegen $N^\tau\equiv N$ ist somit $N^{\prime}\equiv N$. Q.\,E.\,D.\par\endgroup

Hieraus ist auch ersichtlich, dass $(P,\rho^\alpha)\equiv(P,\rho^{\alpha\tau})$ und $(P,\rho^\tau)\equiv(P,\rho^{\tau\tau})$, also allgemein
\[
(P,\rho^\alpha)\equiv(P,\rho^{\alpha\tau^k})\;(\mathrm{mod.}\,\tau)
\]

\SourceLeaf{235}
\Needspace{10\baselineskip}
\Article{351}
\textsc{Satz.} \emph{Es gibt einen Wert der Zahl $\nu$, der kleiner als $p^m$ ist, sodass die Funktion $x^\nu-1$ durch die gegebene Funktion $P$ vom Grad $m$, deren niedrigster Term die Unbestimmte $x$ nicht enthält, nach dem Modul $p$ teilbar ist.}

\emph{Beweis.} Man teile durch $P$ die Folge der Funktionen $1,x,xx\ldots$ bis $x^{p^m-1}$, sobald ihr Grad $m$ übersteigt. Da keine durch $P$ ohne Rest teilbar ist, lassen sich alle Reste auf die Form
\[
Ax^{m-1}+Bx^{m-2}+\dotstwo+N
\]
bringen, wobei alle Koeffizienten positiv und $<p$ sind. Da aber niemals alle $=0$ sein können, gibt es offenbar nur $p^m-1$ Funktionen, deren einer die einzelnen Reste gleich sein müssen. Da man bis zur Potenz von $x$ mit dem Exponenten $p^m-1$ insgesamt $p^m$ Reste erhält, müssen notwendig mindestens zwei übereinstimmen. Bei der Division von $x^a$ und $x^{a+\nu}$ durch $P$ möge also derselbe Rest entstehen, wobei $a+\nu<p^m$. Dann ist $x^{a+\nu}-x^a$ durch $P$ teilbar. Da nach Voraussetzung $x$ und damit auch $x^a$ eine zu $P$ teilerfremde Funktion ist, lässt sich daher auch $x^\nu-1$ durch $P$ teilen. Q.\,E.\,D.

\emph{Folgerung.} Ist $x^\nu-1$ durch $P$ teilbar, so ist auch $x^{k\nu}-1$ durch $P$ teilbar, wobei $k$ eine beliebige ganze Zahl bezeichnet.

\Needspace{10\baselineskip}
\Article{352}
\textsc{Satz.} \emph{Bei den Bezeichnungen des vorigen Artikels sei $P$ eine Primfunktion und $x^\nu$ die niedrigste Potenz, die nach Abzug der Einheit durch $P$ teilbar ist. Dann ist $\nu$ entweder $=p^m-1$ oder ein Teiler dieser Zahl, mit der einzigen Ausnahme $P=x$.}

\Needspace{26\baselineskip}
\emph{Beweis.} Da $P$ eine Primfunktion vom Grad $m$ ist, gibt es $p^m-1$ verschiedene Funktionen von kleinerem Grad als $m$, wenn man die Funktion $0$ aus ihrer Gesamtzahl ausschließt. Sie sind alle zu $P$ teilerfremd. Da nun $x^\nu$ der Annahme nach die niedrigste Potenz ist, die bei der Division durch $P$ die Einheit als Rest lässt, entstehen offenbar bei der Division aller niedrigeren Potenzen von $1,x,\dotstwo$ bis $x^{\nu-1}$ durch $P$ genau $\nu$ verschiedene Reste, die allgemein mit $A$ bezeichnet seien. Erschöpfen sie alle möglichen Reste, so ist der Satz bewiesen. Sind aber noch einige nicht darunter, so sei $B$ irgendeiner davon. Offenbar ergibt die Funktion $Bx^\nu$ bei der Division durch $P$ den Rest $B$, und allgemein ist $Bx^{\nu+k}\equiv Bx^k(\mathrm{mod.}\,P)$. Alle Funktionen von $B$ bis $Bx^{\nu-1}$ liefern aber
\SourceLeaf{236}
Reste, die untereinander und von den Resten $A$ verschieden sind. Wäre nämlich $Bx^\lambda\equiv Bx^{\lambda+\delta}(\mathrm{mod.}\,P)$, so wäre auch $1\equiv x^\delta(\mathrm{mod.}\,P)$ und $\delta<\nu$, entgegen der Voraussetzung. Wäre dagegen $Bx^\lambda\equiv x^\mu(\mathrm{mod.}\,P)$, so wäre $B\equiv x^{\mu+\nu-\lambda}(\mathrm{mod.}\,P)$ und damit $B$ einer der Reste $A$, ebenfalls entgegen der Voraussetzung. Man hat somit offenbar noch $\nu$ neue Reste. Auf dieselbe Weise kann man weiter fortfahren (ganz wie oben, \textsection.\ .). Dabei zeigt sich, dass die Anzahl $p^m-1$ aller möglichen Reste entweder $=\nu$ oder $=2\nu$ oder $=3\nu$ oder allgemein ein Vielfaches der Zahl $\nu$ ist. Q. E. D.

\Needspace{10\baselineskip}
\Article{353}
Aus dem vorigen Satz und der Folgerung zu \textsection.\ 351 ergibt sich, dass jede Primfunktion vom Grad $n$ die Funktion $x^{p^n-1}-1$ nach dem Modul $p$ teilt. Daher teilen alle Funktionen ersten Grades mit der einzigen Ausnahme derjenigen, die $\equiv x$ ist, die Funktion $x^{p-1}-1$. Dies ist der \textsc{Fermatsche Satz}. Alle Primfunktionen zweiten Grades, d. h. von der Form $xx+Ax+B$, teilen die Funktion $x^{pp-1}-1$ usw. Die Zahl $n$ habe nun sämtliche Teiler $n,\delta,\delta^{\prime},\delta^{\prime\prime}$ usw.\ .\ $1$. Offenbar ist $p^n-1$ auch durch $p^\delta-1$, $p^{\delta^{\prime}}-1$, $p^{\delta^{\prime\prime}}-1$ usw. $p-1$ teilbar. Deshalb ist die Funktion $x^{p^n-1}-1$ durch \emph{alle Primfunktionen der Grade $n,\delta,\delta^{\prime},\delta^{\prime\prime}$ usw. bis zu den Primfunktionen ersten Grades (unter Ausschluss der Funktion $x$)} teilbar und daher auch, da alle diese Funktionen an sich prim und somit untereinander teilerfremd sind, durch \emph{das Produkt aus allen}. Eben dieses Produkt hat aber den Grad $p^n-1$ (\textsection.\ 347), da die eine Funktion $x$ fehlt. Somit ist klar, dass \emph{dieses Produkt selbst $x^{p^n-1}-1\;(\mathrm{mod.}\,p)$ kongruent sein muss.}

\Needspace{20\baselineskip}
\Article{354}
\textsc{Satz.} \emph{Ist die Funktion $x^\nu-1$ durch die Funktion $P$ teilbar, so gilt}
\[
(P,\rho^{k\nu+t})\equiv(P,\rho^t)
\]
\emph{wobei $k,t$ beliebige ganze Zahlen bezeichnen.}

\emph{Beweis.} Es sei
\[
P=x^m+Ax^{m-1}+Bx^{m-2}+\text{usw.}
\]
Bekanntlich ergibt die Entwicklung von
\[
\frac{mx^{m-1}+(m-1)Ax^{m-2}+\text{usw.}}{x^m+Ax^{m-1}+\text{usw.}}
\]
in eine unendliche Reihe der Form
\[
m\frac1x+\alpha\frac1{xx}+\beta\frac1{x^3}+\gamma\frac1{x^4}+\text{usw.}
\]
\SourceLeaf{237}
für $\alpha$ die Summe der Wurzeln der Gleichung $P=0$, für $\beta$ die Summe ihrer Quadrate usw. Hieraus folgt ohne Mühe, dass die Summen der Potenzen mit den Exponenten $\nu+1$, $\nu+2$ usw. der Summe der Wurzeln, ihrer Quadrate usw. kongruent sind. Sofern der Modul nicht gleich dem Grad der Funktion $P$ oder kleiner ist, folgt hieraus
\[
(P,\rho^{\nu+1})\equiv P,\quad(P,\rho^{\nu+2})\equiv(P,\rho^2),\quad(P,\rho^{\nu+3})\equiv(P,\rho^3)\text{ usw.}
\]
Jenen Fall werden wir weiter unten betrachten.

\Needspace{20\baselineskip}
\Article{355}
\textsc{Satz.} \emph{Sind in der Folge}
\[
(P,\rho^{0}),\quad(P,\rho)\quad(P,\rho^2),\quad(P,\rho^3)\text{ usw.}
\]
\emph{die auf das Glied an der Stelle $\nu$ folgenden Glieder den ersten der Reihe nach kongruent, so ist $x^\nu-1$ durch $P$ teilbar, sofern $P$ keinen Faktor mehrfach enthält.}

\emph{Beweis.} Setzt man $\frac{\mathrm{d}P}{\mathrm{d}x}=Q$, so ist $Q$ eine zu $P$ teilerfremde Funktion. Es sei
\[
\frac QP\equiv\frac Ax+\frac B{xx}+\frac C{x^3}+\text{usw.}
\]
Dann folgt nach Voraussetzung auf das Glied $\frac N{x^\nu}$
\[
\frac A{x^{\nu+1}}+\frac B{x^{\nu+2}}+\frac C{x^{\nu+3}}+\text{usw.}
\]
Daher ist
\[
\frac QP\equiv\frac{Ax^{\nu-1}+Bx^{\nu-2}+\text{usw.}}{x^\nu-1}
\]
woraus sich ergibt, dass die Funktion $x^\nu-1$ durch $P$ teilbar ist. Q. E. D.

\Needspace{16\baselineskip}
\Article{356}
\textsc{Satz.} \emph{Es sei $P$ eine Primfunktion von $x$ vom Grad $m$ und $X$ eine Funktion von $x,x^p,x^{pp},x^{p^3}\dotstwo x^{p^{m-1}}$, in der alle diese Größen auf gleiche Weise vorkommen, d. h. die unverändert bleibt, wie auch immer diese Größen untereinander vertauscht werden. Dann ergibt die Funktion $X$ bei der Division durch $P$ einen Rest, der eine Zahl ist.}

\emph{Beweis.} Es sei der Rest
\[
Ax^{m-1}+Bx^{m-2}+\dotstwo+N\equiv\xi
\]
Alle Koeffizienten $A,B,C\ldots$ bis ausschließlich $N$ sind $\equiv0$. Dies wird folgendermaßen bewiesen. Da $X-\xi$ durch $P$ teilbar ist, lässt sich auch $X^p-\xi^p$ durch $P$ teilen.
\SourceLeaf{238}
Man erkennt aber leicht, dass $X^p$ aus $X$ entsteht, wenn man $x$ durch $x^p$, $x^p$ durch $x^{pp}$ usw.\ .\ und $x^{p^{m-1}}$ durch $x^{p^m}$ oder, was dasselbe ist, durch $x$ ersetzt. Somit ist offenbar $X^p\equiv X\;(\mathrm{mod.}\,P)$. Da nun $X^p\equiv\xi^p$ und $X\equiv\xi(\mathrm{mod.}\,P)$, ist auch $\xi^p\equiv\xi(\mathrm{mod.}\,P$, oder
\[
\xi^p-\xi\equiv0(\mathrm{mod.}\,P)
\]
Doch ist $\xi^p-\xi$ nach dem Modul $p$ dem Produkt aus $\xi,\xi+1,\xi+2,\dotstwo$ bis $\xi+p-1$ kongruent. Diese Faktoren sind alle zu $P$ teilerfremd, sofern $\xi$ nicht einfach eine Zahl ist. Daher kann auch $\xi^p-\xi$ auf keine andere Weise durch $P$ teilbar sein. Q. E. D.

Solche Funktionen sind die Summe aller Größen, die Summe ihrer Quadrate, Kuben usw. und die Summen der Produkte aus je zwei, drei usw. Größen. Welche Zahl dies aber ist, werden wir im folgenden Artikel bestimmen:

\Needspace{16\baselineskip}
\Article{357}
\textsc{Satz.} \emph{Die Primfunktion des vorigen Artikels sei}
\[
P\equiv x^m-Ax^{m-1}+Bx^{m-2}-Cx^{m-3}+\text{usw.}
\]
\emph{Dann ist der Rest bei der Division der Summe der Größen $x,x^p$ usw. $x^{p^{m-1}}$ durch $P$ $\equiv A$, bei der Summe der Produkte aus je zwei $\equiv B$, bei der Summe der Produkte aus je drei $\equiv C$ usw.}

\emph{Beweis.} Jene Funktionen seien $X,Y,Z$ usw. und ihre Reste der Reihe nach die Zahlen $A^{\prime},B^{\prime},C^{\prime}$ usw. Man sieht leicht, dass $x,x^p,x^{pp}$ usw. Wurzeln der Gleichung
\[
z^m-Xz^{m-1}+Yz^{m-2}-Zz^{m-3}+\text{usw.}=0
\]
sind. Setzt man daher $z=x$, so ist
\[
x^m-Xx^{m-1}+Yx^{m-2}-Zx^{m-3}+\text{usw.}=0
\]
Die Funktionen $X-A^{\prime}$, $Y-B^{\prime}$, $Z-C^{\prime}$ usw. sind aber durch $P$ teilbar und daher auch die Funktion
\[
x^m-A^{\prime}x^{m-1}+B^{\prime}x^{m-2}-C^{\prime}x^{m-3}+\text{usw.}
\]
Dies ist nur möglich, wenn $A^{\prime}\equiv A$, $B^{\prime}\equiv B$, $C^{\prime}\equiv C$ usw. Q. E. D.

Ferner ist bekannt, dass jede andere Funktion $X$ von $x,x^p$ usw. [in der alle diese Größen auf gleiche Weise vorkommen,] stets aus diesen abgeleitet werden kann. So ist
\SourceLeaf{239}
\[
x^2+x^{2p}+x^{3pp}+\text{usw.}\equiv AA-2B(\mathrm{mod.}\,P)\text{ usw. usw.}
\]
Beispiel. Es sei $p=5$ und $P\equiv x^2+2x+3$. Dann ergibt die Funktion $x+x^5$ bei der Division durch $P$ den Rest $\equiv-2$, und es ist $x^6\equiv3$ usw. usw.

\clearpage
\Article{358.\ 359}
\textsc{Satz.} \emph{Es sei $P$ eine Primfunktion und $x^\nu$ die niedrigste Potenz von $x$, die bei der Division durch $P$ den Rest $1$ ergibt. Ferner sei $P\equiv(P,\rho^n)$. Dann ist $n$ einer Potenz der Zahl $p$ nach dem Modul $\nu$ kongruent.}

\emph{Beweis.} Wir haben oben gezeigt, dass, wenn $P$
\[
=x^m+Ax^{m-1}+Bx^{m-2}+\text{usw.}
\]
ist, der Ausdruck
\[
\begin{aligned}
z^m+Az^{m-1}+Bz^{m-2}+\text{usw.}\qquad\qquad\qquad\qquad&\\
{}-(z-x)(z-x^p)\dotstwo(z-x^{p^{m-1}})&
\end{aligned}
\]
durch $P$ teilbar ist. Auf dieselbe Weise würde folgen, dass
\[
\begin{aligned}
z^m+Az^{m-1}+Bz^{m-3}+\text{usw.}\qquad\qquad\qquad\qquad&\\
{}-(z-x^n)(z-x^{np})\dotstwo(z-x^{np^{m-1}})&
\end{aligned}
\]
durch $P$ teilbar ist. Da diese Faktoren aber untereinander teilerfremd sind, müssen die einzelnen Faktoren notwendig den entsprechenden einzelnen Faktoren nach $P,p$ kongruent sein. Daher muss $z-x^n$ $\equiv z-x^{p^\kappa}$ sein, d. h. $p^\kappa\equiv n(\mathrm{mod.}\,\nu)$. Q. E. D.\begingroup\interfootnotelinepenalty=10000\relax\GaussNewcommand{\thefootnote}{*)}\footnote{Ist $(P,\rho^a)\equiv(P,\rho^b)(\mathrm{mod.}\,p)$, so ist $a\equiv p^\kappa b(\mathrm{mod.}\,\nu)$.

\emph{Beweis.} Es sei $z^m+Az^{m-1}+Bz^{m-2}+\dotstwo=\Pi$. Dann ist $(\Pi,\rho^a)\equiv(\Pi,\rho^b)(\mathrm{mod.}\,P)$; es gilt aber
\[
\begin{aligned}
(\Pi,\rho^a)&\equiv(z-x^a)(z-x^{ap})(z-x^{app})\dotstwo(z-x^{ap^{m-1}}),\\
(\Pi,\rho^b)&\equiv(z-x^b)(z-x^{bp})(z-x^{bpp})\dotstwo(z-x^{bpm-1})
\end{aligned}
\]
woraus die Behauptung folgt.

Das Produkt aus $\Pi,(\Pi,\rho^2),(\Pi,\rho^3)$ usw. $(\Pi,\rho^\nu)$ ist $\equiv(z^\nu-1)^m(\mathrm{mod.}\,P)$, denn es ist
\[
\begin{aligned}
(z-x)(z-x^2)(z-x^3)\ldots(z-x^\nu)&\\
{}\equiv(z-x^p)(z-x^{2p})(z-x^{3p})\dotstwo(z-x^{\nu p})&\equiv\text{usw.}\equiv z^\nu-1
\end{aligned}
\]
In der Folge $P,(P,\rho^2),(P,\rho^3)$ usw. $\dotsfour(P,\rho^\nu)$ kommen alle Primteiler der Funktion $x^\nu-1$ vor, und zwar jeder $m$ Mal. Daraus folgt, dass das Produkt aus allen $\equiv(x^\nu-1)^m$ ist.}\endgroup

\par\medskip\Needspace{5\baselineskip}
\begin{center}\emph{Die Primteiler der Funktion $x^\nu-1$ nach einem Primzahlmodul bestimmen.}\end{center}
\Article{360}
Ist $\nu$ durch den Modul $p$ oder eine seiner Potenzen teilbar, so sei $\nu=p^k\lambda$. Dann ist
\[
x^\nu-1\equiv(x^\lambda-1)^{p^k}(\mathrm{mod.}\,p)
\]
Hieraus ergibt sich, dass nur der Fall betrachtet werden muss, in dem $\nu$ nicht durch $p$ teilbar ist.

\SourceLeaf{240}
Ist $p^m\equiv1(\mathrm{mod.}\,\nu)$, und zwar $m$ so klein wie möglich, so ist offenbar $x^{p^m-1}-1$ durch $x^\nu-1$ teilbar. Daher kann $x^\nu-1$ nur solche Teiler haben wie $x^{p^m-1}-1$. Dieser Ausdruck hat aber Primteiler vom Grad $m$ und andere, deren Grad ein Teiler der Zahl $m$ ist. Solche Teiler hat daher auch $x^\nu-1$. Wie viele von jeder Art vorhanden sind, zeigen wir an einem Beispiel, aus dem sich das allgemeine Gesetz leicht ableiten lässt.

Es sei $\nu=63$ und $p=13$. Dann ist $m=6$. Daher hat $x^{63}-1$ nach dem Modul $13$ Primfaktoren der Grade sechs, drei, zwei und eins. Offenbar ist das Produkt aus den Faktoren ersten Grades der gemeinsame Teiler höchsten Grades der Funktionen $x^{63}-1$ und $x^{12}-1$, d. h. $x^3-1$. Es gibt also drei Primfaktoren ersten Grades. Das Produkt aus allen Primfaktoren zweiten und ersten Grades ist der gemeinsame Teiler der Funktionen $x^{63}-1$ und $x^{168}-1$, d. h. $x^{21}-1$. Daher gibt es $\frac{21-3}2$ oder $9$ Faktoren zweiten Grades. Das Produkt aus den Primfaktoren dritten und ersten Grades ist der gemeinsame Teiler der Funktionen $x^{63}-1$ und $x^{2196}-1$, d. h. $x^9-1$. Daher gibt es $\frac{9-3}3$, d. h. $2$ Teiler dritten Grades. Die übrigen haben schließlich den Grad sechs; ihre Anzahl ist daher $=\frac{63-6-18-3}6$, d. h. $6$.

\Needspace{12\baselineskip}
Durch genaue Betrachtung dieses Sachverhalts lässt sich leicht die folgende allgemeine Regel herleiten:

\emph{Es sei $\delta$ ein Teiler von $m$, und es seien alle Teiler der Zahl $\delta$, die kleiner als $\delta$ sind, $\delta^{\prime},\delta^{\prime\prime},\delta^{\prime\prime\prime}$ usw. Die größten gemeinsamen Teiler von $\nu$ mit $p^\delta-1$, $p^{\delta^{\prime}}-1$, $p^{\delta^{\prime\prime}}-1$ usw. seien der Reihe nach $\mu,\mu^{\prime},\mu^{\prime\prime}$ usw. Es sei $\frac\mu{\mu^{\prime}};\frac\mu{\mu^{\prime\prime}},\frac\mu{\mu^{\prime\prime\prime}}$ usw. $=\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}$ usw. Dann hat $x^\nu-1$ $\frac1\delta$ Mal so viele Primteiler vom Grad $\delta$, wie es unterhalb von $\mu$ Zahlen gibt, die durch keine der Zahlen $\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}$ usw. teilbar sind.}

\Needspace{10\baselineskip}
\Article{361}
\textsc{Satz.} \emph{Ist eine Funktion $X$ der Unbestimmten $x$ durch eine andere Funktion $\xi$ teilbar und geht $X$, wenn man $x$ durch $x^k$ ersetzt, in $X^{\prime}$ über, so ist $X^{\prime}$ durch $(\xi,\rho^{\frac1k})$ teilbar.}

\emph{Beweis.} Es sei $X\equiv\xi\upsilon$, und $\xi,\upsilon$ mögen in $\xi^{\prime},\upsilon^{\prime}$ übergehen, wenn man $x$ durch $x^k$ ersetzt. Offenbar ist dann $X^{\prime}\equiv\xi^{\prime}\upsilon^{\prime}$. Doch ist $\xi^{\prime}$ durch $(\xi,\rho^{\frac1k})$ teilbar. Also gilt dies auch für $X^{\prime}$. Q. E. D.

\clearpage
\Article{362}
Mit diesen Grundlagen können wir die Primteiler der Funktion $x^\nu-1$ leicht bestimmen. Wir nehmen an, dass alle Teiler, die auch irgendeine Funktion
\SourceLeaf{241}
$x^\nu-1$ teilen, wobei $\nu^{\prime}<\nu$, bereits gefunden sind, und wollen die übrigen untersuchen. Diese lassen sich alle im Ausdruck $(P,\rho^k)$ erfassen, wenn $P$ einer von ihnen ist und für $k$ alle Zahlen eingesetzt werden, die kleiner als $\nu$ und dazu teilerfremd sind.

Im Kapitel \textsc{vi} haben wir gezeigt, wie sich die primitiven Wurzeln der Gleichung $x^\nu=1$ so in Klassen aufteilen lassen, dass dieselbe Klasseneinteilung entsteht, wenn man alle durch Potenzen einer von ihnen ausdrückt, gleichgültig, welche primitive Wurzel man als Basis nimmt. Solche Zusammenstellungen von Wurzeln haben wir \emph{Perioden} genannt. Offenbar lassen sich die Funktionen $x,x^\alpha,x^\beta,x^\gamma$ usw., wobei $\alpha,\beta,\gamma$ usw. alle zu $\nu$ teilerfremden Zahlen bezeichnen, auf dieselbe Weise in Perioden zerlegen und jede größere Periode wiederum in kleinere, bis man schließlich zu Perioden der Form $x^k,x^{kp},x^{kpp}\dotstwo x^{kp^{m-1}}$ gelangt. Ist dies geschehen, so ist Folgendes klar:

$1$. Da jede Periode aus kleinsten Perioden der Form $x^k+x^{kp}+\text{usw.}$ zusammengesetzt ist, ergibt ihre Division durch irgendeine Primfunktion vom Grad $m$ einen Rest, der eine Zahl ist.

$2$. Alle Terme einer Periode lassen sich stets auf die Form $x^{\kappa\pdot a^\alpha b^\beta c^\gamma}\dotstwo$ bringen, wobei $\kappa.\ a,b,c\dotstwo$ feste Zahlen sind, während für $\alpha,\beta,\gamma\dotstwo$ alle Werte eingesetzt werden können. Daher geht die Periode in sich selbst über, wenn man $x$ durch $x^k$ ersetzt und $k$ die Form $a^\alpha b^\beta c^\gamma\dotstwo(\mathrm{mod.}\,\nu)$ hat. Hieraus erkennt man leicht, dass alle Funktionen $P,(P\;\rho^k)$ usw., wobei $k$ eine solche Zahl bezeichnet, bei der Division der Periode durch sie denselben Rest ergeben.

$3$. Nach Abzug eines solchen Restes lässt sich die Periode somit durch das Produkt aus allen Funktionen $(P,\rho^k)$ teilen.

\Article{363}
Die Hauptaufgabe besteht darin, diese Reste zu bestimmen. Zuerst suche man den Rest, den die größte Periode bei der Division durch das Produkt aller zugehörigen Primfunktionen ergibt. Ist dieses Produkt
\[
\equiv x^\lambda-Ax^{\lambda-1}+\text{usw.}
\]
so ist dieser Rest $\equiv A$. Die Form dieses Produkts lässt sich leicht finden, und aus Kapitel \textsc{vi} folgt, dass $A=0$ ist, wenn $\nu$ durch ein Quadrat teilbar ist; andernfalls ist $A$ entweder $=+1$ oder $=-1$, je nachdem, ob die Anzahl der Primfaktoren von $\nu$ gerade oder ungerade ist.

Nun zerlege man diese größte Periode in kleinere Perioden und stelle die Glieder einer beliebigen Periode durch $x^{kp^\pi u}$ dar, sodass $k$ innerhalb jeder Periode eine
\SourceLeaf{242}
feste Zahl ist, zwischen den Perioden aber wechselt, während $\pi$ und $u$ innerhalb jeder Periode veränderlich sind und die Werte, die sie in einer Periode annehmen, auch in den übrigen annehmen können. Man nehme vorläufig eine beliebige Primfunktion $P$ als Basis an, und die Perioden $\Sigma x^{p^\pi u}$, $\Sigma x^{k^{\prime}p^\pi u}$ usw. mögen bei der Division durch sie jeweils die Reste $A,A^{\prime}$ usw. ergeben. Dann ist $\Sigma x^{p^\pi u}-A$ durch das Produkt aller Funktionen $(P,\rho^u)$ teilbar; $\Sigma x^{k^{\prime}p^\pi u}-A^{\prime}$ durch das Produkt aller Funktionen $(P,\rho^{k^{\prime}u})$; usw., usw. Man sieht leicht, dass die Größen $A,A^{\prime}$ usw. Wurzeln einer bekannten Kongruenz sind. Sind nämlich die Perioden der Wurzeln der Gleichung $x^\nu=1$, die den vorigen Perioden entsprechen, Wurzeln der Gleichung $Q=0$, so sind $A,A^{\prime}$ usw. Wurzeln der Kongruenz $Q\equiv0$. Denn es gilt
\[
\begin{aligned}
A+A^{\prime}+\text{usw.}&\equiv\text{der Summe der Perioden},\\
AA+A^{\prime}A^{\prime}+\text{usw.}&\equiv\text{der Summe der Quadrate der Perioden}
\end{aligned}
\]
usw., usw. Die Rechnung ist derjenigen völlig ähnlich, die wir in Kapitel \textsc{vi} dargestellt haben, wenn man für $\rho$ nun $x$ setzt, da man auch hier für $x^\nu$ die Einheit setzen kann, wie dort für $\rho^\nu$.

Hat man die Wurzeln $A,A^{\prime}$ usw. gefunden, so wähle man eine als Rest der Periode $\Sigma x^{p^\pi u}$ und ordne danach die Reste der übrigen wie in Kapitel \textsc{vi}. Auch hier bleibt diese Wahl frei, da die Funktion $P$ bisher völlig unbestimmt ist. Die folgende Rechnung ist derjenigen ganz analog, die wir in Kapitel \textsc{vi} behandelt haben; jede Einzelheit darzustellen, würde uns zu weit führen. Ist man schließlich zu $\Sigma x^{p^\pi}$ gelangt, so ist die Hauptaufgabe erledigt. Denn setzt man
\[
P\equiv x^m+ax^{m-1}+bx^{m-2}+\text{usw.}
\]
so ist $-a\equiv\Sigma x^{p^\pi}$. Ebenso erhält man den zweiten Koeffizienten der übrigen Funktionen $(P,\rho^k)$, woraus sich die restlichen Koeffizienten von $P$ bestimmen lassen. Es kann häufig vorkommen, dass man zu identischen Kongruenzen gelangt, aus denen sich anscheinend nichts ableiten lässt. Wie man dieser Schwierigkeit begegnen kann, wird weiter unten gezeigt.

\Article{364}
Ein Beispiel wird dies alles viel deutlicher machen. Die Funktion $x^{15}-1$ soll modulo $17$ in Faktoren zerlegt werden. Es ist $m=4$, und da das Produkt aller elementaren Funktionen
\[
\equiv\frac{x^{15}-1\pdot x-1}{x^3-1\pdot x^5-1}=x^8-x^7+x^5-x^4+x^3-x+1
\]

\SourceLeaf{243}
ist, gibt es somit nur zwei Primfaktoren vierten Grades, $P$ und $P^{\prime}$. Nun verteile man $x,xx,x^4,x^7,x^8,x^{11},x^{13},x^{14}$ auf diese beiden Perioden:
\[
\begin{aligned}
\Sigma x^{17^\alpha}&\equiv x+xx+x^4+x^8,\\
\Sigma x^{7\pdot17^\alpha}&\equiv x^7+x^{11}+x^{13}+x^{14}
\end{aligned}
\]
Modulo einer der Funktionen $P,P^{\prime}$ sei
\[
\Sigma x^{17^\alpha}\equiv A,\quad\Sigma x^{7\pdot17^\alpha}\equiv A^{\prime}
\]
Dann gilt
\[
\begin{aligned}
A+A^{\prime}&\equiv1\\
AA&\equiv\Sigma x^{2\pdot17^\alpha}+\Sigma x^{3\pdot17^\alpha}+\Sigma x^{5\pdot17^\alpha}+\Sigma x^{9\pdot17^\alpha}\\
A^{\prime}A^{\prime}&\equiv\Sigma x^{14\pdot17^\alpha}+\Sigma x^{6\pdot17^\alpha}+\Sigma x^{5\pdot17^\alpha}+\Sigma x^{3\pdot17^\alpha}
\end{aligned}
\]
also
\[
\begin{aligned}
AA+A^{\prime}A^{\prime}&\equiv\Sigma x^{17^\alpha}+\Sigma x^{7\pdot17^\alpha}+4\Sigma x^{3\pdot17^\alpha}+2\Sigma x^{5\pdot17^\alpha}\\
&\equiv1-4-4\equiv-7
\end{aligned}
\]
Somit sind $A$ und $A^{\prime}$ die Wurzeln der Kongruenz
\[
xx-x+4\equiv0\;(\mathrm{mod.}\,17)
\]
und diese sind $6,12$. Daher teilt $P$ den Ausdruck
\[
x^8+x^4+xx+x-6
\]
und ist
\[
\equiv x^4-6x^3-2xx-12x+1
\]
Weiter ist $P^{\prime}$ dann $\equiv(P,\rho^7)$ und somit
\[
\equiv x^4-12x^3-2xx-6x+1
\]

\Article{365}
Uns genügt es hier, die Möglichkeit dieser Lösungen gezeigt zu haben. Viele Kunstgriffe, die diese Operationen erleichtern können, übergehen wir der Kürze wegen. Einige sehr wichtige Folgerungen können wir aber nicht auslassen.

Durch das Vorige ist bewiesen, dass alle Hilfsgleichungen zur Lösung der Gleichung $x^\nu=1$, wenn man sie in Kongruenzen umwandelt, mögliche Wurzeln haben, wenn die Periode
\SourceLeaf{244}
\[
x+x^p+x^{pp}+\dotstwo+x^{p^{m-1}}
\]
noch nicht zerlegt ist. Bleiben wir bei dem Fall, dass $\nu$ eine Primzahl ist; dann ist $m$ ein Teiler von $\nu-1$. Hier haben also die Hilfskongruenzen wirkliche Wurzeln, wenn die Anzahl der durch sie gefundenen Perioden ein Teiler von $\frac{\nu-1}m$ ist. Ist daher $\frac{\nu-1}m$ gerade, ist also $m$ ein Teiler von $\frac{\nu-1}2$, oder gilt gleichbedeutend $p^{\frac{\nu-1}2}\equiv1\;(\mathrm{mod.}\,\nu)$, oder ist gleichbedeutend $p$ ein quadratischer Rest der Primzahl $\nu$, so hat die quadratische Gleichung, durch die die Wurzeln in zwei Perioden geteilt werden, wirkliche Wurzeln modulo $p$. In Kapitel \textsc{vi} haben wir aber gezeigt, dass diese Gleichung, wenn man $\nu=4n\pm1$ setzt, stets $xx+x\mp n=0$ ist. Somit erhalten wir den bemerkenswerten

\textsc{Satz.} \emph{Ist die Primzahl $p$ ein quadratischer Rest der Primzahl $4n\pm1$, so hat die Kongruenz}
\[
xx+x\mp n\equiv0(\mathrm{mod.}\,p)
\]
\emph{wirkliche Wurzeln und folglich auch die Kongruenz}
\[
4xx+4x\mp4n\equiv0\quad\text{oder}\quad(2x+1)^2\mp\nu\equiv0
\]
\emph{das heißt, $\pm\nu$ ist ein quadratischer Rest von $p$.}

\Article{366}
Dies ist also der dritte vollständige Beweis des Fundamentalsatzes aus Kapitel \textsc{iv}. Er verdient umso mehr Aufmerksamkeit, als die Prinzipien, aus denen er gewonnen ist, von denen, die wir für die früheren Beweise verwendet haben, völlig verschieden sind.\ .Aus derselben Quelle wollen wir nun auf dem entgegengesetzten Weg einen vierten ableiten. Es sei nämlich $\nu$ eine Primzahl der Form $4n\pm1$, $p$ eine beliebige andere Primzahl, und $\pm\nu$ sei ein quadratischer Rest der Primzahl $p$; wir werden beweisen, dass $p$ ein quadratischer Rest von $\nu$ ist.

\Needspace{34\baselineskip}Es sei $p^m$ die kleinste Potenz von $p$, die $\equiv1(\mathrm{mod.}\,\nu)$ ist. Die elementaren Teiler der Funktion $\frac{x^\nu-1}{x-1}$ modulo $p$ haben den Grad $m$, sodass ihre Gesamtzahl $=\frac{\nu-1}m$ ist. Da nun $\pm\nu Rp$ gilt, ist die Kongruenz
\[
xx+x\mp n\equiv0(\mathrm{mod.}\,p)
\]
lösbar; ihre Wurzeln seien $A,A^{\prime}$. Man verteile die Funktionen $x,xx,\dotstwo x^{\nu-1}$ auf zwei Klassen, die mit $\xi,\xi^{\prime}$ bezeichnet werden. Dann ist
\SourceLeaf{245}
\[
\begin{aligned}
\xi+\xi^{\prime}&\equiv A+A^{\prime}+(1+x+xx+\dotstwo+x^{\nu-1})\\
\xi\xi^{\prime}&\equiv AA^{\prime}+\lambda(1+x+xx+\dotstwo+x^{\nu-1})
\end{aligned}
\]
also ist
\[
(z-\xi)(z-\xi^{\prime})-(z-A)(z-A^{\prime})
\]
durch jeden elementaren Teiler der Funktion $\frac{x^\nu-1}{x-1}$ teilbar. Daher teilt jeder dieser elementaren Teiler entweder $\xi-A$ und $\xi^{\prime}-A^{\prime}$ oder $\xi-A^{\prime}$ und $\xi^{\prime}-A$. Hieraus folgt (da $A$ nicht $\equiv A^{\prime}$ ist): Setzt man für $x$ nun $x^p$, so ändern sich $\xi$ und $\xi^{\prime}$ nicht. Ginge nämlich $\xi$ in $\xi^{\prime}$ über und umgekehrt, so wären $\xi-A$ und $\xi-A^{\prime}$ durch dieselbe Primfunktion teilbar. Q.\ E.\ A. Schließlich folgt daraus, dass $\frac{\nu-1}2$ durch $m$ teilbar ist oder gleichbedeutend $p^{\frac{\nu-1}2}-1$ durch $\nu$. Also ist $p$ ein quadratischer Rest von $\nu$. Q.\ E.\ D.

Alle Fälle des Fundamentalsatzes lassen sich leicht aus den beiden Sätzen ableiten.

\Article{367}
Obwohl wir uns hier auf den Fall beschränkt haben, dass $\nu$ eine Primzahl ist, lassen sich auch für zusammengesetztes $\nu$ ohne große Mühe analoge Sätze bestimmen; der Kürze wegen können wir dies jetzt nicht ausführlicher darstellen.

Es ist offensichtlich, dass sich ähnliche Beobachtungen auch über eine größere Anzahl von Perioden anstellen lassen. Ist also $\frac{\nu-1}m$ durch $3$ teilbar, ist also $p$ ein kubischer Rest der Primzahl $\nu$, so ist die Gleichung, durch die die Wurzeln der Gleichung $x^\nu=1$ auf drei Perioden verteilt werden und deren Bestimmung a priori wir in Kapitel \textsc{vi} gelehrt haben, modulo $p$ lösbar und umgekehrt. So lässt sich zum Beispiel die Kongruenz $x^3+xx-2x-1\equiv0$ modulo jeder Primzahl der Form $7n\pm1$ lösen, nicht aber, wenn sie eine andere Form hat.

Es würde uns nicht schwerfallen, dieses Kapitel mit vielen anderen Beobachtungen zu bereichern, wenn die Grenzen, innerhalb deren wir bleiben müssen, es nicht verhinderten. Denjenigen, die weitergehen möchten, können diese Prinzipien wenigstens den Weg weisen.

\Article{368}
Wir sagen, eine Kongruenz $S\equiv0$ habe \emph{gleiche} Wurzeln oder allgemeiner gleiche Teiler, wenn sie durch eine Potenz irgendeiner Funktion teilbar ist.

\begingroup\postdisplaypenalty=10000\SourceLeaf{246}
Ob eine gegebene Kongruenz gleiche Teiler hat, entscheidet man ebenso wie in der Theorie der Gleichungen. Setzen wir
\[
X\equiv\xi^mP
\]
so ist offensichtlich
\[
\frac{\mathrm{d}X}{\mathrm{d}x}\equiv\xi^{m-1}\left(mP\frac{\mathrm{d}\xi}{\mathrm{d}x}+\xi\frac{\mathrm{d}P}{\mathrm{d}x}\right)
\]
also ist $\frac{\mathrm{d}X}{\mathrm{d}x}$ durch $\xi^{m-1}$ teilbar. Allgemeiner sei
\[
X\equiv A^aB^bC^c\text{ usw.}
\]
wobei $A,B,C$ usw. verschiedene Primfunktionen bezeichnen. Dann ist
\[
\frac{\mathrm{d}X}{\mathrm{d}x}\equiv X\left(\frac{a\,\mathrm{d}A}{A\,\mathrm{d}x}+\frac{b\,\mathrm{d}B}{B\,\mathrm{d}x}+\frac{c\,\mathrm{d}C}{C\,\mathrm{d}x}+\text{usw.}\right)
\]
Daraus folgt, dass, sofern nicht eine der Zahlen $a,b,c$ usw. durch den Modul teilbar ist, $\frac{\mathrm{d}X}{\mathrm{d}x}$ durch $A^{a-1}B^{b-1}C^{c-1}$ usw., nicht aber durch $A^a,B^b,C^c$ usw. teilbar ist. Hieraus folgt der\par\endgroup

\textsc{Satz.} \emph{Ist der gemeinsame Teiler höchsten Grades der Funktionen $X$ und $\frac{\mathrm{d}X}{\mathrm{d}x}$ gleich $\xi$, so kommen alle Primfaktoren von $\xi$ auch in $X$ vor, und zwar jeweils mit einer um $+1$ größeren Vielfachheit als in $\xi$. Sind also $X$ und $\frac{\mathrm{d}X}{\mathrm{d}x}$ teilerfremde Funktionen, so hat $X$ keine gleichen Faktoren.}

\Article{369}
Beispiel I. Gesucht ist, ob die Funktion
\[
x^5+3x^4-6x^3+3x-4\ldots(X)
\]
modulo $17$ gleiche Teiler hat. Es ist
\[
\frac{\mathrm{d}X}{\mathrm{d}x}\equiv5x^4-5x^3-xx+3
\]
Hieraus findet man, dass die Funktionen $X$ und $\frac{\mathrm{d}X}{\mathrm{d}x}$ teilerfremd sind, sodass $X$ keine gleichen Teiler hat.

\Needspace{14\baselineskip}Beispiel II. Es sei
\[
X\equiv x^5+6x^4-3x^3-4xx+2x-3(\mathrm{mod.}\,13)
\]
Dann ist
\[
\frac{\mathrm{d}X}{\mathrm{d}x}\equiv5x^4-2x^3+4xx+5x+2
\]
Der größte gemeinsame Teiler der Funktionen $X,\frac{\mathrm{d}X}{\mathrm{d}x}$ ist $\equiv5xx+7x+7$ oder,
\SourceLeaf{247}
mit $8$ multipliziert: $xx+4x+4$. Da dieser Teiler $\equiv(x+2)^2$ ist, ist die Funktion $X$ durch $(x+2)^3$ teilbar, und der Quotient (der $xx+11$ ist) enthält keinen weiteren doppelten Teiler.

\Needspace{24\baselineskip}\Article{370.\ 371}
Ist die Funktion $X$ nach den vorigen Abschnitten als $A^aB^bC^c$ usw. dargestellt, wobei $A,B,C$ usw. teilerfremd und die Zahlen $a,b,c$ usw. ungleich sind, so lässt sich die Zerlegung weiter fortsetzen. Es sei also $X$ eine Funktion, die keine gleichen Teiler mehr enthält. Wir haben oben gesehen, dass $x^p-x$ das Produkt aller Primfunktionen ersten Grades ist. Es sei $\xi$ der gemeinsame Teiler höchsten Grades der Funktionen $X$ und $x^p-x$; dann ist $\xi$ das Produkt aller Teiler von $X$ ersten Grades, und $\frac X\xi$ hat keine solchen Teiler mehr. Findet man dagegen, dass die Funktionen $X$ und $x^p-x$ teilerfremd sind, so hat $X$ keinen Teiler ersten Grades, und daher hat die Kongruenz $X\equiv0$ keine wirklichen Wurzeln. Da ferner $x^{pp}-x$ das Produkt aller Primfunktionen zweiten und ersten Grades ist, enthält der gemeinsame Teiler höchsten Grades der Funktionen $x^{pp}-x$ und $\frac X\xi$, nämlich $\xi^{\prime}$, alle Teiler von $X$ zweiten Grades. Setzt man dies fort, so erkennt man, dass $X$ auf diese Weise in Faktoren $\xi,\xi^{\prime},\xi^{\prime\prime}$ usw. zerlegt wird, die jeweils alle Teiler ersten, zweiten, dritten usw. Grades enthalten.

\Article{372}
Ist aber das Produkt mehrerer Primfunktionen gleichen Grades gegeben, so müssen die einzelnen Funktionen durch Probieren gefunden werden. Diese Aufgabe hat große Ähnlichkeit mit derjenigen, die Faktoren zusammengesetzter Zahlen zu finden. Hier ist jedoch schon a priori bestimmt, ob sich die gegebene Funktion noch in Faktoren zerlegen lässt. Da auch hier die Anzahl aller möglichen Faktoren endlich ist, können wir ein ähnliches Hilfsmittel wie oben verwenden. Doch wollen wir uns damit nicht aufhalten, denn ein geübter Rechner, der die Prinzipien gründlich erfasst hat, wird bei Bedarf leicht besondere Kunstgriffe finden.

Wir gehen zu einem anderen Thema über, nämlich zur Betrachtung von Kongruenzen, deren Modul keine Primzahl ist, wie wir es bisher stets vorausgesetzt haben. Besonders verdient hier der Fall Aufmerksamkeit, dass der Modul eine Potenz einer Primzahl ist, sowohl an sich als auch deshalb, weil er zur Beseitigung einiger Zweifel (\textsection.\textsection.\ .\ .) nötig ist.

\SourceLeaf{248}
\Article{373}
\textsc{Aufgabe.} \emph{Ist die Funktion $X$ modulo $p$ in teilerfremde Faktoren $\xi,\xi^{\prime},\xi^{\prime\prime}$ usw. zerlegt, so zerlege man $X$ modulo $pp$ in ähnliche Faktoren $\Xi,\Xi^{\prime},\Xi^{\prime\prime}$ usw., sodass}
\[
\xi\equiv\Xi,\quad\xi^{\prime}\equiv\Xi^{\prime},\quad\xi^{\prime\prime}\equiv\Xi^{\prime\prime},\text{ usw.}\;(\mathrm{mod.}\,p)
\]

\emph{Lösung.} Es sei $X\equiv\xi\psi(\mathrm{mod.}\,p)$ oder gleichbedeutend $X=\xi\psi+p\Sigma$. Setzt man
\[
\Xi=\xi+p\varphi,\quad\Psi=\psi+p\omega
\]
so ist
\[
\Xi\Psi=X-p\Sigma+(\varphi\psi+\xi\omega)p+pp\varphi\omega
\]
Soll also $\Xi\Psi$ nun $\equiv X(\mathrm{mod.}\,pp)$ sein, so muss $\varphi\psi+\xi\omega-\Sigma$ notwendig durch $p$ teilbar sein. Da aber $\psi$ und $\xi$ modulo $p$ teilerfremde Funktionen sind, lassen sich $\varphi$ und $\omega$ so bestimmen, dass diese Bedingung erfüllt ist (\textsection.\ 336), und zwar außerdem so, dass die Grade von $\varphi$ und $\omega$ jeweils um eins kleiner sind als die Grade der Funktionen $\xi,\psi$. Daher ist $X\equiv\Xi\Psi(\mathrm{mod.}\,pp)$. Offenbar lässt sich $\Psi$ auf ähnliche Weise wieder in Faktoren $\Xi^{\prime}\Omega$ zerlegen, wobei der Faktor $\Xi^{\prime}$ dann $\equiv\xi^{\prime}(\mathrm{mod.}\,p)$ ist, und so fort, bis schließlich
\[
X\equiv\Xi\,\Xi^{\prime}\,\Xi^{\prime\prime}\text{ usw.}\;(\mathrm{mod.}\,pp).\quad\text{Q. E. Fac.}
\]

\Article{374}
Hieraus lässt sich leicht beweisen, dass die Funktion $X$ auch modulo $p^3,p^4$ usw. in Faktoren zerlegt werden kann. Allgemeiner sei
\[
X\equiv PQ(\mathrm{mod.}\,p^m)\quad\text{oder}\quad X=PQ+p^mR
\]
und die Funktion $P$ sei zu $Q$ modulo $p$ teilerfremd. Setzt man
\[
P^{\prime}=P+Ap^m,\quad Q^{\prime}=Q+Bp^m
\]
so ist
\[
P^{\prime}Q^{\prime}=X-p^mR+(AQ+BP)p^m+ABp^{2m}
\]
Hieraus folgt für jeden Modul $p^\nu$ (wobei $\nu$ dann $>m$ und $<2m+1$ ist)
\[
P^{\prime}Q^{\prime}\equiv X,\quad\text{wenn}\quad R\equiv AQ+BP(\mathrm{mod.}\,p^{\nu-m})
\]

\SourceLeaf{249}
Daraus erkennt man: Hat die Funktion $X$ modulo $p$ keine gleichen Teiler, so lässt sie sich modulo $p^k$ auf ähnliche Weise in Faktoren zerlegen wie modulo $p$. Hat aber $X$ gleiche Teiler, so wird die Sache viel komplizierter und lässt sich durch die vorigen Prinzipien nicht einmal vollständig behandeln. Da wir nicht alles hierzu Gehörige mitteilen können, wollen wir nur einen einzigen Fall betrachten, der sehr häufig vorkommt und dessen Auflösung nötig ist, um gewisse Zweifel im Vorigen zu beseitigen. Dies ist der Fall, dass nur gleiche Faktoren ersten Grades betrachtet werden. Er lässt sich auch unmittelbar zur Bestimmung der Wurzeln von Kongruenzen verwenden. Allgemein werden wir diesen Gegenstand bei anderer Gelegenheit behandeln.

\Article{375}
Es sei also $X\equiv X^{\prime}(x-a)^m(\mathrm{mod.}\,p)$, und die Funktion $X^{\prime}$ sei zu \mbox{$x-a$} teilerfremd: Gesucht sind alle Teiler ersten Grades, die $x-a$ modulo $p$ kongruent sind und $X$ modulo $pp,p^3$ usw. teilen. (Wir setzen voraus, dass die Funktion $X$ ohne einen Modul nicht durch $x-a$ teilbar ist; andernfalls würde $x-a$ die Funktion $X$ nach jedem Modul teilen.) Setzt man $z+a$ für $x$ ein, so erhält man
\[
Z\equiv Z^{\prime}z^m(\mathrm{mod.}\,p)\quad\text{oder}\quad Z=Z^{\prime}z^m+pA
\]
Ist nun $Z$ modulo $pp$ durch einen Teiler der Form $z+\alpha p$ teilbar, so muss $A$ notwendig die Form $zZ^{\prime\prime}+pB$ haben. Ist dies nicht der Fall, so ist die Untersuchung bereits beendet. Setzen wir also
\[
\begin{aligned}
Z&\equiv Z^{\prime}z^m+pZ^{\prime\prime}z(\mathrm{mod.}\,pp)\\
&\text{oder}\quad Z=Z^{\prime}z^m+pZ^{\prime\prime}z+ppB
\end{aligned}
\]
so ist offenbar $Z$ durch $z$ und jeden anderen diesem modulo $p$ kongruenten Teiler teilbar.

Um die Aufmerksamkeit auf einen bestimmten Fall zu richten, setzen wir $m=4$; man sieht leicht, dass jeder andere Fall auf ähnliche Weise behandelt werden kann. Ist nun $Z$ modulo $p^3$ durch einen Teiler der Form $z+\alpha p$ teilbar, so ist
\[
\begin{aligned}
0&\equiv-\alpha ppZ^{\prime\prime}+ppB(\mathrm{modd.}\,z+\alpha p,p^3)\\
&\text{oder}\quad\alpha Z^{\prime\prime}\equiv B(\mathrm{modd.}\,z,p)
\end{aligned}
\]
Nun können drei Fälle eintreten

1) Ist $Z^{\prime\prime}\equiv0(\mathrm{modd.}\,z,p)$ und $B$ nicht $\equiv0$, so erfüllt offenbar kein Wert von $\alpha$ die Kongruenz, sodass $Z$ modulo $p^3$ keinen Teiler der Form $z+\alpha p$ hat. Die Untersuchung ist somit beendet

\SourceLeaf{250}
2) Ist weder $Z^{\prime\prime}$ noch $B$ $\equiv0(\mathrm{modd.}\,z,p)$, so hat $\alpha$ einen einzigen Wert, nämlich
\[
\alpha\equiv\frac B{Z^{\prime\prime}}(\mathrm{modd.}\,z,p).
\]
Daher gibt es einen einzigen Teiler $\equiv z+\alpha p(\mathrm{mod.}\,pp)$ von $Z$ modulo $p^3$, und es ist
\[
Z\equiv V(z+\alpha p)+p^3W
\]
Setzt man nun als Teiler von $Z(\mathrm{mod.}\,p^4)$ den Ausdruck $z+\alpha p+\beta pp$ an, so ist
\[
0\equiv\qquad\qquad
\]
\BookRule{.28\linewidth}

\par\bigskip\Needspace{6\baselineskip}
\pdfbookmark[0]{Bemerkungen zur Analysis Residuorum}{de-bemerkungen-analysis-residuorum}\hypertarget{de-bemerkungen-analysis-residuorum}{}\zlabel{de-bemerkungen-analysis-residuorum}
\begin{center}\large\bfseries BEMERKUNGEN ZUR ANALYSIS RESIDUORUM.\end{center}
\BookRule{.09\linewidth}
\GaussNewcommand{\BookRunningTitle}{Historische Herausgeberbemerkungen zur Analysis Residuorum}

Die beiden vorstehenden Abhandlungen sind einem umfangreichen Manuskript mit dem Titel Analysis Residuorum entnommen, das vermutlich aus dem Jahr 1797 oder 1798 stammt; durch eine vollständige Umarbeitung entstanden daraus später die Disquisitiones Arithmeticae. Der vollständige Titel des sechsten Kapitels lautet:

Lösung der Kongruenz $x^m-1\equiv0$ und der Gleichung $x^m-1=0$; mit Erläuterungen zur Theorie der regelmäßigen Vielecke.

Der wesentliche Inhalt seines zweiten Teils (\textsection\textsection.\ 253--278) ging in den siebten Abschnitt der Disqq. Arithm. über.

Außerdem ist das siebte Kapitel teilweise erhalten: Verschiedene Anwendungen einiger vorangehender Untersuchungen (\textsection\textsection.\ 279--302). Es gliedert sich in folgende Unterabschnitte:

Über Umformungen gewöhnlicher Brüche (\textsection\textsection.\ 279--281).

Über die Umwandlung gewöhnlicher Brüche in Dezimalbrüche (\textsection\textsection.\ 282--292).

Über die Lösung der unbestimmten Gleichung $xx=a+by$ (\textsection\textsection.\ 293--297).

Über die Lösung der unbestimmten Gleichung $axx+byy=c$ (\textsection\textsection.\ 298--301).

Über die Bestimmung der Teiler von Zahlen (\textsection.\ 302; die folgenden Bogen fehlen).

Dies alles ist fast wörtlich in den sechsten Abschnitt der Disqq. Arithm. aufgenommen.

Die beiden hier mitgeteilten Abschnitte behandeln die Gegenstände, die, wie aus der Vorrede und den Artikeln 11, 44, 61, 62, 65, 84 der Disqq. Arithm. hervorgeht, den Inhalt des achten Abschnitts dieses Werks bilden sollten. Es ist jedoch zu bemerken, dass dieser Plan später wieder geändert wurde; unter den Manuskripten findet sich nämlich ein Fragment mit der Überschrift Achter Abschnitt: Ausführlichere Betrachtung einiger Untersuchungen zur Kreisteilung. Dieses
\SourceLeaf{251}
beginnt mit Art.\ 367 und sollte somit die Fortsetzung der Disqq.\ Arithm.\ bilden; der Inhalt der wenigen noch vorhandenen Artikel ging aber später in die Abhandlung Summatio quarundam serierum singularium über, und deshalb wird dieses Fragment von der gegenwärtigen Ausgabe ausgeschlossen.

Im vorstehenden Abdruck der beiden Teile der Analysis Residuorum ist der Text des Originals im Wesentlichen treu beibehalten, obwohl es seiner Form nach nicht als druckfertig gelten kann; die folgenden Bemerkungen geben die wichtigsten Abänderungen an und fügen zugleich einige Erläuterungen hinzu.

\textsection.\ 237.\ Vgl.\ Disqq.\ Arithm.\ artt.\ 61, 62.

\textsection.\ 239.\ Vgl.\ Disqq.\ Arithm.\ artt.\ 53, 54, 65.

\textsection.\ 241.\ Ist $n=2^\nu$ und $\nu\geqq3$, so gibt es zwar keine Zahl $\rho$ der angegebenen Art, aber die gesamte Untersuchung wird dadurch nicht wesentlich geändert.

\textsection.\ 251.\ Vermutlich sollte die hier erwähnte Schwierigkeit durch die Einführung höherer Potenzen von $p$ als Moduln beseitigt werden. Vgl.\ \textsection\textsection.\ 363, 372, 373.

\textsection.\ 332.\ Die Voraussetzung, dass der Modul eine Primzahl ist, wird bis einschließlich \textsection.\ 372 beibehalten.

\textsection.\ 338.\ Das unvollständige Zitat kann sich auf Disqq.\ Arithm.\ art.\ 44 beziehen.

\textsection\textsection.\ 344--346.\ Von den beiden im Manuskript vorhandenen Beweisen ist hier der erste, der mit den Worten »wir gehen nun daran zu beweisen« eingeleitet wird und auf einer näheren Untersuchung der Ausdrücke $(1^\alpha2^\beta3^\gamma\ldots)$ beruht, nach der eigenen Anweisung des Verfassers vollständig unterdrückt (»Der gesamte vorangehende Beweis muss zusammen mit einem anderen Beweis des vorigen Satzes, den wir hinzufügen wollten, unterdrückt werden, da wir einen anderen, unendlich einfacheren entdeckt haben. Er beruht auf dieser Grundlage«); im obigen Abdruck ist ferner der zweite Beweis dadurch verkürzt, dass die Entwicklung von $\frac{x\,\mathrm{d}P}{P\,\mathrm{d}x}$ statt derjenigen von $\frac{x\,\mathrm{d}P}{\mathrm{d}x}$ betrachtet wird, wodurch zugleich ein im Original enthaltener Bezug auf den unterdrückten ersten Beweis vermieden wird.

\textsection.\ 348.\ Der Ausdruck radix prima ist hier in derselben Bedeutung zu verstehen wie radix propria in der Abhandlung Summatio quarundam serierum singularum, art.\ 11. --- Bei der Behauptung, dass die Koeffizienten $A^{\prime}.B^{\prime}\ldots$ des ausmultiplizierten Produkts ganze rationale Zahlen sind, wird auf das sechste Kapitel verwiesen, in dem aber die Theorie der Gleichung $x^\tau-1=0$ nur für den Fall behandelt wird, dass $\tau$ eine Primzahl ist; die Form des Beweises in \textsection.\ 349 führt zunächst zu folgender Ergänzung. Bringt man das ausmultiplizierte Produkt in die (für alle Wurzeln der Gleichung $\theta^\tau=1$ geltende) Form
\[
S=E+F\theta+\ldots+N\theta^{\tau-1}
\]
so sind die Koeffizienten $E,F\ldots N$ Polynome in $x$ mit ganzzahligen rationalen Koeffizienten. Da ferner das Produkt unverändert bleibt, wenn $\theta$ durch $\theta^k$ ersetzt wird, wobei $k$ eine beliebige zu $\tau$ teilerfremde Zahl bedeutet, gilt dasselbe für den Ausdruck $S$. Daraus folgt ohne Schwierigkeit, dass alle in $S$ enthaltenen Potenzen von $\theta$, deren Exponenten $s$ denselben größten gemeinsamen Teiler mit $\tau$ haben, auch identische Koeffizienten haben müssen. Da schließlich jede Summe solcher Potenzen $\theta^s$ stets eine ganze Zahl ist, ist offensichtlich, dass der Ausdruck $S$ und folglich auch das fragliche Produkt ein Polynom in $x$ mit ganzzahligen Koeffizienten ist, was zu zeigen war. Aus dieser Betrachtung ergibt sich zugleich die Richtigkeit der Bemerkung am Schluss des Paragraphen. Andere Gründe lassen jedoch vermuten, dass dem Verfasser schon damals der allgemeine Satz über die Transformation symmetrischer Funktionen (Demonstratio nova altera theorematis omnem functionem etc.\ art.\ 4) bekannt war, aus dem die obigen Sätze unmittelbar folgen.

\textsection.\ 352.\ Das Zeichen $R\equiv S(\mathrm{mod.}\,P)$ oder auch $R\equiv S(\mathrm{mod.}\,P,p)$ bedeutet hier und im
\SourceLeaf{252}
Folgenden, dass die Differenz $R-S$ modulo $p$ den Teiler $P$ hat. --- Das unvollständige Zitat kann sich auf Disqq.\ Arithm.\ art.\ 49 beziehen.

\textsection.\ 354.\ Durch Multiplikation mit $x^\nu-1$ ergibt sich, dass die Summen gleich hoher Potenzen der Wurzeln der beiden Gleichungen $(P,\rho^{k\nu+t})=0$, $(P,\rho^t)=0$ einander kongruent sind $(\mathrm{mod.}\,p)$, und daraus folgt die Kongruenz $(P,\rho^{k\nu+t})\equiv(P,\rho^t)(\mathrm{mod.}\,p)$, sobald $m<p$ gilt (vgl.\ \textsection.\ 244). Ist aber $m\geqq p$, so lässt sich der Koeffizient der Potenz $x^{m-p}$ in einer Gleichung nicht mehr modulo $p$ aus den gegebenen Potenzsummen ihrer Wurzeln bestimmen, weil er in den dazu dienenden Formeln von \textsc{Newton} mit dem Faktor $p$ auftritt. Tatsächlich darf man aus der Kongruenz je zweier gleich hoher Potenzsummen der Wurzeln der Gleichungen $A=0$, $B=0$ allgemein nur folgern, dass $A\equiv\mathfrak A^p\mathfrak C$, $B=\mathfrak B^p\mathfrak C(\mathrm{mod.}\,p)$ gilt, wobei $\mathfrak C$ den größten gemeinsamen Teiler der beiden Funktionen $A,B$ nach dem Primzahlmodul $p$ bezeichnet, während $\mathfrak A$ und $\mathfrak B$ völlig unbestimmte Funktionen sind. Es ist zu vermuten, dass der Verfasser die Allgemeingültigkeit des Satzes aus der Theorie der Transformation symmetrischer Funktionen und insbesondere aus dem folgenden Satz abgeleitet hat: Ist in Bezug auf einen beliebigen Modul $p$ die Differenz $R(x)-S(x)$ durch die Funktion $P(x)$ teilbar, und sind $a,b,c\ldots$ die Wurzeln der Gleichung $P(x)=0$, so sind die Funktionen
\[
\begin{gathered}
(x-R(a))(x-R(b))(x-R(c))\ldots\quad\text{und}\\
(x-S(a))(x-S(b))(x-S(c))\ldots
\end{gathered}
\]
einander modulo $p$ kongruent.

\textsection.\ 355.\ In \textsection.\ 368 wird gezeigt, dass $P$ und $\frac{\mathrm{d}P}{\mathrm{d}x}$ keinen gemeinsamen Teiler haben, wenn $P$ keinen Faktor mehr als einmal enthält.

\textsection\textsection.\ 358, 359.\ Die unter den Text gesetzte Note ist einem einzelnen Blatt entnommen, das wahrscheinlich den bereits in der Handschrift gestrichenen \textsection.\ 359 ersetzen sollte.

\textsection.\ 360.\ In der Formulierung des Satzes ist eine Ungenauigkeit der Handschrift berichtigt.

\textsection.\ 361.\ Hier bedeutet der Exponent $\frac1k$ im Zeichen $(\xi,\rho^{\frac1k})$ jede positive ganze Zahl $k^{\prime}$, für die $kk^{\prime}\equiv1(\mathrm{mod.}\,\nu)$ gilt, wobei $\nu$ die kleinste positive ganze Zahl ist, für die $x^\nu-1$ durch $\xi$ modulo $p$ teilbar wird; dabei ist vorauszusetzen, dass $\xi$ nicht durch $x$ modulo $p$ teilbar ist, und außerdem, dass $k$ zu $\nu$ teilerfremd ist. Die Richtigkeit der Behauptung, dass $\xi^{\prime}$ durch $(\xi,\rho^{\frac1k})$ teilbar ist $(\mathrm{mod.}\,p)$, ergibt sich aus \textsection.\ 354.

\textsection.\ 363.\ Die Schlussbemerkung bezieht sich vermutlich auf die Einführung von Moduln, die Potenzen der Primzahl $p$ sind; vgl.\ \textsection\textsection.\ 251, 372, 373.

\textsection.\ 367.\ Die Wurzeln der Gleichung $x^3+xx-2x-1=0$ sind die zweigliedrigen Perioden, in die die Wurzeln der Gleichung $\frac{x^7-1}{x-1}=0$ zerfallen. Dasselbe Beispiel findet sich auch auf einem einzelnen Blatt, auf dem das Hauptresultat der \textsection\textsection.\ 362, 363 unter dem Titel »der goldene Lehrsatz« ausgesprochen ist.

\textsection.\ 371.\ Dieser Paragraph sollte ein Beispiel enthalten; es ist jedoch nicht ausgeführt.
\begin{flushright}R.\ \textsc{Dedekind}.\end{flushright}
\BookRule{.28\linewidth}

\clearpage\SourceLeaf{253}
\par\bigskip\Needspace{9\baselineskip}
\pdfbookmark[0]{Weitere Entwicklung der Untersuchungen über reine Gleichungen}{de-aequationes-purae}\hypertarget{de-aequationes-purae}{}\zlabel{de-aequationes-purae}
\begin{center}\large\bfseries WEITERE ENTWICKLUNG DER UNTERSUCHUNGEN\par\medskip ÜBER REINE GLEICHUNGEN.\end{center}
\BookRule{.12\linewidth}
\GaussNewcommand{\BookRunningTitle}{Weitere Untersuchungen über reine Gleichungen}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{de-purae-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}

\Article{1}
Das Verfahren, mit dem wir in Artikel~360 der \emph{Disquiss.\ Arithm.} gezeigt haben, wie die Gleichung \mbox{$x^n-1=0$} zu lösen ist, bildet eine überaus fruchtbare und bedeutende Theorie, von der wir in jenem Werk nur die ersten Grundlagen berühren konnten. Wir hoffen daher, dass es den Mathematikern willkommen sein wird, wenn wir diesen Gegenstand hier erneut aufnehmen, das nur kurz und zum Teil unter Auslassung der Beweise Skizzierte ausführlicher behandeln und die seit jener Zeit hinzugekommenen Entwicklungen eingehender verfolgen.

Der Exponent $n$ wird als Primzahl vorausgesetzt und die Zahl $n-1$ als in die Faktoren $\alpha\times\beta\times\gamma$ zerlegt; ferner bezeichnen wir mit $g$ irgendeine primitive Wurzel zum Modul $n$. Es bezeichne $r$ eine beliebige Wurzel der Gleichung \mbox{$x^n-1=0$} und $R$ eine beliebige Wurzel der Gleichung \mbox{$x^\beta-1=0$}. Bezeichnen wir also den Umfang des Kreises, dessen Radius $=1$ ist, mit $P$ und die imaginäre Größe $\mathord{\surd}{-1}$ mit $i$, so werden sämtliche Wurzeln der Gleichung \mbox{$x^\beta-1=0$} oder sämtliche Werte von $R$ durch die Formel
\[
\cos\frac{kP}{\theta}+i\sin\frac{kP}{\theta}
\]
dargestellt, wobei $k$ die ganzen Zahlen $0,1,2,3\ldots\beta-1$ durchläuft. Ferner sind offenbar sämtliche Potenzen jeder Wurzel $R$ selbst ebenfalls Wurzeln; ist $R$ die Wurzel, die einem Wert von $k$ entspricht, der zu $\beta$ teilerfremd ist, so sind alle Potenzen $R^{0},R,R^2,R^3\ldots R^{\beta-1}$ voneinander verschieden und erschöpfen daher die gesamte Menge der Wurzeln. In diesem Fall nennen wir $R$ eine \emph{eigentliche} Wurzel der Gleichung \mbox{$x^\beta-1=0$}; dagegen heißt eine Wurzel $R$,
\SourceLeaf{254}
die einem Wert von $k$ entspricht, der zu $\beta$ nicht teilerfremd ist, \emph{uneigentlich}. Ist $\delta$ der größte gemeinsame Teiler der Zahlen $k$ und $\beta$, so gilt, wie man leicht sieht, $R^{\frac\beta\delta .}=1$, während alle Potenzen $R^{0},R,R^2,R^3\ldots R^{\frac\beta\delta-1}$ voneinander verschieden sind; daher ist $R$ eine eigentliche Wurzel der Gleichung \mbox{$x^{\frac\beta\delta}-1=0$}. Dasselbe gilt für die Gleichung \mbox{$x^n-1=0$}, doch sind deren Wurzeln mit Ausnahme der Wurzel $1$ notwendigerweise sämtlich eigentlich.

\Needspace{20\baselineskip}\Article{2}
Nach diesen Vorbemerkungen soll sich unsere Untersuchung vor allem mit Funktionen der folgenden Form befassen, die aus $\beta\gamma$ Gliedern bestehen:
\[
r+Rr^{g^\alpha}+R^2r^{g^{2\alpha}}+R^3r^{g^{3\alpha}}\ldots+R^{\beta\gamma-1}r^{g^{\alpha\beta\gamma-\alpha}}
\]
Der Kürze halber bezeichnen wir sie mit dem Zeichen $[r,R]$. Die einzelnen Glieder eines solchen Ausdrucks sind Produkte aus Potenzen von $r$ und Potenzen von $R$; die Exponenten der ersteren bilden eine geometrische, die der letzteren eine arithmetische Folge. Die Exponenten
\[
1,\quad g^\alpha,\quad g^{2\alpha},\quad g^{3\alpha}\ldots\ldots g^{\alpha\beta\gamma-\alpha}
\]
sind sämtlich zum Modul $n$ inkongruent zueinander, also jene Potenzen von $r$ voneinander verschieden; weiter fortgesetzt würden sie jedoch dieselbe Reihe erneut beginnen, da $g^{\alpha\beta\gamma}\equiv1(\mathrm{mod.}\,n)$ und daher $r^{g^{\alpha\beta\gamma}}=r$ ist. Die anderen Faktoren
\[
1,\quad R,\quad R^2,\quad R^3\dotsfour R^{\beta\gamma-1}
\]
bilden $\gamma$ gleiche Perioden, da $R^\beta=1$, $R^{\beta-1}=R$ usw. ist. Daraus folgt, dass sich die Funktion $[r,R]$ auch so darstellen lässt:
\[
\begin{aligned}
&r+r^{g^{\alpha\beta}}+r^{g^{2\alpha\beta}}\ldots\ldots+r^{g^{\alpha\beta\gamma-\alpha\beta}}\\
&{}+R\bigl(r^{g^\alpha}+r^{g^{\alpha\beta+\alpha}}+r^{g^{2\alpha\beta+\alpha}}\ldots\ldots+r^{g^{\alpha\beta\gamma-\alpha\beta+\alpha}}\bigr)\\
&{}+R^2\bigl(r^{g^{2\alpha}}+r^{g^{\alpha\beta+2\alpha}}+r^{g^{2\alpha\beta+2\alpha}}\ldots\ldots+r^{g^{\alpha\beta\gamma-\alpha\beta+2\alpha}}\bigr)\\
&{}+\text{usw.}\\
&{}+R^{\beta-1}\bigl(r^{g^{\alpha\beta-\alpha}}+r^{g^{2\alpha\beta-\alpha}}+r^{g^{3\alpha\beta-\alpha}}\ldots\ldots+r^{g^{\alpha\beta\gamma-\alpha}}\bigr).
\end{aligned}
\]
oder, wenn wir das Zeichen aus Artikel~343 der Disq.\ Ar.\ einführen,
\[
[r,R]=(\gamma,1)+R(\gamma,g^\alpha)+R^2(\gamma,g^{2\alpha})\ldots+R^{\beta-1}(\gamma,g^{\alpha\beta-\alpha})
\]

\SourceLeaf{255}
\Needspace{20\baselineskip}\Article{3}
Nehmen wir für die Wurzel $r$ die Einheit, so erhalten wir
\[
[1,R]=1+R+R^2+R^3\ldots+R^{\beta\gamma-1}=\gamma(1+R+R^2+R^3\ldots+R^{\beta-1})
\]
mit dem Wert $=\beta\gamma$, wenn wir auch für $R$ die Wurzel $1$ nehmen, dagegen $=0$ für jeden anderen Wert von $R$. Bleibt hingegen $r$ unbestimmt und setzen wir $R=1$, so ist $[r,1]=r+r^{g^\alpha}+r^{g^{2\alpha}}+r^{g^{3\alpha}}\ldots+r^{g^{\alpha\beta\gamma-\alpha}}$ oder, mit dem in den Disq.\ Ar.\ eingeführten Zeichen, $[r,1]=(\beta\gamma,1)$; das heißt, der Ausdruck besteht aus einer Periode von $\beta\gamma$ Wurzeln, von denen eine $r$ selbst ist. Ist $\alpha=1$, so umfasst diese Periode sämtliche Wurzeln $r,r^2,r^3\ldots r^{n-1}$, nur in anderer Reihenfolge.

Man beachte noch die folgenden Beziehungen, deren Grund unmittelbar ersichtlich ist:
\[
[r,R]=R[r^{g^\alpha},R]=R^2[r^{g^{2\alpha}},R]\quad\text{oder allgemein}\quad=R^k[r^{g^{\alpha k}},R]
\]
wobei $k$ eine beliebige positive ganze Zahl bezeichnet. Daraus folgt, dass die Funktion $[r^m,R]$ entweder $=[1,R]$ ist, nämlich wenn $m$ durch $n$ teilbar ist, oder sich in den übrigen Fällen auf die Form $R^\mu[r^{g^\nu},R]$ mit $\nu<\alpha$ bringen lässt. Ist nämlich $m$ nicht durch $n$ teilbar, so ist es zum Modul $n$ irgendeiner Potenz von $g$ kongruent, deren Exponent sich wie in den Disq.\ Ar.\ zweckmäßig durch $\mathrm{ind.}\,m$ ausdrücken lässt; setzen wir also $\mathrm{ind.}\,m=\lambda\alpha+\nu$, was offenbar so geschehen kann, dass $\nu<\alpha$ ist, so erhalten wir $[r^m,R]=[r^{g^{\lambda\alpha+\nu}},R]=R^{-\lambda}[r^{g^\nu},R]$. Daher ist $\mu=-\lambda$ zu setzen oder, wenn du einen positiven Exponenten wünschst, $\mu\equiv-\lambda(\mathrm{mod.}\,\varbeta)$.

\Article{4}
\textsc{Satz.} \emph{Bezeichnet $r^{\prime}$ ebenso wie $r$ eine beliebige Wurzel der Gleichung \mbox{$x^n-1=0$} und $R^{\prime}$ ebenso wie $R$ eine beliebige Wurzel der Gleichung \mbox{$x^{\varbeta}-1=0$}, so ist das Produkt}
\[
\begin{aligned}
&[r,R]\times[r^{\prime},R^{\prime}]=\\
&\quad[rr^{\prime},RR^{\prime}]+R[r^{g^\alpha}r^{\prime},RR^{\prime}]+R^2[r^{g^{2\alpha}}r^{\prime},RR^{\prime}]\\
&\quad{}+R^3[r^{g^{3\alpha}}r^{\prime},RR^{\prime}]\ldots+R^{\varbeta\gamma-1}[r^{g^{\alpha\varbeta\gamma-\alpha}}r^{\prime},RR^{\prime}]
\end{aligned}
\]

\emph{Beweis.} Multipliziert man $[r,R]$ mit den einzelnen Gliedern von $[r^{\prime},R^{\prime}]$, so lässt sich das Produkt in folgender Form darstellen:
\[
\begin{aligned}
&[r,R]r^{\prime}+RR^{\prime}[r^{g^\alpha},R]r^{\prime g^\alpha}+R^2R^{\prime2}[r^{g^{2\alpha}},R]r^{\prime g^{2\alpha}}\\
&{}+R^3R^{\prime3}[r^{g^{3\alpha}},R]r^{\prime g^{3\alpha}}\ldots\\
&{}+R^{\beta\gamma-1}R^{\prime\beta\gamma-1}[r^{g^{\alpha\beta\gamma-\alpha}},R]r^{\prime g^{\alpha\beta\gamma-\alpha}}
\end{aligned}
\]

\SourceLeaf{256}
Fasst man dann die ersten Glieder der einzelnen, ordnungsgemäß entwickelten Teile zusammen, so ergibt sich $[rr^{\prime},RR^{\prime}]$; sammelt man ebenso die zweiten Glieder, so entsteht $R[r^{g^\alpha}r^{\prime},RR^{\prime}]$, und so weiter. Auf diese Weise erhält man schließlich die angegebene Form des Produkts. Q.\ E.\ D.

Ferner zeigt schon die Vertauschung von $r,R$ mit $r^{\prime},R^{\prime}$, dass sich dasselbe Produkt auch in folgende Form bringen lässt:
\[
\begin{aligned}
&[rr^{\prime},RR^{\prime}]+R^{\prime}[rr^{\prime g^\alpha},RR^{\prime}]+R^{\prime2}[rr^{\prime g^{2\alpha}},RR^{\prime}]\\
&{}+R^{\prime3}[rr^{\prime g^{3\alpha}},RR^{\prime}]\dotsfour+R^{\prime\varbeta\gamma-1}[rr^{\prime g^{\alpha\varbeta\gamma-\alpha}},RR^{\prime}]
\end{aligned}
\]

\Needspace{16\baselineskip}Daraus folgt weiter: Bezeichnen auch $r^{\prime\prime},r^{\prime\prime\prime}$ usw.\ beliebige Wurzeln der Gleichung \mbox{$x^n-1=0$} sowie $R^{\prime\prime},R^{\prime\prime\prime}$ usw.\ beliebige Wurzeln der Gleichung \mbox{$x^{\varbeta}-1=0$}, so ist das Produkt der Funktionen $[r,R],[r^{\prime},R^{\prime}],[r^{\prime\prime},R^{\prime\prime}],[r^{\prime\prime\prime},R^{\prime\prime\prime}]$ usw., wie groß auch ihre Anzahl sein mag, gleich der Summe
\[
\begin{gathered}
\Sigma R^{\prime k^{\prime}}R^{\prime\prime k^{\prime\prime}}R^{\prime\prime\prime k^{\prime\prime\prime}}\text{ usw.}\\
{}[rr^{\prime g^{\alpha k^{\prime}}}r^{\prime\prime g^{\alpha k^{\prime\prime}}}r^{\prime\prime\prime g^{\alpha k^{\prime\prime\prime}}}\text{ usw.},\ RR^{\prime}R^{\prime\prime}R^{\prime\prime\prime}\text{ usw.}]
\end{gathered}
\]
wobei für $k^{\prime},k^{\prime\prime},k^{\prime\prime\prime}$ usw.\ sämtliche Zahlen $0,1,2,3\ldots\varbeta\gamma-1$ eingesetzt werden, die auf alle möglichen verschiedenen Arten miteinander kombiniert werden. Dadurch ergeben sich insgesamt $\varbeta^{\mu-1}\gamma^{\mu-1}$ Glieder, wenn $\mu$ die Anzahl jener miteinander multiplizierten Funktionen bezeichnet.

\Article{5}
Die Formel, mit der wir im vorigen Artikel das Produkt beliebig vieler Funktionen ausgedrückt haben, ist allgemein und setzt keinen Zusammenhang zwischen den Wurzeln $r,r^{\prime},r^{\prime\prime},r^{\prime\prime\prime}$ usw.\ oder zwischen $R,R^{\prime},R^{\prime\prime},R^{\prime\prime\prime}$ usw.\ voraus. Daraus lässt sich leicht ableiten: Dürfen die Wurzeln $r^{\prime},r^{\prime\prime},r^{\prime\prime\prime}$ usw.\ als Potenzen von $r$ und die Wurzeln $R^{\prime},R^{\prime\prime},R^{\prime\prime\prime}$ usw.\ als Potenzen von $R$ betrachtet werden, so hat jedes Glied des Produkts die Form $R^M[r^m,R^\lambda]$, wobei der Exponent $\lambda$ für alle Glieder derselbe ist, nämlich $R^\lambda=RR^{\prime}R^{\prime\prime}R^{\prime\prime\prime}$ usw. Nach dem, was wir in Artikel~3 bemerkt haben, lässt sich daher ein solches Produkt auf die folgende Form bringen:
\[
\begin{aligned}
&A[1,R^\lambda]+B[r,R^\lambda]+B^{\prime}[r^g,R^\lambda]+B^{\prime\prime}[r^{g^2},R^\lambda]+B^{\prime\prime\prime}[r^{g^3},R^\lambda]+\text{usw.}\\
&\hspace{5em}{}+B^{(\alpha-1)}[r^{g^{\alpha-1}},R^\lambda]
\end{aligned}
\]
Dabei haben die einzelnen Koeffizienten $A,B,B^{\prime},B^{\prime\prime},B^{\prime\prime\prime}$ usw.\ die Form
\[
h+h^{\prime}R+h^{\prime\prime}R^2+h^{\prime\prime\prime}R^3+\text{usw.}+h^{(\beta-1)}R^{\beta-1}
\]
und $h,h^{\prime},h^{\prime\prime},h^{\prime\prime\prime}$ usw.\ bezeichnen bestimmte ganze Zahlen.

\SourceLeaf{257}
Der einfachste Fall ist der, in dem $r=r^{\prime}=r^{\prime\prime}=r^{\prime\prime\prime}$ usw.\ und auch $R=R^{\prime}=R^{\prime\prime}=R^{\prime\prime\prime}$ usw.\ gesetzt wird; dann geht unser Produkt in die Potenz $[r,R]^\lambda$ über, die sich daher stets auf die oben angegebene Form bringen lässt.

\Article{6}
Setzen wir also $\lambda=\beta$, so erhält die Potenz $[r,R]^\beta$ die Form
\[
\begin{aligned}
&A[1,1]+B[r,1]+B^{\prime}[r^g,1]+\text{usw.}+B^{\alpha-1)}[r^{g^{\alpha-1}},1]\\
&{}=\beta\gamma A+B(\beta\gamma,1)+B^{\prime}(\beta\gamma,g)+B^{\prime\prime}(\beta\gamma,g^2)+\text{usw.}\\
&\qquad{}+B^{(\alpha-1)}(\beta\gamma,g^{\alpha-1})=\theta^{\prime}
\end{aligned}
\]

Werden also nicht nur der Wert der Wurzel $R$ (und damit auch die Werte der Koeffizienten $A,B,B^{\prime}$ usw.), sondern auch die Werte der einzelnen Summen von $\beta\gamma$ Gliedern $(\beta\gamma,1),(\beta\gamma,g)$ usw.\ als bekannt vorausgesetzt, so ist der Wert von $\theta^{\prime}$ unmittelbar bekannt, und daraus lässt sich $[r,R]$ durch die Formel ${}^{\beta}\!\surd\theta^{\prime}$ ermitteln. Dieser Ausdruck lässt $\beta$ verschiedene Werte zu; daher könnte zweifelhaft erscheinen, welchen man nehmen soll. Man zeigt jedoch leicht, dass diese Wahl völlig beliebig ist, sofern $R$ eine \emph{eigentliche} Wurzel der Gleichung $x^\beta-1=0$ ist. In diesem Fall sind nämlich jene $\beta$ Werte des Wurzelausdrucks ${}^{\beta}\!\surd\theta^{\prime}$ offenbar
\[
[r,R],\quad[r^{g^\alpha},R],\quad[r^{g^{2\alpha}},R]\dotsfour[r^{g^{\alpha\beta-\alpha}},R]
\]
denn die Potenzen dieser Funktionen mit dem Exponenten $\beta$ sind nach Artikel~3 einander gleich, während die Funktionen selbst zu den $\beta$ verschiedenen Wurzeln der Gleichung $x^\beta-1=0$ proportional sind. Solange aber nur die Summen von $\beta\gamma$ Gliedern $(\beta\gamma,1),(\beta\gamma,g)$ usw.\ bekannt sind, ist die Wurzel $r$ selbst nur insofern bestimmt, als sie in der Menge $(\beta\gamma,1)$ enthalten sein muss; es bleibt beliebig, welche Wurzel aus dieser Menge wir für $r$ nehmen. Diese Wurzeln sind $r,r^{g^\alpha},r^{g^{2\alpha}}$ usw., und daher können wir auch von den Funktionen $[r,R],[r^{g^\alpha},R],[r^{g^{2\alpha}},R]$ usw.\ eine beliebige für $[r,R]$ nehmen.

Diese Schlüsse würden nicht gelten, wenn $R$ keine eigentliche Wurzel der Gleichung $x^\beta-1=0$ wäre. Nimmt man nämlich an, dass $R$ eine eigentliche Wurzel der Gleichung $x^{\beta^{\prime}}-1=0$ und $\beta^{\prime}$ ein Teiler von $\beta$ ist, so ergibt sich leicht
\[
[r,R]=[r^{g^{\alpha\beta^{\prime}}},R],\quad[r^{g^\alpha},R]=[r^{g^{\alpha\beta^{\prime}+\alpha}},R]\text{ usw.}
\]
Daher kommen in der Menge der $\beta$ Funktionen $[r,R],[r^{g^\alpha},R]\ldots[r^{g^{\alpha\beta-\alpha}},R]$ nur $\beta^{\prime}$ verschiedene vor; folglich sind auch von den Werten des Ausdrucks ${}^{\beta}\!\surd\theta^{\prime}$ nicht mehr als $\beta^{\prime}$ zulässig, die übrigen $\beta-\beta^{\prime}$ dagegen unzulässig. Man sieht aber leicht, dass man in diesem Fall nicht bis zur Potenz mit dem Exponenten $\beta$ der Funktion $[r,R]$
\SourceLeaf{258}
aufsteigen muss, sondern dass sich bereits die Potenz $[r,R]^{\beta^{\prime}}$ auf unsere Form
\[
\beta\gamma A+B(\beta\gamma,1)+B^{\prime}(\beta\gamma,g)+B^{\prime\prime}(\beta\gamma,g^2)\text{ usw.}
\]
bringen lässt. Wir erhalten somit $[r,R]$ durch einen Ausdruck wie ${}^{\beta^{\prime}}\!\surd\theta$, und es ist gleichgültig, welchen Wert dieses Ausdrucks wir nehmen.

\Article{7}
Ebenso wie $[r,R]$ lassen sich auch die Funktionen $[r,R^2]$, $[r,R^3]$ usw.\ oder allgemein $[r,R^k]$ bestimmen. Nimmt man nämlich an, dass in $\theta^{\prime}$ anstelle von $R$ die Potenzen $R^2,R^3$ usw.\ $R^k$ eingesetzt werden und dadurch die Funktionen $\theta^{\prime\prime},\theta^{\prime\prime\prime}$ usw.\ $\theta^{(k)}$ entstehen, so ist offenbar $[r,R^2]^\beta=\theta^{\prime\prime}$, $[r,R^3]^\beta=\theta^{\prime\prime\prime}$ usw.\ und allgemein $[r,R^k]^\beta=\theta^{(k)}$; daher können auch diese Funktionen durch Wurzelausdrücke dargestellt werden, $[r,R^2]={}^{\beta}\!\surd\theta^{\prime\prime}$ usw. Es ist jedoch nicht zweckmäßig, diese Wurzelausdrücke zu verwenden, wenn eine Größe durch eine Funktion von $[r,R]$, $[r,R^2]$ usw.\ ausgedrückt werden soll. Da nämlich ihre einzelnen Werte nicht vollständig bestimmt sind, bliebe zweifelhaft, welche man miteinander kombinieren dürfte; offenbar ist dies aber keineswegs beliebig. Man sieht leicht, dass, sobald für $[r,R]$ ein bestimmter Wert genommen wird, auch sämtliche $[r,R^2]$, $[r,R^3]$ usw.\ vollständig bestimmte Werte erhalten müssen, die jedoch durch die Wurzelausdrücke nicht angegeben werden. Diese sind daher beiseitezusetzen und andere Ausdrücke zu suchen, mit deren Hilfe $[r,R^2]$, $[r,R^3]$ usw.\ \emph{rational} durch $[r,R]$ und bekannte Größen dargestellt werden. Dies erreichen wir leicht auf folgende Weise.

Nach dem Satz aus Artikel~4 und dem, was wir in Artikel~5 gezeigt haben, lässt sich auch das Produkt $[r,R^k]\times[r,R]^{\beta-k}$ auf eine Form wie
\[
\begin{aligned}
&\beta\gamma A+B(\beta\gamma,1)+B^{\prime}(\beta\gamma,g)+B^{\prime\prime}(\beta\gamma,g^2)+\text{usw.}\\
&\qquad{}+B^{(\alpha-1)}(\beta\gamma,g^{\alpha-1})
\end{aligned}
\]
bringen, wobei $A,B,B^{\prime},B^{\prime\prime}$ usw.\ rationale Funktionen von $R$ sind. Setzen wir also die Produkte
\[
\begin{aligned}
\relax[r,R^2]\times[r,R]^{\beta-2}&=\vartheta^{\prime\prime}\\
\relax[r,R^3]\times[r,R]^{\beta-3}&=\vartheta^{\prime\prime\prime}\\
\relax[r,R^4]\times[r,R]^{\beta-4}&=\beta^{\prime\prime\prime\prime}\\
&\text{usw.}
\end{aligned}
\]
so sind auch $\vartheta^{\prime\prime},\vartheta^{\prime\prime\prime},\vartheta^{\prime\prime\prime\prime}$ usw.\ rational bestimmbare Größen, und es gilt
\SourceLeaf{259}
\[
\begin{aligned}
\relax[r,R^2]&=\frac{\vartheta^{\prime\prime}}{\theta^{\prime}}[r,R]^2\\
\relax[r,R^3]&=\frac{\vartheta^{\prime\prime\prime}}{\theta^{\prime}}[r,R]^3\\
\relax[r,R^4]&=\frac{\vartheta^{\prime\prime\prime\prime}}{\theta^{\prime}}[r,R]^4\\
&\text{usw.}
\end{aligned}
\]

\Needspace{10\baselineskip}Diese Ausdrücke stellen somit die Werte der Funktionen $[r,R^2]$, $[r,R^3]$ usw.\ rational dar, sofern nicht $[r.R]=0$ ist; gälte diese Gleichheit, so würden sie unbestimmt. Wir können aber streng beweisen, dass $[r,R]=0$ niemals eintreten kann, sofern $r$ eine von $1$ verschiedene Wurzel bezeichnet, auch wenn wir uns die Darlegung dieses Beweises für eine andere Gelegenheit vorbehalten müssen, um hier nicht zu ausführlich zu werden.

\Article{8}
Was wir in den vorigen Artikeln dargelegt haben, ist nützlich, wenn wir von Perioden mit $\beta\gamma$ Gliedern zu Perioden mit $\gamma$ Gliedern absteigen wollen. Man sieht nämlich leicht, dass, wenn $R$ eine eigentliche Wurzel bezeichnet, gilt:
\[
\begin{aligned}
\beta(\gamma,1)&=(\beta\gamma,1)+[r,R]+[r,R^2]+[r,R^3]+\text{usw.}+[r,R^{\beta-1}]\\
\beta(\gamma,g^\alpha)&=(\beta\gamma,1)+R^{\beta-1}[r,R]+R^{\beta-2}[r,R^2]\\
&\qquad{}+R^{\beta-3}[r,R^3]+\text{usw.}+R[r,R^{\beta-1}]\\
\beta(\gamma,g^{2\alpha})&=(\beta\gamma,1)+R^{2\beta-2}[r,R]+R^{2\beta-4}[r,R^2]\\
&\qquad{}+R^{2\beta-6}[r,R^3]+\text{usw.}+R^2[r,R^{\beta-1}]\\
&\text{usw.}
\end{aligned}
\]

Nähme man hier für die einzelnen $[r,R]$, $[r,R^2]$ usw.\ die Wurzelausdrücke ${}^{\beta}\!\surd\theta^{\prime}$, ${}^{\beta}\!\surd\theta^{\prime\prime}$ usw., so wäre der Wert jeder Reihe unter $\beta^{\beta-1}$ Werten zweifelhaft. Nimmt man dagegen für $[r,R^2]$ usw.\ die rationalen Ausdrücke, so ist er keiner anderen Mehrdeutigkeit unterworfen als derjenigen, die der Natur der Sache nach unvermeidlich ist. Diese Bemerkung scheint der Aufmerksamkeit des berühmten \textsc{Lagrange} entgangen zu sein, der glaubte, unsere in den Disquis.\ arithm.\ Artikel~360 angegebene Methode \emph{vereinfacht} zu haben, indem er jene Wurzelausdrücke anstelle der rationalen Ausdrücke einsetzte; dabei hatten wir dort die Wurzelausdrücke mit Bedacht übergangen und nur rationale Ausdrücke angegeben (Traité de la résolution numérique des équations; Ausgabe $2$, S.\ 311).

Ferner muss hier kaum darauf hingewiesen werden, dass, sobald die Werte der Perioden $(\gamma,1)$, $(\gamma,g^\alpha)$ usw.\ oder auch nur einer von ihnen ermittelt sind, die Werte aller übrigen Perioden mit $\gamma$ Gliedern rational daraus abgeleitet werden können. Der Abstieg von Perioden mit $\beta\gamma$ Gliedern zu Perioden mit $\gamma$ Gliedern erfordert somit die Lösung der Gleichungen $x^\beta=1$, $x^\beta=\theta^{\prime}$; die übrigen Operationen werden rational ausgeführt.

\SourceLeaf{260}
\clearpage
\Article{9}
All dies war bereits in den Disquis.\ Ar.\ auf nahezu dieselbe Weise behandelt worden; einiges war dort jedoch ohne Beweis hinzugefügt worden, den wir hier nachzutragen für zweckmäßig halten. Wir haben dort angekündigt, dass die Bestimmung des Wertes der Wurzelgröße ${}^{\beta}\!\surd\theta^{\prime}$, die, da $\theta^{\prime}$ eine imaginäre Größe ist, die Teilung sowohl eines Verhältnisses als auch eines Winkels in $\beta$ Teile zu erfordern scheint, nur von der letzteren abhängt und dass die erstere stets auf das Ziehen einer einzigen Quadratwurzel zurückgeführt werden kann. Dies beweisen wir wie folgt.

Bezeichnen wir wie oben die imaginäre Größe $\surd-1$ mit $i$ und schreiben $\theta^{\prime}=P+iQ$ sowie ${}^{\beta}\!\surd\theta^{\prime}=p+iq$, wobei für die Wurzelgröße ein beliebiger Wert gewählt ist und $P,Q,p,q$ reell sind, so ist bekannt: Werden die positiven Größen $E,e$ und die Winkel $F,f$ so bestimmt, dass $P=E\cos F$, $Q=E\sin F$, $p=e\cos f$, $q=e\sin f$ ist, so gilt $e={}^{\beta}\!\surd E$, und $f$ ist gleich einem der Winkel
\[
\frac1\beta F,\quad\frac1\beta(F+360^{0}),\quad\frac1\beta(F+720^{0})\dotsfour\frac1\beta(F+(\beta-1)360^{0})
\]
Somit wird $f$\textsuperscript{.}\ ger durch Teilung des Winkels $F$ in $\beta$ Teile bestimmt; das Ziehen der Wurzel ${}^{\beta}\!\surd E$ können wir jedoch auf folgende Weise vermeiden. Jedes Produkt $r^kR^K$ hat denselben reellen Teil wie $r^{-k}R^{-K}$, während die imaginären, den Faktor $i$ enthaltenden Teile in diesen Produkten gleich, aber entgegengesetzt sind. Daraus folgt unmittelbar $[r^{-1},R^{-1}]=p-iq=e(\cos f-i\sin f)$ und daher
\[
[r,R]\times[r^{-1},R^{-1}]=e^2
\]

Nach dem Satz aus Artikel~4 wird jenes Produkt jedoch
\[
\begin{aligned}
&{}=[1,1]+R[r^{g^\alpha-1},1]+R^2[r^{g^{2\alpha}-1},1]+\text{usw.}\\
&\qquad{}+R^{\beta\gamma-1}[r^{g^{\alpha\beta\gamma-\alpha}-1},1]\\
&{}=\beta\gamma+R(\beta\gamma,g^\alpha-1)+R^2(\beta\gamma,g^{2\alpha}-1)+\text{usw.}\\
&\qquad{}+R^{\beta\gamma-1}(\beta\gamma,g^{\alpha\beta\gamma-\alpha}-1)
\end{aligned}
\]
Diese Größe lässt sich bestimmen, wenn $R$ und sämtliche Perioden mit $\beta\gamma$ Gliedern als bekannt vorausgesetzt werden. Die Bestimmung von $e$ verlangt somit nur das Ziehen einer Quadratwurzel.

Im besonderen Fall $\alpha=1$ sind die einzelnen Perioden $(\beta\gamma,g^\alpha-1)$, $(\beta\gamma,g^{2\alpha}-1)$ usw.\ offenbar $=r+r^2+r^3+r^4+\text{usw.}+r^{n-1}$, und daher
\[
\begin{aligned}
ee&=\beta\gamma+(R+R^2+R^3+\text{usw.}+R^{\beta\gamma-1})(r+r^2+r^3+\text{usw.}+r^{n-1})\\
&=\beta\gamma+1=n
\end{aligned}
\]
\SourceLeaf{261}
sofern $r$ und $R$ als von $1$ verschiedene Wurzeln vorausgesetzt werden; folglich gilt stets $e=\surd n$ (Disq. arithm., Artikel~360 am Ende).

\Article{10}
Bisher haben wir unsere Untersuchung in größter Allgemeinheit geführt, sodass sie beliebige Werte der Zahlen $\alpha,\beta,\gamma$ umfasst; von nun an gehen wir jedoch zu dem eingeschränkteren Fall $\alpha=1$ über, der uns den Weg zu überaus fruchtbaren und eleganten Untersuchungen eröffnen wird. Das Zeichen $[r,R]$ bezeichne also die Funktion
\[
r+Rr^g+R^2r^{g^2}+R^3r^{g^3}+\text{usw.}+R^{n-2}r^{g^{n-2}}
\]
Dabei ist $n$ eine Primzahl, $r$ eine beliebige Wurzel der Gleichung $x^n-1=0$ (die Wurzel $1$ nicht ausgenommen), $R$ eine beliebige Wurzel der Gleichung $x^\beta-1=0$, wobei $\beta$ einen gegebenen Teiler von $n-1$ bezeichnet, und schließlich $g$ eine ganze Zahl, die eine fest gewählte primitive Wurzel zum Modul $n$ ist. Ferner schreiben wir der Kürze halber
\[
\begin{aligned}
1+r+r^2+r^3+\text{usw.}+r^{n-1}&=s\\
1+R+R^2+R^3+\text{usw.}+R^{n-2}&=S
\end{aligned}
\]
Daraus folgt offenbar, dass $s$ den Wert $=n$ für $r=1$ annimmt, dagegen $s=0$ für jeden anderen Wert von $r$; ebenso gilt $S=n-1$ für $R=1$, dagegen $S=0$ für jeden anderen Wert von $R$.

Nach Artikel~3 haben wir daher $[1,R]=S$, $[r,1]=s-1$; ferner gilt für jeden ganzzahligen Wert von $m$, der nicht durch $n$ teilbar ist, $[r^m,R]=R^{-\operatorname{ind}m}[r,R]$ oder allgemeiner $[r^m,R^M]=R^{-M\operatorname{ind}m}[r,R^M]$, wobei $\operatorname{ind}m$ der Exponent der Potenz der Zahl $g$ ist, die zum Modul $n$ der Zahl $m$ kongruent ist. Wenden wir diese Transformation auf das an, was wir in Artikel~5 gezeigt haben, so folgt, dass sich das Produkt zweier oder mehrerer solcher Funktionen $[r^h,R^H]$ auf die Form
\[
A[1,R^\lambda]+B[r,R^\lambda]
\]
bringen lässt. Dabei sind $A$ und $B$ rationale Funktionen von $R$ mit ganzzahligen Koeffizienten, und $\lambda$ ist die Summe aller Werte von $H$. Es wird von großer Bedeutung sein, solche Transformationen auf einen handlichen Algorithmus zurückzuführen; dazu müssen wir vor allem die Beschaffenheit des Produkts zweier Funktionen näher betrachten.

\Needspace{21\baselineskip}
\Article{11}
Das Produkt $[r,R^\mu]\times[r,R^\nu]$ wird nach dem Satz aus Artikel~4 $=$
\SourceLeaf{262}
\[
\begin{aligned}
&[r^2,R^{\mu+\nu}]+R^\mu[r^{g+1},R^{\mu+\nu}]+R^{2\mu}[r^{g^2+1},R^{\mu+\nu}]\\
&\qquad+R^{3\mu}[r^{g^3+1},R^{\mu+\nu}]+\text{usw.}+R^{(n-2)\mu}[r^{g^{n-2}+1},R^{\mu+\nu}]
\end{aligned}
\]
Unter den $n-1$ Exponenten $2,g+1,g^2+1,g^3+1$ usw.\ $g^{n-2}+1$ ist nur einer durch $n$ teilbar, nämlich $g^{\frac12(n-1)}+1$; das entsprechende Glied unserer Summe ist daher $R^{\frac12(n-1)\mu}[1,R^{\mu+\nu}]$. Dieses Glied ist $=0$, sofern nicht $R^{\mu+\nu}=1$ ist, und $=(n-1)R^{\frac12(n-1)\mu}=\pm(n-1)$ für $R^{\mu+\nu}=1$. Die übrigen Teile unserer Summe, deren Summe wir $=\Omega$ setzen, werden auf folgende Weise umgeformt:
\[
\begin{aligned}
\relax[r^2,R^{\mu+\nu}]&=R^{-(\mu+\nu)\operatorname{ind}2}[r,R^{\mu+\nu}]\\
R^\mu[r^{g+1},R^{\mu+\nu}]&=R^{\mu-(\mu+\nu)\operatorname{ind}(g+1)}[r,R^{\mu+\nu}]\\
R^{2\mu}[r^{g^2+1},R^{\mu+\nu}]&=R^{2\mu-(\mu+\nu)\operatorname{ind}(g^2+1)}[r,R^{\mu+\nu}]\\
R^{3\mu}[r^{g^3+1},R^{\mu+\nu}]&=R^{3\mu-(\mu+\nu)\operatorname{ind}(g^3+1)}[r.R^{\mu+\nu}]\\
&\text{usw.}
\end{aligned}
\]

Daraus erhalten wir
\begingroup\postdisplaypenalty=10000
\[
\text{I.}\qquad\Omega=[r,R^{\mu+\nu}]\times\Sigma R^{\mu\operatorname{ind}x-(\mu+\nu)\operatorname{ind}(x+1)}
\]
\endgroup
wenn für $x$ der Reihe nach die Werte $1,g,g^2,g^3\dotsfour g^{n-2}$ mit Ausnahme von $g^{\frac12(n-1)}$ eingesetzt werden oder, was offenbar auf dasselbe hinausläuft, wenn wir für $x$ die Werte $1,2,3,4\dotsfour n-2$ einsetzen, da diese Werte jenen zum Modul $n$, wenn auch in anderer Reihenfolge, kongruent sind.

Nehmen wir die ganze Zahl $y$ zu $x$ invers zum Modul $n$, also so bestimmt, dass $xy\equiv1\pmod n$ gilt, so ist $\operatorname{ind}x\equiv-\operatorname{ind}y\pmod{n-1}$ und $\operatorname{ind}(x+1)+\operatorname{ind}y\equiv\operatorname{ind}(xy+y)\equiv\operatorname{ind}(1+y)\pmod{n-1}$; daraus ergibt sich
\[
\begin{aligned}
\mu\operatorname{ind}x-(\mu+\nu)\operatorname{ind}(x+1)&\equiv-\mu\operatorname{ind}y-(\mu+\nu)\{\operatorname{ind}(y+1)-\operatorname{ind}y\}\\
&\equiv\nu\operatorname{ind}y-(\mu+\nu)\operatorname{ind}(y+1)
\end{aligned}
\]
Da nun die zu $1,2,3\dots n-2$ inversen Zahlen mit diesen selbst übereinstimmen und nur ihre Reihenfolge geändert ist, gilt auch
\[
\text{II.}\qquad\Omega=[r,R^{\mu+\nu}]\times\Sigma R^{\nu\operatorname{ind}y-(\mu+\nu)\operatorname{ind}(y+1)}
\]
wobei für $y$ der Reihe nach die Zahlen $1,2,3\dots n-2$ eingesetzt werden. Dieselbe Formel folgt unmittelbar aus I, da sich die Zahlen $\mu,\nu$ offenbar miteinander vertauschen lassen.

Nehmen wir schließlich die ganze Zahl $z$ zu $x+1$ invers zum
\SourceLeaf{263}
Modul $n$, also $xz+z\equiv1\pmod n$, so gilt $\operatorname{ind}(1-z)\equiv\operatorname{ind}x+\operatorname{ind}z\pmod{n-1}$, $\operatorname{ind}(x+1)\equiv-\operatorname{ind}z\pmod{n-1}$ und daher
\[
\begin{aligned}
\mu\operatorname{ind}x-(\mu+\nu)\operatorname{ind}(x+1)&\equiv\mu(\operatorname{ind}(1-z)-\operatorname{ind}z)+(\mu+\nu)\operatorname{ind}z\\
&\equiv\mu\operatorname{ind}(1-z)+\nu\operatorname{ind}z
\end{aligned}
\]
Da folglich, wenn $x$ die Werte $1,2,3\dots n-2$ durchläuft, die Zahl $z$ die Werte $2,3,4\dots n-1$, wenn auch in anderer Reihenfolge, durchlaufen muss, erhalten wir den dritten Ausdruck
\begingroup\postdisplaypenalty=10000
\[
\text{III.}\qquad\Omega=[r,R^{\mu+\nu}]\times\Sigma R^{\mu\operatorname{ind}(1-z)+\nu\operatorname{ind}z}
\]
\endgroup
wobei für $z$ der Reihe nach die Werte $2,3,4\dots n-1$ eingesetzt werden, oder, wenn du es vorziehst,
\[
\begin{aligned}
\text{IV.}\qquad\Omega&=[r,R^{\mu+\nu}]\times\Sigma R^{\mu\operatorname{ind}(n+1-z)+\nu\operatorname{ind}z}\\
&=[r,R^{\mu+\nu}]\times\Sigma R^{\mu\operatorname{ind}z+\nu\operatorname{ind}(n+1-z)}
\end{aligned}
\]
Da $\operatorname{ind}(1-z)=\frac12(n-1)+\operatorname{ind}(z-1)$ gilt, lässt sich unser Produkt auch so darstellen:
\[
\begin{aligned}
\relax[r,R^\mu]\times[r,R^\nu]&=R^{\frac12(n-1)\mu}\{[1,R^{\mu+\nu}]+[r,R^{\mu+\nu}]\times\Sigma R^{\mu\operatorname{ind}(z-1)+\nu\operatorname{ind}z}\}\\
&=R^{\frac12(n-1)\nu}\{[1,R^{\mu+\nu}]+[r,R^{\mu+\nu}]\times\Sigma R^{\mu\operatorname{ind}z+\nu\operatorname{ind}(z-1)}\}
\end{aligned}
\]
Dabei sind für $z$ stets die Werte $2,3,4\dotsfour n-1$ einzusetzen.

Ferner können in allen diesen Formeln die Zahlen
\[
\mu\operatorname{ind}x-(\mu+\nu)\operatorname{ind}(x+1),\quad\nu\operatorname{ind}y-(\mu+\nu)\operatorname{ind}(y+1),\quad\mu\operatorname{ind}(1-z)+\nu\operatorname{ind}z
\]
usw.\ offenbar durch ihre kleinsten Reste zum Modul $\beta$ ersetzt werden.

Ist $\mu+\nu\equiv0\pmod\beta$, so gilt
\[
\begin{aligned}
\relax[r,R^\mu][r,R^\nu]&=(n-1)R^{\frac12(n-1)\mu}\\
&\quad+(r+r^2+r^3+\dots+r^{n-1})\\
&\qquad\times(1+R^\mu+R^{2\mu}+R^{3\mu}+\dots+R^{(n-2)\mu}-R^{\frac12(n-1)\mu})
\end{aligned}
\]

\clearpage
\Article{12}
Das Produkt $[1,R^\mu]\times[r,R^\nu]$ wird nach dem Satz aus Artikel~4
\[
\begin{aligned}
&=[r,R^{\mu+\nu}]+R^\mu[r,R^{\mu+\nu}]+R^{2\mu}[r,R^{\mu+\nu}]+\text{usw.}+R^{(n-2)\mu}[r,R^{\mu+\nu}]\\
&=[r,R^{\mu+\nu}]\times(1+R^\mu+R^{2\mu}+R^{3\mu}+\text{usw.}+R^{(n-2)\mu})\\
&=[r,R^{\mu+\nu}]\times\frac{n-1}\beta(1+R^\mu+R^{2\mu}+R^{3\mu}+\text{usw.}+R^{(\beta-1)\mu})
\end{aligned}
\]

\SourceLeaf{264}
Daraus entwickelt sich das Produkt $[1,R^\mu]\times[1,R^\nu]$ zu
\[
\frac{n-1}\beta[1,R^{\mu+\nu}]\times(1+R^\mu+R^{2\mu}+R^{3\mu}+\text{usw.}+R^{(\beta-1)\mu})
\]
Nun lässt sich das Produkt $[r^m,R^\mu]\pdot[r^{m^{\prime}},R^{\mu^{\prime}}]$ allgemein ohne Schwierigkeit ermitteln. Denn es ist $[r^m,R^\mu]=R^{-\mu\operatorname{ind}m}[r,R^\mu]$ für einen Wert von $m$, der nicht durch $n$ teilbar ist, und $=[1,R^\mu]$ für einen teilbaren Wert; und da eine ähnliche Transformation für den anderen Faktor $[n^{m^{\prime}},R^{\mu^{\prime}}]$ gilt, führt die Multiplikation entweder auf die Aufgabe des vorigen Artikels oder auf die Fälle zurück, die wir in diesem Artikel betrachtet haben.

\clearpage
\hypertarget{native-264-pure13}{}\label{native-264-pure13}
\Article{13}
Da wir nun gezeigt haben, wie sich ein Produkt aus zwei Faktoren entwickeln lässt, wird die Entwicklung eines Produkts aus mehr Faktoren keine Schwierigkeit bereiten. Ist das Produkt $[r,R^\mu]\times[r,R^\nu]$ auf die Form $A[1,R^{\mu+\nu}]+B[r,R^{\mu+\nu}]$ gebracht, so wird beim Hinzufügen eines dritten Faktors $[r,R^\pi]$ das Produkt offenbar $=C[1,R^{\mu+\nu+\pi}]+D[r,R^{\mu+\nu+\pi}]$, wenn wir
\[
[r,R^{\mu+\nu}][r,R^\pi]=c[1,R^{\mu+\nu+\pi}]+d[r,R^{\mu+\nu+\pi}]
\]
und
\[
\begin{aligned}
C&=Bc\\
D&=Bd+A\{1+R^{\mu+\nu}+R^{2\mu+2\nu}+\text{usw.}+R^{(n-2)(\mu+\nu)}\}
\end{aligned}
\]
setzen. Somit lässt sich $[r,R]^\lambda$ leicht auf die Form $A[1,R^\lambda]+B[r,R^\lambda]$ bringen.

Als Beispiel wollen wir die Potenzen der Funktion $[r,R]$ für $n=11$, $\beta=5$ entwickeln und dabei $g=2$ setzen. Den Zahlen entsprechen dann die folgenden Indizes:
\[
\begin{array}{r@{\quad}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r}
\text{Zahlen}&1&2&3&4&5&6&7&8&9&10\\
\text{Indizes}&0&1&8&2&4&9&7&3&6&5
\end{array}
\]
Zur Entwicklung des Quadrats $[r,R]^2$ nach Formel I aus Artikel~11 haben wir also
\[
\mu=1,\quad\nu=1
\]
\[
\begin{array}{l@{\quad}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r}
\text{Werte von }x\ \ldots&1&2&3&4&5&6&7&8&9\\
\operatorname{ind}x\ \ldots&0&1&8&2&4&9&7&3&6\\
2\operatorname{ind}(x+1)\ \ldots&2&16&4&8&18&14&6&12&10\\
\multicolumn{10}{l}{\text{Kleinste Reste von }\operatorname{ind}x-2\operatorname{ind}(x+1)}\\
\quad\text{zum Modul }5\ \ldots&3&0&4&4&1&0&1&1&1
\end{array}
\]
woraus wir
\SourceLeaf{265}
\[
\Omega=[r,R^2]\times\{2+4R+R^3+2R^4\}
\]
und
\[
1^{\circ}.\qquad[r,R]^2=[1,R^2]+[r,R^2]\times\{2+4R+R^3+2R^4\}
\]
herleiten. Derselbe Ausdruck ergibt sich aus Formel III aus Artikel~11, nämlich
\[
\begin{array}{l@{\quad}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r@{\pdot}r}
\text{Werte von }z\ \ldots&2&3&4&5&6&7&8&9&10\\
\operatorname{ind}z\ \ldots&1&8&2&4&9&7&3&6&5\\
\operatorname{ind}(n+1-z)\ \ldots&5&6&3&7&9&4&2&8&1\\
\multicolumn{10}{l}{\text{kleinste Reste von }\operatorname{ind}z+\operatorname{ind}(n+1-z)}\\
\quad\text{zum Modul }5\ \ldots&1&4&0&1&3&1&0&4&1
\end{array}
\]

Auf ganz dieselbe Weise finden wir
\[
\begin{aligned}
2^{\circ}.\qquad[r,R^2]\pdot[r,R]&=[1,R^3]+[r,R^3]\times\{2+R+4R^2+2R^3\}\\
3^{\circ}.\qquad[r,R^3]\pdot[r,R]&=[1,R^4]+[r,R^4]\times\{2+4R+R^3+2R^4\}
\end{aligned}
\]
Schließlich wird
\[
4^{\circ}.\qquad[r,R^4]\pdot[r,R]=[1,1]+[r,1]\times\{1+2R+2R^2+2R^3+2R^4\}
\]
Multiplizieren wir Gleichung $1^{\circ}$ mit $[r,R]$ und setzen für $[r,R^2]\pdot[r,R]$ seinen Wert aus $2^{\circ}$ ein und verwenden außerdem
\[
[1,R^2]\pdot[r,R]=[r,R^3]\pdot\{2+2R+2R^2+2R^3+2R^4\}
\]
so erhalten wir
\[
\begin{aligned}
\relax[r,R]^3&=[1,R^3]\times\{2+4R+R^3+2R^4\}\\
&\quad+[r,R^3]\times\{12+22R+18R^2+24R^3+15R^4\}
\end{aligned}
\]
und ebenso
\[
\begin{aligned}
\relax[r,R]^4&=[1,R^4]\times\{12+22R+18R^2+24R^3+15R^4\}\\
&\quad+[r,R^4]\times\{164+170R+205R^2+180R^3+190R^4\}\\
\relax[r,R]^5&=[1,1]\times\{164+170R+205R^2+180R^3+190R^4\}\\
&\quad+[r,1]\times\{1836+1830R+1795R^2+1820R^3+1810R^4\}\\
&=1640+1700R+2050R^2+1800R^3+1900R^4\\
&\quad+(1836+1830R+1795R^2+1820R^3+1810R^4)(s-1)\\
&=918Ss-98S-(6R+41R^2+16R^3+26R^4)s\\
&\quad+66R+451R^2+176R^3+286R^4
\end{aligned}
\]

\SourceLeaf{266}
\Article{14}
Die Rechnung in den vorhergehenden Artikeln\textsuperscript{'} ist so durchgeführt, dass sie sich auf sämtliche Werte von $r$ und $R$ erstrecken lässt. Sie wird erheblich kürzer, wenn wir $R$ von Anfang an als eigentliche Wurzel der Gleichung $x^\beta-1=0$ betrachten. Unter dieser Voraussetzung lässt sich das Produkt $[r,R^\mu]\times[r,R^\nu]$ auf die Form $B[r,R^{\mu+\nu}]$ bringen, sofern $\mu+\nu$ nicht durch $\beta$ teilbar ist; ist dagegen $\mu+\nu$ durch $\beta$ teilbar, so wird jenes Produkt $=(n-1)R^{\frac12(n-1)\mu}+[r,1]\Sigma R^{\mu\operatorname{ind}x}$, wenn wir für $\operatorname{ind}x$ alle Zahlen $0,1,2,3\dotsfour n-2$ mit Ausnahme von $\frac12(n-1)$ einsetzen. Daraus folgt leicht, dass in diesem Fall, sofern $\mu$ und damit auch $\nu$ nicht durch $\beta$ teilbar sind,
\[
[r,R^\mu]\pdot[r,R^\nu]=R^{\frac12(n-1)\mu}\{n-1-[r,1]\}
\]
gilt, also $=0$ für $r=1$ und $=nR^{\frac12(n-1)\mu}$ für jeden anderen Wert von $r$. Da ferner $R^{\frac12(n-1)\mu}$ den Wert $=+1$ oder $=-1$ annimmt, je nachdem, ob $\frac{n-1}\beta\pdot\mu$ gerade oder ungerade ist, wird unser Produkt im ersten Fall $=n$, im zweiten $=-n$.

Daraus folgt weiter, dass wir
\[
\begin{aligned}
\relax[r,R]^2&=A^{\prime}[r,R^2]\\
\relax[r,R^2]\pdot[r,R]&=A^{\prime\prime}[r,R^3]\\
\relax[r,R^3]\pdot[r,R]&=A^{\prime\prime\prime}[r,R^4]
\end{aligned}
\]
setzen können, und so fort bis
\[
[r,R^{\beta-2}]\pdot[r,R]=A^{(\beta-2)}[r,R^{\beta-1}]
\]
woraus sich
\[
\begin{aligned}
\relax[r,R]^2&=A^{\prime}[r,R^2]\\
\relax[r,R]^3&=A^{\prime}A^{\prime\prime}[r,R^3]\\
\relax[r,R]^4&=A^{\prime}A^{\prime\prime}A^{\prime\prime\prime}[r,R^4]
\end{aligned}
\]
ergibt, und so fort. Schließlich gilt
\[
[r,R]^\beta=\pm nA^{\prime}A^{\prime\prime}A^{\prime\prime\prime}\dots A^{(\beta-2)}
\]
Dabei ist das obere oder das untere Vorzeichen zu wählen, je nachdem, ob $\frac{n-1}\beta$ gerade oder ungerade ist.

Ist der Wert von $[r,R]$ gefunden, so können die übrigen Funktionen
\[
[r,R^2]=\frac{[r,R]^2}{A^{\prime}},\quad[r,R^3]=\frac{[r,R]^3}{A^{\prime}A^{\prime\prime}}\quad\text{usw.}
\]
hier also offenbar viel leichter bestimmt werden als in den Fällen, in denen die Bedingung $\alpha$ $=1$ nicht erfüllt ist,
\SourceLeaf{267}
wie wir bereits in den \emph{Disq. Ar.} (Artikel~360, \textsc{iii}) angemerkt haben. Eine eingehendere Betrachtung der Natur der Funktionen $A^{\prime},A^{\prime\prime}$ usw. erleichtert diese Operationen noch mehr.

\Article{15}
In Artikel~9 haben wir gezeigt, dass sich der Wert der Funktion $[r,R]$ auf die Form $\surd n(\cos f+i\sin f)$ bringen lässt; ebenso lassen sich die Funktionen $[r,R^2]$, $[r,R^3]$ usw. bis $[r,R^{\beta-1}]$ auf eine ähnliche Form bringen. Setzen wir
\[
\begin{aligned}
\relax[r,R]&=\surd n(\cos f^{\prime}+i\sin f^{\prime})\\
\relax[r,R^2]&=\surd n(\cos f^{\prime\prime}+i\sin f^{\prime\prime})\\
\relax[r,R^3]&=\surd n(\cos f^{\prime\prime\prime}+i\sin f^{\prime\prime\prime})\\
&\text{usw.}
\end{aligned}
\]
so wird
\[
\begin{aligned}
A^{\prime}&=\surd n(\cos(2f^{\prime}-f^{\prime\prime})+i\sin(2f^{\prime}-f^{\prime\prime}))\\
A^{\prime\prime}&=\surd n(\cos(f^{\prime}+f^{\prime\prime}-f^{\prime\prime\prime})+i\sin(f^{\prime}+f^{\prime\prime}-f^{\prime\prime\prime}))\\
A^{\prime\prime\prime}&=\surd n(\cos(f^{\prime}+f^{\prime\prime\prime}-f^{\prime\prime\prime\prime})+i\sin(f^{\prime}+f^{\prime\prime\prime}-f^{\prime\prime\prime\prime}))\\
&\text{usw.}
\end{aligned}
\]
Daraus ist ersichtlich: Werden die Funktionen $A^{\prime},A^{\prime\prime},A^{\prime\prime\prime}$ usw. auf die Formen
\[
\begin{aligned}
A^{\prime}&=a^{\prime}(\cos b^{\prime}+i\sin b^{\prime})\\
A^{\prime\prime}&=a^{\prime\prime}(\cos b^{\prime\prime}+i\sin b^{\prime\prime})\\
A^{\prime\prime\prime}&=a^{\prime\prime\prime}(\cos b^{\prime\prime\prime}+i\sin b^{\prime\prime\prime})\\
&\text{usw.}
\end{aligned}
\]
gebracht, und zwar so, dass alle $a^{\prime},a^{\prime\prime},a^{\prime\prime\prime}$ usw. positiv sind, so gilt
\[
\begin{aligned}
a^{\prime}&=a^{\prime\prime}=a^{\prime\prime\prime}\text{ usw.}=\surd n\\
f^{\prime}&=\frac1\beta(b^{\prime}+b^{\prime\prime}+b^{\prime\prime\prime}+\text{usw.}+b^{(\beta-2)})
\end{aligned}
\]
wenn $\frac{n-1}\beta$ gerade ist, oder
\[
f^{\prime}=\frac1\beta(180^{0}+b^{\prime}+b^{\prime\prime}+\text{usw.}+b^{(\beta-2)})
\]
wenn $\frac{n-1}\beta$ ungerade ist, und dann
\[
\begin{aligned}
\relax[r,R]&=\surd n(\cos f^{\prime}+i\sin f^{\prime})\\
\relax[r,R^2]&=\surd n(\cos(2f^{\prime}-b^{\prime})+i\sin(2f^{\prime}-b^{\prime}))\\
\relax[r,R^3]&=\surd n(\cos(3f^{\prime}-b^{\prime}-b^{\prime\prime})+i\sin(3f^{\prime}-b^{\prime}-b^{\prime\prime}))\\
&\text{usw.}
\end{aligned}
\]
\SourceLeaf{268}
Schließlich gilt nach den Formeln aus Artikel~8
\[
\begin{aligned}
\left(\frac{n-1}\beta,1\right)&=-\frac1\beta+\frac{\surd n}\beta\{\cos f^{\prime\prime}+\cos(2f^{\prime}-b^{\prime})+\cos(3f^{\prime}-b^{\prime}-b^{\prime\prime})+\text{usw.}\\
&\qquad+\cos((\beta-1)f^{\prime}-b^{\prime}-b^{\prime\prime}-b^{\prime\prime\prime}-\text{usw.}-b^{(\beta-2)})\}\\
&\quad+\frac{i\surd n}\beta\{\sin f^{\prime}+\sin(2f^{\prime}-b^{\prime})+\sin(3f^{\prime}-b^{\prime}-b^{\prime\prime})+\text{usw.}\}
\end{aligned}
\]
Ebenso ergeben sich die Werte der Funktionen $\left(\frac{n-1}\beta,g\right)$, $\left(\frac{n-1}\beta,g^2\right)$, $\left(\frac{n-1}\beta,g^3\right)$ usw., wenn wir in dieser Formel für $f^{\prime}$ der Reihe nach $f^{\prime}-\frac{360^{0}k}\beta$, $f^{\prime}-2\frac{360^{0}k}\beta$, $f^{\prime}-3\frac{360^{0}k}\beta$ usw. einsetzen und dabei $R=\cos\frac{360^{0}k}\beta+i\sin\frac{360^{0}k}\beta$ voraussetzen.

\clearpage
\Article{16}
Eine weitere Vereinfachung ergibt sich aus der folgenden Beobachtung. Da nach Artikel~14
\[
\pm[r,R][r,R^{\beta-1}]=[r,R^2][r,R^{\beta-2}]=\pm[r,R^3][r,R^{\beta-3}]\text{ usw.}=n
\]
gilt, wobei [im ersten, dritten usw. Produkt] das obere oder untere Vorzeichen zu wählen ist, je nachdem, ob $\frac{n-1}\beta$ gerade oder ungerade ist, muss im ersten Fall
\[
\cos(f^{\prime}+f^{(\beta-1)})=\cos(f^{\prime\prime}+f^{(\beta-2)})=\cos(f^{\prime\prime\prime}+f^{(\beta-3)})\text{ usw.}=1
\]
im zweiten
\[
-\cos(f^{\prime}+f^{(\beta-1)})=\cos(f^{\prime\prime}+f^{(\beta-2)})=-\cos(f^{\prime\prime\prime}+f^{(\beta-3)})\text{ usw.}=1
\]
und in beiden Fällen
\[
\sin(f^{\prime}+f^{(\beta-1)})=\sin(f^{\prime\prime}+f^{(\beta-2)})=\sin(f^{\prime\prime\prime}+f^{(\beta-3)})\text{ usw.}=0
\]
gelten. Daher dürfen wir im ersten Fall
\[
f^{(\beta-1)}=-f^{\prime},\quad f^{(\beta-2)}=-f^{\prime\prime},\quad f^{(\beta-3)}=-f^{\prime\prime\prime}\quad\text{usw.}
\]
im zweiten
\[
f^{(\beta-1)}=180^{0}-f^{\prime},\quad f^{(\beta-2)}=-f^{\prime\prime},\quad f^{(\beta-3)}=180^{0}-f^{\prime\prime\prime}\quad\text{usw.}
\]
setzen. Daraus folgt aber, dass im ersten Fall
\[
\begin{aligned}
b^{(\beta-2)}&=b^{\prime},&b^{(\beta-3)}&=b^{\prime\prime},&b^{(\beta-4)}&=b^{\prime\prime\prime}\quad\text{usw.}\\
A^{(\beta-2)}&=A^{\prime},&A^{(\beta-3)}&=A^{\prime\prime},&A^{(\beta-4)}&=A^{\prime\prime\prime}\quad\text{usw.}
\end{aligned}
\]
\Needspace{21\baselineskip}
im zweiten dagegen
\SourceLeaf{269}
\[
\begin{aligned}
b^{(\beta-2)}&=b^{\prime}-180^{0},&b^{(\beta-3)}&=b^{\prime\prime}+180^{0},&b^{(\beta-4)}&=b^{\prime\prime\prime}-180^{0}\quad\text{usw.}\\
A^{(\beta-2)}&=-A^{\prime},&A^{(\beta-3)}&=-A^{\prime\prime},&A^{(\beta-4)}&=-A^{\prime\prime\prime}\quad\text{usw.}
\end{aligned}
\]
gilt, sodass sich die Anzahl der Funktionen $A^{\prime},A^{\prime\prime},A^{\prime\prime\prime}$ usw. auf die Hälfte verringert. Daraus ergibt sich weiter im ersten Fall
\begingroup\postdisplaypenalty=10000
\[
f^{\prime}=\frac1\beta(2b^{\prime}+2b^{\prime\prime}+\text{usw.}+2b^{(\frac12\beta-1)})
\]
\endgroup
\begingroup\postdisplaypenalty=10000
\[
\begin{aligned}
\left(\frac{n-1}\beta,1\right)&=-\frac1\beta+\frac{\surd n}\beta\{2\cos f^{\prime}+2\cos(2f^{\prime}-b^{\prime})\\
&\qquad+2\cos(3f^{\prime}-b^{\prime}-b^{\prime\prime})+\text{usw.}\\
&\qquad+2\cos((\tfrac12\beta-1)f^{\prime}-b^{\prime}-b^{\prime\prime}-\text{usw.}-b^{(\frac18\beta-2)})\\
&\qquad+\cos(\tfrac12\beta f^{\prime}-b^{\prime}-b^{\prime\prime}-\text{usw.}-b^{(\frac12\beta-1)})\}
\end{aligned}
\]
\endgroup
(wobei das letzte Glied offenbar $=\cos0=1$ ist) oder
\begingroup\postdisplaypenalty=10000
\[
f^{\prime}=\frac1\beta(2b^{\prime}+2b^{\prime\prime}+\text{usw.}+2b^{(\frac12(\beta-3))}+b^{(\frac12(\beta-1))})
\]
\endgroup
\[
\begin{aligned}
\left(\frac{n-1}\beta,1\right)&=-\frac1\beta+\frac{\surd n}\beta\{2\cos f^{\prime}+2\cos(2f^{\prime}-b^{\prime})\\
&\qquad+2\cos(3f^{\prime}-b^{\prime}-b^{\prime\prime})+\text{usw.}\\
&\qquad+2\cos(\tfrac12(\beta-1)f^{\prime}-b^{\prime}-b^{\prime\prime}-\text{usw.}-b^{(\frac12(\beta-3))})\}
\end{aligned}
\]
je nachdem, ob $\beta$ gerade oder ungerade ist; und im zweiten Fall

\begingroup\postdisplaypenalty=10000
\[
f^{\prime}=\frac1\beta(2b^{\prime}+2b^{\prime\prime}+\text{usw.}+2b^{(\frac12\beta-1)})
\]
\endgroup
\[
\begin{aligned}
\left(\frac{n-1}\beta,1\right)&=-\frac1\beta+\frac{\surd n}\beta\{2\cos(2f^{\prime}-b^{\prime})+2\cos(4f^{\prime}-b^{\prime}-b^{\prime\prime}-b^{\prime\prime\prime})+\text{usw.}\\
&\qquad+2\cos((\tfrac12\beta-2)f^{\prime}-b^{\prime}-b^{\prime\prime}-\text{usw.}-b^{(\frac12\beta-3)})\\
&\qquad+\cos(\tfrac12\beta f^{\prime}-b^{\prime}-b^{\prime\prime}-\text{usw.}-b^{(\frac12\beta-1)})\}\\
&\quad+i\frac{\surd n}\beta\{2\sin f^{\prime}+2\sin(3f^{\prime}-b^{\prime}-b^{\prime\prime})+\text{usw.}\\
&\qquad+2\sin((\tfrac12\beta-1)f^{\prime}-b^{\prime}-b^{\prime\prime}-\text{usw.}-b^{(\frac12\beta-2)})\}
\end{aligned}
\]
\Needspace{32\baselineskip}
oder
\[
f^{\prime}=\frac1\beta(2b^{\prime}+2b^{\prime\prime}+\text{usw.}+2b^{(\frac12\beta-1)}+180^{0})
\]
\[
\begin{aligned}
\left(\frac{n-1}\beta,1\right)&=-\frac1\beta+\frac{\surd n}\beta\{2\cos(2f^{\prime}-b^{\prime})+2\cos(4f^{\prime}-b^{\prime}-b^{\prime\prime}-b^{\prime\prime\prime})+\text{usw.}\\
&\qquad+2\cos((\tfrac12\beta-1)f^{\prime}-b^{\prime}-b^{\prime\prime}-\text{usw.}-b^{(\frac12\beta-2)})\}\\
&\quad+i\frac{\surd n}\beta\{2\sin f^{\prime}+2\sin(3f^{\prime}-b^{\prime}-b^{\prime\prime})+\text{usw.}\\
&\qquad+2\sin((\tfrac12\beta-2)f^{\prime}-b^{\prime}-b^{\prime\prime}-\text{usw.}-b^{(\frac12\beta-3)})\\
&\qquad+\sin(\tfrac12\beta f^{\prime}-b^{\prime}-b^{\prime\prime}-\text{usw.}-b^{(\frac12\beta-1)})\}
\end{aligned}
\]
je nachdem, ob $\frac12\beta$ gerade oder ungerade ist. Für die übrigen Perioden mit $\frac{n-1}\beta$ Gliedern gilt dasselbe, was wir oben angemerkt haben. Allgemein folgt daraus also, dass zur Bestimmung dieser Perioden die Teilung des ganzen Kreises in $\beta$ Teile erforderlich ist, von der die
\SourceLeaf{270}
Konstruktion der Winkel $b^{\prime},b^{\prime\prime},b^{\prime\prime\prime}$ usw. rational abhängt; ferner die Teilung des Winkels $b^{\prime}+b^{\prime\prime}+b^{\prime\prime\prime}+\text{usw.}$ in $\beta$ Teile; schließlich die Quadratwurzel $\surd n$. Setzen wir sogleich $\beta=\frac12(n-1)$, so stimmen jene Perioden offenbar mit den doppelten Kosinus der Winkel $\frac{360^{0}}n$, $2\frac{360^{0}}n$, $3\frac{360^{0}}n$ usw. bis $\frac12(n-1)\frac{360^{0}}n$ überein. Daher hängt die Teilung des Kreises in $n$ Teile von der Teilung des ganzen Kreises in $\frac12(n-1)$ Teile ab, von der Teilung eines nach Ausführung jener Teilung konstruierbaren Winkels in $\frac12(n-1)$ Teile und von der Wurzelgröße $\surd n$. Wollen wir bis zu den Sinus der Winkel $\frac{360^{0}}n$ usw. fortgehen, so ist eine weitere Operation nötig.

\clearpage
\hypertarget{native-270-pure17}{}\label{native-270-pure17}
\Article{17}
Zur weiteren Verdeutlichung greifen wir das Beispiel aus Artikel~13 wieder auf, in dem wir
\[
\begin{aligned}
A^{\prime}=A^{\prime\prime\prime}&=2+4R+R^3+2R^4=2R-2R^2-R^3\\
A^{\prime\prime}&=2+R+4R^2+2R^3=-R+2R^2-2R^4
\end{aligned}
\]
gefunden haben. Nehmen wir für $R$ den Wert $\cos72^{0}+i\sin72^{0}$, so wird
\[
\begin{aligned}
A^{\prime}=A^{\prime\prime\prime}&=2\cos72^{0}-3\cos144^{0}+i(2\sin72^{0}-\sin144^{0})\\
A^{\prime\prime}&=-3\cos72^{0}+2\cos144^{0}+i(\sin72^{0}+2\sin144^{0})
\end{aligned}
\]
Die Winkel $b^{\prime},b^{\prime\prime}$ werden daher durch die Gleichungen
\[
\begin{aligned}
1)\qquad\sin b^{\prime}&=\frac{2\sin72^{0}-\sin144^{0}}{\surd11}\\
2)\qquad\cos b^{\prime}&=\frac{2\cos72^{0}-3\cos144^{0}}{\surd11}\\
3)\qquad\operatorname{tang}b^{\prime}&=\frac{2\sin72^{0}-\sin144^{0}}{2\cos72^{0}-3\cos144^{0}}\\
4)\qquad\sin b^{\prime\prime}&=\frac{\sin72^{0}+2\sin144^{0}}{\surd11}\\
5)\qquad\cos b^{\prime\prime}&=\frac{-3\cos72^{0}+2\cos144^{0}}{\surd11}\\
6)\qquad\operatorname{tang}b^{\prime\prime}&=\frac{\sin72^{0}+2\sin144^{0}}{-3\cos72^{0}+2\cos144^{0}}
\end{aligned}
\]
bestimmt. Jede der Gleichungen $1,2,3$ genügt, um den Winkel $b^{\prime}$ zu bestimmen, sofern der Quadrant bekannt ist, in dem er zu nehmen ist; dieser muss anhand der Vorzeichen der Größen $2\sin72^{0}-\sin144^{0}$, $2\cos72^{0}-3\cos144^{0}$ bestimmt werden. Dasselbe gilt für den Winkel $b^{\prime\prime}$. In unserem Fall ist $b^{\prime}$ zwischen $0$ und $90^{0}$, $b^{\prime\prime}$ zwischen $90^{0}$ und $180^{0}$ zu nehmen. Multiplizieren wir Zähler und Nenner von Gleichung $3$ mit $-3\cos72^{0}+2\cos144^{0}$, so geht sie in
\SourceLeaf{271}
\[
\operatorname{tang}b^{\prime}=\frac2{31}\{-\sin72^{0}+13\sin144^{0}\}
\]
über. Ebenso ergibt sich aus Gleichung $6$, wenn Zähler und Nenner mit $2\cos72^{0}-3\cos144^{0}$ multipliziert werden,
\[
\operatorname{tang}b^{\prime\prime}=\frac2{31}\{-13\sin72^{0}-\sin144^{0}\}
\]
In Zahlen erhalten wir daraus
\[
\begin{aligned}
\operatorname{tang}b^{\prime}&=+0{,}4316226944,\quad\log\operatorname{tang}b^{\prime}=9{,}6351042715\\
&\hspace{1em}b^{\prime}=23^{0}20^{\prime}46^{\prime\prime}04603\\
\operatorname{tang}b^{\prime\prime}&=-0{,}8355819332,\quad\log\operatorname{tang}b^{\prime\prime}=9{,}9219890411\mathrm n\\
&\hspace{1em}b^{\prime\prime}=140^{0}7^{\prime}6^{\prime\prime}52441
\end{aligned}
\]
woraus sich
\[
5f^{\prime}=186^{0}48^{\prime}38^{\prime\prime}61647,\qquad f^{\prime}=37^{0}21^{\prime}43^{\prime\prime}723294
\]
ergibt.

.Wir haben also
\[
\begin{aligned}
(2,1)&=-\frac15+\frac{\surd11}5\{2\cos37^{0}21^{\prime}43^{\prime\prime}723294+2\cos51^{0}22^{\prime}41^{\prime\prime}400558\}\\
(2,2)&=-\frac15+\frac{\surd11}5\{2\cos325^{0}21^{\prime}43^{\prime\prime}723294+2\cos267^{0}22^{\prime}41^{\prime\prime}400558\}\\
(2,4)&=-\frac15+\frac{\surd11}5\{2\cos253^{0}21^{\prime}43^{\prime\prime}723294+2\cos123^{0}22^{\prime}41^{\prime\prime}400558\}\\
(2,8)&=-\frac15+\frac{\surd11}5\{2\cos181^{0}21^{\prime}43^{\prime\prime}723294+2\cos339^{0}22^{\prime}41^{\prime\prime}400558\}\\
(2,5)&=-\frac15+\frac{\surd11}5\{2\cos109^{0}21^{\prime}43^{\prime\prime}723294+2\cos195^{0}22^{\prime}41^{\prime\prime}400558\}
\end{aligned}
\]
woraus wir
\[
\begin{array}{rclcl}
(2,1)&=&+1{,}6825070652&=&2\cos\frac{360^{0}}{11}\\[3pt]
(2,2)&=&+0{,}8308299&=&2\cos\frac{720^{0}}{11}\\[3pt]
(2,4)&=&&=&2\cos\frac{1440^{0}}{11}\\[3pt]
(2,8)&=&&=&2\cos\frac{2880^{0}}{11}\\[3pt]
(2,5)&=&&=&2\cos\frac{1800^{0}}{11}
\end{array}
\]
finden.

\Needspace{13\baselineskip}
\Article{18}
\begingroup
\setlength{\abovedisplayskip}{8pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 2pt}
Ein weiteres Beispiel liefert uns die Gleichung $x^{17}-1=0$, die wir in den \emph{Disquis. Arithm.} schon nach einer anderen Methode behandelt haben. Setzen wir also $n=17$, $\beta=8$, $g=3$; dann entsprechen den Zahlen die folgenden Indizes:
\SourceLeaf{272}
\[
\begin{array}{r*{16}{@{\;}r}}
\text{Zahlen}&1\pdot&2\pdot&3\pdot&4\pdot&5\pdot&6\pdot&7\pdot&8\pdot&9\pdot&10\pdot&11\pdot&12\pdot&13\pdot&14\pdot&15\pdot&16\\
\text{Indizes}&0\pdot&14\pdot&1\pdot&12\pdot&5\pdot&15\pdot&11\pdot&10\pdot&2\pdot&3\pdot&7\pdot&13\pdot&4\pdot&9\pdot&6\pdot&8
\end{array}
\]
Daraus finden wir
\[
\begin{aligned}
A^{\prime}=A^{\prime\prime\prime\prime\prime\prime}&=2R+2R^2+3R^4+4R^5+2R^6+2R^7\\
A^{\prime\prime}=A^{\prime\prime\prime\prime\prime}&=2+3R+R^3+R^4+3R^5+4R^6+R^7\\
A^{\prime\prime\prime}=A^{\prime\prime\prime\prime}&=3+3R+2R^2+3R^3+R^5+2R^6+R^7
\end{aligned}
\]
oder, da in diesem Fall $R^4+1=0$ gilt,
\[
\begin{aligned}
A^{\prime}=A^{\prime\prime\prime\prime\prime\prime}&=-3-2R-2R^3\\
A^{\prime\prime}=A^{\prime\prime\prime\prime\prime}&=1-4R^2\\
A^{\prime\prime\prime}=A^{\prime\prime\prime\prime}&=3+2R+2R^3
\end{aligned}
\]
Setzen wir also $R=\cos45^{0}+i\sin45^{0}$, so wird
\[
\begin{aligned}
A^{\prime}=A^{\prime\prime\prime\prime\prime\prime}&=-3-2i\surd2,\\
A^{\prime\prime}=A^{\prime\prime\prime\prime\prime}&=1-4i,\\
A^{\prime\prime\prime}=A^{\prime\prime\prime\prime}&=3+2i\surd2
\end{aligned}
\]

Somit finden wir $b^{\prime},b^{\prime\prime},b^{\prime\prime\prime}$ aus den Gleichungen
\[
\begin{aligned}
\sin b^{\prime}&=-\surd\tfrac8{17}&\sin b^{\prime\prime}&=-\surd\tfrac{16}{17}&\sin b^{\prime\prime\prime}&=+\surd\tfrac8{17}\\
\cos b^{\prime}&=-\surd\tfrac9{17}&\cos b^{\prime\prime}&=+\surd\tfrac1{17}&\cos b^{\prime\prime\prime}&=+\surd\tfrac9{17}\\
\operatorname{tang}b^{\prime}&=+\surd\tfrac89&\operatorname{tang}b^{\prime\prime}&=-4&\operatorname{tang}b^{\prime\prime\prime}&=+\surd\tfrac89
\end{aligned}
\]
woraus wir
\[
b^{\prime}=223^{0}18^{\prime}49^{\prime\prime},\quad b^{\prime\prime}=284^{0}2^{\prime}10,\quad b^{\prime\prime\prime}=43^{0}18^{\prime}49^{\prime\prime}=b^{\prime}-180^{0}
\]
\[
4f^{\prime}=550^{0}39^{\prime}48^{\prime\prime},\qquad f^{\prime}=137^{0}39^{\prime}57^{\prime\prime}
\]
\begingroup\postdisplaypenalty=10000
\[
\!\begin{aligned}
(2,1)&=\mkern-2mu-\frac18+\frac{\surd17}8\{2\cos137^{0}39^{\prime}57^{\prime\prime}+2\cos52^{0}1^{\prime}5^{\prime\prime}+2\cos265^{0}38^{\prime}52^{\prime\prime}+1\}\\
(2,4)&=\mkern-2mu-\frac18+\frac{\surd17}8\{2\cos92^{0}39^{\prime}57^{\prime\prime}+2\cos322^{0}1^{\prime}5^{\prime\prime}+2\cos130^{0}38^{\prime}52^{\prime\prime}-1\}\\
(2,9)&=\mkern-2mu-\frac18+\frac{\surd17}8\{2\cos47^{0}39^{\prime}57^{\prime\prime}+2\cos232^{0}1^{\prime}5^{\prime\prime}+2\cos355^{0}38^{\prime}52^{\prime\prime}+1\}\\
(2,10)&=\mkern-2mu-\frac18+\frac{\surd17}8\{2\cos2^{0}39^{\prime}57^{\prime\prime}+2\cos142^{0}1^{\prime}5^{\prime\prime}+2\cos220^{0}38^{\prime}52^{\prime\prime}-1\}\\
(2,13)&=\mkern-2mu-\frac18+\frac{\surd17}8\{2\cos317^{0}39^{\prime}57^{\prime\prime}+2\cos52^{0}1^{\prime}5^{\prime\prime}+2\cos85^{0}38^{\prime}52^{\prime\prime}+1\}\\
(2,5)&=\mkern-2mu-\frac18+\frac{\surd17}8\{2\cos272^{0}39^{\prime}57^{\prime\prime}+2\cos322^{0}1^{\prime}5^{\prime\prime}+2\cos310^{0}38^{\prime}52^{\prime\prime}-1\}\\
(2,15)&=\mkern-2mu-\frac18+\frac{\surd17}8\{2\cos227^{0}39^{\prime}57^{\prime\prime}+2\cos232^{0}1^{\prime}5^{\prime\prime}+2\cos175^{0}38^{\prime}52^{\prime\prime}+1\}\\
(2,11)&=\mkern-2mu-\frac18+\frac{\surd17}8\{2\cos182^{0}39^{\prime}57^{\prime\prime}+2\cos142^{0}1^{\prime}5^{\prime\prime}+2\cos40^{0}38^{\prime}52^{\prime\prime}-1\}
\end{aligned}
\]
herleiten.
\endgroup

\SourceLeaf{273}
\[
\begin{array}{rclcl}
\frac12(2,1)&=&+0{,}092268&=&\cos\frac4{17}360^{0}\\[3pt]
\frac12(2,3)&=&&=&\cos\frac5{17}360^{0}\\[3pt]
\frac12(2,9)&=&&=&\cos\frac2{17}360^{0}\\[3pt]
\frac12(2,10)&=&&=&\cos\frac6{17}360^{0}\\[3pt]
\frac12(2,13)&=&+0{,}93247&=&\cos\frac1{17}360^{0}\\[3pt]
\frac12(2,5)&=&&=&\cos\frac3{17}360^{0}\\[3pt]
\frac12(2,15)&=&&=&\cos\frac8{17}360^{0}\\[3pt]
\frac12(2,11)&=&&=&\cos\frac7{17}360^{0}
\end{array}
\]
\endgroup
\begin{center}*\qquad\qquad*\\*\end{center}

\Needspace{21\baselineskip}
Von diesen allgemeineren Untersuchungen über die Funktionen $[r,R]$, welche die in Artikel~360 der \emph{Disquiss. Ar.} begonnene zweite Theorie der reinen Gleichungen weiter verdeutlichen und erweitern, gehen wir zu einer genaueren Betrachtung gewisser besonderer Fälle über, nämlich solcher, in denen für $\beta$ bestimmte Werte genommen werden. Daraus werden mehrere ebenso fruchtbare wie elegante Untersuchungen hervorgehen; einige davon waren zwar schon in den \emph{Disq. Ar.} (Artikel\ .\ .\ .), jedoch nach einer anderen Methode, behandelt worden, andere sind dagegen als völlig neu anzusehen. Den bemerkenswerten Zusammenhang dieser Untersuchungen mit der höheren Arithmetik, die dadurch sehr große und bisher unerwartete Fortschritte macht, wollen wir in einer anderen, bald zu veröffentlichenden Abhandlung darlegen. — Ferner setzen wir in der gesamten folgenden Untersuchung voraus, dass für $r$ eine \emph{eigentliche} Wurzel der Gleichung $x^n-1=0$ und für $R$ eine eigentliche Wurzel der Gleichung $R^\beta-1=0$ genommen wird.

\Article{19}
Wir beginnen mit dem Wert $\beta=2$, wobei also für $R$ der Wert $-1$ zu nehmen ist. Unsere Funktion $[r,R]$ wird daher
\[
=r-r^g+r^{g^2}-r^{g^3}\dotsfour-r^{g^{n-2}}
\]
und es gilt
\[
[r,R]=-[r^g,R]=+[r^{g^2},R]=-[r^{g^3},R]\quad\text{usw.}
\]
Allgemein gilt, wenn $\lambda$ eine beliebige, nicht durch $n$ teilbare ganze Zahl bezeichnet,
\SourceLeaf{274}
\[
\begin{aligned}
\relax[r^\lambda,R]&=+[r,R]\quad\text{wenn }\lambda\text{ quadratischer Rest von }n\text{ ist},\\
\relax[r^\lambda,R]&=-[r,R]\quad\text{wenn }\lambda\text{ quadratischer Nichtrest von }n\text{ ist}.
\end{aligned}
\]
Bezeichnen wir ferner die quadratischen Reste von $n$, die unter $1,2,3\dots n-1$ enthalten sind, unbestimmt mit $a$ und die Nichtreste von $n$ innerhalb derselben Grenzen mit $b$, so sind offenbar die Zahlen
\[
1,g^2,g^4\dotsfour g^{n-3}
\]
ohne Rücksicht auf ihre Reihenfolge zum Modul $n$ den Zahlen $a$ kongruent, und ebenso die Zahlen
\[
g,g^3,g^5\dotsfour g^{n-2}
\]
den Zahlen $b$, sodass $[r,R]=\Sigma r^a-\Sigma r^b$ wird.

\Needspace{15\baselineskip}
Setzen wir also $\frac{360^{0}}n=\omega$ und $r=\cos k\omega+i\sin k\omega$, so wird $[r,R]=\Sigma\cos ak\omega-\Sigma\cos bk\omega+i\Sigma\sin ak\omega-i\Sigma\sin bk\omega$. Nach Artikel~14 ist das Quadrat der Funktion $[r,R]$ gleich $=+n$ oder $=-n$, je nachdem, ob $n$ von der Form $4z+1$ oder $4z-1$ ist; somit gilt im ersten Fall $[r,R]=\pm\surd n$, im zweiten $[r.R]=\pm i\surd n$. Das der Wurzelgröße vorangestellte Vorzeichen bleibt jedoch mehrdeutig. Daraus ergeben sich die folgenden Summen:

\noindent I.\quad Ist $n$ von der Form $4z+1$, so gilt
\[
\begin{aligned}
\Sigma\cos ak\omega-\Sigma\cos bk\omega&=\pm\surd n\\
\Sigma\sin ak\omega-\Sigma\sin bk\omega&=0
\end{aligned}
\]
\noindent II.\quad Ist $n$ von der Form $4z-1$, so gilt
\[
\begin{aligned}
\Sigma\cos ak\omega-\Sigma\cos bk\omega&=0\\
\Sigma\sin ak\omega-\Sigma\sin bk\omega&=\pm\surd n
\end{aligned}
\]

Da ferner die Gesamtheit der Zahlen $a,b$ offenbar mit $1,2,3\dots n-1$ übereinstimmt, gilt $\Sigma r^a+\Sigma r^b=r+r^2+r^3+\text{usw.}+r^{n-1}=-1$, und damit $\Sigma\cos ak\omega+\Sigma\cos bk\omega=-1$, $\Sigma\sin ak\omega+\Sigma\sin bk\omega=0$. Aus diesen und den vorigen Summen folgen die nachstehenden:

\noindent I.\quad Für den ersten Fall
\[
\begin{aligned}
\Sigma\cos ak\omega&=-\tfrac12\pm\tfrac12\surd n\\
\Sigma\cos bk\omega&=-\tfrac12\mp\tfrac12\surd n\\
\Sigma\sin ak\omega&=\Sigma\sin bk\omega=0
\end{aligned}
\]

\SourceLeaf{275}
\noindent II.\quad Für den zweiten Fall
\[
\begin{aligned}
\Sigma\cos ak\omega&=\Sigma\cos bk\omega=-\tfrac12\\
\Sigma\sin ak\omega&=\pm\tfrac12\surd n\\
\Sigma\sin bk\omega&=\mp\tfrac12\surd n
\end{aligned}
\]
\Needspace{9\baselineskip}
Diese Summen wurden bereits in den \emph{Disquiss. Arr.}, Artikel~356, nach einer nicht sehr verschiedenen Methode hergeleitet; keine der beiden Methoden kann jedoch die Mehrdeutigkeit des der Wurzelgröße voranzustellenden Vorzeichens beseitigen. Diesen Mangel haben wir aber vor Kurzem in einer besonderen Abhandlung behoben, in der bewiesen wurde, dass für den Wert $k=1$ in allen angeführten Formeln die oberen Vorzeichen zu nehmen sind.
\BookRule{.3\textwidth}

\clearpage
\par\bigskip
\pdfbookmark[1]{Bemerkungen}{de-purae-bemerkungen}
\begin{center}\textsc{Bemerkungen.}\end{center}
\begingroup\small
Aus der ursprünglichen Fortsetzung dieser Abhandlung von Artikel~19 an, die der Behandlung besonderer Fälle gewidmet war, sind nur noch einige Artikel erhalten. Sie befassen sich mit der quadratischen Gleichung, deren Wurzeln die beiden Perioden mit $\frac{n-1}2$ Gliedern sind; das Manuskript bricht zu Beginn der Untersuchung ab, durch die das Vorzeichen der bei ihrer Lösung auftretenden Quadratwurzel bestimmt werden sollte. Die Übereinstimmung dieses noch erhaltenen Anfangs mit der Abhandlung Summatio quarumdam serierum singularium zeigt, dass der Verfasser seinen Plan änderte, um die eben genannte Bestimmung des Vorzeichens zum Gegenstand einer besonderen Abhandlung zu machen. Vergleicht man damit das Zitat in Artikel~8, wo im Manuskript versehentlich die dritte statt der zweiten Ausgabe des Werkes von \textsc{Lagrange} angegeben war, so ergibt sich, dass diese Handschrift aus dem Jahr 1808 stammt. Dass die Veröffentlichung des Vorangehenden nicht aufgegeben worden war, zeigt ein bei Artikel~19 offenbar später eingefügtes Blatt, auf dem eine andere Fortsetzung beginnt und hinsichtlich der Bestimmung des Vorzeichens bereits auf die Abhandlung Summatio usw. verwiesen wird. Diese zweite Fortsetzung, die aber ebenfalls bald abbricht, ist hier wiedergegeben. Der Text des durchweg druckfertigen Manuskripts wurde bei der Herausgabe getreu beibehalten; nur in Artikel~16 mussten die Formeln für den zweiten Fall hinzugefügt werden.
\begin{flushright}R. \textsc{Dedekind}.\end{flushright}
\endgroup
\BookRule{.34\textwidth}

\clearpage
\SourceLeaf{276}
\GaussNewcommand{\BookRunningTitle}{Die Perioden der Klassen}
\pdfbookmark[0]{Beweis einiger Sätze über die Perioden der Klassen}{de-periodes-classes}\hypertarget{de-periodes-classes}{}\zlabel{de-periodes-classes}
\begin{center}
\Large\bfseries BEWEIS EINIGER SÄTZE ÜBER\par\medskip
\large DIE PERIODEN DER KLASSEN BINÄRER QUADRATISCHER FORMEN.
\end{center}
\BookRule{.18\textwidth}

\pdfbookmark[1]{Satz I}{de-periodes-theoreme-I}
\textsc{Satz. I.}\quad\emph{Die Anzahl der (eigentlich primitiven) Klassen derselben Determinante, die, zur $P$-ten Potenz erhoben, wobei $P$ entweder eine Primzahl oder eine Primzahlpotenz $=p^\pi$ ist, die Hauptklasse $K$ ergeben, ist entweder gleich $1$ oder gleich einer Potenz derselben Primzahl $p$.}

\emph{Beweis.}\quad Es sei $(\mathfrak Q)$ die ganze Gruppe aller in Betracht kommenden Klassen und $n$ ihre Anzahl. Da die Hauptklasse $K$ notwendig in $(\mathfrak Q)$ enthalten ist, ist der Satz evident, wenn sie die einzige darin ist. Gibt es aber noch andere, so wird die Anzahl der in der Periode jeder von ihnen enthaltenen Klassen eine Potenz von $p$ sein; es sei eine von ihnen $A$, und wir nehmen an, ihre Periode $(\mathfrak A)$ enthalte $p^\alpha$ Klassen, die sämtlich in $(\mathfrak Q)$ enthalten sein werden. Erschöpfen nun die Klassen dieser Periode $(\mathfrak A)$ die Gruppe $(\mathfrak Q)$, so gilt $p^\alpha=n$, und der Satz ist bewiesen; andernfalls sei $B$ eine beliebige Klasse von $(\mathfrak Q)$, die nicht in $(\mathfrak A)$ enthalten ist, und wir nehmen an, ihre Periode werde so weit entwickelt, bis wir zu einer Klasse $bB$ gelangen, die zugleich unter den Klassen von $(\mathfrak A)$ vorkommt. Dies muss notwendig eintreten, weil zumindest die Hauptklasse dieser Periode und $(\mathfrak A)$ gemeinsam ist. Nehmen wir nun an, $bB$ sei die \emph{erste} Klasse in der Periode von $B$, die $(\mathfrak A)$ gemeinsam ist, oder $b$ sei so klein wie möglich, so behaupte ich

$1^{\circ}$.\quad Dass $b$ eine Potenz von $p$ sein wird. Denn offenbar erhalten wir, wenn wir $b=p^\beta h$, $bB=iA$ und $hk\equiv1\pmod{p^\pi}$ setzen (was möglich sein wird), $kbB=p^\beta hkB=p^\beta B=ikA$,
\SourceLeaf{277}
das heißt, auch $p^\beta B$ wird unter den Klassen von $(\mathfrak A)$ vorkommen, woraus folgt, dass $h=1$ und $b=p^{\varbeta}$ gilt.

$2^{\circ}$.\quad Dass, wenn wir die Klassen $K,B,2B\dotsfour(b-1)B$ mit $(\mathfrak B)$ bezeichnen, sämtliche Kompositionen einer Klasse von $(\mathfrak A)$ mit einer Klasse von $(\mathfrak B)$ zusammen $p^{\alpha+\varbeta}$ verschiedene Klassen ergeben. Denn nehmen wir $mA+nB=m^{\prime}A+n^{\prime}B$ und $n=n^{\prime}$ an, so gilt notwendig $m=m^{\prime}$; ist $n>n^{\prime}$, so gilt $(n-n^{\prime})B=(m^{\prime}-m)A$, was unmöglich ist, wenn nicht $n=n^{\prime}$ gilt.

$3^{\circ}$.\quad Dass diese $p^{\alpha+\varbeta}$ verschiedenen Klassen in $(\mathfrak Q)$ enthalten sein werden, was evident ist.

Erschöpfen nun diese $p^{\alpha+\varbeta}$ Klassen die Gruppe $(\mathfrak Q)$, so ist der Satz bewiesen; andernfalls wählen wir eine weitere Klasse von $(\mathfrak Q)$, die nicht unter ihnen enthalten ist, nämlich $C$; wir setzen ihre Periode so weit fort, bis wir zu einer Klasse gelangen, die bereits unter den aus $(\mathfrak A)$ und $(\mathfrak B)$ zusammengesetzten Klassen enthalten ist. Durch eine ähnliche Schlussweise wie zuvor\textsuperscript{'} werden wir beweisen, dass der Exponent dieser Klasse eine Potenz von $p$, $=p^\gamma$, sein muss und dass die Komposition der ersten $p^\gamma$ Klassen der Periode von $C$ mit den bereits gefundenen $p^{\alpha+\beta}$ Klassen $p^{\alpha+\beta+\gamma}$ verschiedene Klassen ergibt, die sämtlich in $(\mathfrak Q)$ enthalten sind. Erschöpfen diese Klassen die Gruppe $(\mathfrak Q)$ noch nicht, so behandeln wir in derselben Weise eine vierte Klasse $D$ usw.; und es ist evident, dass, da $(\mathfrak Q)$ aus endlich vielen Klassen besteht, auch diese Operationen enden werden und $n$ gleich einer Potenz von $p$ sein wird.\quad \mbox{Q. E. D.}

\par\bigskip
\pdfbookmark[1]{Satz II}{de-periodes-theoreme-II}
\textsc{Satz. II.}\quad\emph{Wird die Anzahl aller Klassen des Hauptgeschlechts durch $a^\alpha b^\beta c^\gamma$ usw. ausgedrückt, wobei $a,b,c$ verschiedene Primzahlen bezeichnen, so gibt es in diesem Geschlecht $a^\alpha,b^{\varbeta},c^\gamma$ usw. Klassen, die, jeweils zur Potenz $a^\alpha,b^{\varbeta},c^\gamma$ usw. erhoben, die Hauptklasse ergeben.}

\emph{Beweis}\quad Es seien $A,A^{\prime},A^{\prime\prime}$ usw. sämtliche Klassen, die, zur Potenz $a^\alpha$ erhoben, $K$ ergeben, und $(\mathfrak A)$ ihre Gesamtheit; ebenso $B,B^{\prime},B^{\prime\prime}$ usw. $(\mathfrak B)$, $C,C^{\prime},C^{\prime\prime}$, $(\mathfrak C)$ usw. usw. Ich behaupte, dass aus der Komposition aller Klassen von $(\mathfrak A)$ mit allen Klassen von $(\mathfrak B)$ mit allen Klassen von $(\mathfrak C)$ usw. Klassen hervorgehen, die voneinander verschieden sind. Denn ist $A+B+C\dots=A^{\prime}+B^{\prime}+C^{\prime}\dots$ usw., so erhalten wir, wenn wir $A-A^{\prime}=A^{\prime\prime}$, $B-B^{\prime}=B^{\prime\prime}$ usw. setzen,
\[
A^{\prime\prime}+B^{\prime\prime}+C^{\prime\prime}\text{ usw.}=K
\]
also, wenn wir zur Potenz $b^\beta c^\gamma$ usw. erheben, $(b^\beta c^\gamma\dots)A^{\prime\prime}=K$, woraus leicht
\SourceLeaf{278}
$A^{\prime\prime}=K$ und $A=A^{\prime}$ folgt, und ebenso gilt $B=B^{\prime}$, $C=C^{\prime}$ usw. Es sei die Gesamtheit dieser Klassen $=(S)$. Ferner ist klar, dass alle diese Klassen zum Hauptgeschlecht gehören werden. Schließlich kann es im Hauptgeschlecht keine Klasse geben, die nicht in $(S)$ enthalten ist. Es sei\ .\ .\ .
\BookRule{.34\textwidth}

\par\bigskip
\pdfbookmark[1]{Bemerkung}{de-periodes-bemerkung}
\begin{center}\textsc{Bemerkung.}\end{center}
\begingroup\small
Dieses 1801 geschriebene Fragment bezieht sich auf Disq. Arithm., Artikel~306, \textsc{ix}. Das Wort \emph{dignité} wird hier in einem sonst nicht üblichen Sinn gebraucht.
\begin{flushright}\textsc{Stern}.\end{flushright}
\endgroup
\BookRule{.34\textwidth}

\clearpage
\SourceLeaf{279}
\GaussNewcommand{\BookRunningTitle}{Klassenanzahl und Determinante}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{de-nexus-prior-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\pdfbookmark[0]{Klassenanzahl und Determinante. I}{de-nexus-prior}\hypertarget{de-nexus-prior}{}\zlabel{de-nexus-prior}
\begin{center}
[I.]\par\medskip
\Large\bfseries ÜBER DEN ZUSAMMENHANG ZWISCHEN DER ANZAHL DER KLASSEN, IN DIE BINÄRE QUADRATISCHE FORMEN ZERFALLEN, UND IHRER DETERMINANTE.\par\medskip
\normalsize ERSTE ABHANDLUNG\par\medskip
DER KÖNIGLICHEN GESELLSCHAFT VORGELEGT \mbox{1834\ .\ .\ .\ .}
\end{center}
\BookRule{.18\textwidth}

\Article{1}
Dreiunddreißig Jahre sind nun vergangen, seit wir die Prinzipien des bemerkenswerten Zusammenhangs entdeckten, dem diese Abhandlung gewidmet ist, wie schon am Schluss der \emph{Untersuchungen über höhere Arithmetik} angekündigt wurde. Andere Beschäftigungen hatten uns jedoch lange von dieser Untersuchung abgehalten, bis wir in jüngerer Zeit zu ihr zurückkehren und sie durch neue Bemühungen erweitern konnten. Da aber dieser neue Teil der höheren Arithmetik den Umfang einer einzigen Abhandlung übersteigt, soll diese erste den Formen mit negativen Determinanten gewidmet sein; die Formen mit positiven Determinanten, die eine ganz eigene Behandlung erfordern, müssen einer anderen Abhandlung vorbehalten bleiben.

\Article{2}
Die Grundlage des ganzen Gegenstands bildet eine besondere Untersuchung über die Anzahl aller Kombinationen ganzzahliger Werte, die zwei unbestimmte ganze Zahlen $x,y$ innerhalb eines vorgeschriebenen Bereichs annehmen. Offenbar lässt sich diese Aufgabe auch geometrisch darstellen, indem man die Anzahl der \emph{komplexen Zahlen} ermittelt, deren Darstellung in eine vorgeschriebene Figur fällt. Die Beschaffenheit der Figur hängt von der Beschaffenheit der sie umgebenden Linie ab und somit entweder von einer einzigen Gleichung zwischen den Koordinaten $x,y$ (wenn der Rand eine in sich zurückkehrende Kurve ist) oder von mehreren solchen
\SourceLeaf{280}
Gleichungen (wenn er .aus mehreren gekrümmten oder geraden Teilen besteht); dabei bleibt es unserer Wahl überlassen, ob wir Punkte, die komplexen ganzen Zahlen entsprechen und etwa auf dem Rand selbst liegen, mitzählen oder ausschließen wollen.

\Needspace{5\baselineskip}
Bei der analytischen Darstellung der Aufgabe lassen sich diese Begrenzungsbedingungen stets so ausdrücken, dass eine oder mehrere gegebene Funktionen der Variablen $x,y$, nämlich $P,Q,R$ usw., positive oder nichtnegative Werte annehmen müssen (je nachdem, ob der Wert $0$ ausgeschlossen oder zugelassen wird).

Ist beispielsweise die vorgeschriebene Figur ein Kreis mit dem Radius \mbox{$=\surd A$}, und liegt sein Mittelpunkt in einem Punkt, der einer komplexen ganzen Zahl entspricht, so lautet die analytische Bedingung, dass $A-xx-yy$ nicht negativ ist, sofern wir, was wir immer voraussetzen werden, die auf dem Rand selbst liegenden Punkte beibehalten wollen. Ist die Figur ein Dreieck, so müssen die drei linearen Funktionen $ax+by+c$, $a^{\prime}x+b^{\prime}y+c^{\prime}$, $a^{\prime\prime}x+b^{\prime\prime}y+c^{\prime\prime}$ nichtnegative Werte haben, und ebenso in anderen Fällen.

\Article{3}
Eine \emph{exakte} Lösung der Aufgabe muss im Allgemeinen so vorgehen, dass zunächst aus der Beschaffenheit der Bedingungen die eine Variable, beispielsweise $x$, auf Grenzen beschränkt wird, zwischen denen die einzelnen ganzzahligen Werte nacheinander durchlaufen werden. Es ist zu ermitteln, wie viele ganzzahlige Werte der anderen Variablen $y$ jedem davon entsprechen; diese Anzahlen sind dann zusammenzuzählen. In besonderen Fällen wird es meist besondere Verfahren geben, um die Arbeit abzukürzen.

Ist die Figur beispielsweise wie oben ein Kreis mit dem Radius \mbox{$=\surd A$}, so sei $r$ die nächstkleinere ganze Zahl unterhalb von $\surd A$ oder $\surd A$ selbst, falls $A$ ein Quadrat ist. Ebenso seien $r^{\prime},r^{\prime\prime},r^{\prime\prime\prime}$ usw. $r^{(r)}$ die nächstkleineren ganzen Zahlen unterhalb von $\surd(A-1)$, $\surd(A-4)$, $\surd(A-9)$ usw. bis zu $\surd(A-rr)$. Dann ist die gesuchte Anzahl
\[
\begin{aligned}
&=2r+1+2(2r^{\prime}+1)+2(2r^{\prime\prime}+1)+2(2r^{\prime\prime\prime}+1)+\text{usw.}\\
&=1+4r+4r^{\prime}+4r^{\prime\prime}+4r^{\prime\prime\prime}+\text{usw.}+4r^{(r)}
\end{aligned}
\]

In diesem Beispiel ist die folgende Methode kürzer. Es sei $q$ die nächstkleinere ganze Zahl unterhalb von $\surd\tfrac12 A$ (oder dieser gleich, falls sie ganzzahlig ist); ferner seien $r^{(q+1)}$, $r^{(q+2)}$, $r^{(q+3)}$ usw. die nächstkleineren ganzen Zahlen unterhalb von $\surd(A-(q+1)^2)$, $\surd(A-(q+2)^2)$, $\surd(A-(q+3)^2)$ usw. bis zu $\surd(A-rr)$. Dann ist die gesuchte Anzahl
\[
=4qq+1+4r+8(r^{(q+1)}+r^{(q+2)}+r^{(q+3)}+\text{usw.}+r^{(r)})
\]

\SourceLeaf{281}
Nach dieser Formel wurden die folgenden Anzahlen ermittelt:
\[
\begin{array}{r|r||r|r||r|r}
A&&A&&A&\\\hline
100&317&1000&3149&10000&31417\\
200&633&2000&6293&20000&62845\\
300&949&3000&9425&30000&94237\\
400&1257&4000&12581&40000&125629\\
500&1581&5000&15705&50000&157093\\
600&1885&6000&18853&60000&188453\\
700&2209&7000&21993&70000&219901\\
800&2521&8000&25137&80000&251305\\
900&2821&9000&28269&90000&282697\\
1000&3149&10000&31417&100000&314197
\end{array}
\]

\Article{4}
Für unser Vorhaben ist keine exakte Bestimmung erforderlich, sondern die Suche nach einem Ausdruck, der sich der genauen Anzahl beliebig weit nähern kann, während die Grenzen ins Unendliche erweitert werden. Da dies aber etwas Unbestimmtes enthält, müssen wir die Sache zunächst genauer darlegen.

Wir nehmen also an, dass die Funktionen $P,Q,R$ usw. außer den Variablen $x,y$ ein konstantes Element $k$ enthalten, sodass die einzelnen $P,Q,R$ usw. homogene Funktionen der drei Größen $x,y,k$ sind. Die durch die Gleichungen $P=0,Q=0,R=0$ usw. bestimmte Figur hängt damit von $k$ ab, und zwar entsprechen verschiedenen Werten von $k$ ähnliche und bezüglich des Koordinatenursprungs ähnlich gelegene Figuren; entsprechende lineare Abmessungen sind den Werten von $k$, die Flächeninhalte den Werten von $kk$ proportional. Bezeichnen wir nun die Anzahl der Punkte innerhalb der Figur mit $M$, ihren Flächeninhalt mit $V$, so müssen offenbar $M$ und $V$ mit wachsendem $k$ wachsen; wächst $k$ ins Unendliche, so nähern sich $M$ und $V$ dem Verhältnis der Gleichheit beliebig weit. Oder, wenn du elementare Klarheit verlangst: Ist eine Größe $\lambda$ gegeben, wie klein sie auch sei, so lässt sich stets eine solche Grenze angeben, dass für jeden Wert von $k$, der diese Grenze übersteigt, $\frac MV$ sicher zwischen $1-\lambda$ und $1+\lambda$ liegen muss. Nach der üblichen Ausdrucksweise darf man dies so angeben: Es wird $M=V$ für einen unendlichen \mbox{Wert von $k$}.

In unserem Beispiel gilt die erforderliche Bedingung, wenn wir $k=\surd A$ setzen, und die Kurve wird ein Kreis, dessen Flächeninhalt $=\pi A$, wobei $\pi$ den halben Umfang eines Kreises mit dem Radius $=1$ bezeichnet. Die oben angegebenen Zahlen lassen die Konvergenz deutlich erkennen.

\SourceLeaf{282}
Wenn es übrigens der Mühe wert wäre, könnten wir den Beweis dieses Satzes leicht mit der Strenge der Alten durchführen; an dieser Stelle haben wir ihn jedoch lieber unterdrückt und eilen zu schwierigeren Dingen weiter.

\Article{5}
In dieser Abhandlung wird der Rand durch eine \emph{einzige} Gleichung der Form $axx+2bxy+cyy=A$ ausgedrückt, wobei $a,b,c$ ganze Zahlen sind und $bb-ac$ eine negative Zahl ist, die wir $=-D$ setzen. Offenbar ist die die Figur begrenzende Kurve eine Ellipse, und es ist leicht zu sehen, dass die Quadrate der Halbachsen die Wurzeln der Gleichung
\[
(ac-bb)qq-(a+c)Aq+AA=0\quad\text{oder}\quad
=A\left(\frac{a+c\pm\surd(4bb+(a-c)^2)}{2(ac-bb)}\right)
\]
sind.

Das Produkt dieser Wurzeln ist $\frac{AA}{ac-bb}=\frac{AA}D$, also der Flächeninhalt der Ellipse $=\frac{\pi A}{\surd D}$. Daraus folgt, dass die Anzahl aller Kombinationen ganzzahliger Werte von $x,y$, für die $axx+2bxy+cyy$ den Wert $A$ nicht übersteigt, mit wachsendem $A$ dem Wert $\frac{\pi A}{\surd D}$ immer näher kommt und für unendliches $A$ diesem Wert gleichgesetzt werden muss. Dabei ist offenbar gleichgültig, ob die Kombination $x=0,y=0$ zu den übrigen mitgezählt oder ausgeschlossen wird. Somit ist die gesuchte Anzahl (im letzteren Sinn) nichts anderes als die Summe der Anzahlen der Darstellungen der einzelnen Zahlen $1,2,3\ldots A$ durch die binäre quadratische Form $axx+2bxy+cyy$; und da einige dieser Zahlen durch diese Form überhaupt nicht dargestellt werden können, andere mehr, andere weniger Darstellungen zulassen, ist die Größe $\frac\pi{\surd D}$ als mittlerer Wert der Anzahl der Darstellungen einer unbestimmten positiven Zahl durch eine beliebige Form zu betrachten, deren Determinante $=-D$.

\hypertarget{native-282-nexus6}{}\label{native-282-nexus6}
\Article{6}
Bevor wir die Folgerungen hieraus allgemein untersuchen, erschien es uns zweckmäßig, einige besondere Fälle auszuarbeiten, damit sich die Art der Argumentation leichter verstehen lässt. Greifen wir also zunächst die Form $xx+yy$ wieder auf, für die die Anzahl der Darstellungen einer unbestimmten Zahl den mittleren Wert $=\pi$ erhält. Die Anzahl der tatsächlichen Darstellungen einer gegebenen Zahl lässt sich ohne Schwierigkeit aus den in den Untersuchungen über höhere Arithmetik aufgestellten allgemeinen Prinzipien bestimmen. Bezeichnen wir mit $fA$ die Anzahl der Darstellungen der Zahl $A$, so ist diese $=4$, wenn $A=1$ oder $2$ oder eine Potenz von zwei ist; $=8$, wenn $A$ eine Primzahl der Form $4n+1$ oder das Produkt
\SourceLeaf{283}
einer solchen Primzahl mit einer Potenz von zwei ist; $=0$, wenn $A$ eine Primzahl der Form $4n+3$ oder durch eine solche Primzahl, jedoch nicht durch deren Quadrat teilbar ist; schließlich \emph{allgemein}
\[
\begin{aligned}
\text{entweder}\quad&=4(\alpha+1)(\beta+1)(\gamma+1)\ldots\\
\text{oder}\quad&=0
\end{aligned}
\]
Dabei wird die Zahl $A$ auf die Form $2^\mu Sa^\alpha b^\beta c^\gamma\ldots$ gebracht; $a,b,c$ usw. bezeichnen verschiedene Primzahlen der Form $4n+1$ und $S$ das Produkt der Primzahlen der Form $4n+3$, die ein- oder mehrmals unter den Faktoren der Zahl $A$ vorkommen, falls es solche gibt. Es gilt der erste oder zweite Wert, je nachdem, ob die Zahl $S$ ein Quadrat oder kein Quadrat ist. Somit hängt $fA$ offenbar allein davon ab, wie die Primzahlen $3,5,7,11,13$ usw. unter den Faktoren der Zahl $A$ vorkommen, sodass allgemein
\[
fA=4(3)\pdot(5)\pdot(7)\pdot(11)\pdot(13)\dotsfour
\]
zu setzen ist, wenn wir annehmen, dass die Werte der Zeichen $(3),(5),(7)$ usw. so gewählt werden, dass für eine Primzahl $p$ gilt:

\begin{description}
\item[erstens] $(p)=1$, wenn $p$ die Zahl $A$ nicht teilt
\item[zweitens] $(p)=\alpha+1$, wenn $p$ die Form $4n+1$ hat und $p^\alpha$ die höchste Potenz ist, die $A$ teilt
\item[drittens] $(p)=0$, wenn $p$ die Form $4n+3$ hat und der Exponent der höchsten Potenz von $p$, die $A$ teilt, ungerade ist; schließlich
\item[viertens] $(p)=1$, wenn $p$ die Form $4n+3$ hat und der Exponent der höchsten Potenz von $p$, die $A$ teilt, gerade ist.
\end{description}
Offenbar ist der erste Fall im zweiten und vierten enthalten.

Auf diese Weise verlaufen die Glieder der Folge $f1,f2,f3,f4$ usw. sehr unregelmäßig, obwohl sich der mittlere Wert $=\pi$ umso genauer ergeben muss, je mehr Glieder genommen werden. Die Summe $f1+f2+f3+\ldots+fA$ bezeichnen wir mit $FA$.

\Article{7}
Setzen wir nun allgemein $fm+f3m=f^{\prime}m$, so erkennt man leicht, dass
\[
f^{\prime}A=4(5)\pdot(7)\pdot(11)\pdot(13)\ldots
\]
\SourceLeaf{284}
gilt, das heißt, $f^{\prime}A$ wird von der Beziehung von $A$ zum Teiler $3$ unabhängig sein, sodass die Unregelmäßigkeit der Folge $f^{\prime}1,f^{\prime}2,f^{\prime}3,f^{\prime}4,f^{\prime}5,f^{\prime}6$ usw. sowohl später beginnt als auch viel geringer ist. Setzen wir ferner
\[
f^{\prime}1+f^{\prime}2+f^{\prime}3+f^{\prime}4+\text{usw.}+f^{\prime}m=F^{\prime}m
\]
so gilt
\[
\begin{aligned}
F^{\prime}3A&=F3A+f3+f6+f9+\ldots+f9A\\
&=F3A+FA
\end{aligned}
\]
Daraus folgt leicht, dass für ins Unendliche wachsendes $A$
\[
F^{\prime}3A=4\pi A
\]
\begingroup\emergencystretch=1em\displaywidowpenalty=0
zu setzen ist, oder dass der mittlere Wert der Glieder der Folge\hfil\break
\mbox{$f^{\prime}1,f^{\prime}2,f^{\prime}3,f^{\prime}4$ usw.}
\[
=\tfrac43\pi
\]
ist.
\par\endgroup

Ebenso ergibt sich, wenn wir allgemein $-f^{\prime}m+f^{\prime}5m=f^{\prime\prime}m$ setzen,
\[
f^{\prime\prime}A=4(7)(11)(13)\ldots
\]
das heißt, aus der neuen Folge $f^{\prime\prime}1,f^{\prime\prime}2$ usw. verschwinden die Schwankungen, die von der Beziehung zur Zahl $5$ abhängen. Setzen wir die Summe
\[
f^{\prime\prime}1+f^{\prime\prime}2+f^{\prime\prime}3+\ldots+f^{\prime\prime}m=F^{\prime\prime}m
\]
so gilt
\[
F^{\prime\prime}5m=-F^{\prime}m+F^{\prime}5m
\]
woraus folgt, dass für ins Unendliche wachsendes $m$
\[
F^{\prime\prime}5m=\tfrac43\pi\pdot4m
\]
zu setzen ist, oder dass der mittlere Wert der Glieder der Folge $=\tfrac43\pdot\tfrac45\pi$ ist.

Gehen wir in derselben Weise weiter, indem wir neue Folgen bilden und dabei nacheinander die Faktoren $(7),(11),(13),(17)$ usw. entfernen, so nähern sich diese immer mehr der Unveränderlichkeit, und ihre mittleren Werte erhalten nacheinander die neuen Faktoren $\tfrac87,\tfrac{12}{11},\tfrac{12}{13},\tfrac{16}{17},\tfrac{20}{19}$ usw. Die Nenner sind dabei die Primzahlen in ihrer natürlichen Reihenfolge, die Zähler dagegen um eins größer oder kleiner, je nachdem, ob jene die Form $4n-1$ oder ${}^{.}4n+1$ haben. Da nun bei Fortsetzung dieses Verfahrens ins Unendliche der konstante Wert
\SourceLeaf{285}
$4$ dem mittleren Wert immer näher kommen muss, erhalten wir
\[
4=\pi\pdot\tfrac43\pdot\tfrac45\pdot\tfrac87\pdot\tfrac{12}{11}\pdot\tfrac{12}{13}\ldots\text{ bis ins Unendliche}
\]
oder
\[
\pi=4\pdot\frac3{3+1}\pdot\frac5{5-1}\pdot\frac7{7+1}\pdot\frac{11}{11+1}\pdot\frac{13}{13-1}\ldots
\]
Entwickelt man die einzelnen Brüche in unendliche Reihen,
\begingroup\postdisplaypenalty=10000
\[
\begin{aligned}
\frac3{3+1}&=1-\frac13+\frac19-\frac1{27}+\ldots\\
\frac5{5-1}&=1+\frac15+\frac1{25}+\frac1{125}+\ldots\\
\frac7{7+1}&=1-\frac17+\frac1{49}-\frac1{343}+\ldots\\
&\text{usw.}
\end{aligned}
\]
so lässt sich das Produkt leicht in
\endgroup
\[
1-\tfrac13+\tfrac15-\tfrac17+\tfrac19-\tfrac1{11}+\tfrac1{13}\dotsfour
\]
entwickeln; die Summe dieser Reihe ist bekanntlich $=\tfrac14\pi$. Tatsächlich hatte der berühmte \textsc{Euler} schon vor langer Zeit auf umgekehrtem Weg hieraus die Gleichheit zwischen $\tfrac14\pi$ und dem unendlichen Produkt $\tfrac43\pdot\tfrac45\pdot\tfrac87\ldotp\ldotp$ hergeleitet (\emph{Introd. in analys. inf.}, Bd. I, Kap. xv, Artikel~285).

\clearpage
\Article{8}
Betrachten wir an zweiter Stelle die Form $xx+2yy$, für die die Anzahl der Darstellungen einer unbestimmten Zahl den mittleren Wert $=\frac\pi{\surd2}$ haben wird. Bezeichnen wir mit $fA$ die Anzahl der Darstellungen einer gegebenen Zahl $A$ durch diese Form, so ist diese $=2$ für $A=1$ oder $A=2$ oder immer dann, wenn $A$ eine Potenz von zwei ist; ferner $fA=4$, wenn $A$ eine der Primzahlen ist, deren quadratischer Rest $-2$ ist, also eine der Formen $8k+1,8k+3$, etwa $A=3,11,17,19,41,43$ usw.; schließlich $fA=0$, wenn $A$ eine Primzahl ist, deren quadratischer Nichtrest $-2$ ist, etwa aus der Folge $5,7,13,23,29,31$ usw., also entweder der Form $8k+5$ oder der Form $8k+7$. Allgemein ist jedoch
\[
\begin{aligned}
\text{entweder}\quad fA&=2(\alpha+1)(\beta+1)(\gamma+1)\ldots\\
\text{oder}\quad fA&=0
\end{aligned}
\]
zu setzen. Dabei wird die Zahl $A$ auf die Form $2^\mu Sa^\alpha b^\beta c^\gamma\ldots$ gebracht; $a,b,c$ usw. bezeichnen verschiedene Primzahlen der Formen $8k+1,8k+3$, dagegen $S$ das Produkt der
\SourceLeaf{286}
übrigen Zahlen (der Formen $8k+5,8k+7$), falls solche unter den Faktoren der Zahl $A$ vorkommen. Es gilt der erste oder zweite Wert, je nachdem, ob $S$ ein Quadrat oder kein Quadrat ist. Durch ganz ähnliche Schlussfolgerungen wie im vorigen Artikel gehen wir nun von der Folge $f1,f2,f3,f4,f5$ usw., also $2,2,4,2,0,2$ usw., nacheinander zu anderen über, die immer länger \emph{konstant} bleiben. Ihre \emph{mittleren} Werte sind nacheinander $\frac\pi{\surd2}$, $\frac\pi{\surd2}\pdot\frac23$, $\frac\pi{\surd2}\pdot\frac23\pdot\frac65$, $\frac\pi{\surd2}\pdot\frac23\pdot\frac65\pdot\frac87$ usw.; wir gehen dabei so vor, dass wir zu der Gleichung
\[
2=\frac\pi{\surd2}\pdot\frac23\pdot\frac65\pdot\frac87\pdot\frac{10}{11}\pdot\frac{14}{13}\pdot\frac{16}{17}\pdot\frac{18}{19}\ldots
\]
gelangen, in der die Nenner die natürliche Folge der Primzahlen bilden, die Zähler dagegen um eins kleiner sind, wenn die Nenner die Form $8k+1$ oder $8k+3$ haben, und um eins größer, wenn die Nenner die Form $8k+5$ oder $8k+7$ haben.
\BookRule{.30\textwidth}

\clearpage
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{de-nexus-second-prior-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\pdfbookmark[0]{Klassenanzahl und Determinante. II}{de-nexus-second-prior}\hypertarget{de-nexus-second-prior}{}\zlabel{de-nexus-second-prior}
\begin{center}
[II.]\par\medskip
\Large\bfseries ÜBER DEN ZUSAMMENHANG ZWISCHEN DER ANZAHL DER KLASSEN, IN DIE BINÄRE QUADRATISCHE FORMEN ZERFALLEN, UND IHRER DETERMINANTE.\par\medskip
\normalsize ERSTE ABHANDLUNG\par\medskip
DER KÖNIGLICHEN GESELLSCHAFT VORGELEGT 1837\ .\ .\ .
\end{center}
\BookRule{.18\textwidth}

\Article{1}
Sechsunddreißig Jahre sind vergangen, seit die Prinzipien des bemerkenswerten Zusammenhangs entdeckt wurden, der in dieser Abhandlung behandelt werden soll, wie schon am Schluss der \emph{Untersuchungen über höhere Arithmetik} angekündigt wurde. Andere Beschäftigungen hatten die Aufmerksamkeit jedoch lange von dieser Untersuchung abgelenkt, bis es in jüngerer Zeit gelang, zu ihr zurückzukehren und sie durch neue Bemühungen zu erweitern. Da aber dieser neue Teil der höheren Arithmetik den Umfang einer einzigen Abhandlung übersteigt, soll diese erste den Formen mit negativen Determinanten gewidmet sein; die Formen mit positiven Determinanten, die eine ganz eigene Behandlung erfordern, bleiben einer anderen Abhandlung vorbehalten.

\SourceLeaf{287}
\Article{2}
Für unser Vorhaben wird ein Satz benötigt, der an sich zwar arithmetisch ist, dessen Wesen sich jedoch bequemer und deutlicher durch Überlegungen in geometrischer Form vor Augen führen lässt.

Ist in einer unbegrenzten Ebene eine durch eine beliebige Linie begrenzte Figur gegeben, so lässt sich ihr Flächeninhalt näherungsweise bestimmen, indem man die Ebene in Quadrate teilt und sowohl diejenigen zählt, die ganz innerhalb der Figur liegen, als auch diejenigen, die von ihrem Rand geschnitten werden. Offenbar ergibt sich ein kleinerer oder größerer Flächeninhalt als der wahre, je nachdem, ob die letzteren Quadrate weggelassen oder zu den ersteren hinzugezählt werden. Will man aber die letzteren, auf dem Rand liegenden Quadrate nach irgendeiner Regel teils ausschließen, teils mitzählen, so kann der Fehler positiv oder negativ sein; er muss jedoch kleiner sein als der gesamte Flächeninhalt aller Randquadrate. Je kleiner man die Quadrate wählt, desto genauer wird der Flächeninhalt auf diese Weise bestimmt. Man kann eine solche Annäherung unbegrenzt fortsetzen oder die Quadrate so klein wählen, dass der Fehler kleiner als jede gegebene Größe wird. Obwohl dies schon an sich einleuchtend erscheinen mag, werden wir es dennoch nicht verschmähen, es durch einen strengen Beweis abzusichern.

Zwei Quadrate können entweder einen Eckpunkt, zwei oder keinen gemeinsam haben; im ersten und zweiten Fall sollen sie benachbart, im dritten disjunkt heißen. Offenbar können höchstens vier Quadrate sämtlich einander benachbart sein; daher müssen sich unter je fünf verschiedenen Quadraten mindestens zwei disjunkte finden. Da nun der Abstand zwischen zwei Punkten in disjunkten Quadraten nicht kleiner sein kann als die Seitenlänge der Quadrate, die wir mit $a$ bezeichnen wollen, ist klar: Geht ein Punkt von einer beliebigen Stelle eines Quadrats aus, durchquert dann ein zweites, drittes und viertes und gelangt schließlich zu einem fünften, so ist die Länge seines Weges sicher nicht kleiner als $a$. Aus demselben Grund kann, wenn die Linie immer weitere Quadrate durchläuft, der Teil zwischen dem fünften und neunten sowie zwischen dem neunten und dreizehnten usw. nicht kleiner als $a$ sein. Wir schließen daher leicht, dass eine beliebige in sich zurückkehrende Linie, die insgesamt $n$ verschiedene Quadrate berührt hat, sicher nicht kürzer als $\frac{(n-4)a}4$ sein kann. Umgekehrt kann also eine geschlossene Linie der Länge $=l$ sicher nicht mehr als $4+\frac{4l}a$ verschiedene Quadrate berührt haben. Da deren Flächeninhalt $=4aa+4al$ bei unbegrenzt abnehmendem $a$ kleiner als jede gegebene Größe werden kann, gilt dies umso mehr für den Fehler der oben besprochenen Flächenbestimmung.

\SourceLeaf{288}
\Article{3}
Die Regel für die Zulassung oder den Ausschluss der auf dem Rand der Figur liegenden Quadrate ließe sich auf viele verschiedene Arten festlegen. Am einfachsten scheint es jedoch, nur die Lage des Mittelpunkts jedes Quadrats zu beachten: Quadrate, deren Mittelpunkte innerhalb der Figur liegen, werden zugelassen, diejenigen, deren Mittelpunkte außerhalb liegen, ausgeschlossen. Schließlich bleibt es unserer Wahl überlassen, ob Mittelpunkte, die etwa auf dem Rand selbst liegen, den inneren oder den äußeren zugerechnet werden sollen. Anstelle der Mittelpunkte könnten wir auch beliebige andere Punkte nehmen, die in den einzelnen Quadraten jeweils dieselbe relative Lage haben.

Damit kommt es darauf an, sich in der Ebene Punkte in gleichen Abständen auf ebenfalls gleich weit voneinander entfernten Geraden so verteilt zu denken, dass sie Quadrate bilden. Nach dem Satz des vorigen Artikels können wir dann behaupten, dass die Anzahl der in der Figur enthaltenen Punkte, multipliziert mit dem Quadrat des Abstands zweier nächster Punkte, dem Flächeninhalt der Figur beliebig nahe kommt, sofern jener Abstand nur hinreichend klein gewählt wird; oder, nach der gewöhnlichen Ausdrucksweise, dass dieses Produkt den Flächeninhalt angibt, wenn der Abstand unendlich klein ist.

\Article{4}
Die durch die folgende Gleichung zwischen den rechtwinkligen Koordinaten $p,q$ ausgedrückte Kurve,
\[
app+2bpq+cqq=1
\]
ist ein Kegelschnitt, und zwar eine Ellipse, wenn $a,c$ sowie $ac-bb$ positive Größen sind. Der von dieser Ellipse eingeschlossene Flächeninhalt ergibt sich zu $\pdot=\frac\pi{\surd(ac-bb)}$. Der Wert von $app+2bpq+cqq$ ist außerhalb der Ellipse überall größer als $1$, innerhalb kleiner als $1$ und nirgends negativ.

Man denke sich ein .System von Punkten in der Ebene der Ellipse so verteilt, dass sie Quadrate bilden, deren Seiten $=\lambda$ den Koordinatenachsen parallel sind. Dabei ist es gleichgültig, ob der Koordinatenursprung, also der Mittelpunkt der Ellipse, mit einem dieser Punkte zusammenfällt oder nicht. Die Anzahl der Punkte innerhalb der Ellipse, einschließlich etwa auf dem Rand selbst liegender Punkte, sei $=m$. Dann ist nach dem Satz des vorigen Artikels $\frac\pi{\surd(ac-bb)}$ der Grenzwert von $m\lambda\lambda$, dem diese Größe bei unbegrenzt abnehmendem $\lambda$ beliebig nahe kommt.

Nehmen wir an, dass der Koordinatenursprung mit einem Punkt des Systems zusammenfällt, so sind, wenn wir $p=\lambda x,q=\lambda y$ setzen, offenbar für die einzelnen Punkte des Systems $x$ und $y$ ganze Zahlen; umgekehrt entspricht jede Kombination ganzzahliger Werte der Größen
\SourceLeaf{289}
$x,y$ einem Punkt des Systems. Die Zahl $m$ ist daher nichts anderes als die Anzahl aller Kombinationen ganzzahliger Werte von $x,y$, für die $F$ nicht größer als $M$ wird, wenn wir der Kürze wegen die Funktion oder quadratische Form $axx+2bxy+cyy$ mit $F$ und die Größe $\frac1{\lambda\lambda}$ mit $M$ bezeichnen. Die Determinante dieser Form ist $bb-ac$; dafür schreiben wir $-D$. Unser Satz ist nun folgendermaßen auszusprechen.

\textsc{Satz I.}\quad\emph{Die Anzahl $m$ aller Kombinationen ganzzahliger Werte der Unbestimmten $x,y$, für die der Wert einer Form mit negativer Determinante $-D$ die Grenze $M$ nicht überschreitet, wird $=\frac{\pi M}{\surd D}$, zwar näherungsweise, doch mit unbegrenzt zunehmender Annäherung, während $M$ ins Unendliche wächst. Es braucht kaum darauf hingewiesen zu werden, dass die unbegrenzte Annäherung hier, und ebenso im Folgenden, nicht so zu verstehen ist, als ob die Differenz zwischen $\frac{\pi M}{\surd D}$ und $m$ selbst unbegrenzt abnähme. Vielmehr nähert sich das Verhältnis dieser Größen unbegrenzt der Gleichheit; das heißt, $\frac{\pi M}{m\surd D}-1$ nimmt unbegrenzt ab.}

\Needspace{13\baselineskip}
\Article{5}
Um die Auszählung tatsächlich auszuführen, kann man für die einzelnen ganzzahligen Werte von $x$ zwischen den Grenzen $-\surd\frac{cM}D$ und $+\surd\frac{cM}D$ die beiden Werte von $y$ berechnen, die $F=M$ entsprechen; daraus ergibt sich unmittelbar die Anzahl der dazwischenliegenden ganzen Zahlen. Da diese Anzahl für entgegengesetzte Werte von $x$ dieselbe ist, ersparen wir uns nahezu die Hälfte der Arbeit. Man kann auch die Werte von $x$ zählen, die den einzelnen Werten von $y$ zwischen den Grenzen $-\surd\frac{aM}D$ und $+\surd\frac{aM}D$ entsprechen. Durch eine geeignete Verbindung beider Methoden lässt sich die Arbeit weiter verringern; wir führen dies hier jedoch nicht ausführlicher aus. Es möge genügen, einiges zum einfachsten Fall hinzuzufügen.

Die Form sei $F=xx+yy$, also die Kurve ein Kreis; ferner seien $r,r^{\prime},r^{\prime\prime},r^{\prime\prime\prime}\ldots r^{(r)}$ die nächstkleineren ganzen Zahlen unterhalb von
\[
\surd M,\quad\surd(M-1),\quad\surd(M-4),\quad\surd(M-9)\ldots\surd(M-rr)
\]
oder diese Größen selbst, falls sich unter ihnen ganze Zahlen befinden. Dann ist die gesuchte Anzahl
\[
\begin{aligned}
m&=2r+1+2(2r^{\prime}+1)+2(2r^{\prime\prime}+1)+2(2r^{\prime\prime\prime}+1)+\text{usw.}+2(2r^{(r)}+1)\\
&=1+4r+4r^{\prime}+4r^{\prime\prime}+4r^{\prime\prime\prime}+\text{usw.}+4r^{(r)}
\end{aligned}
\]

Dasselbe erreichen wir jedoch schneller, indem wir mit $q$ die nächstkleinere ganze Zahl
\SourceLeaf{290}
unterhalb von $\surd\tfrac12 M$ bezeichnen (oder diese Größe selbst, wenn sie ganzzahlig ist) und die Formel
\[
m=4qq+1+4r+8(r^{(q+1)}+r^{(q+2)}+r^{(q+3)}+\text{usw.}+r^{(r)})
\]
verwenden. Auf diese Weise wurden die folgenden Anzahlen ermittelt.
\[
\begin{array}{r|r||r|r||r|r}
M&m&M&m&M&m\\\hline
100&317&1000&3149&10000&31417\\
200&633&2000&6293&20000&62845\\
300&949&3000&9425&30000&94237\\
400&1257&4000&12581&40000&125629\\
500&1581&5000&15705&50000&157093\\
600&1885&6000&18853&60000&188453\\
700&2209&7000&21993&70000&219901\\
800&2521&8000&25137&80000&251305\\
900&2821&9000&28269&90000&282697\\
1000&3149&10000&31417&100000&314197
\end{array}
\]

\Needspace{14\baselineskip}
\Article{6}
Dem Satz des Artikels 4 geben wir auf folgende Weise größere Allgemeinheit.

\textsc{Satz II.}\quad\emph{Sollen nicht alle Kombinationen ganzzahliger Werte von $x,y$, für die $F$ den Wert $M$ nicht überschreitet, gesammelt werden, sondern nur diejenigen in bestimmten Abständen, nämlich diejenigen, bei denen $x$ einer gegebenen Zahl $G$ zu einem gegebenen Modul $g$ und $y$ einer gegebenen Zahl $H$ zu einem gegebenen Modul $h$ kongruent ist, so wird die Anzahl $m^{\prime}$ dieser Kombinationen näherungsweise durch $\frac{\pi M}{gh\surd D}$ ausgedrückt, mit unbegrenzt zunehmender Annäherung, während $M$ ins Unendliche wächst.}

Setzen wir nämlich $x=gx^{\prime}+G,y=hy^{\prime}+H$, so ist klar, dass $m^{\prime}$ die Anzahl aller Kombinationen ganzzahliger Werte von $x^{\prime},y^{\prime}$ ist, für die
\[
agg(x^{\prime}+\tfrac Gg)^2+2bgh(x^{\prime}+\tfrac Gg)(y^{\prime}+\tfrac Hh)+chh(y^{\prime}+\tfrac Hh)^2
\]
den Wert $M$ nicht überschreitet. Denken wir uns also ein Punktesystem in der Ebene wie in Artikel 4 verteilt, jedoch so, dass nicht der Koordinatenursprung, sondern der Punkt mit den Koordinaten $p=\frac{G\lambda}g,q=\frac{H\lambda}h$ mit einem Punkt des Systems zusammenfällt, so drückt $m^{\prime}$ die Anzahl der Punkte innerhalb der
\SourceLeaf{291}
Ellipse aus, deren Gleichung
\[
aggpp+2bghpq+chhqq=1
\]
ist, wobei etwa auf dem Rand selbst liegende Punkte stets mitgezählt werden. Der Flächeninhalt dieser Ellipse $=\frac\pi{gh\surd(ac-bb)}=\frac\pi{gh\surd D}$ ist der Grenzwert, dem sich das Produkt $m^{\prime}\lambda\lambda=\frac{m^{\prime}}M$ unbegrenzt nähert, wenn $\lambda$ unbegrenzt abnimmt oder $M$ ins Unendliche wächst.

Offenbar umfasst unser Satz auch den Fall, dass nur eine der Unbestimmten $x,y$ in bestimmten Abständen fortschreiten soll, während der Wert der anderen keiner Bedingung unterliegt. Denn dies ist offenbar dasselbe, als wenn entweder $h$ oder $g$ $=1$ gesetzt wird.

\Article{7}
Die bisherigen Ausführungen sind von der Beschaffenheit der Koeffizienten der Form $axx+2bxy+cyy$ unabhängig; von nun an werden wir aber voraussetzen, dass diese Koeffizienten ganzzahlig sind. Damit gibt jede Kombination ganzzahliger Werte von $x,y$ der Form selbst einen ganzzahligen Wert oder entspricht einer Darstellung irgendeiner ganzen Zahl durch diese Form. Daher ist die Gesamtheit aller Kombinationen ganzzahliger Werte von $x,y$, durch die die Form $F=axx+2bxy+cyy$ einen Wert nicht größer als die Grenze $M$ erhält, dieselbe wie die Gesamtheit aller Darstellungen ganzer Zahlen, die die Grenze $M$ nicht überschreiten, also bis zu dieser Grenze einschließlich, falls sie selbst ganzzahlig ist. Bezeichnen wir daher \mbox{der Kürze wegen} die Anzahl der verschiedenen Darstellungen einer bestimmten ganzen Zahl $n$ durch die Form $F$ mit $F(n)$ oder, wenn keine Mehrdeutigkeit zu befürchten ist, einfach mit $Fn$, so ist die oben durch $m$ ausgedrückte Zahl $=F0+F1+F2+F3+\text{usw.}+FM$, und der erste Satz nimmt die folgende Gestalt an.

\textsc{Satz III.}\quad\emph{Die Summe $F0+F1+F2+\text{usw.}+FM$ wird näherungsweise durch $\frac{\pi M}{\surd D}$ ausgedrückt, mit unbegrenzt zunehmender Annäherung, während $M$ ins Unendliche wächst.}

\Article{8}
Es bietet sich an, dem dritten Satz, der die Darstellungen \emph{aller} Zahlen betrifft, einen anderen hinzuzufügen, der nur ungerade Zahlen betrifft. Offenbar können durch die Form $F$ keine ungeraden Zahlen dargestellt werden, wenn $a$ und $c$ beide gerade Zahlen sind; die Untersuchung wird daher auf die drei übrigen Fälle beschränkt.

I. Ist $a$ ungerade und $c$ gerade, so wird eine ungerade Zahl dargestellt, indem man $x$ einen ungeraden Wert gibt, während der Wert von $y$ beliebig bleibt. Satz II
\SourceLeaf{292}
zeigt daher, wenn man $g=2,G=1,h=1$ setzt, dass die Anzahl aller Kombinationen solcher Werte von $x,y$, die der Form einen ungeraden Wert nicht größer als die Grenze $M$ geben, mit unbegrenzter Annäherung durch $\frac{\pi M}{2\surd D}$ ausgedrückt wird, während $M$ ins Unendliche wächst.

II. Ist $a$ gerade und $c$ ungerade, so muss zur Darstellung einer ungeraden Zahl $y$ ungerade sein. Setzen wir daher $g=1,h=2,H=1$, so gelangen wir zum selben Schluss.

III. Sind sowohl $a$ als auch $c$ ungerade, so muss entweder ein ungerader Wert von $x$ mit einem geraden Wert von $y$ oder ein gerader Wert von $x$ mit einem ungeraden Wert von $y$ kombiniert werden, damit sich ein ungerader Wert der Formel ergibt. Für jede der beiden Arten wird die Anzahl aller Kombinationen, für die der Wert der Form die Grenze $M$ nicht überschreitet, mit unbegrenzter Annäherung durch $\frac{\pi M}{4\surd D}$ ausgedrückt. Daher wird die Anzahl aller Kombinationen, die der Form ungerade Werte nicht größer als die Grenze $M$ geben, auch hier mit unbegrenzter Annäherung durch $\frac{\pi M}{2\surd D}$ ausgedrückt.

Da nun die Gesamtheit aller solchen Kombinationen nichts anderes ist als die Gesamtheit aller Darstellungen aller Zahlen $1,3,5,7\ldots M$, wenn $M$ eine ungerade ganze Zahl ist, oder $1,3,5,7\dotsfour M-1$, wenn $M$ gerade ist, haben wir

\begingroup
\setlength{\abovedisplayskip}{3pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{3pt plus 1pt minus 1pt}
\setlength{\abovedisplayshortskip}{3pt plus 1pt minus 1pt}
\setlength{\belowdisplayshortskip}{3pt plus 1pt minus 1pt}
\textsc{Satz IV.}\quad\emph{Die Summe}
\[
F1+F3+F5+F7\ldotp\ldotp+FM\quad\text{oder}\quad F1+F3+F5+F7\ldotp\ldotp+F(M-1)
\]
\emph{(je nachdem, ob $M$ ungerade oder gerade ist) wird mit unbegrenzter Annäherung durch $\frac{\pi M}{2\surd D}$ ausgedrückt, sofern $F$ eine Form ist, in der einer der Koeffizienten $a,c$ oder beide ungerade sind.}
\par\nobreak\begingroup\offinterlineskip\smallskip
\centerline{\rule{.30\textwidth}{.35pt}}\smallskip\endgroup
\endgroup

\clearpage
\par\bigskip\pdfbookmark[0]{Über den Zusammenhang. Fragment III}{de-nexus-fragment-III}\hypertarget{de-nexus-fragment-III}{}\zlabel{de-nexus-fragment-III}\centerline{[III.]}\medskip
Es sei $C$ die Gesamtheit der Repräsentanten sämtlicher Klassen der eigentlich primitiven Formen für die Determinante $-D$. Wir bezeichnen mit $(n)$ die Anzahl aller Darstellungen der Zahl $n$ durch Formen aus der Gesamtheit $C$. Es sei $p$ eine ungerade Primzahl. Dann ist

\SourceLeaf{293}
\[
\begin{aligned}
&1.\quad(pn)=(n)\quad\text{wenn }p\text{ ein Divisor von }D\\
&\left.\begin{aligned}2.\quad(pn)&=(n)+(h)\\3.\quad(pn)&=-(n)+(h)\end{aligned}\right\}
\ \text{wenn }p\text{ Nichtdivisor von }D\\
&\hspace{7em}\left\{\begin{aligned}&\text{Divisor von }xx+D\\&\text{Nichtdivisor von }xx+D\end{aligned}\right.
\end{aligned}
\]
wobei $n=hp^\mu$, $\mu$ beliebig und $h$ nicht durch $p$ teilbar ist.
\[
\begin{aligned}
\text{Im Fall }1.\ \text{ist}\quad&(h)=(ph)=(pph)=(p^3h)\text{ usw.}\\
2.\quad&(ph)=2(h),\ (pph)=3(h),\ (p^3h)=4(h)\text{ usw.}\\
3.\quad&(ph)=0,\ (pph)=(h),\ (p^3h)=0,\ (p^4h)=(h)\text{ usw.}
\end{aligned}
\]
\begin{center}$\ast\qquad\ast$\par$\ast$\end{center}

Aus jeder eigentlich primitiven Klasse für die Determinante $=-D$, deren Anzahl $=\lambda$ ist, sei eine Form ausgewählt; die Gesamtheit dieser Formen sei $L$.

Man bezeichne mit $fA$ die Anzahl sämtlicher Darstellungen der Zahl $A$ durch Formen aus $L$.

Es sei ferner $f(A;p)=f\frac A{p^\alpha}$, wenn $p^\alpha$ die höchste Potenz der Primzahl $p$ ist, die $A$ teilt; ferner $f(A;p,q)=f\frac A{p^\alpha q^\beta}$, wenn $q$ eine andere Primzahl ist, deren höchste $A$ teilende Potenz $=q^\beta$ ist; ebenso $f(A;p,q,r)=f\frac A{p^\alpha q^\beta r^\gamma}$, wenn $r$ eine dritte Primzahl ist, deren höchste $A$ teilende Potenz $r^\gamma$ ist, und so weiter.
\BookRule{.30\textwidth}

\par\bigskip\pdfbookmark[0]{Über den Zusammenhang. Fragment IV}{de-nexus-fragment-IV}\hypertarget{de-nexus-fragment-IV}{}\zlabel{de-nexus-fragment-IV}\centerline{[IV.]}\medskip
Man bezeichne mit $(n)$ die Anzahl der Werte $x$ aus der Gesamtheit
\[
0,1,2,3,4\dotsfour p^n-1
\]
für die $xx-D=xx-ap^\mu$ durch $p^n$ teilbar ist.
\[
\begin{array}{c@{\qquad}cc}
1)\ \mu\text{ ungerade z. B. }=7.&\multicolumn2c{2)\ \mu\text{ gerade z. B. }=6}\\
(1)=1&aNp&aRp\\
(2)=p&(1)=1&(1)=1\\
(3)=p&(2)=p&(2)=p\\
(4)=pp&(3)=p&(3)=p\\
(5)=pp&(4)=pp&(4)=pp
\end{array}
\]

\SourceLeaf{294}
\[
\begin{array}{c@{\qquad}c@{\qquad}c}
(6)=p^3&(5)=pp&(5)=pp\\
(7)=p^3&(6)=p^3&(6)=p^3\\
(8)=0&(7)=0&(7)=2p^3\\
(9)=0&(8)=0&(8)=2p^3\\
\text{usw.}&\text{usw.}&\text{usw.}
\end{array}
\]

\[
\begin{array}{c@{\qquad}c}
\text{Man mache nun}&\text{Dann ist}\\[.4em]
(1)-\dfrac{(2)}p=(1)^{\prime}&fp=(1)^{\prime}\\[.4em]
(2)-\dfrac{(3)}p=(2)^{\prime}&fpp=1+(2)^{\prime}\\[.4em]
(3)-\dfrac{(4)}p=(3)^{\prime}&fp^3=(1)^{\prime}+(3)^{\prime}\\[.4em]
(4)-\dfrac{(5)}p=(4)^{\prime}&fp^4=1+(2)^{\prime}+(4)^{\prime}\\
\text{usw.}&\text{usw.}
\end{array}
\]
Setzt man also $\frac{p-1}p(1+\frac{fp}p+\frac{fpp}{pp}+\frac{fp^3}{p^3}+\text{usw.})=T$, so ist
\[
\begin{aligned}
\frac{p+1}p T&=1+\frac{(1)^{\prime}}p+\frac{(2)^{\prime}}{pp}+\frac{(3)^{\prime}}{p^3}+\frac{(4)^{\prime}}{p^4}+\text{usw.}\\
&=1+\frac{(1)}p=1+\frac1p
\end{aligned}
\]
Also $T=1$
\BookRule{.30\textwidth}

\par\bigskip\pdfbookmark[0]{Über den Zusammenhang. Fragment V}{de-nexus-fragment-V}\hypertarget{de-nexus-fragment-V}{}\zlabel{de-nexus-fragment-V}\centerline{[V.]}\medskip
Die durchschnittliche Anzahl der Klassen\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{[Vgl. \emph{Disquiss. Arithm.}, Artikel 302; die dortige Formel weicht um eine Konstante $\delta$ von der hier im Text vorkommenden ab.]}\endgroup\ in der Nähe der negativen Determinante $-D$ ist näherungsweise
\[
=\frac{\pi\surd D}{4(1+\tfrac1{27}+\tfrac1{125}+\text{usw.})}
\]
Die tatsächliche Anzahl wird durch die folgenden Formeln ausgedrückt. Der Kürze wegen steht dabei $m$ für die durchschnittliche, $M$ für die tatsächliche Anzahl; $p,q$ bezeichnen alle ungeraden Primzahlen, die $D$ nicht teilen, und zwar ersteres die Teiler, letzteres die Nichtteiler von $\square+D$; $r$ die Primzahlen\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{[ungerade.]}\endgroup, die $D$ teilen:

\SourceLeaf{295}
\[
\begin{aligned}
\text{I.}\quad M&=m\ \text{Produkt aus }\frac{p^3+p^2}{p^3-1}\pdot\frac{q^3-q^2}{q^3-1}\pdot\frac{r^3-r}{r^3-1}\\
\text{II.}\quad M&=\frac{\pi\surd D}4\ \text{Produkt aus }\frac{p+1}p\pdot\frac{q-1}q\pdot\frac{rr-1}{rr}\\
\text{III. NB.}\quad M&=\frac{2\surd D}\pi\ \text{Produkt aus }\frac p{p-1}\pdot\frac q{q+1}\\
\text{IV.}\quad M&=\surd\left\{\frac D2\pdot\text{Produkt aus }\frac{p+1}{p-1}\pdot\frac{q-1}{q+1}\pdot\frac{rr-1}{rr}\right\}\\
\text{V.}\quad M&=\frac{2\surd D}\pi\{1\pm\tfrac13\pm\tfrac15\pm\tfrac17\pm\tfrac19\text{ usw.}\}
\end{aligned}
\]
NB. Die Formel III wird unmittelbar aus dem Vergleich der beiden Arten abgeleitet, die darstellbaren Zahlen bis zu einer gewissen Grenze zu zählen.
\BookRule{.30\textwidth}

\par\bigskip\pdfbookmark[0]{Über den Zusammenhang. Fragment VI}{de-nexus-fragment-VI}\hypertarget{de-nexus-fragment-VI}{}\zlabel{de-nexus-fragment-VI}\centerline{[VI.]}\medskip
\textsc{Satz.} Die Anzahl der Klassen, in die alle eigentlich primitiven binären Formen mit der negativen Determinante $-D$\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{[eingeteilt werden.]}\endgroup, ist gleich
\[
\frac\pi4\times\surd D\times\text{Produkt aus }\frac{p-1}p\frac{q+1}q\times\frac{rr-1}{rr}
\]
wobei bezeichnet:
\begin{description}
\item[$p$] alle Primzahlen\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{[ungerade.]}\endgroup, für die $-D$ ein Nichtrest ist,
\item[$q$] alle Primzahlen\textsuperscript{**)}, für die $-D$ ein Rest ist,
\item[$r$] alle Primzahlen\textsuperscript{**)}, die $D$ teilen;
\end{description}
\[
=\frac{\frac\pi4\surd D\ \text{Produkt aus }\frac{rr-1}{rr}}{1\pm\tfrac13\pm\tfrac15\text{ usw.}}
\]

Im Nenner steht das positive Vorzeichen vor den Brüchen, deren Nenner die Form von Nichtteilern haben, das negative vor denen, deren Nenner die Form von Teilern von $xx+D$ haben; die Brüche, deren Nenner nicht zu $D$ teilerfremd sind, werden ganz weggelassen\begingroup\GaussNewcommand{\thefootnote}{***)}\footnote{[Bezeichnet man mit $m$ alle positiven ganzen Zahlen, die zu $2D$ teilerfremd sind, und verwendet das von \textsc{Jacobi} verallgemeinerte Symbol von \textsc{Legendre}, so ist die obige Regel für die Vorzeichen folgendermaßen zu berichtigen: In der vorhergehenden Formel ist der Nenner
\[
1\pm\tfrac13\pm\tfrac15\text{ usw.}=\Sigma\pm\left(\frac{-D}m\right)\frac1m
\]
wobei das obere oder untere Vorzeichen zu nehmen ist, je nachdem die Zahl $m$ ein Produkt aus einer geraden oder ungeraden Anzahl (gleicher oder ungleicher) Primzahlen ist; dagegen ist im Zähler der nachfolgenden Formel
\[
1\pm\tfrac13\pm\tfrac15\ldots=\Sigma\left(\frac{-D}m\right)\frac1m
\]
]}\endgroup.

\SourceLeaf{296}
\[
\begin{aligned}
&=\frac{2\surd D(1\pm\tfrac13\pm\tfrac15\ldots)}\pi\\
&=\frac{\operatorname{cotg}\theta\pm\operatorname{cotg}3\theta\pm\operatorname{cotg}5\theta\ldots\pm\operatorname{cotg}n\theta}{N:\surd D}
\end{aligned}
\]
wobei $\theta=\frac\pi N$, $N=\left\{\begin{smallmatrix}1\\4\end{smallmatrix}\right\}D$ gesetzt und für $n$ alle zu $D$ teilerfremden Zahlen genommen werden, mit dem wie oben bestimmten Vorzeichen\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{[Siehe die weiter unten folgende Anmerkung zu diesem Fragment.]}\endgroup.

Für eine positive Determinante ist die Anzahl der Klassen\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{[In der nachfolgenden Formel bezeichnet $D$ die positive Determinante, und es ist
\[
1\pm\tfrac13\pm\tfrac15\ldots=\Sigma\left(\frac Dm\right)\frac1m
\]
]}\endgroup
\[
=\frac{2\surd D(1\pm\tfrac13\pm\tfrac15\ldots)}{\log .T+U\surd D}
\]
Dabei bezeichnen $T,U$ die kleinsten Werte der Größen $t,u$, die der Gleichung $tt-Duu=1$ genügen
\[
=\frac{\log\sin\tfrac12\theta\pm\log\sin\tfrac32\theta\pm\log\sin\tfrac52\theta\text{ usw.}}{\log T+U\surd D}
\]
\BookRule{.30\textwidth}

\par\bigskip\pdfbookmark[0]{Über den Zusammenhang. Fragment VII}{de-nexus-fragment-VII}\hypertarget{de-nexus-fragment-VII}{}\zlabel{de-nexus-fragment-VII}\centerline{[VII.]}\medskip
Bei einer negativen Determinante $-p$, die\begingroup\GaussNewcommand{\thefootnote}{***)}\footnote{[d. h. wenn $p$ eine positive Primzahl der Form $4n+1$ ist.]}\endgroup\ eine Primzahl der Form $4n+1$ ist, ist die Anzahl der Klassen\begingroup\GaussNewcommand{\thefootnote}{$\dagger$)}\footnote{[die Anzahl der Klassen ist $=2(\alpha-\beta)$.]}\endgroup\ $=(\alpha-\beta)$, wobei $\alpha$ die Anzahl der quadratischen Reste im ersten Viertel
\[
1\pdot2\pdot3\dotsfour\tfrac14(p-1)
\]
und $\beta$ die Anzahl der Nichtreste ist.
\BookRule{.30\textwidth}

\clearpage
\SourceLeaf{297}
\par\bigskip\pdfbookmark[0]{Über den Zusammenhang. Fragment VIII}{de-nexus-fragment-VIII}\hypertarget{de-nexus-fragment-VIII}{}\zlabel{de-nexus-fragment-VIII}\centerline{[VIII.]}\medskip
\[
b\equiv2m+a-1\pmod8
\]
wobei $m$ die [halbe] Anzahl der Klassen für die Determinante $-p$ ist

\begingroup\small
\[
\begin{array}{r|r|r|r|r|r|r|r}
p&m&a&b&f&\frac{2m+a-1-b}8&\alpha&\beta\\\hline
17&2&+1&-4&-4&+1&3&2\\
41&4&+5&+4&+9&+1&3&4\\
73&2&-3&-8&+27&+1&1&6\\
89&6&+5&-8&+34&+3&9&2\\
97&2&+9&+4&+22&+1&5&6\\
113&4&-7&+8&+15&-1&9&4\\
137&4&-11&+4&+37&-1&3&8\\
193&2&-7&+12&+81&-2&11&6\\
233&6&+13&+8&+144&+2&15&2\\
241&6&+15&+4&+64&-1&13&6\\
257&8&+1&+16&+16&0&15&4\\
281&10&+5&-16&+53&+5&9&10\\
313&4&+13&-12&-25&+1&5&12\\
337&4&+9&+16&-148&0&7&12\\
353&8&+17&+8&+42&+3&15&8\\
5&.1&+1&+2&+2&0&&\\
13&1&-3&-2&+5&0&&\\
29&3&+5&+2&+12&+1&&\\
37&1&+1&-6&-6&+1&&\\
53&3&-7&-2&+23&0&&\\
61&3&+5&-6&+11&+2&&\\
101&7&+1&-10&-10&+3&&\\
109&3&-3&+10&+33&-1&&\\
149&7&-7&-10&+44&+2&&\\
157&3&-11&-6&-28&0&&\\
173&7&+13&+2&+80&+3&&\\
181&5&+9&+10&-19&+1&&\\
197&5&+1&-14&-14&+3&&\\
229&5&-15&+2&-107&-1&&\\
269&11&+13&+10&-82&+3&&\\
277&3&+9&+14&-60&0&&\\
293&9&+17&+2&+138&+4&&\\
317&5&-11&+14&+114&-2&&\\
349&7&+5&+18&-136&0&&\\
373&5&-7&+18&+104&-2&&\\
389&11&+17&-10&-115&+6&&\\
397&3&-19&-6&+63&-1&&
\end{array}
\]
\endgroup
\BookRule{.30\textwidth}

\clearpage
\SourceLeaf{298}
\par\bigskip\pdfbookmark[0]{Über den Zusammenhang. Fragment IX}{de-nexus-fragment-IX}\hypertarget{de-nexus-fragment-IX}{}\zlabel{de-nexus-fragment-IX}\centerline{[IX.]}\medskip
\begin{center}\emph{Verteilung der quadratischen Reste auf Achtel.}\end{center}
$p$ eine Primzahl; $(r)$ die Anzahl der quadratischen Reste von $p$, die zwischen $(r-1)\frac p8$ und $r\frac p8$ liegen.

Erster Fall; $p=8n+1$.
\[
\begin{aligned}
2t&\quad\text{Anzahl der Klassen für die Determinante }-p;\\
2u&\quad\text{Anzahl der Klassen für die Determinante }-2p.
\end{aligned}
\]
\[
\begin{aligned}
(1)=(8)&=\tfrac14(2n+t+u)\\
(2)=(4)=(5)=(7)&=\tfrac14(2n+t-u)\\
(3)=(6)&=\tfrac14(2n-3t+u)
\end{aligned}
\]
\[
\begin{array}{r|r|r|r|r|r|r}
p&2n&t&u&(1)&(2)&(3)\\\hline
17&4&2&2&2&1&0\\
41&10&4&2&4&3&0\\
73&18&2&8&7&3&5\\
89&22&6&4&8&6&2\\
97&24&2&10&9&4&7\\
113&28&4&4&9&7&5\\
137&34&4&6&11&8&7\\
193&48&2&10&15&10&13\\
233&58&6&4&17&15&11\\
241&60&6&10&19&14&13\\
257&64&8&8&20&16&12\\
281&70&10&4&21&19&11\\
313&78&4&18&25&16&21\\
337&84&4&12&25&19&21\\
353&88&8&12&27&21&19\\
401&100&10&6&29&26&19
\end{array}
\]

\clearpage
Zweiter Fall; $p=8n+5$.
\[
\begin{aligned}
2t&\quad\text{Anzahl der Klassen für die Determinante }-p;\\
2u&\quad\text{Anzahl der Klassen für die Determinante }-2p.
\end{aligned}
\]
\[
\begin{aligned}
(1)=(3)=(6)=(8)&=\tfrac14(2n-t+u)\\
(2)=(7)&=\tfrac14(2n+3t-u+2)\\
(4)=(5)&=\tfrac14(2n-t-u+2)
\end{aligned}
\]
\[
\begin{array}{r|r|r|r|r|r|r}
p&2n&t&u&(1)&(2)&(4)\\\hline
5&0&1&1&0&1&0\\
13&2&1&3&1&1&0\\
29&6&3&1&1&4&1\\
37&8&1&5&3&2&1\\
53&12&3&3&3&5&2\\
61&14&3&5&4&5&2\\
101&24&7&3&5&11&4\\
109&26&3&5&7&8&5\\
149&36&7&3&8&14&7\\
157&38&3&13&12&9&6\\
173&42&7&5&10&15&8\\
181&44&5&9&12&13&8\\
197&58&5&5&12&15&10\\
229&56&5&13&16&15&10\\
269&66&11&5&15&24&13\\
277&68&3&11&19&17&14\\
293&72&9&9&18&23&14\\
317&78&5&7&20&22&17\\
349&86&7&13&23&24&17\\
373&92&5&13&25&24&19\\
389&96&11&7&23&31&20\\
397&98&3&21&29&22&19
\end{array}
\]

\SourceLeaf{299}
\clearpage
Dritter Fall; $p=8n+3$.
\[
\begin{aligned}
t&\quad\text{Anzahl der Klassen für die Determinante }-p\\
2u&\quad\text{Anzahl der Klassen für die Determinante }-2p.
\end{aligned}
\]
\[
\begin{aligned}
(1)=(4)=(7)&=\tfrac14(2n+t-u)\\
(2)=(5)=(8)&=\tfrac14(2n-t+u)\\
(3)&=\tfrac14(2n+t+u+2)\\
(6)&=\tfrac14(2n-t-u+2)
\end{aligned}
\]
\[
\begin{array}{r|r|r|r|r|r|r|r}
p&2n&t&u&(1)&(2)&(3)&(6)\\\hline
3&0&1&1&0&0&1&0\\
11&2&3&1&1&0&2&0\\
19&4&3&3&1&1&3&0\\
43&10&3&5&2&3&5&1\\
59&14&9&3&5&2&7&1\\
67&16&3&7&3&5&7&2\\
83&20&9&5&6&4&9&2\\
107&26&9&3&8&5&10&4\\
131&32&15&3&11&5&13&4\\
139&34&9&7&9&8&13&5\\
163&40&3&11&8&12&14&7\\
179&44&15&3&14&8&16&7\\
211&52&9&5&14&12&17&10\\
227&56&15&7&16&12&20&9\\
251&62&21&7&19&12&23&9\\
283&70&9&15&16&19&24&12\\
307&76&9&17&17&21&26&13\\
331&82&9&11&20&21&26&16\\
347&86&15&5&24&19&27&17\\
379&94&9&11&23&24&29&19
\end{array}
\]

\clearpage
Vierter Fall; $p=8n+7$.
\[
\begin{aligned}
t&\quad\text{Anzahl der Klassen für die Determinante }-p;\\
2u&\quad\text{Anzahl der Klassen für die Determinante }-2p.
\end{aligned}
\]
\[
\begin{aligned}
(1)&=\tfrac14(2n+2t-u)\\
(2)=(3)=(5)&=\tfrac14(2n+u+2)\\
(4)=(6)=(7)&=\tfrac14(2n-u+2)\\
(8)&=\tfrac14(2n-2t+u)
\end{aligned}
\]
\[
\begin{array}{r|r|r|r|r|r|r|r}
p&2n&t&u&(1)&(2)&(4)&(8)\\\hline
7&0&1&2&0&1&0&0\\
23&4&3&2&2&2&1&0\\
31&6&3&4&2&3&1&1\\
47&10&5&4&4&4&2&1\\
71&16&7&2&7&5&4&1\\
79&18&5&4&6&6&4&3\\
103&24&5&10&6&9&4&6\\
127&30&5&8&8&10&6&7\\
151&36&7&6&11&11&8&7\\
167&40&11&6&14&12&9&6\\
191&46&13&4&17&13&11&6\\
199&48&9&10&14&15&10&10\\
223&54&7&16&13&18&10&14\\
239&58&15&4&21&16&14&8\\
263&64&13&6&21&18&15&11\\
271&66&11&12&19&20&14&14\\
311&76&19&6&27&21&18&11\\
359&88&19&6&30&24&21&14\\
367&90&9&20&22&28&18&23\\
383&94&17&12&29&27&21&18
\end{array}
\]
\BookRule{.30\textwidth}

\clearpage
\SourceLeaf{300}
\par\bigskip\pdfbookmark[0]{Über den Zusammenhang. Fragment X}{de-nexus-fragment-X}\hypertarget{de-nexus-fragment-X}{}\zlabel{de-nexus-fragment-X}\centerline{[X.]}\medskip
\begin{center}\emph{Verteilung der quadratischen Reste auf Zwölftel.}\end{center}
$p$ eine Primzahl; $(r)$ die Anzahl der quadratischen Reste von $p$, die zwischen $\frac{r-1}{12}p$ und $\frac r{12}p$ liegen.

Erster Fall; $p=24n+1$.
\[
\begin{aligned}
2t&\quad\text{Anzahl der Klassen für die Determinante }-p\\
4u&\quad\text{Anzahl der Klassen für die Determinante }-3p
\end{aligned}
\]
\[
\begin{aligned}
(1)=(12)&=\tfrac16(6n+3t+2u)\\
(2)=(4)=(6)=(7)=(9)=(11)&=\tfrac16(6n-3t+2u)\\
(3)=(5)=(8)=(10)&=\tfrac16(6n+3t-4u)
\end{aligned}
\]
\[
\begin{array}{r|r|r|r|r|r|r}
p&n&t&u&(1)&(2)&(3)\\\hline
73&3&2&3&5&3&2\\
97&4&2&3&6&4&3\\
193&8&2&6&11&9&5\\
241&10&6&3&14&8&11
\end{array}
\]

\Needspace{20\baselineskip}
Zweiter Fall; $p=24n+13$.
\[
\begin{aligned}
2t&\quad\text{Anzahl der Klassen für die Determinante }-p;\\
4u&\quad\text{Anzahl der Klassen für die Determinante }-3p.
\end{aligned}
\]
\[
\begin{aligned}
(1)=(3)=(10)=(12)&=\tfrac12(2n+1+t)\\
(2)=(6)=(7)=(1.1)&=\tfrac12(2n+1-t)\\
(4)=(9)&=\tfrac12(2n+1-t+2u)\\
(5)=(8)&=\tfrac12(2n+1+t-2u)
\end{aligned}
\]
\[
\begin{array}{r|r|r|r|r|r|r|r}
p&n&t&u&(1)&(2)&(4)&(5)\\\hline
13&0&1&1&1&0&1&0\\
37&1&1&2&2&1&3&0\\
61&2&3&2&4&1&3&2\\
109&4&3&3&6&3&6&3\\
157&6&3&4&8&5&9&4\\
181&7&5&3&10&5&8&7\\
229&9&5&3&12&7&10&9
\end{array}
\]

\Needspace{20\baselineskip}
Dritter Fall; $p=24n+5$.
\[
\begin{aligned}
2t&\quad\text{Anzahl der Klassen für die Determinante }-p;\\
2u&\quad\text{Anzahl der Klassen für die Determinante }-3p.
\end{aligned}
\]

\SourceLeaf{301}
\[
\begin{aligned}
(1)=(2)=(6)=(7)=(11)=(12)&=n\\
(3)=(10)&=\tfrac12(2n+1+t)\\
(4)=(9)&=\tfrac12(2n-t+u)\\
(5)=(8)&=\tfrac12(2n+1-u)
\end{aligned}
\]
\[
\begin{array}{r|r|r|r|r|r|r|r}
p&n&t&u&(1)&(3)&(4)&(5)\\\hline
5&0&1&1&0&1&0&0\\
29&1&3&3&1&3&1&0\\
53&2&3&5&2&4&3&0\\
101&4&7&5&4&8&3&2\\
149&6&7&7&6&10&6&3\\
173&7&7&9&7&11&8&3\\
197&8&5&11&8&11&11&3\\
269&11&11&7&11&17&9&8
\end{array}
\]

\Needspace{20\baselineskip}
Vierter Fall; $p=24n+17$.
\[
\begin{aligned}
2t&\quad\text{Anzahl der Klassen für die Determinante }-p;\\
2u&\quad\text{Anzahl der Klassen für die Determinante }-3p.
\end{aligned}
\]
\[
\begin{aligned}
(1)=(2)=(6)=(7)=(11)=(12)&=\tfrac16(6n+3+u)\\
(3)=(10)&=\tfrac16(6n+6+3t-2u)\\
(4)=(9)&=\tfrac16(6n+3-3t+u)\\
(5)=(8)&=\tfrac16(6n+6-2u)
\end{aligned}
\]
\[
\begin{array}{r|r|r|r|r|r|r|r}
p&n&t&u&(1)&(3)&(4)&(5)\\\hline
17&0&2&3&1&1&0&0\\
41&1&4&3&2&3&0&1\\
89&3&6&3&4&6&1&3\\
113&4&4&9&6&4&4&2\\
137&5&4&9&7&5&5&3\\
233&9&6&15&12&8&9&5\\
257&10&8&9&12&12&8&8
\end{array}
\]
\BookRule{.30\textwidth}

\clearpage
\SourceLeaf{302}
\par\bigskip\pdfbookmark[0]{Bemerkungen zu Über den Zusammenhang}{de-nexus-bemerkungen}\hypertarget{de-nexus-bemerkungen}{}\zlabel{de-nexus-bemerkungen}
\begin{center}
\textsc{Bemerkungen zur Abhandlung}\\[1em]
\textsc{Über den Zusammenhang zwischen der Anzahl der Klassen, in die binäre quadratische Formen zerfallen, und ihrer Determinante.}
\end{center}
\BookRule{.16\textwidth}
\par\medskip\pdfbookmark[1]{Zu I. und II.}{de-nexus-note-I-II}\centerline{Zu I. und II.}\smallskip

Die zweite Formel für die Anzahl der Punkte innerhalb des Kreises (I, Artikel 3, und II, Artikel 5) ergibt sich aus der Betrachtung des in den Kreis eingeschriebenen Quadrats, dessen Seiten parallel zu den Koordinatenachsen sind; der Vergleich beider Formeln führt zu dem auch arithmetisch leicht zu beweisenden Satz
\[
r^{\prime}+r^{\prime\prime}+\ldots+r^{(q)}=qq+r^{(q+1)}+r^{(q+2)}+\ldots+r^{(r)}
\]
aus dem sich wiederum die Richtigkeit der ersten der beiden folgenden Regeln ergibt, die sich auf einem besonderen Blatt vorfanden:

„Auflösungen der Gleichung $xx+yy\leqq A$; Formel
\[
1+4\surd A+4\surd\tfrac12 A+8\Sigma(\surd(A-nn)-n)
\]
wobei bei jeder Wurzel der Bruchteil weggelassen und von $n=1$ bis $n=\surd A$ „(soll heißen $\surd\tfrac12 A$)“ summiert wird.

Andere Formel
\[
1+4\{A-\tfrac A3+\tfrac A5-\tfrac A7+\tfrac A9-\tfrac A{11}\ldots\}
\]
wobei bei jedem Glied der Bruchteil weggelassen wird.“

Diese letztere Formel folgt aus dem später (I, Artikel 6) angewandten Satz über die Anzahl aller verschiedenen Darstellungen einer bestimmten Zahl durch die Form $xx+yy$ (vgl. Disqq. Arithm., Artikel 182, Anmerkung). Er lässt sich leicht folgendermaßen umformen: Die Anzahl der verschiedenen Darstellungen einer positiven ganzen Zahl $m$ durch die Form $xx+yy$ ist $=4(a-b)$, wobei $a,b$ die Anzahlen der Teiler von $m$ bezeichnen, die jeweils die Form $4n+1,\ 4n+3$ haben. Aus dem Vergleich
\SourceLeaf{303}
dieser arithmetischen Formel mit der (in I, Artikel 5, oder II, Artikel 4) durch geometrische Betrachtungen gewonnenen mittleren Darstellungsanzahl erhält man leicht und in aller Strenge das bekannte Ergebnis
\[
\frac\pi4=1-\tfrac13+\tfrac15-\tfrac17+\ldots
\]
das in der Abhandlung (I, Artikel 7) durch einen ähnlichen Vergleich, aber mithilfe unendlicher Produkte hergeleitet wird.
\BookRule{.25\textwidth}

\clearpage
\par\medskip\pdfbookmark[1]{Zu III und IV.}{de-nexus-note-III-IV}\centerline{Zu III und IV.}\smallskip
Ist $C$ die Gesamtheit aller positiven, nicht eigentlich äquivalenten, eigentlich primitiven Formen mit negativem Determinanten $-D$, und weist man den Variablen jeder dieser Formen zwei zueinander teilerfremde Werte zu, so ist die Anzahl aller Darstellungen einer positiven ganzen Zahl $m$ gleich $\epsilon\psi(m)$. Dabei bezeichnet $\epsilon$ die Anzahl der Lösungen der Gleichung $tt+Duu=1$ und $\psi(m)$ die Anzahl derjenigen Wurzeln $n$ der Kongruenz $nn+D\equiv0\pmod m$, für die die drei Zahlen $m,\ 2n$ und $\frac{nn+D}m$ keinen gemeinsamen Teiler haben (Disqq. Arithm., Art. 180). Für den Faktor gilt $\epsilon$$=4$ für $D=1$, in allen anderen Fällen $=2$. Ist ferner $m=p^\pi p^{\prime\pi^{\prime}}p^{\prime\prime\pi^{\prime\prime}}\ldots$, wobei $p,p^{\prime},p^{\prime\prime}\ldots$ verschiedene Primzahlen sind, so ist $\psi(m)=\psi(p^\pi)\psi(p^{\prime\pi^{\prime}})\psi(p^{\prime\prime\pi^{\prime\prime}})\ldots$; bezeichnet $\mathfrak A(m)$ die Anzahl der Wurzeln $n$ der Kongruenz $nn+D\equiv0\pmod m$, und verwendet man das von \textsc{Legendre} eingeführte und von \textsc{Jacobi} verallgemeinerte Zeichen, so ist $\psi(p^\pi)=\mathfrak A(p^\pi)=1+\left(\frac{-D}p\right)$, wenn $p$ kein Teiler von $2D$ ist, andernfalls aber $=\mathfrak A(p^\pi-\frac1p\mathfrak A(p^{\pi+1})$; die Anzahl $\mathfrak A(p^\pi)$ lässt sich stets leicht bestimmen (Disqq. Arithm., Art. 104). Für das Folgende genügt jedoch die Bemerkung, dass $\mathfrak A(p^\pi)$ stets von $\pi$ unabhängig wird, sobald $\pi$ eine gewisse Größe überschreitet.

Weist man den Variablen der in der Gesamtheit $C$ enthaltenen Formen ausnahmslos alle ganzzahligen Werte zu (Disqq. Arithm., Art. 181), so wird die Anzahl $(m)$ aller Darstellungen der Zahl $m$ gleich $\epsilon f(m)$, wobei $f(m)=\Sigma\psi\left(\frac m{\mu\mu}\right)$ ist und die Summe über alle quadratischen Teiler $\mu\mu$ der Zahl $m$ zu bilden ist. Daraus folgt unmittelbar
\[
f(m)=f(p^\pi p^{\prime\pi^{\prime}}p^{\prime\prime\pi^{\prime\prime}}\ldots)=f(p^\pi)f(p^{\prime\pi^{\prime}})f(p^{\prime\prime\pi^{\prime\prime}})\ldots
\]
und
\[
f(p^\pi)=\psi(p^\pi)+\psi(p^{\pi-2})+\psi(p^{\pi-4})+\ldots
\]
wobei die Reihe so lange fortzusetzen ist, wie die Exponenten $\pi,\ \pi-2,\ \pi-4\ldots$ nicht negativ werden. Wenn $p$ kein Teiler von $2D$ ist, folgt daraus
\[
f(p^\pi)=1+\left(\frac{-D}p\right)+\left(\frac{-D}{pp}\right)+\ldots+\left(\frac{-D}{p^\pi}\right)
\]
und allgemein, wenn $m$ zu $2D$ teilerfremd ist,
\[
f(m)=\Sigma\left(\frac{-D}n\right)
\]
wobei die Summe über alle Teiler $n$ der Zahl $m$ zu bilden ist.

\Needspace{18\baselineskip}
\SourceLeaf{304}
Aus diesen Bemerkungen ergibt sich unmittelbar die Richtigkeit der im Text (III, 1, 2, 3) aufgestellten Sätze über die Anzahl $(m)$, wenn man beim ersten noch die Bedingung hinzufügt, dass $D$ nicht durch $pp$ teilbar sein darf (die Bestimmung der Klassenanzahl ist schon in den Disqq. Arithm., Art. 256, auf den Fall zurückgeführt, in dem $D$ durch kein Quadrat teilbar ist). Zugleich findet man auch ohne diese Einschränkung, dass die unendliche Reihe
\[
1+\frac{f(p)}p+\frac{f(pp)}{pp}+\frac{f(p^3)}{p^3}+\ldots
\]
den Wert
\[
\frac1{1-\frac1p}\quad\text{oder}\quad\frac1{1-.\frac1p}\pdot\frac1{1-\left(\frac{-D}p\right)\frac1p}
\]
hat, je nachdem, ob $2D$ durch die Primzahl $p$ teilbar oder nicht teilbar ist.
\BookRule{.25\textwidth}

\par\medskip\pdfbookmark[1]{Zu V.}{de-nexus-note-V}\centerline{Zu V.}\smallskip
Die Bemerkung zu Formel III zeigt, auf welchem Weg der Verfasser die Anzahl $k$ der in der Gesamtheit $C$ enthaltenen Formen bestimmt hat. Aus geometrischen Betrachtungen (vgl. I, Art. 5, und II, Art. 4) ergibt sich, dass der Grenzwert, dem sich der Quotient
\[
\frac{(1)+(2)+(3)+\ldots+(m)}m
\]
bei unbegrenzt wachsendem $m$ nähert, also die mittlere Anzahl der Darstellungen einer unbestimmten positiven ganzen Zahl,
\[
=k\frac\pi{\surd D}
\]
ist. Ein zweiter Ausdruck für denselben Grenzwert lässt sich auf verschiedene Arten aus der Beschaffenheit der zuvor bestimmten Anzahl $(m)=\epsilon f(m)$ der Darstellungen der Zahl $m$ ableiten. Nach den erhaltenen Bruchstücken (I, Art. 7, 8; III und IV) scheint der Verfasser dabei zunächst den folgenden Weg eingeschlagen zu haben.

Ist $\theta(m)$ eine beliebige Funktion der positiven ganzen Zahl $m$ und $p$ eine beliebige Primzahl, so lässt sich aus $\theta(m)$ stets eine neue Funktion $\theta^{\prime}(m)$ ableiten, deren Wert unabhängig davon ist, ob und wie oft $p$ als Faktor in $m$ enthalten ist, und die für alle nicht durch $p$ teilbaren Zahlen $m$ mit $\theta(m)$ übereinstimmt. Man erhält eine solche Funktion, indem man $\theta^{\prime}(m)=\theta\left(\frac m{p^\pi}\right)$ setzt, wobei $p^\pi$ die höchste in $m$ aufgehende Potenz von $p$ bezeichnet; man kann sagen, dass die Funktion $\theta^{\prime}(m)$ aus $\theta(m)$ durch Elimination der Primzahl $p$ entsteht. Bildet man auf diese Weise aus $f(m)$ eine neue Funktion $f^{\prime}(m)$ durch Elimination der Primzahl $2$, daraus die Funktion $f^{\prime\prime}(m)$ durch Elimination von $3$ und so weiter, so verläuft jede folgende Funktion regelmäßiger als die vorhergehenden. Eliminiert man die Primzahlen nacheinander in aufsteigender Reihenfolge, so hat eine solche Funktion
\SourceLeaf{305}
$\theta(m)$ für unendlich viele Werte von $m$ den Wert $f(1)=1$, insbesondere für alle Werte von $m$, die kleiner als die zuletzt eliminierte Primzahl sind. Durch unendliche Fortsetzung dieses Verfahrens nähert man sich immer mehr der Funktion $f^\infty(m)$, die für alle Werte von $m$ den Wert $1$ hat und deren mittlerer Wert folglich ebenfalls $=1$ ist. Gelingt es nun, den mittleren Wert einer Funktion $\theta(m)$ durch denjenigen der nächstfolgenden $\theta^{\prime}(m)$ auszudrücken, so lässt sich auch der mittlere Wert der Funktion $f(m)$ durch eine unendliche Kette von Operationen finden.

Ist $p$ die Primzahl, durch deren Elimination $\theta^{\prime}(m)$ aus $\theta(m)$ entsteht, so ist $\theta(m)=\theta^{\prime}(m)f(p^\pi)$, wobei $p^\pi$ wieder die höchste in $m$ aufgehende Potenz von $p$ bezeichnet. Wenn $p$ kein Teiler von $2D$ ist, findet man daraus leicht
\[
\theta^{\prime}(m)=\theta(mp)-\left(\frac{-D}p\right)\theta(m)
\]
Setzt man zur Abkürzung
\[
\begin{aligned}
\Theta(m)&=\theta(1)+\theta(2)+\ldots+\theta(m)\\
\Theta^{\prime}(m)&=\theta^{\prime}(1)+\theta^{\prime}(2)+\ldots+\theta(m)
\end{aligned}
\]
so ergibt sich
\[
\Theta^{\prime}(mp)=\Theta(mp)-\left(\frac{-D}p\right)\Theta(m)
\]
und daraus, wenn $\omega,\omega^{\prime}$ die jeweiligen mittleren Werte der Funktionen $\theta(m),\theta^{\prime}(m)$ bezeichnen,
\[
\omega=\frac{\omega^{\prime}}{1-\left(\frac{-D}p\right)\frac1p}
\]

Wenn dagegen die Primzahl $p$ ein Teiler von $2D$ ist, besteht zwischen den Funktionen $\theta(m)$ und $\theta^{\prime}(m)$ im Allgemeinen keine so einfache Beziehung mehr; auf ähnliche Weise ergibt sich jedoch leicht, dass in diesem Fall $\omega=\omega^{\prime}$ ist. Die Beziehung zwischen $\omega$ und $\omega^{\prime}$ lässt sich in beiden Fällen auch auf folgendem Weg ableiten. Setzt man
\[
\vartheta(m)=\Sigma\theta(\mu)
\]
wobei die Summe über alle Zahlen $\mu$ zu bilden ist, die nicht durch $p$ teilbar und zudem nicht größer als $m$ sind, und bezeichnet man mit $m^{\prime},m^{\prime\prime},m^{\prime\prime\prime}\ldots$ die jeweiligen größten in $\frac mp,\frac{m^{\prime}}p,\frac{m^{\prime\prime}}p\ldots$ enthaltenen ganzen Zahlen, so ist
\begingroup\postdisplaypenalty=10000
\[
\begin{aligned}
\Theta(m)&=\vartheta(m)+\vartheta(m^{\prime})f(p)+\vartheta(m^{\prime\prime})f(pp)+\vartheta(m^{\prime\prime\prime})f(p^3)+\ldots\\
\Theta^{\prime}(m)&=\vartheta(m)+\vartheta(m^{\prime})+\vartheta(m^{\prime\prime})+\vartheta(m^{\prime\prime\prime})+\ldots
\end{aligned}
\]
\endgroup
und daraus folgt
\[
\frac\omega{\omega^{\prime}}=(1-\tfrac1p)\{1+\frac{f(p)}p+\frac{f(pp)}{pp}+\frac{f(p^3)}{p^8}+\ldots\}
\]
in Übereinstimmung mit dem oben gefundenen Ergebnis (vgl. die Note zu III und IV).

Der mittlere Wert der Funktion $f(m)$ ist daher gleich dem unendlichen Produkt
\[
\Pi\frac1{1-\left(\frac{-D}p\right)\frac1p}
\]
\SourceLeaf{306}
in dem $p$ alle Primzahlen durchlaufen muss, die keine Teiler von $2D$ sind; daraus folgt
\[
k=\frac{\epsilon\surd D}\pi\Pi\frac1{1-\left(\frac{-D}p\right)\frac1p}
\]

Hinsichtlich der Strenge dieser Herleitung bleibt jedoch ein Bedenken gegen die Methode, den mittleren Wert der Funktion $f(m)$ durch schrittweise Elimination aller Primzahlen zu bestimmen. Zwar ist ersichtlich, dass die durch Elimination der ersten $n$ Primzahlen erhaltene Funktion $f^{(n)}(m)$ im Wert mit der Funktion $f^\infty(m)=1$ übereinstimmt, solange $m$ kleiner als die zuletzt eliminierte Primzahl bleibt. Durch hinreichend große Wahl von $n$ lässt sich diese Übereinstimmung somit bis zu jeder vorgegebenen Größe der Zahl $m$ erreichen. Damit allein ist aber keineswegs bewiesen, dass sich bei unbegrenzt wachsendem $n$ der mittlere Wert von $f^{(n)}(m)$ dem mittleren Wert von $f^\infty(m)$, also dem Wert $1$, unbegrenzt nähert. Wie der Verfasser diese Lücke ausfüllen wollte, lässt sich aus den erhaltenen Papieren nicht mit Sicherheit erkennen. Doch führt die schon oben (in der Note zu I) mitgeteilte Formel
\[
1+4\{A-\frac A3+\frac A5-\frac A7+\frac A9-\frac A{11}\ldots\}
\]
für die Anzahl der Zahlenpaare, deren Quadratsumme den Wert $A$ nicht übersteigt, zu der Vermutung, dass der Verfasser unter Umgehung des unendlichen Produkts für den mittleren Wert der Funktion $f(m)$ unmittelbar die unendliche Reihe
\[
\Sigma\left(\frac{-D}n\right)\frac1n
\]
gefunden hat. Dabei muss $n$ der Größe nach alle positiven ganzen Zahlen durchlaufen, die zu $2D$ teilerfremd sind. Die einfachste Art, diesen Übergang anzudeuten, scheint die folgende zu sein.

\Needspace{6\baselineskip}
Ist $\mu$ der größte unter den Teilern einer Zahl $m$, die zu $2D$ teilerfremd sind, und setzt man $\theta(m)=f(\mu)$, so ist $\theta(m)$ die Funktion, die durch Elimination aller in $2D$ aufgehenden Primzahlen aus $f(m)$ entsteht und deren mittlerer Wert nach dem Obigen mit demjenigen von $f(m)$ übereinstimmt. Da nun $\theta(m)=\Sigma\left(\frac{-D}n\right)$ ist, wobei $n$ alle Teiler von $\mu$, also alle Teiler von $m$, die zu $2D$ teilerfremd sind, durchläuft, ergibt sich die zur obigen analoge Formel
\[
\Theta(m)=\theta(1)+\theta(2)+\ldots+\theta(m)=\Sigma\left(\frac{-D}n\right)\frac mn
\]
wobei in der rechten Summe der Buchstabe $n$ alle zu $2D$ teilerfremden Zahlen durchläuft und vom Quotienten $\frac mn$ stets nur die größte in ihm enthaltene ganze Zahl zu nehmen ist. Ordnet man die Glieder dieser Reihe nach wachsenden Zahlen $n$, so nimmt der Faktor $\frac mn$ fortwährend ab oder zumindest nie zu, und die Reihe bricht ab, sobald $n>m$ wird. Außerdem folgt aus dem Fundamentaltheorem der Theorie der quadratischen Reste und seiner Verallgemeinerung, dass die Summe von jeweils $\varphi(4D)$ aufeinanderfolgenden Werten des Faktors $\left(\frac{-D}n\right)$ verschwindet. Daraus ergibt sich, dass die Summe beliebig vieler aufeinanderfolgender Werte
\SourceLeaf{307}
dieses Faktors ihrem absoluten Wert nach niemals die endliche, nur vom Determinanten $D$ abhängige Größe $\Delta=\varphi(2D)$ übersteigt. Verbindet man diese beiden Bemerkungen, so findet man leicht, dass die Summe aller auf das Glied $\left(\frac{-D}n\right)\frac mn$ folgenden Glieder dem absoluten Wert nach kleiner als $\Delta\frac mn$ ist und folglich der Quotient $\Theta(m):m$ bei unendlich wachsendem $m$ die in der angegebenen Weise geordnete, konvergierende unendliche Reihe
\[
\Sigma\left(\frac{-D}n\right)\frac1n
\]
zum Grenzwert hat. Nachdem so der gemeinsame mittlere Wert der Funktionen $\theta(m)$ und $f(m)$ gefunden ist, erhält man unmittelbar
\[
k=\frac{\epsilon\surd D}\pi\Sigma\left(\frac{-D}n\right)\frac1n
\]

Ferner ist zu bemerken, dass die Artikel 6 und 8 der Abhandlung II auf eine in mancher Hinsicht einfachere und auch leicht durchführbare Behandlung des Problems hinweisen, bei der nur Darstellungen ungerader Zahlen oder sogar nur solcher Zahlen betrachtet werden, die zu $2D$ teilerfremd sind.
\BookRule{35mm}

\clearpage
\pdfbookmark[2]{Zu VI und VII.}{de-nexus-remarks-vi-vii}
\begin{center}\large Zu VI und VII.\end{center}

Wie der Verfasser die Reihe $\Sigma\left(\frac{-D}n\right)\frac1n$ summiert hat, geht aus einigen besonderen Beispielen hervor, die sich auf einzelnen Blättern finden.

Ist $D\equiv3\pmod4$, so folgt aus dem Fundamentaltheorem der Theorie der quadratischen Reste unter Verwendung der Reihe
\[
\operatorname{cotang}u=\frac1u+\frac1{u-\pi}+\frac1{u+\pi}+\frac1{u-2\pi}+\frac1{u+2\pi}+\ldots
\]
dass
\[
\Sigma\left(\frac{-D}n\right)\frac1n=\Sigma\left(\frac nD\right)\frac1n=\frac\pi{2D}\Sigma\left(\frac\nu D\right)\operatorname{cotang}\frac{\nu\pi}{2D}
\]
ist, wobei $\nu$ alle zu $2D$ teilerfremden Zahlen durchläuft, die kleiner als $D$ sind. Setzt man
\[
\surd-1=i,\quad\cos\frac{2\pi}D+i\sin\frac{2\pi}D=r
\]
und bezeichnet mit $\mu$ alle zu $D$ teilerfremden Zahlen, die nicht größer als $D$ sind, so lässt sich die vorstehende Summe leicht umformen zu
\[
\Sigma\left(\frac{-D}n\right)\frac1n=\frac{\pi i}{4D}\left(\frac2D\right)\Sigma\left(\frac\mu D\right)\frac{r^\mu-1}{r^\mu+1}
\]
Wendet man nun die für jede Wurzel $\omega$ der Gleichung $\omega^D=1$ gültige Formel
\SourceLeaf{308}
\[
\frac{\omega-1}{\omega+1}=\Sigma(-1)^{\alpha-1}\omega^\alpha
\]
an, in der $\alpha$ die Zahlen $1,2,3\ldots(D-1)$ durchlaufen muss, so erhält man durch Umkehrung der Summationsreihenfolge
\[
\Sigma\left(\frac{-D}n\right)\frac1n=\frac{\pi i}{4D}\left(\frac2D\right)\Sigma(-1)^{\alpha-1}\Sigma\left(\frac\mu D\right)r^{\alpha\mu}
\]
\Needspace{9\baselineskip}
Die Summation über $\mu$ lässt sich bekanntlich mithilfe der in der Abhandlung \emph{Summatio quarundam serierum singularium} bewiesenen Sätze ausführen. Beschränkt man sich auf den Fall, in dem $D$ durch kein Quadrat teilbar ist, so findet man allgemein
\begingroup\postdisplaypenalty=10000
\[
\Sigma\left(\frac\mu D\right)r^{\alpha\mu}=\left(\frac\alpha D\right)i^{\left(\frac{D-1}2\right)^2}\surd D
\]
\endgroup
wobei $\left(\frac\alpha D\right)=0$ zu setzen ist, wenn $\alpha$ nicht zu $D$ teilerfremd ist. Im Fall $D\equiv3\pmod4$ erhält man daher
\begingroup\postdisplaypenalty=10000\interlinepenalty=10000
\[
\Sigma\left(\frac{-D}n\right)\frac1n=\frac\pi{4\surd D}\left(\frac2D\right)\Sigma(-1)^\alpha\left(\frac\alpha D\right)=\frac\pi{2\surd D}\Sigma\left(\frac{\alpha^{\prime}}D\right)
\]
wobei $\alpha^{\prime}$ alle zu $D$ teilerfremden Zahlen durchläuft, die kleiner als $\frac12D$ sind. Da schließlich $\epsilon=2$ ist, wird die Klassenanzahl
\[
k=\Sigma\left(\frac{\alpha^{\prime}}D\right)
\]
\endgroup

Ist dagegen $D\equiv1\pmod4$, so erhält man unter Verwendung der Reihe
\[
\operatorname{cosec}u=\frac1u-\frac1{u-\pi}-\frac1{u+\pi}+\frac1{u-2\pi}+\frac1{u+2\pi}-\ldots
\]
auf ähnliche Weise
\[
\begin{aligned}
\Sigma\left(\frac{-D}n\right)\frac1n&=\Sigma(-1)^{\frac{n-1}2}\left(\frac nD\right)\frac1n
=\frac\pi{2D}\Sigma(-1)^{\frac{\nu-1}2}\left(\frac\nu D\right)\operatorname{cosec}\frac{\nu\pi}{2D}\\
&=\frac\pi{2D}\Sigma\left(\frac\mu D\right)\frac{r^\mu}{r^{2\mu}+1}
\end{aligned}
\]
wobei die Buchstaben $\nu$ und $\mu$ ihre frühere Bedeutung haben. Schließt man den offensichtlichen Fall $D=1$ aus und wendet die für jede Wurzel $\omega$ der Gleichung $\omega^D=1$ (außer $\omega=1$) gültige Formel
\[
\frac\omega{\omega\omega+1}=1+\Sigma\omega^{4\alpha^{\prime\prime}}+\Sigma\omega^{D-4\alpha^{\prime\prime}}
\]
an, in der $\alpha^{\prime\prime}$ die Zahlen $1,2,3\ldots\frac14(D-1)$ durchlaufen muss, so ergibt sich, wieder unter der Einschränkung, dass $D$ durch kein Quadrat teilbar ist,
\[
\Sigma\left(\frac{-D}n\right)\frac1n=\frac\pi{\surd D}\Sigma\left(\frac{\alpha^{\prime\prime}}D\right)
\]
und daraus, da $\epsilon=2$ ist,
\[
k=2\Sigma\left(\frac{\alpha^{\prime\prime}}D\right)
\]

\SourceLeaf{309}
Die Fälle, in denen $D$ gerade ist, ließen sich ganz ähnlich behandeln. —

\Needspace{19\baselineskip}
Zur Bestimmung der Klassenanzahl für \emph{positive} Determinanten $D$ finden sich außer der im Text mitgeteilten Schlussformel nur einzelne geometrische Figuren. Sie stellen Hyperbelsektoren endlicher Ausdehnung dar; daneben stehen Ungleichungen, die die Punkte, deren Koordinaten die Variablen der quadratischen Formen sind, auf das Innere eines solchen Hyperbelsektors beschränken. Diese Hyperbelsektoren treten an die Stelle der Ellipsen, die den quadratischen Formen mit negativen Determinanten entsprechen. Durch die Bestimmung ihrer Flächeninhalte ergibt sich wiederum die mittlere Darstellungsanzahl, sofern nur Darstellungen zugelassen werden, deren Variablen die erwähnten Ungleichungen erfüllen. Andererseits dienen diese Ungleichungen dazu, aus den unendlich vielen Darstellungen einer Zahl $m$, die alle zu ein und derselben Wurzel $n$ der Kongruenz $nn-D\equiv0\pmod{\frac m{\mu\mu}}$ gehören und sämtlichen Lösungen der Gleichung $tt-Duu=1$ entsprechen (vgl. Disqq. Arithm., Art. 205), eine einzige herauszugreifen und alle anderen auszuschließen. Die Anzahl aller zugelassenen Darstellungen der Zahl $m$ durch die Gesamtheit aller nicht eigentlich äquivalenten, eigentlich primitiven Formen ist dann gleich dem Wert der Funktion $f(m)$, in der nur $-D$ durch $D$ zu ersetzen ist. Aus ihren Eigenschaften ergibt sich wie zuvor bei negativen Determinanten ein zweiter Ausdruck für die mittlere Darstellungsanzahl; der Vergleich mit dem zuvor geometrisch abgeleiteten Wert führt dann unmittelbar zur Bestimmung der Klassenanzahl.
\BookRule{35mm}

\clearpage
\begingroup
\setlength{\abovedisplayskip}{7pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{7pt plus 1pt minus 1pt}
\setlength{\abovedisplayshortskip}{3pt plus 1pt minus 1pt}
\setlength{\belowdisplayshortskip}{7pt plus 1pt minus 1pt}
\pdfbookmark[2]{Zu VIII.}{de-nexus-remarks-viii}
\begin{center}\large Zu VIII.\end{center}

Hier bezeichnet $p$ eine positive Primzahl der Form $4n+1$; die Bezeichnung stimmt mit der in der Abhandlung \emph{Theoria residuorum biquadraticorum} I, Art. 23, verwendeten überein. Es gilt also
\[
\begin{gathered}
f\equiv1\pdot2\pdot3\dotsfour\tfrac12(p-3)\pdot\tfrac12(p-1)\pmod p\\
p=aa+bb;\quad a\equiv1\pmod4;\quad b\equiv af\pmod p
\end{gathered}
\]
Die mit $\alpha,\beta$ bezeichneten Zahlen sind durch die Zerlegung $p=\alpha\alpha+2\beta\beta$ bestimmt. Die Spalte $f$ ist den beiden vorgefundenen Tabellen hinzugefügt worden; außerdem wurden einige Lücken darin ausgefüllt.

Der im Text aufgestellte Satz hängt mit dem biquadratischen Charakter der Zahl $2$ zusammen. Da nämlich (vgl. \emph{Theoria resid. biqu.} I, Art. 21)
\[
2^{\frac{p-1}4}\equiv f^{\frac12 b}\pmod p
\]
gilt, folgt aus der Kongruenz
\[
b\equiv2m+a-1\pmod8
\]
die andere Kongruenz
\SourceLeaf{310}
\[
2^{\frac{p-1}4}\equiv f^{m+\frac{a-1}2}\pmod p
\]
und umgekehrt die erste aus der zweiten. Die zweite Kongruenz lässt sich leicht folgendermaßen beweisen. Ist $\mu$ die Anzahl der quadratischen Reste $\alpha_1$ zwischen $0$ und $\frac14p$, so ist nach VII
\[
m=2\mu-\tfrac14(p-1)
\]
und die Anzahl der quadratischen Reste $\alpha_2$ zwischen $\frac14p$ und $\frac12p$ ist $=\frac14(p-1)-\mu$. Ist nun $p\equiv1\pmod8$, also die Zahl $2$ ein quadratischer Rest, so bilden die Zahlen $2\alpha_1$ und $p-2\alpha_2$ zusammen dieselbe Gesamtheit wie die Zahlen $\alpha_1$ und $\alpha_2$. Bezeichnet man das Produkt dieser Zahlen mit $A$, ergibt sich
\[
2^{\frac{p-1}4}A\equiv(-1)^{\frac14(p-1)-\mu}A\pmod p
\]
und folglich
\[
2^{\frac{p-1}4}\equiv(-1)^\mu\equiv f^{2\mu}\equiv f^{m+\frac14(p-1)}\pmod p
\]
Da ferner in diesem Fall $b\equiv0\pmod4$ und somit
\[
\frac{p-1}4=(a+1)\frac{a-1}4+\frac{bb}4\equiv2\frac{a-1}4\equiv\frac{a-1}2\pmod4
\]
gilt, erhält man die zu beweisende Kongruenz
\[
2^{\frac{p-1}4}\equiv f^{m+\frac{a-1}2}\pmod p
\]

Ist dagegen $p\equiv5\pmod8$, also die Zahl $2$ ein quadratischer Nichtrest, so stimmen die Zahlen $2\alpha_1$ und $p-2\alpha_2$ mit sämtlichen quadratischen Nichtresten zwischen $0$ und $\frac12p$ überein. Bezeichnet man ihr Produkt mit $B$ und das Produkt der Zahlen $\alpha_1$ und $\alpha_2$ wieder mit $A$, so ist
\[
f\equiv AB,\quad(-1)^{\frac{p-1}4-\mu}2^{\frac{p-1}4}A\equiv B\pmod p
\]
Quadriert man diese beiden Kongruenzen und berücksichtigt dabei, dass
\[
ff\equiv-1,\quad2^{\frac{p-1}2}\equiv-1\pmod p
\]
ist, erhält man
\[
-1\equiv AABB,\quad-AA\equiv BB
\]
und daraus $A^4\equiv+1$. Da nun $A$ ein Produkt quadratischer Reste ist, ist $AA$ ein Produkt biquadratischer Reste und somit selbst ein biquadratischer Rest. Daher muss $AA\equiv+1$ sein, weil $-1$ ein biquadratischer Nichtrest ist. Daraus folgt
\SourceLeaf{311}
\[
(-1)^{\frac{p-1}4-\mu}2^{\frac{p-1}4}\equiv AB\equiv f\pmod p
\]
und
\[
2^{\frac{p-1}4}\equiv(-1)^{\mu-1}f\equiv f^{2\mu-1}\equiv f^{m+\frac{p-5}4}\pmod p
\]
Da schließlich in diesem Fall $b\equiv2\pmod4$ und folglich
\[
\frac{p-5}4=(a+1)\frac{a-1}4+\frac{bb-4}4\equiv2\frac{a-1}4\equiv\frac{a-1}2\pmod4
\]
gilt, erhält man wiederum die zu beweisende Kongruenz
\[
2^{\frac{p-1}4}\equiv f^{m+\frac{a-1}2}\pmod p
\]
\BookRule{35mm}
\par\endgroup

\clearpage
\begingroup
\setlength{\abovedisplayskip}{3pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{3pt plus 1pt minus 1pt}
\setlength{\abovedisplayshortskip}{0pt plus 1pt}
\setlength{\belowdisplayshortskip}{3pt plus 1pt minus 1pt}
\pdfbookmark[2]{Zu IX.}{de-nexus-remarks-ix}
\begin{center}\large Zu IX.\end{center}

Es sei $p$ eine positive ungerade Zahl, die durch kein Quadrat teilbar ist, und
\[
S_r=\Sigma\left(\frac{s_r}p\right)
\]
wobei $s_r$ alle zu $p$ teilerfremden Zahlen durchlaufen muss, die zwischen $(r-1)\frac p8$ und $r\frac p8$ liegen. Bezeichnet man die Anzahlen der nicht eigentlich äquivalenten, eigentlich primitiven Formen für die Determinanten $-p$ und $-2p$ mit $C_1$ beziehungsweise $C_2$, so ist (vgl. \textsc{Dirichlet}, Recherches sur diverses applications etc., § 11, in \textsc{Crelle}'s Journal XXI)
\[
C_1=2(S_1+S_2),\quad C_2=2(S_1-S_4)
\]
oder
\[
C_1=S_1+S_2+S_3+S_4,\quad C_2=2(S_2+S_3)
\]
je nachdem, ob $p\equiv1$ oder $\equiv3\pmod4$ ist. Ferner bilden die Zahlen $s_1$ und $s_2$ zusammen dieselbe Gesamtheit wie die Zahlen $2s_1$ und $p-2s_4$, ebenso die Zahlen $s_3$ und $s_4$ dieselbe Gesamtheit wie die Zahlen $2s_2$ und $p-2s_3$. Im Fall $p\equiv1\pmod4$ ist die Summe $S_1+S_2+S_3+S_4=0$. Daraus ergeben sich in beiden Fällen zwei weitere Beziehungen zwischen den vier Summen $S_1,S_2,S_3,S_4$, sodass jede durch $C_1$ und $C_2$ ausgedrückt werden kann. Auf diese Weise erhält man, wenn $p\equiv1\pmod4$ ist,
\[
\begin{aligned}
S_1=S_8&=\tfrac14\left(\frac2p\right)C_1+\tfrac14C_2\\
S_2=S_7&=\tfrac14\left(2-\left(\frac2p\right)\right)C_1-\tfrac14C_2\\
S_3=S_6&=-\tfrac14\left(2+\left(\frac2p\right)\right)C_1+\tfrac14C_2\\
S_4=S_5&=\tfrac14\left(\frac2p\right)C_1-\tfrac14C_2
\end{aligned}
\]
\SourceLeaf{312}
und, wenn $p\equiv3\pmod4$ ist,
\[
\begin{aligned}
S_1=-S_8&=\tfrac14\left(3+\left(\frac2p\right)\right)C_1-\tfrac14C_2\\
S_2=-S_7&=-\tfrac14\left(1-\left(\frac2p\right)\right)C_1+\tfrac14C_2\\
S_3=-S_6&=\tfrac14\left(1-\left(\frac2p\right)\right)C_1+\tfrac14C_2\\
S_4=-S_5&=\tfrac14\left(1-\left(\frac2p\right)\right)C_1-\tfrac14C_2
\end{aligned}
\]

Ist $p$ eine Primzahl, so folgen daraus unmittelbar die im Text angegebenen Formeln für die Anzahl der quadratischen Reste in den einzelnen Achteln.
\par\nobreak\begingroup\offinterlineskip\smallskip
\centerline{\rule{35mm}{.35pt}}\smallskip\endgroup
\par\endgroup

\clearpage
\pdfbookmark[2]{Zu X.}{de-nexus-remarks-x}
\begin{center}\large Zu X.\end{center}

Es sei $p$ eine positive Zahl der Form $6n\pm1$, die durch kein Quadrat teilbar ist, und
\[
S_r=\Sigma\left(\frac{s_r}p\right)
\]
wobei $s_r$ alle zu $p$ teilerfremden Zahlen durchlaufen muss, die zwischen $(r-1)\frac p{12}$ und $r\frac p{12}$ liegen. Bezeichnet man die Anzahlen der nicht eigentlich äquivalenten, eigentlich primitiven Formen für die Determinanten $-p$ und $-3p$ mit $C_1$, $C_3$, so findet man leicht (vgl. \textsc{Dirichlet}, Recherches etc., § 11, oder die Note zu VI und VII)
\[
C_1=2(S_1+S_2+S_3),\quad C_3=2(S_1+S_2-S_5-S_6)
\]
oder
\[
C_1=S_1+S_2+S_3+S_4+S_5+S_6,\quad C_3=2(S_2+S_3+S_4+S_5)
\]
je nachdem, ob $p\equiv1$ oder $\equiv3\pmod4$ ist. Berücksichtigt man außerdem, dass
\begin{center}\small
\begin{tabular}{@{}ccccccl@{}}
die&Zahlen&$s_1$ und $s_2$&mit&den&Zahlen&$2s_1$ und $p-2s_6$\\
„&„&$s_3$ und $s_4$&„&„&„&$2s_2$ und $p-2s_5$\\
„&„&$s_5$ und $s_6$&„&„&„&$2s_3$ und $p-2s_4$
\end{tabular}
\end{center}
und ebenso
\begin{center}\small
\begin{tabular}{@{}ccccccl@{}}
die&Zahlen&$s_1,s_2,s_3$&mit&den&Zahlen&$3s_1,\ 3s_5-p,\ p-3s_4$\\
„&„&$s_4,s_5,s_6$&„&„&„&$3s_2,\ 3s_6-p,\ p-3s_3$
\end{tabular}
\end{center}
übereinstimmen und dass im Fall $p\equiv1\pmod4$ die Summe $S_1+S_2+S_3+S_4+S_5+S_6=0$ ist, so erhält man neben den beiden obigen vier weitere Beziehungen zwischen den sechs Summen $S_1,S_2\ldots S_6$, sodass alle aus $C_1$ und $C_3$ bestimmt werden können. Auf diese Weise erhält man, wenn $p\equiv1\pmod4$ ist,
\SourceLeaf{313}
\[
\begin{aligned}
S_1=S_{12}&=\tfrac14\left(1+\left(\frac3p\right)\right)C_1+\tfrac1{12}\left(1+\left(\frac2p\right)\right)C_3\\
S_2=S_{11}&=-\tfrac14\left(1+\left(\frac3p\right)\right)C_1+\tfrac1{12}\left(1+\left(\frac2p\right)\right)C_3\\
S_3=S_{10}&=\tfrac12C_1-\tfrac16\left(1+\left(\frac2p\right)\right)C_3\\
S_4=S_9&=-\tfrac12C_1-\tfrac16\left(2-\left(\frac2p\right)\right)C_3\\
S_5=S_8&=\tfrac14\left(1+\left(\frac3p\right)\right)C_1-\tfrac1{12}\left(5-\left(\frac2p\right)\right)C_3\\
S_6=S_7&=-\tfrac14\left(1+\left(\frac3p\right)\right)C_1+\tfrac1{12}\left(1+\left(\frac2p\right)\right)C_3
\end{aligned}
\]
und, wenn $p\equiv3\pmod4$ ist,
\[
\begin{aligned}
S_1=-S_{12}&=\tfrac1{12}\left(9+3\left(\frac2p\right)-\left(\frac3p\right)+\left(\frac6p\right)\right)C_1-\tfrac14C_3\\
S_2=-S_{11}&=\tfrac14\left(-1+\left(\frac2p\right)+\left(\frac3p\right)-\left(\frac6p\right)\right)C_1+\tfrac14C_3\\
S_3=-S_{10}&=\tfrac16\left(-\left(\frac3p\right)+\left(\frac6p\right)\right)C_1\\
S_4=-S_9&=\tfrac16\left(3-2\left(\frac3p\right)-\left(\frac6p\right)\right)C_1\\
S_5=-S_8&=\tfrac14\left(-1-\left(\frac2p\right)+\left(\frac3p\right)+\left(\frac6p\right)\right)C_1+\tfrac14C_3\\
S_6=-S_7&=\tfrac1{12}\left(3-3\left(\frac2p\right)+\left(\frac3p\right)-\left(\frac6p\right)\right)C_1-\tfrac14C_3
\end{aligned}
\]

Ist $p$ eine Primzahl, so folgen aus dem ersten System die im Text angegebenen Formeln; für die anderen Fälle erhält man ähnliche Formeln aus dem zweiten System.
\begin{flushright}\textsc{R. Dedekind.}\end{flushright}
\BookRule{55mm}

\clearpage
\GaussNewcommand{\BookRunningTitle}{Geometrische Seite der ternären Formen}
\SourceLeaf{315}
\pdfbookmark[0]{Geometrische Seite der ternären Formen}{de-ternary-geometry}\hypertarget{de-ternary-geometry}{}\zlabel{de-ternary-geometry}
\begin{center}\Large\bfseries GEOMETRISCHE SEITE DER TERNÄREN FORMEN.\end{center}
\BookRule{30mm}

Ein Punkt im Raum $(0)$ werde als Anfangspunkt gewählt. Der Übergang von da zu drei anderen Punkten $P,P^{\prime},P^{\prime\prime}$, die mit jenem nicht in einer Ebene liegen, sei jeweils $t,t^{\prime},t^{\prime\prime}$; wobei, wenn keine Verwechslung möglich ist, die Punkte $P,P^{\prime},P^{\prime\prime}$ selbst durch $(t)$. $(t^{\prime})$, $(t^{\prime\prime})$ bezeichnet werden können.

Ferner sei allgemein $(t,t^{\prime})$ das Produkt der Längen der beiden Linien $t,t^{\prime}$ mit dem Kosinus ihres Neigungswinkels usw.

Man hat allgemein $(\alpha t+\alpha^{\prime}t^{\prime}+\alpha^{\prime\prime}t^{\prime\prime}+\ldots\quad\varbeta u+\varbeta^{\prime}u^{\prime}+\varbeta^{\prime\prime}u^{\prime\prime}+\mathinner{.\,.})$ wenn man die Multiplikation
\[
(\alpha t+\alpha^{\prime}t^{\prime}+\alpha^{\prime\prime}t^{\prime\prime}+\mathinner{.\,.})\times(\varbeta u+\varbeta^{\prime}u^{\prime}+\varbeta^{\prime\prime}u^{\prime\prime}+\mathinner{.\,.})
\]
ausführt und statt $tu,\allowbreak tu^{\prime},\allowbreak tu^{\prime\prime},\allowbreak t^{\prime}u^{\prime},\allowbreak t^{\prime}u^{\prime\prime}\mathinner{.\,.}$ usw. $(t,u),\allowbreak(t,u^{\prime}),\allowbreak(t,u^{\prime\prime}),\allowbreak(t^{\prime},u^{\prime}),\allowbreak(t^{\prime},u^{\prime\prime})$ usw. schreibt.

Jeder Punkt im Raum kann durch ein Trinom
\[
(xt+x^{\prime}t^{\prime}+x^{\prime\prime}t^{\prime\prime})
\]
dargestellt werden.

Für alle Punkte, die in einer bestimmten Ebene liegen, wird dann eine Gleichung
\[
\lambda x+\lambda^{\prime}x^{\prime}+\lambda^{\prime\prime}x^{\prime\prime}=L
\]
\SourceLeaf{316}
gelten, wo $\lambda,\lambda^{\prime},\lambda^{\prime\prime},L$ feste Zahlen bezeichnen. Für eine Ebene durch die drei Punkte $\mu t,\mu^{\prime}t^{\prime},\mu^{\prime\prime}t^{\prime\prime}$ ist
\[
\lambda\mu=\lambda^{\prime}\mu^{\prime}=\lambda^{\prime\prime}\mu^{\prime\prime}=L
\]

Schreibt man
\[
\begin{gathered}
(t,t)=a,\quad(t^{\prime},t^{\prime})=a^{\prime},\quad(t^{\prime\prime},t^{\prime\prime})=a^{\prime\prime},\\
(t^{\prime},t^{\prime\prime})=b,\quad(t,t^{\prime\prime})=b^{\prime},\quad(t,t^{\prime})=b^{\prime\prime}
\end{gathered}
\]
und
\[
\begin{gathered}
a^{\prime}a^{\prime\prime}-bb=A,\quad aa^{\prime\prime}-b^{\prime}b^{\prime}=A^{\prime},\quad aa^{\prime}-b^{\prime\prime}b^{\prime\prime}=A^{\prime\prime}\\
b^{\prime}b^{\prime\prime}-ab=B,\quad bb^{\prime\prime}-a^{\prime}b^{\prime}=B^{\prime},\quad bb^{\prime}-a^{\prime\prime}b^{\prime\prime}=B^{\prime\prime}\\
D=aa^{\prime}a^{\prime\prime}+2bb^{\prime}b^{\prime\prime}-abb-a^{\prime}b^{\prime}b^{\prime}-a^{\prime\prime}b^{\prime\prime}b^{\prime\prime}
\end{gathered}
\]
so ist
\[
\begin{array}{rclll}
T&=&At+B^{\prime\prime}t^{\prime}+B^{\prime}t^{\prime\prime}&\text{senkrecht zu}&t^{\prime}\text{ und }t^{\prime\prime}\\
T^{\prime}&=&B^{\prime\prime}t+A^{\prime}t^{\prime}+Bt^{\prime\prime}&&t\text{ und }t^{\prime\prime}\\
T^{\prime\prime}&=&B^{\prime}t+Bt^{\prime}+A^{\prime\prime}t^{\prime\prime}&&t\text{ und }t^{\prime}
\end{array}
\]
und allgemein, wenn
\[
\lambda x+\lambda^{\prime}x^{\prime}+\lambda^{\prime\prime}x^{\prime\prime}=L
\]
die Gleichung einer Ebene ist, so wird die Linie
\[
\lambda T+\lambda^{\prime}T^{\prime}+\lambda^{\prime\prime}T^{\prime\prime}
\]
zu ihr senkrecht sein.

Ferner gilt
\[
\begin{aligned}
aT+b^{\prime\prime}T^{\prime}+b^{\prime}T^{\prime\prime}&=Dt\\
b^{\prime\prime}T+a^{\prime}T^{\prime}+bT^{\prime\prime}&=Dt^{\prime}\\
b^{\prime}T+bT^{\prime}+a^{\prime\prime}T^{\prime\prime}&=Dt^{\prime\prime}
\end{aligned}
\]
und die Linien $t,t^{\prime},t^{\prime\prime}$ sind senkrecht zu den Ebenen, deren Gleichungen
\[
\begin{aligned}
ax+b^{\prime\prime}x^{\prime}+b^{\prime}x^{\prime\prime}&=\mathrm{Const}\\
b^{\prime\prime}x+a^{\prime}x^{\prime}+bx^{\prime\prime}&=\mathrm{Const}\\
b^{\prime}x+bx^{\prime}+a^{\prime\prime}x^{\prime\prime}&=\mathrm{Const}
\end{aligned}
\]

\SourceLeaf{317}
Der doppelte Flächeninhalt des Dreiecks durch die Punkte $mt,m^{\prime}t^{\prime},m^{\prime\prime}t^{\prime\prime}$ ist gleich der Quadratwurzel aus dem Wert der Form
\[
F\ldots\left(\begin{smallmatrix}A,&A^{\prime},&A^{\prime\prime}\\B,&B^{\prime},&B^{\prime\prime}\end{smallmatrix}\right)
\]
wenn man einsetzt: $X=m^{\prime}m^{\prime\prime},X^{\prime}=mm^{\prime\prime},X^{\prime\prime}=mm^{\prime}$, während das sechsfache Volumen der Pyramide, die sich dadurch mit dem Punkt $0$ bildet, $=mm^{\prime}m^{\prime\prime}\surd D$ wird, also ist das Lot
\[
=\surd\frac{D}{F(\frac1m,\frac1{m^{\prime}},\frac1{m^{\prime\prime}})}
\]
$T,T^{\prime},T^{\prime\prime}$ beziehen sich ebenso auf die Form $\left(\begin{smallmatrix}AD,&A^{\prime}D,&A^{\prime\prime}D\\BD,&B^{\prime}D,&B^{\prime\prime}D\end{smallmatrix}\right)$ wie $t,t^{\prime},t^{\prime\prime}$ auf $\left(\begin{smallmatrix}a,&a^{\prime},&a^{\prime\prime}\\b,&b^{\prime},&b^{\prime\prime}\end{smallmatrix}\right)$

Die drei Wurzeln der Gleichung
\[
0=p^3-pp(a+a^{\prime}+a^{\prime\prime})+p(A+A^{\prime}+A^{\prime\prime})-D
\]
geben die Quadrate der drei Hauptachsen eines Ellipsoids an, das in dasjenige Parallelepiped eingeschrieben ist, auf welches sich die positive ternäre Form
\[
\left(\begin{smallmatrix}a,&a^{\prime},&a^{\prime\prime}\\b,&b^{\prime},&b^{\prime\prime}\end{smallmatrix}\right)
\quad\text{mit adjungierter Form }\left(\begin{smallmatrix}A,&A^{\prime},&A^{\prime\prime}\\B,&B^{\prime},&B^{\prime\prime}\end{smallmatrix}\right)
\quad\text{und Determinante }=-D
\]
bezieht.
\BookRule{.30\textwidth}

\subsection*{Beziehung der Raumverhältnisse auf ein gegebenes Tetraeder.}
\pdfbookmark[1]{Beziehung der Raumverhältnisse auf ein gegebenes Tetraeder}{de-ternary-tetraeder}
Es bezeichnen $(0),(1),(2),(3)$ die vier Ecken, gegenüberliegenden Flächen und Lote. Jeder Punkt des Raums $P$ hat dann bezüglich eines beliebigen Anfangspunkts $M$ vier Koordinaten $x,x^{\prime},x^{\prime\prime},x^{\prime\prime\prime}$, zwischen denen jedoch die Beziehung
\[
x+x^{\prime}+x^{\prime\prime}+x^{\prime\prime\prime}=0
\]
gilt. Dabei bezeichnet $x$ den Quotienten, den man erhält, wenn man den Abstand des
\SourceLeaf{318}
Punktes $P$ von einer durch $M$ zur Ebene $(0)$ gelegten parallelen Ebene durch das Lot $(0)$ dividiert usw.

Allgemein ist dann
\[
\begin{aligned}
-(PM)^2={}&xx^{\prime}(01)^2+xx^{\prime\prime}(02)^2+xx^{\prime\prime\prime}(03)^2\\
&+x^{\prime}x^{\prime\prime}(12)^2+x^{\prime}x^{\prime\prime\prime}(13)^2+x^{\prime\prime}x^{\prime\prime\prime}(23)^2
\end{aligned}
\]
\BookRule{.30\textwidth}

\emph{Das Grundgesetz der Kristallisation} lässt sich am kürzesten so aussprechen: Zwischen je fünf dabei vorkommenden Ebenen besteht folgende Beziehung:

Sind ihre Normalen auf der Kugeloberfläche $(0),(1),(2),(3),(4)$, so sind stets die Produkte $\sin102\pdot\sin304$, $\sin103\pdot\sin204$, $\sin203\pdot\sin104$ in einem rationalen Verhältnis; ist dies wie $\alpha:\beta:\gamma$, so ist $\beta=\alpha+\gamma$.

Sind die Koordinaten der $5$ Punkte auf der Kugeloberfläche
\[
\left.\begin{array}{ccc}
a&b&c\\a^{\prime}&b^{\prime}&c^{\prime}\\a^{\prime\prime}&b^{\prime\prime}&c^{\prime\prime}\\a^{\prime\prime\prime}&b^{\prime\prime\prime}&c^{\prime\prime\prime}\\0&0&1
\end{array}\right\}
\quad\text{so müssen}\quad
\begin{gathered}
(ab^{\prime}-ba^{\prime})\pdot(a^{\prime\prime}b^{\prime\prime\prime}-b^{\prime\prime}a^{\prime\prime\prime})\\
(ab^{\prime\prime}-ba^{\prime\prime})\pdot(a^{\prime\prime\prime}b^{\prime}-b^{\prime\prime\prime}a^{\prime})\\
(ab^{\prime\prime\prime}-ba^{\prime\prime\prime})\pdot(a^{\prime}b^{\prime\prime}-b^{\prime}a^{\prime\prime})
\end{gathered}
\]
in rationalem Verhältnis stehen.

Allgemein seien $1,2,3,4,5$ die $5$ Punkte auf der Kugeloberfläche, $0$ der Mittelpunkt; dann stehen, wenn $12$ das Volumen des Tetraeders $0345$ bedeutet
\[
\left.\begin{array}{c}23\pdot45\\24\pdot53\\25\pdot34\end{array}\right\}
\quad\text{in rationalem Verhältnis}
\]
ebenso
\[
\left.\begin{array}{c}12\pdot34\\13\pdot42\\14\pdot23\end{array}\right\}\quad\text{usw.}
\]

\SourceLeaf{319}
\subsection*{Transformationen der Form $\left(\begin{smallmatrix}5,&5,&5\\-1,&-1,&-1\end{smallmatrix}\right)$ Det. $=108$}
\pdfbookmark[1]{Transformationen der Form}{de-ternary-transformationen}
\begin{center}\scriptsize
\setlength{\tabcolsep}{2pt}
\begin{tabular}{ccccc l}
&&&&&Chaux carbonatée\\
$\left\{\begin{smallmatrix}+1&+1&-1\\-1&+1&+1\\+1&-1&+1\end{smallmatrix}\right\}$&
$\begin{gathered}\left(\begin{smallmatrix}17&17&17\\-7&-7&-7\end{smallmatrix}\right)\\36\pdot108\end{gathered}$&&
$\begin{gathered}\left(\begin{smallmatrix}240&240&240\\+168&+168&+168\end{smallmatrix}\right)\\256\pdot11664\end{gathered}$&
$\begin{gathered}\left(\begin{smallmatrix}10&10&10\\+7&+7&+7\end{smallmatrix}\right)\\216\end{gathered}$&equiaxe\\[1.4ex]
$\left\{\begin{smallmatrix}+1&+1&0\\0&+1&+1\\+1&0&+1\end{smallmatrix}\right\}$&
$\begin{gathered}\left(\begin{smallmatrix}8&8&8\\+2&+2&+2\end{smallmatrix}\right)\\4\pdot108\end{gathered}$&
$\begin{gathered}\left(\begin{smallmatrix}4&4&4\\+1&+1&+1\end{smallmatrix}\right)\\54\end{gathered}$&
$\begin{gathered}\left(\begin{smallmatrix}15&15&15\\-3&-3&-3\end{smallmatrix}\right)\\27\pdot108\end{gathered}$&
$\begin{gathered}\left(\begin{smallmatrix}5&5&5\\-1&-1&-1\end{smallmatrix}\right)\\54\end{gathered}$&inverse\\[1.4ex]
$\left\{\begin{smallmatrix}+2&+1&+1\\+1&+2&+1\\+1&+1&+2\end{smallmatrix}\right\}$&
$\begin{gathered}\left(\begin{smallmatrix}20&20&20\\+14&+14&+14\end{smallmatrix}\right)\\16\pdot108\end{gathered}$&
$\begin{gathered}\left(\begin{smallmatrix}10&10&10\\+7&+7&+7\end{smallmatrix}\right)\\216\end{gathered}$&
$\begin{gathered}\left(\begin{smallmatrix}51&51&51\\-21&-21&-21\end{smallmatrix}\right)\\432\pdot108\end{gathered}$&
$\begin{gathered}\left(\begin{smallmatrix}17&17&17\\-7&-7&-7\end{smallmatrix}\right)\\16\pdot108\end{gathered}$&contrastante\\[1.4ex]
$\left\{\begin{smallmatrix}+1&+2&+2\\+2&+1&+2\\+2&+2&+1\end{smallmatrix}\right\}$&
$\begin{gathered}\left(\begin{smallmatrix}29&29&29\\+23&+23&+23\end{smallmatrix}\right)\\25\pdot108\end{gathered}$&&
$\begin{gathered}\left(\begin{smallmatrix}312&312&312\\-138&-138&-138\end{smallmatrix}\right)\\67500\pdot108\end{gathered}$&
$\begin{gathered}\left(\begin{smallmatrix}52&52&52\\-23&-23&-23\end{smallmatrix}\right)\\33750\end{gathered}$&mixte
\end{tabular}\end{center}

Schreibt man die ursprüngliche Form allgemein als $\left(\begin{smallmatrix}t,&t,&t\\u,&u,&u\end{smallmatrix}\right)$ und eine abgeleitete als $\left(\begin{smallmatrix}T,&T,&T\\U,&U,&U\end{smallmatrix}\right)$ so gilt
\[
\begin{array}{rll}
1,&T=3t-2u&U=-t+2u\\
2,&T=2t+2u&U=t+3u\\
3,&T=6t+10u&U=5t+11u\\
4,&T=9t+16u&U=8t+17u
\end{array}
\]

Die Form $\left(\begin{smallmatrix}1,&3,&k\\0,&0,&0\end{smallmatrix}\right)$ geht durch die Substitution
\[
\begin{array}{lll}
x=u+u^{\prime}-2u^{\prime\prime}&\text{umgekehrt}&6u=x+3y+2z\\
y=u-u^{\prime}&&6u^{\prime}=x-3y+2z\\
z=u+u^{\prime}+u^{\prime\prime}&&6u^{\prime\prime}=-2x+2z
\end{array}
\]
\[
x\equiv z^{\prime}\pmod3,\quad x\equiv y\pmod2
\]
über in $\left(\begin{smallmatrix}4+k,&4+k,&4+k\\k-2,&k-2,&k-2\end{smallmatrix}\right)$

Um Kalkspat zu erhalten, ist $k=0{,}973103$ zu setzen.

Hind die komplexen Werte der orthographischen Projektion von drei gleich langen und zueinander senkrechten Geraden $a,b,c$, so gilt $aa+bb+cc=0$, allgemein kann man, mit beliebigen komplexen Zahlen $p$ und $q$, setzen
\[
\begin{gathered}
a=(p-q)(q-pii),\quad b=(q-qi)(pii-pi),\\c=(qi-p)(pi-q)
\end{gathered}
\]

\clearpage
\SourceLeaf{320}
\subsection*{Hexakisoktaeder.}
\pdfbookmark[1]{Hexakisoktaeder}{de-ternary-hexakisoctaeder}
\begin{center}
\resizebox{!}{14mm}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (210,250);
\begin{pgfinterruptboundingbox}
\draw[line width=2.2bp] (35,22) -- (172,104) -- (33,204) -- cycle;
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (75,125) {\scalebox{3.7}{\ensuremath{pqr}}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}\qquad Gleichung: $px+qy+rz=1$
\end{center}

\begin{center}\emph{Koordinaten.}\end{center}
\begin{center}
\begin{minipage}{.28\textwidth}\centering
\resizebox{\linewidth}{!}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (490,475);
\begin{pgfinterruptboundingbox}
\draw[line width=2.2bp] (255,54) -- (407,169) -- (438,358) -- (256,433) -- (78,363) -- (104,174) -- cycle;
\draw[line width=2.2bp] (255,54) -- (255,259) -- (256,433);
\draw[line width=2.2bp] (104,174) -- (255,259) -- (438,358);
\draw[line width=2.2bp] (78,363) -- (255,259) -- (407,169);
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (196,166) {\scalebox{3.2}{\ensuremath{\varbeta\alpha\gamma}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (313,164) {\scalebox{3.2}{\ensuremath{\alpha\varbeta\gamma}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (158,266) {\scalebox{3.2}{\ensuremath{\gamma\alpha\varbeta}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (361,266) {\scalebox{3.2}{\ensuremath{\alpha\gamma\varbeta}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (196,350) {\scalebox{3.2}{\ensuremath{\gamma\varbeta\alpha}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (311,353) {\scalebox{3.2}{\ensuremath{\varbeta\gamma\alpha}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (257,30) {\scalebox{3.5}{\ensuremath{z}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (43,372) {\scalebox{3.5}{\ensuremath{x1}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (455,370) {\scalebox{3.5}{\ensuremath{y}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (254,452) {\scalebox{3.5}{\ensuremath{2}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (273,260) {\scalebox{3.5}{\ensuremath{3}}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}
\[\alpha<\varbeta<\gamma\]
\end{minipage}\hfill
\begin{minipage}{.68\textwidth}
\[
\begin{array}{rccc}
1.&\dfrac1\gamma&0&0\\[1ex]
2.&\dfrac1{\beta+\gamma}&\dfrac1{\beta+\gamma}&0\\[1ex]
3.&\dfrac1{\alpha+\beta+\gamma}&\dfrac1{\alpha+\beta+\gamma}&\dfrac1{\alpha+\beta+\gamma}
\end{array}
\]
\end{minipage}
\end{center}

Sechsfaches Volumen einer Elementarpyramide
\[
=\frac1{\gamma\pdot(\beta+\gamma)(\alpha+\beta+\gamma)}
\]
Alle [Flächen] sind um eine Kugel beschrieben, deren Radius
\[
=\frac1{\surd(\alpha\alpha+\beta\beta+\gamma\gamma)}
\]
Doppelter Flächeninhalt eines Dreiecks
\[
=\frac{\surd(\alpha\alpha+\beta\beta+\gamma\gamma)}{\gamma(\beta+\gamma)(\alpha+\beta+\gamma)}
\]
Kante
\[
\begin{aligned}
1\pdot2&=\frac{\surd(\beta\beta+\gamma\gamma)}{\gamma(\beta+\gamma)},\\
1\pdot3&=\frac{\surd((\alpha+\beta)^2+2\gamma\gamma)}{\gamma(\alpha+\beta+\gamma)},\\
2\pdot3&=\frac{\surd(2\alpha\alpha+(\beta+\gamma)^2)}{(\beta+\gamma)(\alpha+\beta+\gamma)}
\end{aligned}
\]
Kosinus des Winkels zwischen den Kanten $3\pdot1\pdot2$
\[
=\frac{\alpha\beta+\beta\beta+\gamma\gamma}{\surd(\beta\beta+\gamma\gamma)((\alpha+\beta)^3+2\gamma\gamma)}
\]
Sinus
\[
=\frac{\gamma\pdot\surd(\alpha\alpha+\beta\beta+\gamma\gamma)}{\surd(\beta\beta+\gamma\gamma)((\alpha+\beta)^2+2\gamma\gamma)}
\]

\Needspace{23\baselineskip}
\begin{center}\emph{Vorkommende Werte.}\end{center}
\begin{center}
\begin{tabular}{rccc l}
&$\alpha$&$\beta$&$\gamma$&\\
7.&0.&0.&1&Hexaeder\\
3.&0.&1.&1&Rhombendodekaeder\\
6.&0.&1.&2&Tetrakishexaeder\\
&0.&1.&3&\\
&0.&2.&3&\\
1.&1.&1.&1&Oktaeder\\
5.&1.&1.&2&Trapezikositetraeder\\
&1.&1.&3&\\[1.2ex]
&$\alpha$&$\beta$&$\gamma$&\\
2.&1.&2.&2.&Triakisoktaeder\\
4.&1.&2.&3.&Hexakisoktaeder\\
&1.&2.&4.&\\
2.&1.&3.&3.&Triakisoktaeder\\
4.&1.&3.&5.&Hexakisoktaeder\\
2.&2.&3.&3&Triakisoktaeder\\
&2.&3.&4?&\\
&3.&5.&11&
\end{tabular}
\end{center}
\BookRule{.36\textwidth}

\clearpage
\SourceLeaf{321}
\section*{BEMERKUNGEN.}
\pdfbookmark[1]{Bemerkungen zur geometrischen Seite der ternären Formen}{de-ternary-bemerkungen}
\BookRule{.15\textwidth}
Neben den vorstehenden Notizen, die die in der Besprechung von \textsc{Seeber}s Untersuchungen der ternären Formen dargestellten Gesichtspunkte teilweise weiterentwickeln, sind in der Handschrift mehrere eigene Kristallmessungen mit einem achtzölligen \textsc{Reichenbach}schen Theodoliten aufgezeichnet. Die einzelnen Protokolle enthalten jeweils das Beobachtungsdatum, aus dem hervorgeht, dass diese Untersuchung dem Juli $1831$ angehört.

Aus der Theorie der indefiniten ternären quadratischen Formen findet sich im handschriftlichen Nachlass nur der folgende, wahrscheinlich während der Ausarbeitung der Disqu. Arr. aufgezeichnete Satz
\begin{quote}
„Alle Transformationen der ternären Form
\[
\left(\begin{smallmatrix}1,&1,&-1\\0,&0,&0\end{smallmatrix}\right)
\]
in sich selbst werden durch die Formel
\[
\begin{array}{ccc}
\alpha\delta+\beta\gamma&\alpha\beta-\gamma\delta&\alpha\beta+\gamma\delta\\[.5ex]
\alpha\gamma-\beta\delta&\frac12(\alpha\alpha+\delta\delta-\beta\beta-\gamma\gamma)&\frac12(\alpha\alpha+\gamma\gamma-\beta\beta-\delta\delta)\\[.5ex]
\alpha\gamma+\beta\delta&\frac12(\alpha\alpha+\beta\beta-\gamma\gamma-\delta\delta)&\frac12(\alpha\alpha+\beta\beta+\gamma\gamma+\delta\delta)
\end{array}
\]
dargestellt, wobei $\alpha,\beta,\gamma,\delta$ so gewählt werden, dass $\alpha\delta-\beta\gamma=1$ gilt.“
\end{quote}

Es entstehen nämlich alle Transformationen, in denen die neun Koeffizienten ganze Zahlen sind, wenn für $\alpha,\beta,\gamma,\delta$ sowohl alle die der Bedingungsgleichung genügenden ganzen Zahlen und zwar zwei gerade und zwei ungerade gesetzt werden, als auch alle die ungeraden Vielfachen von $\surd\frac12$, die dieselbe Bedingungsgleichung $\alpha\delta-\beta\gamma=1$ erfüllen.

\SourceLeaf{322}
Zu Seite $309$. Chaux carbonatée équiaxe, inverse, contrastante und mixte sind die von \textsc{Hauy} (Traité de Minéralogie $1801$ Band II, S. $132$, $137$) gebrauchten Benennungen.

Die Tafel der Transformationen der Form $\left(\begin{smallmatrix}5,&5,&5\\1,&1,&1\end{smallmatrix}\right)$ enthält in der ersten vertikalen Spalte die Koeffizienten der Substitution, in der zweiten die dadurch entstandene neue Form, in der dritten die der letzteren Form entsprechende primitive, wenn diese nicht bereits selbst primitiv ist, und in der vierten deren adjungierte Form.
\begin{flushright}\textsc{Schering.}\end{flushright}
\BookRule{.30\textwidth}

\clearpage
\SourceLeaf{323}
\chapter*{ZUR THEORIE DER BIQUADRATISCHEN RESTE.}
\pdfbookmark[0]{Zur Theorie der biquadratischen Reste}{de-nachlass-biquadratic}\hypertarget{de-nachlass-biquadratic}{}\zlabel{de-nachlass-biquadratic}
\GaussNewcommand{\BookRunningTitle}{Zur Theorie der biquadratischen Reste}
\BookRule{.18\textwidth}
\begin{center}\textbf{[I.]}\end{center}
\pdfbookmark[1]{I}{de-nachlass-biquadratic-I}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[2]{Art. #1}{de-nachlass-biquadratic-I-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\Article{1}
Wir erweitern das Gebiet der höheren Arithmetik, indem wir darin auch die komplexen Größen aufnehmen. In dieser Untersuchung nennen wir jede Größe $x+iy$ eine komplexe ganze Zahl, wenn $x,y$ reelle ganze Zahlen sind.

\Article{2}
Die unendlich vielen komplexen ganzen Zahlen lassen sich am bequemsten durch Punkte in einer unbegrenzten Ebene anschaulich darstellen; wir nennen den Punkt mit der Abszisse $x$ und der Ordinate $y$ den Punkt $x+iy$; alle Punkte, die ganze Zahlen darstellen, sollen ganzzahlige Punkte heißen.

\Article{3}
Um eine bestimmte Festlegung zu treffen, sollen die Abszissen stets nach links positiv und die Ordinaten nach oben positiv sein.

\Article{4}
Die vom Punkt $x+iy$ zum Punkt $x^{\prime}+iy^{\prime}$ gezogene gerade Linie soll die gerade Linie $(x+iy,x^{\prime}+iy^{\prime})$ heißen; dabei berücksichtigen wir, wo es darauf ankommt, zugleich die Richtung und unterscheiden daher die gerade Linie $x+iy,x^{\prime}+iy^{\prime}$ von $x^{\prime}+iy^{\prime},x+iy$.

\SourceLeaf{324}
\Article{5}
Der Kürze halber wollen wir komplexe Größen wie $x+iy$ auch durch einen einzigen Buchstaben bezeichnen, etwa $z$.

\Article{6}
Die von den geraden Linien $zz^{\prime},z^{\prime}z^{\prime\prime},z^{\prime\prime}z^{\prime\prime\prime}\ldots z^{n-1}z^n,z^nz$ begrenzte Figur nennen wir die Figur $zz^{\prime}z^{\prime\prime}z^{\prime\prime\prime}\dotstwo z^n$. Wir schließen den Fall nicht aus, dass einige dieser Linien einander schneiden.

\Article{7}
Mit $S(z,z^{\prime},z^{\prime\prime}\ldots z^n)$ bezeichnen wir allgemein die Summe von so vielen reellen ganzen Zahlen, wie ganzzahlige Punkte innerhalb der Figur liegen. Dabei setzen wir für jeden Punkt, den die Grenzlinie der Figur einmal, zweimal, dreimal usw. umläuft, die Zahl $\pm1$, $\pm2$, $\pm3$ usw.; die oberen Zeichen gelten, wenn die Grenzlinie den Punkt so umgibt, dass er auf der rechten Seite der Figur liegt, die unteren im entgegengesetzten Fall. Schneiden sich also keine Seiten der Figur, so ist $S(z,z^{\prime},z^{\prime\prime}\dotstwo)$ die Anzahl der Punkte innerhalb der Figur, positiv oder negativ genommen.

\Article{8}
Offenbar gilt stets
\[
\begin{aligned}
S(z,z^{\prime},z^{\prime\prime}\ldots z^n)&=S(z^{\prime},z^{\prime\prime},z^{\prime\prime\prime}\dotstwo z^n,z)\\
&=S(z^{\prime\prime},z^{\prime\prime\prime}\dotstwo z^{\prime})\text{ usw.}\\
&=-S(z^n,z^{n-1}\dotstwo z^{\prime\prime},z^{\prime},z)\\
&=-S(z^{n-1}\pdot z^{n-2}\dotstwo z^{\prime},z,z^n)\text{ usw.}
\end{aligned}
\]

\Article{9}
Wie die auf der Grenzlinie selbst liegenden Punkte zu behandeln sind, muss noch genauer festgelegt werden. In vielen Fällen können auf der Grenzlinie überhaupt keine ganzzahligen Punkte liegen; dann ist keine Festlegung nötig. Liegen aber auf der Grenzlinie $zz^{\prime}$ solche Punkte, so zeigen wir durch ein zwischen $z$ und $z^{\prime}$ eingefügtes $+$ an, dass diese Punkte so zu behandeln sind, als lägen sie rechts von der Grenzlinie, und durch ein $-$, als lägen sie links. Wir werden auch gelegentlich ein $0$ oder $\frac12$ einfügen, um anzuzeigen, dass sie auf
\SourceLeaf{325}
jeder Seite gar nicht oder nur mit ihrem halben Wert zu berücksichtigen sind. Ist einer der Punkte $z,z^{\prime},z^{\prime\prime}$ usw. selbst ein ganzzahliger Punkt, so wird er, sofern nicht ausdrücklich das Gegenteil gesagt wird, überhaupt nicht mitgezählt, außer soweit er zugleich auch als Punkt, der kein Eckpunkt ist, in Betracht kommt.

\Article{10}
Sätze. Werden alle $z,z^{\prime},z^{\prime\prime}$ usw. um dieselbe ganze Zahl vermehrt, so bleibt $S$ unverändert.

Wird $i$ durch $-i$ und jedes Verbindungszeichen durch sein entgegengesetztes ersetzt, so ändert $S$ nur sein Vorzeichen.
\[
\begin{aligned}
S(z,z^{\prime},z^{\prime\prime}\ldots z^n)={}&S(z,u,u^{\prime}\dotstwo u^n,z^{\prime},z^{\prime\prime},z^n)\\
&-S(z,u,u^{\prime}\dotstwo u^n,z^{\prime})\\
={}&S(z,u,u^{\prime},u^{\prime\prime}\dotstwo u^n,z^m,z^{m+1}\dotstwo z^n)\\
&-S(z,u,u^{\prime},u^{\prime\prime}\dotstwo u^n,z^m,z^{m-1}\dotstwo z^{\prime},z)
\end{aligned}
\]
Dabei müssen die Verbindungszeichen einander entsprechen, zwischen den rückwärts laufenden Gliedern jedoch umgekehrt werden.

Ist $\zeta$ eine ganze Zahl $=a+bi$, so gilt, wenn die gegenüberliegenden Verbindungszeichen entgegengesetzt sind,
\[
S(z,z^{\prime},z^{\prime}+\zeta,z+\zeta)=[bx^{\prime}-ay^{\prime}]-[bx-ay]
\]
Ist hierbei $bx^{\prime}-ay^{\prime}$ selbst eine ganze Zahl, so ist diese für $[bx^{\prime}-ay^{\prime}]$ zu nehmen, wenn das Verbindungszeichen zwischen $z^{\prime}$ und $z^{\prime}+\zeta$ $+$ ist, dagegen $1$ oder $\frac12$ weniger, wenn dieses Zeichen $-$ oder $\frac12$ ist; für $bx-ay$ gilt das Umgekehrte.

Die Formel gilt nur, wenn $a$ und $b$ keinen gemeinsamen Teiler haben; ist ihr größter gemeinsamer Teiler $=h$, so ist stattdessen
\[
h\left[\frac{bx^{\prime}-ay^{\prime}}h\right]-h\left[\frac{bx-ay}h\right]
\]
zu nehmen.

\Article{11}
Wenden wir uns nun unserem eigentlichen Gegenstand näher zu. Sind für den Modul $m=a+bi$ die Zahlen $f,f^{\prime},f^{\prime\prime}$ usw. so beschaffen, dass sie erstens alle modulo $m$ paarweise inkongruent sind und zweitens jede ganze Zahl notwendig einer von ihnen kongruent sein muss, so nennen wir die
\SourceLeaf{326}
Gesamtheit der Zahlen $f,f^{\prime},f^{\prime\prime}$ usw. das System der Primitivreste von $m$. Ihre Anzahl ist stets $=aa+bb$.

\Article{12}
Das System der Primitivreste kann auf viele Arten gebildet werden. Am einfachsten wählt man die Punkte innerhalb des Quadrats $0,m,(1+i)m,im$; hinzuzufügen sind jedoch noch
\begin{enumerate}
\item[I.] der Punkt oder die Größe $0$;
\item[II.] alle Punkte auf zwei einander nicht gegenüberliegenden Grenzlinien.
\end{enumerate}
Statt auf einer der $4$ Grenzlinien alle Punkte zu nehmen, kann man sie auch auf mehreren zugleich nehmen.

Die Auswahl dieser Punkte auf den Grenzlinien, falls dort welche liegen, kann auf mehrere Arten geschehen, die den obigen Bedingungen genügen. Die einfachste ist die folgende.

Man nehme auf der Grenzlinie $0,m$ alle Punkte zwischen $0$ und $\frac12m$, inklusive, und auf der Grenzlinie $0,im$ alle Punkte von $\frac12im$ bis $im$, exklusive, und verfahre bei den beiden anderen ähnlich.

Diese beiden Verfahren lassen sich so veranschaulichen:
\begin{center}\resizebox{.85\textwidth}{!}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (1230,440);
\begin{pgfinterruptboundingbox}
\draw[line width=2.2bp] (228,69) -- (72,214) -- (218,366) -- (373,219) -- (326,168);
\draw[line width=2.2bp] (322,163) -- (257,96);
\draw[line width=2.2bp] (250,90) -- (228,69);
\draw[line width=2bp] (148,136) circle[radius=5bp];
\draw[line width=2bp] (304,140) circle[radius=5bp];
\draw[line width=2bp] (297,284) circle[radius=5bp];
\draw[line width=2bp] (152,290) circle[radius=5bp];
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (53,214) {\scalebox{3.5}{\ensuremath{m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (228,48) {\scalebox{3.5}{\ensuremath{(1+i)m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (399,220) {\scalebox{3.5}{\ensuremath{im}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (213,387) {\scalebox{3.5}{\ensuremath{0}}};
\draw[line width=2.2bp] (839,229) -- (993,77) -- (1143,234) -- (987,378) -- cycle;
\draw[line width=2bp] (878,197) circle[radius=5bp];
\draw[line width=2bp] (906,155) circle[radius=5bp];
\draw[line width=2bp] (951,112) circle[radius=5bp];
\draw[line width=2bp] (1023,116) circle[radius=5bp];
\draw[line width=2bp] (1069,151) circle[radius=5bp];
\draw[line width=2bp] (1112,193) circle[radius=5bp];
\draw[line width=2bp] (869,270) circle[radius=5bp];
\draw[line width=2bp] (915,303) circle[radius=5bp];
\draw[line width=2bp] (956,344) circle[radius=5bp];
\draw[line width=2bp] (984,373) circle[radius=5bp];
\draw[line width=2bp] (1024,352) circle[radius=5bp];
\draw[line width=2bp] (1055,309) circle[radius=5bp];
\draw[line width=2bp] (1098,269) circle[radius=5bp];
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (819,229) {\scalebox{3.5}{\ensuremath{m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (991,54) {\scalebox{3.5}{\ensuremath{(1+i)m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1166,236) {\scalebox{3.5}{\ensuremath{im}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (978,397) {\scalebox{3.5}{\ensuremath{0}}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}\end{center}

\Article{13}
Schließt man von den Primitivpunkten aus:
\begin{enumerate}
\item[I.] nur den Punkt $0$, wenn $a$ gerade und $b$ ungerade ist, oder umgekehrt;
\item[II.] die Punkte $0$ und $\frac12(1+i)m$, wenn $a$ und $b$ beide ungerade sind;
\item[III.] die vier Punkte $0,\frac12m,\frac12(1+i)m,\frac12im$, wenn $a$ und $b$ beide gerade sind,
\end{enumerate}
so nennen wir die verbleibenden eigentliche Primitivpunkte und die ausgeschlossenen uneigentliche. Die Anzahl der ersteren ist also
\[
\begin{array}{rrcl}
\text{im Fall}&\mathrm{I}&=&aa+bb-1\\
&\mathrm{II}&=&aa+bb-2\\
&\mathrm{III}&=&aa+bb-4
\end{array}
\]
und damit stets durch $4$ teilbar.

\SourceLeaf{327}
\Article{14}
Diese eigentlichen Primitivpunkte lassen sich in $4$ Klassen $F,F^{\prime},F^{\prime\prime},F^{\prime\prime\prime}$ aufteilen, sodass
\[
\begin{array}{llll}
iF\equiv F^{\prime}&iF^{\prime}\equiv F^{\prime\prime}&iF^{\prime\prime}\equiv F^{\prime\prime\prime}&iF^{\prime\prime\prime}\equiv F\\
-F\equiv F^{\prime\prime}&-F^{\prime}\equiv F^{\prime\prime\prime}&-F^{\prime\prime}\equiv F&-F^{\prime\prime\prime}\equiv F^{\prime}\\
-iF\equiv F^{\prime\prime\prime}&-iF^{\prime}\equiv F&-iF^{\prime\prime}\equiv F^{\prime}&-iF^{\prime\prime\prime}\equiv F^{\prime\prime}
\end{array}
\]
\Needspace{17\baselineskip}
Dabei gilt nun der folgende äußerst wichtige Satz.

Es sei $M$ eine Zahl, die mit $m$ keinen Faktor gemeinsam hat. Von den Zahlen $MF$ gehören zur Klasse $F$ eine Anzahl von $n$,
\[
\begin{array}{cc}F^{\prime}&n^{\prime}\\F^{\prime\prime}&n^{\prime\prime}\\F^{\prime\prime\prime}&n^{\prime\prime\prime}\end{array}
\]
und der kleinste Rest von $n^{\prime}+2n^{\prime\prime}+3n^{\prime\prime}$ modulo $4$ sei $=N$, also $N$ gleich einer der $4$ Zahlen $0,1,2,3$. Unter dieser Voraussetzung ist $N$ \emph{unabhängig} von der Aufteilung der Primitivreste in Klassen. Wir nennen ihn den Dezidenten des biquadratischen Verhältnisses der Zahl $M$ zu $m$.

\Article{15}
Die einfachste Art der Aufteilung ist allerdings die folgende:
\begin{center}\resizebox{.35\textwidth}{!}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (520,520);
\begin{pgfinterruptboundingbox}
\draw[line width=2.8bp] (72,266) -- (269,75) -- (368,176);
\draw[line width=2.8bp] (375,183) -- (462,269) -- (263,465) -- (248,450);
\draw[line width=2.8bp] (240,439) -- (72,266);
\draw[line width=2.8bp] (169,170) -- (262,266) -- (360,365);
\draw[line width=2.8bp] (365,170) -- (329,205);
\draw[line width=2.8bp] (323,211) -- (262,266) -- (162,362);
\draw[line width=2.3bp] (218,113) circle[radius=5bp];
\draw[line width=2.3bp] (313,124) circle[radius=5bp];
\draw[line width=2.3bp] (122,224) circle[radius=5bp];
\draw[line width=2.3bp] (417,218) circle[radius=5bp];
\draw[line width=2.3bp] (110,315) circle[radius=5bp];
\draw[line width=2.3bp] (411,311) circle[radius=5bp];
\draw[line width=2.3bp] (215,409) circle[radius=5bp];
\draw[line width=2.3bp] (320,418) circle[radius=5bp];
\draw[line width=2.8bp] (209,222) -- (221,210);
\draw[line width=2.8bp] (215,228) -- (227,216);
\draw[line width=2.8bp] (301,218) -- (313,230);
\draw[line width=2.8bp] (307,212) -- (319,224);
\draw[line width=2.8bp] (205,308) -- (217,320);
\draw[line width=2.8bp] (211,302) -- (223,314);
\draw[line width=2.8bp] (300,318) -- (312,306);
\draw[line width=2.8bp] (306,324) -- (318,312);
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (267,173) {\scalebox{4.1}{\ensuremath{F^{\prime\prime}}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (172,249) {\scalebox{4.1}{\ensuremath{F^{\prime}}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (368,272) {\scalebox{4.1}{\ensuremath{F^{\prime\prime\prime}}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (267,364) {\scalebox{4.1}{\ensuremath{F}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (49,266) {\scalebox{3.9}{\ensuremath{m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (270,49) {\scalebox{3.9}{\ensuremath{(1+i)m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (485,270) {\scalebox{3.9}{\ensuremath{im}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (257,485) {\scalebox{3.9}{\ensuremath{0}}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}\end{center}
In besonderen Fällen kann jedoch eine andere Aufteilung vorteilhafter sein.

\Article{16}
Sind $f,f^{\prime},f^{\prime\prime}$ usw. sämtliche Primitivreste des Moduls $m$, so gilt
\SourceLeaf{328}
\[
\begin{aligned}
&S(z+\tfrac fm,\ z^{\prime}+\tfrac fm,\ z^{\prime\prime}+\tfrac fm,\ \text{usw.})\\
&+S(z+\tfrac{f^{\prime}}m,\ z^{\prime}+\tfrac{f^{\prime}}m,\ z^{\prime\prime}+\tfrac{f^{\prime}}m,\ \text{usw.})\\
&+S(z+\tfrac{f^{\prime\prime}}m,\ z^{\prime}+\tfrac{f^{\prime\prime}}m,\ z^{\prime\prime}+\tfrac{f^{\prime\prime}}m,\ \text{usw.})\\
&+\text{usw.}\\
&=S(mz,mz^{\prime},mz^{\prime\prime},\ \text{usw.}
\end{aligned}
\]

\clearpage
\Article{17}
\begin{center}\emph{Theorie des biquadratischen Restes} $1+i$.\end{center}
Der Modul soll mit dem Rest keinen Teiler gemeinsam haben. Wir nehmen daher an, dass von den Zahlen $a$ und $b$ die eine gerade und die andere ungerade ist. Das folgende Schema zeigt die Aufteilung der eigentlichen Primitivreste in die vier Klassen:
\begin{center}\resizebox{.90\textwidth}{!}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (1290,520);
\begin{pgfinterruptboundingbox}
\draw[line width=2.4bp] (55,259) -- (253,62) -- (452,260) -- (254,455) -- cycle;
\draw[line width=2.4bp] (253,62) -- (254,455);
\draw[line width=2.4bp] (55,259) -- (452,260);
\draw[line width=2bp] (108,211) circle[radius=4.5bp];
\draw[line width=2bp] (200,107) circle[radius=4.5bp];
\draw[line width=2bp] (300,113) circle[radius=4.5bp];
\draw[line width=2bp] (407,206) circle[radius=4.5bp];
\draw[line width=2bp] (105,312) circle[radius=4.5bp];
\draw[line width=2bp] (212,409) circle[radius=4.5bp];
\draw[line width=2bp] (397,311) circle[radius=4.5bp];
\draw[line width=2bp] (306,409) circle[radius=4.5bp];
\draw[line width=2bp] (158,255) circle[radius=4.5bp];
\draw[line width=2bp] (356,263) circle[radius=4.5bp];
\draw[line width=2bp] (257,177) circle[radius=4.5bp];
\draw[line width=2bp] (246,353) circle[radius=4.5bp];
\draw[line width=2.8bp] (145,154) -- (157,166);
\draw[line width=2.8bp] (344,168) -- (356,156);
\draw[line width=2.8bp] (153,365) -- (165,353);
\draw[line width=2.8bp] (348,352) -- (360,364);
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (191,204) {\scalebox{4}{\ensuremath{F^{\prime}}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (318,202) {\scalebox{4}{\ensuremath{F^{\prime\prime}}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (182,323) {\scalebox{4}{\ensuremath{F}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (312,338) {\scalebox{4}{\ensuremath{F^{\prime\prime\prime}}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (33,259) {\scalebox{3.8}{\ensuremath{m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (273,43) {\scalebox{3.8}{\ensuremath{(1+i)m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (483,262) {\scalebox{3.8}{\ensuremath{im}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (253,479) {\scalebox{3.8}{\ensuremath{0}}};
\draw[line width=2.4bp] (918,254) -- (1111,252) -- (1112,456) -- cycle;
\draw[line width=2.4bp] (1011,351) -- (1111,252);
\fill (1013,254) circle[radius=2.4bp];
\fill (1112,351) circle[radius=2.4bp];
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (895,256) {\scalebox{3.8}{\ensuremath{m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (994,225) {\scalebox{3.4}{\ensuremath{(\frac14+\frac34 i)m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=west] at (1119,253) {\scalebox{3.4}{\ensuremath{(\frac12+\frac12 i)m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (985,367) {\scalebox{3.8}{\ensuremath{\frac12 m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=west] at (1120,345) {\scalebox{3.4}{\ensuremath{(\frac14+\frac14 i)m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1106,475) {\scalebox{3.8}{\ensuremath{0}}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}\end{center}

Zu $n$ sind alle Zahlen zu rechnen auf
\[
\text{der Linie }0\ldots\tfrac12m\qquad\text{Anzahl }=g
\]
Zu $n^{\prime}$ alle Zahlen auf
\[
\text{der Linie }0\ldots(\tfrac14+\tfrac14i)m\qquad\text{Anzahl }=g^{\prime}
\]
Zu $n^{\prime\prime}$ alle Zahlen innerhalb
\[
\text{des Dreiecks }\tfrac12m,m,(\tfrac12+\tfrac12i)m\qquad\text{Anzahl }=h
\]
Zu $n^{\prime\prime\prime}$ alle Zahlen innerhalb
\[
\text{des Dreiecks }0,\tfrac12m,(\tfrac12+\tfrac12i)m\qquad\text{Anzahl }=h^{\prime}
\]
und außerdem alle Zahlen auf
\[
\text{der Linie }(\tfrac14+\tfrac14i)m\dotstwo(\tfrac12+\tfrac12i)m\qquad\text{Anzahl }=g^{\prime\prime}
\]

Es gilt stets $g^{\prime}+g^{\prime\prime}=g$, $aa+bb=p$, $\frac14(p-1)=g+g^{\prime}+g^{\prime\prime}+h+h^{\prime}$. Der Dezident ist also
\SourceLeaf{329}

\[
D=S(0_{(+)},\tfrac12m,(\tfrac12+\tfrac12i)m_{(-)})+\tfrac12(p-1)+2g^{\prime\prime}
\]

Man nehme nun für den Modul $m+1+i$ die folgenden Übergänge an:
\[
\begin{array}{clc}
g&\text{geht über in}&G\\
g^{\prime}&&G^{\prime}\\
g^{\prime\prime}&&G^{\prime\prime}\\
h&&H\\
h^{\prime}&&H^{\prime}
\end{array}
\]
so gilt
\[
\begin{aligned}
&\Delta S(0_{(+)},\tfrac12m,(\tfrac12+\tfrac12i)m_{(-)})\\
&\quad=+S(0_{(+)},(\tfrac12+\tfrac12i)m,(\tfrac12+\tfrac12i)m+i_{(-)})\\
&\qquad-S(0_{(+)},\tfrac12m,\tfrac12m+\tfrac12+\tfrac12i_{(-)})\\
&\qquad-S(\tfrac12m,(\tfrac12+\tfrac12i)m,(\tfrac12+\tfrac12i)m+i,\ \tfrac12m+\tfrac12+\tfrac12i)
\end{aligned}
\]

Das letzte dieser $S$ ist
\[
=\left[\tfrac12(a-b)\right]-\left[\tfrac12a\right]-S((\tfrac12+\tfrac12i)m,\tfrac12m,\tfrac12m+\tfrac12-\tfrac12i)
\]
wenn $a$ ungerade oder gerade ist
\[
\begin{aligned}
={}&\left[\tfrac12(a-b)\right]-\left[\tfrac12a\right]-S(-\tfrac12+\tfrac12i,\tfrac12m-\tfrac12+\tfrac12i,\tfrac12m+i)\\
={}&\left[\tfrac12(a-b)\right]-\left[\tfrac12a\right]+S(0_{(+)},\tfrac12m,\tfrac12m+\tfrac12+\tfrac12i_{(-)})\\
&-S(0_{(+)},(\tfrac12+\tfrac12i)m,(\tfrac12+\tfrac12i)m+i_{(-)})
\end{aligned}
\]

Also
\[
\begin{aligned}
\Delta D={}&-\left[\tfrac12(a-b)\right]+\left[\tfrac12a\right]\\
&+2S(0_{(+)},(\tfrac12+\tfrac12i)m,(\tfrac12+\tfrac12i)m+i_{(-)})+a+b+1\\
&-2S(0_{(+)},\tfrac12m,\tfrac12m+\tfrac12+\tfrac12i_{(-)})-2g^{\prime\prime}+2G^{\prime\prime}
\end{aligned}
\]

Die Verbindungszeichen gelten alle für den Fall, dass $a-b$ positiv ist; sonst nimmt man die entgegengesetzten.

Wir zerlegen ferner $S(0_{(+)},(\frac12+\frac12i)m,(\frac12+\frac12i)m+i_{(-)})$ in
\[
\begin{aligned}
&S(0_{(+)},(\tfrac14+\tfrac14i)m,(\tfrac14+\tfrac14m)+\tfrac12i_{(-)})\\
&+\left[\tfrac12(a-b)\right]-\left[\tfrac14(a-b)\right]\\
&-S((\tfrac12+\tfrac12i)m_{(-)},(\tfrac14+\tfrac14i)m,(\tfrac14+\tfrac14i)m-\tfrac12i_{(-)})
\end{aligned}
\]

\SourceLeaf{330}

Der letzte Teil
\[
\begin{aligned}
={}&-S(\tfrac12+\tfrac12i_{(-)},(-\tfrac14-\tfrac14i)m+\tfrac12+\tfrac12i,\ (-\tfrac14-\tfrac14i)m+\tfrac12_{(+)})\\
={}&-S(-\tfrac12-\tfrac12i_{(-)},(\tfrac14+\tfrac14i)m-\tfrac12-\tfrac12i,\ (\tfrac14+\tfrac14i)m-\tfrac12_{(+)})\\
={}&-S(-\tfrac12-\tfrac12i_{(+)},(\tfrac14+\tfrac14i)m-\tfrac12-\tfrac12i,\ (\tfrac14+\tfrac14i)m-\tfrac12_{(-)})+g^{\prime\prime}-G^{\prime\prime}\\
={}&S(0_{(+)},(\tfrac14+\tfrac14i)m,(\tfrac14+\tfrac14i)m+\tfrac12i_{(-)})\\
&-S(0_{(+)},\tfrac12m,\tfrac12m+\tfrac12+\tfrac12i_{(-)})+g^{\prime\prime}-G^{\prime\prime}
\end{aligned}
\]

Damit ergibt sich also
\[
\begin{aligned}
\Delta D={}&+\left[\tfrac12(a-b)\right]+\left[\tfrac12a\right]\\
&-4S(-\tfrac12-\tfrac12i_{(+)},\tfrac14+\tfrac14im-\tfrac12-\tfrac12i,\ (\tfrac14+\tfrac14i)m-\tfrac12_{(-)})\\
&-2\left[\tfrac14(a-b)\right]+a+b+1
\end{aligned}
\]

\Needspace{12\baselineskip}
Für die Vermehrung des Moduls um $1-i,-1+i,-1-i$ ist keine besondere Untersuchung nötig, weil die Moduln $m,im,-m,-im$ offenbar gleiche Dezidenten haben. Wir haben also die folgenden Sätze:

Sind der Modul und sein Dezident $a+bi,=D$, so haben die folgenden Moduln die angegebenen Dezidenten:
{\small
\[
\begin{array}{l|l}
a+1+(b+1)i&D+a+b+1+[\tfrac12a]+[\tfrac12(a-b)]-2[\tfrac14(a-b)]\\
a+1+(b-1)i&D+a-b+1+[-\tfrac12b]+[-\tfrac12(a+b)]-2[-\tfrac14(a+b)]\\
a-1+(b+1)i&D-a+b+1+[\tfrac12b]+[\tfrac12(a+b)]-2[\tfrac14(a+b)]\\
a-1+(b-1)i&D-a-b+1+[-\tfrac12a]+[\tfrac12(b-a)]-2[\tfrac14(b-a)]
\end{array}
\]
}

Daraus ferner
{\footnotesize
\[
\begin{array}{l|l|l}
&&\begin{gathered}\text{oder wenn }a\text{ un-}\\\text{gerade ist}\end{gathered}\\
a+2+bi&\begin{aligned}D-\tfrac{a-b-3}2+2[\tfrac12a]&-2[\tfrac{a-b}4]\\&-2[\tfrac{-a-b-2}4]\end{aligned}&D+\tfrac{b-a-1}2\\[1ex]
a-2+bi&\begin{aligned}D+\tfrac{a-b+3}2+2[-\tfrac12a]&-2[\tfrac{b-a}4]\\&-2[\tfrac{a+b-2}4]\end{aligned}&D\\[1ex]
a+(b+2)i&\begin{aligned}D-\tfrac{a+b-3}2+2[\tfrac12b]&-2[\tfrac{a+b}4]\\&-2[\tfrac{a-b-2}4]\end{aligned}&D+\tfrac{a+b-3}2\\[1ex]
a+(b-2)i&\begin{aligned}D+\tfrac{a+b+3}2+2[-\tfrac12b]&-2[\tfrac{-a-b}4]\\&-2[\tfrac{b-a-2}4]\end{aligned}&
\end{array}
\]
}

\[
\begin{array}{l|rl}
a+2+(b+2)i&2a-b+1+D&\text{oder }D+b-1\\
a+2+(b-2)i&-a-2b+1+D&D+a-1\\
a-2+(b+2)i&a+2b+1+D&D-a-1\\
a-2+(b-2)i&-2a+b+1+D&D-b-1
\end{array}
\]

\SourceLeaf{331}

\[
\begin{array}{l|l@{\qquad}l|l}
a+4+bi&D+a+b&a+8+bi&D+2\\
a+(b+4)i&D-a+b&&\\
a-4+bi&D-a-b&&\\
a+(b-4)i&D+a-b&&
\end{array}
\]
\[
\begin{array}{l|l}
a+4+(b+4)i&D+2b\\
a+4+(b-4)i&D+2a\\
a-4+(b+4)i&D+2a\\
a-4+(b-4)i&D+2b
\end{array}
\]

Das Ergebnis der vorhergehenden Untersuchungen ist also folgendes:
Für den Modul $m=a+bi$, wobei $a$ ungerade und $b$ gerade ist, gilt
\[
\begin{aligned}
D\frac{1+i}{m}&=\tfrac18(-aa+2ab+bb-8b+1)\\
&\quad\text{(und wenn }a+bi=1+(2+2i)(\alpha+\beta i))\\
&\text{oder }\tfrac18(-aa+2ab-3bb+1)\equiv-(\alpha-\beta)^2-\beta
\end{aligned}
\]
\[
\begin{aligned}
D\frac{1-i}{m}&=\tfrac18(+aa+2ab-bb-8b-1)\\
&\text{oder }\tfrac18(+aa+2ab+3bb-1)
\end{aligned}
\]
\[
\begin{aligned}
D\frac{-1-i}{m}&=\tfrac18(-aa+2ab+bb+1)\\
&=\beta+\alpha\alpha+2\alpha\beta-\beta\beta\equiv-\beta+(\alpha+\beta)^2
\end{aligned}
\]
\[
\begin{aligned}
D\frac{-1+i}{m}&=\tfrac18(+aa+2ab-bb-1)\\
&=\alpha+\alpha\alpha-2\alpha\beta-\beta\beta\equiv-\alpha-(\alpha+\beta)^2
\end{aligned}
\]
\[
\begin{aligned}
D\frac2m&=\tfrac12ab\\
D\frac im&=\tfrac14(aa+bb-1)\\
D\frac{-1}m&=\tfrac12(aa+bb-1)
\end{aligned}
\]

\begin{center}\emph{Allgemeiner Satz über die Dezidenten.}\end{center}
Es seien $A,B,C$ usw. verschiedene (ungerade komplexe) Primzahlen, von denen keine die Zahl $M$ teilt; dann gilt
\[
D\frac{M}{A^\alpha B^\beta C^\gamma D^\delta}=\alpha D\frac MA+\beta D\frac MB+\gamma D\frac MC+\text{usw.}
\]
\[
M^{\frac14(aa+bb-1)}\equiv i^{D\frac{M}{a+bi}}\ (\mathrm{mod.}\ (a+bi)\quad\text{wenn }a+bi\text{ eine Primzahl}
\]

\[
\begin{aligned}
D\frac{1+i}m&=\tfrac18(-aa+2ab-3bb+1)\\
&=-\tfrac18(3(a-b)\mp1)(a-b\mp1)\quad\text{wenn }a\equiv\substack{1\\3}\\
D\frac{1-i}m&=\tfrac18(+aa+2ab+3bb-1)\\
D\frac{-1-i}m&=\tfrac18(-aa+2ab+bb+1)\\
&=\tfrac18(a-b\mp1)(a-b\mp3)\quad\text{wenn }a\equiv\pm1\\
D\frac{-1+i}m&=\tfrac18(+aa+2ab-bb-1)
\end{aligned}
\]

\SourceLeaf{332}

Allgemein $m\equiv1\ \mathrm{mod.}(1+i)$
\[
\begin{aligned}
D\frac{1+i}m&=-\text{Realteil }\frac{(1+i)(m^4-1)}{16}=\text{Imaginärkoeff. }\frac{m^4-1}{8+8i}\\
D\frac{1-i}m&=+\text{Realteil }\frac{(1-i)(m^4-1)}{16}=\text{Imaginärkoeff. }\frac{m^4-1}{8-8i}
\end{aligned}
\]

\[
\begin{array}{c|rrrrrrrr}
\multicolumn{9}{c}{1+i\ (\mathrm{mod.}\ 16)}\\\hline
a&\multicolumn{8}{l}{\quad b}\\
&0&2&4&6&8&10&12&14\\\hline
1&0&3&3&0&2&1&1&2\\
3&3&3&0&2&1&1&2&0\\
5&1&2&0&3&3&0&2&1\\
7&2&0&3&3&0&2&1&1\\
9&2&1&1&2&0&3&3&0\\
11&1&1&2&0&3&3&0&2\\
13&3&0&2&1&1&2&0&3\\
15&0&2&1&1&2&0&3&3
\end{array}
\]

\Article{18}
\begin{center}\emph{Theorie des biquadratischen Restes $-1-2i$.}\end{center}
Der Modul $=m=a+bi$ sei so beschaffen, dass $a$ ungerade und $b$ gerade ist; außerdem setzen wir voraus, dass er eine Primzahl ist.

Die folgenden Schemata stellen den Dezidenten dar; von ihrer Identität überzeugt man sich leicht:
\begin{center}\resizebox{\textwidth}{!}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (1860,500);
\begin{pgfinterruptboundingbox}
\draw[line width=2.8bp] (78,178) -- (102,167);
\draw[line width=2.8bp] (109,164) -- (207,117);
\draw[line width=2.8bp] (214,113) -- (350,50) -- (476,307) -- (213,441) -- (78,178);
\draw[line width=2.8bp] (215,122) -- (215,441);
\draw[line width=2.8bp] (350,50) -- (350,255);
\draw[line width=2.8bp] (350,288) -- (350,317);
\draw[line width=2.8bp] (350,337) -- (350,374);
\draw[line width=2.8bp] (78,178) -- (415,177);
\draw[line width=2.8bp] (142,307) -- (476,307);
\fill (83,53) circle[radius=3.8bp];
\fill (216,50) circle[radius=3.8bp];
\fill (350,50) circle[radius=3.8bp];
\fill (482,50) circle[radius=3.8bp];
\fill (78,178) circle[radius=3.8bp];
\fill (214,177) circle[radius=3.8bp];
\fill (350,177) circle[radius=3.8bp];
\fill (482,177) circle[radius=3.8bp];
\fill (79,310) circle[radius=3.8bp];
\fill (213,307) circle[radius=3.8bp];
\fill (351,307) circle[radius=3.8bp];
\fill (476,307) circle[radius=3.8bp];
\fill (78,439) circle[radius=3.8bp];
\fill (213,441) circle[radius=3.8bp];
\fill (351,443) circle[radius=3.8bp];
\fill (481,442) circle[radius=3.8bp];
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (180,159) {\scalebox{3.8}{\ensuremath{2}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (279,135) {\scalebox{3.8}{\ensuremath{3}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (382,161) {\scalebox{3.8}{\ensuremath{2}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (171,237) {\scalebox{3.8}{\ensuremath{1}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (277,244) {\scalebox{3.8}{\ensuremath{0}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (388,239) {\scalebox{3.8}{\ensuremath{1}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (192,334) {\scalebox{3.8}{\ensuremath{2}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (276,352) {\scalebox{3.8}{\ensuremath{3}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (382,338) {\scalebox{3.8}{\ensuremath{2}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (42,177) {\scalebox{3.6}{\ensuremath{\frac12 m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (210,468) {\scalebox{3.8}{\ensuremath{0}}};
\draw[line width=2.8bp] (738,179) -- (1007,49) -- (1137,313) -- (870,445) -- cycle;
\draw[line width=2.8bp] (738,169) -- (738,49) -- (1007,49);
\draw[line width=2.8bp] (870,445) -- (1139,447) -- (1137,313);
\draw[line width=2.8bp] (870,49) -- (870,112);
\draw[line width=2.8bp] (870,122) -- (870,445);
\draw[line width=2.8bp] (1007,49) -- (1007,447);
\draw[line width=2.8bp] (738,179) -- (1072,179);
\draw[line width=2.8bp] (805,313) -- (1137,313);
\fill (738,50) circle[radius=3.8bp];
\fill (870,49) circle[radius=3.8bp];
\fill (1007,49) circle[radius=3.8bp];
\fill (1138,49) circle[radius=3.8bp];
\fill (738,179) circle[radius=3.8bp];
\fill (870,177) circle[radius=3.8bp];
\fill (1007,177) circle[radius=3.8bp];
\fill (1140,181) circle[radius=3.8bp];
\fill (739,314) circle[radius=3.8bp];
\fill (872,310) circle[radius=3.8bp];
\fill (1007,310) circle[radius=3.8bp];
\fill (1137,313) circle[radius=3.8bp];
\fill (741,445) circle[radius=3.8bp];
\fill (870,445) circle[radius=3.8bp];
\fill (1007,447) circle[radius=3.8bp];
\fill (1139,447) circle[radius=3.8bp];
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (801,88) {\scalebox{3.8}{\ensuremath{1}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (843,158) {\scalebox{3.8}{\ensuremath{2}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (916,71) {\scalebox{3.8}{\ensuremath{2}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (944,134) {\scalebox{3.8}{\ensuremath{3}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (922,360) {\scalebox{3.8}{\ensuremath{-1}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (961,426) {\scalebox{3.8}{\ensuremath{-2}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1038,335) {\scalebox{3.8}{\ensuremath{-2}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1052,401) {\scalebox{3.8}{\ensuremath{-3}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (704,177) {\scalebox{3.6}{\ensuremath{\frac12 m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (867,469) {\scalebox{3.8}{\ensuremath{0}}};
\draw[line width=2.8bp] (1459,43) .. controls (1439,86) and (1448,138) .. (1452,181) .. controls (1458,222) and (1442,237) .. (1427,246) .. controls (1454,265) and (1456,287) .. (1453,333) .. controls (1448,380) and (1450,411) .. (1459,430);
\draw[line width=2.8bp] (1830,151) -- (1830,41) -- (1560,41) -- (1560,175) -- (1830,175) -- (1830,166);
\draw[line width=2.8bp] (1696,41) -- (1696,175);
\draw[line width=2.8bp] (1560,175) -- (1830,41);
\fill (1560,41) circle[radius=4.3bp];
\fill (1696,41) circle[radius=4.3bp];
\fill (1830,41) circle[radius=4.3bp];
\fill (1560,175) circle[radius=4.3bp];
\fill (1696,175) circle[radius=4.3bp];
\fill (1830,175) circle[radius=4.3bp];
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1619,89) {\scalebox{3.8}{\ensuremath{1}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1663,151) {\scalebox{3.8}{\ensuremath{2}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1737,66) {\scalebox{3.8}{\ensuremath{2}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1763,136) {\scalebox{3.8}{\ensuremath{3}}};
\draw[line width=2.8bp] (1563,305) -- (1830,305) -- (1830,438) -- (1563,438) -- cycle;
\draw[line width=2.8bp] (1696,305) -- (1696,438);
\draw[line width=2.8bp] (1563,438) -- (1830,305);
\fill (1563,305) circle[radius=4.3bp];
\fill (1696,305) circle[radius=4.3bp];
\fill (1830,305) circle[radius=4.3bp];
\fill (1563,438) circle[radius=4.3bp];
\fill (1696,438) circle[radius=4.3bp];
\fill (1830,438) circle[radius=4.3bp];
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1619,353) {\scalebox{3.8}{\ensuremath{1}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1663,415) {\scalebox{3.8}{\ensuremath{2}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1737,330) {\scalebox{3.8}{\ensuremath{2}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1763,400) {\scalebox{3.8}{\ensuremath{3}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1512,112) {\scalebox{4.5}{\ensuremath{-}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1512,367) {\scalebox{4.5}{\ensuremath{+}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1549,195) {\scalebox{3.8}{\ensuremath{0}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (1545,456) {\scalebox{3.7}{\ensuremath{\frac12}}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}\end{center}

Der Kürze halber bezeichnen wir $S(x,x+\alpha,x+\alpha+\beta,x+\beta)$ mit $[x,\alpha,\beta]$, sodass
\[
\begin{aligned}
\relax
[x,\alpha,\beta]&=-[x,\beta,\alpha]=[x+\alpha,\beta,-\alpha]\\
&=-[x+\alpha,-\alpha,\beta]\\
&=[x+\alpha+\beta,-\alpha,-\beta]\\
&=-[x+\alpha+\beta,-\beta,-\alpha]
\end{aligned}
\]

\Needspace{16\baselineskip}
Setzt man ferner
\[
\frac{m}{-2-4i}=\frac{-a-2b}{10}+\frac{-b+2a}{10}i=Q
\]
\SourceLeaf{333}

so besteht der Dezident aus den folgenden acht Teilen:
\[
\begin{aligned}
\mathrm{I}&=[0,\tfrac12,-iQ]\\
-2\mathrm{II}&=-2[0,\tfrac12,Q]\\
\mathrm{III}&=+[Q,\tfrac12,-iQ]\\
\mathrm{IV}&=+[-iQ,\tfrac12,Q]\\
-3\mathrm{V}&=-3[Q,\tfrac12,Q]\\
-3\mathrm{VI}&=-3[2Q,\tfrac12,-iQ]\\
+2\mathrm{VII}&=+2[(1-i)Q,\tfrac12,Q]\\
+\mathrm{VIII}&=+[0,\tfrac12,\tfrac12im]
\end{aligned}
\]

Bezeichne $F$ einen beliebigen Elementarrest des Moduls $-1-2i$, so gilt
\[
\Sigma[2FQ,\tfrac12,iQ]=[0,-\tfrac12-i,\tfrac12im]
\]

Setzt man also für $F$ die Werte $0,1,i,-1,-i$ ein, so gilt
\[
\begin{array}{rll}
0={}&[0,\tfrac12,iQ]&=\mathrm{IX}\\
&+[2Q,\tfrac12,iQ]&=\mathrm{X}\pdot\\
&+[2iQ,\tfrac12,iQ]&=\mathrm{XI}\\
&+[-2Q,\tfrac12,iQ]&=\mathrm{XII}\\
&+[-2iQ,\tfrac12,iQ]&=\mathrm{XIII}\\
&-[0,-\tfrac12-i,\tfrac12im]&=-\mathrm{XIV}
\end{array}
\]

Man addiere dies zum vorigen Wert des Dezidenten. Aus dieser Verbindung ergeben sich die folgenden Resultate:

(1) Da $(1+2i)Q+\frac12$ eine ganze Zahl ist, gilt
\[
\begin{aligned}
\mathrm{XI}&=[-Q-\tfrac12,\tfrac12,iQ]= -[-Q,-\tfrac12,iQ]\\
&=-[Q,\tfrac12,-iQ]
\end{aligned}
\]
also
\[
\mathrm{III}+\mathrm{XI}=0
\]

(2) Wir fassen $\mathrm{IV},-3\mathrm{V},\mathrm{X},\mathrm{XIII}$ auf folgende Weise zusammen:
\[
\begin{aligned}
\mathrm{IV}&=+[-2Q+\tfrac12i,\tfrac12,Q]=[-2iQ-\tfrac12,\tfrac12i,iQ]\\
\mathrm{V}^{\prime}&=-[2Q,+\tfrac12,-Q]=-[-2iQ,-\tfrac12i,iQ]\\
\mathrm{X}&=[+iQ-\tfrac12i,\tfrac12,iQ]\\
&=[-iQ+\tfrac12i,-\tfrac12,-iQ]=[-2iQ-\tfrac12+\tfrac12i,\tfrac12,iQ]\\
\mathrm{XIII}&=[-2iQ,\tfrac12,iQ]
\end{aligned}
\]

\SourceLeaf{334}

Das gesamte Ergebnis aus diesen Teilen ist also
\[
\begin{aligned}
&-4\mathrm{V}\\
&+R(-2iQ)-R(-iQ)-I(-2iQ)+I(-iQ)\\
&-\text{Quadr. }[-2iQ-\tfrac14+\tfrac14i]\\
&+\text{Quadr. }[-2iQ+\tfrac14-\tfrac14i]
\end{aligned}
\]

(3) Fasst man $\mathrm{I},-2\mathrm{II},-3\mathrm{VI},+2\mathrm{VII},+\mathrm{IX},+\mathrm{XII}$ zusammen, so ergibt sich
\[
\begin{aligned}
\mathrm{I}&=[0,\tfrac12,-iQ]\\
\mathrm{II}&=[0,-\tfrac12i,-iQ]\\
\mathrm{VI}&=[iQ-\tfrac12i,\tfrac12,-iQ]=[\tfrac12-\tfrac12i,-\tfrac12,iQ]\\
&=[-\tfrac12+\tfrac12i,\tfrac12,-iQ]\\
\mathrm{VII}&=[-Q-\tfrac12i,\tfrac12,Q]=[-\tfrac12+\tfrac12i,-\tfrac12,-Q]\\
&=[+\tfrac12+\tfrac12i,-\tfrac12i,-iQ]\\
\mathrm{IX}&=[0,-\tfrac12,-iQ]\\
\mathrm{XII}&=[-iQ+\tfrac12i,\tfrac12,iQ]=[\tfrac12+\tfrac12i,-\tfrac12,-iQ]
\end{aligned}
\]
\[
\begin{aligned}
={}&+4\mathrm{I}-4\mathrm{II}-4\mathrm{VI}+4\mathrm{XII}\\
&-I(\tfrac12i)+I(-iQ+\tfrac12i)+I0-I(-iQ)-2R0+2R(-iQ)\\
&+2\text{Quadr. }(-iQ+\tfrac14+\tfrac14i)\\
={}&4\mathrm{I}-4\mathrm{II}-4\mathrm{VI}+4\mathrm{XII}\\
&+R(-1-2i)Q-R(-2iQ)-I(-iQ)+2R(-iQ)\\
&+2\text{Quadr. }(-2iQ+\tfrac14+\tfrac14i)
\end{aligned}
\]

Dies alles zusammen ergibt folglich
\[
\begin{aligned}
&+4\mathrm{I}-4\mathrm{II}-4\mathrm{V}-4\mathrm{VI}+4\mathrm{XII}+\tfrac12(a-1)-\tfrac12b\\
&+\text{Quadr. }(-2iQ+\tfrac14-\tfrac14i)\\
&+2\text{Quadr. }(-2iQ+\tfrac14+\tfrac14i)\\
&-\text{Quadr. }(-2iQ-\tfrac14+\tfrac14i)
\end{aligned}
\]

Schließlich ergibt sich $\mathrm{VIII}-\mathrm{XIV}=\frac12(a-1)+\frac12b$.
Da die drei Quadratteile dem Dezidenten von $\frac{m}{-1-2i}$ gleich sind, gilt also
\[
\text{Dez. }\frac{-1-2i}{m}\equiv a-1+\text{Dez. }\frac{m}{-1-2i}\quad\text{Was zu beweisen war.}
\]

Wahrscheinlich lässt sich der Beweis noch erheblich dadurch vereinfachen, dass
\[
\text{Dez. }\frac{1+2i}{m}=\vcenter{\hbox{\resizebox{.35\textwidth}{!}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (620,220);
\begin{pgfinterruptboundingbox}
\draw[line width=2.1bp] (147,35) -- (485,32) -- (213,173) -- cycle;
\node[inner sep=0pt,outer sep=0pt,anchor=east] at (138,34) {\scalebox{2.6}{\ensuremath{\frac12(1+i)m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=west] at (494,32) {\scalebox{2.6}{\ensuremath{(-1+i)m}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (205,194) {\scalebox{3.6}{\ensuremath{0}}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}}}
\]

\SourceLeaf{335}

\Article{19}
Durch Induktion wurde Folgendes gefunden:
\[
\begin{aligned}
\text{Dez. }\frac{a-bi}{a+bi}&\equiv\frac{aa+2ab-1}{4},& a&\equiv1\ (\mathrm{mod.}\ 4)\\
&\equiv\frac{aa+2ab+2bb-1}{4},&a+bi&\equiv1\ (\mathrm{mod.}\ 2+2i)
\end{aligned}
\]

Damit hängt Folgendes zusammen:
Es sei $aa+bb=p$ (Primzahl), $a\equiv1\ (\mathrm{mod.}\ 4)$
\[
\begin{aligned}
1\pdot2\pdot3\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\tfrac14(p-1)&\equiv\alpha\ \mathrm{mod.}p\\
\tfrac14(p+3)\pdot\tfrac14(p+7)\ldots\tfrac12(p-1)&\equiv\beta\\
\tfrac12(p+1)\pdot\tfrac12(p+3)\ldots\tfrac34(p-1)&\equiv\gamma\\
\tfrac14(3p+1)\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.}\ p-1&\equiv\delta
\end{aligned}
\]
so gilt
\[
\begin{aligned}
\alpha&\equiv\delta,&\beta&\equiv\gamma&\text{wenn }\tfrac12b\text{ gerade}\\
\alpha&\equiv-\delta,&\beta&\equiv-\gamma&\text{wenn }\tfrac12b\text{ ungerade}
\end{aligned}
\]
\[
\begin{gathered}
\pm\alpha\beta\equiv i,\quad\pm\beta\beta\equiv2b,\quad\frac\beta\alpha\equiv2a,\\
\frac\beta{1+\alpha\beta}\equiv\surd a,\quad\tfrac12\beta(1-\alpha\beta)\equiv\surd a
\end{gathered}
\]

Es kommt demnach nur noch darauf an, die Dezidenten bei reellen Resten zu bestimmen.
\[
\begin{gathered}
a^{\frac14bb}\pdot b^{\frac14(aa-1)}\equiv1\ (\mathrm{mod.}\ (aa+bb))\\
\text{wenn }a\equiv1)(\mathrm{mod.}\ 4)\quad b\text{ gerade}\quad aa+bb\text{ Primzahl}
\end{gathered}
\]

Will man nur mit reellen Zahlen arbeiten, so kommt es auf den folgenden Hauptsatz an. Es sei $a-1$ durch $4$ und $b$ durch $2$ teilbar; $a$ und $b$ seien ohne gemeinsamen Teiler, und $k$ bezeichne die Zahlen $1,2,3\ldots aa+bb-1$.
Es sei
\begin{list}{}{\setlength{\labelwidth}{1.5em}\setlength{\leftmargin}{2em}}
\item[$\alpha$] die Anzahl aller Werte von $k$, für die die kleinsten Reste von $ak,\allowbreak bk,\quad\allowbreak aak,\quad\allowbreak abk$ alle zwischen $0$ und $\frac12(aa+bb)$ liegen
\item[$\beta$] $ak,bk,\quad aak,-abk$
\item[$\gamma$] $ak,bk,-aak,-abk$
\item[$\delta$] $ak,bk,-aak,\quad abk$
\end{list}
Dann ist $\beta+2\gamma+3\delta-\frac14(aa-1)$ durch $4$ teilbar.
\BookRule{.35\textwidth}

\clearpage
\SourceLeaf{336}

\section*{[II.]}
\begin{center}VORBEREITUNGEN ZUR ALLGEMEINEN THEORIE\\DER BIQUADRATISCHEN RESTE.\end{center}
\pdfbookmark[1]{II. Vorbereitungen zur allgemeinen Theorie der biquadratischen Reste}{de-nachlass-biquadratic-II}
\BookRule{.15\textwidth}
\par\medskip\pdfbookmark[2]{(1.)}{de-nachlass-biquadratic-II-prefatory-1}\centerline{(1.)}\smallskip
Es sei $P=x+iy$, wobei weder $x$ noch $y$ eine ganze Zahl ist. Wir bezeichnen die Zahl $+1$ mit $LP,L^{\prime}P,L^{\prime\prime}P,L^{\prime\prime\prime}P$, je nachdem $P$ im ersten, zweiten, dritten oder vierten Quadranten liegt (im ersten und zweiten Quadranten ist $[y]$ gerade, im dritten und vierten ungerade; im ersten und vierten ist $[x]$ gerade, im zweiten und dritten ungerade). In allen Fällen, in denen diese Zeichen nicht $=1$ sind, werden sie als $=0$ vorausgesetzt. Dann gelten die folgenden $24$ Relationen:

\[
\begin{array}{lll}
L(P\pm1)=L^{\prime}P&L(P\pm i)=L^{\prime\prime\prime}P&L(P\pm1\pm i)=L^{\prime\prime}P\\
L^{\prime}(P\pm1)=LP&L^{\prime}(P\pm i)=L^{\prime\prime}P&L^{\prime}(P\pm1\pm i)=L^{\prime\prime\prime}P\\
L^{\prime\prime}(P\pm1)=L^{\prime\prime\prime}P&L^{\prime\prime}(P\pm i)=L^{\prime}P&L^{\prime\prime}(P\pm1\pm i)=LP\\
L^{\prime\prime\prime}(P\pm1)=L^{\prime\prime}P&L^{\prime\prime\prime}(P\pm i)=LP&L^{\prime\prime\prime}(P\pm1\pm i)=L^{\prime}P
\end{array}
\]
\[
\begin{array}{lll}
LiP=L^{\prime\prime\prime}P&L(-P)=L^{\prime\prime}P&L(-iP)=L^{\prime}P\\
L^{\prime}iP=LP&L^{\prime}(-P)=L^{\prime\prime\prime}P&L^{\prime}(-iP)=L^{\prime\prime}P\\
L^{\prime\prime}iP=L^{\prime}P&L^{\prime\prime}(-P)=LP&L^{\prime\prime}(-iP)=L^{\prime\prime\prime}P\\
L^{\prime\prime\prime}iP=L^{\prime\prime}P&L^{\prime\prime\prime}(-P)=L^{\prime}P&L^{\prime\prime\prime}(-iP)=LP
\end{array}
\]

\par\medskip\pdfbookmark[2]{(2.)}{de-nachlass-biquadratic-II-prefatory-2}\centerline{(2.)}\smallskip
Mit $PP^{\prime}$ oder $z$ bezeichnen wir eine Linie, die bei $P$ beginnt und bei $P^{\prime}$ endet. Sie muss nicht gerade sein. Wir geben allen von $2x+2iy$ nach $2x+(2y+1)i$ gezogenen geraden Linien (wobei $x,y$ sämtliche ganzen Zahlen durchlaufen) eine positive und eine negative Seite; als positive wählen wir die rechte, als negative die linke. Mit $Tz$ bezeichnen wir die Anzahl aller Schnitte
\SourceLeaf{337}

der Linie $z$ mit den eben beschriebenen Linien, wobei diejenigen positiv gezählt werden, bei denen $z$ von der negativen auf die positive Seite übergeht, und die anderen negativ. Ferner setzen wir
\[
Tz-T(z-1)=Sz
\]

\Needspace{18\baselineskip}
($z-1$ ist eine zu $z$ parallele Linie, die vom Punkt $P-1$ nach $P^{\prime}-1$ geht). Offenbar brauchen wir dem obigen Liniensystem nur noch die von $2x+1+2yi$ nach $2x+1+(2y+1)i$ gezogenen Linien hinzuzufügen und deren linke Seiten als positiv und die rechten als negativ zu betrachten, um in $Sz$ die Anzahl aller Schnitte von $z$ mit diesem doppelten System gerader Linien zu erkennen. Ferner gilt
\[
\begin{aligned}
T(-z)&=-T(z+i)\\
T(z)+T(z+i)&=[\tfrac12x]-[\tfrac12x^{\prime}]\\
S(z+1)&=-Sz\\
S(z+i)&=-Sz+LP+L^{\prime\prime\prime}P-LP^{\prime}-L^{\prime\prime\prime}P^{\prime}\\
S(z+1+i)&=Sz-LP+L^{\prime\prime\prime}P+LP^{\prime}+L^{\prime\prime\prime}P^{\prime}\\
Siz&=Sz-LP+LP^{\prime}\\
S(-z)&=Sz-LP-L^{\prime\prime\prime}P+LP^{\prime}+L^{\prime\prime\prime}P^{\prime}\\
S(-iz)&=Sz+L^{\prime}P-L^{\prime}P^{\prime}
\end{aligned}
\]

\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[2]{Art. #1}{de-nachlass-biquadratic-II-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\Article{1}
Wir betrachten in der Ebene zwei Arten von Punkten: erstens diejenigen, denen ganze Zahlen entsprechen; zweitens diejenigen, die durch Produkte ganzer Zahlen mit der Größe $Q=\frac{m}{2M}$ bestimmt sind. Wir können sie als Punkte erster und Punkte zweiter Ordnung unterscheiden.

\Article{2}
Verbindet man jeden Punkt zweiter Ordnung mit seinen vier Nachbarn durch gerade Linien, die wir \emph{Ligaturen} nennen werden, so wird die ganze Ebene in unendlich viele Quadrate geteilt. Die Punkte erster Ordnung liegen teils innerhalb dieser Quadrate, teils auf den Ligaturen innerhalb ihrer
\SourceLeaf{338}

Grenzen und teils auf den Grenzen der Ligaturen; Letzteres gilt, wenn sie zugleich Punkte zweiter Ordnung sind. Ist $kQ$ ein solcher Punkt, so muss, sofern $m,M$ ohne gemeinsamen Teiler und beide ungerade sind, $k$ durch $M$ teilbar sein.

\Article{3}
Bei den Ligaturen können wir auch zwischen Anfangs- und Endpunkt unterscheiden, also $PQ$ von $QP$, oder diese Unterscheidung in einigen Fällen beiseitelassen. Zwei solche Ligaturen nennen wir entgegengesetzte. Im Allgemeinen lassen sich die Ligaturen am bequemsten durch ihren Anfangs- und Endpunkt bezeichnen, die man gegebenenfalls in eine Klammer einschließen kann. Die zu einer Ligatur entgegengesetzte soll durch doppeltes Überstreichen angezeigt werden: $QP=\overline{\overline{PQ}}$.

\Needspace{13\baselineskip}
\Article{4}
Jedes der betrachteten Quadrate wird von vier solchen Ligaturen eingeschlossen
\[
\begin{gathered}
\{kQ,(k+1)Q\},\ \{(k+1)Q,(k+1+i)Q\},\\
\{(k+1+i)Q,(k+i)Q\},\ \{(k+i)Q,kQ\}\dotsfour\Omega
\end{gathered}
\]
denen es zur Rechten liegt. Dabei ist es wichtig, auf die Form der Zahl $k$ zu achten. Wir unterscheiden vier Arten von Quadraten, je nachdem $k\equiv0,1,1+i,i\ (\mathrm{mod.}\ 2)$ gilt, und verwenden die Zahlen $0,1,2,3$, die wir die jeweiligen Intensoren der Quadrate nennen.

\Article{5}
Den Ligaturen geben wir dieselben Intensoren wie den Quadraten, die ihnen zur Rechten liegen.

\Article{6}
Nun haben wir ein anderes, größeres Quadrat $\Omega^{\prime}$ zu betrachten, nämlich dasjenige, das entsteht, wenn das in $4$ für $k=0$ angegebene mit $M$ multipliziert wird. Es wird also von den geraden Linien $\mu,\mu^{\prime},\mu^{\prime\prime},\mu^{\prime\prime\prime}$ begrenzt
\[
\{0,\tfrac12m\},\ \{\tfrac12m,\tfrac12(1+i)m\},\ \{\tfrac12(1+i)m,\tfrac12im\},\ \{\tfrac12im,0\}
\]
Es besteht aus ganzen Quadraten $\Omega$ und Teilen solcher Quadrate. Man zähle
\SourceLeaf{339}

alle Punkte erster Ordnung in seinem Innern zusammen, indem man für jeden Punkt den Intensor des Quadrats $\Omega$ nimmt, in dem er liegt. Diese Summe oder ihr kleinster Rest modulo $4$ heißt der Dezident von $M$ für den Modul $m$ und bestimmt die biquadratische Modalität von $M$ bezüglich dieses Moduls.

\Article{7}
Wir zerlegen das Quadrat $\Omega^{\prime}$ auf folgende Weise in $5$ Teile. Man verbinde den Punkt $0$ mit $\frac14(1+i)(m-1)$ durch die Linie $\lambda$, die ausschließlich entlang Ligaturen innerhalb von $\Omega^{\prime}$ verläuft. Es sei
\[
\tfrac12m+i\lambda=\lambda^{\prime},\quad\tfrac12(1+i)m-\lambda=\lambda^{\prime\prime},\quad\tfrac12im-i\lambda=\lambda^{\prime\prime\prime}
\]
Diese $4$ Linien gehen also von den Ecken des Quadrats $\Omega^{\prime}$ ins Innere und enden an den vier Ecken des innersten Quadrats. Dessen Intensor ist $0$, wenn $m\equiv1\ (\mathrm{mod.}\ 2+2i)$; die Ligaturen dieses Quadrats seien $\nu,\nu^{\prime},\nu^{\prime\prime},\nu^{\prime\prime\prime}$.

Die $5$ Teile werden also begrenzt sein durch
\[
\begin{array}{rll}
\mathrm{I}.&\ldots&\mu,\ \lambda^{\prime},\ \overline{\overline\nu},\ \overline{\overline\lambda}\\
\mathrm{II}.&\ldots&\mu^{\prime},\ \lambda^{\prime\prime},\ \overline{\overline{\nu^{\prime}}},\ \overline{\overline{\lambda^{\prime}}}\\
\mathrm{III}.&\ldots&\mu^{\prime\prime},\ \lambda^{\prime\prime\prime},\ \overline{\overline{\nu^{\prime\prime}}},\ \overline{\overline{\lambda^{\prime\prime}}}\\
\mathrm{IV}.&\ldots&\mu^{\prime\prime\prime},\ \lambda,\ \overline{\overline{\nu^{\prime\prime\prime}}},\ \overline{\overline{\lambda^{\prime\prime\prime}}}\\
\mathrm{V}.&\multicolumn{2}{l}{\text{das innere Quadrat }\nu,\ \nu^{\prime},\ \nu^{\prime\prime},\ \nu^{\prime\prime\prime}}
\end{array}
\]
Der Dezident ist also die Aufzählung aller Punkte erster Ordnung in I. II. III. IV.

\Article{8}
Der Kürze halber soll der Intensor eines beliebigen Punktes der Intensor des Quadrats sein, in dem er liegt, und durch ein vorangestelltes $\Upsilon$ bezeichnet werden.

\Article{9}
Der Dezident ist also
\[
\Sigma\Upsilon P+\Sigma\Upsilon P^{\prime}+\Sigma\Upsilon P^{\prime\prime}+\Sigma\Upsilon P^{\prime\prime\prime}
\]
wobei $P$ alle Punkte in I. usw. bezeichnet.

\SourceLeaf{340}

\Article{10}
Wir betrachten nun noch den Bereich $\mathrm{VI}=-i\mathrm{IV}$, der außerhalb von $\Omega^{\prime}$ liegt, sich aber entlang $\mu$ an I anschließt und mit ihm zusammen den Bereich $\omega$ bildet, der aus $AA+BB$ vollständigen Quadraten besteht. Bezeichnet $\Pi$ alle ganzen und $\Pi^{\prime}$ alle um $\frac12i$ vermehrten ganzen Punkte dieses Bereichs, so lässt sich leicht beweisen, dass der Dezident
\[
\begin{aligned}
={}&\Sigma\Upsilon\Pi-\Sigma\Upsilon\Pi^{\prime}+\text{Anzahl aller ganzen Punkte innerhalb VI}\\
&-\text{Anzahl aller halben Punkte innerhalb VI.}
\end{aligned}
\]

\Article{11}
Man stelle sich von jedem ganzen Punkt $k$ nach $k+\frac12i$ gerade Linien gezogen vor, deren rechte Seite als positiv und deren linke als negativ gilt. Es sei $l$ eine Linie, und $Sl$ bezeichne die Summe aller Schnitte von $l$ mit diesem Liniensystem, wobei diejenigen positiv gezählt werden, bei denen $l$ von der negativen auf die positive Seite übergeht, und die entgegengesetzten Schnitte negativ. Für den Dezidenten gilt dann der folgende Ausdruck:
\[
\Sigma(\Upsilon l\pdot Sl)+\Sigma Sl^{\prime}-S\mu
\]

Dabei bezeichnet $l$ alle Ligaturen der Quadrate in $\omega$ (stets so genommen, dass die Quadrate ihnen zur Rechten liegen), und $l^{\prime}$ diejenigen Ligaturen, die auf dem Umfang der Figur $\omega$ zwischen $0$ und $\frac12m$ liegen, also außerhalb von $\Omega^{\prime}$.

Alle Ligaturen $l$ bestehen aus
\begin{enumerate}
\item[1)] $l^{\prime}$;
\item[2)] $l^{\prime\prime}$, den innerhalb von $\Omega^{\prime}$ liegenden Grenzligaturen, also $\lambda^{\prime},\overline{\overline\nu},\overline{\overline\lambda}$;
\item[3)] $l^{\prime\prime\prime}$, die im Innern von $\omega$ liegen.
\end{enumerate}
Verstünde man unter $l$ unbestimmt alle Ligaturen, die innerhalb von $\omega$ oder auf den Grenzen dieser Figur liegen, sofern sie von Punkten $\frac{km}{2M}$ ausgehen, wobei $k$ durch $1+i$ teilbar ist, so wäre der Dezident
\[
=\Sigma\alpha\pdot Sl-S\mu
\]

\begin{list}{}{\setlength{\labelwidth}{5em}\setlength{\leftmargin}{5.5em}}
\item[wobei $\alpha=1$] für alle Ligaturen im Innern von $\omega$;
\item[$\alpha=\Upsilon l+1$] für alle Grenzligaturen außerhalb von $\Omega^{\prime}$, deren Richtung entlang der von $0$ nach $\frac12m$ gehenden Grenze verläuft;
\end{list}

\SourceLeaf{341}

\begin{list}{}{\setlength{\labelwidth}{9em}\setlength{\leftmargin}{9.5em}}
\item[$\alpha=-(\Upsilon\overline{\overline\lambda}+1)=-\Upsilon l$] für alle auf dieser Grenze, die in entgegengesetzter Richtung verlaufen;
\item[$\alpha=\Upsilon l$] für alle Grenzligaturen innerhalb von $\Omega^{\prime}$, deren Richtung auf $0$ zugeht;
\item[$\alpha=-\Upsilon l+1$] für alle Grenzligaturen innerhalb von $\Omega^{\prime}$, deren Richtung von $0$ wegführt.
\end{list}

\Article{12}
Wir können nun sämtliche vorkommenden $l$ (nach dem letzten Verfahren) paarweise zusammenfassen, nämlich $l$ mit $\overline{\overline{\frac12m-l}}$, die wir verbundene Ligaturen nennen wollen. Eine einzige ist davon ausgenommen, die isoliert steht oder mit ihrer verbundenen Ligatur identisch ist, nämlich diejenige, die von
\[
\tfrac12(M-1)\pdot\frac{m}{2M}\quad\text{nach}\quad\tfrac12(M+1)\frac{m}{2M}\quad\text{läuft}
\]
Für verbundene Ligaturen ist $\alpha$ stets gleich.
\BookRule{.3\textwidth}

\clearpage
\par\bigskip\Needspace{7\baselineskip}
\pdfbookmark[1]{Theorie der biquadratischen Reste. III}{de-nachlass-biquadratic-III}
\begin{center}[III.]\par\medskip\textsc{Theorie der biquadratischen Reste.}\end{center}
\BookRule{.08\textwidth}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[2]{Art. #1}{de-nachlass-biquadratic-III-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\Article{1}
Die kleinsten Reste zum Modul $m=a+bi$ sind die ganzen Zahlen $\mu=\alpha+\beta i$, für die bei $\frac{\mu}{m}=x+yi$ die Größen $x$ und $y$ positiv und kleiner als $1$ sind. Hinzu kommt der Rest $0$\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{und, falls $a$ und $b$ einen gemeinsamen Teiler $e$ haben, die Zahlen $\frac{m}{e},\frac{2m}{e},\frac{3m}{e}\dotstwo\frac{(e-1)m}{e}$. Diesen Fall wollen wir jedoch vorerst aus der Untersuchung ausschließen.}\endgroup. Ihre Anzahl ist $=aa+bb$.

\Article{2}
Ist $aa+bb$ ungerade, so hat $aa+bb$ die Form $4n+1$. Lässt man den kleinsten Rest $0$ weg, so zerfallen die übrigen in vier Klassen. Zur ersten Klasse $f$ zählen wir diejenigen, bei denen $x$ und $y$ kleiner als $\frac12$ sind,
\SourceLeaf{342}
\[
\begin{array}{lcll}
\text{die zweite}&f^{\prime}&\text{bei denen }x>\tfrac12,&y<\tfrac12\\
\text{dritte}&f^{\prime\prime}&x>\tfrac12,&y>\tfrac12\\
\text{vierte}&f^{\prime\prime\prime}&x<\tfrac12,&y>\tfrac12
\end{array}
\]
Man erhält alle Reste
\[
\begin{array}{rcl}
f^{\prime}&\text{aus}&if+m\\
f^{\prime\prime}&\text{aus}&-f+(1+i)m\\
f^{\prime\prime\prime}&\text{aus}&-if+im
\end{array}
\]

\Needspace{27\baselineskip}\Article{3}
Es sei $M$ eine andere Zahl, die mit $m$ keinen Faktor gemeinsam hat. Dann gilt
\[
M^{aa+bb-1}\equiv1\ (\mathrm{mod.}\ m)
\]
folglich ist $M^{\frac14(aa+bb-1)}$ entweder $\equiv1$, oder $\equiv i$, oder $\equiv-1$, oder $\equiv-i$, das heißt $\equiv i^{\varepsilon}$, wobei $\varepsilon$ eine der vier Zahlen $0,1,2,3$ bezeichnet. Im ersten Fall ist $M$ ein biquadratischer Rest von $m$, also auch ein quadratischer. Im dritten Fall ist $M$ ein quadratischer, aber kein biquadratischer Rest; im zweiten und vierten Fall sowohl ein quadratischer als auch ein biquadratischer Nichtrest. Wir nennen dieses $\varepsilon$, von dem der biquadratische Charakter der Zahl $M$ bezüglich des Moduls $m$ abhängt, den Dezidenten von $M$ zum Modul $m$. Durch Induktion erhält man den folgenden schönen Satz. „Sind $M$ und $m$ ungerade Primzahlen der Form $1+(2+2i)\mu$, wobei $\mu$ eine ganze Zahl ist, so ist die Differenz der beiden Dezidenten, von $M$ zum Modul $m$ und von $m$ zum Modul $M$, entweder $=0$ oder $=2$; das Erste gilt, wenn wenigstens eine der Zahlen $m,M$ die Form $1+4N$ hat, das Andere, wenn beide die Form $1+2i+4N$ haben.“ Dieser Reziprozitätssatz ist dem für quadratische Reste bei ausschließlich reellen Zahlen analog.

\Article{4}
Man multipliziere alle Zahlen $f$ mit $M$ und bestimme ihre kleinsten Reste zum Modul $m$. Befinden sich darunter
\[
\begin{array}{cll}
\alpha&\text{zu }f&\text{gehörig}\\
\beta&f^{\prime}&\\
\gamma&f^{\prime\prime}&\\
\delta&f^{\prime\prime\prime}&
\end{array}
\]
so ist $\varepsilon\equiv\beta+2\gamma+3\delta\ (\mathrm{mod.}\ 4)$.

\SourceLeaf{343}
Beweis. Die Gesamtheit derjenigen Zahlen aus $f$, deren Produkte mit $M$ Reste aus $f$ ergeben, sei $g$; die Gesamtheit derjenigen, deren Produkte Reste aus $f^{\prime}$ ergeben, sei $g^{\prime}$, und ebenso $g^{\prime\prime}\pdot g^{\prime\prime\prime}$. Dann sind die kleinsten Reste von
\begingroup\postdisplaypenalty=10000
\[
-ig^{\prime}M,\quad -g^{\prime\prime}M,\quad ig^{\prime\prime\prime}M
\]
sämtlich in $f$ enthalten und sowohl voneinander als auch von den kleinsten Resten der Produkte $gM$ verschieden. Folglich ist das Produkt aller
\[
gM,\quad -ig^{\prime}M,\quad -g^{\prime\prime}M,\quad +ig^{\prime\prime\prime}M
\]
zum Produkt aller $f$ kongruent, also auch zum Produkt aller $g,g^{\prime},g^{\prime\prime},g^{\prime\prime\prime}$. Jenes Produkt ist aber gleich dem Produkt aller $g,g^{\prime},g^{\prime\prime},g^{\prime\prime\prime}$ multipliziert mit
\[
M^{\alpha}\pdot(-iM)^{\beta}\pdot(-M)^{\gamma}\pdot(iM)^{\delta}
\]
also ist dieses letzte Produkt $\equiv1$
\[
\begin{aligned}
\text{folglich}\qquad&M^{\alpha+\beta+\gamma+\delta}(-i)^{\beta}(-1)^{\gamma}i^{\delta}\equiv1\\
\text{oder}\qquad&M^{\alpha+\beta+\gamma+\delta}\equiv i^{\beta}(-1)^{\gamma}(-i)^{\delta}\equiv i^{\beta+2\gamma+3\delta}
\end{aligned}
\]
woraus der Satz unmittelbar folgt.\endgroup

\Needspace{19\baselineskip}\Article{5}
Ob der kleinste Rest einer Zahl $N$ zum Modul $m$ zur Klasse $f,f^{\prime},f^{\prime\prime}$ oder $f^{\prime\prime\prime}$ gehört, lässt sich leicht entscheiden. Ist nämlich $\omega$ die in $\frac{N}{m}$ enthaltene ganze Zahl, so ist jener Rest $=N-\omega m$ und gehört somit zu $f,f^{\prime},f^{\prime\prime}$, je nachdem nach dem Ansatz
\[
\frac{N}{m}-\omega=x+iy
\]
die folgenden Bedingungen gelten:
\[
\begin{array}{ll}
x<\tfrac12,&y<\tfrac12\\
x>\tfrac12,&y<\tfrac12\\
x>\tfrac12,&y>\tfrac12\\
x<\tfrac12,&y>\tfrac12
\end{array}
\]
In diesen $4$ Fällen ist die in $\frac{2N}{m}$ enthaltene ganze Zahl der Reihe nach die folgende:
\SourceLeaf{344}
\[
\begin{array}{l}
2\omega\\
2\omega+1\\
2\omega+1+i\\
2\omega+i
\end{array}
\]
Daraus ist ersichtlich, dass der kleinste Rest von $N$ zum Modul $m$ zu $f,f^{\prime},f^{\prime\prime},f^{\prime\prime\prime}$ gehört, je nachdem die folgenden Bedingungen gelten, wenn man die in $\frac{2N}{m}$ enthaltene ganze Zahl $=\xi+\eta i$ setzt:
\[
\begin{array}{ll}
\xi\ \text{gerade}&\eta\ \text{gerade}\\
\xi\ \text{ungerade}&\eta\ \text{gerade}\\
\xi\ \text{ungerade}&\eta\ \text{ungerade}\\
\xi\ \text{gerade}&\eta\ \text{ungerade}
\end{array}
\]

\Needspace{27\baselineskip}\Article{6}
Danach erhält man den Dezidenten von $M$ zum Modul $m$ wie folgt. Man bestimme die ganzen Zahlen, die in den einzelnen $\frac{2fM}{m}$ enthalten sind. Bezeichnet man diese allgemein mit $x+yi$, so lasse man diejenigen ganz außer Acht, bei denen $x$ und $y$ beide gerade sind; man rechne für jede derjenigen, bei denen $x$ ungerade und $y$ gerade ist, eins, nehme für jede derjenigen, bei denen $x$ und $y$ beide ungerade sind, zwei und für jede derjenigen, bei denen $x$ gerade und $y$ ungerade ist, drei. Von der Summe aller dieser Zahlen nehme man den kleinsten Rest modulo $4$; dies ist der gesuchte Dezident. Wir drücken dies so aus:
\[
\mathrm{Dec.}\frac{M}{m}=\Sigma n
\]
wobei $[\frac{2fM}{m}]=x+yi$ und $n=0$ zu setzen ist, wenn $x$ gerade und $y$ gerade ist
\[
\begin{array}{cll}
1&x\ \text{ungerade}&y\ \text{gerade}\\
2&x\ \text{ungerade}&y\ \text{ungerade}\\
3&x\ \text{gerade}&y\ \text{ungerade}
\end{array}
\]
Der Kürze halber wollen wir $n$ mit der Charakteristik $\Theta$ bezeichnen, \mbox{$n=\Theta\frac{2fM}{m}$}\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Um zu entscheiden, zu welcher Klasse $M$ bezüglich $m$ gehört, wählt man diejenigen Werte von $k$ (unter den Zahlen $1,2,3\ldots p-1$) aus, für die $[\frac{2km^{\prime}M}{p}]$ gerade wird, und addiert $-\Sigma[\frac{2km^{\prime}}{p}]^2$. Nimmt man $k$ nur bis $\frac12p$, so ist zu summieren
\[
-\Sigma\{[\frac{2km^{\prime}M}{p}]^2+[\frac{2km^{\prime}}{p}]^2\}
\]
für diejenigen Werte von $[\frac{2km^{\prime}M}{p}]$, die durch $1+i$ teilbar sind.}\endgroup.

\clearpage
\SourceLeaf{345}
\par\medskip\Needspace{4\baselineskip}\pdfbookmark[2]{Art. 7. 8.}{de-nachlass-biquadratic-III-art-7-8}\centerline{\textbf{7. 8.}}\nobreak\smallskip
Diese Regel ist allgemein, welche Zahl $M$ auch bezeichnet. Für den Fall, der zunächst Gegenstand unserer Untersuchung sein soll, in dem $M$ als ungerade und von der Form $1+(2+2i)N$ vorausgesetzt wird, ist eine etwas abgeänderte Regel zweckmäßiger.

Man denke sich die Zahlen $f$ erneut in $4$ Klassen zerlegt. In die erste setzt man die $(h)$, deren Doppeltes ebenfalls in $f$ liegt; zur zweiten, $h^{\prime}$, zählen wir diejenigen, deren Doppeltes $2h^{\prime}$ zu $f^{\prime}$ gehört. Ebenso bezeichnen $h^{\prime\prime}$ und $h^{\prime\prime\prime}$ diejenigen, deren Doppeltes zu $f^{\prime\prime}$ und $f^{\prime\prime\prime}$ gehört. Der Dezident $\varepsilon$ ist also
\[
\varepsilon=\Sigma\Theta\frac{2hM}{m}+\Sigma\Theta\frac{2h^{\prime}M}{m}+\Sigma\Theta\frac{2h^{\prime\prime}M}{m}+\Sigma\Theta\frac{2h^{\prime\prime\prime}M}{m}
\]
Die Gesamtheit aller $2h$ und $-2h^{\prime\prime}+(1+i)m$ nennen wir $H$

die aller $-i(2h^{\prime}-m)$ und $i(2h^{\prime\prime\prime}-im)$ nennen wir $H^{\prime}$

$H$ und $H^{\prime}$ umfassen somit alle $f$; jene sind die geraden, diese die ungeraden.

Ferner sind die folgenden Beziehungen anzuwenden
\[
\begin{aligned}
\Theta iN&=1+\Theta N\\
\Theta(-N)&=2+\Theta N\\
\Theta(-iN)&=3+\Theta N\\
\Theta(N+1)&=1-\Theta N\\
\Theta(N+1+i)&=2+\Theta N\\
\Theta(N+i)&=3-\Theta N
\end{aligned}
\]
folglich
\[
\begin{aligned}
\Theta\frac{(-2h^{\prime}i+mi)M}{m}&=3-\Theta\frac{-2h^{\prime}iM}{m}=-\Theta\frac{2h^{\prime}M}{m}\\
\Theta\frac{(-2h^{\prime\prime}+m(1+i))M}{m}&=2+\Theta\frac{-2h^{\prime\prime}M}{m}=\Theta\frac{2h^{\prime\prime}M}{m}\\
\Theta\frac{(2h^{\prime\prime\prime}i+m)M}{m}&=1-\Theta\frac{2h^{\prime\prime\prime}iM}{m}=-\Theta\frac{2h^{\prime\prime\prime}M}{m}
\end{aligned}
\]
und
\[
\begin{aligned}
\varepsilon={}&\Sigma\Theta\frac{2hM}{m}-\Theta\frac{(-2h^{\prime}i+mi)M}{m}\\
&+\Theta\frac{(-2h^{\prime\prime}+m(1+i))M}{m}-\Theta\frac{(2h^{\prime\prime\prime}i+m)M}{m}\\
={}&\Sigma\Theta\frac{HM}{m}-\Sigma\Theta\frac{H^{\prime}M}{m}
\end{aligned}
\]

\SourceLeaf{346}
oder
\[
\varepsilon=\Sigma\pm\Theta\frac{fM}{m}
\]
wobei das obere Zeichen für gerade $f$, das untere für ungerade zu nehmen ist.

\Article{9}
Es sei nun allgemein $f=\xi+\eta i$. Die Zahlen $\xi,\eta$ sind durch die Bedingung, dass $f$ ein kleinster Rest von $m$ ist, oder dass nach dem Ansatz $\frac{f}{m}=x+yi$ die Größen $x$ und $y$ zwischen den Grenzen $0$ und $\frac12$ liegen müssen, auf bestimmte Bereiche beschränkt. Durch Unterscheidung der verschiedenen Fälle ließen sich dafür leicht bestimmte Regeln angeben. Geben wir $\eta$ einen bestimmten Wert, so hat wiederum $\xi$ seine bestimmten Grenzen. Nehmen wir zum Beispiel an, dass $a$ negativ und $b$ positiv ist, so müssen wegen
\[
\begin{aligned}
x&=\frac{a\xi+b\eta}{aa+bb}\\
y&=\frac{a\eta-b\xi}{aa+bb}
\end{aligned}
\]
die folgenden Bedingungen gelten:
\[
\begin{array}{rll}
\mathrm{I.}&\text{damit }x\text{ positiv werde}&\xi<-\frac{b}{a}\eta\\[3pt]
\mathrm{II.}&\text{damit }y\text{ positiv werde}&\xi<\frac{a}{b}\eta\\[3pt]
\mathrm{III.}&\text{damit }x<\frac12\text{ werde}&\xi>\frac{aa+bb-2b\eta}{2a}\\[3pt]
\mathrm{IV.}&\text{damit }y<\frac12\text{ werde}&\xi>\frac{2a\eta-aa-bb}{2b}
\end{array}
\]

Für positives $\eta$ schließt die zweite Bedingung bereits die erste ein, für negatives $\eta$ ist es umgekehrt. Ebenso ist die dritte Bedingung bereits in der vierten enthalten,
\[
\begin{array}{ll}
\text{wenn}&\eta<\tfrac12(a+b)\\
\text{und umgekehrt, wenn}&\eta>\tfrac12(a+b)
\end{array}
\]

Wir brauchen jedoch nicht alle acht Fälle, die hier auftreten können, einzeln zu betrachten. Für einen bestimmten Wert von $\eta$ bezeichnen wir lediglich die kleinere Grenze von $\xi$ mit $\xi^{0}$, die größere mit $\xi^{00}$, und bemerken nur, dass an diesen Grenzwerten stets entweder $x=0,y=0,x=\frac12,y=\frac12$ gilt, und zwar muss Folgendes gelten:
\SourceLeaf{347}
\[
\begin{array}{l|l|l}
\text{wenn}&\text{in der \emph{oberen} Grenze}&\text{in der \emph{unteren} Grenze}\\
a\text{ pos. }b\text{ positiv}&x=\frac12\text{ oder }y=0&x=0\text{ oder }y=\frac12\\
a\text{ neg. }b\text{ positiv}&x=0\text{ oder }y=0&x=\frac12\text{ oder }y=\frac12\\
a\text{ neg. }b\text{ negativ}&x=0\text{ oder }y=\frac12&x=\frac12\text{ oder }y=0\\
a\text{ pos. }b\text{ negativ}&x=\frac12\text{ oder }y=\frac12&x=0\text{ oder }y=0
\end{array}
\]
Der Kürze halber unterscheiden wir diese vier Fälle, indem wir sagen, dass im ersten $m$ zum ersten Quadranten gehört, im zweiten zum zweiten usw.

\Article{10}
Wir wollen nun die Summe aller $\pm\Theta\frac{fM}{m}$ näher betrachten, bei denen $\eta$ einen bestimmten Wert hat. Wenn $\xi$ nach und nach stetig vom kleinsten Wert $\xi^{0}$ zum größten $\xi^{00}$ wächst, ändert sich auch
\[
\frac{(\xi+\eta i)M}{m}=X+Yi
\]
nach dem Gesetz der Stetigkeit. Liegt $\frac{M}{m}$ im ersten Quadranten, so wachsen sowohl $X$ als auch $Y$ fortwährend; liegt $\frac{M}{m}$ im zweiten Quadranten, so nimmt $X$ fortwährend ab und $Y$ zu. Im dritten Quadranten tritt das Umgekehrte des ersten, im vierten das Umgekehrte des zweiten Falls ein. Die in $X+iY$ enthaltene ganze Zahl ändert sich jedoch sprunghaft, indem sich entweder $[X]$ oder $[Y]$ um eine Einheit ändert. Die Werte von $\xi$, bei denen ein solcher Übergang stattfindet, das heißt, bei denen entweder $X$ oder $Y$ eine ganze Zahl wird, seien der Reihe nach
\[
\xi^{\prime},\ \xi^{\prime\prime},\ \xi^{\prime\prime\prime}\dotsfour\xi^n
\]

Hier ist zu bemerken, dass weder diese Werte noch $\xi^{0}$ und $\xi^{00}$ ganze Zahlen sein können, außer für $\eta=0$, wo entweder $\xi^{0}$ oder $\xi^{00}=0$ wird. Es sei nun
\[
\begin{aligned}
\Theta\frac{(\xi^{\prime}+\eta i)M}{m}-\Theta\frac{(\xi^{0}+\eta i)M}{m}&=\delta^{\prime}\quad\text{(anders auszudrücken)}\\
\Theta\frac{(\xi^{\prime\prime}+\eta i)M}{m}-\Theta\frac{(\xi^{\prime}+\eta i)M}{m}&=\delta^{\prime\prime}\\
&\text{usw.}\\
\Theta\frac{(\xi^{00}+\eta i)M}{m}-\Theta\frac{(\xi^{n-1}+\eta i)M}{m}&=\delta^n
\end{aligned}
\]
\SourceLeaf{348}
Dann sieht man leicht, da zwischen $\xi^{0}$ und $\xi^{\prime}$ $[\frac12\xi^{\prime}]-[\frac12\xi^{0}]$ gerade und $[\frac12\xi^{\prime}+\frac12]-[\frac12\xi^{0}+\frac12]$ ungerade ganze Zahlen liegen usw., dass bei Betrachtung allein des bestimmten Wertes von $\eta$ gilt:
\[
\begin{aligned}
(\pm1)\Sigma\Theta\frac{fM}{m}
={}&\{[\tfrac12\xi^{\prime}]-[\tfrac12\xi^{0}]-[\tfrac12\xi^{\prime}+\tfrac12]+[\tfrac12\xi^{0}+\tfrac12]\}\\
&\qquad\pdot\Theta\frac{(\xi^{0}+\eta i)M}{m}\\
&+\{[\tfrac12\xi^{\prime\prime}]-[\tfrac12\xi^{\prime}]-[\tfrac12\xi^{\prime\prime}+\tfrac12]+[\tfrac12\xi^{\prime}+\tfrac12]\}\\
&\qquad\pdot\{\Theta\frac{(\xi^{0}+\eta i)M}{m}+\delta^{\prime}\}\\
&+\{[\tfrac12\xi^{\prime\prime\prime}]-[\tfrac12\xi^{\prime\prime}]-[\tfrac12\xi^{\prime\prime\prime}+\tfrac12]+[\tfrac12\xi^{\prime\prime}+\tfrac12]\}\\
&\qquad\pdot\{\Theta\frac{(\xi^{0}+\eta i)M}{m}+\delta^{\prime}+\delta^{\prime\prime}\}\\
&+\text{usw.}\\
&+\{[\tfrac12\xi^{00}]-[\tfrac12\xi^n]-[\tfrac12\xi^{00}+\tfrac12]+[\tfrac12\xi^n+\tfrac12]\}\\
&\qquad\pdot\{\Theta\frac{(\xi^{0}+\eta i)M}{m}+\delta^{\prime}+\delta^{\prime\prime}+\dotstwo+\delta^n\}
\end{aligned}
\]
\[
\begin{aligned}
={}&-([\tfrac12\xi^{0}]-[\tfrac12\xi^{0}+\tfrac12])\pdot\Theta\frac{(\xi^{0}+\eta i)M}{m}\\
&-([\tfrac12\xi^{\prime}]-[\tfrac12\xi^{\prime}+\tfrac12])\pdot\delta^{\prime}\\
&-([\tfrac12\xi^{\prime\prime}]-[\tfrac12\xi^{\prime\prime}+\tfrac12])\pdot\delta^{\prime\prime}\\
&-\text{usw.}\\
&-([\tfrac12\xi^n]-[\tfrac12\xi^n+\tfrac12])\pdot\delta^n\\
&+([\tfrac12\xi^{00}]-[\tfrac12\xi^{00}+\tfrac12])\pdot\Theta\frac{(\xi^{00}+\eta i)M}{m}
\end{aligned}
\]
(Dabei gilt das obere Zeichen für gerades $\eta$, das untere für ungerades.)

\Needspace{17\baselineskip}Die Zahlen $\delta^{\prime},\delta^{\prime\prime},\delta^{\prime\prime\prime}$ usw. können keine anderen Werte als $+1$ und $-1$ haben. Den Wert $+1$ erhält $\delta^{\prime}$ unter den folgenden Bedingungen, wobei die Werte von $X,Y$, die zu $\xi^{\prime}$ gehören, mit $X^{\prime},Y^{\prime}$ bezeichnet sind:
\[
\begin{array}{l|l}
\frac{M}{m}\text{ im 1. Quadr.}&\frac{M}{m}\text{ im 2. Quadr.}\\
X^{\prime}\text{ ganze gerade Zahl}&X^{\prime}\text{ ganze gerade Zahl}\\
\text{und }[Y]\text{ ungerade}&[Y]\text{ gerade}\\\hline
Y^{\prime}\text{ ganze gerade Zahl}&Y^{\prime}\text{ ganze gerade Zahl}\\
\text{und }[X]\text{ gerade}&[X]\text{ gerade}
\end{array}
\]
\[
\begin{array}{l|l}
\frac{M}{m}\text{ im 3. Quadr.}&\frac{M}{m}\text{ im 4. Quadr.}\\
X^{\prime}\text{ ganze gerade Zahl}&X^{\prime}\text{ ganze gerade Zahl}\\
\text{und }[Y]\text{ gerade}&[Y]\text{ ungerade}\\\hline
Y^{\prime}\text{ ganze gerade Zahl}&Y^{\prime}\text{ ganze gerade Zahl}\\
\text{und }[X]\text{ ungerade}&[X]\text{ ungerade}
\end{array}
\]

\SourceLeaf{349}
Sobald sich eine dieser Bedingungen in die entgegengesetzte ändert, wird $\delta=-1$; ändern sich beide, so bleibt $\delta=+1$.

\Article{11}
Die folgenden Formeln dienen der bequemeren Übersicht dieser Rechnungen:
\[
\begin{aligned}
\text{es ist }m&=a+bi,\qquad aa+bb=d\\
M&=A+Bi,\qquad AA+BB=D\\
\frac{dM}{m}&=\alpha+\beta i,\qquad\alpha=aA+bB,\quad\beta=aB-bA\\
\frac{\xi+i\eta}{m}&=x+iy,\qquad M(x+iy)=X+iY
\end{aligned}
\]

Sind $\eta$ und $X$ gegeben, so gilt
\[
\begin{array}{rl}
1.&\xi=\frac{\beta\eta}{\alpha}+\frac{dX}{\alpha}\\[3pt]
2.&Y=\frac{D\eta}{\alpha}+\frac{\beta X}{\alpha}
\end{array}
\]
Sind $\eta$ und $Y$ gegeben, so gilt
\[
\begin{array}{rl}
3.&\xi=-\frac{\alpha\eta}{\beta}+\frac{dY}{\beta}\\[3pt]
4.&X=-\frac{D\eta}{\beta}+\frac{\alpha Y}{\beta}
\end{array}
\]
Sind $\eta$ und $x$ gegeben, so gilt
\[
\begin{array}{rl}
5.&\xi=-\frac{b\eta}{a}+\frac{dx}{a}\\[3pt]
6.&X=-\frac{B\eta}{a}+\frac{\alpha x}{a}\\[3pt]
7.&Y=\frac{A\eta}{a}+\frac{\beta x}{a}
\end{array}
\]
Sind $\eta$ und $y$ gegeben, so gilt
\[
\begin{array}{rl}
8.&\xi=\frac{a\eta}{b}-\frac{dy}{b}\\[3pt]
9.&X=\frac{A\eta}{b}-\frac{\alpha y}{b}\\[3pt]
10.&Y=\frac{B\eta}{b}-\frac{\beta y}{b}
\end{array}
\]

\Article{12}
Die Regel des Artikels $10$ lässt sich nun so ausdrücken. Erhält $\eta$ einen bestimmten Wert, so ist
\[
\Sigma\pm\Theta\frac{fM}{m}=k^{0}\Theta(X^{0}+Y^{0}i)-k^{00}\Theta(X^{00}+Y^{00}i)+\Sigma k
\]

\SourceLeaf{350}
Hier ist $k^{0}=0$, wenn $[\xi^{0}]$ gerade ist; $k^{0}=+1$, wenn $[\xi^{0}]$ ungerade und $\eta$ gerade ist; $k^{0}=-1$, wenn $[\xi^{0}]$ ungerade und $\eta$ ungerade ist. $k^{00}$ wird ebenso durch $[\xi^{00}]$ und $\eta$ bestimmt. Schließlich ist $\Sigma k$ eine Summe aus so vielen Zahlen, wie es zwischen $\xi=\xi^{0}$ und $\xi=\xi^{00}$ ganze Werte von $X$ oder $Y$ gibt. Jedes Mal ist $k=0$, wenn das entsprechende $[\xi]$ gerade ist, hingegen $=\pm1$, wenn $[\xi]$ ungerade ist. Das Zeichen wird wie folgt bestimmt. Ist $X$ eine ganze Zahl, so wird $k=1$, wenn zugleich gilt:
\[
\begin{array}{ll}
\eta&\text{gerade}\\
X&\text{gerade}\\
\relax[Y]&\text{gerade}\\
\frac{M}{m}&\text{im zweiten oder dritten Quadranten d.\,h. }\alpha\text{ negativ}
\end{array}
\]

Ist eine oder sind drei dieser Bedingungen nicht erfüllt, so wird $k=-1$; fehlen zwei oder alle vier, so bleibt $k=1$. Ist hingegen $Y$ eine ganze Zahl, so wird $k=1$, wenn von den $4$ Bedingungen
\[
\begin{array}{ll}
\eta&\text{gerade}\\
Y&\text{gerade}\\
\relax[X]&\text{gerade}\\
\frac{M}{m}&\text{im ersten oder zweiten Quadranten d.\,h. }\beta\text{ positiv}
\end{array}
\]
alle, zwei oder keine erfüllt sind.

\Article{13}
Jetzt müssen wir noch die Fälle einzeln betrachten, in denen $\xi^{0}$ oder $\xi^{00}$ (oder $X^{0},Y^{0},X^{00},Y^{00}$) eine ganze Zahl ist. Hier sind vier Fälle zu unterscheiden, wobei wir $a$ und $A$ als ungerade voraussetzen.

I. Liegt $m$ im ersten Quadranten, so ist für $x=\frac12,y=0$ die Größe $\eta=\frac12b$ eine ganze Zahl. Dann ist $Y^{00}=\frac12B$ eine ganze Zahl, und $\Theta(X^{00}+Y^{00}i)$ wird nur dann $=\Theta(\frac12A+\frac12Bi)$ sein, wenn $\beta$ negativ ist. Bei positivem $\beta$ wird hingegen $\Theta(\frac12A+(\frac12B-1)i)$ dafür genommen.

II. Liegt $m$ im zweiten Quadranten, so ergibt sich für $x=0,y=0$ der Wert $\eta=0$. Hier gilt für diesen Wert von $\eta$: $X^{00}=0,Y^{00}=0$. Man hat dann

\SourceLeaf{351}
\[
\begin{array}{rll}
\Theta(X^{00}+Y^{00}i)=&2,&\text{je nachdem }\dfrac{M}{m}\text{ im }1.\\
&3,&\hfill2.\\
&0&\hfill3.\\
&1&\hfill4.\text{ Quadr. liegt, und }k^{00}=1
\end{array}
\]

III. Liegt $m$ im dritten Quadranten, so ist für $x=\frac12,y=0$ die Größe $\eta=\frac12b$ eine ganze Zahl, wofür $X^{0}+Y^{0}i=\frac12A+\frac12Bi$ gilt. Man setzt dann
\[
\Theta(X^{0}+Y^{0}i)=\Theta(\tfrac12A+(\tfrac12B-1)i)
\]
sooft $\beta$ negativ ist.

IV. Liegt $m$ im vierten Quadranten, so ist für $\eta=0$
$\Theta(X^{0}+Y^{0}i=0,1,2,3$ zu setzen, je nachdem $\frac{M}{m}$ im $1.\ 2.\ 3.\ 4.$ Quadranten liegt;
$k^{0}=0$.

\Article{14}
Aus den vorhergehenden Untersuchungen folgt nun die folgende Bestimmung des Dezidenten.

Man sammle alle Werte von $x$ und $y$, die \emph{innerhalb} der Grenzen $0$ und $\frac12$ liegen und für die entweder $\eta$ und $X$ oder $\eta$ und $Y$ ganze Zahlen sind, und bestimme für jedes $x+iy$ nach den Regeln des Artikels $12$ den Wert von $k$.

Man sammle ferner alle Werte auf den Grenzen, das heißt, wo entweder $x=0$ oder $\frac12$, während $y$ \emph{zwischen} $0$ und $\frac12$ liegt, oder $y=0$ oder $=\frac12$, während $x$ \emph{zwischen} $0$ und $\frac12$ liegt, und die so beschaffen sind, dass $\eta$ eine ganze Zahl und $[\xi]$ ungerade ist. Das zugehörige $l$ bestimme man wie folgt. Es sei $\Theta M(x+yi)=\pm\theta$, das obere Zeichen für gerades, das untere für ungerades $\eta$
\[
\begin{array}{c|c|c|c|c}
&\multicolumn{4}{c}{\text{so ist für }m\text{ im}}\\
\text{für}&1.\text{ Quadr.}&2.\text{ Quadr.}&3.\text{ Quadr.}&4.\text{ Quadr.}\\
y=0&l=-\theta&l=-\theta&l=+\theta&l=+\theta\\
x=\frac12&l=-\theta&l=+\theta&l=+\theta&l=-\theta\\
y=\frac12&l=+\theta&l=+\theta&l=-\theta&l=-\theta\\
x=0&l=+\theta&l=-\theta&l=-\theta&l=+\theta
\end{array}
\]

\SourceLeaf{352}
Kürzer so:
\[
l=\pm\theta,
\]
\[
\begin{array}{ll}
\text{das Zeichen ist dasselbe wie das von }a&\text{wenn }x=0\\
\text{das entgegengesetzte}&\text{wenn }x=\frac12\\
\text{dasselbe wie das von }b&\text{wenn }y=\frac12\\
\text{das entgegengesetzte}&\text{wenn }y=0
\end{array}
\]

\Needspace{22\baselineskip}Zu $\Sigma k+\Sigma l$ kommt dann noch hinzu
\[
\left.\begin{array}{ll}
\text{wenn }m\text{ im zweiten Quadranten liegt:}&2,1,0,3\\
\text{wenn }m\text{ im vierten Quadranten liegt:}&0,
\end{array}\right\}
\begin{array}{l}\text{je nachdem }\frac{M}{m}\text{ im}\\1.\ 2.\ 3.\ 4.\text{ Quadr.}\end{array}
\]
wenn $m$ im ersten Quadranten liegt und $\frac12(a-1)$ ungerade ist,
\[
\begin{array}{ll}
\Theta(\frac12A+(\frac12B-1)i)&\text{wenn }\beta\text{ positiv}\\
\Theta(\frac12A+\frac12Bi)&\text{wenn }\beta\text{ negativ}
\end{array}
\]
wenn $m$ im dritten Quadranten liegt und $\frac12(a-1)$ ungerade ist,
\[
\begin{array}{ll}
-\Theta(\frac12A+\frac12Bi)&\text{wenn }\beta\text{ positiv}\\
-\Theta(\frac12A+(\frac12B-1)i)&\text{wenn }\beta\text{ negativ.}
\end{array}
\]
\BookRule{.3\textwidth}

\clearpage
\par\bigskip\pdfbookmark[0]{Zur Theorie der biquadratischen Reste. IV.}{de-nachlass-biquadratic-IV}\hypertarget{de-nachlass-biquadratic-IV}{}\zlabel{de-nachlass-biquadratic-IV}\centerline{\textbf{[IV.]}}\medskip
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{de-nachlass-biquadratic-IV-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\Article{1}
\[
\begin{array}{lll}
\text{Biquadratischer Rest?}&m=a+bi;&aa+bb=d\\[3pt]
\text{Modulus}&M=A+Bi,&AA+BB=D
\end{array}
\]
\[
\frac{mD}{M}=\mu\qquad
\mu=\alpha+\beta i,\quad\alpha=aA+bB,\quad\beta=Ab-Ba
\]
\[
\xi+\eta i=\pi;\quad\pi m=x+yi=p;\quad\pi M=X+Yi=P
\]
Beziehungen
\[
\begin{array}{lll}
x=a\xi-b\eta&d\xi=ax+by&D\xi=AX+BY\\
y=b\xi+a\eta&d\eta=-bx+ay&D\eta=-BX+AY\\
X=A\xi-B\eta&dX=\alpha x+\beta y&Dx=\alpha X-\beta Y\\
Y=B\xi+A\eta&dY=-\beta x+\alpha y&Dy=\beta X+\alpha Y
\end{array}
\]

\SourceLeaf{353}
\[
\begin{aligned}
\varbeta\xi&=-Bx+bX=Ay-aY\\
\varbeta\eta&=-Ax+aX=-By+bY\\
\alpha\xi&=Ax+aY=By+aX\\
\alpha\eta&=-Bx+aY=Ay-bX
\end{aligned}
\]

Diejenigen $\pi$, bei denen $\xi$ und $\eta$ zwischen $0$ und $\frac12$ liegen, sollen mit $\pi^{0}$ bezeichnet werden, die entsprechenden $p$ und $P$ mit $p^{0}$ und $P^{0}$; diejenigen $\pi$, bei denen $\eta=0$ und $\xi$ zwischen $0$ und $\frac12$ liegt, mit $\pi^{\prime}$; diejenigen, bei denen $\xi=\frac12$ und $\eta$ zwischen $0$ und $\frac12$ liegt, mit $\pi^{\prime\prime}$; diejenigen $\pi$, bei denen $\eta=\frac12$ und $\xi$ zwischen $0$ und $\frac12$ liegt, mit $\pi^{\prime\prime\prime}$; schließlich diejenigen, bei denen $\xi=0$ und $\eta$ zwischen $0$ und $\frac12$ liegt, mit $\pi^{\prime\prime\prime\prime}$.

Den Dezidenten von $\frac{m}{M}$ findet man wie folgt:

Man sammle alle \emph{ganzen} $P^{0}$, für die somit $x^{0}$ und $y^{0}$ gebrochen sind. Die jeweiligen Intensoren von $p^{0}$ seien $t^{0}$, das heißt die Zahlen $0,1.\ 2,3$, je nachdem
\[
\begin{array}{lllll}
[x^{0}]&\text{gerade,}&\text{ungerade,}&\text{ungerade,}&\text{gerade}\\
\relax[y^{0}]&\text{gerade,}&\text{gerade,}&\text{ungerade,}&\text{ungerade}
\end{array}
\]
Dann ist der gesuchte Dezident $=\Sigma\pm t^{0}$, wobei das obere Zeichen für gerade $P^{0}$, das untere für die ungeraden zu nehmen ist.

Dies ist die \emph{erste} Methode.

\Needspace{20\baselineskip}\Article{2}
Wir wollen nun die einzelnen $P^{0}$ nach den Werten von $Y^{0}$ zusammenordnen. Beschränken wir uns auf den Fall, dass $a,b,A,B$ positiv sind, so ist der kleinste Wert durch $Y^{0}\dotstwo+1$ angegeben, der größte durch $\frac12(A+B-1)$. Für jeden bestimmten Wert von $Y^{0}$ müssen die Werte von $X^{0}$ zwischen bestimmten Grenzen liegen, nämlich

I. wenn $A-B$ positiv ist
\[
\begin{array}{c|c|c}
\text{wenn}&\text{zwischen}&\text{und}\\
Y<\frac12B&-\frac{BY^{0}}{A}&\frac{AY^{0}}{B}\\[5pt]
Y=\frac12B&-\frac{BB}{2A}&\frac12A\\[5pt]
Y>\frac12B\text{ und }<\frac12A&-\frac{BY^{0}}{A}&-\frac{BY^{0}}{A}+\frac{D}{2A}\\[5pt]
Y>\frac12A&\frac{AY^{0}}{B}-\frac{D}{2B^{0}}&-\frac{BY^{0}}{A}+\frac{D}{2A}
\end{array}
\]

\SourceLeaf{354}
II. Wenn $A-B$ negativ ist,
\[
\begin{array}{c|c|c}
\text{wenn}&\text{zwischen}&\text{und}\\
Y<\frac12A&-\frac{BY^{0}}{A}&\frac{AY^{0}}{B}\\[5pt]
Y>\frac12A\text{ und }<\frac12B&\frac{AY^{0}}{B}-\frac{D}{2B}&\frac{AY^{0}}{B}\\[5pt]
Y=\frac12B&\frac{AB-D}{2B}&\frac12A\\[5pt]
Y>\frac12B&\frac{AY^{0}}{B}-\frac{D}{2B}&-\frac{BY^{0}}{A}+\frac{D}{2A}
\end{array}
\]

An den kleineren Grenzen gilt entweder $\xi=0$ oder $\eta=\frac12$, an den größeren hingegen entweder $\eta=0$ oder $\xi=\frac12$. Es lässt sich leicht beweisen, dass die Grenzen von $x$ nie ganze Zahlen sind.

\Needspace{20\baselineskip}\Article{3}
Wir wollen nun die Partialsummen für jedes bestimmte $Y^{0}$ anders darstellen. An den Grenzen hat $p$ bestimmte Werte, die mit $p^*,p^{**}$ bezeichnet seien. Während sich $X$ stetig von der einen Grenze zur anderen ändert, geht $p$ stetig von $p^*$ zu $p^{**}$ über. Die in $[p]$ enthaltene ganze Zahl ändert sich dabei jedoch sprunghaft, indem sich stets entweder der reelle oder der imaginäre Teil um eine Einheit ändert. Die Änderungen treten bei den Werten von $X$
\[
X^{\prime},\ X^{\prime\prime},\ X^{\prime\prime\prime}\ldots X^\mu
\]
ein, die bereits nach ihrer Größe geordnet sind und denen die Werte von $p$
\[
p^{\prime},\ p^{\prime\prime}.\ p^{\prime\prime\prime}\ldots
\]
entsprechen.

Das letzte $X^\mu$ kann auch mit $X^{**}$ identisch sein, wenn $\beta$ positiv ist, oder $X^{\prime}$ mit $X^*$ identisch sein usw.

Die $x$ nehmen hier zu; wenn also $x^{**}$ eine ganze Zahl ist, wird sie als $x^\mu$ gezählt.

\Needspace{6\baselineskip}Die $y$ nehmen bei positivem $\beta$ zu; dann wird $y^{**}$ ganz mitgezählt;
\begin{center}bei negativem $\beta$ nehmen sie ab; dann wird $y^*$ mitgezählt.\end{center}

\SourceLeaf{355}
Die Intensoren von $p^*,p^{**}$ seien $\lambda^*$ und $\lambda^{**}$
\[
\begin{array}{rll}
\text{der Intensor von }p^{\prime}&\text{an bis }p^{\prime\prime}\dotstwo&\lambda^*+\delta^{\prime}\\
p^{\prime\prime}&\text{bis }p^{\prime\prime\prime}\dotstwo&\lambda^*+\delta^{\prime}+\delta^{\prime\prime}\\
p^\mu&\text{bis }p^{**}\dotstwo&\lambda^*+\delta^{\prime}+\delta^{\prime\prime}\dotstwo+\delta^\mu=\lambda^{**}
\end{array}
\]
Dann wird die Partialsumme, sofern $Y^{0}$ gerade ist,
\[
\begin{aligned}
={}&\lambda^*(g-h)+(\lambda^*+\delta^{\prime})(g^{\prime}-h^{\prime})\\
&+(\lambda^*+\delta^{\prime}+\delta^{\prime\prime})(g^{\prime\prime}-h^{\prime\prime})+\text{usw.}+\lambda^{**}(g^\mu-h^\mu)
\end{aligned}
\]
wobei $g$ die Anzahl der geraden $X^{0}$ von $X^*$ bis $X^{\prime}$ und $h$ die der ungeraden bezeichnet.

\clearpage\Article{4}
Diese Formel lässt sich auch so darstellen:
\[
\begin{aligned}
&\lambda^*\{[\tfrac12X^*-\tfrac12]-[\tfrac12X^*]\}\\
&+\delta^{\prime}\{[\tfrac12X^{\prime}-\tfrac12]-[\tfrac12X^{\prime}]\}\\
&+\delta^{\prime\prime}\{[\tfrac12X^{\prime\prime}-\tfrac12]-[\tfrac12X^{\prime\prime}]\}\\
&+\text{usw.}\\
&+\delta^\mu\{[\tfrac12X^\mu-\tfrac12]-[\tfrac12X^\mu]\}\\
&-\lambda^{**}\{[\tfrac12X^{**}-\tfrac12]-[\tfrac12X^{**}]\}
\end{aligned}
\]
oder durch
\[
\lambda^*\varepsilon^*+\delta^{\prime}\varepsilon^{\prime}+\delta^{\prime\prime}\varepsilon^{\prime\prime}+\text{usw.}+\delta^\mu\varepsilon^\mu-\lambda^{**}\varepsilon^{**}
\]
\[
\begin{array}{rll}
\text{wo allgemein }\varepsilon=0&\text{wenn }[X]\text{ ungerade}\\
\text{und }=-1&\text{wenn }[X]\text{ gerade ist und }Y\text{ gerade}\\
+1&\text{wenn }[X]\text{ gerade und }Y\text{ ungerade.}
\end{array}
\]

Für $\delta$ hat man hingegen die Werte
\[
\begin{array}{ll|rr}
&&\multicolumn{2}{c}{\beta}\\
&&\text{positiv}&\text{negativ}\\
\text{wenn }x\text{ eine ganze gerade Zahl,}&[y]\text{ gerade}&-1&-1\\
&[y]\text{ ungerade}&+1&+1\\
x\text{ eine ganze ungerade Zahl,}&[y]\text{ gerade}&+1&+1\\
&[y]\text{ ungerade}&-1&-1\\
y\text{ eine ganze gerade Zahl,}&[x]\text{ gerade}&-3&+3\\
&[x]\text{ ungerade}&-1&+1\\
y\text{ eine ganze ungerade Zahl,}&[x]\text{ gerade}&+3&-3\\
&[x]\text{ ungerade}&+1&-1
\end{array}
\]

\SourceLeaf{356}
\clearpage\Article{5}
Hieraus leiten wir die folgende zweite Methode zur Bestimmung des Dezidenten ab.

I. Man sammle alle Kombinationen ganzer Werte von $Y$ und $x$, die folgende Eigenschaften haben:
\begin{enumerate}
\item dass $\xi=\frac{Ax+bY}{\alpha}$ zwischen $0$ und $\frac12$ liegt, wobei die zweite Grenze eingeschlossen ist;
\item dass $\eta=\frac{-Bx+aY}{\alpha}$ zwischen $0$ und $\frac12$ liegt, wobei die erste Grenze eingeschlossen ist.
\end{enumerate}

II. Dafür berechne man
\[
\begin{aligned}
X&=\frac{Dx+\beta Y}{\alpha}\\[3pt]
y&=\frac{\beta x+dY}{\alpha}
\end{aligned}
\]

III. Man lasse alle diejenigen weg, bei denen $[X]$ ungerade ist, und teile die übrigen, bei denen $[X]$ gerade ist, in zwei Klassen;

in die erste Klasse setze man diejenigen, bei denen zugleich gilt:
\[
\begin{array}{l}
Y\text{ gerade, }x\text{ gerade, }[y]\text{ gerade}\\
\text{oder wo eine dieser Bedingungen gilt;}
\end{array}
\]
in die zweite diejenigen, bei denen zwei dieser Bedingungen oder gar keine erfüllt sind,
\[
\begin{array}{rl}
\text{oder in I.}&\text{wo }[Y+x+y]\text{ gerade}\\
\text{II.}&\text{wo }[Y+x+y]\text{ ungerade}
\end{array}
\]
und nenne den Überschuss der Anzahl in der ersten Klasse über die in der zweiten $c$.

IV. Man sammle alle Kombinationen ganzer Werte von $Y$ und $y$, die folgende Eigenschaften haben:
\begin{enumerate}
\item dass $\xi=\frac{Ay-aY}{\beta}$ zwischen $0$ und $\frac12$ liegt, die erste Grenze eingeschlossen bei negativem $\beta$, die zweite bei positivem $\beta$;
\item dass $\eta=\frac{-By+bY}{\beta}$ zwischen $0$ und $\frac12$ liegt, die erste Grenze eingeschlossen bei positivem $\beta$, die zweite bei negativem.
\end{enumerate}
\BookRule{.3\textwidth}

\clearpage
\SourceLeaf{357}
\par\bigskip\Needspace{7\baselineskip}
\pdfbookmark[1]{Zur Theorie der biquadratischen Reste. V.}{de-nachlass-biquadratic-V}
\centerline{[V.]}\medskip
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[2]{Art. #1}{de-nachlass-biquadratic-V-art-#1}\centerline{\textbf{[#1.]}}\nobreak\smallskip}
\Article{1}
\[
\begin{array}{lll}
\text{Modulus}&M=A+Bi&AA+BB=D\\
\text{Rest}&m=a+bi,&aa+bb=d
\end{array}
\]
\[
\frac{mD}{M}=\mu=\alpha+\beta i=aA+bB+(Ab-Ba)i
\]
\[
\xi+\eta i=\pi,\quad\pi m=p=x+yi;\quad\pi M=P=X+Yi
\]
$\omega$ ist eine unbestimmte unendlich kleine reelle positive Größe.

\Article{2}
\begin{center}\emph{Vorbereitung.}\end{center}
I. Man sammle alle $\pi$, für die gilt:
\[
\begin{array}{l}
\xi\text{ nicht negativ und nicht größer als }\frac12\\
\eta\text{ positiv und kleiner als }\frac12\\
\text{Entweder }x\text{ oder }y\text{ eine ganze Zahl}\\
\text{Entweder }X\text{ oder }Y\text{ eine ganze Zahl}
\end{array}
\]
und bestimme für jedes $\pi$ die Größe $\varepsilon$ nach folgender Regel:
\[
\begin{array}{ll}
\text{Es sei }p^{0}&\text{die nächste durch }1+i\text{ teilbare ganze Zahl bei }p\\
P^{0}&\text{die nächste durch }1+i\text{ teilbare ganze Zahl bei }P
\end{array}
\]
und setze $\varepsilon=\pm1$, wobei das Zeichen stets dasselbe ist wie das Zeichen des imaginären Teils der Größe
\[
\frac{p-p^{0}}{P-P^{0}}(\alpha-\beta i)
\]

Es gelten die folgenden besonderen Regeln. Erste Klasse, $x$ und $X$ ganze Zahlen
\[
\begin{aligned}
\beta\xi&=-Bx+bX\\
\beta\eta&=-Ax+aX\\
\beta y&=-\alpha x+dX\\
\beta Y&=-Dx+\alpha X
\end{aligned}
\]

\SourceLeaf{358}
$\varepsilon=-1$, wenn $\beta$ positiv, $x$ gerade, $[y]$ gerade, $X$ gerade, $[Y]$ gerade ist oder wenn nur eine ungerade Anzahl dieser Bedingungen gilt.

$\varepsilon=+1$, wenn keine oder eine gerade Anzahl dieser Bedingungen gilt.

Zweite Klasse, $y$ und $Y$ ganze Zahlen
\[
\begin{aligned}
\beta\xi&=+Ay-aY\\
\beta\eta&=-By+bY\\
\beta x&=+\alpha y-dY\\
\beta X&=+Dy-\alpha Y
\end{aligned}
\]
$\varepsilon=-1$, wenn $\beta$ positiv, $[x]$ gerade, $y$ gerade, $[X]$ gerade, $Y$ gerade ist oder wenn eine ungerade Anzahl dieser Bedingungen gilt.

$\varepsilon=+1$, wenn keine oder eine gerade Anzahl gilt.

Dritte Klasse, $y$ und $X$ ganze Zahlen
\[
\begin{aligned}
\alpha\xi&=+By+aX\\
\alpha\eta&=+Ay-bX\\
\alpha x&=-\beta y+dX\\
\alpha Y&=+Dy-\beta X
\end{aligned}
\]
$\varepsilon=-1$, wenn $\alpha$ positiv ist und $[x],y,X,[Y]$ alle gerade sind oder wenn eine ungerade Anzahl dieser Bedingungen gilt.

$\varepsilon=+1$, wenn keine oder eine gerade Anzahl erfüllt ist.

Vierte Klasse, $x$ und $Y$ ganze Zahlen
\[
\begin{aligned}
\alpha\xi&=+Ax+bY\\
\alpha\eta&=-Bx+aY\\
\alpha y&=+\beta x+dY\\
\alpha X&=+Dx+\beta Y
\end{aligned}
\]
$\varepsilon=+1$, wenn $\alpha$ positiv ist und $x,[y],[X],Y$ alle gerade sind oder wenn eine ungerade Anzahl dieser Bedingungen gilt.

$\varepsilon=-1$, wenn keine oder eine gerade Anzahl davon gilt.

\SourceLeaf{359}
\Needspace{22\baselineskip}
\Article{3}
II. Man sammle alle $\pi$, für die gilt:
\[
\begin{array}{l}
\xi\text{ positiv und kleiner als }\frac12\\
\eta=\omega\\
\text{und entweder }X\text{ oder }Y\text{ eine ganze Zahl,}
\end{array}
\]
und setze $\varepsilon=\pm1$, wobei das Zeichen des imaginären Teils von
\[
\frac{M}{P-P^{0}}
\]
zu nehmen ist.

Besondere Regel: erste Klasse, $X$ ganz
\[
\begin{aligned}
A\xi&=+X+B\omega\\
Ax&=+aX-\beta\omega\\
Ay&=+bX-\alpha\omega\\
AY&=+BX+D\omega
\end{aligned}
\]
$\varepsilon=-1$, wenn $A$ positiv ist und $X$ und $[Y]$ gerade sind oder wenn nur eine Bedingung gilt.

$\varepsilon=+1$, wenn keine oder zwei gelten.

Zweite Klasse, $Y$ ganz
\[
\begin{aligned}
B\xi&=+Y-A\omega\\
Bx&=+aY-\alpha\omega\\
By&=+bY-\beta\omega\\
BX&=+AY-D\omega
\end{aligned}
\]
$\varepsilon=+1$, wenn $B$ positiv ist und $[X]$ und $Y$ gerade sind oder wenn nur eine Bedingung gilt.

$\varepsilon=-1$, wenn keine oder zwei gelten.

\clearpage
\Article{4}
III. Man sammle alle $\pi$, für die gilt:
\begin{quote}
$\xi$ und $\eta$ unterliegen denselben Bedingungen wie in II;\par
entweder $x$ oder $y$ ist ganz,
\end{quote}
und setze $\varepsilon=\pm1$ mit dem Zeichen des imaginären Teils von
\[
\frac{m}{p-p^{0}}
\]

\SourceLeaf{360}
Besondere Regeln: erste Klasse, $x$ ganz
\[
\begin{aligned}
a\xi&=+x+b\omega\\
ay&=+bx+d\omega\\
aX&=+Ax+\beta\omega\\
aY&=+Bx+\alpha\omega
\end{aligned}
\]
$\varepsilon=-1$, wenn $a$ positiv ist und $x,[y]$ beide gerade sind oder wenn nur eine Bedingung gilt.

$\varepsilon=+1$, wenn keine oder zwei gelten.

Zweite Klasse, $y$ ganz
\[
\begin{aligned}
b\xi&=+y-a\omega\\
bx&=+ay-d\omega\\
bX&=+Ay-\alpha\omega\\
bY&=+By+\beta\omega
\end{aligned}
\]
$\varepsilon=+1$, wenn $b$ positiv ist und $[x]$ und $y$ gerade sind oder wenn nur eine Bedingung gilt.

$\varepsilon=-1$, wenn keine gilt.

\clearpage
\Article{5}
IV. Man sammle alle $\pi$, für die gilt:
\[
\begin{array}{l}
\xi=\frac12+\frac12\omega\\
\eta\text{ positiv und kleiner als }\frac12\\
X\text{ oder }Y\text{ ganz,}
\end{array}
\]
und setze $\varepsilon=\pm1$ mit dem Zeichen des imaginären Teils von
\[
\frac{iM}{P-P^{0}}
\]
Besondere Regeln: erste Klasse, $X$ eine ganze Zahl,
\[
\begin{aligned}
2B\eta&=+A-2X+A\omega\\
2Bx&=-\beta+2bX-\beta\omega\\
2By&=+\alpha-2aX+\alpha\omega\\
2BY&=+D-2AX+D\omega
\end{aligned}
\]
$\varepsilon=+1$, wenn $B$ positiv ist und $X,[Y]$ gerade sind oder wenn eine Bedingung gilt,

$\varepsilon=-1$, wenn keine oder zwei Bedingungen gelten.

\SourceLeaf{361}
Zweite Klasse, $Y$ eine ganze Zahl
\[
\begin{aligned}
2A\eta&=-B+2Y-B\omega\\
2Ax&=+\alpha-2bY+\alpha\omega\\
2Ay&=+\beta+2aY+\beta\omega\\
2AX&=+D-2BY+D\omega
\end{aligned}
\]
\noindent $\varepsilon=+1$, wenn $A$ positiv ist und $[X],Y$ gerade sind oder wenn eine Bedingung gilt;\par
\noindent $\varepsilon=-1$, wenn keine oder zwei Bedingungen gelten.

\clearpage
\Article{6}
V. Man sammle alle $\pi$, für die gilt:
\[
\begin{gathered}
\xi,\eta\text{ denselben Bedingungen unterworfen sind wie in IV,}\\
\text{und wo }x\text{ oder }y\text{ eine ganze Zahl,}
\end{gathered}
\]
und setze $\varepsilon=\pm1$ mit dem Zeichen des imaginären Teils von
\[
\frac{im}{p-p^{0}}
\]

Besondere Regeln: erste Klasse, $x$ eine ganze Zahl
\[
\begin{aligned}
2b\eta&=+a-2x+a\omega\\
2by&=+d-2ax+d\omega\\
2bX&=+\beta+2Bx+\beta\omega\\
2bY&=+\alpha-2Ax+\alpha\omega
\end{aligned}
\]
\noindent $\varepsilon=+1$, wenn $b$ positiv ist und $x,[y]$ gerade sind oder wenn eine Bedingung gilt;\par
\noindent $\varepsilon=-1$, wenn keine oder zwei Bedingungen gelten.

Zweite Klasse, $y$ eine ganze Zahl
\[
\begin{aligned}
2a\eta&=-b+2y-b\omega\\
2ax&=+d-2by+d\omega\\
2aX&=+\alpha-2By+\alpha\omega\\
2aY&=-\beta+2Ay-\beta\omega
\end{aligned}
\]
\noindent $\varepsilon=+1$, wenn $a$ positiv ist und $[x],y$ gerade sind oder wenn eine Bedingung gilt;\par
\noindent $\varepsilon=-1$, wenn keine oder zwei Bedingungen gelten.

\SourceLeaf{362}
\Needspace{24\baselineskip}
\Article{7}
Die erste Methode ergibt nun folgendes Resultat:
\[
\begin{aligned}
4\text{ Dezident}={}&\mathrm{I}\quad\Sigma\varepsilon\text{ von allen}\\
&\phantom{\mathrm{I}\quad}{-}4\Sigma\varepsilon\text{ von denen, wo }y\text{ ganz }[x]\text{ gerade}\\[3pt]
&\mathrm{II.}\ {-}\Sigma\varepsilon\text{ von allen}\\
&\phantom{\mathrm{II.}\ }{+}4\Sigma\varepsilon\text{ von denen, wo }[x]\text{ gerade }[y]\text{ ungerade}\\[3pt]
&\mathrm{IV.}\ {+}4\Sigma\varepsilon\text{ von denen, wo nicht zugleich}\\
&\phantom{\mathrm{IV.}\ {+}4\Sigma\varepsilon\text{ von denen, wo }}[x]\text{ und }[y]\text{ gerade}\\
&\phantom{\mathrm{IV.}\ }{+}Q
\end{aligned}
\]

Hier ist
\[
\begin{array}{cc|l}
\text{für }A&B&Q=\\
+&+&-\text{Intens.}\ {+}\mu\omega i+\text{Int.}\ \frac12m-\mu\omega\\
+&-&-\text{Intens.}\ {+}\mu\omega+\text{Int.}\ \frac12mi-\mu\omega i\\
-&-&-\text{Intens.}\ {-}\mu\omega i-\text{Int.}\ \frac12m+\mu\omega\\
-&+&-\text{Intens.}\ {-}\mu\omega-\text{Int.}\ \frac12mi+\mu\omega i
\end{array}
\]
Die folgende Tabelle stellt dies dar:

\[
\setlength{\arraycolsep}{4pt}
\begin{array}{cc|rr|rr|rr|rr}
\alpha&\beta& A&B&A&B&A&B&A&B\\
&&+&+&+&-&-&-&-&+\\ \cline{3-10}
+&+&+2&0&0&+2&-3&-5&-3&-5\\
+&-&0&+2&-2&0&-5&-3&-1&-3\\
-&-&-3&-1&-1&+1&-4&-2&0&-2\\
-&+&+1&-1&-1&+1&0&-2&-4&-6\\[3pt]
\multicolumn{2}{r}{\dfrac{m-1}{2}}&\text{gerade,}&\text{ungerade}&\multicolumn{6}{c}{}
\end{array}
\]

Der erste Teil von
\[
2Q\dotstwo -3-(\alpha\beta AB)+(A\alpha)+(A\beta)+(B\alpha)-(B\beta)
\]
Das ganze $2Q$ für
\[
\begin{aligned}
\frac{m-1}{2}\text{ ungerade}\quad&-3+4(A)-(B)-(\beta)+(\alpha A)+(\alpha B)\\
&\quad +(\beta A)-(\beta B)-(\alpha\beta AB)\\[3pt]
\frac{m-1}{2}\text{ gerade}\quad&-3+2(A)+(B)+(\beta)+(\alpha A)+(\alpha B)\\
&\quad +(\beta A)-(\beta B)+2(\beta AB)-(\alpha\beta AB)
\end{aligned}
\]

\SourceLeaf{363}
\Needspace{30\baselineskip}
Beispiel
\[
\begin{array}{r|r}
m=+3-2i&13\\
M=-1-6i&37
\end{array}
\qquad
\begin{gathered}
(1+i)M+(-2+i)m=1\\
mM=-15-16i
\end{gathered}
\]
\[
\mu=+9+20i
\]

\[
\begin{array}{r|r|r|r}
+4+13i&+38+31i&+1&-1\\
+5+7i&+29+11i&0&+0\\
+6+i&+20-9i&0-i&-3\\
+10+14i&+58+22i&+1&+1\\
+11+8i&+49+2i&+1&-1\\
+12+2i&+40-18i&+1-i&+2\\
+16+15i&+78+13i&+2&-0\\
+17+9i&+69-7i&+1-i&+2\\
+18+3i&+60-27i&+1-i&-2\\ \cline{3-4}
\multicolumn{2}{c}{}&\multicolumn{2}{c}{\text{Dezident}=-2}
\end{array}
\]
\[
\begin{array}{lrr}
\mathrm{I}\dotstwo&+1&0\\
\mathrm{II}\dotstwo&0&-4\\
\mathrm{IV}\dotstwo&&0\\
Q=&-5&\\ \hline
\multicolumn{3}{c}{-8}\\
\multicolumn{3}{c}{\text{Gut.}}
\end{array}
\]

\noindent I
\[
\begin{array}{r|r|r|r|r|r|r}
x&X&20\xi&20\eta&20y&20Y&\varepsilon\\
+1&0&6&1&-9&-37&-1\\
&+1&4&4&+4&-28&-1\\
&+2&2&7&+17&-19&-1\\
+2&+1&10&5&-5&-65&-1\\
&+2&8&8&+8&-56&+1\\
\multicolumn{6}{c}{}&-3
\end{array}
\]
\[
\begin{array}{r|r|r|r|r|r|r}
y&Y&20\xi&20\eta&20x&20X&\varepsilon\\
0&-1&3&2&+13&+9&+1^{*}\\
&-2&6&4&+26&+18&+1\\
&-3&9&6&+39&+27&+1\\
+1&-1&2&8&+22&+46&+1\\
\multicolumn{6}{c}{}&+4\\
\multicolumn{6}{c}{}&(+1)
\end{array}
\]

\[
\begin{array}{r|r|r|r|r|r|r}
y&X&9\xi&9\eta&9x&9Y&\varepsilon\\
0&+1&3&2&+13&-20&+1\\
-2&+2&0&3&+6&-3&-1^{*}\\
\multicolumn{6}{c}{}&0(-1)
\end{array}
\]
\[
\begin{array}{r|r|r|r|r|r|r}
x&Y&9\xi&9\eta&9y&9X&\varepsilon\\
+1&-1&1&3&+7&+17&-1\\
+2&-3&4&3&+1&+14&+1\\
\multicolumn{6}{c}{}&0
\end{array}
\]
\[
\mathrm{I}\pdot\pdot\pdot\;+1(0)
\]

\noindent II
\[
\begin{array}{r|r|l|r|r|r}
Y&6\xi&6x&6y&6X&\varepsilon\\
-1&+1&+3+9\omega&-2&-1&-1^{*}\\
-2&+2&+6+9\omega&-4&-2&+1\\
\multicolumn{5}{c}{}&0(-1)
\end{array}
\]
\noindent III
\[
\begin{array}{r|r|r|r|l|r}
x&3\xi&3y&3X&3Y&\varepsilon\\
+1&1&-2&-1&-6+9\omega&-1
\end{array}
\]

\noindent IV
\[
\begin{array}{r|r|l|r|r|r}
X&12\eta&12x&12y&12Y&\varepsilon\\
0&+1&+20+20\omega&-9&-37&-1^{*}\\
+1&+3&+24+20\omega&-3&-39&+1^{*}\\
+2&+5&+28+20\omega&+3&-41&-1\\
\multicolumn{5}{c}{}&-1(0)
\end{array}
\]
\noindent V
\[
\begin{array}{r|r|r|l|r|r}
x&4\eta&4y&4X&4Y&\varepsilon\\
+2&+1&-1&+4-20\omega&-13&+1
\end{array}
\]
\[
\begin{array}{r|r|r|r|r|r}
y&6\eta&6x&6X&6Y&\varepsilon\\
0&+2&+13&+9&-20&+1
\end{array}
\]

\SourceLeaf{364}
\Article{8}
Wir wollen nun das Resultat von I näher betrachten. Es gibt vier Kombinationen:\par
\noindent $1^{0}$, wenn $x$ und $X$ ganze Zahlen sind. Hier gilt
\[
\begin{aligned}
\varbeta\xi&=-Bx+bX\\
\varbeta\eta&=-Ax+aX\\
\varbeta y&=-\alpha x+dX\\
\varbeta Y&=-Dx+\alpha X
\end{aligned}
\]

\Needspace{20\baselineskip}
Es seien $y^{0}$ und $Y^{0}$ die absolut kleinsten Reste von $-\alpha x+dX$, $-Dx+\alpha X$ modulo $\varbeta$ und $\varbeta y=\varbeta y^{\prime}+y^{0}$, $\varbeta Y=\varbeta Y^{\prime}+Y^{0}$, und man setze
\[
\begin{alignedat}{2}
\varbeta u&=-By^{0}+bY^{0}\qquad&y^{0}&=+au-bt\\
\varbeta t&=-Ay^{0}+aY^{0}&Y^{0}&=+Au-Bt
\end{alignedat}
\]
Dann werden $t,u$ ganze Zahlen sein, nämlich
\[
\begin{aligned}
-u+ti&=M(x+y^{\prime}i)-m(X+Y^{\prime}i)\;{}^*\\
i(t+ui)&=Mi(y^{\prime}-y)-mi(Y^{\prime}-Y)
\end{aligned}
\]

und es gilt dann $\varepsilon=-1$, wenn\par
\noindent $t+u$ gerade und $\varbeta,y^{0},Y^{0}$ positiv sind oder wenn zwei oder keine Bedingung gilt; sonst $\varepsilon=+1$.\par
\Needspace{22\baselineskip}
Wir setzen
\[
\begin{array}{rl}
t+ui=+\theta&\text{wenn }y^{0}\text{ und }Y^{0}\text{ beide positiv}\\
-\theta&y^{0}\text{ und }Y^{0}\text{ beide negativ}\\
+\theta^{\prime}&y^{0}\text{ positiv }Y^{0}\text{ negativ}\\
-\theta^{\prime}&y^{0}\text{ negativ }Y^{0}\text{ positiv}
\end{array}
\]
\[
\begin{array}{llr}
\text{jedem durch }1+i\text{ teilbaren}&\theta&\text{entspricht dann ein }\varepsilon=-1\\
\text{jedem durch }1+i\text{ teilbaren}&\theta^{\prime}&\varepsilon=+1\\
\text{jedem durch }1+i\text{ nicht teilbaren}&\theta&\varepsilon=+1\\
\text{jedem durch }1+i\text{ nicht teilbaren}&\theta^{\prime}&\varepsilon=-1
\end{array}
\]
sofern $\varbeta$ positiv ist.\par
Für negatives $\varbeta$ ist die Regel umgekehrt.

\SourceLeaf{365}
\[
\setlength{\arraycolsep}{4pt}
\begin{array}{r|r|r|r|r|r|r|r}
x&X&y^{0}&Y^{0}&t+ui&\theta&\theta^{\prime}&\varepsilon\\
+1&0&-9&+3&0-3i&&0+3i&-1\\
&+1&+4&-8&-1+2i&&-1+2i&-1\\
&+2&-3&+1&0-i&&0+i&-1\\
+2&+1&-5&-5&-1-i&+1+i&&-1\\
&+2&+8&+4&+1+2i&+1+2i&&+1
\end{array}
\]

\Article{9}
$2^{0}$, wenn $y$ und $Y$ ganze Zahlen sind. Hier seien $x^{\prime},X^{\prime}$ die nächsten ganzen Zahlen bei $x$ und $X$, und
\[
x-x^{\prime}=\frac{x^{0}}{\varbeta},\quad X-X^{\prime}=\frac{X^{0}}{\varbeta}
\]
und man setze
\[
\begin{gathered}
\varbeta(t+ui)=-Mx^{0}+mX^{0}=-Mp^{0}+mP^{0},\\
t+ui=Mp^{\prime}-mP^{\prime}
\end{gathered}
\]
das heißt,
\[
\begin{alignedat}{2}
\varbeta t&=-Ax^{0}+aX^{0}\qquad&x^{0}&=-bt+au\\
\varbeta u&=-Bx^{0}+bX^{0}&X^{0}&=-Bt+Au
\end{alignedat}
\]

Es gilt dann
\[
\begin{aligned}
\varepsilon=-1,&\text{ wenn }\varbeta\text{ positiv, }x^{0}\text{ positiv, }X^{0}\text{ positiv, }t+u\text{ gerade}\\
&\text{usw.}
\end{aligned}
\]
Wir setzen
\[
\begin{array}{rll}
&&\textit{besser}\\
t+ui=+\theta&\text{wenn }x^{0}\text{ und }X^{0}\text{ positiv}&+\theta^{\prime\prime}\\
=-\theta&\text{wenn beide negativ}&-\theta^{\prime\prime}\\
=+\theta^{\prime}&\text{wenn }x^{0}\text{ positiv, }X^{0}\text{ negativ}&-\theta\\
=-\theta^{\prime}&\text{wenn }x^{0}\text{ negativ, }X^{0}\text{ positiv}&+\theta
\end{array}
\]
wobei für $\varepsilon$ dieselbe Regel wie oben gelten wird.

\[
\setlength{\arraycolsep}{4pt}
\begin{array}{r|r|r|r|r|r|r|r}
y&Y&x^{0}&X^{0}&t+ui&\theta&\theta^{\prime}&\varepsilon\\
0&-1&-7&+9&+1-3i&&-1+3i&+1\\
&-2&+6&-2&0+2i&&0+2i&+1\\
&-3&-1&+7&+1-i&&-1+i&+1\\
+1&-1&+2&+6&+1&+1&&+1
\end{array}
\]

\SourceLeaf{366}
Man kann nun beweisen:
\begin{enumerate}\GaussNewcommand{\labelenumi}{\arabic{enumi})}
\item Dass alle $\theta$, die aus (1) und aus (2) hervorgegangen sind, voneinander verschieden sind. Ihre Gesamtheit heiße $\Theta$.
\item Dass alle $\theta=T+Ui$ die Eigenschaft haben, dass
\[
\begin{gathered}
-bT+aU\\
-BT+AU
\end{gathered}
\]
positive Zahlen kleiner als $\frac12\beta$ sind.
\item Dass, wenn $T,U$ zwei ganze Zahlen sind, die den eben genannten Bedingungen unterliegen, $T+Ui$ gewiss in $\Theta$ liegt.\par
(Wie denn? Es wird auf die obige Gleichung $^*$ gegründet.)
\item Ähnlich verhält es sich mit $\theta^{\prime}$, deren Gesamtheit $\Theta^{\prime}$ aus denjenigen Zahlen $T^{\prime}+U^{\prime}i$ bestehen wird, für die
\[
\begin{gathered}
-bT^{\prime}+aU^{\prime}\\
-(-BT^{\prime}+AU^{\prime})
\end{gathered}
\]
positive Zahlen kleiner als $\frac12\beta$ sind.
\end{enumerate}

In unserem Fall gilt
\[
\setlength{\arraycolsep}{4pt}
\begin{array}{r|r||r|r||r|r||r|r}
\theta&\varepsilon&\theta^{\prime}&\varepsilon&\theta^{\prime\prime}&\varepsilon&\theta^{\prime\prime\prime}&\varepsilon\\
+1&+1&0+i&-1&+2-i&+1&+1&-1\\
+1+i&-1&0+2i&+1&+3-i&-1&+2&+1\\
+1+2i&+1&0+3i&-1&\multicolumn{4}{c}{}\\
\multicolumn{2}{c||}{}&-1+i&+1&\multicolumn{4}{c}{}\\
\multicolumn{2}{c||}{}&-1+2i&-1&\multicolumn{4}{c}{}\\
\multicolumn{2}{c||}{}&-1+3i&+1&\multicolumn{4}{c}{}
\end{array}
\]

Hier ist
\[
\begin{aligned}
\theta&=-{}_*M+{}_*m\\
\theta^{\prime}&=-{}_*M-{}_*m\\
\theta^{\prime\prime}&=+{}_*Mi+{}_*m\\
\theta^{\prime\prime\prime}&=+{}_*Mi-{}_*m
\end{aligned}
\]

\SourceLeaf{367}
\Article{10}
$3^{0}$. $y$ und $X$ ganze Zahlen. Es seien $x^{\prime},Y^{\prime}$ die nächsten ganzen Zahlen bei $x$ und $Y$, und
\[
x^{\prime}+yi=p^{\prime},\quad X+Y^{\prime}i=P^{\prime};\quad p-p^{\prime}=\frac{p^{0}}{\alpha},\quad P-P^{\prime}=\frac{P^{0}}{\alpha}
\]
und man setze
\[
\begin{aligned}
i(t+ui)&=Mp^{\prime}-mP^{\prime}=-\frac{Mp^{0}}{\alpha}+\frac{mP^{0}}{\alpha}\\
&=-\frac{Mx^{0}}{\alpha}+\frac{miY^{0}}{\alpha}\quad\text{d. h.}
\end{aligned}
\]
\[
\begin{alignedat}{3}
\alpha t&=-Bx^{0}+aY^{0}\quad&\text{so ist}\quad&x^{0}&=-bt+au\\
\alpha u&=+Ax^{0}+bY^{0}&&Y^{0}&=+At+Bu
\end{alignedat}
\]

Es gilt dann
\[
\varepsilon=-1,\text{ wenn }\alpha\text{ positiv, }x^{0}\text{ positiv, }Y^{0}\text{ positiv, }t+u\text{ gerade usw.}
\]
\Needspace{22\baselineskip}
Wir setzen
\[
\begin{array}{rll}
&&\textit{besser}\\
t+ui=+\theta^{\prime\prime}&\text{wenn }x^{0}\text{ positiv, }Y^{0}\text{ positiv}&+\theta^{\prime}\\
=+\theta^{\prime\prime\prime}&\text{wenn }x^{0}\text{ positiv, }Y^{0}\text{ negativ}&-\theta^{\prime\prime\prime}\\
-\theta^{\prime\prime}&\text{wenn }x^{0}\text{ negativ, }Y^{0}\text{ negativ}&-\theta^{\prime}\\
-\theta^{\prime\prime\prime}&\text{wenn }x^{0}\text{ negativ, }Y^{0}\text{ positiv}&+\theta^{\prime\prime\prime}
\end{array}
\]
\[
\begin{array}{lr}
\text{Es wird also für jedes}&\theta^{\prime\prime}\pdot\pdot\pdot\;\varepsilon=-1\\
&\theta^{\prime\prime\prime}\pdot\pdot\pdot\;\varepsilon=+1
\end{array}
\]
sofern $\theta^{\prime\prime}$ oder $\theta^{\prime\prime\prime}$ durch $1+i$ teilbar und $\alpha$ positiv ist.

\[
\setlength{\arraycolsep}{4pt}
\begin{array}{r|r|r|r|r|r|r|r}
y&X&x^{0}&X^{0}&t+ui&\theta^{\prime\prime}&\theta^{\prime\prime\prime}&\varepsilon\\
0&+1&+4&-2&+2&&+2&+1\\
+1&+2&-3&-3&-3+i&+3-i&&-1
\end{array}
\]

\Needspace{28\baselineskip}
\Article{11}
Klasse $4$, $x$ und $Y$ ganze Zahlen. Unter ähnlichen Voraussetzungen wie in 3 setze man
\[
\begin{aligned}
-(t+ui)&=Mp^{\prime}-mP^{\prime}=-\frac{Mp^{0}}{\alpha}+\frac{mP^{0}}{\alpha}\\
&=-\frac{Miy^{0}}{\alpha}+\frac{mX^{0}}{\alpha}
\end{aligned}
\]
\[
\begin{alignedat}{2}
\alpha t&=-By^{0}-aX^{0}\qquad&y^{0}&=-bt+au\\
\alpha u&=+Ay^{0}-bX^{0}&X^{0}&=-At-Bu
\end{alignedat}
\]
Es gilt dann
\[
\varepsilon=+1\text{ wenn }\alpha\text{ positiv, }y^{0}\text{ positiv, }X^{0}\text{ positiv, }t+u\text{ gerade usw.}
\]

\SourceLeaf{368}
Wir setzen
\[
\begin{array}{rl}
t+ui=+\theta^{\prime\prime}&\text{wenn }y^{0}\text{ positiv }X^{0}\text{ negativ}\\
+\theta^{\prime\prime\prime}&\text{wenn }y^{0}\text{ positiv }X^{0}\text{ positiv}\\
-\theta^{\prime\prime}&\text{wenn }y^{0}\text{ negativ }X^{0}\text{ positiv}\\
-\theta^{\prime\prime\prime}&\text{wenn }y^{0}\text{ negativ }X^{0}\text{ negativ}
\end{array}
\]
Für $\varepsilon$ gilt dann die Regel (wie oben in 3), sofern $\alpha$ positiv ist:
\[
\begin{aligned}
\varepsilon=-1\text{ für jedes durch }1+i&\left\{\begin{array}{ll}\text{teilbare}&\theta^{\prime\prime}\\\text{nicht teilbare}&\theta^{\prime\prime\prime}\end{array}\right.\\[3pt]
\varepsilon=+1\text{ für jedes durch }1-i&\left\{\begin{array}{ll}\text{teilbare}&\theta^{\prime\prime\prime}\\\text{nicht teilbare}&\theta^{\prime\prime}\end{array}\right.
\end{aligned}
\]

\[
\setlength{\arraycolsep}{4pt}
\begin{array}{r|r|r|r|r|r|r|r}
x&Y&y^{0}&X^{0}&t+ui&\theta^{\prime\prime}&\theta^{\prime\prime\prime}&\varepsilon\\
+1&-1&-2&-1&-1&&+1&-1\\
+2&-3&+1&-4&+2-i&+2-i&&+1
\end{array}
\]

Die Gesamtheit aller $\theta^{\prime\prime}$ aus 3 und 4, die wir mit $\Theta^{\prime\prime}$ bezeichnen, besteht also aus allen Zahlen $T+Ui$, für die
\[
\left.\begin{array}{r}
-bT+aU\\
\text{und }+AT+BU
\end{array}\right\}\text{ positiv und kleiner als }\frac12\alpha
\]
die Gesamtheit aller $\theta^{\prime\prime\prime}\pdot\pdot\pdot\;(\Theta^{\prime\prime\prime})$ aus denen, für die
\[
\left.\begin{array}{r}
-bT+aU\\
-AT-BU
\end{array}\right\}\text{ positiv und kleiner als }\frac12\alpha
\]

\Needspace{36\baselineskip}
\Article{12}
Nach der obigen Verbesserung lautet die Regel also so:\par
Es enthalte
\[
\begin{aligned}
\Theta\quad&\text{alle Zahlen }T+Ui,\text{ wo }+bT-aU\text{ positiv}\\
&\quad -BT+AU\text{ positiv und }<\tfrac12\beta\\
\Theta^{\prime}\quad&\text{alle Zahlen }T+Ui,\text{ wo }-bT+aU\text{ positiv}\\
&\quad +AT+BU\text{ positiv und }<\tfrac12\alpha\\
\Theta^{\prime\prime}\quad&\text{alle Zahlen }T+Ui,\text{ wo }-bT+aU\text{ positiv}\\
&\quad -BT+AU\text{ positiv und }<\tfrac12\beta\\
\Theta^{\prime\prime\prime}\quad&\text{alle Zahlen }T+Ui,\text{ wo }+bT-aU\text{ positiv}\\
&\quad +AT+BU\text{ positiv und }<\tfrac12\alpha
\end{aligned}
\]
sofern jeweils $\beta$ oder $\alpha$ positiv ist.

\SourceLeaf{369}
\[
\begin{array}{c|c|l}
\text{Für alle durch}&\text{ist dann}&\text{wenn}\\
1+i\text{ teilbaren}&\varepsilon=&\\
\theta&+1&\beta\text{ positiv}\\
\theta^{\prime}&-1&\alpha\text{ positiv}\\
\theta^{\prime\prime}&-1&\beta\text{ positiv}\\
\theta^{\prime\prime\prime}&+1&\alpha\text{ positiv}
\end{array}
\]

\[
\setlength{\arraycolsep}{4pt}
\begin{array}{r|r||r|r||r|r||r|r}
\multicolumn{2}{c||}{\Theta}&\multicolumn{2}{c||}{\Theta^{\prime}}&\multicolumn{2}{c||}{\Theta^{\prime\prime}}&\multicolumn{2}{c}{\Theta^{\prime\prime\prime}}\\
0-i&-1&+2-i&+1&+1&+1&-1&-1\\
0-2i&+1&+3-i&-1&+1+i&-1&-2&+1\\
0-3i&-1&\multicolumn{2}{c||}{}&+1+2i&+1&\multicolumn{2}{c}{}\\
+1-i&+1&\multicolumn{6}{c}{}\\
+1-2i&-1&\multicolumn{6}{c}{}\\
+1-3i&+1&\multicolumn{6}{c}{}
\end{array}
\]

\begin{center}
\resizebox{.86\textwidth}{!}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (1200,1640);
\begin{pgfinterruptboundingbox}
\draw[line width=3.1bp] (114,322) -- (425,119) -- (527,735) -- (220,941) -- (129,412);
\draw[line width=3.1bp] (128,405) -- (114,322);
\draw[line width=3.1bp] (636,322) -- (943,118) -- (1045,736) -- (733,943) -- (686,646);
\draw[line width=3.1bp] (685,635) -- (636,322);
\draw[line width=3.1bp] (109,1253) -- (418,1048) -- (1043,946) -- (730,1152) -- cycle;
\draw[line width=3.1bp] (111,1557) -- (420,1357) -- (1038,1255) -- (735,1459) -- cycle;
\fill (126.74,119.53) circle[radius=4.11bp];
\fill (223.57,117.53) circle[radius=4.03bp];
\fill (322.28,117.53) circle[radius=3.87bp];
\fill (425,119) circle[radius=4.5bp];
\draw[line width=3.2bp] (425,119) -- (425,106);
\draw[line width=3.2bp] (425,119) -- (435,109);
\draw[line width=3.2bp] (425,119) -- (438,119);
\draw[line width=3.2bp] (425,119) -- (435,127);
\draw[line width=3.2bp] (425,119) -- (425,132);
\draw[line width=3.2bp] (425,119) -- (415,129);
\draw[line width=3.2bp] (425,119) -- (412,119);
\draw[line width=3.2bp] (425,119) -- (416,110);
\fill (529.85,117.52) circle[radius=4.62bp];
\fill (632.28,117.53) circle[radius=3.87bp];
\fill (734.18,117.0) circle[radius=4.18bp];
\fill (839.18,117.0) circle[radius=4.18bp];
\fill (943,118) circle[radius=4.1bp];
\fill (1043.65,121.02) circle[radius=4.44bp];
\fill (1149.04,119.35) circle[radius=5.47bp];
\fill (125.57,214.53) circle[radius=4.03bp];
\fill (222.57,215.53) circle[radius=4.03bp];
\fill (325.57,213.53) circle[radius=4.03bp];
\fill (423.57,213.53) circle[radius=4.03bp];
\fill (530.28,216.53) circle[radius=3.87bp];
\fill (634.5,219.0) circle[radius=4.37bp];
\fill (734.88,217.95) circle[radius=3.66bp];
\fill (842.23,214.77) circle[radius=3.74bp];
\fill (944.98,217.41) circle[radius=3.95bp];
\fill (1045.66,219.5) circle[radius=4.51bp];
\fill (1149.91,221.44) circle[radius=4.65bp];
\fill (114,322) circle[radius=4.1bp];
\fill (223,321) circle[radius=3.2bp];
\draw[line width=2.5bp] (223,321) circle[radius=7.5bp];
\fill (323.57,320.53) circle[radius=4.03bp];
\fill (425.14,320.75) circle[radius=5.86bp];
\fill (530.88,319.73) circle[radius=3.95bp];
\fill (636,322) circle[radius=4.1bp];
\fill (733.74,320.53) circle[radius=4.11bp];
\fill (842.9,322.25) circle[radius=6.15bp];
\fill (942.28,325.53) circle[radius=3.87bp];
\fill (1045.57,327.53) circle[radius=4.03bp];
\fill (1149.8,329.21) circle[radius=4.92bp];
\fill (115.28,423.53) circle[radius=3.87bp];
\fill (219.57,423.53) circle[radius=4.03bp];
\fill (322.68,420.98) circle[radius=3.57bp];
\fill (423.88,423.79) circle[radius=3.7bp];
\fill (529.28,424.53) circle[radius=3.87bp];
\fill (638.28,428.53) circle[radius=3.87bp];
\fill (731.5,428.0) circle[radius=3.48bp];
\fill (843.94,427.35) circle[radius=4.03bp];
\fill (942.68,428.98) circle[radius=3.57bp];
\fill (1046.31,435.5) circle[radius=4.3bp];
\fill (1149.84,434.13) circle[radius=4.89bp];
\fill (118.5,526.0) circle[radius=3.48bp];
\fill (220.06,527.64) circle[radius=5.81bp];
\fill (324.18,525.0) circle[radius=4.18bp];
\fill (423,526) circle[radius=3.2bp];
\draw[line width=2.5bp] (423,526) circle[radius=7.5bp];
\fill (528.98,526.88) circle[radius=3.61bp];
\fill (634.67,528.98) circle[radius=3.57bp];
\fill (733.28,534.53) circle[radius=3.87bp];
\fill (841,536) circle[radius=3.2bp];
\draw[line width=2.5bp] (841,536) circle[radius=7.5bp];
\fill (940.5,536.0) circle[radius=3.48bp];
\fill (1044.31,539.1) circle[radius=4.44bp];
\fill (1150.09,537.81) circle[radius=4.51bp];
\fill (117.2,628.17) circle[radius=3.83bp];
\fill (219.5,630.0) circle[radius=4.37bp];
\fill (324.74,629.53) circle[radius=4.11bp];
\fill (423.74,629.53) circle[radius=4.11bp];
\fill (527.39,628.84) circle[radius=4.03bp];
\fill (634.5,630.0) circle[radius=4.37bp];
\fill (734.5,631.0) circle[radius=4.37bp];
\fill (840.57,631.54) circle[radius=3.34bp];
\fill (941.28,632.53) circle[radius=3.87bp];
\fill (1045.61,637.17) circle[radius=4.75bp];
\fill (1148.65,635.02) circle[radius=4.44bp];
\fill (115.82,732.21) circle[radius=4.62bp];
\fill (219,734) circle[radius=3.2bp];
\draw[line width=2.5bp] (219,734) circle[radius=7.5bp];
\fill (323.91,733.44) circle[radius=4.65bp];
\fill (426.06,732.64) circle[radius=5.81bp];
\fill (527,735) circle[radius=4.1bp];
\fill (633.46,736.2) circle[radius=3.83bp];
\fill (733.88,735.95) circle[radius=3.66bp];
\fill (841.81,736.62) circle[radius=5.67bp];
\fill (940.57,738.54) circle[radius=3.34bp];
\fill (1045,736) circle[radius=4.5bp];
\draw[line width=3.2bp] (1045,736) -- (1045,723);
\draw[line width=3.2bp] (1045,736) -- (1055,726);
\draw[line width=3.2bp] (1045,736) -- (1058,736);
\draw[line width=3.2bp] (1045,736) -- (1055,744);
\draw[line width=3.2bp] (1045,736) -- (1045,749);
\draw[line width=3.2bp] (1045,736) -- (1035,746);
\draw[line width=3.2bp] (1045,736) -- (1032,736);
\draw[line width=3.2bp] (1045,736) -- (1036,727);
\fill (1146.29,739.03) circle[radius=4.55bp];
\fill (117.91,832.44) circle[radius=4.65bp];
\fill (216.57,834.53) circle[radius=4.03bp];
\fill (324.5,831.0) circle[radius=4.37bp];
\fill (424.5,832.0) circle[radius=4.37bp];
\fill (525.67,838.98) circle[radius=3.57bp];
\fill (634.57,836.53) circle[radius=4.03bp];
\fill (733.76,837.59) circle[radius=3.43bp];
\fill (843.28,840.53) circle[radius=3.87bp];
\fill (943.57,838.53) circle[radius=4.03bp];
\fill (1044.61,842.17) circle[radius=4.75bp];
\fill (1146.5,843.0) circle[radius=4.37bp];
\fill (111.88,940.95) circle[radius=3.66bp];
\fill (220,941) circle[radius=4.1bp];
\fill (320.76,939.59) circle[radius=3.43bp];
\fill (418.05,940.12) circle[radius=3.61bp];
\fill (525.67,939.98) circle[radius=3.57bp];
\fill (632.98,936.2) circle[radius=3.61bp];
\fill (733,943) circle[radius=4.1bp];
\fill (841.5,945.0) circle[radius=4.37bp];
\fill (941.74,950.53) circle[radius=4.11bp];
\fill (1043,946) circle[radius=4.5bp];
\draw[line width=3.2bp] (1043,946) -- (1043,933);
\draw[line width=3.2bp] (1043,946) -- (1053,936);
\draw[line width=3.2bp] (1043,946) -- (1056,946);
\draw[line width=3.2bp] (1043,946) -- (1053,954);
\draw[line width=3.2bp] (1043,946) -- (1043,959);
\draw[line width=3.2bp] (1043,946) -- (1033,956);
\draw[line width=3.2bp] (1043,946) -- (1030,946);
\draw[line width=3.2bp] (1043,946) -- (1034,937);
\fill (1145.06,946.64) circle[radius=5.81bp];
\fill (113.57,1044.53) circle[radius=4.03bp];
\fill (216.57,1044.54) circle[radius=3.34bp];
\fill (322.22,1048.38) circle[radius=3.78bp];
\fill (418,1048) circle[radius=4.1bp];
\fill (523.57,1046.53) circle[radius=4.03bp];
\fill (629.74,1048.53) circle[radius=4.11bp];
\fill (733.57,1051.53) circle[radius=4.03bp];
\fill (839.88,1051.95) circle[radius=3.66bp];
\fill (939.02,1053.45) circle[radius=4.11bp];
\fill (1044.03,1051.71) circle[radius=4.69bp];
\fill (1144.61,1053.17) circle[radius=4.75bp];
\fill (109.65,1147.02) circle[radius=4.44bp];
\fill (215.28,1147.53) circle[radius=3.87bp];
\fill (319.68,1145.97) circle[radius=3.57bp];
\fill (419,1148) circle[radius=3.2bp];
\draw[line width=2.5bp] (419,1148) circle[radius=7.5bp];
\fill (526.88,1150.95) circle[radius=3.66bp];
\fill (631.84,1151.13) circle[radius=4.89bp];
\fill (730,1152) circle[radius=4.1bp];
\fill (836.11,1146.76) circle[radius=4.72bp];
\fill (939.65,1148.02) circle[radius=4.44bp];
\fill (1040.11,1147.76) circle[radius=4.72bp];
\fill (1144.3,1149.26) circle[radius=6.05bp];
\fill (109,1253) circle[radius=4.1bp];
\fill (214.68,1250.97) circle[radius=3.57bp];
\fill (320.5,1250.0) circle[radius=4.37bp];
\fill (421.28,1249.53) circle[radius=3.87bp];
\fill (525.57,1250.53) circle[radius=4.03bp];
\fill (633.28,1250.53) circle[radius=3.87bp];
\fill (730.02,1251.85) circle[radius=3.91bp];
\fill (838.65,1255.02) circle[radius=4.44bp];
\fill (938.5,1255.0) circle[radius=4.37bp];
\fill (1038,1255) circle[radius=4.1bp];
\fill (1141.22,1253.14) circle[radius=6.18bp];
\fill (109.65,1354.02) circle[radius=4.44bp];
\fill (215.57,1355.53) circle[radius=4.03bp];
\fill (320.65,1360.02) circle[radius=4.44bp];
\fill (420,1357) circle[radius=4.5bp];
\draw[line width=3.2bp] (420,1357) -- (420,1344);
\draw[line width=3.2bp] (420,1357) -- (430,1347);
\draw[line width=3.2bp] (420,1357) -- (433,1357);
\draw[line width=3.2bp] (420,1357) -- (430,1365);
\draw[line width=3.2bp] (420,1357) -- (420,1370);
\draw[line width=3.2bp] (420,1357) -- (410,1367);
\draw[line width=3.2bp] (420,1357) -- (407,1357);
\draw[line width=3.2bp] (420,1357) -- (411,1348);
\fill (522.57,1355.53) circle[radius=4.03bp];
\fill (629.65,1359.02) circle[radius=4.44bp];
\fill (731.28,1362.53) circle[radius=3.87bp];
\fill (838,1359) circle[radius=3.2bp];
\draw[line width=2.5bp] (838,1359) circle[radius=7.5bp];
\fill (938.65,1362.02) circle[radius=4.44bp];
\fill (1040.5,1360.0) circle[radius=4.37bp];
\fill (1142.22,1359.78) circle[radius=5.7bp];
\fill (107.57,1451.53) circle[radius=4.03bp];
\fill (218.74,1454.53) circle[radius=4.11bp];
\fill (321.57,1454.53) circle[radius=4.03bp];
\fill (414.88,1456.95) circle[radius=3.66bp];
\fill (526.28,1456.53) circle[radius=3.87bp];
\fill (628.41,1456.72) circle[radius=3.83bp];
\fill (735,1459) circle[radius=4.1bp];
\fill (839.05,1458.12) circle[radius=3.61bp];
\fill (939.65,1457.02) circle[radius=4.44bp];
\fill (1041.06,1458.08) circle[radius=4.44bp];
\fill (1141.65,1458.02) circle[radius=4.44bp];
\fill (111,1557) circle[radius=4.1bp];
\fill (214.65,1556.02) circle[radius=4.44bp];
\fill (318.44,1559.62) circle[radius=4.95bp];
\fill (415.65,1561.02) circle[radius=4.44bp];
\fill (526.58,1564.62) circle[radius=5.01bp];
\fill (624.87,1564.98) circle[radius=5.17bp];
\fill (726.65,1566.02) circle[radius=4.44bp];
\fill (832.91,1567.44) circle[radius=4.65bp];
\fill (935.87,1563.98) circle[radius=5.17bp];
\fill (1039.58,1563.62) circle[radius=5.01bp];
\fill (1141.86,1562.33) circle[radius=6.26bp];
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (47,524) {\scalebox{4.2}{\ensuremath{\theta}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (56,1130) {\scalebox{4.2}{\ensuremath{\theta^{\prime}}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (810,70) {\scalebox{4.2}{\ensuremath{\theta^{\prime\prime}}}};
\node[inner sep=0pt,outer sep=0pt,anchor=center] at (75,1425) {\scalebox{4.2}{\ensuremath{\theta^{\prime\prime\prime}}}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}
\end{center}

\SourceLeaf{370}
\Article{13}
Daraus folgt die folgende Regel. Es seien die Resultate aus den Vorschriften
\[
\mathrm{II}\pdot\pdot\pdot\;G,\quad
\mathrm{III}\pdot\pdot\pdot\;g,\quad
\mathrm{IV}\pdot\pdot\pdot\;H,\quad
\mathrm{V}\pdot\pdot\pdot\;h
\]
Dann gilt
\[
\begin{aligned}
4\Theta&=R=0\\
4\Theta^{\prime}&=-g+G-h-H+R^{\prime}\\
4\Theta^{\prime\prime}&=-2g+2G+R^{\prime\prime}\\
4\Theta^{\prime\prime\prime}&=-g+G+h+H+R^{\prime\prime\prime}
\end{aligned}
\]

In unserem Beispiel gilt
\[
\begin{gathered}
G=0,\quad g=-1,\quad H=-1,\quad h=+2,\\
R^{\prime}=0,\quad R^{\prime\prime}=+2,\quad R^{\prime\prime\prime}=-2\\
4\Theta=0,\quad4\Theta^{\prime}=+1-1+0=0,\\
4\Theta^{\prime\prime}=+2+2=+4,\quad4\Theta^{\prime\prime\prime}=+1+1-2=0
\end{gathered}
\]
und die Korrekturen $R,R^{\prime}$ usw. werden folgendermaßen bestimmt:

\[
R=\left\{\begin{array}{l}
-(\beta)+\frac12(\alpha\beta)+\frac12(\alpha\beta abAB)\\
-\frac12(b)-\frac12(B)\\
+(\beta)-\frac12(\alpha\beta)-\frac12(\alpha\beta abAB)\\
+\frac12(b)+\frac12(B)
\end{array}\right.
\]

\[
R^{\prime}=\left\{\begin{array}{l}
+(\alpha)-\frac12(\alpha\beta)+\frac12(\alpha\beta abAB)\\
-\frac12(b)-\frac12(A)\\
0\\
-\frac12(a)+\frac12(B)
\end{array}\right.
\]

\[
R^{\prime\prime}=\left\{\begin{array}{l}
+(\beta)+\frac12(\alpha\beta)+\frac12(\alpha\beta abAB)\\
-\frac12(b)+\frac12(B)\\
+(\beta)+\frac12(\alpha\beta)+\frac12(\alpha\beta abAB)\\
-\frac12(b)+\frac12(B)
\end{array}\right.
\]

\[
R^{\prime\prime\prime}=\left\{\begin{array}{l}
-(\alpha)-\frac12(\alpha\beta)+\frac12(\alpha\beta abAB)\\
-\frac12(b)+\frac12(A)\\
0\\
+\frac12(a)+\frac12(B)
\end{array}\right.
\]
wobei die Größen in Klammern nur die Zeichen angeben.

\SourceLeaf{371}
Es gilt also
\[
R+R^{\prime}+R^{\prime\prime}+R^{\prime\prime\prime}=2(\alpha\beta abAB)-2(b)+2(B)+2(\beta)
\]
folglich
\[
\begin{aligned}
\Theta+\Theta^{\prime}+\Theta^{\prime\prime}+\Theta^{\prime\prime\prime}={}&-g+G+\tfrac12(\alpha\beta abAB)\\
&+\tfrac12(\beta)-\tfrac12(b)+\tfrac12(B)\\
={}&-g+G+S
\end{aligned}
\]

\begingroup\small\setlength{\arraycolsep}{2.6pt}
\[
\begin{array}{ccccc||ccc||ccc||ccc}
\multicolumn{2}{c}{ab}&\multicolumn{3}{c||}{+\quad+}&\multicolumn{3}{c||}{-\quad+}&\multicolumn{3}{c||}{-\quad-}&\multicolumn{3}{c}{+\quad-}\\\hline
A&B&\alpha&\beta&S&\alpha&\beta&S&\alpha&\beta&S&\alpha&\beta&S\\
+&+&+&+&+1&-&+&+1&-&-&+1&+&-&+1\\
&&+&-&-1&+&+&0&-&+&+1&-&-&0\\
-&+&+&-&0&+&+&+1&-&+&+2&-&-&+1\\
&&-&-&-1&+&-&-1&+&+&+1&-&+&+1\\
-&-&-&-&-1&+&-&-1&+&+&+1&-&+&+1\\
&&-&+&-1&-&-&-2&+&-&-1&+&+&0\\
+&-&-&+&0&-&-&-1&+&-&0&+&+&+1\\
&&+&+&-1&-&+&-1&-&-&-1&+&-&-1\\
\end{array}
\]
\endgroup

\Article{14}
Danach erhält die erste Regel nun folgende Gestalt:
\[
\begin{aligned}
4\,\text{Dez.}={}&\text{I.}\;-4\Sigma\varepsilon\ \text{von denen, für die }y\text{ ganz, }[x]\text{ gerade}\\
&\text{II.}\;+4\Sigma\varepsilon\ \text{von denen, für die }[x]\text{ gerade, }[y]\text{ ungerade}\\
&\text{III.}\;-\Sigma\varepsilon\ \text{von allen}\\
&\text{IV.}\;+4\Sigma\varepsilon\ \text{von denen, für die nicht zugleich}\\
&\qquad [x]\text{ und }[y]\text{ gerade}\\
&+Q+S
\end{aligned}
\]

In unserem Beispiel
\[
\begin{array}{rc}
\mathrm{I}\dotsfour&0\\
\mathrm{II}\dotsfour&-4\\
\mathrm{III}&+1\\
\mathrm{IV}&0\\
Q&-5\\
S&0\\\cline{2-2}
&-8
\end{array}
\]
Man denke sich nun in III diejenigen besonders markiert, für die $y$ ganz und $[x]$ gerade ist. Dann gilt

\SourceLeaf{372}
\[
\begin{gathered}
\left.\begin{array}{rl}
\mathrm{III.}&\Sigma\varepsilon\ \text{von allen}\\
&-4\Sigma\varepsilon\ \text{der besonders markierten}
\end{array}\right\}\\
={}\text{Intensor }(\tfrac12-\omega)m-\text{Intens. }\omega m=-W
\end{gathered}
\]
Hier ist
\[
W=\begin{array}{cc|rr}
a&b&&\\
+&+&-3&-1\\
-&+&-2&0\\
-&-&+2&0\\
-&+&+3&+1\\[3pt]
&&\frac{m-1}{2}&\frac{m-1}{2}\\
&&\text{gerade}&\text{ungerade}
\end{array}
\]

Also
\[
\begin{aligned}
4\,\text{Dezident}={}&\text{I.}\;-4\Sigma\varepsilon\quad y\text{ ganz, }[x]\text{ gerade}\\
&\text{II.}\;+4\Sigma\varepsilon\quad[x]\text{ gerade, }[y]\text{ ungerade}\\
&\text{III.}\;-4\Sigma\varepsilon\quad y\text{ ganz, }[x]\text{ gerade}\\
&\text{IV.}\;+4\Sigma\varepsilon\quad\text{alle, für die nicht zugleich }[x],[y]\text{ gerade}\\
&+Q+S+W
\end{aligned}
\]

\begin{center}Tabelle für $\frac14(Q+S+W)$\end{center}
\begingroup\small\setlength{\arraycolsep}{2pt}
\[
\begin{array}{cccccc|rr||cccccc|rr}
a&b&A&B&\alpha&\beta&&&a&b&A&B&\alpha&\beta&&\\
+&+&+&+&+&+&0&0&-&-&+&+&-&-&0&0\\
&&&&+&-&-1&0&&&&&-&+&+1&0\\
&&-&+&+&-&-1&-1&&&-&+&-&+&0&-1\\
&&&&-&-&-1&-1&&&&&+&+&0&-1\\
&&-&-&-&-&-2&-1&&&-&-&+&+&0&-1\\
&&&&-&+&-1&-1&&&&&+&-&-1&-1\\
&&+&-&-&+&-1&0&&&+&-&+&-&0&0\\
&&&&+&+&-1&0&&&&&-&-&0&0\\[3pt]
-&+&+&+&-&+&0&0&+&-&+&+&+&-&+1&+1\\
&&&&+&+&0&0&&&&&-&-&0&0\\
&&-&+&+&+&-1&-1&&&-&+&-&-&+1&0\\
&&&&+&-&-1&-1&&&&&-&+&0&-1\\
&&-&-&+&-&-2&-1&&&-&-&-&+&+1&0\\
&&&&-&-&-2&-1&&&&&+&+&0&-1\\
&&+&-&-&-&-1&0&&&+&-&+&+&+1&+1\\
&&&&-&+&-1&0&&&&&+&-&0&0\\
\end{array}
\]
\endgroup

\SourceLeaf{373}
\Article{15}
Die zweite Methode ist folgende:
\[
\begin{aligned}
\text{Dezident}={}&\text{I.}\;+\Sigma\varepsilon,\ \text{für die }Y\text{ ganz, }[X]\text{ gerade}\\
&-4\Sigma\varepsilon,\ \text{unter diesen, für die auch }y\text{ ganz, }[x]\text{ gerade}\\
&\text{II.}\;+\Sigma\lambda\varepsilon,\ \text{für die }Y\text{ ganz, }[X]\text{ gerade;}\\
&\qquad\lambda\text{ ist der Intensor von }p\\
&\text{II.}\;-\Sigma\lambda^{\prime}\varepsilon,\ \text{für die }X\text{ ganz, }[Y]\text{ ungerade}\\
&\qquad\lambda^{\prime}\text{ der Intensor von }ip=1,\,2,\,3,\,0\\
&\qquad\qquad\text{wenn }\lambda=0,\,1,\,2,\,3\\
&\text{IV.}\;+\Sigma\lambda\varepsilon,\ \text{für die }Y\text{ ganz, }[X]\text{ gerade,}\\
&\qquad\lambda\text{ der Intensor von }p\\
&\text{IV.}\;+\Sigma\lambda^{\prime}\varepsilon,\ \text{für die }X\text{ ganz, }[Y]\text{ gerade}\\
&\qquad\lambda^{\prime}\text{ der Intensor von }im-ip=0\quad3\quad2\quad1\\
&\qquad\qquad\text{wenn Int. }p=0\quad1\quad2\quad3\\
&+q
\end{aligned}
\]

Hier ist $q=0$, wenn $\frac{M-1}{2}$ ungerade, das heißt nur durch $1+i$, nicht durch $2$ teilbar ist und nicht zugleich $AB\,+\,-$ gilt; sonst hingegen
\begingroup\small\setlength{\arraycolsep}{2pt}
\[
\begin{array}{cc|l||rr|rr|rr|rr}
&&&\alpha&\beta&\alpha&\beta&\alpha&\beta&\alpha&\beta\\
A&B&&+&+&-&+&-&-&+&-\\
+&+&\text{Int. }\frac12(m-\omega\mu)&+3&+1&+3&+1&+0&+2&+0&+2\\
-&+&0&\multicolumn{2}{c|}{0}&\multicolumn{2}{c|}{0}&\multicolumn{2}{c|}{0}&\multicolumn{2}{c}{0}\\
-&-&-\text{Int. }\frac12(m+\omega\mu)&-0&-2&-0&-2&-3&-1&-3&-1\\
+&-&-\text{Int. }\omega\mu&\multicolumn{2}{c|}{-0}&\multicolumn{2}{c|}{-1}&\multicolumn{2}{c|}{-2}&\multicolumn{2}{c}{-3}
\end{array}
\]
\endgroup
Wo zwei Zahlen stehen, gilt die erste für gerades $\frac{m-1}{2}$, die andere für ungerades.

In unserem Beispiel:
\[
\begin{array}{rc|r|r|r|r}
\mathrm{I.}&y&Y&20x&20Y&\varepsilon\\
&0&-1&+13&+9&+1^{*}\\
&0&-2&+26&+18&+1\\
&+1&-1&+22&+46&+1\\
&&&&&+3(+1)
\end{array}
\qquad
\begin{array}{r}
+3\\-4\\-1\\\hline
\text{Dez.}=-2
\end{array}
\]

II. Fehlen.
\begingroup\small\setlength{\arraycolsep}{2pt}
\[
\begin{array}{rc|r|r|r|r|r|r|r}
\mathrm{IV.}&X&12x&12y&12Y&\varepsilon&\lambda&\lambda^{\prime}&\lambda^{\prime}\varepsilon\\
&0&+20+20\omega&-9&-37&-1&2&2&-2\\
&+1&+24+20\omega&-3&-39&+1&3&1&+1\\
&+2&+28+20\omega&+3&-41&-1&0&0&0\\
&&&&&&&&-1
\end{array}
\]
\endgroup

\SourceLeaf{374}
Die Beiträge aus II vereinigen sich zu folgendem Resultat:
\[
\begin{aligned}
\mathrm{II.}\;&-\Sigma\varepsilon,\ \text{für die }Y\text{ ganz, }[X]\text{ gerade}\\
&+4\Sigma\varepsilon,\ \text{von eben diesen, wenn zugleich }[x]\text{ gerade,}\\
&\qquad[y]\text{ ungerade}\\
\mathrm{II.}\;&+\Sigma\lambda^{\prime}\varepsilon,\ \text{für die }Y\text{ ganz, }[X]\text{ gerade}\\
&-\Sigma\lambda^{\prime}\varepsilon,\ \text{für die }X\text{ ganz, }[Y]\text{ ungerade,}\\
&\qquad\lambda^{\prime}\text{ der Intensor von }ip
\end{aligned}
\]

Die letzten beiden Teile vereinigen sich wiederum zu
\[
\begin{aligned}
\mathrm{III.}\;&+\Sigma\varepsilon,\ \text{für die }[X]\text{ gerade, }[Y]\text{ ungerade}\\
&-4\Sigma\varepsilon,\ \text{wenn zugleich }x\text{ eine ganze Zahl, }[y]\text{ ungerade}\\
&+r+s
\end{aligned}
\]
wobei $r=0$, wenn $AB\dotsfive\left\{\begin{array}{cc}+&+\\-&+\\-&-\end{array}\right.$

und $r=\text{Int. }\omega mi$, wenn $AB\dotstwo+\,-$
\[
\begin{gathered}
s=-\text{Int. }(\tfrac12-\omega)mi,\quad\text{wenn }\frac{M-1}{2}\text{ gerade und }B\text{ positiv,}\\
\text{in allen anderen Fällen }=0
\end{gathered}
\]

In unserem Beispiel
\[
\text{III. Fällt aus.}\quad r=0,\ s=0
\]
Die Beiträge aus IV vereinigen sich zu folgendem Resultat:
\[
\begin{aligned}
\mathrm{IV.}\;&+4\Sigma\varepsilon,\ \text{für die }Y\text{ ganz, }[X]\text{ gerade und nicht zugleich}\\
&\qquad[x]\text{ gerade, }[y]\text{ gerade}\\
&-\Sigma\lambda^{\prime}\varepsilon,\ \text{für die }Y\text{ ganz, }[X]\text{ gerade}\\
&+\Sigma\lambda^{\prime}\varepsilon,\ \text{für die }X\text{ ganz, }[Y]\text{ gerade}\\
&\qquad\text{für die }\lambda^{\prime}\text{ Int. von }im-ip
\end{aligned}
\]

Die letzten beiden Teile vereinigen sich wiederum zu
\[
\begin{aligned}
\mathrm{V.}\;&+\Sigma\varepsilon,\ \text{wo nicht zugleich }[X]\text{ und }[Y]\text{ gerade}\\
&-4\Sigma\varepsilon,\ \text{wo zugleich }x\text{ eine ganze Zahl, }[y]\text{ gerade}\\
&+w
\end{aligned}
\]
Hier ist $w=0$, wenn $\frac{M-1}{2}$ gerade und $A$ positiv ist; in allen übrigen Fällen
\[
=-\text{Intensor }(\tfrac12i+\omega)m
\]

\SourceLeaf{375}
In unserem Beispiel
\[
\begin{gathered}
\mathrm{V.}\\
\begin{array}{c|r|r|r|r}
y&6x&6X&6Y&\varepsilon\\
0&+13&+9&-20&+1
\end{array}\\
w=-2
\end{gathered}
\]

\begin{center}Tafel für $q,r,s,w$ und deren Summe.\end{center}
\begingroup\scriptsize\setlength{\arraycolsep}{1.1pt}\GaussNewcommand{\arraystretch}{1.12}
\[
\begin{array}{cccccc|rrrrr|rrrrr|rrrrr|rrrrr}
a&b&A&B&\alpha&\beta&\multicolumn{5}{c|}{\begin{array}{c}\frac{M-1}{2}\ \text{ger.}\\\frac{m-1}{2}\ \text{ger.}\end{array}}&\multicolumn{5}{c|}{\begin{array}{c}\frac{M-1}{2}\ \text{ung.}\\\frac{m-1}{2}\ \text{ger.}\end{array}}&\multicolumn{5}{c|}{\begin{array}{c}\frac{M-1}{2}\ \text{ger.}\\\frac{m-1}{2}\ \text{ung.}\end{array}}&\multicolumn{5}{c|}{\begin{array}{c}\frac{M-1}{2}\ \text{ung.}\\\frac{m-1}{2}\ \text{ung.}\end{array}}\\[4pt]
+&+&+&+&+&+&+3&0&0&0&+3&0&0&0&0&0&+1&0&-2&0&-1&0&0&0&-2&-2\\
&&&&+&-&0&0&0&0&0&0&0&0&0&0&+2&0&-2&0&0&0&0&0&-2&-2\\
&&-&+&+&-&0&0&0&0&0&0&0&0&0&0&0&0&-2&-2&-4&0&0&0&-2&-2\\
&&&&-&-&0&0&0&0&0&0&0&0&0&0&0&0&-2&-2&-4&0&0&0&-2&-2\\
&&-&-&-&-&-3&0&0&0&-3&0&0&0&0&0&-1&0&0&-2&-3&0&0&0&-2&-2\\
&&&&-&+&0&0&0&0&0&0&0&0&0&0&-2&0&0&-2&-4&0&0&0&-2&-2\\
&&+&-&-&+&-1&+1&0&0&0&-1&+1&0&0&0&-1&+1&0&0&0&-1&+1&0&-2&-2\\
&&&&+&+&0&+1&0&0&+1&0&+1&0&0&+1&0&+1&0&0&+1&0&+1&0&-2&-1\\[4pt]
-&+&+&+&-&+&+3&0&0&0&+3&0&0&0&-1&-1&+1&0&-2&0&-1&0&0&0&-3&-3\\
&&&&+&+&+3&0&0&0&+3&0&0&0&-1&-1&+1&0&-2&0&-1&0&0&0&-3&-3\\
&&-&+&+&+&0&0&0&-1&-1&0&0&0&-1&-1&0&0&-2&-3&-5&0&0&0&-3&-3\\
&&&&+&-&0&0&0&-1&-1&0&0&0&-1&-1&0&0&-2&-3&-5&0&0&0&-3&-3\\
&&-&-&+&-&-3&0&0&-1&-4&0&0&0&-1&-1&-1&0&0&-3&-4&0&0&0&-3&-3\\
&&&&-&-&-3&0&0&-1&-4&0&0&0&-1&-1&-1&0&0&-3&-4&0&0&0&-3&-3\\
&&+&-&-&-&-2&+2&0&0&0&-2&+2&0&-1&-1&-2&+2&0&0&0&-2&+2&0&-3&-3\\
&&&&-&+&-1&+2&0&0&+1&-1&+2&0&-1&0&-1&+2&0&0&+1&-1&+2&0&-3&-2\\[4pt]
-&-&+&+&-&-&0&0&-1&0&-1&0&0&0&-1&-1&+2&0&-3&0&-1&0&0&0&-3&-3\\
&&&&-&+&+3&0&-1&0&+2&0&0&0&-1&-1&+1&0&-3&0&-2&0&0&0&-3&-3\\
&&-&+&-&+&0&0&-1&-1&-2&0&0&0&-1&-1&0&0&-3&-3&-6&0&0&0&-3&-3\\
&&&&+&+&0&0&-1&-1&-2&0&0&0&-1&-1&0&0&-3&-3&-6&0&0&0&-3&-3\\
&&-&-&+&+&0&0&0&-1&-1&0&0&0&-1&-1&-2&0&0&-3&-5&0&0&0&-3&-3\\
&&&&+&-&-3&0&0&-1&-4&0&0&0&-1&-1&-1&0&0&-3&-4&0&0&0&-3&-3\\
&&+&-&+&-&-3&+3&0&0&0&-3&+3&0&-1&-1&-3&+3&0&0&0&-3&+3&0&-3&-3\\
&&&&-&-&-2&+3&0&0&+1&-2&+3&0&-1&0&-2&+3&0&0&+1&-2&+3&0&-3&-2\\[4pt]
+&-&+&+&+&-&0&0&-1&0&-1&0&0&0&0&0&+2&0&-3&0&-1&0&0&0&-2&-2\\
&&&&-&-&0&0&-1&0&-1&0&0&0&0&0&+2&0&-3&0&-1&0&0&0&-2&-2\\
&&-&+&-&-&0&0&-1&0&-1&0&0&0&0&0&0&0&-3&-2&-5&0&0&0&-2&-2\\
&&&&-&+&0&0&-1&0&-1&0&0&0&0&0&0&0&-3&-2&-5&0&0&0&-2&-2\\
&&-&-&-&+&0&0&0&0&0&0&0&0&0&0&-2&0&0&-2&-4&0&0&0&-2&-2\\
&&&&+&+&0&0&0&0&0&0&0&0&0&0&-2&0&0&-2&-4&0&0&0&-2&-2\\
&&+&-&+&+&0&0&0&0&0&0&0&0&0&0&0&0&0&0&0&0&0&0&-2&-2\\
&&&&+&-&-3&0&0&0&-3&-3&0&0&0&-3&-3&0&0&0&-3&-3&0&0&-2&-5\\
\end{array}
\]
\endgroup

\SourceLeaf{376}
\clearpage
\Article{16}
Es gilt folglich
\[
\text{Dez. }\frac mM-\text{Dez. }\frac Mm=
\]
\[
\begin{aligned}
\mathrm{I.}\;&-4\Sigma\varepsilon,\ \text{für die }y,Y\text{ ganz, }[x],[X]\text{ gerade}\\
\mathrm{II.}\;&+4\Sigma\varepsilon,\ Y\text{ ganz, }[X]\text{ gerade, }[x]\text{ gerade, }[y]\text{ ungerade}\\
\mathrm{III.}\;&-4\Sigma\varepsilon,\ x\text{ ganz, }[X]\text{ gerade, }[Y]\text{ ungerade,}\\
&\qquad [y]\text{ ungerade}\\
\mathrm{IV.}\;&+4\Sigma\varepsilon,\ Y\text{ ganz, }[X]\text{ gerade, und nicht zugleich }[x],[y]\text{ gerade}\\
\mathrm{V.}\;&-4\Sigma\varepsilon,\ x\text{ ganz, }[y]\text{ gerade und nicht zugleich }[X],[Y]\text{ gerade}\\
&+\psi
\end{aligned}
\]

Hier ist $\psi$ in folgender Tabelle dargestellt:
\begingroup\small\setlength{\arraycolsep}{1.8pt}
\[
\begin{array}{cccccc|rrrr||cccccc|rrrr}
a&b&A&B&\alpha&\beta&\multicolumn{4}{c||}{\psi}&a&b&A&B&\alpha&\beta&\multicolumn{4}{c}{\psi}\\
+&+&+&+&+&+&+4&0&0&-2&-&-&+&+&-&-&0&0&0&-2\\
&&+&+&+&-&0&0&0&-2&&&+&+&-&+&+4&0&0&-2\\
&&-&+&+&-&0&-4&0&-2&&&-&+&-&+&0&-4&0&-2\\
&&-&+&-&-&0&-4&0&-2&&&-&+&+&+&0&-4&0&-2\\
&&-&-&-&-&-4&-4&0&-2&&&-&-&+&+&0&-4&0&-2\\
&&-&-&-&+&0&-4&0&-2&&&-&-&+&-&-4&-4&0&-2\\
&&+&-&-&+&0&0&0&-2&&&+&-&+&-&0&0&0&-2\\
&&+&-&+&+&0&0&0&-2&&&+&-&-&-&0&0&0&-2\\[4pt]
-&+&+&+&-&+&+4&0&0&-2&+&-&+&+&+&-&0&0&0&-2\\
&&+&+&+&+&+4&0&0&-2&&&+&+&-&-&0&0&0&-2\\
&&-&+&+&+&0&-4&0&-2&&&-&+&-&-&0&-4&0&-2\\
&&-&+&+&-&0&-4&0&-2&&&-&+&-&+&0&-4&0&-2\\
&&-&-&+&-&-4&-4&0&-2&&&-&-&-&+&0&-4&0&-2\\
&&-&-&-&-&-4&-4&0&-2&&&-&-&+&+&0&-4&0&-2\\
&&+&-&-&-&0&0&0&-2&&&+&-&+&+&0&0&0&-2\\
&&+&-&-&+&0&0&0&-2&&&+&-&+&-&-4&-4&-4&-6\\
\end{array}
\]
\endgroup

\[
\begin{array}{lll}
\text{Hier gelten die ersten beiden Spalten}&\text{für }\frac12(M-1)\text{ gerade}\\
\text{die letzten beiden}&\text{für }\frac12(M-1)\text{ ungerade}\\
\text{die erste und dritte}&\text{für }\frac12(m-1)\text{ gerade}\\
\text{die zweite und vierte}&\text{für }\frac12(m-1)\text{ ungerade}
\end{array}
\]

\SourceLeaf{377}
\clearpage
\Article{17}
Die $128$ Fälle, die in der obigen Tafel bei der Bestimmung von $\psi$ unterschieden werden, lassen sich viel kürzer folgendermaßen zusammenfassen:
\[
\psi=k+l
\]
$k=-4$, wenn $a,A,\alpha,b,B,\beta$ gleichzeitig die Zeichen $+\ +\ +\ -\ -\ -$ haben, sonst stets
\[
k=0
\]

\begingroup\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{ll|ll}
\frac12(M-1)\text{ gerade}&\frac12(m-1)\text{ gerade}&l=+4,&\text{wenn }AB\beta\text{ positiv}\\
&&-4,&\text{wenn }AB\beta\text{ negativ}\\
&&0,&\text{in allen übrigen Fällen}\\[3pt]
\frac12(M-1)\text{ gerade}&\frac12(m-1)\text{ ungerade}&l=-4,&\text{wenn }A\text{ negativ}\\
&&0,&\text{wenn }A\text{ positiv}\\[3pt]
\frac12(M-1)\text{ ungerade}&\frac12(m-1)\text{ gerade}&l=0&\\[3pt]
\frac12(M-1)\text{ ungerade}&\frac12(m-1)\text{ ungerade}&l=-2&
\end{array}
\]
\endgroup

Es ist noch zu versuchen, ob es vorteilhafter ist, $A$ und $a$ positiv, dagegen aber $m\equiv1$, $M\equiv1$ nur modulo $2$ (nicht modulo $2+2i$) zu nehmen. Das Endresultat muss sein
\[
\text{Dez. }\frac mM-\text{Dez. }\frac Mm\equiv
\]
\[
\begin{array}{r|rrrr}
&\multicolumn{4}{c}{M\equiv}\\
m\equiv&1&1+2i&3&3+2i\\\hline
1&0&0&0&0\\
1+2i&0&2&2&0\\
3&0&2&0&2\\
3+2i&0&0&2&2
\end{array}
\]
Alles modulo $4$.
\BookRule{.3\textwidth}

\clearpage
\SourceLeaf{378}
\par\bigskip\Needspace{9\baselineskip}
\pdfbookmark[1]{Theorie der biquadratischen Reste. VI.}{de-nachlass-biquadratic-VI}
\centerline{[VI.]}\medskip
\begin{center}\large\scshape Theorie der biquadratischen Reste.\end{center}
\BookRule{.18\textwidth}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[2]{Art. #1}{de-nachlass-biquadratic-VI-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\Article{1}
Eine Folge komplexer ganzer Zahlen $\varphi,\varphi^{\prime},\varphi^{\prime\prime}$ usw. sei so beschaffen, dass sie erstens modulo $\mu=\alpha+\beta i$ alle paarweise inkongruent sind, wobei $\alpha$ und $\beta$ ganze reelle Zahlen bezeichnen, und dass zweitens jede komplexe ganze Zahl modulo $\mu$ einer von ihnen kongruent ist. Unter dieser Voraussetzung heißt die Gesamtheit der Zahlen $\varphi,\varphi^{\prime},\varphi^{\prime\prime}$ usw. ein vollständiges Restsystem für den Modul $\mu$. Es ist bewiesen, dass die Anzahl seiner Zahlen gleich der Norm von $\mu$ ist, also der Zahl $\alpha\alpha+\beta\beta$, die mit $\nu$ bezeichnet werden soll.

\Article{2}
Unter den Zahlen $\varphi,\varphi^{\prime},\varphi^{\prime\prime}$ usw. ist eine durch $\mu$ teilbar. Wird sie ausgeschlossen und die Gesamtheit der übrigen mit $\chi$ bezeichnet, so bildet $\chi$ ein vollständiges System der durch den Modul nicht teilbaren Reste, deren Anzahl $=\nu-1$ ist. Beschränken wir die Untersuchung auf ungerade Moduln, so ist $\nu-1$ durch $4$ teilbar. Dann sind ferner $f,if,-f,-if$ untereinander inkongruent; folglich sind diejenigen Zahlen in $\chi$, die jeweils $if,-f,-if$ kongruent sind, voneinander und von $f$ verschieden. (Assoziierte und zusammengesetzte Zahlen.)

Daraus ergibt sich eine Zerlegung von $\chi$ in vier Gruppen oder Teilsysteme $\kappa,\kappa^{\prime},\kappa^{\prime\prime},\kappa^{\prime\prime\prime}$. Man setzt eine beliebige Zahl aus $\chi$, zum Beispiel $\varphi$, in die Gruppe $\kappa$ und die drei den Zahlen $i\varphi,-\varphi,-i\varphi$ kongruenten Glieder von $\chi$ der Reihe nach in die Gruppen $\kappa^{\prime},\kappa^{\prime\prime},\kappa^{\prime\prime\prime}$. Nachdem diese vier Zahlen aus $\chi$ gestrichen sind, setzt man wieder eine beliebige der übrigen in $\kappa$ und die drei auf dieselbe Weise von ihr abhängigen in $\kappa^{\prime},\kappa^{\prime\prime},\kappa^{\prime\prime\prime}$. So fährt man fort, bis das ganze System $\chi$ verteilt ist. Die Gruppen $\kappa,\kappa^{\prime},\kappa^{\prime\prime},\kappa^{\prime\prime\prime}$ sollen zusammengehörige Viertelsysteme heißen. Offenbar haben sie folgende Eigenschaften:

\SourceLeaf{379}
\begin{enumerate}
\GaussNewcommand{\labelenumi}{\arabic{enumi})}
\item Jedes Viertelsystem besteht aus $\frac14(\nu-1)=\frac14(\alpha\alpha+\beta\beta-1)$ Zahlen.
\item Kennzeichnend für ein Viertelsystem ist, dass keine seiner Zahlen, weder selbst noch mit $i,-1$ oder $-i$ multipliziert, einer anderen Zahl aus demselben Viertelsystem kongruent ist, dass aber jede durch $\mu$ nicht teilbare Zahl, entweder selbst oder mit $i,-1$ oder $-i$ multipliziert, darin vorkommt oder einer seiner Zahlen kongruent ist.
\item So wie die Multiplikation der Zahlen in $\kappa$ mit $i,-1$ und $-i$ jeweils die Zahlen in $\kappa^{\prime},\kappa^{\prime\prime},\kappa^{\prime\prime\prime}$ oder ihnen kongruente Zahlen ergibt, erzeugt die Multiplikation der Zahlen in $\kappa^{\prime}$ mit jenen Faktoren jeweils wieder die Zahlen in $\kappa^{\prime\prime},\kappa^{\prime\prime\prime},\kappa$; die Multiplikation der Zahlen in $\kappa^{\prime\prime}$ erzeugt auf ähnliche Weise die Zahlen in $\kappa^{\prime\prime\prime},\kappa,\kappa^{\prime}$; schließlich erzeugt die Multiplikation der Zahlen in $\kappa^{\prime\prime\prime}$ wieder $\kappa,\kappa^{\prime},\kappa^{\prime\prime}$.
\end{enumerate}

Der Kürze halber lässt sich diese wechselseitige Abhängigkeit der vier Viertelsysteme so ausdrücken:
\[
\begin{aligned}
\kappa^{\prime}&\equiv i\kappa,\\
\kappa^{\prime\prime}&\equiv-\kappa\equiv i\kappa^{\prime},\\
\kappa^{\prime\prime\prime}&\equiv i\kappa^{\prime\prime}\equiv-\kappa^{\prime}\equiv-i\kappa.
\end{aligned}
\]

\Article{3}
Wenn $m$ eine komplexe ganze Zahl bezeichnet, die mit $\mu$ keinen gemeinsamen Teiler hat, und sämtliche Zahlen eines Viertelsystems $\kappa$ mit $m$ multipliziert werden, so bilden die Produkte oder beliebige ihnen kongruente Zahlen ihrerseits ein Viertelsystem. Ebenso entstehen durch Multiplikation der Zahlen der Systeme $\kappa^{\prime},\kappa^{\prime\prime},\kappa^{\prime\prime\prime}$ drei weitere Viertelsysteme, die mit dem ersten zusammengehören. Der Beweis lässt sich leicht führen. Diese vier neuen Systeme mögen mit $m\kappa,m\kappa^{\prime},m\kappa^{\prime\prime},m\kappa^{\prime\prime\prime}$ bezeichnet werden, unabhängig davon, ob die Produkte selbst oder ihnen kongruente Zahlen gewählt werden. Im letzteren Fall kann man stets Zahlen wählen, die in einem der Systeme $\kappa,\kappa^{\prime},\kappa^{\prime\prime},\kappa^{\prime\prime\prime}$ liegen. So ist das System $\chi$, wenigstens im Allgemeinen gesprochen, auf zwei verschiedene Arten in Viertelsysteme zerlegt. Nehmen wir an, dass $m\kappa$ gemeinsam hat

\[
\begin{array}{rl}
\text{mit }\kappa\dotsfive&\lambda\text{ Zahlen}\\
\kappa^{\prime}\dotsfive&\lambda^{\prime}\text{ Zahlen}\\
\kappa^{\prime\prime}\dotsfive&\lambda^{\prime\prime}\text{ Zahlen}\\
\kappa^{\prime\prime\prime}\dotsfive&\lambda^{\prime\prime\prime}\text{ Zahlen}
\end{array}
\]
Dann haben auch $\kappa^{\prime}$ mit $m\kappa^{\prime}$, $\kappa^{\prime\prime}$ mit $m\kappa^{\prime\prime}$ und $\kappa^{\prime\prime\prime}$ mit $m\kappa^{\prime\prime\prime}$ jeweils $\lambda$ Glieder gemeinsam;
\SourceLeaf{380}
$\kappa^{\prime\prime}$ mit $m\kappa^{\prime}$, $\kappa^{\prime\prime\prime}$ mit $m\kappa^{\prime\prime}$, $\kappa$ mit $m\kappa^{\prime\prime\prime}$ jeweils $\lambda^{\prime}$ Glieder usw. Es sei $\varepsilon$ der kleinste Rest von $\lambda^{\prime}+2\lambda^{\prime\prime}+3\lambda^{\prime\prime\prime}$ modulo $4$, oder $\varepsilon$ eine der vier Zahlen $0,1,2,3$, je nachdem $\lambda^{\prime}+2\lambda^{\prime\prime}+3\lambda^{\prime\prime\prime}$ die Form $4n,4n+1,4n+2,4n+3$ hat. Ich behaupte nun, dass $\varepsilon$ von der Anordnung des Viertelsystems $\kappa$ unabhängig ist.

Um die Beweisführung zu erleichtern, verwende ich folgende Bezeichnung. $\Pi\psi$ soll die Zahl $0,1,2,3$ bezeichnen, je nachdem die durch $\mu$ nicht teilbare Zahl $\psi$ (selbst oder durch Kongruenzrepräsentation) in der Gruppe $\kappa,\kappa^{\prime},\kappa^{\prime\prime},\kappa^{\prime\prime\prime}$ liegt. Daraus ergeben sich unmittelbar folgende Aussagen:

I.\quad $\Pi(i\psi)\equiv1+\Pi\psi\ (\text{mod. }4)$.

II.\quad Die Zahl $i^{-\Pi\psi}\pdot\psi$ liegt selbst oder durch Kongruenzrepräsentation in der Gruppe $\kappa$.

III.\quad $\Sigma\Pi m\varphi\equiv\varepsilon,\ (\text{mod. }4)$, wenn die Summation über alle in $\kappa$ liegenden Glieder $\varphi$ erstreckt wird.

Es sei nun $k$ ein anderes Viertelsystem aus $f,f^{\prime},f^{\prime\prime}$ usw., während $\kappa$ aus $\varphi,\varphi^{\prime},\varphi^{\prime\prime}$ usw. besteht. Ich setze voraus, was erlaubt ist, da die \emph{Reihenfolge} der Glieder in $\kappa$ beliebig ist, dass $f$ mit $\varphi$ identisch ist oder zusammengehört, $f^{\prime}$ mit $\varphi^{\prime}$, $f^{\prime\prime}$ mit $\varphi^{\prime\prime}$ usw. Die mit $k$ zusammengehörigen Viertelsgruppen seien $k^{\prime}(\equiv ik)$, $k^{\prime\prime}(\equiv-k)$, $k^{\prime\prime\prime}(\equiv-ik)$. Ferner habe die Charakteristik $\mathrm{P}$ für die Gruppen $k,k^{\prime},k^{\prime\prime},k^{\prime\prime\prime}$ dieselbe Bedeutung wie $\Pi$ für $\kappa,\kappa^{\prime},\kappa^{\prime\prime},\kappa^{\prime\prime\prime}$, sodass $\mathrm{P}\psi=0,1,2,3$, je nachdem $\psi$ zu $k,k^{\prime},k^{\prime\prime},k^{\prime\prime\prime}$ gehört.

Geht man also von der Zerlegung von $\chi$ in die Viertelsysteme $k,k^{\prime},k^{\prime\prime},k^{\prime\prime\prime}$ anstelle von $\kappa,\kappa^{\prime},\kappa^{\prime\prime},\kappa^{\prime\prime\prime}$ aus, so tritt an die Stelle von $\varepsilon$ der kleinste Rest von $\mathrm{P}mf+\mathrm{P}mf^{\prime}+\mathrm{P}mf^{\prime\prime}+\mathrm{P}mf^{\prime\prime\prime}$ usw. usw. oder von $\Sigma\mathrm{P}mf$ modulo $4$, und es ist zu beweisen, dass $\Sigma\mathrm{P}mf-\Sigma\Pi m\varphi$ durch $4$ teilbar ist.

Wir schreiben diese Größe so:
\[
\begin{array}{l}
\phantom{+}\mathrm{P}mf+\mathrm{P}mf^{\prime}+\mathrm{P}mf^{\prime\prime}+\mathrm{P}mf^{\prime\prime\prime}+\text{usw.}\\
-\mathrm{P}m\varphi-\mathrm{P}m\varphi^{\prime}-\mathrm{P}m\varphi^{\prime\prime}-\mathrm{P}m\varphi^{\prime\prime\prime}-\\
+\mathrm{P}m\varphi+\mathrm{P}m\varphi^{\prime}+\mathrm{P}m\varphi^{\prime\prime}+\mathrm{P}m\varphi^{\prime\prime\prime}+\\
-\Pi m\varphi-\Pi m\varphi^{\prime}-\Pi m\varphi^{\prime\prime}-\Pi m\varphi^{\prime\prime\prime}-
\end{array}
\]

Da nach Voraussetzung $f$ und $\varphi$ kongruent sind oder zusammengehören, gilt dasselbe für $mf$ und $m\psi$, und es ist

\SourceLeaf{381}
\[
\left.\begin{aligned}
f&\equiv i^{-\mathrm{P}\varphi}\varphi\\
i^{-\mathrm{P}mf}mf&\equiv i^{-\mathrm{P}m\varphi}m\varphi
\end{aligned}\right\}\ \text{mod. }\mu
\]
Daraus folgt leicht $\mathrm{P}mf-\mathrm{P}m\varphi\equiv-\mathrm{P}\varphi\ (\text{mod. }4)$, und die Summe der beiden obersten Reihen $\equiv-\Sigma\mathrm{P}\varphi$. Da ferner $\mathrm{P}m\varphi-\Pi m\varphi\equiv\mathrm{P}(i^{-\Pi m\varphi}m\varphi)$, $m\varphi\pdot i^{-\Pi m\varphi}$ zu $\kappa$ gehört und die Gesamtheit \emph{aller} $m\varphi\pdot i^{-\Pi m\varphi}$ ohne Rücksicht auf die Reihenfolge mit allen $\varphi$ übereinstimmt, ist die Summe \emph{aller} $\mathrm{P}(m\varphi\pdot i^{-\Pi m\varphi})$ gleich der Summe aller $\mathrm{P}\varphi$. Folglich ist die Summe der dritten und vierten Reihe $\equiv\Sigma\mathrm{P}\varphi\ (\text{mod. }4)$, also die Summe aller vier Reihen $\equiv0\ (\text{mod. }4)$. Was zu beweisen war.

Da $\varepsilon$ also unabhängig von der Wahl der Viertelsysteme nur von $m$ und $\mu$ abhängt, nennen wir $\varepsilon$ den Charakter der Zahl $m$ in Bezug auf den Modul $\mu$ und bezeichnen ihn mit $\text{Ch. }m\ (\text{mod. }\mu)$. Offenbar ist dies nur eine Verallgemeinerung der Definition, die (Art. $\ldots$) für den Fall gegeben wurde, dass $\mu$ eine Primzahl ist, oder schließt sie ein.

\Article{4}
Ich gehe jetzt zu \emph{bestimmten} Anordnungen der Viertelsysteme über und setze den mit $m$ bezeichneten Modul $=ea+ebi$. Dabei bezeichnet die positive ganze Zahl $e$ den größten reellen Divisor, also den größten gemeinsamen Divisor der beiden Bestandteile von $m$; somit sind $a,b$ teilerfremd. Das am einfachsten angeordnete Viertelsystem ist dasjenige, dessen Glieder $x+iy$ so beschaffen sind, dass $ax+by$ positiv und kleiner als $\frac12e(aa+bb)$ ist, während $ay-bx$ nichtnegativ und ebenfalls kleiner als $\frac12e(aa+bb)$ ist. Die letzte Bedingung ist absichtlich so ausgedrückt, dass auch die Fälle $ay-bx=0$ eingeschlossen sind. Man sieht leicht, dass es insgesamt $\frac12(e-1)$ solche Fälle gibt, nämlich

\[
\begin{array}{rlrl}
x&=a,&y&=b\\
x&=2a,&y&=2b\\
x&=3a,&y&=3b\\
\multicolumn{4}{c}{\text{usw. bis}}\\
x&=\frac12(e-1)a,&y&=\frac12(e-1)b
\end{array}
\]
also gar keine, wenn die Bestandteile von $m$ keinen gemeinsamen Divisor
\SourceLeaf{382}
haben. Nennen wir dieses Viertelsystem $k$ und diejenigen Systeme, die durch Multiplikation der zu $k$ gehörenden Zahlen mit $i,-1,-i$ entstehen, $k^{\prime},k^{\prime\prime},k^{\prime\prime\prime}$; oder man kann auch setzen
\[
k^{\prime}=m+ik,\quad k^{\prime\prime}=(1+i)m-k,\quad k^{\prime\prime\prime}=im-ik
\]

So erhält man die folgende Regel, um zu entscheiden, ob eine beliebige vorgegebene, durch $m$ nicht teilbare ganze Zahl $x+iy$ einem Glied von $k,k^{\prime},k^{\prime\prime}$ oder $k^{\prime\prime\prime}$ kongruent ist. Man kann nämlich $2(ax+by)$ in die Form $Pe(aa+bb)+Q$ und $2(ay-bx)$ in die Form $Re(aa+bb)+S$ bringen, wobei $P,Q,R,S$ ganze reelle Zahlen sind und folgende Bedingungen erfüllen:

\begin{center}wenn $x+iy$ einer Zahl aus folgendem System kongruent ist\end{center}
\begingroup\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{l||l|l|l|l}
\text{so dass}&k&k^{\prime}&k^{\prime\prime}&k^{\prime\prime\prime}\\
P&\text{gerade}&\text{ungerade}&\text{ungerade}&\text{gerade}\\
R&\text{gerade}&\text{gerade}&\text{ungerade}&\text{ungerade}\\
Q&\text{positiv}&\text{positiv}&\text{positiv}&\text{nichtnegativ}\\
e(aa+bb)-Q&\text{positiv}&\text{nichtnegativ}&\text{positiv}&\text{positiv}\\
S&\text{nichtnegativ}&\text{positiv}&\text{positiv}&\text{positiv}\\
e(aa+bb)-S&\text{positiv}&\text{positiv}&\text{nichtnegativ}&\text{positiv}
\end{array}
\]
\endgroup

Die Übersicht wird leichter, wenn man die Fälle, in denen keine der Zahlen $ax+by$, $ay-bx$ durch $e(aa+bb)$ teilbar ist, von den übrigen unterscheidet.

I. Im ersten Fall nimmt man für $P$ einfach die (algebraisch) kleinere der beiden ganzen Zahlen, zwischen denen $\frac{2(ax+by)}{e(aa+bb)}$ ausschließlich liegt, und ebenso für $R$ die kleinere der beiden, zwischen denen $\frac{2(ay-bx)}{e(aa+bb)}$ liegt.

II. Ist $ax+by$ durch $e(aa+bb)$ teilbar, so ist $ay-bx$ zwar durch $aa+bb$, aber nicht durch $e(aa+bb)$ teilbar (weil sonst $x+iy$ durch $ea+ebi$ teilbar wäre). Ist nun $R$, also die unmittelbar unter $\frac{2(ay-bx)}{e(aa+bb)}$ liegende ganze Zahl, gerade, so ist $x+iy$ modulo $ea+ebi$ einer Zahl aus $k^{\prime}$ kongruent, dagegen einer aus $k^{\prime\prime\prime}$, wenn $R$ ungerade ist.

III. Ist $ay+bx$ durch $e(aa+bb)$ teilbar, nicht aber $ax+by$, so ist $x+iy$ einer Zahl aus $k$ oder aus $k^{\prime\prime}$ kongruent, je nachdem die algebraisch unmittelbar unter $\frac{2(ax+by)}{e(aa+bb)}$ liegende ganze Zahl gerade oder ungerade ist.

\SourceLeaf{383}

\Article{5}
Aus dem Vorstehenden ergibt sich ohne Mühe die folgende Methode, um den Charakter einer gegebenen ganzen Zahl $M=A+Bi$ bezüglich des ungeraden Moduls $m=ea+ebi$, der sie nicht teilt, zu bestimmen.

Zur Abkürzung verwenden wir folgende Bezeichnung. Ist $p$ eine beliebige nichtganze reelle Zahl, so bezeichnet $[p]$ diejenige ganze Zahl, die sowohl $p-[p]$ als auch $1+[p]-p$ positiv macht. Diese Definition schließt also die Anwendung der Bezeichnung auf ganze Zahlen aus. Würde man verlangen, dass weder $p-[p]$ noch $1+[p]-p$ negativ ist, so wäre das Zeichen $[p]$ für ganzzahliges $p$ zweideutig. Man könnte auch, wie in einer früheren Abhandlung geschehen, verlangen, dass $1+[p]-p$ positiv und $p-[p]$ lediglich nichtnegativ ist. Für unseren Zweck ist es etwas bequemer, bei der ersten Definition zu bleiben.

Das Viertelsystem $k$ besteht demnach aus allen ganzen Zahlen $f$, für die, wenn man $\frac{2f}{m}=\xi+\eta i$ setzt, $\xi$ ausschließlich zwischen $0$ und $1$ liegt und $\eta$ zwischen $0$ und $1$, mit eingeschlossener $0$; oder
\[
\begin{array}{lll}
&[\xi]=0,&[\eta]=0\\
\text{oder}&[\xi]=0,&\eta=0
\end{array}
\]

Setzt man nun für jedes $f$ $\frac{2fM}{m}=\xi+i\eta$ und nimmt
\begingroup\small\setlength{\arraycolsep}{2pt}
\[
\begin{array}{rl}
\Psi f=0&\text{wenn zugleich }[\xi]\text{ gerade und entweder }[\eta]\text{ gerade oder }\eta\text{ ganz}\\
1&[\eta]\text{ gerade und entweder }[\xi]\text{ ungerade oder }\xi\text{ ganz}\\
2&[\xi]\text{ ungerade und entweder }[\eta]\text{ ungerade oder }\eta\text{ ganz}\\
3&[\eta]\text{ ungerade und entweder }[\xi]\text{ gerade oder }\xi\text{ ganz}
\end{array}
\]
\endgroup

oder in Tabellenform
\[
\begin{array}{l|c|c|c}
&[\eta]\text{ gerade}&[\eta]\text{ ungerade}&\eta\text{ ganz}\\\hline
[\xi]\text{ gerade}&0&3&0\\
\relax[\xi]\text{ ungerade}&1&2&2\\
\xi\text{ ganz}&1&3&-\ \pdot
\end{array}
\]
was man mit $\nabla(\xi+i\eta)$ bezeichnen kann, so ist der gesuchte Charakter der Zahl $M$ bezüglich des Moduls $m$ gleich dem kleinsten Rest von $\Sigma\Psi f$ modulo $4$.

\SourceLeaf{384}

\Article{6}
Die im vorhergehenden Artikel gegebene Vorschrift ist allgemein; für den Fall, dass $M$ ungerade ist, werden wir ihr jedoch eine andere Gestalt geben. Zugleich nehmen wir an, dass die reellen Teile von $m$ und $M$ ungerade und daher die imaginären Teile gerade sind.

Wir ordnen jeder zum Viertelsystem $k$ gehörenden Zahl $f$ eine andere Zahl $g$ zu, die aus $f$ folgendermaßen abgeleitet wird. Setzt man $\frac{2f}{m}=\xi+i\eta$, so unterscheidet man vier Fälle:
\[
\begin{array}{ll}
\mathrm{I.}&\text{Wenn }[2\xi]=0\text{ und entweder }[2\eta]=0\text{ oder }\eta=0\\
\mathrm{II.}&\text{Wenn }[2\xi]=1\text{ und entweder }[2\eta]=0\text{ oder }\eta=0\\
\mathrm{III.}&\text{Wenn }[2\xi]=0\text{ und }[2\eta]=1\\
\mathrm{IV.}&\text{Wenn }[2\xi]=1\text{ und }[2\eta]=1
\end{array}
\]
Im ersten Fall setzt man $g=2f$, im zweiten $g=im-2if$, im dritten $g=m+2if$, im vierten $g=(1+i)m-2f$. Man sieht leicht, dass die Gesamtheit aller $g$ ein vollständiges Viertelsystem $l$ bildet. Seine kennzeichnende Eigenschaft ist, dass, wenn man $\frac gm=\xi+i\eta$ setzt, zugleich folgende Bedingungen gelten:

\[
\begin{array}{llll}
\text{entweder}&[\xi]=0,&[\eta]=0&\\
\text{oder}&\eta=0,&[\xi]=0&\text{und }g\text{ durch }1+i\text{ teilbar}\\
\text{oder}&\xi=0,&[\eta]=0&\text{und }g\text{ durch }1+i\text{ nicht teilbar}
\end{array}
\]
Daraus folgt, dass $l$ sich von $k$ nur dadurch unterscheidet, dass diejenigen Zahlen in $k$, für die $\eta=0$ und die durch $1+i$ nicht teilbar sind, nämlich
\[
\begin{aligned}
&a+bi,\quad3(a+bi),\quad5(a+bi)\ldots\frac{e-3}{2}(a+bi)\\
&\text{oder bis }\frac{e-1}{2}(a+bi)
\end{aligned}
\]
je nachdem $e$ die Form $4n+1$ oder $4n+3$ hat, in $l$ fehlen und stattdessen in der letzteren Gesamtheit die Produkte dieser Zahlen mit $i$ auftreten. Zugleich sieht man, dass für $e=1$, also wenn $m$ durch keine reelle ganze Zahl teilbar ist, $k$ und $l$ völlig gleich sind.

Nun ist $\Psi f$ unmittelbar aus dem zu $f$ gehörenden $g$ abzuleiten. Das Ergebnis ist, dass für die obigen $4$ Fälle gilt:
\[
\begin{aligned}
\mathrm{I.}\quad&\Psi f=\nabla\frac{gM}{m}\\
\mathrm{II.}\quad&\Psi f=\left\{\begin{array}{ll}
-\nabla\frac{gM}{m}&\begin{gathered}\text{wenn weder reeller noch imaginärer Teil}\\\text{ von }\frac{gM}{m}\text{ ganz}\end{gathered}\\
1-\nabla\frac{gM}{m}&\text{wenn einer von beiden ganz ist}
\end{array}\right.
\end{aligned}
\]
III. wie II.\quad IV. wie I.
\BookRule{.3\textwidth}

\clearpage
\SourceLeaf{385}

\par\bigskip\Needspace{8\baselineskip}
\pdfbookmark[1]{Bemerkungen zur Theorie der biquadratischen Reste}{de-nachlass-biquadratic-bemerkungen}
\begin{center}\large\scshape Bemerkungen.\end{center}
\BookRule{.2\textwidth}
Nach der Stelle zu urteilen, die die betreffenden Handschriften in einem Notizbuch einnehmen, stammen die hier im Druck mit I und II bezeichneten Bruchstücke aus dem Jahr $1811$ oder der unmittelbar folgenden Zeit. Von den vorangegangenen Versuchen, das Fundamentaltheorem für biquadratische Reste mit den hier für den Rest $1+i$ angewandten Methoden zu beweisen, ist eine Aufzeichnung erhalten, die den besonderen Fall des Restes $1+2i$ erledigt und von jener Bestimmung des biquadratischen Charakters ausgeht, die Artikel $6$ des Bruchstücks III als Anmerkung beigefügt wurde. Im Übrigen lassen sich die historischen Angaben, die \textsc{Gauss} in den Anzeigen seiner arithmetischen Abhandlungen veröffentlicht hat, mithilfe des Nachlasses dahin ergänzen, dass die in den Artikeln $15$ bis $20$ der \emph{Theoria residuorum biquadrat.} enthaltenen Lehrsätze schon vor der Ausarbeitung der \emph{Theoria motus corporum coel.} niedergeschrieben wurden. Die in den Anzeigen erwähnten Untersuchungen über kubische Reste sind wohl nicht zur Ausarbeitung gelangt; aufgezeichnet sind davon die mit den Hilfsmitteln der Abhandlung \emph{Disquisitionum circa aequationes puras ulterior evolutio} geführten Beweise der Reziprozitätssätze für zwei Primzahlen, von denen eine reell ist.

Die Bruchstücke III bis VI bilden in der Handschrift besondere Hefte. Bei den ersten drei weist die Form der Schriftzüge auf eine Zeit hin, die nicht weit von derjenigen der Bruchstücke I und II entfernt liegt, während für das letzte, Nr. VI, ein erheblich späterer Zeitpunkt anzunehmen ist.

\par\medskip
[I.] Art. $10$. Die Anzahl der Gitterpunkte in $(z,z^{\prime},z^{\prime}+\zeta,z+\zeta)$ ergibt sich aus dem Satz: Sind $a$ und $b$ teilerfremd, so geht die von $\xi+\eta i$ nach $\xi+\eta i+a+bi$ gezogene Gerade durch einen Gitterpunkt, wenn der imaginäre Teil von $(\xi+\eta i)\pdot(-a+bi)$ eine ganze Zahl ist.

\SourceLeaf{386}

[I.] Art. $17$. Die erste Umformung des letzten $S$ im Ausdruck für $\Delta S$ erhält man, indem man das betreffende Flächenstück in drei Teile zerlegt, sodass jenes $S$ in
\[
\begin{aligned}
&S\bigl(\tfrac12m+\tfrac12-\tfrac12i,\ (\tfrac12+\tfrac12i)m,\\
&\qquad(\tfrac12+\tfrac12i)m+i,\ \tfrac12m+\tfrac12+\tfrac12i_{(+)}\bigr)\\
&-S\bigl(\tfrac12m,\ \tfrac12m+\tfrac12+\tfrac12i_{(+)},\ \tfrac12m+\tfrac12-\tfrac12i\bigr)\\
&-S\bigl((\tfrac12+\tfrac12i)m,\ \tfrac12m,\ \tfrac12m+\tfrac12-\tfrac12i\bigr)
\end{aligned}
\]
übergeht, dann die Gitterpunkte im ersten Flächenteil mithilfe des Satzes in Artikel $10$ auszählt und außerdem berücksichtigt, dass im zweiten Flächenteil kein Gitterpunkt liegt.

Die zweite Umformung erhält man, indem man die den Eckpunkten des dritten Flächenteils entsprechenden Größen mit $i$ multipliziert und um die ganze Zahl $(1-i)\frac{m-1}{2}$ vermehrt; schließlich erhält man die dritte, indem man die zuletzt entstandene Figur nach der Vorschrift von Artikel $16$ mit derjenigen vergleicht, die gegenüber ihr die Ortsverschiebung $\frac{-1}{1+i}$ hat.

[I.] Art. $[18.]$ Eine Erläuterung zum ersten Schema findet sich in den Artikeln $1$ bis $6$ des später niedergeschriebenen, hier mit [II.] bezeichneten Bruchstücks.

[I.] Art. $[18.]\ (2.)$ Die geometrische Deutung ergibt mithilfe der beiden Systeme von Gitterpunkten
\[
[-2iQ-\tfrac12,\tfrac12,iQ]=[-2iQ+\tfrac12,\tfrac12,iQ]=\mathrm{IV}^{*}
\]
und
\[
-[-2iQ+\tfrac12i,-\tfrac12i,iQ]=-[-2iQ-\tfrac12i,-\tfrac12i,iQ]=\mathrm{X}^{*}
\]
die Gleichungen
\[
\begin{aligned}
\mathrm{IV}-\mathrm{IV}^{*}+[-2iQ,\tfrac12i,-\tfrac12]
&=-\mathrm{X}+\mathrm{X}^{*}+[-iQ,\tfrac12i,-\tfrac12]\\
\mathrm{XIII}+\mathrm{IV}^{*}&=[-2iQ,1,iQ]=-I(-2iQ)+I(-iQ)\\
\mathrm{V}+\mathrm{X}^{*}&=-[-2iQ,-i,iQ]=R(-2iQ)-R(-iQ)
\end{aligned}
\]
wobei allgemein $Rx$ und $Ix$ die größten im reellen Teil und im Koeffizienten des imaginären Teils von $x$ enthaltenen ganzen Zahlen bezeichnen.

$[-2iQ,\tfrac12i,-\tfrac12]$ ist aber die Anzahl der Gitterpunkte in dem Quadrat, dessen Mittelpunkt bei $-2iQ-\tfrac14+\tfrac14i$ liegt und zwischen dessen Endpunkten die Ortsverschiebungen $\tfrac12$ und $\tfrac12i$ bestehen.

$[-iQ,\tfrac12i,-\tfrac12]$ oder $[-2iQ,-\tfrac12i,\tfrac12]$ ist die Anzahl der Gitterpunkte in einem gleichen Quadrat mit Mittelpunkt $-2iQ+\tfrac14-\tfrac14i$.

[I.] Art. $[18.]\ (3.)$ Mithilfe der Gitterpunkte
\[
[0,\tfrac12i,-iQ]=-[-\tfrac12i,-\tfrac12i,-iQ]=\mathrm{I}^{*}
\]
erhält man

\SourceLeaf{387}

\[
\begin{aligned}
\mathrm{VII}-\mathrm{XII}&=\mathrm{I}-\mathrm{I}^{*}+[-iQ,\tfrac12,\tfrac12i]-[0,\tfrac12,\tfrac12i]\\
&=\mathrm{I}-\mathrm{I}^{*}+[-2iQ,\tfrac12,\tfrac12i]\\
\mathrm{II}-\mathrm{I}^{*}&=[0,-i,-iQ]=-R0+R(-iQ)\\
\mathrm{IX}-\mathrm{I}&=[0,-1,-iQ]=I0-I(-iQ)\\
\mathrm{VI}-\mathrm{XII}&=-[\tfrac12i,-1,-iQ]=-I(\tfrac12i)+I(-iQ+\tfrac12i)\\
\mathrm{VIII}-\mathrm{XIV}&=-[\tfrac12,-1-i,\tfrac12im_{(-)}]=\frac{a-1}{2}+\frac b2
\end{aligned}
\]

[II.] Art. $10$. Es gilt
\[
\begin{aligned}
\Upsilon P^{\prime}&\equiv-\Upsilon(-iP^{\prime}+\tfrac12im),\\
\Upsilon P^{\prime\prime}&\equiv-1-\Upsilon(P^{\prime\prime}-\tfrac12im),\\
\Upsilon P^{\prime\prime\prime}&\equiv1+\Upsilon(-iP^{\prime\prime\prime})\ (\text{mod. }4)
\end{aligned}
\]
und $-iP^{\prime}+\tfrac12im$, $P^{\prime\prime}-\tfrac12im$ sind die jeweils um $\tfrac12i$ vermehrten Gitterpunkte in I und VI.

[III.] Art. $6$. Die in der Anmerkung angegebenen Regeln zur Bestimmung von $\mathrm{Dec.}\frac Mm$ habe ich der vorliegenden Abhandlung aus einer anderen Stelle der Handschriften beigefügt. Die erste dieser beiden Regeln, die, wie leicht zu sehen ist, mit der zweiten übereinstimmt, folgt aus derjenigen von Artikel $6$, weil
\[
\begin{gathered}
k\equiv f\pdot i^{-n}\ (\text{mod. }m),\quad n=\Theta\frac{2fM}{m},\quad p=mm^{\prime},\\
\left[\frac{2km^{\prime}}p\right]^2\equiv\Theta\frac{2km^{\prime}}p\ (\text{mod. }2+2i)
\end{gathered}
\]
gilt.

[III.] Art. $8$ enthält in der Handschrift ein Beispiel zu Artikel $7$, nämlich die Bestimmung des Dezidenten von $-1+2i$ für den Modul $-11+4i$.

[III.] Art. $10$. Zur Bemerkung ‘anders auszudrücken’ kann man Artikel $3$ des folgenden Bruchstücks [IV] vergleichen.

[IV.] Die Artikel $1$. $2$. $4$ enthalten in der Handschrift außer dem hier Abgedruckten noch die Anwendung auf die beiden Beispiele für $m=5+8i$, $M=9+4i$ und für $m=9+4i$, $M=5+8i$.

[V.] Art. $[7.]$ Hier bezeichnet $\mathrm{Dec.}\frac mM$, wie in Artikel $1$ des vorhergehenden Bruchstücks [IV], den Wert von
\[
\Sigma(-1)^X\Sigma(-1)^Y\mathrm{Int.}\,p
\]
wobei die Summation über alle ganzen Zahlen $X$ und $Y$ erstreckt wird, für die die zugehörigen $\xi$ und $\eta$ innerhalb der Grenzen $0$ und $\tfrac12$ liegen.

Nach der Angabe im Text wurden die Formeln für den Dezidenten in den Artikeln $7$ und $15$ auf zwei besonderen
\SourceLeaf{388}
Wegen gefunden. Um diese Erläuterungen jedoch nicht zu sehr auszudehnen, werden sie hier aus einer gemeinsamen Quelle abgeleitet.

Nimmt $X$ einen beliebigen bestimmten ganzzahligen Wert an, so sei $Y^{*}$ der kleinere und $Y^{**}$ der größere der beiden Werte von $Y$, die den Grenzwerten von $\xi$, $\eta$ entsprechen. Die zu $Y^{*}$ und $Y^{**}$ gehörenden Werte von $p$ seien $p^{*}$ und $p^{**}$. Ebenso wie $Y^{*}$ und $Y^{**}$ können sie nicht gleich sein, weil die Summe $\Sigma$ sich nicht über die Grenzwerte von $\xi$ und $\eta$ erstreckt.

Führt man wie in den beiden vorhergehenden Aufsätzen [III] und [IV] die Summation über alle beim selben $X$ auftretenden Werte von $Y$ aus, setzt dabei für die Anzahl der zwischen $Y^{\prime}$ und $Y^{\prime\prime}$ liegenden ungeraden Zahlen $[\tfrac12Y^{\prime\prime}-\tfrac12]-[\tfrac12Y^{\prime}-\tfrac12]$ und fügt die auf die Grenzen $\xi=0$ und $=\tfrac12$ bezogenen Intensoren zweimal mit entgegengesetzten Zeichen hinzu, so erhält man für $\Sigma(-1)^Y\mathrm{Int.}\,p$ den aus sieben Teilen bestehenden Ausdruck
\[
\begin{gathered}
-\Sigma[-\mathrm{Int.}(p-\mu\omega i)+\mathrm{Int.}(p+\mu\omega i)]\\
\text{wobei alle }p\text{ aufzunehmen sind, für die }[Y]\text{ gerade,}\\
x\text{ oder }y\text{ ganz, einschl. }\xi=0\text{ und }\tfrac12,\quad
\text{ausschl. }\eta=0\text{ und }\tfrac12
\end{gathered}
\]
\[
\left.\begin{aligned}
&-\mathrm{Int.}(p^{*}-\mu\omega i)\text{ wenn }[Y^{*}]\text{ gerade}\\
&+\mathrm{Int.}(p^{**}+\mu\omega i)\text{ wenn }[Y^{**}]\text{ gerade}
\end{aligned}\right\}\ \xi=0\text{ oder }\tfrac12,\quad0<\eta<\tfrac12
\]
\[
\left.\begin{aligned}
&-\mathrm{Int.}(p^{*}+\mu\omega i)\text{ wenn }[Y^{*}]\text{ gerade}\\
&+\mathrm{Int.}(p^{**}-\mu\omega i)\text{ wenn }[Y^{**}]\text{ gerade}
\end{aligned}\right\}\ 0<\xi<\tfrac12,\quad\eta=0\text{ oder }\tfrac12
\]
\[
\left.\begin{aligned}
&-\mathrm{Int.}(p^{*}+\mu\omega i)\text{ wenn }[Y^{*}]\text{ gerade}\\
&+\mathrm{Int.}(p^{**}-\mu\omega i)\text{ wenn }[Y^{**}-\omega]\text{ gerade}
\end{aligned}\right\}\ \xi=0\text{ oder }\tfrac12,\quad\eta=0\text{ oder }\tfrac12
\]
der, mit $(-1)^X$ multipliziert und über alle ganzzahligen $X$ summiert, den Dezidenten $\frac mM$ ergibt.

Aus dem ersten Teil des Ausdrucks entsteht so für die nach Artikel $2$, Vorschrift I gebildeten $\varepsilon$
\[
\begin{aligned}
&\Sigma\varepsilon\text{ wobei }X\text{ ganz, }[Y]\text{ gerade}\\
&-\Sigma\varepsilon\text{ wobei außerdem }y\text{ ganz, }[x]\text{ gerade}
\end{aligned}
\]
Für die folgenden Teile kann man
\[
\left.\begin{aligned}
&-(B)\mathrm{Int.}(p-B\mu\omega i)\text{ wenn }\xi=0\\
&+(B)\mathrm{Int.}(p+B\mu\omega i)\text{ wenn }\xi=\tfrac12
\end{aligned}\right\}\ X\text{ ganz, }[Y]\text{ gerade, }0<\eta<\tfrac12
\]
\[
\left.\begin{aligned}
&-(A)\mathrm{Int.}(p+A\mu\omega i)\text{ wenn }\eta=0\\
&+(A)\mathrm{Int.}(p-A\mu\omega i)\text{ wenn }\eta=\tfrac12
\end{aligned}\right\}\ X\text{ ganz, }[Y]\text{ gerade, }0<\xi<\tfrac12
\]
\[
\begin{gathered}
-\tfrac12[(A^{\prime})+(B^{\prime})]\mathrm{Int.}(p+A^{\prime}\mu\omega i)\\
\text{wenn }X\text{ ganz, }[Y+A^{\prime}\omega]\text{ gerade, }\xi\text{ und }\eta=0\text{ oder }\tfrac12
\end{gathered}
\]
setzen. Dabei ist $A^{\prime}=+A$ oder $-A$, wenn $\eta=0$ oder $\tfrac12$, und $B^{\prime}=+B$ oder $-B$, wenn $\xi=0$ oder $\tfrac12$; zum Beispiel verwendet man die Bezeichnung $(A):+1$ oder $-1$, je nachdem $A$ positiv oder negativ ist.

Multipliziert man mit $(-1)^X$, führt die Summation über $X$ aus und lässt dabei in diesen Ausdrücken, und zwar im
\[
\begin{aligned}
\text{ersten}\quad&p-B\mu\omega i,\ P-BD\omega i,\ \pi-AB\omega i-BB\omega,\ X,\ [Y]\\
&\text{jeweils in }ip,\ iP,\ i\pi,\ -Y,\ [X]\\[3pt]
\text{zweiten}\quad&p+B\mu\omega i,\ P+BD\omega i,\ \pi+AB\omega i+BB\omega,\ X,\ [Y]\\
&\dotstwo\quad p,\ P,\ \pi\quad X,\ [Y]\\[3pt]
\text{dritten}\quad&p+A\mu\omega i,\ P+AD\omega i,\ \pi+AA\omega i+AB\omega,\ X,\ [Y]\\
&\dotstwo\quad p,\ P,\ \pi\quad X,\ [Y]\\[3pt]
\text{vierten}\quad&p-A\mu\omega i,\ P-AD\omega i,\ \pi-AA\omega i-AB\omega,\ X,\ [Y]\\
&\dotstwo\text{ in }im-ip,\ iM-iP,\ i-i\pi,\ Y-B,\ A-1-[X]
\end{aligned}
\]

\SourceLeaf{389}
die angegebenen Größen ineinander übergehen und bezeichnet das Ergebnis aus dem fünften Ausdruck mit $Q_1$, so erhält man
\[
\begin{aligned}
&-\Sigma(-1)^Y(B)\mathrm{Int.}\,ip,\\
&\qquad\text{wobei }Y\text{ ganz, }[X]\text{ gerade, }\eta=\omega,\ 0<\xi<\tfrac12\\
&+\Sigma(-1)^X(B)\mathrm{Int.}\,p,\\
&\qquad\text{wobei }X\text{ ganz, }[Y]\text{ gerade, }\xi=\tfrac12+\omega,\ 0<\eta<\tfrac12\\
&-\Sigma(-1)^X(A)\mathrm{Int.}\,p,\\
&\qquad\text{wobei }X\text{ ganz, }[Y]\text{ gerade, }\eta=\omega,\ 0<\xi<\tfrac12\\
&+\Sigma(-1)^Y(A)\mathrm{Int.}(im-ip),\\
&\qquad\text{wobei }Y\text{ ganz, }[X]\text{ gerade, }\xi=\tfrac12+\omega,\ 0<\eta<\tfrac12\\
&+Q_1
\end{aligned}
\]

Die Untersuchung der einzelnen Fälle zeigt, dass unter der Voraussetzung $M\equiv1\ (\text{mod. }2+2i)$
\[
\begin{aligned}
Q_1={}&-\mathrm{Int.}\,\mu\omega i\text{ ist, wenn }M\text{ im }1.\text{ Quadranten liegt}\\
&-\mathrm{Int.}(\tfrac12mi+\mu\omega i),\quad\text{wenn }M\text{ im }2.\text{ Quadr. und }\frac{M-1}{2}\text{ gerade}\\
&+\mathrm{Int.}(\tfrac12mi-\mu\omega i),\quad\text{wenn }M\text{ im }4.\text{ Quadr. und }\frac{M-1}{2}\text{ gerade}
\end{aligned}
\]
wobei man eine komplexe Zahl gerade oder ungerade nennt, je nachdem sie durch $2$ teilbar ist oder nicht.

Bei Anwendung der in den Vorschriften II und IV bestimmten $\varepsilon$ ergibt sich somit
\[
\begin{aligned}
\mathrm{Dec.}\frac mM={}&\mathrm{I},& &\Sigma\varepsilon,\ \text{wobei }X\text{ ganz, }[Y]\text{ gerade}\\
&&&-4\Sigma\varepsilon,\ \text{wobei außerdem }y\text{ ganz, }[x]\text{ gerade}\\
&\mathrm{II},&&-\Sigma\varepsilon\mathrm{Int.}\,ip,\ \text{wobei }Y\text{ ganz, }[X]\text{ gerade}\\
&\mathrm{IV},&&+\Sigma\varepsilon\mathrm{Int.}\,p,\ \text{wobei }X\text{ ganz, }[Y]\text{ gerade}\\
&\mathrm{II},&&+\Sigma\varepsilon\mathrm{Int.}\,p,\ \text{wobei }X\text{ ganz, }[Y]\text{ gerade}\\
&\mathrm{IV},&&+\Sigma\varepsilon\mathrm{Int.}(im-ip),\ \text{wobei }Y\text{ ganz, }[X]\text{ gerade}\\
&&&+Q_1
\end{aligned}
\]

Eine andere Form des Ausdrucks für den Dezidenten erhält man, wenn man zuerst über $X$ summiert und die Anzahl der zwischen $X^{\prime}$ und $X^{\prime\prime}$ liegenden ungeraden Zahlen durch $[\tfrac12X^{\prime\prime}+\tfrac12]-[\tfrac12X^{\prime}+\tfrac12]$ darstellt, nämlich
\[
\begin{aligned}
\mathrm{Dec.}\frac mM={}&\mathrm{I},& &\Sigma\varepsilon,\ \text{wobei }Y\text{ ganz, }[X]\text{ ungerade}\\
&&&-4\Sigma\varepsilon,\ \text{wobei außerdem }y\text{ ganz, }[x]\text{ gerade}\\
&\mathrm{II},&&-\Sigma\varepsilon\mathrm{Int.}\,ip,\ \text{wobei }X\text{ ganz, }[Y]\text{ gerade}\\
&\mathrm{IV},&&+\Sigma\varepsilon\mathrm{Int.}\,p,\ \text{wobei }Y\text{ ganz, }[X]\text{ ungerade}\\
&\mathrm{II},&&+\Sigma\varepsilon\mathrm{Int.}\,p,\ \text{wobei }Y\text{ ganz, }[X]\text{ ungerade}\\
&\mathrm{IV},&&+\Sigma\varepsilon\mathrm{Int.}(im-ip),\ \text{wobei }X\text{ ganz, }[Y]\text{ ungerade}\\
&&&+Q_2
\end{aligned}
\]
\[
\begin{aligned}
Q_2={}&-\mathrm{Int.}(-\mu\omega),\quad\text{wenn }M\text{ im }2.\text{ Quadr.}\\
&+\mathrm{Int.}(\tfrac12m-\mu\omega),\quad\text{wenn }M\text{ im }1.\text{ Quadr. und }\frac{M-1}{2}\text{ ungerade}\\
&-\mathrm{Int.}(\tfrac12m+\mu\omega),\quad\text{wenn }M\text{ im }3.\text{ Quadr. und }\frac{M-1}{2}\text{ ungerade}
\end{aligned}
\]

\SourceLeaf{390}
Führt man die Summation über $Y$ zuerst aus, wählt aber die zweite soeben verwendete Methode, um die Anzahl der zwischen zwei Werten liegenden ungeraden Zahlen zu bestimmen, so ergibt sich
\[
\begin{aligned}
\mathrm{Dec.}\frac mM={}&\mathrm{I},& &\Sigma\varepsilon,\ \text{wobei }X\text{ ganz, }[Y]\text{ ungerade}\\
&&&-4\Sigma\varepsilon,\ \text{wobei außerdem }y\text{ ganz, }[x]\text{ gerade}\\
&\mathrm{II},&&-\Sigma\varepsilon\mathrm{Int.}\,ip,\ \text{wobei }Y\text{ ganz, }[X]\text{ ungerade}\\
&\mathrm{IV},&&+\Sigma\varepsilon\mathrm{Int.}\,p,\ \text{wobei }X\text{ ganz, }[Y]\text{ ungerade}\\
&\mathrm{II},&&+\Sigma\varepsilon\mathrm{Int.}\,p,\ \text{wobei }X\text{ ganz, }[Y]\text{ ungerade}\\
&\mathrm{IV},&&+\Sigma\varepsilon\mathrm{Int.}(im-ip),\ \text{wobei }Y\text{ ganz, }[X]\text{ ungerade}\\
&&&+Q_3
\end{aligned}
\]
\[
\begin{aligned}
Q_3={}&-\mathrm{Int.}(-\mu\omega i),\quad\text{wenn }M\text{ im }3.\text{ Quadr.}\\
&-\mathrm{Int.}(\tfrac12mi+\mu\omega i),\quad\text{wenn }M\text{ im }2.\text{ Quadr. und }\frac{M-1}{2}\text{ ungerade}\\
&+\mathrm{Int.}(\tfrac12mi-\mu\omega i),\quad\text{wenn }M\text{ im }4.\text{ Quadr. und }\frac{M-1}{2}\text{ ungerade}
\end{aligned}
\]

Summiert man auch zuerst über $X$ und verwendet die erste Darstellung der Anzahl der zwischen zwei Werten liegenden ungeraden Zahlen, so erhält man die in [V], Artikel $15$ angegebene Form für den Dezidenten. Dabei kann die Größe $q$ auch durch folgende Gleichung definiert werden:
\[
\begin{aligned}
q={}&-\mathrm{Int.}\,\mu\omega,\quad\text{wenn }M\text{ im }4.\text{ Quadr.}\\
&+\mathrm{Int.}(\tfrac12m-\mu\omega),\quad\text{wenn }M\text{ im }1.\text{ Quadr. und }\frac{M-1}{2}\text{ gerade}\\
&-\mathrm{Int.}(\tfrac12m+\mu\omega),\quad\text{wenn }M\text{ im }3.\text{ Quadr. und }\frac{M-1}{2}\text{ gerade}
\end{aligned}
\]

Die Vereinigung dieser vier Ausdrücke für den Dezidenten ergibt das in [V], Artikel $7$ aufgestellte Resultat. Denn $\mathrm{Int.}\,ip-\mathrm{Int.}\,p$ ist gleich $3$ für gerades $[x]$ und ungerades $[y]$, sonst aber gleich $1$; ferner ist $\mathrm{Int.}(im-ip)+\mathrm{Int.}\,p$ gleich $0$, wenn $[x]$ und $[y]$ gerade sind, in allen übrigen Fällen aber gleich $4$.

[V.] Art. $[7.]$ Die erste Tafel zum Beispiel gibt in der ersten Spalte die zu jedem ganzzahligen $P$ gehörenden Werte von $\frac{37\pdot P}{M}$ oder $37(\xi+\eta i)$, wenn $0<\xi<\tfrac12$, $0<\eta<\tfrac12$; in der zweiten $\frac{37\pdot Pm}{M}$ oder $37\pdot p$; in der dritten die größte in $p$ enthaltene ganze Zahl; und in der vierten $\pm\mathrm{Int.}\,p$, wobei das obere Zeichen gilt, wenn $P$ durch $1+i$ teilbar ist, das untere, wenn $P$ nicht durch $1+i$ teilbar ist.

[V.] Art. $[9.]$. $[12.]$ Die verbesserte Bezeichnung der $\theta$ ist nur bei der zweiten und dritten Klasse, Artikel $9$. $10$, angedeutet, aber auch auf die erste und vierte, Artikel $8$. $11$, auszudehnen. Demnach hat ein $\theta^\lambda=T+Ui$ denjenigen Index $\lambda,=0,1,2$ oder $3$, für den die durch die Gleichungen

\SourceLeaf{391}
\[
\begin{aligned}
i^\lambda M&=\mathfrak A+\mathfrak B i,\quad i^{-\lambda}\mu=\rho+\sigma i\\
\sigma\varphi^{0}&=-\text{Koeff. Imag. }\theta^\lambda(a-bi)=+bT-aU\\
\sigma\Phi^{0}&=+\text{Koeff. Imag. }\theta^\lambda(\mathfrak A-\mathfrak B i)=-\mathfrak B T+\mathfrak A U
\end{aligned}
\]
bestimmten Größen $\varphi^{0}$ und $\Phi^{0}$ zwischen $0$ und $\tfrac12$ liegen.

Um nach den Andeutungen in Artikel $9$ $(3)$ zu beweisen, dass, wenn $T$, $U$ zwei ganze reelle Zahlen sind, die die soeben aufgestellten Bedingungen erfüllen, $T+Ui$ auch in der bei einer der vier Kombinationen, Artikel $8$. $11$, bestimmten Gesamtheit $\theta^\lambda$ liegt, bezeichne man mit $\varphi^{\prime}$, $\Phi^{\prime}$ diejenigen komplexen ganzen Zahlen, für die die Gleichung
\[
T+Ui=\varphi^{\prime}i^\lambda M+\Phi^{\prime}m
\]
gilt und für die eine der vier Größen $\pm\frac{\varphi^{\prime}-\varphi^{0}}{m}$, $\pm i\frac{\varphi^{\prime}-\varphi^{0}}{m}$ so beschaffen ist, dass ihr reeller Teil und der Koeffizient ihres imaginären Teils zwischen $0$ und $\tfrac12$ liegen (\textit{Theoria residuorum biquadr. artt.} $45,46$). Die betreffende Größe ist dann, wie man aus der Untersuchung der sechzehn einzelnen Fälle in den vier Kombinationen leicht erkennt, $\frac pm$, und die ihr entsprechende Größe unter $\pm\frac{\Phi^{\prime}-\Phi^{0}}{m}$, $\pm i\frac{\Phi^{\prime}-\Phi^{0}}{M}$ ist $\frac PM$, weil $\frac{\Phi^{\prime}-\Phi^{0}}{M}=-\frac{\varphi^{\prime}-\varphi^{0}}{m}i^\lambda$.

Aus dieser Darstellung der Größen $\frac pm$ oder $\frac PM$ folgt auch, dass $\mathrm I,\ \Sigma\varepsilon$ von allen aus $\Theta+\Theta^{\prime}+\Theta^{\prime\prime}+\Theta^{\prime\prime\prime}$ besteht. Dabei bezeichnet $\Theta^\lambda$ die Summe derjenigen $\varepsilon$, die für jeden Gitterpunkt $\theta$ innerhalb des Parallelogramms $0,\ \tfrac12m,\ \tfrac12m+\tfrac12i^\lambda M,\ \tfrac12i^\lambda M,$
\begin{itemize}
\item[] $=+1$ zu setzen sind, wenn $\theta$ durch $1+i$ teilbar und $\text{Koeff. Imag. }\mu i^{-\lambda}$ positiv ist oder wenn keine Bedingung gilt; dagegen
\item[] $=-1$, wenn nur eine gilt.
\end{itemize}

[V.] Art. $13$. Die Bestimmung von $\Theta^\lambda$ kann entweder mit den vier oben für $\mathrm{Dec.}\frac mM$ verwendeten Summationsarten oder, was im Wesentlichen dasselbe ist, mit den in [II], Artikel $11$ angedeuteten Methoden ausgeführt werden. Dabei sind die vier Konstruktionen zugrunde zu legen, die entstehen, wenn man die Punkte, deren $\theta$ ein Vielfaches von $1+i$ ist, jeweils mit den Punkten $\theta+1$, $\theta+i$, $\theta-1$ und $\theta-i$ verbindet.

Ordnet man auf der Begrenzung des zuvor genannten Parallelogramms allen Punkten ein $\theta$ zu, für die der reelle oder imaginäre Teil von $\theta$ eine ganze Zahl ist, bezeichnet mit $\theta^{0}$ die nächste durch $1+i$ teilbare ganze Zahl bei $\theta$ und mit $l$ die Ortsverschiebung von einem Punkt des geraden Begrenzungsstücks, das $\theta$ enthält, zu einem beliebigen nachfolgenden Punkt derselben Geraden, also zum Beispiel bei diesem Parallelogramm der Reihe nach die Größen $m,\ Mi^\lambda,\ -m,\ -Mi^\lambda$, und setzt
\[
\varepsilon=\pm1\text{ mit dem Zeichen des imaginären Teils von }\frac l{\theta-\theta^{0}}
\]
so ergibt die Vereinigung der auf die eine oder andere Weise erhaltenen vier Resultate $4\Theta^\lambda=-\Sigma\varepsilon$.

Die gesonderte Bestimmung der zu den Eckpunkten gehörenden $\theta$ und $\varepsilon$ wird vermieden, wenn man dieses Parallelogramm durch ein anderes ersetzt, dessen Begrenzungen denjenigen des ersten
\SourceLeaf{392}
unendlich nahe sind und das die beiden Punkte $0$ und $\tfrac12m+\tfrac12i^\lambda M$ nicht einschließt. Die Begrenzung eines solchen Parallelogramms erhält man, indem man sie auf die positiven Seiten der Linien
\[
\begin{gathered}
0\dotsfour\tfrac12m,\quad\tfrac12m+\tfrac12i^\lambda M\dotsfour\tfrac12m,\\
\tfrac12m+\tfrac12i^\lambda M\dotsfour\tfrac12i^\lambda M,\quad 0\dotsfour\tfrac12i^\lambda M
\end{gathered}
\]
legt. Ordnet man den vier so entstandenen Geraden der Reihe nach die unendlich kleinen positiven Größen $\omega_1,\omega_2,\omega_3,\omega_4$ zu, so kann man für die auf ihnen liegenden Punkte $\theta$
\[
\begin{aligned}
\theta&=p=m(\xi+\omega_1i),\\
-\theta i^\lambda+\tfrac12mi^\lambda+\tfrac12M&=P=M(\xi+\omega_2i),\\
-\theta+\tfrac12m+\tfrac12Mi^\lambda&=p=m(\xi+\omega_3i),\\
\theta i^{-\lambda}&=P=M(\xi+\omega_4i)\quad\text{wenn }\lambda\text{ gerade}
\end{aligned}
\]
\[
\begin{aligned}
\theta&=p=m(\xi+\omega_1i),\\
\theta i^{1-\lambda}-\tfrac12mi^{1-\lambda}+\tfrac12M&=P=M(\tfrac12+\omega_2+\eta i),\\
\theta i+\tfrac12m-\tfrac12Mi^{1+\lambda}&=p=m(\tfrac12+\omega_3+\eta i),\\
\theta i^{-\lambda}&=P=M(\xi+\omega_4i)\quad\text{wenn }\lambda\text{ ungerade}
\end{aligned}
\]
setzen. Dabei überschreiten $\xi$ und $\eta$ zur Schließung der Figur teilweise auch den Bereich der reellen Werte von $0$ bis $\tfrac12$ um unendlich kleine Größen.

Bezeichnen $G$, $g$, $H$, $h$ die Summen der jeweils nach den Vorschriften II, III, IV, V (in den Artikeln $3$ bis $6$) gebildeten $\varepsilon$, umfassen $G^{\prime}$ oder $G_{\prime}$ und $g^{\prime}$ oder $g_{\prime}$ diejenigen $\varepsilon$, die für die beim zweiten Parallelogramm gegebenenfalls auftretenden unendlich kleinen Werte von $\xi$ gelten, im Übrigen aber jeweils nach den Vorschriften II und III gebildet sind, beziehen sich ferner $G^{\prime\prime}$ oder $G_{\prime\prime}$ und $g^{\prime\prime}$ oder $g_{\prime\prime}$ ebenso auf dieselben Vorschriften, jedoch auf die unendlich kleinen Werte von $\tfrac12-\xi$, und schließlich $H^{\prime},h_{\prime},H^{\prime\prime},h_{\prime\prime}$ jeweils auf die Vorschriften IV, V, IV, V und die unendlich kleinen Werte von $\tfrac12-\eta,\tfrac12-\eta,\eta,\eta$, so gilt
\[
\begin{aligned}
4\Theta^\lambda={}&-(g+g^{\prime}+g^{\prime\prime})-i^\lambda(G+G^{\prime}+G^{\prime\prime})\\
&+i^\lambda(g+g_{\prime}+g_{\prime\prime})+(G+G_{\prime}+G_{\prime\prime})\quad\text{wenn }\lambda\text{ gerade}\\
4\Theta^\lambda={}&-(g+g^{\prime}+g^{\prime\prime})-i^{1-\lambda}(H+H^{\prime}+H^{\prime\prime})\\
&-i^{\lambda-1}(h+h_{\prime}+h_{\prime\prime})+(G+G_{\prime}+G_{\prime\prime})\quad\text{wenn }\lambda\text{ ungerade}
\end{aligned}
\]

Für den Eckpunkt $\theta$ des Parallelogramms, der dem Punkt $0$ am nächsten liegt, bezeichne $\xi_1$ den zugehörigen Wert des $\xi$ der ersten Seite und $\xi_4$ den zugehörigen Wert des $\xi$ der vierten Seite, sodass
\[
\theta=m(\xi_1+\omega_1i)=i^\lambda M(\xi_4+\omega_4i)
\]
Dann ergibt sich dasjenige $\xi$, dem auf der ersten Seite oder ihrer Verlängerung ein Punkt $p$ mit reellem Teil gleich $0$ entspricht, aus der Gleichung
\[
(\mathrm{Real.}\,p=0),\quad\xi-\xi_1=\sigma a\mathfrak A\omega_1-\sigma\omega_4
\]
wobei die positiven Faktoren der unendlich kleinen positiven Größen durch die Einheit ersetzt sind und $\sigma$, $\mathfrak A$ die durch
\[
\rho+\sigma i=i^{-\lambda}(\alpha+\beta i),\quad\mathfrak A+\mathfrak B i=i^\lambda(A+Bi)
\]
bestimmten reellen Größen bezeichnen. Dieser Punkt $p$ liegt auf der ersten Seite selbst, wenn $\xi-\xi_1$ positiv ist, also, wenn man $\omega_1$ unendlich klein gegenüber $\omega_4$ annimmt, wenn $\sigma$ negativ ist. Der dem Punkt $p$ nächste Punkt $p^{0}$, dessen darstellende Zahl durch $1+i$ geteilt wird, ist der Punkt $0$; daher hat
\SourceLeaf{393}
$\mathrm{Imag.}\frac m{p-p^{0}}$ oder $\mathrm{Imag.}\frac1{\xi+\omega_1i}$ das Minuszeichen. Für $\mathrm{Real.}\,p=0$ erhält man somit
\[
\varepsilon=-1\text{ wenn }(\sigma)=-1,\quad\varepsilon=0\text{ wenn }(\sigma)=+1,\quad\text{d. h. }\varepsilon=-\tfrac12+\tfrac12(\sigma)
\]
und ebenso für $\mathrm{Imag.}\,p=0$
\[
\begin{gathered}
\xi-\xi_1=\sigma b\mathfrak B\omega_1-\sigma\omega_4,\quad\mathrm{Imag.}\frac m{p-p^{0}}=\mathrm{Imag.}\frac1{\xi+\omega_1i},\\
\varepsilon=-\tfrac12+\tfrac12(\sigma)\quad\text{also }g^{\prime}=-1+(\sigma)
\end{gathered}
\]

Bezüglich der vierten Seite gilt $P^{0}=0$, $\mathrm{Imag.}\frac M{P-P^{0}}=\mathrm{Imag.}\frac1{\xi+\omega_4i}$,
\[
\begin{aligned}
&\text{also für }\mathrm{Real.}(i^\lambda P)=0;&&\xi-\xi_4=-\sigma a\mathfrak A\omega_4+\sigma\omega_1,\\
&&&\varepsilon=-\tfrac12+\tfrac12(\sigma a\mathfrak A)\\
&\text{und für }\mathrm{Imag.}(i^\lambda P)=0;&&\xi-\xi_4=-\sigma b\mathfrak B\omega_4+\sigma\omega_1,\\
&&&\varepsilon=-\tfrac12+\tfrac12(\sigma b\mathfrak B)
\end{aligned}
\]
also $G_{\prime}=-1+\tfrac12(\sigma a\mathfrak A)+\tfrac12(\sigma b\mathfrak B)$ oder, weil $\rho=a\mathfrak A+b\mathfrak B$, $G_{\prime}=-1+\tfrac12(\rho\sigma)+\tfrac12(\rho\sigma ab\mathfrak A\mathfrak B)$.

Der Teil $R_1^\lambda$ von $4\Theta^\lambda$, der aus dem unendlich nahe beim Punkt $0$ liegenden Stück der Begrenzung entsteht, ist somit
\[
R_1^\lambda=+G_{\prime}-g^{\prime}=-(\sigma)+\tfrac12(\rho\sigma)+\tfrac12(\rho\sigma ab\mathfrak A\mathfrak B)
\]

Durch ähnliche Überlegungen findet man für die Teile $R_2^\lambda$, $R_3^\lambda$, $R_4^\lambda$, die jeweils dieselbe Beziehung zu den Punkten $\tfrac12m,\tfrac12m+\tfrac12Mi^\lambda,\tfrac12Mi^\lambda$ haben wie $R_1^\lambda$ zum Punkt $0$, bei geradem $\lambda$
\[
\begin{aligned}
R_2^\lambda&=-g^{\prime\prime}-i^\lambda G^{\prime\prime}=-\tfrac12(b)-\tfrac12(\mathfrak B),\\
R_3^\lambda&=-i^\lambda G^{\prime}+i^\lambda g_{\prime}=i^\lambda(\sigma)-\tfrac12i^\lambda(\rho\sigma)-\tfrac12i^\lambda(\rho\sigma ab\mathfrak A\mathfrak B)\\
R_4^\lambda&=+i^\lambda g_{\prime\prime}+G_{\prime\prime}=\tfrac12i^\lambda(b)+\tfrac12i^\lambda(\mathfrak B)
\end{aligned}
\]
und bei ungeradem $\lambda$
\[
\begin{aligned}
R_2^\lambda&=-g^{\prime\prime}-i^{1-\lambda}H^{\prime\prime}=-\tfrac12(b)-\tfrac12(\mathfrak B),\\
R_3^\lambda&=-i^{1-\lambda}H^{\prime}-i^{\lambda-1}h_{\prime}=0,\\
R_4^\lambda&=-i^{\lambda-1}h_{\prime\prime}+G_{\prime\prime}=\tfrac12i^{\lambda+1}(a)+\tfrac12i^{\lambda+1}(\mathfrak A)
\end{aligned}
\]

[V.] Art. $[14.]$ Die Auswertung der Summen der nach Vorschrift III gebildeten $\varepsilon$ ergibt sich aus der Gleichung
\[
\begin{aligned}
&\mathrm{III},\quad\Sigma\varepsilon\text{ von allen }-4\Sigma\varepsilon\text{ von denen, für die }y\text{ ganz, }[x]\text{ gerade}\\
&=\mathrm{III},\quad\Sigma[-\mathrm{Int.}(p-m\omega)+\mathrm{Int.}(p+m\omega)]
\end{aligned}
\]
die anhand der Definition der $\varepsilon$ leicht zu überprüfen ist. Dabei nimmt $p$ alle Werte an, die die unter Vorschrift III angegebenen Bedingungen erfüllen. Mit Ausnahme der beiden Intensoren, die dem kleinsten $(\xi^{*})$ und dem größten zulässigen Wert $(\xi^{**})$ von $\xi$ entsprechen und jeweils gleich
\[
\begin{gathered}
-\mathrm{Int.}(p^{*}-m\omega)\text{ und }+\mathrm{Int.}(p^{**}+m\omega)\text{ oder}\\
-\mathrm{Int.}(\omega m)\text{ und }+\mathrm{Int.}(\tfrac12-\omega)m
\end{gathered}
\]
sind, lassen sich diese Intensoren stets paarweise als $+\mathrm{Int.}(p^{\prime}+m\omega)$ und $-\mathrm{Int.}(p^{\prime\prime}-m\omega)$ so zusammenstellen, dass zwischen $\xi^{\prime}$ und $\xi^{\prime\prime}$, die den Größen $p^{\prime}$ und $p^{\prime\prime}$ entsprechen, kein Wert von $\xi$ liegt, der den reellen oder imaginären Teil von $p$ zu einer ganzen Zahl macht. Die beiden Intensoren heben sich daher immer gegenseitig auf.

\SourceLeaf{394}
[V.] Art. $[15.]$ Es gilt
\[
\begin{aligned}
\mathrm{II},\quad&+\Sigma\varepsilon\mathrm{Int.}\,ip\text{ wobei }Y\text{ ganz }[X]\text{ gerade},\\
&-\Sigma\varepsilon\mathrm{Int.}\,ip\text{ wobei }X\text{ ganz }[Y]\text{ ungerade}\\
={}&\Sigma[-\mathrm{Int.}\,i(p-m\omega)+\mathrm{Int.}\,i(p+m\omega)]\\
&\text{für diejenigen }p,\text{ für die }x\text{ oder }y\text{ ganz, }[X]\text{ gerade}\\
&Y\text{ ungerade, }0<\xi<\tfrac12,\quad\eta=\omega\\
&+\mathrm{Int.}\,i(p^{*}-m\omega)\text{ wenn }[X^{*}]\text{ gerade }[Y^{*}]\text{ ungerade}\\
&-\mathrm{Int.}\,i(p^{**}+m\omega)\text{ wenn }[X^{**}]\text{ gerade }[Y^{**}]\text{ ungerade}
\end{aligned}
\]
wie man leicht erkennt, wenn man auf der zweiten Seite der Gleichung nach dem Verfahren der vorhergehenden Anmerkung über jedes Intervall von $\xi_{\prime}$ bis $\xi_{\prime\prime}$ summiert, das so klein ist, dass zwischen $\xi_{\prime}$ und $\xi_{\prime\prime}$ kein $\xi$ liegt, das im zugehörigen $P$ den reellen oder imaginären Teil zu einer ganzen Zahl macht. Die Anwendung der nach Vorschrift III gebildeten $\varepsilon$ bringt die zweite Seite dieser Gleichung in die in Artikel $15$ angegebene Form.

[V.] Art. $[15.]$ Die Umformung der Summen der nach Vorschrift IV gebildeten $\lambda^{\prime}\varepsilon$ in die Summen der $\varepsilon$ aus V ergibt sich durch dieselben Überlegungen wie in der letzten Anmerkung, wenn man außerdem die Gleichung
\[
\begin{aligned}
&\mathrm V,\quad\Sigma\varepsilon\text{ von allen, }-4\Sigma\varepsilon\text{ wobei }x\text{ ganz }[y]\text{ gerade},\\
&=+\mathrm{Int.}(\tfrac12im+m\omega)-\mathrm{Int.}(\tfrac12im+\tfrac12-\omega m)
\end{aligned}
\]
verwendet, die der zuvor ermittelten Auswertung der Summe der $\varepsilon$ in Vorschrift III entspricht.

[V.] Art. $[17.]$ Bestimmt man die Hilfsgrößen $U$, $T$, $L$, $V$ durch die Gleichungen
\[
\begin{aligned}
U={}&1-2(B)-(AB)+(\alpha a)+(\beta b)+(\alpha b)-(\beta a)\\
&+(\alpha\beta ab)-(\alpha\beta abAB)\quad\text{oder}\\
U={}&(1+(A))(1-(B))(1-(a\beta)+(b\beta)+(\alpha\beta))
\end{aligned}
\]
\[
\begin{gathered}
\text{weil }(\alpha a)+(\beta b)=(A)+(A\alpha\beta ab),\\
(\alpha b)-(\beta a)=(B)-(B\alpha\beta ab)\text{ ist},
\end{gathered}
\]
\[
\begin{aligned}
T&=-2+(a)+(b)-(\beta)-2(B)-(\alpha ab)\quad\text{oder}\\
T&=-2+(a)+(b)-(\beta)-2(B)-(aA)+(bB)-(\beta AB)\\
L&=(1+(A))(1+(B))(1+(\beta))-(1-(A))(1-(B))(1-(\beta))\\
V&=(1+(A))(1-(B))(-2(a)+2(\beta)+(ab)+(\alpha\beta))\quad\text{oder}\\
V&=(1+(A))(1-(B))(-(a)+(b)+(\beta)+(ab)-(\beta ab)+(\alpha\beta))
\end{aligned}
\]
\[
\text{weil }(a)+(b)=(\beta)+(\beta ab)\text{ wenn }A\text{ positiv }B\text{ negativ}
\]
und bezeichnet mit $W^{\prime}$, $S^{\prime}$, $Q^{\prime}$ die Größen, in die $W$, $S$, $Q$ im Ausdruck für $\mathrm{Dec.}\frac mM$ in Artikel $14$ übergehen, wenn man darin $m$ mit $M$, also $\alpha+\beta i$ mit $\alpha-\beta i$, vertauscht, so gilt

\SourceLeaf{395}
\[
\begin{aligned}
2W^{\prime}&=-5(B)-(AB)\quad\text{wenn }\frac{M-1}{2}\text{ gerade}\\
2W^{\prime}&=-(B)-(AB)\quad\text{wenn }\frac{M-1}{2}\text{ ungerade}\\
2S^{\prime}&=-(\alpha\beta abAB)-(\beta)-(B)+(b)\\
2Q^{\prime}+2S^{\prime}+2W^{\prime}&=2T+U\quad\text{wenn }\frac{M-1}{2}\text{ gerade}\\
2Q^{\prime}+2S^{\prime}+2W^{\prime}&=-4+4(a)+U\quad\text{wenn }\frac{M-1}{2}\text{ ungerade}\\
8\psi&=8(q+r+s+w)-(2Q^{\prime}+2S^{\prime}+2W^{\prime})
\end{aligned}
\]

Ersetzt man hier $8(q+r+s+w)$ durch den in Artikel $15$ angegebenen Wert, bringt ihn jedoch in die Form
\[
\begin{array}{lll}
2T+4L+V&\text{wenn }\dfrac{M-1}{2}\text{ gerade}&\dfrac{m-1}{2}\text{ gerade}\\[4pt]
2T-16+16(A)+V&\text{wenn }\dfrac{M-1}{2}\text{ gerade}&\dfrac{m-1}{2}\text{ ungerade}\\[4pt]
-4+4(a)+V&\text{wenn }\dfrac{M-1}{2}\text{ ungerade}&\dfrac{m-1}{2}\text{ gerade}\\[4pt]
-20+4(a)+V&\text{wenn }\dfrac{M-1}{2}\text{ ungerade}&\dfrac{m-1}{2}\text{ ungerade}
\end{array}
\]
und beachtet, dass
\[
V-U=-\tfrac12(1+(a))(1+(A))(1+(\alpha))(1-(b))(1-(B))(1-(\beta))
\]
gilt, so erhält man für $\psi$ die in Artikel $17$ angegebene Bestimmung.

[VI.] Art. $3$. Das unvollständige Zitat kann auf Artikel $4$ des Bruchstücks III bezogen werden.
\begin{flushright}\textsc{Schering.}\end{flushright}
\BookRule{.3\textwidth}

\clearpage
\SourceLeaf{396}%
\SourceLeaf{397}%
\clearpage
\GaussNewcommand{\BookRunningTitle}{Zur Theorie der komplexen Zahlen}
\pdfbookmark[0]{Zur Theorie der komplexen Zahlen}{de-nachlass-complexe-zahlen}\hypertarget{de-nachlass-complexe-zahlen}{}\zlabel{de-nachlass-complexe-zahlen}
\begin{center}\Large ZUR THEORIE DER KOMPLEXEN ZAHLEN.\end{center}
\BookRule{.15\textwidth}
\pdfbookmark[1]{I. Neue Theorie der Zerlegung der Kuben}{de-nachlass-complexe-I}
\begin{center}[I.]\par\medskip\large NEUE THEORIE DER ZERLEGUNG DER KUBEN.\end{center}

I. Wir nehmen an, die Gleichung $x^3+y^3+z^3=0$ habe eine Lösung, nämlich $x=a,\ y=b,\ z=c$, wobei $a,b,c$ keinen gemeinsamen Teiler haben und folglich auch paarweise teilerfremd sind. Wir setzen
\[
\begin{aligned}
b+c&=\alpha\\
c+a&=\beta\\
a+b&=\gamma
\end{aligned}
\]
wobei auch $\alpha,\beta,\gamma$ notwendig paarweise teilerfremd sind. Hätten nämlich $\alpha$ und $\beta$ einen gemeinsamen Teiler, so würde dieser auch $a^3$ und $b^3$ teilen; daher müssten auch $a$ und $b$ einen gemeinsamen Teiler haben.

Wir haben nun
\[
(\beta+\gamma-\alpha)^3+(\gamma+\alpha-\beta)^3+(\alpha+\beta-\gamma)^3=0
\]
Es gilt aber die Identität
\[
\begin{aligned}
&(\beta+\gamma-\alpha)^3+(\gamma+\alpha-\beta)^3+(\alpha+\beta-\gamma)^3\\
&=(\alpha+\beta+\gamma)^3-24\alpha\beta\gamma
\end{aligned}
\]
Folglich ist
\[
(\alpha+\beta+\gamma)^3=24\alpha\beta\gamma
\]

\SourceLeaf{398}%
Sind $\alpha,\beta,\gamma$ reelle Zahlen, so ist $\alpha+\beta+\gamma$ durch $3$ teilbar, also $\alpha+\beta+\gamma)^3$ durch $27$ und folglich $\alpha\beta\gamma$ durch $9$. Daher muss eine der Zahlen $\alpha,\beta,\gamma$, zum Beispiel $\gamma$, durch $9$ teilbar sein, also auch $c^3$ und folglich $c$ durch $3$.

Sind dagegen $\alpha,\beta,\gamma$ imaginäre Zahlen, so schließen wir, dass $\alpha+\beta+\gamma$ durch $1-\varepsilon$, folglich $24\alpha\beta\gamma$ durch $(1-\varepsilon)^3$ und somit $\alpha\beta\gamma$ durch $1-\varepsilon$ teilbar sein muss. Also ist eine der Zahlen $\alpha,\beta,\gamma$ durch $1-\varepsilon$ teilbar und folglich auch eine der Zahlen $a,b,c$.

II. Allgemein gilt die Identität
\[
\begin{aligned}
&(p+q+r)^3+(p+q\varepsilon+r\varepsilon\varepsilon)^8+(p+q\varepsilon\varepsilon+r\varepsilon)^3\\
&=27pqr+3(p+q+r)(p+q\varepsilon+r\varepsilon\varepsilon)(p+q\varepsilon\varepsilon+r\varepsilon)
\end{aligned}
\]
Ist also $p+q+r=0$, so ist
\[
(p+q\varepsilon+r\varepsilon\varepsilon)^3+(p+q\varepsilon\varepsilon+r\varepsilon)^3-27pqr=0
\]

Sind hier $p,q,r,$ selbst Kuben, nämlich der Reihe nach $=a^3,b^3,c^3$, das heißt, gibt es eine Lösung der Gleichung $x^3+y^3+z^3=0$, so setzen wir
\[
\begin{aligned}
a^3+b^3\varepsilon+c^3\varepsilon\varepsilon&=a^{\prime}\\
a^3+b^3\varepsilon\varepsilon+c^3\varepsilon&=b^{\prime}\\
-3abc&=c^{\prime}
\end{aligned}
\]
und erhalten ebenfalls $a^{\prime3}+b^{\prime3}+c^{\prime3}=0$. Aus dieser neuen Lösung lässt sich auf dieselbe Weise eine dritte ableiten und so weiter. Man sieht leicht, dass auch die dritte Lösung aus reellen Zahlen besteht, wenn dies für die erste gilt.

Weiter ist zu bemerken: Haben $a,b,c$ keinen gemeinsamen Faktor, so gilt dies auch für $a^{\prime},b^{\prime},c^{\prime}$, abgesehen vom Faktor $1-\varepsilon$. Es ist nämlich
\[
\begin{aligned}
\frac{a^{\prime}}{1-\varepsilon}&=-\varepsilon\varepsilon a^3+\varepsilon b^3=a^2-\varepsilon c^3=-b^3+\varepsilon\varepsilon c^3\\
\frac{b^{\prime}}{1-\varepsilon}&=a^3-\varepsilon b^3=-\varepsilon\varepsilon a^3+\varepsilon c^3=\varepsilon\varepsilon b^3-c^3\\
\frac{c^{\prime}}{1-\varepsilon}&=(\varepsilon\varepsilon-1)abc
\end{aligned}
\]
Die ersten beiden Zahlen haben also weder mit $a$ noch mit $b$ noch mit $c$ einen gemeinsamen Faktor und können auch nicht durch $1-\varepsilon$ teilbar sein, sofern nicht $a,b,c$
\SourceLeaf{399}%
alle durch $1-\varepsilon$ teilbar sind. Daher haben sie auch keinen gemeinsamen Faktor mit der dritten Zahl.

III. Aber auch der umgekehrte Weg steht offen. Wir haben gesehen, dass eine der Größen durch $1-\varepsilon$ teilbar ist; dies sei $c$. Da man für $a$ auch $a\varepsilon$ oder $a\varepsilon\varepsilon$ und ebenso für $b$ auch $b\varepsilon$ oder $b\varepsilon\varepsilon$ einsetzen kann, dürfen wir voraussetzen, dass $a$ entweder $\equiv1$ oder $\equiv-1$ ist. Wir nehmen den ersten Fall an, da im anderen Fall $b\equiv1$ gelten würde und es nur mit $a$ vertauscht werden müsste. Wir setzen also
\[
\begin{aligned}
a&=1+3\alpha\\
b&=-1+3\beta
\end{aligned}
\]
und
\[
\begin{aligned}
\frac{a\varepsilon+b\varepsilon\varepsilon}{\varepsilon-\varepsilon\varepsilon}&=1+(\varepsilon\varepsilon-\varepsilon)(\alpha\varepsilon+\beta\varepsilon\varepsilon)=A\\
\frac{a\varepsilon\varepsilon+b\varepsilon}{\varepsilon-\varepsilon\varepsilon}&=-1+(\varepsilon\varepsilon-\varepsilon)(\alpha\varepsilon\varepsilon+\beta\varepsilon)=B\\
\frac{a+b}{\varepsilon-\varepsilon\varepsilon}&=(\varepsilon\varepsilon-\varepsilon)(\alpha+\beta)=C
\end{aligned}
\]
wobei $A+B+C=0$ und $ABC=\frac{a^3+b^3}{(\varepsilon-\varepsilon\varepsilon)^3}=\left(\frac c{\varepsilon\varepsilon-\varepsilon}\right)^3$ gilt.

\Needspace{14\baselineskip}
Da hier
\[
\begin{aligned}
a&=-\varepsilon A+\varepsilon\varepsilon B\\
b&=\varepsilon\varepsilon A-\varepsilon B
\end{aligned}
\]
gilt, können $A$ und $B$ keinen gemeinsamen Faktor haben, weil dieser sonst auch ein gemeinsamer Faktor von $a$ und $b$ wäre. Wegen $A+B+C=0$ kann folglich auch $C$ weder mit $A$ noch mit $B$ einen gemeinsamen Faktor haben. Daraus folgt leicht, dass $A$ und $B$ und somit auch $C$ Kuben sind. Denn $\left(\frac c{\varepsilon\varepsilon-\varepsilon}\right)^3$ ist durch $\varepsilon-\varepsilon\varepsilon$ und folglich auch durch $(\varepsilon-\varepsilon\varepsilon)^3$ teilbar oder $\alpha+\beta$ durch $3$; daher gilt $A\equiv1$, $B\equiv-1\ (\text{mod. }3)$.

Setzen wir nun
\[
\begin{aligned}
A&=a^{\prime3}\\
B&=b^{\prime3}\\
C&=c^{\prime3}
\end{aligned}
\]
so haben wir aus der Lösung der Gleichung $x^3+y^3+z^3=0$

\SourceLeaf{400}%
\[
\begin{aligned}
x&=a\\
y&=b\\
z&=c
\end{aligned}
\]
eine andere Lösung abgeleitet,
\[
\begin{aligned}
x&=a^{\prime}\\
y&=b^{\prime}\\
z&=c^{\prime}
\end{aligned}
\]
\[
\text{wo }a^{\prime3}b^{\prime3}c^{\prime3}=\frac{c^3}{(\varepsilon\varepsilon-\varepsilon)^3}
\]
wobei also $c^{\prime}$ den Faktor $1-\varepsilon$ einmal weniger enthält als $c$. Dies ist aber widersinnig, wenn $c$ nur durch eine bestimmte Potenz von $1-\varepsilon$ teilbar ist, das heißt, wenn $c$ von $0$ verschieden ist. Denn durch Fortsetzen dieser Operationen kämen wir sonst schließlich zu einer Lösung, bei der $z$ überhaupt nicht durch $1-\varepsilon$ teilbar wäre, im Widerspruch zu (I).
\BookRule{.3\textwidth}

Für Potenzen mit dem Exponenten $5$ kann man einen ähnlichen Weg einschlagen. Ist nämlich $a^5+b^5+c^5=0$, so setzen wir $b+c=\alpha,\ c+a=\beta,\ a+b=\gamma$ und erhalten
\[
\begin{aligned}
0&=(2a)^5+(2b)^5+(2c)^5\\
&=(\beta+\gamma-\alpha)^5+(\gamma+\alpha-\beta)^5+(\alpha+\beta-\gamma)^5\\
&=(\alpha+\beta+\gamma)^5-80\alpha\beta\gamma(\alpha\alpha+\beta\beta+\gamma\gamma)
\end{aligned}
\]

\Needspace{7\baselineskip}
Es kann aber nicht $(\alpha+\beta+\gamma)^5=80\alpha\beta\gamma(\alpha\alpha+\beta\beta+\gamma\gamma)$ gelten, ohne dass eine der Zahlen $\alpha,\beta,\gamma$ durch $1-\varepsilon$ teilbar ist. Wäre nämlich keine davon teilbar, so müssten sowohl $\alpha+\beta+\gamma$ als auch $\alpha\alpha+\beta\beta+\gamma\gamma$ durch $1-\varepsilon$ teilbar sein, folglich auch $2(\alpha\alpha+\beta\beta+\gamma\gamma)+2(\alpha+\beta+\gamma)(\alpha+\beta-\gamma)=(2\alpha+\beta)^2+3\beta\beta$, was unmöglich ist.

Man kann dies auch so darstellen. Ist $a^5+b^5+c^5=0$, so ist
\[
\begin{aligned}
4(a+b+c)^5&=5(b+c)(c+a)(a+b)\\
&\qquad[(a+2b+3c)^2+3(a+c)^2-8(a+b+c)c]\\
&=5(b+c)(c+a)(a+b)\\
&\qquad[(b-c)^2+3(b+c)^2+4(a+b+c)a]
\end{aligned}
\]
\[
4(a+b+c)^5+5abc[(b-c)^2+3(b+c)^2]=5(a+b+c)\{\dotsfour\}
\]
Im Übrigen wäre der Beweis dem vorherigen sehr ähnlich.

Versucht man aber dasselbe Vorgehen bei siebenten Potenzen, so gelingt es nicht zu beweisen, dass bei einer gegebenen Lösung
\SourceLeaf{401}%
\[
a^7+b^7+c^7=0
\]
notwendig eine der Größen $a,b,c$ durch $7$ teilbar sein muss. Es folgt nämlich nur
\[
\begin{aligned}
(\alpha+\beta+\gamma)^7={}&5\alpha\beta\gamma\{3(\alpha^4+\beta^4+\gamma^4)\\
&\qquad+10(\alpha\alpha\beta\beta+\alpha\alpha\gamma\gamma+\beta\beta\gamma\gamma)\}
\end{aligned}
\]
was gelten kann, ohne dass $\alpha,\beta,\gamma$ durch $1-\varepsilon$ teilbar sind.

Hoffentlich lässt sich dies jedoch künftig aus der Natur der Determinanten und der Einheiten ableiten.
\BookRule{.3\textwidth}

\pdfbookmark[1]{II. Bestimmung der nächsten ganzen Zahl}{de-complexe-II}
\begin{center}[II.]\par\medskip
BESTIMMUNG DER NÄCHSTEN GANZEN ZAHL.
\end{center}
Es sei
\[
\begin{aligned}
\varepsilon^3&=1,\quad m=a+b\varepsilon+c\varepsilon\varepsilon\\
2a-b-c&=A+\alpha\\
2b-c-a&=B+\beta\\
2c-a-b&=C+\gamma
\end{aligned}
\]
wobei $A,B,C$ ganze Zahlen und $\alpha,\beta,\gamma$ positive echte Brüche sind. Dann gilt
\[
A+B+C+\alpha+\beta+\gamma=0
\]
\Needspace{5\baselineskip}
Es sind also drei Fälle zu unterscheiden:

I. $\alpha+\beta+\gamma=0$, folglich $\alpha=0$, $\beta=0$, $\gamma=0$

1, $A\equiv B\equiv C\ (\text{mod. }3)$. Hier ist $m$ selbst eine ganze Zahl.

2, $A-B\equiv B-C\equiv C-A\equiv\pm1\ (\text{mod. }3)$. Hier ist $m\pm\frac{\varepsilon-\varepsilon\varepsilon}{3}\pdot\varepsilon^n$ eine ganze Zahl.

II. $\alpha+\beta+\gamma=1$.

Hier ist jede der Zahlen
\[
\begin{aligned}
&A+B\varepsilon+C\varepsilon\varepsilon+1\\
&A+B\varepsilon+C\varepsilon\varepsilon+\varepsilon\\
&A+B\varepsilon+C\varepsilon\varepsilon+\varepsilon\varepsilon
\end{aligned}
\]
\SourceLeaf{402}%
durch $1-\varepsilon$ teilbar und eine davon durch $3$. Der Quotient oder
\[
m+\frac{\varepsilon^n-\alpha-\beta\varepsilon-\gamma\varepsilon\varepsilon}{3}
\]
ist die gesuchte ganze Zahl.

III. $\alpha+\beta+\gamma=2$

Hier sind
\[
\begin{aligned}
&A+B\varepsilon+C\varepsilon\varepsilon+\varepsilon+\varepsilon\varepsilon\\
&A+B\varepsilon+C\varepsilon\varepsilon+\varepsilon\varepsilon+1\\
&A+B\varepsilon+C\varepsilon\varepsilon+1+\varepsilon
\end{aligned}
\]
durch $1-\varepsilon$ und eine dieser Zahlen durch $3$ teilbar. Der Quotient oder
\[
m+\frac{\varepsilon^n(\varepsilon+\varepsilon\varepsilon)-\alpha-\beta\varepsilon-\gamma\varepsilon\varepsilon}{3}
\]
ist die gesuchte ganze Zahl.

In allen drei Fällen hat der Rest die Form
\[
x+y\varepsilon+z\varepsilon\varepsilon
\]
sodass $x,y,z$ dem Betrag nach kleiner als $\frac13$ sind und $x+y+z=0$ gilt. Daraus folgt notwendig
\[
xx+yy+zz=2xx-2yz=2yy-2xz=2zz-2xy<\tfrac29
\]
weil zwei der drei Größen $x,y,z$ notwendig dasselbe Vorzeichen haben. Folglich ist die Determinante des Restes
\[
=\tfrac32(xx+yy+zz)<\tfrac13\qquad\text{Q. E. D.}
\]

Die nächste ganze Zahl lässt sich \emph{bequemer} auf folgende Weise bestimmen. Gegeben sei $a+b\varepsilon+c\varepsilon\varepsilon=m$; man setze
\[
\begin{aligned}
b-a&=C+\gamma\\
c-b&=A+\alpha\\
a-c&=B+\beta
\end{aligned}
\]
wobei $A,B,C$ die nächstkleineren ganzen Zahlen und $\alpha,\beta,\gamma$ positive Brüche sind.
Hier sind drei Fälle zu unterscheiden:

\SourceLeaf{403}%
I. $\alpha+\beta+\gamma=0$; dann ist $m$ selbst eine ganze Zahl

II. $\alpha+\beta+\gamma=1$; dann ist die nächste ganze Zahl
\[
\begin{array}{ll}
B+(B+C)\varepsilon&\text{wenn }\alpha\text{ der größte Bruch ist.}\\
\qquad C\varepsilon+(A+C)\varepsilon\varepsilon&\qquad\beta\\
A+B\quad\pdot\quad+A\varepsilon\varepsilon&\qquad\gamma
\end{array}
\]

II. $\alpha+\beta+\gamma=2$; dann ist die nächste ganze Zahl
\[
\begin{array}{ll}
B+1+(B+C+2)\varepsilon&\text{wenn }\alpha\text{ der kleinste Bruch ist.}\\
\qquad(C+1)\varepsilon+(A+C+2)\varepsilon\varepsilon&\qquad\beta\\
A+B+2\quad\pdot\quad+(A+1)\varepsilon\varepsilon&\qquad\gamma
\end{array}
\]
In II, $1$ ist der Rest $\beta+(\beta+\gamma)\varepsilon$, dessen Determinante
\[
\begin{aligned}
&=\beta\beta+\beta\gamma+\gamma\gamma\\
&=\tfrac13-\tfrac16[(\alpha-\beta)(1+3\beta)+(\alpha-\gamma)(1+3\gamma)]
\end{aligned}
\]
ist.

\emph{Noch einfacher so:}

Man ordne die Brüche $a-[a],b-[b],c-[c]$ nach ihrer Größe und bezeichne sie der Reihe nach mit $p,q,r$. Sind alle drei gleich groß, so ist $m$ eine ganze Zahl. Sind sie aber ungleich, so sei $t$ ein beliebiger Bruch zwischen
\[
\begin{array}{llll}
p\text{ und }q,&\text{jenachdem}&q-p&\text{am größten ist}\\
q\text{ und }r&&r-q&\\
r\text{ und }1+p&&1+p-r&
\end{array}
\]
Dann ist
\[
[a-t]+[b-t]\varepsilon+[c-t]\varepsilon\varepsilon
\]
die nächste ganze Zahl.
\BookRule{.3\textwidth}

\SourceLeaf{404}%
\pdfbookmark[1]{III.}{de-complexe-III}
\begin{center}[III.]\end{center}
Es sei $\varepsilon^5=1$
\[
\begin{aligned}
a+b\varepsilon+c\varepsilon\varepsilon+d\varepsilon^2+e\varepsilon^4&=q^{\prime}\\
a+b\varepsilon^{-1}+c\varepsilon^{-2}+d\varepsilon^{-3}+e\varepsilon^{-4}&=q^{\prime\prime\prime\prime}
\end{aligned}
\]
\[
\begin{aligned}
(a-b)^2+(b-c)^2+(c-d)^2+(d-e)^2+(e-a)^2&=2p^{\prime}\\
(a-c)^2+(b-d)^2+(c-e)^2+(d-a)^2+(e-b)^2&=2p^{\prime\prime}
\end{aligned}
\]
\[
\begin{aligned}
q^{\prime}q^{\prime\prime\prime\prime}&=-p^{\prime}\varepsilon-p^{\prime\prime}\varepsilon\varepsilon-p^{\prime\prime}\varepsilon^3-p^{\prime}\varepsilon^4=P^{\prime}\\
q^{\prime\prime}q^{\prime\prime\prime}&=-p^{\prime}\varepsilon\varepsilon-p^{\prime\prime}\varepsilon^4-p^{\prime\prime}\varepsilon-p^{\prime}\varepsilon^3=P^{\prime\prime}
\end{aligned}
\]

\[
\text{Determinante}=P^{\prime}P^{\prime\prime}=-p^{\prime}p^{\prime}+3p^{\prime}p^{\prime\prime}-p^{\prime\prime}p^{\prime\prime}
\]
\[
\begin{aligned}
\text{Mensura}&=2p^{\prime}+2p^{\prime\prime}=2P^{\prime}+2P^{\prime\prime}\\
&=5(aa+bb+cc+dd+ee)-(a+b+c+d+e)^2
\end{aligned}
\]
Multiplikation mit $1-\varepsilon$ ergibt die neue Mensur $=8p^{\prime}$
\[
\text{Höchste Mensur}=2\left(\frac{\sin72^{0}}{\sin36^{0}}+\frac{\sin36^{0}}{\sin72^{0}}\right)\surd D=4{,}472\surd D
\]

\emph{Modul} $=1-\varepsilon$
\[
\begin{aligned}
1-\varepsilon&=x\\
\varepsilon&=1-x\\
\varepsilon\varepsilon&=1-2x+xx\\
\varepsilon^3&=1-3x+3xx-x^3\\
\varepsilon^4&=1-4x+6xx-4x^3+x^4\\
&=-4+6x-4xx+x^3
\end{aligned}
\]
Also
\[
\begin{aligned}
\frac{1-\varepsilon^n}{1-\varepsilon}&\equiv n\text{ mod. }(1-\varepsilon)\\
\varepsilon^n&\equiv1-nx\text{ mod. }(1-\varepsilon)^2\\
\left(\frac{\varepsilon+\varepsilon^4}{\varepsilon\varepsilon+\varepsilon^3}\right)^n&\equiv1+nxx\text{ mod. }(1-\varepsilon)^3
\end{aligned}
\]
Eine Zahl, die $\equiv1\text{ mod. }(1-\varepsilon)^3$ ist, kann also \emph{nur} dann eine Einheit sein, wenn sie zugleich $\equiv1\ (\text{mod. }5)$ ist.
\BookRule{.3\textwidth}

\SourceLeaf{405}%
\Needspace{17\baselineskip}
\pdfbookmark[1]{IV. Einiges über die Mensur der Zahlen}{de-complexe-IV}
\begin{center}[IV.]\par\medskip
EINIGES ÜBER DIE MENSUR DER ZAHLEN.
\end{center}
Es sei $\varepsilon^n=1$, wobei $n$ eine Primzahl ist,
\[
\begin{aligned}
m&=a+a^{\prime}\varepsilon+a^{\prime\prime}\varepsilon\varepsilon+a^{\prime\prime\prime}\varepsilon^3+\ldots+a^{(n-1)}\varepsilon^{n-1}=f\varepsilon\\
D&=f\varepsilon\pdot f\varepsilon\varepsilon\pdot f\varepsilon^3\ldots f\varepsilon^{n-1}\\
f\varepsilon\pdot f\varepsilon^{n-1}&=-b^{\prime}(\varepsilon+\varepsilon^{n-1})-b^{\prime\prime}(\varepsilon^2+\varepsilon^{-2})\\
&\qquad-b^{\prime\prime\prime}(\varepsilon^3+\varepsilon^{-3})\ldots
\end{aligned}
\]
dann ist
\[
\begin{aligned}
2b^{\prime}&=(a-a^{\prime})^2+(a^{\prime}-a^{\prime\prime})^2+(a^{\prime\prime}-a^{\prime\prime\prime})^2+\text{usw.}\\
2b^{\prime\prime}&=(a-a^{\prime\prime})^2+(a^{\prime}-a^{\prime\prime\prime})^2+(a^{\prime\prime}-a^{\prime\prime\prime\prime})^2+\text{usw.}\\
&\text{usw.}
\end{aligned}
\]

Hier sind also $b^{\prime},b^{\prime\prime},b^{\prime\prime\prime}\dotstwo$ ausschließlich positive Größen; sie heißen \emph{Partialmensuren} von $m$, ihre Summe
\[
\begin{aligned}
b^{\prime}+b^{\prime\prime}+b^{\prime\prime\prime}+\text{usw.}={}&n(aa+a^{\prime}a^{\prime}+a^{\prime\prime}a^{\prime\prime}+\dotstwo)\\
&\qquad-(a+a^{\prime}+a^{\prime\prime}+\text{usw.})^2
\end{aligned}
\]
die \emph{Generalmensur}. Setzt man
\[
f\varepsilon\pdot f\varepsilon^{n-1}=c^{\prime},\quad f\varepsilon\varepsilon\pdot f\varepsilon^{n-2}=c^{\prime\prime}\quad\text{usw.}
\]
so ist
\[
\begin{aligned}
&c^{\prime}+c^{\prime\prime}+c^{\prime\prime\prime}+\text{usw.}+c^{\frac12(n-1)}\\
&\qquad=b^{\prime}+b^{\prime\prime}+b^{\prime\prime\prime}+\text{usw.}+b^{\frac12(n-1)}
\end{aligned}
\]
\[
\begin{aligned}
&c^{\prime}(\varepsilon+\varepsilon^{n-1})+c^{\prime\prime}(\varepsilon\varepsilon+\varepsilon^{n-2})+c^{\prime\prime\prime}(\varepsilon^3+\varepsilon^{n-3})+\text{usw.}\\
&\qquad=2(b^{\prime}+b^{\prime\prime}+b^{\prime\prime\prime}+\text{usw.}+b^{\frac12(n-1)})-nb^{\prime}
\end{aligned}
\]
\[
\begin{aligned}
&c^{\prime}(2-\varepsilon-\varepsilon^{n-1})+c^{\prime\prime}(2-\varepsilon\varepsilon-\varepsilon^{n-2})\\
&\qquad+c^{\prime\prime\prime}(2-\varepsilon^3-\varepsilon^{n-3})+\text{usw.}=nb^{\prime}
\end{aligned}
\]
\[
b^{\prime}>\frac{n-1}{2n}(nD)^{\frac2{n-1}},\quad b^{\prime}+b^{\prime\prime}+b^{\prime\prime\prime}+\text{usw.}>\frac{n-1}{2}\pdot D^{\frac2{n-1}}
\]

Gilt allgemein
\[
f\varepsilon\pdot f\varepsilon^{n-1}=A+A^{\prime}\varepsilon+A^{\prime\prime}\varepsilon\varepsilon+A^{\prime\prime\prime}\varepsilon^3+\dotstwo
\]
so ist die Generalmensur $\triangle=-A-A^{\prime}-A^{\prime\prime}-\text{usw.}+nA$

Mensur von $(1+\varepsilon)f\varepsilon\ldots$
\[
\triangle^{\prime}=4\triangle-2n(A-A^{\prime})=4\triangle-2nb^{\prime}
\]
Ist $a+a^{\prime}+a^{\prime\prime}+\dotstwo=0$, so ist $\triangle=n(aa+a^{\prime}a^{\prime}+a^{\prime\prime}a^{\prime\prime}+\text{usw.})$

und ist $A+A^{\prime}+A^{\prime\prime}+\ldots=0$, so ist $\triangle=nA$, $\triangle^{\prime}=n(2A+2A^{\prime})$

Ist also einer der Koeffizienten $A^{\prime},A^{\prime\prime}$ usw. negativ und dem Betrag nach größer als $\frac12A$, so lässt sich die Mensur verringern, ohne die Determinante zu ändern.
\BookRule{.3\textwidth}

\SourceLeaf{406}%
\Needspace{13\baselineskip}
\pdfbookmark[1]{V.}{de-complexe-V}
\begin{center}[V.]\end{center}
Sollte sich bestätigen, dass jede Einheit nur aus Faktoren der Form
\[
\frac{\varepsilon^\alpha-\varepsilon^\beta}{\varepsilon^\gamma-\varepsilon^\delta}
\]
zusammengesetzt ist, so wäre folgender Satz bewiesen:

\emph{Ist $f(\varepsilon)$ eine Einheit, so ist}
\[
\frac{f(\varepsilon)}{f(\varepsilon^{-1})}=\varepsilon^n
\]

Auch ohne \emph{jenen} Satz \emph{vorauszusetzen}, lässt sich der Schlusssatz leicht beweisen.
Es sei
\[
\frac{f\varepsilon}{f\varepsilon^{-1}}=F\varepsilon
\]
dann ist
\[
F\varepsilon\pdot F\varepsilon^{-1}=1
\]
woraus sich mithilfe der Lehre von der Mensur leicht ergibt, dass
\[
F\varepsilon=\pm\varepsilon^n
\]
Das untere Zeichen ist jedoch unmöglich, weil sonst $f\varepsilon$ durch $1-\varepsilon$ teilbar sein müsste.

Dass die Determinante einer von $0$ verschiedenen Zahl nicht $=0$ sein kann, lässt sich leicht beweisen. Ist die Determinante durch $m$ teilbar, so ist die Zahl selbst durch $1-\varepsilon$ teilbar. Ist also die Determinante durch $m^{m-1}$ teilbar, so muss die Zahl selbst durch $m$ teilbar sein. Dies ist widersinnig, denn bei der Determinante $0$ könnte man die Zahl zunächst so oft durch $m$ teilen, ohne die Determinante zu ändern, bis sie nicht mehr teilbar wäre. Der erste Satz wird so ersichtlich. Es sei die gegebene Zahl
\[
a+b\varepsilon+c\varepsilon\varepsilon+\text{usw.}\equiv a+b+c\dotstwo\text{ mod. }1-\varepsilon
\]
also ihre Determinante $\equiv(a+b+c\dotstwo)^{m-1}\text{ mod. }1-\varepsilon$.
\BookRule{.3\textwidth}

\SourceLeaf{407}%
\Needspace{16\baselineskip}
\pdfbookmark[1]{VI.}{de-complexe-VI}
\begin{center}[VI.]\end{center}
Es sei $\varepsilon^n=1$
\[
\begin{aligned}
f\varepsilon&=a+b\varepsilon+c\varepsilon\varepsilon+d\varepsilon^3+\text{usw.}\\
m&=\text{Determinante dieser Zahl}\\
\frac{m}{f\varepsilon}&=f\varepsilon\varepsilon\pdot f\varepsilon^3\ldots f\varepsilon^{n-1}\\
&=A+B\varepsilon+C\varepsilon\varepsilon+\text{usw.}=F\varepsilon
\end{aligned}
\]
Der Zahl $f\varepsilon$ entspricht eine Wurzel der Kongruenz $x^n\equiv1\ (\text{mod. }m.)$ Sie sei $r$. Es gilt
\[
\begin{aligned}
nA&=F1+F\varepsilon+F\varepsilon\varepsilon+\dotstwo\\
nB&=F1+\varepsilon^{-1}F\varepsilon+\varepsilon^{-2}F\varepsilon\varepsilon+\dotstwo\\
nC&=F1+\varepsilon^{-2}F\varepsilon+\varepsilon^{-4}F\varepsilon\varepsilon+\dotstwo\\
&\text{usw.}
\end{aligned}
\]

Da $F\varepsilon\varepsilon,F\varepsilon^3,F\varepsilon^4$ usw. durch $f\varepsilon$ teilbar sind, sind also
\[
\begin{gathered}
nA-F1-\varepsilon(nB-F1)\\
nA-F1-\varepsilon\varepsilon(nC-F1)\\
nA-F1-\varepsilon^3(nD-F1)\\
\text{usw.}
\end{gathered}
\]
alle durch $f\varepsilon$ teilbar oder auch
\[
\begin{gathered}
n(A-B)-\varepsilon n(B-C)\\
n(B-C)-\varepsilon n(C-D)\\
\text{usw.}
\end{gathered}
\]
durch $f\varepsilon$ teilbar; folglich [wenn $f\varepsilon$ durch $1-\varepsilon$ und $F\varepsilon$ durch eine reelle ganze Zahl nicht teilbar ist]
\[
\varepsilon\equiv\frac{A-B}{B-C}\equiv\frac{B-C}{C-D}\equiv\frac{C-D}{D-E}\text{ usw. }(\text{mod. }f\varepsilon)
\]
\BookRule{.3\textwidth}

\clearpage
\SourceLeaf{408}%
\pdfbookmark[1]{Bemerkungen zu den komplexen Zahlen}{de-complexe-Bemerkungen}
\begin{center}BEMERKUNGEN.\end{center}
\BookRule{.15\textwidth}
Die hier unter der gemeinsamen Überschrift Zur Theorie der komplexen Zahlen zusammengestellten Untersuchungen sind verstreute Notizen in der Handschrift. Sie enthalten die wesentlichen Schritte des Beweises des \textsc{Fermat}schen Satzes für die dritte und fünfte Potenz. Die aus dritten Einheitswurzeln zusammengesetzten Zahlen sind in unvollständigen, hier nicht abgedruckten Aufzeichnungen sowohl mithilfe der Theorie der binären quadratischen Formen als auch der Kreisteilung untersucht. Bei der Anwendung der letzteren, und zwar während der Ausarbeitung der Abhandlung \emph{Disquisitionum circa aequationes puras ulterior evolutio}, wurde auch die ternäre kubische Form aufgestellt, in die $27\frac{x^n-1}{x-1}$ für eine Primzahl $n\equiv1\text{ mod. }3$ umgewandelt werden kann. Zugleich wurde die Theorie der Komposition der damit verwandten Form $X^3+mY^3+mmZ^3-3mXYZ$ entwickelt.

Die in den Untersuchungen des Bruchstücks [I] vorausgesetzte Eigenschaft der aus dritten Einheitswurzeln gebildeten ganzen Zahlen, dass jede nur auf eine Weise in Primfaktoren zerlegt werden kann, ergibt sich aus dem \textsc{Euklid}ischen Verfahren zur Bestimmung der gemeinsamen Teiler zweier Zahlen, wenn man dabei den unter [II] hergeleiteten Satz über die nächste ganze Zahl zu einem beliebig vorgegebenen Bruch anwendet.

Dass dieselbe grundlegende Eigenschaft auch den aus fünften Einheitswurzeln zusammengesetzten Zahlen zukommt, folgt daraus, dass der nach einer ganz entsprechenden Regel wie in [II] gebildete Bruchrest entweder von $m$ oder aber von $m$ multipliziert mit einer geeigneten Einheit $E$ so beschaffen ist, dass er durch Subtraktion von der gegebenen Zahl $mE$ eine ganze Zahl ergibt und dass seine Determinante die Einheit nicht übersteigt. Die Einheiten lassen sich aber, wie in [III] angedeutet, aus der Theorie der binären quadratischen Formen der Determinante $5$ in Verbindung mit der Zerlegung irgendeiner reellen Primzahl in vier Faktoren (zum Beispiel $11=\text{Det. }(2+\varepsilon)$) ableiten, nämlich als Produkte der Potenzen von $\varepsilon$ und $1+\varepsilon$.
\begin{flushright}\textsc{Schering.}\end{flushright}
\BookRule{.3\textwidth}

\clearpage
\SourceLeaf{409}%
\GaussNewcommand{\BookRunningTitle}{Tafel des quadratischen Charakters}
\pdfbookmark[0]{Tafel des quadratischen Charakters}{de-quadratic-character-table}\hypertarget{de-quadratic-character-table}{}\zlabel{de-quadratic-character-table}
\begin{center}
{\Large TAFEL}\par\bigskip
DES QUADRATISCHEN CHARAKTERS\par\bigskip
DER PRIMZAHLEN VON 2 BIS 997 ALS RESTE\par\bigskip
IN BEZUG\par\bigskip
AUF DIE PRIMZAHLEN VON 3 BIS 503 ALS TEILER.
\end{center}
\clearpage

\SourceLeaf{410}%
\begin{center}\begingroup\fontsize{8}{10.5}\selectfont\setlength{\tabcolsep}{2pt}
\endgroup\end{center}

\clearpage
\SourceLeaf{411}%
\GaussNewcommand{\BookRunningTitle}{Tafel II. Disquiss. Arithm. (Art. 99)}
\begin{center}\begingroup\fontsize{8}{10.5}\selectfont\setlength{\tabcolsep}{2pt}
%
\endgroup\end{center}

\clearpage\SourceLeaf{421}\thispagestyle{empty}
\pdfbookmark[0]{Tafel zur Umwandlung gewöhnlicher Brüche in Dezimalbrüche}{de-decimal-table}\hypertarget{de-decimal-table}{}\zlabel{de-decimal-table}
\GaussNewcommand{\BookRunningTitle}{Umwandlung gewöhnlicher Brüche in Dezimalbrüche}
\begin{center}
\vspace*{1.0in}
{\LARGE T A F E L}\par\bigskip
{\large ZUR UMWANDLUNG}\par\bigskip
{\Large GEWÖHNLICHER BRÜCHE MIT NENNERN AUS DEM ERSTEN TAUSEND}\par\bigskip
{\large IN DEZIMALBRÜCHE.}
\end{center}

\clearpage\SourceLeaf{422}%
\begingroup\raggedright\interlinepenalty=10000 
\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{3}\enspace $(1)\dotstwo6$; $(0)\dotstwo3$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{7}\enspace $(0)\dotstwo428571$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{9}\enspace $(1)\dotstwo2$; $(2)\dotstwo4$; $(3)\dotstwo8$; $(4)\dotstwo7$; $(5)\dotstwo5$; $(0)\dotstwo1$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{11}\enspace $(1)\dotstwo81$; $(2)\dotstwo63$; $(3)\dotstwo27$; $(4)\dotstwo54$; $(0)\dotstwo90$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{13}\enspace $(1)\dotstwo615384$; $(0)\dotstwo769230$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{17}\enspace $(0)\dotstwo5882352941\;\allowbreak 176470$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{19}\enspace $(0)\dotstwo5263157894\;\allowbreak 73684210$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{23}\enspace $(0)\dotstwo4347826086\;\allowbreak 9565217391\;\allowbreak 30$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{27}\enspace $(1)\dotstwo740$; $(2)\dotstwo481$; $(3)\dotstwo962$; $(4)\dotstwo925$; $(5)\dotstwo851$; $(0)\dotstwo370$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{29}\enspace $(0)\dotstwo3448275862\;\allowbreak 0689655172\;\allowbreak 41379310$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{31}\enspace $(1)\dotstwo4838709677\;\allowbreak 41935$; $(0)\dotstwo3225806451\;\allowbreak 61290$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{37}\enspace $(1)\dotstwo351$; $(2)\dotstwo756$; $(3)\dotstwo783$; $(4)\dotstwo918$; $(5)\dotstwo594$; $(6)\dotstwo972$; $(7)\dotstwo864$; $(8)\dotstwo324$; $(9)\dotstwo621$; $(10)\dotstwo108$; $(11)\dotstwo540$; $(0)\dotstwo270$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{41}\enspace $(1)\dotstwo46341$; $(2)\dotstwo78048$; $(3)\dotstwo68292$; $(4)\dotstwo09756$; $(5)\dotstwo58536$; $(6)\dotstwo51219$; $(7)\dotstwo07317$; $(0)\dotstwo24390$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{43}\enspace $(1)\dotstwo5116279069\;\allowbreak 7674418604\;\allowbreak 6$; $(0)\dotstwo2325581395\;\allowbreak 3488372093\;\allowbreak 0$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{47}\enspace $(1)\dotstwo2127659574\;\allowbreak 4680851063\;\allowbreak 8297872340\;\allowbreak 4255319148\;\allowbreak 936170$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{49}\enspace $(0)\dotstwo2040816326\;\allowbreak 5306122448\;\allowbreak 9795918367\;\allowbreak 3469387755\;\allowbreak 10$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{53}\enspace $(1)\dotstwo9056603773\;\allowbreak 584$; $(2)\dotstwo5471698113\;\allowbreak 207$; $(3)\dotstwo2264150943\;\allowbreak 396$; $(0)\dotstwo1886792452\;\allowbreak 830$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{59}\enspace $(0)\dotstwo1694915254\;\allowbreak 2472881355\;\allowbreak 9322033898\;\allowbreak 3050847457\;\allowbreak 6271186440\;\allowbreak 67796610$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{61}\enspace $(0)\dotstwo1639344262\;\allowbreak 2950819672\;\allowbreak 1311475409\;\allowbreak 8360655737\;\allowbreak 7049180327\;\allowbreak 8688524590$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{67}\enspace $(1)\dotstwo7910447761\;\allowbreak 1940298507\;\allowbreak 4626865671\;\allowbreak 641$; $(0)\dotstwo1492537313\;\allowbreak 4328358208\;\allowbreak 9552238805\;\allowbreak 970$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{71}\enspace $(1)\dotstwo7323943661\;\allowbreak 9718309859\;\allowbreak 1549295774\;\allowbreak 64788$; $(0)\dotstwo1408450704\;\allowbreak 2253521126\;\allowbreak 7605633802\;\allowbreak 81690$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{73}\enspace $(1)\dotstwo68493150$; $(2)\dotstwo42465753$; $(3)\dotstwo12328767$; $(4)\dotstwo61643835$; $(5)\dotstwo08219178$; $(6)\dotstwo41095890$ $(7)\dotstwo05479452$; $(8)\dotstwo27397260$; $(0)\dotstwo13698630$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{79}\enspace $(1)\dotstwo6708860759\;\allowbreak 493$; $(2)\dotstwo4556962025\;\allowbreak 316$; $(3)\dotstwo2151898734\;\allowbreak 177$; $(4)\dotstwo2405063291\;\allowbreak 139$; $(5)\dotstwo9746835443\;\allowbreak 037$; $(0)\dotstwo1265822784\;\allowbreak 810$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{81}\enspace $(1)\dotstwo358024691$; $(2)\dotstwo938271604$; $(3)\dotstwo320987654$; $(4)\dotstwo530864197$; $(5)\dotstwo839506172$; $(0)\dotstwo123456790$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{83}\enspace $(1)\dotstwo0240963855\;\allowbreak 4216867469\;\allowbreak 8795180722\;\allowbreak 8915662650\;\allowbreak 6$; $(0)\dotstwo1204819277\;\allowbreak 1084337349\;\allowbreak 3975903614\;\allowbreak 4578313253\;\allowbreak 0$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{89}\enspace $(1)\dotstwo3707865168\;\allowbreak 5393258426\;\allowbreak 9662921348\;\allowbreak 3146067415\;\allowbreak 7303$; $(0)\dotstwo1123595505\;\allowbreak 6179775280\;\allowbreak 8988764044\;\allowbreak 9438202247\;\allowbreak 1910$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{97}\enspace $(0)\dotstwo1030927835\;\allowbreak 0515463917\;\allowbreak 5257731958\;\allowbreak 7628865979\;\allowbreak 3814432989\;\allowbreak 6907216494\;\allowbreak 8453608247\;\allowbreak 4226804123\;\allowbreak 7113402061\;\allowbreak 855670$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{101}\enspace $(1)\dotstwo1980$; $(2)\dotstwo3960$; $(3)\dotstwo7920$; $(4)\dotstwo5841$; $(5)\dotstwo1683$; $(6)\dotstwo3366$; $(7)\dotstwo6732$; $(8)\dotstwo3465$; $(9)\dotstwo6930$; $(10)\dotstwo3861$; $(11)\dotstwo7722$; $(12)\dotstwo5445$; $(13)\dotstwo0891$; $(14)\dotstwo1782$; $(15)\dotstwo3564$; $(16)\dotstwo7128$; $(17)\dotstwo4257$; $(18)\dotstwo8514$; $(19)\dotstwo7029$; $(20)\dotstwo4059$; $(21)\dotstwo8118$; $(22)\dotstwo6237$; $(23)\dotstwo2475$; $(24)\dotstwo4950$; $(0)\dotstwo0990$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{103}\enspace $(1)\dotstwo5825242718\;\allowbreak 4466019417\;\allowbreak 4757281553\;\allowbreak 3980$; $(2)\dotstwo4951456310\;\allowbreak 6796116504\;\allowbreak 8543689320\;\allowbreak 3883$ $(0)\dotstwo0970873786\;\allowbreak 4077669902\;\allowbreak 9126213592\;\allowbreak 2330$\par\smallskip

\par\endgroup

\SourceLeaf{423}%
\begingroup\raggedright\interlinepenalty=10000 
\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{107}\enspace $(1)\dotstwo8878504672\;\allowbreak 8971962616\;\allowbreak 8224299065\;\allowbreak 4205607476\;\allowbreak 6355140186\;\allowbreak 915$ $(0)\dotstwo0934579439\;\allowbreak 2523364485\;\allowbreak 9813084112\;\allowbreak 1495327102\;\allowbreak 8037383177\;\allowbreak 570$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{109}\enspace $(0)\dotstwo0917431192\;\allowbreak 6605504587\;\allowbreak 1559633027\;\allowbreak 5229357798\;\allowbreak 1651376146\;\allowbreak 7889908256\;\allowbreak 8807339449\;\allowbreak 5412844036\;\allowbreak 6972477064\;\allowbreak 2201834862\;\allowbreak 38532110$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{113}\enspace $(0)\dotstwo0884955752\;\allowbreak 2123893805\;\allowbreak 3097345132\;\allowbreak 7433628318\;\allowbreak 5840707964\;\allowbreak 6017699115\;\allowbreak 0442477876\;\allowbreak 1061946902\;\allowbreak 6548672566\;\allowbreak 3716814159\;\allowbreak 2920353982\;\allowbreak 30$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{121}\enspace $(1)\dotstwo8925619834\;\allowbreak 7107438016\;\allowbreak 52$; $(2)\dotstwo2396694214\;\allowbreak 8760330578\;\allowbreak 51$; $(3)\dotstwo3884297520\;\allowbreak 6611570247\;\allowbreak 93$; $(4)\dotstwo5950413223\;\allowbreak 1404958677\;\allowbreak 68$; $(0)\dotstwo0826446280\;\allowbreak 9917355371\;\allowbreak 90$;\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{127}\enspace $(1)\dotstwo3464566929\;\allowbreak 1338582677\;\allowbreak 1653543307\;\allowbreak 0866141732\;\allowbreak 28$; $(2)\dotstwo7244094488\;\allowbreak 1889763779\;\allowbreak 5275590551\;\allowbreak 1811023622\;\allowbreak 04$; $(0)\dotstwo0787401574\;\allowbreak 8031496062\;\allowbreak 9921259842\;\allowbreak 5196850393\;\allowbreak 70$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{131}\enspace $(0)\dotstwo0763358778\;\allowbreak 6259541984\;\allowbreak 7328244274\;\allowbreak 8091603053\;\allowbreak 4351145038\;\allowbreak 1679389312\;\allowbreak 9770992366\;\allowbreak 4122137404\;\allowbreak 5801526717\;\allowbreak 5572519083\;\allowbreak 9694656488\;\allowbreak 5496183206\;\allowbreak 1068702290$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{137}\enspace $(1)\dotstwo87591240$; $(2)\dotstwo51094890$; $(3)\dotstwo13138686$; $(4)\dotstwo57664233$; $(5)\dotstwo91970802$; $(6)\dotstwo03649635$; $(7)\dotstwo43795620$; $(8)\dotstwo25547445$; $(9)\dotstwo06569343$; $(10)\dotstwo78832116$; $(11)\dotstwo45985401$; $(12)\dotstwo51824817$; $(13)\dotstwo21897810$; $(14)\dotstwo62773722$; $(15)\dotstwo53284671$; $(16)\dotstwo39416058$; $(0)\dotstwo07299270$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{139}\enspace $(1)\dotstwo6187050359\;\allowbreak 7122302158\;\allowbreak 2733812949\;\allowbreak 6402877697\;\allowbreak 841726$; $(2)\dotstwo9208633093\;\allowbreak 5251798561\;\allowbreak 1510791366\;\allowbreak 9064748201\;\allowbreak 438848$; $(0)\dotstwo0719424460\;\allowbreak 4316546762\;\allowbreak 5899280575\;\allowbreak 5395683453\;\allowbreak 237410$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{149}\enspace $(0)\dotstwo0671140939\;\allowbreak 5973154362\;\allowbreak 4161073825\;\allowbreak 5033557046\;\allowbreak 9798657718\;\allowbreak 1208053691\;\allowbreak 2751677852\;\allowbreak 3489932885\;\allowbreak 9060402684\;\allowbreak 5637583892\;\allowbreak 6174496644\;\allowbreak 2953020134\;\allowbreak 2281879194\;\allowbreak 6308724832\;\allowbreak 21476510$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{151}\enspace $(1)\dotstwo5496688741\;\allowbreak 7218543046\;\allowbreak 3576158940\;\allowbreak 3973509933\;\allowbreak 7748344370\;\allowbreak 8609271523\;\allowbreak 1788079470\;\allowbreak 19867$ $(0)\dotstwo0662251655\;\allowbreak 6291390728\;\allowbreak 4768211920\;\allowbreak 5298013245\;\allowbreak 0331125827\;\allowbreak 8145695364\;\allowbreak 2384105960\;\allowbreak 26490$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{157}\enspace $(1)\dotstwo1464968152\;\allowbreak 8662420382\;\allowbreak 1656050955\;\allowbreak 4140127388\;\allowbreak 5350318471\;\allowbreak 3375796178\;\allowbreak 3439490445\;\allowbreak 85987261$ $(0)\dotstwo0636942675\;\allowbreak 1592356687\;\allowbreak 8980891719\;\allowbreak 7452229299\;\allowbreak 3630573248\;\allowbreak 4076433121\;\allowbreak 0191082802\;\allowbreak 54777070$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{163}\enspace $(1)\dotstwo2944785276\;\allowbreak 0736196319\;\allowbreak 0184049079\;\allowbreak 7546012269\;\allowbreak 9386503067\;\allowbreak 4846625766\;\allowbreak 8711656441\;\allowbreak 7177914110\;\allowbreak 4$ $(0)\dotstwo0613496932\;\allowbreak 5153374233\;\allowbreak 1288343558\;\allowbreak 2822085889\;\allowbreak 5705521472\;\allowbreak 3926380368\;\allowbreak 0981595092\;\allowbreak 0245398773\;\allowbreak 0$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{167}\enspace $(0)\dotstwo0598802395\;\allowbreak 2095808383\;\allowbreak 2335329341\;\allowbreak 3173652694\;\allowbreak 6107784431\;\allowbreak 1377245508\;\allowbreak 9820359281\;\allowbreak 4371257485\;\allowbreak 0299401197\;\allowbreak 6047904191\;\allowbreak 6167664670\;\allowbreak 6586826347\;\allowbreak 3053892215\;\allowbreak 5688622754\;\allowbreak 4910179640\;\allowbreak 7185628742\;\allowbreak 514970$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{169}\enspace $(1)\dotstwo1065088757\;\allowbreak 3964497041\;\allowbreak 4201183431\;\allowbreak 9526627218\;\allowbreak 9349112426\;\allowbreak 0355029585\;\allowbreak 7988165680\;\allowbreak 47337278$ $(0)\dotstwo0591715976\;\allowbreak 3313609467\;\allowbreak 4556213017\;\allowbreak 7514792899\;\allowbreak 4082840236\;\allowbreak 6863905325\;\allowbreak 4437869822\;\allowbreak 48520710$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{173}\enspace $(1)\dotstwo7398843930\;\allowbreak 6358381502\;\allowbreak 8901734104\;\allowbreak 0462427745\;\allowbreak 664$; $(2)\dotstwo6705202312\;\allowbreak 1387283236\;\allowbreak 9942196531\;\allowbreak 7919075144\;\allowbreak 508$; $(3)\dotstwo9826589595\;\allowbreak 3757225433\;\allowbreak 5260115606\;\allowbreak 9364161849\;\allowbreak 710$; $(0)\dotstwo0578034682\;\allowbreak 0809248554\;\allowbreak 9132947976\;\allowbreak 8786127167\;\allowbreak 630$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{179}\enspace $(0)\dotstwo0558659217\;\allowbreak 8770949720\;\allowbreak 6703910614\;\allowbreak 5251396648\;\allowbreak 0446927374\;\allowbreak 3016759776\;\allowbreak 5363128491\;\allowbreak 6201117318\;\allowbreak 4357541899\;\allowbreak 4413407821\;\allowbreak 2290502793\;\allowbreak 2960893854\;\allowbreak 7486033519\;\allowbreak 5530726256\;\allowbreak 9832402234\;\allowbreak 6368715083\;\allowbreak 7988826815\;\allowbreak 64245810$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{181}\enspace $(0)\dotstwo0552486187\;\allowbreak 8453038674\;\allowbreak 0331491712\;\allowbreak 7071823204\;\allowbreak 4198895027\;\allowbreak 6243093922\;\allowbreak 6519337016\;\allowbreak 5745856353\;\allowbreak 5911602209\;\allowbreak 9447513812\;\allowbreak 1546961325\;\allowbreak 9668508287\;\allowbreak 2928176795\;\allowbreak 5801104972\;\allowbreak 3756906077\;\allowbreak 3480662983\;\allowbreak 4254143646\;\allowbreak 4088397790$\par\smallskip

\par\endgroup

\SourceLeaf{424}%
\begingroup\raggedright\interlinepenalty=10000 
\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{191}\enspace $(1)\dotstwo2198952879\;\allowbreak 5811518324\;\allowbreak 6073298429\;\allowbreak 3193717277\;\allowbreak 4869109947\;\allowbreak 6439790575\;\allowbreak 9162303664\;\allowbreak 9214659685\;\allowbreak 8638743455\;\allowbreak 49738$; $(0)\dotstwo0523560209\;\allowbreak 4240837696\;\allowbreak 3350785340\;\allowbreak 3141361256\;\allowbreak 5445026178\;\allowbreak 0104712041\;\allowbreak 8848167539\;\allowbreak 2670157068\;\allowbreak 0628272251\;\allowbreak 30890$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{193}\enspace $(0)\dotstwo0518134715\;\allowbreak 0259067357\;\allowbreak 5129533678\;\allowbreak 7564766839\;\allowbreak 3782383419\;\allowbreak 6891191709\;\allowbreak 8445595854\;\allowbreak 9222797927\;\allowbreak 4611398963\;\allowbreak 7305699481\;\allowbreak 8652849740\;\allowbreak 9326424870\;\allowbreak 4663212435\;\allowbreak 2331606217\;\allowbreak 6165803108\;\allowbreak 8082901554\;\allowbreak 4041450777\;\allowbreak 2020725388\;\allowbreak 6010362694\;\allowbreak 30$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{197}\enspace $(1)\dotstwo7055837563\;\allowbreak 4517766497\;\allowbreak 4619289340\;\allowbreak 1015228426\;\allowbreak 3959390862\;\allowbreak 9441624365\;\allowbreak 4822335025\;\allowbreak 3807106598\;\allowbreak 9847715736\;\allowbreak 04060913$; $(0)\dotstwo0507614213\;\allowbreak 1979695431\;\allowbreak 4720812182\;\allowbreak 7411167512\;\allowbreak 6903553299\;\allowbreak 4923857868\;\allowbreak 0203045685\;\allowbreak 2791878172\;\allowbreak 5888324873\;\allowbreak 09644670$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{199}\enspace $(1)\dotstwo3819095477\;\allowbreak 3869346733\;\allowbreak 6683417085\;\allowbreak 4271356783\;\allowbreak 9195979899\;\allowbreak 4974874371\;\allowbreak 8592964824\;\allowbreak 1206030150\;\allowbreak 7537688442\;\allowbreak 211055276$; $(0)\dotstwo0502512562\;\allowbreak 8140703517\;\allowbreak 5879396984\;\allowbreak 9246231155\;\allowbreak 7788944723\;\allowbreak 6180904522\;\allowbreak 6130653266\;\allowbreak 3316582914\;\allowbreak 5728643216\;\allowbreak 080402010$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{211}\enspace $(1)\dotstwo3317535545\;\allowbreak 0236966824\;\allowbreak 6445497630$; $(2)\dotstwo3222748815\;\allowbreak 1658767772\;\allowbreak 5118483412$; $(3)\dotstwo2559241706\;\allowbreak 1611374407\;\allowbreak 5829383886$; $(4)\dotstwo7914691943\;\allowbreak 1279620853\;\allowbreak 0805687203$; $(5)\dotstwo5402843601\;\allowbreak 8957345971\;\allowbreak 5639810426$; $(6)\dotstwo7819905213\;\allowbreak 2701421800\;\allowbreak 9478672985$; $(0)\dotstwo0473933649\;\allowbreak 2890995260\;\allowbreak 6635071090$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{223}\enspace $(0)\dotstwo0448430493\;\allowbreak 2735426008\;\allowbreak 9686098654\;\allowbreak 7085201793\;\allowbreak 7219730941\;\allowbreak 7040358744\;\allowbreak 3946188340\;\allowbreak 8071748878\;\allowbreak 9237668161\;\allowbreak 4349775784\;\allowbreak 7533632286\;\allowbreak 9955156950\;\allowbreak 6726457399\;\allowbreak 1031390134\;\allowbreak 5291479820\;\allowbreak 6278026905\;\allowbreak 8295964125\;\allowbreak 5605381165\;\allowbreak 9192825112\;\allowbreak 1076233183\;\allowbreak 8565022421\;\allowbreak 5246636771\;\allowbreak 30$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{227}\enspace $(1)\dotstwo1806167400\;\allowbreak 8810572687\;\allowbreak 2246696035\;\allowbreak 2422907488\;\allowbreak 9867841409\;\allowbreak 6916299559\;\allowbreak 4713656387\;\allowbreak 6651982378\;\allowbreak 8546255506\;\allowbreak 6079295154\;\allowbreak 1850220264\;\allowbreak 317$; $(0)\dotstwo0440528634\;\allowbreak 3612334801\;\allowbreak 7621145374\;\allowbreak 4493392070\;\allowbreak 4845814977\;\allowbreak 9735682819\;\allowbreak 3832599118\;\allowbreak 9427312775\;\allowbreak 3303964757\;\allowbreak 7092511013\;\allowbreak 2158590308\;\allowbreak 370$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{229}\enspace $(0)\dotstwo0436681222\;\allowbreak 7074235807\;\allowbreak 8602620087\;\allowbreak 3362445414\;\allowbreak 8471615720\;\allowbreak 5240174672\;\allowbreak 4890829694\;\allowbreak 3231441048\;\allowbreak 0349344978\;\allowbreak 1659388646\;\allowbreak 2882096069\;\allowbreak 8689956331\;\allowbreak 8777292576\;\allowbreak 4192139737\;\allowbreak 9912663755\;\allowbreak 4585152838\;\allowbreak 4279475982\;\allowbreak 5327510917\;\allowbreak 0305676855\;\allowbreak 8951965065\;\allowbreak 5021834061\;\allowbreak 1353711790\;\allowbreak 39301310$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{233}\enspace $(0)\dotstwo0429184549\;\allowbreak 3562231759\;\allowbreak 6566523605\;\allowbreak 1502145922\;\allowbreak 7467811158\;\allowbreak 7982832618\;\allowbreak 0257510729\;\allowbreak 6137339055\;\allowbreak 7959914163\;\allowbreak 0901287553\;\allowbreak 6480686695\;\allowbreak 2789799570\;\allowbreak 8154506437\;\allowbreak 7682403433\;\allowbreak 4763948497\;\allowbreak 8540772532\;\allowbreak 1888412017\;\allowbreak 1673819742\;\allowbreak 4892703862\;\allowbreak 6609442060\;\allowbreak 0858369098\;\allowbreak 7124463519\;\allowbreak 3133047210\;\allowbreak 30$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{239}\enspace $(1)\dotstwo4644351$; $(2)\dotstwo2552301$; $(3)\dotstwo9330543$; $(4)\dotstwo6569037$; $(5)\dotstwo9916317$; $(6)\dotstwo7071129$; $(7)\dotstwo7489539$; $(8)\dotstwo2133891$; $(9)\dotstwo4686192$; $(10)\dotstwo4016736$; $(11)\dotstwo0585774$; $(12)\dotstwo0502092$; $(13)\dotstwo7573221$; $(14)\dotstwo5062761$; $(15)\dotstwo7196652$; $(16)\dotstwo1882845$; $(17)\dotstwo5899581$; $(18)\dotstwo6485355$; $(19)\dotstwo6987447$; $(20)\dotstwo4560669$; $(21)\dotstwo9623430$; $(22)\dotstwo6820083$; $(23)\dotstwo8702928$; $(24)\dotstwo4602510$; $(25)\dotstwo1087866$; $(26)\dotstwo8075313$; $(27)\dotstwo2635983$; $(28)\dotstwo2259414$; $(29)\dotstwo9079497$; $(30)\dotstwo7782426$; $(31)\dotstwo2384937$; $(32)\dotstwo3472803$; $(33)\dotstwo1548117$; $(0)\dotstwo0418410$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{241}\enspace $(1)\dotstwo5809128630\;\allowbreak 7053941908\;\allowbreak 7136929460$; $(2)\dotstwo1327800829\;\allowbreak 8755186721\;\allowbreak 9917012448$; $(3)\dotstwo8589211618\;\allowbreak 2572614107\;\allowbreak 8838174273$; $(4)\dotstwo0248962655\;\allowbreak 6016597510\;\allowbreak 3734439834$; $(5)\dotstwo3485477178\;\allowbreak 4232365145\;\allowbreak 2282157676$; $(6)\dotstwo8796680497\;\allowbreak 9253112033\;\allowbreak 1950207468$; $(7)\dotstwo3153526970\;\allowbreak 9543568464\;\allowbreak 7302904564$; $(0)\dotstwo0414937759\;\allowbreak 3360995850\;\allowbreak 6224066390$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{243}\enspace $(1)\dotstwo6748971193\;\allowbreak 4156378600\;\allowbreak 8230452$; $(3)\dotstwo8683127572\;\allowbreak 0164609053\;\allowbreak 4979423$; $(3)\dotstwo4403292181\;\allowbreak 0699588477\;\allowbreak 3662551$; $(4)\dotstwo6213991769\;\allowbreak 5473251028\;\allowbreak 8065843$; $(5)\dotstwo3909465020\;\allowbreak 5761316872\;\allowbreak 4279835$; $(0)\dotstwo0411522633\;\allowbreak 7448559670\;\allowbreak 7818930$\par\smallskip

\par\endgroup

\SourceLeaf{425}%
\begingroup\raggedright\interlinepenalty=10000 
\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{251}\enspace $(1)\dotstwo4223107569\;\allowbreak 7211155378\;\allowbreak 4860557768\;\allowbreak 9243027888\;\allowbreak 4462151394$; $(2)\dotstwo8764940239\;\allowbreak 0438247011\;\allowbreak 9521912350\;\allowbreak 5976095617\;\allowbreak 5298804780$; $(3)\dotstwo2908366533\;\allowbreak 8645418326\;\allowbreak 6932270916\;\allowbreak 3346613545\;\allowbreak 8167330677$; $(4)\dotstwo2828685258\;\allowbreak 9641434262\;\allowbreak 9482071713\;\allowbreak 1474103585\;\allowbreak 6573705179$; $(0)\dotstwo0398406374\;\allowbreak 5019920318\;\allowbreak 7250996015\;\allowbreak 9362549800\;\allowbreak 7968127490$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{257}\enspace $(0)\dotstwo0389105058\;\allowbreak 3657587548\;\allowbreak 6381322957\;\allowbreak 1984435797\;\allowbreak 6653696498\;\allowbreak 0544747081\;\allowbreak 7120622568\;\allowbreak 0933852140\;\allowbreak 0778210116\;\allowbreak 7315175097\;\allowbreak 2762645914\;\allowbreak 3968871595\;\allowbreak 3307392996\;\allowbreak 1089494163\;\allowbreak 4241245136\;\allowbreak 1867704280\;\allowbreak 1556420233\;\allowbreak 4630350194\;\allowbreak 5525291828\;\allowbreak 7937743190\;\allowbreak 6614785992\;\allowbreak 2178988326\;\allowbreak 8482490272\;\allowbreak 3735408560\;\allowbreak 3112840466\;\allowbreak 926070$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{263}\enspace $(0)\dotstwo0380228136\;\allowbreak 8821292775\;\allowbreak 6653992395\;\allowbreak 4372623574\;\allowbreak 1444866920\;\allowbreak 1520912547\;\allowbreak 5285171102\;\allowbreak 6615969581\;\allowbreak 7490494296\;\allowbreak 5779467680\;\allowbreak 6083650190\;\allowbreak 1140684410\;\allowbreak 6463878326\;\allowbreak 9961977186\;\allowbreak 3117870722\;\allowbreak 4334600760\;\allowbreak 4562737642\;\allowbreak 5855513307\;\allowbreak 9847908745\;\allowbreak 2471482889\;\allowbreak 7338403041\;\allowbreak 8250950570\;\allowbreak 3422053231\;\allowbreak 9391634980\;\allowbreak 9885931558\;\allowbreak 9353612167\;\allowbreak 30$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{269}\enspace $(0)\dotstwo0371747211\;\allowbreak 8959107806\;\allowbreak 6914498141\;\allowbreak 2639405204\;\allowbreak 4609665427\;\allowbreak 5092936802\;\allowbreak 9739776951\;\allowbreak 6728624535\;\allowbreak 3159851301\;\allowbreak 1152416356\;\allowbreak 8773234200\;\allowbreak 7434944237\;\allowbreak 9182156133\;\allowbreak 8289962825\;\allowbreak 2788104089\;\allowbreak 2193308550\;\allowbreak 1858736059\;\allowbreak 4795539033\;\allowbreak 4572490706\;\allowbreak 3197026022\;\allowbreak 3048327137\;\allowbreak 5464684014\;\allowbreak 8698884758\;\allowbreak 3643122676\;\allowbreak 5799256505\;\allowbreak 5762081784\;\allowbreak 38661710$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{271}\enspace $(1)\dotstwo22140$; $(2)\dotstwo32841$; $(3)\dotstwo97047$; $(4)\dotstwo82287$; $(5)\dotstwo93726$; $(6)\dotstwo62361$; $(7)\dotstwo74169$; $(8)\dotstwo45018$; $(9)\dotstwo70110$; $(10)\dotstwo20664$; $(11)\dotstwo23985$; $(12)\dotstwo43911$; $(13)\dotstwo63468$; $(14)\dotstwo80811$; $(15)\dotstwo84870$; $(16)\dotstwo09225$; $(17)\dotstwo55350$; $(18)\dotstwo32103$; $(19)\dotstwo92619$; $(20)\dotstwo55719$; $(21)\dotstwo34317$; $(22)\dotstwo05904$; $(23)\dotstwo35424$; $(24)\dotstwo12546$; $(25)\dotstwo75276$; $(26)\dotstwo51660$; $(27)\dotstwo09963$; $(28)\dotstwo59778$; $(29)\dotstwo58671$; $(30)\dotstwo52029$; $(31)\dotstwo12177$; $(32)\dotstwo73062$; $(33)\dotstwo38376$; $(34)\dotstwo30258$; $(35)\dotstwo81549$; $(36)\dotstwo89298$; $(37)\dotstwo35793$; $(38)\dotstwo14760$; $(39)\dotstwo88560$; $(40)\dotstwo31365$; $(41)\dotstwo88191$; $(42)\dotstwo29151$; $(43)\dotstwo74907$; $(44)\dotstwo49446$; $(45)\dotstwo96678$; $(46)\dotstwo80073$; $(47)\dotstwo80442$; $(48)\dotstwo82656$; $(49)\dotstwo95940$; $(50)\dotstwo75645$; $(51)\dotstwo53874$; $(52)\dotstwo23447$; $(53)\dotstwo39483$; $(0)\dotstwo03690$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{277}\enspace $(1)\dotstwo8880866425\;\allowbreak 9927797833\;\allowbreak 9350180505\;\allowbreak 4151624548\;\allowbreak 7364620938\;\allowbreak 6281588447\;\allowbreak 653429602$ $(2)\dotstwo0469314079\;\allowbreak 4223826714\;\allowbreak 8014440433\;\allowbreak 2129963898\;\allowbreak 9169675090\;\allowbreak 2527075812\;\allowbreak 274368231$ $(3)\dotstwo7545126353\;\allowbreak 7906137184\;\allowbreak 1155234657\;\allowbreak 0397111913\;\allowbreak 3574007220\;\allowbreak 2166064981\;\allowbreak 949458483$ $(0)\dotstwo0361010830\;\allowbreak 3249097472\;\allowbreak 9241877256\;\allowbreak 3176895306\;\allowbreak 8592057761\;\allowbreak 7328519855\;\allowbreak 595667870$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{281}\enspace $(1)\dotstwo9217081850\;\allowbreak 5338078291\;\allowbreak 81494661$; $(2)\dotstwo7722419928\;\allowbreak 8256227758\;\allowbreak 00711743$; $(3)\dotstwo7010676156\;\allowbreak 5836298932\;\allowbreak 38434163$; $(4)\dotstwo8576512455\;\allowbreak 5160142348\;\allowbreak 75444839$; $(5)\dotstwo3131672597\;\allowbreak 8647686832\;\allowbreak 74021352$; $(6)\dotstwo9110320284\;\allowbreak 6975088967\;\allowbreak 97153024$; $(7)\dotstwo1957295373\;\allowbreak 6654804270\;\allowbreak 46263345$; $(8)\dotstwo5693950177\;\allowbreak 9359430604\;\allowbreak 98220640$; $(9)\dotstwo7473309608\;\allowbreak 5409252669\;\allowbreak 03914590$; $(0)\dotstwo0355871886\;\allowbreak 1209964412\;\allowbreak 81138790$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{283}\enspace $(1)\dotstwo1519434628\;\allowbreak 9752650176\;\allowbreak 6784452296\;\allowbreak 8197879858\;\allowbreak 6572438162\;\allowbreak 5441696113\;\allowbreak 0742049469\;\allowbreak 9646643109\;\allowbreak 5406360424\;\allowbreak 0282685512\;\allowbreak 3674911660\;\allowbreak 7773851590\;\allowbreak 1060070671\;\allowbreak 3780918727\;\allowbreak 9$ $(0)\dotstwo0353356890\;\allowbreak 4593639575\;\allowbreak 9717314487\;\allowbreak 6325088339\;\allowbreak 2226148409\;\allowbreak 8939929328\;\allowbreak 6219081272\;\allowbreak 0848056537\;\allowbreak 1024734982\;\allowbreak 3321554770\;\allowbreak 3180212014\;\allowbreak 1342756183\;\allowbreak 7455830388\;\allowbreak 6925795053\;\allowbreak 0$\par\smallskip

\par\endgroup

\SourceLeaf{426}%
\begingroup\raggedright\interlinepenalty=10000 
\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{289}\enspace $(0)\dotstwo0346020761\;\allowbreak 2456747404\;\allowbreak 8442906574\;\allowbreak 3944636678\;\allowbreak 2006920415\;\allowbreak 2249134948\;\allowbreak 0968858131\;\allowbreak 4878892733\;\allowbreak 5640138408\;\allowbreak 3044982698\;\allowbreak 9619377162\;\allowbreak 6297577854\;\allowbreak 6712802768\;\allowbreak 1660899653\;\allowbreak 9792387543\;\allowbreak 2525951557\;\allowbreak 0934256055\;\allowbreak 3633217993\;\allowbreak 0795847750\;\allowbreak 8650519031\;\allowbreak 1418685121\;\allowbreak 1072664359\;\allowbreak 8615916955\;\allowbreak 0173010380\;\allowbreak 6228373702\;\allowbreak 4221453287\;\allowbreak 1972318339\;\allowbreak 10$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{293}\enspace $(1)\dotstwo0375426621\;\allowbreak 1604095563\;\allowbreak 1399317406\;\allowbreak 1433447098\;\allowbreak 9761092150\;\allowbreak 1706484641\;\allowbreak 6382252559\;\allowbreak 7269624573\;\allowbreak 3788395904\;\allowbreak 4368600682\;\allowbreak 5938566552\;\allowbreak 9010238907\;\allowbreak 8498293515\;\allowbreak 3583617747\;\allowbreak 440273$ $(0)\dotstwo0341296928\;\allowbreak 3276450511\;\allowbreak 9453924914\;\allowbreak 6757679180\;\allowbreak 8873720136\;\allowbreak 5187713310\;\allowbreak 5802047781\;\allowbreak 5699658703\;\allowbreak 0716723549\;\allowbreak 4880546075\;\allowbreak 0853242320\;\allowbreak 8191126279\;\allowbreak 8634812286\;\allowbreak 6894197952\;\allowbreak 218430$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{307}\enspace $(1)\dotstwo4951140065\;\allowbreak 1465798045\;\allowbreak 6026058631\;\allowbreak 9218241042\;\allowbreak 3452768729\;\allowbreak 6416938110\;\allowbreak 7491856677\;\allowbreak 5244299674\;\allowbreak 2671009771\;\allowbreak 9869706840\;\allowbreak 3908794788\;\allowbreak 2736156351\;\allowbreak 7915309446\;\allowbreak 2540716612\;\allowbreak 3778501628\;\allowbreak 664$ $(0)\dotstwo0325732899\;\allowbreak 0228013029\;\allowbreak 3159609120\;\allowbreak 5211726384\;\allowbreak 3648208469\;\allowbreak 0553745928\;\allowbreak 3387622149\;\allowbreak 8371335504\;\allowbreak 8859934853\;\allowbreak 4201954397\;\allowbreak 3941368078\;\allowbreak 1758957654\;\allowbreak 7231270358\;\allowbreak 3061889250\;\allowbreak 8143322475\;\allowbreak 570$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{311}\enspace $(1)\dotstwo2958199356\;\allowbreak 9131832797\;\allowbreak 4276527331\;\allowbreak 1897106109\;\allowbreak 3247588424\;\allowbreak 4372990353\;\allowbreak 6977491961\;\allowbreak 4147909967\;\allowbreak 8456591639\;\allowbreak 8713826366\;\allowbreak 5594855305\;\allowbreak 4662379421\;\allowbreak 2218649517\;\allowbreak 6848874598\;\allowbreak 0707395498\;\allowbreak 39228$ $(0)\dotstwo0321543408\;\allowbreak 3601286173\;\allowbreak 6334405144\;\allowbreak 6945337620\;\allowbreak 5787781350\;\allowbreak 4823151125\;\allowbreak 4019292604\;\allowbreak 5016077170\;\allowbreak 4180064308\;\allowbreak 6816720257\;\allowbreak 2347266881\;\allowbreak 0289389067\;\allowbreak 5241157556\;\allowbreak 2700964630\;\allowbreak 2250803858\;\allowbreak 52090$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{313}\enspace $(0)\dotstwo0319488817\;\allowbreak 8913738019\;\allowbreak 1693290734\;\allowbreak 8242811501\;\allowbreak 5974440894\;\allowbreak 5686900958\;\allowbreak 4664536741\;\allowbreak 2140575079\;\allowbreak 8722044728\;\allowbreak 4345047923\;\allowbreak 3226837060\;\allowbreak 7028753993\;\allowbreak 6102236421\;\allowbreak 7252396166\;\allowbreak 1341853035\;\allowbreak 1437699680\;\allowbreak 5111821086\;\allowbreak 2619808306\;\allowbreak 7092651757\;\allowbreak 1884984025\;\allowbreak 5591054313\;\allowbreak 0990415335\;\allowbreak 4632587859\;\allowbreak 4249201277\;\allowbreak 9552715654\;\allowbreak 9520766773\;\allowbreak 1629392971\;\allowbreak 2460063897\;\allowbreak 7635782747\;\allowbreak 6038338658\;\allowbreak 1469648562\;\allowbreak 30$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{317}\enspace $(1)\dotstwo2397476340\;\allowbreak 6940063091\;\allowbreak 4826498422\;\allowbreak 7129337539\;\allowbreak 4321766561\;\allowbreak 5141955835\;\allowbreak 9621451104\;\allowbreak 100946372$ $(2)\dotstwo0220820189\;\allowbreak 2744479495\;\allowbreak 2681388012\;\allowbreak 6182965299\;\allowbreak 6845425867\;\allowbreak 5078864353\;\allowbreak 3123028391\;\allowbreak 167192429$ $(3)\dotstwo5678233438\;\allowbreak 4858044164\;\allowbreak 0378548895\;\allowbreak 8990536277\;\allowbreak 6025236593\;\allowbreak 0599369085\;\allowbreak 1735015772\;\allowbreak 870662460$ $(0)\dotstwo0315457413\;\allowbreak 2492113564\;\allowbreak 6687697160\;\allowbreak 8832807570\;\allowbreak 9779179810\;\allowbreak 7255520504\;\allowbreak 7318611987\;\allowbreak 381703470$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{331}\enspace $(1)\dotstwo1178247734\;\allowbreak 1389728096\;\allowbreak 6767371601\;\allowbreak 2084592145\;\allowbreak 0151057401\;\allowbreak 8126888217\;\allowbreak 5226586102\;\allowbreak 7190332326\;\allowbreak 2839879154\;\allowbreak 0785498489\;\allowbreak 4259818731$ $(2)\dotstwo3595166163\;\allowbreak 1419939577\;\allowbreak 0392749244\;\allowbreak 7129909365\;\allowbreak 5589123867\;\allowbreak 0694864048\;\allowbreak 3383685800\;\allowbreak 6042296072\;\allowbreak 5075528700\;\allowbreak 9063444108\;\allowbreak 7613293051$ $(0)\dotstwo0302114803\;\allowbreak 6253776435\;\allowbreak 0453172205\;\allowbreak 4380664652\;\allowbreak 5679758308\;\allowbreak 1570996978\;\allowbreak 8519637462\;\allowbreak 2356495468\;\allowbreak 2779466193\;\allowbreak 3534743202\;\allowbreak 4169184290$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{337}\enspace $(0)\dotstwo0296735905\;\allowbreak 0445103857\;\allowbreak 5667655786\;\allowbreak 3501483679\;\allowbreak 5252225519\;\allowbreak 2878338278\;\allowbreak 9317507418\;\allowbreak 3976261127\;\allowbreak 5964391691\;\allowbreak 3946587537\;\allowbreak 0919881305\;\allowbreak 6379821958\;\allowbreak 4569732937\;\allowbreak 6854599406\;\allowbreak 5281899109\;\allowbreak 7922848664\;\allowbreak 6884272997\;\allowbreak 0326409495\;\allowbreak 5489614243\;\allowbreak 3234421364\;\allowbreak 9851632047\;\allowbreak 4777448071\;\allowbreak 2166172106\;\allowbreak 8249258160\;\allowbreak 2373887240\;\allowbreak 3560830860\;\allowbreak 5341246290\;\allowbreak 8011869436\;\allowbreak 2017804154\;\allowbreak 3026706231\;\allowbreak 4540059347\;\allowbreak 1810089020\;\allowbreak 7715133531\;\allowbreak 157270$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{343.}\enspace $(0)\dotstwo0291545189\;\allowbreak 5043731778\;\allowbreak 4256559766\;\allowbreak 7638483965\;\allowbreak 0145772594\;\allowbreak 7521865889\;\allowbreak 2128279883\;\allowbreak 3819241982\;\allowbreak 5072886297\;\allowbreak 3760932944\;\allowbreak 6064139941\;\allowbreak 6909620991\;\allowbreak 2536443148\;\allowbreak 6880466472\;\allowbreak 3032069970\;\allowbreak 8454810495\;\allowbreak 6268221574\;\allowbreak 3440233236\;\allowbreak 1516034985\;\allowbreak 4227405247\;\allowbreak 8134110787\;\allowbreak 1720116618\;\allowbreak 0758017492\;\allowbreak 7113702623\;\allowbreak 9067055393\;\allowbreak 5860058309\;\allowbreak 0379008746\;\allowbreak 3556851311\;\allowbreak 9533527696\;\allowbreak 7930$\par\smallskip

\par\endgroup

\SourceLeaf{427}%
\begingroup\raggedright\interlinepenalty=10000 
\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{347}\enspace $(1)\dotstwo6023054755\;\allowbreak 0432276657\;\allowbreak 0605187319\;\allowbreak 8847262247\;\allowbreak 8386167146\;\allowbreak 9740634005\;\allowbreak 7636887608\;\allowbreak 0691642651\;\allowbreak 2968299711\;\allowbreak 8155619596\;\allowbreak 5417867435\;\allowbreak 1585014409\;\allowbreak 2219020172\;\allowbreak 9106628242\;\allowbreak 0749279538\;\allowbreak 9048991354\;\allowbreak 4668587896\;\allowbreak 253$ $(0)\dotstwo0288184438\;\allowbreak 0403458213\;\allowbreak 2564841498\;\allowbreak 5590778097\;\allowbreak 9827089337\;\allowbreak 1757925072\;\allowbreak 0461095100\;\allowbreak 8645533141\;\allowbreak 2103746397\;\allowbreak 6945244956\;\allowbreak 7723342939\;\allowbreak 4812680115\;\allowbreak 2737752161\;\allowbreak 3832853025\;\allowbreak 9365994236\;\allowbreak 3112391930\;\allowbreak 8357348703\;\allowbreak 170$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{.349}\enspace $(1)\dotstwo3037249283\;\allowbreak 6676217765\;\allowbreak 0429799426\;\allowbreak 9340974212\;\allowbreak 0343839541\;\allowbreak 5472779369\;\allowbreak 6275071633\;\allowbreak 2378223495\;\allowbreak 7020057306\;\allowbreak 5902578796\;\allowbreak 5616045845\;\allowbreak 272206$ $(2)\dotstwo8194842406\;\allowbreak 8767908309\;\allowbreak 4555873925\;\allowbreak 5014326647\;\allowbreak 5644699140\;\allowbreak 4011461318\;\allowbreak 0515759312\;\allowbreak 3209169054\;\allowbreak 4412607449\;\allowbreak 8567335243\;\allowbreak 5530085959\;\allowbreak 885386$ $(0)\dotstwo0286532951\;\allowbreak 2893982808\;\allowbreak 0229226361\;\allowbreak 0315186246\;\allowbreak 4183381088\;\allowbreak 8252148997\;\allowbreak 1346704871\;\allowbreak 0601719197\;\allowbreak 7077363896\;\allowbreak 8481375358\;\allowbreak 1661891117\;\allowbreak 478510$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{353}\enspace $(1)\dotstwo7932011331\;\allowbreak 4447592067\;\allowbreak 9886685552\;\allowbreak 40$; $(2)\dotstwo2096317280\;\allowbreak 4532577903\;\allowbreak 6827195467\;\allowbreak 42$; $(3)\dotstwo8696883852\;\allowbreak 6912181303\;\allowbreak 1161473087\;\allowbreak 81$; $(4)\dotstwo3512747875\;\allowbreak 3541076487\;\allowbreak 2521246458\;\allowbreak 92$; $(5)\dotstwo8356940509\;\allowbreak 9150141643\;\allowbreak 0594900849\;\allowbreak 85$; $(6)\dotstwo3994334277\;\allowbreak 6203966005\;\allowbreak 6657223796\;\allowbreak 03$; $(7)\dotstwo1841359773\;\allowbreak 3711048158\;\allowbreak 6402266288\;\allowbreak 95$; $(8)\dotstwo1558073654\;\allowbreak 3909348441\;\allowbreak 9263456090\;\allowbreak 65$; $(9)\dotstwo3626062322\;\allowbreak 9461756373\;\allowbreak 9376770538\;\allowbreak 24$; $(10)\dotstwo1529745042\;\allowbreak 4929178470\;\allowbreak 2549575070\;\allowbreak 82$; $(0)\dotstwo0283286118\;\allowbreak 9801699716\;\allowbreak 7138810198\;\allowbreak 30$;\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{359}\enspace $(1)\dotstwo3286908077\;\allowbreak 9944289693\;\allowbreak 5933147632\;\allowbreak 3119777158\;\allowbreak 7743732590\;\allowbreak 5292479108\;\allowbreak 6350974930\;\allowbreak 3621169916\;\allowbreak 4345403899\;\allowbreak 7214484679\;\allowbreak 6657381615\;\allowbreak 5988857938\;\allowbreak 7186629526\;\allowbreak 4623955431\;\allowbreak 7548746518\;\allowbreak 1058485821\;\allowbreak 7270194986\;\allowbreak 072423398$ $(0)\dotstwo0278551532\;\allowbreak 0334261838\;\allowbreak 4401114206\;\allowbreak 1281337047\;\allowbreak 3537604456\;\allowbreak 8245125348\;\allowbreak 1894150417\;\allowbreak 8272980501\;\allowbreak 3927576601\;\allowbreak 6713091922\;\allowbreak 0055710306\;\allowbreak 4066852367\;\allowbreak 6880222841\;\allowbreak 2256267409\;\allowbreak 4707520891\;\allowbreak 3649025069\;\allowbreak 6378830083\;\allowbreak 565459610$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{361}\enspace $(0)\dotstwo0277008310\;\allowbreak 2493074792\;\allowbreak 2437673130\;\allowbreak 1939058171\;\allowbreak 7451523545\;\allowbreak 7063711911\;\allowbreak 3573407202\;\allowbreak 2160664819\;\allowbreak 9445983379\;\allowbreak 5013850415\;\allowbreak 5124653739\;\allowbreak 6121883656\;\allowbreak 5096952908\;\allowbreak 5872576177\;\allowbreak 2853185595\;\allowbreak 5678670360\;\allowbreak 1108033240\;\allowbreak 9972299168\;\allowbreak 9750692520\;\allowbreak 7756232686\;\allowbreak 9806094182\;\allowbreak 8254847645\;\allowbreak 4293628808\;\allowbreak 8642659279\;\allowbreak 7783933518\;\allowbreak 0055401662\;\allowbreak 0498614958\;\allowbreak 4487534626\;\allowbreak 0387811634\;\allowbreak 3490304709\;\allowbreak 1412742382\;\allowbreak 2714681440\;\allowbreak 4432132963\;\allowbreak 9889196675\;\allowbreak 90$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{367}\enspace $(0)\dotstwo0272479564\;\allowbreak 0326975476\;\allowbreak 8392370572\;\allowbreak 2070844686\;\allowbreak 6485013623\;\allowbreak 9782016348\;\allowbreak 7738419618\;\allowbreak 5286103542\;\allowbreak 2343324250\;\allowbreak 6811989100\;\allowbreak 8174386920\;\allowbreak 9809264305\;\allowbreak 1771117166\;\allowbreak 2125340599\;\allowbreak 4550408719\;\allowbreak 3460490463\;\allowbreak 2152588555\;\allowbreak 8583106267\;\allowbreak 0299727520\;\allowbreak 4359673024\;\allowbreak 5231607629\;\allowbreak 4277929155\;\allowbreak 3133514986\;\allowbreak 3760217983\;\allowbreak 6512261580\;\allowbreak 3814713896\;\allowbreak 4577656675\;\allowbreak 7493188010\;\allowbreak 8991825613\;\allowbreak 0790190735\;\allowbreak 6948228882\;\allowbreak 8337874659\;\allowbreak 4005449591\;\allowbreak 2806539509\;\allowbreak 5367847411\;\allowbreak 4441416893\;\allowbreak 732970$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{373}\enspace $(1)\dotstwo1983914209\;\allowbreak 1152815013\;\allowbreak 4048257372\;\allowbreak 6541554959\;\allowbreak 7855227882\;\allowbreak 0375335120\;\allowbreak 6434316353\;\allowbreak 8873994638\;\allowbreak 0697050938\;\allowbreak 3378016085\;\allowbreak 7908847184\;\allowbreak 9865951742\;\allowbreak 6273458445\;\allowbreak 0402144772\;\allowbreak 1179624664\;\allowbreak 8793565683\;\allowbreak 6461126005\;\allowbreak 3619302949\;\allowbreak 061662$ $(0)\dotstwo0268096514\;\allowbreak 7453083109\;\allowbreak 9195710455\;\allowbreak 7640750670\;\allowbreak 2412868632\;\allowbreak 7077747989\;\allowbreak 2761394101\;\allowbreak 8766756032\;\allowbreak 1715817694\;\allowbreak 3699731903\;\allowbreak 4852546916\;\allowbreak 8900804289\;\allowbreak 5442359249\;\allowbreak 3297587131\;\allowbreak 3672922252\;\allowbreak 0107238605\;\allowbreak 8981233243\;\allowbreak 9678284182\;\allowbreak 305630$\par\smallskip

\par\endgroup

\SourceLeaf{428}%
\begingroup\raggedright\interlinepenalty=10000 
\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{379}\enspace $(0)\dotstwo0263852242\;\allowbreak 7440633245\;\allowbreak 3825857519\;\allowbreak 7889182058\;\allowbreak 0474934036\;\allowbreak 9393139841\;\allowbreak 6886543535\;\allowbreak 6200527704\;\allowbreak 4854881266\;\allowbreak 4907651715\;\allowbreak 0395778364\;\allowbreak 1160949868\;\allowbreak 0738786279\;\allowbreak 6833773087\;\allowbreak 0712401055\;\allowbreak 4089709762\;\allowbreak 5329815303\;\allowbreak 4300791556\;\allowbreak 7282321899\;\allowbreak 7361477572\;\allowbreak 5593667546\;\allowbreak 1741424802\;\allowbreak 1108179419\;\allowbreak 5250659630\;\allowbreak 6068601583\;\allowbreak 1134564643\;\allowbreak 7794722955\;\allowbreak 1451187335\;\allowbreak 0923482849\;\allowbreak 6042216358\;\allowbreak 8390501319\;\allowbreak 2612137203\;\allowbreak 1662269129\;\allowbreak 2875989445\;\allowbreak 9102902374\;\allowbreak 6701846965\;\allowbreak 6992084432\;\allowbreak 71767810$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{383}\enspace $(0)\dotstwo0261096605\;\allowbreak 7441253263\;\allowbreak 7075718015\;\allowbreak 6657963446\;\allowbreak 4751958224\;\allowbreak 5430809399\;\allowbreak 4778067885\;\allowbreak 1174934725\;\allowbreak 8485639686\;\allowbreak 6840731070\;\allowbreak 4960835509\;\allowbreak 1383812010\;\allowbreak 4438642297\;\allowbreak 6501305483\;\allowbreak 0287206266\;\allowbreak 3185378590\;\allowbreak 0783289817\;\allowbreak 2323759791\;\allowbreak 1227154046\;\allowbreak 9973890339\;\allowbreak 4255874673\;\allowbreak 6292428198\;\allowbreak 4334203655\;\allowbreak 3524804177\;\allowbreak 5456919060\;\allowbreak 0522193211\;\allowbreak 4882506527\;\allowbreak 4151436031\;\allowbreak 3315926892\;\allowbreak 9503916449\;\allowbreak 0861618798\;\allowbreak 9556135770\;\allowbreak 2349869451\;\allowbreak 6971279373\;\allowbreak 3681462140\;\allowbreak 9921671018\;\allowbreak 2767624020\;\allowbreak 8877284595\;\allowbreak 30$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{389}\enspace $(0)\dotstwo0257069408\;\allowbreak 7403598971\;\allowbreak 7223650385\;\allowbreak 6041131105\;\allowbreak 3984575835\;\allowbreak 4755784061\;\allowbreak 6966580976\;\allowbreak 8637532133\;\allowbreak 6760925449\;\allowbreak 8714652956\;\allowbreak 2982005141\;\allowbreak 3881748071\;\allowbreak 9794344473\;\allowbreak 0077120822\;\allowbreak 6221079691\;\allowbreak 5167095115\;\allowbreak 6812339331\;\allowbreak 6195372750\;\allowbreak 6426735218\;\allowbreak 5089974293\;\allowbreak 0591259640\;\allowbreak 1028277634\;\allowbreak 9614395886\;\allowbreak 8894601542\;\allowbreak 4164524421\;\allowbreak 5938303341\;\allowbreak 9023136246\;\allowbreak 7866323907\;\allowbreak 4550128534\;\allowbreak 7043701799\;\allowbreak 4858611825\;\allowbreak 1928020565\;\allowbreak 5526992287\;\allowbreak 9177377892\;\allowbreak 0308483290\;\allowbreak 4884318766\;\allowbreak 0668380462\;\allowbreak 7249357326\;\allowbreak 47814910$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{397}\enspace $(1)\dotstwo3501259445\;\allowbreak 8438287153\;\allowbreak 6523929471\;\allowbreak 0327455919\;\allowbreak 3954659949\;\allowbreak 6221662468\;\allowbreak 5138539042\;\allowbreak 8211586901\;\allowbreak 7632241813\;\allowbreak 602015113$; $(2)\dotstwo5667506297\;\allowbreak 2292191435\;\allowbreak 7682619647\;\allowbreak 3551637279\;\allowbreak 5969773299\;\allowbreak 7481108312\;\allowbreak 3425692695\;\allowbreak 2141057934\;\allowbreak 5088161209\;\allowbreak 068010075$; $(3)\dotstwo3778337531\;\allowbreak 4861460957\;\allowbreak 1788413098\;\allowbreak 2367758186\;\allowbreak 3979848866\;\allowbreak 4987405541\;\allowbreak 5617128463\;\allowbreak 4760705289\;\allowbreak 6725440806\;\allowbreak 045340050$; $(0)\dotstwo0251889168\;\allowbreak 7657430730\;\allowbreak 4785894206\;\allowbreak 5491183879\;\allowbreak 0931989924\;\allowbreak 4332493702\;\allowbreak 7707808564\;\allowbreak 2317380352\;\allowbreak 6448362720\;\allowbreak 303022670$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{401}\enspace $(1)\dotstwo7381546134\;\allowbreak 6633416458\;\allowbreak 8528678304\;\allowbreak 2394014962\;\allowbreak 5935162094\;\allowbreak 7630922693\;\allowbreak 2668329177\;\allowbreak 0573566084\;\allowbreak 7880299251\;\allowbreak 8703241895\;\allowbreak 2618453865\;\allowbreak 3366583541\;\allowbreak 1471321695\;\allowbreak 7605985037\;\allowbreak 4064837905\;\allowbreak 2369077306\;\allowbreak 7331670822\;\allowbreak 9426433915\;\allowbreak 2119700748\;\allowbreak 1296758104$ $(0)\dotstwo0249376558\;\allowbreak 6034912718\;\allowbreak 2044887780\;\allowbreak 5486284289\;\allowbreak 2768079800\;\allowbreak 4987531172\;\allowbreak 0698254364\;\allowbreak 0897755610\;\allowbreak 9725685785\;\allowbreak 5361596009\;\allowbreak 9750623441\;\allowbreak 3965087281\;\allowbreak 7955112219\;\allowbreak 4513715710\;\allowbreak 7231920199\;\allowbreak 5012468827\;\allowbreak 9301745635\;\allowbreak 9102244389\;\allowbreak 0274314214\;\allowbreak 4638403990$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{409}\enspace $(1)\dotstwo2542787286\;\allowbreak 0635696821\;\allowbreak 5158924205\;\allowbreak 3789731051\;\allowbreak 3447432762\;\allowbreak 8361858190\;\allowbreak 7090464547\;\allowbreak 6772616136\;\allowbreak 9193154034\;\allowbreak 2298288508\;\allowbreak 5574572127\;\allowbreak 1393643031\;\allowbreak 7848410757\;\allowbreak 9462102689\;\allowbreak 4865525672\;\allowbreak 3716381418\;\allowbreak 0929095354\;\allowbreak 5232273838\;\allowbreak 6308068459\;\allowbreak 6577017114\;\allowbreak 9144$ $(0)\dotstwo0244498777\;\allowbreak 5061124694\;\allowbreak 3765281173\;\allowbreak 5941320293\;\allowbreak 3985330073\;\allowbreak 3496332518\;\allowbreak 3374083129\;\allowbreak 5843520782\;\allowbreak 3960880195\;\allowbreak 5990220048\;\allowbreak 8997555012\;\allowbreak 2249388753\;\allowbreak 0562347188\;\allowbreak 2640586797\;\allowbreak 0660146699\;\allowbreak 2665036674\;\allowbreak 8166259168\;\allowbreak 7041564792\;\allowbreak 1760391198\;\allowbreak 0440097799\;\allowbreak 5110$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{419}\enspace $(0)\dotstwo0238663484\;\allowbreak 4868735083\;\allowbreak 5322195704\;\allowbreak 0572792362\;\allowbreak 7684964200\;\allowbreak 4773269689\;\allowbreak 7374701670\;\allowbreak 6443914081\;\allowbreak 1455847255\;\allowbreak 3699284009\;\allowbreak 5465393794\;\allowbreak 7494033412\;\allowbreak 8878281622\;\allowbreak 9116945107\;\allowbreak 3985680190\;\allowbreak 9307875894\;\allowbreak 9880668257\;\allowbreak 7565632458\;\allowbreak 2338902147\;\allowbreak 9713603818\;\allowbreak 6157517899\;\allowbreak 7613365155\;\allowbreak 1312649164\;\allowbreak 6778042959\;\allowbreak 4272076372\;\allowbreak 3150357995\;\allowbreak 2267303102\;\allowbreak 6252983293\;\allowbreak 5560859188\;\allowbreak 5441527446\;\allowbreak 3007159904\;\allowbreak 5346062052\;\allowbreak 5059665871\;\allowbreak 1217183770\;\allowbreak 8830548926\;\allowbreak 0143198090\;\allowbreak 6921241050\;\allowbreak 1183317422\;\allowbreak 4343675417\;\allowbreak 6610978520\;\allowbreak 2863961813\;\allowbreak 84248210$\par\smallskip

\par\endgroup

\SourceLeaf{429}%
\begingroup\raggedright\interlinepenalty=10000 
\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{421}\enspace $(1)\dotstwo2826603325\;\allowbreak 4156769596\;\allowbreak 1995249406\;\allowbreak 1757719714\;\allowbreak \mathord{.}9643705463\;\allowbreak 1828978622\;\allowbreak 3277909738\;\allowbreak 7173396674\;\allowbreak 5843230403\;\allowbreak 8004750593\;\allowbreak 8242280285\;\allowbreak 0356294536\;\allowbreak 8171021377\;\allowbreak 6722090261$ $(2)\dotstwo2636579572\;\allowbreak 4465558194\;\allowbreak 7743467933\;\allowbreak 4916864608\;\allowbreak 0760095011\;\allowbreak 8764845605\;\allowbreak 7007125890\;\allowbreak 7363420427\;\allowbreak 5534441805\;\allowbreak 2256532066\;\allowbreak 5083135391\;\allowbreak 9239904988\;\allowbreak 1235154394\;\allowbreak 2992874109$ $(0)\dotstwo0237529691\;\allowbreak 2114014251\;\allowbreak 7814726840\;\allowbreak 8551068883\;\allowbreak 6104513064\;\allowbreak 1330166270\;\allowbreak 7838479809\;\allowbreak 9762470308\;\allowbreak 7885985748\;\allowbreak 2185273159\;\allowbreak 1448931116\;\allowbreak 3895486935\;\allowbreak 8669833729\;\allowbreak 2161520190$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{431}\enspace $(1)\dotstwo4872389791\;\allowbreak 1832946635\;\allowbreak 7308584686\;\allowbreak 7749419953\;\allowbreak 5962877030\;\allowbreak 1624129930\;\allowbreak 3944315545\;\allowbreak 2436194895\;\allowbreak 5916473317\;\allowbreak 8654292343\;\allowbreak 3874709976\;\allowbreak 7981438515\;\allowbreak 0812064965\;\allowbreak 1972197772\;\allowbreak 6218097447\;\allowbreak 7958236658\;\allowbreak 9327146171\;\allowbreak 6937354988\;\allowbreak 3990719257\;\allowbreak 5406032482\;\allowbreak 5986078886\;\allowbreak 31090$ $(0)\dotstwo0232018561\;\allowbreak 4849187935\;\allowbreak 0348027842\;\allowbreak 2273781902\;\allowbreak 5522041763\;\allowbreak 3410672853\;\allowbreak 8283062645\;\allowbreak 0116009280\;\allowbreak 7424593967\;\allowbreak 5174013921\;\allowbreak 1136890951\;\allowbreak 2761020881\;\allowbreak 6705336426\;\allowbreak 9141531322\;\allowbreak 5058004640\;\allowbreak 3712296983\;\allowbreak 7587006960\;\allowbreak 5568445475\;\allowbreak 6380510440\;\allowbreak 8352668213\;\allowbreak 4570765661\;\allowbreak 25290$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{433}\enspace $(0)\dotstwo0230946882\;\allowbreak 2170900692\;\allowbreak 8406466512\;\allowbreak 7020785219\;\allowbreak 3995381062\;\allowbreak 3556581986\;\allowbreak 1431870669\;\allowbreak 7459584295\;\allowbreak 6120092378\;\allowbreak 7528868360\;\allowbreak 2771362586\;\allowbreak 6050808314\;\allowbreak 0877598152\;\allowbreak 4249422632\;\allowbreak 7944572748\;\allowbreak 2678983833\;\allowbreak 7182448036\;\allowbreak 9515011547\;\allowbreak 3441108545\;\allowbreak 0346420323\;\allowbreak 3256351039\;\allowbreak 2609699769\;\allowbreak 0531177829\;\allowbreak 0993071593\;\allowbreak 5334872979\;\allowbreak 2147806004\;\allowbreak 6189376443\;\allowbreak 4180138568\;\allowbreak 1293302540\;\allowbreak 4157043879\;\allowbreak 9076212471\;\allowbreak 1316397228\;\allowbreak 6374133949\;\allowbreak 1916859122\;\allowbreak 4018475750\;\allowbreak 5773672055\;\allowbreak 4272517321\;\allowbreak 0161662817\;\allowbreak 5519630484\;\allowbreak 9884526558\;\allowbreak 8914549653\;\allowbreak 5796766743\;\allowbreak 6489607390\;\allowbreak 30$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{439}\enspace $(1)\dotstwo4920273348\;\allowbreak 5193621867\;\allowbreak 8815489749\;\allowbreak 4305239179\;\allowbreak 9544419134\;\allowbreak 3963553530\;\allowbreak 7517084282\;\allowbreak 4601366742\;\allowbreak 5968109339\;\allowbreak 4077448747\;\allowbreak 1526195899\;\allowbreak 7722095671\;\allowbreak 9817767653\;\allowbreak 7585421412\;\allowbreak 3006833712\;\allowbreak 9840546697\;\allowbreak 0387243735\;\allowbreak 7630979498\;\allowbreak 8610478359\;\allowbreak 9088838268\;\allowbreak 7927107061\;\allowbreak 503416856$ $(0)\dotstwo0227790432\;\allowbreak 8018223234\;\allowbreak 6241457858\;\allowbreak 7699316628\;\allowbreak 7015945330\;\allowbreak 2961275626\;\allowbreak 4236902050\;\allowbreak 1138952164\;\allowbreak 0091116173\;\allowbreak 1207289293\;\allowbreak 8496583143\;\allowbreak 5079726651\;\allowbreak 4806378132\;\allowbreak 1184510250\;\allowbreak 5694760820\;\allowbreak 0455580865\;\allowbreak 6036446469\;\allowbreak 2482915717\;\allowbreak 5398633257\;\allowbreak 4031890660\;\allowbreak 5922551252\;\allowbreak 847380410$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{443}\enspace $(1)\dotstwo4176072234\;\allowbreak 7629796839\;\allowbreak 7291196388\;\allowbreak 2618510158\;\allowbreak 0135440180\;\allowbreak 5869574492\;\allowbreak 0993227990\;\allowbreak 9706546275\;\allowbreak 3950338600\;\allowbreak 4514672686\;\allowbreak 2302483069\;\allowbreak 9774266365\;\allowbreak 6884875846\;\allowbreak 5011286681\;\allowbreak 7155756207\;\allowbreak 6749435665\;\allowbreak 9142212189\;\allowbreak 6162528216\;\allowbreak 7042889390\;\allowbreak 5191873589\;\allowbreak 1647855530\;\allowbreak 4740406320\;\allowbreak 5$ $(0)\dotstwo0225733634\;\allowbreak 3115124153\;\allowbreak 4988713318\;\allowbreak 2844243792\;\allowbreak 3250564334\;\allowbreak 0857787810\;\allowbreak 3837471783\;\allowbreak 2957110609\;\allowbreak 4808126410\;\allowbreak 8352144469\;\allowbreak 5259593679\;\allowbreak 4582392776\;\allowbreak 5237020316\;\allowbreak 0270880361\;\allowbreak 1738148984\;\allowbreak 1986455981\;\allowbreak 9413092550\;\allowbreak 7900677200\;\allowbreak 9029345372\;\allowbreak 4604966139\;\allowbreak 9548532731\;\allowbreak 3769751693\;\allowbreak 0$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{449}\enspace $(1)\dotstwo7572383073\;\allowbreak 4966592427\;\allowbreak 6169265033\;\allowbreak 40$; $(2)\dotstwo7461024498\;\allowbreak 8864142538\;\allowbreak 9755011135\;\allowbreak 85$; $(3)\dotstwo3674832962\;\allowbreak 1380846325\;\allowbreak 1670378619\;\allowbreak 15$; $(4)\dotstwo4944320712\;\allowbreak 6948775055\;\allowbreak 6792873051\;\allowbreak 22$; $(5)\dotstwo8106904231\;\allowbreak 6258351893\;\allowbreak 0957683741\;\allowbreak 64$; $(6)\dotstwo5634743875\;\allowbreak 2783964365\;\allowbreak 2561247216\;\allowbreak 03$; $(7)\dotstwo1581291759\;\allowbreak 4654788418\;\allowbreak 7082405345\;\allowbreak 21$; $(8)\dotstwo3763919821\;\allowbreak 8262806236\;\allowbreak 0801781737\;\allowbreak 19$; $(9)\dotstwo7973273942\;\allowbreak 0935412026\;\allowbreak 7260579064\;\allowbreak 58$; $(10)\dotstwo1091314031\;\allowbreak 1804008908\;\allowbreak 6859688195\;\allowbreak 99$; $(11)\dotstwo7104677060\;\allowbreak 1336302895\;\allowbreak 3229398663\;\allowbreak 69$; $(12)\dotstwo1559020044\;\allowbreak 5434298440\;\allowbreak 9799554565\;\allowbreak 70$; $(13)\dotstwo3006681514\;\allowbreak 4766146993\;\allowbreak 3184855233\;\allowbreak 85$; $(0)\dotstwo0222717149\;\allowbreak 2204899777\;\allowbreak 2828507795\;\allowbreak 10$\par\smallskip

\par\endgroup

\SourceLeaf{430}%
\begingroup\raggedright\interlinepenalty=10000 
\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{457}\enspace $(1)\dotstwo7768052516\;\allowbreak 4113785557\;\allowbreak 9868708971\;\allowbreak 5536105032\;\allowbreak 8227571115\;\allowbreak 9737417943\;\allowbreak 1072210065\;\allowbreak 6455142231\;\allowbreak 9474835886\;\allowbreak 2144420131\;\allowbreak 2910284463\;\allowbreak 8949671772\;\allowbreak 4288840262\;\allowbreak 5820568927\;\allowbreak 7899343544\;\allowbreak 85$ $(2)\dotstwo0765864332\;\allowbreak 6039387308\;\allowbreak 5339168490\;\allowbreak 1531728665\;\allowbreak 2078774617\;\allowbreak 0678336980\;\allowbreak 3063457330\;\allowbreak 4157549234\;\allowbreak 1356673960\;\allowbreak 6126914660\;\allowbreak 8315098468\;\allowbreak 2713347921\;\allowbreak 2253829321\;\allowbreak 6630196936\;\allowbreak 5426695842\;\allowbreak 45$ $(0)\dotstwo0218818380\;\allowbreak 7439824945\;\allowbreak 2954048140\;\allowbreak 0437636761\;\allowbreak 4879649890\;\allowbreak 5908096280\;\allowbreak 0875273522\;\allowbreak 9759299781\;\allowbreak 1816192560\;\allowbreak 1750547045\;\allowbreak 9518599562\;\allowbreak 3632385120\;\allowbreak 3501094091\;\allowbreak 9037199124\;\allowbreak 7264770240\;\allowbreak 70$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{461}\enspace $(0)\dotstwo0216919739\;\allowbreak 6963123644\;\allowbreak 2516268980\;\allowbreak \mathord{.}4772234273\;\allowbreak 3188720173\;\allowbreak 5357917570\;\allowbreak 4989154013\;\allowbreak 0151843817\;\allowbreak 7874186550\;\allowbreak 9761388286\;\allowbreak 3340563991\;\allowbreak 3232104121\;\allowbreak 4750542299\;\allowbreak 3492407809\;\allowbreak 1106290672\;\allowbreak 4511930585\;\allowbreak 6832971800\;\allowbreak 4338394793\;\allowbreak 9262472885\;\allowbreak 0325379609\;\allowbreak 5444685466\;\allowbreak 3774403470\;\allowbreak 7158351409\;\allowbreak 9783080260\;\allowbreak 3036876355\;\allowbreak 7483731019\;\allowbreak 5227765726\;\allowbreak 6811279826\;\allowbreak 4642082429\;\allowbreak 5010845986\;\allowbreak 9848156182\;\allowbreak 2125813449\;\allowbreak 0238611713\;\allowbreak 6659436008\;\allowbreak 6767895878\;\allowbreak 5249457700\;\allowbreak 6507592190\;\allowbreak 8893709327\;\allowbreak 5488069414\;\allowbreak 3167028199\;\allowbreak 5661605206\;\allowbreak 0737527114\;\allowbreak 9674620390\;\allowbreak 4555314533\;\allowbreak 6225596529\;\allowbreak 2841648590$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{463}\enspace $(1)\dotstwo7580993520\;\allowbreak 5183585313\;\allowbreak 1749460043\;\allowbreak 1965442764\;\allowbreak 5788336933\;\allowbreak 0453563714\;\allowbreak 9028077753\;\allowbreak 7796976241\;\allowbreak 9006479481\;\allowbreak 6414686825\;\allowbreak 0539956803\;\allowbreak 4557235421\;\allowbreak 1663066954\;\allowbreak 6436285097\;\allowbreak 1922246220\;\allowbreak 3023$ $(2)\dotstwo9092872570\;\allowbreak 1943844492\;\allowbreak 4406047516\;\allowbreak 1987041036\;\allowbreak 7170626349\;\allowbreak 8920086393\;\allowbreak 0885529157\;\allowbreak 6673866090\;\allowbreak 7127429805\;\allowbreak 6155507559\;\allowbreak 3952483801\;\allowbreak 2958963282\;\allowbreak 9373650107\;\allowbreak 9913606911\;\allowbreak 4470842332\;\allowbreak 6133$ $(0)\dotstwo0215982721\;\allowbreak 3822894168\;\allowbreak 4665226781\;\allowbreak 8574514038\;\allowbreak 8768898488\;\allowbreak 1209503239\;\allowbreak 7408207343\;\allowbreak 4125269978\;\allowbreak 4017278617\;\allowbreak 7105831533\;\allowbreak 4773218142\;\allowbreak 5485961123\;\allowbreak 1101511879\;\allowbreak 0496760259\;\allowbreak 1792656587\;\allowbreak 4730$\par\smallskip

\par\begingroup\small\setlength{\arraycolsep}{1.4pt}
\[\left[\begin{array}{l*{18}{r}}
\text{Teiler . . . . . . } & 3 & 9 & 11 & 13 & 27 & 31 & 37 & 41 & 43 & 53 & 67 & 71 & 73 & 79 & 81 & 83 & 89 & 101\\
\text{Primitive Wurzel . .} & 2 & 2 & 2 & 6 & 2 & 17 & 5 & 6 & 28 & 26 & 12 & 62 & 5 & 29 & 11 & 50 & 30 & 2
\end{array}\right.\]
\endgroup

\par\begingroup\small\setlength{\arraycolsep}{1.4pt}
\[\begin{array}{l*{15}{r}}
\text{Teiler . . . . . } & 103 & 107 & 121 & 127 & 137 & 139 & 151 & 157 & 163 & 169 & 173 & 191 & 197 & 199 & 211\\
\text{Primitive Wurzel . .} & 6 & 63 & 35 & 106 & 12 & 92 & 114 & 18 & 70 & 137 & 82 & 157 & 73 & 127 & 7
\end{array}\]
\endgroup

\par\begingroup\small\setlength{\arraycolsep}{1.4pt}
\[\begin{array}{l*{15}{r}}
\text{Teiler . . . . . } & 227 & 239 & 241 & 243 & 251 & 271 & 277 & 281 & 283 & 293 & 307 & 311 & 317 & 331 & 347\\
\text{Primitive Wurzel . .} & 163 & 35 & 14 & 65 & 111 & 6 & 80 & 54 & 259 & 89 & 138 & 258 & 71 & 37 & 125
\end{array}\]
\endgroup

\par\begingroup\small\setlength{\arraycolsep}{1.4pt}
\[\left.\begin{array}{l*{14}{r}}
\text{Teiler . . . . . } & 349 & 353 & 359 & 373 & 397 & 401 & 409 & 421 & 431 & 439 & 443 & 449 & 457 & 463\\
\text{Primitive Wurzel . .} & 220 & 28 & 299 & 82 & 133 & 190 & 174 & 54 & 21 & 285 & 240 & 34 & 264 & 174
\end{array}\right]\]
\endgroup

\par\endgroup

\SourceLeaf{431}%
\begingroup\raggedright\interlinepenalty=10000 
\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{467}\enspace $2141327623\;\allowbreak 1263383297\;\allowbreak 6445396145\;\allowbreak 6102783725\;\allowbreak 9100642398\;\allowbreak 2869379014\;\allowbreak 9892933618\;\allowbreak 8436830835\;\allowbreak 1177730192\;\allowbreak 7194860813\;\allowbreak 7044967880\;\allowbreak 0856531049\;\allowbreak 2505353319\;\allowbreak 0578158458\;\allowbreak 2441113490\;\allowbreak 3640256959\;\allowbreak 3147751605\;\allowbreak 9957173447\;\allowbreak 5374732334\;\allowbreak 0471092077\;\allowbreak 0877944325\;\allowbreak 4817987152\;\allowbreak 0342612419\;\allowbreak 700\underline{2141327}\quad\mathinner{.\,.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{479}\enspace $2087682672\;\allowbreak 2338204592\;\allowbreak 9018789144\;\allowbreak 0501043841\;\allowbreak 3361169102\;\allowbreak 2964509394\;\allowbreak 5720250521\;\allowbreak 9206680584\;\allowbreak 5511482254\;\allowbreak 6972860125\;\allowbreak 2609603340\;\allowbreak 2922755741\;\allowbreak 1273486430\;\allowbreak 0626304801\;\allowbreak 6701461377\;\allowbreak 8705636743\;\allowbreak 2150313152\;\allowbreak 4008350730\;\allowbreak 6889352818\;\allowbreak 3716075156\;\allowbreak 5762004175\;\allowbreak 3653444676\;\allowbreak 4091858037\;\allowbreak 578288100\underline{2}\quad\mathinner{.\,.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{487}\enspace $2053388090\;\allowbreak 3490759753\;\allowbreak 5934291581\;\allowbreak 1088295687\;\allowbreak 8850102669\;\allowbreak 4045174537\;\allowbreak 9876796714\;\allowbreak 5790554414\;\allowbreak 7843942505\;\allowbreak 1334702258\;\allowbreak 7268993839\;\allowbreak 8357289527\;\allowbreak 7207392197\;\allowbreak 1252566735\;\allowbreak 1129363449\;\allowbreak 6919917864\;\allowbreak 4763860369\;\allowbreak 6098562628\;\allowbreak 3367556468\;\allowbreak 1724845995\;\allowbreak 8932238193\;\allowbreak 0184804928\;\allowbreak 1314163377\;\allowbreak 8234086242\;\allowbreak 2997946611\;\allowbreak 9096509240\;\allowbreak 2464065708\;\allowbreak 4188911704\;\allowbreak 3121149897\;\allowbreak 3305954825\;\allowbreak 4620123203\;\allowbreak 2854209445\;\allowbreak 5852156057\;\allowbreak 4948665297\;\allowbreak 7412731006\;\allowbreak 1601642710\;\allowbreak 4722792607\;\allowbreak 8028747433\;\allowbreak 2648870636\;\allowbreak 5503080082\;\allowbreak 1355236139\;\allowbreak 6303901437\;\allowbreak 3716632443\;\allowbreak 5318275154\;\allowbreak 0041067761\;\allowbreak 8069815195\;\allowbreak 0718685831\;\allowbreak 6221765913\;\allowbreak 757700\underline{2053}\quad\mathinner{.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{491}\enspace $2036659877\;\allowbreak 8004073319\;\allowbreak 7556008146\;\allowbreak 6395112016\;\allowbreak 2932790224\;\allowbreak 0325865580\;\allowbreak 4480651731\;\allowbreak 1608961303\;\allowbreak 4623217922\;\allowbreak 6069246435\;\allowbreak 8452138492\;\allowbreak 8716904276\;\allowbreak 9857433808\;\allowbreak 5539714867\;\allowbreak 6171079429\;\allowbreak 7352342158\;\allowbreak 8594704684\;\allowbreak 3177189409\;\allowbreak 3686354378\;\allowbreak 8187372708\;\allowbreak 7576374745\;\allowbreak 4175152749\;\allowbreak 4908350305\;\allowbreak 4989816700\;\allowbreak 6109979633\;\allowbreak 4012219959\;\allowbreak 2668024439\;\allowbreak 9185336048\;\allowbreak 8798370672\;\allowbreak 0977596741\;\allowbreak 3441955193\;\allowbreak 4826883910\;\allowbreak 3869653767\;\allowbreak 8207739307\;\allowbreak 5356415478\;\allowbreak 6150712830\;\allowbreak 9572301425\;\allowbreak 6619144602\;\allowbreak 8513238289\;\allowbreak 2057026476\;\allowbreak 5784114052\;\allowbreak 9531568228\;\allowbreak 1059063136\;\allowbreak 4562118126\;\allowbreak 2729124236\;\allowbreak 2525458248\;\allowbreak 4725050916\;\allowbreak 4969450101\;\allowbreak 8329938900\quad\mathinner{.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{499}\enspace $2004008016\;\allowbreak 0320641282\;\allowbreak 5651302605\;\allowbreak 2104208416\;\allowbreak 8336673346\;\allowbreak 6933867735\;\allowbreak 4709418837\;\allowbreak 6753507014\;\allowbreak 0280561122\;\allowbreak 2444889779\;\allowbreak 5591182364\;\allowbreak 7294589178\;\allowbreak 3567134268\;\allowbreak 5370741482\;\allowbreak 9659318637\;\allowbreak 2745490981\;\allowbreak 9639278557\;\allowbreak 1142284569\;\allowbreak 1382765531\;\allowbreak 0621242484\;\allowbreak 9699398797\;\allowbreak 5951903807\;\allowbreak 6152304609\;\allowbreak 2184368737\;\allowbreak 4749498997\;\allowbreak 9959919839\;\allowbreak 6793587174\;\allowbreak 3486973947\;\allowbreak 8957915831\;\allowbreak 6633266533\;\allowbreak 0661322645\;\allowbreak 2905811623\;\allowbreak 2464929859\;\allowbreak 7194388777\;\allowbreak 5551102204\;\allowbreak 4088176352\;\allowbreak 7054108216\;\allowbreak 4328657314\;\allowbreak 6292585170\;\allowbreak 3406813627\;\allowbreak 2545090180\;\allowbreak 3607214428\;\allowbreak 8577154308\;\allowbreak 6172344689\;\allowbreak 3787575150\;\allowbreak 3006012024\;\allowbreak 0480961923\;\allowbreak 8476953907\;\allowbreak 8156312625\;\allowbreak 2505010020\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{503}\enspace $1988071570\;\allowbreak 5765407554\;\allowbreak 6719681908\;\allowbreak 5487077534\;\allowbreak 7912524850\;\allowbreak 8946322067\;\allowbreak 5944333996\;\allowbreak 0238568588\;\allowbreak 4691848906\;\allowbreak 5606361829\;\allowbreak 0258449304\;\allowbreak 1749502982\;\allowbreak 1073558648\;\allowbreak 1113320079\;\allowbreak 5228628230\;\allowbreak 6163021868\;\allowbreak 7872763419\;\allowbreak 4831013916\;\allowbreak 5009940357\;\allowbreak 8528827037\;\allowbreak 7733598409\;\allowbreak 5427435387\;\allowbreak 6739562624\;\allowbreak 2544731610\;\allowbreak 3379721669\;\allowbreak 9801192842\;\allowbreak 9423459244\;\allowbreak 5328031809\;\allowbreak 1451292246\;\allowbreak 5208747514\;\allowbreak 9105367793\;\allowbreak 2405566600\;\allowbreak 3976143141\;\allowbreak 1530815109\;\allowbreak 3439363817\;\allowbreak 0974155069\;\allowbreak 5825049701\;\allowbreak 7892644135\;\allowbreak 1888667992\;\allowbreak 0477137176\;\allowbreak 9383697813\;\allowbreak 1212723658\;\allowbreak 0516898608\;\allowbreak 3499005964\;\allowbreak 2147117296\;\allowbreak 2226640159\;\allowbreak 0457256461\;\allowbreak 2326043737\;\allowbreak 5745526838\;\allowbreak 9662027833\;\allowbreak 00\underline{19880715}\quad\mathinner{.\,.\,.\,.\,.}$\par\smallskip

\par\endgroup

\SourceLeaf{432}%
\begingroup\raggedright\interlinepenalty=10000 
\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{509}\enspace $1964636542\;\allowbreak 2396856581\;\allowbreak 5324165029\;\allowbreak 4695481335\;\allowbreak 9528487229\;\allowbreak 8624754420\;\allowbreak 4322200392\;\allowbreak 9273084479\;\allowbreak 3713163064\;\allowbreak 8330058939\;\allowbreak 0962671905\;\allowbreak 6974459724\;\allowbreak 9508840864\;\allowbreak 4400785854\;\allowbreak 6168958742\;\allowbreak 6326129666\;\allowbreak 0117878192\;\allowbreak 5343811394\;\allowbreak 8919449901\;\allowbreak 7681728880\;\allowbreak 1571709233\;\allowbreak 7917485265\;\allowbreak 2259332023\;\allowbreak 5756385068\;\allowbreak 7622789783\;\allowbreak 8899803536\;\allowbreak 3457760314\;\allowbreak 3418467583\;\allowbreak 4970530451\;\allowbreak 8664047151\;\allowbreak 2770137524\;\allowbreak 5579567779\;\allowbreak 9607072691\;\allowbreak 5520628683\;\allowbreak 6935166994\;\allowbreak 1060903732\;\allowbreak 8094302554\;\allowbreak 0275049115\;\allowbreak 9135559921\;\allowbreak 4145383104\;\allowbreak 1257367387\;\allowbreak 0333988212\;\allowbreak 1807465618\;\allowbreak 8605108055\;\allowbreak 0098231827\;\allowbreak 1119842829\;\allowbreak 0766208251\;\allowbreak 4734774066\;\allowbreak 7976424361\;\allowbreak 4931237721\;\allowbreak 02161100\underline{19}\quad\mathinner{.\,.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{521}\enspace $1919385796\;\allowbreak 5451055662\;\allowbreak 1880998080\;\allowbreak 6142034548\;\allowbreak 9443378119\;\allowbreak 00\underline{19}19\underline{3857}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{523}\enspace $1912045889\;\allowbreak 1013384321\;\allowbreak 2237093690\;\allowbreak 2485659655\;\allowbreak 8317399617\;\allowbreak 5908221797\;\allowbreak 3231357552\;\allowbreak 5812619502\;\allowbreak 8680688336\;\allowbreak 5200764818\;\allowbreak 3556405353\;\allowbreak 7284894837\;\allowbreak 4760994263\;\allowbreak 8623326959\;\allowbreak 8470363288\;\allowbreak 7189292543\;\allowbreak 0210325047\;\allowbreak 8011472275\;\allowbreak 3346080305\;\allowbreak 9273422562\;\allowbreak 1414913957\;\allowbreak 9349904397\;\allowbreak 7055449330\;\allowbreak 7839388145\;\allowbreak 3154875717\;\allowbreak 0172084130\;\allowbreak 0\underline{191204588}\quad\mathinner{.\,.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{529}\enspace $1890359168\;\allowbreak 2419659735\;\allowbreak 3497164461\;\allowbreak 2476370510\;\allowbreak 3969754253\;\allowbreak 3081285444\;\allowbreak 2344045368\;\allowbreak 6200378071\;\allowbreak 8336483931\;\allowbreak 9470699432\;\allowbreak 8922495274\;\allowbreak 1020793950\;\allowbreak 8506616257\;\allowbreak 0888468809\;\allowbreak 0737240075\;\allowbreak 6143667296\;\allowbreak 7863894139\;\allowbreak 8865784499\;\allowbreak 0548204158\;\allowbreak 7901701323\;\allowbreak 2514177693\;\allowbreak 7618147448\;\allowbreak 0151228733\;\allowbreak 4593572778\;\allowbreak 8279773156\;\allowbreak 8998109640\;\allowbreak 8317580340\;\allowbreak 2646502835\;\allowbreak 5387523629\;\allowbreak 4896030245\;\allowbreak 7466918714\;\allowbreak 5557655954\;\allowbreak 6313799621\;\allowbreak 9281663516\;\allowbreak 0680529300\;\allowbreak 5671077504\;\allowbreak 7258979206\;\allowbreak 0491493383\;\allowbreak 7429111531\;\allowbreak 1909262759\;\allowbreak 9243856332\;\allowbreak 7032136105\;\allowbreak 8601134215\;\allowbreak 5009451795\;\allowbreak 8412098298\;\allowbreak 6767485822\;\allowbreak 3062381852\;\allowbreak 5519848771\;\allowbreak 2665406427\;\allowbreak 2211720226\;\allowbreak 843100\underline{1890}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{541}\enspace $1848428835\;\allowbreak 4898336414\;\allowbreak 0480591497\;\allowbreak 2273567467\;\allowbreak 6524953789\;\allowbreak 2791127541\;\allowbreak 5896487985\;\allowbreak 2125693160\;\allowbreak 8133086876\;\allowbreak 1552680221\;\allowbreak 8114602587\;\allowbreak 8003696857\;\allowbreak 6709796672\;\allowbreak 8280961182\;\allowbreak 9944547134\;\allowbreak 9353049907\;\allowbreak 5785582255\;\allowbreak 0831792975\;\allowbreak 9704251386\;\allowbreak 3216266173\;\allowbreak 7523105360\;\allowbreak 4436229205\;\allowbreak 1756007393\;\allowbreak 7153419593\;\allowbreak 3456561922\;\allowbreak 3659889094\;\allowbreak 2698706099\;\allowbreak 8151571164\;\allowbreak 5101663385\;\allowbreak 9519408502\;\allowbreak 7726432532\;\allowbreak 3475046210\;\allowbreak 7208872458\;\allowbreak 4103512014\;\allowbreak 7874306839\;\allowbreak 1866913123\;\allowbreak 8447319778\;\allowbreak 1885397412\;\allowbreak 1996303142\;\allowbreak 3290203327\;\allowbreak 1719038817\;\allowbreak 0055452865\;\allowbreak 0646950092\;\allowbreak 4214417744\;\allowbreak 9168207024\;\allowbreak 0295748613\;\allowbreak 6783733826\;\allowbreak 2476894639\;\allowbreak 5563770794\;\allowbreak 8243992606\;\allowbreak 2846580406\;\allowbreak 6543438077\;\allowbreak 6340110905\;\allowbreak 7301293900\;\allowbreak \underline{1}848428835\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{547}\enspace $1828153564\;\allowbreak 8994515539\;\allowbreak 3053016453\;\allowbreak 3820840950\;\allowbreak 6398537477\;\allowbreak 1480804387\;\allowbreak 5685557586\;\allowbreak 8372943327\;\allowbreak 2394881170\;\allowbreak 0\underline{1}828153\underline{56}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{557}\enspace $1795332136\;\allowbreak 4452423698\;\allowbreak 3842010771\;\allowbreak 9928186714\;\allowbreak 5421903052\;\allowbreak 0646319569\;\allowbreak 1202872531\;\allowbreak 4183123877\;\allowbreak 9174147217\;\allowbreak 2351885098\;\allowbreak 7432675044\;\allowbreak 8833034111\;\allowbreak 3105924596\;\allowbreak 0502692998\;\allowbreak 2046678635\;\allowbreak 5475763016\;\allowbreak 1579892280\;\allowbreak 0718132854\;\allowbreak 5780969479\;\allowbreak 3536804308\;\allowbreak 7971274685\;\allowbreak 8168761220\;\allowbreak 8258527827\;\allowbreak 6481149012\;\allowbreak 5673249551\;\allowbreak 1669658886\;\allowbreak 8940754039\;\allowbreak 49730700\underline{17}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{563}\enspace $1776198934\;\allowbreak 2806394316\;\allowbreak 1634103019\;\allowbreak 5381882770\;\allowbreak 8703374777\;\allowbreak 9751332149\;\allowbreak 2007104795\;\allowbreak 7371225577\;\allowbreak 2646536412\;\allowbreak 0781527531\;\allowbreak 0834813499\;\allowbreak 1119005328\;\allowbreak 5968028419\;\allowbreak 1829484902\;\allowbreak 3090586145\;\allowbreak 6483126110\;\allowbreak 1243339253\;\allowbreak 9964476021\;\allowbreak 3143872113\;\allowbreak 6767317939\;\allowbreak 6092362344\;\allowbreak 5825932504\;\allowbreak 4404973357\;\allowbreak 0159857904\;\allowbreak 0852575488\;\allowbreak 4547069271\;\allowbreak 7584369449\;\allowbreak 3783303730\;\allowbreak 0\underline{1}7761989\underline{3}\quad\mathinner{.\,.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{569}\enspace $1757469244\;\allowbreak 2882249560\;\allowbreak 6326889279\;\allowbreak 4376098418\;\allowbreak 2776801405\;\allowbreak 9753954305\;\allowbreak 7996485061\;\allowbreak 5114235500\;\allowbreak 8787346221\;\allowbreak 4411247803\;\allowbreak 1634446397\;\allowbreak 1880492091\;\allowbreak 3884007029\;\allowbreak 8769771528\;\allowbreak 9982425307\;\allowbreak 5571177504\;\allowbreak 3936731107\;\allowbreak 2056239015\;\allowbreak 8172231985\;\allowbreak 9402460456\;\allowbreak 9420035149\;\allowbreak 3848857644\;\allowbreak 9912126537\;\allowbreak 7855887521\;\allowbreak 9683655536\;\allowbreak 0281195079\;\allowbreak 0861159929\;\allowbreak 7012302284\;\allowbreak 7100\underline{175746}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\endgroup

\SourceLeaf{433}%
\begingroup\raggedright\interlinepenalty=10000 
\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{571}\enspace $1751313485\;\allowbreak 1138353765\;\allowbreak 3239929947\;\allowbreak 4605954465\;\allowbreak 8493870402\;\allowbreak 8021015761\;\allowbreak 8213660245\;\allowbreak 1838879159\;\allowbreak 3695271453\;\allowbreak 5901926444\;\allowbreak 8336252189\;\allowbreak 1418563922\;\allowbreak 9422066549\;\allowbreak 9124343257\;\allowbreak 4430823117\;\allowbreak 3380035026\;\allowbreak 2697022767\;\allowbreak 0753064798\;\allowbreak 5989492119\;\allowbreak 0893169877\;\allowbreak 4080560420\;\allowbreak 3152364273\;\allowbreak 2049036777\;\allowbreak 5831873905\;\allowbreak 4290718038\;\allowbreak 5288966725\;\allowbreak 0437828371\;\allowbreak 2784588441\;\allowbreak 3309982486\;\allowbreak 8651488616\;\allowbreak 4623467600\;\allowbreak 7005253940\;\allowbreak 4553415061\;\allowbreak 2959719789\;\allowbreak 8423817863\;\allowbreak 3975481611\;\allowbreak 2084063047\;\allowbreak 2854640980\;\allowbreak 7355516637\;\allowbreak 4781085814\;\allowbreak 3607705779\;\allowbreak 3345008756\;\allowbreak 5674255691\;\allowbreak 7688266199\;\allowbreak 6497373029\;\allowbreak 7723292469\;\allowbreak 3520140105\;\allowbreak 0788091068\;\allowbreak 3012259194\;\allowbreak 3957968476\;\allowbreak 3572679509\;\allowbreak 6322241681\;\allowbreak 2609457092\;\allowbreak 8196147110\;\allowbreak 3327495621\;\allowbreak 7162872154\;\allowbreak 1155866900\;\allowbreak \underline{1}751313485\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{577}\enspace $1733102253\;\allowbreak 0329289428\;\allowbreak 0762564991\;\allowbreak 3344887348\;\allowbreak 3535528596\;\allowbreak 1871750433\;\allowbreak 2755632582\;\allowbreak 3223570190\;\allowbreak 6412478336\;\allowbreak 2218370883\;\allowbreak 8821490467\;\allowbreak 9376083188\;\allowbreak 9081455805\;\allowbreak 8925476603\;\allowbreak 1195840554\;\allowbreak 5927209705\;\allowbreak 3726169844\;\allowbreak 0207972270\;\allowbreak 3639514731\;\allowbreak 3691507798\;\allowbreak 9601386481\;\allowbreak 8024263431\;\allowbreak 5424610051\;\allowbreak 9930675909\;\allowbreak 8786828422\;\allowbreak 8769497400\;\allowbreak 3466204506\;\allowbreak 0658578856\;\allowbreak 1525129982\;\allowbreak 6689774696\;\allowbreak 7071057192\;\allowbreak 3743500866\;\allowbreak 5511265164\;\allowbreak 6447140381\;\allowbreak 2824956672\;\allowbreak 4436741767\;\allowbreak 7642980935\;\allowbreak 8752166377\;\allowbreak 8162911611\;\allowbreak 7850953206\;\allowbreak 2391681109\;\allowbreak 1854419410\;\allowbreak 7452339688\;\allowbreak 0415944540\;\allowbreak 7279029462\;\allowbreak 7383015597\;\allowbreak 9202772963\;\allowbreak 6048526863\;\allowbreak 0849220103\;\allowbreak 9861351819\;\allowbreak 7573656845\;\allowbreak 7538994800\;\allowbreak 6932409012\;\allowbreak 1317157712\;\allowbreak 3050259965\;\allowbreak 3379549393\;\allowbreak 4142114384\;\allowbreak 748700\underline{1}733\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{587}\enspace $1703577512\;\allowbreak 7768313458\;\allowbreak 2623509369\;\allowbreak 1763202725\;\allowbreak 7240204429\;\allowbreak 3015332197\;\allowbreak 6149914821\;\allowbreak 1243611584\;\allowbreak 3270868824\;\allowbreak 5315161839\;\allowbreak 8637137989\;\allowbreak 7785349233\;\allowbreak 3901192504\;\allowbreak 2589437819\;\allowbreak 4207836456\;\allowbreak 5587734241\;\allowbreak 9080068143\;\allowbreak 1005110732\;\allowbreak 5383304940\;\allowbreak 3747870528\;\allowbreak 1090289608\;\allowbreak 1771720613\;\allowbreak 2879045996\;\allowbreak 5928449744\;\allowbreak 4633730834\;\allowbreak 7529812606\;\allowbreak 4735945485\;\allowbreak 5195911413\;\allowbreak 9693356047\;\allowbreak 7001703577\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{593}\enspace $1686340640\;\allowbreak 8094435075\;\allowbreak 8853288364\;\allowbreak 2495784148\;\allowbreak 3979763912\;\allowbreak 3102866779\;\allowbreak 0893760539\;\allowbreak 6290050590\;\allowbreak 2192242833\;\allowbreak 0522765598\;\allowbreak 6509274873\;\allowbreak 5244519392\;\allowbreak 9173693086\;\allowbreak 0033726812\;\allowbreak 8161888701\;\allowbreak 5177065767\;\allowbreak 2849915682\;\allowbreak 9679595278\;\allowbreak 2462057335\;\allowbreak 5817875210\;\allowbreak 7925801011\;\allowbreak 8043844856\;\allowbreak 6610455311\;\allowbreak 9730185497\;\allowbreak 4704890387\;\allowbreak 8583473861\;\allowbreak 7200674536\;\allowbreak 2563237774\;\allowbreak 0303541315\;\allowbreak 3456998313\;\allowbreak 6593591905\;\allowbreak 5649241146\;\allowbreak 7116357504\;\allowbreak 2158516020\;\allowbreak 2360876897\;\allowbreak 1332209106\;\allowbreak 2394603709\;\allowbreak 9494097807\;\allowbreak 7571669477\;\allowbreak 2344013490\;\allowbreak 7251264755\;\allowbreak 4806070826\;\allowbreak 3069139966\;\allowbreak 2731871838\;\allowbreak 1112984822\;\allowbreak 9342327150\;\allowbreak 0843170320\;\allowbreak 4047217537\;\allowbreak 9426644182\;\allowbreak 1247892074\;\allowbreak 1989881956\;\allowbreak 1551433389\;\allowbreak 5446880269\;\allowbreak 8145025295\;\allowbreak 1096121416\;\allowbreak 5261382799\;\allowbreak 3254637436\;\allowbreak 7622259696\;\allowbreak 4586846543\;\allowbreak 001686340\underline{6}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{599}\enspace $1669449081\;\allowbreak 8030050083\;\allowbreak 4724540901\;\allowbreak 5025041736\;\allowbreak 2270450751\;\allowbreak 2520868113\;\allowbreak 5225375626\;\allowbreak 0434056761\;\allowbreak 2687813021\;\allowbreak 7028380634\;\allowbreak 3906510851\;\allowbreak 4190317195\;\allowbreak 3255425709\;\allowbreak 5158597662\;\allowbreak 7712854757\;\allowbreak 9298831385\;\allowbreak 6427378964\;\allowbreak 9415692821\;\allowbreak 3689482470\;\allowbreak 7846410684\;\allowbreak 4741235392\;\allowbreak 3205342237\;\allowbreak 0617696160\;\allowbreak 2671118530\;\allowbreak 8848080133\;\allowbreak 5559265442\;\allowbreak 4040066777\;\allowbreak 9632721202\;\allowbreak 0033388981\;\allowbreak 636060100\underline{1}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{601}\enspace $1663893510\;\allowbreak 8153078202\;\allowbreak 9950083194\;\allowbreak 6755407653\;\allowbreak 9101497504\;\allowbreak 1597337770\;\allowbreak 3826955074\;\allowbreak 8752079866\;\allowbreak 8885191347\;\allowbreak 7537437603\;\allowbreak 9933444259\;\allowbreak 5673876871\;\allowbreak 8801996672\;\allowbreak 2129783693\;\allowbreak 8435940099\;\allowbreak 8336106489\;\allowbreak 1846921797\;\allowbreak 0049916805\;\allowbreak 3244592346\;\allowbreak 0898502495\;\allowbreak 8402662229\;\allowbreak 6173044925\;\allowbreak 1247920133\;\allowbreak 1114808652\;\allowbreak 2462562396\;\allowbreak 0066555740\;\allowbreak 4326123128\;\allowbreak 1198003327\;\allowbreak 7870216306\;\allowbreak 1564059900\;\allowbreak \underline{1}\underline{6}63893510\quad\mathinner{.\,.\,.}$\par\smallskip

\par\endgroup

\begingroup\raggedright\interlinepenalty=10000 
\par\noindent\SourceLeaf{434}\hangindent=3em\hangafter=1\makebox[2.4em][r]{607}\enspace $1647446457\;\allowbreak 9901153212\;\allowbreak 5205930807\;\allowbreak 2487644151\;\allowbreak 5650741350\;\allowbreak 9060955518\;\allowbreak 9456342668\;\allowbreak 8632619439\;\allowbreak 8682042833\;\allowbreak 6079077429\;\allowbreak 9835255354\;\allowbreak 2009884678\;\allowbreak 7479406919\;\allowbreak 2751235584\;\allowbreak 8434925864\;\allowbreak 9093904448\;\allowbreak 1054365733\;\allowbreak 1136738056\;\allowbreak 0131795716\;\allowbreak 6392092257\;\allowbreak 00\underline{1}6474464\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{613}\enspace $1631321370\;\allowbreak 3099510603\;\allowbreak 5889070146\;\allowbreak 8189233278\;\allowbreak 9559543230\;\allowbreak 0\underline{16313}21\underline{37}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{617}\enspace $1620745542\;\allowbreak 9497568881\;\allowbreak 6855753646\;\allowbreak 6774716369\;\allowbreak 5299837925\;\allowbreak 4457050243\;\allowbreak 1118314424\;\allowbreak 6353322528\;\allowbreak 36304700\underline{16}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{619}\enspace $1615508885\;\allowbreak 2988691437\;\allowbreak 8029079159\;\allowbreak 9353796445\;\allowbreak 8804523424\;\allowbreak 8788368336\;\allowbreak 0258481421\;\allowbreak 6478190630\;\allowbreak 0484652665\;\allowbreak 5896607431\;\allowbreak 3408723747\;\allowbreak 9806138933\;\allowbreak 7641357027\;\allowbreak 4636510500\;\allowbreak 8077544426\;\allowbreak 4943457189\;\allowbreak 0145395799\;\allowbreak 6768982229\;\allowbreak 4022617124\;\allowbreak 3941841680\;\allowbreak 1292407108\;\allowbreak 2390953150\;\allowbreak 2423263327\;\allowbreak 9483037156\;\allowbreak 7043618739\;\allowbreak 9030694668\;\allowbreak 8206785137\;\allowbreak 3182552504\;\allowbreak 0387722132\;\allowbreak 4717235945\;\allowbreak 0726978998\;\allowbreak 3844911147\;\allowbreak 0113085621\;\allowbreak 9709208400\;\allowbreak 6462035541\;\allowbreak 1954765751\;\allowbreak 2116316639\;\allowbreak 7415185783\;\allowbreak 5218093699\;\allowbreak 5153473344\;\allowbreak 1033925686\;\allowbreak 5912762520\;\allowbreak 1938610662\;\allowbreak 3586429725\;\allowbreak 3634894991\;\allowbreak 9224555735\;\allowbreak 0565428109\;\allowbreak 8546042003\;\allowbreak 2310177705\;\allowbreak 9773828756\;\allowbreak 0581583198\;\allowbreak 7075928917\;\allowbreak 6090468497\;\allowbreak 5767366720\;\allowbreak 5169628432\;\allowbreak 9563812600\;\allowbreak 9693053311\;\allowbreak 7932148626\;\allowbreak 8174474959\;\allowbreak 6122778675\;\allowbreak 2827140549\;\allowbreak 27302100\underline{16}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{631}\enspace $1584786053\;\allowbreak 8827258320\;\allowbreak 1267828843\;\allowbreak 1061806656\;\allowbreak 1014263074\;\allowbreak 4849445324\;\allowbreak 8811410459\;\allowbreak 5879556259\;\allowbreak 9049128367\;\allowbreak 6703645007\;\allowbreak 9239302694\;\allowbreak 1362916006\;\allowbreak 3391442155\;\allowbreak 3090332805\;\allowbreak 0713153724\;\allowbreak 2472266244\;\allowbreak 0570522979\;\allowbreak 3977812995\;\allowbreak 2456418383\;\allowbreak 5182250396\;\allowbreak 1965134706\;\allowbreak 8145800316\;\allowbreak 9572107765\;\allowbreak 4516640253\;\allowbreak 5657686212\;\allowbreak 3613312202\;\allowbreak 8526148969\;\allowbreak 8890649762\;\allowbreak 2820919175\;\allowbreak 9112519809\;\allowbreak 8256735340\;\allowbreak 72900\underline{15847}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{641}\enspace $1560062402\;\allowbreak 4960998439\;\allowbreak 9375975039\;\allowbreak 001560\underline{0624}\quad\mathinner{.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{643}\enspace $1555209953\;\allowbreak 3437013996\;\allowbreak 8895800933\;\allowbreak 1259720062\;\allowbreak 2083981337\;\allowbreak 4805598755\;\allowbreak 8320373250\;\allowbreak 3888024883\;\allowbreak 3592534992\;\allowbreak 2239502332\;\allowbreak 814930015\underline{5}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{647}\enspace $1545595054\;\allowbreak 0958268933\;\allowbreak 5394126738\;\allowbreak 7944358578\;\allowbreak 0525502318\;\allowbreak 3925811437\;\allowbreak 4034003091\;\allowbreak 1901081916\;\allowbreak 5378670788\;\allowbreak 2534775888\;\allowbreak 7171561051\;\allowbreak 0046367851\;\allowbreak 6228748068\;\allowbreak 0061823802\;\allowbreak 1638330757\;\allowbreak 3415765069\;\allowbreak 5517774343\;\allowbreak 1221020092\;\allowbreak 7357032457\;\allowbreak 4961360123\;\allowbreak 6476043276\;\allowbreak 6615146831\;\allowbreak 5301391035\;\allowbreak 5486862442\;\allowbreak 0401854714\;\allowbreak 0649149922\;\allowbreak 7202472952\;\allowbreak 0865533230\;\allowbreak 2936630602\;\allowbreak 7820710973\;\allowbreak 7248840803\;\allowbreak 7094281298\;\allowbreak 2998454404\;\allowbreak 9459041731\;\allowbreak 0664605873\;\allowbreak 2612055641\;\allowbreak 4219474497\;\allowbreak 6816074188\;\allowbreak 5625965996\;\allowbreak 9088098918\;\allowbreak 0834621329\;\allowbreak 2117465224\;\allowbreak 1112828438\;\allowbreak 9489953632\;\allowbreak 1483771251\;\allowbreak 9319938176\;\allowbreak 1978361669\;\allowbreak 2426584234\;\allowbreak 9304482225\;\allowbreak 6568778979\;\allowbreak 9072642967\;\allowbreak 5425038639\;\allowbreak 8763523956\;\allowbreak 7233384853\;\allowbreak 1684698608\;\allowbreak 9644513137\;\allowbreak 5579598145\;\allowbreak 2859350850\;\allowbreak 0772797527\;\allowbreak 0479134466\;\allowbreak 7697063369\;\allowbreak 3972179289\;\allowbreak 0262751159\;\allowbreak 1962905718\;\allowbreak 701700154\underline{5}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{653}\enspace $1531393568\;\allowbreak 1470137825\;\allowbreak 4211322312\;\allowbreak 4042879019\;\allowbreak 9081163859\;\allowbreak 1117917304\;\allowbreak 7473200612\;\allowbreak 5574272588\;\allowbreak 0551301684\;\allowbreak 5329249617\;\allowbreak 1516079632\;\allowbreak 4655436447\;\allowbreak 1669218989\;\allowbreak 2802450229\;\allowbreak 7090352220\;\allowbreak 5206738131\;\allowbreak 6998468606\;\allowbreak 4318529862\;\allowbreak 1745788667\;\allowbreak 6875957120\;\allowbreak 9800918836\;\allowbreak 1408882082\;\allowbreak 6952526799\;\allowbreak 3874425727\;\allowbreak 4119448698\;\allowbreak 3154670750\;\allowbreak 3828483920\;\allowbreak 3675344563\;\allowbreak 5528330781\;\allowbreak 0107197549\;\allowbreak 7702909647\;\allowbreak 7794793261\;\allowbreak 8683001\underline{531}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\endgroup

\begingroup\raggedright\interlinepenalty=10000 
\par\noindent\SourceLeaf{435}\hangindent=3em\hangafter=1\makebox[2.4em][r]{659}\enspace $1517450682\;\allowbreak \mathord{\cdot}\,8528072837\;\allowbreak 6327769347\;\allowbreak 4962063732\;\allowbreak 9286798179\;\allowbreak 0591805766\;\allowbreak 3125948406\;\allowbreak 6767830045\;\allowbreak 5235204855\;\allowbreak 8421851289\;\allowbreak 8330804248\;\allowbreak 8619119878\;\allowbreak 6039453717\;\allowbreak 7541729893\;\allowbreak 7784522003\;\allowbreak 0349013657\;\allowbreak 0561456752\;\allowbreak 6555386949\;\allowbreak 9241274658\;\allowbreak 5735963581\;\allowbreak 1836115326\;\allowbreak 2518968133\;\allowbreak 5356600910\;\allowbreak 4704097116\;\allowbreak 8437025796\;\allowbreak 6616084977\;\allowbreak 2382397572\;\allowbreak 0789074355\;\allowbreak 0834597875\;\allowbreak 5690440060\;\allowbreak 6980273141\;\allowbreak 1229135053\;\allowbreak 1107738998\;\allowbreak 4825493171\;\allowbreak 4719271623\;\allowbreak 6722306525\;\allowbreak 0379362670\;\allowbreak 7132018209\;\allowbreak 4081942336\;\allowbreak 8740515933\;\allowbreak 2321699544\;\allowbreak 7647951441\;\allowbreak 5781487101\;\allowbreak 6691957511\;\allowbreak 3808801213\;\allowbreak 9605462822\;\allowbreak 4582701062\;\allowbreak 2154779969\;\allowbreak 6509863429\;\allowbreak 4385432473\;\allowbreak 4446130500\;\allowbreak 7587253414\;\allowbreak 2640364188\;\allowbreak 1638846737\;\allowbreak 4810318664\;\allowbreak 6433990895\;\allowbreak 2959028831\;\allowbreak 5629742033\;\allowbreak 3839150227\;\allowbreak 6176024279\;\allowbreak 2109256449\;\allowbreak 1654021244\;\allowbreak 3095599393\;\allowbreak 0197268588\;\allowbreak 7708649468\;\allowbreak 89226100\underline{15}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{661}\enspace $1512859304\;\allowbreak 0847201210\;\allowbreak 2874432677\;\allowbreak 7609682299\;\allowbreak 5461422087\;\allowbreak 7458396369\;\allowbreak 1376701966\;\allowbreak 7170953101\;\allowbreak 3615733736\;\allowbreak 7624810892\;\allowbreak 5869894099\;\allowbreak 8487140695\;\allowbreak 9152798789\;\allowbreak 7125567322\;\allowbreak 2390317700\;\allowbreak 4538577912\;\allowbreak 2541603630\;\allowbreak 8623298033\;\allowbreak 2829046898\;\allowbreak 6384266263\;\allowbreak 2375189107\;\allowbreak 4130105900\;\allowbreak \underline{15}12859304\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{673}\enspace $1485884101\;\allowbreak 0401188707\;\allowbreak 2808320950\;\allowbreak 9658246656\;\allowbreak 7607726597\;\allowbreak 3254086181\;\allowbreak 2778603268\;\allowbreak 9450222882\;\allowbreak 6151560178\;\allowbreak 3060921248\;\allowbreak 1426448736\;\allowbreak 9985141158\;\allowbreak 9895988112\;\allowbreak 9271916790\;\allowbreak 4903417533\;\allowbreak 4323922734\;\allowbreak 0267459138\;\allowbreak 1872213967\;\allowbreak 3105497771\;\allowbreak 1738484398\;\allowbreak 2169390787\;\allowbreak 5185735512\;\allowbreak 6300148588\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{677}\enspace $1477104874\;\allowbreak 4460856720\;\allowbreak 8271787296\;\allowbreak 8980797636\;\allowbreak 6322008862\;\allowbreak 6292466765\;\allowbreak 1403249630\;\allowbreak 7237813884\;\allowbreak 7858197932\;\allowbreak 0531757754\;\allowbreak 8005908419\;\allowbreak 4977843426\;\allowbreak 8833087149\;\allowbreak 1875923190\;\allowbreak 5465288035\;\allowbreak 4505169867\;\allowbreak 0605612998\;\allowbreak 5228951255\;\allowbreak 5391432791\;\allowbreak 7282127031\;\allowbreak 0192023633\;\allowbreak 6779911373\;\allowbreak 7075332348\;\allowbreak 5967503692\;\allowbreak 7621861152\;\allowbreak 1418020679\;\allowbreak 4682422451\;\allowbreak 9940915805\;\allowbreak 0221565731\;\allowbreak 1669128508\;\allowbreak 1240768094\;\allowbreak 5347119645\;\allowbreak 4948301329\;\allowbreak 39438700\underline{14}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{683}\enspace $1464128843\;\allowbreak 3382137628\;\allowbreak 1112737920\;\allowbreak 9370424597\;\allowbreak 3645680819\;\allowbreak 9121522693\;\allowbreak 9970717423\;\allowbreak 1332357247\;\allowbreak 4377745241\;\allowbreak 5812591508\;\allowbreak 0527086383\;\allowbreak 6017569546\;\allowbreak 1200585651\;\allowbreak 5373352855\;\allowbreak 0512445095\;\allowbreak 1683748169\;\allowbreak 8389458272\;\allowbreak 3279648609\;\allowbreak 0775988286\;\allowbreak 9692532942\;\allowbreak 8989751098\;\allowbreak 0966325036\;\allowbreak 6032210834\;\allowbreak 5534407027\;\allowbreak 8184480234\;\allowbreak 2606149341\;\allowbreak 1420204978\;\allowbreak 0380673499\;\allowbreak 2679355783\;\allowbreak 3089311859\;\allowbreak 4436310395\;\allowbreak 3147877013\;\allowbreak 1771595900\;\allowbreak 4392386530\;\allowbreak \underline{0146412884}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{691}\enspace $1447178002\;\allowbreak 8943560057\;\allowbreak 8871201157\;\allowbreak 7424023154\;\allowbreak 8480463096\;\allowbreak 9609261939\;\allowbreak 2185238784\;\allowbreak 3704775687\;\allowbreak 4095513748\;\allowbreak 1910274963\;\allowbreak 8205499276\;\allowbreak 4109985528\;\allowbreak 2199710564\;\allowbreak 3994211287\;\allowbreak 9884225759\;\allowbreak 7684515195\;\allowbreak 3690303907\;\allowbreak 3806078147\;\allowbreak 6121562952\;\allowbreak 2431259044\;\allowbreak 8625180897\;\allowbreak 2503617945\;\allowbreak 0072358900\;\allowbreak 1447178022\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{701}\enspace $1426533523\;\allowbreak 5378031383\;\allowbreak 7375178316\;\allowbreak 6904422253\;\allowbreak 9229671897\;\allowbreak 2895863052\;\allowbreak 7817403708\;\allowbreak 9871611982\;\allowbreak 8815977175\;\allowbreak 4636233951\;\allowbreak 4978601997\;\allowbreak 1469329529\;\allowbreak 2439372325\;\allowbreak 2496433666\;\allowbreak 1911554921\;\allowbreak 5406562054\;\allowbreak 2082738944\;\allowbreak 3651925820\;\allowbreak 2567760342\;\allowbreak 3680456490\;\allowbreak 7275320970\;\allowbreak 0427960057\;\allowbreak 0613409415\;\allowbreak 1212553495\;\allowbreak 0071326676\;\allowbreak 1768901569\;\allowbreak 1868758915\;\allowbreak 8345221112\;\allowbreak 6961483594\;\allowbreak 8644793152\;\allowbreak 6390870185\;\allowbreak 4493580599\;\allowbreak 1440798858\;\allowbreak 7731811697\;\allowbreak 5748930099\;\allowbreak 8573466476\;\allowbreak 4621968616\;\allowbreak 2624821683\;\allowbreak 3095577746\;\allowbreak 0770328102\;\allowbreak 7104136947\;\allowbreak 2182596291\;\allowbreak 0128388017\;\allowbreak 1184022824\;\allowbreak 5363766048\;\allowbreak 5021398002\;\allowbreak 8530670470\;\allowbreak 7560627674\;\allowbreak 7503566333\;\allowbreak 8088445078\;\allowbreak 4593437945\;\allowbreak 7917261055\;\allowbreak 6348074179\;\allowbreak 7432239657\;\allowbreak 6319543509\;\allowbreak 2724679029\;\allowbreak 9572039942\;\allowbreak 9386590584\;\allowbreak 8787446504\;\allowbreak 9928673323\;\allowbreak 8231098430\;\allowbreak 8131241084\;\allowbreak 1654778887\;\allowbreak 3038516405\;\allowbreak 1355206847\;\allowbreak 3609129814\;\allowbreak 5506419400\;\allowbreak 8559201141\;\allowbreak 2268188302\;\allowbreak 4251069900\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\endgroup

\begingroup\raggedright\interlinepenalty=10000 
\par\noindent\SourceLeaf{436}\hangindent=3em\hangafter=1\makebox[2.4em][r]{709}\enspace $1410437235\;\allowbreak 5430183356\;\allowbreak 8406205923\;\allowbreak 8363892806\;\allowbreak 7700987306\;\allowbreak 0648801128\;\allowbreak 3497884344\;\allowbreak 1466854724\;\allowbreak 9647390691\;\allowbreak 1142454160\;\allowbreak 7898448519\;\allowbreak 0409026798\;\allowbreak 3074753173\;\allowbreak 4837799717\;\allowbreak 9125528913\;\allowbreak 9633286318\;\allowbreak 7588152327\;\allowbreak 2214386459\;\allowbreak 8025387870\;\allowbreak 2397743300\;\allowbreak 4231311706\;\allowbreak 6290550070\;\allowbreak 5218617771\;\allowbreak 5091678420\;\allowbreak 3102961918\;\allowbreak 1946403385\;\allowbreak 0493653032\;\allowbreak 4400564174\;\allowbreak 8942172073\;\allowbreak 3427362482\;\allowbreak 3695345557\;\allowbreak 1227080394\;\allowbreak 9224259520\;\allowbreak 4513399153\;\allowbreak 7376586741\;\allowbreak 8899858956\;\allowbreak 2764456981\;\allowbreak 6643159379\;\allowbreak 4076163610\;\allowbreak 7193229901\;\allowbreak 2693935119\;\allowbreak 8871650211\;\allowbreak 5655853314\;\allowbreak 5275035260\;\allowbreak 9308885754\;\allowbreak 5839210155\;\allowbreak 1480959097\;\allowbreak 3201692524\;\allowbreak 6826516220\;\allowbreak 0282087447\;\allowbreak 1086036671\;\allowbreak 3681241184\;\allowbreak 7672778561\;\allowbreak 3540197461\;\allowbreak 2129760225\;\allowbreak 6699576868\;\allowbreak 8293370944\;\allowbreak 9929478138\;\allowbreak 2228490832\;\allowbreak 1579689703\;\allowbreak 8081805359\;\allowbreak 6614950634\;\allowbreak 6967559943\;\allowbreak 5825105782\;\allowbreak 7926657263\;\allowbreak 7517630465\;\allowbreak 4442877291\;\allowbreak 9605077574\;\allowbreak 0479548660\;\allowbreak 0846262341\;\allowbreak 32581100\underline{14}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{719}\enspace $1390320584\;\allowbreak 1446453407\;\allowbreak 5104311543\;\allowbreak 8108484005\;\allowbreak 5632823365\;\allowbreak 7858136300\;\allowbreak 4172461752\;\allowbreak 4339360222\;\allowbreak 5312934631\;\allowbreak 4325452016\;\allowbreak 6898470097\;\allowbreak 3574408901\;\allowbreak 2517385257\;\allowbreak 3018080667\;\allowbreak 5938803894\;\allowbreak 2976356050\;\allowbreak 0695410292\;\allowbreak 0723226703\;\allowbreak 7552155771\;\allowbreak 9054242002\;\allowbreak 7816411682\;\allowbreak 8929068150\;\allowbreak 2086230876\;\allowbreak 2169680111\;\allowbreak 2656467315\;\allowbreak 7162726008\;\allowbreak 3449235048\;\allowbreak 6787204450\;\allowbreak 6258692628\;\allowbreak 6509040333\;\allowbreak 7969401947\;\allowbreak 1488178025\;\allowbreak 0347705146\;\allowbreak 0361613351\;\allowbreak 8776077885\;\allowbreak 952712100\underline{1}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{727}\enspace $1375515818\;\allowbreak 4319119669\;\allowbreak 8762035763\;\allowbreak 4112792297\;\allowbreak 1114167812\;\allowbreak 9298486932\;\allowbreak 5997248968\;\allowbreak 3631361760\;\allowbreak 6602475928\;\allowbreak 4731774415\;\allowbreak 4057771664\;\allowbreak 3741403026\;\allowbreak 1348005502\;\allowbreak 0632737276\;\allowbreak 4786795048\;\allowbreak 1430536451\;\allowbreak 1691884456\;\allowbreak 6712517193\;\allowbreak 9477303988\;\allowbreak 9958734525\;\allowbreak 4470426409\;\allowbreak 9037138927\;\allowbreak 0976616231\;\allowbreak 0866574965\;\allowbreak 6121045392\;\allowbreak 0220082530\;\allowbreak 9491059147\;\allowbreak 1801925722\;\allowbreak 1458046767\;\allowbreak 5378266850\;\allowbreak 0687757909\;\allowbreak 2159559834\;\allowbreak 9381017881\;\allowbreak 7056396148\;\allowbreak 5557083906\;\allowbreak 4649243466\;\allowbreak 2998624484\;\allowbreak 1815680880\;\allowbreak 3301237964\;\allowbreak 2365887207\;\allowbreak 7028885832\;\allowbreak 1870701513\;\allowbreak 0674002751\;\allowbreak 0316368638\;\allowbreak 2393397524\;\allowbreak 0715268225\;\allowbreak 5845942228\;\allowbreak 3356258596\;\allowbreak 9738651994\;\allowbreak 4979367262\;\allowbreak 7235213204\;\allowbreak 9518569463\;\allowbreak 5488308115\;\allowbreak 5433287482\;\allowbreak 8060522696\;\allowbreak 0110041265\;\allowbreak 4745529573\;\allowbreak 5900962861\;\allowbreak 0729023383\;\allowbreak 7689133425\;\allowbreak 0343878954\;\allowbreak 6079779917\;\allowbreak 4690508940\;\allowbreak 8528198074\;\allowbreak 2778541953\;\allowbreak 2324621733\;\allowbreak 1499312242\;\allowbreak 0907840440\;\allowbreak 1650618982\;\allowbreak 1182943603\;\allowbreak 8514442916\;\allowbreak 0935350756\;\allowbreak 533700\underline{1375}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{729}\enspace $1371742112\;\allowbreak 4828532235\;\allowbreak 9396433470\;\allowbreak 5075445816\;\allowbreak 1865569272\;\allowbreak 9766803840\;\allowbreak 8779149519\;\allowbreak 8902606310\;\allowbreak 0\underline{137174211}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{733}\enspace $1364256480\;\allowbreak 2182810368\;\allowbreak 3492496589\;\allowbreak 3587994542\;\allowbreak 9740791268\;\allowbreak 7585266030\;\allowbreak 0\underline{136425648}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{739}\enspace $1353179972\;\allowbreak 9364005412\;\allowbreak 7198917456\;\allowbreak 0216508795\;\allowbreak 6698240866\;\allowbreak 0351826792\;\allowbreak 9634641407\;\allowbreak 3071718538\;\allowbreak 5656292286\;\allowbreak 8741542625\;\allowbreak 1691474966\;\allowbreak 1705006765\;\allowbreak 8998646820\;\allowbreak 0270635994\;\allowbreak 5872801082\;\allowbreak 5439783491\;\allowbreak 2043301759\;\allowbreak 1339648173\;\allowbreak 2070365358\;\allowbreak 5926928281\;\allowbreak 4614343707\;\allowbreak 7131258457\;\allowbreak 3748308525\;\allowbreak 0338294993\;\allowbreak 234100\underline{1353}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{743}\enspace $1345895020\;\allowbreak 1884253028\;\allowbreak 2637954239\;\allowbreak 5693135935\;\allowbreak 3970390309\;\allowbreak 5558546433\;\allowbreak 3781965006\;\allowbreak 7294751009\;\allowbreak 4212651413\;\allowbreak 1897711978\;\allowbreak 4656796769\;\allowbreak 8519515477\;\allowbreak 7927321668\;\allowbreak 9098250336\;\allowbreak 4737550471\;\allowbreak 0632570659\;\allowbreak 4885598923\;\allowbreak 2839838492\;\allowbreak 5975773889\;\allowbreak 6366083445\;\allowbreak 4912516823\;\allowbreak 6877523553\;\allowbreak 1628532974\;\allowbreak 4279946164\;\allowbreak 1991924629\;\allowbreak 8788694481\;\allowbreak 8304172274\;\allowbreak 5625841184\;\allowbreak 3876177658\;\allowbreak 1426648721\;\allowbreak 3997308209\;\allowbreak 9596231493\;\allowbreak 9434724091\;\allowbreak 5208613728\;\allowbreak 1292059219\;\allowbreak 3808882907\;\allowbreak 1332436069\;\allowbreak 9865410497\;\allowbreak 9811574697\;\allowbreak 1736204576\;\allowbreak 0430686406\;\allowbreak 4602960969\;\allowbreak 0444145356\;\allowbreak 6621803499\;\allowbreak 3270524899\;\allowbreak 0578734858\;\allowbreak 6810228802\;\allowbreak 1534320323\;\allowbreak 0148048452\;\allowbreak 2207267833\;\allowbreak 1090174966\;\allowbreak 3526244952\;\allowbreak 8936742934\;\allowbreak 0511440107\;\allowbreak 6716016150\;\allowbreak 7402422611\;\allowbreak 0363391655\;\allowbreak 4508748317\;\allowbreak 6312247644\;\allowbreak 6837146702\;\allowbreak 5572005383\;\allowbreak 5800807537\;\allowbreak 0121130551\;\allowbreak 8169582772\;\allowbreak 5437415881\;\allowbreak 5612382234\;\allowbreak 1857335127\;\allowbreak 8600269179\;\allowbreak 0040376850\;\allowbreak 6056527590\;\allowbreak 8479138627\;\allowbreak 1870794078\;\allowbreak 0619111709\;\allowbreak 2866756393\;\allowbreak 00\underline{13458}950\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\endgroup

\begingroup\raggedright\interlinepenalty=10000 
\par\noindent\SourceLeaf{437}\hangindent=3em\hangafter=1\makebox[2.4em][r]{751}\enspace $1331557922\;\allowbreak 7696404793\;\allowbreak 6085219707\;\allowbreak 0572569906\;\allowbreak 7909454061\;\allowbreak 2516644474\;\allowbreak 0346205059\;\allowbreak 9201065246\;\allowbreak 3382157123\;\allowbreak 8348868175\;\allowbreak 7656458055\;\allowbreak 9254327563\;\allowbreak 24900\underline{13315}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{757}\enspace $1321003963\;\allowbreak 0118890356\;\allowbreak 6710700\underline{132}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{761}\enspace $1314060446\;\allowbreak 7805519053\;\allowbreak 8764783180\;\allowbreak 0262812089\;\allowbreak 3561103810\;\allowbreak 7752956636\;\allowbreak 0052562417\;\allowbreak 8712220762\;\allowbreak 1550591327\;\allowbreak 2010512483\;\allowbreak 5742444152\;\allowbreak 4310118265\;\allowbreak 4402102496\;\allowbreak 7148488830\;\allowbreak 4862023653\;\allowbreak 0880420499\;\allowbreak 3429697766\;\allowbreak 0972404730\;\allowbreak 6176084099\;\allowbreak 8685939553\;\allowbreak 2194480946\;\allowbreak 1235216819\;\allowbreak 9737187910\;\allowbreak 6438896189\;\allowbreak 2247043363\;\allowbreak 9947437582\;\allowbreak 1287779237\;\allowbreak 8449408672\;\allowbreak 7989487516\;\allowbreak 4257555847\;\allowbreak 5689881734\;\allowbreak 5597897503\;\allowbreak 2851511169\;\allowbreak 5137976346\;\allowbreak 9119579500\;\allowbreak 6570302233\;\allowbreak 9027595269\;\allowbreak 3823915900\;\allowbreak \underline{1}3\underline{1}4\underline{060446}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{769}\enspace $1300390117\;\allowbreak 0351105331\;\allowbreak 5994798439\;\allowbreak 5318595578\;\allowbreak 6736020806\;\allowbreak 2418725617\;\allowbreak 6853055916\;\allowbreak 7750325097\;\allowbreak 5292587776\;\allowbreak 3328998699\;\allowbreak 6098829648\;\allowbreak 8946684005\;\allowbreak 2015604681\;\allowbreak 4044213263\;\allowbreak 9791937581\;\allowbreak 2743823146\;\allowbreak 9440832249\;\allowbreak 6749024707\;\allowbreak 4122236671\;\allowbreak 00\underline{1300}390\underline{1}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{773}\enspace $1293661060\;\allowbreak 8020698576\;\allowbreak 9728331177\;\allowbreak 2315653298\;\allowbreak 8357050452\;\allowbreak 7813712807\;\allowbreak 2445019404\;\allowbreak 9159120310\;\allowbreak 4786545924\;\allowbreak 9676584734\;\allowbreak 7994825355\;\allowbreak 7567917205\;\allowbreak 6921096675\;\allowbreak 2910737386\;\allowbreak 8046571798\;\allowbreak 1888745148\;\allowbreak 7710219922\;\allowbreak 3803363518\;\allowbreak 7580853816\;\allowbreak 300\underline{1293661}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{787}\enspace $1270648030\;\allowbreak 4955527318\;\allowbreak 9326556543\;\allowbreak 8373570520\;\allowbreak 9656925031\;\allowbreak 7662007623\;\allowbreak 8881829733\;\allowbreak 1639135959\;\allowbreak 3392630241\;\allowbreak 4231257941\;\allowbreak 5501905972\;\allowbreak 0457433290\;\allowbreak 9783989834\;\allowbreak 8157560355\;\allowbreak 7814485387\;\allowbreak 5476493011\;\allowbreak 4358322744\;\allowbreak 5997458703\;\allowbreak 9390088945\;\allowbreak 3621346886\;\allowbreak 9123252858\;\allowbreak 9580686149\;\allowbreak 9364675984\;\allowbreak 7522236340\;\allowbreak 5336721728\;\allowbreak 0813214739\;\allowbreak 5171537484\;\allowbreak 1168996188\;\allowbreak 0559085133\;\allowbreak 4180432020\;\allowbreak 3303684879\;\allowbreak 2884371029\;\allowbreak 2249047013\;\allowbreak 9771283354\;\allowbreak 5108005082\;\allowbreak 5921219822\;\allowbreak 1092757306\;\allowbreak 2261753494\;\allowbreak 2820838627\;\allowbreak 700\underline{12}70648\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{797}\enspace $1254705144\;\allowbreak 2910915934\;\allowbreak 7553324968\;\allowbreak 6323713927\;\allowbreak 2271016311\;\allowbreak 1668757841\;\allowbreak 9071518193\;\allowbreak 2245922208\;\allowbreak 2810539523\;\allowbreak 2120451693\;\allowbreak 8519447929\;\allowbreak 7365119196\;\allowbreak 9887076537\;\allowbreak 0138017565\;\allowbreak 8720200752\;\allowbreak 8230865746\;\allowbreak 5495608531\;\allowbreak 9949811794\;\allowbreak 2283563362\;\allowbreak 609786700\underline{1}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{809}\enspace $1236093943\;\allowbreak 1396786155\;\allowbreak 7478368355\;\allowbreak 9950556242\;\allowbreak 2744128553\;\allowbreak 7700865265\;\allowbreak 7601977750\;\allowbreak 3090234857\;\allowbreak 8491965389\;\allowbreak 3695920889\;\allowbreak 9876390605\;\allowbreak 6860321384\;\allowbreak 4252163164\;\allowbreak 4004944375\;\allowbreak 7725587144\;\allowbreak 6229913473\;\allowbreak 4239802224\;\allowbreak 9690976514\;\allowbreak 2150803461\;\allowbreak 0630407911\;\allowbreak 00\underline{12360939}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{811}\enspace $1233045622\;\allowbreak 6880394574\;\allowbreak 5992601726\;\allowbreak 2638717632\;\allowbreak 5524044389\;\allowbreak 6424167694\;\allowbreak 2046855733\;\allowbreak 6621454993\;\allowbreak 8347718865\;\allowbreak 5980271270\;\allowbreak 0369913686\;\allowbreak 8064118372\;\allowbreak 3797780517\;\allowbreak 8791615289\;\allowbreak 7657213316\;\allowbreak 8927250308\;\allowbreak 2614056720\;\allowbreak 0986436498\;\allowbreak 1504315659\;\allowbreak 6794081381\;\allowbreak 0110974106\;\allowbreak 0419235511\;\allowbreak 7139334155\;\allowbreak 3637484586\;\allowbreak 9297163995\;\allowbreak 0678175092\;\allowbreak 4784217016\;\allowbreak 0295930949\;\allowbreak 4451294697\;\allowbreak 9038224414\;\allowbreak 3033292231\;\allowbreak 8125770653\;\allowbreak 5141800246\;\allowbreak 6091245376\;\allowbreak 0789149198\;\allowbreak 5203452527\;\allowbreak 7435265104\;\allowbreak 8088779284\;\allowbreak 8335388409\;\allowbreak 3711467324\;\allowbreak 2909987669\;\allowbreak 5437731196\;\allowbreak 0542540073\;\allowbreak 9827373612\;\allowbreak 8236744759\;\allowbreak 5561035758\;\allowbreak 3230579531\;\allowbreak 4426633785\;\allowbreak 4500616522\;\allowbreak 8113440197\;\allowbreak 2872996300\;\allowbreak 8631319358\;\allowbreak 8162762022\;\allowbreak 1948212083\;\allowbreak 8471023427\;\allowbreak 8668310727\;\allowbreak 4969173859\;\allowbreak 4327990135\;\allowbreak 6350184956\;\allowbreak 8434032059\;\allowbreak 1861898890\;\allowbreak 2589395807\;\allowbreak 6448828606\;\allowbreak 6584463625\;\allowbreak 1541307028\;\allowbreak 3600493218\;\allowbreak 2490752157\;\allowbreak 8298397040\;\allowbreak 6905055487\;\allowbreak 0530209617\;\allowbreak 7558569667\;\allowbreak 0776818742\;\allowbreak 2934648581\;\allowbreak 9975339087\;\allowbreak 5462392108\;\allowbreak 5080147965\;\allowbreak 4747225647\;\allowbreak 3489519112\;\allowbreak 2071516646\;\allowbreak 1159062885\;\allowbreak 3267570900\;\allowbreak 123\underline{304}5\underline{662}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\endgroup

\begingroup\raggedright\interlinepenalty=10000 
\par\noindent\SourceLeaf{438}\hangindent=3em\hangafter=1\makebox[2.4em][r]{821}\enspace $1218026796\;\allowbreak 5895249695\;\allowbreak 4933008526\;\allowbreak 1875761266\;\allowbreak 7478684531\;\allowbreak 0596833130\;\allowbreak 3288672350\;\allowbreak 7917174177\;\allowbreak 8319123020\;\allowbreak 7064555420\;\allowbreak 2192448233\;\allowbreak 8611449451\;\allowbreak 8879415347\;\allowbreak 1376370280\;\allowbreak 1461632155\;\allowbreak 9074299634\;\allowbreak 5919610231\;\allowbreak 4250913520\;\allowbreak 0974421437\;\allowbreak 2716199756\;\allowbreak 3946406820\;\allowbreak 9500609013\;\allowbreak 3982947624\;\allowbreak 8477466504\;\allowbreak 2630937880\;\allowbreak 6333739342\;\allowbreak 2655298416\;\allowbreak 5651644336\;\allowbreak 1753958587\;\allowbreak 0889159561\;\allowbreak 5103532277\;\allowbreak 7101096224\;\allowbreak 1169305724\;\allowbreak 7259439707\;\allowbreak 6735688185\;\allowbreak 1400730816\;\allowbreak 0779537149\;\allowbreak 8172959805\;\allowbreak 1157125456\;\allowbreak 7600487210\;\allowbreak 7186358099\;\allowbreak 8781973203\;\allowbreak 4104750304\;\allowbreak 5066991473\;\allowbreak 8124238733\;\allowbreak 2521315468\;\allowbreak 9403166869\;\allowbreak 6711327649\;\allowbreak 2082825822\;\allowbreak 1680876979\;\allowbreak 2935444579\;\allowbreak 7807551766\;\allowbreak 1388550548\;\allowbreak 1120584652\;\allowbreak 8623629719\;\allowbreak 8538367844\;\allowbreak 0925700365\;\allowbreak 4080389768\;\allowbreak 5749086479\;\allowbreak 9025578562\;\allowbreak 7283800243\;\allowbreak 6053593179\;\allowbreak 0499390986{}^{\mathord{\cdot}}\;\allowbreak 6017052375\;\allowbreak 1522533495\;\allowbreak 7369062119\;\allowbreak 3666260657\;\allowbreak 7344701583\;\allowbreak 4348355663\;\allowbreak 8246041412\;\allowbreak 9110840438\;\allowbreak 4896467722\;\allowbreak 2898903775\;\allowbreak 8830694275\;\allowbreak 2740560292\;\allowbreak 3264311814\;\allowbreak 8599269183\;\allowbreak 9220462850\;\allowbreak 1827040194\;\allowbreak 8842874543\;\allowbreak 2399512789\;\allowbreak 2813641900\;\allowbreak \underline{1218026796}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{823}\enspace $1215066828\;\allowbreak 6755771567\;\allowbreak 4362089914\;\allowbreak 9453219927\;\allowbreak 0959902794\;\allowbreak 6537059538\;\allowbreak 2746051032\;\allowbreak 8068043742\;\allowbreak 4058323207\;\allowbreak 7764277035\;\allowbreak 2369380315\;\allowbreak 9173754556\;\allowbreak 5006075334\;\allowbreak 1433778857\;\allowbreak 8371810449\;\allowbreak 5747266099\;\allowbreak 6354799513\;\allowbreak 9732685297\;\allowbreak 6913730255\;\allowbreak 1640340218\;\allowbreak 7120291616\;\allowbreak 0388821385\;\allowbreak 1761846901\;\allowbreak 5795868772\;\allowbreak 7825030376\;\allowbreak 6707168894\;\allowbreak 2891859052\;\allowbreak 2478736330\;\allowbreak 4981773997\;\allowbreak 5698663426\;\allowbreak 4884568651\;\allowbreak 2758201701\;\allowbreak 0935601458\;\allowbreak 0801944106\;\allowbreak 9258809234\;\allowbreak 5078979343\;\allowbreak 8639125151\;\allowbreak 8833535844\;\allowbreak 4714459295\;\allowbreak 2612393681\;\allowbreak 6524908869\;\allowbreak 9878493317\;\allowbreak 1324422843\;\allowbreak 2563791008\;\allowbreak 5054678007\;\allowbreak 2904009720\;\allowbreak 5346294046\;\allowbreak 1725394896\;\allowbreak 7193195625\;\allowbreak 7594167679\;\allowbreak 2223572296\;\allowbreak 4763061968\;\allowbreak 4082624544\;\allowbreak 3499392466\;\allowbreak 5856622114\;\allowbreak 2162818955\;\allowbreak 0425273390\;\allowbreak 0364520048\;\allowbreak 6026731470\;\allowbreak 2308626974\;\allowbreak 4835965978\;\allowbreak 1287970838\;\allowbreak 3961117861\;\allowbreak 4823815309\;\allowbreak 8420413122\;\allowbreak 7217496962\;\allowbreak 3329283110\;\allowbreak 5710814094\;\allowbreak 7752126366\;\allowbreak 9501822600\;\allowbreak 2430133657\;\allowbreak 3511543134\;\allowbreak 8724179829\;\allowbreak 8906439854\;\allowbreak 1919805589\;\allowbreak 3074119076\;\allowbreak 5492102065\;\allowbreak 6136087484\;\allowbreak 8116646415\;\allowbreak 5528554070\;\allowbreak 4738760631\;\allowbreak 8347509113\;\allowbreak 00\underline{12150668}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{827}\enspace $1209189842\;\allowbreak 8053204353\;\allowbreak 0834340991\;\allowbreak 5356711003\;\allowbreak 6275695284\;\allowbreak 1596130592\;\allowbreak 5030229746\;\allowbreak 0701330108\;\allowbreak 8270858524\;\allowbreak 7883917775\;\allowbreak 0906892382\;\allowbreak 1039903264\;\allowbreak 8125755743\;\allowbreak 6517533252\;\allowbreak 7206771463\;\allowbreak 1197097944\;\allowbreak 3772672309\;\allowbreak 5525997581\;\allowbreak 6203143893\;\allowbreak 5912938331\;\allowbreak 3180169286\;\allowbreak 5779927448\;\allowbreak 6094316807\;\allowbreak 7388149939\;\allowbreak 5405078597\;\allowbreak 3397823458\;\allowbreak 2829504232\;\allowbreak 1644498186\;\allowbreak 2152357920\;\allowbreak 1934703748\;\allowbreak 4885126964\;\allowbreak 9334945586\;\allowbreak 4570737605\;\allowbreak 8041112454\;\allowbreak 6553808948\;\allowbreak 0048367593\;\allowbreak 7122128174\;\allowbreak 1233373639\;\allowbreak 6614268440\;\allowbreak 1451027811\;\allowbreak 3663845223\;\allowbreak 700\underline{1209189}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{829}\enspace $1206272617\;\allowbreak 6115802171\;\allowbreak 2907117008\;\allowbreak 4439083232\;\allowbreak 8106151990\;\allowbreak 3498190591\;\allowbreak 0735826296\;\allowbreak 7430639324\;\allowbreak 4873341375\;\allowbreak 1507840772\;\allowbreak 0144752714\;\allowbreak 1133896260\;\allowbreak 5548854041\;\allowbreak 0132689987\;\allowbreak 9372738238\;\allowbreak 8419782870\;\allowbreak 9288299155\;\allowbreak 6091676718\;\allowbreak 9384800965\;\allowbreak 0180940892\;\allowbreak 6417370325\;\allowbreak 6936067551\;\allowbreak 2665862484\;\allowbreak 9215922798\;\allowbreak 5524728588\;\allowbreak 6610373944\;\allowbreak 5114595898\;\allowbreak 673100\underline{1206}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{839}\enspace $1191895113\;\allowbreak 2300357568\;\allowbreak 5339690107\;\allowbreak 2705601907\;\allowbreak 0321811680\;\allowbreak 5721096543\;\allowbreak 5041716328\;\allowbreak 9630512514\;\allowbreak 8986889153\;\allowbreak 7544696066\;\allowbreak 7461263408\;\allowbreak 8200238379\;\allowbreak 0226460071\;\allowbreak 5137067938\;\allowbreak 0214541120\;\allowbreak 3814064362\;\allowbreak 3361144219\;\allowbreak 3087008343\;\allowbreak 2657926102\;\allowbreak 5029797377\;\allowbreak 8307508939\;\allowbreak 2133492252\;\allowbreak 6817640047\;\allowbreak 6758045292\;\allowbreak 0143027413\;\allowbreak 5876042908\;\allowbreak 2240762812\;\allowbreak 8724672228\;\allowbreak 8438617401\;\allowbreak 6686531585\;\allowbreak 2205005959\;\allowbreak 4755661501\;\allowbreak 7878426698\;\allowbreak 4505363528\;\allowbreak 0095351609\;\allowbreak 0584028605\;\allowbreak 4827175208\;\allowbreak 5816448152\;\allowbreak 5625744934\;\allowbreak 4457687723\;\allowbreak 4803337306\;\allowbreak 317044100\underline{1}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\endgroup

\begingroup\raggedright\interlinepenalty=10000 
\par\noindent\SourceLeaf{439}\hangindent=3em\hangafter=1\makebox[2.4em][r]{841}\enspace $1189060642\;\allowbreak 0927467300\;\allowbreak 8323424494\;\allowbreak 6492271105\;\allowbreak 8263971462\;\allowbreak 5445897740\;\allowbreak 7847800237\;\allowbreak 8121284185\;\allowbreak 4934601664\;\allowbreak 6848989298\;\allowbreak 4542211652\;\allowbreak 7942925089\;\allowbreak 1795481569\;\allowbreak 5600475624\;\allowbreak 2568370986\;\allowbreak 9203329369\;\allowbreak 7978596908\;\allowbreak 4423305588\;\allowbreak 5850178359\;\allowbreak 0963139120\;\allowbreak 0951248513\;\allowbreak 6741973840\;\allowbreak 6658739595\;\allowbreak 7193816884\;\allowbreak 6611177170\;\allowbreak 0356718192\;\allowbreak 6278240190\;\allowbreak 2497027348\;\allowbreak 3947681331\;\allowbreak 7479191438\;\allowbreak 7633769322\;\allowbreak 2354340071\;\allowbreak 3436385255\;\allowbreak 6480380499\;\allowbreak 4054696789\;\allowbreak 5362663495\;\allowbreak 8382877526\;\allowbreak 7538644470\;\allowbreak 8680142687\;\allowbreak 2770511296\;\allowbreak 0760998810\;\allowbreak 9393579072\;\allowbreak 5326991676\;\allowbreak 5755053507\;\allowbreak 7288941736\;\allowbreak 0285374554\;\allowbreak 1022592152\;\allowbreak 1997621878\;\allowbreak 7158145065\;\allowbreak 3983353151\;\allowbreak 0107015457\;\allowbreak 7883472057\;\allowbreak 0749108204\;\allowbreak 5184304399\;\allowbreak 5243757431\;\allowbreak 6290130796\;\allowbreak 6706302021\;\allowbreak 4030915576\;\allowbreak 6944114149\;\allowbreak 8216409036\;\allowbreak 8608799048\;\allowbreak 7514863258\;\allowbreak 0261593341\;\allowbreak 2604042806\;\allowbreak 1831153388\;\allowbreak 8228299643\;\allowbreak 2818073721\;\allowbreak 7598097502\;\allowbreak 9726516052\;\allowbreak 3186682520\;\allowbreak 8085612366\;\allowbreak 2306777645\;\allowbreak 6599286563\;\allowbreak 6147443519\;\allowbreak 6195005945\;\allowbreak 3032104637\;\allowbreak 3365041617\;\allowbreak 1224732461\;\allowbreak 3555291319\;\allowbreak 8573127229\;\allowbreak 4887039239\;\allowbreak 00\underline{1189}0\underline{606}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{853}\enspace $1172332942\;\allowbreak 5556858147\;\allowbreak 7139507620\;\allowbreak 1641266119\;\allowbreak 5779601406\;\allowbreak 7995310668\;\allowbreak 2297772567\;\allowbreak 4091441969\;\allowbreak 5193434935\;\allowbreak 5216881594\;\allowbreak 3728018757\;\allowbreak 3270808909\;\allowbreak 7303634232\;\allowbreak 1219226260\;\allowbreak 2579132473\;\allowbreak 6225087924\;\allowbreak 9706916764\;\allowbreak 3610785463\;\allowbreak 0715123094\;\allowbreak 9589683470\;\allowbreak 1055099648\;\allowbreak 300\underline{1172}33\underline{2}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{857}\enspace $1166861143\;\allowbreak 5239206534\;\allowbreak 4224037339\;\allowbreak 5565927654\;\allowbreak 6091015169\;\allowbreak 1948658109\;\allowbreak 6849474912\;\allowbreak 4854142357\;\allowbreak 0595099183\;\allowbreak 1971995332\;\allowbreak 5554259043\;\allowbreak 1738623103\;\allowbreak 8506417736\;\allowbreak 2893815635\;\allowbreak 9393232205\;\allowbreak 3675612602\;\allowbreak 1003500583\;\allowbreak 4305717619\;\allowbreak 6032672112\;\allowbreak 0186697782\;\allowbreak 9638273045\;\allowbreak 5075845974\;\allowbreak 3290548424\;\allowbreak 7374562427\;\allowbreak 0711785297\;\allowbreak 5495915985\;\allowbreak 9976662777\;\allowbreak 1295215869\;\allowbreak 3115519253\;\allowbreak 2088681446\;\allowbreak 9078179696\;\allowbreak 6161026837\;\allowbreak 8063010501\;\allowbreak 7502917152\;\allowbreak 8588098016\;\allowbreak 3360560093\;\allowbreak 3488914819\;\allowbreak 1365227537\;\allowbreak 9229871645\;\allowbreak 2742123687\;\allowbreak 2812135355\;\allowbreak 8926487747\;\allowbreak 9579929988\;\allowbreak 3313885647\;\allowbreak 6079346557\;\allowbreak 7596266044\;\allowbreak 3407234539\;\allowbreak 0898483080\;\allowbreak 5134189031\;\allowbreak 5052508751\;\allowbreak 4585764294\;\allowbreak 0490081680\;\allowbreak 2800466744\;\allowbreak 4574095682\;\allowbreak 6137689614\;\allowbreak 9358226371\;\allowbreak 0618436406\;\allowbreak 0676779463\;\allowbreak 2438739789\;\allowbreak 9649941656\;\allowbreak 9428238039\;\allowbreak 6732788798\;\allowbreak 1330221703\;\allowbreak 6172695449\;\allowbreak 2415402567\;\allowbreak 0945157526\;\allowbreak 2543757292\;\allowbreak 8821470245\;\allowbreak 0408401400\;\allowbreak 2333722287\;\allowbreak 0478413068\;\allowbreak 8448074679\;\allowbreak 1131855309\;\allowbreak 2182030338\;\allowbreak 3897316219\;\allowbreak 3698949824\;\allowbreak 9708284714\;\allowbreak 1190198366\;\allowbreak 3943990665\;\allowbreak 1108518086\;\allowbreak 3477246207\;\allowbreak 7012835472\;\allowbreak 5787631271\;\allowbreak 8786464410\;\allowbreak 7351225204\;\allowbreak 200700\underline{1166}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{859}\enspace $1164144353\;\allowbreak 8998835855\;\allowbreak 646100\underline{1164}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{863}\enspace $1158748551\;\allowbreak 5643105446\;\allowbreak 1181923522\;\allowbreak 5955967555\;\allowbreak 0405561993\;\allowbreak 0475086906\;\allowbreak 1413673232\;\allowbreak 9084588644\;\allowbreak 2641946697\;\allowbreak 5666280417\;\allowbreak 1494785631\;\allowbreak 5179606025\;\allowbreak 4924681344\;\allowbreak 1483198146\;\allowbreak 0023174971\;\allowbreak 0312862108\;\allowbreak 9223638470\;\allowbreak 4519119351\;\allowbreak 1008111239\;\allowbreak 8609501738\;\allowbreak 1228273464\;\allowbreak 6581691772\;\allowbreak 8852838933\;\allowbreak 9513325608\;\allowbreak 3429895712\;\allowbreak 6303592120\;\allowbreak 5098493626\;\allowbreak 8829663962\;\allowbreak 9200463499\;\allowbreak 4206257242\;\allowbreak 1784472769\;\allowbreak 4090382387\;\allowbreak 0220162224\;\allowbreak 7972190034\;\allowbreak 7624565469\;\allowbreak 2931633835\;\allowbreak 4577056778\;\allowbreak 6790266512\;\allowbreak 1668597914\;\allowbreak 2526071842\;\allowbreak 4101969872\;\allowbreak 5376593279\;\allowbreak 2584009269\;\allowbreak 9884125144\;\allowbreak 8435689455\;\allowbreak 3881807647\;\allowbreak 7404403244\;\allowbreak 4959443800\;\allowbreak 6952491309\;\allowbreak 3858632676\;\allowbreak 7091541135\;\allowbreak 5735805330\;\allowbreak 2433371958\;\allowbreak 2850521436\;\allowbreak 8482039397\;\allowbreak 4507531865\;\allowbreak 5851680185\;\allowbreak 3997682502\;\allowbreak 8968713789\;\allowbreak 1077636152\;\allowbreak 9548088064\;\allowbreak 8899188876\;\allowbreak 0139049826\;\allowbreak 1877172653\;\allowbreak 5341830822\;\allowbreak 7114716106\;\allowbreak 6048667439\;\allowbreak 1657010438\;\allowbreak 7369640787\;\allowbreak 9490150637\;\allowbreak 3117033603\;\allowbreak 7079953650\;\allowbreak 0579374275\;\allowbreak 7821552723\;\allowbreak 0590961761\;\allowbreak 2977983777\;\allowbreak 5202780996\;\allowbreak 5237543453\;\allowbreak 0706836616\;\allowbreak 4542294322\;\allowbreak 1320973348\;\allowbreak 7833140208\;\allowbreak 5747392815\;\allowbreak 7589803012\;\allowbreak 7462340672\;\allowbreak 0741599073\;\allowbreak 00\underline{11587485}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\endgroup

\begingroup\raggedright\interlinepenalty=10000 
\par\noindent\SourceLeaf{440}\hangindent=3em\hangafter=1\makebox[2.4em][r]{877}\enspace $1140250855\;\allowbreak 1881413911\;\allowbreak 0604332953\;\allowbreak 2497149372\;\allowbreak 8620296465\;\allowbreak 2223489167\;\allowbreak 6168757126\;\allowbreak 5678449258\;\allowbreak 8369441277\;\allowbreak 0809578107\;\allowbreak 1835803876\;\allowbreak 8529076396\;\allowbreak 8072976054\;\allowbreak 7320410490\;\allowbreak 3078677309\;\allowbreak 0079817559\;\allowbreak 8631698973\;\allowbreak 7742303306\;\allowbreak 7274800456\;\allowbreak 1003420752\;\allowbreak 5655644241\;\allowbreak 7331812998\;\allowbreak 8597491448\;\allowbreak 1185860889\;\allowbreak 3956670467\;\allowbreak 5028506271\;\allowbreak 3797035347\;\allowbreak 7765108323\;\allowbreak 8312428734\;\allowbreak 3215507411\;\allowbreak 6305587229\;\allowbreak 1904218928\;\allowbreak 1641961231\;\allowbreak 4709236031\;\allowbreak 9270239452\;\allowbreak 6795895096\;\allowbreak 9213226909\;\allowbreak 9201824401\;\allowbreak 3683010262\;\allowbreak 2576966932\;\allowbreak 7251995438\;\allowbreak 9965792474\;\allowbreak 3443557582\;\allowbreak 66818700\underline{11}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{881}\enspace $1135073779\;\allowbreak 7956867196\;\allowbreak 3677639046\;\allowbreak 5380249716\;\allowbreak 2315550510\;\allowbreak 7832009080\;\allowbreak 5902383654\;\allowbreak 9375709421\;\allowbreak 1123723041\;\allowbreak 9977298524\;\allowbreak 4040862656\;\allowbreak 0726447219\;\allowbreak 0692395005\;\allowbreak 6753688989\;\allowbreak 7843359818\;\allowbreak 3881952326\;\allowbreak 9012485811\;\allowbreak 5777525539\;\allowbreak 1600454029\;\allowbreak 5119182746\;\allowbreak 8785471055\;\allowbreak 6186152099\;\allowbreak 8864926220\;\allowbreak 2043132803\;\allowbreak 6322360953\;\allowbreak 4619750283\;\allowbreak 7684449489\;\allowbreak 2167990919\;\allowbreak 4097616345\;\allowbreak 0624290578\;\allowbreak 8876276958\;\allowbreak 0022701475\;\allowbreak 5959137343\;\allowbreak 9273552780\;\allowbreak 9307604994\;\allowbreak 3246311010\;\allowbreak 2156640181\;\allowbreak 6118047673\;\allowbreak 0987514188\;\allowbreak 4222474460\;\allowbreak 8399545970\;\allowbreak 4880817253\;\allowbreak 1214528944\;\allowbreak 3813847900\;\allowbreak \underline{1}135\underline{0}73779\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{883}\enspace $1132502831\;\allowbreak 2570781426\;\allowbreak 9535673839\;\allowbreak 1845979614\;\allowbreak 9490373725\;\allowbreak 9343148357\;\allowbreak 8708946772\;\allowbreak 3669309173\;\allowbreak 2729331823\;\allowbreak 3295583238\;\allowbreak 9580973952\;\allowbreak 4348810872\;\allowbreak 0271800679\;\allowbreak 5016987542\;\allowbreak 4688561721\;\allowbreak 4043035107\;\allowbreak 5877689694\;\allowbreak 2242355605\;\allowbreak 8890147225\;\allowbreak 3680634201\;\allowbreak 5855039637\;\allowbreak 5990939977\;\allowbreak 3499433748\;\allowbreak 5843714609\;\allowbreak 2865232163\;\allowbreak 0804077010\;\allowbreak 1925754813\;\allowbreak 1370328425\;\allowbreak 8210645526\;\allowbreak 6138165345\;\allowbreak 4133635334\;\allowbreak 0883352208\;\allowbreak 3805209513\;\allowbreak 0237825594\;\allowbreak 5639864099\;\allowbreak 6602441506\;\allowbreak 2287655719\;\allowbreak 1392978482\;\allowbreak 4462061155\;\allowbreak 1528878822\;\allowbreak 1970554926\;\allowbreak 3873159682\;\allowbreak 8992072480\;\allowbreak 1812004530\;\allowbreak 0\underline{11325028}3\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{887}\enspace $1127395715\;\allowbreak 8962795941\;\allowbreak 3754227733\;\allowbreak 9346110484\;\allowbreak 7801578354\;\allowbreak 0022547914\;\allowbreak 3179255918\;\allowbreak 8275084554\;\allowbreak 6786922209\;\allowbreak 6956031567\;\allowbreak 0800450958\;\allowbreak 2863585118\;\allowbreak 3765501691\;\allowbreak 0935738444\;\allowbreak 1939120631\;\allowbreak 3416009019\;\allowbreak 1657271702\;\allowbreak 3675310033\;\allowbreak 8218714768\;\allowbreak 8838782412\;\allowbreak 6268320180\;\allowbreak 3833145434\;\allowbreak 0473506200\;\allowbreak 6764374295\;\allowbreak 3776775648\;\allowbreak 2525366403\;\allowbreak 6076662908\;\allowbreak 6809470124\;\allowbreak 0135287485\;\allowbreak 9075535512\;\allowbreak 9650507328\;\allowbreak 0721533258\;\allowbreak 1736189402\;\allowbreak 4802705749\;\allowbreak 7181510710\;\allowbreak 2593010146\;\allowbreak 5614430665\;\allowbreak 1634723788\;\allowbreak 0496054114\;\allowbreak 9943630214\;\allowbreak 2051860202\;\allowbreak 9312288613\;\allowbreak 3032694475\;\allowbreak 7609921082\;\allowbreak 2998872604\;\allowbreak 2841037204\;\allowbreak 0586245772\;\allowbreak 2660653889\;\allowbreak 5152198421\;\allowbreak 6459977452\;\allowbreak 0856820744\;\allowbreak 0811724915\;\allowbreak 4453213077\;\allowbreak 7903043968\;\allowbreak 4329199549\;\allowbreak 0417136414\;\allowbreak 8816234498\;\allowbreak 3089064261\;\allowbreak 5558060879\;\allowbreak 3686583990\;\allowbreak 9808342728\;\allowbreak 2976324689\;\allowbreak 9661781285\;\allowbreak 2311161217\;\allowbreak 5873731679\;\allowbreak 8196166854\;\allowbreak 5659526493\;\allowbreak 7993235625\;\allowbreak 7046223224\;\allowbreak 3517474633\;\allowbreak 5963923337\;\allowbreak 0913190529\;\allowbreak 8759864712\;\allowbreak 5140924464\;\allowbreak 4870349492\;\allowbreak 6719278466\;\allowbreak 7418263810\;\allowbreak 5975197294\;\allowbreak 2502818489\;\allowbreak 2897406989\;\allowbreak 8534385569\;\allowbreak 3348365276\;\allowbreak 2119503945\;\allowbreak 8850056369\;\allowbreak 7857948139\;\allowbreak 7970687711\;\allowbreak 3866967305\;\allowbreak 5242390078\;\allowbreak 917700\underline{1127}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{907}\enspace $1102535832\;\allowbreak 4145534729\;\allowbreak 8787210584\;\allowbreak 3439911797\;\allowbreak 1334068357\;\allowbreak 2216097023\;\allowbreak 1532524807\;\allowbreak 0562293274\;\allowbreak 5314222712\;\allowbreak 2381477398\;\allowbreak 0154355016\;\allowbreak 5380374862\;\allowbreak 1830209481\;\allowbreak 8081587651\;\allowbreak 5986769570\;\allowbreak 0\underline{110253583}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{911}\enspace $1097694840\;\allowbreak 8342480790\;\allowbreak 3402854006\;\allowbreak 5861690450\;\allowbreak 0548847420\;\allowbreak 4171240395\;\allowbreak 1701427003\;\allowbreak 2930845225\;\allowbreak 0274423710\;\allowbreak 2085620197\;\allowbreak 5850713501\;\allowbreak 6465422612\;\allowbreak 5137211855\;\allowbreak 1042810098\;\allowbreak 7925356750\;\allowbreak 8232711306\;\allowbreak 2568605927\;\allowbreak 5521405049\;\allowbreak 3962678375\;\allowbreak 4116355653\;\allowbreak 1284302963\;\allowbreak 7760702524\;\allowbreak 6981339187\;\allowbreak 7058177826\;\allowbreak 5642151481\;\allowbreak 8880351262\;\allowbreak 3490669593\;\allowbreak 8529088913\;\allowbreak 2821075740\;\allowbreak 9440175631\;\allowbreak 1745334796\;\allowbreak 9264544456\;\allowbreak 6410537870\;\allowbreak 4720087815\;\allowbreak 5872667398\;\allowbreak 4632272228\;\allowbreak 3205268935\;\allowbreak 2360043907\;\allowbreak 7936333699\;\allowbreak 2316136114\;\allowbreak 1602634467\;\allowbreak 6180021953\;\allowbreak 8968166849\;\allowbreak 6158068057\;\allowbreak 0801317233\;\allowbreak 80900\underline{10}9\underline{76}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\endgroup

\begingroup\raggedright\interlinepenalty=10000 
\par\noindent\SourceLeaf{441}\hangindent=3em\hangafter=1\makebox[2.4em][r]{919}\enspace $1088139281\;\allowbreak 8280739934\;\allowbreak 7116430903\;\allowbreak 1556039173\;\allowbreak 0141458106\;\allowbreak 6376496191\;\allowbreak 5125136017\;\allowbreak 4102285092\;\allowbreak 4918389553\;\allowbreak 8628944504\;\allowbreak 8966267682\;\allowbreak 2633297062\;\allowbreak 0239390642\;\allowbreak 0021762785\;\allowbreak 6365614798\;\allowbreak 6942328618\;\allowbreak 0631120783\;\allowbreak 4602829162\;\allowbreak 1327529923\;\allowbreak 8302502720\;\allowbreak 3482045701\;\allowbreak 8498367791\;\allowbreak 0772578890\;\allowbreak 0979325353\;\allowbreak 6452665941\;\allowbreak 2404787812\;\allowbreak 8400435255\;\allowbreak 7127312295\;\allowbreak 9738846572\;\allowbreak 3612622415\;\allowbreak 6692056583\;\allowbreak 2426550598\;\allowbreak 4766050054\;\allowbreak 4069640914\;\allowbreak 0369967355\;\allowbreak 8215451577\;\allowbreak 8019586507\;\allowbreak 0729053318\;\allowbreak 8248095756\;\allowbreak 2568008705\;\allowbreak 1142546245\;\allowbreak 9194776931\;\allowbreak 4472252448\;\allowbreak 3133841131\;\allowbreak 6648531011\;\allowbreak 9695321001\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{929}\enspace $1076426264\;\allowbreak 8008611410\;\allowbreak 1184068891\;\allowbreak 2809472551\;\allowbreak 1302475780\;\allowbreak 4090419806\;\allowbreak 2432723358\;\allowbreak 4499461786\;\allowbreak 8675995694\;\allowbreak 2949407965\;\allowbreak 5543595263\;\allowbreak 7244348762\;\allowbreak 1097954790\;\allowbreak 0968783638\;\allowbreak 3207750269\;\allowbreak 1065662002\;\allowbreak 1528525296\;\allowbreak 0172228202\;\allowbreak 3681377825\;\allowbreak 6189451022\;\allowbreak 6049515608\;\allowbreak {}^{\mathord{\cdot}}\!1808396124\;\allowbreak 8654467168\;\allowbreak 9989235737\;\allowbreak 3519913885\;\allowbreak 8988159311\;\allowbreak 0871905274\;\allowbreak 4886975242\;\allowbreak 1959095801\;\allowbreak 9375672766\;\allowbreak 4155005382\;\allowbreak 1313240043\;\allowbreak 0570505920\;\allowbreak 3444564047\;\allowbreak 3627556512\;\allowbreak 3789020452\;\allowbreak 0990312163\;\allowbreak 6167922497\;\allowbreak 3089343379\;\allowbreak 9784714747\;\allowbreak 0398277717\;\allowbreak 9763186221\;\allowbreak 7438105489\;\allowbreak 7739504843\;\allowbreak 9181916038\;\allowbreak 7513455328\;\allowbreak 3100107642\quad\mathinner{.\,.\,.\,.}{}^{\mathord{\cdot}}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{937}\enspace $1067235859\;\allowbreak 1248665955\;\allowbreak 1760939167\;\allowbreak 5560298826\;\allowbreak 0405549626\;\allowbreak 4674493062\;\allowbreak 9669156883\;\allowbreak 6712913553\;\allowbreak 8954108858\;\allowbreak 0576307363\;\allowbreak 9274279615\;\allowbreak 7950907150\;\allowbreak 4802561366\;\allowbreak 0618996798\;\allowbreak 2924226254\;\allowbreak 0021344717\;\allowbreak 1824973319\;\allowbreak 1035218783\;\allowbreak 3511205976\;\allowbreak 5208110992\;\allowbreak 5293489861\;\allowbreak 2593383137\;\allowbreak 6734258271\;\allowbreak 0779082177\;\allowbreak 1611526147\;\allowbreak 2785485592\;\allowbreak 3159018143\;\allowbreak 0096051227\;\allowbreak 3212379935\;\allowbreak 9658484525\;\allowbreak 0800426894\;\allowbreak 3436499466\;\allowbreak 3820704375\;\allowbreak 6670224119\;\allowbreak 5304162219\;\allowbreak 8505869797\;\allowbreak 2251867662\;\allowbreak 7534685165\;\allowbreak 4215581643\;\allowbreak 5432230522\;\allowbreak 9455709711\;\allowbreak 8463180362\;\allowbreak 8601921024\;\allowbreak 5464247598\;\allowbreak 7193169690\;\allowbreak 5016008537\;\allowbreak 8868729989\;\allowbreak 3276414087\;\allowbreak 5133404482\;\allowbreak 3906083244\;\allowbreak 3970117395\;\allowbreak 9445037353\;\allowbreak 2550693703\;\allowbreak 3084311632\;\allowbreak 8708644610\;\allowbreak 4589114194\;\allowbreak 2369263607\;\allowbreak 2572038420\;\allowbreak 4909284951\;\allowbreak 9743863393\;\allowbreak 8100320170\;\allowbreak 7577374599\;\allowbreak 7865528281\;\allowbreak 7502668089\;\allowbreak 6478121664\;\allowbreak 8879402347\;\allowbreak 9188900747\;\allowbreak 0651013874\;\allowbreak 0661686232\;\allowbreak 6574172892\;\allowbreak 2091782283\;\allowbreak 8847385272\;\allowbreak 1451440768\;\allowbreak 4098185699\;\allowbreak 0394877267\;\allowbreak 8762006403\;\allowbreak 4151547491\;\allowbreak 9957310565\;\allowbreak 6350053361\;\allowbreak 7929562433\;\allowbreak 2977588046\;\allowbreak 9583778014\;\allowbreak 9413020277\;\allowbreak 4813233724\;\allowbreak 6531483457\;\allowbreak 8441835645\;\allowbreak 6776947705\;\allowbreak 4429028815\;\allowbreak 3681963713\;\allowbreak 9807897545\;\allowbreak 3575240128\;\allowbreak 0683030949\;\allowbreak 8399146211\;\allowbreak 312700\underline{1067}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{941}\enspace $1062699256\;\allowbreak 1105207226\;\allowbreak 3549415515\;\allowbreak 4091392136\;\allowbreak 0255047821\;\allowbreak 4665249734\;\allowbreak 3251859723\;\allowbreak 6981934112\;\allowbreak 6461211477\;\allowbreak 1519659936\;\allowbreak 2380446333\;\allowbreak 6875664187\;\allowbreak 0350690754\;\allowbreak 5164718384\;\allowbreak 6971307120\;\allowbreak 0850159404\;\allowbreak 8884165781\;\allowbreak 0839532412\;\allowbreak 3273113708\;\allowbreak 8204038257\;\allowbreak 1732199787\;\allowbreak 4601487778\;\allowbreak 9585547290\;\allowbreak 1168969181\;\allowbreak 7215727948\;\allowbreak 9904357066\;\allowbreak 9500531349\;\allowbreak 6280552603\;\allowbreak 6131774707\;\allowbreak 7577045696\;\allowbreak 0680127523\;\allowbreak 9107332624\;\allowbreak 8671625929\;\allowbreak 8618490967\;\allowbreak 0563230605\;\allowbreak 7385759829\;\allowbreak 9681190223\;\allowbreak 1668437832\;\allowbreak 0935175345\;\allowbreak 3772582359\;\allowbreak 1923485653\;\allowbreak 5600425079\;\allowbreak 7024442082\;\allowbreak 8905419766\;\allowbreak 2061636556\;\allowbreak 8544102019\;\allowbreak 1285866099\;\allowbreak 8937300743\;\allowbreak 8894792773\;\allowbreak 6450584484\;\allowbreak 5908607863\;\allowbreak 9744952178\;\allowbreak 5334750265\;\allowbreak 6748140276\;\allowbreak 3018065887\;\allowbreak 3538788522\;\allowbreak 8480340063\;\allowbreak 7619553666\;\allowbreak 3124335812\;\allowbreak 9649309245\;\allowbreak 4835281615\;\allowbreak 3028692879\;\allowbreak 9149840595\;\allowbreak 1115834218\;\allowbreak 9160467587\;\allowbreak 6726886291\;\allowbreak 1795961742\;\allowbreak 8267800212\;\allowbreak 5398512221\;\allowbreak 0414452709\;\allowbreak 8831030818\;\allowbreak 2784272051\;\allowbreak 0095642933\;\allowbreak 0499468650\;\allowbreak 3719447396\;\allowbreak 3868225292\;\allowbreak 2422954303\;\allowbreak 9319872476\;\allowbreak 0892667375\;\allowbreak 1328374070\;\allowbreak 1381509032\;\allowbreak 9436769394\;\allowbreak 2614240170\;\allowbreak 0318809776\;\allowbreak 8331562167\;\allowbreak 9064824654\;\allowbreak 6227417640\;\allowbreak 8076514346\;\allowbreak 4399574920\;\allowbreak 2975557917\;\allowbreak 1094580233\;\allowbreak 7938363443\;\allowbreak 1455897980\;\allowbreak 8714133900\;\allowbreak 1062699256\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\endgroup

\begingroup\raggedright\interlinepenalty=10000 
\par\noindent\SourceLeaf{442}\hangindent=3em\hangafter=1\makebox[2.4em][r]{947}\enspace $1055966209\;\allowbreak 0813093980\;\allowbreak 9926082365\;\allowbreak 3643083421\;\allowbreak 3305174234\;\allowbreak 4244984160\;\allowbreak 5068637803\;\allowbreak 5902851108\;\allowbreak 7645195353\;\allowbreak 7486800422\;\allowbreak 3864836325\;\allowbreak 2375923970\;\allowbreak 4329461457\;\allowbreak 2333685322\;\allowbreak 0696937697\;\allowbreak 9936642027\;\allowbreak 4551214361\;\allowbreak 1404435058\;\allowbreak 0781414994\;\allowbreak 7201689545\;\allowbreak 9345300950\;\allowbreak 3695881731\;\allowbreak 7845828933\;\allowbreak 4741288278\;\allowbreak 7750791974\;\allowbreak 6568109820\;\allowbreak 4857444561\;\allowbreak 7740232312\;\allowbreak 5659978880\;\allowbreak 6758183738\;\allowbreak 1203801478\;\allowbreak 3526927138\;\allowbreak 3315733896\;\allowbreak 5153115100\;\allowbreak 3167898627\;\allowbreak 2439281942\;\allowbreak 9778247096\;\allowbreak 0929250263\;\allowbreak 9915522703\;\allowbreak 2734952481\;\allowbreak 5205913410\;\allowbreak 7708553326\;\allowbreak 2935586061\;\allowbreak 2460401267\;\allowbreak 1594508975\;\allowbreak 7127771911\;\allowbreak 2988384371\;\allowbreak 700\underline{1055966}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{953}\enspace $1049317943\;\allowbreak 3368310598\;\allowbreak 1112277019\;\allowbreak 9370409233\;\allowbreak 9979013641\;\allowbreak 1332633788\;\allowbreak 0377754459\;\allowbreak 6012591815\;\allowbreak 3200419727\;\allowbreak 1773347324\;\allowbreak 2392444910\;\allowbreak 8079748163\;\allowbreak 6935991605\;\allowbreak 4564533053\;\allowbreak 5152151101\;\allowbreak 7838405036\;\allowbreak 7261280167\;\allowbreak 8908709338\;\allowbreak 9296956977\;\allowbreak 9643231899\;\allowbreak 2654774396\;\allowbreak 6421825813\;\allowbreak 2214060860\;\allowbreak 4407135362\;\allowbreak 0146904512\;\allowbreak 0671563483\;\allowbreak 7355718782\;\allowbreak 7911857292\;\allowbreak 7597061909\;\allowbreak 7586568730\;\allowbreak 3252885624\;\allowbreak 3441762854\;\allowbreak 1448058761\;\allowbreak 8048268625\;\allowbreak 3934942287\;\allowbreak 5131164742\;\allowbreak 9171038824\;\allowbreak \mathord{.}\!7639034627\;\allowbreak 4921301154\;\allowbreak 2497376705\;\allowbreak 1416579223\;\allowbreak 5047219307\;\allowbreak 4501573976\;\allowbreak 9150052465\;\allowbreak 8971668415\;\allowbreak 5299055613\;\allowbreak 8509968520\;\allowbreak 4616998950\;\allowbreak 6820566631\;\allowbreak 6894018887\;\allowbreak 7229800629\;\allowbreak 5907660020\;\allowbreak 9863588667\;\allowbreak 3662119622\;\allowbreak 2455403987\;\allowbreak 4081846799\;\allowbreak 5802728226\;\allowbreak 6526757607\;\allowbreak 5550891920\;\allowbreak 2518363064\;\allowbreak 0083945435\;\allowbreak 4669464847\;\allowbreak 8488982161\;\allowbreak 5949632738\;\allowbreak 7198321091\;\allowbreak 2906610703\;\allowbreak 0430220356\;\allowbreak 7681007345\;\allowbreak 2256033578\;\allowbreak 1741867785\;\allowbreak 9391395592\;\allowbreak 8646379853\;\allowbreak 0954879328\;\allowbreak 4365162644\;\allowbreak 2812172088\;\allowbreak 1427072402\;\allowbreak 9380902413\;\allowbreak 4312696747\;\allowbreak 1143756558\;\allowbreak 2371458551\;\allowbreak 9412381951\;\allowbreak 7313746065\;\allowbreak 0577124868\;\allowbreak 8352570828\;\allowbreak 9611752360\;\allowbreak 9653725078\;\allowbreak 6988457502\;\allowbreak 6232948583\;\allowbreak 4207764952\;\allowbreak 7806925498\;\allowbreak 4260230849\;\allowbreak 9475341028\;\allowbreak 3315844700\;\allowbreak 9443861490\;\allowbreak 0314795383\;\allowbreak 00\underline{10493179}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{961}\enspace $1040582726\;\allowbreak 3267429760\;\allowbreak 6659729448\;\allowbreak 4911550468\;\allowbreak 2622268470\;\allowbreak 3433922996\;\allowbreak 8782518210\;\allowbreak 1977107180\;\allowbreak 0208116545\;\allowbreak 2653485952\;\allowbreak 1331945889\;\allowbreak 6982310093\;\allowbreak 6524453694\;\allowbreak 0686784599\;\allowbreak 3756503642\;\allowbreak 0395421436\;\allowbreak 0041623309\;\allowbreak 0530697190\;\allowbreak 4266389177\;\allowbreak 9396462018\;\allowbreak 7304890738\;\allowbreak 8137356919\;\allowbreak 8751300728\;\allowbreak 4079084287\;\allowbreak 2008324661\;\allowbreak 8106139438\;\allowbreak 0853277835\;\allowbreak 5879292403\;\allowbreak 7460978147\;\allowbreak 7627471383\;\allowbreak 9750260145\;\allowbreak 6815816857\;\allowbreak 4401664932\;\allowbreak 3621227887\;\allowbreak 6170655567\;\allowbreak 1175858480\;\allowbreak 7492195629\;\allowbreak 5525494276\;\allowbreak 7950052029\;\allowbreak 1363163371\;\allowbreak 4880332986\;\allowbreak 4724245577\;\allowbreak 5234131113\;\allowbreak 4235171696\;\allowbreak 1498439125\;\allowbreak 9105098855\;\allowbreak 35900\underline{1040}5\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{967}\enspace $1034126163\;\allowbreak 3919338159\;\allowbreak 2554291623\;\allowbreak 5780765253\;\allowbreak 3609100310\;\allowbreak 2378490175\;\allowbreak 8014477766\;\allowbreak 2874870734\;\allowbreak 2295760082\;\allowbreak 7300930713\;\allowbreak 5470527404\;\allowbreak 3433298862\;\allowbreak 4612202688\;\allowbreak 7280248190\;\allowbreak 2792140641\;\allowbreak 1582213029\;\allowbreak 9896587383\;\allowbreak 6608066184\;\allowbreak 0744570837\;\allowbreak 6421923474\;\allowbreak 6639089968\;\allowbreak 9762150982\;\allowbreak 4198552223\;\allowbreak 3712512926\;\allowbreak 5770423991\;\allowbreak 7269966928\;\allowbreak 6452947259\;\allowbreak 5656670113\;\allowbreak 7538779731\;\allowbreak 1271975180\;\allowbreak 9720785935\;\allowbreak 8841778697\;\allowbreak 00\underline{10341261}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\endgroup

\begingroup\raggedright\interlinepenalty=10000 
\par\noindent\SourceLeaf{443}\hangindent=3em\hangafter=1\makebox[2.4em][r]{971}\enspace $1029866117\;\allowbreak 4047373841\;\allowbreak 4006179196\;\allowbreak 7044284243\;\allowbreak 0484037075\;\allowbreak 1802265705\;\allowbreak 4582904222\;\allowbreak 4510813594\;\allowbreak 2327497425\;\allowbreak 3347064881\;\allowbreak 5653964984\;\allowbreak 5520082389\;\allowbreak 2893923789\;\allowbreak 9073120494\;\allowbreak 3357363542\;\allowbreak 7394438722\;\allowbreak 9660144181\;\allowbreak 2564366632\;\allowbreak 3377960865\;\allowbreak 0875386199\;\allowbreak 7940267765\;\allowbreak 1905252317\;\allowbreak 1987641606\;\allowbreak 5911431513\;\allowbreak 9031925849\;\allowbreak 6395468589\;\allowbreak 0834191555\;\allowbreak 0978372811\;\allowbreak 5345005149\;\allowbreak 3305870236\;\allowbreak 8692070030\;\allowbreak 8959835221\;\allowbreak 4212152420\;\allowbreak 1853759011\;\allowbreak 3285272914\;\allowbreak 5211122554\;\allowbreak 0679711637\;\allowbreak 4871266735\;\allowbreak 3244078269\;\allowbreak 8249227600\;\allowbreak 4119464469\;\allowbreak 6189495365\;\allowbreak 6024716786\;\allowbreak 8177136972\;\allowbreak 1936148300\;\allowbreak 7209062821\;\allowbreak 8331616889\;\allowbreak 8043254376\;\allowbreak 9309989701\;\allowbreak 3388259526\;\allowbreak 2615859938\;\allowbreak 2080329557\;\allowbreak 1575695159\;\allowbreak 6292481977\;\allowbreak 3429454170\;\allowbreak 9577754891\;\allowbreak 8640576725\;\allowbreak 0257466529\;\allowbreak 3511843460\;\allowbreak 3501544799\;\allowbreak 1761071060\;\allowbreak 7621009268\;\allowbreak 7950566426\;\allowbreak 3645726055\;\allowbreak 6127703398\;\allowbreak 5581874356\;\allowbreak 3336766220\;\allowbreak 3913491246\;\allowbreak 1380020597\;\allowbreak 3223480947\;\allowbreak 4768280123\;\allowbreak 5839340885\;\allowbreak 6848609680\;\allowbreak 7415036045\;\allowbreak 3141091658\;\allowbreak 0844490216\;\allowbreak 2718846549\;\allowbreak 9485066941\;\allowbreak 2976313079\;\allowbreak 2996910401\;\allowbreak 6477857878\;\allowbreak 4757981462\;\allowbreak 4098867147\;\allowbreak 2708547888\;\allowbreak 7744593202\;\allowbreak 8836251287\;\allowbreak 3326467559\;\allowbreak 2173017507\;\allowbreak 7239958805\;\allowbreak 3553038105\;\allowbreak 0463439752\;\allowbreak 8321318228\;\allowbreak 6302780638\;\allowbreak 5169927909\;\allowbreak 3717816683\;\allowbreak 8311019567\;\allowbreak 4562306900\;\allowbreak \underline{1029866117}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{977}\enspace $1023541453\;\allowbreak 4288638689\;\allowbreak 8669396110\;\allowbreak 5424769703\;\allowbreak 1729785056\;\allowbreak 2947799385\;\allowbreak 8751279426\;\allowbreak 8167860798\;\allowbreak 3623336745\;\allowbreak 1381780962\;\allowbreak 1289662231\;\allowbreak 3203684749\;\allowbreak 2323439099\;\allowbreak 2835209825\;\allowbreak 9979529178\;\allowbreak 9314227226\;\allowbreak 2026612077\;\allowbreak 7891504605\;\allowbreak 9365404298\;\allowbreak 8741044012\;\allowbreak 2824974411\;\allowbreak 4636642784\;\allowbreak 0327533265\;\allowbreak 0972364380\;\allowbreak 7574206755\;\allowbreak 3735926305\;\allowbreak 0153531218\;\allowbreak 0143295803\;\allowbreak 4800409416\;\allowbreak 5813715455\;\allowbreak 4759467758\;\allowbreak 4442169907\;\allowbreak 8812691914\;\allowbreak 0225179119\;\allowbreak 7543500511\;\allowbreak 7707267144\;\allowbreak 3193449334\;\allowbreak 6980552712\;\allowbreak 3848515864\;\allowbreak 8925281473\;\allowbreak 8996929375\;\allowbreak 6397134083\;\allowbreak 9303991811\;\allowbreak 6683725690\;\allowbreak 8904810644\;\allowbreak 8311156601\;\allowbreak 8423746161\;\allowbreak 7195496417\;\allowbreak 6049129989\;\allowbreak 7645854657\;\allowbreak 1136131013\;\allowbreak 3060388945\;\allowbreak 7523029682\;\allowbreak 7021494370\;\allowbreak 5220061412\;\allowbreak 4872057318\;\allowbreak 3213920163\;\allowbreak 7666325486\;\allowbreak 1821903787\;\allowbreak 1033776867\;\allowbreak 9631525076\;\allowbreak 7656090071\;\allowbreak 6479017400\;\allowbreak 2047082906\;\allowbreak 8577277379\;\allowbreak 7338792221\;\allowbreak 0849539406\;\allowbreak 3459570112\;\allowbreak 5895598771\;\allowbreak 7502558853\;\allowbreak 6335721596\;\allowbreak 7246673490\;\allowbreak 2763561924\;\allowbreak 2579324462\;\allowbreak 6407369498\;\allowbreak 4646878198\;\allowbreak 5670419651\;\allowbreak 9959058341\;\allowbreak 8628454452\;\allowbreak 4053224155\;\allowbreak 5783009211\;\allowbreak 8730808597\;\allowbreak 7482088024\;\allowbreak 5649948822\;\allowbreak 9273285568\;\allowbreak 0655066530\;\allowbreak 1944728761\;\allowbreak 5148413510\;\allowbreak 7471852610\;\allowbreak 0307062436\;\allowbreak 0286591606\;\allowbreak 9600818833\;\allowbreak 1627430910\;\allowbreak 9518935516\;\allowbreak 8884339815\;\allowbreak 7625383828\;\allowbreak 0450358239\;\allowbreak 508700\underline{1023}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{983}\enspace $1017293997\;\allowbreak 9654120040\;\allowbreak 6917599186\;\allowbreak 1648016276\;\allowbreak 7039674465\;\allowbreak 9206510681\;\allowbreak 5869786368\;\allowbreak 2604272634\;\allowbreak 7914547304\;\allowbreak 1709053916\;\allowbreak 5818921668\;\allowbreak 3621566632\;\allowbreak 7568667344\;\allowbreak 8626653102\;\allowbreak 7466937945\;\allowbreak 0661241098\;\allowbreak 6775178026\;\allowbreak 4496439471\;\allowbreak 0071210579\;\allowbreak 8575788402\;\allowbreak 8484231943\;\allowbreak 0315361159\;\allowbreak 3692777212\;\allowbreak 6144455747\;\allowbreak 7110885045\;\allowbreak 7782299084\;\allowbreak 4354018311\;\allowbreak 2919633774\;\allowbreak 1607324516\;\allowbreak 7853509664\;\allowbreak 2929806714\;\allowbreak 1403865717\;\allowbreak 1922685656\;\allowbreak 1546286876\;\allowbreak 9074262461\;\allowbreak 8514750762\;\allowbreak 9704984740\;\allowbreak 5900305188\;\allowbreak 1993896236\;\allowbreak 0122075279\;\allowbreak 7558494404\;\allowbreak 8830111902\;\allowbreak 3397761953\;\allowbreak 2044760935\;\allowbreak 9104781281\;\allowbreak 7904374364\;\allowbreak 1912512716\;\allowbreak 1749745676\;\allowbreak 5005086469\;\allowbreak 9898270600\;\allowbreak 2034587995\;\allowbreak 9308240081\;\allowbreak 3835198372\;\allowbreak 3296032553\;\allowbreak 4079348931\;\allowbreak 8413021363\;\allowbreak 1739572736\;\allowbreak 5208545269\;\allowbreak 5829094608\;\allowbreak 3418107833\;\allowbreak 1637843336\;\allowbreak 7243133265\;\allowbreak 5137334689\;\allowbreak 7253306205\;\allowbreak 4933875890\;\allowbreak 1322482197\;\allowbreak 3550556052\;\allowbreak 8992878942\;\allowbreak 0142421159\;\allowbreak 7151576805\;\allowbreak 6968463886\;\allowbreak 0630722278\;\allowbreak 7385554425\;\allowbreak 2288911495\;\allowbreak 4221770091\;\allowbreak 5564598168\;\allowbreak 8708036622\;\allowbreak 5839267548\;\allowbreak 3214649033\;\allowbreak 5707019328\;\allowbreak 5859613428\;\allowbreak 2807731434\;\allowbreak 3845371312\;\allowbreak 3092573753\;\allowbreak 8148524923\;\allowbreak 7029501525\;\allowbreak 9409969481\;\allowbreak 1800610376\;\allowbreak 3987792472\;\allowbreak 0244150559\;\allowbreak 5116988809\;\allowbreak 7660223804\;\allowbreak 6795523906\;\allowbreak 4089521871\;\allowbreak 8209562563\;\allowbreak 5808748728\;\allowbreak 3825025432\;\allowbreak 3499491353\;\allowbreak 00\underline{10172939}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\endgroup

\begingroup\small\raggedright\interlinepenalty=10000 
\par\noindent\SourceLeaf{444}\hangindent=3em\hangafter=1\makebox[2.4em][r]{991}\enspace $1009081735\;\allowbreak 6205852674\;\allowbreak 0665993945\;\allowbreak 5095862764\;\allowbreak 8839556004\;\allowbreak 0363269424\;\allowbreak 8234106962\;\allowbreak 6639757820\;\allowbreak 3834510595\;\allowbreak 3582240161\;\allowbreak 4530776992\;\allowbreak 9364278506\;\allowbreak 5590312815\;\allowbreak 3380423814\;\allowbreak 3289606458\;\allowbreak 1231079717\;\allowbreak 4571140262\;\allowbreak 3612512613\;\allowbreak 5216952573\;\allowbreak 1584258324\;\allowbreak 9243188698\;\allowbreak 9845610494\;\allowbreak 4500504540\;\allowbreak 8678102926\;\allowbreak 3370332996\;\allowbreak 9727547931\;\allowbreak 3824419778\;\allowbreak 0020181634\;\allowbreak 7124117053\;\allowbreak 4813319878\;\allowbreak 9101917255\;\allowbreak 2976791120\;\allowbreak 0807265388\;\allowbreak 4964682139\;\allowbreak 2532795156\;\allowbreak 4076690211\;\allowbreak 9071644803\;\allowbreak 2290615539\;\allowbreak 8587285570\;\allowbreak 1311806256\;\allowbreak 3067608476\;\allowbreak 2865792129\;\allowbreak 1624621594\;\allowbreak 3491422805\;\allowbreak 2472250252\;\allowbreak 2704339051\;\allowbreak 4631685166\;\allowbreak \mathord{.}\!4984863773\;\allowbreak 9656912209\;\allowbreak 88900\underline{10090}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\noindent\hangindent=3em\hangafter=1\makebox[2.4em][r]{997}\enspace $1003009027\;\allowbreak 0812437311\;\allowbreak 9358074222\;\allowbreak 6680040120\;\allowbreak 3610832497\;\allowbreak 4924774322\;\allowbreak 9689067201\;\allowbreak 6048144433\;\allowbreak 2998996990\;\allowbreak 9729187562\;\allowbreak 6880641925\;\allowbreak 7773319959\;\allowbreak 8796389167\;\allowbreak 5025075225\;\allowbreak 6770310932\;\allowbreak 7983951855\;\allowbreak 566700\underline{1003}\quad\mathinner{.\,.\,.\,.}$\par\smallskip

\par\endgroup

\clearpage
\SourceLeaf{445}%
\pdfbookmark[0]{Tafel der Häufigkeit der Primzahlen}{de-prime-frequency-table}\hypertarget{de-prime-frequency-table}{}\zlabel{de-prime-frequency-table}
\GaussNewcommand{\BookRunningTitle}{Tafel der Häufigkeit der Primzahlen}
\begin{center}
{\large TAFEL DER}\\[3pt]
{\large HÄUFIGKEIT DER PRIMZAHLEN.}
\end{center}

\begingroup\fontsize{10}{10.5}\selectfont\setlength{\tabcolsep}{1.45pt}
\GaussNewcommand{\arraystretch}{1.0}\centering
\noindent\begin{tabular}{@{}rr|rr|rr|rr|rr|rr|rr|rr|rr|rr@{}}\hline
\SourceLeaf{446}1 & 168 & 51 & 89 & 101 & 81 & 151 & 85 & 201 & 77 & 251 & 71 & 301 & 85 & 351 & 74 & 401 & 70 & 451 & 92 \\
2 & 135 & 52 & 97 & 102 & 93 & 152 & 90 & 202 & 87 & 252 & 88 & 302 & 83 & 352 & 80 & 402 & 71 & 452 & 76 \\
3 & 127 & 53 & 89 & 103 & 87 & 153 & 88 & 203 & 78 & 253 & 78 & 303 & 72 & 353 & 82 & 403 & 76 & 453 & 63 \\
4 & 120 & 54 & 92 & 104 & 80 & 154 & 77 & 204 & 78 & 254 & 81 & 304 & 84 & 354 & 79 & 404 & 75 & 454 & 72 \\
5 & 119 & 55 & 90 & 105 & 91 & 155 & 84 & 205 & 77 & 255 & 76 & 305 & 88 & 355 & 87 & 405 & 70 & 455 & 74 \\
6 & 114 & 56 & 93 & 106 & 82 & 156 & 85 & 206 & 85 & 256 & 87 & 306 & 80 & 356 & 79 & 406 & 83 & 456 & 82 \\
7 & 117 & 57 & 99 & 107 & 92 & 157 & 76 & 207 & 83 & 257 & 72 & 307 & 82 & 357 & 67 & 407 & 67 & 457 & 73 \\
8 & 107 & 58 & 91 & 108 & 76 & 158 & 88 & 208 & 87 & 258 & 78 & 308 & 73 & 358 & 80 & 408 & 81 & 458 & 77 \\
9 & 110 & 59 & 90 & 109 & 91 & 159 & 87 & 209 & 85 & 259 & 86 & 309 & 76 & 359 & 83 & 409 & 79 & 459 & 75 \\
10 & 112 & 60 & 94 & 110 & 88 & 160 & 85 & 210 & 88 & 260 & 76 & 310 & 80 & 360 & 71 & 410 & 82 & 460 & 68 \\[1pt]
11 & 106 & 61 & 88 & 111 & 83 & 161 & 85 & 211 & 84 & 261 & 77 & 311 & 79 & 361 & 68 & 411 & 73 & 461 & 77 \\
12 & 103 & 62 & 87 & 112 & 84 & 162 & 84 & 212 & 86 & 262 & 73 & 312 & 69 & 362 & 79 & 412 & 81 & 462 & 69 \\
13 & 109 & 63 & 88 & 113 & 81 & 163 & 81 & 213 & 69 & 263 & 79 & 313 & 86 & 363 & 76 & 413 & 74 & 463 & 74 \\
14 & 105 & 64 & 93 & 114 & 88 & 164 & 83 & 214 & 81 & 264 & 84 & 314 & 86 & 364 & 84 & 414 & 69 & 464 & 77 \\
15 & 102 & 65 & 80 & 115 & 82 & 165 & 77 & 215 & 86 & 265 & 80 & 315 & 76 & 265 & 77 & 415 & 90 & 465 & 85 \\
16 & 108 & 66 & 98 & 116 & 93 & 166 & 80 & 216 & 74 & 266 & 78 & 316 & 77 & 366 & 77 & 416 & 80 & 466 & 74 \\
17 & 98 & 67 & 84 & 117 & 81 & 167 & 81 & 217 & 76 & 267 & 87 & 317 & 84 & 367 & 85 & 417 & 67 & 467 & 69 \\
18 & 104 & 68 & 99 & 118 & 90 & 168 & 83 & 218 & 80 & 268 & 94 & 318 & 84 & 368 & 79 & 418 & 82 & 468 & 83 \\
19 & 94 & 69 & 80 & 119 & 79 & 169 & 73 & 219 & 84 & 269 & 75 & 319 & 81 & 369 & 72 & 419 & 85 & 469 & 85 \\
20 & 102 & 70 & 81 & 120 & 87 & 170 & 87 & 220 & 91 & 270 & 78 & 320 & 86 & 370 & 68 & 420 & 75 & 470 & 72 \\[1pt]
21 & 98 & 71 & 98 & 121 & 88 & 171 & 87 & 221 & 78 & 271 & 84 & 321 & 79 & 371 & 70 & 421 & 75 & 471 & 87 \\
22 & 104 & 72 & 95 & 122 & 86 & 172 & 81 & 222 & 80 & 272 & 78 & 322 & 80 & 372 & 76 & 422 & 73 & 472 & 78 \\
23 & 100 & 73 & 90 & 123 & 88 & 173 & 89 & 223 & 81 & 273 & 83 & 323 & 81 & 373 & 81 & 423 & 77 & 473 & 73 \\
24 & 104 & 74 & 83 & 124 & 88 & 174 & 79 & 224 & 80 & 274 & 71 & 324 & 71 & 374 & 73 & 424 & 83 & 474 & 78 \\
25 & 94 & 75 & 92 & 125 & 83 & 175 & 83 & 225 & 83 & 275 & 80 & 325 & 87 & 375 & 82 & 425 & 81 & 475 & 80 \\
26 & 98 & 76 & 91 & 126 & 84 & 176 & 75 & 226 & 84 & 276 & 83 & 326 & 85 & 376 & 85 & 426 & 74 & 476 & 86 \\
27 & 101 & 77 & 83 & 127 & 83 & 177 & 95 & 227 & 76 & 277 & 83 & 327 & 73 & 377 & 80 & 427 & 71 & 477 & 75 \\
28 & 94 & 78 & 95 & 128 & 86 & 178 & 73 & 228 & 80 & 278 & 74 & 328 & 86 & 378 & 71 & 428 & 78 & 478 & 69 \\
29 & 98 & 79 & 84 & 129 & 89 & 179 & 89 & 229 & 89 & 279 & 81 & 329 & 73 & 379 & 77 & 429 & 71 & 479 & 85 \\
30 & 92 & 80 & 91 & 130 & 83 & 180 & 94 & 230 & 88 & 280 & 73 & 330 & 81 & 380 & 83 & 430 & 89 & 480 & 71 \\[1pt]
31 & 95 & 81 & 88 & 131 & 85 & 181 & 71 & 231 & 84 & 281 & 87 & 331 & 80 & 381 & 72 & 431 & 76 & 481 & 77 \\
32 & 92 & 82 & 92 & 132 & 83 & 182 & 79 & 232 & 78 & 282 & 85 & 332 & 82 & 382 & 76 & 432 & 79 & 482 & 78 \\
33 & 106 & 83 & 89 & 133 & 87 & 183 & 91 & 233 & 76 & 283 & 77 & 333 & 72 & 383 & 74 & 433 & 84 & 483 & 82 \\
34 & 100 & 84 & 84 & 134 & 82 & 184 & 79 & 234 & 71 & 284 & 72 & 334 & 80 & 384 & 81 & 434 & 80 & 484 & 75 \\
35 & 94 & 85 & 87 & 135 & 80 & 185 & 83 & 235 & 87 & 285 & 90 & 335 & 77 & 385 & 78 & 435 & 85 & 485 & 65 \\
36 & 92 & 86 & 85 & 136 & 89 & 186 & 91 & 236 & 73 & 286 & 77 & 336 & 77 & 386 & 80 & 436 & 82 & 486 & 63 \\
37 & 99 & 87 & 88 & 137 & 96 & 187 & 79 & 237 & 76 & 287 & 71 & 337 & 84 & 387 & 78 & 437 & 73 & 487 & 82 \\
38 & 94 & 88 & 93 & 138 & 80 & 188 & 87 & 238 & 73 & 288 & 71 & 338 & 80 & 388 & 69 & 438 & 70 & 488 & 78 \\
39 & 90 & 89 & 76 & 139 & 85 & 189 & 80 & 239 & 87 & 289 & 85 & 339 & 77 & 389 & 75 & 439 & 75 & 489 & 83 \\
40 & 96 & 90 & 94 & 140 & 84 & 190 & 88 & 240 & 79 & 290 & 84 & 340 & 68 & 390 & 84 & 440 & 75 & 490 & 78 \\[1pt]
41 & 88 & 91 & 89 & 141 & 87 & 191 & 75 & 241 & 80 & 291 & 84 & 341 & 84 & 391 & 81 & 441 & 79 & 491 & 78 \\
42 & 101 & 92 & 85 & 142 & 87 & 192 & 81 & 242 & 91 & 292 & 77 & 342 & 77 & 392 & 79 & 442 & 72 & 492 & 76 \\
43 & 102 & 93 & 97 & 143 & 82 & 193 & 89 & 243 & 76 & 293 & 78 & 343 & 77 & 393 & 86 & 443 & 85 & 493 & 67 \\
44 & 85 & 94 & 86 & 144 & 77 & 194 & 84 & 244 & 77 & 294 & 68 & 344 & 80 & 394 & 87 & 444 & 88 & 494 & 82 \\
45 & 96 & 95 & 87 & 145 & 79 & 195 & 74 & 245 & 78 & 295 & 85 & 345 & 80 & 395 & 75 & 445 & 82 & 495 & 80 \\
46 & 86 & 96 & 95 & 146 & 85 & 196 & 85 & 246 & 80 & 296 & 75 & 346 & 76 & 396 & 72 & 446 & 68 & 496 & 87 \\
47 & 90 & 97 & 84 & 147 & 84 & 197 & 76 & 247 & 84 & 297 & 82 & 347 & 80 & 397 & 75 & 447 & 68 & 497 & 68 \\
48 & 95 & 98 & 82 & 148 & 83 & 198 & 87 & 248 & 79 & 298 & 73 & 348 & 82 & 398 & 75 & 448 & 73 & 498 & 81 \\
49 & 89 & 99 & 87 & 149 & 83 & 199 & 96 & 249 & 88 & 299 & 73 & 349 & 77 & 399 & 82 & 449 & 70 & 499 & 72 \\
50 & 98 & 100 & 87 & 150 & 91 & 200 & 77 & 250 & 80 & 300 & 78 & 350 & 82 & 400 & 81 & 450 & 80 & 500 & 81 \\
\hline\end{tabular}\par\endgroup

\clearpage
\begingroup\fontsize{10}{10.5}\selectfont\setlength{\tabcolsep}{1.45pt}
\GaussNewcommand{\arraystretch}{1.0}\centering
\noindent\begin{tabular}{@{}rr|rr|rr|rr|rr|rr|rr|rr|rr|rr@{}}\hline
\SourceLeaf{447}501 & 78 & 551 & 79 & 601 & 75 & 651 & 61 & 701 & 75 & 751 & 68 & 801 & 85 & 851 & 70 & 901 & 74 & 951 & 76 \\
502 & 74 & 552 & 75 & 602 & 73 & 652 & 74 & 702 & 71 & 752 & 85 & 802 & 66 & 852 & 77 & 902 & 73 & 952 & 70 \\
503 & 67 & 553 & 71 & 603 & 83 & 653 & 85 & 703 & 81 & 753 & 73 & 803 & 70 & 853 & 74 & 903 & 70 & 953 & 78 \\
504 & 76 & 554 & 80 & 604 & 76 & 654 & 69 & 704 & 71 & 754 & 71 & 804 & 69 & 854 & 66 & 904 & 63 & 954 & 65 \\
505 & 76 & 555 & 77 & 605 & 73 & 655 & 78 & 705 & 87 & 755 & 83 & 805 & 78 & 855 & 71 & 905 & 81 & 955 & 73 \\
506 & 83 & 556 & 61 & 606 & 74 & 656 & 73 & 706 & 68 & 756 & 70 & 806 & 79 & 856 & 73 & 906 & 70 & 956 & 76 \\
507 & 76 & 557 & 88 & 607 & 72 & 657 & 71 & 707 & 82 & 757 & 66 & 807 & 68 & 857 & 78 & 907 & 80 & 957 & 58 \\
508 & 71 & 558 & 68 & 608 & 78 & 658 & 70 & 708 & 74 & 758 & 68 & 808 & 70 & 858 & 76 & 908 & 80 & 958 & 69 \\
509 & 76 & 559 & 74 & 609 & 78 & 659 & 79 & 709 & 77 & 759 & 79 & 809 & 69 & 859 & 69 & 909 & 79 & 959 & 77 \\
510 & 75 & 560 & 77 & 610 & 80 & 660 & 73 & 710 & 77 & 760 & 77 & 810 & 78 & 860 & 71 & 910 & 82 & 960 & 69 \\[1pt]
511 & 72 & 561 & 86 & 611 & 73 & 661 & 83 & 711 & 78 & 761 & 77 & 811 & 78 & 861 & 77 & 911 & 62 & 961 & 68 \\
512 & 82 & 562 & 61 & 612 & 71 & 662 & 70 & 712 & 76 & 762 & 80 & 812 & 72 & 862 & 74 & 912 & 81 & 962 & 88 \\
513 & 70 & 563 & 83 & 613 & 76 & 663 & 74 & 713 & 72 & 763 & 68 & 813 & 69 & 863 & 83 & 913 & 71 & 963 & 71 \\
514 & 77 & 564 & 67 & 614 & 79 & 664 & 77 & 714 & 73 & 764 & 79 & 814 & 72 & 864 & 60 & 914 & 54 & 964 & 74 \\
515 & 81 & 565 & 77 & 615 & 71 & 665 & 77 & 715 & 66 & 765 & 72 & 815 & 78 & 865 & 80 & 915 & 73 & 965 & 74 \\
516 & 66 & 566 & 78 & 616 & 75 & 666 & 77 & 716 & 83 & 766 & 82 & 816 & 69 & 866 & 80 & 916 & 70 & 966 & 70 \\
517 & 85 & 567 & 72 & 617 & 85 & 667 & 73 & 717 & 69 & 767 & 78 & 817 & 75 & 867 & 68 & 917 & 72 & 967 & 73 \\
518 & 83 & 568 & 72 & 618 & 81 & 668 & 73 & 718 & 65 & 768 & 68 & 818 & 75 & 868 & 78 & 918 & 79 & 968 & 66 \\
519 & 76 & 569 & 71 & 619 & 67 & 669 & 66 & 719 & 67 & 769 & 77 & 819 & 62 & 869 & 80 & 919 & 75 & 969 & 75 \\
520 & 78 & 570 & 80 & 620 & 73 & 670 & 74 & 720 & 74 & 770 & 74 & 820 & 83 & 870 & 73 & 920 & 71 & 970 & 73 \\[1pt]
521 & 73 & 571 & 85 & 621 & 77 & 671 & 75 & 721 & 78 & 771 & 77 & 821 & 75 & 871 & 79 & 921 & 72 & 971 & 76 \\
522 & 83 & 572 & 72 & 622 & 70 & 672 & 76 & 722 & 77 & 772 & 75 & 822 & 72 & 872 & 58 & 922 & 72 & 972 & 78 \\
523 & 79 & 573 & 85 & 623 & 74 & 673 & 76 & 723 & 73 & 773 & 70 & 823 & 84 & 873 & 76 & 923 & 72 & 973 & 74 \\
524 & 69 & 574 & 72 & 624 & 75 & 674 & 77 & 724 & 86 & 774 & 76 & 824 & 78 & 874 & 65 & 924 & 81 & 974 & 63 \\
525 & 77 & 575 & 70 & 625 & 68 & 675 & 69 & 725 & 75 & 775 & 72 & 825 & 71 & 875 & 75 & 925 & 76 & 975 & 85 \\
526 & 79 & 576 & 77 & 626 & 69 & 676 & 75 & 726 & 69 & 776 & 67 & 826 & 81 & 876 & 80 & 926 & 80 & 976 & 70 \\
527 & 84 & 577 & 78 & 627 & 70 & 677 & 74 & 727 & 76 & 777 & 70 & 827 & 78 & 877 & 75 & 927 & 74 & 977 & 66 \\
528 & 72 & 578 & 77 & 628 & 70 & 678 & 63 & 728 & 75 & 778 & 76 & 828 & 69 & 878 & 67 & 928 & 63 & 978 & 60 \\
529 & 70 & 579 & 76 & 629 & 71 & 679 & 82 & 729 & 76 & 779 & 81 & 829 & 69 & 879 & 68 & 929 & 70 & 979 & 80 \\
530 & 78 & 580 & 77 & 630 & 75 & 680 & 83 & 730 & 75 & 780 & 71 & \({}^{\mathord{\cdot}}\!830\) & 68 & 880 & 75 & 930 & 80 & 980 & 65 \\[1pt]
531 & 80 & 581 & 73 & 631 & 67 & 681 & 75 & 731 & 69 & 781 & 70 & 831 & 76 & 881 & 80 & 931 & 69 & 981 & 67 \\
532 & 68 & 582 & 79 & 632 & 81 & 682 & 78 & 732 & 76 & 782 & 82 & 832 & 79 & 882 & 69 & 932 & 69 & 982 & 75 \\
533 & 79 & 583 & 73 & 633 & 77 & 683 & 66 & 733 & 71 & 783 & 68 & 833 & 82 & 883 & 72 & 933 & 76 & 983 & 70 \\
534 & 74 & 584 & 78 & 634 & 70 & 684 & 78 & 734 & 75 & 784 & 74 & 834 & 68 & 884 & 73 & 934 & 68 & 984 & 70 \\
535 & 72 & 585 & 72 & 635 & 82 & 685 & 72 & 735 & 74 & 785 & 75 & 835 & 67 & 885 & 69 & 935 & 81 & 985 & 74 \\
536 & 71 & 586 & 81 & 636 & 78 & 686 & 74 & 736 & 79 & 786 & 77 & 836 & 73 & 886 & 77 & 936 & 68 & 986 & 76 \\
537 & 87 & 587 & 79 & 637 & 73 & 687 & 74 & 737 & 69 & 787 & 70 & 837 & 71 & 887 & 76 & 937 & 71 & 987 & 76 \\
538 & 67 & 588 & 87 & 638 & 74 & 688 & 82 & 738 & 78 & 788 & 73 & 838 & 64 & 888 & 71 & 938 & 71 & 988 & 63 \\
539 & 78 & 589 & 73 & 639 & 59 & 689 & 74 & 739 & 70 & 789 & 80 & 839 & 80 & 889 & 77 & 939 & 72 & 989 & 71 \\
540 & 71 & 590 & 68 & 640 & 72 & 690 & 79 & 740 & 81 & 790 & 68 & 840 & 69 & 890 & 68 & 940 & 68 & 990 & 72 \\[1pt]
541 & 73 & 591 & 71 & 641 & 77 & 691 & 60 & 741 & 67 & 791 & 78 & 841 & 70 & 891 & 68 & 941 & 74 & 991 & 71 \\
542 & 77 & 592 & 67 & 642 & 71 & 692 & 79 & 742 & 74 & 792 & 71 & 842 & 69 & 892 & 80 & 942 & 79 & 992 & 79 \\
543 & 78 & 593 & 80 & 643 & 68 & 693 & 77 & 743 & 73 & 793 & 82 & 843 & 83 & 893 & 69 & 943 & 72 & 993 & 65 \\
544 & 81 & 594 & 77 & 644 & 70 & 694 & 73 & 744 & 67 & 794 & 71 & 844 & 68 & 894 & 72 & 944 & 76 & 994 & 68 \\
545 & 68 & 595 & 78 & 645 & 86 & 695 & 76 & 745 & 64 & 795 & 73 & 845 & 78 & 895 & 74 & 945 & 73 & 995 & 78 \\
546 & 68 & 596 & 77 & 646 & 75 & 696 & 77 & 746 & 67 & 796 & 79 & 846 & 70 & 896 & 80 & 946 & 66 & 996 & 69 \\
547 & 73 & 597 & 79 & 647 & 74 & 697 & 73 & 747 & 76 & 797 & 77 & 847 & 69 & 897 & 64 & 947 & 72 & 997 & 69 \\
548 & 76 & 598 & 73 & 648 & 79 & 698 & 79 & 748 & 71 & 798 & 72 & 848 & 77 & 898 & 75 & 948 & 66 & 998 & 83 \\
549 & 77 & 599 & 72 & 649 & 73 & 699 & 62 & 749 & 76 & 799 & 71 & 849 & 75 & 899 & 76 & 949 & 67 & 999 & 74 \\
550 & 78 & 600 & 73 & 650 & 84 & 700 & 72 & 750 & 72 & 800 & 81 & 850 & 68 & 900 & 61 & 950 & 75 & 1000 & 65 \\
\hline\end{tabular}\par\endgroup

\clearpage
\noindent\begin{minipage}{\linewidth}\centering
\SourceLeaf{448}
\pdfbookmark[1]{1000000...1100000}{de-primefreq-1000000}
\(1000000\mathinner{.\,.\,.}1100000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $0$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ &  \\ \hline
$1$ & $1$ &  &  &  &  &  &  &  &  &  & $1$ \\
$2$ &  & $1$ &  &  &  & $1$ &  & $1$ & $1$ &  & $4$ \\
$3$ &  & $4$ & $2$ & $2$ & $3$ & $1$ & $2$ & $3$ & $3$ & $1$ & $21$ \\
$4$ & $\mathord{.}\!2$ & $8$ & $5$ & $4$ & $3$ & $6$ & $9$ & $4$ & $5$ & $8$ & $54$ \\
$5$ & $11$ & $10$ & $8$ & $18$ & $12$ & $10$ & $10$ & $12$ & $15$ & $8$ & $114$ \\
$6$ & $14$ & $14$ & $18$ & $21$ & $\mathord{\cdot}\!16$ & $22$ & $19$ & $15$ & $17$ & $15$ & $171$ \\
$7$ & $26$ & $17$ & $23$ & $23$ & $24$ & $24$ & $17$ & $22$ & $20$ & $21$ & $217$ \\
$8$ & $19$ & $19$ & $21$ & $7$ & $14$ & $15$ & $20$ & $17$ & $15$ & $17$ & $164$ \\
$9$ & $11$ & $13$ & $9$ & $13$ & $14$ & $14$ & $12$ & $13$ & $11$ & $16$ & $126$ \\
$10$ & $8$ & $6$ & $8$ & $5$ & $9$ & $5$ & $5$ & $9$ & $7$ & $9$ & $71$ \\
$11$ & $6$ & $6$ & $4$ & $6$ & $3$ & $1$ & $3$ & $1$ & $4$ & $5$ & $39$ \\
$12$ & $1$ & $1$ & $2$ & $1$ & $1$ & $1$ & $2$ & $2$ & $1$ &  & $12$ \\
$13$ & $1$ & $1$ &  &  & $1$ &  & $1$ & $1$ & $1$ &  & $6$ \\
$14$ &  &  &  &  &  &  &  &  &  &  &  \\
$15$ &  &  &  &  &  &  &  &  &  &  &  \\
$16$ &  &  &  &  &  &  &  &  &  &  &  \\
\hline
 & $752$ & $719$ & $732$ & $700$ & $731$ & $698$ & $713$ & $722$ & $706$ & $737$ & $7210$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=7212{,}99\]
\end{minipage}\par

\par\medskip
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{1100000...1200000}{de-primefreq-1100000}
\(1100000\mathinner{.\,.\,.}1200000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $0$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ &  \\ \hline
$0$ &  &  &  &  &  &  &  &  &  &  & $0$ \\
$1$ &  &  &  &  & $1$ &  &  &  &  &  & $1$ \\
$2$ &  &  & $1$ &  &  &  & $1$ & $1$ &  & $2$ & $5$ \\
$3$ & $4$ & $3$ & $3$ & $3$ & $3$ & $3$ & $3$ & $2$ &  & $1$ & $25$ \\
$4$ & $5$ & $6$ & $7$ & $5$ & $9$ & $4$ & $4$ & $5$ & $6$ & $6$ & $57$ \\
$5$ & $8$ & $13$ & $10$ & $12$ & $11$ & $11$ & $9$ & $12$ & $12$ & $9$ & $107$ \\
$6$ & $14$ & $20$ & $17$ & $20$ & $17$ & $17$ & $18$ & $16$ & $17$ & $14$ & $170$ \\
$7$ & $21$ & $19$ & $22$ & $19$ & $21$ & $21$ & $20$ & $18$ & $29$ & $27$ & $217$ \\
$8$ & $22$ & $13$ & $10$ & $12$ & $18$ & $20$ & $17$ & $19$ & $9$ & $20$ & $160$ \\
$9$ & $13$ & $14$ & $16$ & $17$ & $7$ & $11$ & $16$ & $14$ & $12$ & $11$ & $131$ \\
$10$ & $9$ & $6$ & $10$ & $10$ & $8$ & $9$ & $6$ & $8$ & $3$ & $8$ & $77$ \\
$11$ & $1$ & $4$ & $2$ & $2$ & $2$ & $1$ & $4$ & $5$ & $9$ & $2$ & $32$ \\
$12$ & $1$ & $1$ & $1$ &  & $2$ & $3$ & $1$ &  & $2$ &  & $11$ \\
$13$ & $1$ & $1$ & $1$ &  &  &  & $1$ &  & $1$ &  & $5$ \\
$14$ & $1$ &  &  &  & $1$ &  &  &  &  &  & $2$ \\
\hline
 & $736$ & $710$ & $716$ & $713$ & $697$ & $725$ & $729$ & $723$ & $735$ & $710$ & $7194$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=7165{,}911\]
\end{minipage}\par

\clearpage
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{1200000...1300000}{de-primefreq-1200000}
\(1200000\mathinner{.\,.\,.}1300000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $0$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ &  \\ \hline
$0$ &  &  &  &  &  &  &  &  &  &  &  \\
$1$ &  &  &  &  &  &  &  & $1$ & $1$ &  & $2$ \\
$2$ & $2$ &  & $2$ & $1$ &  &  &  &  &  & $1$ & $6$ \\
$3$ & $3$ & $2$ & $4$ & $5$ & $4$ & $3$ & $1$ & $4$ & $3$ & $3$ & $32$ \\
$4$ & $7$ & $7$ & $7$ & $3$ & $5$ & $7$ & $12$ & $2$ & $3$ & $10$ & $63$ \\
$5$ & $15$ & $12$ & $12$ & $15$ & $10$ & $14$ & $9$ & $15$ & $6$ & $12$ & $120$ \\
$6$ & $16$ & $14$ & $13$ & $19$ & $17$ & $16$ & $16$ & $15$ & $20$ & $14$ & $160$ \\
$7$ & $24$ & $15$ & $25$ & $24$ & $21$ & $20$ & $15$ & $22$ & $24$ & $24$ & $214$ \\
$8$ & $17$ & $19$ & $16$ & $11$ & $17$ & $15$ & $22$ & $18$ & $19$ & $14$ & $168$ \\
$9$ & $8$ & $12$ & $7$ & $10$ & $12$ & $13$ & $14$ & $13$ & $13$ & $9$ & $111$ \\
$10$ & $3$ & $11$ & $10$ & $8$ & $10$ & $4$ & $5$ & $3$ & $9$ & $10$ & $73$ \\
$11$ & $3$ & $6$ & $3$ & $2$ & $3$ & $5$ & $3$ & $6$ & $1$ & $3$ & $35$ \\
$12$ & $\mathord{\cdot}\!1$ & $1$ & $1$ &  &  & $1$ & $3$ & $1$ & $1$ &  & $9$ \\
$13$ & $1$ & $1$ &  & $1$ &  & $2$ &  &  &  &  & $5$ \\
$14$ &  &  &  & $1$ &  &  &  &  &  &  & $1$ \\
$16$ &  &  &  &  & $1$ &  &  &  &  &  & $1$ \\
\hline
 & $676$ & $744$ & $693$ & $693$ & $724$ & $713$ & $718$ & $709$ & $722$ & $689$ & $7081$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=7123{,}35\]
\end{minipage}\par

\par\medskip
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{1300000...1400000}{de-primefreq-1300000}
\(1300000\mathinner{.\,.\,.}1400000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $0$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ &  \\ \hline
$1$ &  &  &  &  &  & $1$ &  &  &  &  & $1$ \\
$2$ &  & $1$ & $1$ &  & $1$ & $1$ & $1$ & $2$ & $1$ & $1$ & $9$ \\
$3$ & $3$ & $1$ & $1$ & $3$ & $2$ & $2$ & $2$ &  & $5$ &  & $19$ \\
$4$ & $3$ & $10$ & $7$ & $11$ & $6$ & $8$ & $7$ & $6$ & $6$ & $5$ & $69$ \\
$5$ & $17$ & $13$ & $11$ & $11$ & $15$ & $12$ & $8$ & $8$ & $14$ & $10$ & $119$ \\
$6$ & $15$ & $14$ & $17$ & $14$ & $20$ & $18$ & $23$ & $17$ & $16$ & $19$ & $173$ \\
$7$ & $22$ & $18$ & $26$ & $18$ & $21$ & $16$ & $16$ & $28$ & $19$ & $23$ & $207$ \\
$8$ & $14$ & $22$ & $14$ & $16$ & $14$ & $13$ & $21$ & $17$ & $15$ & $15$ & $161$ \\
$9$ & $17$ & $11$ & $12$ & $14$ & $12$ & $9$ & $12$ & $7$ & $13$ & $13$ & $120$ \\
$10$ & $5$ & $6$ & $2$ & $11$ & $5$ & $15$ & $5$ & $8$ & $6$ & $7$ & $70$ \\
$11$ & $4$ & $2$ & $7$ & $1$ & $1$ & $3$ & $3$ & $6$ & $3$ & $3$ & $33$ \\
$12$ &  & $1$ & $2$ & $1$ & $2$ & $2$ & $2$ & $1$ & $1$ & $3$ & $15$ \\
$13$ &  & $1$ &  &  & $1$ &  &  &  & $1$ &  & $3$ \\
$14$ &  &  &  &  &  &  &  &  &  & $1$ & $1$ \\
\hline
 & $709$ & $702$ & $713$ & $705$ & $692$ & $713$ & $709$ & $723$ & $695$ & $737$ & $7098$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=7084{,}48\]
\end{minipage}\par

\clearpage
\noindent\begin{minipage}{\linewidth}\centering
\SourceLeaf{449}
\pdfbookmark[1]{1400000...1500000}{de-primefreq-1400000}
\(1400000\mathinner{.\,.\,.}1500000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $141$ & $142$ & $143$ & $144$ & $145$ & $146$ & $147$ & $148$ & $149$ & $150$ &  \\ \hline
$0$ &  &  &  &  &  &  &  &  &  &  & $0$ \\
$1$ &  &  & $1$ &  & $1$ & $1$ & $1$ &  &  & $1$ & $5$ \\
$2$ &  & $1$ & $1$ &  & $2$ &  &  &  & $2$ & $1$ & $7$ \\
$3$ & $3$ & $3$ & $0$ & $2$ & $1$ & $2$ & $2$ & $4$ & $2$ & $0$ & $19$ \\
$4$ & $8$ & $8$ & $8$ & $4$ & $6$ & $7$ & $9$ & $9$ & $5$ & $8$ & $72$ \\
$5$ & $17$ & $9$ & $7$ & $14$ & $13$ & $11$ & $14$ & $15$ & $16$ & $13$ & $129$ \\
$6$ & $21$ & $23$ & $20$ & $18$ & $20$ & $19$ & $11$ & $16$ & $16$ & $19$ & $183$ \\
$7$ & $17$ & $23$ & $18$ & $18$ & $13$ & $24$ & $18$ & $11$ & $15$ & $22$ & $179$ \\
$8$ & $12$ & $16$ & $28$ & $17$ & $24$ & $14$ & $17$ & $18$ & $23$ & $14$ & $183$ \\
$9$ & $12$ & $11$ & $4$ & $15$ & $6$ & $10$ & $13$ & $12$ & $7$ & $8$ & $98$ \\
$10$ & $7$ & $2$ & $7$ & $7$ & $9$ & $7$ & $8$ & $9$ & $8$ & $9$ & $73$ \\
$11$ & $2$ & $2$ & $2$ & $4$ & $2$ & $3$ & $6$ & $5$ & $4$ & $4$ & $34$ \\
$12$ & $1$ & $2$ & $3$ & $1$ & $2$ & $2$ & $1$ & $1$ & $2$ & $1$ & $16$ \\
$13$ &  &  & $1$ &  & $1$ &  &  &  &  &  & $2$ \\
\hline
 & $679$ & $680$ & $717$ & $723$ & $703$ & $701$ & $716$ & $705$ & $706$ & $698$ & $7028$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=7048{,}78186\]
\end{minipage}\par

\par\medskip
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{1500000...1600000}{de-primefreq-1500000}
\(1500000\mathinner{.\,.\,.}1600000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $151$ & $152$ & $153$ & $154$ & $155$ & $156$ & $157$ & $158$ & $159$ & $160$ &  \\ \hline
$0$ &  &  &  &  &  &  &  &  &  &  & $0$ \\
$1$ &  &  &  &  &  & $1$ & $1$ &  &  &  & $2$ \\
$2$ &  &  & $1$ & $1$ & $2$ &  & $2$ &  & $1$ & $3$ & $10$ \\
$3$ & $2$ &  & $4$ & $2$ & $2$ & $3$ & $5$ & $3$ & $6$ & $1\mathord{.}$ & $28$ \\
$4$ & $8$ & $5$ & $5$ & $7$ & $9$ & $13$ & $6$ & $10$ & $7$ & $7$ & $77$ \\
$5$ & $8$ & $19$ & $9$ & $13$ & $11$ & $9$ & $12$ & $15$ & $11$ & $17$ & $124$ \\
$6$ & $16$ & $20$ & $25$ & $21$ & $20$ & $12$ & $26$ & $14$ & $23$ & $22$ & $199$ \\
$7$ & $19$ & $21$ & $18$ & $19$ & $18$ & $15$ & $12$ & $19$ & $11$ & $20$ & $172$ \\
$8$ & $19$ & $12$ & $15$ & $18$ & $15$ & $17$ & $10$ & $17$ & $15$ & $11$ & $149$ \\
$9$ & $16$ & $14$ & $16$ & $12$ & $8$ & $17$ & $15$ & $6$ & $11$ & $9$ & $124$ \\
$10$ & $8$ & $3$ & $5$ & $4$ & $9$ & $7$ & $5$ & $10$ & $10$ & $2$ & $63$ \\
$11$ &  & $5$ & $2$ & $2$ & $3$ & $3$ & $3$ & $2$ & $4$ & $5$ & $29$ \\
$12$ & $4$ &  &  & $1$ & $3$ & $1$ & $1$ & $4$ & $1$ & $2$ & $17$ \\
$13$ &  & $1$ &  &  &  & $2$ & $2$ &  &  & $1$ & $6$ \\
\hline
 & $731$ & $702$ & $691$ & $686$ & $698$ & $714$ & $680$ & $701$ & $693$ & $675$ & $6971$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=7015{,}78776\]
\end{minipage}\par

\clearpage
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{1600000...1700000}{de-primefreq-1600000}
\(1600000\mathinner{.\,.\,.}1700000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $161$ & $162$ & $163$ & $164$ & $165$ & $166$ & $167$ & $168$ & $169$ & $170$ &  \\ \hline
$0$ &  &  &  &  &  &  &  & $1$ &  &  & $1$ \\
$1$ &  &  &  &  &  & $2$ &  &  &  &  & $2$ \\
$2$ & $1$ & $3$ & $1$ &  & $1$ & $1$ & $2$ &  &  & $2$ & $11$ \\
$3$ & $3$ & $3$ & $3$ & $4$ & $4$ & $2$ & $2$ & $4$ & $4$ &  & $29$ \\
$4$ & $\mathord{\cdot}\!7$ & $4$ & $9$ & $7$ & $7$ & $10$ & $4$ & $4$ & $10$ & $6$ & $68$ \\
$5$ & $10$ & $11$ & $8$ & $12$ & $11$ & $11$ & $13$ & $12$ & $18$ & $14$ & $120$ \\
$6$ & $18$ & $22$ & $15$ & $19$ & $15$ & $11$ & $14$ & $19$ & $10$ & $16$ & $159$ \\
$7$ & $22$ & $15$ & $14$ & $21$ & $25$ & $18$ & $22$ & $24$ & $24$ & $18$ & $203$ \\
$8$ & $14$ & $23$ & $25$ & $15$ & $17$ & $16$ & $17$ & $15$ & $13$ & $19$ & $174$ \\
$9$ & $8$ & $12$ & $18$ & $12$ & $12$ & $21$ & $12$ & $8$ & $14$ & $13$ & $130$ \\
$10$ & $7$ & $2$ & $5$ & $8$ & $4$ & $6$ & $11$ & $7$ & $4$ & $9$ & $63$ \\
$11$ & $7$ & $3$ & $1$ & $1$ & $3$ & $1$ & $3$ & $2$ & $2$ & $3$ & $26$ \\
$12$ & $2$ & $1$ & $1$ & $1$ &  &  &  & $4$ &  &  & $9$ \\
$13$ & $1$ &  &  &  & $1$ &  &  &  & $1$ &  & $3$ \\
$14$ &  & $1$ &  &  &  &  &  &  &  &  & $1$ \\
$15$ &  &  &  &  &  & $1$ &  &  &  &  & $1$ \\
\hline
 & $719$ & $694$ & $710$ & $692$ & $692$ & $700$ & $716$ & $702$ & $675$ & $712$ & $7012$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=6985{,}13714\]
\end{minipage}\par

\par\medskip
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{1700000...1800000}{de-primefreq-1700000}
\(1700000\mathinner{.\,.\,.}1800000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $171$ & $172$ & $173$ & $174$ & $175$ & $176$ & $177$ & $178$ & $179$ & $180$ &  \\ \hline
$0$ &  &  &  &  &  &  &  &  &  &  & $0$ \\
$1$ &  &  &  & $1$ &  &  &  &  &  &  & $1$ \\
$2$ & $1$ &  &  &  &  & $2$ & $1$ &  &  & $1$ & $5$ \\
$3$ & $3$ & $4$ &  & $3$ & $3$ & $4$ & $3$ & $5$ & $3$ & $2$ & $30$ \\
$4$ & $7$ & $9$ & $6$ & $6$ & $5$ & $8$ & $6$ & $6$ & $10$ & $7$ & $70$ \\
$5$ & $13$ & $15$ & $19$ & $16$ & $12$ & $15$ & $21$ & $13$ & $13$ & $15$ & $152$ \\
$6$ & $17$ & $16$ & $22$ & $22$ & $20$ & $14$ & $15$ & $13$ & $18$ & $17$ & $174$ \\
$7$ & $23$ & $21$ & $22$ & $15$ & $22$ & $19$ & $19$ & $21$ & $17$ & $15$ & $194$ \\
$8$ & $11$ & $16$ & $11$ & $15$ & $16$ & $15$ & $13$ & $18$ & $19$ & $13$ & $147$ \\
$9$ & $18$ & $11$ & $8$ & $11$ & $15$ & $10$ & $12$ & $14$ & $10$ & $15$ & $124$ \\
$10$ & $3$ & $1$ & $8$ & $7$ & $2$ & $9$ & $6$ & $9$ & $5$ & $11$ & $61$ \\
$11$ & $1$ & $3$ & $3$ & $1$ & $3$ & $4$ & $4$ & $1$ & $4$ & $2$ & $26$ \\
$12$ & $2$ & $3$ &  & $1$ & $1$ &  &  &  & $1$ & $2$ & $10$ \\
$13$ & $1$ & $1$ & $1$ & $2$ &  &  &  &  &  &  & $5$ \\
$14$ &  &  &  &  &  &  &  &  &  &  &  \\
$15$ &  &  &  &  &  &  &  &  &  &  & $1$ \\
\hline
 & $695$ & $685$ & $691$ & $689$ & $706$ & $684$ & $679$ & $700$ & $689$ & $713$ & $6931$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=6956{,}53562\]
\end{minipage}\par

\clearpage
\noindent\begin{minipage}{\linewidth}\centering
\SourceLeaf{450}
\pdfbookmark[1]{1800000...1900000}{de-primefreq-1800000}
\(1800000\mathinner{.\,.\,.}1900000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $181$ & $182$ & $183$ & $184$ & $185$ & $186$ & $187$ & $188$ & $189$ & $190$ &  \\ \hline
$0$ &  &  &  &  &  &  &  &  &  &  &  \\
$1$ &  &  &  &  &  &  &  &  &  &  &  \\
$2$ & $1$ & $1$ & $2$ & $1$ &  & $2$ &  &  &  & $3$ & $10$ \\
$3$ & $3$ & $2$ & $1$ & $5$ & $1$ & $1$ & $1$ & $2$ & $3$ & $3$ & $22$ \\
$4$ & $6$ & $5$ & $10$ & $12$ & $7$ & $6$ & $5$ & $5$ & $8$ & $7$ & $71$ \\
$5$ & $14$ & $15$ & $10$ & $11$ & $11$ & $12$ & $19$ & $17$ & $12$ & $14$ & $135$ \\
$6$ & $13$ & $20$ & $14$ & $15$ & $21$ & $19$ & $16$ & $19$ & $23$ & $15$ & $175$ \\
$7$ & $25$ & $26$ & $18$ & $17$ & $21$ & $21$ & $20$ & $22$ & $19$ & $17$ & $206$ \\
$8$ & $15$ & $19$ & $13$ & $18$ & $22$ & $15$ & $19$ & $15$ & $11$ & $14$ & $161$ \\
$9$ & $10$ & $7$ & $19$ & $13$ & $9$ & $8$ & $10$ & $12$ & $10$ & $15$ & $113$ \\
$10$ & $9$ & $4$ & $8$ & $6$ & $6$ & $13$ & $4$ & $6$ & $8$ & $10$ & $74$ \\
$11$ & $2$ &  & $4$ &  &  & $3$ & $5$ & $2$ & $5$ & $2$ & $23$ \\
$12$ & $2$ & $1$ & $1$ & $2$ & $2$ &  & $1$ &  & $1$ &  & $10$ \\
$13$ &  &  &  &  &  &  &  &  &  &  &  \\
$14$ &  &  &  &  &  &  &  &  &  &  &  \\
\hline
 & $704$ & $672$ & $718$ & $674$ & $700$ & $707$ & $703$ & $689$ & $697$ & $691$ & $6955$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=6929{,}73917\]
\end{minipage}\par

\par\medskip
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{1900000...2000000}{de-primefreq-1900000}
\(1900000\mathinner{.\,.\,.}2000000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $191$ & $192$ & $193$ & $194$ & $195$ & $196$ & $197$ & $198$ & $199$ & $200$ &  \\ \hline
$0$ &  &  &  &  &  &  &  &  &  &  &  \\
$1$ & $1$ &  &  &  &  &  &  &  &  &  & $1$ \\
$2$ &  &  & $1$ &  &  & $1$ & $2$ &  & $1$ &  & $5$ \\
$3$ & $4$ & $3$ & $1$ & $2$ & $10$ & $1$ & $3$ & $4$ & $4$ & $2$ & $34$ \\
$4$ & $5$ & $4$ & $4$ & $6$ & $4$ & $9$ & $7$ & $10$ & $11$ & $7$ & $67$ \\
$5$ & $12$ & $18$ & $15$ & $18$ & $11$ & $12$ & $11$ & $16$ & $11$ & $12$ & $136$ \\
$6$ & $19$ & $20$ & $18$ & $16$ & $17$ & $24$ & $20$ & $20$ & $18$ & $10$ & $182$ \\
$7$ & $21$ & $20$ & $23$ & $27$ & $20$ & $16$ & $25$ & $17$ & $21$ & $31$ & $221$ \\
$8$ & $16$ & $10$ & $16$ & $14$ & $14$ & $18$ & $17$ & $15$ & $8$ & $20$ & $148$ \\
$9$ & $15$ & $14$ & $8$ & $8$ & $9$ & $12$ & $8$ & $8$ & $15$ & $6$ & $103$ \\
$10$ & $5$ & $6$ & $8$ & $6$ & $11$ & $4$ & $5$ & $5$ & $6$ & $6$ & $62$ \\
$11$ & $2$ & $4$ & $6$ & $2$ & $3$ & $2$ & $1$ & $3$ & $2$ & $5$ & $30$ \\
$12$ &  & $1$ &  & $1$ &  &  &  & $2$ & $1$ &  & $5$ \\
$13$ &  &  &  &  & $1$ &  & $1$ &  & $1$ &  & $3$ \\
$14$ &  &  &  &  &  & $1$ &  &  & $1$ & $1$ & $3$ \\
\hline
 & $689$ & $697$ & $711$ & $683$ & $692$ & $685$ & $673$ & $670$ & $688$ & $714$ & $6902$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=6904{,}54424\]
\end{minipage}\par

\clearpage
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{2000000...2100000}{de-primefreq-2000000}
\(2000000\mathinner{.\,.\,.}2100000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $201$ & $202$ & $203$ & $204$ & $205$ & $206$ & $207$ & $208$ & $209$ & $210$ &  \\ \hline
$0$ &  &  &  &  &  &  &  &  &  &  &  \\
$1$ &  &  &  &  & $2$ & $1$ &  &  &  &  & $3$ \\
$2$ &  &  & $2$ & $2$ & $1$ &  &  & $2$ & $2$ & $1$ & $10$ \\
$3$ & $3$ & $3$ & $5$ & $2$ & $2$ & $3$ & $4$ & $5$ & $2$ & $3$ & $32$ \\
$4$ & $7$ & $8$ & $9$ & $4$ & $8$ & $5$ & $6$ & $7$ & $9$ & $6$ & $69$ \\
$5$ & $13$ & $10$ & $9$ & $15$ & $13$ & $10$ & $12$ & $13$ & $9$ & $15$ & $119$ \\
$6$ & $25$ & $20$ & $13$ & $16$ & $26$ & $23$ & $25$ & $14$ & $17$ & $18$ & $197$ \\
$7$ & $10$ & $22$ & $23$ & $25$ & $13$ & $23$ & $18$ & $23$ & $25$ & $22$ & $204$ \\
$8$ & $13$ & $17$ & $15$ & $22$ & $12$ & $13$ & $12$ & $16$ & $18$ & $19$ & $157$ \\
$9$ & $16$ & $15$ & $11$ & $4$ & $11$ & $12$ & $11$ & $14$ & $11$ & $10$ & $115$ \\
$10$ & $10$ & $2$ & $8$ & $6$ & $11$ & $7$ & $7$ & $3$ & $3$ & $6$ & $63$ \\
$11$ & $2$ & $1$ & $5$ & $3$ &  & $1$ & $3$ & $3$ & $3$ &  & $21$ \\
$12$ &  & $2$ &  &  & $1$ & $2$ & $2$ &  & $1$ &  & $8$ \\
$13$ & $1$ &  &  & $1$ &  &  &  &  &  &  & $2$ \\
\hline
 & $705$ & $691$ & $693$ & $690$ & $671$ & $696$ & $694$ & $674$ & $686$ & $674$ & $6874$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=6880{,}780\]
\end{minipage}\par

\par\medskip
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{2100000...2200000}{de-primefreq-2100000}
\(2100000\mathinner{.\,.\,.}2200000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $211$ & $212$ & $213$ & $214$ & $215$ & $216$ & $217$ & $218$ & $219$ & $220$ &  \\ \hline
$0$ &  &  &  &  &  &  &  &  &  &  &  \\
$1$ &  & $1$ &  &  &  &  & $1$ &  &  &  & $2$ \\
$2$ & $1$ & $1$ & $1$ &  &  & $1$ & $1$ & $1$ & $1$ & $2$ & $9$ \\
$3$ & $5$ & $3$ & $3$ & $1$ & $4$ &  & $2$ & $3$ & $2$ & $4$ & $27$ \\
$4$ & $7$ & $7$ & $2$ & $13$ & $5$ & $3$ & $9$ & $6$ & $9$ & $8$ & $69$ \\
$5$ & $12$ & $14$ & $20$ & $16$ & $16$ & $12$ & $17$ & $13$ & $12$ & $14$ & $146$ \\
$6$ & $12$ & $20$ & $17$ & $14$ & $16$ & $25$ & $16$ & $23$ & $21$ & $19$ & $183$ \\
$7$ & $19$ & $14$ & $18$ & $23$ & $26$ & $22$ & $18$ & $22$ & $22$ & $17$ & $201$ \\
$8$ & $22$ & $21$ & $20$ & $20$ & $12$ & $16$ & $20$ & $10$ & $12$ & $15$ & $168$ \\
$9$ & $12$ & $10$ & $8$ & $7$ & $9$ & $10$ & $7$ & $13$ & $16$ & $17$ & $109$ \\
$10$ & $6$ & $5$ & $6$ & $2$ & $7$ & $7$ & $8\mathord{\cdot}$ & $5$ & $2$ & $4$ & $52$ \\
$11$ & $3$ & $2$ & $3$ & $1$ & $4$ & $2$ & $1$ &  & $2$ &  & $18$ \\
$12$ & $1$ & $1$ & $1$ & $1$ & $1$ & $2$ &  & $2$ &  &  & $9$ \\
$13$ &  & $1$ & $1$ & $1$ &  &  &  &  & $1$ &  & $4$ \\
$14$ &  &  &  & $1$ &  &  &  & $2$ &  &  & $3$ \\
\hline
 & $699$ & $683$ & $697$ & $673$ & $693$ & $712$ & $666$ & $691$ & $679$ & $664$ & $6857$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=6858{,}292\]
\end{minipage}\par

\clearpage
\noindent\begin{minipage}{\linewidth}\centering
\SourceLeaf{451}
\pdfbookmark[1]{2200000...2300000}{de-primefreq-2200000}
\(2200000\mathinner{.\,.\,.}2300000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $221$ & $222$ & $223$ & $224$ & $225$ & $226$ & $227$ & $228$ & $229$ & $230$ &  \\ \hline
$1$ &  &  &  &  & $1$ &  &  &  & $1$ &  & $2$ \\
$2$ &  &  & $1$ & $1$ &  & $2$ &  &  & $3$ & $2$ & $9$ \\
$3$ & $5$ & $2$ & $4$ & $7$ & $2$ & $1$ & $2$ & $2$ & $2$ & $2$ & $29$ \\
$4$ & $8$ & $9$ & $5$ & $5$ & $10$ & $7$ & $7$ & $7$ & $6$ & $9$ & $73$ \\
$5$ & $12$ & $24$ & $16$ & $13$ & $11$ & $10$ & $14$ & $14$ & $15$ & $9$ & $138$ \\
$6$ & $17$ & $18$ & $12$ & $18$ & $18$ & $20$ & $16$ & $17$ & $21$ & $22$ & $179$ \\
$7$ & $19$ & $17$ & $25$ & $21$ & $18$ & $20$ & $23$ & $25$ & $19$ & $18$ & $205$ \\
$8$ & $12$ & $12$ & $19$ & $15$ & $18$ & $24$ & $13$ & $17$ & $16$ & $22$ & $168$ \\
$9$ & $14$ & $9$ & $6$ & $9$ & $19$ & $11$ & $16$ & $9$ & $13$ & $7$ & $113$ \\
$10$ & $7$ & $6$ & $6$ & $6$ & $1$ & $3$ & $7$ & $5$ &  & $3$ & $44$ \\
$11$ & $5$ & $2$ & $4$ & $4$ & $2$ & $2$ & $2$ & $2$ & $2$ & $5$ & $30$ \\
$12$ & $1$ & $1$ & $2$ & $1$ &  &  &  & $2$ & $2$ & $1$ & $10$ \\
\hline
 & $701$ & $660$ & $695$ & $680$ & $683$ & $688$ & $701$ & $694$ & $662$ & $685$ & $6849$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=6836{,}977\]
\end{minipage}\par

\par\medskip
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{2300000...2400000}{de-primefreq-2300000}
\(2300000\mathinner{.\,.\,.}2400000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $231$ & $232$ & $233$ & $234$ & $235$ & $236$ & $237$ & $238$ & $239$ & $240$ &  \\ \hline
$1$ & $1$ & $1$ & $1$ &  & $1$ &  &  &  &  &  & $4$ \\
$2$ &  &  & $1$ &  & $2$ & $2$ & $1$ & $2$ & $1$ & $2$ & $11$ \\
$3$ & $4$ & $1$ & $2$ & $3$ & $4$ & $3$ & $2$ & $6$ & $4$ & $3$ & $32$ \\
$4$ & $8$ & $12$ & $10$ & $9$ & $8$ & $7$ & $3$ & $13$ & $7$ & $9$ & $86$ \\
$5$ & $13$ & $18$ & $13$ & $14$ & $17$ & $12$ & $10$ & $13$ & $10$ & $16$ & $136$ \\
$6$ & $15$ & $16$ & $21$ & $20$ & $16$ & $21$ & $26$ & $11$ & $14$ & $16$ & $176$ \\
$7$ & $22$ & $25$ & $20$ & $20$ & $13$ & $16$ & $26$ & $18$ & $19$ & $15$ & $194$ \\
$8$ & $13$ & $9$ & $16$ & $21$ & $17$ & $15$ & $15$ & $15$ & $21$ & $16$ & $158$ \\
$9$ & $13$ & $9$ & $6$ & $7$ & $14$ & $14$ & $8$ & $13$ & $14$ & $14$ & $112$ \\
$10$ & $7$ & $5$ & $3$ & $2$ & $5$ & $5$ & $8$ & $7$ & $8$ & $5$ & $55$ \\
$11$ & $3$ & $3$ & $4$ & $3$ & $3$ & $5$ & $1$ & $2$ & $2$ & $2$ & $28$ \\
$12$ & $1$ &  & $3$ & $1\mathord{\cdot}$ &  &  &  &  &  & $2$ & $7$ \\
$13$ &  & $1$ &  &  &  &  &  &  &  &  & $1$ \\
\hline
 & $690$ & $662$ & $672$ & $671$ & $666$ & $690$ & $691$ & $660$ & $705$ & $680$ & $6787$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=6816{,}706\]
\end{minipage}\par

\clearpage
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{2400000...2500000}{de-primefreq-2400000}
\(2400000\mathinner{.\,.\,.}2500000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $241$ & $242$ & $243$ & $244$ & $245$ & $246$ & $247$ & $248$ & $249$ & $250$ &  \\ \hline
$1$ &  &  &  &  &  &  &  &  & $1$ &  & $1$ \\
$2$ & $2$ &  &  &  &  &  & $1$ & $1$ & $2$ & $3$ & $9$ \\
$3$ & $4$ & $6$ & $4$ & $4$ & $1$ & $5$ & $3$ & $5$ & $3$ & $2$ & $37$ \\
$4$ & $12$ & $8$ & $7$ & $7$ & $9$ & $7$ & $10$ & $8$ & $6$ & $4$ & $78$ \\
$5$ & $13$ & $14$ & $17$ & $19$ & $15$ & $12$ & $18$ & $11$ & $11$ & $17$ & $147$ \\
$6$ & $18$ & $16$ & $21$ & $20$ & $18$ & $22$ & $18$ & $18$ & $20$ & $22$ & $193$ \\
$7$ & $21$ & $16$ & $19$ & $20$ & $17$ & $17$ & $21$ & $22$ & $19$ & $17$ & $189$ \\
$8$ & $10$ & $16$ & $14$ & $14$ & $21$ & $17$ & $10$ & $17$ & $16$ & $16$ & $151$ \\
$9$ & $8$ & $13$ & $9$ & $11$ & $7$ & $12$ & $6$ & $11$ & $12$ & $13$ & $102$ \\
$10$ & $9$ & $6$ & $5$ & $4$ & $6$ & $4$ & $8$ & $6$ & $7$ & $3$ & $58$ \\
$11$ & $2$ & $4$ & $3$ & $1$ & $4$ & $1$ & $4$ & $1$ & $2$ & $1$ & $23$ \\
$12$ & $1$ &  & $1$ &  & $1$ & $1$ & $1$ &  &  & $2$ & $7$ \\
$13$ &  & $1$ &  &  & $1$ & $2$ &  &  & $1$ &  & $5$ \\
\hline
 & $660$ & $690$ & $672$ & $657$ & $701$ & $687$ & $666$ & $672$ & $687$ & $674$ & $6766$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=6797{,}394\]
\end{minipage}\par

\par\medskip
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{2500000...2600000}{de-primefreq-2500000}
\(2500000\mathinner{.\,.\,.}2600000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $251$ & $252$ & $253$ & $254$ & $255$ & $256$ & $257$ & $258$ & $259$ & $260$ &  \\ \hline
$1$ &  & $1$ & $1$ &  &  &  &  &  &  & $1$ & $3$ \\
$2$ & $1$ & $2$ &  & $1$ & $1$ &  &  &  &  &  & $5$ \\
$3$ & $4$ &  & $6$ & $6$ & $2$ & $2$ & $1$ & $2$ & $8$ & $4$ & $35$ \\
$4$ & $7$ & $18$ & $9$ & $7$ & $8$ & $6$ & $10$ & $7$ & $8$ & $8$ & $88$ \\
$5$ & $10$ & $11$ & $7$ & $15$ & $15$ & $23$ & $16$ & $16$ & $10$ & $13$ & $136$ \\
$6$ & $22$ & $14$ & $20$ & $21$ & $20$ & $15$ & $18$ & $19$ & $20$ & $25$ & $194$ \\
$7$ & $24$ & $17$ & $12$ & $20$ & $22$ & $22$ & $23$ & $15$ & $13$ & $12$ & $180$ \\
$8$ & $18$ & $15$ & $20$ & $9$ & $16$ & $18$ & $16$ & $20$ & $19$ & $19$ & $170$ \\
$9$ & $8$ & $10$ & $13$ & $7$ & $9$ & $7$ & $6$ & $12$ & $6$ & $10$ & $88$ \\
$10$ & $2$ & $5$ & $8$ & $10$ & $5$ & $4$ & $7$ & $4$ & $9$ & $4$ & $58$ \\
$11$ & $1$ & $5$ & $3$ & $2$ & $2$ & $1$ & $2$ & $3$ & $5$ &  & $24$ \\
$12$ & $1$ & $1$ & $1$ & $2$ &  & $2$ & $1$ & $2$ & $1$ & $2$ & $13$ \\
$13$ & $2$ & $1$ &  &  &  &  &  &  & $1$ & $2$ & $6$ \\
\hline
 & $677$ & $675$ & $696$ & $670$ & $670$ & $671$ & $678$ & $698$ & $693$ & $676$ & $6804$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=6778{,}960\]
\end{minipage}\par

\clearpage
\noindent\begin{minipage}{\linewidth}\centering
\SourceLeaf{452}
\pdfbookmark[1]{2600000...2700000}{de-primefreq-2600000}
\(2600000\mathinner{.\,.\,.}2700000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $261$ & $262$ & $263$ & $264$ & $265$ & $266$ & $267$ & $268$ & $269$ & $270$ &  \\ \hline
$0$ &  &  &  & $1$ &  &  &  &  &  &  & $1$ \\
$1$ &  &  & $2$ &  &  &  &  & $2$ &  &  & $4$ \\
$2$ & $1$ & $2$ & $1$ &  & $2$ &  & $1$ & $2$ & $1$ &  & $10$ \\
$3$ & $3$ & $6$ & $2$ & $2$ & $4$ &  & $3$ & $3$ & $3$ & $2$ & $28$ \\
$4$ & $9$ & $6$ & $6$ & $12$ & $3$ & $7$ & $7$ & $8$ & $6$ & $7$ & $71$ \\
$5$ & $11$ & $15$ & $14$ & $11$ & $13$ & $17$ & $22$ & $16$ & $18$ & $21$ & $158$ \\
$6$ & $26$ & $17$ & $14$ & $18$ & $23$ & $19$ & $20$ & $24$ & $19$ & $15$ & $195$ \\
$7$ & $23$ & $11$ & $27$ & $20$ & $21$ & $21$ & $21$ & $14$ & $22$ & $21$ & $201$ \\
$8$ & $14$ & $23$ & $16$ & $13$ & $15$ & $16$ & $12$ & $8$ & $12$ & $13$ & $142$ \\
$9$ & $9$ & $10$ & $13$ & $16$ & $10$ & $10$ & $5$ & $10$ & $5$ & $8$ & $96$ \\
$10$ & $3$ & $6$ & $5$ & $4$ & $2$ & $8$ & $2$ & $5$ & $8$ & $10$ & $53$ \\
$11$ & $1$ & $1$ &  & $1$ & $3$ & $1$ & $4$ & $4$ & $5$ & $2$ & $22$ \\
$12$ &  & $3$ &  & $2$ & $4$ & $1$ & $1$ & $4$ & $1$ & $1$ & $17$ \\
$13$ &  &  &  &  &  &  & $1$ &  &  &  & $1$ \\
$14$ &  &  &  &  &  &  & $1$ &  &  &  & $1$ \\
\hline
 & $653$ & $681$ & $672$ & $680$ & $689$ & $695$ & $660$ & $665$ & $681$ & $686$ & $6762$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=6761{,}332\]
\end{minipage}\par

\par\medskip
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{2700000...2800000}{de-primefreq-2700000}
\(2700000\mathinner{.\,.\,.}2800000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $271$ & $272$ & $273$ & $274$ & $275$ & $276$ & $277$ & $278$ & $279$ & $280$ &  \\ \hline
$1$ &  &  &  &  &  & $1$ &  &  & $1$ &  & $2$ \\
$2$ & $2$ &  & $2$ &  &  & $2$ &  &  & $1$ &  & $7$ \\
$3$ & $4$ & $5$ & $6$ & $5$ & $4$ & $4$ & $4$ & $3$ & $3$ & $5$ & $43$ \\
$4$ & $9$ & $7$ & $16$ & $7$ & $8$ & $9$ & $8$ & $8$ & $12$ & $11$ & $95$ \\
$5$ & $10$ & $14$ & $13$ & $14$ & $13$ & $12$ & $13$ & $17$ & $11$ & $18$ & $135$ \\
$6$ & $24$ & $18$ & $15$ & $28$ & $19$ & $20$ & $15$ & $21$ & $18$ & $17$ & $195$ \\
$7$ & $18$ & $22$ & $15$ & $20$ & $24$ & $16$ & $23$ & $19$ & $22$ & $9$ & $188$ \\
$8$ & $13$ & $10$ & $13$ & $12$ & $15$ & $13$ & $20$ & $19$ & $15$ & $15$ & $145$ \\
$9$ & $9$ & $9$ & $10$ & $4$ & $11$ & $12$ & $9$ & $7$ & $8$ & $8$ & $87$ \\
$10$ & $6$ & $9$ & $6$ & $7$ & $5$ & $8$ & $7$ & $2$ & $7$ & $10$ & $67$ \\
$11$ & $3$ & $3$ & $4$ & $2$ &  & $2$ &  & $3$ & $1$ & $6$ & $24$ \\
$12$ & $1$ & $3$ &  & $1$ & $1$ & $1$ &  &  & $1$ & $1$ & $9$ \\
$13$ &  &  &  &  &  &  & $1$ & $1$ &  &  & $2$ \\
$14$ &  &  &  &  &  &  &  &  &  &  &  \\
$15$ &  &  &  &  &  &  &  &  &  &  &  \\
$16$ &  &  &  &  &  &  &  &  &  &  &  \\
$17$ & $1$ &  &  &  &  &  &  &  &  &  & $1$ \\
\hline
 & $679$ & $695$ & $644$ & $657$ & $672$ & $671$ & $684$ & $666$ & $662$ & $684$ & $6714$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=6744{,}430\]
\end{minipage}\par

\clearpage
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{2800000...2900000}{de-primefreq-2800000}
\(2800000\mathinner{.\,.\,.}2900000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $281$ & $282$ & $283$ & $284$ & $285$ & $286$ & $287$ & $288$ & $289$ & $290$ &  \\ \hline
$1$ &  &  &  &  & $1$ &  & $1$ &  &  &  & $2$ \\
$2$ &  & $2$ & $4$ &  & $5$ & $2$ &  & $1$ & $1$ &  & $15$ \\
$3$ & $2$ & $4$ & $4$ & $3$ & $4$ & $3$ & $1$ & $3$ & $2$ & $4$ & $30$ \\
$4$ & $9$ & $7$ & $6$ & $9$ & $7$ & $8$ & $10$ & $11$ & $10$ & $8$ & $85$ \\
$5$ & $14$ & $7$ & $14$ & $14$ & $7$ & $16$ & $19$ & $16$ & $18$ & $15$ & $140$ \\
$6$ & $18$ & $17$ & $20$ & $13$ & $23$ & $18$ & $16$ & $18$ & $15$ & $21$ & $179$ \\
$7$ & $24$ & $22$ & $21$ & $20$ & $20$ & $27$ & $22$ & $23$ & $21$ & $22$ & $222$ \\
$8$ & $13$ & $18$ & $9$ & $20$ & $13$ & $12$ & $9$ & $12$ & $12$ & $14$ & $132$ \\
$9$ & $10$ & $17$ & $12$ & $12$ & $8$ & $6$ & $14$ & $9$ & $10$ & $11$ & $109$ \\
$10$ & $7$ & $4$ & $6$ & $3$ & $5$ & $7$ & $5$ & $5$ & $8$ & $3$ & $53$ \\
$11$ &  & $1$ & $3$ & $3$ & $5$ &  & $1$ & $2$ & $1$ & $2$ & $18$ \\
$12$ & $2$ & $1$ &  &  &  & $1$ & $2$ &  & $2$ &  & $8$ \\
$13$ &  &  & $1$ & $2$ & $2$ &  &  &  &  &  & $5$ \\
$14$ & $1$ &  &  & $1$ &  &  &  &  &  &  & $2$ \\
\hline
 & $690$ & $695$ & $667$ & $704$ & $671$ & $654$ & $672$ & $653$ & $676$ & $662$ & $6744$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=6728{,}220\]
\end{minipage}\par

\par\medskip
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{2900000...3000000}{de-primefreq-2900000}
\(2900000\mathinner{.\,.\,.}3000000\)\par\smallskip
\begingroup\fontsize{10.5}{11.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $291$ & $292$ & $293$ & $294$ & $295$ & $296$ & $297$ & $298$ & $299$ & $300$ &  \\ \hline
$1$ &  & $1$ &  &  &  &  &  &  & $1$ &  & $2$ \\
$2$ &  & $1$ & $2$ & $1$ & $2$ & $2$ &  & $1$ & $1$ & $3$ & $13$ \\
$3$ & $3$ & $3$ & $5$ & $2$ & $8$ & $6$ & $4$ & $4$ & $5$ & $4$ & $44$ \\
$4$ & $7$ & $7$ & $6$ & $6$ & $7$ & $9$ & $6$ & $6$ & $6$ & $4$ & $64$ \\
$5$ & $20$ & $11$ & $14$ & $18$ & $12$ & $15$ & $17$ & $19$ & $16$ & $11$ & $153$ \\
$6$ & $17$ & $21$ & $22$ & $18$ & $18$ & $16$ & $11$ & $26$ & $21$ & $17$ & $187$ \\
$7$ & $19$ & $30$ & $18$ & $22$ & $22$ & $25$ & $27$ & $13$ & $15$ & $23$ & $214$ \\
$8$ & $14$ & $11$ & $12$ & $12$ & $17$ & $11$ & $13$ & $11$ & $14$ & $19$ & $134$ \\
$9$ & $10$ & $9$ & $12$ & $13$ & $9$ & $6$ & $12$ & $12$ & $9$ & $11$ & $103$ \\
$10$ & $6$ & $4$ & $5$ & $6$ & $3$ & $6$ & $8$ & $7$ & $9$ & $4$ & $58$ \\
$11$ & $2$ & $1$ & $3$ & $1$ &  & $2$ & $1$ &  & $1$ & $4$ & $15$ \\
$12$ & $2$ & $1$ &  & $1$ & $2$ & $2$ &  & $1$ & $2$ &  & $11$ \\
$13$ &  &  & $1$ &  &  &  &  &  &  &  & $1$ \\
$14$ &  &  &  &  &  &  &  &  &  &  &  \\
$15$ &  &  &  &  &  &  & $1$ &  &  &  & $1$ \\
\hline
 & $680$ & $663$ & $671$ & $680$ & $649$ & $652$ & $694$ & $658$ & $671$ & $687$ & $6705$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=6712{,}64\]
\end{minipage}\par

\clearpage
\noindent\begin{minipage}{\linewidth}\centering
\SourceLeaf{453}
\pdfbookmark[1]{1000000...2000000}{de-primefreq-summary-1000000}
\(1000000\mathinner{.\,.\,.}2000000\)\par\smallskip
\begingroup\fontsize{10}{10.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $110$ & $120$ & $130$ & $140$ & $150$ & $160$ & $170$ & $180$ & $190$ & $200$ &  \\ \hline
$0$ &  &  &  &  &  &  & $1$ &  &  &  & $1$ \\
$1$ & $1$ & $1$ & $2$ & $1$ & $5$ & $2$ & $2$ & $1$ &  & $1$ & $16$ \\
$2$ & $4$ & $5$ & $6$ & $9$ & $7$ & $10$ & $11$ & $5$ & $10$ & $5$ & $72$ \\
$3$ & $21$ & $25$ & $32$ & $19$ & $19$ & $28$ & $29$ & $30$ & $22$ & $34$ & $259$ \\
$4$ & $54$ & $57$ & $63$ & $69$ & $72$ & $77$ & $68$ & $70$ & $71$ & $67$ & $668$ \\
$5$ & $114$ & $107$ & $120$ & $119$ & $129$ & $124$ & $120$ & $152$ & $135$ & $136$ & $1256$ \\
$6$ & $171$ & $170$ & $160$ & $173$ & $183$ & $199$ & $159$ & $174$ & $175$ & $182$ & $1746$ \\
$7$ & $217$ & $217$ & $214$ & $207$ & $179$ & $172$ & $203$ & $194$ & $206$ & $221$ & $2030$ \\
$8$ & $164$ & $160$ & $168$ & $161$ & $183$ & $149$ & $174$ & $147$ & $161$ & $148$ & $1615$ \\
$9$ & $126$ & $131$ & $111$ & $120$ & $98$ & $124$ & $130$ & $124$ & $113$ & $103$ & $1180$ \\
$10$ & $71$ & $77$ & $73$ & $70$ & $73$ & $63$ & $63$ & $61$ & $74$ & $62$ & $687$ \\
$11$ & $39$ & $32$ & $35$ & $33$ & $34$ & $29$ & $26$ & $26$ & $23$ & $30$ & $307$ \\
$12$ & $12$ & $11$ & $9$ & $15$ & $16$ & $17$ & $9$ & $10$ & $10$ & $5$ & $114$ \\
$13$ & $6$ & $5$ & $5$ & $3$ & $2$ & $6$ & $3$ & $5$ &  & $3$ & $38$ \\
$14$ &  & $2$ & $1$ & $1$ &  &  & $1$ &  &  & $3$ & $8$ \\
$15$ &  &  &  &  &  &  & $1$ & $1$ &  &  & $2$ \\
$16$ &  &  & $1$ &  &  &  &  &  &  &  & $1$ \\
\hline
 & $7210$ & $7194$ & $7081$ & $7098$ & $7028$ & $6971$ & $7012$ & $6931$ & $6955$ & $6902$ & $70382$ \\ \hline
\end{tabular}\par\endgroup
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=70427{,}78\]
\end{minipage}\par

\par\medskip
\noindent\begin{minipage}{\linewidth}\centering
\pdfbookmark[1]{2000000...3000000}{de-primefreq-summary-2000000}
\(2000000\mathinner{.\,.\,.}3000000\)\par\smallskip
\begingroup\fontsize{10}{10.5}\selectfont\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1}
\begin{tabular}{r|rrrrrrrrrr|r}\hline
 & $210$ & $220$ & $230$ & $240$ & $250$ & $260$ & $270$ & $280$ & $290$ & $300$ &  \\ \hline
$0$ &  &  &  &  &  &  & $1$ &  &  &  & $1$ \\
$1$ & $3$ & $2$ & $2$ & $4$ & $1$ & $3$ & $4$ & $2$ & $2$ & $2$ & $25$ \\
$2$ & $10$ & $9$ & $9$ & $11$ & $9$ & $5$ & $10$ & $7$ & $15$ & $13$ & $98$ \\
$3$ & $32$ & $27$ & $29$ & $32$ & $37$ & $35$ & $28$ & $43$ & $30$ & $44$ & $337$ \\
$4$ & $69$ & $69$ & $73$ & $86$ & $78$ & $88$ & $71$ & $95$ & $85$ & $64$ & $778$ \\
$5$ & $119$ & $146$ & $138$ & $136$ & $147$ & $136$ & $158$ & $135$ & $140$ & $153$ & $1408$ \\
$6$ & $197$ & $183$ & $179$ & $176$ & $193$ & $194$ & $195$ & $195$ & $179$ & $187$ & $1878$ \\
$7$ & $204$ & $201$ & $205$ & $194$ & $189$ & $180$ & $201$ & $188$ & $222$ & $214$ & $1998$ \\
$8$ & $157$ & $168$ & $168$ & $158$ & $151$ & $170$ & $142$ & $145$ & $132$ & $134$ & $1525$ \\
$9$ & $115$ & $109$ & $113$ & $112$ & $102$ & $88$ & $96$ & $87$ & $109$ & $103$ & $1034$ \\
$10$ & $63$ & $52$ & $44$ & $55$ & $58$ & $58$ & $53$ & $67$ & $53$ & $58$ & $561$ \\
$11$ & $21$ & $18$ & $30$ & $28$ & $23$ & $24$ & $22$ & $24$ & $18$ & $15$ & $223$ \\
$12$ & $8$ & $9$ & $10$ & $7$ & $7$ & $13$ & $17$ & $9$ & $8$ & $11$ & $99$ \\
$13$ & $2$ & $4$ &  & $1$ & $5$ & $6$ & $1$ & $2$ & $5$ & $1$ & $27$ \\
$14$ &  & $3$ &  &  &  &  & $1$ &  & $2$ &  & $6$ \\
$15$ &  &  &  &  &  &  &  &  &  & $1$ & $1$ \\
$16$ &  &  &  &  &  &  &  &  &  &  &  \\
$17$ &  &  &  &  &  &  &  & $1$ &  &  & $1$ \\
\hline
 & $6874$ & $6857$ & $6849$ & $6787$ & $6766$ & $6804$ & $6762$ & $6714$ & $6744$ & $6705$ & $67862$ \\ \hline
\end{tabular}\par\endgroup
\noindent Die Hundertergruppe an Position \(26379\) enthält keine Primzahl\par
\noindent Die Hundertergruppe an Position \(27050\) enthält \(17\) Primzahlen.\par
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{4pt}
\[\int\frac{\mathrm{d}x}{\log x}=67915{,}733\]
\end{minipage}\par

\clearpage
\SourceLeaf{454}%
\pdfbookmark[0]{Gauss an Enke}{de-gauss-an-enke-1849}\hypertarget{de-gauss-an-enke-1849}{}\zlabel{de-gauss-an-enke-1849}
\GaussNewcommand{\BookRunningTitle}{Gauss an Enke}
\begingroup\brokenpenalty=10000
\begin{center}{\large GAUSS AN ENKE.}\end{center}
\BookRule{.20\textwidth}
\begin{center}Hochverehrter Freund!\end{center}

— — Ihre freundlich mitgeteilten Bemerkungen über die Häufigkeit der Primzahlen waren für mich in mehr als einer Hinsicht interessant. Sie haben mich an meine eigenen Arbeiten zu diesem Gegenstand erinnert, deren erste Anfänge weit zurückliegen, im Jahr 1792 oder 1793, als ich mir \textsc{Lambert}s Supplemente zu den Logarithmentafeln angeschafft hatte. Noch bevor ich mich mit feineren Untersuchungen der höheren Arithmetik beschäftigt hatte, gehörte es zu meinen ersten Aufgaben, meine Aufmerksamkeit auf die abnehmende Häufigkeit der Primzahlen zu richten. Dazu zählte ich sie in den einzelnen Tausendergruppen und verzeichnete die Ergebnisse auf einem der angehefteten weißen Blätter. Ich erkannte bald, dass diese Häufigkeit trotz aller Schwankungen im Durchschnitt annähernd umgekehrt proportional zum Logarithmus sei, sodass die Anzahl aller Primzahlen unter einer gegebenen Grenze $n$ annähernd durch das Integral
\[
\int\frac{\mathrm{d}n}{\log n}
\]
ausgedrückt werde, wobei der natürliche Logarithmus gemeint ist. Als ich später die in \textsc{Vega}s Tafeln (von 1796) abgedruckte Liste bis 400031 kennenlernte, dehnte ich meine Zählung weiter aus, was dieses Verhältnis bestätigte. Große Freude bereitete mir 1811 das Erscheinen von \textsc{Chernac}s
\SourceLeaf{455}%
cribrum, und ich verwendete sehr oft einzelne freie Viertelstunden darauf, bald hier, bald dort eine Tausendergruppe abzuzählen (da ich zu einer anhaltenden Zählung der Reihe nach keine Geduld hatte); schließlich ließ ich es jedoch ganz liegen, ohne mit der Million ganz fertig zu werden. Erst später machte ich mir \textsc{Goldschmidt}s Fleiß zunutze, teils um die verbliebenen Lücken in der ersten Million zu füllen, teils um die Zählung nach \textsc{Burck\-hardt}s Tafeln fortzusetzen So sind (nun schon seit vielen Jahren) die ersten drei Millionen abgezählt und mit dem Integralwert verglichen. Ich gebe hier nur einen kleinen Auszug:

\begin{center}
\begingroup\fontsize{10}{11.5}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{r|r|rr|rr}
Unter & \shortstack{gibt es\\Primzahlen} & \shortstack{Integral\\$\displaystyle\int\frac{\mathrm{d}n}{\log n}$} & Abweich. & \shortstack{Ihre\\Formel} & Abweich. \\
500000 & 41556 & $41606{,}4$ & $+50{,}4$ & $41596{,}9$ & $+40{,}9$ \\
1000000 & 78501 & $79627{,}5$ & $+126{,}5$ & $78672{,}7$ & $+171{,}7$ \\
1500000 & 114112 & $114263{,}1$ & $+151{,}1$ & $114374{,}0$ & $+264{,}0$ \\
2000000 & 148883 & $149054{,}8$ & $+171{,}8$ & $149233{,}0$ & $+350{,}0$ \\
2500000 & 183016 & $183245{,}0$ & $+229{,}0$ & $183495{,}1$ & $+479{,}1$ \\
3000000 & 216745 & $216970{,}6$ & $+225{,}6$ & $217308{,}5$ & $+563{,}5$
\end{tabular}\endgroup
\end{center}

Dass sich auch \textsc{Legendre} mit diesem Gegenstand beschäftigt hatte, war mir nicht bekannt. Ihr Brief veranlasste mich, in seiner \textit{Théorie des Nombres} nachzusehen, und ich fand in der zweiten Ausgabe einige darauf bezogene Seiten, die ich früher übersehen (oder seitdem vergessen) haben muss. \textsc{Legendre} verwendet die Formel
\[
\frac{n}{\log n-A}
\]
wobei $A$ eine Konstante sein soll, für die er $1{,}08366$ setzt. Nach einer flüchtigen Rechnung finde ich damit in den obigen Fällen die Abweichungen
\[
\begin{array}{r}
-23{,}3\\
+42{,}2\\
+68{,}1\\
+92{,}8\\
+159{,}1\\
+167{,}6
\end{array}
\]

Diese Differenzen sind noch kleiner als die mit dem Integral, scheinen aber bei zunehmendem $n$ schneller zu wachsen als diese, sodass es durchaus möglich
\SourceLeaf{456}%
wäre, dass jene bei einer viel weiteren Fortsetzung die letzteren überträfen. Um Zählung und Formel in Übereinstimmung zu bringen, müsste man jeweils statt $A=1{,}08366$ setzen
\[
\begin{array}{r}
1{,}09040\\
1{,}07682\\
1{,}07582\\
1{,}07529\\
1{,}07179\\
1{,}07297
\end{array}
\]

Es scheint, dass bei wachsendem $n$ der (Durchschnitts-)Wert von $A$ abnimmt. Ob aber der Grenzwert, wenn $n$ ins Unendliche wächst, $1$ oder eine von $1$ verschiedene Größe sein wird, darüber wage ich keine Vermutung. Ich kann nicht sagen, dass es einen Grund gibt, einen ganz einfachen Grenzwert zu erwarten; andererseits könnte der Überschuss von $A$ über $1$ durchaus eine Größe der Ordnung $\frac{1}{\log n}$ sein. Ich wäre geneigt zu glauben, dass das Differential der betreffenden Funktion einfacher sein muss als die Funktion selbst. Während ich dafür $\frac{\mathrm{d}n}{\log n}$ angenommen habe, würde \textsc{Legendre}s Formel eine Differentialfunktion voraussetzen, die etwa $\frac{\mathrm{d}n}{\log n-(A-1)}$ wäre. Ihre Formel könnte übrigens für ein sehr großes $n$ als übereinstimmend mit
\begingroup\predisplaypenalty=10000\postdisplaypenalty=10000
\[
\frac{n}{\log n-\frac{1}{2k}}
\]
betrachtet werden, wobei $k$ der Modul der \textsc{Briggs}schen Logarithmen ist, also mit \textsc{Legendre}s Formel, wenn
\[
A=\tfrac{1}{2k}=1{,}1513\ \text{gesetzt wird.}
\]
\endgroup

Schließlich will ich noch bemerken, dass ich zwischen Ihren Zählungen und meinen ein paar Unterschiede bemerkt habe.
\begin{center}
\begin{tabular}{lrlrlrlr}
Zwischen & 59000 & und & 60000 & haben Sie & 95 & ich & 94\\
 & 101000 & & 102000 & & 94 & & 93
\end{tabular}
\end{center}
Der erste Unterschied liegt vielleicht daran, dass in \textsc{Lambert}s Supplementen die Primzahl 59023 zweimal aufgeführt ist. Die Tausendergruppe von 101000—102000 wimmelt in \textsc{Lambert}s Supplementen von Fehlern; in meinem Exemplar habe ich 7 Zahlen markiert, die keine Primzahlen sind, und hingegen 2 fehlende eingefügt.
\SourceLeaf{457}%
Könnten Sie nicht den jungen \textsc{Dase} dazu veranlassen, die Primzahlen in den folgenden Millionen aus den Tafeln bei der Akademie abzuzählen, die, wie ich fürchte, das Publikum nicht besitzen soll? Für diesen Fall bemerke ich, dass die Zählung in der 2. und 3. Million auf meine Anweisung nach einem besonderen Schema vorgenommen wurde, das ich selbst auch schon bei einem Teil der ersten Million angewandt hatte. Die Zählungen für jeweils 100000 stehen auf einer (kleinen) Oktavseite in 10 Spalten, von denen sich jede auf eine Zehntausendergruppe bezieht; dazu kommt noch eine Spalte davor (links) und eine dahinter rechts. Als Beispiel folgt hier eine senkrechte Spalte mit den beiden Zusatzspalten aus dem Intervall $1000000\mathinner{.\,.\,.}1100000$ \mbox{— — —}

\Needspace{20\baselineskip}
Zur Erläuterung diene zum Beispiel die 1. senkrechte Spalte. In der Zehntausendergruppe von 1000000 bis 1010000 liegen 100 Hundertergruppen; darunter ist 1, die nur eine Primzahl enthält; gar keine mit 2 oder 3; 2 mit je 4 Primzahlen; 11 mit je 5 usw. Alle zusammen ergeben $752=1\pdot1+4\pdot2+5\pdot11+6\pdot14+\dotstwo$ Die letzte Spalte enthält die Summen aus den 10 einzelnen Spalten. Die Zahlen 14. 15. 16 in der ersten senkrechten Spalte sind hier überflüssig, da keine Hundertergruppen mit so vielen Primzahlen vorkommen; auf den folgenden Blättern kommen sie aber zur Anwendung. Zuletzt werden die 10 Seiten wieder zu 1 vereinigt und umfassen so die ganze 2. Million.

Doch es ist Zeit abzubrechen. \mbox{— — —} Mit herzlichen Wünschen für Ihr Wohlbefinden
\begin{center}Stets der Ihrige\end{center}
\noindent Göttingen, 24. Dezember 1849.\hfill C. F. \textsc{Gauss}.
\BookRule{.25\textwidth}
\par\endgroup

\clearpage
\SourceLeaf{459}%
\pdfbookmark[0]{Tafel der Anzahl der Klassen binärer quadratischer Formen}{de-class-count-table}\hypertarget{de-class-count-table}{}\zlabel{de-class-count-table}
\GaussNewcommand{\BookRunningTitle}{Anzahl der Klassen binärer quadratischer Formen}
\begin{center}
{\large TAFEL}\\[3pt]
{DER ANZAHL DER KLASSEN}\\[3pt]
{BINÄRER QUADRATISCHER FORMEN.}
\end{center}
\noindent
\begin{minipage}[t]{.49\textwidth}
\SourceLeaf{460}%
\pdfbookmark[1]{Hundertergruppe 1.}{de-class-count-centas-1}
\begingroup\fontsize{10}{10.5}\selectfont\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.0}
\begin{tabular}{@{}rl@{}}
\multicolumn{2}{@{}l}{Hundertergruppe 1.}\\
\multicolumn{2}{@{}l}{G. I\(\mathinner{.\,.\,.\,.}\)(17)\(\mathinner{.\,.}\)(61)}\\
1. & 1. 2. 3.\\
 & 4. 7\\
3 & 11. 19. 23.\\
 & 27. 31. 43.\\
 & 67\\
5 & 47. 79\\
7 & 71\\
9 & 59. 83\\
\multicolumn{2}{@{}l}{G. II\(\mathinner{.\,.}\)(58)\(\mathinner{.\,.}\)(280)}\\
1 & 5. 6. 8.\\
 & 9. 10. 12.\\
 & 13. 15. 16.\\
 & 18. 22. 25.\\
 & 28. 37. 58.\\
2 & 14. 17. 20.\\
 & 32. 34. 36.\\
 & 39. 46. 49.\\
 & 52. 55. 63.\\
 & 64. 73. 82.\\
 & 97. 100\\
3 & 26. 29. 35.\\
 & 38. 44. 50.\\
 & 51. 53. 54.\\
 & 61. 75. 76.\\
 & 81. 87. 91.\\
 & 92. 99\\
4 & 41. 62. 68.\\
 & 94. 95. 98\\
5 & 74. 86\\
6 & 89\\
\multicolumn{2}{@{}l}{G. IV\(\mathinner{.\,.}\)(25)\(\mathinner{.\,.}\)(136)}\\
1 & 21. 24. 30.\\
 & 33. 40. 42.\\
 & 45. 48. 57.\\
 & 60. 70. 72.\\
 & 78. 85. 88.\\
 & 93\\
2 & 56. 65. 66.\\
 & 69. 77. 80.\\
 & 84. 90. 96\\
\cline{2-2}\noalign{\vskip2pt}
\multicolumn{2}{@{}l}{Summe 233\(\mathinner{.\,.\,.}\)477}\\
\multicolumn{2}{@{}l}{Irreg. 0\qquad Impr. 74}
\end{tabular}\endgroup
\end{minipage}\hfill%
\begin{minipage}[t]{.49\textwidth}
\pdfbookmark[1]{Hundertergruppe 2.}{de-class-count-centas-2}
\begingroup\fontsize{10}{10.5}\selectfont\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.0}
\begin{tabular}{@{}rl@{}}
\multicolumn{2}{@{}l}{Hundertergruppe 2.}\\
\multicolumn{2}{@{}l}{G. I\(\mathinner{.\,.\,.\,.\,.}\)(11)\(\mathinner{.\,.}\)(101)}\\
3 & 163\\
5 & 103. 127\\
7 & 151\\
9 & 107. 139. 199\\
11 & 167\\
13 & 191\\
15 & 131. 179\\
\multicolumn{2}{@{}l}{G. II\(\mathinner{.\,.\,.\,.\,.}\)(46)\(\mathinner{.\,.}\)(406)}\\
2 & 142. 148. 193\\
3 & 106. 108. 109.\\
 & 115. 118. 121.\\
 & 123. 124. 135.\\
 & 147. 157. 162.\\
 & 169. 172. 175.\\
 & 187\\
4 & 111. 113. 128.\\
 & 137. 158. 178.\\
 & 183. 196\\
5 & 119. 122. 125.\\
 & 143. 159. 166.\\
 & 181. 188. 197\\
6 & 116. 155. 171\\
7 & 101. 134. 149.\\
 & 173\\
8 & 146. 164\\
10 & 194\\
\multicolumn{2}{@{}l}{G. IV\(\mathinner{.\,.\,.\,.}\)(39)\(\mathinner{.\,.}\)(356)}\\
1 & 102. 112. 130.\\
 & 133. 177. 190\\
2 & 114. 117. 126.\\
 & 132. 136. 138.\\
 & 141. 144. 145.\\
 & 150. 153. 154.\\
 & 156. 160. 180.\\
 & 184. 192. 198\\
3 & 104. 110. 129.\\
 & 140. 152. 170.\\
 & 174. 176. 182.\\
 & 186. 189. 195.\\
 & 200\\
4 & 161. 185\\
\multicolumn{2}{@{}l}{G. VIII\(\mathinner{.\,.\,.}\)(4)\(\mathinner{.\,.\,.}\)(32)}\\
1 & 105. 120. 165.\\
 & 168\\
\cline{2-2}\noalign{\vskip2pt}
\multicolumn{2}{@{}l}{Summe 291\(\mathinner{.\,.\,.}\)895}\\
\multicolumn{2}{@{}l}{Irreg. 0}
\end{tabular}\endgroup
\end{minipage}\par
\clearpage
\noindent
\begin{minipage}[t]{.49\textwidth}
\pdfbookmark[1]{Hundertergruppe 3.}{de-class-count-centas-3}
\begingroup\fontsize{10}{10.5}\selectfont\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.0}
\begin{tabular}{@{}rl@{}}
\multicolumn{2}{@{}l}{Hundertergruppe 3.}\\
\multicolumn{2}{@{}l}{G. I\(\mathinner{.\,.\,.\,.\,.\,.\,.}\)(9)\(\mathinner{.\,.\,.\,.\,.}\)(109)}\\
7 & 223\\
9 & 211. 243(${}^{*}3^{*}$). 283\\
11 & 271\\
13 & 263\\
15 & 227. 239\\
21 & 251\\
\multicolumn{2}{@{}l}{G. II\(\mathinner{.\,.\,.\,.\,.\,.}\)(42)\(\mathinner{.\,.\,.\,.\,.}\)(482)}\\
3 & 202. 207. 214. 235.\\
 & 247. 262. 267. 268.\\
 & 277. 298\\
4 & 226. 256. 289. 292.\\
 & 295\\
5 & 218. 229. 242. 250\\
6 & 203. 212. 219. 233.\\
 & 241. 244. 259. 274.\\
 & 275. 279. 291\\
7 & 215. 278. 284. 287\\
8 & 254. 257\\
9 & 236. 293\\
10 & 206. 281\\
11 & 269\\
12 & 299\\
\multicolumn{2}{@{}l}{G. IV\(\mathinner{.\,.\,.\,.\,.}\)(43)\(\mathinner{.\,.\,.\,.\,.}\)(512)}\\
1 & 232. 253\\
2 & 205. 208. 213. 217.\\
 & 220. 225. 228. 238.\\
 & 252. 258. 265. 282.\\
 & 288\\
3 & 201. 204. 216. 222.\\
 & 231. 234. 237. 245.\\
 & 246. 249. 255. 261.\\
 & 270. 286. 294. 297.\\
 & 300\\
4 & 221. 224. 248. 260.\\
 & 272. 276\\
5 & 209. 230. 266. 290.\\
 & 296\\
\multicolumn{2}{@{}l}{G. VIII\(\mathinner{.\,.\,.\,.}\)(6)\(\mathinner{.\,.\,.\,.\,.\,.}\)(64)}\\
1 & 210. 240. 273. 280.\\
2 & 264. 285\\
\cline{2-2}\noalign{\vskip2pt}
\multicolumn{2}{@{}l}{Summe 313\(\mathinner{.\,.\,.\,.\,.}\)1167}\\
\multicolumn{2}{@{}l}{Irreg. 1\qquad Impr. 183.}
\end{tabular}\endgroup
\end{minipage}\hfill%
\begin{minipage}[t]{.49\textwidth}
\pdfbookmark[1]{Hundertergruppe 4.}{de-class-count-centas-4}
\begingroup\fontsize{10}{10.5}\selectfont\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.0}
\begin{tabular}{@{}rl@{}}
\multicolumn{2}{@{}l}{Hundertergruppe 4.}\\
\multicolumn{2}{@{}l}{G. I\(\mathinner{.\,.\,.\,.\,.\,.\,.}\)(9)\(\mathinner{.\,.\,.\,.\,.}\)(113)}\\
7 & 343\\
9 & 307(${}^{*}3^{*}$). 331. 367.\\
 & 379\\
15 & 347\\
17 & 383\\
19 & 311. 359\\
\multicolumn{2}{@{}l}{G. II\(\mathinner{.\,.\,.\,.\,.\,.}\)(40)\(\mathinner{.\,.\,.\,.\,.}\)(554)}\\
3 & 358. 397\\
4 & 313. 337. 382. 388\\
5 & 303. 316. 317. 319.\\
 & 346. 361. 373. 375.\\
 & 394\\
6 & 302. 323. 324. 327.\\
 & 334. 351. 355. 363.\\
 & 387\\
7 & 338. 349. 391\\
8 & 353\\
9 & 332. 335. 339(${}^{*}3^{*}$).\\
 & 362\\
10 & 386. 398\\
11 & 326. 389\\
12 & 356. 371. 395\\
13 & 314\\
\multicolumn{2}{@{}l}{G. IV\(\mathinner{.\,.\,.\,.\,.}\)(43)\(\mathinner{.\,.\,.\,.\,.}\)(608)}\\
2 & 301. 310. 322. 328.\\
 & 333. 340. 352. 372.\\
 & 400\\
3 & 304. 309. 315. 318.\\
 & 325. 342. 348. 364.\\
 & 366. 368. 370. 378.\\
 & 393. 396\\
4 & 305. 306. 308. 320.\\
 & 350. 354. 369. 376.\\
 & 377. 380. 384. 392.\\
 & 399\\
5 & 321. 344. 365. 381.\\
6 & 329\\
7 & 341. 374\\
\multicolumn{2}{@{}l}{G. VIII\(\mathinner{.\,.\,.\,.}\)(8)\(\mathinner{.\,.\,.\,.\,.\,.}\)(88)}\\
1 & 312. 330. 345. 357.\\
 & 385\\
2 & 336. 360. 390\\
\cline{2-2}\noalign{\vskip2pt}
\multicolumn{2}{@{}l}{Summe 325\(\mathinner{.\,.\,.\,.\,.}\)1363}\\
\multicolumn{2}{@{}l}{Irreg. 2\qquad Impr. 229}
\end{tabular}\endgroup
\end{minipage}\par

\clearpage
\SourceLeaf{461}%
\GaussNewcommand{\BookRunningTitle}{Negative Determinanten}
\pdfbookmark[1]{Negative Determinanten}{de-class-count-negative}
\begin{center}NEGATIVE DETERMINANTEN.\end{center}
\noindent
\begin{minipage}[t]{.49\textwidth}
\pdfbookmark[2]{Hundertergruppe 5.}{de-class-count-centas-5}
\begingroup\fontsize{10}{10.5}\selectfont\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.0}
\end{center}
\noindent Irreg. 31(${}^{*}2^{*}$). 32(${}^{*}3^{*}$)\(\mathinner{.\,.\,.}\)63
\par\noindent Größter Quotient
\par\noindent\quad $1{,}729662$ aus $9434$. IV, $42$
\par\noindent kleinster
\par\noindent\quad $0{,}2421048$ aus $9823$. IV, $6$
\Needspace{7\baselineskip}\par\noindent Anzahl der Klassen
\begin{center}%
\end{center}
\par\medskip
\pdfbookmark[2]{Achthundert negative Determinanten.}{de-class-count-octingenti-15n7}
\noindent Achthundert negative Determinanten.\par\noindent der Form $-(15n+7)$.
\par\medskip
\begingroup\small
\setlength{\tabcolsep}{4pt}
%
\end{center}
\noindent Impr. Klassen $4049$
\par\noindent Eigentliche zusammen mit uneigentlichen
\par\noindent\quad $28396$ erwartet $28418{,}62$

\SourceLeaf{483}
\par\medskip
\pdfbookmark[2]{Achthundert negative Determinanten.}{de-class-count-octingenti-15n13}
\noindent Achthundert negative Determinanten.\par\noindent der Form $-(15n+13)$
\par\medskip
\begingroup\small
\setlength{\tabcolsep}{4pt}
%
\end{center}
\noindent Quot. min. $0{,}2349782$ aus $163{,}2608$
\par\noindent\quad max. $0{,}7354322$ aus $11833$
\par\noindent Det. der Form
\begin{center}%
\end{center}
\par\medskip
\pdfbookmark[2]{Det. in Hundertergruppe 10000}{de-class-count-cent10000-15n}
\noindent [Det. in Hundertergruppe $10000$ der Form $15n$]
\begin{center}
%
\par\medskip
\pdfbookmark[1]{Positive Determinanten.}{de-class-count-positive}
\Needspace{6\baselineskip}\GaussNewcommand{\BookRunningTitle}{Positive Determinanten}
\begin{center}Positive Determinanten.\end{center}
\pdfbookmark[2]{Hundertergruppe 1.}{de-positive-centas-1}
\noindent Hundertergruppe 1.
\par\noindent Quadratische Determinanten entfallen: 10.
\begingroup\small
\setlength{\tabcolsep}{4pt}
%
\endgroup

\clearpage
\SourceLeaf{487}%
\pdfbookmark[0]{Tafel zur Kreisteilung}{de-cyklotechnie}\hypertarget{de-cyklotechnie}{}\zlabel{de-cyklotechnie}
\GaussNewcommand{\BookRunningTitle}{Tafel zur Kreisteilung}
\begin{center}
{\large TAFEL}\\[3pt]
{ZUR}\\[3pt]
{KREISTEILUNG.}
\end{center}
\SourceLeaf{488}%
\pdfbookmark[1]{Zerlegbare aa+1}{de-cyklotechnie-aa-plus-one}
\GaussNewcommand{\BookRunningTitle}{Tafel zur Kreisteilung}
\begingroup\small\setlength{\tabcolsep}{4pt}
\endgroup
\par\medskip\begin{center}\rule{0.25\linewidth}{0.3pt}\end{center}

\clearpage
\GaussNewcommand{\BookRunningTitle}{Neue Quadratur des Kreises}
\SourceLeaf{507}%
\pdfbookmark[0]{Neue Quadratur des Kreises}{de-circuli-quadratura-nova}\hypertarget{de-circuli-quadratura-nova}{}\zlabel{de-circuli-quadratura-nova}
\begin{center}\textbf{NEUE QUADRATUR DES KREISES.}\end{center}
\begin{center}I.\quad $\operatorname{Acotg}.5=(2)-(13).$\end{center}
\begingroup\fontsize{8.5}{11}\selectfont\setlength{\tabcolsep}{2pt}
\begin{longtable}{@{}rrrrrrr@{}}
\hline
$26684971$ & $0210071265$ & $7279572372$ & $8848455203$ & $4183360499$ & $1499728341$ & $833$\\
 & $364$ & $7220869565$ & $2173913043$ & $4782608695$ & $6521739130$ & $434$\\
 &  & $4977954329$ & $5694145758$ & $6618876941$ & $4575866188$ & $769$\\
 &  & \multicolumn{2}{r}{$(43)\mathinner{.\,.\,.\,.\,.\,.\,.}204560302$} & $8420465116$ & $2790697674$ & $418$\\
 &  & \multicolumn{2}{r}{$(47)\mathinner{.\,.\,.\,.\,.\,.\,.}299441$} & $4645858042$ & $5531914893$ & $617$\\
 &  & \multicolumn{2}{r}{$(51)\mathinner{.\,.\,.\,.\,.\,.\,.}441$} & $5293752324$ & $0156862745$ & $098$\\
 &  &  & \multicolumn{2}{r}{$(55)\mathinner{.\,.\,.\,.\,.\,.\,.\,.}6550690367$} & $0843578181$ & $818$\\
 &  &  & \multicolumn{2}{r}{$(59)\mathinner{.\,.\,.\,.\,.\,.\,.\,.}9770521$} & $2254817540$ & $338$\\
 &  &  & \multicolumn{2}{r}{$(63)\mathinner{.\,.\,.\,.\,.\,.\,.}14640$} & $2730743726$ & $600$\\
 &  &  & \multicolumn{2}{r}{$(67)\mathinner{.\,.\,.\,.\,.\,.\,.}22$} & $0259630730$ & $860$\\
 &  &  &  & \multicolumn{2}{r}{$(71)\mathinner{.\,.\,.\,.\,.\,.\,.\,.}332561019$} & $920$\\
 &  &  &  & \multicolumn{2}{r}{$(75)\mathinner{.\,.\,.\,.\,.\,.\,.}503719$} & $091$\\
 &  &  &  & \multicolumn{2}{r}{$(79)\mathinner{.\,.\,.\,.\,.\,.\,.}765$} & $142$\\
 &  &  &  & \multicolumn{2}{r}{$(83)\mathinner{.\,.\,.\,.\,.\,.}1$} & $165$\\
 &  &  &  &  & \multicolumn{2}{r}{$(87)\mathinner{.\,.\,.\,.\,.\,.\,.}1$}\\
\hline
$26684971$ & $0210071630$ & $9478396268$ & $6921374192$ & $0505397169$ & $7498644659$ & $104$\\
\hline
$0{,}2000640569$ & $5190437336$ & $8654456654$ & $4566544566$ & $5445665445$ & $6654456654$ & $456$\\
 & $7710131$ & $0688316235$ & $2941176470$ & $5882352941$ & $1764705882$ & $352$\\
 &  & $185127900$ & $6896551724$ & $1379310344$ & $8275862068$ & $965$\\
 &  & $266673$ & $0412205651$ & $4831745270$ & $7696610135$ & $634$\\
 &  &  & $7830238$ & $1276333963$ & $9002267573$ & $696$\\
 &  & \multicolumn{2}{r}{$(53)\mathinner{.\,.\,.\,.\,.\,.\,.}16$} & $9947155749$ & $8300377358$ & $490$\\
 &  &  & \multicolumn{2}{r}{$(57)\mathinner{.\,.\,.\,.\,.\,.\,.\,.}252833663$} & $2909752140$ & $350$\\
 &  &  & \multicolumn{2}{r}{$(61)\mathinner{.\,.\,.\,.\,.\,.\,.\,.}378007$} & $0506907695$ & $003$\\
 &  &  & \multicolumn{2}{r}{$(65)\mathinner{.\,.\,.\,.\,.\,.\,.}567$} & $5921253449$ & $092$\\
 &  &  &  & \multicolumn{2}{r}{$(69)\mathinner{.\,.\,.\,.\,.\,.\,.\,.}8555011744$} & $329$\\
 &  &  &  & \multicolumn{2}{r}{$(73)\mathinner{.\,.\,.\,.\,.\,.\,.}12937990$} & $364$\\
 &  &  &  & \multicolumn{2}{r}{$(77)\mathinner{.\,.\,.\,.\,.\,.}19625$} & $419$\\
 &  &  &  & \multicolumn{2}{r}{$(81)\mathinner{.\,.\,.\,.\,.\,.}29$} & $850$\\
 &  &  &  &  & \multicolumn{2}{r}{$(85)\mathinner{.\,.\,.\,.\,.\,.\,.}45$}\\
\hline
$0{,}2000640569$ & $5198147467$ & $9528161463$ & $4824308667$ & $9015775954$ & $9600162348$ & $045$\\
$26684971$ & $0210071630$ & $9478396268$ & $6921374192$ & $0505397169$ & $7498644659$ & $104$\\
\hline
$0{,}1973955598$ & $4988075837$ & $0049765194$ & $7902934475$ & $8510378785$ & $2101517688$ & $941$\\
\end{longtable}\endgroup

\par\Needspace{40\baselineskip}
\SourceLeaf{508}%
\pdfbookmark[1]{II. Acotg.70}{de-circuli-quadratura-ii}
\begin{center}II.\quad $\operatorname{Acotg}.70=2(2)-2(13)-(29)$\end{center}
\begingroup\fontsize{8.5}{11}\selectfont\setlength{\tabcolsep}{2pt}
\begin{longtable}{@{}rrrrrrr@{}}
\hline
$0{,}0142857142$ & $8571428571$ & $4285714285$ & $7142857142$ & $8571428571$ & $4285714285$ & $714$\\
$3)\quad 29154$ & $5189504373$ & $1778425655$ & $9766763848$ & $3965014577$ & $2594752186$ & $588$\\
$5)\quad 5$ & $9499018266$ & $1986077229$ & $7257095257$ & $9282441839$ & $7096447908$ & $609$\\
\multicolumn{2}{r}{$7)\quad 12142656$} & $7890201240$ & $2509644305$ & $1546792335$ & $0693284989$ & $369$\\
\multicolumn{2}{r}{$9)\quad 2478$} & $0932222490$ & $0490308090$ & $6745213631$ & $0887896588$ & $773$\\
 & \multicolumn{2}{r}{$11)\quad 5057333106$} & $6306222511$ & $8552396982$ & $3736915897$ & $263$\\
 & \multicolumn{2}{r}{$13)\quad 1032108$} & $7972715555$ & $6146643346$ & $3229334064$ & $468$\\
 & \multicolumn{2}{r}{$15)\quad 210$} & $6344484227$ & $6644111559$ & $8665965170$ & $217$\\
 &  & \multicolumn{2}{r}{$17)\quad 429866221$} & $2709519206$ & $4407891013$ & $300$\\
 &  & \multicolumn{2}{r}{$19)\quad 87727$} & $8002593779$ & $4298858753$ & $268$\\
 &  & \multicolumn{2}{r}{$21)\quad 17$} & $9036327059$ & $9549856909$ & $949$\\
 &  &  & \multicolumn{2}{r}{$23)\quad 36538025$} & $9306030583$ & $042$\\
 &  &  & \multicolumn{2}{r}{$25)\quad 7456$} & $7399858373$ & $588$\\
 &  &  & \multicolumn{2}{r}{$27)\quad 1$} & $5217836705$ & $790$\\
 &  &  &  & \multicolumn{2}{r}{$29)\quad 3105680$} & $960$\\
 &  &  &  & \multicolumn{2}{r}{$31)\quad 633$} & $812$\\
 &  &  &  &  & \multicolumn{2}{r}{$33)\quad 128$}\\
\hline
$9718$ & $1729834791$ & $0592808551$ & $9922254616$ & $1321671525$ & $7531584062$ & $196$\\
 & $1734665$ & $2555743034$ & $3215663472$ & $1649541762$ & $1527612141$ & $338$\\
 &  & $459757555$ & $1482383864$ & $7141126998$ & $3976083263$ & $387$\\
 &  & $14$ & $0422965615$ & $1776274103$ & $9911064344$ & $681$\\
 &  &  & $4617$ & $2526452304$ & $1805203092$ & $277$\\
 &  &  &  & $1588609$ & $8230696981$ & $871$\\
 &  &  &  &  & $563623581$ & $695$\\
 &  &  &  &  & $20$ & $447$\\
\hline
$9718$ & $1731569456$ & $3608309155$ & $5043272185$ & $4416655304$ & $3545867487$ & $890$\\
\hline
$0{,}0142857142$ & $8571428571$ & $4285714285$ & $7142857142$ & $8571428571$ & $4285714285$ & $714$\\
$1$ & $1899803653$ & $2397215445$ & $9451419051$ & $5856488367$ & $9419289581$ & $721$\\
 & $275$ & $3436913610$ & $0054478676$ & $7416134847$ & $8987544065$ & $419$\\
 &  & $79392$ & $9844055042$ & $7395895642$ & $0248410312$ & $651$\\
 &  &  & $25286248$ & $3100559953$ & $3200464177$ & $252$\\
 &  &  &  & $8525539383$ & $8073802709$ & $997$\\
 &  &  &  & $298$ & $2695994334$ & $943$\\
 &  &  &  &  & $107092$ & $446$\\
 &  &  &  &  &  & $3$\\
\hline
$0{,}0142857144$ & $0471232500$ & $0119922734$ & $6518096163$ & $0866047064$ & $6911326560$ & $146$\\
$9718$ & $1731569456$ & $3608309155$ & $5043272185$ & $4416655304$ & $3545867487$ & $890$\\
\hline
$0{,}0142847425$ & $8739663043$ & $6511613579$ & $1474823977$ & $6449391760$ & $3365459072$ & $256$\\
\end{longtable}\endgroup

\par\Needspace{40\baselineskip}
\SourceLeaf{509}%
\pdfbookmark[1]{III. Acotg.99}{de-circuli-quadratura-iii}
\begin{center}III.\quad $\operatorname{Acotg}.99=-(2)+2(13)-(29).$\end{center}
\begingroup\fontsize{8.5}{11}\selectfont\setlength{\tabcolsep}{2pt}
\begin{longtable}{@{}rrrrrrr@{}}
\hline
$0{,}0101010101$ & $0101010101$ & $0101010101$ & $0101010101$ & $0101010101$ & $0101010101$ & $010$\\
$3)\quad 10306$ & $1015212836$ & $4555667892$ & $0621375472$ & $9212335579$ & $0228548210$ & $397$\\
$5)\quad 1$ & $0515357128$ & $1335022514$ & $8344109925$ & $0559046254$ & $0127571528$ & $232$\\
\multicolumn{2}{r}{$7)\quad 1072886$} & $1471414653$ & $8633643925$ & $1020361090$ & $3228255032$ & $295$\\
\multicolumn{2}{r}{$9)\quad 109$} & $4670081768$ & $6617552662$ & $3737477845$ & $2290911973$ & $781$\\
 & \multicolumn{2}{r}{$11)\quad 111689631$} & $8506950061$ & $4898861083$ & $3430495960$ & $817$\\
 & \multicolumn{2}{r}{$13)\quad 11395$} & $7383788077$ & $7534424942$ & $4633550708$ & $689$\\
 & \multicolumn{2}{r}{$15)\quad 1$} & $1627118027$ & $5561425816$ & $2373699984$ & $767$\\
 &  & \multicolumn{2}{r}{$17)\quad 1186319$} & $5620402145$ & $2725474308$ & $742$\\
 &  & \multicolumn{2}{r}{$19)\quad 121$} & $0406654464$ & $0491044329$ & $589$\\
 &  &  & \multicolumn{2}{r}{$21)\quad 123498281$} & $2431434654$ & $048$\\
 &  &  & \multicolumn{2}{r}{$23)\quad 12600$} & $5796595391$ & $761$\\
 &  &  & \multicolumn{2}{r}{$25)\quad 1$} & $2856422466$ & $625$\\
 &  &  &  & \multicolumn{2}{r}{$27)\quad 1311745$} & $991$\\
 &  &  &  & \multicolumn{2}{r}{$29)\quad 133$} & $837$\\
 &  &  &  &  & \multicolumn{2}{r}{$31)\quad 13$}\\
\hline
$3435$ & $3671737612$ & $1518555964$ & $0207125157$ & $6404111859$ & $6776182736$ & $799$\\
 & $153269$ & $4495916379$ & $1233377703$ & $5860051584$ & $3318322147$ & $470$\\
 &  & $10153602$ & $8955177278$ & $3172623734$ & $8493681450$ & $983$\\
 &  &  & $775141201$ & $8370761721$ & $0824913332$ & $317$\\
 &  &  & $6$ & $3705613392$ & $8446897069$ & $978$\\
 &  &  &  & $547$ & $8512895451$ & $815$\\
 &  &  &  &  & $48583$ & $184$\\
\hline
$3435$ & $3671890881$ & $6024625946$ & $1170821347$ & $7513162840$ & $6372940772$ & $546$\\
\hline
$0{,}0101010101$ & $0101010101$ & $0101010101$ & $0101010101$ & $0101010101$ & $0101010101$ & $010$\\
 & $2103071425$ & $6267004502$ & $9668821985$ & $0111809250$ & $8025514305$ & $646$\\
 & $12$ & $1630099085$ & $4068616962$ & $4859719760$ & $5810101330$ & $420$\\
 &  & $876$ & $5952599082$ & $9041109610$ & $9587196208$ & $360$\\
 &  &  & $69783$ & $5036494243$ & $8395616135$ & $808$\\
 &  &  &  & $5880870$ & $5353877840$ & $668$\\
 &  &  &  &  & $514256898$ & $665$\\
 &  &  &  &  & $4$ & $615$\\
\hline
$0{,}0101010101$ & $2204081538$ & $7998024565$ & $9791117914$ & $9156023837$ & $7787572825$ & $192$\\
$3435$ & $3671890881$ & $6024625946$ & $1170821347$ & $7513162840$ & $6372940772$ & $546$\\
\hline
$0{,}0101006665$ & $8532190657$ & $1973398619$ & $8620296567$ & $1642860997$ & $1414632052$ & $646$\\
\end{longtable}\endgroup

\par\Needspace{35\baselineskip}
\SourceLeaf{510}%
\pdfbookmark[1]{IV. Acotg.307}{de-circuli-quadratura-iv}
\begin{center}IV.\quad $\operatorname{Acotg}.307=-3(2)+3(5)+(13)+(29).$\end{center}
\begingroup\fontsize{8.5}{11}\selectfont\setlength{\tabcolsep}{2pt}
\begin{longtable}{@{}rrrrrrrr@{}}
\hline
 & $0{,}0032573289$ & $9022801302$ & $9315960912$ & $0521172638$ & $4364820846$ & $9055374592$ & $833$\\
 & $3)\quad 345$ & $6088648397$ & $3443000295$ & $0769987174$ & $1094169326$ & $1556823471$ & $597$\\
 & \multicolumn{2}{r}{$5)\quad 36669764$} & $6489336152$ & $1087234559$ & $3817877050$ & $8899421286$ & $416$\\
 & \multicolumn{2}{r}{$7)\quad 389$} & $0732490417$ & $2580304164$ & $8671007839$ & $6274855960$ & $501$\\
 &  & \multicolumn{2}{r}{$9)\quad 41281419$} & $3298311709$ & $4522474201$ & $4009658191$ & $131$\\
 &  & \multicolumn{2}{r}{$11)\quad 438$} & $0037913381$ & $6985798496$ & $2620441698$ & $672$\\
 &  &  & \multicolumn{2}{r}{$13)\quad 46473043$} & $8878046300$ & $7405517516$ & $808$\\
 &  &  & \multicolumn{2}{r}{$15)\quad 493$} & $0879254719$ & $3742187243$ & $551$\\
 &  &  &  & \multicolumn{2}{r}{$17)\quad 52317576$} & $3638805103$ & $367$\\
 &  &  &  & \multicolumn{2}{r}{$19)\quad 555$} & $9995380734$ & $067$\\
 &  &  &  &  & \multicolumn{2}{r}{$21)\quad 58897127$} & $616$\\
 &  &  &  &  & \multicolumn{2}{r}{$23)\quad 624$} & $909$\\
\hline
$0{,}0032$ & $115$ & $2029549465$ & $7814333365$ & $0256662391$ & $3698056442$ & $0518941157$ & $199$\\
 &  & $55$ & $5818927202$ & $4654329166$ & $4095858262$ & $8039265137$ & $214$\\
 &  &  & $39$ & $8185264852$ & $8816890772$ & $3874585608$ & $970$\\
 &  &  &  & $32$ & $8725283647$ & $9582812482$ & $903$\\
 &  &  &  &  & $29$ & $2157651617$ & $582$\\
 &  &  &  &  &  & $27$ & $169$\\
\hline
 & $115$ & $2029549521$ & $3633260607$ & $3096256443$ & $5336089154$ & $4173256031$ & $037$\\
\hline
 & $0{,}0032573289$ & $9022801302$ & $9315960912$ & $0521172638$ & $4364820846$ & $9055374592$ & $833$\\
 &  & $7333952$ & $9297867230$ & $4217446911$ & $8763575410$ & $1779884257$ & $283$\\
 &  &  & $4586824$ & $3699812412$ & $1613608244$ & $6001073132$ & $347$\\
 &  &  &  & $3574849$ & $5298311253$ & $9031193655$ & $139$\\
 &  &  &  &  & $3077504$ & $4919929711$ & $962$\\
 &  &  &  &  &  & $2804625$ & $124$\\
\hline
 & $0{,}0032573289$ & $9030135255$ & $8618414966$ & $8442006812$ & $0043393260$ & $0790259974$ & $688$\\
 & $115$ & $2029549521$ & $3633260607$ & $3096256443$ & $5336089154$ & $4173256031$ & $037$\\
\hline
 & $0{,}0032573174$ & $7000585734$ & $4985154359$ & $5345750368$ & $4707304105$ & $6617003943$ & $651$\\
\end{longtable}\endgroup
\par\Needspace{14\baselineskip}
\pdfbookmark[1]{Tafel der Bögen zu gegebenen Primtangenten}{de-circuli-tabula-arcuum}
\begin{center}\small TAFEL DER BÖGEN ZU GEGEBENEN PRIMTANGENTEN\\
IN EINHEITEN DES RADIUS, AUF $110$ ZIFFERN.\end{center}
\begingroup\fontsize{8.5}{11}\selectfont\setlength{\tabcolsep}{1.5pt}
\begin{longtable}{@{}r|rrrrrrrr@{}}
\hline
$2$ & $0{,}7853981633$ & $9744830961$ & $5660845819$ & $8757210492$ & $9234984377$ & $6455243736$ & $1480769541$ & \\
$5$ & $0{,}4636476090$ & $0080611621$ & $4256231461$ & $2144020285$ & $3705428612$ & $0263810933$ & $0887201978$ & $6$\\
$13$ & $0{,}5880026035$ & $4756755124$ & $5611080625$ & $0854276017$ & $0724605592$ & $4353726047$ & $2072$ & \\
$17$ & $0{,}2449786631$ & $2686415417$ & $2082481211$ &  &  &  &  & \\
$29$ & $0{,}3805063771$ & $1236486630$ & $3587916810$ & $4331044974$ & $0571365810$ & $0837576305$ & $623$ & \\
$37$ & $0{,}1651486774$ & $1462683827$ & $9128289643$ & $9435540983$ & $8$ &  &  & \\
\end{longtable}\endgroup

\clearpage
\SourceLeaf{511}%
\GaussNewcommand{\BookRunningTitle}{Zur Berechnung der gewöhnlichen Logarithmen}
\pdfbookmark[0]{Zur Berechnung der gewöhnlichen Logarithmen}{de-gemeine-logarithmen}\hypertarget{de-gemeine-logarithmen}{}\zlabel{de-gemeine-logarithmen}
\begin{center}\Large ZUR BERECHNUNG DER GEWÖHNLICHEN LOGARITHMEN.\end{center}
Man bestimme die Logarithmen von
\[
\begin{aligned}
\log\frac{1025}{*}&=a\\
\log\frac{1024^2}{*}&=b\\
\log\frac{81^2}{*}&=c\\
\log\frac{125^2}{*}&=d\\
\log\frac{99^2}{*}&=e
\end{aligned}
\]
($*$ zeigt einen um $1$ kleineren Nenner als Zähler an) dann gilt, wie man sich leicht überzeugen kann:
\[
\log 2=\frac{14\frac34+\frac54a+2b-\frac34c-2d+e}{49}=f
\]
Außerdem lässt sich leicht herleiten
\[
\begin{aligned}
\log 41&=a+12f-2=g\\
\log 3&=\frac{1+c+4f+g}{8}
\end{aligned}
\]
$\log 11\pdot31$ und $\log\frac{11}{7}$ und also auch $\log 7\pdot31$\par\medskip\noindent\rule{.32\textwidth}{.3pt}

\par\SourceLeaf{512}%
\[
\begin{array}{c|}
\begin{array}{cc}\dfrac7{23\pdot73}&\dfrac{1680^2}{*}\end{array}\\[4pt]
\begin{array}{cc|}\dfrac{17}{23\pdot73}&\dfrac{136000}{*}\\[4pt]\dfrac{7\pdot73}{17}&\dfrac{511^2}{*}\end{array}\quad\text{aus diesen }\frac7{23}
\end{array}\quad\begin{gathered}\text{hieraus }73\\[3pt]\left[\text{und }\frac7{23},\ \frac7{17}\right]\end{gathered}
\]
\[
\begin{gathered}
\begin{array}{cc|}7\pdot7\pdot43&\dfrac{512001}{*}\\[4pt]17\pdot43&\dfrac{730^2}{*}\end{array}\quad
\frac{7\pdot7}{17}\ \text{hieraus und }\frac7{17}\left[\text{und }\frac7{23}\right]\\[3pt]
\text{wird }7,\ 17,\ 23,\ 43
\end{gathered}
\]\par\medskip\noindent\rule{.32\textwidth}{.3pt}
\begingroup\GaussNewcommand{\arraystretch}{2.15}
\begin{longtable}{@{}llrr@{}}
$a,$ & $\frac{81}{8}$ & $\frac{81}{80}$ & \\
$b,$ & $\frac{41}{4}$ & $\frac{6561}{6560}$ & \\
$c,$ & $2$ & $\frac{1025}{1024}$ & \\
$d,$ & $7$ & $\frac{2401}{2400}$ & \\
$e,$ & $29$ & $\frac{1681^2}{1680\pdot 1682}$ & \\
$f,$ & $43$ & $\frac{512001}{512000}$ & \\
$g,$ & $23\pdot 73$ & $\frac{1680^2}{1679\pdot 1681}$ & \\
$h,$ & $17$ & $\frac{136000}{135999}$ & \\
$i,$ & $73$ & $\frac{511^2}{510\pdot 512}$ &  $\frac{730^2}{729\pdot 731}$\\
$k,$ & $13$ & $\frac{729^2}{728\pdot 730}$ & \\
$l,$ & $19$ & $\frac{512^2}{511\pdot 513}$ & \\
$m,$ & $47$ & $\frac{2116^2}{2115\pdot 2117}$ & \\
$n,$ & $61$ & $\frac{2500^2}{2499\pdot 2501}$ & \\
$o,$ & $31$ & $\frac{17081^2}{17080\pdot 17082}$ & \\
$p,$ & $11$ & $\frac{1024^2}{1023\pdot 1025}$ &  $\frac{2001^2}{2000\pdot 2002}$\\
$q,$ & $71$ & $\frac{10935^2}{10934\pdot 10936}$ & \\
$r,$ & $53$ & $\frac{788800}{788799}$ & \\
$s,$ & $67$ & $\frac{274700}{274699}$ &  $\frac{3751^2}{*}$\\
$t,$ & $37$ & $\frac{1000000}{999999}$ &  $\frac{1331^2}{1330\pdot 1332}$\\
$u,$ & $59$ & $\frac{3481^2}{3480\pdot 3481}$ & \\
$v,$ & $89$ & $\frac{4095^2}{4094\pdot 4096}$ & \\
$w,$ & $83$ & $\frac{6889^2}{6888\pdot 6890}$ & \\
$x,$ & $79$ & $\frac{3879^2}{3880\pdot 3882}$ & \\
$y,$ & $97$ & $\frac{13871^2}{13870\pdot 13872}$ &  $\frac{46656^2}{46655\pdot 46657}$\\
\end{longtable}\endgroup
[Die Anwendung dieser Brüche zur Bestimmung der Logarithmen der nebenstehenden kleinen Primzahlen mit Hilfe der noch wachsenden Potenzen von $\frac1x$ fortschreitenden sehr rasch konvergierenden Reihen für $\log\frac{x}{x-1}$ ergibt sich unmittelbar aus dem zu Anfang ausgeführten Beispiel.\par
Es lassen sich übrigens zur Bestimmung der Logarithmen der kleinsten Primzahlen $2$, $3$, $7$ noch vorteilhaftere Reihen aufstellen, wenn man diese Zahlen von \textsc{Gauss} auf geeignete Weise mit den von \textsc{Huyghens} (\textsc{Hugenii}, Opera varia, Lugduni $1724$ S. $457$) angegebenen verbindet:
\begingroup\GaussNewcommand{\arraystretch}{1.15}
\begin{longtable}{@{}rl@{}}
$2$ & $1000$\\
 & $1024=2^{10}$\\
$3$ & $32805=3^8\pdot 5$\\
 & $32768=2^{15}$\\
$7$ & $2400=100\pdot 2^3\pdot 3$\\
 & $2401=7^4$\\
$11$ & $9800=100\pdot 2\pdot 7^2$\\
 & $9801=3^4\pdot 11^2$\\
$13$ & $123200=100\pdot 2^4\pdot 7\pdot 11$\\
 & $123201=3^6\pdot 13$\\
$17$ & $2600=100\pdot 2\pdot 13$\\
 & $2601=3^2\pdot 17^2$\\
$19$ & $28899=3^2\pdot 13^2\pdot 19$\\
 & $28900=100\pdot 17^2$\\
$23$ & $25920=10\pdot 2^5\pdot 3^4$\\
 & $25921=7^2\pdot 23^2$\\
$29$ & $613088=2^5\pdot 7^2\pdot 17\pdot 23$\\
 & $613089=3^6\pdot 29^2$\\
\end{longtable}\endgroup

\par\SourceLeaf{513}%
\begingroup\GaussNewcommand{\arraystretch}{1.08}
\begin{longtable}{@{}rl@{}}
$31$ & $116280=10\pdot 2^{2}\pdot 3^{2}\pdot 17\pdot 19\pdot$\\
 & $116281=11^{2}\pdot 31$\\
$37$ & $165648=2^{4}\pdot 3\pdot 7\pdot 17\pdot 29$\\
 & $165649=11^{2}\pdot 37$\\
$41$ & $1413720=10\pdot 2^{2}\pdot 3^{3}\pdot 7\pdot 11\pdot 17$\\
 & $1413721=29^{2}\pdot 41^{2}$\\
$43$ & $978120=10\pdot 2^{2}\pdot 3^{2}\pdot 11\pdot 13\pdot 19$\\
 & $978121=23^{2}\pdot 43^{2}$\\
$47$ & $664848=2^{5}\pdot 3^{6}\pdot 7\pdot 13$\\
 & $664849=31^{2}\pdot 47^{2}$\\
$53$ & $3059000=100\pdot 7\pdot 19\pdot 23$\\
 & $3059001=3^{2}\pdot 11^{2}\pdot 53^{2}$\\
$59$ & $5851560=10\pdot 2^{2}\pdot 3\pdot 11^{2}\pdot 13\pdot 31$\\
 & $5851561=41^{2}\pdot 59^{2}$\\
$61$ & $3575880=10\pdot 2^{2}\pdot 3^{3}\pdot 7\pdot 11\pdot 43$\\
 & $3575881=31^{2}\pdot 61^{2}$\\
$67$ & $1620528=2^{4}\pdot 3\pdot 7^{2}\pdot 13$\\
 & $1620529=19^{2}\pdot 67^{2}$\\
$71$ & $2016399=3\pdot 7^{2}\pdot 11\pdot 29\pdot 43$\\
 & $2016400=100\pdot 2^{2}\pdot 71^{2}$\\
$73$ & $5116644=2^{2}\pdot 3^{2}\pdot 13^{2}\pdot 29^{2}$\\
 & $5116645=7\pdot 17\pdot 19\pdot 31\pdot 73$\\
$79$ & $5997600=100\pdot 2^{3}\pdot 3^{2}\pdot 7^{2}\pdot 17$\\
 & $5997601=31^{2}\pdot 79^{2}$\\
$83$ & $1164240=10\pdot 2^{3}\pdot 3^{3}\pdot 7^{2}\pdot 11$\\
 & $1164241=13^{2}\pdot 83^{2}$\\
$89$ & $2859480=10\pdot 2^{2}\pdot 3^{2}\pdot 13^{2}\pdot 47$\\
 & $2859481=19^{2}\pdot 89^{2}\pdot$\\
$97$ & $1138488=2^{3}\pdot 3\pdot 13\pdot 41\pdot 89$\\
 & $1138489=11^{2}\pdot 97^{2}$\\
\end{longtable}\endgroup
Zur Bestimmung der Logarithmen für alle die Primzahlen, welche kleiner als $200$ sind, kann man mit Vorteil die in den Tafeln zur Kreisteilung gefundenen Zerlegungen von $aa+1$, $a+2$, $..\,aa+81$ benutzen, wenn man sich auf diejenigen Zahlen $a$ beschränkt, welche selbst nur Primzahlen unter $200$ als Teiler enthalten. Die übrigen $a$ lassen sich dann zur Bestimmung der Logarithmen der darin vorkommenden größeren Primteiler verwenden.]
\par\nobreak\smallskip\noindent\hfill\rule{.32\textwidth}{.3pt}\hfill\mbox{}\par

\clearpage\SourceLeaf{514}%
\GaussNewcommand{\BookRunningTitle}{Die ersten zehntausend Quadrate}
\pdfbookmark[0]{Die ersten zehntausend Quadrate}{de-quadratorum-myrias-prima}\hypertarget{de-quadratorum-myrias-prima}{}\zlabel{de-quadratorum-myrias-prima}
\begin{center}\textbf{NACHLASS.\quad DIE ERSTEN ZEHNTAUSEND QUADRATE.}\end{center}
\begingroup\fontsize{8.5}{10}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1}
\begin{longtable}{@{}r|r|r|r|r|r|r|r|r|r|r@{}}
\hline
 & $10$ & $20$ & $30$ & $40$ & $50$ & $60$ & $70$ & $80$ & $90$ & \\
\hline\endhead
$00$ & $1000$ & $4000$ & $9000$ & $16000$ & $25000$ & $36000$ & $49000$ & $64000$ & $81000$ & $000$\\
$1$ & $02$ & $04$ & $06$ & $08$ & $10$ & $12$ & $14$ & $16$ & $18$ & $001$\\
$2$ & $04$ & $08$ & $12$ & $16$ & $20$ & $24$ & $28$ & $32$ & $36$ & $004$\\
$3$ & $06$ & $12$ & $18$ & $24$ & $30$ & $36$ & $42$ & $48$ & $54$ & $009$\\
$4$ & $08$ & $16$ & $24$ & $32$ & $40$ & $48$ & $56$ & $64$ & $72$ & $016$\\
$5$ & $10$ & $20$ & $30$ & $40$ & $50$ & $60$ & $70$ & $80$ & $81090$ & $025$\\
$6$ & $12$ & $24$ & $36$ & $48$ & $60$ & $72$ & $84$ & $64096$ & $81108$ & $036$\\
$7$ & $14$ & $28$ & $42$ & $56$ & $70$ & $84$ & $49098$ & $64112$ & $26$ & $049$\\
$8$ & $16$ & $32$ & $48$ & $64$ & $80$ & $36096$ & $49112$ & $28$ & $44$ & $064$\\
$09$ & $18$ & $36$ & $54$ & $72$ & $25090$ & $36108$ & $26$ & $44$ & $62$ & $081$\\
$10$ & $20$ & $40$ & $60$ & $80$ & $25100$ & $20$ & $40$ & $60$ & $80$ & $100$\\
$1$ & $22$ & $44$ & $66$ & $88$ & $10$ & $32$ & $54$ & $76$ & $81198$ & $121$\\
$2$ & $24$ & $48$ & $72$ & $16096$ & $20$ & $44$ & $68$ & $64192$ & $81216$ & $144$\\
$3$ & $26$ & $52$ & $78$ & $16104$ & $30$ & $56$ & $82$ & $64208$ & $34$ & $169$\\
$4$ & $28$ & $56$ & $84$ & $12$ & $40$ & $68$ & $49196$ & $24$ & $52$ & $196$\\
$5$ & $30$ & $60$ & $90$ & $20$ & $50$ & $80$ & $49210$ & $40$ & $70$ & $225$\\
$6$ & $32$ & $64$ & $9096$ & $28$ & $60$ & $36192$ & $24$ & $56$ & $81288$ & $256$\\
$7$ & $34$ & $68$ & $9102$ & $36$ & $70$ & $36204$ & $38$ & $72$ & $81306$ & $289$\\
$8$ & $36$ & $72$ & $08$ & $44$ & $80$ & $16$ & $52$ & $64288$ & $24$ & $324$\\
$19$ & $38$ & $76$ & $14$ & $52$ & $25190$ & $28$ & $66$ & $64304$ & $42$ & $361$\\
$20$ & $40$ & $80$ & $20$ & $60$ & $25200$ & $40$ & $80$ & $20$ & $60$ & $400$\\
$1$ & $42$ & $84$ & $26$ & $68$ & $10$ & $52$ & $49294$ & $36$ & $78$ & $441$\\
$2$ & $44$ & $88$ & $32$ & $76$ & $20$ & $64$ & $49308$ & $52$ & $81396$ & $484$\\
$3$ & $46$ & $92$ & $38$ & $84$ & $30$ & $76$ & $22$ & $68$ & $81414$ & $529$\\
$4$ & $1048$ & $4096$ & $44$ & $16192$ & $40$ & $36288$ & $36$ & $64384$ & $32$ & $576$\\
$5$ & $50$ & $4100$ & $50$ & $16200$ & $50$ & $36300$ & $50$ & $64400$ & $50$ & $625$\\
$6$ & $52$ & $04$ & $56$ & $08$ & $60$ & $12$ & $64$ & $16$ & $68$ & $676$\\
$7$ & $54$ & $08$ & $62$ & $16$ & $70$ & $24$ & $78$ & $32$ & $81486$ & $729$\\
$8$ & $56$ & $12$ & $68$ & $24$ & $80$ & $36$ & $49392$ & $48$ & $81504$ & $784$\\
$29$ & $58$ & $16$ & $74$ & $32$ & $25290$ & $48$ & $49406$ & $64$ & $22$ & $841$\\
$30$ & $60$ & $20$ & $80$ & $40$ & $25300$ & $60$ & $20$ & $80$ & $40$ & $900$\\
$1$ & $62$ & $24$ & $86$ & $48$ & $10$ & $72$ & $34$ & $64496$ & $58$ & $961$\\
$2$ & $65$ & $29$ & $93$ & $57$ & $21$ & $85$ & $49$ & $64513$ & $77$ & $024$\\
$3$ & $67$ & $33$ & $9199$ & $65$ & $31$ & $36397$ & $63$ & $29$ & $81595$ & $089$\\
$4$ & $69$ & $37$ & $9205$ & $73$ & $41$ & $36409$ & $77$ & $45$ & $81613$ & $156$\\
$5$ & $71$ & $41$ & $11$ & $81$ & $51$ & $21$ & $49491$ & $61$ & $31$ & $225$\\
$6$ & $73$ & $45$ & $17$ & $89$ & $61$ & $33$ & $49505$ & $77$ & $49$ & $296$\\
$7$ & $75$ & $49$ & $23$ & $16297$ & $71$ & $45$ & $19$ & $64593$ & $67$ & $369$\\
$8$ & $77$ & $53$ & $29$ & $16305$ & $81$ & $57$ & $33$ & $64609$ & $81685$ & $444$\\
$39$ & $79$ & $57$ & $35$ & $13$ & $25391$ & $69$ & $47$ & $25$ & $81703$ & $521$\\
$40$ & $81$ & $61$ & $41$ & $21$ & $25401$ & $81$ & $61$ & $41$ & $21$ & $600$\\
$1$ & $83$ & $65$ & $47$ & $29$ & $11$ & $36493$ & $75$ & $57$ & $39$ & $681$\\
$2$ & $85$ & $69$ & $53$ & $37$ & $21$ & $36505$ & $49589$ & $73$ & $57$ & $764$\\
$3$ & $87$ & $73$ & $59$ & $45$ & $31$ & $17$ & $49603$ & $64689$ & $75$ & $849$\\
$4$ & $89$ & $77$ & $65$ & $53$ & $41$ & $29$ & $17$ & $64705$ & $81793$ & $936$\\
$5$ & $92$ & $82$ & $72$ & $62$ & $52$ & $42$ & $32$ & $22$ & $81812$ & $025$\\
$6$ & $94$ & $86$ & $78$ & $70$ & $62$ & $54$ & $46$ & $38$ & $30$ & $116$\\
$7$ & $96$ & $90$ & $84$ & $78$ & $72$ & $66$ & $60$ & $54$ & $48$ & $209$\\
$8$ & $1098$ & $94$ & $90$ & $86$ & $82$ & $78$ & $74$ & $70$ & $66$ & $304$\\
$94$ & $1100$ & $4198$ & $9296$ & $16394$ & $25492$ & $36590$ & $49688$ & $64786$ & $81884$ & $401$\\
\hline\end{longtable}\endgroup
\clearpage
\begingroup\fontsize{8.5}{10}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1}
\begin{longtable}{@{}r|r|r|r|r|r|r|r|r|r@{}}
\hline
$11$ & $21$ & $31$ & $41$ & $51$ & $61$ & $71$ & $81$ & $91$ & \\
\hline\endhead
$1210$ & $4410$ & $9610$ & $16810$ & $26010$ & $37210$ & $50410$ & $65610$ & $82810$ & $000$\\
$12$ & $14$ & $16$ & $18$ & $20$ & $22$ & $24$ & $26$ & $28$ & $201$\\
$14$ & $18$ & $22$ & $26$ & $30$ & $34$ & $38$ & $42$ & $46$ & $404$\\
$16$ & $22$ & $28$ & $34$ & $40$ & $46$ & $52$ & $58$ & $64$ & $609$\\
$18$ & $26$ & $34$ & $42$ & $50$ & $58$ & $66$ & $74$ & $82882$ & $816$\\
$21$ & $31$ & $41$ & $51$ & $61$ & $71$ & $81$ & $65691$ & $82901$ & $025$\\
$23$ & $35$ & $47$ & $59$ & $71$ & $83$ & $50495$ & $65707$ & $19$ & $236$\\
$25$ & $39$ & $53$ & $67$ & $81$ & $37295$ & $50509$ & $23$ & $37$ & $449$\\
$27$ & $43$ & $59$ & $75$ & $26091$ & $37307$ & $23$ & $39$ & $55$ & $664$\\
$29$ & $47$ & $65$ & $83$ & $26101$ & $19$ & $37$ & $55$ & $73$ & $881$\\
$32$ & $52$ & $72$ & $16892$ & $12$ & $32$ & $52$ & $72$ & $82992$ & $100$\\
$34$ & $56$ & $78$ & $16900$ & $22$ & $44$ & $66$ & $65788$ & $83010$ & $321$\\
$36$ & $60$ & $84$ & $08$ & $32$ & $56$ & $80$ & $65804$ & $28$ & $544$\\
$38$ & $64$ & $90$ & $16$ & $42$ & $68$ & $50594$ & $20$ & $46$ & $769$\\
$40$ & $68$ & $9696$ & $24$ & $52$ & $80$ & $50608$ & $36$ & $64$ & $996$\\
$43$ & $73$ & $9703$ & $33$ & $63$ & $37393$ & $23$ & $53$ & $83083$ & $225$\\
$45$ & $77$ & $09$ & $41$ & $73$ & $37405$ & $37$ & $69$ & $83101$ & $456$\\
$47$ & $81$ & $15$ & $49$ & $83$ & $17$ & $51$ & $65885$ & $19$ & $689$\\
$49$ & $85$ & $21$ & $57$ & $26193$ & $29$ & $65$ & $65901$ & $37$ & $924$\\
$52$ & $90$ & $28$ & $66$ & $26204$ & $42$ & $80$ & $18$ & $56$ & $161$\\
$1254$ & $94$ & $34$ & $74$ & $14$ & $54$ & $50694$ & $34$ & $74$ & $400$\\
$56$ & $4498$ & $40$ & $82$ & $24$ & $66$ & $50708$ & $50$ & $83192$ & $641$\\
$58$ & $4502$ & $46$ & $90$ & $34$ & $78$ & $22$ & $66$ & $83210$ & $884$\\
$61$ & $07$ & $53$ & $16999$ & $45$ & $37491$ & $37$ & $83$ & $29$ & $129$\\
$63$ & $11$ & $59$ & $17007$ & $55$ & $37503$ & $51$ & $65999$ & $47$ & $376$\\
$65$ & $15$ & $65$ & $15$ & $65$ & $15$ & $65$ & $66015$ & $65$ & $625$\\
$67$ & $19$ & $71$ & $23$ & $75$ & $27$ & $79$ & $31$ & $83283$ & $876$\\
$70$ & $24$ & $78$ & $32$ & $86$ & $40$ & $50794$ & $48$ & $83302$ & $129$\\
$72$ & $28$ & $84$ & $40$ & $26296$ & $52$ & $50808$ & $64$ & $20$ & $384$\\
$74$ & $32$ & $90$ & $48$ & $26306$ & $64$ & $22$ & $80$ & $38$ & $641$\\
$76$ & $36$ & $9796$ & $56$ & $16$ & $76$ & $36$ & $66096$ & $56$ & $900$\\
$79$ & $41$ & $9803$ & $65$ & $27$ & $37589$ & $51$ & $66113$ & $75$ & $161$\\
$81$ & $45$ & $09$ & $73$ & $37$ & $37601$ & $65$ & $29$ & $83393$ & $424$\\
$83$ & $49$ & $15$ & $81$ & $47$ & $13$ & $79$ & $45$ & $83411$ & $689$\\
$85$ & $53$ & $21$ & $89$ & $57$ & $25$ & $50893$ & $61$ & $29$ & $956$\\
$88$ & $58$ & $28$ & $17098$ & $68$ & $38$ & $50908$ & $78$ & $48$ & $225$\\
$90$ & $62$ & $34$ & $17106$ & $78$ & $50$ & $22$ & $66194$ & $66$ & $496$\\
$93$ & $66$ & $40$ & $14$ & $88$ & $62$ & $36$ & $66210$ & $83484$ & $769$\\
$95$ & $71$ & $47$ & $23$ & $26399$ & $75$ & $51$ & $27$ & $83503$ & $044$\\
$1297$ & $75$ & $53$ & $31$ & $26409$ & $87$ & $65$ & $43$ & $21$ & $321$\\
$1299$ & $79$ & $59$ & $39$ & $19$ & $37699$ & $79$ & $59$ & $39$ & $600$\\
$1301$ & $83$ & $65$ & $47$ & $29$ & $37711$ & $50993$ & $75$ & $57$ & $881$\\
$04$ & $88$ & $72$ & $56$ & $40$ & $24$ & $51008$ & $66292$ & $76$ & $164$\\
$06$ & $92$ & $78$ & $64$ & $50$ & $36$ & $22$ & $66308$ & $83594$ & $449$\\
$08$ & $4596$ & $84$ & $72$ & $60$ & $48$ & $36$ & $24$ & $83612$ & $736$\\
$11$ & $4601$ & $91$ & $81$ & $71$ & $61$ & $51$ & $41$ & $31$ & $025$\\
$13$ & $05$ & $9897$ & $89$ & $81$ & $73$ & $65$ & $57$ & $49$ & $316$\\
$15$ & $09$ & $9903$ & $17197$ & $26491$ & $85$ & $79$ & $73$ & $67$ & $609$\\
$17$ & $13$ & $09$ & $17205$ & $26501$ & $37797$ & $51093$ & $66389$ & $83685$ & $904$\\
$1320$ & $4618$ & $9916$ & $17214$ & $26512$ & $37810$ & $51108$ & $66406$ & $83704$ & $201$\\
\hline\end{longtable}\endgroup

\clearpage\SourceLeaf{515}
\begingroup\fontsize{8.5}{10}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1}
\begin{longtable}{@{}r|r|r|r|r|r|r|r|r|r|r@{}}
\hline
 & $10$ & $20$ & $30$ & $40$ & $50$ & $60$ & $70$ & $80$ & $90$ & \\
\hline\endhead
$50$ & $1102$ & $4202$ & $9302$ & $16402$ & $25502$ & $36602$ & $49702$ & $64802$ & $81902$ & $500$\\
$1$ & $04$ & $06$ & $08$ & $10$ & $12$ & $14$ & $16$ & $18$ & $20$ & $601$\\
$2$ & $06$ & $10$ & $14$ & $18$ & $22$ & $26$ & $30$ & $34$ & $38$ & $704$\\
$3$ & $08$ & $14$ & $20$ & $26$ & $32$ & $38$ & $44$ & $50$ & $56$ & $809$\\
$4$ & $10$ & $18$ & $26$ & $34$ & $42$ & $50$ & $58$ & $66$ & $74$ & $916$\\
$5$ & $13$ & $23$ & $33$ & $43$ & $53$ & $63$ & $73$ & $83$ & $81993$ & $025$\\
$6$ & $15$ & $27$ & $39$ & $51$ & $63$ & $75$ & $49787$ & $64899$ & $82011$ & $136$\\
$7$ & $17$ & $31$ & $45$ & $59$ & $73$ & $87$ & $49801$ & $64915$ & $29$ & $249$\\
$8$ & $19$ & $35$ & $51$ & $67$ & $83$ & $36699$ & $15$ & $31$ & $47$ & $364$\\
$59$ & $21$ & $39$ & $57$ & $75$ & $25593$ & $36711$ & $29$ & $47$ & $65$ & $481$\\
$60$ & $23$ & $43$ & $63$ & $83$ & $25603$ & $23$ & $43$ & $63$ & $82083$ & $600$\\
$1$ & $25$ & $47$ & $69$ & $91$ & $13$ & $35$ & $57$ & $79$ & $82101$ & $721$\\
$2$ & $27$ & $51$ & $75$ & $16499$ & $23$ & $47$ & $71$ & $64995$ & $19$ & $844$\\
$3$ & $29$ & $55$ & $81$ & $16507$ & $33$ & $59$ & $49885$ & $65011$ & $37$ & $969$\\
$4$ & $32$ & $60$ & $88$ & $16$ & $44$ & $72$ & $49900$ & $28$ & $56$ & $096$\\
$5$ & $34$ & $64$ & $9394$ & $24$ & $54$ & $84$ & $14$ & $44$ & $74$ & $225$\\
$6$ & $36$ & $68$ & $9400$ & $32$ & $64$ & $36796$ & $28$ & $60$ & $82192$ & $356$\\
$7$ & $38$ & $72$ & $06$ & $40$ & $74$ & $36808$ & $42$ & $76$ & $82210$ & $489$\\
$8$ & $40$ & $76$ & $12$ & $48$ & $84$ & $20$ & $56$ & $65092$ & $28$ & $624$\\
$69$ & $42$ & $80$ & $18$ & $56$ & $25694$ & $32$ & $70$ & $65108$ & $46$ & $761$\\
$70$ & $1144$ & $84$ & $24$ & $64$ & $25704$ & $44$ & $84$ & $24$ & $64$ & $900$\\
$1$ & $47$ & $89$ & $31$ & $73$ & $15$ & $57$ & $49999$ & $41$ & $82283$ & $041$\\
$2$ & $49$ & $93$ & $37$ & $81$ & $25$ & $69$ & $50013$ & $57$ & $82301$ & $184$\\
$3$ & $51$ & $4297$ & $43$ & $89$ & $35$ & $81$ & $27$ & $73$ & $19$ & $329$\\
$4$ & $53$ & $4301$ & $49$ & $16597$ & $45$ & $36893$ & $41$ & $65189$ & $37$ & $476$\\
$5$ & $55$ & $05$ & $55$ & $16605$ & $55$ & $36905$ & $55$ & $65205$ & $55$ & $625$\\
$6$ & $57$ & $09$ & $61$ & $13$ & $65$ & $17$ & $69$ & $21$ & $73$ & $776$\\
$7$ & $59$ & $13$ & $67$ & $21$ & $75$ & $29$ & $83$ & $37$ & $82391$ & $929$\\
$8$ & $62$ & $18$ & $74$ & $30$ & $86$ & $42$ & $50098$ & $53$ & $82409$ & $084$\\
$79$ & $64$ & $22$ & $80$ & $38$ & $25796$ & $54$ & $50112$ & $70$ & $28$ & $241$\\
$80$ & $66$ & $26$ & $86$ & $46$ & $25806$ & $66$ & $26$ & $65286$ & $46$ & $400$\\
$1$ & $68$ & $30$ & $92$ & $54$ & $16$ & $78$ & $40$ & $65302$ & $64$ & $561$\\
$2$ & $70$ & $34$ & $9498$ & $62$ & $26$ & $36990$ & $54$ & $18$ & $82482$ & $724$\\
$3$ & $72$ & $38$ & $9504$ & $70$ & $36$ & $37002$ & $68$ & $34$ & $82500$ & $889$\\
$4$ & $75$ & $43$ & $11$ & $79$ & $47$ & $15$ & $83$ & $51$ & $19$ & $056$\\
$5$ & $77$ & $47$ & $17$ & $87$ & $57$ & $27$ & $50197$ & $67$ & $37$ & $225$\\
$6$ & $79$ & $51$ & $23$ & $16695$ & $67$ & $39$ & $50211$ & $83$ & $55$ & $396$\\
$7$ & $81$ & $55$ & $29$ & $16703$ & $77$ & $51$ & $25$ & $65399$ & $73$ & $569$\\
$8$ & $83$ & $59$ & $35$ & $11$ & $87$ & $63$ & $39$ & $65415$ & $82591$ & $744$\\
$89$ & $85$ & $63$ & $41$ & $19$ & $25897$ & $75$ & $53$ & $31$ & $82609$ & $921$\\
$90$ & $88$ & $68$ & $48$ & $28$ & $25908$ & $37088$ & $68$ & $48$ & $28$ & $100$\\
$1$ & $90$ & $72$ & $54$ & $36$ & $18$ & $37100$ & $82$ & $64$ & $46$ & $281$\\
$2$ & $92$ & $76$ & $60$ & $44$ & $28$ & $12$ & $50296$ & $80$ & $64$ & $464$\\
$3$ & $94$ & $80$ & $66$ & $52$ & $38$ & $24$ & $50310$ & $65496$ & $82682$ & $649$\\
$4$ & $96$ & $84$ & $72$ & $60$ & $48$ & $36$ & $24$ & $65512$ & $82700$ & $836$\\
$5$ & $1199$ & $89$ & $79$ & $69$ & $59$ & $49$ & $39$ & $29$ & $19$ & $025$\\
$6$ & $1201$ & $93$ & $85$ & $77$ & $69$ & $61$ & $53$ & $45$ & $37$ & $216$\\
$7$ & $03$ & $4397$ & $91$ & $85$ & $79$ & $73$ & $67$ & $61$ & $55$ & $409$\\
$8$ & $05$ & $4401$ & $9597$ & $16793$ & $89$ & $85$ & $81$ & $77$ & $73$ & $604$\\
$9$ & $1207$ & $4405$ & $9603$ & $16801$ & $25999$ & $37197$ & $50395$ & $65693$ & $82791$ & $801$\\
\hline\end{longtable}\endgroup
\clearpage
\begingroup\fontsize{8.5}{10}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1}
\begin{longtable}{@{}r|r|r|r|r|r|r|r|r|r@{}}
\hline
$11$ & $21$ & $31$ & $41$ & $51$ & $61$ & $71$ & $81$ & $91$ & \\
\hline\endhead
$1322$ & $4622$ & $9922$ & $17222$ & $26522$ & $37822$ & $51122$ & $66422$ & $83722$ & $500$\\
$24$ & $26$ & $28$ & $30$ & $32$ & $34$ & $36$ & $38$ & $40$ & $801$\\
$27$ & $31$ & $35$ & $39$ & $43$ & $47$ & $51$ & $55$ & $59$ & $104$\\
$29$ & $35$ & $41$ & $47$ & $53$ & $59$ & $65$ & $71$ & $77$ & $409$\\
$31$ & $39$ & $47$ & $55$ & $63$ & $71$ & $79$ & $66487$ & $83795$ & $716$\\
$34$ & $44$ & $54$ & $64$ & $74$ & $84$ & $51194$ & $66504$ & $83814$ & $025$\\
$36$ & $48$ & $60$ & $72$ & $84$ & $37896$ & $51208$ & $20$ & $32$ & $336$\\
$38$ & $52$ & $66$ & $80$ & $26594$ & $37908$ & $22$ & $36$ & $50$ & $649$\\
$40$ & $56$ & $72$ & $88$ & $26604$ & $20$ & $36$ & $52$ & $68$ & $964$\\
$43$ & $61$ & $79$ & $17297$ & $15$ & $33$ & $51$ & $69$ & $83887$ & $281$\\
$45$ & $65$ & $85$ & $17305$ & $25$ & $45$ & $65$ & $66585$ & $83905$ & $600$\\
$47$ & $69$ & $91$ & $13$ & $35$ & $57$ & $79$ & $66601$ & $23$ & $921$\\
$50$ & $74$ & $9998$ & $22$ & $46$ & $70$ & $51294$ & $18$ & $42$ & $244$\\
$52$ & $78$ & $10004$ & $30$ & $56$ & $82$ & $51308$ & $34$ & $60$ & $569$\\
$54$ & $82$ & $10$ & $38$ & $66$ & $37994$ & $22$ & $50$ & $78$ & $896$\\
$57$ & $87$ & $17$ & $47$ & $77$ & $38007$ & $37$ & $67$ & $83997$ & $225$\\
$1359$ & $91$ & $23$ & $55$ & $87$ & $19$ & $51$ & $83$ & $84015$ & $556$\\
$1361$ & $4695$ & $29$ & $63$ & $26697$ & $31$ & $65$ & $66699$ &  & $889$\\
$64$ & $4700$ & $36$ & $72$ & $26708$ & $44$ & $80$ & $66716$ &  & $224$\\
$66$ & $04$ & $42$ & $80$ & $18$ & $56$ & $51394$ & $32$ &  & $561$\\
$68$ & $08$ & $48$ & $88$ & $28$ & $68$ & $51408$ &  &  & $900$\\
$71$ & $13$ & $55$ & $17397$ & $39$ & $81$ & $23$ &  &  & $241$\\
$73$ & $17$ & $61$ & $17405$ & $49$ & $38093$ & $37$ &  &  & $584$\\
$75$ & $21$ & $67$ & $13$ & $59$ & $38105$ & $51$ &  &  & $929$\\
$78$ & $26$ & $74$ & $22$ & $70$ & $18$ & $66$ &  &  & $276$\\
$80$ & $30$ & $80$ & $30$ & $80$ & $30$ & $80$ &  &  & $625$\\
$82$ & $34$ & $86$ & $38$ & $26790$ & $42$ & $51494$ &  &  & $976$\\
$85$ & $39$ & $93$ & $47$ & $26801$ & $55$ & $51509$ &  &  & $329$\\
$87$ & $43$ & $10099$ & $55$ & $11$ & $67$ & $23$ &  &  & $684$\\
$90$ & $48$ & $10106$ & $64$ & $22$ & $80$ & $38$ &  &  & $041$\\
$92$ & $52$ & $12$ & $72$ & $32$ & $38192$ & $52$ &  &  & $400$\\
$94$ & $56$ & $18$ & $80$ & $42$ & $38204$ & $66$ &  &  & $761$\\
$97$ & $61$ & $25$ & $89$ & $53$ & $17$ & $81$ &  &  & $124$\\
$1399$ & $65$ & $31$ & $17497$ & $63$ & $29$ & $51595$ &  &  & $489$\\
$1401$ & $69$ & $37$ & $17505$ & $73$ & $41$ & $51609$ &  &  & $856$\\
$04$ & $74$ & $44$ & $14$ & $84$ & $54$ & $24$ &  &  & $225$\\
$06$ & $78$ & $50$ & $22$ & $26894$ & $66$ & $38$ &  &  & $596$\\
$08$ & $82$ & $56$ & $30$ & $26904$ & $78$ & $52$ &  &  & $969$\\
$11$ & $87$ & $63$ & $39$ & $15$ & $38291$ & $67$ &  &  & $344$\\
$13$ & $91$ & $69$ & $47$ & $25$ & $38303$ & $81$ &  &  & $721$\\
$16$ & $4796$ & $76$ & $56$ & $36$ & $16$ & $51696$ &  &  & $100$\\
$18$ & $4800$ & $82$ & $64$ & $46$ & $28$ & $51710$ &  &  & $481$\\
$20$ & $04$ & $88$ & $72$ & $56$ & $40$ & $24$ &  &  & $864$\\
$23$ & $09$ & $10195$ & $81$ & $67$ & $53$ & $39$ &  &  & $249$\\
$25$ & $13$ & $10201$ & $89$ & $77$ & $65$ & $53$ &  &  & $636$\\
$28$ & $18$ & $08$ & $17598$ & $88$ & $78$ & $68$ &  &  & $025$\\
$30$ & $22$ & $14$ & $17606$ & $26998$ & $38390$ & $82$ &  &  & $416$\\
$32$ & $26$ & $20$ & $14$ & $27008$ & $38402$ & $51796$ &  &  & $809$\\
$35$ & $31$ & $27$ & $23$ & $19$ & $15$ & $51811$ &  &  & $204$\\
$1437$ & $4835$ & $10233$ & $17631$ & $27029$ & $38427$ & $51825$ &  &  & $601$\\
\hline\end{longtable}\endgroup

\clearpage\SourceLeaf{516}
\GaussNewcommand{\BookRunningTitle}{Indizes der Primzahlen im höheren Zahlenbereich}
\pdfbookmark[0]{Indizes der Primzahlen im höheren Zahlenbereich}{de-indices-primes-higher}\hypertarget{de-indices-primes-higher}{}\zlabel{de-indices-primes-higher}
\begin{center}\textbf{NACHLASS\quad INDIZES DER PRIMZAHLEN IM HÖHEREN ZAHLENBEREICH.}\end{center}
\begingroup\fontsize{8.5}{10}\selectfont\setlength{\tabcolsep}{1.1pt}\GaussNewcommand{\arraystretch}{1}
\begin{longtable}{@{}r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r@{}}
\hline
 & \rotatebox{90}{$-1+2i$} & \rotatebox{90}{$-1-2i$} & \rotatebox{90}{$-3$} & \rotatebox{90}{$3+2i$} & \rotatebox{90}{$3-2i$} & \rotatebox{90}{$1+4i$} & \rotatebox{90}{$1-4i$} & \rotatebox{90}{$-5+2i$} & \rotatebox{90}{$-5-2i$} & \rotatebox{90}{$-1+6i$} & \rotatebox{90}{$-1-6i$} & \rotatebox{90}{$5+4i$} & \rotatebox{90}{$5-4i$} & \rotatebox{90}{$-7$} & \rotatebox{90}{$7+2i$} & \rotatebox{90}{$7-2i$} & \rotatebox{90}{$-5+6i$} & \rotatebox{90}{$-5-6i$} & \rotatebox{90}{$-3+8i$} & \rotatebox{90}{$-3-8i$} & \rotatebox{90}{$5+8i$} & \rotatebox{90}{$5-8i$} & \rotatebox{90}{$9+4i$} & \rotatebox{90}{$9-4i$}\\
\hline
 & \rotatebox{90}{$i$} & \rotatebox{90}{$i$} & \rotatebox{90}{$1-i$} & \rotatebox{90}{$-1-i$} & \rotatebox{90}{$+1-i$} & \rotatebox{90}{$+1-2i$} & \rotatebox{90}{$+1-2i$} & \rotatebox{90}{$+1+i$} & \rotatebox{90}{$-1+i$} & \rotatebox{90}{$+1+i$} & \rotatebox{90}{$-1+i$} & \rotatebox{90}{$+2-i$} & \rotatebox{90}{$+1-2i$} & \rotatebox{90}{$+1-2i$} & \rotatebox{90}{$-1+i$} & \rotatebox{90}{$1+i$} & \rotatebox{90}{$1-i$} & \rotatebox{90}{$-1-i$} & \rotatebox{90}{$1+i$} & \rotatebox{90}{$-1-i$} & \rotatebox{90}{$1-i$} & \rotatebox{90}{$1-i$} & \rotatebox{90}{$1+i$} & \rotatebox{90}{$1+4i$}\\
\hline\endhead
$i$ & $1$ & $1$ & $2$ & $3$ & $3$ & $4$ & $4$ & $7$ & $7$ & $9$ & $9$ & $10$ & $10$ & $12$ & $13$ & $13$ & $15$ & $15$ & $18$ & $18$ & $22$ & $22$ & $24$ & $24$\\
$1+i$ & $2$ & $3$ & $3$ & $7$ & $4$ & $7$ & $5$ & $1$ & $22$ & $1$ & $28$ & $32$ & $2$ & $46$ & $40$ & $1$ & $16$ & $31$ & $1$ & $37$ & $23$ & $23$ & $1$ & $7$\\
$1-i$ & $1$ & $2$ & $1$ & $4$ & $1$ & $3$ & $1$ & $22$ & $15$ & $28$ & $19$ & $22$ & $32$ & $34$ & $27$ & $40$ & $1$ & $16$ & $55$ & $19$ & $1$ & $1$ & $73$ & $79$\\
$-1+2i$ & $\ast$ & $3$ & $7$ & $4$ & $5$ & $9$ & $2$ & $18$ & $12$ & $13$ & $6$ & $27$ & $21$ & $25$ & $19$ & $10$ & $35$ & $9$ & $68$ & $65$ & $10$ & $40$ & $20$ & $63$\\
$-1-2i$ & $1$ & $\ast$ & $5$ & $11$ & $4$ & $14$ & $15$ & $12$ & $18$ & $6$ & $31$ & $31$ & $17$ & $31$ & $10$ & $45$ & $39$ & $5$ & $11$ & $68$ & $40$ & $54$ & $81$ & $44$\\
$-3$ & $3$ & $1$ & $\ast$ & $2$ & $2$ & $3$ & $5$ & $17$ & $3$ & $16$ & $16$ & $25$ & $35$ & $16$ & $21$ & $47$ & $12$ & $12$ & $6$ & $42$ & $51$ & $29$ & $14$ & $50$\\
$3+2i$ & $2$ & $1$ & $6$ & $\ast$ & $1$ & $13$ & $9$ & $13$ & $23$ & $14$ & $35$ & $26$ & $33$ & $3$ & $4$ & $44$ & $28$ & $52$ & $9$ & $44$ & $79$ & $38$ & $36$ & $23$\\
$3-2i$ & $3$ & $2$ & $2$ & $7$ & $\ast$ & $15$ & $11$ & $9$ & $27$ & $17$ & $14$ & $3$ & $6$ & $21$ & $44$ & $4$ & $52$ & $28$ & $44$ & $27$ & $82$ & $57$ & $89$ & $60$\\
$1+4i$ & $1$ & $2$ & $3$ & $9$ & $7$ & $\ast$ & $6$ & $15$ & $20$ & $21$ & $2$ & $8$ & $9$ & $29$ & $22$ & $24$ & $38$ & $11$ & $23$ & $52$ & $27$ & $81$ & $78$ & $1$\\
$1-4i$ & $2$ & $3$ & $1$ & $1$ & $3$ & $10$ & $\ast$ & $20$ & $1$ & $2$ & $3$ & $19$ & $8$ & $11$ & $24$ & $22$ & $41$ & $38$ & $52$ & $5$ & $15$ & $5$ & $79$ & $18$\\
$-5+2i$ & $0$ & $2$ & $1$ & $3$ & $11$ & $11$ & $12$ & $\ast$ & $25$ & $5$ & $28$ & $29$ & $24$ & $30$ & $51$ & $41$ & $19$ & $36$ & $71$ & $66$ & $8$ & $75$ & $91$ & $58$\\
$-5-2i$ & $2$ & $0$ & $3$ & $5$ & $9$ & $4$ & $13$ & $11$ & $\ast$ & $28$ & $23$ & $24$ & $39$ & $18$ & $15$ & $25$ & $36$ & $49$ & $30$ & $53$ & $53$ & $8$ & $70$ & $85$\\
$-1+6i$ & $3$ & $0$ & $4$ & $8$ & $3$ & $5$ & $10$ & $19$ & $22$ & $\ast$ & $29$ & $33$ & $5$ & $22$ & $27$ & $33$ & $34$ & $59$ & $39$ & $67$ & $65$ & $12$ & $39$ & $32$\\
$-1-6i$ & $0$ & $1$ & $4$ & $9$ & $8$ & $6$ & $3$ & $22$ & $5$ & $11$ & $\ast$ & $15$ & $3$ & $10$ & $7$ & $1$ & $29$ & $34$ & $49$ & $21$ & $12$ & $87$ & $32$ & $9$\\
$5+4i$ & $3$ & $3$ & $5$ & $6$ & $11$ & $4$ & $3$ & $5$ & $16$ & $25$ & $15$ & $\ast$ & $32$ & $9$ & $16$ & $9$ & $46$ & $32$ & $69$ & $13$ & $26$ & $55$ & $4$ & $43$\\
$5-4i$ & $1$ & $1$ & $7$ & $5$ & $6$ & $5$ & $12$ & $16$ & $19$ & $33$ & $7$ & $32$ & $\ast$ & $15$ & $35$ & $16$ & $32$ & $46$ & $31$ & $15$ & $33$ & $70$ & $37$ & $28$\\
$-7$ & $1$ & $3$ & $4$ & $7$ & $1$ & $1$ & $7$ & $10$ & $10$ & $10$ & $10$ & $1$ & $11$ & $\ast$ & $28$ & $28$ & $23$ & $53$ & $51$ & $33$ & $83$ & $61$ & $11$ & $5$\\
$7+2i$ & $1$ & $0$ & $1$ & $10$ & $12$ & $2$ & $8$ & $21$ & $9$ & $1$ & $25$ & $36$ & $7$ & $44$ & $\ast$ & $43$ & $55$ & $26$ & $37$ & $10$ & $87$ & $85$ & $27$ & $89$\\
$7-2i$ & $0$ & $3$ & $3$ & $2$ & $10$ & $8$ & $14$ & $23$ & $7$ & $7$ & $19$ & $37$ & $36$ & $20$ & $17$ & $\ast$ & $26$ & $25$ & $46$ & $55$ & $19$ & $65$ & $23$ & $21$\\
$-5+6i$ & $1$ & $1$ & $0$ & $6$ & $10$ & $10$ & $1$ & $25$ & $6$ & $4$ & $27$ & $2$ & $4$ & $43$ & $37$ & $8$ & $\ast$ & $31$ & $21$ & $43$ & $85$ & $2$ & $45$ & $29$\\
$-5-6i$ & $3$ & $3$ & $0$ & $10$ & $6$ & $7$ & $6$ & $6$ & $11$ & $9$ & $4$ & $4$ & $22$ & $13$ & $8$ & $11$ & $1$ & $\ast$ & $25$ & $39$ & $46$ & $19$ & $83$ & $3$\\
$-3+8i$ & $0$ & $3$ & $6$ & $5$ & $4$ & $15$ & $18$ & $7$ & $26$ & $3$ & $33$ & $9$ & $31$ & $23$ & $1$ & $6$ & $33$ & $13$ & $\ast$ & $26$ & $28$ & $24$ & $73$ & $13$\\
$-3-8i$ & $1$ & $0$ & $2$ & $4$ & $11$ & $8$ & $19$ & $26$ & $21$ & $15$ & $21$ & $21$ & $19$ & $17$ & $6$ & $27$ & $43$ & $3$ & $62$ & $\ast$ & $24$ & $28$ & $67$ & $7$\\
$5+8i$ & $2$ & $0$ & $7$ & $7$ & $10$ & $11$ & $15$ & $4$ & $5$ & $9$ & $8$ & $38$ & $13$ & $19$ & $39$ & $7$ & $25$ & $2$ & $24$ & $56$ & $\ast$ & $30$ & $77$ & $79$\\
$5-8i$ & $0$ & $2$ & $5$ & $10$ & $1$ & $9$ & $13$ & $19$ & $4$ & $8$ & $27$ & $23$ & $18$ & $37$ & $33$ & $13$ & $2$ & $55$ & $56$ & $24$ & $74$ & $\ast$ & $1$ & $35$\\
$9+4i$ & $0$ & $1$ & $2$ & $8$ & $5$ & $14$ & $7$ & $11$ & $14$ & $35$ & $4$ & $28$ & $25$ & $39$ & $3$ & $39$ & $21$ & $7$ & $1$ & $11$ & $49$ & $1$ & $\ast$ & $90$\\
$9\quad4i$ & $3$ & $0$ & $6$ & $11$ & $8$ & $1$ & $2$ & $14$ & $25$ & $4$ & $17$ & $35$ & $28$ & $33$ & $13$ & $29$ & $37$ & $51$ & $65$ & $19$ & $23$ & $71$ & $6$ & $\ast$\\
$-1+10i$ & $2$ & $2$ & $5$ & $2$ & $0$ & $7$ & $7$ & $16$ & $17$ & $31$ & $17$ & $21$ & $10$ & $5$ & $46$ & $35$ & $50$ & $45$ & $39$ & $34$ & $57$ & $42$ & $10$ & $54$\\
$-1-10i$ & $2$ & $2$ & $7$ & $0$ & $2$ & $1$ & $1$ & $3$ & $16$ & $35$ & $13$ & $30$ & $31$ & $35$ & $9$ & $46$ & $15$ & $50$ & $70$ & $21$ & $86$ & $79$ & $42$ & $22$\\
$3+10i$ & $1$ & $3$ & $2$ & $0$ & $9$ & $6$ & $5$ & $14$ & $24$ & $23$ & $24$ & $17$ & $18$ & $38$ & $49$ & $50$ & $54$ & $56$ & $14$ & $2$ & $69$ & $51$ & $65$ & $31$\\
$3-10i$ & $1$ & $3$ & $6$ & $3$ & $0$ & $3$ & $10$ & $24$ & $14$ & $24$ & $5$ & $38$ & $27$ & $26$ & $50$ & $23$ & $56$ & $54$ & $38$ & $50$ & $29$ & $3$ & $49$ & $47$\\
$-7+8i$ & $3$ & $2$ & $7$ & $1$ & $9$ & $14$ & $9$ & $22$ & $9$ & $7$ & $22$ & $7$ & $15$ & $12$ & $5$ & $23$ & $48$ & $6$ & $4$ & $47$ & $11$ & $68$ & $58$ & $82$\\
$-7-8i$ & $2$ & $1$ & $5$ & $3$ & $7$ & $15$ & $2$ & $23$ & $22$ & $22$ & $25$ & $5$ & $37$ & $36$ & $49$ & $31$ & $6$ & $48$ & $29$ & $4$ & $68$ & $77$ & $46$ & $70$\\
$-11$ & $2$ & $2$ & $0$ & $11$ & $5$ & $5$ & $3$ & $1$ & $15$ & $24$ & $24$ & $37$ & $7$ & $40$ & $12$ & $12$ & $15$ & $45$ & $61$ & $7$ & $16$ & $16$ & $94$ & $34$\\
$-11+4i$ & $0$ & $1$ & $3$ & $4$ & $3$ & $7$ & $15$ & $14$ & $27$ & $29$ & $13$ & $36$ & $29$ & $26$ & $32$ & $21$ & $57$ & $29$ & $54$ & $30$ & $41$ & $18$ & $9$ & $38$\\
$-11-4i$ & $3$ & $0$ & $1$ & $9$ & $4$ & $9$ & $1$ & $13$ & $14$ & $31$ & $11$ & $39$ & $36$ & $38$ & $47$ & $32$ & $59$ & $27$ & $66$ & $18$ & $62$ & $63$ & $26$ & $39$\\
$7+10i$ & $3$ & $1$ & $3$ & $3$ & $4$ & $12$ & $0$ & $3$ & $1$ & $26$ & $10$ & $23$ & $20$ & $4$ & $6$ & $12$ & $44$ & $22$ & $29$ & $31$ & $47$ & $14$ & $12$ & $75$\\
$7-10i$ & $3$ & $1$ & $1$ & $4$ & $9$ & $0$ & $4$ & $15$ & $17$ & $10$ & $26$ & $20$ & $13$ & $28$ & $12$ & $6$ & $22$ & $44$ & $13$ & $47$ & $58$ & $25$ & $69$ & $84$\\
$11+6i$ & $2$ & $3$ & $4$ & $11$ & $7$ & $0$ & $12$ & $17$ & $4$ & $20$ & $12$ & $7$ & $14$ & $17$ & $18$ & $49$ & $8$ & $29$ & $43$ & $18$ & $13$ & $11$ & $75$ & $20$\\
$11-6i$ & $1$ & $2$ & $4$ & $1$ & $5$ & $4$ & $0$ & $4$ & $3$ & $12$ & $20$ & $34$ & $37$ & $23$ & $23$ & $18$ & $59$ & $8$ & $54$ & $25$ & $77$ & $35$ & $44$ & $69$\\
$-23+2i$ & $1$ & $0$ & $7$ & $2$ & $8$ & $15$ & $4$ & $27$ & $1$ & $20$ & $18$ & $18$ & $32$ & $7$ & $33$ & $36$ & $24$ & $7$ & $26$ & $28$ & $72$ & $66$ & $38$ & $77$\\
$-23-2i$ & $0$ & $3$ & $5$ & $8$ & $2$ & $12$ & $9$ & $15$ & $13$ & $18$ & $20$ & $32$ & $38$ & $1$ & $36$ & $7$ & $37$ & $24$ & $28$ & $62$ & $22$ & $72$ & $35$ & $26$\\
$-9+20i$ & $0$ & $0$ & $2$ & $11$ & $1$ & $3$ & $6$ & $8$ & $16$ & $19$ & $3$ & $20$ & $37$ & $15$ & $42$ & $37$ & $5$ & $42$ & $53$ & $59$ & $39$ & $56$ & $61$ & $16$\\
$-9-10i$ & $0$ & $0$ & $6$ & $7$ & $5$ & $10$ & $5$ & $16$ & $8$ & $21$ & $1$ & $7$ & $20$ & $9$ & $11$ & $42$ & $42$ & $35$ & $41$ & $71$ & $56$ & $17$ & $16$ & $19$\\
$-7+12i$ & $2$ & $1$ & $4$ & $0$ & $11$ & $9$ & $4$ & $12$ & $13$ & $1$ & $14$ & $11$ & $22$ & $20$ & $30$ & $5$ & $42$ & $19$ & $59$ & $50$ & $81$ & $64$ & $87$ & $87$\\
\hline\end{longtable}\endgroup

\clearpage\SourceLeaf{517}
\GaussNewcommand{\BookRunningTitle}{Hilfstafel zur Lösung der unbestimmten Gleichung}
\pdfbookmark[0]{Hilfstafel zur Lösung der unbestimmten Gleichung}{de-hulfstafel-ausschliessung}\hypertarget{de-hulfstafel-ausschliessung}{}\zlabel{de-hulfstafel-ausschliessung}
\begin{center}
\textbf{HILFSTAFEL}\\[.7em]
ZUR LÖSUNG DER UNBESTIMMTEN GLEICHUNG
\[
A=fxx+gyy
\]
MIT DEM AUSSCHLUSSVERFAHREN.
\end{center}
\BookRule{.18\textwidth}
Es wird vorausgesetzt, dass als Ausschlusszahl eine Primzahl $p$ gewählt wurde, durch die keine der Zahlen $A$, $f$, $g$ teilbar ist. Die Tafel beschränkt sich außerdem auf die beiden Fälle, in denen der Wert des Ausdrucks $\frac{A}{f}(\mathrm{mod}.p)$ entweder ein bestimmter quadratischer Rest (stets $1$) oder ein bestimmter quadratischer Nichtrest modulo $p$ ist. Schließlich hat man sich damit begnügt, die Tafel nur für den Fall einzurichten, dass $fg$ ein quadratischer Rest von $p$ ist, und den entgegengesetzten Fall ganz übergangen. Der sechste Abschnitt der \textit{Disquisitiones Arithmeticae} gibt ausreichend Anleitung, wie sich das, was die Tafel nicht unmittelbar enthält, leicht aus ihr ableiten lässt.
\par\medskip\textit{Beispiele.} Die zu lösende Gleichung sei $21680143=xx+78yy$
\par\medskip\noindent 1) Ausschlusszahl $=5$\hfill $fg=\mathrm{N},\quad \frac{A}{f}\equiv3\equiv2\pdot2^2$
\par\noindent Aus der Tafel $1,4$ für $fg=R$ und daher $0,2,3$ für $fg=\mathrm{N}$,
und für den obigen Fall $0,1,4$ oder ausgeschlossen $5n\pm2$
\par\medskip\noindent 2) Ausschlusszahl $=7$\hfill $fg=R,\quad \frac{A}{f}\equiv2\equiv1,3^2$
\par\noindent Aus der Tafel $0,1,2,5,6$ Für den vorliegenden Fall $0,3,6,1,4$ und ausgeschlossen $7n\pm2$
\par\medskip\noindent 3) Ausschlusszahl $=11$\hfill $fg=R,\quad \frac{A}{f}\equiv1$
\par\noindent Man erhält also $0,1,3,5,6,8,10$; ausgeschlossen $11n\pm2,4$
\par\medskip\noindent 4) Ausschlusszahl $=17$\hfill $fg=\mathrm{N},\quad \frac{A}{f}\equiv9\equiv1\pdot3^1$
\[
\begin{gathered}
0\pdot1\pdot3\pdot4\pdot6\\
0\pdot3\pdot8\pdot5\pdot1\\
0,2,3,4,6,7\\
\text{Ausschlusszahl}\quad\pm1,5,8
\end{gathered}
\]

\clearpage\SourceLeaf{518}
\begingroup\fontsize{9.5}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.10}
\begin{longtable}{r|c|p{262pt}}
\hline
$p$ & \shortstack{Wert von\\$\dfrac{A}{f}(\mathrm{mod}.p)$} & Zahlen, denen $x$ modulo $p$ kongruent sein muss, wenn sie positiv oder negativ genommen werden.\\\hline
\endfirsthead
$p$ & \shortstack{Wert von\\$\dfrac{A}{f}(\mathrm{mod}.p)$} & Zahlen, denen $x$ modulo $p$ kongruent sein muss, wenn sie positiv oder negativ genommen werden.\\\hline
\endhead
$3$ & $1$ & $0,1$\\
 & $2$ & $1$\\
$5$ & $1$ & $0,1$\\
 & $2$ & $1$\\
$7$ & $1$ & $0,1,2$\\
 & $6$ & $2,3$\\
$11$ & $1$ & $0,1,3,5$\\
 & $10$ & $1,3,4$\\
$13$ & $1$ & $0,1,2,6$\\
 & $2$ & $1,4,5$\\
$17$ & $1$ & $0,1,3,4,6$\\
 & $3$ & $1,2,4,6$\\
$19$ & $1$ & $0,1,2,3,4,7$\\
 & $18$ & $1,3,6,7,8$\\
$23$ & $1$ & $0,1,4,8,9,10,11$\\
 & $22$ & $1,2,3,4,6,8$\\
$29$ & $1$ & $0,1,5,6,8,9,11,13$\\
 & $2$ & $1,3,5,6,8,13,14$\\
$31$ & $1$ & $0,1,2,4,5,7,10,11,13$\\
 & $30$ & $4,5,6,8,11,12,13,14$\\
$37$ & $1$ & $0,1,2,7,8,10,11,14,16,18$\\
 & $2$ & $1,3,6,7,8,14,15,17,18$\\
$41$ & $1$ & $0,1\pdot 3,9,12,13,14,16,17,18,19$\\
 & $3$ & $1,2,6,7,8,9,11,12,13,17$\\
$43$ & $1$ & $0,1,2,3,7,8,9,11,13,17,18,20$\\
 & $42$ & $1,2,5,6,7,8,9,16,17,19,21$\\
$47$ & $1$ & $0,1,4,6,9,10,11,16,18,19,20,22,23$\\
 & $46$ & $2,3,5,9,13,15,16,18,19,21,22,23$\\
$53$ & $1$ & $0,1,4,5,8,10,12,13,14,16,19,20,21,22$\\
 & $2$ & $1,3,7,8,11,12,15,16,18,21,24,25,26$\\
$59$ & $1$ & $0,1,3,5,10,11,13,14,15,17,19,22,23,24,25,29$\\
 & $58$ & $1,3,6$\\
\end{longtable}\endgroup
\clearpage
\begingroup\fontsize{8.3}{9.2}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.00}
\begin{longtable}{r|r|r|p{113pt}|p{29pt}|p{120pt}}
\hline
\shortstack{Ausschluss-\\zahl\\$p$} & $\dfrac{A}{f}$ & $\dfrac{f}{A}$ & \multicolumn{3}{c}{$fg\,R\,p$}\\\cline{4-6}
& & & \multicolumn{2}{c|}{Zugelassen} & Ausgeschlossen\\\hline
\endfirsthead
\shortstack{Ausschluss-\\zahl\\$p$} & $\dfrac{A}{f}$ & $\dfrac{f}{A}$ & \multicolumn{3}{c}{$fg\,R\,p$}\\\cline{4-6}
& & & \multicolumn{2}{c|}{Zugelassen} & Ausgeschlossen\\\hline
\endhead
$3$ & $1$ & $1$ & $0$ & $1\pdot 2$ & \\
 & $2$ & $2$ & $1\pdot 2$ &  & $0$\\
$5$ & $1$ & $1$ & $0$ & $1\pdot 4$ & $2\pdot 3$\\
 & $2$ & $3$ & $1\pdot 4$ &  & $0\pdot 2\pdot 3$\\
 & $3$ & $2$ & $2\pdot 3$ &  & $0\pdot 1\pdot 4$\\
 & $4$ & $4$ & $0$ & $2\pdot 3$ & $1\pdot 4$\\
$7$ & $1$ & $1$ & $0\pdot 2\pdot 5$ & $1\pdot 6$ & $3\pdot 4$\\
 & $2$ & $4$ & $0\pdot 1\pdot 6$ & $3\pdot 4$ & $2\pdot 5$\\
 & $3$ & $5$ & $1\pdot 3\pdot 4\pdot 6$ &  & $0\pdot 2\pdot 5$\\
 & $4$ & $2$ & $0\pdot 3\pdot 4$ & $2\pdot 5$ & $1\pdot 6$\\
 & $5$ & $3$ & $1\pdot 2\pdot 5\pdot 6$ &  & $0\pdot 3\pdot 4$\\
 & $6$ & $6$ & $2\pdot 3\pdot 4\pdot 5$ &  & $0\pdot 1\pdot 6$\\
$11$ & $1$ & $1$ & $0\pdot 3\pdot 5\pdot 6\pdot 8$ & $1\pdot 10$ & $2\pdot 4\pdot 7\pdot 9$\\
 & $2$ & $6$ & $1\pdot 2\pdot 3\pdot 8\pdot 9\pdot 10$ &  & $0\pdot 4\pdot 5\pdot 6\pdot 7$\\
 & $3$ & $4$ & $0\pdot 3\pdot 4\pdot 7\pdot 8$ & $5\pdot 6$ & $1\pdot 2\pdot 9\pdot 10$\\
 & $4$ & $3$ & $0\pdot 1\pdot 5\pdot 6\pdot 10$ & $2\pdot 9$ & $3\pdot 4\pdot 7\pdot 8$\\
 & $5$ & $9$ & $0\pdot 1\pdot 2\pdot 9\pdot 10$ & $4\pdot 7$ & $3\pdot 5\pdot 6\pdot 8$\\
 & $6$ & $2$ & $1\pdot 4\pdot 5\pdot 6\pdot 7\pdot 10$ &  & $0\pdot 2\pdot 3\pdot 8\pdot 9$\\
 & $7$ & $8$ & $2\pdot 3\pdot 5\pdot 6\pdot 8\pdot 9$ &  & $0\pdot 1\pdot 4\pdot 7\pdot 10$\\
 & $8$ & $7$ & $2\pdot 4\pdot 5\pdot 6\pdot 7\pdot 9$ &  & $0\pdot 1\pdot 3\pdot 8\pdot 10$\\
 & $9$ & $5$ & $0\pdot 2\pdot 4\pdot 7\pdot 9$ & $3\pdot 8$ & $1\pdot 5\pdot 6\pdot 10$\\
 & $10$ & $10$ & $1\pdot 3\pdot 4\pdot 7\pdot 8\pdot 10$ &  & $0\pdot 2\pdot 5\pdot 6\pdot 9$\\
$13$ & $1$ & $1$ & $0\pdot 2\pdot 6\pdot 7\pdot 11$ & $1\pdot 12$ & $3\pdot 4\pdot 5\pdot 8\pdot 9\pdot 10$\\
 & $2$ & $7$ & $1\pdot 4\pdot 5\pdot 8\pdot 9\pdot 12$ &  & $0\pdot 2\pdot 3\pdot 6\pdot 7\pdot 10\pdot 11$\\
 & $3$ & $9$ & $0\pdot 2\pdot 5\pdot 8\pdot 11$ & $4\pdot 9$ & $1\pdot 3\pdot 6\pdot 7\pdot 10\pdot 12$\\
 & $4$ & $10$ & $0\pdot 1\pdot 4\pdot 9\pdot 12$ & $2\pdot 11$ & $3\pdot 5\pdot 6\pdot 7\pdot 8\pdot 10$\\
 & $5$ & $8$ & $1\pdot 2\pdot 3\pdot 10\pdot 11\pdot 12$ &  & $0\pdot 4\pdot 5\pdot 6\pdot 7\pdot 8\pdot 9$\\
 & $6$ & $11$ & $3\pdot 4\pdot 6\pdot 7\pdot 9\pdot 10$ &  & $0\pdot 1\pdot 2\pdot 5\pdot 8\pdot 11\pdot 12$\\
 & $7$ & $2$ & $2\pdot 4\pdot 6\pdot 7\pdot 9\pdot 11$ &  & $0\pdot 1\pdot 3\pdot 5\pdot 8\pdot 10\pdot 12$\\
 & $8$ & $5$ & $2\pdot 3\pdot 5\pdot 8\pdot 10\pdot 11$ &  & $0\pdot 1\pdot 4\pdot 6\pdot 7\pdot 9\pdot 12$\\
 & $9$ & $3$ & $0\pdot 5\pdot 6\pdot 7\pdot 8$ & $3\pdot 10$ & $1\pdot 2\pdot 4\pdot 9\pdot 11\pdot 12$\\
 & $10$ & $4$ & $0\pdot 1\pdot 3\pdot 10\pdot 12$ & $6\pdot 7$ & $2\pdot 4\pdot 5\pdot 8\pdot 9\pdot 11$\\
 & $11$ & $6$ & $1\pdot 5\pdot 6\pdot 7\pdot 8\pdot 12$ &  & $0\pdot 2\pdot 3\pdot 4\pdot 9\pdot 10\pdot 11$\\
 & $12$ & $12$ & $0\pdot 3\pdot 4\pdot 9\pdot 10$ & $5\pdot 8$ & $1\pdot 2\pdot 6\pdot 7\pdot 11\pdot 12$\\
$17$ & $1$ & $1$ & $0\pdot 3\pdot 4\pdot 6\pdot 11\pdot 13\pdot 14$ & $1\pdot 16$ & $2\pdot 5\pdot 7\pdot 8\pdot 9\pdot 10\pdot 12\pdot 15$\\
 & $2$ & $9$ & $0\pdot 1\pdot 2\pdot 7\pdot 10\pdot 15\pdot 16$ & $6\pdot 11$ & $3\pdot 4\pdot 5\pdot 8\pdot 9\pdot 12\pdot 13\pdot 14$\\
 & $3$ & $6$ & $1\pdot 2\pdot 4\pdot 6\pdot 11\pdot 13\pdot 15\pdot 16$ &  & $0\pdot 3\pdot 5\pdot 7\pdot 8\pdot 9\pdot 10\pdot 12\pdot 14$\\
 & $4$ & $13$ & $0\pdot 5\pdot 6\pdot 8\pdot 9\pdot 11\pdot 12$ & $2\pdot 15$ & $1\pdot 3\pdot 4\pdot 7\pdot 10\pdot 13\pdot 14\pdot 16$\\
 & $5$ & $7$ & $1\pdot 2\pdot 3\pdot 8\pdot 9\pdot 14\,15\pdot 16$ &  & $0\pdot 4\pdot 5\pdot 6\pdot 7\pdot 10\pdot 11\pdot 12\pdot 13$\\
 & $6\pdot $ & $3$ & $2\pdot 5\pdot 6\pdot 7\pdot 10\pdot 11\pdot 12\pdot 15$ &  & $0\pdot 1\pdot 3\pdot 4\pdot 8\pdot 9\pdot 13\pdot 14\pdot 16$\\
 & $7$ & $5$ & $3\pdot 4\pdot 5\pdot 7\pdot 10\pdot 12\pdot 13\pdot 14$ &  & $0\pdot 1\pdot 2\pdot 6\pdot 8\pdot 9\pdot 11\pdot 15\pdot 16$\\
 & $8$ & $15$ & $0\pdot 2\pdot 3\pdot 4\pdot 13\pdot 14\pdot 15$ & $5\pdot 12$ & $1\pdot 6\pdot 7\pdot 8\pdot 9\pdot 10\pdot 11\pdot 16$\\
 & $9$ & $2$ & $0\pdot 1\pdot 5\pdot 8\,9\pdot 12\pdot 16$ & $3\pdot 14$ & $2\pdot 4\pdot 6\pdot 7\pdot 10\pdot 11\pdot 13\pdot 15$\\
 & $10$ & $12$ & $1\pdot 3\pdot 5\pdot 6\pdot 11\pdot 12\pdot 14\pdot 16$ &  & $0\pdot 2\pdot 4\pdot 7\pdot 8\pdot 9\pdot 10\pdot 13\pdot 15$\\
 & $11$ & $14$ & $3\pdot 6\pdot 7\pdot 8\pdot 9\pdot 10\pdot 11\pdot 14$ &  & $0\pdot 1\pdot 2\pdot 4\pdot 5\pdot 12\pdot 13\pdot 15\pdot 16$\\
 & $12$ & $10$ & $2\pdot 4\pdot 5\pdot 8\pdot 9\pdot 12\pdot 13\pdot 15$ &  & $0\pdot 1\pdot 3\pdot 6\pdot 7\pdot 10\pdot 11\pdot 14\pdot 16$\\
 & $13$ & $4$ & $0\pdot 2\pdot 3\pdot 7\pdot 10\pdot 14\pdot 15$ & $8\pdot 9$ & $1\pdot 4\pdot 5\pdot 6\pdot 11\pdot 12\pdot 13\pdot 16$\\
 & $14$ & $11$ & $1\pdot 4\pdot 7\pdot 8\pdot 9\pdot 10\pdot 13\pdot 16$ &  & $0\pdot 2\pdot 3\pdot 5\pdot 6\pdot 11\pdot 12\pdot 14\pdot 15$\\
 & $15$ & $8$ & $0\pdot 4\pdot 6\pdot 8\pdot 9\pdot 11\pdot 13$ & $\pdot 7\pdot 10$ & $1\pdot 2\pdot 3\pdot 5\pdot 12\pdot 14\pdot 15\pdot 16$\\
 & $16$ & $16$ & $0\pdot 1\pdot 5\pdot 7\pdot 10\pdot 12\pdot 16$ & $4\pdot 13$ & $2\pdot 3\pdot 6\pdot 8\pdot 9\pdot 11\pdot 14\pdot 15$\\
\hline
$p$ & $\dfrac{A}{f}$ & $\dfrac{f}{A}$ & Ausgeschlossen & & Zugelassen\\\cline{4-4}\cline{6-6}
& & & \multicolumn{3}{c}{$fg\,N\,p$}\\
\end{longtable}\endgroup

\clearpage\SourceLeaf{519}
\GaussNewcommand{\BookRunningTitle}{Hilfstafel zur Lösung der Gleichung}
\begin{center}\small
\textbf{NACHLASS. HILFSTAFEL ZUR LÖSUNG DER GLEICHUNG}\\[.4em]
$A=fxx+gyy.$
\end{center}
\begingroup\fontsize{8.7}{10.4}\selectfont\setlength{\tabcolsep}{1.9pt}\GaussNewcommand{\arraystretch}{1.00}
\begin{longtable}{r|r|r|p{125pt}|p{28pt}|p{125pt}}
\hline
\shortstack{Ausschluss-\\zahl\\$p$} & $\dfrac{A}{f}$ & $\dfrac{f}{A}$ & \multicolumn{3}{c}{$fg\,R\,p$}\\\cline{4-6}
& & & \multicolumn{2}{c|}{Zugelassen} & Ausgeschlossen\\\hline
\endfirsthead
\shortstack{Ausschluss-\\zahl\\$p$} & $\dfrac{A}{f}$ & $\dfrac{f}{A}$ & \multicolumn{3}{c}{$fg\,R\,p$}\\\cline{4-6}
& & & \multicolumn{2}{c|}{Zugelassen} & Ausgeschlossen\\\hline
\endhead
$19$ & $1$ & $1$ & $0\mspace{8mu}2\pdot 3\pdot 4\pdot 7\pdot 12\pdot 15\pdot 16\pdot 17$ & $1\pdot 18$ & $5\pdot 6\pdot 8\mspace{8mu}9\pdot 10\pdot 11\pdot 13\pdot 14$\\
 & $2$ & $10$ & $1\pdot 2\pdot 4\pdot 6\pdot 9\pdot 10\pdot 13\pdot 15\pdot 17\pdot 18$ &  & $0\pdot 3\pdot 5\pdot 7\pdot 8\pdot 11\pdot 12\pdot 14\pdot 16$\\
 & $3$ & $13$ & $4\pdot 5\pdot 6\pdot 7\pdot 9\pdot 10\pdot 12\pdot 13\pdot 14\pdot 15$ &  & $0\pdot 1\pdot 2\pdot 3\pdot 8\pdot 11\pdot 16\pdot 17\pdot 18$\\
 & $4$ & $5$ & $0\pdot 4\pdot 5\pdot 6\pdot 8\pdot 11\pdot 13\pdot 14\pdot 15$ & $2\pdot 17$ & $1\pdot 3\pdot 7\pdot 9\pdot 10\pdot 12\pdot 16\pdot 18$\\
 & $5$ & $4$ & $0\pdot 1\pdot 2\pdot 6\pdot 8\pdot 11\pdot 13\pdot 17\pdot 18$ & $9\pdot 10$ & $3\mspace{8mu}4\pdot 5\pdot 7\pdot 12\pdot 14\pdot 15\pdot 16$\\
 & $6$ & $16$ & $0\pdot 1\pdot 3\pdot 4\pdot 9\pdot 10\pdot 15\pdot 16\pdot 18$ & $5\pdot 14$ & $2\mspace{8mu}6\pdot 7\pdot 8\pdot 11\pdot 12\pdot 13\pdot 17$\\
 & $7$ & $11$ & $0\pdot 1\pdot 3\pdot 5\pdot 6\pdot 13\pdot 14\pdot 16\pdot 18$ & $8\pdot 11$ & $2\pdot 4\pdot 7\pdot 9\pdot 10\pdot 12\pdot 13\pdot 15$\\
 & $8$ & $12$ & $1\pdot 2\pdot 4\pdot 7\pdot 8\pdot 11\pdot 12\pdot 15\pdot 17\pdot 18$ &  & $0\pdot 3\pdot 5\pdot 6\mspace{8mu}9\pdot 10\pdot 13\mspace{8mu}14\pdot 16$\\
 & $9$ & $17$ & $0\pdot 2\pdot 6\pdot 7\pdot 9\pdot 10\pdot 12\pdot 13\pdot 17$ & $3\pdot 16$ & $1\pdot 4\pdot 5\pdot 8\pdot 11\pdot 14\pdot 15\pdot 18$\\
 & $10$ & $2$ & $1\pdot 2\pdot 3\pdot 5\pdot 9\pdot 10\pdot 14\pdot 16\pdot 17\pdot 18$ &  & $0\pdot 4\pdot 6\pdot 7\pdot 8\pdot 11\pdot 12\pdot 13\pdot 15$\\
 & $11$ & $7$ & $0\pdot 2\mspace{8mu}5\pdot 8\pdot 9\pdot 10\pdot 11\pdot 14\pdot 17$ & $7\pdot 12$ & $1\pdot 3\pdot 4\mspace{8mu}6\pdot 13\pdot 15\pdot 16\pdot 18$\\
 & $12$ & $8$ & $1\mathbin{\raisebox{.4ex}{.}} 5\pdot 7\pdot 8\pdot 9\pdot 10\pdot 11\pdot 12\pdot 14\pdot 18$ &  & $0\pdot 2\pdot 3\pdot 4\pdot 6\pdot 13\pdot 15\pdot 16\pdot 17$\\
 & $13$ & $3$ & $2\pdot 3\pdot 4\pdot 5\pdot 8\pdot 11\pdot 14\pdot 15\pdot 16\pdot 17$ &  & $0\pdot 1\pdot 6\pdot 7\pdot 9\pdot 10\pdot 12\pdot 13\pdot 18$\\
 & $14$ & $15$ & $3\pdot 4\pdot 6\pdot 8\pdot 9\pdot 10\pdot 11\pdot 13\pdot 15\pdot 16$ &  & $0\pdot 1\pdot 2\mspace{8mu}5\pdot 7\pdot 12\pdot 14\pdot 17\pdot 18$\\
 & $15$ & $14$ & $2\pdot 3\pdot 5\pdot 6\pdot 7\pdot 12\pdot 13\pdot 14\pdot 16\pdot 17$ &  & $0\pdot 1\pdot 4\pdot 8\pdot 9\pdot 10\pdot 11\pdot 15\pdot 18$\\
 & $16$ & $6$ & $0\pdot 3\pdot 7\pdot 8\pdot 9\pdot 10\pdot 11\pdot 12\pdot 16$ & $4\pdot 15$ & $1\pdot 2\pdot 5\pdot 6\pdot 13\pdot 14\pdot 17\pdot 18$\\
 & $17$ & $9$ & $0\pdot 1\pdot 4\pdot 5\pdot 6\pdot 13\pdot 14\pdot 15\pdot 18$ & $6\pdot 13$ & $2\pdot 3\pdot 8\pdot 9\pdot 10\pdot 11\pdot 16\pdot 17$\\
 & $18$ & $18$ & $1\pdot 3\pdot 6\pdot 7\pdot 8\pdot 11\pdot 12\pdot 13\pdot 16\pdot 18$ &  & $0\pdot 2\pdot 4\pdot 5\pdot 9\pdot 10\pdot 14\pdot 15\pdot 17$\\
$23$ & $1$ & $1$ & $0\pdot 4\pdot 8\pdot 9\pdot 10\pdot 11\pdot 12\pdot 13\pdot 14\pdot 15\pdot 19$ & $1\pdot 22$ & $2\pdot 3\pdot 5\pdot 6\pdot 7\pdot 16\pdot 17\pdot 18\pdot 20\pdot 21$\\
 & $2$ & $12$ & $0\pdot 1\pdot 3\pdot 4\pdot 6\mspace{8mu}9\pdot 14\pdot 17\pdot 19\pdot 20\pdot 22$ & $5\pdot 18$ & $2\pdot 7\pdot 8\pdot 10\pdot 11\pdot 12\pdot 13\pdot 15\pdot 16\pdot 21$\\
 & $3$ & $8$ & $0\pdot 1\pdot 5\pdot 6\pdot 8\pdot 10\pdot 13\pdot 15\pdot 17\pdot 18\pdot 22$ & $7\pdot 16$ & $2\pdot 3\pdot 4\pdot 9\pdot 11\pdot 12\pdot 14\pdot 19\pdot 20\pdot 21$\\
 & $4$ & $6$ & $0\pdot 1\pdot 3\pdot 5\pdot 7\pdot 8\pdot 15\pdot 16\pdot 18\pdot 20\pdot 22$ & $2\pdot 21$ & $4\pdot 6\pdot 9\pdot 10\pdot 11\pdot 12\pdot 13\pdot 14\pdot 17\pdot 19$\\
 & $5$ & $14$ & $1\pdot 2\pdot 4\pdot 5\pdot 7\pdot 9\pdot 14\pdot 16\pdot 18\pdot 19\pdot 21\pdot 22$ &  & $0\pdot 3\pdot 6\pdot 8\pdot 10\pdot 11\pdot 12\pdot 13\pdot 15\pdot 17\pdot 20$\\
 & $6$ & $4$ & $0\pdot 2\pdot 4\pdot 5\pdot 6\pdot 7\pdot 16\pdot 17\pdot 18\pdot 19\pdot 21$ & $11\pdot 12$ & $1\pdot 3\pdot 8\pdot 9\pdot 10\pdot 13\pdot 14\pdot 15\pdot 20\pdot 22$\\
 & $7$ & $10$ & $1\pdot 2\pdot 7\pdot 8\pdot 9\pdot 11\mspace{8mu}12\pdot 14\pdot 15\pdot 16\pdot 21\pdot 22$ &  & $0\pdot 3\mspace{8mu}4\pdot 5\pdot 6\pdot 10\pdot 13\pdot 17\pdot 18\pdot 19\pdot 20$\\
 & $8$ & $3$ & $0\pdot 2\pdot 5\pdot 6\pdot 8\pdot 11\pdot 12\pdot 15\mspace{8mu}17\pdot 18\pdot 21$ & $10\pdot 13$ & $1\pdot 3\pdot 4\pdot 7\pdot 9\pdot 14\pdot 16\pdot 19\pdot 20\pdot 22$\\
 & $9$ & $18$ & $0\pdot 1\pdot 4\mspace{8mu}7\pdot 10\pdot 11\pdot 12\pdot 13\pdot 16\pdot 19\pdot 22$ & $3\pdot 20$ & $2\pdot 5\pdot 6\pdot 8\pdot 9\pdot 14\pdot 15\pdot 17\pdot 18\pdot 21$\\
 & $10$ & $7$ & $1\pdot 2\pdot 3\pdot 5\pdot 10\pdot 11\pdot 12\pdot 13\pdot 18\pdot 20\pdot 21\pdot 22$ &  & $0\pdot 4\pdot 6\pdot 7\pdot 8\pdot 9\pdot 14\pdot 15\pdot 16\pdot 17\pdot 19$\\
 & $11$ & $21$ & $3\pdot 4\pdot 5\pdot 7\pdot 8\pdot 10\mspace{8mu}13\pdot 15\pdot 16\pdot 18\pdot 19\pdot 20$ &  & $0\pdot 1\pdot 2\pdot 6\pdot 9\pdot 11\pdot 12\pdot 14\pdot 17\pdot 21\pdot 22$\\
 & $12$ & $2$ & $0\pdot 2\pdot 3\pdot 7\pdot 10\pdot 11\pdot 12\pdot 13\pdot 16\pdot 20\pdot 21$ & $9\pdot 14$ & $1\pdot 4\pdot 5\pdot 6\pdot 8\pdot 15\pdot 17\pdot 18\pdot 19\pdot 22$\\
 & $13$ & $16$ & $0\pdot 1\pdot 2\pdot 3\pdot 8\pdot 9\pdot 14\pdot 15\pdot 20\pdot 21\pdot 22$ & $6\pdot 17$ & $4\pdot 5\pdot 7\pdot 10\pdot 11\pdot 12\pdot 13\pdot 16\pdot 18\pdot 19$\\
 & $14$ & $5$ & $1\pdot 5\pdot 6\pdot 9\pdot 10\mspace{8mu}11\pdot 12\pdot 13\mspace{8mu}14\pdot 17\pdot 18\pdot 22$ &  & $0\pdot 2\pdot 3\pdot 4\pdot 7\pdot 8\pdot 15\pdot 16\pdot 19\pdot 20\pdot 21$\\
 & $15$ & $20$ & $3\pdot 5\pdot 6\pdot 7\pdot 9\pdot 11\pdot 12\pdot 14\pdot 16\pdot 17\pdot 18\pdot 20$ &  & $0\pdot 1\pdot 2\pdot 4\pdot 8\pdot 10\pdot 13\mspace{8mu}15\pdot 19\pdot 21\pdot 22$\\
 & $16$ & $13$ & $0\pdot 2\pdot 6\pdot 7\pdot 9\pdot 10\pdot 13\pdot 14\pdot 16\pdot 17\mspace{8mu}21$ & $4\pdot 19$ & $1\pdot 3\pdot 5\pdot 8\pdot 11\pdot 12\pdot 15\pdot 18\pdot 20\pdot 22$\\
 & $17$ & $19$ & $1\pdot 2\pdot 3\pdot 4\pdot 6\pdot 10\pdot 13\pdot 17\pdot 19\pdot 20\pdot 21\pdot 22$ &  & $0\pdot 5\pdot 7\pdot 8\pdot 9\pdot 11\pdot 12\pdot 14\pdot 15\pdot 16\pdot 18$\\
 & $18$ & $9$ & $0\pdot 3\pdot 4\pdot 5\pdot 9\pdot 11\pdot 12\pdot 14\pdot 18\pdot 19\pdot 20$ & $8\pdot 15$ & $1\pdot 2\pdot 6\pdot 7\pdot 10\pdot 13\pdot 16\pdot 17\pdot 21\pdot 22$\\
 & $19$ & $17$ & $1\pdot 4\pdot 6\pdot 7\pdot 8\pdot 11\pdot 12\pdot 15\pdot 16\pdot 17\pdot 19\pdot 22$ &  & $0\pdot 2\pdot 3\pdot 5\pdot 9\pdot 10\pdot 13\pdot 14\pdot 18\pdot 20\pdot 21$\\
 & $20$ & $15$ & $2\pdot 4\pdot 5\pdot 8\pdot 9\pdot 10\pdot 13\pdot 14\pdot 15\pdot 18\mspace{8mu}19\pdot 21$ &  & $0\pdot 1\pdot 3\pdot 6\pdot 7\pdot 11\pdot 12\pdot 16\pdot 17\pdot 20\pdot 22$\\
 & $21$ & $11$ & $3\pdot 6\pdot 7\pdot 8\pdot 9\pdot 10\pdot 13\pdot 14\pdot 15\pdot 16\pdot 17\pdot 20$ &  & $0\pdot 1\pdot 2\pdot 4\pdot 5\pdot 11\pdot 12\pdot 18\pdot 19\pdot 21\pdot 22$\\
 & $22$ & $22$ & $2\pdot 3\pdot 4\pdot 6\mspace{8mu}8\pdot 11\pdot 12\pdot 15\pdot 17\pdot 19\pdot 20\pdot 21$ &  & $0\pdot 1\pdot 5\pdot 7\pdot 9\pdot 10\pdot 13\pdot 14\pdot 16\pdot 18\pdot 22$\\*
\hline
$p$ & $\dfrac{A}{f}$ & $\dfrac{f}{A}$ & Ausgeschlossen & & Zugelassen\\*\cline{4-4}\cline{6-6}
& & & \multicolumn{3}{c}{$fg\,N\,p$}\\
\end{longtable}\endgroup

\clearpage\SourceLeaf{520}
\GaussNewcommand{\BookRunningTitle}{Achter Abschnitt.}
\pdfbookmark[0]{Achter Abschnitt. Ausführlichere Betrachtung einiger Untersuchungen zur Kreisteilung.}{de-sectio-octava}\hypertarget{de-sectio-octava}{}\zlabel{de-sectio-octava}
\begin{center}
\textbf{ACHTER ABSCHNITT.}\\[1em]
AUSFÜHRLICHERE BETRACHTUNG EINIGER UNTERSUCHUNGEN ZUR KREISTEILUNG.
\end{center}
\BookRule{.18\textwidth}
\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{367.}{de-sectio-octava-art-367}\centerline{\textbf{367.}}\nobreak\smallskip
Was wir im späteren Teil des siebten Abschnitts von Artikel $355$ an dargelegt haben, gibt gewiss gewichtige Beispiele für die große Fruchtbarkeit der Theorie der Kreisteilung und für den erstaunlichen Zusammenhang, der dieses Gebiet mit verschiedenen \textit{arithmetischen} Untersuchungen verbindet. Wegen der allzu engen Grenzen von Raum und Zeit konnten wir dieses Feld dort jedoch nur leicht berühren; je weiter wir darin vordringen, desto reicher ist die Ernte, mit der es unsere Bemühungen belohnt. Deshalb wollen wir hier die eine oder andere der dort begonnenen Fragen erneut aufnehmen und ausführlicher behandeln: Die Leser werden gewiss mit großem Staunen sehen, dass die Lösung mehrerer arithmetischer Probleme, die jeder für himmelweit von diesem Gebiet entfernt gehalten hätte, auf dieser Grundlage beruht.
\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{368.}{de-sectio-octava-art-368}\centerline{\textbf{368.}}\nobreak\smallskip
Ein besonders fruchtbares Thema bietet die in Artikel $356$ begonnene Untersuchung. Dort teilten wir die Gesamtheit der Wurzeln der Gleichung $x^n-1=0$ (ohne eins) in zwei Klassen und zeigten, wie die Summe in jeder Klasse zu bestimmen ist. Dabei ergaben sich $=-\frac12+\frac12\surd n$ und $-\frac12-\frac12\surd n$ für den Fall, dass $n$ die Form $4n+1$ hat, oder $=-\frac12+\frac12\surd -n$ und $-\frac12-\frac12\surd -n$ für den Fall, dass $n$ die Form $4n+3$ hat. Wir hatten uns dort aber nicht nur \SourceLeaf{521}auf den Fall beschränkt, dass $n$ eine \textit{Primzahl} ist, sondern auch, was noch viel schwerer wog, das \textit{Vorzeichen} des Wurzelausdrucks unbestimmt gelassen oder vielmehr versäumt, diese mit wenigen Worten angedeutete Bestimmung durch einen festen Beweis zu stützen. Diese Mängel müssen wir daher vor allem anderen beheben.
\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{369.}{de-sectio-octava-art-369}\centerline{\textbf{.369.}}\nobreak\smallskip
Nun sei $n$ eine beliebige positive ganze Zahl und $R$ eine Wurzel der Gleichung $x^n-1\pdot=0$, deren Potenzen vor der Potenz mit Exponenten $n$ sämtlich von eins verschieden sind (siehe Artikel $359$, II.). Wie in Abschnitt VII bezeichnen wir mit $[\lambda]$ die Potenz $R^\lambda$, sodass $[0]=1$, $[1]$, $[2]$, $[3]\dotsfour[n-1]$ alle Wurzeln der Gleichung $x^n-1=0$ darstellen. Ferner bezeichnen wir die Summe
\[
{}[0]+[1]+[4]+[9]+\dotsfour+[(n-1)^2]\quad\text{mit }\Sigma[\mathfrak{Q}]
\]
und allgemeiner
\[
{}[0]+[\lambda]+[4\lambda]+[9\lambda]\dotsfour+[\lambda(n-1)^2]\quad\text{mit }\Sigma[\mathfrak{Q}\lambda]
\]
Dabei bezeichnet $\mathfrak{Q}$ ohne nähere Festlegung die Quadrate der Zahlen $0,1,2,3\dotsfour n-1$. Wie allgemein $[\lambda]=[\mu]$ gilt, wenn $\lambda$, $\mu$ beliebige (positive oder negative) ganze Zahlen sind, die modulo $n$ kongruent sind, so gilt offenbar auch $\Sigma[\mathfrak{Q}\lambda]=\Sigma[\mathfrak{Q}\mu]$, wenn $\lambda\equiv\mu$. Nach diesen Vorbereitungen erhalten wir Folgendes.
\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{370.}{de-sectio-octava-art-370}\centerline{\textbf{370.}}\nobreak\smallskip
\textsc{Aufgabe.} \textit{Das Produkt der beiden Summen $\Sigma[\mathfrak{Q}]$ und $\Sigma[-\mathfrak{Q}]$ bestimmen.}
\par\noindent\textit{Lösung.} Wegen $nn\equiv0$, $(n+1)^2\equiv1$, $(n+2)^2\equiv4$ usw. $(\mathrm{mod}.n)$ ergibt sich leicht, dass $\Sigma[\mathfrak{Q}]$ wird
\[
\begin{aligned}
&=[1]+[4]+[9]+[16]\dotsfive+[nn]\\
&=[4]+[9]+[16]+[25]\dotsfive+[(n+1)]^2\\
&=[9]+[16]+[25]+[36]\dotsfive+[(n+2)^2]
\end{aligned}
\]
\centerline{usw.\quad oder allgemein}
\[
{}=[kk]+[(k+1)^2]+[(k+2)^2]+[(k+3)^2]\dotsfour+[(n+k-1)^2]
\]
Daraus folgt für $[-kk]\times\Sigma[\mathfrak{Q}]$
\[
{}=[0]+[2k+1]+[4k+4]+[6k+9]\dotsfive+[(n-1)^2+2(n-1)k]
\]

\SourceLeaf{522}Damit entwickelt sich $\Sigma[-\mathfrak{Q}]\times\Sigma[\mathfrak{Q}]$ zu
\[
\begin{aligned}
&-[0]+[1]+[4]+[9]\dotsfive+[(n-1)^2]\\
&+[0]+[3]+[8]+[15]\dotsfive+[nn-1]\\
&+[0]+[5]+[12]+[21]\dotsfive+[nn+2n-3]\\
&+[0]+[7]+[16]+[27]\dotsfive+[nn+4n-5]\\
&+\text{usw.}\\
&+[0]+[2n-1]+[4n]+[6n+3]\dotsfive+[3nn-6n+3]
\end{aligned}
\]
Addiert man diese Teile \textit{spaltenweise}, so erhält man
\[
\begin{aligned}
&n[0]+[1]\times\frac{1-[2n]}{1-[2]}+[4]\frac{1-[4n]}{1-[4]}+[9]\frac{1-[6n]}{1-[6]}\\
&\qquad+\text{usw.}+[(n-1)^2]\times\frac{1-[2nn-2n]}{1-[2n-2]}
\end{aligned}
\]
In diesem Ausdruck verschwinden alle Teile außer dem ersten, wenn $n$ ungerade ist; denn dann werden $1-[2n]$, $1-[4n]$, $1-[6n]$ usw. sämtlich $=0$, dagegen keiner der Nenner $1-[2]$, $1-[4]$, $1-[6]$, $1-[8]$ usw. bis $1-[2n-2]$. Ist $n$ hingegen gerade, so ist auch einer der Nenner $=0$, nämlich $1-[n]$, dem der Term $[\frac14nn]\times\frac{1-[nn]}{1-[n]}$ entspricht; die Summe der Teile, aus denen dieser entstanden ist, wird jedoch $=n[\frac14nn]$. Hier sind erneut zwei Fälle zu unterscheiden. Ist $n$ durch vier teilbar, so gilt $\frac14nn\equiv0\, (\mathrm{mod}.n)$ und daher $[\frac14nn]=1$; ist $n$ dagegen das Doppelte einer ungeraden Zahl, so gilt $\frac14nn\equiv\frac12n\, (\mathrm{mod}.n)$ und daher notwendig $[\frac14nn]=-1$. Schließlich folgt daraus
\par\noindent 1) für einen ungeraden Wert von $n$ ist das gesuchte Produkt $=n$
\par\noindent 2) für einen durch vier teilbaren Wert ist das Produkt $=2n$
\par\noindent 3) für einen Wert, der das Doppelte einer ungeraden Zahl ist, ist es $=0$.\quad \mbox{Q. E. I.}
\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{371.}{de-sectio-octava-art-371}\centerline{\textbf{371.}}\nobreak\smallskip
Es lohnt sich nun, die Beschaffenheit der Summe $\Sigma[\mathfrak{Q}]$ näher zu betrachten.
\par I. Da man die Quadrate $0$, $1$, $4$, $9$, $16$ usw. durch ihre kleinsten Reste modulo $n$ ersetzen darf, gilt offenbar: Bezeichnet $M$ ohne nähere Festlegung die quadratischen Reste der Zahl $n$ von $0$ bis $n-1$ und $m$ die Anzahl der Wurzeln der Kongruenz $xx\equiv M(\mathrm{mod}.m)$, so ist $\Sigma[\mathfrak{Q}]=\Sigma m[M]$. Wie die Zahl $m$ zu bestimmen ist, haben wir in den Artikeln $104$, $105$ gezeigt.
\par II. Ist $n$ eine (ungerade) Primzahl, so gilt für $M=0$ die Gleichung $m=1$, für jeden anderen Wert von $M$ hingegen $m=2$. Ist $n$ eine Potenz einer ungeraden Primzahl $=p^\nu$, so gilt $m=2$ für jeden Wert von $M$, der nicht durch $p$ teilbar ist\quad\textemdash
\par\nobreak\noindent\hbox to\linewidth{\textemdash\hfil\textemdash\hfil\textemdash\hfil\textemdash\hfil\textemdash\hfil\textemdash\hfil\textemdash\hfil\textemdash\hfil\textemdash\hfil\textemdash\hfil\textemdash\hfil\textemdash\hfil\textemdash\hfil\textemdash\hfil\textemdash\hfil\textemdash\hfil\textemdash}\par

\SourceLeaf{523}\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{372.}{de-sectio-octava-art-372}\centerline{\textbf{372.}}\nobreak\smallskip
Ist $n$ eine (ungerade) Primzahl, so bestehen die Reste $m$ aus null, wofür $M=1$ gilt, und $\frac12(n-1)$ anderen Zahlen, für die $M=2$ gilt. Bezeichnen wir diese Reste (ohne den Rest $0$) ohne nähere Festlegung mit $\mu$, so ist unsere Folge $=1+2\Sigma r^\mu$. Bezeichnet ferner $\nu$ ohne nähere Festlegung alle übrigen Zahlen unter $n$, deren Anzahl ebenfalls $\frac12(n-1)$ ist und die alle quadratischen Nichtreste von $n$ unter $n$ umfassen, so gilt offenbar
\[
1+\Sigma r^\mu+\Sigma r^\nu=1+r+rr+r^3\dotsfour+r^{n-1}=\frac{1-r^n}{1-r}=0
\]
Setzen wir also die Summe unserer Folge, das heißt $1+2\Sigma r^\mu=A$, so gilt $1+2\Sigma r^\nu=-A$ und außerdem $\Sigma r^\mu-\Sigma r^\nu=A$.
\par Nach Artikel $356$ gilt daher $A=\pm\surd n$ oder $\pm\surd{-n}$, je nachdem, ob $n$ die Kongruenz $\equiv1$ oder $\equiv3\, (\mathrm{mod}.4)$ erfüllt. Das Vorzeichen der Wurzel ist dadurch aber noch nicht bestimmt.
\par Ersetzt man in unserer Folge, die wir mit $\Pi$ bezeichnen wollen, $r$ durch eine andere gleichartige Wurzel der Gleichung $x^n-1=0$, etwa $r^{\prime}=r^\lambda$, so sei $\Pi^{\prime}$ das Ergebnis.
\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{373.}{de-sectio-octava-art-373}\centerline{\textbf{373.}}\nobreak\smallskip
Ist $n$ das Quadrat oder eine höhere Potenz einer Primzahl, etwa $=p^\pi$, so bestehen einige Reste $m$ aus nicht durch $p$ teilbaren Zahlen; andere sind durch $pp$, aber nicht durch eine höhere Potenz von $p$ teilbar; wieder andere lassen sich durch $p^4$, aber nicht. durch $p^5$ teilen, und so weiter bis zu denen, die durch $p^{\pi-2}$, aber nicht durch $p^{\pi-1}$ oder durch $p^{\pi-1}$, aber nicht durch $p^\pi$ teilbar sind, je nachdem, ob $\pi$ gerade oder ungerade ist. Schließlich kommt der Rest $0$ hinzu, der einzige durch $p^\pi$ teilbare Rest (vgl. Artikel $102$). Bezeichnen wir nun ohne nähere Festlegung mit $\mu$ die quadratischen Reste der Zahl $p$ unter $p$ ohne null (deren Anzahl $=\frac12(p-1)$ ist), so lassen sich diese verschiedenen Restklassen wie folgt darstellen. Die ersten, die nicht durch $p$ teilbar sind, werden durch $\mu+kp$ dargestellt; dabei sind für $k$ alle ganzen Zahlen von $0$ bis $p^{\pi-1}-1$ einzusetzen, sodass die Anzahl aller in dieser Form enthaltenen Reste $=\frac12(p-1)p^{\pi-1}$ ist; für jeden von ihnen gilt $M=2$. Die Summe aller diesen Resten entsprechenden Terme in $\Pi$ ist
\[
\begin{aligned}
&=2\Sigma r^{\mu+kp}=2\Sigma r^\mu\pdot\Sigma r^{kp}\\
&=2\Sigma r^\mu\pdot\frac{r^{p^\pi}-1}{r^p-1}=0
\end{aligned}
\]
Die zweite Klasse der Reste wird durch $\mu pp+kp^3$ dargestellt; dabei sind für $k$ alle ganzen Zahlen von $0$ bis $p^{\pi-3}-1$ einzusetzen, sodass die Anzahl aller in dieser

\SourceLeaf{524}Form enthaltenen Reste $=\frac12(p-1)p^{\pi-3}$ ist; für jeden von ihnen gilt jedoch $M=2p$. Die Summe der daraus entstehenden Terme in $\Pi$ wird
\[
\begin{aligned}
&=2p\Sigma r^{\mu pp+kp^3}=2p\Sigma r^{\mu pp}\pdot\Sigma r^{kp^3}\\
&=2p\Sigma r^{\mu pp}\pdot\frac{r^{p^\pi}-1}{r^{p^3}-1}=0
\end{aligned}
\]
vorausgesetzt, dass $\pi>3$. Ebenso wird die dritte, vierte usw. Klasse durch $\mu p^4+kp^5$, $\mu p^6+kp^7$ usw. dargestellt, wobei für $k$ alle ganzen Zahlen von $0$ bis $p^{\pi-5}-1$, $p^{\pi-7}-1$ usw. zu nehmen sind; für diese gilt $M=2pp$, $M=2p^3$ usw. Die Summe der aus der dritten, vierten usw. Klasse entstehenden Terme in $\Pi$ verschwindet, sofern jeweils $\pi>5$, $\pi>7$ usw.. gilt.
\par Daraus folgt für den Fall, dass $\pi$ gerade ist: In $\Pi$ bleiben nur die dem Rest $0$ entsprechenden Terme übrig, die $=1$ sind; für diese gilt aber $M=p^{\frac12\pi}$, sodass die Summe aller Terme in $\Pi$ $=p^{\frac12\pi}$ wird.
\BookRule{.27\textwidth}

\clearpage\GaussNewcommand{\BookRunningTitle}{Gauss an Dirichlet.}
\begingroup\fontsize{10.5}{12}\selectfont
\pdfbookmark[0]{Gauss an Dirichlet.}{de-gauss-an-dirichlet}\hypertarget{de-gauss-an-dirichlet}{}\zlabel{de-gauss-an-dirichlet}
\begin{center}\textbf{GAUSS AN DIRICHLET.}\end{center}
\begin{center}
\begin{tabular}{ll}
\hline
An Herrn&\\
\quad Herrn \textsc{Lejeune Dirichlet}&\quad in Paris.\\
\hline
\end{tabular}
\end{center}
Schon früher hätte ich Ihnen meinen Dank für die mir so freundlich übersandte Abhandlung und die große Freude, die Sie mir damit bereitet haben, ausgesprochen, wenn ich nicht zunächst etwas über den Erfolg dessen hätte erfahren wollen, was ich in Berlin im Hinblick auf Ihre Wünsche und, wie ich hinzufügen kann, meine eigenen zu tun versucht habe. Ich freue mich außerordentlich, jetzt aus einem Brief des Sekretärs der Akademie in Berlin zu erfahren, dass wir hoffen können, man werde Ihnen bald im Vaterland eine angemessene feste Stelle verschaffen wollen.

\par\SourceLeaf{525}Je seltener diese Neigung ist, desto mehr freut es mich, dass Sie sich dem Teil der Mathematik so stark verbunden fühlen, der seit jeher mein Lieblingsstudium ist. Ich wünsche Ihnen von Herzen äußere Verhältnisse, unter denen Sie möglichst weitgehend Herr Ihrer Zeit und der Wahl Ihrer Arbeiten bleiben. Mich selbst hinderten gleich nach dem Erscheinen meiner Disquisitiones andersartige Beschäftigungen und später meine äußeren Verhältnisse sehr daran, meiner Neigung in dem gewünschten Maß zu folgen. Statt eines zweiten Teils dieses Werks, den ich früher beabsichtigte, werde ich mich aller Wahrscheinlichkeit nach darauf beschränken müssen, von Zeit zu Zeit eine Abhandlung über einen einzelnen Gegenstand vorzulegen.
Die drei bisher erschienenen Abhandlungen dieser Art im 16. Band der hiesigen Commentationen und im ersten und vierten Band der Commentationes recentiores enthalten jedoch (abgesehen von einem Teil der zweiten) keine der Fragen, die ich schon 1801 für die Fortsetzung im Blick hatte, sondern neue. Auch meine späteren Arbeiten dieser Art betreffen daher einen neuen Gegenstand, nämlich die Theorie der biquadratischen Reste, die ich in etwa drei Abhandlungen darzustellen denke. Die erste davon wird bald für den sechsten Band der Comment. rec. gedruckt werden; die Hauptmaterialien für das Übrige sowie für die ähnliche Theorie der kubischen Reste sind im Wesentlichen als erledigt anzusehen, obwohl davon noch wenig ordentlich zu Papier gebracht ist.
\par Empfehlen Sie mich bitte Herrn von \textsc{Humboldt}, falls er noch in Paris ist, und entschuldigen Sie, dass ich ihm jetzt nicht selbst schreibe, mit meiner Sorge, mein Brief könnte ihn nicht erreichen, da er, wie ich höre, Paris verlassen wollte.
\par\Needspace{5\baselineskip}Mit aufrichtiger Hochschätzung
\par\nobreak\noindent\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}r@{}}
&Ihr ergebenster\\
Göttingen, den 13. September 1826.&C. F. \textsc{Gauss}.\\
\end{tabular*}
\BookRule{.25\textwidth}
\par\endgroup

\clearpage\SourceLeaf{526}\pdfbookmark[1]{Für Ihr gütiges Schreiben}{de-gauss-dirichlet-fur-ihr-gutiges-schreiben}
Für Ihren freundlichen Brief und die freundliche Übersendung Ihrer beiden Abhandlungen danke ich Ihnen, mein sehr geschätzter Freund, aufs Verbindlichste. Mit Freude sehe ich das wachsende Interesse, das man jetzt den Untersuchungen der höheren Arithmetik entgegenzubringen beginnt. Die gelungene Art, wie Sie das Zweite über die biquadratische Residualität der Zahl 2 aus dem Ersten ableiten, hat mir sehr gefallen.
\par Vermutlich hat der 6. Band unserer Commentationen jetzt Breslau erreicht, sodass Ihnen meine Commentatio prima über die biquadratischen Reste inzwischen wohl bekannt ist. Bei einer passenden Gelegenheit würde ich Ihnen auch gern einen Sonderabdruck übersenden. Für das darin vorkommende Theorem hätte ich zwischen mehreren Beweisarten wählen können; Ihnen wird aber nicht entgehen, warum ich hier den dort ausgeführten Beweis vorgezogen habe: vor allem deshalb, weil die Einordnung von 2 bei den Moduln, für die es quadratischer Nichtrest ist (unter $B$ oder $D$), als wesentlicher Bestandteil des Theorems gelten muss, auf den die meisten anderen Beweisarten nicht anwendbar scheinen.
\par Die ganze Untersuchung, deren Stoff ich schon seit 23 Jahren vollständig besitze, die Beweise der Haupttheoreme (zu denen das Theorem in der ersten Abhandlung noch \textit{nicht} zu rechnen ist) aber seit etwa 14 Jahren \textemdash{} (wobei ich wünsche und hoffe, an Letzteren, den Beweisen, noch einiges vereinfachen zu können) \textemdash{}, habe ich auf ungefähr 3 Abhandlungen angelegt. Mit der Abfassung der zweiten habe ich bereits begonnen und hoffe, sie bald zu vollenden, sofern die mir neuerdings wieder übertragenen Vermessungsarbeiten dabei nicht noch eine Verzögerung verursachen.
\par Das Schlusstheorem $b\equiv\frac12rr\, (\mathrm{mod}.p)$ hatte ich schon vor drei Jahren ebenfalls in den hiesigen gel. Anzeigen bekannt gemacht und auf den merkwürdigen Knoten hingewiesen, der dabei noch zu lösen war; bisher habe ich aber nicht gehört, dass jemand einen Versuch dazu unternommen hätte. Vor einigen Tagen ist mir nun die Lösung für die \textit{eine Hälfte} tatsächlich gelungen. Dieser Fund hat mir umso mehr Freude gemacht, als er sich überhaupt nicht auf Induktion stützt \textemdash{} denn ich gestehe, dass ich gerade \textit{diesen} Zusammenhang nicht erwartet hätte \textemdash{}, sondern a priori auf die Verbindung anderer \textit{sehr verschlungener} und interessanter, schon 28 Jahre alter, aber noch völlig unveröffentlichter Untersuchungen,

\SourceLeaf{527}die in der Schlussanmerkung der Disquis. Arithm. S. 668 [\textsc{Gauss} Werke Bd. I. S. 466] leicht angedeutet sind.
\par Es handelt sich dabei um ein ausreichendes Kriterium für den Fall, dass $p$ die Form $8n+5$ hat.
\par Die Anzahl der Klassen, welche die binären Formen in jeder der beiden Gattungen für die Determinante $-p$ bilden, sei $=k$. Der Anfang einer von mir bis zur Determinante $-3000$ aufgestellten Tafel steht in Disquis. Arithm. S. 520. [Art. 303.] Außerdem ist zu beachten, dass für ein $p$ der angenommenen Form stets $k=2m+1$ gilt, wenn $m$ die Anzahl der Zerlegungen von $p$ in drei positive Quadrate bezeichnet (ich sage positive, um $0$ auszuschließen). Dies hat \textsc{Legendre} durch Induktion gefunden; in den Disquis. Arithm. wurde es erstmals aus der Theorie der \textit{ternären} Formen bewiesen. Es gilt zum Beispiel
\begingroup\fontsize{8.7}{11}\selectfont\setlength{\arraycolsep}{2pt}
\[
\begin{array}{r*{10}{c}l}
\text{für }p=&5,&13,&29,&37,&53,&61,&101,&109,&149,&157&\text{usw.}\\
k=&1,&1,&3,&1,&3,&3,&7,&3,&7,&3&\\
m=&0,&0,&1,&0,&1,&1,&3,&1,&3,&1&\\[5pt]
&&&\overline{\begin{array}{c}4\\9\\16\end{array}}&\overline{\vphantom{\begin{array}{c}0\\0\\0\end{array}}\hspace{1em}}&\overline{\begin{array}{c}1\\16\\36\end{array}}&\overline{\begin{array}{c}9\\16\\36\end{array}}&\SourceVectorBrace{\begin{array}{ccc}1&4&16\\36&16&36\\64&81&49\end{array}}&\overline{\begin{array}{c}9\\36\\64\end{array}}&\SourceVectorBrace{\begin{array}{ccc}1&4&36\\4&64&64\\144&81&49\end{array}}&\overline{\begin{array}{c}4\\9\\144\end{array}}&
\end{array}
\]
\endgroup
Unter dieser Voraussetzung ist der Wert von $b$, der $\equiv\frac12rr\, (\mathrm{mod}.p)$ ist, stets
\[
{}\equiv2k+a-1\equiv4m+a+1\ (\mathrm{mod}.8)
\]
Dadurch ist das Vorzeichen von $b$ vollständig bestimmt. Hier sehen Sie 22 Beispiele; damit verdopple ich den Umfang der am Ende der Abhandlung gegebenen Tafel.
\begin{center}
\begin{tabular}{r|r|r|r||r|r|r|r}
$p$&$k$&$a$&$b$&$p$&$k$&$a$&$b$\\\hline
$5$&$1$&$+1$&$+2$&$181$&$5$&$+9$&$+10$\\
$13$&$1$&$-3$&$-2$&$197$&$5$&$+1$&$-14$\\
$29$&$3$&$+5$&$+2$&$229$&$5$&$-15$&$+2$\\
$37$&$1$&$+1$&$-6$&$269$&$11$&$+13$&$+10$\\
$53$&$3$&$-7$&$-2$&$277$&$3$&$+9$&$+14$\\
$61$&$3$&$+5$&$-6$&$293$&$9$&$+17$&$+2$\\
$101$&$7$&$+1$&$-10$&$317$&$5$&$-11$&$+14$\\
$109$&$3$&$-3$&$+10$&$349$&$7$&$+5$&$+18$\\
$149$&$7$&$-7$&$-10$&$373$&$5$&$-7$&$+18$\\
$157$&$3$&$-11$&$-6$&$389$&$11$&$+17$&$-10$\\
$173$&$7$&$+13$&$+2$&$397$&$3$&$-19$&$-6$\\
\end{tabular}
\end{center}

\par\SourceLeaf{528}Die Vorschrift lässt sich also auch so ausdrücken; (stets unter der Voraussetzung $p\equiv5\ (\mathrm{mod}.8)$)
\[
\begin{aligned}
\text{Es ist }b&\equiv a+1\ (\mathrm{mod}.8),&\quad&\text{wenn }m\text{ gerade}\\
b&\equiv a+5&&\text{wenn }m\text{ ungerade.}
\end{aligned}
\]
Ich wage noch keine Vermutung darüber, ob ein noch einfacheres Kriterium möglich ist, mit dem sich der Fall des geraden $m$ von dem ungeraden Fall \textit{im Voraus} unterscheiden ließe, also ohne den Wert von $m$ selbst zu kennen, da diese Verbindung, wie ich schon oben bemerkt habe, noch ganz neu ist.
\newpage
\par Für den Fall $p\equiv1\ (\mathrm{mod}.8)$ bleibt zwar die obige Kongruenz $b\equiv2k+a-1\ (\mathrm{mod}.8)$ richtig, sie entscheidet aber nicht mehr über das Vorzeichen von $b$, da sowohl der positive als auch der negative Wert von $b$ ihr genügt. Hier ist nämlich $k$ immer gerade, $=2m$ (wenn $m$ dieselbe Bedeutung wie oben hat) oder $=2m+2$, wenn $m$ die Anzahl der Zerlegungen von $p$ in 3 positive \textit{ungleiche} Quadrate bezeichnet, und $b\equiv0\ (\mathrm{mod}.4)$ oder $b\equiv-b\ (\mathrm{mod}.8)$. Ich vermute, dass der Fall $p\equiv1\ (\mathrm{mod}.8)$ oder $b\equiv0\ (\mathrm{mod}.4)$ einer tieferen Untersuchung bedarf und vielleicht wiederum
\[
\begin{aligned}
b&\equiv4\ (\mathrm{mod}.8)&&\text{leichter als }b\equiv0\ (\mathrm{mod}.8)\\
b&\equiv8\ (\mathrm{mod}.16)&&\text{leichter als }b\equiv0\ (\mathrm{mod}.16)
\end{aligned}
\]
usw.
\par\Needspace{5\baselineskip}Mit ausgezeichneter Hochachtung beharre ich
\par\nobreak\noindent\hfill Ihr freundschaftlich ergebenster
\par\nobreak\noindent Göttingen, den 30. Mai 1828.\hfill C. F. \textsc{Gauss}.
\BookRule{.25\textwidth}

\clearpage\SourceLeaf{529}\GaussNewcommand{\BookRunningTitle}{Bemerkungen.}
\pdfbookmark[0]{Bemerkungen.}{de-bemerkungen-second-impression}\hypertarget{de-bemerkungen-second-impression}{}\zlabel{de-bemerkungen-second-impression}
\begin{center}\textbf{BEMERKUNGEN.}\end{center}
\BookRule{.16\textwidth}
In diesen zweiten Band von \textsc{Gauss}’ Werken habe ich alle Abhandlungen, Aufsätze und Tafeln aus dem Gebiet der höheren Arithmetik aufgenommen, soweit sie nicht schon in den sieben Abschnitten der \textit{Disqu. Arithm.} enthalten sind: die fünf in den ‘\textit{Commentationes societatis regiae scientiarum Gottingensis}’ (in Quart) veröffentlichten Abhandlungen, die in den ‘\textit{Göttingischen Gelehrten Anzeigen}’ (in Oktav) erschienenen Besprechungen sowohl dieser eigenen als auch einiger fremder Schriften (von \textsc{Gauss} nicht unterzeichnet, aber durch die Akten der Göttinger Universitätsbibliothek als seine Arbeiten bestätigt), sowie eine Auswahl aus dem handschriftlichen Nachlass.
\par Beim zweiten Abdruck habe ich noch die Tafeln ‘Circuli quadratura nova’, ‘Zur Berechnung der Logarithmen’, ‘Quadratorum myrias prima’, ‘Indizes der Primzahlen im höheren Zahlenbereich’, ‘Hilfstafel zur Lösung der unbestimmten Gleichung $A=fxx+gyy$ mit dem Ausschlussverfahren’, ferner ‘Sectio octava’, soweit sie niedergeschrieben ist, und schließlich zwei Briefe von \textsc{Gauss} an \textsc{Dirichlet} als wesentliche Stücke der Geschichte der höheren Arithmetik hinzugefügt.
\par Damit die Gegenstände in einem so umfangreichen Band leichter zu überblicken sind, werden die Lehrsätze einheitlich durch den Druck hervorgehoben. Um den Gebrauch sowohl der älteren Ausgaben als auch der vorliegenden zu erleichtern, sind bei Verweisen auf die Disq. Arithm. die Seitenzahlen durch die Artikelnummern ersetzt, bei Angaben von Abhandlungen die Veröffentlichungsorte durch die eigenen Titel. Die Anmerkung, die ursprünglich Artikel 2 der Abhandlung ‘\textit{Theorematis arithmetici demonstratio nova}’

\SourceLeaf{530}beigegeben war und eine Berichtigung von Artikel 139 der Disqu. Arithm. enthielt, ist dort an der betreffenden Stelle eingefügt. Die Anmerkung auf Seite 91 ist einer handschriftlichen Notiz entnommen. Im Übrigen unterscheidet sich die vorliegende Ausgabe von den früheren nur durch die Berichtigung einiger Druckfehler. Die von mir hinzugefügten Einschaltungen sind durch eckige Klammern [\,] gekennzeichnet.
\par Die \textit{Tafel des quadratischen Charakters der Primzahlen} ist nach dem Muster der Tabula II der Disqu. Arithm. gedruckt, die in Artikel 99 beschrieben und (in Artikel 331) vorzugsweise zur Zerlegung von Zahlen verwendet wird. Die Schriftzüge der Handschrift mit dem Titel ‘\textit{Quadratorum numeris primis divisorum residua lateralia}’ ähneln am meisten denen des zweiten Teils der Tafel zur Umwandlung gemeiner Brüche in Dezimalbrüche. Anstelle der waagerechten Striche, die einen quadratischen Rest anzeigen, enthält sie kleine Kreise; diejenigen in benachbarten waagerechten oder senkrechten Reihen sind jeweils durch Linien verbunden. Bei der Korrektur fielen mir mehrere Fehler auf. Bei einer einmaligen Vergleichung mit \textsc{Jacobi}’s \textit{Canon Arithmeticus} fand ich dann 190 Abweichungen in den angegebenen Charakteren und durch direkte Bestimmung Übereinstimmung mit jenen gedruckten Tafeln. Entsprechend ist die Ausgabe hier berichtigt.
\par Der erste Teil der \textit{Tafel zur Umwandlung gemeiner Brüche in Dezimalbrüche} ist hier ähnlich wie Tabula III der Disqu. Arithm. eingerichtet. Er enthält für die Primzahlen und ihre Potenzen $p^\pi$ zwischen 3 und 463 die Mantissen $(1)$, $(2)\dotstwo(0)$ der Dezimalbrüche von $\frac{10\pdot r}{p^\pi}$, $\frac{10\pdot rr}{p^\pi}\dotstwo\frac{10}{p^\pi}$. Dabei bedeutet $r$ die Einheit, sodass $(1)=(2)=\dotstwo(0)$ gilt, wenn 10 eine Primitivwurzel von $p^\pi$ ist; andernfalls bezeichnet $r$ die kleinste derjenigen Primitivwurzeln von $p^\pi$, für die als Basis der Index von 10 seinen kleinsten Wert annimmt. Die von 1 verschiedenen Werte von $r$ habe ich zur Erleichterung des Gebrauchs auf Seite 420 der Tafel beigefügt. Die Handschrift, die auch noch nicht die Unterscheidungsziffern der verschiedenen Perioden enthält, ähnelt äußerlich am meisten der Analysis residuorum und scheint zeitlich vor dem hier als zweiten Teil der ganzen Tafel angeordneten Stück zu liegen.
Dieser zweite Teil enthält für die Primzahlen und ihre Potenz $p^\pi$ zwischen 467 und 997 die Mantissen der Dezimalbrüche von $\frac{100}{p^\pi}$. Die Handschrift gibt die Teiler in absteigender Reihenfolge an und schließt mit den Worten: \textit{Explicitus October} 11. 1795. Im Druck habe ich beim Teiler 191 in Periode $(1)$ die 71. Ziffer hinzugefügt und beim Teiler 829 eine Zahl zwischen der 151. und 152. Ziffer weggelassen.
\par Der erste Teil der \textit{Tafel der Häufigkeit der Primzahlen}, die \textsc{Gauss} selbst in einem Brief (Seite 444) erläutert, gibt die Anzahl der Primzahlen in jeder der ersten 1000 Tausendergruppen an und liegt in einer Handschrift von \textsc{Gauss} vor. Im Nachlass fehlen jedoch die im Brief angedeuteten Abzählungen der Hundertergruppen der ersten Million, die eine bestimmte Anzahl von Primzahlen enthalten. Der andere Teil der Tafel, für die zweite und dritte Million, stammt aus einer Handschrift von \textsc{Goldschmidt} allein. Herr \textsc{Meissel} hat durch Abzählung und durch seine Formel die folgenden Berichtigungen zu Seite 436 und 437 gefunden:

\SourceLeaf{531}
\begin{center}
\begin{tabular}{rrr@{\hspace{2em}}rrr}
\shortstack{Tausender-\\gruppe} & \textsc{Gauss} & \shortstack{Wahrer\\Wert} & \shortstack{Tausender-\\gruppe} & \textsc{Gauss} & \shortstack{Wahrer\\Wert} \\
$20$ & $102$ & $104$ & $546$ & $68$ & $69$ \\
$159$ & $87$ & $77$ & $601$ & $75$ & $76$ \\
$199$ & $96$ & $86$ & $625$ & $68$ & $78$ \\
$206$ & $85$ & $83$ & $668$ & $73$ & $74$ \\
$245$ & $78$ & $88$ & $675$ & $69$ & $73$ \\
$289$ & $85$ & $77$ & $784$ & $74$ & $75$ \\
$290$ & $84$ & $85$ & $800$ & $81$ & $71$ \\
$334$ & $80$ & $81$ & $879$ & $68$ & $78$ \\
$352$ & $80$ & $81$ & $985$ & $74$ & $70$ \\
$501$ & $78$ & $79$ &  &  &  \\
\end{tabular}
\end{center}
\par Die im Brief von \textsc{Gauss} an \textsc{Encke} erwähnte Formel \textsc{Encke}’s scheint die folgende
\[
\frac{n}{\log n}\overset{2\log n}{\surd}10
\]
zu sein, die \textsc{Encke} in einem Brief an \textsc{Gauss} vom 4. Dezember 1849 mitteilt.
\par Die \textit{Tafel der Anzahl der Klassen binärer quadratischer Formen} gibt die Anzahl der Geschlechter und Klassen sowie den Index der Irregularität für die negativen Determinanten in den Hundertergruppen 1 bis 30, 43, 51, 61, 62, 63, 91 bis 100, 117 bis 120 an; ferner in einer gesonderten Zusammenstellung für die der 1., 3. und 10. Tausendergruppe, für die ersten 800 der Formen $-(15n+7)$ und $-(15n+13)$ sowie für einige sehr große Determinanten; außerdem für die positiven Determinanten der 1., 2., 3., 9. und 10. Hundertergruppe und für einige weitere. Die Handschrift besteht aus einzelnen Zetteln mit unterschiedlich eingerichteten Tafeln. So steht bei den älteren das Wort Ordo anstelle von Genus, bei den einzelnen Hundertergruppen mit Ausnahme der 9. und 10. positiver Determinanten, aber auch bei einzelnen vorläufigen Zusammenstellungen in Tausendergruppen.
Zur besseren Übersicht ist hier durchweg die Bezeichnung der Disqu. Arithm. gewählt. Aus Platzmangel stehen die größten und kleinsten Quotienten der Klassenanzahl geteilt durch die Determinante sowie die Anzahl der Determinanten, deren Quotient innerhalb bestimmter Grenzen liegt, nicht unter den einzelnen Hundertergruppen, sondern zusammen am Ende der Tafel für die negativen Determinanten. Einige erhaltene Aufzeichnungen scheinen darauf hinzudeuten, dass \textsc{Gauss} zunächst die Klassen für diejenigen Determinanten berechnet hat, die derselben Hundertergruppe und demselben Rest beim Teiler 15 angehören. Die Determinanten dieser Abteilungen wurden dann nach der Anzahl der Geschlechter und Klassen geordnet, zuletzt alle derselben Hundertergruppe angehörigen auf die hier wiedergegebene Weise.
In die Tafeln der einzelnen Hundertergruppen sind manche spätere Berichtigungen eingefügt, nicht aber in die Zusammenstellungen in Tausendergruppen. Datierungen enthalten nur die beiden Tafeln mit den Determinanten der Formen $-(15n+7)$ und $-(15n+13)$, und zwar entsprechend ‘\textit{Expl. In. Febr. 1801}’ und ‘\textit{Expl. 27 Febr. 1807.}’
\par In diesen Tafeln habe ich unter anderem die folgenden Fehler bemerkt. Zur leichteren Kontrolle füge ich die Periodenzahlen der Fundamentalklassen hinzu, etwa $4\pdot\ 4\pdot\ 2$ bei der Determinante

\begingroup\setlength{\tabcolsep}{5.8pt}\SourceLeaf{532}$-11713$ sowie die Zahlen, die durch Formen der jeweiligen Fundamentalklassen dargestellt werden, etwa $31\pdot\ 37\pdot\ 2$. Wie in meiner Abhandlung in Band 14 der Abhandlungen der Königlichen Gesellschaft der Wissenschaften zu Göttingen sind dabei als Fundamentalklassen solche Klassen genommen, die zusammen mit den Klassen ihrer Perioden durch Komposition jede eigentlich primitive Klasse der Determinante einmal und nur einmal erzeugen.
\par\Needspace{5\baselineskip}Die folgenden Angaben sind bereits weggelassen:
\begin{longtable}{rcrl}
Hundertergruppe 9 & G. IV $\mathinner{.\,.\,.}$ & $3\pdot,$ & $-827[21::3]$ \\
26 & IV & $14$ & $-2587[24::11]$ \\
26 & VIII & $6$ & $-2564[56::3]$ \\
91 & I & $111$ & $-9059[117::5]$ \\
120 & IV & $32$ & $-11956{}^{*}2^{*}[36\pdot2::11\pdot49]$ \\
1 & I & $2$ & $+37[3::3]$ \\
2 & I & $2$ & $+101[3::4]$ \\
\end{longtable}
\par\Needspace{5\baselineskip}und hinzugefügt:
\begin{longtable}{rcrl}
Hundertergruppe 9 & G. IV $\mathinner{.\,.\,.}$ & $3\dotstwo$ & $-828[6\pdot2::31\pdot23]$ \\
26 & IV & $14$ & $-2586[28\pdot2::7\pdot2]$ \\
26 & VIII & $6$ & $-2565[12\pdot2\pdot2::7\pdot2\pdot5]$ \\
91 & I & $117$ & $-9059[117::5]$ \\
120 & IV & $32$ & $-11966{}^{*}2^{*}[32\pdot4::5\pdot83]$ \\
1 & I & $3$ & $+37[3::3]$ \\
2 & I & $3$ & $+101[3::4]$ \\
\end{longtable}
\par Bei der Tafel für Hundertergruppe 3 und der letzten auf Seite 476, die in der Handschrift zusammen mit einer äußerlich anders als hier gedruckt eingerichteten Aufzeichnung der Hundertergruppen 1 und 2 vorkommen, sind die zwölf Abteilungen statt mit I. Ordo unicus. 1; I. O. 2; I. O. 3; I. O. 4; II. Ordines duo. 1. 1; II. O. 1. 2; II. O. 2. 2; II. O. 3. 3; III. Ordines quatuor. 1. 1. 1. 1; III. O. 1. 1. 2. 2; III. O. 2. 2. 2. 2; IV. Ordines octo 1. 1. 1. 1. 1. 1. 1. 1; hier auf die sonst verwendete Weise mit G. I. 1; G. I. 3; G. I. 5; G. I. 7; G. II. 1; G. II. 2; G. II. 3; G. II. 5; G. IV. 1; G. IV. 2; G. IV. 3; G. VIII. 1; bezeichnet. Die Rechnung ergibt nämlich etwa 269. I. $3\ [3::4]$; 235. IV. $3\ [6\pdot2::3\pdot5]$; 401. I. $5\ [5::9]$; 577. I. $7\ [7::3]$; 727. II. $5\ [10::3]$. (Genera I statt Genus I auf Seite 469 ist ein Druckfehler).
\par\Needspace{5\baselineskip}Wegen Druckfehlern ist wegzulassen:
\begin{longtable}{rcrl}
Hundertergruppe 27. & G. IV $\dotsfour$ & $16\mathinner{.\,.\,.}$ & $-2624{}^{*}3^{*}$ \\
93 & IV & $16$ & $-9216$ \\
118 & VIII & $4$ & $-11713{}^{*}3^{*}$ \\
\end{longtable}
\par\Needspace{5\baselineskip}und hinzuzufügen:
\begin{longtable}{rcrl}
Hundertergruppe 27. & G. IV $\dotsfour$ & $16\mathinner{.\,.\,.}$ & $-2624{}^{*}2^{*}[16\pdot4::3\pdot16]$ \\
93 & IV & $16$ & $-9216{}^{*}2^{*}[16\pdot4::5\pdot9]$ \\
118 & VIII & $4$ & $-11713{}^{*}2^{*}[4\pdot4\pdot2::31\pdot37\pdot2]$ \\
\end{longtable}
\par\Needspace{5\baselineskip}Nach meiner Berechnung ist außerdem wegzulassen:
\begin{longtable}{rcrl}
Hundertergruppe 10. & G. II $\dotsfour$ & $9\mathinner{.\,.\,.}$ & $-972[6\pdot3::7\pdot13]$ \\
17 & IV & $4$ & $-1660[10\pdot2::11\pdot5]$ \\
20 & IV & $12$ & $-1982[24::3]$ \\
21 & IV & $6$ & $-2096[30\pdot2::3\pdot4]$ \\
23 & IV & $9$ & $-2221[18::10]$ \\
24 & IV & $12$ & $-2376[12\pdot2\pdot2::5\pdot8\pdot8]$ \\
29 & IV & $9$ & $-2887[25::8]$ \\
61 & IV & $7$ & $-6028[12\pdot2::13\pdot4]$ \\
96 & VIII & $13$ & $-9594[20\pdot2\pdot2::31\pdot2\pdot13]$ \\
118 & IV & $25$ & $-11780[16\pdot4\pdot2::3\pdot8\pdot19]$ \\
118 & VIII & $16$ & $-11780[16\pdot4\pdot2::3\pdot8\pdot19]$ \\
119 & VIII & $16$ & $-11840[24\pdot2\pdot2::5\pdot9\pdot7]$ \\
\noalign{\SourceLeaf{533}}
Tausendergruppe I & G. II $\mathinner{.\,.\,.}$ & $3\mathinner{.\,.\,.}$ & $-541[10::11]$ \\
I & II & $4$ & $-415[10::13]$ \\
I & II & $8$ & $-527[18::3]$ \\
I & II & $8$ & $-722[18::3]$ \\
I & II & $9$ & $-194[20::5]$ \\
I & II & $9$ & $-459[6\pdot3::5\pdot9]$ \\
I & II & $9$ & $-972[6\pdot3::7\pdot13]$ \\
I & II & $11$ & $-842[26::13]$ \\
I & IV & $3$ & $-784[8\pdot2::5\pdot4]$ \\
I & IV & $4$ & $-532[4\pdot2::13\pdot7]$ \\
I & IV & $5$ & $-425[12\pdot2::3\pdot17]$ \\
I & IV & $5$ & $-608[12\pdot2::13\pdot27]$ \\
I & IV & $5$ & $-629[18\pdot2::5\pdot2]$ \\
III & II & $15$ & $-2578[16::13]$ \\
X & I & $111$ & $-9059[117::5]$ \\
\multicolumn{2}{l}{Formen $-(15n+13)$ IV} & $4$ & $-2788{}^{*}2^{*}[8\pdot2::19\pdot17]$ \\
\end{longtable}
\par\Needspace{5\baselineskip}und hinzuzufügen:
\begin{longtable}{rcrl}
Hundertergruppe 10. & G. II $\dotsfour$ & $9$ & $-972{}^{*}3^{*}[6\pdot3::7\pdot13]$ \\
17 & IV & $12$ & $-1700[24\pdot2::3\pdot17]$ \\
20 & IV & $12$ & $-1937[24\pdot2::7\pdot2]$ \\
21 & IV & $6$ & $-2097[12\pdot2::47\pdot2]$ \\
23 & IV & $9$ & $-2224[18\pdot2::5\pdot16]$ \\
24 & IV & $12$ & $-2366[24\pdot2::3\pdot2]$ \\
29 & IV & $9$ & $-2885[18\pdot2::3\pdot5]$ \\
61 & IV & $6$ & $-6028[12\pdot2::13\pdot4]$ \\
96 & VIII & $13$ & $-9546[26\pdot2\pdot2::5\pdot3\pdot37]$ \\
118 & IV & $25$ & $-11750[50\pdot2::3\pdot47]$ \\
118 & VIII & $16$ & $-11780{}^{*}2^{*}[16\pdot4\pdot2::3\pdot8\pdot19]$ \\
119 & VIII & $16$ & $-11840{}^{*}2^{*}[16\pdot4\pdot2::3\pdot16\pdot5]$ \\
Tausendergruppe I. & G. II $\dotsfour$ & $5\mathinner{.\,.\,.}$ & $-415[10::13]$ \\
I & II & $5$ & $-541[10::11]$ \\
I & II & $9$ & $-459{}^{*}3^{*}[6\pdot3::5\pdot9]$ \\
I & II & $9$ & $-527[18::3]$ \\
I & II & $9$ & $-722[18::3]$ \\
I & II & $9$ & $-972{}^{*}3^{*}[6\pdot3::7\pdot13]$ \\
I & II & $10$ & $-194[20::5]$ \\
I & II & $13$ & $-842[26::13]$ \\
I & IV & $2$ & $-532[4\pdot2::13\pdot7]$ \\
I & IV & $4$ & $-784[8\pdot2::5\pdot4]$ \\
I & IV & $6$ & $-425[12\pdot2::3\pdot17]$ \\
I & IV & $6$ & $-608[12\pdot2::13\pdot27]$ \\
I & IV & $9$ & $-629[18\pdot2::5\pdot2]$ \\
III & II & $15$ & $-2518[30::19]$ \\
X & I & $117$ & $-9059[117::5]$ \\
\multicolumn{2}{l}{Formen $-(15n+13)$ IV} & $4$ & $-2788[8\pdot2::19\pdot17]$ \\
\end{longtable}
\par Die Tafeln \textit{zur Kreisteilung} geben für 2452 Zahlen der Formen $aa+1$, $aa+4$, $aa+9$, $\dotsfour aa+81$ sämtliche ungeraden Primteiler $p$ neben dem zugehörigen $a$ an, und zwar in den Fällen, in denen alle Primteiler unter 200 liegen; nur dann werden $aa+1$ usw. zerlegbar genannt.
\par Zur leichteren Übersicht beim Gebrauch hat \textsc{Gauss} für jede Tafel, aus der sich die vollständigen Zerlegungen von Zahlen einer der besonderen Formen bestimmen lassen, eine Hilfstafel aufgestellt. Sie enthält neben jeder Primzahl $p$ diejenigen Zahlen $a$, deren um 1 oder $4\mathinner{.\,.\,.}$ vermehrtes Quadrat $p$ als größten Primteiler hat.
\par Der Hauptzweck der Tafeln ist die Erleichterung der genauen Berechnung von Bögen, deren Kotangenten gegebene rationale Zahlen sind. Zunächst lassen sich mit ihrer Hilfe die Bögen für kleine Kotangenten aus Bögen für große Kotangenten zusammensetzen. Dadurch werden die noch nötigen Berechnungen der Reihen, die die Bögen durch ihre Kotangenten ausdrücken, auf ein sehr geringes Maß beschränkt. Die darauf gerichteten Entwicklungen im handschriftlichen Nachlass sind wenig umfangreich; die folgende ist am weitesten fortgeführt. Darin bezeichnen
\[
\begin{array}{l}
[2]\ [5]\ [13]\ [17]\ [29]\ [37]\ [41]\ [53]\ [61]\mathinner{.\,.\,.}[197]\\
(18)\ (57)\ (239)\ \left(\frac{79}{3}\right)\mathinner{.\,.\,.}
\end{array}
\]
die Bögen zu den Kotangenten
\[
1\quad2\quad\frac{3}{2}\quad4\quad\frac{5}{2}\quad6\quad\frac{5}{4}\quad\frac{7}{2}\quad\frac{6}{5}\mathinner{.\,.\,.}14\quad18\quad57\quad239\quad\frac{79}{3}\mathinner{.\,.\,.}
\]
Mit Hilfe der Tafeln wurde durch Zerlegung von $18+i$, $57+i$, $239+i$ in ihre komplexen Primfaktoren
\[
\begin{aligned}
(18)&=2[2]-2[5]-[13]\\
(57)&=-[2]+3[5]-[13]\\
(239)&=3[2]\phantom{-2[5]}-4[13]
\end{aligned}
\]
\endgroup

\SourceLeaf{534}gefunden und daraus
\[
\begin{aligned}
{}[2]&=12(18)+8(57)-5(239)\\
{}[5]&=7(18)+5(57)-3(239)\\
{}[13]&=9(18)+6(57)-4(239)
\end{aligned}
\]
ferner mit Hilfe der Tafeln
\[
\begin{aligned}
(268)&=-2[5]+2[13]-[17]\quad\raisebox{.4ex}{$\pdot$}\\
(38)&=-[5]\phantom{+2[13]}+2[17]
\end{aligned}
\]
und daraus durch Elimination von $[17]$ und Einsetzen der zuvor erhaltenen Werte von $[5]$, $[13]$
\[
(38)+2(268)=(18)-(57)-(239)
\]
Die Elimination von $(18)$ ergab dann die neue Bestimmung
\[
\begin{aligned}
{}[2]&=12(38)+20(57)+7(239)+24(268)\\
{}[5]&=7(38)+12(57)+4(239)+14(268)\\
{}[13]&=9(38)+15(57)+5(239)+18(268)\\
{}[17]&=4(38)+6(57)+2(239)+7(268)
\end{aligned}
\]
\par Nach der aufeinanderfolgenden Anwendung der Kotangenten 117, 327, 882, 18543, 307, 278, 378, 829, 993, 2943, 447, 606, 931, 1143, 1772, 6118, 34208, 44179, 85353, 485298, 17772, 9466, 330182, 5257, 114669, 12943 sind schließlich $[2][5]\mathinner{.\,.\,.}[61]$ durch $(5257)$, $(9466)\mathinner{.\,.\,.}(485298)$ ausgedrückt und ihre Koeffizienten in den folgenden Spalten zusammengestellt:
\begingroup\fontsize{9.5}{12}\selectfont\setlength{\tabcolsep}{2.3pt}
\begin{center}
\begin{tabular}{r|r|r|r|r|r|r|r|r|r}
 & $5257$ & $9466$ & $12943$ & $34208$ & $44179$ & $85353$ & $114669$ & $330182$ & $485298$ \\\hline
$2$ & $+2805$ & $-398$ & $+1950$ & $+1850$ & $+2021$ & $+2097$ & $+1484$ & $+1389$ & $+808$ \\
$5$ & $+1656$ & $-235$ & $+1151$ & $+1092$ & $+1193$ & $+1238$ & $+876$ & $+820$ & $+477$ \\
$13$ & $+2100$ & $-298$ & $+1460$ & $+1385$ & $+1513$ & $+1570$ & $+1111$ & $+1040$ & $+605$ \\
$17$ & $+875$ & $-124$ & $+608$ & $+577$ & $+630$ & $+654$ & $+463$ & $+433$ & $+252$ \\
$29$ & $+1359$ & $-193$ & $+945$ & $+896$ & $+979$ & $+1016$ & $+719$ & $+673$ & $+391$ \\
$37$ & $+590$ & $-84$ & $+410$ & $+389$ & $+425$ & $+441$ & $+312$ & $+292$ & $+170$ \\
$41$ & $+2410$ & $-342$ & $+1675$ & $+1589$ & $+1736$ & $+1802$ & $+1275$ & $+1193$ & $+694$ \\
$53$ & $+994$ & $-141$ & $+691$ & $+655$ & $+716$ & $+743$ & $+526$ & $+492$ & $+286$ \\
$61$ & $+2481$ & $-352$ & $+1725$ & $+1637$ & $+1788$ & $+1855$ & $+1313$ & $+1229$ & $+715$ \\
\end{tabular}
\end{center}\endgroup
\begingroup\raggedright
\par Von der Richtigkeit dieser Gleichungen, die zur Bestimmung von $[2][5]\dotsfour[61]$ dienen können, überzeugt man sich unmittelbar anhand der Zerlegungen, die sich aus den obigen Tafeln ergeben:\par\endgroup
\begingroup\fontsize{10}{13}\selectfont\setlength{\arraycolsep}{1.3pt}
\[
\begin{array}{r@{\;}rrrrrrrrr}
(5257)={} & [2] & +2[5] & -[13] & +[17] & \pdot & \pdot & -[41] & \pdot & -[61] \\
(9466)={} & 2[2] & \pdot & \pdot & \pdot & -[29] & -3[37] & \pdot & \pdot & -[61] \\
(12943)={} & [2] & -4[5] & +3[13] & \pdot & \pdot & \pdot & \pdot & \pdot & -[61] \\
(34208)={} & 2[2] & -[5] & -2[13] & +[17] & +[29] & \pdot & \pdot & -2[53] & \pdot \\
(44179)={} & 3[2] & \pdot & -3[13] & -2[17] & -[29] & \pdot & \pdot & +[53] & \pdot \\
(85353)={} & -[2] & -[5] & +[13] & -[17] & \pdot & -[37] & +2[41] & -[53] & \pdot \\
(114669)={} & -3[2] & \pdot & \pdot & +[17] & \pdot & +[37] & \pdot & +2[53] & +2[61] \\
(330182)={} & -4[2] & +5[5] & +[13] & \pdot & +[29] & -[37] & -[41] & \pdot & +[61] \\
(485298)={} & -2[2] & -[5] & +4[13] & \pdot & -2[29] & +[37] & \pdot & +[53] & \pdot \\
\end{array}
\]
\endgroup

\SourceLeaf{535}\par Die bisher von den Rechnern verwendeten Verfahren zur Bestimmung von $\frac{\pi}{4}=(1)$ stellt \textsc{Gauss} in der folgenden Übersicht zusammen
\begingroup\fontsize{10}{13}\selectfont\setlength{\tabcolsep}{3pt}
\begin{longtable}{@{}l p{.74\linewidth}@{}}
\textsc{Machin} & $(1)=4(5)-(239)$\par auch \textsc{Clausen} \\[3pt]
\textsc{Euler} & ${}=(2)+(3)$\par (\textsc{Euler} an \textsc{Goldbach} 1746 Mai 28) \\[3pt]
\textsc{Vega} & ${}=5(7)+2(\frac{79}{3})$\par (\textsc{Vega} Thesaurus logar. p. 633) \\[3pt]
\textsc{Vega} & ${}=2(3)+(7)$\par auch \textsc{Clausen} (Astr. Nachr. Bd. 25. S. 209) \\[3pt]
\textsc{Rutherford} & ${}=4(5)-(70)+(99)$\par (Philos. Trans. 1841. p. 283) \\[3pt]
\textsc{Dase} & ${}=(2)+(5)+(8)$\par (\textsc{Crelle} Journal. Bd. 27. S. 198) \\[3pt]
\textsc{Gauss}. 1. & ${}=12(18)+8(57)-5(239)$ \\[3pt]
\textsc{Gauss}. 2. & ${}=12(38)+20(57)+7(239)+24(268)$ \\[3pt]
\end{longtable}\endgroup
\par Die ersten Rechnungen für die Tafeln stammen aus der Zeit der Ausarbeitung der \textit{Disquiss. Arr.}; sie wurden dann besonders in den Jahren 1846 und 47 vorangebracht. Am 21. Juli 1847 waren 2283 Zerlegungen in der hier wiedergegebenen Ordnung in Tafeln gebracht. Die übrigen 169 wurden später berechnet, und ich habe sie in diesen Abdruck eingeordnet, der sich in der Einrichtung vom Original nur durch die zur Erleichterung des Satzes verwendete Wiederholung der Faktoren anstelle von Potenzen unterscheidet.
\par Die Handschriften mit diesen letzten Rechnungen scheinen die Ergebnisse in der Form zu enthalten, in der sie unmittelbar gefunden wurden. Die Reihenfolge der Zahlen $a$ lässt vermuten, dass nur für die kleineren die Teiler von $aa+1$ usw. aufgesucht wurden und die größeren Zahlen daraus durch besondere Kunstgriffe hervorgingen. Aufgezeichnet ist aber nur die folgende Regel: \textit{Aus drei Zahlen $a$, $2a-n$, $2a+n$ findet sich eine vierte}
\[
\frac{4a^3-(nn-3)a}{nn+1}
\]
\textit{Diese ist für $n=0$ und $n=1$ stets eine ganze Zahl, sonst nur}
\[
\begin{aligned}
&\textit{für}\quad a\equiv0\quad\textit{und}\quad\equiv\pm\surd-1\quad mod(nn+1)\quad\textit{wenn }n\textit{ gerade}\\
&\textit{und für}\quad a\equiv0\quad\textit{und}\quad\equiv\pm\surd-1\quad mod\frac{nn+1}{2}\quad\textit{wenn }n\textit{ ungerade}
\end{aligned}
\]
\begin{center}
\begin{tabular}{lrrr}
\textit{Beispiele} & $a=253,$ & $n=6,$ & $1750507$\\
 & $a=294,$ & $n=11,$ & $832902$\\
 & $a=119,$ & $n=1,$ & $3370437$\\
 & $a=57,$ & $n=3,$ & $74043$\\
 & $a=123,$ & $n=9,$ & $90657$
\end{tabular}
\end{center}
\par Zur vierten Zahl gehören nämlich keine anderen Primteiler als zu den ersten drei; davon sind nur diejenigen ungeraden Primteiler ausgeschlossen, die zur Zahl $n$ gehören.
\par Die Tafel ‘\textit{Quadratorum myrias prima}’ enthält in der Überschriftenzeile die Tausender und Hunderter, in der ersten senkrechten Spalte die Zehner und Einer der Grundzahl, ferner in der letzten

\SourceLeaf{536}senkrechten Spalte jeder einzelnen Tafel die drei niedrigsten Ziffern des Quadrats und im Inneren die vier oder fünf höheren Ziffern des Quadrats.
\par Die Tafel ‘\textit{Indizes der Primzahlen im höheren Zahlenbereich}’ enthält in der obersten waagerechten Reihe den jeweiligen Modul, in der zweiten Reihe die verwendete Basis, in der ersten senkrechten Spalte die Restzahlen und im Inneren die Indizes. Die Sterne $*$ bezeichnen die Nullreste.
\par Die Handschrift des Fragments ‘\textit{Achter Abschnitt. Ausführlichere Betrachtung einiger Untersuchungen zur Kreisteilung}’ scheint aus der Zeit der Umarbeitung der ‘Analysis residuorum’ in die ‘Disquisitiones arithmeticae’ zu stammen. Die Briefe von \textsc{Gauss} an \textsc{Dirichlet} bestätigen die Ansicht, dass \textsc{Gauss} auch in der höheren Arithmetik erheblich mehr entdeckt hat, als sich im Nachlass findet.
\begin{flushright}\textsc{Schering}.\end{flushright}
\BookRule{.25\textwidth}

\clearpage
\GaussNewcommand{\BookRunningTitle}{Inhalt.}
\SourceLeaf{537}\pdfbookmark[0]{Inhalt.}{de-historical-contents}\hypertarget{de-historical-contents}{}\zlabel{de-historical-contents}
\begin{center}\Large INHALT.\par\medskip
\large GAUSS’ WERKE, BAND II. HÖHERE ARITHMETIK.
\end{center}
\BookRule{.25\textwidth}
\par\medskip\Needspace{5\baselineskip}\textit{Abhandlungen.}
\begingroup\fontsize{10}{13}\selectfont
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.60\linewidth}@{\quad}>{\raggedright\arraybackslash}p{.24\linewidth}@{\quad}r@{}}
Ein neuer Beweis eines arithmetischen Satzes .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 1808 Jan. .\,. & Seite 1 \\[3pt]
Summation einiger besonderer Reihen .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 1808 Aug. .\,. & — 9 \\[3pt]
Neue Beweise und Erweiterungen des Fundamentaltheorems in der Theorie der quadratischen Reste .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 1817 Febr. . & — 47 \\[3pt]
Theorie der biquadratischen Reste. Erste Abhandlung .\kern.1em.\kern.4em.\,.\,.\,.\,.\,. & 1825 Apr. . & — 65 \\[3pt]
Theorie der biquadratischen Reste. Zweite Abhandlung .\,.\,.\,.\,.\,. & 1831 Apr. . & — 93 \\[3pt]
\end{longtable}\endgroup
\par\medskip\Needspace{5\baselineskip}\textit{Besprechungen eigener Schriften.}
\begingroup\fontsize{10}{13}\selectfont
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.60\linewidth}@{\quad}>{\raggedright\arraybackslash}p{.24\linewidth}@{\quad}r@{}}
Ein neuer Beweis eines arithmetischen Satzes .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 1808 Mai .\,. & — 151 \\[3pt]
Summation einiger besonderer Reihen .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 1808 Sept. . & — 155 \\[3pt]
Fundamentaltheorem in der Theorie der Reste usw. .\,.\,.\,.\,.\,.\,.\,. & 1817 März . & — 159 \\[3pt]
Theorie der biquadratischen Reste. Abh. I. .\,.\,.\,.\,.\,.\,.\,.\,.\,. & 1825 April . & — 165 \\[3pt]
Theorie der biquadratischen Reste. Abh. II. .\,.\,.\,.\,.\,.\,.\,.\,.\,. & 1831 April . & — 169 \\[3pt]
\end{longtable}\endgroup
\par\medskip\Needspace{5\baselineskip}\textit{Besprechungen fremder Schriften.}
\begingroup\fontsize{10}{13}\selectfont
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.60\linewidth}@{\quad}>{\raggedright\arraybackslash}p{.24\linewidth}@{\quad}r@{}}
[\textsc{Dalberg}] Untersuchungen über die arithmetische und geometrische Irreduzibilität der Zahlen und ihrer Potenzen .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 1809 März . & — 181 \\[3pt]
\textsc{Chernac}. Arithmetisches Sieb .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 1812 März . & — 181 \\[3pt]
\textsc{Burckhardt}. Teilertafeln .\,.\,.\,.\,.\,.\,. & 1814 Nov. 1816 Nov. 1817 Aug. . & — 183 \\[3pt]
\textsc{Erchinger}. Konstruktion des Siebzehnecks .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 1825 Dez. . & — 186 \\[3pt]
\textsc{Seeber}. Untersuchungen über die Eigenschaften der positiven ternären quadratischen Formen .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 1831 Juli .\,. & — 188 \\[3pt]
\end{longtable}\endgroup

\SourceLeaf{538}\par\medskip\Needspace{5\baselineskip}\textit{Nachlass.}
\begingroup\fontsize{10}{13}\selectfont
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.86\linewidth}@{\quad}r@{}}
\multicolumn{2}{@{}l}{Untersuchung der Reste:}\\[3pt]
Sechstes Kapitel. Erster Teil. Lösung der Kongruenz $x^m-1\equiv0$ .\,.\,.\,.\,.\,.\,.\,.\,. & Seite 199 \\[3pt]
Achtes Kapitel. Allgemeine Untersuchungen über Kongruenzen .\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 212 \\[3pt]
Weiterentwicklung der Untersuchungen über reine Gleichungen .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 243 \\[3pt]
Beweis einiger Sätze über die Perioden der Klassen binärer quadratischer Formen .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 266 \\[3pt]
Über den Zusammenhang zwischen der Anzahl der Klassen, in die binäre quadratische Formen zerfallen, und ihrer Determinante. I. II\,.\,. X .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 269 \\[3pt]
Geometrischer Aspekt der ternären Formen .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 305 \\[3pt]
Zur Theorie der biquadratischen Reste. I.\,.\,. VI .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 313 \\[3pt]
Zur Theorie der komplexen Zahlen. I.\,.\,. VI .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 387 \\[3pt]
Tafel des quadratischen Charakters der Primzahlen .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 399 \\[3pt]
Tafel zur Umwandlung gemeiner Brüche in Dezimalbrüche .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 411 \\[3pt]
Tafel der Häufigkeit der Primzahlen .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 435 \\[3pt]
Tafel der Anzahl der Klassen binärer quadratischer Formen .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 449 \\[3pt]
Tafel zur Kreisteilung .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 477 \\[3pt]
Neue Quadratur des Kreises .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,-\,.\,.\,.\,.\,.\,.\,. & — . 497 \\[3pt]
Zur Berechnung der Logarithmen .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 501 \\[3pt]
Die ersten zehntausend Quadrate .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 504 \\[3pt]
Indizes der Primzahlen im höheren Zahlenbereich .\,.\,.\,.\,.\,.\,.\,.\,.\,,\,.\,.\,.\,.\,. & — 506 \\[3pt]
Hilfstafel zur Lösung der Gleichung $A=fxx+gyy$ .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 509 \\[3pt]
Achter Abschnitt. Ausführlichere Betrachtung einiger Untersuchungen zur Kreisteilung.  & — 510 \\[3pt]
Briefe von \textsc{Gauss} an \textsc{Dirichlet} .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\kern.6em.\,.\,.\,. & — 514 \\[3pt]
\end{longtable}\endgroup
\begingroup\fontsize{10}{13}\selectfont
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.86\linewidth}@{\quad}r@{}}
\textit{Bemerkungen} .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & — 519 \\[3pt]
\end{longtable}\endgroup
\BookRule{.25\textwidth}
\begin{center}
GÖTTINGEN,\par\smallskip
DRUCK DER DIETRICHSCHEN UNIVERSITÄTSBUCHDRUCKEREI.\par\smallskip
W. FR. KAESTNER.
\end{center}

\clearpage
\endgroup
\end{document}